\documentclass[11pt]{article}
\usepackage[margin=1in]{geometry}
\usepackage[T1]{fontenc}
\usepackage{lmodern,microtype,amsmath,amssymb,amsthm,mathtools}
\usepackage{booktabs,enumitem,indentfirst,tabularx,xurl,xcolor}
\usepackage[unicode,colorlinks=true,urlcolor=blue,linkcolor=blue,linktoc=all,citecolor=blue,pagebackref]{hyperref}
\renewcommand*{\backrefalt}[4]{\ifcase#1\or Cited on p.~#2.\else Cited on pp.~#2.\fi}

\usepackage{needspace}
\hypersetup{pdfauthor={Baiying Liu},pdftitle={Base change, induction and descent}}
\makeatletter
\newcommand{\ps@basechange}{
  \def\@oddhead{\hfil\normalfont\small\scshape
    \ifodd\value{page}Base change, induction and descent\else Baiying Liu\fi\hfil}
  \let\@evenhead\@oddhead
  \def\@oddfoot{\hfil\normalfont\thepage\hfil}
  \let\@evenfoot\@oddfoot}
\renewcommand*{\@pnumwidth}{2.4em}
\renewcommand*{\@tocrmarg}{3.2em}
\renewcommand*{\l@subsection}{\@dottedtocline{2}{1.5em}{3.8em}}
\renewcommand*{\l@section}[2]{\ifnum\c@tocdepth>\z@
    \addpenalty{-\@highpenalty}\vskip 1em plus 1pt
    \begingroup\bfseries\@dottedtocline{1}{0em}{2.7em}{#1}{#2}\endgroup
  \fi}
\makeatother
\newcommand{\topic}[1]{\par\medskip\noindent\textbf{#1}\par\nobreak}
\newcommand{\sectionopening}[1]{#1\par\smallskip}
\makeatletter
\let\basechangeparttoc\l@part
\renewcommand*{\l@part}[2]{\Needspace{7\baselineskip}\basechangeparttoc{#1}{#2}}
\makeatother
\newcommand{\paperpart}[1]{\par\Needspace{11\baselineskip}\addvspace{2.5ex}\refstepcounter{part}\expandafter\def\csname @currentlabelname\endcsname{#1}\addcontentsline{toc}{part}{\thepart\hspace{1em}#1}{\raggedright\Large\bfseries Part~\thepart.\quad #1\par}\nobreak}
\newcommand{\proofstep}[1]{\par\smallskip\noindent\textit{#1.}\enspace}
\title{Base change, induction and descent}
\author{Baiying Liu}
\date{}
\newcommand{\Q}{\mathbb Q}
\newcommand{\C}{\mathbb C}
\newcommand{\A}{\mathbb A}
\newcommand{\GL}{\mathrm{GL}}
\newcommand{\Z}{\mathbb Z}
\newcommand{\R}{\mathbb R}
\newcommand{\Gal}{\operatorname{Gal}}
\newcommand{\SL}{\mathrm{SL}}
\newcommand{\Ind}{\operatorname{Ind}}
\newcommand{\Res}{\operatorname{Res}}
\newcommand{\Irr}{\operatorname{Irr}}
\newcommand{\tr}{\operatorname{tr}}
\newcommand{\rk}{\operatorname{rk}}
\newcommand{\Stab}{\operatorname{Stab}}
\newcommand{\Nm}{\operatorname{N}}
\newcommand{\nr}[1]{|\cdot|^{#1}}
\newcommand{\pair}[2]{\langle #1,#2\rangle}
\newcommand{\ind}{\mathcal I}
\newcommand{\res}{\mathcal R}
\newcommand{\eps}{\varepsilon}
\newcommand{\cond}{\mathsf T}
\newcommand{\ord}{\operatorname{ord}}
\newcommand{\gr}{\mathcal G}
\newcommand{\ol}{\overline}
\newcommand{\tw}[2]{{}^{#1}\!#2}
\newcommand{\one}{\mathbf 1}
\newtheorem{thm}{Theorem}[section]
\newtheorem{prop}[thm]{Proposition}
\newtheorem{lem}[thm]{Lemma}
\newtheorem{cor}[thm]{Corollary}
\newtheorem{supplem}{Lemma}

\makeatletter
\def\BR@citex[#1]#2{\leavevmode\Hy@backout{#2}\BRorg@citex[{#1}]{#2}}
\makeatother
\begin{document}
\maketitle
\thispagestyle{empty}

\begin{abstract}
The result of this paper is reconstructed from the Lean files posted on GitHub
by the anonymous author \textit{constantterm} \cite{CT}.
Let $K/k$ be a finite extension of number fields. For isobaric automorphic
representations of general linear groups we study base change from $k$ to
$K$, automorphic induction from $K$ to $k$, and descent, with compatibility of
local parameters at every place.
For towers of cyclic extensions both strong transfers follow from the work
of Arthur--Clozel and Henniart \cite{AC,Hen}.
Applying weak induction to a base field \cite[Theorem~FB.6]{LiuSA},
the proportion statement of \cite[Definition~X.3\,(iv)]{LiuSA} and Theorem~\ref{varymainthm}, we obtain weak automorphic induction to
$\Q$ for every unitary cuspidal representation over every number field.
We deduce both strong transfers for arbitrary finite extensions in all
ranks and for all real exponents, and prove that their existence is
equivalent to this weak induction criterion.
From weak induction we also obtain the strong
Artin conjecture, matched at every place, together with the analytic
properties of Artin $L$-functions.
Applying \cite[Theorem~61.373F]{LiuLG}, we also obtain the converse: every unitary
isobaric sum whose archimedean parameters are trivial on $\C^\times$ is matched at
every place by an Artin representation. Separately, applying the Hecke
character result of \cite[Theorems~A.1 and~1.1(2)]{LiuFR}, we locate
the zeros of the meromorphic Artin completion by Brauer induction.
For a general Galois extension we classify descents by projective
representations of stabilizers using the resulting weak transfers between
intermediate fields. For a class of solvable Galois groups we give an
independent proof.
\end{abstract}
\tableofcontents

\section{Introduction}\label{intro}

\sectionopening{In this paper, we study base change and automorphic induction for $\GL_n$ over number fields and the corresponding descent problem. The results are reconstructed from the Lean files posted on GitHub by the anonymous author \textit{constantterm} \cite{CT} (\href{https://github.com/constantterm/gln}{\nolinkurl{github.com/constantterm/gln}}). Subsection~\ref{intro:main} states the main theorem, Subsection~\ref{intro:further} the further results, and Subsection~\ref{intro:scope} the dependencies of the proofs.}

Let $K/k$ be a finite extension of number fields. For a family
$T=(T_v)_v$ of local parameters of rank $n$ over $k$ and a family $S=(S_w)_w$
of rank $n$ over $K$ put
\[
 (\res_{K/k}T)_w=\Res^{W_{k_v}}_{W_{K_w}}T_v\quad(w\mid v),\qquad
 (\ind_{K/k}S)_v=\bigoplus_{w\mid v}\Ind_{W_{K_w}}^{W_{k_v}}S_w ,
\]
families of rank $n$ over $K$ and of rank $[K:k]\,n$ over $k$; at finite places
the factor $\SL_2(\C)$ acts throughout (see \eqref{loc}).
\emph{Transfer} asks whether these families are attached to isobaric
automorphic representations; \emph{descent} starts with an isobaric sum over
$K$ and asks whether it is the restriction of one over $k$.
A realization is \emph{weak} if it matches at almost all finite places and
\emph{strong} if it matches at every place.

\subsection{Main results}\label{intro:main}
\sectionopening{Our main result gives strong base change and automorphic induction
for every finite extension of number fields. We deduce the strong Artin
correspondence and classify descents over a finite Galois extension
in terms of projective representations of stabilizers.}

The starting point is weak induction to $\Q$. Write (SH) for the criterion
that for every number field $K$ and every unitary cusp $\sigma$ over $K$,
the family $\ind_{K/\Q}\sigma$ has a weak isobaric realization.
We apply Theorem~\ref{varymainthm} with weak induction to a base field
\cite[Theorem~FB.6]{LiuSA} and the proportion statement of \cite[Definition~X.3\,(iv)]{LiuSA} to obtain (SH). Theorem~\ref{singlethm}
then gives both transfers at every place. Conversely, taking $k=\Q$
in strong induction gives (SH).

For the weak products in (10)(a) and (18), we apply
Corollary~\ref{wp:tr1w}, which starts from the product over $\Q$ of
\cite[Theorem~9.3]{LiuSel}. This gives \hyperref[scope09:product]{(Tr1$^{\mathrm w}$)} (p.~\pageref{scope09:product}),
matching at almost all finite places. Neither the strong transfers nor
these weak products require a global Langlands group.

\paragraph{Notation for parts (10), (15) and (19)--(22) of Theorem~\ref{mainthm09}.}
The converse in (15) is equivalent to the finiteness law \hyperref[scope09:art]{(Ar)}
(p.~\pageref{scope09:art}): every cusp over $F$ with archimedean
parameters trivial on $\C^\times$ has the Frobenius eigenvalues of a
continuous finite-image Galois representation at almost all finite places.
This law does not involve a Langlands group. It holds over every number field by
\cite[Theorem~61.373F]{LiuLG}, with the frame conditions (Comp) and (Int) of \cite[\S61.10]{LiuLG}.

The extra unitarity and local matching assertions in (10), and parts (19)--(22), concern a
group $L$ with specified properties. We summarize the conditions of
\S\ref{lgroute}. Write $L_K$ for the inverse image of
$\Gal(\bar\Q/K)$ under the continuous surjection $g\colon L\to\Gal(\bar\Q/\Q)$.
An \emph{attached} representation matches Satake parameters at almost
all finite places. A \emph{compatible} one matches local parameters
at every place (pp.~\pageref{scope09:attach} and~\pageref{scope09:attachreal}).
\begin{itemize}
\item \hyperref[scope09:base]{(LG)} (p.~\pageref{scope09:base}) specifies $g$ and local maps
$\ell_p\colon W_{\Q_p}\times SU(2)\to L$ lifting the Galois maps. Every unitary cusp over every $K$
has an attached continuous unitary representation of $L_K$.
Conversely, over $\Q$ every such representation unramified at almost
all finite places is attached to an isobaric sum.
\item \hyperref[scope09:prime]{(LG$'$)} (p.~\pageref{scope09:prime}) extends this converse to
every $K$. \hyperref[scope09:plus]{(LG$^+$)} (p.~\pageref{scope09:plus}) includes a lift
$\ell_\infty\colon W_\R\to L$ at infinity and requires compatible realizations in
both directions over every $K$. Thus \hyperref[scope09:plus]{(LG$^+$)} implies \hyperref[scope09:prime]{(LG$'$)}.
\item \hyperref[scope09:three]{(LG3)} (p.~\pageref{scope09:three}) gives uniqueness up to
isomorphism for continuous unitary representations of $L_K$ unramified
with the same Frobenius eigenvalues at almost all finite places.
\item In (21), \hyperref[scope09:norm]{(LG$^\R$)} (p.~\pageref{scope09:norm}) gives a topological
decomposition $L\simeq\R_{>0}\times L^1$ with $L^1$ compact Hausdorff.
The first projection $\|\cdot\|$ satisfies $\|\ell_p(u,c)\|=|u|$ at each finite
prime. The extra condition \hyperref[scope09:infty]{(LG$^\R_\infty$)} (p.~\pageref{scope09:infty})
is $\|\ell_\infty(u)\|=|u|$.
\end{itemize}
All group representations in this description are finite-dimensional.
For the dependencies see \S\ref{intro:scope}, and for the proof outline
see \S\ref{outline}.

Throughout, $k\subset K$ are number fields and $E/F$ is a finite Galois
extension with group $G$. A sum is an isobaric sum of cusps $\pi\nr{x}$
with real exponents, as in \S\ref{parameters}. We use $\res_{K/k}$ and
$\ind_{K/k}$ for the operations on families in \eqref{loc}.

\begin{thm}[Main theorem]\label{mainthm09}
\emph{Transfers.}
\begin{enumerate}
\item[(1)] Every isobaric sum has a parameter at every place, of
its rank, and two isobaric sums of arbitrary real exponents with the same
Satake parameters at almost all finite places are equal
(Lemmas~\ref{uncond}(vii) and~\ref{pole}).
\item[(2)] For every finite extension $K/k$ and every exponent set,
the strong restriction of every sum over $k$ and the strong induction of
every sum over $K$ exist. They are unique, every weak realization equals the
strong one, $\rk\res_{K/k}A=\rk A$ and $\rk\ind_{K/k}B=[K:k]\rk B$
for sums $A$ over $k$ and $B$ over $K$, both preserve the exponent of each constituent, and both carry
unitary sums to unitary sums; since exponents are preserved, if
$\res_{K/k}A$ is unitary then $A$ is unitary. For unitary cusps the transfers have the Satake and
infinitesimal-character description of Corollary~\ref{satakeform}
(Theorem~\ref{singlethm}, Proposition~\ref{trequiv}, Lemmas~\ref{pole}
and~\ref{automatic} and the remarks before Proposition~\ref{adj},
Corollary~\ref{satakeform}). For a tower of cyclic extensions $K/k$ all of
this also follows directly from Theorem~\ref{cycthm}.
\item[(3)] If $A$ is a strong realization of $\ind_{K/k}B$, the
local $L$- and $\eps$-factors of $A$ are those of $B$ at every place, with
the factors $\lambda_{w/v}$ of Proposition~\ref{factors}; if moreover $B$ is
unitary, $A$ and $B$ have the same completed $L$-function, conductor, root
number and poles (Propositions~\ref{factors} and~\ref{completed}).
\item[(4)] At an archimedean place the restriction of the
parameter to $\C^\times$ behaves as in Lemma~\ref{archemb} under real and
complex conjugate embeddings, and a strong realization of $\res_{K/k}A$ has
the infinitesimal characters of $A$; in particular it is L-algebraic exactly
when $A$ is (Lemma~\ref{archemb} and the remark after it).
\item[(5)] Let $A$ be a unitary sum over $k$ and $B$ a unitary sum over $K$.
\begin{enumerate}
\item[(a)] The projection formula
$\Ind(\Res U\otimes V)=U\otimes\Ind V$ holds for the local parameters at every
place (\eqref{projection}).
\item[(b)] If $A'$ is a weak realization of $\res A$ and $B'$
one of $\ind B$, then $\pair{A}{B'\nr{it}}=\pair{A'}{B\nr{it}}$ and
$\pair{A^\vee}{B'\nr{it}}=\pair{A'^\vee}{B\nr{it}}$ for real $t$, and the
corresponding Rankin--Selberg pole orders agree
(Corollary~\ref{adjgiven}(i)).
\item[(c)] If $Y$ over $K$ and $Z$ over $k$ are isobaric sums with
the Satake multisets of $(\res A)\otimes B$ and $A\otimes(\ind B)$ at almost
all places, then $Z$ is the strong induction of $Y$
(Lemma~\ref{uncond}(ii), Proposition~\ref{trequiv}).
\end{enumerate}
\item[(6)] Let $A$ be a unitary sum over $k$ and $B$ a unitary sum over $K$.
By (2) and Proposition~\ref{adj}, $\res A$
is cuspidal if $A$ is a cusp occurring once in $\ind\res A$, and $\ind B$ is
cuspidal if $B$ is a cusp occurring once in $\res\ind B$. The converses hold as well (Corollary~\ref{lgcondlist}, item~1, by
Proposition~\ref{trcondlist}(i)). For towers of cyclic extensions they also
follow directly (Corollary~\ref{adjgiven}(ii),(iii) and the remark after it).
\item[(7)] Every cusp $\pi$ over $K$ has a conjugate
$\tw{\sigma}{\pi}$ over $K'$ for every isomorphism $\sigma\colon K\to K'$,
compatible with composition, unitarity and exponents
(Lemma~\ref{conjexist}). Let $b$ be a cusp over $K$. Then
$\ind_{K/k}b$ is cuspidal exactly when, for every embedding $\sigma$ of $K$
over $k$ other than the inclusion, $\res_{K\sigma(K)/K}b$ and
$\res_{K\sigma(K)/\sigma(K)}\tw{\sigma}{b}$ have disjoint supports; and the
double coset formula of Proposition~\ref{mackey} holds for every $E/F$
(Corollary~\ref{lgcondlist}, items~3 and~4, by
Proposition~\ref{trcondlist}(i)).
\item[(8)] Let $B$ be a unitary sum over $E$ and $B'$ a weak
realization of $I_1^GB$. Then $\sum_{g\in G}\tw{g}{B}$ is a weak realization
of $R_1^GB'$, strong if $B'$ is strong, and $B'$ is cuspidal exactly when $B$
is a cusp with trivial stabilizer in $G$. A sum over $E$ that is, up to a
finite invariant twist, a weak realization of a restriction from $F$ is
$G$-invariant (Lemma~\ref{uncond}(i),(vi)).
\item[(9)] For $K/k$ cyclic both strong transfers exist for
every exponent set, $\res\ind B=\sum_g\tw{g}{B}$ and
$\ind\res A=\sum_\eta A\eta$, a sum over $K$ descends exactly when it is
$\Gal(K/k)$-invariant, a sum over $k$ is induced exactly when it is invariant
under the characters of $C_k$ trivial on norms, and the cuspidality criteria
and fibres are as in Theorem~\ref{cycthm}; every surjection of $\Gamma_k$ onto
a cyclic group of order $d$ with kernel $\Gamma_K$ gives such a character of
order $d$ (Theorem~\ref{cycthm}, Lemmas~\ref{uncond}(iii)
and~\ref{automatic}).
\item[(10)] Products.
\begin{enumerate}
\item[(a)] For isobaric sums $\pi,\pi'$ over
$K$ of ranks $n,n'$ there is a unique isobaric sum $\pi\boxtimes\pi'$ of rank
$nn'$ whose Satake multiset at almost all places is
$\{ab:a\in\alpha_v,\ b\in\alpha'_v\}$, counted with multiplicity, for the Satake multisets
$\alpha_v,\alpha'_v$ of $\pi,\pi'$; it is additive, compatible with norm twists, and a unitary cusp
when $\pi,\pi'$ are unitary and it is a cusp. For a group satisfying \hyperref[scope09:prime]{(LG$'$)}, the product is unitary
for all unitary $\pi,\pi'$ (Lemma~\ref{trtensor}(i),(ii),
Proposition~\ref{trcondlist}(iii); Proposition~\ref{lgtensor}(a)).
\item[(b)] Let $L$ satisfy \hyperref[scope09:plus]{(LG$^+$)}. For isobaric sums $\pi,\pi'$ over $K$ with arbitrary
exponents, the parameter of $\pi\boxtimes\pi'$ at every place is the tensor
product of those of $\pi$ and $\pi'$ (Proposition~\ref{lgtensor}(b) and the
remark after its proof).
\end{enumerate}
\end{enumerate}

\emph{Strong Artin and Artin $L$-functions.} Let $\rho\colon\Gamma_F\to\GL_n(\C)$
be continuous, $n\ge1$, and $d=\dim\rho^{\Gamma_F}$.
\begin{enumerate}
\item[(11)] $\rho$ has finite image, its restrictions to the
local Weil groups form a family of rank $n$, and $\rho$ is determined up to
isomorphism by the eigenvalues of $\rho(\Phi_v)$ at almost all finite $v$
(Lemma~\ref{uncond}(iv)).
\item[(12)] There is exactly one isobaric sum $A_\rho$ over $F$ whose
parameter at every place is the restriction of $\rho$; it is unitary, and
every sum matched by $\rho$ at almost all finite places equals it. It is the
sum of the unitary cusps $A_{\rho_i}$ for the irreducible constituents
$\rho_i$ of $\rho$, so it is a cusp exactly when $\rho$ is irreducible;
$A_{\rho^\vee}=A_\rho^\vee$; $A_{\rho'}=A_\rho$ exactly when $\rho'\simeq\rho$;
and $\pair{A_\rho}{\one}=d$
(Corollary~\ref{sacor}).
\item[(13)] By (12), the function $(s(s-1))^d\Lambda(s,\rho)$ is entire, bounded
in vertical strips and of order at most one; it satisfies the functional
equation with $\eps(s,\rho,\psi)=W(\rho)N(\rho)^{1/2-s}$ and $|W(\rho)|=1$; and
it has no zeros outside $0<\Re s<1$, so that $\Lambda(s,\rho)$ has poles of
order exactly $d$ at $s=0,1$ and no others (Proposition~\ref{artinL}).
\item[(14)] Applying \cite[Theorems~A.1 and~1.1(2)]{LiuFR}, every zero
of the meromorphic function $(s(s-1))^d\Lambda(s,\rho)$ has real part
$\tfrac12$ (paragraph after Corollary~\ref{artinRH}).
\end{enumerate}

\emph{The converse.}
\begin{enumerate}
\item[(15)] Let $A$ be a unitary sum of rank $n$ over $F$. If a
continuous $\rho\colon\Gamma_F\to\GL_n(\C)$ matches $A$ at every place, then
the archimedean parameters of $A$ are trivial on $\C^\times$. Conversely, if the
archimedean parameters of $A$ are trivial on
$\C^\times$, there is a continuous $\rho\colon\Gamma_F\to\GL_n(\C)$ matching $A$
at every place, unique up to isomorphism, and $A$ is a cusp exactly when
$\rho$ is irreducible. This converse for every such $A$ over $F$
is equivalent to \hyperref[scope09:art]{(Ar)} over $F$, which holds by \cite[Theorem~61.373F]{LiuLG}
(Corollary~\ref{convartin} and the remark after it, Proposition~\ref{trcondlist}(i)).
\end{enumerate}

\emph{Descent and classification.} Let $\pi$ be a cusp over $E$,
$H=\Stab_G\pi$ and $O=\sum_{gH}\tw{g}{\pi}$.
\begin{enumerate}
\item[(16)] Using the transfers of (2), write $I_1^G\pi=\sum_am_aa$ on distinct cusps. Then
$R_1^Ga=m_aO$, $\sum_am_a^2=|H|$, $\pair{R_1^Ga}{\pi}=\pair{a}{I_1^G\pi}=m_a$
and $m_a^2[G:H]\le|G|$; the $a$ are all the cusps over $F$ whose
restrictions contain $\pi$, so $\pi$ occurs in the restriction of some cusp
over $F$. The map $I_H^G$ is a length-preserving bijection from descents of
$m\pi$ to $F_H$ onto descents of $mO$ to $F$, and a sum over $E$ descends
exactly when it is invariant and each orbit multiplicity satisfies the
dimension condition of~(17) (Corollary~\ref{lgcondlist}, items~5, 6 and~11, by
Proposition~\ref{trcondlist}(i)).
\item[(17)] $\theta\mapsto\beta_\theta$ is a homomorphism from the
finite invariant characters of $E$ onto $H^2(G,\C^\times)$, whose kernel
consists of the characters extending to $\Gamma_F$; the orbit of $\pi$ has
$[F_H:F]$ members (Lemma~\ref{uncond}(v),(vi)). If $\pi$ is
invariant it has a finite invariant twist $\pi\nu$ which is the restriction
of a cusp of the same rank, unitary when $\pi$ is; the class
$o_G(\pi)=\beta_{\nu^{-1}}\in H^2(G,\C^\times)$ of $\pi$ (Corollary~\ref{solvclass},
Theorem~\ref{main}) is independent of $\nu$, and an invariant cusp descends exactly
when $o_G(\pi)=0$. Descents of $mO$ correspond to isomorphism classes of
$m$-dimensional projective representations of $H$ with a fixed multiplier
representing $o_H(\pi)$, the class of $\pi$ relative to $E/F_H$, length
counting irreducible summands. For every
cusp $a$ over $F$ the length of $R_1^Ga$ divides $|G|$. A single invariant
finite twist makes a multiplicity-free sum of invariant cusps descend
exactly when their classes agree, and per-orbit finite twists, chosen over
the stabilizer fields, make every invariant sum descend
(Corollary~\ref{lgcondlist}, items~8--10, 12 and~15, by
Proposition~\ref{trcondlist}(i)).
\item[(18)] Let $a$ be a
cusp over $F$ with $R_1^Ga=\pi_0$ cuspidal. For every cusp $\xi$ over $F$ with
$R_1^G\xi=(\rk\xi)\one$, $a\boxtimes\xi$ is a cusp with
$R_1^G(a\boxtimes\xi)=(\rk\xi)\pi_0$; every cusp over $F$ whose restriction
contains $\pi_0$ is $a\boxtimes\xi$ for exactly one such $\xi$; and
$R_1^Ga'=\pi_0$ exactly when $a'=a\eta$ for a Hecke character $\eta$ of $F$
with $\eta_E=\one$. More generally, for an invariant cusp $\chi$ over $E$ with
$\pi_0\boxtimes\chi$ a cusp, $A\mapsto a\boxtimes A$ is a length-preserving
bijection from descents of $m\chi$ onto descents of $m(\pi_0\boxtimes\chi)$.
For invariant cusps $\pi,\pi'$ with $\pi\boxtimes\pi'$ a cusp,
$o_G(\pi\boxtimes\pi')=o_G(\pi)+o_G(\pi')$
(Propositions~\ref{lggallagher} and~\ref{lgobsadd},
Corollary~\ref{lgclifford}, by Proposition~\ref{trcondlist}(ii)).
\end{enumerate}

\emph{Clauses relative to a Langlands group.} Let $L$, $g$, $\ell_p$ and
$\ell_\infty$ be as in the structural parts of \hyperref[scope09:base]{(LG)} and \hyperref[scope09:plus]{(LG$^+$)}, with the
notions ``attached'' and ``compatible'' of \S\ref{lgroute}.
The representations of $L_k$ and $L_K$ in these clauses are finite-dimensional.
\begin{enumerate}
\item[(19)] Let $A$ be a unitary sum over $k$, $B$ one over $K$, $\rho$ a
continuous unitary representation of $L_k$ and $r$ one of $L_K$. If $\rho$
is compatible with $A$, then $\rho|_{L_K}$ is compatible with $B$ exactly when
$B$ is the strong restriction of $A$. If moreover $r$ is compatible with
$B$, then $\rho\simeq\Ind_{L_K}^{L_k}r$, a condition equivalent to the
character identity of Proposition~\ref{lgtransfer}(iv), implies that $A$ is
the strong induction of $B$; under \hyperref[scope09:three]{(LG3)} the converse holds
(Proposition~\ref{lgtransfer}(ii)--(iv)).
\item[(20)] Let $L$ satisfy \hyperref[scope09:prime]{(LG$'$)} and \hyperref[scope09:three]{(LG3)}. For a unitary sum $B$ over $K$ and a
representation $r$ of $L_K$ attached to $B$, $B$ is the strong restriction
of a sum over $k$ exactly when $r$ extends to a continuous unitary
representation of $L_k$, and every extension is attached to such a sum.
Under \hyperref[scope09:plus]{(LG$^+$)}, if $r$ is compatible with $B$, the sum may be taken with the
extension compatible with it (Proposition~\ref{lgdescent}).
\item[(21)] Let $B$ be a sum of rank $n$ over $K$ with arbitrary real exponents
and $\tau\colon L_K\to\GL_n(\C)$ a continuous semisimple representation attached
to $B$. For $L$ satisfying \hyperref[scope09:prime]{(LG$'$)}, \hyperref[scope09:three]{(LG3)} and \hyperref[scope09:norm]{(LG$^\R$)}, $B$ is the strong
restriction of a sum over $k$ exactly when $\tau$ extends to a continuous
$\rho\colon L_k\to\GL_n(\C)$, and every such $\rho$ is semisimple and attached
to a sum whose strong restriction is $B$. For $L$ satisfying \hyperref[scope09:plus]{(LG$^+$)}, \hyperref[scope09:norm]{(LG$^\R$)}
and \hyperref[scope09:infty]{(LG$^\R_\infty$)}, compatibility of $\tau$ with $B$ implies, even
without \hyperref[scope09:three]{(LG3)}, that every such extension
$\rho$ is compatible with a sum whose strong restriction is $B$
(Proposition~\ref{lgextension}(iv),(v)).
\item[(22)] Let $L$ satisfy \hyperref[scope09:plus]{(LG$^+$)} and \hyperref[scope09:three]{(LG3)}. For number fields $k\subset E_i$ and unitary
sums $f_i$ of rank $n_i$ over $E_i$, $1\le i\le s$, there is a global parameter
$\Phi$ of $(f_i)$ into the unitary form $\mathcal L$ of the $L$-group of
$\prod_i\Res_{E_i/k}\GL_{n_i}$, unique up to conjugation, whose composite
with each local map is a local parameter. Every continuous finite-dimensional
unitary representation $r\colon\mathcal L\to U(m)$ with $m\ge1$ has a unique
lift to an isobaric sum $Y$ of rank $m$ over $k$ whose parameter at every
place is $r$ composed with the local parameter. The sum $Y$ is unitary and
tempered at every place. It is a cusp exactly
when $r\circ\Phi$ is irreducible, the multiplicity of $\nr{-it}$ in $Y$ is the
multiplicity of the unique character $\nu_t$ of $L_k$ lifting $\nr{-it}$ in
$r\circ\Phi$, and the lift of $r^\vee$ is $Y^\vee$ (Proposition~\ref{lgglobal}).
\end{enumerate}
\end{thm}

\paragraph{Remark on the deductions in Theorem~\ref{mainthm09}.}
We explain how Theorem~\ref{varymainthm} and Corollary~\ref{wp:tr1w} enter the argument.
For a unitary cusp $\sigma$ of rank $n$ over $K$,
Theorem~\ref{varymainthm} with \cite[Theorem~FB.6]{LiuSA} and the proportion statement of \cite[Definition~X.3\,(iv)]{LiuSA} gives a unitary isobaric sum of rank $n[K:\Q]$ with the Satake multiset of $\ind_{K/\Q}\sigma$ at almost all primes. This is precisely the weak realization required in Theorem~\ref{singlethm}.

In (2), (SH) gives
condition (4) of Proposition~\ref{trequiv} by Theorem~\ref{singlethm}; so both
weak transfers of all unitary cusps exist for every $K/k$, and the remarks
before Proposition~\ref{adj}, with Lemmas~\ref{pole} and~\ref{automatic},
give uniqueness, the agreement of weak and strong realizations, the
preservation of exponents and the reflection of unitarity; the ranks are
those of \eqref{loc}. In (5)(c), Proposition~\ref{trequiv} gives a strong
realization of $\ind Y$, which is $Z$ by Lemma~\ref{uncond}(ii). In (6), (7)
and (16)--(17), Proposition~\ref{trcondlist}(i) applied to (SH) shows that the
conclusions of Corollary~\ref{lgcondlist} hold, items~1--15 with the qualification on item~15 stated there.

For (10)(a) and (18), Corollary~\ref{wp:tr1w}
supplies the weak products. This gives (Tr1$^{\mathrm w}$) over every number
field, without requiring the product to be unitary.
For (18), Proposition~\ref{trcondlist}(ii) now yields the conclusions of
Propositions~\ref{lggallagher} and~\ref{lgobsadd} and
Corollary~\ref{lgclifford}, with $\boxtimes$ as in Lemma~\ref{trtensor}.

In (12), (13) and the converse construction in (15), (SH)
enters through Proposition~\ref{trcondlist}(i), which gives the conditions
of Proposition~\ref{sa09} over every number field. Part (14) uses
Brauer induction and the Hecke character result directly.

\paragraph{Scope and alternative arguments.}
\begin{enumerate}
\item[(i)] The Langlands group gives an alternative implication.
By Proposition~\ref{lgprop}, (LG) implies (SH); (LG$'$)
implies in addition (Tr1$^{\mathrm w}$), by Proposition~\ref{lgtensor}(a) and the
paragraph after Proposition~\ref{trequiv}; by Proposition~\ref{lglaws},
(LG) and (LG$'$) follow from the laws (C), (C$'$), (A), (U) and (Gd) for every
$K$, (LG3) from (C), (U) and (Un$'$), and (LG$^+$) from these together with
(W). These laws do not supply the norm conditions
\hyperref[scope09:norm]{(LG$^\R$)} and
\hyperref[scope09:infty]{(LG$^\R_\infty$)} in (21).
\item[(ii)] Parts (19)--(22) describe the relation between automorphic
representations and representations of a given $L$. They make no
existence assertion for $L$. Parts (19), (20) and (22) concern unitary
sums. In (21) the norm on $L$ allows arbitrary real exponents.
\item[(iii)] Part~(14) concerns zeros. In a Brauer quotient it does not
exclude poles in the critical strip. Part~(13) supplies holomorphy there
by (12). The alternative argument in Corollary~\ref{artinRH} uses
(SH) and (StdRH). The converse in~(15) uses in addition \hyperref[scope09:art]{(Ar)},
which is \cite[Theorem~61.373F]{LiuLG}.
For $F=\Q$ and $n=2$, \hyperref[scope09:art]{(Ar)} includes attaching Galois
representations to Maass forms of Laplace eigenvalue $1/4$.
Weak induction supplies the passage from Galois representations to
automorphic sums in (12), whereas (Ar) supplies the reverse passage
on the specified class of cusps.
\item[(iv)] The local Langlands correspondence for $\GL_n$ over $p$-adic fields
is due to Harris and Taylor and to Henniart \cite{HaT,HenLLC}.
\item[(v)] Descent through $\ell$-adic Galois representations, that is, the
statement that a sum attached to a geometric $\ell$-adic representation $\tau$
descends exactly when $\tau$ extends, is not part of the theorem. For the CM fields of Theorem~\ref{regular},
Corollary~\ref{regdes} proves the criterion for a unitary sum satisfying
\eqref{regcm} on the combined lists, with irreducible Galois representations
for all its constituents at a common choice of $\ell,\iota$.
\item[(vi)] Several parts admit independent proofs in special cases. In
(2) and (6) this is the case for towers of cyclic extensions
(Theorem~\ref{cycthm}). For nilpotent $G$, parts (16) and~(17) follow directly
(Proposition~\ref{fib}, Theorem~\ref{main}, \S\ref{orbits}). For solvable $G$, the twisted descent and the counts of
descents follow from Theorems~\ref{solv}, \ref{recsol}
and~\ref{soltwist}. Theorem~\ref{nilcyc} gives the classification by
projective representations for the normal series and Sylow subgroups
specified there.
\end{enumerate}

\paragraph{Related results.}
The OpenAI series \emph{The arithmetic tensor curve} asserts results
overlapping with Theorem~\ref{mainthm09}. On a group of motions whose
irreducible unitary representations of dimension $n$ correspond to the
unitary cusps of rank $n$ \cite[Thm.~1.2, p.~2]{OpenATC8},
\cite[Thm.~16.2, p.~58]{OpenATC8} gives restriction, ordinary
induction and tensor induction along every finite extension, with the
local parameter at every place; compare parts (2), (9) and (19)--(21).
Algebraic operations on parameters, among them $\pi\boxtimes\pi'$, are
\cite[Thm.~15.3, p.~55]{OpenATC8}; compare (10) and (22). The strong Artin
conjecture with matching at every place is
\cite[Cor.~16.4, p.~60]{OpenATC8}; compare (12).
Separately, for every finite-image $\rho$ over every number field, with
$d=\dim\rho^{\Gamma_F}$ as in (13), \cite[Thm.~1.1, p.~1]{OpenAH09} states that
$(s(s-1))^d\Lambda(s,\rho)$ is entire with all its zeros on
$\Re s=\tfrac12$; compare (13) and (14).
For the converse in (15), \cite[Thm.~18.1, p.~64]{OpenATC8} attaches to
an L-algebraic cusp an irreducible geometric $\ell$-adic representation
with the same Weil--Deligne pair at every finite place, and
\cite[Prop.~2.5, p.~10]{OpenATC17} shows that a semisimple geometric representation
with all Hodge--Tate weights zero has finite image; compare
\hyperref[scope09:art]{(Ar)}. The proofs in this paper do not use these
results.

\subsection{Further results}\label{intro:further}
\sectionopening{We give a second approach to transfer through families of
cusps, together with independent results on local matching, small degrees
and solvable descent. The family argument is separate from the deduction
of Theorem~\ref{mainthm09} from weak induction.}
\begin{itemize}
\item Using Theorem~\ref{spectmass} (see \S\ref{familyroute} for its
ingredients), we prove a second reduction to automorphic
matches for a specified family of prime-rank Galois
representations after varying auxiliary towers
(Theorem~\ref{potential9}). Independently of the spectral evaluation in
Theorem~\ref{spectmass}, using Proposition~\ref{countfull} for inclusion in
the full classes, we count original cusps satisfying simultaneous congruences
(Theorem~\ref{ordmass}), construct their representations
with the prescribed local conditions
(Theorem~\ref{eligible9}) and prove the descent from
the towers (Proposition~\ref{flextower9}).
We further construct common residual arcs
at suitable levels (Theorem~\ref{bothends9}).
For the local continuation argument we use the statements of
\cite{DFpc9} collected in $(\mathrm{DF})$ in \S\ref{localcomp9}.
With these results Theorem~\ref{localgo9} gives local continuation from
a single family through an ordinary point, and Corollary~\ref{lastlocal9}
reduces the matching problem to Hecke occurrence on a global family
through a suitable ordinary point. Local continuation alone does not
give this global occurrence.
The automorphy criterion $\mathrm{(RT}_\Omega\mathrm)$ is stated in
\S\ref{item2hyp9}. When the normal closure of $K$ over $\Q$ is totally
real or CM, Proposition~\ref{cmitem2} shows that this criterion over the
CM fields $JF'$ supplies the simultaneous matches of Theorem~\ref{potential9}
for $K$. In general the list also includes non-CM fields.
\item Over every cubic or quartic extension we prove character
induction and base change through rank three at every place
(Theorems~\ref{cub} and~\ref{quartic}).
\item For a Galois extension $M/\Q$ with group $A_5$, not totally
real, every Hecke character of a subfield of $M$ attached to a
character of $\Gal(M/K')$, for a subfield $K'$ of $M$, has a strong unitary induction to $\Q$
(Proposition~\ref{icos} and Corollary~\ref{strongicos9}). The weak
induction uses the modularity of odd two-dimensional Artin
representations \cite{KW}, Kim's symmetric fourth power lift
\cite{Kim03}, and the published results cited
in the proof of Proposition~\ref{icos}. The passage to strong induction
uses Theorem~\ref{cmfull} and the results on which it rests. The
representation of $\GL_5$ obtained there is asserted to be an
isobaric sum, not to be cuspidal. For a quintic field $K$ we obtain
strong induction to $\Q$ of $\xi$ the product of a character of
the Galois group of the closure over $K$ and a character pulled back
from $\Q$, when the closure group is dihedral of order ten or Frobenius
of order twenty, or $A_5$ and not totally real, or $S_5$ with real
quadratic subfield and not totally real (Corollary~\ref{quintic9},
using Proposition~\ref{s5asai}, the modularity theorem of
\cite{PS16} and the Asai transfer of \cite{RamGO}). These characters are not of the kind
used in $(\mathrm{WI}_\xi)$ in Theorem~\ref{satest09}.
\item A given weak induction matches at all infinite places,
at every finite place where one side is tame, and everywhere if
the total rank is at most nine (Lemma~\ref{ratlocal}, Theorems~\ref{tamelocal},
\ref{morelocal} and~\ref{nine}). Only the comparison above $3$ in total
ranks six through nine uses $(\mathrm{Gan}_3)$ of \S\ref{gan3sec},
the adjoint lift from $\GL_3$ to $\GL_8$ at almost all places for
cusps with a supercuspidal component. In ranks eight and nine we also use
varying ramification in a dyadic comparison.
\item In all ranks a given weak induction between totally real or
CM fields is strong, with no solvability restriction. For weak
base change we prove this under solvability of the normal closure
(Theorem~\ref{cmfull}). For CM fields in a common CM overfield
solvable and Galois over the base, Theorem~\ref{regular} constructs
regular transfers and Corollary~\ref{regdes} characterizes descent
by extension of the associated Galois representation. Each result
specifies the lists in \eqref{regcm} and the attachments that must be
irreducible for one choice of $\ell,\iota$.
\item A rank $n$ local family is automorphic if its restrictions to $n$
cyclic extensions of pairwise coprime degrees greater than one are
automorphic in the same sense, for $n\ge3$. The sharp counts for
ranks one and two are two and three, respectively. Theorem~\ref{finite}
proves this and shows by local families over $\Q$ that these counts are
optimal in every rank.
\item For every solvable Galois extension we give an exact recursion
for descent multiplicities, prove divisibility of restriction length
and construct a finite twist for each cusp orbit giving a cuspidal
descent (Theorems~\ref{recsol} and~\ref{soltwist}).
\item For the groups in \eqref{affgroups}, including nonnormal
prime-degree fields with solvable closure, Theorem~\ref{affcriterion}
reduces binary base change, when the restriction to the closure is cuspidal
(the other case being Lemma~\ref{affsplit}), to a uniform pole
condition on an explicit family of quotients, or equivalently to a
trace bound; over $\Q$ a single quotient suffices.
\item For general Galois extensions, applying the weak transfers of Theorem~\ref{mainthm09}(2) among
intermediate fields, we classify the descents of sums by projective
representations of stabilizers (Theorem~\ref{main}). An independent argument gives the same description
for strong descent when $G$ is solvable and meets the Sylow
subgroup conditions of Theorem~\ref{nilcyc},
including groups with Sylow subgroups of class at most two
or chief factors of dimension at most seven
(Corollaries~\ref{class2} and~\ref{layerbound}). The dimension
bound behind this method is optimal for every prime $q$, with
obstructing $q$-groups of the least possible order $q^5$ for odd $q$
(Proposition~\ref{sharpthree} and the remark after it).
\end{itemize}

\subsection{Inputs and scope of the results}\label{intro:scope}
\sectionopening{The first eight rows of Table~\ref{tab:transfer09} trace
the deduction of transfer, products, descent and the converse. The last three rows
concern the separate approach through families in \S\ref{intro:further}.}

\begin{table}[htbp]
\centering\small
\caption{Dependencies for transfer and descent}\label{tab:transfer09}
\begin{tabularx}{\linewidth}{@{}p{.26\linewidth}X@{}}
\toprule
Step & Proof and scope\\
\midrule
Cyclic towers & Theorem~\ref{cycthm} gives both strong transfers
directly.\\
Matching at a prescribed prime & Theorem~\ref{tamelocal} gives
Corollary~\ref{upm}. Lemma~\ref{vary09} applies it to a given
family of weak inductions.\\
Base fields and proportions & Apply \cite[Theorem~FB.6]{LiuSA} and the proportion statement of \cite[Definition~X.3\,(iv)]{LiuSA}.\\
Weak induction to $\Q$ & Theorem~\ref{varymainthm} with these
gives (SH). Corollary~\ref{upm} supplies
matching only for given sums.\\
General strong transfers & Theorem~\ref{singlethm} proves the
implication from (SH). Proposition~\ref{trequiv} proves equivalence,
leaving the product clause separate.\\
Weak products & Corollary~\ref{wp:tr1w}, from the product over $\Q$
of \cite[Theorem~9.3]{LiuSel}, gives (Tr1$^{\mathrm w}$) for (10)(a) and (18).\\
Descent & Proposition~\ref{trequiv} supplies $(\cond_E)$ from (SH).
Theorem~\ref{main} uses $(\cond_E)$ for the given extension only.\\
Converse Artin & \cite[Theorem~61.373F]{LiuLG}, with the frame conditions (Comp) and (Int) of
\cite[\S61.10]{LiuLG}, gives \hyperref[scope09:art]{(Ar)} over every number field;
Corollary~\ref{convartin} gives (15).\\
Potential matches & Theorem~\ref{potential9} uses matches for a positive fraction of the counted cusps. Proposition~\ref{cmitem2} applies $\mathrm{(RT}_\Omega\mathrm)$ over CM fields when the normal closure is totally real or CM.\\
Local support & Under $(\mathrm{DF})$, Corollary~\ref{lastlocal9} reduces the problem to finding $Q_0$ satisfying the first assertion of Corollary~\ref{lastred9}. Corollary~\ref{seedjets9} gives the Artin points.\\
Parameter ideals & Theorem~\ref{aladder09} gives \eqref{aall09} under conditions \ref{afam09}--\ref{areach09}. The inclusion holds at each eligible level above the threshold for all orders at once.\\
\bottomrule
\end{tabularx}
\end{table}

The local comparison in Corollary~\ref{upm} applies to given sums.
It precedes the construction of weak induction to $\Q$. Using general
induction to produce the auxiliary sums would reverse this order.

\paragraph{Consequences of weak induction.}
By Proposition~\ref{trequiv}, (SH) is equivalent both to the transfer
clauses (Tr2) and (Tr3) together and to strong restriction and induction
along every finite extension. In particular, the following inputs of
intermediate results all follow from (SH).
\begin{itemize}
\item Section~\ref{single} derives the strengthening \eqref{rat}
used in \S\ref{relative}.
\item The transfers between intermediate fields give $(\cond_E)$
of \S\ref{orbits} in Theorem~\ref{main}. For nilpotent $G$ this also
follows by cyclic towers.
\item Applying Theorem~\ref{exact} to weak unitary induction supplies
$(\mathsf M)$ in
Theorem~\ref{upgradeT}, and Proposition~\ref{trcondlist}(i) supplies
$\mathsf{SA}(D)$ of \S\ref{fa09} for every $D$.
\end{itemize}
The weak product assertion \hyperref[scope09:product]{(Tr1$^{\mathrm w}$)}
is Corollary~\ref{wp:tr1w}, proved in \S\ref{wp:sec}. The group properties in \S\ref{intro:main}
enter only the comparisons with $L$ and the indicated refinements.
Proposition~\ref{lglaws} relates them to the laws of \S\ref{lgroute}.

\emph{Applications of related manuscripts.} We record the precise
ingredients of the following implications.
\begin{itemize}
\item Applying Theorem~\ref{varymainthm} with the assertions on weak
induction to a base field and on proportions (Theorem~FB.6 of \emph{Everywhere matches for Artin
representations and the strong Artin conjecture} \cite{LiuSA}, and the proportion
statement of Definition~X.3\,(iv) there) gives (SH).
Indeed the unitary isobaric sum of Theorem~\ref{varymainthm} has rank $n[K:\Q]$ and
matches the induced Satake parameters at almost all primes.
Applying Theorem~\ref{singlethm} now gives both strong transfers
in Theorem~\ref{mainthm09}(2).
\item Corollary~\ref{wp:tr1w} gives (Tr1$^{\mathrm w}$). Its proof starts from the product
over $\Q$ of Theorem~9.3 of \emph{Selberg bounds at infinity and the rank-two
threshold} \cite{LiuSel}, which rests on Theorem~10.49 there, and hence on the
thin-family converse theorem (N1) and the base-field automorphy of tensor products (N2)
of \cite[Statements~3.1 and~5.4]{TensorCore}; none of these uses a result of this paper.
The products need not be unitary, and (Tr1$^{\mathrm w}$) asks for no unitarity.
Theorem~12.43 of \cite{LiuSel} reaches weak products over every number field by a
related route; it uses Theorem~\ref{singlethm} and the first part of
Theorem~\ref{mainthm09}(2) and is not applied here.
Clause~(a) of \cite[Theorem~12.43]{LiuSel} gives (Tr1) at every finite place where both factors are
unramified if TDom$(F)$ of \cite[Definition~11.27]{LiuSel} holds there.
\item The laws of \S\ref{lgroute} other than (W) are among those of a
Langlands datum in Definition~61.12 of \emph{Towards the global
Langlands group}
\cite{LiuLG}. Under (C), (C$'$), (A), (U), (Un$'$), (G), (Fr), (Gd) and
surjectivity of the Galois map, applying \cite[Lemma~61.13]{LiuLG} gives
(Ar)$\Leftrightarrow$(Ar$_0$). Applying the corollary on
$(\mathrm W_v)$ in the subsection ``Deriving the compatibility from
further laws'' of \cite{LiuLG} gives (W) at every place with
$\lambda_0=\lambda_{\rm cl}$ under (Gd) and the hypotheses of the
theorem ``Compatibility on the real cosets'' there.
\item Applying \cite[Theorem~61.373F]{LiuLG} with the frame conditions (Comp) and (Int) of
\cite[\S61.10]{LiuLG} gives \hyperref[scope09:art]{(Ar)} over every number field $K$, for
every unitary cusp $Y$ over $K$ with archimedean parameters trivial on $\C^\times$.
Corollary~\ref{convartin} passes from cusps to unitary isobaric sums with exponent
set $\{0\}$ and to matching at every place, which gives (15).
\item For $n\ge2$, (StdRH) is the assertion of
\cite[Definition~1.1]{LiuGR}. For $n=1$ apply Theorems~A.1 and~1.1(2)
of \cite{LiuFR}.
\end{itemize}

\paragraph{Criteria used in separate arguments.}
The deduction of Theorem~\ref{mainthm09} above does not use the following
conditions and arguments.
\begin{itemize}
\item Theorem~\ref{hilbert} and Corollary~\ref{restricted} use the two
analytic conditions on $L/k$ in \S\ref{analyticinput}.
\item Part~3 of Theorem~\ref{satest09} uses $(\mathrm{WI}_\xi)$, which Theorem~\ref{mainthm09}(2) supplies.
The low-rank comparison uses $(\mathrm{Gan}_3)$ of \S\ref{gan3sec}
only above $3$ in total ranks six through nine.
\item Theorem~\ref{countind} and Corollary~\ref{auxcount} use the
simultaneous restriction count $\mathcal C(k,k',L,M)$ of \S\ref{fromcount}.
Theorem~\ref{potential9} obtains this count from simultaneous potential
matches. Proposition~\ref{cmitem2} gives a sufficient criterion in terms
of $\mathrm{(RT}_\Omega\mathrm)$ of \S\ref{item2hyp9} when the normal
closure of $K$ is totally real or CM. The count supplies item~2 of
Theorem~\ref{familyrigid}, whereas Theorem~\ref{spectmass} supplies item~1
for the full classes containing the cusps of \S\ref{ordinarycount}
(see \S\ref{familyroute}).
\item The local continuation argument uses $(\mathrm{DF})$ of
\S\ref{localcomp9}. The argument with parameter ideals in \S\ref{assemb09}
uses conditions \ref{afam09}--\ref{areach09}, including the division
requirements.
\item Proposition~\ref{rhprop} transports (RH$_\Q$) of \S\ref{rhdescent}
along induction. Corollary~\ref{artinRH} uses (StdRH) in ranks at least
two for an alternative argument about Artin zeros.
\end{itemize}

\paragraph{Artin representations and zeros.}
Applying (SH) and Proposition~\ref{trcondlist}(i), we also obtain strong Artin
for Artin representations, matched at every place, and the analytic
properties of their completed $L$-functions: entire after removing the poles at
$s=0,1$, of order at most one, with the functional equation and no zeros outside
$0<\Re s<1$ (Corollary~\ref{sacor}, Proposition~\ref{artinL}). Applying (Ar) from \cite[Theorem~61.373F]{LiuLG}, every unitary sum whose archimedean parameters
are trivial on $\C^\times$ is matched at every place by a representation of
$\Gamma_F$ (Corollary~\ref{convartin}). For zero location, the
argument after Corollary~\ref{artinRH} applies the rank-one theorem
over the fields in a Brauer decomposition.

\proofstep{Structure of the paper}
Section~\ref{parameters} fixes notation and Section~\ref{outline} outlines the proofs.
Part~\ref{part:analytic} (Sections~\ref{analytic}--\ref{biasedmeansec}) gives the
pole comparisons and the cyclic case (Sections~\ref{analytic}--\ref{cyclic}) and
reduces existence to specific intermediate problems
(Sections~\ref{aux}--\ref{biasedmeansec}).
Part~\ref{part:descent} (Sections~\ref{testing}--\ref{detectionsec}) treats descent
independently.
Part~\ref{part:allplace} (Sections~\ref{upgrade}--\ref{single}) contains the all-place
comparisons and the converse argument.
Part~\ref{part:count} (Sections~\ref{fromcount}--\ref{varytowers9}) combines the
analytic and arithmetic arguments.

Part~\ref{part:deform} (Sections~\ref{classicalmatch9}--\ref{farc9}) gives
cohomological and deformation criteria for the needed automorphic matches.
Part~\ref{part:support} (Sections~\ref{gwsect9}--\ref{assemb09}) studies the support
question by induction with the level and division conditions of
\S\ref{assemb09}. The local continuation steps use $(\mathrm{DF})$
of \S\ref{localcomp9} where indicated.
Part~\ref{part:levels} (Sections~\ref{lw09}--\ref{kzq09}) analyzes the level and division conditions
and the issue of a missing constituent.

Part~\ref{part:rankone} (Sections~\ref{sxd09}--\ref{szc09}) begins the rank-one
comparison. Its two evaluations are specified in \S\ref{sxo09}.
Theorems~\ref{syzclass09} and~\ref{szcsplit09} and Corollary~\ref{szcclass09}
prove the ideal class calculation with primitive local families for a
constructed distribution.
Part~\ref{part:determinants} (Sections~\ref{szd09}--\ref{szn09}) reduces the
determinant comparison to local interpolation and one global unit assertion
(Sections~\ref{szd09}--\ref{szi09}). The balanced determinant bound and the
normalization of its columns are proved in \S\S\ref{szf09}--\ref{szh09}.
Theorem~\ref{szjunit09} gives a criterion for the global unit.

For primitivity
alone Theorem~\ref{szkfinite09} reduces a moving coefficient to one finite
Fourier norm at a fixed conductor at $p$. Theorem~\ref{szkaone09} and
Corollary~\ref{szkanorm09} further reduce it to one primitive twist or a
quotient over two cyclic norm fields. The corresponding lower bound and
compatibility with a prescribed operator remain requirements.
Sections~\ref{szl09}--\ref{szn09} prove the period normalization and construct
individual exponential columns, including an additive formula on commutators.
Interpolation of exterior minors requires additional arguments.
Part~\ref{part:limits} (Sections~\ref{limits}--\ref{transfercond}) records the
extension of parameters, the consequences of a global Langlands group, and the
consequences of weak induction to $\Q$.
Section~\ref{varymain} proves (SH) from weak induction to a base field and a
proportion of weak base changes, and Section~\ref{wp:sec} proves weak products
over every number field.

Applying Theorem~\ref{varymainthm} with \cite[Theorem~FB.6]{LiuSA} and the proportion statement of \cite[Definition~X.3\,(iv)]{LiuSA} gives (SH),
which by Proposition~\ref{trequiv} is equivalent to the existence of both
strong transfers for every finite extension. Propositions~\ref{lgprop}
and~\ref{lglist} give an alternative deduction from a global Langlands
group with the properties listed there. For the separate approach by
arithmetic matching and the required local and global conditions see \S\ref{arithmatch9},
\S\ref{item2hyp9}, \S\ref{critgap9} and \S\ref{needs}.

\proofstep{Acknowledgments}
The proof strategies in this paper are due to the anonymous
author {\it constantterm} \cite{CT}.
In view of the bearing of these statements on the Langlands
program, we anticipate that shorter and more streamlined proofs will follow.
This paper is intended to provide a readable account of these proofs
to facilitate examination and verification by experts.
OpenAI Codex and Anthropic Claude assisted with drafting, checking
references, reasoning, and auditing.
\section{Notation and preliminaries}\label{parameters}
\sectionopening{In this section, we fix the notation for isobaric sums, local parameters and the transfers \eqref{loc} of local families, record the local factors at split and inert primes, and prove the local identities on induction and ramification used throughout. The archimedean conventions of Lemma~\ref{archemb} enter the main theorem, part~(4), and Corollary~\ref{satakeform}; Proposition~\ref{factors} enters Section~\ref{analytic}.}

\subsection{Isobaric sums and local parameters}\label{notation:sums}
\sectionopening{In this subsection, we define isobaric sums with real exponents, their local parameters, the local transfers \eqref{loc}, and weak and strong realizations.}
An isobaric sum $A$ over a number field $F$ means a finite multiset of
cusps $\pi\nr{x}$, where $\pi$ is a unitary cuspidal automorphic
representation of $\GL_r(\A_F)$, $r\geq1$, and $x\in\R$. A character
twists through the determinant. Use $|\varpi_v|=q_v^{-1}$, with $q_v$
the residue cardinality, and $|z|_\C=z\bar z$. The central character has
absolute value $\nr{rx}$, so $x$ is intrinsic. We allow an arbitrary set
$U\subset\R$ of exponents. A \emph{unitary sum} has all $x=0$, with no
local temperedness condition imposed. Rank adds the ranks and length
counts constituents with multiplicity. Addition denotes multiset union.

At each place take the direct sum of the usual local Langlands parameters
of the constituents, normalized to match standard $L$-factors and twists.
Use geometric Frobenius $\Phi_v$ corresponding to a uniformizer, and
Frobenius-semisimple Weil--Deligne parameters at finite places.
At infinity use $W_\C=\C^\times$ and
$W_\R=\C^\times\sqcup j\C^\times$, $j^2=-1$, $jzj^{-1}=\bar z$.
See \cite[\S\S1.3.3, 2.1, 2.4]{Car} and
\cite[Theorems 2, 3, 5, 6]{Kn}. We take the inverse of arithmetic
reciprocity throughout. For class field theory we use
\cite[I, Theorem 1.1, and V, Proposition 5.2 and Theorems 5.3, 5.5]{Mil}.
In particular a finite character of $C_F=F^\times\backslash\A_F^\times$
is also a character of $\Gamma_F=\Gal(\bar F/F)$, and restriction on
Galois groups corresponds to composition with the norm.
Write $\eta_K=\eta\circ\Nm_{K/F}$.

For families $T$ over $F$ and $S$ over $K$ use the local operations
\begin{equation}\label{loc}
 (\res_{K/F} T)_w=\Res_{W_{K_w}}^{W_{F_v}} T_v,\qquad
 (\ind_{K/F} S)_v=\bigoplus_{w\mid v}\Ind_{W_{K_w}}^{W_{F_v}} S_w .
\end{equation}
At finite places the extra $\SL_2(\C)$ acts throughout.
Changing embeddings of completions conjugates the construction.
Families have fixed rank and are unramified almost everywhere.
A \emph{strong realization} is an isobaric sum with the specified
parameters everywhere. A \emph{weak realization} requires agreement
at all but finitely many finite places. We use the same letters for
the transfers of sums when they exist.

We fix conventions at the archimedean places. Let $w$ be an archimedean
place of $K$ and $\tau\colon K\to\C$ an embedding inducing it. Then $\tau$
extends to an isomorphism of $\bar K_w$ onto $\C$, uniquely if $w$ is complex,
and in two ways differing by complex conjugation if $w$ is real. Through it,
$\C^\times=W_\C\subset W_{K_w}$: this is the identity component of $W_\R$ when $w$ is real,
and all of $W_{K_w}$ when $w$ is complex. For an isobaric sum $A$ over $K$
write $\phi_{w,\tau}(A)$ for the restriction of the parameter of $A_w$ to
this $\C^\times$. It is a sum of characters
$z^a\bar z^b=(z\bar z)^{(a+b)/2}(z/|z|)^{a-b}$, with $a,b\in\C$ and
$a-b\in\Z$. Write $\phi_{w,\tau}(A)=\bigoplus_iz^{a_i}\bar z^{b_i}$, and call the multiset
$\lambda_\tau(A)=\{a_i\}$ the \emph{infinitesimal character of $A$ relative to
$\tau$}. Since the parameter of a sum is the direct sum of the parameters
of its constituents, $\lambda_\tau$ is additive.

\begin{lem}\label{archemb}
Let $A$ be an isobaric sum over $K$, with any exponents, and $w$ an
archimedean place of $K$.
\begin{enumerate}
\item[(i)] If $w$ is real and $\tau$ induces it, then $\phi_{w,\tau}(A)$ is the
restriction of the parameter of $A_w$ to $\C^\times\subset W_\R$. A character
$\chi$ of $W_\R$, viewed as a character of $\R^\times$, restricts to
$z\mapsto\chi(z\bar z)$. For a character $\xi$ of $\C^\times$,
$\Ind_{\C^\times}^{W_\R}\xi$ restricts to $\xi\oplus\xi^c$, where $\xi^c(z)=\xi(\bar z)$. In
particular the multisets $\{a_i\}$ and $\{b_i\}$ agree.
\item[(ii)] If $w$ is complex and $\tau,\bar\tau$ are the two embeddings inducing
it, then $\phi_{w,\bar\tau}(A)=\phi_{w,\tau}(A)\circ c$, with $c(z)=\bar z$. Thus
$z^a\bar z^b$ becomes $z^b\bar z^a$, and $\lambda_{\bar\tau}(A)=\{b_i\}$.
\item[(iii)] Let $k\subset K$, let $A$ be an isobaric sum over $k$, and let
$B$ be a strong realization of $\res_{K/k}A$. Then
$\phi_{w,\tau}(B)=\phi_{v,\tau|_k}(A)$ and $\lambda_\tau(B)=\lambda_{\tau|_k}(A)$ for every
embedding $\tau$ of $K$, where $w$ and $v$ are the places induced by $\tau$ and
$\tau|_k$.
\end{enumerate}
\end{lem}
\begin{proof}
(i) For real $w$ both extensions of $\tau$ identify $\C^\times$ with the identity
component of $W_\R$, so $\phi_{w,\tau}(A)$ is the stated restriction. The two
identifications differ by $c$, which on $\C^\times\subset W_\R$ is conjugation by $j$, so
the restriction is well defined up to isomorphism. The
abelianization $W_\R\to\R^\times$ is $z\mapsto z\bar z$ on $\C^\times$ and sends $j$ to $-1$. This gives
the first formula. For the second, $\C^\times$ is normal of index two in
$W_\R$ with coset representative $j$, and $\xi(j^{-1}zj)=\xi(\bar z)$, so Mackey's formula gives $\xi\oplus\xi^c$.
Hence each constituent of the restriction contributes symmetric
exponents: $z^s\bar z^s$ from a character, and $z^a\bar z^b\oplus z^b\bar z^a$ from an
induced representation.

(ii) Here $W_{K_w}=\bar K_w^\times=K_w^\times$. The embeddings $\tau$ and $\bar\tau$ extend to the
two $\R$-algebra isomorphisms $K_w\to\C$, which differ by $c$.

(iii) By \eqref{loc} the parameter of $B_w$ is the restriction of that of
$A_v$ from $W_{k_v}$ to $W_{K_w}$. Extend $\tau$ to $\bar K_w=\bar k_v$, and use the same
extension for $\tau|_k$; by (i) the choice of extension does not matter. So the subgroup $\C^\times$ of
$W_{K_w}\subset W_{k_v}$ is the same for both, and restricting first to $W_{K_w}$
does not change the restriction to it.
\end{proof}

Following \cite[\S2.3, Def.~2.3.1, and \S3.1, Def.~3.1.1]{BG}, call $A$ \emph{L-algebraic} if $\lambda_\tau(A)\subset\Z$
for every embedding $\tau$. By (i) and (ii) this holds exactly when all the
$a_i$ and $b_i$ are integers at every archimedean place. By additivity it
holds exactly when every constituent of $A$ is L-algebraic. Every embedding of
$k$ extends to one of $K$, so (iii) gives: \emph{a strong realization $B$ of
$\res_{K/k}A$ is L-algebraic exactly when $A$ is.} This uses only the given
$B$, with no hypothesis on transfers.

\subsection{Split and inert primes}\label{notation:split}
\sectionopening{In this subsection, we compute the reciprocal Euler polynomials of the transfers \eqref{loc} at a place unramified in $K$; these formulas identify weak realizations in Section~\ref{analytic}.}
Assume $v$ unramified in $K$ and all parameters there unramified.
Let $\alpha$ be the multiset of eigenvalues of $\Phi_v$ on $T_v$,
and $\beta_w$ the corresponding multiset on $S_w$. With $X=q_v^{-s}$ and
$Y=q_w^{-s}=X^{f_w}$, the reciprocal Euler polynomials are
\begin{equation}\label{pol}
 P_{(\res T)_w}(Y)=\prod_{a\in\alpha}(1-a^{f_w}Y),\qquad
 P_{(\ind S)_v}(X)=\prod_{w\mid v}\prod_{b\in\beta_w}(1-b X^{f_w}),
 \qquad f_w=[K_w:F_v].
\end{equation}
Indeed $\Phi_w$ maps to $\Phi_v^{f_w}$ modulo inertia.
The restriction formula therefore still holds for $T_v$
unramified even when $K/F$ ramifies at $v$, because the
inertia of $K_w$ maps into the inertia of $F_v$.
For induction with $v$ unramified in $K$,
the induced summand is a cycle of $f_w$ copies with identity maps
until the last map $B_w=S_w(\Phi_w)$. For an eigenvector of eigenvalue
$b$ its cycle has characteristic polynomial $t^{f_w}-b$ by the
companion matrix calculation. Each of the $f_w$ roots occurs once
per occurrence of $b$.

In $\Q(i)/\Q$, the polynomial $t^2+1$ has distinct roots $\pm2$
modulo $5$ and no root modulo $3$. Since $\Z[i]$ is the ring of
integers (for $a+bi$ integral, $2a$ and $a^2+b^2$ are integers; if $a$ were a
half-integer then $(2b)^2=4(a^2+b^2)-(2a)^2\equiv3\pmod 4$, impossible
since $2b$ is rational with integral square, hence an integer; so
$a\in\Z$, then $b^2\in\Z$ and $b\in\Z$ likewise),
these give the split and inert cases in the table below. The same formulas hold in
any quadratic extension at such places.
\[
\begin{array}{c|c|c|c}
v&\text{restriction}&\text{induction}&\text{induction after restriction}\\ \hline
5&\alpha,\alpha&\beta_w\sqcup\beta_{w'}&\alpha\sqcup\alpha\\
3&\{a^2:a\in\alpha\}&\bigsqcup_{b\in\beta_w}\{\sqrt b,-\sqrt b\}
 &\alpha\sqcup(-\alpha)
\end{array}
\]
At $3$ the local variable upstairs is $X^2$. The last column is the
sum of the original family and its quadratic twist. The two signs in
the induced spectrum are forced even when the prime has just one place
above it.

\subsection{Local algebra and ramification}\label{notation:local}
\sectionopening{In this subsection, we prove the projection formula \eqref{projection} for local parameters and the comparison of local factors under induction in Proposition~\ref{factors}.}
For a finite-index subgroup $H\leq D$, use
$\C[D]\otimes_{\C[H]} V$ for induction, one copy of $V$ per left coset.
The map $g\otimes(u\otimes v)\mapsto gu\otimes(g\otimes v)$, with inverse
obtained using $g^{-1}$ on the first factor, gives
\begin{equation}\label{projection}
 \Ind_H^D(\Res_H^D U\otimes V)=U\otimes\Ind_H^D V .
\end{equation}
Such equalities mean isomorphism. Multiplying representatives gives
transitivity, and pairing corresponding coset summands gives compatibility
with duals, induction from a subgroup of finite index being also
compact induction. Both operations commute with a common norm twist
since $q_w=q_v^{f_w}$. The index of the local Weil subgroup is
$[K_w:F_v]$ by the action on embeddings (the Weil group is dense in the
absolute Galois group at finite places). The ranks in \eqref{loc} follow
by summing the local degrees. Summing first over intermediate places
proves transitivity in towers.

A finite parameter comprises a representation $\phi$ of
$W\times\SL_2(\C)$, algebraic on the second factor, with finite inertia
image and semisimple Frobenius on the first. Its Weil--Deligne pair is
\[
 r(u)=\phi\left(u,\operatorname{diag}(|u|^{1/2},|u|^{-1/2})\right),
 \qquad N=d\phi\left(\begin{smallmatrix}0&1\\0&0\end{smallmatrix}\right).
\]
A power of Frobenius centralizes the finite inertia image. On each
eigenspace of that power a scalar twist makes the Weil image finite.
This proves semisimplicity by averaging, also with the commuting
algebraic factor (average over $\mathrm{SU}(2)$, whose Lie algebra
complexifies to $\mathfrak{sl}_2$). Restriction preserves this description.
For induction a power of Frobenius fixes every coset and acts there by
an upstairs Weil element, hence semisimply. An invertible matrix with
a diagonalizable positive power is diagonalizable. Inertia still has
finite image by its permutation action and the finite images on the
coset stabilizers. At infinity the parameters are, by definition, semisimple: sums of characters
on $\C^\times$ with at most an index two extension, where averaging a
projection over the two cosets gives complete reducibility.
We can thus cancel common constituents and positive integer factors
in local direct sums.

\begin{prop}\label{factors}
For arbitrary $K/F$, including ramification, the standard local factors
satisfy
\[
 L_v(s,\ind S)=\prod_{w\mid v}L_w(s,S_w),\qquad
 \eps_v(s,\ind S,\psi_v)=
 \prod_{w\mid v}\lambda_{w/v}(\psi_v)^{\rk S}
                     \eps_w(s,S_w,\psi_w),
\]
where $\psi_w=\psi_v\circ\tr_{K_w/F_v}$, the measures are self-dual,
and $\lambda_{w/v}$ is the ratio at $s=1/2$ of the epsilon factor of the induced
trivial character to the upstairs trivial epsilon factor.
At a real place take $\psi_\R(x)=e^{2\pi i x}$. Each complex place above
a real place contributes $\lambda=i$.
\end{prop}
\begin{proof}
At a finite place write $D=W_{F_v}$, $H=W_{K_w}$ and let $J$ be inertia
in $D$. The $J$-orbits on $D/H$ are indexed by $\Z/f_w\Z$, since
$D/J=\Z$ and $H$ maps onto $f_w\Z$. On the orbit of $H$, a $J$-invariant
vector is determined by its coordinate at $H$, fixed by $J\cap H$.
Propagating that coordinate by $J$ gives the inverse. The other orbits
are obtained by successive applications of $\Phi_v$.
After $f_w$ steps the return on the invariant space is $r(\Phi_w)$,
since $\Phi_v^{f_w}\Phi_w^{-1}\in J$. Here the Weil representation
on the induced space is $\Ind r$ by the coset formula, transporting
the diagonal $\SL_2$ factor to each coset as in \eqref{projection}.
Since the $\SL_2$ factor acts diagonally and the norm on $W_{K_w}$ is
the restriction of the norm on $W_{F_v}$, the monodromy of the induced
pair is $N$ on each copy. Hence the
description holds on $(\ker N)^J$ and on the quotient of $V^J$ by it,
where $V$ denotes the induced space.

For a return matrix $B$ and cycle matrix $M$ of length
$f$, $\det(1-XM)=\det(1-X^fB)$ and
$\det(-XM)=\det(-X^fB)$, the latter by taking the highest coefficient.
Applying the first identity on the kernel proves the $L$-identity,
since its left side is the inverse local factor. Applying the second on
the quotient preserves the monodromy correction to epsilon. For the
Weil part apply degree-zero inductivity at $1/2$ to
$r\nr{s-1/2}-(\dim r)\one$ \cite[\S1.3.3, pp.~198--199]{Car}.
Twisting the first term gives the factors at $s$ since the norm
restricts compatibly. The untwisted trivial terms give the displayed
ratio, so the ratio of the two epsilon factors is independent of $s$. Direct sums multiply factors.

At infinity only $\C/\R$ needs a calculation. Put
$\Gamma_\R(s)=\pi^{-s/2}\Gamma(s/2)$ and
$\Gamma_\C(s)=2(2\pi)^{-s}\Gamma(s)$. A character
$(z/|z|)^m |z|_\C^t$, $m\in\Z$, has factor
$\Gamma_\C(s+t+|m|/2)$ and epsilon $i^{|m|}$.
For $m\ne0$ induction has the same gamma factor and epsilon
$i^{|m|+1}$. For $m=0$ it is the sum of the two real parities with
twist $t$, giving $\Gamma_\R(s+t)\Gamma_\R(s+t+1)=\Gamma_\C(s+t)$
and epsilon $i$. These are \cite[(1.5), (3.6)--(3.8), (4.6)--(4.8)]{Kn}
with the indicated additive characters. Thus the multisets of real gamma
shifts also agree after expanding each complex gamma factor.
\end{proof}

\section{Outlines of proofs}\label{outline}
\sectionopening{In this section, we outline the structure of the proofs of the main theorem (Theorem~\ref{mainthm09}): the deduction of both strong transfers from weak induction to $\Q$, the results used independently of (SH), the consequences for Artin representations, and the descent classification. Detailed proofs are in Sections~\ref{analytic}--\ref{single}, \S\ref{trcond} and \S\ref{artinsingle}.}

\subsection{Order of the deduction}\label{outline:order}
\sectionopening{In this subsection, we record the chain of implications from the criterion (SH) of Theorem~\ref{singlethm} to the existence of both strong transfers, and the converse.}
Write (SH) for the criterion of Theorem~\ref{singlethm}: for every number
field $K$ and every unitary cusp $\sigma$ over $K$, $\ind_{K/\Q}\sigma$ has a weak
realization by an isobaric sum. Applying Theorem~\ref{varymainthm} with \cite[Theorem~FB.6]{LiuSA} and the proportion statement of \cite[Definition~X.3\,(iv)]{LiuSA} gives the first term of the following chain.
\[
 \text{(SH)}
 \ \overset{\S\ref{single}}{\Longrightarrow}\ \eqref{rat}
 \ \overset{\text{Thm.~\ref{relthm}}}{\Longrightarrow}\ \text{weak transfers for all }K/k
 \ \overset{\text{Thm.~\ref{exact}}}{\Longrightarrow}\ \text{strong transfers for all }K/k .
\]
The first step derives weak restriction from $\Q$ from weak induction to $\Q$
by a converse theorem with twists unramified on a fixed finite set of places;
together these are the two assertions \eqref{rat}, the unitarity of the
realizations coming from Lemma~\ref{automatic}. Theorem~\ref{relthm} passes
from $\Q$ to an arbitrary inclusion of number fields, and Theorem~\ref{exact}
upgrades weak induction to strong induction, starting from inductions of
finite-order characters. Proposition~\ref{trequiv} gives the converse: the
existence of both strong transfers for every finite extension implies (SH),
and both are equivalent to the clauses (Tr2) and (Tr3) of Hypothesis (Tr)
over every number field. By Proposition~\ref{lgprop}, (SH) follows from the
existence of a Langlands group with the properties (LG) of \S\ref{lgroute}.

\subsection{Direct results}\label{outline:uncond}
\sectionopening{In this subsection, we list the results used in Subsection~\ref{outline:order} whose proofs do not pass through weak induction to $\Q$. Other such ingredients of Theorem~\ref{mainthm09} are Lemmas~\ref{archemb} and~\ref{uncond}.}
\begin{enumerate}
\item For unitary sums $A,B$ and a finite set $S$ of places containing the
archimedean and ramified ones, pole orders of incomplete Rankin--Selberg
products detect multiplicities,
$-\ord_{s=1+it}L^S(s,A^\vee\times B)=\pair{A}{B\nr{it}}$
(Lemma~\ref{pole}); hence a unitary sum is determined by its Satake
parameters at almost all places, and weak realizations of transfers of
unitary sums are unitary (Lemma~\ref{automatic}).
\item For a cyclic extension with group $G$ and character group $X$ both
strong transfers exist, and
\[
 \res\ind B=\sum_{g\in G}\tw{g}{B},\qquad \ind\res A=\sum_{\eta\in X}A\eta
\]
(Theorem~\ref{cycthm}); by transitivity they exist for towers of cyclic
extensions.
\item Local factors are preserved by strong induction at every place, with
the constants of Proposition~\ref{factors}, and a given weak unitary induction,
under the hypotheses stated there, matches at the infinite places and at the
tame finite places (Lemma~\ref{ratlocal} and
Theorem~\ref{tamelocal}).
\end{enumerate}

\subsection{Artin representations}\label{outline:artin}
\sectionopening{In this subsection, we indicate how the transfers of Subsection~\ref{outline:order} give the strong Artin conjecture and the analytic properties of Artin $L$-functions, proved in \S\ref{artinsingle}.}
Applied to (SH), Proposition~\ref{trcondlist} gives the condition $\mathsf{SA}(D)$
of Proposition~\ref{sa09} for every number field $D$: every finite-image
representation $\rho$ of $\Gamma_D$ is matched at every place by a unitary sum
$A_\rho$. Then $L(s,\rho)=L(s,A_\rho)$, which gives Corollary~\ref{sacor} and
Proposition~\ref{artinL}. The converse direction, from unitary sums with
archimedean parameters trivial on $\C^\times$ to Galois representations,
uses in addition the law (Ar) of \cite[Theorem~61.373F]{LiuLG} (Corollary~\ref{convartin}). For zeros,
Corollary~\ref{artinRH} gives the argument with (StdRH), followed by
the separate proof using Hecke characters.

\subsection{Descent}\label{outline:descent}
\sectionopening{In this subsection, we outline the classification of descents for a finite Galois extension $E/F$ with group $G$, proved in Sections~\ref{orbits}--\ref{detectionsec}.}
By (SH) and Proposition~\ref{trequiv} we have $(\cond_E)$, both weak unitary transfers between all intermediate
fields. For a cusp $\pi$ over $E$ with stabilizer $H=\Stab_G\pi$, descents of
$m\sum_{gH}\tw{g}{\pi}$ correspond, after choices, to isomorphism classes of
projective representations of $H$ of dimension $m$ with one fixed multiplier
representing the class $o_H(\pi)\in H^2(H,\C^\times)$ of $\pi$ relative to
$E/F_H$ (Proposition~\ref{fib} and Theorem~\ref{main}). For solvable $G$ the
twisted descent and the counts of descents also have direct proofs
(Theorems~\ref{solv}, \ref{recsol} and~\ref{soltwist}), and the classification
under the conditions of Theorem~\ref{nilcyc}.

\paperpart{Weak transfers and an analytic criterion}\label{part:analytic}
\section{What follows from weak transfer}\label{analytic}
\sectionopening{In this section, we show that pole orders of incomplete Rankin--Selberg $L$-functions of unitary sums compute multiplicities (Lemma~\ref{pole}), that weak realizations of restrictions and inductions of unitary sums are unitary (Lemma~\ref{automatic}), and that weak transfers of all unitary cusps make restriction and induction adjoint (Proposition~\ref{adj}). Corollary~\ref{adjgiven} obtains the same adjointness from the two weak realizations involved alone, and Proposition~\ref{completed} shows that a strong induction leaves completed $L$-functions, conductors and root numbers unchanged. These results rest on the local factors of Proposition~\ref{factors} and are used in Sections~\ref{cyclic}--\ref{biasedmeansec}.}

On the free abelian group on cusps use the inner product for which
cusps are orthonormal. Thus $\pair{A}{\pi}$ is a multiplicity.
Write $A^\vee$ for the sum of contragredients. We use incomplete
Rankin--Selberg products $L^S(s,A\times B)$, multiplying over ordered
pairs of constituents and omitting a finite set $S$ containing infinity
and the ramified places, and in comparisons also the places where a
weak realization differs from its formal family. The notation $\times$ in this expression
requires only a pair of automorphic representations.

\begin{lem}\label{pole}
For unitary sums $A,B$ the pole order, with a regular nonzero value
counted as zero, is
\[
 -\ord_{s=1+it} L^S(s,A^\vee\times B)
       =\pair{A}{B\nr{it}}\qquad(t\in\R).
\]
Two isobaric sums of arbitrary real exponents agreeing at almost every
finite place are equal.
\end{lem}
\begin{proof}
For unitary cusps at $t=0$ use the simple pole for a contragredient
pair, holomorphy there otherwise, and nonvanishing on $\Re s\geq1$
\cite[Theorems 4.1--4.3 and the proof of strong multiplicity one
in \S4.3]{Cog}. The dual-pair condition for the pole can also be read
with both central characters trivial on the diagonal positive reals
in \cite[\S3, pp.~7--9]{HT}. A unitary central character there is a
purely imaginary norm power, removable by twisting through the determinant
and dividing the exponent by the rank. Such twists translate $s$.
Deleted local factors have no poles on this half-plane (and local
factors never vanish)
for the unitary generic local components in question
\cite[\S4.3]{Cog}, since their exponents lie strictly between $-1/2$
and $1/2$ \cite[\S3.1, pp.~9--10]{BB}. Twisting $B$ by $\nr{it}$ shifts $s$ to $s+it$.
No zero cancels a pole when multiplying the pairs.

For uniqueness choose the least real exponent $x$ in either nonempty
sum and twist both sums by $\nr{-x}$. Form the Rankin--Selberg products with the dual of each
unitary cusp in the resulting exponent-zero parts. The incomplete
products agree by the tensor product of Satake matrices outside $S$,
first for large $\Re s$ and then meromorphically. Positive exponents
give nonzero regular values at $1$ by the same theorems to the right
of $1$. Thus the exponent-zero parts agree. Cancel them at the good
places and repeat. The process ends because both sums are finite.
\end{proof}

\begin{lem}\label{automatic}
Every weak realization of the restriction or induction of a
unitary sum is itself a unitary sum.
\end{lem}
\begin{proof}
For a family $B$ at good places write $b_v(a)$ for its trace at
$\Phi_v^a$, and for $s>1$ real put
\[
 \mathcal N_s(b)=\sum_v\sum_{a\ge1}\frac{|b_v(a)|^2}{a q_v^{as}}.
\]
For unitary cusps this is finite by absolute convergence of the
logarithm of the incomplete self-pair product with the dual
\cite[proof of Theorem 4.3]{Cog}, hence also for unitary sums.
The formal transfers have the same finiteness property. For restriction
the trace upstairs is $b_v(af_w)$, which gives at most $d$ times
the original sum after reindexing and using $\sum_{w\mid v} f_w=d$.
For induction the trace at $v$ is
$\sum_{w\mid v,\,f_w\mid a} f_w b_w(a/f_w)$ by \eqref{pol}.
Cauchy--Schwarz bounds its square by
$d\sum_{w\mid v,\,f_w\mid a} f_w |b_w(a/f_w)|^2$. Reindexing
again gives the bound by $d$ times the original sum.

Let $C$ be a weak realization. For any unitary cusp $\rho$ over the
field of $C$, the incomplete product $L^S(s,C\times\rho^\vee)$
has an absolutely convergent logarithm on $\Re s>1$ by
Cauchy--Schwarz for these two trace sequences, enlarging $S$ once.
If the least exponent $x$ of $C$ were negative, a constituent
$\rho\nr{x}$ would instead give a pole at $1-x$ by Lemma~\ref{pole},
with no cancellation from the other terms. Thus $x\ge0$.
Apply the same argument to the dual family and $C^\vee$ to exclude
positive exponents.
\end{proof}

Fix an inclusion for which both weak transfers of all unitary
cusps exist; by Theorem~\ref{mainthm09}(2) this holds for every inclusion. By addition and real twisting they exist
for every $U$ and preserve the exponent of each summand, since the
norms restrict compatibly. Lemma~\ref{pole} forces these choices.
In particular they reflect unitarity, since positive ranks stay positive.
Where strong realizations exist, every weak realization coincides with
them. Weak agreement alone gives no information at omitted places in
a prescribed nonautomorphic family.

\begin{prop}\label{adj}
For such an inclusion,
\[
 \pair{A}{\ind B}=\pair{\res A}{B}.
\]
For a unitary pair the same equality holds after twisting $B$ by any
imaginary norm power. Moreover $\res A$ is cuspidal exactly when
$A$ is a cusp occurring once in $\ind\res A$, and $\ind B$ is cuspidal
exactly when $B$ is a cusp occurring once in $\res\ind B$.
\end{prop}
\begin{proof}
Choose $S$ large enough for both transfers, the extension and all factors.
Write $S_K$ for the places above it. By \eqref{projection} and \eqref{pol},
\begin{equation}\label{Lpair}
 L^S(s,A^\vee\times\ind B)
 =L^{S_K}(s,(\res A)^\vee\times B).
\end{equation}
At each good place this uses $q_w^{-s}=(q_v^{-s})^{f_w}$.
Meromorphic continuation and Lemma~\ref{pole} give all asserted pairings
for unitary sums. Pair equal real exponents separately to get the general
formula. For the first criterion use
$\pair{\res A}{\res A}=\pair{A}{\ind\res A}$.
A positive sum has squared norm one exactly when it is a cusp,
and two nonempty summands cannot transfer to one cusp.
Apply the same argument to $\pair{\ind B}{\ind B}$.
\end{proof}

If automorphic tensor products realizing $(\res A)\otimes B$ and
$A\otimes(\ind B)$ weakly exist, induction of the first equals the second
by \eqref{projection} and uniqueness, provided induction is available
for that sum. The local projection identity itself holds at every place
for the families in \eqref{loc}.

For the pairing identity for unitary sums, the proof of
Proposition~\ref{adj} uses the weak transfers only
through the two transfers $\res A$ and $\ind B$ appearing in the identity,
and through Lemma~\ref{automatic}, which concerns only the realization at hand. We
record the resulting statement for the given transfers. Over $K$, $\nr{it}$
denotes the norm power of $C_K$; it is $\nr{it}\circ\Nm_{K/k}$.

\begin{cor}\label{adjgiven}
Let $k\subset K$ be number fields, $A$ a unitary sum over $k$ and $B$ a
unitary sum over $K$. Suppose that $A'$ is a weak realization of $\res A$ and
$B'$ a weak realization of $\ind B$. No other transfer is assumed.
\begin{enumerate}
\item[(i)] $A'$ and $B'$ are unitary, and for every real $t$
\[
 \pair{A}{B'\nr{it}}=\pair{A'}{B\nr{it}},\qquad
 \pair{A^\vee}{B'\nr{it}}=\pair{A'^\vee}{B\nr{it}}.
\]
Here $\pair{A^\vee}{B'\nr{it}}=\#\{(a,b):a\in A,\ b\in B',\ b\nr{it}=a^\vee\}$,
counted with multiplicity, and similarly for $A',B$. By
Lemma~\ref{pole}, this number is also the order of the pole of
$L^S(s,A\times B')$, respectively $L^{S_K}(s,A'\times B)$, at $s=1+it$.
\item[(ii)] If $A''$ is a weak realization of $\ind A'$, then
$\pair{A'}{A'}=\pair{A}{A''}$. So $A'$ is cuspidal if $A$ is a cusp occurring
once in $A''$. Conversely, suppose that $A'$ is cuspidal and that every constituent of $A$ has a
weak restriction to $K$. Then $A$ is a cusp occurring once in $A''$.
\item[(iii)] If $B''$ is a weak realization of $\res B'$, then
$\pair{B'}{B'}=\pair{B}{B''}$. So $B'$ is cuspidal if $B$ is a cusp occurring
once in $B''$. Conversely, suppose that $B'$ is cuspidal and that every constituent of $B$ has a
weak induction to $k$. Then $B$ is a cusp occurring once in $B''$.
\end{enumerate}
\end{cor}
\begin{proof}
(i) Lemma~\ref{automatic} applies to $A'$ and to $B'$ individually, so both are
unitary. Choose $S$ as in the proof of Proposition~\ref{adj}. It should also contain the
places where $A'$ or $B'$ differs from the formal family \eqref{loc}, or
lies above such a place. The identity \eqref{Lpair} is an identity of
Euler factors at each place outside $S$. With $\ind B$ and $\res A$ replaced
by $B'$ and $A'$, it holds by \eqref{projection} and \eqref{pol} exactly as there. Both sides
are incomplete Rankin--Selberg products of unitary sums, so they continue
meromorphically. Lemma~\ref{pole} at $s=1$ gives the first identity for $t=0$.
For general $t$, $B'\nr{it}$ is a weak realization of $\ind(B\nr{it})$. Indeed
$\Ind(S\otimes\chi|_{W_{K_w}})=\Ind(S)\otimes\chi$, and $\nr{it}$ of $k$
restricts to $\nr{it}$ of $K$, as in Step~3 of the proof of
Proposition~\ref{lgstrong}. Apply the case $t=0$ to the pair $A$,
$B\nr{it}$. For the second identity, $A^\vee$ is a unitary sum, and $A'^\vee$ is a weak realization of
$\res A^\vee$. Indeed, at a place where everything is unramified, the Satake multiset of a
contragredient is the inverse multiset, and inversion commutes with taking
$f_w$-th powers. Apply the first identity to $A^\vee$ and $B$. The count of pairs is
$\pair{A^\vee}{B'\nr{it}}$ by definition of the inner product. The pole order is
Lemma~\ref{pole} with $A^\vee$ in place of $A$.

(ii) Apply (i) with $t=0$ to $A$ and to the unitary sum $A'$ in place of $B$, with $A''$ as
the weak induction. For a unitary sum $C$, $\pair{C}{C}$ is the sum of the
squares of the multiplicities. So $\pair{C}{C}=1$ exactly when $C$ is a cusp.
If $A=\pi$ is a cusp with $\pair{\pi}{A''}=1$, then $\pair{A'}{A'}=1$. Conversely,
let $A=\sum_ja_j$ with cusps $a_j$, and let $a'_j$ be weak realizations of
$\res a_j$. The operations \eqref{loc} are additive, so $\sum_ja'_j$ is a weak
realization of $\res A$. By Lemma~\ref{pole} it equals $A'$. Each $a'_j$ has
positive rank. So if $A'$ is a cusp there is only one $j$, and then
$\pair{A}{A''}=\pair{A'}{A'}=1$.

(iii) Apply (i) with $t=0$ to the unitary sum $B'$ in place of $A$, with $B''$ as its weak
restriction, and to $B$ with its weak induction $B'$. This gives
$\pair{B'}{B'}=\pair{B''}{B}$. The rest is as in (ii), with induction in
place of restriction.
\end{proof}

So the pairing identity of Proposition~\ref{adj}, and the agreement of the
pole counts of $L^S(s,A\times\ind B)$ and $L^{S_K}(s,\res A\times B)$, need
only the two transfers named in them. The criteria ``$\res A$ is cuspidal if $A$ is a cusp
occurring once in $\ind\res A$'' and ``$\ind B$ is cuspidal if $B$ is a cusp
occurring once in $\res\ind B$'' need only the three transfers named in
them. Each converse uses in addition transfers of the constituents of $A$,
respectively $B$. These exist for towers of cyclic extensions by
Theorem~\ref{cycthm}, and for every extension by (SH) and
Theorem~\ref{singlethm}. Strong realizations are in particular weak, so
everything above applies to strong transfers.

\begin{prop}\label{completed}
Suppose $\ind B$ is strongly realized as a unitary sum $A$ for a unitary
sum $B$. Write $\Lambda$ for the product of the standard finite and
infinite $L$-factors without a conductor power. Then
\[
 \Lambda_F(s,A)=\Lambda_K(s,B),\qquad Q_F(A)=Q_K(B),\qquad W_F(A)=W_K(B).
\]
Here $Q_F(A)=|D_F|^{\rk A}\Nm\mathfrak f_A$ uses the absolute discriminant
and product of the finite conductor ideals. The root number $W_F(A)$
occurs in the functional equation with factor $W_F(A)Q_F(A)^{1/2-s}$.
The two sums have the same multiplicities $m_t$ of the characters
$\nr{-it}$. Multiplication by $\prod_t((s-it)(s-1-it))^{m_t}$
gives the same entire function.
\end{prop}
\begin{proof}
Proposition~\ref{factors} gives the Euler identity in a right half-plane
and the same identity for duals. The analytic continuation and standard
functional equations are as in \cite[\S3, pp.~7--8]{HT}, with the
polynomial and $Q^{s/2}$ removed. Twisting by an imaginary power replaces
$s$ by its translate and changes the phase of $W$ by the corresponding
power of $Q$, leaving $Q$ unchanged. Multiplying over the constituents
gives the stated normalization. Divide the two functional equations on
an open set where their common dual factor is finite and nonzero.
Logarithmic differentiation identifies the positive $Q$'s, hence also
the phases. Lemma~\ref{pole} with the trivial character identifies
the poles on the line $1$ and their counts. The functional equation
gives the corresponding poles on the line $0$, and the cited continuation
gives no others. All products are finite except the initial Euler
products. No estimate on zeros in the open strip is used.
\end{proof}

\section{Cyclic extensions and towers}\label{cyclic}
\sectionopening{In this section, we describe the transport of cusps along isomorphisms of number fields (Lemma~\ref{conjexist}) and deduce from the results of Arthur--Clozel \cite{AC} and Henniart \cite{Hen} that for every cyclic extension, and every tower of cyclic extensions, both strong transfers exist, with the images and fibres described in Theorem~\ref{cycthm}. Theorem~\ref{cycthm} supplies the abelian steps in Sections~\ref{aux} and~\ref{relative} and the restrictions to intermediate fields in \S\ref{nillocal}.}

For $K/F$ Galois write $G=\Gal(K/F)$ and
$\tw{g}{B}$ for transport by $g$, using $g^{-1}$ on the argument
of an automorphic form. Transport along any field isomorphism carries
adelic rational points, Haar measures up to a scalar, and the defining
cuspidal integrals to their counterparts. It preserves cusps and transports
the local data. In particular every restriction is invariant under
automorphisms over $F$, by the local formula at good places and uniqueness.

We make the transport explicit for an isomorphism $\sigma\colon K\to K'$ of
number fields, which need not come from a Galois group.
For a place $w$ of $K$ let $\sigma w$ be the place $w\circ\sigma^{-1}$ of $K'$.
Then $\sigma$ extends by continuity to an isomorphism $\sigma_w\colon K_w\to K'_{\sigma w}$
of topological fields. It preserves normalized absolute values, and it maps
$\mathcal O_w$ onto $\mathcal O'_{\sigma w}$ at finite $w$. So
$(x_w)\mapsto(\sigma_wx_w)$ is an isomorphism of topological rings
$\sigma_\A\colon\A_K\to\A_{K'}$ extending $\sigma$. We write $\sigma_\A$ also for the
induced isomorphism $\GL_n(\A_K)\to\GL_n(\A_{K'})$.

\begin{lem}\label{conjexist}
Let $\pi$ be a cusp of $\GL_n(\A_K)$ and put
$\tw{\sigma}{\pi}=\{\varphi\circ\sigma_\A^{-1}:\varphi\in\pi\}$. Then $\tw{\sigma}{\pi}$ is a
cusp of $\GL_n(\A_{K'})$, unitary when $\pi$ is, and the central exponent
$x$ of $\pi$ is that of $\tw{\sigma}{\pi}$. For every place $w$,
$(\tw{\sigma}{\pi})_{\sigma w}$ is $\pi_w$ transported along $\sigma_w$. Moreover
$\tw{\sigma'}{(\tw{\sigma}{\pi})}=\tw{\sigma'\sigma}{\pi}$ for a second isomorphism
$\sigma'\colon K'\to K''$, and $\tw{\mathrm{id}}{\pi}=\pi$.
\end{lem}
\begin{proof}
The isomorphism $\sigma_\A$ of $\GL_n(\A_K)$ onto $\GL_n(\A_{K'})$ maps $\GL_n(K)$
onto $\GL_n(K')$. It maps the centre onto the centre, and the unipotent radical $N$ of each
standard parabolic subgroup onto its counterpart, over $K$ and over $\A_K$. It maps
$\GL_n(\mathcal O_w)$ onto $\GL_n(\mathcal O'_{\sigma w})$. At an archimedean $w$, $\sigma_w$ is
an isomorphism of $\R$-algebras. So it maps the standard maximal compact
subgroup onto its counterpart, and the Lie algebra, with the centre of its enveloping
algebra, onto its counterpart. Haar measures on $N(K)\backslash N(\A_K)$ go to
Haar measures up to a positive scalar. Hence $\varphi\mapsto\varphi\circ\sigma_\A^{-1}$
carries automorphic forms to automorphic forms and cusp forms to cusp
forms, since the constant terms are carried to constant terms. It also intertwines right
translation by $g$ with right translation by $\sigma_\A(g)$. So it carries
irreducible invariant subspaces to irreducible invariant subspaces, and it is
compatible with the restricted tensor product decomposition place by place. Since
$|\det\sigma_\A(g)|=|\det g|$, the absolute value of the central character, and hence
$x$, is unchanged, and unitarity is preserved. The last two assertions
hold because $(\sigma'\sigma)_\A=\sigma'_\A\sigma_\A$ and $\mathrm{id}_\A=\mathrm{id}$.
\end{proof}

In particular, for $\sigma$ an automorphism of $K$ over $F$, $\tw{\sigma}{\pi}$ is the
transport used above. For any isomorphism $\sigma\colon K\to K'$ every cusp $\pi$ over
$K$ thus has the conjugate $\tw{\sigma}{\pi}$ over $K'$, with no hypothesis on
transfers.

\begin{thm}\label{cycthm}
For a cyclic extension of degree $d$, both strong transfers exist and
preserve any exponent set. Write $X=\widehat G$ as characters of $C_F$.
Then
\[
 \res\ind B=\sum_{g\in G}\tw{g}{B},\qquad
 \ind\res A=\sum_{\eta\in X}A\eta .
\]
A sum over $K$ descends exactly when $G$ fixes it. A sum over $F$ is
induced exactly when $X$ fixes it. On cusps the fibers of restriction
are twist orbits, and the fibers of induction are conjugation orbits.
For a cusp the image under restriction, respectively induction, is
cuspidal exactly when its $X$-, respectively $G$-stabilizer is trivial.
Both strong transfers exist for every tower of cyclic extensions.
\end{thm}
\begin{proof}
Apply Henniart \cite[Theorems 1--4, pp.~4--6, and \S1.11, p.~6]{Hen} to the
cyclic extension of number fields and unitary cuspidal support.
Arthur and Clozel \cite[Chapter~III, Theorems~4.2 and~5.1,
pp.~202--203, 212]{AC} prove existence of base change, and describe its
image and fibres, for cyclic extensions of prime degree; Henniart
\cite[\S\S1.6, 2.1, 2.3--2.5, pp.~4, 8, 10--11]{Hen} extends the
description of image and fibres to every cyclic degree $d$. These give strong base change, including the description of a cusp's
image as one full orbit with each term once, and the realization of each
such orbit by a cusp. That every $G$-invariant sum is a base change is
the remark after Th\'eor\`eme~2, proved in \cite[\S2.5, p.~11]{Hen}. Henniart's Theorem~3
\cite[p.~5]{Hen} gives weak induction $A=\ind B$ with
$\res A=\sum_g\tw{g}{B}$ and $A\eta=A$ for $\eta\in X$.
Class field theory identifies $X$ with the powers of a generating
character trivial on norms. The cited theorems use unitary cuspidal
support, so they apply here before any real twists.

To check induction at \emph{every} place, including infinity, apply
the local operation $\ind$ to the strong equality for $\res A$.
On the left we obtain $A_v$ tensored with the permutation representation
on the $F$-embeddings of $K$, restricted to the local Weil group.
Indeed the orbits of that group are indexed by $w\mid v$, with
stabilizers the local Weil subgroups, and \eqref{projection} applies to
each orbit. The global permutation representation is the regular
representation of $G$, a sum of $X$ by the character basis of a cyclic
group. This gives $d A_v$ by twist invariance. On the right, transport
permutes the places and conjugates the inducing subgroups, and the
local Langlands correspondence is compatible with isomorphisms of local
fields, giving
$d(\ind B)_v$ with $\ind$ here defined by \eqref{loc}. Cancellation
proves the claim. This also proves the second displayed identity for
general $A$ by the permutation calculation. This derivation covers
the infinite places beyond the finite-place statement of
\cite[Theorem 5, p.~7]{Hen}; Henniart's remarks on p.~7 and in \S3.7,
p.~16, also assert the archimedean case. At a real place $v$ with
$K_w=\C$ the derivation uses that archimedean base change from $\R$ to
$\C$ is restriction of Langlands parameters \cite[Chapter~I,
\S7, p.~71]{AC}.

For a cusp $a$ over $F$ and a constituent $b$ of $\res a$,
adjunction gives $a$ once in $\ind b$, since $b$ occurs once in
$\res a$ by \cite[Theorem 1, pp.~4--5]{Hen}. Its twists occur once as well.
Any other cusp $a'$ in $\ind b$ restricts to the same orbit as $a$,
hence occurs in $\ind\res a$ and is one of its twists. Thus the two
maps exchange individual cusps and full orbits on the opposite side.
This proves the fiber assertions and both image criteria by decomposing
a fixed multiset into orbits with constant multiplicities. Squared norms
in the two displayed identities count stabilizers, by
Proposition~\ref{adj}. Untwisting real exponents one at a time and
composing \eqref{loc} in a tower finishes the proof.
\end{proof}

In particular an invariant cusp descends to a cusp, and a cusp fixed
by a generator of $X$ is induced from a cusp. A solvable Galois extension
has a tower of cyclic steps, from a subnormal series of its Galois
group with quotients of prime order.
An arbitrary subextension need not have such a tower, as a nonnormal
cubic subfield of an $S_3$-extension shows. In rank one,
$\res_{K/F}\eta=\eta_K=\eta\circ\Nm_{K/F}$ for any extension $K/F$, by local and global
reciprocity.

\section{Removing auxiliary abelian character sums}\label{aux}
\sectionopening{In this section, we prove that equality of Euler factors grouped by rational primes isolates the factors at a single rational prime (Lemma~\ref{iso}), that unit characters prescribed at finitely many places extend to a unitary idele class character (Lemma~\ref{units}), and that the induction of a unitary cusp from $K$ to $\Q$ has a weak unitary realization once its sums of twists by the characters of suitable auxiliary abelian fields do (Theorem~\ref{auxthm}). The possibly nonnormal middle induction left open by this reduction is the subject of Sections~\ref{analyticinput}--\ref{biasedmeansec} and of Theorem~\ref{countind}.}

The exceptional primes
of a weak realization may depend on the field: one cannot fix a prime
and use weak agreement for a newly chosen field at that prime.

\begin{lem}[Isolation of one rational prime]\label{iso}
Suppose two finite products of automorphic $L$-functions, standard or
Rankin--Selberg, of isobaric sums of cusps (with real norm twists),
over possibly different number fields, have equal Euler
factors grouped by rational primes off a finite set, also for their
duals. Fix a rational prime $l$. If all the factors over $l$ on both
sides and for both duals have poles strictly to the left of $\Re s=1/2$,
then the two Euler products over $l$ agree.
\end{lem}
\begin{proof}
Use the meromorphic functional equations of \cite[Theorem 4.1]{Cog}
and \cite[\S3]{HT} without the entire-function prefactors.
Divide one by the other. Cancellation leaves a finite product of
rational functions of $p^{-s}$, quotients of gamma factors and a
nonvanishing exponential. At $l$ the rational function is the ratio
of the original factors divided by the ratio of the dual factors at
$1-s$. Each uncancelled zero or pole coming from a nonzero finite
root repeats on a vertical arithmetic progression of period
$2\pi/\log l$ in the imaginary coordinate. For $p\ne l$ each of the
finitely many progressions at $p$ intersects it at most once,
since $l^a=p^b$ is impossible for positive integers $a,b$. Gamma
divisors have finitely many imaginary coordinates. Thus this progression
cannot be cancelled. The original and reflected divisors at $l$ lie in
opposite open half-planes, so the original ratio has no divisor.
Its rational expression in $l^{-s}$ is constant, being regular and equal
to one at zero and having no zero or pole in $\C^\times$.
\end{proof}

For standard factors of unitary cusps the strict bound used here holds
at every finite place, also for the contragredient, by
\cite[(3.1)--(3.3)]{HT}. Imaginary norm twists preserve absolute values.
For a pair we will verify the bound at the selected prime by its local
parameters. We need the following way to separate places.

\begin{lem}\label{units}
Characters of the finite local unit groups, prescribed at finitely many
places and continuous, extend simultaneously to a unitary idele class
character unramified at every other finite place.
\end{lem}
\begin{proof}
On the product of all finite units take the given characters and the
trivial ones elsewhere. Cancel their product on global units by an
archimedean character as follows. The log absolute values at infinity of
global units form a discrete subgroup of a real vector space, with
finite kernel, because bounded conjugates bound the integer coefficients
of the minimal polynomial. The kernel consists of roots of unity.
At one embedding the angular character (the sign in the real case)
has powers giving every character of this cyclic kernel. After matching
there the remaining prescription factors through the log subgroup.
A discrete subgroup of a real vector space has a basis independent
over $\R$. Indeed a maximal independent set generates a lattice of
finite index by compactness of the closed fundamental parallelepiped,
so the subgroup is free abelian of the same rank by integer row reduction.
Choose arguments on a basis and extend linearly to get the required
character. We now have a character on the product of the infinite groups
and finite units, trivial on its intersection with principal ideles.
Its image domain in the idele class group is open. Extend to the full
group by adjoining one element at a time, taking an appropriate root
when a least positive power belongs to the current subgroup, and any
value in the circle otherwise. Unions of
chains give an extension to the full group by maximality. Continuity
holds since the initial subgroup is open.
\end{proof}

Thus, when comparing two local families after all common unitary
character twists, one can isolate a place $v\mid l$. Take a character
trivial on units at $v$ and with sufficiently large conductor at every
other place above $l$. On both sides all the other inertia invariants
disappear because each parameter has open inertia kernel and the twisting
character can be chosen nontrivial on that kernel. Such characters exist
since the groups $1+\mathfrak p^a$ strictly decrease and the finite
abelian quotients have separating characters. Remove the remaining
unramified scalar at $v$ by rescaling the local variable.

\begin{thm}[Auxiliary fields for induction to the rationals]\label{auxthm}
Let $\sigma$ be a unitary cusp over $K$ and let $T=\ind_{K/\Q}\sigma$
as a local family. Suppose there is a finite set $S$ of rational primes
such that for each finite $P\supset S$ and every prime $p>\max P$
beyond a bound depending on $P$ there is a finite abelian $k/\Q$ with the following properties.
\begin{enumerate}
\item $k$ is unramified on $P$ and at $l\in P$ its residue degree divides
the order of $l$ modulo $p$.
\item For $X=\widehat{\Gal(k/\Q)}$ the family
$\sum_{\chi\in X}T\chi$ has a weak realization $A$ by a unitary sum.
\end{enumerate}
Then $T$ has a weak realization by a unitary sum.
\end{thm}
\begin{proof}
Enlarge $S$ to include the ramification of $K$ and $\sigma$. Write
$A X$ for $\sum_{\chi\in X} A\chi$. Fix one pair $(A_0,X_0)$ and
take a finite $Q$ containing $S$ and all ramification of $A_0,X_0$.
All subsequent pairs $(A_i,X_i)$ use $P\supset Q$. By weak agreement
and Lemma~\ref{pole},
\[
 A_0 X_i=A_i X_0,\qquad A_i\chi=A_i\quad(\chi\in X_i).
\]
Keep only cusps that are unramified outside $Q$.
On the left this gives $A_0$. Indeed a nontrivial finite character
of $\Q$ unramified on $Q$ ramifies somewhere else. To see this, a
finite character unramified at all finite places factors through the
positive reals by using rational generators of fractional ideals and
the principal idele $-1$, so is trivial. On the right we get $U_i X_0$,
where $U_i$ consists of the retained cusps of $A_i$. Consequently
$\rk U_i=\rk T$. The translates $U_i\chi$ have disjoint supports for
distinct $\chi\in X_i$ by the same ramification argument. Twist invariance
and rank give $A_i=U_i X_i$. Comparing $A_i X_j=A_j X_i$ and filtering
once more gives
$|X_i\cap X_j| U_i=|X_i\cap X_j| U_j$.
Call the common sum $U$.

Fix $l\notin Q$. Apply Lemma~\ref{iso} to $A_i$ and the product of the
standard functions of $\sigma\chi_K$, $\chi\in X_i$. Their weak equality
and that of their duals follow from \eqref{pol}. Thus at $l$, whenever
$l\in P$, the spectra of $U X_i$ and $T X_i$ agree.
Indeed the prescribed polynomial has the full degree, forcing all of
the actual space to be in $(\ker N)^I$ and in particular $N=0$. Let $s$ be a large
odd prime and $p$ any prime dividing
$1+l+\cdots+l^{s-1}$. If $l\equiv1\bmod p$ then $p=s$,
otherwise $\ord_p(l)=s$ and $p>s$. In particular $p$ is sufficiently
large for $P=Q\cup\{l\}$ and every $\chi\in X_i$ is trivial on
$\Phi_l^s$. Taking $s$-th powers of the spectra and cancelling
$|X_i|$ gives equality for $U$ and $T$ after this power.
Take $s$ larger than the orders of all root-of-unity ratios of distinct
members of the two original spectra. The power map is then injective
on their union. This proves equality at every $l\notin Q$.
\end{proof}

\begin{cor}[A positive density of auxiliary primes]\label{auxdens09}
In Theorem~\ref{auxthm} it suffices that for each finite $P\supset S$
the primes $p>\max P$ admitting the two required properties have
upper Dirichlet density at least $\eta>0$, independent of $P$.
The sets of primes may vary with $P$.
\end{cor}
\begin{proof}
Use the first paragraph of the proof of Theorem~\ref{auxthm}.
It needs only one initial pair and the pairs available for
$P\supset Q$. Thus $A_i=U X_i$ for a single $U$. At $l\in P\setminus Q$
the same local factor comparison gives equality of the spectra of
$U$ and $T$ after raising to $f$, the residue degree at $l$.
Indeed all character values then become one and we cancel $|X_i|$
copies.

Suppose that the spectra differ at infinitely many $l\notin Q$.
At each such $l$ choose an entry $\alpha$ of excess multiplicity
in the first spectrum. For each entry $\beta$ of excess multiplicity
in the second for which $\alpha/\beta$ is a root of unity, choose
one prime divisor of its order. Write $B_l$ for the resulting set,
of size at most $n=\rk T$. For any admissible $p$ with $l\in P$,
some $b\in B_l$ divides $\ord_p(l)$. Indeed after cancelling common
entries, $\alpha^f$ must equal some $\beta^f$ and $f\mid\ord_p(l)$.

Pass to an infinite subsequence on which $B_l=B\sqcup C_l$ with
$B$ fixed and the $C_l$ pairwise disjoint. To see this, whenever
a prime occurs infinitely often in the remaining sets, retain
those sets and move the prime to $B$. This can happen at most
$n$ times. Then each chosen remainder meets only finitely many
others, so greedy selection works.

Choose $a\ge1$ so large that
$\sum_{b\in B}1/\varphi(b^{a+1})<\eta/3$, where $\varphi$ is Euler's
function. Outside a set of primes $p$ of Dirichlet density less than
$\eta/3$, the part $D$ of $p-1$ supported on $B$ divides
$D_0=\prod_{b\in B}b^a$. This follows by counting the classes
$p\equiv1\bmod b^{a+1}$ by Chebotarev
\cite[V, Theorem~3.23, PDF p.~173]{Mil}.
Choose $r\ge1$ with
\[
             \sum_{D\mid D_0}(1-1/D)^r<\eta/3 .
\]
Choose $r$ distinct primes $l$ from the subsequence outside $B$,
forming a set $R$, so far out that
$\sum_{l\in R}\sum_{b\in C_l}1/(b-1)<\eta/3$.
This is possible by disjointness and the bound $n$.
The primes $p$ for which any such $b$ divides $p-1$ have density
less than $\eta/3$ by the same theorem.

Take $P=Q\cup R$. An admissible $p$ outside the two excluded sets
must have $p\equiv1\bmod D$ for some $D\mid D_0$ and no $l\in R$
can be a $D$-th power modulo $p$. Indeed a $D$-th power has order
dividing $(p-1)/D$, prime to every member of $B$ for the actual
choice of $D$. For fixed $D$ these two conditions have density
\[
                    \frac{1}{\varphi(D)}(1-1/D)^r .
\]
In fact over $\Q(\mu_D)$ the splitting fields of $X^D-l$ for
$l\in R$ give a product of $r$ cyclic groups of order $D$.
At a place over $l$, the cyclotomic field and the other radicals
are unramified, since their defining roots of unity and roots of
units lift from the algebraic closure of the residue field by
simple-root lifting. Thus $l$ still has valuation one there,
and adjoining its $D$-th root has degree at least $D$ by valuation.
All its conjugates are obtained by multiplication by $\mu_D$.
This proves the product assertion by adjoining the radicals in turn.
For a prime split in the cyclotomic field, having a root modulo $p$
means that Frobenius fixes a root and hence all roots of the
corresponding polynomial. Nonidentity in every coordinate is
conjugacy invariant, so Chebotarev gives the displayed density,
also for $D=1$ when it is zero. Summing and adding the two excluded
sets gives upper Dirichlet density strictly below $\eta$, a
contradiction. Thus $U$ realizes $T$ weakly.
\end{proof}

One sufficient condition for the second hypothesis of Theorem~\ref{auxthm} is that $K$ and $k$
be linearly disjoint and that $\res_{Kk/K}\sigma$ admit weak induction
from $Kk$ to a field $c\subset k$, in unitary sums. The restriction to
$Kk$ and the subsequent induction from $c$ to $\Q$ are available by
Theorem~\ref{cycthm}, since the extensions in these two steps are abelian, hence
split into towers of cyclic steps.
The resulting local family at good places is
$\ind_{K/\Q}(\sigma\otimes\Ind_{Kk/K}\one)=T X$ by \eqref{projection}.
The middle step $Kk/c$ can be nonnormal.
Theorem~\ref{countind} proves its automorphy given
the simultaneous restriction count for suitable
auxiliary fields and the geometric expansion of
Theorem~\ref{spectmass}, which uses the local identity of
Corollary~\ref{verifiedshell} (see \S\ref{familyroute}). Theorem~\ref{potential9} gives
an arithmetic condition implying that count with
the required freedom in $P,p$. The additional automorphy hypothesis for this argument is formulated in \S\ref{item2hyp9} as Hypothesis $\mathrm{(RT}_\Omega\mathrm)$.

\section{From rational to relative transfers}\label{relative}
\sectionopening{In this section, we prove that the two rational assertions \eqref{rat} imply both weak transfers for all inclusions of number fields, preserving every exponent set (Theorem~\ref{relthm}). The proof uses the local information at an auxiliary prime in Lemma~\ref{tag} and the weak realization of $\res_{M/F}\ind_{P/F}\sigma$ for Galois $M/\Q$ in Lemma~\ref{normal}; Theorem~\ref{relthm} is used in Section~\ref{single}.}

Throughout this section we use the following two assertions for every
number field $D$. Applying Theorem~\ref{varymainthm} with \cite[Theorem~FB.6]{LiuSA} and the proportion statement of \cite[Definition~X.3\,(iv)]{LiuSA} gives the first.
\begin{equation}\label{rat}
 \begin{gathered}
 \ind_{D/\Q}\text{ has a weak unitary realization on every unitary cusp of }D,\\
 \res_{D/\Q}\text{ has a weak unitary realization on every unitary cusp of }\Q.
 \end{gathered}
\end{equation}
We treat the two assertions separately in this section. Adjointness on cusps
alone does not exhibit an automorphic sum with prescribed local data.
Section~\ref{single} derives the second assertion from the first by
a converse theorem.

\begin{lem}[Local information at an auxiliary prime]\label{tag}
Let $F\subset P,D$ be number fields, $\sigma$ a unitary cusp over $P$,
and $l$ a rational prime unramified in all three fields with $\sigma$
unramified above $l$. For any unitary character $\chi$ of $F$, put
\[
 \Pi_\chi=\ind_{P/\Q}(\sigma\chi_P),\qquad
 S_\chi=\big(\res_{D/\Q}\Pi_\chi\big)\chi_D^{-1}
\]
using the weak realizations in \eqref{rat}. At $l$, $\Pi_\chi$ has the
full parameter prescribed by induction, even for ramified $\chi$.
At every $u\mid l$ of $D$, the standard Euler polynomial of $S_\chi$
is that of the indicated local operations. If $D$ is Galois over $\Q$
and contains the normal closure of $F$, the full local parameter of
$S_\chi$ is prescribed there.
\end{lem}
\begin{proof}
Let $L/\Q$ be abelian. The sum $\res_{L/\Q}\Pi_\chi$ exists strongly
by Theorem~\ref{cycthm}. Factor $P\otimes_\Q L=\prod_j P_j$, with
each $P_j$ an abelian extension of $P$ since it is a compositum with
$L$, covered by the tower clause of Theorem~\ref{cycthm}. At good places the sum agrees with the formal inductions to $L$
of $\res_{P_j/P}(\sigma\chi_P)$. Indeed restriction partitions the
embeddings of $P$ into the orbits of $\Gamma_L$ with stabilizers
$\Gamma_{P_j}$, and the coset model for induction gives the formula
orbit by orbit. This works locally at any place for the prescribed
families. The places of the tensor product are the orbits of a local
Weil group on pairs of embeddings. Stabilizers are intersections of
the two stabilizers.

Twist by any unitary character of $L$, pulling it back to the $P_j$.
Compare the standard functions on $L$ and the product over $P_j$.
All are automorphic by the cyclic tower theorem, and unitary by
Lemma~\ref{automatic}, so the bound of Lemma~\ref{iso} applies. Lemmas~\ref{iso}
and \ref{units} give equality of the twisted standard factors at each
individual place of $L$ by Proposition~\ref{factors}. Thus we know
these factors of the restriction of $(\Pi_\chi)_l$ to every unramified
extension of $\Q_l$ of degree $a$. Indeed for $l^a-1>1$ take
$L=\Q(\zeta_{l^a-1})$, whose completion has degree $a$ because
the roots reduce bijectively to roots of unity of order prime to $l$
of the specified exponent by simple-root lifting, and $a$ is the
least $b>0$ with $l^a-1\mid l^b-1$. For $l^a=2$ take $\Q$.

In the prescribed parameter inertia acts through a sum of characters,
since each $P_w/\Q_l$ is unramified and $\sigma_w$ is unramified.
Monodromy is zero. For an occurring inertia character $\alpha$ let
$a$ be its orbit length under Frobenius. On the degree $a$ unramified
extension, $\alpha^{-1}$ extends to a Weil character by assigning the
value one to $\Phi_l^a$, since this power stabilizes it. Local
reciprocity and Lemma~\ref{units} realize its inertia action by a
global twist, with at most an unramified scalar to remove. Hence the
factor just computed determines the characteristic polynomial of
$\Phi_l^a$ on the $\alpha$-space of $\ker N$, including its dimension.
The dimensions for the prescribed characters sum to the whole rank.
Thus on the actual parameter $N=0$ and all inertia spaces are accounted
for. On each orbit the return matrix determines the action, by transporting
a basis successively around the orbit. This proves the first assertion.

For the second assertion let $\eta$ be any unitary character of $D$.
Compare the standard function of $(\res_{D/\Q}\Pi_\chi)\eta$
with the Rankin--Selberg function of
$\Pi_\chi\times\ind_{D/\Q}\eta$. They agree at good primes, also
for duals. The first assertion applied to the character $\eta$ gives
the full induced parameter at $l$ (use the trivial cusp over $D$
and take $F=P=D$ there). This parameter is unitary with finite inertia.
The eigenvalues of the prescribed $\Pi_\chi$ have absolute values
strictly below $l^{1/2}$, also on the dual, by the cycle calculation
for the unramified $\sigma$ with unitary scalar twists on the return maps.
Both sides are unitary sums by Lemma~\ref{automatic}. Thus the local
pair satisfies the bound of Lemma~\ref{iso}.
Here we use compatibility of the local correspondence with pair
factors \cite[\S2.1, Theorem 1, and \S2.4, pp.~200--202]{Car}. The projection identity and
Proposition~\ref{factors} convert the answer to the product over $u\mid l$.
Varying $\eta$ isolates each $u$, including after the twist by
$\chi_D^{-1}$. Finally, if $D$ contains all copies of $F$ and is
Galois over $\Q$, the prescribed inertia characters at $u$ already
extend to $W_{D_u}$. Each comes from a conjugate of $\chi$ and the
common inverse twist. Using them as above exhausts the dimension
without any further extension.
\end{proof}

At a large good rational prime we can choose $\chi$ so that its pullbacks to
the inertia group of a common unramified overfield, one for each
embedding of $F$, are pairwise distinct. For a place $v$ of degree $f$
above $l$, use a character of the cyclic group $\mathbf F_{l^f}^\times$
with Frobenius orbit of size $f$. Choose different orbits for different
$v$ of the same degree. Indeed among the $l^f-1$ characters at most
$\sum_{b\mid f,\ b<f}(l^b-1)<fl^{f/2}$ lie in shorter orbits, so for
large $l$ there are more than $[F:\Q]$ orbits of size $f$, while there
are at most $[F:\Q]/f$ places of degree $f$. Pullback by the
finite field norm is injective since the norm is onto, and preserves
the orbit size. The embeddings at each $v$ run over precisely these
conjugates. Lemma~\ref{units} makes the choices simultaneously at any
finite set of large good primes. We call such a character separating
at those primes.

\begin{lem}\label{normal}
Let $M/\Q$ be Galois containing $F$, let $P/F$ be arbitrary and let
$\sigma$ be a unitary cusp over $P$. Then the formal
family $\res_{M/F}\ind_{P/F}\sigma$ has a weak unitary realization.
\end{lem}
\begin{proof}
Let $J$ be the $m=[F:\Q]$ embeddings of $F$ into $M$. For $x\in J$
let $Y_x$ denote the formal restriction to $M$ of the family induced
from $P$ to $F$, transported along $x$. Write $\chi_x$ for the
corresponding norm pullback. Then
\[
 W(\chi)=\res_{M/\Q}\Pi_\chi
          \quad\text{agrees weakly with}\quad
             \sum_{x\in J} Y_x\chi_x .
\]
This follows from the coset calculation in Lemma~\ref{tag}, and that
lemma prescribes the full local parameter at the places over every
sufficiently large good auxiliary prime.

Choose $m$ distinct large good primes $l_1,\ldots,l_m$ and characters
$\eta_i$ separating at $l_i$ and unramified at all other finite primes.
Write $\eta=\prod_i\eta_i$. A cusp in $W(\eta\chi)$ for $\chi$
unramified at the $l_i$ has, at a chosen place over $l_i$, a nonempty
set $D_i\subset J$ indexing its inertia characters among the
pairwise distinct characters of $(\eta_i)_x$, $x\in J$.
For any bijection $i\mapsto x_i$ onto $J$ one has the virtual identity
\begin{equation}\label{difference}
 \sum_{B\subset\{1,\ldots,m\}}(-1)^{m-|B|}
 W\Big(\chi\prod_{i\in B}\eta_i\Big)
              \prod_{i\notin B}(\eta_i)_{x_i}=0 .
\end{equation}
Indeed on the $Y_x$ term the coefficient is
$\chi_x\prod_i((\eta_i)_x-(\eta_i)_{x_i})$ in the formal twist ring,
which vanishes. Apply weak uniqueness to the two positive sides.
In a term missing $i$ the only possible index there is $x_i$.
Thus for every bijection each cusp of the full term has some
$D_i=\{x_i\}$, since otherwise its coefficient is positive.
This forces all $D_i$ to be the same singleton.
In fact the average number of matches over all bijections is
$\#\{i:|D_i|=1\}/m\le1$. Equality requires every $D_i$ a singleton
and exactly one match per bijection. Two different singleton indices
would admit a bijection with two matches.

Let $W_x(\chi)$ be the part with common index $x$.
For the $m-1$ indices obtained by omitting one fixed index $j$, assign
the indices $J\setminus\{x\}$ bijectively. Form the same alternating
sum on these indices, including $\eta_j$ as a fixed factor of the
argument of $W$. At good places only the $Y_x$ term survives.
Consequently this virtual sum at $\chi$ equals its value at $1$
twisted by $\chi_x$, again by weak uniqueness. Keep the terms with
common index $x$ at all $m$ primes. Every term missing an index has
a different index there. Hence
$W_x(\chi)=W_x(1)\chi_x$. Put $B_x=W_x(1)\eta_x^{-1}$.

At a further large good prime where all $B_x$ are unramified choose
$\chi$ separating there and unramified at the $l_i$. Compare
$W(\eta\chi)=\sum_x B_x\eta_x\chi_x$ with
$\sum_x Y_x\eta_x\chi_x$ at every place above this prime.
Lemma~\ref{tag} gives the full local comparison, and the inertia
characters are distinct. Cancelling the common character on each space
identifies $B_x$ with $Y_x$ there. This works outside a fixed finite
set. This proves the claim for the inclusion embedding, and the same
argument gives $B_x$ realizing $Y_x$ for every $x\in J$.
\end{proof}

\begin{thm}\label{relthm}
The two rational assertions \eqref{rat} imply both weak transfers for
all inclusions of number fields, preserving every exponent set.
\end{thm}
\begin{proof}
With $F\subset P,D$ as above, we seek the family
$Y=\res_{D/F}\ind_{P/F}\sigma$ of rank $n=[P:F]\rk\sigma$.
Take $M$ Galois over $\Q$ containing $D$. Lemma~\ref{normal}
realizes $\res_{M/D}Y$ by a sum $U$ and also supplies weak restriction
to $M$ for every cusp over $D$ (use $P=F=D$ in that lemma).
Only finitely many unitary cusps $a$ over $D$ satisfy
$\pair{\res_{M/D}a}{U}>0$. Indeed
\[
 \res_{M/\Q}\ind_{D/\Q} a
    =\sum_{x:D\hookrightarrow M}\res_{M/xD}(\tw{x}{a})
\]
by the coset calculation and uniqueness. If $\res_{M/D}a$ contains
$b$ in $U$, some cusp $c$ in $\ind_{D/\Q}a$ restricts to a sum
containing $b$. By rational adjunction $c$ occurs in $\ind_{M/\Q}b$
and $a$ occurs in $\res_{D/\Q}c$. These are finite lists.

Discard the ramification of this finite list, of $M,P,\sigma$ and of
all $Y_x$ realizations of Lemma~\ref{normal}. For any finite nonempty
set of remaining large rational primes choose $\chi$ separating on
that set. With $e$ the inclusion $F\hookrightarrow M$, weak uniqueness
gives
\[
 \res_{M/D} S_\chi = U + \sum_{x\ne e} B_x\chi_x\chi_e^{-1}.
\]
Here $B_x$ realizes $Y_x$ in Lemma~\ref{normal}. Every constituent
of $U$ on the right comes from a member of the finite list on the
left. The subsum $V$ of $S_\chi$ on that list therefore has rank at
least $n$, since restriction preserves ranks. At each selected place of
$D$ it is unramified. By Lemma~\ref{tag} the standard polynomial of
$S_\chi$ there is exactly that of $Y$. Indeed after restriction to $M$
all nonidentity terms have nontrivial inertia by separation, and inertia
does not change in these unramified local extensions. The identity term
over $D$ is precisely $Y$, by the identity orbit of $F$-embeddings.
Hence the polynomial has degree $n$. Additivity of degrees forces
$\rk V=n$ and agreement of $V$ with $Y$ at every selected place.

There are finitely many sums of rank $n$ on the list. Suppose each of
them disagrees with $Y$ at infinitely many primes. Choosing one such
prime for each, all large and outside the discarded set, and selecting
them in the construction above contradicts the agreement just proved. We thus have a weak realization. Take
$P=F$ for restriction and $D=F$ for induction, and use real twisting
and addition.
\end{proof}

\section{An analytic criterion for the middle induction}\label{analyticinput}
\sectionopening{In this section, we prove that for an extension $L/k$ of degree $d$ satisfying two analytic hypotheses on the Hermitian pairing of Frobenius trace arrays, weak unitary induction from $L$ to $k$ follows from weak realizations of finitely many tensor products (Theorem~\ref{hilbert} and Corollary~\ref{restricted}); this subdivides the middle step left open in Theorem~\ref{auxthm}. In \S\ref{rigid} we reduce the analytic hypotheses to continuation and pole conditions and a summability estimate (Proposition~\ref{phasetest}). These conditions are derived from families of conjugate self-dual cusps of large prime rank over a CM field in Sections~\ref{momenttests}--\ref{biasedmeansec} (Theorem~\ref{familyrigid} and Corollary~\ref{geomtoanalytic}), and alternative criteria are given in Section~\ref{rigiditytests} and \S\ref{onecase}.}

We allow a tensor product of unitary cusps to have
constituents of arbitrary real exponents. Let $L/k$ be
\emph{any} extension of degree $d$. At a good prime let $u_v(a)$
be the trace of the $a$-th Frobenius power. Define $I,R$ on these arrays by
\[
 (Iu)_v(a)=\sum_{w\mid v,\ f_w\mid a} f_w u_w(a/f_w),
 \qquad (Rz)_w(a)=z_v(af_w).
\]
Use zero entries at bad places, discarding finitely many base primes
when necessary. Use the Hermitian form linear in the first entry
\[
 [u,z]_t=\frac{1}{\log(1/t)}
  \sum_{v}\sum_{a\ge1}\frac{u_v(a)\ol{z_v(a)}}{a q_v^{a(1+t)}}
                    \qquad(0<t<1/2).
\]
For unitary cusps the limit as $t\downarrow0$ gives orthonormality.
Indeed the numerator is the logarithm from the absolutely converging
Rankin--Selberg Euler product \cite[proof of Theorem 4.3]{Cog}.
The logarithmic singularity is the pole order times $\log(1/t)$
by Lemma~\ref{pole}, with a bounded remainder by taking a local
logarithm of the nonzero regular part. Finitely many omitted primes
contribute bounded amounts before division for parameters bounded
in absolute value by $q_v^\theta$ with $\theta<1/2$.
These bounds hold for the cusp arrays and are preserved by $I,R$
and finite twists.

Write $\|u\|_t^2=[u,u]_t$ and use $[u,z]$ only for ordinary
limits that exist. Discard the same finite set of base primes
on both sides of any calculation. For each $t$ substitution gives
\begin{equation}\label{weight}
 [Iu,z]_t=[u,Rz]_t,\qquad
 \|Rz\|_t\le\sqrt d\,\|z\|_t,\qquad
 \|Iu\|_t\le\sqrt d\,\|u\|_t .
\end{equation}
Indeed the weight at index $af_w$ is multiplied by $f_w$ for $w$,
and $\sum_{w\mid v} f_w=d$ at good places. The last bound follows
by Cauchy--Schwarz and adjunction, first for finite supports and
then by truncation. We will also use $I(u Rz)=(Iu)z$ pointwise.

Here are two analytic hypotheses on the extension $L/k$.
\begin{enumerate}
\item For each unitary cusp $b$ over $L$ the limits $[Ib,Ib]$ and
$[Ib,\pi]$ for all unitary cusps $\pi$ over $k$ are integers,
with at least one cusp pairing strictly positive.
\item For any such $b$ and unitary sum $A$ over $k$, if
$\|Ib-A\|_t^2\to0$, then $Ib$ and $A$ agree at all powers outside
finitely many places.
\end{enumerate}
The second assertion is a rigidity condition. For general bounded
arrays it fails since an array supported on infinitely many primes
with summable reciprocal norms has zero limiting norm.

Suppose these hypotheses hold. Fix $b$, take $d>1$ and put
$m=d(d-1)+1$. We specify the finite data used below. Choose $m$
finite-order characters $\eta_j$ over $L$, places $v_j$ of $k$
splitting completely in the normal closure of $L/k$, and unitary
cusps $\pi_j$ over $k$ such that
\begin{enumerate}
\item at the $d$ places over $v_j$ the local characters of $\eta_j$
have pairwise distinct restrictions to units under the split
identifications, and all earlier $\eta_i,\pi_i$ are unramified
over $v_j$,
\item $[I(\eta_j b),\pi_j]\ge1$,
\item the ranks $n_j=\rk\pi_j$ are either all equal or satisfy
$n_{j+1}>d n_j$ for every $j$.
\end{enumerate}
Such data exist before asking for any tensor products. Recursively
choose new split places avoiding all previous ramification,
also split over the cyclotomic field of an odd prime order $q>d$
adjoined to $k$, with residue characteristic different from $q$,
by \cite[V, Theorem 3.23]{Mil}. There are at least $q$ residue
characters of order dividing $q$. Use distinct ones, prescribe
value one on uniformizers and globalize over $L$ by
\cite[Theorem 2.2]{Wang}. The first analytic hypothesis for
$\eta_j b$ supplies $\pi_j$. In an infinite sequence of choices
there is an infinite constant-rank subsequence or the ranks are
unbounded on every tail. In either case we can extract a list
of the stated length retaining the earlier ramification conditions.

\begin{thm}[A criterion for induction using finitely many tensor products]\label{hilbert}
Assume the two analytic hypotheses. For each $b$, suppose that
for one list as above the following arrays over $k$ have weak
realizations by isobaric sums of arbitrary real exponents.
\begin{enumerate}
\item For each $i<j$ take just one product,
\[
 U_{ij}=
 \begin{cases}
 (I(\eta_i\bar\eta_j))\pi_j,&\text{equal ranks},\\
 (I(\eta_j\bar\eta_i))\pi_i,&\text{increasing ranks}.
 \end{cases}
\]
\item In the equal-rank case also take the single sum
$\sum_{j=1}^m(I\bar\eta_j)\pi_j$.
\end{enumerate}
Then weak unitary induction from $L$ to $k$ exists. The conclusion
for any particular $b$ requires the tensor assumptions only for
its own list. The analytic hypotheses are used for $b$, for the
twists $\eta_jb$ and for the characters occurring inside $I$ in that list. At most $m(m+1)/2$ individual products suffice.
\end{thm}

\begin{proof}
An array of power traces at a given good place determines the
reciprocal polynomial by
$\det(1-XB)=\exp(-\sum_{a\ge1}\tr(B^a)X^a/a)$, hence the
spectrum and rank. Throughout the proof the known ranks of
formal products therefore agree with those of their realizations.

\emph{Character factors.} Every finite character $\eta$ occurring
inside $I$ in the displayed products or in the last sum has
irreducible induction from $\Gamma_L$ to $\Gamma_k$. Indeed at
the later chosen split place the induced lines have pairwise
distinct inertia characters, so any invariant subspace is a sum
of lines by character orthogonality. The lines are permuted
transitively. Thus $[I\eta,I\eta]=1$ by Chebotarev on the common
finite Galois quotient of this representation and its dual.
More explicitly, the terms at powers at least two are bounded
before division by comparison with $\sum_v q_v^{-2}$, and each
conjugacy class contributes its Dirichlet density to the limit
at the first powers. The average of the squared character is
one since averaging conjugation projects onto the scalars.
The first analytic hypothesis applied to $\eta$ gives a unitary
cusp pairing to at least one, so the squared difference tends to
zero by Cauchy--Schwarz. The second hypothesis gives a weakly
matching rank $d$ cusp.

\emph{Unitarity.} Each required realization is a unitary sum.
In fact the incomplete pair product of such a sum with any dual
unitary cusp $\rho^\vee$ has an absolutely convergent logarithm
on $\Re s>1$ by the bound $d$ on the character traces and
Cauchy--Schwarz on the arrays $\pi_i,\rho$. This follows first
far to the right by weak equality and then by continuation.
If the least exponent $x$ in the sum were negative, taking
$\rho\nr{x}$ to be a constituent would force a pole at
$1-x>1$ by Lemma~\ref{pole} applied after the shift by $\nr{x}$.
No zero cancels that pole: the other pair factors have exponents at
least $x$ and do not vanish on $\Re s\ge1-x$, and the finitely many
deleted local factors have neither zeros nor poles on $\Re s\ge1-x$,
as in the proof of Lemma~\ref{pole}. Applying this to the dual excludes
a positive largest exponent. The argument works also for the
single aggregate in the theorem.

\emph{Cross terms.} Over $L$ put $h_i=\bar\eta_i R\pi_i$.
By \eqref{weight}, $[b,h_i]\ge1$ and
$\limsup_{t\downarrow0}\|h_i\|_t^2\le d$. For $i<j$ we have
\[
 [h_i,h_j]_t=[(I(\eta_j\bar\eta_i))\pi_i,\pi_j]_t .
\]
The reverse pairing gives the formula with $i,j$ interchanged.
In the increasing-rank case the displayed product has a unitary
realization of rank $d n_i<n_j$. Its limiting pairing is zero
by cusp orthogonality. We claim that in the equal-rank case
$[h_j,h_i]$ is either zero or one.

Write $v=v_j$ and let $M$ be the cusp matching $I(\eta_i\bar\eta_j)$.
Its local parameter at $v$ is the sum of the $d$ prescribed unitary
characters $\gamma_\ell$ on the split lines. To see this, compare
the standard function of $M$ with the inducing Hecke function,
using twists over $k$ on the first side and their norm pullbacks
on the second. For each $\ell$ prescribe the inverse of
$\gamma_\ell$ on units at $v$, and sufficiently ramified twists
elsewhere over the same rational prime by Lemma~\ref{units}.
Lemma~\ref{iso} applies by the strict standard bound. After
removing the common unramified scalar at $v$ the standard
polynomial of $M_v\gamma_\ell^{-1}$ is $1-X$, since exactly one
line survives on the inducing side. Thus $\ker N$ contains a
line with inertia and Frobenius action $\gamma_\ell$. These
lines exhaust the rank because their inertia characters differ.

Compare next the standard function of the realization of $U_{ij}$
with the pair function of $M$ and $\pi_j$, again isolating $v$
by twisting the realization and the first factor of the pair.
Weak equality and its dual hold by construction. At $v$ the pair
is a product of the standard factors of $\pi_{j,v}\gamma_\ell$,
hence has the strict bound and its dual bound, even if $\pi_j$
is ramified there. The local character twists here can also be
obtained up to an unramified unitary twist by Lemma~\ref{units}.
Thus Lemma~\ref{iso} gives the degree of the standard polynomial
of the realization at $v$ as
\[
      \sum_\ell \dim\big((\ker N_{\pi_{j,v}})\otimes
                              \gamma_\ell\big)^{I_v}\ \le\ n_j ,
\]
since the distinct inverse inertia characters select disjoint
isotypic spaces. Each occurrence of $\pi_i$ contributes $n_i=n_j$
to this degree since it is unramified at $v$. Consequently the
multiplicity $[U_{ij},\pi_i]=[h_j,h_i]$ is at most one as claimed.

\emph{An integral distance.} In the increasing-rank case
the vanishing cross terms give
$\limsup_{t\downarrow0}\|b-m^{-1}\sum_i h_i\|_t^2\le-1+d/m<0$,
a contradiction. For equal ranks the bound one gives
\[
 \limsup_{t\downarrow0}\left\|b-\frac1m\sum_i h_i\right\|_t^2
 \le 1-2+\frac{md+m(m-1)}{m^2}=\frac{d-1}{m}.
\]
Apply $I$ and use \eqref{weight}. As $Ih_i=(I\bar\eta_i)\pi_i$,
the last tensor assumption gives a finite positive real linear
combination $z$ of unitary cusps, the realizing sum divided by
$m$, with
\[
            \lim_{t\downarrow0}\|Ib-z\|_t^2\le
                             \frac{d(d-1)}m<1 .
\]
The limit exists by the first analytic hypothesis. On the fixed
finite support of $z$ the minimizing nonnegative real coefficients
in this limit are $c_\pi=\max(0,[Ib,\pi])$ by orthonormality
and completion of squares. They are integers. The minimum
$[Ib,Ib]-\sum_\pi c_\pi^2$ is also an integer, nonnegative and
less than one, hence zero. Apply rigidity to
$\sum_\pi c_\pi\pi$. Equality at all the good powers gives the
prescribed parameters there, completing the proof.
\end{proof}

The analytic hypotheses are strong. Applied to finite-order characters
$\eta$ they already give a cusp weakly matching $\Ind\eta$, as in the
paragraph on character factors, that is, strong Artin for these monomial
representations, which is open in general, also for some solvable normal closures.
In the increasing-rank case the proof derives a contradiction, so
under the analytic hypotheses together with the tensor realizations
of the $U_{ij}$ that case does not occur. Section~\ref{limits} discusses
which of the hypotheses restate the conclusion.

\begin{cor}[A uniform tensor hypothesis]\label{restricted}
With the two analytic hypotheses of Theorem~\ref{hilbert}, it
suffices to have weak tensor realization over $k$ for a unitary
cusp and a rank $d$ unitary cusp matching almost everywhere an
irreducible induction of a finite-order character from $L$.
The tensor realizations can initially have arbitrary real exponents.
\end{cor}
\begin{proof}
For $d=1$ the conclusion is immediate. Otherwise choose a list
for each $b$ as above. The character factors have the required
cuspidal realizations by the first step in the proof of
Theorem~\ref{hilbert}. The tensor hypothesis thus supplies every
listed product, and adding the final $m$ realizations gives the
required sum.
\end{proof}

This still requires a tensor theorem. The formal identity
$\pi\otimes I\chi=I(\chi R\pi)$ alone cannot supply such a
realization when restriction and induction are both in question.

\subsection{From continuation to a detectable prime power}\label{rigid}
\sectionopening{In this subsection, we show that continuation and pole conditions for $Z(Ib,Ib;s)$ and $Z(Ib,\pi;s)$ near the line $\Re s=1$ give the integral pairings required in Theorem~\ref{hilbert}, and that a zero squared limit of $\Delta=Ib-A$ then makes $\sum_v\sum_{a\ge1}|\Delta_v(a)|^2a^{-1}q_v^{-a(1-8\beta)}$ finite for some $\beta>0$. We prove that holomorphy and phase conditions for twisted products cannot coexist with variation of one coefficient and bounded long Dirichlet polynomials (Proposition~\ref{phasetest}), and give a second-moment criterion for the latter (Corollary~\ref{moment}); these are applied in \S\S\ref{weightroute}, \ref{diskapp} and~\ref{dirichletfamily}.}

Fix $b$ and put $d=Ib$ in this subsection only. For
two arrays write
\[
 Z(u,z;s)=\exp\sum_{v}\sum_{a\ge1}
       \frac{u_v(a)\ol{z_v(a)}}{a q_v^{a s}},
 \qquad \Re s>1 .
\]
Here $v$ runs over the finite places outside a fixed finite exceptional set. Absolute convergence follows
for the arrays here from Cauchy--Schwarz and the norm bounds for
induction at each $t>0$. Changing that set by finitely many places
multiplies $Z$ by a holomorphic nonzero factor near the line $1$.

Consider the following continuation and pole conditions.
\begin{enumerate}
\item $Z(d,d;s)$ and $Z(d,\pi;s)$ for every unitary cusp $\pi$ over
$k$ continue meromorphically to neighborhoods of the line $1$.
\item If $Z(d,d;s)$ has a pole at $1$, some $Z(d,\pi;s)$ has a
pole at $1+iy$ for real $y$.
\end{enumerate}
Then the diagonal and mixed limits in Theorem~\ref{hilbert} are
integers by taking logarithms radially. Near a zero or pole of
order $h$, the logarithm along $1+t$ differs from $h\log t$ by
a bounded term since the remaining analytic unit has a logarithm
locally and the branch difference is constant. If rigidity against
the empty sum holds, the diagonal limit is positive. Indeed the
induced array cannot vanish at all powers of a good place of positive
rank by the characteristic polynomial identity. Hence the second
condition supplies a strictly positive cusp pairing, replacing $\pi$
by $\pi\nr{-iy}$ because the second argument is conjugated.

Now suppose $\Delta=d-A$ has zero squared limit, with $A$ any
unitary sum. Then $Z(\Delta,\Delta;s)$ continues near one by expanding
the product into the above functions, their conjugate reflections
$s\mapsto\ol{Z(u,z;\bar s)}$, and ordinary pair functions.
The zero limit gives order zero. Taking a logarithm therefore continues
the series in its exponent to a neighborhood of one. Consequently,
for some $\beta>0$,
\begin{equation}\label{gain}
       \sum_{v}\sum_{a\ge1}\frac{|\Delta_v(a)|^2}{a q_v^{a(1-8\beta)}}<\infty.
\end{equation}
Indeed at a real center $1+t$ inside the continuation disk the
Taylor series converges a little beyond $1$ to the left if $t$ is
sufficiently small. Each Taylor term in the leftward displacement
is a nonnegative sum, obtained by differentiating the absolutely
convergent series. Interchanging these sums and summing the exponential
proves \eqref{gain}.

We give a sufficient condition for rigidity. It shows why an estimate
on long sums of prime powers, together with variation at a single
coefficient, would give rigidity. Use $u=s-1/2$. For each large
scale $X$ let $t$ index twists with traces $z_{t,v}(a)$ bounded by a
fixed $N$. Omit a fixed finite set $\Sigma$ of places including all
those omitted in \eqref{gain}. For $f=d,A$ put
\[
 G_{f,t}(u)=\exp\sum_{v\notin\Sigma,\ a\ge1}
        \frac{f_v(a)z_{t,v}(a)}{a q_v^{a(1/2+u)}}\qquad(\Re u>1).
\]
Let $C_t(n)$ be the coefficient of $n^{-u}$ in the difference of
these two logarithms, summing over $q_v^a=n$. Thus $C_t(1)=0$ and
$|C_t(n)|\ll 1$ uniformly, since at most $[k:\Q]$ places contribute
and $|f_v(a)|\ll q_v^{a/2}$. The hypothesis below is for an unbounded
sequence of $X$ with $N$ and other implied constants fixed on that
sequence.

\begin{prop}[A sufficient condition for rigidity]\label{phasetest}
The following data cannot coexist.
\begin{enumerate}
\item Each $G_{f,t}$ continues holomorphically to a neighborhood of
$|u-2|\le3$, with $|G_{f,t}|\ll X^B$ there, $B\ge0$ fixed.
For $-1\le y\le1$ off the poles of a common gamma product $\Gamma_f$,
\[
 e^{i(\lambda_{f,t}y+\theta_{f,t})}\Gamma_f(iy)
       H_{f,t}(iy)G_{f,t}(iy)\in\R,
\quad
 H_{f,t}(u)=\prod_j(1-\alpha_j Q_j^{-u})^{-1}.
\]
Here $\lambda_{f,t},\theta_{f,t}$ are real, the gamma products have
no zeros and are independent of $t$ at fixed $X$, and each $H$ has
boundedly many factors with $Q_j=p_j^{e_j}$, $e_j\ge1$ integral,
$p_j$ in a fixed finite set $P$ of primes, and
$|\alpha_j|\le Q_j^{-\delta}$ for a fixed $\delta>0$.
\item For a fixed $n_0\ge2$ prime to $P$, there are twists $t,t'$
at each scale with $|C_t(n_0)-C_{t'}(n_0)|\ge c>0$ and
\begin{equation}\label{long}
 h_X(u)=\sum_{n\le X^R}\big(C_t(n)-C_{t'}(n)\big)n^{-u},
 \qquad |h_X(u)|\ll 1+|u| \quad(\Re u\ge-\beta).
\end{equation}
Here $R$ must be sufficiently large in terms of $B,\beta$ alone.
\end{enumerate}
\end{prop}

\begin{proof}
Set $L_1=G_{d,t}G_{A,t'}$, $L_2=G_{A,t}G_{d,t'}$, where the
subscript $A$ denotes the automorphic sum, and the exponent $R$ in
\eqref{long} denotes the cutoff exponent. At $u=2$ absolute
convergence bounds $|L_2(2)|$ below by a positive constant, and on
$\Re u=3$ the tail estimate $\sum_{n>X^R} n^{-3}\ll X^{-2R}$
gives $|L_1-e^{h_X}L_2|\ll X^{-2R}$.

Put $a=\min(\beta/2,1/10)$ and take the rectangle
$-a\le x\le3$, $|y|\le2$ with $u=x+iy$. It lies inside the disk
of the first hypothesis. For $F=L_1-e^{h_X}L_2$ we have
$|F|\ll X^{2B}$ throughout. The harmonic function
\[
 w(x,y)=\frac{\sinh(\pi(x+a)/4)\cos(\pi y/4)}
                   {\sinh(\pi(3+a)/4)}
\]
vanishes on three sides and takes values in $[0,1]$ on the right.
The maximum principle applied to $F$ times the exponential of
$(2R+2B)\log X$ times the holomorphic function with real part $w$
gives $|F|\ll X^{2B-(2R+2B)w}$. In particular on $x=0$, $|y|\le1$,
the exponent can be made smaller than $-D-2$ for any fixed $D$.

There is a $D$ depending only on $B$ for which
$|L_2(iy)|\ge X^{-D}$ on a subset of $[-1,1]$ of length at least
one for large $X$. To verify this, center the disk at $2$ and write
$z=u-2$. Jensen's bound gives $O((1+B)\log X)$ zeros in $|z|\le2.7$.
Indeed the circle mean of $\log|L_2|$ at a radius $\rho$ between
$2.8$ and $2.9$ minus $\log|L_2(2)|$ is the sum of
$\log(\rho/|z_j|)$ over interior zeros, avoiding zeros on the circle.
This follows by factoring the zeros and using the
harmonic mean-value identity on the nonvanishing part and the power
series of $\log(1-z_j/z)$ on the circle. Take a zero-free boundary
of radius $r$ between $2.5$ and $2.7$. Divide out the inner factors
$r(z-z_j)/(r^2-\bar z_j z)$ there.

The quotient $g$ is nonzero in
the disk, bounded by $M=C X^{2B}$ by the boundary modulus and satisfies
$|g(0)|\gg1$ in centered coordinates. The positive harmonic function
$\log(M/|g|)$ on $|z|\le\sqrt5$ is at most
$(r+\sqrt5)/(r-\sqrt5)$ times its central value, by bounding the
Poisson kernel. Each removed factor contributes at most
$\log(2r/|z-z_j|)$ to the negative logarithm, of bounded integral
along $z=-2+iy$, $|y|\le1$, since $-\log|y-y_0|$ is locally
integrable with uniformly bounded positive part there.
Thus $\int_{-1}^1\log^+(1/|L_2(iy)|)\,dy\ll (1+B)\log X$
for large $X$, with an absolute implied constant once $X$ absorbs
the fixed bounds. Taking $D$ larger than that constant times $1+B$
proves the assertion by the integral bound.

Use this $D$ and the preceding choice of cutoff. On the resulting
subset $L_1/L_2=e^{h_X}(1+O(X^{-1}))$, since $h_X$ is bounded there.
Cancel the common gamma products in the real-value identities.
Adjoin to $h_X$ the logarithm of $H_{d,t}H_{A,t'}/(H_{A,t}H_{d,t'})$
using the convergent series of $-\log(1-z)$, and denote the result
by $g_X$. For some real $b_X,d_X$,
\begin{equation}\label{line}
 \operatorname{dist}\big(\Im g_X(iy)+b_X y+d_X,\pi\Z\big)\ll X^{-1}
\end{equation}
on that subset, except for isolated gamma poles. This follows by
taking the argument of a nonzero real number and bounding the
argument of $1+O(X^{-1})$.

On $\Re u>-\min(\beta,\delta)/2$ the functions $g_X$ are bounded by
a common multiple of $1+|u|$. Their derivatives are uniformly bounded
on the compact imaginary segment by Cauchy's formula. The $b_X$ are
bounded. Otherwise along a subsequence the phase in \eqref{line}
has derivative of absolute value at least $|b_X|/2$ with constant
sign. It meets $O(1+|b_X|)$ multiples of $\pi$ within the indicated
tolerance and each inverse interval has length $O(X^{-1}/|b_X|)$,
a contradiction. Reduce $d_X$ modulo $\pi$ and take a subsequence
on which $b_X,d_X$ converge to $b,d'$ and $g_X$ converges locally
uniformly to a holomorphic $g$. For the latter extraction one may
take convergence on a countable dense set and use the uniform
derivative bounds on compact disks, followed by Cauchy's formula.

The limiting phase belongs to $\pi\Z$ on a set of length at least
one. Indeed every fixed closed tolerance neighborhood has preimage of
that length by uniform convergence, and we can decrease the tolerance
to zero. The phase is real analytic, so one value $j\pi$ occurs
identically on the segment, by the identity theorem and bounded range.
Thus $g(u)+bu+i(d'-j\pi)$ is real on the imaginary axis by reflection
and the identity theorem in the common strip. Reflecting it by
$u\mapsto-\bar u$ extends it to the whole plane with at most linear
growth. Cauchy's estimates make it affine. Hence $g$ is affine too.

On $\Re u\ge3$ the Dirichlet coefficients are uniformly bounded
and supported on $n\ge2$. The local logarithms add bounded coefficients
only at powers of primes in $P$. Pass to a further diagonal subsequence
for the coefficients. Dominated convergence gives a Dirichlet series
for $g$ with coefficient of modulus at least $c$ at $n_0$.
It tends to zero along the positive real axis, so the affine function
is zero. Its first nonzero coefficient would be recovered by multiplying
by the corresponding $n^u$ and taking $u\to+\infty$, a contradiction.
\end{proof}

\begin{cor}\label{moment}
In the setting of Proposition~\ref{phasetest}, the second condition
follows if for a probability measure on the twists the logarithmic
truncations $P_t(u)=\sum_{n\le X^R} C_t(n)n^{-u}$ satisfy
\[
 \sup_{\Re u\ge-2\beta}\mathbb E|P_t(u)|^2\ll1,
 \qquad \mathbb E|C_t(n_0)-C_{t'}(n_0)|^2\gg1
\]
for independent $t,t'$ and the stated sufficiently large cutoff.
\end{cor}
\begin{proof}
The second estimate and bounded coefficients give an event of probability
bounded below on which the coefficient difference exceeds a fixed
positive constant. Indeed split the second moment at half the square root
of its lower bound. The expected integral of $|P_t(x+iy)|^2/(1+y^2)$
over $-2\beta\le x\le4$ is bounded, also for $t'$. Hence both integrals
are bounded by a sufficiently large constant on some pair in that event
by Markov's inequality. On $-\beta\le\Re u\le3$ use the disk mean
inequality for $|P_t|^2$ with radius $\min(1/2,\beta/2)$, obtained by
integrating the squared power series. It gives $|P_t(u)|\ll1+|u|$
and the same for $t'$. Farther right use absolute convergence.
\end{proof}

We give a version with centering and two ranges.
For every $b$ in Theorem~\ref{hilbert} and every $A$, including
the empty sum, with zero squared limit but differences at infinitely
many places, suppose the same family satisfies the first hypothesis
of Proposition~\ref{phasetest} and the following conditions. It may
depend on $b,A$. There are finite sets of twists of size at least
$\delta_0 V_X$ for fixed $\delta_0>0$, where $V_X\ge1$ is a
scale depending only on $X$, and a split point $Y\le X^R$.
Use the uniform probability on these sets. Write $p=(v,a)$,
$n_p=q_v^a$, $z_{t,p}=z_{t,v}(a)$ and
$b_p(u)=\Delta_v(a)/(a n_p^{1/2+u})$, outside $\Sigma$.
\begin{enumerate}
\item For $n_p\le Y$ there are centers $m_p$ such that for all coefficients
$c_p$ supported there,
\[
 \mathbb E\left|\sum_p c_p(z_{t,p}-m_p)\right|^2
       \ll \sum_v\left(\sum_a|c_{v,a}|\right)^2.
\]
\item For $Y<n_p\le X^R$ there are centers $m_p$ such that
$\mathbb E|\sum_p b_p(u)(z_{t,p}-m_p)|^2\ll1$ on $\Re u=-2\beta$,
the sum here being over just this range.
\item For some fixed $n_0=q_v^a$ with $\Delta_v(a)\ne0$ and
$n_0$ prime to $P$, every disk of a fixed radius $c>0$ contains
$C_t(n_0)$ for at most $\delta_0 V_X/2$ twists.
\end{enumerate}
These conditions, together with continuation condition 1 of
\S\ref{rigid} from which \eqref{gain} was derived, suffice for
rigidity. Indeed on $\Re u=-2\beta$
one has
\[
 \left(\sum_a |b_{v,a}(u)|\right)^2
 \le \left(\sum_a\frac{|\Delta_v(a)|^2}{a q_v^{a(1-8\beta)}}\right)
         \sum_a\frac{q_v^{-4a\beta}}{a}.
\]
The last factor is uniformly bounded. By \eqref{gain} the full
centered polynomial has bounded mean square on that line, hence
throughout the right half-plane it bounds. For the latter assertion
apply the maximum principle to any unit linear functional of the
vector of polynomials with its probability-weighted Euclidean norm.
For fixed $X$ the scalar polynomial is bounded in this half-plane.
Divide by $1+\epsilon(u+2\beta)$, use large semicircles and then
let $\epsilon\downarrow0$. The disk condition gives probability
at least $1/2$ of separation by $c$ upon fixing the other twist.
The argument of Corollary~\ref{moment} now applies to the centered
polynomials, since the centers cancel in the difference. This
contradicts Proposition~\ref{phasetest}.

Infinitely many differing places allow one to choose a discrepancy
outside $\Sigma$ and away from $P$. They do not ensure variation of
the grouped coefficient, since all contributions with the same
rational norm are added. The disk condition and the second moments,
especially for the long range, remain to be proved.

\section{Weighted families and the model means}\label{momenttests}
\sectionopening{In this section, we reduce the second condition of Proposition~\ref{phasetest} to moment comparisons for weighted families (Proposition~\ref{weighted}), derive these comparisons from a trace identity with a correction measure (Propositions~\ref{corr} and~\ref{lowrankmass}), and prove the continuation of the model means (Theorem~\ref{meancontinuation}), the polynomial bounds for pair functions (Proposition~\ref{polyedges}) and the bounds for Asai factors (Lemma~\ref{asbound}).}

\subsection{Counting and weighting the same family}\label{weightroute}
\sectionopening{In this subsection, we show that for twists covered by classes at level $T$, with bounds on the number of classes and of good twists and nonnegative masses satisfying \eqref{weightmass}, moment comparisons at one rational norm $n_0$ and the mean bound \eqref{integralmean} give the second condition of Proposition~\ref{phasetest} (Proposition~\ref{weighted}). We also introduce the two local model distributions, at split pairs and at inert places of a CM field, used from \S\ref{corrtrace} on.}

We give another sufficient condition for the second part of
Proposition~\ref{phasetest}, with central characters and ramified local
components fixed. The variation at one rational norm is
separated from the moment over long sums.

Suppose the twists are indexed by a finite set covered by
classes $\mathcal F_i$ at level $T\to\infty$, with $N=2n+1\ge3$
fixed. We can use $X=T^N$ in Proposition~\ref{phasetest}.
For uniform constants $H,\delta>0$ suppose
\[
 \#\{i\}\le H T^{N/2},\qquad
 |\mathcal G|\ge\delta T^{N(N+1)/4},
\]
where $\mathcal G$ consists of twists for which the first
condition of that proposition holds with the same data.
The intended classes fix the central character and the
components at the exceptional places. On each class suppose
there are nonnegative masses $w_t$ and numbers $s_t\ge0$ with
\begin{equation}\label{weightmass}
 w_t s_t\ge a T^{-N(N-1)/4},\qquad
             \sum_{t\in\mathcal F_i}w_t s_t^2\le H
\end{equation}
for fixed $a>0$. The weights may depend on the class.
Then some class has
\[
          \sum_{t\in\mathcal F_i\cap\mathcal G}w_t
                    \ge m_*:=a^2\delta^2/H^3 .
\]
Indeed the cover contains a class meeting $\mathcal G$ in at
least $(\delta/H)T^{N(N-1)/4}$ indices. Sum the first inequality
there and use weighted Cauchy--Schwarz and the second inequality.
In particular these estimates require a supply of good twists.
A bound on a class conditional on its being nonempty cannot
provide that supply.

\topic{Two local distributions}
For a CM field group the places outside $\Sigma$ into conjugate
pairs and single self-conjugate places. Assume $\Sigma$ is
conjugation-stable and includes the ramified places of the
quadratic extension over the real subfield. Use independent
variables for the groups, with the following densities relative
to products of uniform probability on the unit circle. At a
split pair take $N-1$ variables $x_i$, $x_N=(\prod_{i<N}x_i)^{-1}$
and density
\[
      \frac1{N!}\left|\det(x_i^{j-1})_{i,j=1}^N\right|^2.
\]
For each $m\ge1$ take traces $\zeta^m\sum_i x_i^m$ and its
conjugate at the two places, where $|\zeta|=1$ may depend on
the place, class and scale. At an inert place take $n$ variables
with density
\[
      \frac1{2^n n!}\left|\det(x_i^j-x_i^{-j})_{i,j=1}^n\right|^2
\]
and trace $1+\sum_{i=1}^n(x_i^m+x_i^{-m})$. Denote the model
traces by $Z_p$ for $p=(v,m)$.

Both densities integrate to one. In the first determinant
expansion a monomial survives precisely when all its exponents
are equal. Their sum is zero, so the two permutations coincide.
In the second, the one-variable functions $x^j-x^{-j}$
are orthogonal of squared norm two. Both densities are bounded
in terms of $N$ by expanding the determinants. For $1\le m<N$
the means are respectively zero at split places and
$\one_{m\ {\rm odd}}$ at inert places. In the split calculation
the exponent sum changes by $m$, which is not divisible by $N$.
In the inert calculation integrate out all but the coordinate
under consideration. By orthogonality the expectation of the sum
without its constant one is
\[
    \tfrac12\sum_{j=1}^n\int_{|x|=1}
             (x^m+x^{-m})(2-x^{2j}-x^{-2j})\,d x
      =-\one_{\{2,4,\ldots,2n\}}(m),
\]
where $d x$ denotes circle probability.

For a fixed rational norm $n_0$, let
\[
 \mathcal Z=\sum_{q_v^m=n_0}c_{v,m} Z_{v,m},\qquad
 c_{v,m}=\frac{\Delta_v(m)}{m\sqrt{n_0}},
\]
with at least one coefficient nonzero. Uniformly in the phases,
all $z\in\C$ and $0<r<1$ we have
\begin{equation}\label{traceball}
                     \Pr(|\mathcal Z-z|\le r)\ll_{N,c}\sqrt r .
\end{equation}
Condition on all groups but one with a nonzero coefficient
and use the density bound on the remaining group. For any
fixed place only one exponent occurs at this norm.
With $x$ uniform on the circle,
$\Pr(|\Re(x^m)-u|\le h)\ll\sqrt h$ uniformly in real $u$
and $m\ge1$. Indeed $x^m$ is uniform and integration of
$1/(\pi\sqrt{1-y^2})$ on an interval of length $2h$ has this
bound by splitting at zero and integrating inverse square
roots at the two endpoints. This handles the inert case by
keeping one coordinate free.

At a split pair the variable contribution is $bS+b'\bar S$,
$S=\sum_i x_i^m$, with phases absorbed into the coefficients.
Choose a unit complex number $\omega$ so the two terms of
$\kappa=\omega b+\bar\omega\bar b'$ point in the same direction
when both are nonzero. Then $|\kappa|=|b|+|b'|$ and the
projection after multiplying by $\omega$ is $\Re(\kappa S)$.
Keep $x_1$ free, writing $Y=(\prod_{2\le i<N}x_i)^{-m}$.
Its variable part is
$\Re((\kappa+\bar\kappa\bar Y)x_1^m)$. The preceding one-dimensional
bound is $O(\sqrt r\,|\kappa+\bar\kappa\bar Y|^{-1/2})$.
Since $N\ge3$, $Y$ is uniform in the remaining product measure.
The mean of this inverse square root is finite, uniformly up
to the factor $|\kappa|^{-1/2}$, by integrating
$|1-e^{i\theta}|^{-1/2}$. This proves \eqref{traceball}.

\begin{prop}\label{weighted}
Assume the cover, counts and mass bounds above, and take
$n_0$ prime to $P$ as in \eqref{traceball}. On each class
write $M_i=\sum_{\mathcal F_i}w_t$. Suppose $M_i\le H$,
and uniformly in the classes for each fixed $j,k\ge0$,
\[
  \sum_{\mathcal F_i}w_t C_t(n_0)^j\ol{C_t(n_0)}^{\,k}
          =M_i\,\mathbb E\big(\mathcal Z^j\ol{\mathcal Z}^{\,k}\big)+o(1).
\]
For $P_t$ as in Corollary~\ref{moment} assume that, with a
Dirichlet polynomial $D_i$ common to the class,
\begin{equation}\label{integralmean}
 \sum_{t\in\mathcal F_i}w_t
   \int_{\R}\frac{|P_t(-2\beta+iy)-D_i(-2\beta+iy)|^2}
                   {1+y^2}\,dy \ll 1 .
\end{equation}
Use the same sufficiently large $R$ as in
Proposition~\ref{phasetest}. Then its second condition follows.
In the moment assumption it suffices to take $j,k$ up to a
fixed bound depending on the uniform constants,
$N,n_0$ and the coefficients at $n_0$.
\end{prop}
\begin{proof}
Choose $L\ge1$ bounding both the model and actual modulus at
$n_0$ by the trace bounds. For $|z|\le2L$ take the polynomial
$Q_z(w)=(1-|w-z|^2/(16L^2))^J$ with $J$ a positive integer.
It takes values in $[0,1]$ on the disk $|w|\le L$.
By \eqref{traceball} its model mean is
$O_{N,c}(J^{-1/8})+\exp(-\sqrt J/(16L^2))$, splitting at
$|w-z|=J^{-1/4}$. Fix $J$ large enough that $H$ times this
bound is below $m_*/8$. The coefficients in $w,\bar w$ are
bounded uniformly in these $z$, so the moment assumption
through $J$ makes the weighted sum less than $m_*/4$ for
large scales. On a disk of radius $c_0>0$ small enough
around $z$ the polynomial is at least $1/2$. Take $c_0<1$,
so larger centers are irrelevant. Every such disk thus has
mass at most $m_*/2$.

In the class guaranteed by the counting argument discard
indices where the integral in \eqref{integralmean} exceeds
a sufficiently large constant. Less than $m_*/4$ mass is
discarded, so among the remaining good twists there are two
whose coefficients differ by at least $c_0$. For either one
apply Cauchy's formula to
\[
                 f(u)=\frac{P_t(u)-D_i(u)}{1+2\beta+u}
\]
in the half-plane $\Re u>-2\beta$. For a fixed polynomial
the large semicircle contribution tends to zero by boundedness
of the numerator in this half-plane. On the boundary the
squared norm of the Cauchy kernel without the constant factor
is $\pi/(\Re u+2\beta)$ by elementary integration. Thus
Cauchy--Schwarz bounds $|f(u)|$ uniformly on $\Re u\ge-\beta$.
Subtracting the two polynomials cancels $D_i$ and gives
\eqref{long}.
\end{proof}

The model itself obeys \eqref{integralmean} with expectation
in place of the weighted sum, centered by its means. Indeed
independence and the trace bound give the low-range inequality
above for the whole polynomial, with a factor of two for
pairing conjugate places. The same Cauchy--Schwarz calculation
with \eqref{gain} bounds it uniformly on the indicated line.
If $4\beta N>1$, one may center at the low-power means
$0,\one_{m\ {\rm odd}}$ for all powers. The change is bounded
by a constant times
\[
  \left(\sum_{v,m}\frac{|\Delta_v(m)|^2}
                         {m q_v^{m(1-8\beta)}}\right)^{1/2}
  \left(\sum_{v,m\ge N}\frac{q_v^{-4m\beta}}{m}\right)^{1/2}
\]
with $m\ge N$ in the second sum and all $v$ allowed. The
second series converges by geometric summation and comparison
with $\sum_{d\ge2} d^{-4\beta N}$ with a bounded field-degree
factor. Neither independence of the model nor comparison at
one norm establishes the arithmetic estimate \eqref{integralmean}.
The family counts, masses, comparison and disk and phase
hypotheses must hold for the same choices.

\subsection{A sufficient trace identity for the two moment conditions}\label{corrtrace}
\sectionopening{In this subsection, we compute the moments of the centered model variables, which are Gaussian for monomials of small local degree (Lemma~\ref{gaussmom}), and prove that a trace identity \eqref{tracecorrect} with a correction measure on sequences, an additional arithmetic hypothesis, gives the moment comparison and the mean bound \eqref{integralmean} required in Proposition~\ref{weighted} (Proposition~\ref{corr}). We apply Proposition~\ref{corr} in \S\S\ref{nocutoff} and~\ref{recovery}.}

We derive both moment estimates from a trace identity
involving a normalized exponential. The model identities follow
from the two densities; the arithmetic trace identity
\eqref{tracecorrect} is an additional hypothesis.

Write $p=(v,m)$, $\bar p=(\bar v,m)$ and $n_p=q_v^m$. Define
\[
 \mu_p=\begin{cases}
  1 &\text{at an inert place for odd }m,\\
  0 &\text{otherwise},
 \end{cases}\qquad
 x_p=(Z_p-\mu_p)/\sqrt m,\qquad
 x_p(t)=(z_{t,p}-\mu_p)/\sqrt m .
\]
The model has $x_{\bar p}=\bar x_p$. Use $\mathbb E_0$ for its
expectation. The weight of $x_p$ in a monomial is $m$,
independent of its norm. At one split pair or one inert place
call the sum of these weights the local degree.

\begin{lem}\label{gaussmom}
For monomials with local degrees less than $N$, the moments
of the $x_p$ are those of independent standard complex Gaussians
and their conjugates at split pairs, and independent standard
real Gaussians at inert places. A standard complex Gaussian has
independent real and imaginary parts of variance $1/2$.
Independence here is across the different pairs or singletons
and the different positive powers.
\end{lem}
\begin{proof}
We give a direct verification, dropping the split phases since
the Gaussian distribution is invariant under multiplying each
complex coordinate by a unit scalar together with the inverse
on its conjugate. At one split pair the condition
$\prod x_i=1$ on the circle variables of the density can be
dropped at these degrees. In the determinant expansion the sum
of the exponents of any term after insertion has absolute value
less than $N$. If they are all equal they must all be zero,
as in the unrestricted circle integral.

In the split calculation put $L=N$, let $y_i$ be the $L$
free circle variables and $p_r=\sum_i y_i^r$ for $r\in\Z$.
In the inert calculation take $L=2n=N-1$ and let the $y_i$
be the $n$ free circle variables and their inverses, so
$p_{-r}=p_r$. Always $p_0=L$. Write $F$ for a product of
$p_r$ with nonzero signed $r$ in the split case and positive
$r$ in the inert case. In a sum indexed by its factors, $F_r$
means removing that occurrence. For $m>0$ we have, in the
split case,
\begin{equation}\label{loopU}
 0=\mathbb E_0\left(Lp_mF+
       \sum_{j=1}^{m-1}p_jp_{m-j}F+\sum_r r p_{m+r}F_r\right).
\end{equation}
In the inert case, writing $\delta_m=\one_{2\mid m}$, we have
\begin{equation}\label{loopS}
\begin{aligned}
 0={}&\mathbb E_0\left((L+1)p_mF+
       \sum_{j=1}^{m-1}p_jp_{m-j}F+
       2\sum_{0<2j<m}p_{m-2j}F\right)\\
   &+\mathbb E_0\left(\delta_m LF+
        \sum_r r(p_{m+r}-p_{m-r})F_r\right).
\end{aligned}
\end{equation}

Indeed on each free circle variable $x$ integrate the derivative
$x\,d/dx$ of the density times $F$ times $x^m$ in the split
case and $x^m-x^{-m}$ in the inert case, and sum the resulting
zero integrals. This derivative is $1/i$ times the angular
derivative. The multipliers give $mp_m$, and differentiating $F$
gives the final sums in the formulas. For the squared Vandermonde
density the logarithmic derivatives give
\[
 \sum_{a<b}\frac{(y_a^m-y_b^m)(y_a+y_b)}{y_a-y_b}
     =(L-m)p_m+\sum_{j=1}^{m-1}p_j p_{m-j}
\]
by expanding the quotient and adding the diagonal terms back.

In the inert case the density is proportional to the absolute
Vandermonde on the $L$ variables times $\prod_x|x-x^{-1}|$
over the free ones. Indeed $x^j-x^{-j}$ is $x-x^{-1}$ times
a monic polynomial of degree $j-1$ in $x+x^{-1}$, and the
four cross differences between two inverse pairs multiply up
to sign to the square of the difference of their sums.
The absolute Vandermonde contributes half the displayed pair
sum with each $y^m$ replaced by $y^m-y^{-m}$. Inverting every
variable shows this is the full displayed sum. The extra factors
give
\[
 \sum_x (x^m-x^{-m})\frac{x+x^{-1}}{x-x^{-1}}
        =p_m+2\sum_{0<2j<m}p_{m-2j}+\delta_m L .
\]
These differentiations away from the diagonals suffice since
multiplication by the density restores polynomial identities.
This proves both formulas.

At total degree $k=m+\sum_r|r|<N$, these relations uniquely
determine the moments given the lower degrees. For a product
choose any positive factor, using conjugation first if all are
negative in the split case. The coefficient of its expectation
in the first term is $N$. The sum of the absolute coefficients
of all other same-degree terms is at most
$m-1+\sum_r|r|=k-1$. Thus in the difference of two solutions
a term of maximum absolute value must vanish.

We verify the Gaussian solution. In the split case put
$p_r=\sqrt r\,g_r$ for $r>0$ with the stated independent complex
Gaussians, and $p_{-r}=\overline{p_r}$. In the inert case put
$p_r=\sqrt r\,g_r-\delta_r$ with the real Gaussians. Use the
formal exponential $F=\exp(\sum_r t_r p_r)$ to collect the
identities, using its coefficients for the products $F$ above.
Divide by its Gaussian expectation. Completing the square
gives the mean of an inserted $p_r$ as
\[
 B_0=L,\qquad B_r=|r|t_{-r}\quad\text{(split)},\qquad
 B_r=B_{-r}=r t_r-\delta_r\quad(r>0,\ \text{inert}),
\]
where the split rule is for $r\ne0$. For two insertions add
their covariance to the product of the means.

In \eqref{loopU} we obtain the expression
\[
    LB_m+\sum_{j=1}^{m-1} B_j B_{m-j}
                +\sum_{r\ne0} r t_r B_{m+r}.
\]
In the last sum pair $r>0$ with $-m-r$. The index $-m$
cancels the first term and $-m<r<0$ cancels the middle sum.
In \eqref{loopS} we get
\[
\begin{aligned}
 &(L+1)B_m+\sum_{j=1}^{m-1} B_j B_{m-j}
             +(m/2)\delta_m+2\sum_{0<2j<m} B_{m-2j}\\
 &\hspace{35mm}+\delta_m L+\sum_{r>0} r t_r(B_{m+r}-B_{m-r}).
\end{aligned}
\]
The covariance term is from $j=m/2$. For quadratic terms,
shift the negative terms with $r>m$ by $m$ to cancel the
positive ones, and use the negative terms with $r<m$ to
cancel those in the convolution. The linear terms of the
convolution cancel those of the short sum. In the last sum
the constant parts of $B_{m+r}$ and $B_{m-r}$ agree for
$r\ne m$, and the coefficient of $m t_m$ in the whole expression
is $L+1-1-L=0$. The constant is zero for odd $m$ and is
$-1+(m/2-1)+m/2-2(m/2-1)=0$ otherwise. This proves the
identities. Since the normalized traces are exactly the stated
Gaussian variables in this solution, uniqueness and independence
between different place groups prove the lemma.
\end{proof}

For a polynomial $F$ in finitely many traces define
\begin{equation}\label{corrmean}
 M_F(J)=\lim_{B\to\infty}\mathbb E_0\left[
       F(x)\exp\left(\sum_{n_p\le B} J_p x_p
                   -\tfrac12\sum_{n_p\le B}J_p J_{\bar p}
                 \right)\right].
\end{equation}
Conjugates may occur in $F$. Only on the model side use
$\bar x_p=x_{\bar p}$ to replace them.

\begin{prop}\label{corr}
Assume \eqref{gain}. Keep $X=T^N$ and the class notation of
Proposition~\ref{weighted}. For each class suppose there is a
complex measure $\nu_i$ on sequences $J$ with
\begin{equation}\label{Jsupport}
 |J_p|\ll n_p^{-\theta},\qquad
 \int\big(1+\mathcal B(J)\big)\,d|\nu_i|(J)=o(1),\qquad
 \mathcal B(J)=\sum_p |J_p|^2 n_p^{-4\beta},
\end{equation}
the pointwise bound on the support and both estimates uniform
in the classes. Assume $N\min(\theta,2\beta)>1$.
Suppose the trace identity
\begin{equation}\label{tracecorrect}
 \sum_{t\in\mathcal F_i}w_t F(x(t))
   =\mathbb E_0 F(x)+\int M_F(J)\,d\nu_i(J)
                         +o(1)\|F\|_{2,0}
\end{equation}
holds for the following polynomials, the norm being model
root mean square.
\begin{enumerate}
\item The constant $1$ and the fixed monomials in the variables
and conjugates at norm $n_0$ needed in
Proposition~\ref{weighted}.
\item For each $y\in\R$,
\[
 F=\left|\sum_p a_p x_p\right|^2,\qquad
 a_p=\one_{n_p\le X^R}\,
     \frac{\Delta_v(m)}{\sqrt m\, n_p^{1/2-2\beta+iy}}.
\]
\end{enumerate}
Take the errors uniform in the classes and in $y$. Then
$M_i=1+o(1)$ and both the moment comparison and
\eqref{integralmean} in Proposition~\ref{weighted} hold.
In fact the weighted second moment in part 2 differs from
the model value by $o(1)$ uniformly.
\end{prop}
\begin{proof}
First $M_1(J)$ exists and is bounded for
$|J_p|\ll n_p^{-\eta}$ with $N\eta>1$, uniformly for fixed
implied constant. At one place group of residue cardinality
$q$, replace each coefficient $J_p$ in the cutoff exponential
by $(J_p q^{m\eta})z^m$. The resulting local expectation is
analytic and bounded on $|z|\le r$ for any fixed
$2^{-\eta}<r<1$, independently of the cutoff and the place.
Indeed the exponent is bounded by geometric series using
$|x_p|\le N+1$. By Lemma~\ref{gaussmom} all Taylor terms of
positive degree less than $N$ vanish.

Indeed these terms are unchanged on passing to the Gaussians,
whose exponential expectation is one after the quadratic
subtraction. By the Taylor bound at $z=q^{-\eta}$ the local
factor is $1+O(q^{-N\eta})$. These errors are summable, each
local expectation converges by the geometric bound, and
independence now proves the assertion by taking products.
The same argument, treating finitely many place groups
separately, proves existence and a uniform bound for fixed
monomials there. All limits are measurable as limits of functions
of finitely many coordinates. This settles part 1, since the
model norms are bounded and \eqref{Jsupport} makes the
correction $o(1)$. In particular one can insert the factor
$M_i=1+o(1)$ on the model side of the moment comparison.

For part 2 put $b_p=\overline{a_{\bar p}}$ and $h=z a+w b$
for $|z|,|w|<2$. We have
\[
        \sum |a_p|^2 n_p^{4\beta}\ll1,\qquad
        |a_p|+|b_p|\ll n_p^{-2\beta}
\]
by \eqref{gain}. Put $\eta=\min(\theta,2\beta)$, so $N\eta>1$. For $C>0$
let $\mathcal J(C)$ be the set of sequences with
$|J'_p|\le Cn_p^{-\eta}$. Write $M_1^B(J')$ for the
expectation in \eqref{corrmean} with $F=1$ and cutoff $B$.
We claim
\begin{equation}\label{unifM}
 \sup_{J'\in\mathcal J(C)}|M_1^B(J')-M_1(J')|\to0,
 \qquad
 \sup_{B,\,J'\in\mathcal J(C)}|M_1^B(J')|<\infty .
\end{equation}
For a place group $g$ let $E_g^B(J')$ and $E_g(J')$ be the
expectations of its factor of the exponential, with and
without cutoff. The indices $p,\bar p$ lie in one group.
By independence $M_1^B=\prod_{q_g\le B}E_g^B$. The bound in
the first paragraph on $|z|\le r$ depends only on
$C,\eta,N,r$. The Taylor tail from degree $N$ at
$z=q_g^{-\eta}\le2^{-\eta}$ therefore gives
$|E_g^B-1|\le c_1q_g^{-N\eta}$, uniformly in $B$, $g$ and
$J'\in\mathcal J(C)$, and likewise for $E_g$. The exponent
of the group factor is bounded by a constant $c_3$. It
changes by at most $c_2B^{-\eta}$ when the cutoff is
removed, since $|x_p|\le N+1$, $q_g\ge2$ and a group has at
most two places. By $|e^\alpha-e^{\alpha'}|\le|\alpha-\alpha'|
e^{\max(\Re\alpha,\Re\alpha')}$ we get
$|E_g^B-E_g|\le c_2e^{c_3}B^{-\eta}$. At most $d_k$ groups
lie above a rational prime $\ell$, each with $q_g\ge\ell$.
Hence $\sum_gq_g^{-N\eta}<\infty$, and
$K_0=\prod_g(1+c_1q_g^{-N\eta})$ bounds every partial
product. This gives the second part of \eqref{unifM}. For
$Y\le B$ split the products at $q_g=Y$ as $M_1^B=A_BT_B$
and $\prod_gE_g=AT$. From
$|\prod(1+\delta_i)-1|\le\exp(\sum|\delta_i|)-1$,
\[
 |T_B-1|,\ |T-1|\le\tau(Y)
    =\exp\Big(c_1\sum_{q_g>Y}q_g^{-N\eta}\Big)-1 .
\]
Telescoping gives $|A_B-A|\le n(Y)K_0^2c_2e^{c_3}B^{-\eta}$,
with $n(Y)$ the number of groups with $q_g\le Y$. Hence
\[
 \Big|M_1^B-\prod_gE_g\Big|
   \le n(Y)K_0^3c_2e^{c_3}B^{-\eta}+2K_0\tau(Y)
\]
on $\mathcal J(C)$. Choosing $Y$ and then $B$ large proves
\eqref{unifM}, with $M_1=\prod_gE_g$.

By \eqref{Jsupport} and the bounds on $a_p,b_p$ there is
$C$, independent of $J$, the classes and $y$, such that
$J+h\in\mathcal J(C)$ for $|z|,|w|<2$. Let $B\ge X^R$.
Expanding the quadratic term and reindexing
$p\mapsto\bar p$ in $\sum_ph_pJ_{\bar p}$ gives
\[
 \mathbb E_0\Big[e^{\sum_ph_px_p}
   \exp\Big(\sum_{n_p\le B}J_px_p
     -\tfrac12\sum_{n_p\le B}J_pJ_{\bar p}\Big)\Big]
 =G_B(z,w),
\]
where $G_B=M_1^B(J+h)\exp(\sum_pJ_ph_{\bar p}
+\frac12\sum_ph_ph_{\bar p})$. The left side involves
finitely many bounded coordinates and is entire in
$(z,w)$. Differentiating under $\mathbb E_0$ and using
$\partial_z\partial_we^{\sum_ph_px_p}|_{0,0}
=(\sum_pa_px_p)(\sum_pb_px_p)=F(x)$ on the model gives
the cutoff expectation in \eqref{corrmean} as
$\partial_z\partial_wG_B(0,0)$. By \eqref{unifM},
$G_B\to G=M_1(J+h)\exp(\sum_pJ_ph_{\bar p}
+\frac12\sum_ph_ph_{\bar p})$ uniformly on the bidisk
$|z|,|w|\le3/2$.

Hence $G$ is continuous there, and
holomorphic in each variable by the one-variable
Weierstrass theorem. A continuous function holomorphic in each
variable separately is holomorphic (Osgood's lemma), so the
iterated Cauchy formula applies in either order. Applying the one-variable Cauchy
formula twice gives, for $G_B$ and for $G$,
\[
 \partial_z\partial_wG(0,0)=\frac{1}{(2\pi i)^2}
  \oint_{|\zeta|=1}\oint_{|\omega|=1}
   \frac{G(\zeta,\omega)}{\zeta^2\omega^2}\,d\omega\,d\zeta .
\]
Uniform convergence on the torus therefore gives
$\partial_z\partial_wG_B(0,0)\to\partial_z\partial_wG(0,0)$.
Thus the limit defining $M_F(J)$ exists and
\[
 M_F(J)=\left.\partial_z\partial_w\left[
  M_1(J+h)\exp\left(\sum_p J_p h_{\bar p}
           +\tfrac12\sum_p h_p h_{\bar p}\right)\right]\right|_{0,0}.
\]
Cauchy's estimates bound the derivatives of $M_1(J+h)$ by
constants. The linear coefficients of the exponent are
$O(\mathcal B(J)^{1/2})$ by weighted Cauchy--Schwarz, the
quadratic coefficients $O(1)$. Hence
$M_F(J)\ll 1+\mathcal B(J)$. At $J=0$ the same calculation
with $\partial_z^2\partial_w^2$ proves $\|F\|_{2,0}\ll1$.

The correction tends to zero by \eqref{Jsupport}. The
center in \eqref{integralmean} is
\[
           D_i(u)=\sum_{n_p\le X^R}
             \frac{\Delta_v(m)\mu_p}{m n_p^{1/2+u}}.
\]
Thus the integrand numerator is exactly the second polynomial
on evaluating at $x(t)$. Its weighted sum is uniformly bounded,
since $\mathbb E_0F\le\|F\|_{2,0}\ll1$,
so integration against $dy/(1+y^2)$ proves the assertion.
\end{proof}

\topic{A useful order of choices}
Suppose, for example, that a trace identity is given for all
monomials of length at most $X^A$, length being the product
of the norms $n_p$ with repetitions, and their linear span,
with error $O(X^{-A}\|F\|_{2,0})$ for the whole polynomial.
The following specifications of its correction suffice.

Choose $R$ for the disk growth exponent and $\beta$ first,
and then $A\ge2R$. All polynomials above are in range for
large $T$, including the fixed monomials irrespective of
their fixed degrees. Suppose the main term is a sum over
lists $(\pi_a,s_a)_{a=1}^h$ of total positive ranks at most
$2A+1$, with the empty list giving $\mathbb E_0 F$. Suppose
$s_a=\sigma+i t_a$, $|t_a|\le T^{C_1}$, and each representation
$\pi_a$ ranges over $O(T^{C_2})$ choices. For the nonempty
lists suppose the terms are integrals against $dt_1\cdots dt_h$
of $M_F(J)$ times a density bounded by
\[
 T^{C_3}\prod_a X^{-\sigma\,\rk\pi_a}
\]
up to constants. Allow other probability integrations with
the same bounds. Write
\[
 J_p=\sum_a\left(
       d_{\pi_a^*,p} n_p^{s_a}
              -d_{\pi_a,p} n_p^{-s_a}\right),
\]
where both arrays for each representation satisfy
\[
 |d_{\pi,p}|\ll n_p^{-\alpha},\qquad
            \sum_p |d_{\pi,p}|^2 n_p^{-2\beta}\ll T^D .
\]

Choose $0<\sigma<\min(\beta,\alpha)$ fixed. Pushing the sum
of the nonempty measures to the sequences $J$ gives
$|J_p|\ll n_p^{-\theta}$ and
$\int(1+\mathcal B)\,d|\nu_i|\ll T^{D-\kappa}$, with
\[
 \theta=\alpha-\sigma,\qquad
 \kappa=N\sigma-(2A+1)(C_1+C_2)-C_3
\]
by summing absolute values. Thus one can take large odd $N$
provided the displayed exponents were available independently
of $N$, with the original disk exponent still valid at that
rank. Conjugate variables in the length condition are counted
with their original norms. These bounds require a trace identity
with a remainder controlled on the \emph{sum} of the quadratic
terms. A separate error for each pair of prime powers need not
give that bound. Proving the arithmetic identity and the counting
and mass assumptions for the same family remains a problem.

\subsection{Estimating the correction without a spectral cutoff}\label{nocutoff}
\sectionopening{In this subsection, we bound the normalized Frobenius traces $d_{\pi,p}$ of unitary cusps of bounded rank over the CM field $k$ in terms of the analytic conductor (Lemma~\ref{logcond}), and prove that the conclusions of Proposition~\ref{corr} follow from an expansion \eqref{tracesplit} of the weighted sums by rank, with the truncation bound \eqref{geotrunc} for large ranks and measures on lists of cusps and heights satisfying \eqref{condmoment} for small ranks (Proposition~\ref{lowrankmass}). The small-rank hypothesis is derived from a geometric expansion in \S\ref{recovery}.}

We next verify the estimates for \eqref{tracecorrect} under
more specific arithmetic hypotheses. The correction can be
integrated directly over all heights and conductors.

Use the unitary cuspidal representations $\pi$ over the CM field $k$,
normalized to have central character trivial on the positive
real factor of the idele classes, and retain continuous norm
twists as separate variables. Let $C(\pi)$ denote the analytic
conductor at height zero as in \cite[(3.4)]{HT}, and
$\pi^*$ the conjugate of the contragredient under the field
involution. Use the local roots of the standard Euler factor,
including zero padding at ramified primes, to set
\[
 d_{\pi,p}=\frac{\sum_j\alpha_{\pi,j}(v)^m}{\sqrt{m n_p}},
 \qquad p=(v,m),\quad n_p=q_v^m .
\]
In particular $d_{\pi^*,p}=\overline{d_{\pi,\bar p}}$.
This normalization gives $\sum_{p} d_{\pi,p} x_p n_p^{-s}$
as the logarithmic prime series of a standard pair at
$1/2+s$ with the low-power means removed, at unramified places.

\begin{lem}\label{logcond}
For fixed $h\ge1$, $\gamma>0$ and $\rk\pi\le h$,
\[
 |d_{\pi,p}|\le \rk(\pi)\, m^{-1/2}n_p^{-\alpha},\qquad
 \sum_p |d_{\pi,p}|^2 n_p^{-\gamma}\ll_{k,h,\gamma}\log(2C(\pi)),
 \qquad \alpha=(h^2+1)^{-1}.
\]
\end{lem}
\begin{proof}
The first bound is \cite[(3.2)--(3.3)]{HT}. Outside the finite
ramification set the second sum is the real logarithm of the
incomplete Rankin--Selberg product for $\pi,\pi^\vee$ at
$1+\gamma$, by unramified compatibility and absolute convergence.
Its full product has polynomial growth in $C(\pi)$ by
\cite[(3.13)]{HT}, since $C(\pi^\vee)=C(\pi)$ and the factor
removing the pole is bounded below at this fixed argument.
Each omitted Euler factor contributes $O_{h,\gamma}(1)$ in the
logarithm of the modulus, by \cite[(3.7)]{HT} and the geometric
series. The number of omitted ramified primes is at most
$\log C(\pi)/\log 2$ by the conductor formula. The direct
contribution at each of them is bounded by the first estimate.
One can omit the additional fixed set $\Sigma$ throughout by
positivity. Conjugating the field and taking contragredients
preserves conductor, so the estimates also hold for $\pi^*$.
\end{proof}

\begin{prop}\label{lowrankmass}
Assume \eqref{gain}, choose an integer $A\ge\max(1,2R)$, set
$h=2A+1$, $\alpha=(h^2+1)^{-1}$, and fix
$0<\sigma<\min(2\beta,\alpha)$. Suppose for odd $N>2h+1$
with $N\min(2\beta,\alpha-\sigma)>1$ and $X=T^N$ the following
identities hold for the polynomials of Proposition~\ref{corr} of
length at most $\ell=X^A$.
\begin{equation}\label{tracesplit}
 \sum_{t\in\mathcal F_i}w_t F(x(t))
 =\mathbb E_0 F+\sum_{r=1}^{(N-1)/2} E_{i,r}(F).
\end{equation}
For $r>h$ assume, for some $\mu_g\ge0$ and a sufficiently large
$M$ depending on $\mu_g,A,N$,
\begin{equation}\label{geotrunc}
 |E_{i,r}(F)|\ll
  (X\ell)^{\mu_g} \big(\ell\, T^{-r(N-r)}\big)^M\|F\|_{2,0}.
\end{equation}
For $1\le r\le h$ suppose $E_{i,r}(F)$ is the integral
of $M_F(J)$ with respect to a complex measure $\lambda_{i,r}$
on lists of representations and heights $(\pi_a,t_a)$ of total rank
$r$. The same measure is to work for all polynomials $F$ in the stated class. Assume
\begin{align}
 J_p&=\sum_a\left(d_{\pi_a^*,p} n_p^{\sigma+i t_a}
                         -d_{\pi_a,p} n_p^{-\sigma-i t_a}\right),
                   \label{listJ}\\
 \int Q\,d|\lambda_{i,r}|&\ll T^{C'}X^{-r\sigma},\qquad
 Q=\prod_a C(\pi_a)(1+|t_a|),\qquad C'<N\sigma .
                   \label{condmoment}
\end{align}
All bounds are uniform in the level, class and polynomial $F$.
Then the conclusions of Proposition~\ref{corr} hold.
\end{prop}
\begin{proof}
For $2A+2\le r\le (N-1)/2$ one has
$r(N-r)\ge (2A+2)(N-2A-2)>NA$.
Hence \eqref{geotrunc} sums to $o(1)\|F\|_{2,0}$ once
$M((2A+2)(N-2A-2)-NA)>N\mu_g(1+A)$.
Push the remaining measures to sequences $J$ by \eqref{listJ}
and add them to obtain $\nu_i$. Lemma~\ref{logcond} gives
$|J_p|\le2h n_p^{-\alpha+\sigma}$ using the total rank bound
in its first estimate. By Cauchy--Schwarz and the second
estimate with $\gamma=4\beta-2\sigma>0$,
\[
  1+\mathcal B(J)\ll 1+\sum_a\log(2C(\pi_a))\ll Q .
\]
Total variation of a pushforward is bounded by the pushforward
of total variation, so \eqref{condmoment} gives
\eqref{Jsupport} with integral $O(T^{C'-N\sigma})$.
This also verifies absolute integrability by the proof of
Proposition~\ref{corr}, and \eqref{tracesplit} gives the required
identity \eqref{tracecorrect}.
\end{proof}

If the estimate \eqref{geotrunc} applies also for the lower
ranks, then for a fixed monomial, or even for length
$\ell\le T^{N-1-\epsilon}$ with fixed $\epsilon>0$, it suffices
by itself, taking $M>(2N-1)\mu_g/\epsilon$. This uses
$r(N-r)\ge N-1$. Thus the low-rank measures are needed here
only for the long second moment. One may take
$\sigma=\alpha/20$ by increasing $A$ first. A bound $C'$
independent of $N$ then suffices if one is free to take $N$
large \emph{after} fixing $R,\beta,A$. No count of representations
at a cutoff depending on $T$ is needed.

\subsection{Continuation of the model integrals}\label{altcont}
\sectionopening{In this subsection, we prove from the two torus densities alone that the model mean $M_F$ of \eqref{corrmean} continues holomorphically in the local parameters, with the bounds \eqref{meancontinuationbound}, for every polynomial in the span of trace monomials of bounded length (Theorem~\ref{meancontinuation}); the proof rests on the degree bounds of Lemma~\ref{imbalance}. This continuation is used in \S\S\ref{recovery}, \ref{measurecompare} and~\ref{singlevector}.}

The identity for the small ranks involves \eqref{corrmean}
on a line close to zero; we also need its continuation
to the right. We prove it from the two torus densities alone,
without a trace formula, for the full linear span
of trace monomials of bounded length.

At a split pair write $x=(x_1,\ldots,x_N)$ with
$\prod_j x_j=1$ as in the density and let $x^{-1}$ denote
componentwise inversion. At a single inert place write
$x=(x_1,\ldots,x_n)$, $N=2n+1$. For later use put
\[
 \begin{split}
 D_s(x)&=\det(x_j^{N-i})_{1\le i,j\le N},\\
 D_u(x)&=\det(x_j^{n-i+1}-x_j^{-n+i-1})_{1\le i,j\le n}.
 \end{split}
\]
Thus the two densities are $|D_s|^2/N!$ and $|D_u|^2/(2^nn!)$. A list $a$ of length $r$
has power sums $p_m(a)=\sum_i a_i^m$ and
$\Delta(a)=\prod_{i<j}(a_i-a_j)$. Use primes to denote
independent lists, not derivatives, and put
\[
 \begin{split}
 P_s(a,a')&=\prod_{i,j}(1-a_i a'_j),\\
 P_u(a)&=\prod_{i<j}(1-a_i a_j),\qquad
 P_u^+(a)=\prod_{i\le j}(1-a_i a_j).
 \end{split}
\]

\begin{lem}\label{rowdet}
For $n\ge r$ the two functions
\[
 \frac{D_s(x)P_s(a,a')}{\prod_{i,j}(1-a_i x_j)(1-a'_i/x_j)},
 \qquad
 \frac{D_u(x)P_u(a)}{\prod_{i,j}(1-a_i x_j)(1-a_i/x_j)}
\]
are given by the following determinants divided respectively
by $\Delta(a)\Delta(a')$ and $\Delta(a)$. Each row is specified
as a function of the column variable $x$.
\begin{enumerate}
\item In the first determinant take the $r$ rows
$x^{N-r}/(1-a_i x)$ in increasing order of $i$, then
$x^{N-r-1},\ldots,x^r$, then $x^{r-1}/(1-a'_i/x)$
in decreasing order of $i$.
\item In the second take $t=n-r+1$ and start with the $r$ rows
\[
          f_{a_i}(x)=\frac{x^t}{1-a_i x}
                        -\frac{x^{-t}}{1-a_i/x}
\]
in increasing order. Append $x^j-x^{-j}$ for
$j=t-1,\ldots,1$.
\end{enumerate}
The quotients extend across coincidences in the lists.
\end{lem}
\begin{proof}
Multiply the first determinant by the two denominator products.
This gives a polynomial in the lists, alternating separately.
When $a'_j=a_i^{-1}$ the corresponding two rows are dependent
modulo the middle rows, since
\[
 \frac{x^{N-r}}{1-a_i x}
  +a_i^{-(N-2r+1)}
      \frac{x^{r-1}}{1-a_i^{-1}/x}
 =\frac{x^{N-r}-a_i^{-(N-2r)}x^r}{1-a_i x}
\]
is a linear combination of those powers. Hence the polynomial
is divisible by $\Delta(a)\Delta(a')P_s(a,a')$. Its degree
in each variable is at most $2r-1$. Indeed as $a_i$ tends
to infinity the first $N-2r$ terms of the expansion of its
row are multiples of the middle rows, so the determinant
is $O(|a_i|^{-(N-2r+1)})$, before multiplying by $N$
linear factors. The bottom rows work in the same way.
Thus the quotient by the indicated divisor is constant in
the lists. At zero the least-degree nonzero determinant
terms select the distinct geometric powers $0,\ldots,r-1$
in each group. Sorting the rows gives
$\Delta(a)\Delta(a')D_s(x)$, with the stated reverse order
for the bottom group. This proves the first formula.

For the second use the same polynomial argument.
The row $f_{a^{-1}}-a^{2t}f_a$ lies in the span of the
fixed rows by expanding
\[
          a x^{1-t}\frac{1-(a x)^{2t-1}}{1-a x}
\]
and subtracting its value at $x^{-1}$. Hence $P_u(a)$
divides the polynomial. At infinity the terms of order
$a^{-j}$ for $1\le j\le2t-1$ are in the fixed span, since
$|t-j|\le t-1$. The degree bound is therefore
$2n-2t=2r-2$ in each variable after clearing denominators.
This is exactly the degree of $\Delta(a)P_u(a)$.
The least-degree terms at zero give $\Delta(a)D_u(x)$
as before.
\end{proof}

Choose $r$ variables in each of $a,b$ and, at a split pair,
$a',b'$, padding with zeros if needed. For the local part of
\eqref{corrmean} insert
\[
   J_{v,m}=\frac{p_m(a)-p_m(b)}{\sqrt m},\qquad
   J_{\bar v,m}=\frac{p_m(a')-p_m(b')}{\sqrt m}
         \quad\text{at a split pair},
\]
using only the first formula in the inert case. Absorb the
split phases $\zeta,\bar\zeta$ into the respective lists by
multiplication. This leaves the quadratic subtraction unchanged.
For a symmetric Laurent polynomial $F$ on the local torus,
also invariant under independent inversions in the inert case,
write $\mathcal L_F$ for the resulting normalized mean.

For list entries of modulus less than one, expand
$-\log(1-z)=\sum_{m\ge1}z^m/m$. At a split pair this gives
\begin{equation}\label{splitavg}
 \mathcal L_F=
 \frac{P_s(b,b')}{P_s(a,b')P_s(b,a')}\,
 P_s(a,a')\,
 \mathbb E_0 F(x)\prod_{i,j}
 \frac{(1-b_i x_j)(1-b'_i/x_j)}
      {(1-a_i x_j)(1-a'_i/x_j)} .
\end{equation}
At an inert place the answer is
\begin{equation}\label{inertavg}
 \mathcal L_F=
 \frac{P_u^+(b)}{P_s(a,b)}\,P_u(a)\,
 \mathbb E_0 F(x)\prod_{i,j}
 \frac{(1-b_i x_j)(1-b_i/x_j)}
      {(1-a_i x_j)(1-a_i/x_j)} .
\end{equation}
Here $F$ is inside both expectations. Indeed the constant term
in $Z_{v,m}-\mu_{v,m}$ is $\one_{2\mid m}$ in the inert case.
The scalar exponent from this term and the subtraction is
\[
 \sum_{m\ge1}\frac{p_{2m}(a)-p_{2m}(b)
                           -(p_m(a)-p_m(b))^2}{2m},
\]
giving exactly the three scalar factors in \eqref{inertavg}.

\begin{lem}\label{imbalance}
Assume $N\ge2r+1$.
Let $R$ be $P_s(a,b')P_s(b,a')$ in \eqref{splitavg} and
$P_s(a,b)$ in \eqref{inertavg}. If $F$ is a linear combination
of Laurent monomials $x^w$ with $\sum_j|w_j|\le D$, then
$R\mathcal L_F$ is a polynomial. In each of its monomials,
write $d_a,d_b$ for total degrees in the corresponding
lists, including their primed lists. Then
\[
                 d_a-d_b\le D,\qquad d_a\le D+2rN .
\]
For $F=1$ one has $d_a\le2r^2$. In particular, if $N>4r^2$,
every monomial of $R(\mathcal L_1-1)$ satisfies
\[
                   d_b-d_a\ge N-4r^2,\qquad d_b+d_a\ge N .
\]
\end{lem}
\begin{proof}
It suffices to consider one $x^w$. Insert Lemma~\ref{rowdet}
into the expectation after writing the density with determinants
$D(x)$ and $D(x^{-1})$. Use the row expansion on $D(x)$, keeping
the other determinant unexpanded for the moment. Take a term
from the numerator products in $b,b'$ of degree $u$, with
torus exponent $y$. Then $|y_j|\le r$ and
$\sum_j|y_j|\le u$. The further factors $P_s(b,b')$ or
$P_u^+(b)$ can only increase the degree in these lists.

In the split determinant expand the first and last $r$ rows in
geometric series. Within each group only distinct powers occur.
After sorting, the exponents of its $N$ rows are
\[
 N-i+\lambda_i\ (1\le i\le r),\quad
 N-i\ (r<i\le N-r),\quad
 N-i-\nu_{N-i+1}\ (N-r<i\le N),
\]
for nonincreasing $r$-tuples $\lambda,\nu$ of nonnegative
integers. The powers chosen in the first group are the
$\lambda_i+r-i$ in some order, and similarly in the last.
After the Vandermonde divisions the degrees in $a,a'$ are
$|\lambda|,|\nu|$, where bars on tuples denote sums. Indeed
the alternating sums of powers are polynomial multiples of
the respective Vandermondes of degrees $r(r-1)/2$.

For a nonzero integral, the row exponents in some order,
plus $w+y$, must be a permutation of $N-i$ shifted by one
integer $c$ common to all coordinates, since $\prod x_j=1$.
The sum of absolute differences between two ordered lists is
minimal when both are paired in sorted order. This follows by
removing inversions using
$|a-d|+|b-c'|\ge |a-c'|+|b-d|$ for $a\le b$, $c'\le d$.
It follows that
\[
 D+u\ge \sum_{i=1}^r|\lambda_i-c|+
          (N-2r)|c|+\sum_{i=1}^r|-\nu_i-c|
          \ge|\lambda|+|\nu| .
\]
The last inequality follows directly for either sign of $c$,
as the $r$ terms of one sign offset the possible loss on the
other. If $w=0$, comparing just the largest and smallest row
exponents with the permitted range of the shifted permutation
gives $\lambda_1\le r+c$ and $\nu_1\le r-c$, as required.

In the inert determinant the geometric powers yield sorted
positive exponents $n-i+1+\lambda_i$ in the first $r$ rows,
and $n-i+1$ thereafter, with both signs allowed in each row.
Here $d_a=|\lambda|$. The other determinant supplies
a signed permutation of $n-i+1$, with no common translation.
Taking absolute values cannot increase the coordinate differences,
so the sorting argument gives $D+u\ge|\lambda|$.
When $w=0$ the largest exponent gives $\lambda_1\le r$.
In both cases $u\le 2rN$, so only finitely many sorted powers
can contribute. This proves polynomiality and the bounds, first
on open disks of convergence, hence as a continuation.

Finally all terms of degree $<N$ in the Taylor expansion of
$\mathcal L_1-1$ vanish. Indeed the degree of each power sum
is precisely its moment weight in Lemma~\ref{gaussmom}.
Thus these terms are given by the Gaussian expectation with
the quadratic subtraction, which is identically one before
subtracting the constant. Multiplication by $R$ preserves the
vanishing. The monomials of $R$ also satisfy $d_a\le2r^2$,
since each factor of $R$ has degree at most $r^2$ in the
lists $a,a'$. Since $d_a\le2r^2$, equality $d_b=d_a$ is now
excluded for $N>4r^2$, and subtraction of $2d_a$ gives
the indicated difference bound.
\end{proof}

\begin{thm}\label{meancontinuation}
Fix $N=2n+1>4r^2$, and $\eta>0$ with $N\eta>1$.
Let $F$ belong to the span of trace monomials of length
at most $\ell$ as in \S\ref{corrtrace}. Suppose that all local
lists, of length at most $r$, vary holomorphically and satisfy
for some common $\sigma\ge0$
\begin{equation}\label{meanregion}
 |a_i|,|a'_i|\le q^{\sigma-\eta},\qquad
 |b_i|,|b'_i|\le q^{-\sigma-\eta}
\end{equation}
at each group of residue cardinality $q$. The local formulae
and products over independent groups give a holomorphic
continuation of $M_F$ from the region of convergence near
$\sigma=0$, with
\begin{equation}\label{meancontinuationbound}
 |M_F|\ll_{\epsilon,k,N,r,\eta}
                 \ell^{\sigma+1/2+\epsilon}\|F\|_{2,0},
 \qquad |M_1-1|\ll_{k,N,r,\eta} 2^{-\sigma}
\end{equation}
for any $\epsilon>0$. Here the parameters may range in an open
domain each point of which satisfies \eqref{meanregion} with
strict inequalities for some common $\sigma\ge0$. In the absence of a convergence point, the same
rational formulas of Lemma~\ref{imbalance} define the function
there.
\end{thm}
\begin{proof}
In \eqref{meanregion}, all factors of $R$ are bounded away
from zero by $1-2^{-2\eta}$. For $\|F\|_{2,0}\le1$ locally,
on a fixed polydisk of radii $2^{-\eta}<\rho<1$,
$R\mathcal L_F$ is bounded in terms of $N,r,\rho$ alone,
by \eqref{splitavg} and \eqref{inertavg} and Cauchy--Schwarz.
Each coefficient of total degree $l$ is therefore
$O(\rho^{-l})$. Using the degree inequalities and summing
the geometric series in the list entries after removing
$q^{\sigma D}$ gives
\[
       |\mathcal L_F|\ll q^{\sigma D},\qquad
       |\mathcal L_1-1|\ll q^{-\sigma-N\eta}.
\]
The implied constants depend only on $N,r,\eta$, and not
on $\sigma$. For the second estimate apply the same coefficient bound to
$R(\mathcal L_1-1)$ and extract the extra $q^{-\sigma}$
and $N$ powers of $q^{-\eta}$. In particular the product of
the constant means converges locally uniformly and differs
from one by $O(2^{-\sigma})$, by
$\prod(1+|u_j|)\le\exp(\sum |u_j|)$ and summability of
$q^{-N\eta}$. Products with any subset of the factors omitted
are bounded as well.

To pass to arbitrary linear combinations, work on the finitely
many place groups of norms at most $\ell$. Multiplication by
$D(x^{-1})$ at one group changes the model squared norm to
the ordinary torus squared norm divided by $N!$ or $2^n n!$.
The product is alternating under permutations and, in the
inert case, also under individual inversions. Collect its
Fourier terms into signed orbit sums, with the sign of these
operations. At a split pair the exponent lattice is
$\Z^N/\Z(1,\ldots,1)$, and at an inert place it is $\Z^n$.
Only free orbits contribute. Indeed in the split case a
permutation inducing a common shift must have shift zero by
summing the coordinates. A repetition of exponents gives a
transposition reversing sign. In the inert case zero or a
repeated absolute value gives a sign-reversing stabilizer.
Each signed orbit sum, divided back by $D(x^{-1})$ off its
null set of zeros, is thus of model norm one. Distinct orbits
give orthogonal functions.

Assign to an orbit the least $\sum_j |w_j|$ such that an
exponent in it comes from an exponent of $D(x^{-1})$ by
addition of $w$. Denote this weight by $D_0$. There is one
orbit of weight zero, giving the constant function up to sign.
The number of orbits of weight $u$ is $O_N((1+u)^N)$ by
counting the possible additions. The estimate
$|\mathcal L_F|\ll q^{\sigma D_0}$ applies to each resulting
basis function. Indeed in the proof of Lemma~\ref{imbalance}
only the exponents of $F D(x^{-1})$ were used, and each of
them has the asserted description by acting on a minimizing
representative. The coefficient bound uses only the norm.

For any monomial of length at most $\ell$, the tensor products
of basis functions occurring in its expansion have
$\prod_v q_v^{D_0(v)}\le\ell$, indexing $v$ once per group.
A trace of a power $m$ adds at most $m$ to the local weight,
including after centering and conjugation. Thus the same
support condition holds for their span. For a tensor with
$s$ nonconstant entries the product bound just proved is
$O(C_0^s\ell^\sigma)$ for some fixed $C_0\ge1$. The sum of
$C_0^{2s}$ over the permitted tensors is at most
\[
  \ell^{1+2\epsilon}
   \prod_v\left(1+C_0^2\sum_{u\ge1}
        \frac{O_N((1+u)^N)}{q_v^{(1+2\epsilon)u}}\right)
   \ll_{\epsilon,k,N,C_0}\ell^{1+2\epsilon}.
\]
Cauchy--Schwarz in the orthonormal expansion proves
\eqref{meancontinuationbound}. Agreement near $\sigma=0$
follows by independence from the cutoff definition
\eqref{corrmean}, using the convergent local expansion and
the uniform tail bound in the proof of Proposition~\ref{corr}.
\end{proof}

For example, take the lists of \eqref{listJ} with total rank
at most $h$, replacing $\sigma+i t_a$ throughout by complex
variables $s_a$. Each positive list entry has the form
$\alpha_{\pi_a^*,j}(v)q_v^{-1/2+s_a}$ and each negative one
$\alpha_{\pi_a,j}(v)q_v^{-1/2-s_a}$, with the split phases
as above. If $|\Re s_a-\sigma|<\alpha/8$, one can use
$\eta=7\alpha/8$. Indeed the first bound of Lemma~\ref{logcond}
gives $|\alpha_{\pi,j}(v)|\le q_v^{1/2-\alpha}$, since
$\max_j|\alpha_{\pi,j}(v)|=\limsup_m|\sum_j\alpha_{\pi,j}(v)^m|^{1/m}$.
See also \cite[(3.3)]{HT}. Thus for sufficiently
large $N$ depending only on $h$ the model integral continues
along every common line from zero to arbitrarily large
positive real parts. In fact the same conclusion holds when the positive list
has total rank at most $2h$ with shifts $z_b$ in
$d_{\rho_b,p} n_p^{-z_b}$ satisfying only
$\Re z_b>-\sigma-\alpha/8$. Take $r=2h$ and $\eta=\alpha/8$,
since $(4h^2+1)^{-1}\ge\alpha/4$. Here the roots satisfy
$|\alpha_{\rho_b,j}(v)|\le q_v^{1/2-(4h^2+1)^{-1}}$, by the same
deduction from Lemma~\ref{logcond} with $2h$ in place of $h$, the
positive representations having rank at most $2h$. The union over $\sigma\ge0$
of these domains is convex by projection, so continuation
from an open neighborhood of the origin is unique.

For fixed $r,\eta$ the mean for $F=1$ is uniformly within $1/2$
of one far enough to the right, with the starting line independent
of sufficiently large $N$. Indeed the bound on the polydisk for
$R(\mathcal L_1-1)$ contributes at most $C^N$ since there are $O_r(N)$
factors in the two formulas and the measures are probabilities.
Retaining the full difference in Lemma~\ref{imbalance} gives
\[
       |\mathcal L_1-1|\le C_1^N q^{-N\eta-\sigma(N-4r^2)}.
\]
For $N\ge8r^2$ and $N\eta\ge2$ the sum is at most
$C_k(C_1 2^{-\sigma/2})^N$. Choose $\sigma$ to make this at
most $\log(3/2)$. Furthermore when the negative lists vanish
the local and global means for $F=1$ are exactly one, since
every surviving correction requires a positive degree in $b$
or $b'$.

\subsection{Polynomial bounds and the number of cuspidal representations}\label{polybd}
\sectionopening{In this subsection, we prove that the pair functions $D^\circ_{\pi,\rho}$ of normalized unitary cusps of bounded rank are entire with polynomial bounds on vertical strips and satisfy the polynomial lower bound \eqref{edgelower} on the imaginary axis, a form of Brumley's bound, and that the number of such cusps of conductor at most $Y$ is $O(Y^{B_0})$ (Proposition~\ref{polyedges}). These estimates are used in \S\ref{recovery} and throughout \S\S\ref{cutmom}--\ref{biasexpansion}.}

We give proofs of the two uniform estimates needed for the
low-rank integrals. The first is a version of Brumley's
polynomial lower bound at the edge of the strip
\cite[Theorem~5 and the discussion below it, p.~2]{BrEdge}. We delete
one good prime before a Mellin integral. This keeps the lower bound
from the first Dirichlet coefficient and removes the residue at zero.
The same argument bounds the number of representations by a finite
dimensional rank estimate.

Continue to use normalized unitary cusps over $k$, of ranks
at most a fixed $h$. With the finite places in $\Sigma$ omitted
let
\begin{align}
 D_{\pi,\rho}(z)&=\exp\sum_{p}
       d_{\pi,p}\overline{d_{\rho,p}} n_p^{-z}
                     \qquad(\Re z>0),\label{pairD}\\
 D^\circ_{\pi,\rho}(z)&=z^{\one_{\pi=\rho}}D_{\pi,\rho}(z),
   \qquad R_\pi=D^\circ_{\pi,\pi}(0).\notag
\end{align}
Convergence follows from Lemma~\ref{logcond}. Put
$Q_{\pi,\rho}(t)=2C(\pi)C(\rho)(1+|t|)$.

\begin{prop}\label{polyedges}
The functions $D^\circ_{\pi,\rho}$ are entire and on any
fixed vertical strip are bounded by $O(Q_{\pi,\rho}(\Im z)^B)$
for a constant $B$. In particular $R_\pi>0$. There is a
constant $B_0$ depending only on $h,k,\Sigma$ such that
\begin{equation}\label{edgelower}
   |D^\circ_{\pi,\rho}(it)|\gg Q_{\pi,\rho}(t)^{-B_0}
               \qquad (t\in\R).
\end{equation}
Moreover the number of normalized representations of rank at most $h$
and conductor at most $Y\ge2$ is $O(Y^{B_0})$, increasing
$B_0$ if needed.
\end{prop}

\begin{proof}
\emph{Upper bounds.}
Write $s=1+z$. At an unramified place the factor in
\eqref{pairD} equals that of $L(s,\pi\times\rho^\vee)$.
At every place retained, including a ramified one, its reciprocal
polynomial divides the full reciprocal pair polynomial. Indeed
the tensor of the inertia invariants in the two monodromy
kernels embeds as a Frobenius submodule of the inertia invariants
in the kernel of the tensor monodromy. This uses local pair
compatibility as in Section~\ref{parameters}. Thus our function
is the finite Rankin--Selberg function times polynomials at the
omitted or ramified primes. Throughout the proof, finite means
with the factors at infinity removed.

Use \cite[\S3.2, (3.5)--(3.11)]{HT} for the pole, order,
functional equation and conductor of the pair. Normalization
rules out a nonzero imaginary shift giving a dual pair. The
possible pole at zero of the diagonal completed product is
cancelled in the finite one, since the archimedean endomorphism
parameter contains a trivial line. The polynomial corrections
are bounded on fixed vertical strips by a fixed power of
$2C(\pi)C(\rho)$, since all roots are bounded by $q_v$ and
the product of the norms of the ramified primes divides the
product of the norms of the conductors. This remains true after
omitting any extra primes whose product of norms is bounded
by a fixed power of $2C(\pi)C(\rho)$.

The strip bound below avoids a quantitative zero estimate. At $\Re s\ge 5/2$ the Euler
product is uniformly bounded by the root bound. Take a left
boundary $\Re s=1/2-j$, $j\ge2$ integral. Then
$1-\bar s=s+2j$. In the functional equation the absolute
value of each ratio of archimedean factors is that of
$\Gamma_v(s+2j+\mu)/\Gamma_v(s+\mu)$, using conjugation of
the parameters under duality. The gamma recurrence
\cite[(5.5.1)]{DLMF} makes this polynomially bounded including
possible denominator poles. The conductor inequality
\cite[(3.10)]{HT} controls the shifts and the finite conductor.
Thus, after removing the possible pole at one, the boundary
bounds are polynomial in $Q_{\pi,\rho}(\Im s)$. They extend to
the strip. To see this, divide by a suitable power of
$2C(\pi)C(\rho)(j+2+s)$, multiply by $\exp(\epsilon s^2)$,
and use the maximum principle on growing rectangles, then
$\epsilon\downarrow0$. The horizontal sides tend to zero
for each fixed pair. Indeed the completion after pole removal
has order one and $1/\Gamma(w)$ grows at most as
$\exp(O((1+|w|)\log(2+|w|)))$ by
\cite[(5.8.2)]{DLMF}, splitting its product at $2|w|$ and
bounding the logarithmic tail by $O(\sum_{l>2|w|}|w|^2/l^2)$.
This proves the upper assertion. The diagonal residue is
nonzero by the pole and the strict root bounds at $s=1$,
and positive by \eqref{pairD} on the positive real axis.

\emph{A positive comparison.}
Omit all primes ramified in either representation, those in $\Sigma$
and one further prime $\mathfrak l$. We can take $\mathfrak l$
of polynomial norm. Choose a rational prime dividing one plus
the product of the norms of the primes to be avoided, and any
place above it. Write $L_{\pi,\rho}(s)$ for the resulting
partial pair with the second representation dualized. In particular
$L_{\pi,\pi}(0)=0$, since at $\mathfrak l$ at least one
diagonal root is one. Our upper bounds hold also for these
products with poles cleared, and for any fixed number of their
derivatives in a smaller strip by Cauchy's formula.

For $x>0$ use
\[
 W(x)=\frac1{2\pi i}\int_{\Re s=3}
                         x^s e^{s^2}\frac{ds}{s}.
\]
Shifting the contour to any fixed positive real part gives
$W(x)\ll_b x^b$ for $b>0$. Differentiating with respect
to $\log x$ and shifting to $\Re s=0$ gives
$(2\sqrt\pi)^{-1}e^{-(\log x)^2/4}$ by the Gaussian integral
(or by integration by parts in its Fourier transform).
Thus $0<W<1$ and $W(x)\ge1/2$ for $x\ge1$.

For a list $(\pi_a,t_a)$ chosen below consider
\[
       P(s)=\prod_{a,b}L_{\pi_a,\pi_b}(s+i(t_a-t_b)).
\]
Its Dirichlet coefficients are nonnegative, with constant
coefficient one. Indeed the logarithm at each retained prime
has coefficients
$\big|\sum_a q_v^{-i m t_a}
      \sum_j\alpha_{\pi_a,j}(v)^m\big|^2/m$.
Let $Q=Q_{\pi,\rho}(t)$, taking $\rho=\pi$ when only that
representation is used. The lists have length at most three, heights
among $0,t,2t$, and entries chosen from $\pi,\rho$. Then
$P(0)=0$ by its diagonal factors. For $Y\ge1$ shift
the integral defining $W(Y)$ with integrand multiplied by
$P(s)$ to $\Re s=-3/2$. Absolute convergence on the right,
the strip bounds and the Gaussian give
\begin{equation}\label{positiveedge}
 \tfrac12\le
 \sum_{\Re u=1}\operatorname*{Res}_{s=u}
                 \frac{Y^s e^{s^2}P(s)}s
   + O(Q^{B_1}Y^{-3/2}),
\end{equation}
where the sum is over the finitely many possible poles.
All constants here are uniform in the indicated parameters.

\emph{Edge values.}
Take $Y=cQ^b$ with $b,c$ so large that the error in
\eqref{positiveedge} is at most $1/4$. A singleton $(\pi,0)$
gives a polynomial lower bound on the diagonal residue.
For distinct representations take $(\pi,t),(\rho,0)$. There is only
a possible double pole at $1$, with the two cross factors
conjugate there. At most one derivative is needed for the
residue, so each term retains one undifferentiated cross
factor at $1$. The other factors with their poles removed
and the derivatives are bounded polynomially, giving
$|L_{\pi,\rho}(1+it)|\gg Q^{-B_2}$ for some $B_2$.

For a repeated representation put $L=L_{\pi,\pi}$. The diagonal
residue bound and the derivative estimate for $(s-1)L(s)$
give the result for $|t|$ at most a sufficiently small
inverse power of $2C(\pi)$, including zero. Otherwise use
the three entries $(\pi,0),(\pi,t),(\pi,2t)$. This gives
\[
            P(s)=\prod_{j=-2}^{2} L(s+ijt)^{3-|j|}.
\]
At $u=1$ there are four factors with arguments $1\pm it$
and at most two derivatives. At $u=1\pm it$ there are at
least three such factors and at most one derivative. At
$u=1\pm2it$ there are two such factors and no derivative.
Every residue therefore retains a factor of modulus
$|L(1+it)|$. All other terms are bounded polynomially,
since every nonzero spacing between potential poles is at
least $|t|$, whose reciprocal is now polynomially bounded.
Equation~\eqref{positiveedge} gives the desired estimate.

Restoring the additional deleted factors of \eqref{pairD}
at $s=1+it$ contributes at most $2^{h^2}$ in the lower bound per
prime by the strict root bound. Their number is logarithmic
in $Q$. Restoring the pole-clearing factor $it$ away from the
small interval contributes at most another power of $Q$. This proves
\eqref{edgelower}.

\emph{Counting.}
Take all representations of conductor at most $Y$ together, now using
\eqref{pairD} including the padded roots at retained ramified
primes. Write $P_\pi(v,m)=\sum_j\alpha_{\pi,j}(v)^m$.
Use the positive weight
\[
       W_0(x)=\frac1{2\pi i}\int_{\Re s=3}x^s e^{s^2}\,ds
              =\frac1{2\sqrt\pi}\exp(-(\log x)^2/4)
\]
For $Z\ge2$ assign to $\pi$ a vector indexed by nonnegative
integral arrays $\nu=(\nu_p)$ of finite support at the
retained prime powers, with $l(\nu)=\prod n_p^{\nu_p}\le Z^2$.
Its entries are
\[
       W_0(Z/l(\nu))^{1/2}
       \prod_{p=(v,m)}
          \frac{(P_\pi(v,m)/\sqrt m)^{\nu_p}}{\sqrt{\nu_p!}}.
\]
Their number is $O_k(Z^4)$ by
$\sum_\nu l(\nu)^{-2}=\prod_p(1-n_p^{-2})^{-1}<\infty$.
Expanding the exponential of the Euler logarithm shows that
the inner product with the vector for $\rho$ is
\[
     \frac1{2\pi i}\int_{\Re s=3}
           D_{\pi,\rho}(s-1) Z^s e^{s^2}\,ds
                                   +O(Z^{-3}).
\]
Indeed beyond $Z^2$ use $W_0(Z/l)\ll (Z/l)^9$, so the weight
is $O(Z^{-3}l^{-3})$. The corresponding absolutely majorized
product at $3$ is bounded uniformly by Cauchy--Schwarz from
the two diagonal products.

Shifting to $\Re s=-3/2$ crosses only a possible pole at one,
giving
\[
  \one_{\pi=\rho}\,e Z R_\pi
                     +O(Y^{B_3} Z^{-3/2}+Z^{-3})
\]
for some $B_3$. Thus for $Z$ a sufficiently large fixed
power of $Y$ all vectors are nonzero, and their normalizations
have off-diagonal inner products $O(Y^{B_4} Z^{-5/2})$
for a fixed $B_4$, by the residue bound.

If $m$ normalized vectors have Gram matrix $G$ in dimension
$D\ll Z^4$, Cauchy--Schwarz on its nonzero eigenvalues gives
\[
          m^2\le D\,\tr G^2
                \le D(m+O(m^2 Y^{2B_4} Z^{-5})).
\]
Increasing the exponent of $Z$ makes the second term at most
$m^2/2$. Thus $m\le2D$ for every finite selection, proving the count.
\end{proof}

The factors $D^\circ_{\pi,\rho}(it)$ in \eqref{edgelower}
include the pole removal at coincidence of two representations. Dividing
by $1+it$ there would have only a polynomial loss. This proof
requires no zero repulsion for the family.

\subsection{Asai factors with the local normalization of the mean}\label{asnorm}
\sectionopening{In this subsection, we define the Asai factors $A_\pm$ attached to sequences over the CM field $k$, factor them over lists of cusps by \eqref{asproduct}, and prove that $zA_\pm(\pi;z)$ is holomorphic for $\Re z>-\alpha$ with bounds polynomial in $C(\pi)(1+|\Im z|)$ (Lemma~\ref{asbound}). The lemma is used in \S\S\ref{recovery}, \ref{asaimean} and~\ref{biasedcfg}.}

Write $k^+$ for the maximal real subfield. Keep the same
$\Sigma$, containing the places over primes ramified in $k/k^+$,
and work outside it. For sequences $b,c$ put
\[
 [b,c]=\sum_p b_pc_{\bar p},\quad
 d_\pi[z]_p=d_{\pi,p} n_p^{-z},\quad
 A_\pm(b)=\exp\left(\pm\sum_p\frac{\mu_p b_p}{\sqrt m}
                                  +\tfrac12[b,b]\right)
\]
with $p=(v,m)$, initially in absolute convergence.
Write $A_\pm(\pi;z)=A_\pm(d_\pi[z])$.
For a list $\boldsymbol\pi=(\pi_a)_{a=1}^l$ and
$b=\sum_a d_{\pi_a}[z_a]$ the formula
\begin{equation}\label{asproduct}
 A_\pm(b)=\prod_a A_\pm(\pi_a;z_a)
            \prod_{a<b'}D_{\pi_a,\pi_{b'}^*}(z_a+z_{b'})
\end{equation}
follows by expanding the square. Use it also for continuation.
Here and below products over an empty list are one.

\begin{lem}\label{asbound}
For normalized representations of rank at most $h$, put
$\alpha=(h^2+1)^{-1}$. The functions $z A_\pm(\pi;z)$ are
holomorphic for $\Re z>-\alpha$ and polynomially bounded in
$C(\pi)(1+|\Im z|)$ on each closed vertical strip there.
The exponent on $-\alpha/2\le\Re z\le 2$ can be chosen in
terms of $k,h$ alone. On $\Re z\ge 2$ both $A_\pm(\pi;z)$
and their inverses are bounded uniformly.
\end{lem}

\begin{proof}
At a prime of $k^+$ of norm $q$ set $s=1+2z$,
$X=q^{-s}$ and $P_v(j)=\sum_i\alpha_{\pi,i}(v)^j$.
At a split prime the local logarithm is
$\sum_{j\ge1}P_v(j)P_{\bar v}(j)X^j/j$.
At an inert prime the norm upstairs is $q^2$, and the
logarithm is
\[
 \pm\sum_{\substack{j\ge1\\j\ {\rm odd}}} P_v(j)X^j/j
       +\sum_{j\ge1}P_v(j)^2 X^{2j}/(2j).
\]
Thus at unramified primes these are the Asai factors of signs
$+$ and $-$ with the indicated argument. In fact the split
operator is the tensor product, and the inert operator is
$\pm(1\otimes A_v)$ times the interchange of the factors,
where $A_v$ has the indicated roots. Its odd and even powers
have the displayed traces. At a ramified representation we use the
very same prescription on the spaces giving the standard
roots. This choice need not supply the full local Asai factor.
All the resulting roots have modulus at most $q^{1-2\alpha}$.
Indeed at a place $v$ of $k$ over this prime the standard roots have
modulus at most $q_v^{1/2-\alpha}$ by the first bound of
Lemma~\ref{logcond}, since the largest modulus of the roots is
$\limsup_m|\sum_j\alpha_j^m|^{1/m}$. Here $q_v=q$ at split and
$q_v=q^2$ at inert primes. The roots above are
$\alpha_i(v)\alpha_j(\bar v)$ in the split case and $\pm\alpha_i(v)$,
$\pm(\alpha_i(v)\alpha_j(v))^{1/2}$ in the inert case. This proves the last assertion.

Apply Finis--Lapid \cite[\S2.1, Theorem~5.1(3),
Lemma~5.2(4), pp.~27--30]{FL} to
$\operatorname{Res}_{k/k^+}\GL_{\rk\pi}$, the normalized
cuspidal representation $\pi$ and either Asai representation.
The split component of the center used there acts trivially
by our normalization, and we use no further character twist.
Write $L^b$ for their partial function with precisely their
omissions in \S2.1. Then $s(1-s)L^b(s)$ is entire of finite
order. Restoring factors by the above prescription at the
omitted primes outside $\Sigma$ contributes at most a constant per
prime on $\Re s\ge1-2\alpha+\delta$ for fixed $\delta>0$.
There are $O_{k,h}(\log(2C(\pi)))$ such primes, since they
come from the fixed fields or the ramification of $\pi$.
Further deletion at $\Sigma$ contributes at most a constant there.
This proves holomorphy in the asserted region and reduces
the growth assertion to $L^b$.

We spell out the uniformity in this reduction. The level
and the infinitesimal character norm of \cite[pp.~11--12]{FL}
are polynomially bounded by $C(\pi)$. For the level use the
natural representation on $k^{\rk\pi}$ over $k^+$ and its
standard integral lattice. At each finite place $v$ the
component is generic, hence is the irreducible induction of
Langlands type to which the newform theorem applies
\cite[\S2.2.4, Theorems 3.1 and 3.9 and Remark 3.15]{Hum}.
Thus it has a fixed vector for the principal congruence
subgroup of exponent its conductor, since this subgroup lies
in the last-row congruence group. For rank one this is the
definition of the conductor. Taking the norm of the conductor
ideal from $k$ to $k^+$ suffices as level, since its extension
back lies in the original ideal.

At infinity write each character of $\C^\times$ in the form
$(w/|w|)^j|w|^{2\nu}$. Then
\begin{equation}\label{complexexponent}
      |\Re\nu|\le\tfrac12-\alpha,\qquad
            |j|+|\nu|\ll C(\pi).
\end{equation}
Indeed unitarity supplies also $(j,-\bar\nu)$, so among the
archimedean shifts of the diagonal pair are $\pm2\Re\nu$.
Use \cite[(3.7)]{HT} and the archimedean tensor rule
\cite[Theorems 5 and 6, (4.6)--(4.8), pp.~406, 408]{Kn}, with the pair convention
\cite[\S3.2]{Cog}. The standard shift is
$\nu+|j|/2$, controlled by \cite[(3.4)]{HT}, proving the
second bound. The infinitesimal character consists of the
lists $\nu\pm j/2$ by normalized induction
\cite[\S2.3]{BG}. This proves the
archimedean comparison.

Now use properties (FE$+$) and (CC) in \cite[Definitions
2.4 and 2.9, equations (1), (6)--(8)]{FL}. In the functional
equation relating $L^b(s)$ to the conjugate at $1-\bar s$,
the absolute value of the factor is
\[
 n_0^{1/2-\Re s}
 \prod_j\left|
 \frac{\Gamma_\R(1-\bar s+\alpha_j)}
      {\Gamma_\R(s+\alpha_j)}\right|
 \prod_{p\in S_f^\Q}
 \left|\frac{P_p(p^{-s})}{P_p(p^{\bar s-1})}\right|.
\]
Here $p$ denotes an omitted rational prime, $n_0$ is their
reduced conductor and $\alpha_j$ are the reduced archimedean
shifts. The constant phase has modulus one by applying the
equation twice. Degrees are bounded, $P_p(0)=1$, the roots
of $P_p$ have modulus at least $p^{-\beta_0}$, and
$\Re\alpha_j\ge-\beta_0$ for some fixed $\beta_0$.
The quantities $n_0$ and $1+|\alpha_j|$ are bounded above by
fixed powers of $2C(\pi)$ up to constants, by (CC) and the
preceding comparisons. The product of the omitted rational
primes is $O_k(C(\pi))$ by the definition of the omissions.

Take $\Re s=1/2-j_0$ with $j_0$ a sufficiently large fixed
integer. The gamma ratios are polynomially bounded by the
recurrence, the polynomial denominators are bounded below
by a fixed positive constant per prime and the numerators
are $O(p^{B})$ for some fixed $B$. The product on the opposite
line converges absolutely with uniform bound by the local root
estimate. This proves a polynomial bound on both lines.
Apply the same strip argument as in Proposition~\ref{polyedges}
to $s(1-s)L^b(s)$. For a general finite order one can use the
damping $\exp((-1)^{a+1}\epsilon s^{2a})$ with $2a$ larger
than that order. For each fixed representation and $a$ the real part
of $(-1)^{a+1}s^{2a}$ is bounded above on the strip. Hence
letting $\epsilon\downarrow0$ preserves the original uniform
boundary constant after polynomial division. Since $1-2\alpha
\ge0$, division by $s$ is bounded on the smaller closed strips
under consideration. This proves the lemma.
\end{proof}

\section{A family of conjugate self-dual cusps of prime rank}\label{primefamily}
\sectionopening{In this section, we specify a family of conjugate self-dual cusps of odd prime rank $N$ over a CM field with prescribed elliptic components (Proposition~\ref{epsfamily}), recover its small-rank terms from a geometric expansion (Theorem~\ref{recoverythm}), bound its masses and its number of classes (Propositions~\ref{shortmass} and~\ref{classcount}), and prove that a geometric expansion together with enough members having simultaneous weak restrictions makes $\Delta=Ib-A$ vanish at all powers of almost every prime (Theorem~\ref{familyrigid}).}

\subsection{A family with specified ramification}\label{elliptic}
\sectionopening{In this subsection, we show that a representation of $\GL_N$, $N$ an odd prime, containing an elliptic character \eqref{ellchar} is supercuspidal of conductor exponent $Ne$, and bound the Artin conductors of its tensor products with parameters of smaller dimension (Lemma~\ref{localell}). We then specify the classes of conjugate self-dual cusps of rank $N$ over $k$, assumed tempered outside $\Sigma$, used in the rest of the section, and prove for them the functional equations \eqref{pairfe} with the bounds \eqref{fixedeps} and \eqref{smalleps} (Proposition~\ref{epsfamily}).}

For the rest of this comparison let $N$ be an odd prime
greater than $h$. We first prove a local fact. At a finite
place write $K_j=1+\mathfrak p^j M_N(\mathcal O)$ for
$j\ge1$, and $K_0=\GL_N(\mathcal O)$. An elliptic character
at depth $e-1$, $e\ge2$, is the character of $K_{e-1}$
\begin{equation}\label{ellchar}
  1+\varpi^{e-1}Y\longmapsto
          \psi_0(\tr(B\bar Y))
\end{equation}
for a nontrivial additive character $\psi_0$ of the residue
field and a matrix $B$ over that field with irreducible
characteristic polynomial. Here $\bar Y$ denotes reduction.
The character is trivial on $K_e$ by construction.

\begin{lem}\label{localell}
Suppose an irreducible admissible representation of $\GL_N$
contains \eqref{ellchar}. It is supercuspidal with conductor
exponent $Ne$. Let $V$ denote its Weil parameter and $W$ any
Weil--Deligne parameter of dimension $d<N$. Write $a$ for
the Artin exponent. Then
\[
   (V\otimes W)^I=0,\qquad
   N\max(de,a(W))\le a(V\otimes W)\le N(de+a(W)).
\]
For a supercuspidal representation of rank $N$ and conductor
exponent at most $e_0$, the same inertia vanishing holds and
$a(V\otimes W)=Na(W)+O_{N,h,e_0}(1)$ for $d\le h<N$.
\end{lem}
\begin{proof}
If the representation were a subquotient of induction from
a proper parabolic, a vector of type \eqref{ellchar} would
already occur in that induction by the compact averaging
projection. Conjugate the parabolic to a standard block
upper triangular one. Realize the induction by functions
with right translation and take a nonzero value of such a
vector on $k_0\in K_0$. This is possible by the parabolic
decomposition, obtained by triangularization by integral
column operations over a discrete valuation ring.
The unipotent radical acts trivially on the inducing space.
Consequently the character conjugated by $k_0$ is trivial
on the intersection of that radical with $K_{e-1}$.
Evaluating on elementary upper block entries shows that the
conjugated matrix $B$ has all strictly lower blocks zero,
since the trace pairing on opposite entries is nondegenerate
even after applying the nontrivial $\psi_0$. This contradicts
irreducibility of the polynomial. Thus $V$ is an irreducible
Weil module by \cite[\S2.1, Theorem~1]{Car}.

Take an additive character $\psi$ of conductor $\mathcal O$
inducing $\psi_0$ on $\varpi^{-1}\mathcal O/\mathcal O$.
For a vector of the indicated type take a matrix coefficient
equal to one at the identity, transforming on the right by
that character. In the Godement--Jacquet integral take the
test function supported on $K_{e-1}$ equal there to the inverse
character. The integral is a nonzero constant since determinants
are units. Its additive Fourier transform on matrices, with
kernel $\psi(\tr(X\,{}^tY))$, is supported on
\[
 \varpi^{-e}\big({}^t\widetilde B+\mathfrak p M_N(\mathcal O)\big)
\]
by orthogonality on the translated matrix lattice, where
$\widetilde B$ is any lift. This set has determinant absolute
value $q^{Ne}$ since $B$ is invertible. Both standard local
factors are one by irreducibility of rank greater than one
and cyclicity of the unramified quotient. In the functional
equation \cite[\S2.3.2, (2.15), (2.17)]{Hum}, the integral
at $1-s$ is therefore a nonzero constant times $q^{-Nes}$.
Comparison gives $a(V)=Ne$. For a character twist of conductor
exponent at most $e$, the same proof applies since the
determinant modulo $\mathfrak p^e$ on $K_{e-1}$ adds a scalar
matrix to $B$ in \eqref{ellchar}. Such a translate is still
elliptic. In particular \emph{none} of these twists lowers
the conductor.

Use upper groups $G^x$
for $x>0$ with the group at a break taken on the left.
For a parameter $Y$ with monodromy $N_Y$,
\begin{equation}\label{artform}
 a(Y)=\dim Y-\dim(\ker N_Y)^I+
        \int_0^\infty\operatorname{codim}Y^{G^x}\,dx
\end{equation}
by the Artin formula \cite[(3.4)]{BK} and the monodromy
correction of \cite[\S1.3.3, p.~199]{Car}. That correction is stated there for
$\epsilon$, as a factor of degree $\dim Y^I-\dim(\ker N_Y)^I$ in $q^{-s}$ once $s$ is included
by the unramified twist \cite[(4.1.6)]{Tate}. Added to the
Artin conductor $\dim Y-\dim Y^I$ plus the Swan term, this degree gives the formula. See \S\ref{dyadicswan}
for the change of numbering. Unramified twists have no effect.
By normality, invariants of an irreducible Weil module under
these groups are either zero or the whole space. Thus its
last positive break, taken as zero in the tame case, is its
Swan exponent divided by its dimension. For $V$ as above it
is $c=e-1$.

For any irreducible $V$ of rank $N$, its inertia types are
conjugate and occur once. Indeed the stabilizer of a type
in the Weil group is cyclic modulo inertia. On the corresponding
isotypic part take an intertwiner on the simple module for a
generator. After this factor is removed the generator acts on
the multiplicity space, which has an eigenline. Its translates
give a nonzero submodule, so the multiplicity must be one.
A common constituent of $V^\vee|_I$ and $W|_I$ would therefore
force $\dim W\ge N$. This proves the asserted inertia
vanishing in both cases.

Decompose the underlying Weil representation of $W$ into
irreducibles $U$. If the last breaks of $V$ and $U$ differ,
the last interval with nontrivial action on $V\otimes U$ has
no invariants, since only the factor of larger break acts
there. Hence the Swan exponent divided by dimension is the
larger break. In the elliptic case the same holds if both
breaks equal $c$. Indeed a common type of $V^\vee$ and $U$
on $G^c$ would occur with all its conjugates. Their number
times the dimension of the type divides both $N$ and $\dim U$
by the same isotypic decomposition, now allowing multiplicities.
Since $N$ is prime and $\dim U<N$, both actions would be
scalar there with inverse scalar characters.

Write $p_0$ for the residue characteristic. One of $N,\dim U$
is prime to $p_0$. Taking the determinant on the corresponding
factor and raising to an integer power produces a character
equal to the inverse scalar of $V$ on $G^c$, because the scalar
has finite $p_0$-power order. This character is trivial above
$c$ and has conductor at most $e$ by \eqref{artform}.
It would lower the conductor of $V$, contrary to the matrix
calculation. Thus there is no cancellation even if $p_0=N$.

Adding the resulting Swan exponents and using the inertia
vanishing proves both elliptic inequalities, since the first
two terms of \eqref{artform} for $W$ lie between zero and $d$.
For bounded $a(V)$ all blocks $U$ of larger break still give
the exact larger break. The other blocks have bounded Swan
exponents before and after tensoring, since both factors are
trivial above a fixed break. This proves the last assertion.
\end{proof}

Partition the finite part of $\Sigma$ into two fixed sets
$\Sigma_d,\Sigma_f$, the first nonempty. Consider classes
of unitary cusps $\Pi$ of rank $N$ over $k$ subject to the
following specifications.
\begin{itemize}
\item They satisfy $\Pi^\vee=\Pi^c$ for the field involution
$c$ and are unramified and tempered outside $\Sigma$, a
Ramanujan-type assumption on the family. Their
traces there give the local points of the model. At each
complex place the parameters are the fixed characters
$(w/|w|)^{2\ell}$ for a list of $N$ integral weights $\ell$.
\item At $v\in\Sigma_d$ they contain \eqref{ellchar} with
level $e=e_v\ge2$. At $v\in\Sigma_f$ they are supercuspidal of
bounded conductor exponent. Put
$T=\prod_{v\in\Sigma_d}q_v^{e_v}$ and $X=T^N$.
\item Within each class $i$ the central character and the
local representations on $\Sigma$ are fixed.
\end{itemize}
Here the trace specification means the traces of all positive
powers, including the inverse pair at a split place and a
singleton one together with $n$ inverse pairs at an inert place.
At split places the prescribed phase is an $N$-th root of the
determinant. These requirements on a family do not assert its
existence.

\begin{prop}\label{epsfamily}
For such a member $\Pi$ and any normalized representation $\pi$ of
rank $d\le h$ set
\[
      L_{\Pi,\pi}(u)=L(1/2+u,\Pi\times\pi)
\]
using the finite product. It is entire and polynomially
bounded on fixed vertical strips, with bounds allowed to
depend on the two representations. For $\Re u\ge2$ one has
\[
       L_{\Pi,\pi}(u)= A_+(d_\pi[u])V(d_\pi[u];x(\Pi)),
 \qquad V(b;x)=\exp\left(\sum_p b_p x_p-\tfrac12[b,b]\right).
\]
There are nowhere vanishing exponentials $\epsilon_i(\pi,u)$
and meromorphic functions $\gamma_\pi(u)$ independent of $i$
such that
\begin{align}
 L_{\Pi,\pi}(u)&=\epsilon_i(\pi,u)\gamma_\pi(u)
                               L_{\Pi,\pi^*}(-u),\label{pairfe}\\
 |\epsilon_i(\pi,u)|&\asymp_\pi X^{-d\Re u}
                        \quad\text{on fixed vertical strips}.\label{fixedeps}
\end{align}
The functions $\gamma_\pi$ are holomorphic for
$\Re u<\alpha$ and polynomially bounded on closed vertical
strips there. For $0<\sigma\le\alpha/10$ fixed and
$u=\sigma+i t$ one has the uniform bound
\begin{equation}\label{smalleps}
 |\epsilon_i(\pi,u)\gamma_\pi(u)|\ll
   \max\{T^d,(C(\pi)(1+|t|))^\kappa\}^{-N\sigma}
\end{equation}
with $\kappa>0$ depending only on $k,h$.
The implied constant may depend on the fixed family parameters
including $N$ and the weights.
\end{prop}
\begin{proof}
The pair has unequal ranks and both representations are normalized.
Thus \cite[\S3.2]{HT} and the strip argument of
Proposition~\ref{polyedges} give the first assertion.
By Lemma~\ref{localell} the omitted Euler factors are one.
At all remaining places the roots of the pair are exactly
the products of the $N$ unramified roots with the standard
roots of $\pi_v$, since unramified characters twist the local
parameter. Taking logarithms gives the claimed exponential.
The dual product agrees with that for $\Pi,\pi^*$ by
conjugating the places.

Use the additive character obtained from the global trace,
with $x\mapsto e^{2\pi i x}$ on $\R$, and self-dual measures.
Use the factors at infinity in $\gamma_\pi$ and the finite
epsilon product in $\epsilon_i$, by the product formula and
functional equation \cite[\S3.2 and \S4, Theorem 4.1]{Cog} and
the local comparison \cite[\S\S2.1, 2.4]{Car}. To see class
independence at $v\notin\Sigma$, write $W$ for the parameter
of $\pi_v$, $\omega$ for the central character of $\Pi$ and
$n_v$ for the exponent of the different of $k_v/\Q_p$. The
local additive character has conductor ideal
$\mathfrak p_v^{-n_v}$ by the trace definition. One has
\[
  \epsilon_v(s,\Pi_v\times\pi_v,\psi_v)=
       \epsilon_v(s,W,\psi_v)^N
       \omega_v(\varpi_v)^{a(W)+d n_v}.
\]
Indeed tensoring by the unramified parameter amounts to
twisting $W$ separately by its $N$ unramified characters.

Each Frobenius value enters with exponent $a(W)+d n_v$
by \cite[\S3, (8)--(10)]{Ply}. The monodromy determinant
adds $\dim W^I-\dim(\ker N_W)^I$ to the exponent for the
underlying Weil representation. Multiplication leaves only
the determinant of the unramified parameter as claimed.
At $\Sigma$ independence holds by specification. By the
normalized functional equation \cite[(3.8)]{HT} the absolute
value of $\epsilon_i(\pi,u)$ is
$\mathfrak q^{-\Re u}$ with
\[
 \mathfrak q=|\operatorname{disc}k|^{Nd}
              \prod_v q_v^{a(\Pi_v\otimes\pi_v)}
\]
over the finite places. In particular, with $C_f(\pi)$ the
norm of the finite conductor, Lemma~\ref{localell} gives
\[
    \max\{X^d,C_f(\pi)^N\}\ll\mathfrak q
              \ll X^d C_f(\pi)^N .
\]
The unchanged good places contribute $N a(\pi_v)$ to each
local exponent. This proves \eqref{fixedeps}.

At a complex place each weight $\ell$ and character $(j,\nu)$
as in \eqref{complexexponent} contribute to $\gamma_\pi(u)$
a factor
\[
       i^b\frac{\Gamma_\C(1/2-u-\nu+b/2)}
                        {\Gamma_\C(1/2+u+\nu+b/2)},
       \qquad b=|2\ell+j|,
\]
by \cite[Theorem 5, (4.6)--(4.8), pp.~406, 408]{Kn}, applied to the tensor
product of the parameters as in \cite[\S3.2]{Cog}, with
$\Gamma_\C(s)=2(2\pi)^{-s}\Gamma(s)$. The possible poles
have $\Re u\ge\alpha$ by \eqref{complexexponent}, and the
gamma estimates \cite[(5.11.1)]{DLMF} give polynomial growth
on closed
interior strips for fixed data. For the uniform bound
permute the numerator weights $(j,\nu)$ by
$(j,\nu)\mapsto(j,-\bar\nu)$, available by unitarity.
After conjugating in absolute value each ratio is, apart
from the fixed power of $2\pi$, of the form
\[
        \left|\frac{\Gamma(z-\sigma)}{\Gamma(z+\sigma)}\right|,
        \qquad z=\tfrac12+it+\nu+b/2 .
\]
Since $\Re z\ge\alpha$, this is
$O((1+|z|)^{-2\sigma})$ by \cite[(5.11.12)]{DLMF}
in the right half-plane and compactness on bounded sets.

Put $H_\infty=1+\max_{v,j,\nu}(|j|+|t+\Im\nu|)$.
There are at least $N$ factors for which $1+|z|\gg H_\infty$,
by taking the maximizing character and all family weights,
which are fixed. Hence $|\gamma_\pi(u)|\ll H_\infty^{-2N\sigma}$.
The sum of the $\Im\nu$ over all characters at all complex
places is zero by normalization. Thus $|t|\le H_\infty$,
and \cite[(3.4)]{HT} gives
$C(\pi)(1+|t|)\ll C_f(\pi) H_\infty^{B}$ for some
$B=B(k,h)\ge2$. Combine the two bounds with
$\kappa=2/B$.
\end{proof}

\subsection{Recovery of the small-rank terms}\label{recovery}
\sectionopening{In this subsection, we state the hypothesis that the weighted sums over the classes of \S\ref{elliptic} have a geometric expansion on lines far to the right, \eqref{largeline} and \eqref{largeTV}, with measures independent of the level, class and Hecke polynomial, and we prove that it gives small-rank measures \eqref{smallrecover} with the moment bound \eqref{recmoment} (Theorem~\ref{recoverythm}). This yields the hypothesis \eqref{condmoment} of Proposition~\ref{lowrankmass}.}

We now derive the small-line hypothesis of
Proposition~\ref{lowrankmass} from a geometric expansion on a
line far to the right. The essential hypothesis is that the
\emph{same measures} work for the different levels, classes
and Hecke polynomials. None of
the measures on the small line or their densities is
assumed.

Fix the field, $h\ge1$ and the family conventions of
\S\ref{elliptic}. Write $s_a=\sigma+i t_a$ on a common line.
For an ordered list $\boldsymbol\rho=(\rho_j)_{j=1}^l$ of
total rank $r\le h$ put
\[
 \begin{split}
   b_{\boldsymbol\rho}(s)&=\sum_j d_{\rho_j}[s_j],\qquad
   J_{\boldsymbol\rho}(s)=b_{\boldsymbol\rho^*}(-s)
                                    -b_{\boldsymbol\rho}(s),\\
   \epsilon_i(\boldsymbol\rho,s)&=\prod_j\epsilon_i(\rho_j,s_j),
   \qquad Q_{\boldsymbol\rho}(t)=\prod_j C(\rho_j)(1+|t_j|).
 \end{split}
\]
The superscript $*$ acts entrywise. Use
$M_{i,F}(\boldsymbol\rho,s)$ for the continuation of the
mean $M_F(J_{\boldsymbol\rho}(s))$ of Theorem~\ref{meancontinuation}
with the phases of class $i$. The representation set is countable by
Proposition~\ref{polyedges}.

\topic{Hypothesis on the geometric expansion}
Assume nonempty finite classes at arbitrarily large $T$.
For each class suppose \eqref{tracesplit} holds with complex
weights and \eqref{geotrunc} holds for \emph{all} $r\ge1$ in
that expansion, every length bound $\ell\ge1$ and every
polynomial in that length range. Here $M$ can be taken as
specified below. The sums for a class use all its members.
We assume this along an unbounded set of odd primes $N$ as in
\S\ref{elliptic}, with $N>4h^2$ and $N\alpha>1$. Suppose there are constants $\eta_0>0$ and
$C_0\ge0$ independent of $N$, and $\mu_0\ge0$ possibly depending on
$N$, all three independent of the weights at infinity, such that
\eqref{geotrunc} holds with exponent $\mu_g=\mu_0$ and, for every threshold $M_*$ as below, for some $M_2>M_1\ge M_*$, for
$M=M_1,M_2$ and $1\le r\le h$,
\begin{align}
 E_{i,r}(F)
  &=\sum_{\boldsymbol\rho}
       \frac1{l!}\int_{\R^l}
      \epsilon_i(\boldsymbol\rho,s) M_{i,F}(\boldsymbol\rho,s)
      \,d\Omega_{\boldsymbol\rho}^{M}(t),
       \qquad s_j=M+i t_j,\label{largeline}\\
 \sum_{\boldsymbol\rho}\int_{\R^l}
       Q_{\boldsymbol\rho}(t)^{\eta_0 M}
       |\epsilon_i(\boldsymbol\rho,s)|\,d|\Omega_{\boldsymbol\rho}^{M}|(t)
   &\ll X^{\mu_0-rM}T^{C_0M}.\label{largeTV}
\end{align}
The sums are over ordered lists of total rank $r$, with $l$
the length of the list in each term. Each $\Omega^M$ is a
finite complex measure for each such list, covariant under
simultaneous permutation of the representations and real coordinates,
independent of $i,T,F$. The constants are uniform in the
classes and levels. Here $M_*$ ranges over thresholds depending only
on the data fixed before the choice of the lines. The hypothesis is
that such lines exist above every such threshold. It suffices to have the geometric bound
\eqref{geotrunc} with $M=M_1$. One may, for example, take
$M_1=4M_0/3$, $M_2=5M_0/3$ in a range $M_0<M<2M_0$
available for a single family. The measures may differ between
lines. Choose the lines before fixing the weights at infinity,
as the obstruction in Corollary~\ref{weightgap} will show. If the
constants of the hypothesis grew with the weights, the hypothesis
could be empty, so their independence of the weights is part of it.

\begin{thm}\label{recoverythm}
Assume the geometric expansion above. For any fixed $B_0\ge1$
and for both $\sigma=\alpha/20,\alpha/10$, there are measures
on the lists and heights such that
\begin{align}
 E_{i,r}(F)
   &=\int M_{i,F}(\boldsymbol\rho,\sigma+i t)\,
                    d\lambda_{i,r}^\sigma(\boldsymbol\rho,t),
                      \label{smallrecover}\\
 \int Q_{\boldsymbol\rho}(t)^{B_0}\,d|\lambda_{i,r}^\sigma|
   &\ll T^{C_1}X^{-r\sigma}\qquad(1\le r\le h).\label{recmoment}
\end{align}
Here $C_1$ can be fixed in terms of $k,h,B_0$ before $N$
is chosen. One requires $N$ sufficiently large in terms
of $k,h,B_0,\eta_0,C_0$, which is possible since $\eta_0,C_0$ do
not depend on $N$, then $M_1$ sufficiently large
also in terms of $N,\mu_0$. The implied constants may depend
on all fixed parameters. This gives \eqref{condmoment}
when $C_1<N\sigma$.
\end{thm}

We keep the full list
in the calculation because repeated representations change the pole
orders. The Gaussian identity below will be an equality of
integrals for one fixed list at a time.

\topic{Polynomials of increasing length}
For a list $\boldsymbol\pi=(\pi_a)_{a=1}^m$ of total rank
$q\le h$, put $d_a=\rk\pi_a$. For $x\in\C^m$ let
\[
 g_x(u)=\prod_{a\le b}(u_a+u_b)
                 \exp\Big(\sum_a(u_a^2+x_a u_a)\Big),\qquad
 \Delta_{\boldsymbol\pi}(u)=
        \prod_{\substack{a\ne b\\\pi_a=\pi_b}}(u_a-u_b).
\]
The second product is over ordered pairs. Write
$\int_{(a)^m}$ for integration over $u_j=a+i y_j$ with
measure $\prod_j dy_j/(2\pi)$, equivalently
$\prod_j du_j/(2\pi i)$ upwards. The symbol $x$ in $g_x$
will only be a Fourier or Laplace variable. To avoid confusion
write the traces in $V$ as $\mathbf x$.

Expand the normalized exponential into its formal series
\[
 V(b;\mathbf x)=\sum_\nu V_\nu(\mathbf x)b^\nu,\qquad
 V_Y(b;\mathbf x)=\sum_{l(\nu)\le Y} V_\nu(\mathbf x)b^\nu,
 \qquad l(\nu)=\prod_p n_p^{\nu_p}.
\]
Each $V_\nu$ has length at most $l(\nu)$, since the quadratic
part of the exponential removes pairs of variables. Moreover
for any fixed $C>0$
\begin{equation}\label{absoluteV}
   \sum_\nu \|V_\nu\|_\infty
             \prod_p (C n_p^{-2})^{\nu_p}<\infty ,
\end{equation}
where the sup norm is taken on $|\mathbf x_p|\le N+1$.
Indeed taking absolute coefficients before multiplying the
two exponentials bounds the sum by
$\exp((N+1)\sum_p C n_p^{-2}+\tfrac12\sum_p C^2 n_p^{-4})$.
Set $Y=X^{q+1/5}$ and $b=b_{\boldsymbol\pi}(u)$. Define the polynomial
\begin{equation}\label{growing}
 P_i(\mathbf x)=\int_{(2)^m}
       \frac{g_x(u)\Delta_{\boldsymbol\pi}(u)A_+(b)}
                  {\epsilon_i(\boldsymbol\pi,u)}\,
                  V_Y(b;\mathbf x).
\end{equation}
This polynomial has length at most $Y$ and sup norm
$O_{\boldsymbol\pi,x}(X^{2q})$ by \eqref{fixedeps},
\eqref{absoluteV} and Gaussian decay.

We will take functionals on this polynomial bounded at length
$\ell$ by $C\ell^w\|F\|_\infty$ with $w\ge0$ fixed. For any
$D>0$ move the integral to $\Re u_a=B$ with $B$ fixed and
large, then replace $V_Y$ by the full series interpreted
termwise inside the functional. The error is $O(CX^{-D})$,
uniformly for such functionals. In fact the finite integral
shifts by holomorphy on the right and Gaussian decay.
On the new line $|b_p|\le q n_p^{-B}$. By
\eqref{absoluteV} and \eqref{fixedeps} the error is at most
a constant times
\[
      C X^{q B} Y^{-B+w+2}
        = C X^{-B/5+(q+1/5)(w+2)} .
\]
The constant may depend on $B$ and the fixed list $\boldsymbol\pi$,
which suffices. No limiting procedure in the degree of the
polynomial at a fixed level is assumed.

\topic{Limit on the cuspidal side}
Write $\mathcal A_i$ for the arithmetic functional on the
left of \eqref{tracesplit}. By \eqref{geotrunc} at $M_1$,
\[
 |(\mathcal A_i-\mathbb E_0)(F)|
 \ll T^{N\mu_0-M_1(N-1)}\ell^{\mu_0+M_1}\|F\|_\infty .
\]
Here $r(N-r)\ge N-1$ and $M_1(N-1)>N\mu_0$. Thus the arithmetic
functional has the preceding bound with $w=\mu_0+M_1$ and $C$
bounded. Remove the cutoff on $\Re u_a=B$ taking $B>(5q+1)(w+2)$,
so that the cutoff error $X^{-B/5+(q+1/5)(w+2)}$ tends to zero. At the point of $\Pi$ the product
$A_+(b)V(b;\mathbf x)$ is $\prod_a L_{\Pi,\pi_a}(u_a)$
by cancellation of the quadratic terms. Move the resulting
integral to $\Re u_a=-B$. Proposition~\ref{epsfamily} gives
entireness and polynomial growth on the intervening strip
for each fixed member. Since each class is finite this
suffices for the exact shift. Apply \eqref{pairfe} and
cancel the finite epsilon product.

On this new line \eqref{absoluteV} applies to the dual
series even after multiplication of each norm by $l(\nu)^w$,
since each dual coefficient at $p$ has modulus at most
$q n_p^{-B}$. Thus replacing the arithmetic average by the
model average contributes $O(T^{N\mu_0-M_1(N-1)})$ by the displayed
bound, absolute summation and the integrable Gaussian times a
polynomial. The model mean of
$V(b_{\boldsymbol\pi^*}(-u);\mathbf x)$ is exactly one by
Lemma~\ref{imbalance}, since its negative lists vanish.
Move the remaining integral to the lines $-2$ by
Proposition~\ref{epsfamily}, absolute convergence on the
right for the dual Asai and pair functions, and Gaussian
decay.

It follows that the limit of the cuspidal side of
\eqref{tracesplit} on $P_i$ is
\begin{equation}\label{spectrallimit}
       \int_{(-2)^m}g_x(u)\Delta_{\boldsymbol\pi}(u)
          \prod_a\gamma_{\pi_a}(u_a)\,
                       A_+(b_{\boldsymbol\pi^*}(-u)).
\end{equation}
In particular this limit does not depend on the choices of
classes along any unbounded sequence.

\topic{Induction on total rank}
We argue for $q=1,\ldots,h$. At each step we prove
\eqref{smallrecover} and \eqref{recmoment}, allowing a
fixed enlargement of $B_0$ throughout. Its size will be
specified by the estimates below and will be independent of
$N,\mu_0,M_1,M_2$. There is no lower positive rank when $q=1$.

For $r>q$ the bound \eqref{geotrunc} and the norm of $P_i$
give a total of order at most
\[
 X^{2q+(q+6/5)\mu_0+
           M_1(q+1/5-(q+1)(1-(q+1)/N))}.
\]
Here $r\le (N-1)/2$ and $r(N-r)$ is increasing in this range.
For $N$ large in terms of $h$, then $M_1$ large, this is $o(1)$.
For $1\le r<q$ use \eqref{smallrecover} on $\sigma=\alpha/10$
from earlier steps. For $r=q$ use \eqref{largeline} with
$\sigma=M_1$ or $M_2$. In either case we need the mean on
$P_i$ at $s_j=\sigma+i t_j$.

Apply the removal of the cutoff with $w=\sigma+1$ by
Theorem~\ref{meancontinuation}. We may also vary each $s_j$
in a disk of radius $\theta=\alpha/(100(h+1))$ about its
point on the line. After removal, the mean is the integral
over $(B)^m$ of
\begin{equation}\label{crossmean}
 \frac{g_x(u)\Delta_{\boldsymbol\pi}(u)A_+(b)}
                   {\epsilon_i(\boldsymbol\pi,u)}
 \prod_{a,j}
 \frac{D_{\pi_a,\rho_j}(u_a-s_j)}
      {D_{\pi_a,\rho_j^*}(u_a+s_j)}
 \ M_1\big(J_{\boldsymbol\rho}(s)+b\big),
\end{equation}
up to $O(X^{-D})$ with $D$ arbitrarily large. The empty list
$\boldsymbol\rho$ gives the rank-zero model term and the same
calculation applies with $\sigma=0$. The means in this expression
use the phases of the class under consideration.

For justification, first take the $s_j$ close to zero.
The identity
$V(J)V(b)=\exp([b,J])V(J+b)$ holds on any finite set of
place groups. When $b$ is supported on these groups, the
exponential there is bounded and the constant means on
the complementary groups have a convergent product by the
proof of Proposition~\ref{corr}. Thus the same identity holds
in the normalized average, using ordinary power series on
the fixed groups. Let the support of $b$ increase. On the
left the tail estimate above applies to the expansion in
$b$ since $B$ is large, and on the right the mean converges
by Theorem~\ref{meancontinuation} and its product proof.
The scalar exponential gives exactly the displayed ratio
of $D$'s. Continue in $s$ to the stated disks using the same
theorem on both sides and locally uniform convergence of
the series. We take $B>\sigma+3$, and the positive lists
now have total rank at most $2h$. In the rest of the proof
take $N>16h^2$ and large enough for the theorem with
$\eta=\alpha/8$.

\topic{Residues and their uniform bound}
Move all $u_a$ to the common real part
\[
 k_0=
 \begin{cases}
    -\alpha/20,& r=0\text{ or }0<r<q,\\
    (1-\lambda)\sigma,&r=q,
 \end{cases}
 \qquad 0<\lambda\le 1/2.
\]
The constant $\lambda$ will be fixed independently of $N$.
For $r>0$ the arguments $u_a+s_j$ have real part bounded
below by a positive constant depending only on $h$.
Their inverse factors are polynomially bounded in
$Q_{\boldsymbol\rho}(t)$ by \eqref{pairD} and
Lemma~\ref{logcond}, using Cauchy--Schwarz in the logarithm.
The mean in \eqref{crossmean} is holomorphic and bounded on
the region of movement, by \eqref{meanregion} with the
common $\sigma$ and the lower bound on $\Re u_a$.
The product $\prod_{a\le b}(u_a+u_b)$ cancels every possible
pole of $A_+(b)$ there by \eqref{asproduct},
Lemma~\ref{asbound} and Proposition~\ref{polyedges}.
The only possible poles are
\[
                  u_a=s_j\quad (\pi_a=\rho_j).
\]

After multiplying by all the corresponding $u_a-s_j$,
the integrand on this box is bounded by
\begin{equation}\label{crossbound}
 C_2\,
 Q_{\boldsymbol\rho}(t)^{B_2(1+\sigma-k_0)}
 X^{\sum_a d_a\Re u_a}
            \prod_a(1+|\Im u_a|)^{-2}.
\end{equation}
Here $C_2$ may depend on the fixed list $\boldsymbol\pi$,
$x,N$ and the lines, while $B_2$ depends only on $k,h$.
To see the linear dependence of the exponent on the width,
apply the proof of Proposition~\ref{polyedges} to
$D^\circ_{\pi_a,\rho_j}(u_a-s_j)$ with the left boundary
there chosen within a bounded distance of the left edge,
or at $-3/2$ if farther left. The conductor power from the
functional equation and the degrees in the gamma recurrence
are $O_h(1+\sigma-k_0)$, as is the exponent on each deleted
prime norm. The fixed places of $\Sigma$ may be absorbed
in $C_2$. On the right beyond absolute convergence only the
linear pole-clearing factor contributes a power. Splitting
$1+|\Im(u_a-s_j)|\ll(1+|\Im u_a|)(1+|t_j|)$ handles the
heights. All growth in $\Im u_a$, including that from the
regularized fixed factors, is absorbed by the Gaussian.
Finally \eqref{fixedeps} supplies the power of $X$.

For the moment suppose the $s_j$ are mutually separated
by a fixed small distance. Each contour crosses simple poles,
with residues taken with positive sign. Horizontal segments
vanish by \eqref{crossbound}. Each term in the resulting sum
assigns some of the $u_a$ to matching $s_j$ and integrates the
rest on $k_0$. Repeated use of a given $s_j$ gives zero by
$\Delta_{\boldsymbol\pi}$. For an injective assignment
all remaining difference denominators are bounded away from
zero in modulus by separation or by the distance of the new
contour. Therefore \eqref{crossbound} applies after evaluating
the assigned variables and integrating the rest, up to a
constant depending on the separation. At rank zero this gives
$O(X^{-q\alpha/20})$.

A full assignment is possible only for $r=q$ and a
representation-preserving bijection $e$ from the indices of $\boldsymbol\pi$ to the
configuration indices. Write $s_e=(s_{e(a)})_a$.
The mean in \eqref{crossmean} then becomes the constant
mean with positive lists only, hence one. Indeed restrict
to the matching diagonal $u_a=s_{e(a)}$ near zero where
the opposite lists cancel directly, then continue the
identity along the common shift. The product of
the denominator factors equals $\exp([b,b])$ at $u=s_e$,
so division of $A_+(b)$ by it gives $1/A_-(b)$.
Each matched pole gives the residue $R_{\pi_a}$.
The remaining numerator factors combine with the ordered
differences to give $D^\circ$. Thus the full term is
\begin{equation}\label{fullterm}
   \frac{g_x(s_e)}
        {\epsilon_i(\boldsymbol\rho,s)}
   \frac{\prod_a R_{\pi_a}\,
         \prod_{a\ne b}D^\circ_{\pi_a,\pi_b}(s_{e(a)}-s_{e(b)})}
        {A_-(b_{\boldsymbol\rho}(s))}.
\end{equation}
In this formula $\sigma=M_1$ or $M_2$ is large, so the
denominator Asai expression is nonzero by its convergent
exponential.

Subtract the full terms, including their multiplicities,
from the original integral on the $B$ lines. The difference
is holomorphic in the disks for the $s_j$, including
coincidences. Its bound there at the centers follows from
the separated case. Indeed, with $r_1=\theta$ and
$r_{j+1}=r_j/(16h)$ choose radii in $[r_j/2,r_j]$ differing
from each distance of center $j$ to a later center by at
least $r_j/(8h)$. This is possible as the excluded length
is at most $r_j/4$. On the product of the resulting circles
all coordinates are separated by at least $r_l/(16h)$
by the triangle inequality. Use the maximum principle
one variable at a time. This argument applies to the sum
of the remaining terms even when the individual residues
would have singularities. The conductor product on these
circles is comparable with that at the centers.

\topic{Isolation of the given rank}
If $0<r<q$, there is at least one unassigned variable and
the matched total rank is at most $r$. The bound obtained is
\[
         O\big(Q_{\boldsymbol\rho}(t)^{2B_2}
                     X^{r(\sigma+\theta)-\alpha/20}\big).
\]
Use \eqref{recmoment} in the induction with
$B_*=\max(B_0,2B_2)$ throughout. The integrated error is
$O(T^{C_1}X^{r\theta-\alpha/20})=o(1)$ since
$r\theta<\alpha/100$ and $N$ can be taken large after $C_1$.

For $r=q$ put
$\lambda=\min(1/2,\eta_0/(4\max(1,B_2)))$.
For $M=M_1,M_2$ sufficiently large one has
$B_2(1+\lambda M)\le\eta_0 M$. Each incomplete assignment
saves at least $\lambda M$ in the exponent of $X$ compared
with $q(M+\theta)$. Multiply by the outer epsilon product
of \eqref{largeline} at the original points, and apply
\eqref{largeTV}. The integrated error is
\[
        O\left(X^{\mu_0+q\theta-(\lambda-C_0/N)M}\right)=o(1)
\]
by our order of choices. In all these comparisons choose $D$
in the removal of the cutoff large enough to absorb the
polynomial total-variation bounds, after fixing both lines.
This proves that only \eqref{fullterm} contributes to the
limit. For each permutation of $m$ indices there is exactly
one ordered representation list compatible with it, even if several
permutations give the same list. Thus the $m!$ terms cancel
$1/m!$ by symmetry of the measures.

The remaining integral is independent of the class and level
because the epsilon products cancel and the common measure
was used. It converges absolutely for this fixed list by
finiteness of the measure, the Gaussian and the polynomial
bounds. Taking any sequence of classes tending to infinite
level and comparing with \eqref{spectrallimit} proves
\begin{equation}\label{gaussid}
\begin{aligned}
 &\int_{\R^m} g_x(s)
 \frac{\prod_a R_{\pi_a}
       \prod_{a\ne b}D^\circ_{\pi_a,\pi_b}(s_a-s_b)}
       {A_-(b_{\boldsymbol\pi}(s))}
                  \,d\Omega_{\boldsymbol\pi}^{M}(t)\\
 &\hspace{6mm}=\int_{(-2)^m}g_x(u)\Delta_{\boldsymbol\pi}(u)
       \prod_a\gamma_{\pi_a}(u_a)
                      A_+(b_{\boldsymbol\pi^*}(-u)),
 \qquad s_j=M+i t_j .
\end{aligned}
\end{equation}

\topic{Recovering a singleton}
For each representation let
\[
              G_\pi(z)=z\gamma_\pi(z)A_+(\pi^*;-z)
                         \qquad(\Re z<\alpha).
\]
This is holomorphic there by Lemma~\ref{asbound} and
Proposition~\ref{epsfamily}. We continue it to $\Re z<M_2$,
with polynomial growth in height on closed interior strips,
allowing constants depending on the individual representation. For
representations of smaller rank the construction at their own step
has already given this for the same lines. At rank $q$,
use \eqref{gaussid} with the singleton list and $M=M_2$.
For $\tau,y\in\R$ put
\[
 H_\tau(y)=\int_{(-2)}G_\pi(z)\exp((z-i\tau)^2+yz).
\]
Since the singleton polynomial in $g_x$ is $2z$,
\eqref{gaussid} with $x=y-2i\tau$ gives, after multiplying
by $e^{-\tau^2}/2$,
\[
 H_\tau(y)=
 \int_{\R}\frac{s R_\pi}{A_-(\pi;s)}
                 \exp((s-i\tau)^2+ys)\,d\Omega_\pi^{M_2}(t),
 \qquad s=M_2+it.
\]
The left and right lines respectively give
\[
       |H_\tau(y)|\ll_\pi (1+|\tau|)^{B_3}
                          \min(e^{-2y},e^{M_2 y}).
\]
For the right line use finiteness of the measure and the
bounded inverse in Lemma~\ref{asbound}.

It follows that on $-2<\Re z<M_2$ we can put
\begin{equation}\label{lapinv}
 G_\pi(z)= e^{-(z-i\tau)^2}
                    \int_\R H_\tau(y)e^{-zy}\,dy .
\end{equation}
The expression is holomorphic by exponential decay on compact
substrips. It agrees with the previous function on
$\Re z=-3/2$ by shifting the defining line of $H_\tau$ there
and applying Fourier inversion. Thus all choices of $\tau$
agree by uniqueness. Taking $\tau=\Im z$ gives polynomial
growth on closed interior strips, and the original expression
covers the remaining left half-plane.

Fourier inversion above and uniqueness below both follow by
inserting a Gaussian. On $\Re z=a=-3/2$,
$H_\tau(y)e^{-ay}$ is the Fourier integral of
$G_\pi(a+it)e^{(a+it-i\tau)^2}$ with kernel $e^{iyt}dt/(2\pi)$.
Insert $e^{-\delta y^2}$ into \eqref{lapinv}. Fubini and
the Gaussian integral give convolution of that continuous,
integrable function with
$(4\pi\delta)^{-1/2}\exp(-t^2/(4\delta))$ before division
by the exponential. Splitting into $|t|$ small and its
complement shows convergence at each argument. The bound
on $H_\tau$ gives dominated convergence on the other side.
In any dimension the product kernels likewise show that a
finite complex measure with zero Fourier transform convolves
to zero for every $\delta>0$. Pairing with continuous functions
of compact support and using uniform convergence of their
convolutions proves that the measure vanishes.

\topic{The density on the large line}
Apply \eqref{asproduct} to the right of \eqref{gaussid}.
The factors $2u_a$ convert the single-representation terms to
$2G_{\pi_a}(u_a)$, and each cross term becomes
\[
        (u_a+u_b)D_{\pi_a^*,\pi_b}(-u_a-u_b)
                      \qquad (a<b).
\]
Indeed $D_{\pi_a^*,\pi_b}=D_{\pi_b^*,\pi_a}$ by the
bilinear expression. All these products are holomorphic
in the box between $-2$ and $M_1$, by the singleton
continuation and removal of possible poles by the sums.
Polynomial bounds times the Gaussian permit moving all lines
to $M=M_1$ one at a time. Taking arbitrary real $x$ now gives
Fourier transforms of finite complex measures after cancellation
of $\exp(M\sum x_a)$. By uniqueness they agree.

At $s_a=M_1+i t_a$ all factors multiplying
$d\Omega_{\boldsymbol\pi}^{M_1}$ in \eqref{gaussid} at
$x=0$ are nonzero by absolute convergence on the right
and \eqref{edgelower}. Divide on compact subsets and use
\eqref{asproduct} once more. The result is
\begin{align}
 d\Omega^{M_1}_{\boldsymbol\pi}(t)
   &=(2\pi)^{-m} H_{\boldsymbol\pi}(s)\,dt,\label{density}\\
 H_{\boldsymbol\pi}(s)
   &=\prod_a\frac{G_{\pi_a}(s_a) A_-(\pi_a;s_a)}
                      {s_a R_{\pi_a}}\notag\\
   &\hspace{3mm}\cdot
      \prod_{a<b}
        \frac{D_{\pi_a^*,\pi_b}(-s_a-s_b)
                    D_{\pi_a,\pi_b^*}(s_a+s_b)}
             {D_{\pi_a,\pi_b}(s_a-s_b)
                    D_{\pi_b,\pi_a}(s_b-s_a)} .\label{densityH}
\end{align}
At coincident representations use $1/D_{\pi,\pi}(z)=
z/D^\circ_{\pi,\pi}(z)$ on the imaginary axis. The two
ordered differences in $\Delta_{\boldsymbol\pi}$ for each
equal pair are exactly what gives this prescription. The
density vanishes at collisions of equal representations, and the
measure has no additional singular term there.

\topic{Uniform moments on a small line}
Use \eqref{densityH} also for $s_a=\sigma+i t_a$ with
$\sigma=\alpha/20$ or $\alpha/10$. Define on the ordered
lists of total rank $q$
\begin{equation}\label{actualmeasure}
 d\lambda^\sigma_{i,q}(\boldsymbol\pi,t)=
 \frac{\epsilon_i(\boldsymbol\pi,s) H_{\boldsymbol\pi}(s)}
                         {m!(2\pi)^m}\,dt.
\end{equation}
The singletons here are the original functions on the small
line. By \eqref{edgelower} and the uniform upper bounds in
Proposition~\ref{polyedges} and Lemma~\ref{asbound}, the
absolute value of the density is at most
\[
   C_3 Q_{\boldsymbol\pi}(t)^{B_5}
       \prod_a |\epsilon_i(\pi_a,s_a)\gamma_{\pi_a}(s_a)|.
\]
Indeed all sum arguments stay a positive distance from zero,
the difference denominators are controlled on the imaginary
axis including zero, and $R_\pi$ has a polynomial lower bound.
The exponent $B_5$ depends only on $k,h$, since additional
fixed deletions on these lines contribute at most a fixed constant
per deleted place. For the inverse bounds one may first work
without the additional deletions, then insert the factors by
the strict local root bounds on $\Re s=1$.

Take a fixed integer $L$ so large that
$\kappa L\alpha/20>B_*+B_5+B_6+2$, where $B_6$ is an
exponent for the count in Proposition~\ref{polyedges},
taken once with just the field-dependent deletions. Require
$N\ge L$, $C_0/N<\lambda/2$ and $C_1/N<\alpha/25$ with
$C_1$ as below.
Use $L$ of the $N$ powers in \eqref{smalleps} for conductor
decay and the others for level decay. Thus the density
multiplied by $Q^{B_*}$ is bounded by
\[
 C_4 T^{-(N-L)q\sigma}
            Q_{\boldsymbol\pi}(t)^{-B_6-2}.
\]
Integration over the heights and summation over the representations
are finite by the count, for instance by splitting the
conductors into dyadic intervals. This proves
\eqref{recmoment} with $C_1=hL\alpha/10$, uniformly for both
choices. All exponents giving $L$ were independent of $N$.
In particular one can impose the inequalities on $C_1/N$
used at the earlier steps.

\topic{A simultaneous contour shift}
Finally insert \eqref{density} into \eqref{largeline}.
For each fixed list keep the differences $s_j-s_1$ fixed
and move the common real part from $M_1$ to $\sigma$.
The reciprocal pair factors are then constant on that
contour, including at coincidences. All other factors in
\[
     \epsilon_i(\boldsymbol\pi,s)
      H_{\boldsymbol\pi}(s) M_{i,F}(\boldsymbol\pi,s)
\]
are holomorphic in the shifting variable, with polynomial
growth in all heights for the fixed list, fixed class and
fixed polynomial. Indeed the singletons were continued beyond
$M_1$, the sum arguments avoid zero, and
Theorem~\ref{meancontinuation} applies on each common line.
To justify Fubini and the shift, first multiply by
$\exp(\delta\sum s_a^2)$ for $\delta>0$. Change real
coordinates to $t_1,t_2-t_1,\ldots,t_m-t_1$, with determinant
one, shift the first contour and integrate the differences.
The Gaussian makes the integrals absolutely convergent.
As $\delta\downarrow0$ the endpoint integrals converge by
dominated convergence. At $M_1$ use \eqref{largeTV} and
the mean bound, and at $\sigma$ use the moment just proved.
Both endpoint bounds are also summable over the lists.
This gives \eqref{smallrecover} with \eqref{actualmeasure},
completing the induction and the proof of
Theorem~\ref{recoverythm}.\hfill$\square$

\subsection{The mass estimate from short polynomials}\label{asaimean}
\sectionopening{In this subsection, we prove that $s_\Pi=L_\Pi(1)$ is positive for the members of the family of \S\ref{elliptic} (Lemma~\ref{signmass}), and that the bounds \eqref{shorttests} for polynomials of length at most $X^{1/2}$, which follow from \eqref{tracesplit} and \eqref{geotrunc}, together with the normalization \eqref{massscalar} of the weights give the mass bounds \eqref{weightmass} (Proposition~\ref{shortmass}). We also show that the hypotheses of Theorem~\ref{recoverythm} force distinct archimedean weights to be widely separated (Corollary~\ref{weightgap}).}

We derive the second inequality in \eqref{weightmass} from the
short part of the geometric bound. It needs neither the small-line
formula nor a zero-density estimate. First we check which sign is
regular. Write $q$ for the norm of a prime $v$ of $k^+$, omit all
primes below $\Sigma$, and use the family of \S\ref{elliptic}. Set
\[
     L_\Pi(s)= A_-(\Pi;(s-1)/2),\qquad s_\Pi=L_\Pi(1).
\]

\begin{lem}\label{signmass}
The function $L_\Pi$ is holomorphic at one and $s_\Pi>0$.
\end{lem}
\begin{proof}
Write $\eta$ for the quadratic idele class character of $k^+$
belonging to $k$, so that its component at every real place
is the sign. We use a unitary idele class character $\xi$ of
$k$ restricting to $\eta$, trivial on the diagonal positive
reals, constructed as follows. Choose a conjugation-invariant
open subgroup $U$ of the finite integral units of $k$, congruent
to one modulo $3$ and small enough that the finite part of
$\eta$ kills $U\cap\A_{k^+,f}^\times$. On the open subgroup
$k^\times\A_{k^+}^\times U k_\infty^\times$ prescribe
\[
       \xi(bxuz)=\eta(x)\prod_{v\mid\infty}z_v/|z_v|
\]
using one complex embedding over each real place.
If $bxuz=1$, then $b/\bar b$ is a unit congruent to one modulo
$3$, of modulus one at every embedding. Unless it is one, the
absolute norm of $b/\bar b-1$ is at most $2^{[k:\Q]}$ and is
divisible by $3^{[k:\Q]}$, a contradiction. Thus $b\in k^+$.
The finite part of $\eta$ is trivial on $bx$ and its infinite
part cancels the angular product, proving well-definedness.
The character is continuous by restriction to the open subgroup
$U k_\infty^\times$. Extend it to the whole idele group by
maximality, since when adjoining one generator one need only
extract a root in the circle if some positive power lies in
the old subgroup. The open subgroup still ensures continuity.

At all but finitely many places $L_\Pi(s)$ is the ordinary
positive Asai product for $\Pi\otimes\xi$. At a split pair
the two new scalars multiply to $1$, and at an inert prime
the scalar on the uniformizer upstairs is $-1$. This changes
precisely the odd terms in the inert logarithm of
\S\ref{asnorm}. The central character of $\Pi\otimes\xi$
on a real scalar $-1$ at one infinite place is $-1$, since
the weights of $\Pi$ are even and $N$ is odd. An ordinary
period over $\GL_N(k^+)\backslash\GL_N(\A_{k^+})$ modulo
positive scalar dilation therefore vanishes, by translating
by that scalar.

Use the partial-product argument of
\cite[proof of Lemma 5.2(4), pp.~28--30, (28)--(29)]{FL}
for this normalized cusp. The integral in (28) uses the
mirabolic Eisenstein series whose polar coefficient at one
is constant in the group variable by the Poisson formula
just above (28). Thus its residue is a multiple of the
vanishing period. Unfolding gives the partial positive Asai
function times the local integrals at the omitted places.
The argument following (29) permits data at each such
place for which the local integral is nonzero at one, or
has a pole there. In particular a pole of the partial function
would give a pole of the global integral for such data.
Consequently the partial function is regular. Restoring any
additional primes outside $\Sigma$ with the prescribed factors
of $L_\Pi$ cannot add a pole there, since all these roots have
modulus one by the temperedness assumption of \S\ref{elliptic}.

The identity
\[
    A_+(\Pi;(s-1)/2)L_\Pi(s)=D_{\Pi,\Pi}(s-1)
\]
follows from $\Pi^*=\Pi$ and the logarithms.
The right side has a simple pole by Lemma~\ref{pole}, and
the first factor on the left at most a simple pole by
Lemma~\ref{asbound} with $h=N$. Thus $L_\Pi(1)\ne0$. Its
absolutely convergent logarithm on the real interval $s>1$
is real, by the inverse-pair description, so $s_\Pi>0$.
\end{proof}

\begin{prop}\label{shortmass}
Suppose that on each such class the weights are nonnegative
and, uniformly for polynomials of length at most $X^{1/2}$,
\begin{equation}\label{shorttests}
 \left|\sum_{\Pi\in\mathcal F_i} w_\Pi F(x(\Pi))-
                \mathbb E_0 F\right|\ll\|F\|_{2,0}.
\end{equation}
Then $\sum_{\mathcal F_i} w_\Pi s_\Pi^b\ll_b1$ for every fixed
$b>0$. Equations \eqref{tracesplit} and \eqref{geotrunc}
for all ranks with $M$ sufficiently large imply
\eqref{shorttests}. If in addition
\begin{equation}\label{massscalar}
  w_\Pi s_\Pi=c_0 b_\Pi,\qquad
  b_\Pi\gg T^{-N(N-1)/4},\qquad b_\Pi>0,
\end{equation}
with $c_0$ independent of class and level, these geometric
bounds at unbounded inhabited levels imply \eqref{weightmass}.
\end{prop}
\begin{proof}
We may take $X$ sufficiently large. By the conductor calculation
in Lemma~\ref{localell} and the fixed archimedean type,
$C(\Pi)\ll X$. Write $\alpha_N=1/(N^2+1)$.
On the disk $|s-2|\le1+\alpha_N$ one has $|L_\Pi(s)|\ll X^B$
for a fixed $B$, by Lemmas~\ref{asbound} and~\ref{signmass}
and the maximum principle, applied where Lemma~\ref{signmass} makes
the function holomorphic, its possible singularity at $s=1$ being
removable there. The Euler product gives
$|L_\Pi(2)|\gg1$ and no zeros in $\Re s>1$. We claim
\begin{equation}\label{rightshift}
  s_\Pi\ll L_\Pi(1+1/\log X).
\end{equation}
As in Proposition~\ref{phasetest}, Jensen's bound gives
$O(\log X)$ zeros in a centered disk of radius $r$ with
$1+\alpha_N/3<r<1+2\alpha_N/3$, avoiding a zero on its
boundary. In $z=s-2$ divide out the factors
$r(z-z_j)/(r^2-\bar z_j z)$ to get $g$. The gradient of
$\log|g|$ is $O(\log X)$ on $|z|\le1$. Indeed apply the
Poisson formula to the nonnegative harmonic function
$\log(C X^B/|g|)$, whose central value is $O(\log X)$, and
differentiate the kernel, bounded with its derivatives on
this smaller disk. Along the segment in \eqref{rightshift}
each numerator modulus is nondecreasing and each denominator
has logarithmic derivative bounded by $1/(r-1)$ in modulus.
Integration over length $1/\log X$ gives \eqref{rightshift}.

Let $u=1+1/\log X$. For the model or actual traces put
\[
   Y_v=\begin{cases}
      |Z_{w,1}|^2-1&\text{if $v$ splits and $w$ lies above $v$},\\
      1-Z_{w,1}&\text{if $v$ is inert and $w$ lies above $v$},
   \end{cases}
\]
with $Z$ replaced by the actual trace in the latter application.
These are real, bounded in terms of $N$ and have model mean
zero by Lemma~\ref{gaussmom}. Each is a polynomial of length at
most $q^2$, since an inert prime has this norm upstairs.
By the local calculation of \S\ref{asnorm},
\[
     \log L_\Pi(u)
        =\sum_v q^{-u}(Y_v(\Pi)+\eta(v))+O(1)
        =\sum_v q^{-u}Y_v(\Pi)+O(1).
\]
In both equalities the terms of degree at least two in local
logarithms contribute $O_N(\sum_v q^{-2})$. For the second
equality use the holomorphy and nonvanishing of the incomplete
$L$-function of $\eta$ at one by Lemma~\ref{pole} in rank one.

For $y\ge2$, $\#\{v:q\le y\}\ll_k y/\log y$, with $v$ over the primes of $k^+$. Indeed each rational prime
lies under at most $[k^+:\Q]$ primes, and the rational primes
between $m$ and $2m$ divide $\binom{2m}{m}\le4^m$.
Summing their logarithms over dyadic intervals and separating
the primes below $\sqrt y$ gives the bound. It follows that
$\sum_{y<q\le y^2}q^{-1}\ll1$ uniformly for $y>1$, by partial
summation for $y\ge2$ and a finite bound otherwise.
For any fixed $\delta>0$, the tail $\sum_{q>X^\delta}q^{-u}$
is $O_\delta(1)$ by these intervals with
$y=X^{\delta 2^j}$, summing the factors $\exp(-\delta 2^j)$.

Form the blocks
\[
    B_j=b\sum_{X^{\delta 2^{-j-1}}<q\le X^{\delta 2^{-j}}}
                  q^{-u}Y_v,\qquad j=0,1,\dots .
\]
They are bounded in modulus by some $H=H(k,N,b)$ independent
of $\delta$ on both the model and the actual points.
For $K_j=K(j+1)$ let $P_j$ be the Taylor polynomial of
the exponential at zero of degree $K_j$. Choose $K$ large
enough that
\[
  |P_j(y)e^{-y}-1|\le e^{2H} H^{K_j+1}/(K_j+1)!
     \le 2^{-j-2}\qquad (|y|\le H,\ y\in\R).
\]
This is possible by the ratio of successive terms.
The polynomial $F=\prod_j P_j(B_j)$ has only finitely many
nonconstant factors and is positive and comparable to
$\exp(\sum_j B_j)$. Its length is at most
$X^{2\delta\sum_j K_j 2^{-j}}$ by multiplication of lengths.
Choose $\delta$ small enough, now fixed, to make the exponent
at most $1/2$.

By independence across $v$, centering and the uniform bound on
$Y_v$, we have
\[
 \|F\|_{2,0}^2\ll
       \prod_{q\le X^\delta}\mathbb E_0 e^{2b q^{-u}Y_v}
       \le\prod_v (1+C_{b,N} q^{-2})\ll1.
\]
Equations \eqref{rightshift} and \eqref{shorttests} give the
result since $s_\Pi^b\ll F(x(\Pi))$ and $\mathbb E_0 F\le
\|F\|_{2,0}$. The geometric bound suffices by $N/2<N-1$,
taking $M(N/2-1)>3N\mu_g/2$. Applied to $F=1$ it
gives total weight $1+o(1)$. With \eqref{massscalar} and
Lemma~\ref{signmass} this forces $c_0>0$. Take $b=2$ to
finish.
\end{proof}

\begin{cor}\label{weightgap}
Under the hypotheses of Theorem~\ref{recoverythm}, any two
distinct indices in the weight list at the same infinite
place satisfy
\[
                    |\ell-\ell'|>2M_2-1 .
\]
In particular a fixed list of weights does not admit the
hypotheses on arbitrarily far lines.
\end{cor}
\begin{proof}
For a character $\pi$ the function $G_\pi$ in
\eqref{lapinv} is meromorphic on the plane. Indeed
up to finitely many local factors $A_+(\pi^*;-z)$ is the
finite Hecke function of
$\pi^*|_{\A_{k^+}^\times}$ at $s=1-2z$ with prescribed
deletions. For our use it suffices that this equality hold
up to factors regular and nonzero at $s=-r$ for positive
integers $r$. To check this qualification, compare Euler
products away from ramification. At a split prime the factor
uses the product of the two values, and at an inert prime
it uses the value on the uniformizer downstairs. The finitely
many differing factors are made up of unitary characters or
zero roots and therefore have the required property.
At a place with ramified components the modified product
may indeed be missing a factor of the restricted character.

In fact $G_\pi$ has no pole even on the boundary $\Re z=M_2$.
For $\tau=0$ in the singleton calculation we have
\[
    e^{-M_2y}H_0(y)=\int e^{iyt}\,d\mu(t)
\]
for a finite complex measure, by the formula on $M_2$.
The left side decays exponentially as $y\to+\infty$ by
the formula on $-2$. Multiply by $e^{-iyt_0}$ and average
on $[0,Y]$. By dominated convergence of the averaged kernels
$\mu(\{t_0\})=0$ for all $t_0$. In \eqref{lapinv} put
$z=M_2-\varepsilon+it_0$ and multiply by $\varepsilon>0$.
The positive half of the integral tends to zero by the same
decay. For the negative half, Fubini gives the integral
against $\mu$ of $\varepsilon/(\varepsilon+i(t-t_0))$,
which tends to zero by dominated convergence. This excludes
a pole by meromorphicity. Inside the half-plane the absence
of poles follows from the recovery theorem.

Suppose a gap violates the inequality and set
$r=\max(1,|\ell-\ell'|)$. At that place take angular
exponent $j=-\ell-\ell'$ for unequal weights and $j=1-2\ell$
for repetitions. At each other complex place choose one
weight $a$ and take $j=(r\bmod 2)-2a$. All exponents have
parity $r$. They occur in a unitary Hecke character $\pi$
of $k$ trivial on positive scalar dilation. To see this let
$\Phi$ consist of the chosen complex embeddings, one per place.
On global units $u$ the product of the angular characters is
\[
 \left(\prod_{\tau\in\Phi}\tau(u)\right)^{r\bmod 2}
       \prod_{\tau\in\Phi}\tau(u/\bar u)^{(j_\tau-(r\bmod 2))/2},
\]
since $\prod_{\tau\in\Phi}|\tau(u)|=1$. This is an algebraic
unit in the normal closure, and all its conjugates have
absolute value one. Indeed composition with an embedding
maps $\Phi$ to a set of representatives for the conjugate
pairs. For $u\equiv1\bmod3$ this product is congruent to
one modulo $3$ and hence equals one by the norm argument
of Lemma~\ref{signmass}. Thus one may prescribe the angular
character, the trivial character on the finite principal
units modulo $3$, and triviality on $k^\times$, then extend
from the resulting open subgroup as in that lemma.

At $z_0=(1+r)/2\le M_2$ the numerator of $\gamma_\pi$ has
a pole for each weight $a$ with $|2a+j|\le r$, since
$|2a+j|\equiv r\bmod 2$ and the argument of $\Gamma_\C$
is $(|2a+j|-r)/2$. The denominator is regular and nonzero.
We have at least $[k^+:\Q]+1$ such poles counted with
multiplicity. In contrast $A_+(\pi^*;-z)$ has a zero of
order exactly $[k^+:\Q]$ at $z_0$. Indeed on $k^+$ each
infinite sign exponent has parity $r$, giving the factor
$\Gamma_\R(s+(r\bmod 2))$ with a simple pole at $s=-r$.
The completed function has a finite nonzero value there by
reflection to $1+r$ and absolute convergence, by
\cite[Definition 2.2.7, Corollary 2.3.13]{Zheng}; see also \cite[Theorem~11.7, pp.~63--64]{Oh9}.
The finite modifications were checked above. This leaves a
pole of $G_\pi$ at $z_0$, a contradiction.
\end{proof}

\subsection{Counting classes by the local matrix characters}\label{ellcount}
\sectionopening{In this subsection, we prove that the members of \S\ref{elliptic}, grouped by central character and local components on $\Sigma$, form $O(T^{N/2})$ nonempty classes (Proposition~\ref{classcount}); this is the bound on the number of classes required in \S\ref{weightroute} and used in Theorem~\ref{familyrigid}.}

\begin{prop}\label{classcount}
Take any collection of members as in \S\ref{elliptic}, partitioned
by equality of the central character and of the local components
on $\Sigma$. Assume $\Sigma_d$ and $\Sigma_f$ are stable under
conjugation and the levels $e_v$ are constant on conjugate pairs.
Then the number of nonempty classes is $O(T^{N/2})$. The implied
constant may depend on the field, the rank and the fixed sets and
bounds. The estimate also holds if a deep place is fixed by
conjugation.
\end{prop}
\begin{proof}
We first work locally with the notation of \S\ref{elliptic}, local
field $F$, residue cardinality $q$ and $K=K_0$.
An irreducible representation with the indicated elliptic character
contains an irreducible $K/K_e$-module $\tau$ with that character.
Indeed its $K_e$-invariants are $K$-stable and decompose under
this finite quotient. Every $K_{e-1}/K_e$-character of $\tau$
is elliptic, since the characters form one conjugacy orbit by
irreducibility.

\emph{Uniqueness up to unramified twist.}
If two such types at the same level intertwine under $g$, meaning
there is a nonzero map commuting with $h$ on one side and $ghg^{-1}$
on the other for all $h\in K\cap g^{-1}Kg$, then $g\in F^\times K$.
Indeed by row and column operations over the valuation ring one
reduces $g$ to diagonal form with nonincreasing exponents of
$\varpi$. For example clear a row and column at an entry of
least valuation and repeat. If the exponents drop after position
$a$, take the subgroup of $K_{e-1}$ with entries off the identity
only in the first $a$ rows and last $N-a$ columns. Conjugation by
the diagonal sends it into $K_e$. Averaging on this subgroup
forces a trivial restriction of some character in the source type.
As in Lemma~\ref{localell} the opposite rectangle of its matrix
would be zero, impossible. This proves the assertion.

Extend $\tau$ to $D=F^\times K$ by the central character of the
given representation. The compact induction from this extension
is irreducible and contains no other elliptic $K$-type at this
level. In fact in its model of functions $f(dg)=\tau(d)f(g)$
with finite support modulo $D$, evaluation at $g$ on any copy
of such a type intertwines that type with $\tau$ as above.
It must vanish off $D$. The space supported on $D$ is a single
copy of $\tau$ under right translation. A nonzero invariant
subspace contains a function nonzero at $1$ after translation.
Projecting onto the $\tau$-isotypic part leaves its value at $1$
unchanged by $K$-equivariance. The projection preserves the
subspace by averaging, or by passing to a finite quotient on the
span of the translates of this smooth vector under $K$. Hence
the subspace contains the whole copy and all its translates,
which span the induction. The original representation is a
quotient by sending the copy supported on $D$ to the given
copy and translating. This is well-defined since functions on
different left cosets are independent and translation on $D$
acts by the extension. Thus the quotient is an isomorphism.
Two extensions differ only by the scalar on a central uniformizer,
which can be adjusted by an unramified twist using an $N$-th
root. This proves the asserted uniqueness.

\emph{Counting the types.}
Set $j=\lfloor e/2\rfloor$ and $R=\mathcal O/\mathfrak p^j$.
Work in $K/K_e$ with bars on subgroups suppressed. Then
$H=K_{e-j}/K_e$ is the additive matrix group over $R$ via
$1+\varpi^{e-j}Y\mapsto Y$. Its characters are
\[
             Y\longmapsto\psi_R(\tr(BY)),\qquad B\in M_N(R),
\]
for any additive character $\psi_R$ nontrivial on
$\mathfrak p^{j-1}/\mathfrak p^j$. The pairing is perfect since
each nonzero ideal contains that subgroup, and the two sets
have equal size. Such characters exist by extending one from
the indicated subgroup. For each type counted above every
$B$ that occurs has irreducible reduction, by restriction to
$K_{e-1}/K_e$.

The matrices for a single type form a conjugacy orbit. For any
one of them a nonzero residue vector and its first $N-1$
iterates form a basis modulo the maximal ideal, since the
residue module is simple of dimension $N$. Lifting the vector
gives a cyclic basis over $R$ by the determinant criterion.
In this basis the matrix is determined by its characteristic
polynomial. Thus there are at most $q^{Nj}$ orbits. Moreover
the commuting algebra is $A=R[B]$, free of rank $N$, since
a commuting operator is determined by the image of the cyclic
vector. Reduction of $A$ modulo the maximal ideal of $R$
is a field, so an element not in $\mathfrak p A$ is a unit
by lifting the inverse through the nilpotent ideal.

Fix an orbit, its character at $B$, and its stabilizer $J$.
Then $J/K_j=A^\times$, by surjectivity of reduction from $K$,
and $[K_j:H]\le q^{N^2}$. The character space in the type is
an irreducible $J$-module with scalar $H$-action, and its
induction determines the type. Indeed the different translates
are the distinct character spaces in direct sum. A proper
submodule of one would give a proper submodule of the sum.
There are at most $[K_j:H]$ possible irreducible $K_j$-constituents
of such a space, since all occur in induction from the fixed
character to $K_j$, of this dimension. Two irreducible
$J$-modules sharing one constituent are twists of each other
by a character of $J/K_j$. The space of $K_j$-maps is
nonzero, the finite abelian quotient acts on it by conjugation,
and an eigenline gives the twisting isomorphism.
Thus there are $O(1)$ orbits under such twists and at most
$O(q^{Nj})$ modules for this $B$. The bound on the number
of local types is $O(q^{2Nj})=O(q^{Ne})$.

\emph{A self-conjugate deep place.}
Here $c$ is a nontrivial field involution and only types
invariant under conjugation followed by duality are possible,
by the uniqueness just proved. For any additive involution $\sigma$ on a free
$R$-module $D_0$ of fixed rank $m$, semilinear for $c$,
\[
    |\ker(1-\sigma)|\asymp|\ker(1+\sigma)|
                       \asymp q^{mj/2}.
\]
Indeed the image of $1+\sigma$ lies in the plus subgroup,
so the product of the two sizes is at least $|D_0|$.
The intersection is killed by $2$ and thus bounded independently
of $j$, giving the reverse inequality up to a constant.
Multiplication by a fixed nonzero integral element of trace
zero, obtained as $x-c(x)$, takes each subgroup to the other
and has bounded kernel. This proves the assertion even in
residue characteristic two.

On the matrices parametrizing characters of $H$, the
involution acts by $B\mapsto u c(B)$ for a unit $u\in R$
with $u c(u)=1$. In fact applying $c$ in the coordinates
of $H$ introduces a unit from the uniformizer, duality
introduces a minus sign, and $\psi_R\circ c$ differs from
$\psi_R$ by multiplication of its argument by a unit, by
the perfect pairing. Applying the operation twice gives
the formula for the norm of $u$. Hence the degree-$i$
characteristic coefficient of a stable orbit is fixed by
$x\mapsto u^i c(x)$. There are $O(q^{Nj/2})$ stable orbits.
For one of them choose $k_0\in K$ such that
$B=u k_0 c(B)k_0^{-1}$. Then
$\sigma(a)=k_0 c(a)k_0^{-1}$ preserves $A$ and is an
involution on it, since $k_0c(k_0)$ centralizes $B$
modulo $\mathfrak p^j$ and $A$ is commutative.

On the irreducible $J$-modules above this $B$, the operation
of conjugate duality followed by the indicated transport to
$B$ is compatible with the automorphism
$\nu\mapsto(\nu\circ\sigma)^{-1}$ of the character group
$D_1$ of $A^\times$. Indeed transport acts by $\sigma$ on the
quotient and taking duals inverts a twist. In a twist orbit
containing a fixed member, use that member as origin. The
fixed members are the kernel of one minus this automorphism
on a quotient of $D_1$ by a stable subgroup. This kernel has
size at most that on $D_1$ itself. On a finite abelian group
an endomorphism has kernel and cokernel of equal size, and
cokernels pass to quotients. The full kernel has size
\[
       \left|A^\times/\{a\sigma(a):a\in A^\times\}\right|
                           \ll q^{Nj/2}.
\]
Indeed there are $\gg q^{Nj/2}$ fixed units, by adding one
to the fixed additive subgroup in $\mathfrak p A$, which
has index at most $q^N$ in the full fixed subgroup.
Their squares are norms. The kernel of squaring has bounded
size because $(a-1)(a+1)=0$ in $A$ forces one factor divisible
by $\varpi^{j-\operatorname{ord}_F(2)}$ when
$j>\operatorname{ord}_F(2)$. Here valuations add up to
truncation, since every nonzero element of $A$ is a power
of $\varpi$ times a unit. Combining the two savings gives
$O(q^{Nj})\le O(q^{Ne/2})$ invariant local types.

\emph{Global count.}
For a split pair of deep places one local twist class determines
the opposite one by polarization. These and the preceding
self-conjugate counts therefore give $O(T^{N/2})$ possible
collections at the deep places. At the fixed places there
are boundedly many local possibilities modulo unramified twist
by the bounded-conductor argument for irreducible Weil modules
in the proof of Lemma~\ref{uniform} below. That argument works
over any fixed finite extension of $\Q_p$, replacing the
base valuation ring there by the valuation ring of the local
field. Local correspondence \cite[\S2.1, Theorem~1, and \S2.3.2]{Car}
identifies the parameters and preserves conductors, and
the supercuspidal hypothesis ensures a single irreducible
Weil module at each of these places.

A choice of the local twist classes fixes the central character
on all finite units, since the other finite places are unramified.
The archimedean character is given. Ratios of possible global
central characters thus factor through the ideal class group,
finite by \cite[Theorem~4.4]{MilANT}. For any such choice,
at each of the finitely many exceptional places there are
at most $N$ possible unramified twists of a representative,
since the $N$-th power of the twist on a uniformizer has
been specified. This proves the proposition.
\end{proof}

\subsection{From simultaneous weak restrictions to local information}\label{nillocal}
\sectionopening{In this subsection, we compare the local parameters of a unitary sum $\Pi$ over $k$ with those of its weak restrictions to $L$ and to the fixed fields of cyclic, respectively nilpotent, subgroups of $\Gal(M/k')$, at infinite and unramified places, on wild inertia, and for irreducible parameters of odd prime dimension. We prove that these comparisons give $W=V|_{L_w}$ at finite places, under the cyclic comparisons for irreducible $V$ of odd prime dimension prime to $[M_y:k_v]$ with zero monodromy, and under the nilpotent comparisons whenever the inertia image over $k'$ is abelian (Proposition~\ref{simstrong}); these local results enter \S\ref{diskapp}.}

Here we check the analytic conditions on a twist over the
middle field. We first prove a local comparison which uses
only weak restrictions to a specified list of intermediate
fields. We keep $k\subset L$ for the proposed induction,
take a finite Galois overfield $M/k$ containing $L$, and
allow $k\subset k'\subset L$ with $k'/k$ a tower of cyclic
extensions. Write $G=\Gal(M/k')$. We use these hypotheses
on a unitary sum $\Pi$ over $k$.
\begin{enumerate}
\item There is a weak isobaric restriction $B_L$ to $L$.
\item For every cyclic subgroup $C\le G$, including $1$,
there is a weak isobaric restriction $B_{M^C}$ to $M^C$.
\end{enumerate}
Call these the cyclic comparisons. In the nilpotent
comparisons allow every nilpotent subgroup in the second
condition. There is no normality requirement on such
subgroups. All the sums are unitary by Lemma~\ref{automatic}.
Put $B_{k'}=\res_{k'/k}\Pi$ by Theorem~\ref{cycthm}.
The comparison results of Lemma~\ref{ratlocal} and
Theorem~\ref{tamelocal} below depend only on cyclic transfer
and standard factor comparisons. In particular they can be
used here without assuming the induction under study.

Fix a place $y$ of $M$, its restriction $v$ to $k$, and
$w$ to $L$. Use compatible embeddings of the completions.
Write $V=\Pi_v$, $W=(B_L)_w$ for local parameters and
$D$ for the decomposition group of $y$ over $k'$. We
write $V|_E$ for local restriction to a field $E$ in an
algebraic closure of $k_v$. In particular all the comparisons
below are between parameters over the same local field.

\begin{lem}\label{cycprobe}
Assume the cyclic comparisons.
\begin{enumerate}
\item At infinite places $W=V|_{L_w}$ if $k$ is totally
imaginary. At a finite place where $D$ is cyclic the standard
factors of $W$ and $V|_{L_w}$ agree whenever $V$ is unramified.
In this case $W=V|_{L_w}$.
\item At a finite place the standard factors of $V$ and $W$
agree upon restriction to $M_y$, also for the duals, and
these comparisons persist after further restriction through
cyclic towers and twisting by finite local characters.
\item The restrictions of $V$ and $W$ to the wild inertia
of $M_y$, together with the $\SL_2$ factor, agree.
If $V$ has zero monodromy and bounded Weil image, then
so does $W$. In all cases
\begin{equation}\label{cpconduct}
        a(W)=e(w/v)a(V)+O_{M_y/k_v}(\dim V).
\end{equation}
\end{enumerate}
\end{lem}
\begin{proof}
For each $F=k',L$ put $G_F=\Gal(M/F)$. There are integers
$m>0,n_C$ (depending on $F$) such that
\[
    m\one_{G_F}=\sum_C n_C\Ind_C^{G_F}\one ,
\]
where $C$ runs over representatives of conjugacy classes of
cyclic subgroups. Indeed the permutation characters on the
right evaluated at generators of these subgroups give an
integer triangular matrix when ordered by decreasing subgroup
order. The entries count fixed cosets and the diagonal is
positive. Since values depend only on the conjugacy class
of the generated subgroup, solve over $\Q$ and clear denominators.
Consequently
\begin{equation}\label{artinprobe}
       m B_F\ \sim\ \sum_C n_C\ind_{M^C/F} B_{M^C}
\end{equation}
at almost all places. There each local parameter on the
right before induction is the appropriate restriction
of $\Pi$, so the claim is the projection formula.

Move negative terms to the other side. Lemma~\ref{ratlocal}
applies to these two sums of formal inductions, as does the
multiplicity comparison in the first paragraph of
Theorem~\ref{tamelocal}. Indeed the proof of the lemma uses
the product of the standard functions of each side's sources
and their twists by norm pullbacks. Both lists of sources
remain available after cyclic extension by factoring the
corresponding tensor products of fields. Thus the same proof
works with either or both sides given by formal inductions.
In particular we can restrict this local comparison to any
tower of cyclic local extensions, using the globalization
in Lemma~\ref{ratlocal}.

For $F$ as above let $u$ be the place below $y$ and
$D_F=D\cap G_F$. Divide the right hand side of
\eqref{artinprobe} at $u$ by $m$, in the rational vector
space on local irreducible parameters, and denote it by
$\mathcal U_F$. For
$J\le D_F$ cyclic, or nilpotent when the nilpotent comparisons
are available, set
\[
       U_J=(B_{M^J})_{y|_{M^J}} .
\]
Its local field is $M_y^J$, since $J$ fixes $y$. Then
\begin{equation}\label{UJ}
                \mathcal U_F|_{M_y^J}=U_J .
\end{equation}
To check this, for $gC\in G_F/C$ put $J_g=J\cap gCg^{-1}$.
The summand after restriction indexed by the $J$-orbit of
$gC$ is the induction from $M_y^{J_g}$ of the corresponding
conjugate parameter restricted there. This follows by grouping
the cosets first under $D_F$ and then under $J$, precisely
as in the local decomposition of Lemma~\ref{tag}.

The conjugate global sum on $M^{gCg^{-1}}$ and $B_{M^J}$
both have strong restrictions to $M^{J_g}$ agreeing there
by weak uniqueness. Indeed the first extension is cyclic,
the second is reached through cyclic steps. For the latter
fact every subgroup of a finite nilpotent group lies in a
chain of cyclic normal steps up to the group. A proper
subgroup is strictly contained in its normalizer, by the
first term of the upper central series not contained in
the subgroup, so enlarge by a prime-order subgroup of the
normalizer quotient and iterate. Thus each orbit contributes
$U_J$ tensored with its permutation representation. The
permutation identity restricted to $J$ now gives \eqref{UJ}.

At an infinite place over a totally imaginary field all
completions are complex. Take $J=1$ and use the archimedean
comparison in \eqref{artinprobe} for both $F$. At finite
places $M_y/F_u$ is Galois with solvable group, since the
wild subgroup is a $p$-group with cyclic tame inertia
quotient and cyclic residue quotient, as recalled in
Theorem~\ref{tamelocal}. Thus it is reached by a tower of
cyclic extensions. Again taking $J=1$ shows that both $V$
and $W$ have the required standard factor comparisons to
$U_1$ after restriction to $M_y$, proving part two.
If $D$ is cyclic, take $J=D$ over $k'$ first. For
unramified $V$ its standard polynomial has full degree
$\dim V$, so the equality of standard factors forces $U_D$
unramified with the same eigenvalues as the restriction
of $V$. Since $D_L\le D$, restriction gives $U_{D_L}$
by cyclic transfer and uniqueness. Apply the same full
degree argument over $L$ to obtain part one.

Choose a finite Galois extension $E/k_v$ containing $M_y$
and killing the inertia actions of both Weil representations.
Such an extension exists because inertia has finite image,
so its kernel contains the intersection of inertia with
some open normal subgroup of the absolute Galois group.
For every cyclic subgroup $C$ of the wild subgroup of
$\Gal(E/M_y)$, the extension $E^C/M_y$ is reached through
cyclic steps. Indeed ascend from $C$ to the wild subgroup
by the nilpotent argument above, then use the cyclic tame
and residue quotients. Over $E^C$ both local parameters
have cyclic inertia image, since inertia acts through the
subgroup $C$. Each irreducible Weil constituent with abelian
inertia image is induced from a character of an unramified
extension, by the eigenspace argument of
Theorem~\ref{tamelocal}.

Thus the comparisons in part two,
over this field and its unramified extensions, identify
every block with its $\SL_2$ degree by the multiplicity
argument of that theorem. Every element of the wild inertia
of $M_y$ has image in such a cyclic $C$, proving the trace
identity there with the $\SL_2$ factor. Character orthogonality
on the finite inertia quotient and the distinct highest
powers in the $\SL_2$ characters prove the claimed equality.
In particular the monodromy operators have the same block
sizes. Thus zero monodromy on $V$ gives zero monodromy on $W$.
If also $V$ has bounded image, all Frobenius eigenvalues
over $E$ have modulus one by the comparison for $C=1$. The Weil action of
$W$ on restriction to $E$ is therefore bounded by
Frobenius semisimplicity. Boundedness descends by finite
index.

Fix $x_0>0$ above the last upper ramification break of
$M_y/k_v$. For $x>x_0$ the group $G_{k_v}^x$ belongs to
the wild inertia of $M_y$ by \eqref{herb9}. We have just
proved that
\[
               \dim W^{G_{k_v}^x}=\dim V^{G_{k_v}^x}.
\]
By \eqref{herb9} below, $G_{k_v}^x$ here is the upper
group of $L_w$ at index $\psi_{L_w/k_v}(x)$. On this ray
that function is affine of slope $e(w/v)$, by the ratio
of the final slopes for the Galois extensions $M_y/k_v$
and $M_y/L_w$. In \eqref{artform} the bounded initial
intervals and the inertia terms contribute $O_{M_y/k_v}(\dim V)$.
Changing variables on the ray proves \eqref{cpconduct}.
\end{proof}

\begin{lem}\label{primeprobe}
Let $V$ be an irreducible local Weil representation of odd
prime dimension $N$ and $W$ a parameter of the same dimension
and determinant. Let $Q/F$ be a finite Galois extension of
nonarchimedean local fields of characteristic zero and degree
prime to $N$.
Suppose the standard local factors agree after restriction
to $Q$, further restriction along any local cyclic tower,
and twisting by arbitrary finite characters at its top.
Then $W=V$.
\end{lem}
\begin{proof}
Restriction to $Q$ preserves irreducibility of $V$, as does
restriction along any cyclic tower with degrees prime to $N$.
Indeed for one cyclic step the isotypic spaces are permuted
transitively. Their number divides both $N$ and the index,
and multiplicity is one by choosing an intertwiner on a
simple factor for a generator and an eigenline of the remaining
operator on the multiplicity space. Its translates must span
by irreducibility. Every local Galois extension is reached
by such cyclic steps if its degree is prime to $N$.

We claim that for an irreducible Weil module of this dimension
over $Q$ some Galois extension $R/Q$ of degree prime to $N$
makes it induced from a character along cyclic steps. An
unramified twist makes the image finite, since a positive
power of a Frobenius lift acts by scalars, as in
Theorem~\ref{upgradeT}. Work with this finite image. If there
is a nontrivial decomposition into permuted subspaces, it
consists of $N$ lines. The solvable permutation group is a
subgroup of the affine group on $\mathbb F_N$ containing the
translations. Indeed a minimal nontrivial normal subgroup
is abelian by solvability, transitive since its orbits have
equal size and the degree is prime, and acts freely since an
element fixing one point fixes them all. Thus it is regular
cyclic of order $N$ and its normalizer is the affine group.
Take $R$ corresponding to the quotient by the translations,
of degree dividing $N-1$. The restricted representation is
induced from a line stabilizer of cyclic index $N$.

We may now assume that the representation is primitive.
Let $J$ be the projective image and $P$ the projective wild
inertia, of residue characteristic $p$. If $P=1$,
Theorem~\ref{tamelocal} gives induction from a character of
an unramified extension, contradicting primitivity.
Set $Z=Z(P)[p]$, nonzero by the class equation. Commutators
of lifts of $Z$ define an alternating bilinear pairing into
$\mu_p$, as commutators are scalar and $p$-th powers of lifts
are scalar. There is no nonzero $J$-stable totally isotropic
subgroup. Its commuting lifts would give a permuted eigenspace
decomposition with at least two spaces, since some lift is
nonscalar. In particular the radical is zero. Each commutator
has determinant one, so $p=N$. The lifts are linearly independent
in the matrix algebra since conjugation by $Z$ acts on them
by distinct characters by nondegeneracy. Thus $|Z|\le N^2$,
forcing $Z$ to be a symplectic plane over $\mathbb F_N$.
The lifts span the full matrix algebra. Any projective
centralizer acts on these lifts by a character, which can
be removed by a lift of $Z$, leaving a scalar. In particular
$P=Z$ and $S=J/P$ embeds in $\SL_2(\mathbb F_N)$, acting
irreducibly since every line is isotropic.

Its cyclic normal tame inertia $T_0$ has order prime to $N$
and cyclic quotient. If $T_0$ is central, $S$ is abelian
and a nontrivial $N$-part would have a nonzero proper space
of fixed vectors, stable under $S$. Indeed elements of
$N$-power order are unipotent, and two commuting ones have
a common fixed line if either is nonidentity. If $T_0$ is
noncentral, $S$ preserves the unordered pair of eigenlines
of a generator over the algebraic closure. The subgroup
preserving both lines has order prime to $N$, being finite
diagonal, and index at most two. Thus $N\nmid |S|$ in both
cases, using oddness.

Take the field $R$ corresponding to the quotient $S$.
The representation on $R$ is still irreducible and the
preimage of any line in $P$ is abelian of cyclic index $N$
in the finite image there. An eigenline for this abelian
subgroup gives induction by dimension and adjunction.
This proves the claim, including after the unramified twist
is restored.

Write $V|_R=\Ind_{W_{E}}^{W_R}\xi$ for the resulting cyclic
tower. We may twist by $\xi^{-1}$ over $E$ since an
unramified twist merely translates the standard factors.
The factor of $V|_E\otimes\xi^{-1}$ has a pole at zero,
and hence so does the one with $W$. This gives a nonzero
map from $\xi$ to the monodromy kernel on $E$, by taking
Frobenius fixed vectors on the inertia invariants.
Adjunction gives a nonzero map from $V|_R$ to the monodromy
kernel of $W|_R$. By dimension this is an isomorphism and
there is no monodromy. Descend first to $Q$, then to $F$.
At each stage two extensions of an irreducible module over
a normal subgroup differ by a character of the quotient,
by Schur's lemma on the intertwiner line. The determinants
make its $N$-th power trivial, and the index is prime to $N$.
This proves the assertion.
\end{proof}

In particular a given weak induction in Lemma~\ref{ratlocal}
is strong at a finite place if either parameter is an
irreducible Weil module of odd prime dimension. This follows
by taking $Q=F$ in Lemma~\ref{primeprobe}, using the tower
comparisons in Lemma~\ref{ratlocal}. An irreducible Weil module
here means a single block with zero monodromy.

\begin{prop}\label{simstrong}
With the cyclic comparisons, $W=V|_{L_w}$ at a finite place if
$V$ is irreducible of odd prime dimension $N$ prime to
$[M_y:k_v]$ and has zero monodromy. With the nilpotent
comparisons the same equality holds in arbitrary dimension if
the restriction of $V$ to the completion of $k'$ has abelian
inertia image. This includes all tame $V$.
In particular the nilpotent comparisons give a strong
restriction to $L$ for the family of \S\ref{elliptic}
whenever $N>[M:k]$, and without this inequality if
$\Sigma_f$ is empty.
\end{prop}
\begin{proof}
In the first case $V|_{M_y}$ is irreducible by the proof of
Lemma~\ref{primeprobe}, hence so is $V|_{L_w}$.
The determinants of $W$ and $V|_{L_w}$ agree by rank-one
uniqueness applied to the central character and the norm
pullback. Now use Lemmas~\ref{cycprobe} and~\ref{primeprobe}
with $Q=M_y$ over $L_w$.

For the second assertion let $I$ be inertia over the completion
of $k'$, $Q_0$ its closed commutator subgroup and $P$ the
image of $Q_0$ in $D$. The group $Q_0$ is pro-$p$, since it
lies in wild inertia by cyclicity of the finite tame inertia
quotients. Use $\mathcal U=\mathcal U_{k'}$ from
\eqref{artinprobe}. Work with the Weil group times $\SL_2(\C)$,
the latter factor recording the monodromy blocks.
Every irreducible Weil module trivial on $Q_0$ has abelian
inertia image and hence is induced from a character along
an unramified extension as above. By Theorem~\ref{tamelocal}
applied to the two sides of \eqref{artinprobe}, the sum of
these blocks of $\mathcal U$, with rational multiplicities,
equals the restriction of $V$ to the completion of $k'$.
Thus the dimension of the $Q_0$-invariants is the full dimension
of $\mathcal U$. By \eqref{UJ} with $J=P$ its restriction to
the inverse image of $P$ is an actual representation. Hence
$Q_0$ acts trivially there and, by \eqref{UJ}, its intersection
with the domain of each $U_J$ acts trivially on $U_J$.

We claim that the trace of $\mathcal U$ is constant on cosets
of $Q_0$, for each fixed argument in $\SL_2$.
Let $g,g'$ be the images in $D$ of two Weil elements differing
by $Q_0$, so they coincide modulo $P$. Write each as
the product of its commuting $p$-part and prime-to-$p$ part,
where $p$ is the residue characteristic. The latter parts
have the same image and are conjugate by $P$.

For this last assertion, two prime-to-$p$ lifts of a generator
of order $m$ both have order $m$, since the kernel is a
$p$-group. Induct on $|P|$, reducing modulo the nonzero
characteristic elementary subgroup $Z(P)[p]$ when $P\ne1$.
After conjugation the lifts are $a$ and $u a$, with $u$
in this elementary subgroup written additively. The affine
map $x\mapsto u+axa^{-1}$ on it has $m$-th power the identity.
The average of the $m$ iterates of zero exists in characteristic
$p$ and is a fixed point, giving the required conjugation.

Lift the conjugating element to $Q_0$ and conjugate
one of the Weil elements accordingly. This does not change its
trace or coset. The two $p$-parts now generate a $p$-group,
since their images modulo $P$ generate the same cyclic
$p$-group. They both commute with the common prime-to-$p$
part. Hence both images lie in one nilpotent subgroup $J$.
In $U_J$ the two Weil elements act identically by the
triviality just proved on $Q_0$. This proves the claim.

Averaging the trace over $Q_0$ therefore leaves it
unchanged. But averaging inserts the projector onto the
$Q_0$-invariants. Thus $\mathcal U$ equals its invariant part in the rational
representation group. Here and in the following restriction
argument traces determine semisimple representations. To see this,
separate the $\SL_2$ characters by their highest
powers on the diagonal torus. For the finitely many irreducible
Weil modules in one coefficient take a common positive power
of Frobenius acting as a scalar on each, by finiteness of
inertia and Schur's lemma. Translating by its powers separates
the distinct scalars by a Vandermonde matrix. Within each
scalar class an unramified twist then makes all images finite,
and character orthogonality applies.

Finally $\mathcal U|_{L_w}=\mathcal U_L$ because their
restrictions to the inverse images of all cyclic subgroups of
$D_L$ agree by \eqref{UJ}, hence they have the same trace
everywhere. Applying the same multiplicity comparison over
$L$, all the blocks of $V|_{L_w}$ with abelian inertia occur in
$W$ with the prescribed multiplicities. Their sum has the full
dimension, proving the second assertion. The family in
\S\ref{elliptic} is unramified or supercuspidal at every
finite place. Thus the two assertions and the infinite
place comparison in Lemma~\ref{cycprobe} suffice when
$N>[M:k]$.

For the refinement at the deep places, the compact induction
in the proof of Proposition~\ref{classcount} is fixed by the
unramified twist of order $N$, since every determinant in
$k_v^\times\GL_N(\mathcal O_v)$ has valuation divisible by
$N$. By local twist compatibility \cite[\S2.1, Theorem~1]{Car}
the irreducible Weil module has this same self-twist. An
intertwining automorphism commutes with inertia and has
its eigenvalues permuted by a primitive $N$-th root under
Frobenius. Its $N$-th power is scalar by Schur's lemma, so
it has $N$ distinct eigenlines. Inertia acts diagonally on
these lines. Thus the second assertion covers every deep
place without a size restriction.
\end{proof}

\subsection{The analytic criterion for the transferred members}\label{diskapp}
\sectionopening{In this subsection, we prove that every member of the family of \S\ref{elliptic} satisfying the cyclic comparisons of \S\ref{nillocal} satisfies the first condition of Proposition~\ref{phasetest} (Proposition~\ref{gooddisk}). We deduce that, for $\Delta=Ib-A$ satisfying the summability estimate of \S\ref{rigid}, geometric expansions as in \S\ref{recovery} together with enough members having these comparisons make $\Delta$ vanish at all powers of almost every prime (Theorem~\ref{familyrigid}); the first assumption of this theorem is verified for the prescribed full families occurring at unbounded levels in Theorem~\ref{spectmass}.}

Keep $k\subset k'\subset L\subset M$ as in \S\ref{nillocal},
now with $k$ CM. Fix a unitary cusp $b$ of rank $r$ over $L$
and a unitary sum $A$ over $k$, possibly empty. Let
$d=Ib$ as in \S\ref{rigid}, $D=r[L:k]$ and $D_A=\rk A$.
In the products $G_{f,t}$ of Proposition~\ref{phasetest}
use a finite set $\Sigma'$ containing $\Sigma$, all places
over the rational primes below the ramification of $M/k$,
$b$ and $A$, and any additional fixed omissions. Here
$\Sigma$ is still the set of the family in \S\ref{elliptic}.
The extra omissions only set the corresponding coefficients
of the Hecke polynomials to zero. Let $P$ contain the rational
primes below $\Sigma'$.

\begin{prop}\label{gooddisk}
For every member $\Pi$ of that family satisfying the cyclic
comparisons, the first condition of Proposition~\ref{phasetest}
holds, uniformly for large levels at fixed $N$. One may use
$B=2\max(D,D_A)$ independently of $N$. More precisely the
products are entire and, for $f=d,A$ and every positive
integer $m$, satisfy
\[
   |G_{f,\Pi}(u)|\ll_{m,N}
        X^{m D_f}(1+|u|)^{mN[k:\Q]D_f}\qquad(\Re u\ge-m)
\]
with $D_d=D$. The implied constants also depend on the fixed
fields, local specifications, $b,A$ and omissions.
\end{prop}
\begin{proof}
We give the argument for $d$. The same proof with $L=k$
and identity restriction works separately for each constituent
of $A$, and one multiplies the bounds. By Lemma~\ref{cycprobe}
the local parameters of $B_L$ have the desired unramified
values everywhere outside $\Sigma'$ since there $D$ in the
notation of \S\ref{nillocal} is a cyclic decomposition group.
Thus, with $s=1/2+u$,
\[
       G_{d,\Pi}(u)=L^{\Sigma'}(s,B_L\times b)
\]
by the induction and tensor formulas. We omit all places over
$\Sigma'$ in this equation. In particular the exceptional
set is independent of the member, even though the weak
comparisons were allowed their own exceptional sets.

At every finite place the family parameter has zero monodromy
and bounded Weil image. This follows outside $\Sigma$ by
temperedness and at $\Sigma$ by supercuspidality, since a power
of Frobenius is scalar and the determinant is unitary.
Lemma~\ref{cycprobe} proves the same for $B_L$. Thus the roots
of each omitted pair factor have moduli at most
$q_w^{1/2-\delta}$ for a fixed $\delta>0$. Indeed the tempered
blocks of the fixed representation $b_w$ have real twists
strictly between $-1/2$ and $1/2$ by
\cite[\S3.1, pp.~9--10]{BB}. Tensoring a tempered block with
a bounded Weil representation preserves temperedness, so the
roots before these twists have modulus at most one. This
proves the required bound for the restored factors $H_{d,\Pi}$
after shifting by $1/2$. Each $Q_j$ is one of the fixed
$q_w$ and the number of roots per place is at most $rN$.

No constituent of $B_L$ can be an imaginary norm twist of
$b^\vee$ for sufficiently large $T$. To see this, choose a
place of maximal $e_v$ in the nonempty fixed set $\Sigma_d$.
Then $e_v\to\infty$. Choose $w$ above it and choose a fixed
upper index $x$ above all the finitely many overfield breaks
in the proof of Lemma~\ref{cycprobe} and so large that
$G_{k_v}^x$ acts trivially on $b_w$ for each such choice.
For $e_v-1>x$, Lemma~\ref{localell} gives
$V^{G_{k_v}^x}=0$, so also $W^{G_{k_v}^x}=0$ by that
proof. This excludes any such constituent, since an
unramified twist does not affect the inertia action.

The complete functional equation is therefore pole-free by
\cite[(3.8)]{HT}, applied to each cuspidal pair after removing
and then restoring imaginary norm twists. In particular
the finite and incomplete functions are entire, since the
reciprocal gamma factors and the deleted Euler polynomials
are entire. The archimedean gamma product $\Gamma_d(u)$ is
fixed by the infinite place comparison in Lemma~\ref{cycprobe}.
For each complex place and each angular weight $2\ell$ of
$\Pi$ and character $(j,\nu)$ of $b$ in the notation of
\eqref{complexexponent}, its factor is
\[
        \Gamma_\C(1/2+u+\nu+|2\ell+j|/2)
\]
by \cite[Theorem 5, (4.6)--(4.8), pp.~406, 408]{Kn} and \cite[\S3.2]{Cog}. There are
$Nr[L:\Q]/2$ such factors.

The finite conductor including the field factor satisfies
\[
 \mathfrak q=|\operatorname{disc} L|^{Nr}
        \prod_{w<\infty}q_w^{a((B_L)_w\otimes b_w)}
                   \ll X^D .
\]
In fact $a(W\otimes b_w)\le r a(W)+N a(b_w)$ by
\eqref{artform}, since the tensor product of invariant
spaces is contained in the invariant space of the tensor
product, also for the monodromy kernels. Use \eqref{cpconduct}
at the fixed finite set of exceptional places, with
$a(V)=Ne_v$ at the deep places, and sum using
$\sum_{w\mid v} e(w/v) f(w/v)=[L:k]$. At all other places
both factors are unramified. This proves the bound.

If the root number is $e^{i\theta}$, on the central line
the functional equation reads
$\Lambda(1/2+iy)=e^{i\theta}\ol{\Lambda(1/2+iy)}$
for the completion including $\mathfrak q^{s/2}$. Therefore
the phase in Proposition~\ref{phasetest} can be taken to be
$y(\log\mathfrak q)/2-\theta/2$. This uses the gamma product
for $d$ independently of that for $A$.

On $\Re u\ge1$ the full finite product is bounded uniformly.
At the retained primes use the strict standard bound for the
fixed $b$ in \cite[(3.2)--(3.3)]{HT} and the unitary Satake
roots of the family. The omitted factors were bounded above.
On the line $\Re u=-m$ reflect by the functional equation
to $m+i\Im u$ in absolute value. The conductor contributes
$\mathfrak q^m$, and each quotient of complex gamma factors
contributes $O_m((1+|u|)^{2m})$ by the recurrence
\cite[(5.5.1)]{DLMF}. This holds even at a pole of a
denominator by continuation. Deleting the exceptional factors
contributes a bounded amount throughout the strip. For the
interior divide by $(m+2+u)^{mN[k:\Q]D}$ and apply the
strip maximum principle as in Proposition~\ref{polyedges},
using finite order for each member. This gives the claimed
estimate. Taking $m=2$ covers a neighborhood of the whole
closed disk. For the empty sum the product is one and the
phase is zero.
\end{proof}

\begin{thm}[Rigidity from the geometric expansion]\label{familyrigid}
Suppose $\Delta=Ib-A$ satisfies \eqref{gain}. Make the
following assumptions for the fields, cusp $b$ and sum $A$ of
\S\ref{diskapp}.
\begin{enumerate}
\item For each sufficiently large fixed $h$, there are
arbitrarily large odd primes $N$ with families and geometric
expansions as in \S\ref{recovery}, with the constants and
order of choices there. Use the classes of
Proposition~\ref{classcount}, and suppose the weights in the
expansion satisfy \eqref{massscalar}.
\item For the same family, at unbounded levels $T$, at least
$\delta T^{N(N+1)/4}$ distinct members satisfy the cyclic
comparisons of \S\ref{nillocal}, for some $\delta>0$ fixed
after the family has been chosen.
\end{enumerate}
Then $\Delta$ vanishes at all powers of almost every prime.
Equivalently $A$ is the weak induction of $b$.
\end{thm}
\begin{proof}
Suppose there are infinitely many differing primes. Fix
$\beta$ as in \eqref{gain}, decreasing it if necessary.
Proposition~\ref{gooddisk} gives a disk exponent $B$ before
the rank is chosen. Choose $R$ as in
Proposition~\ref{phasetest}, then an integer $a\ge2R$ large
enough for $h=2a+1$ to be in the hypothesis and
$\sigma=1/(20(h^2+1))<2\beta$. Choose $N$ large enough for
Theorem~\ref{recoverythm} with $B_0=1$, for $C_1<N\sigma$
and for Proposition~\ref{lowrankmass} with length exponent
$a$. All these choices precede the choice of the two lines,
which can now be taken sufficiently far right for those
results and for Proposition~\ref{shortmass}. The weights at
infinity, the exceptional sets and $\delta$ can be fixed next.
Here the hypothesis on the lines means that we can meet
these lower bounds with the same family for the two lines.

For each class taking $F=1$ in \eqref{tracesplit}
and \eqref{geotrunc} gives total mass $1+o(1)$, uniformly.
By Lemma~\ref{signmass} and \eqref{massscalar} all the
weights lie on a common ray independent of the level.
This ray must be the positive real ray, since the class
masses tend to one along inhabited levels. Now apply
Proposition~\ref{shortmass} to obtain \eqref{weightmass}.
Proposition~\ref{classcount} supplies the class bound, so
the counting argument in \S\ref{weightroute} gives a class
with mass bounded below on the members in part two.

Fix $v_0$ above a rational prime outside $P$ and $m_0\ge1$
with $\Delta_{v_0}(m_0)\ne0$, and take $n_0=q_{v_0}^{m_0}$.
The bound \eqref{traceball} applies to the entire group of
terms at this norm. Theorem~\ref{recoverythm} supplies the
small-rank integrals and \eqref{condmoment}. Thus
Propositions~\ref{lowrankmass} and~\ref{corr} give precisely
the moment comparisons and \eqref{integralmean} for the
coefficients with the fixed omissions of \S\ref{diskapp}.
In applying them assign coefficient zero to the additional
omissions, retaining the original model and measures.
The quadratic polynomials have length at most $X^{2R}\le X^a$.
All required fixed monomials at $n_0$ also lie in range
eventually. Proposition~\ref{weighted} now gives the second
condition of Proposition~\ref{phasetest} for two members
satisfying the first, a contradiction.
Equality at every power outside finitely many places gives
the required equality of local polynomials by
\eqref{pol}.
\end{proof}

\section{A geometric expansion and the lower-rank measures}\label{rationalorbits}
\sectionopening{In this section, we expand the Whittaker coefficient of a theta series by rational orbits (Theorem~\ref{geomW}) and bound its terms of positive rank (Proposition~\ref{geosize}), pass from trace monomials to arbitrary Hecke polynomials (Corollary~\ref{lifttrace}), reduce the common measures in \eqref{largeline} to a variation bound and a comparison at one place (Proposition~\ref{measurecriterion}), and prove the variation bound (Theorem~\ref{TVproof}).}

\subsection{A geometric expansion by rational orbits}\label{geomorbits}
\sectionopening{In this subsection, we unfold the Whittaker coefficient $\mathcal W(\Phi)$ of the theta series \eqref{thetaW} on the symmetric space $S=\{s:s\bar s=1\}$ by rational orbits, identifying the rank-zero term $E_0(\Phi)$ and the terms \eqref{geomWE} of positive rank (Theorem~\ref{geomW}), and we bound the terms of positive rank in terms of the size and support of the test function (Proposition~\ref{geosize}). No spectral formula is used; the test functions are constructed in Proposition~\ref{adelictests}.}

We now prove the geometric part of the construction of
the expansion in \S\ref{recovery}. The
identification of the lower-rank terms rests on the local
identity of Corollary~\ref{verifiedshell}, whose proof in
\S\S\ref{singlevector}--\ref{gammaaverage} uses the results listed in
\S\ref{familyroute}. The test function is specified by
bounds at finite and infinite places.

Throughout, $N$ is odd and $k$ is a CM field.
Write $F=k^+$, let a bar denote the involution of $k/F$, and
let $U_j$ be the upper unitriangular group of size $j$.
Use the symmetric space and action
\[
 S=\{s\in\GL_N:s\bar s=1\},\qquad s\cdot x=x^{-1}s\bar x
\]
over $F$, with matrices over $k$ on rational points and over
$\A_k$ on adelic points. Conjugation is entrywise. In
particular the stabilizer of $1$ is $\GL_N$ over $F$. Write
$k^1=\{z\in k^\times:z\bar z=1\}$. Choose a nontrivial additive
character $\psi$ of $\A_k/k$ trivial on $\A_F$. One may multiply
the argument of the standard trace character by a nonzero
element of $k$ of relative trace zero. Then
$\psi(\bar x)=\psi(x)^{-1}$. Put
\[
 \chi_j(u)=\psi\left(\sum_{a=1}^{j-1}u_{a,a+1}\right),
      \qquad [U_j]=U_j(k)\backslash U_j(\A_k).
\]

Normalize additive measures to give rational quotients volume
one, including on the fixed and anti-invariant subspaces
$\A_F,\A_k^-$, and use product measures on strictly upper
entries. Multiplication in $U_j$ is triangular in order of
increasing superdiagonal, with translations on each new
superdiagonal. The measures are left and right invariant
and $[U_j]$ has volume one. In fact at each stage subtract
rational entries to put the current coordinates in additive
fundamental regions, without changing earlier ones.

The additive regions for the full field adeles can be taken
bounded at infinity and integral at all finite places. First
clear the finitely many denominators by subtracting a rational
element using the Chinese remainder theorem in a common
fractional ideal. Then reduce at infinity modulo the lattice
of integral elements, using a half-open parallelepiped. The
lattice property follows by taking an integral basis and
the nonzero embedding determinant. For $\A_k^-$ transport
such a region from $\A_F$ by a nonzero trace-zero element.
All regions have compact closure. The additive splitting
$\A_k=\A_F\oplus\A_k^-$ carries the sum of the two rational
lattices onto the rational lattice, so has global Jacobian
one for these measures.

For a Borel measurable test function $\Phi$ on $S(\A_F)$ invariant under
$k^1$ let
\begin{equation}\label{thetaW}
  \Theta_\Phi(x)=\sum_{[s]\in S(F)/k^1}\Phi(s\cdot x),\qquad
  \mathcal W(\Phi)=\int_{[U_N]}\Theta_\Phi(u)\chi_N(u)^{-1}\,du .
\end{equation}
We assume $\sum_{[s]}\sup_{x\in C}|\Phi(s\cdot x)|<\infty$
for each compact $C\subset\GL_N(\A_k)$. Below we give sufficient
conditions. Right action by rational matrices permutes
the classes, so the integral is well-defined. For
$1\le r\le n=(N-1)/2$ let $\Delta_r(s)$ be the minor in
the last $r$ rows and first $r$ columns, in natural order.
Define the rank of $[s]$ here to be the largest such $r$
with nonzero minor, or zero if all vanish. This index is
invariant under $U_N(k)$ because left and right upper
unitriangular operations leave each minor unchanged.

For rank $r>0$ use blocks of sizes $r,m,r$ with $m=N-2r$.
Write
\[
 S(a)=\begin{pmatrix}
     0&0&a^{-1}\\0&1_m&0\\\bar a&0&0
       \end{pmatrix},\qquad
 b=\begin{pmatrix}
    1_r&A&B\\0&1_m+V&C\\0&0&1_r
       \end{pmatrix}.
\]

The section $\mathcal B_r$ consists of these $b$ with $A,B,C$
arbitrary over $\A_k$, and $V$ strictly upper triangular with
entries in $\A_k^-$. For $r=0$ use just $1_N+V$. On these
sections use the product additive measures. Put
\begin{align}
 H_r(a)&=|\det a|_{\A_k}^{(N-r-1)/2}
    \int_{\mathcal B_r}\Phi(S(a)\cdot b)\chi_N(b)^{-1}\,db,
                    &&a\in\GL_r(\A_k),\label{geomH}\\
 \mathcal P_{H_r}(g)&=\int_{[U_r]}\sum_{a\in\GL_r(k)}
                  H_r(t^{-1}ag)\chi_r(t)\,dt .
                    &&\label{geomP}
\end{align}
The determinant power is a convenient normalization for
the continuation parameter. Its value will be one throughout
the rational unfolding.

\begin{thm}\label{geomW}
In \eqref{thetaW} the contribution of rank zero equals
\[
     E_0(\Phi)=\int_{\mathcal B_0}\Phi(b^{-1}\bar b)
                                     \chi_N(b)^{-1}\,db .
\]
For $1\le r\le n$ the rank-$r$ contribution equals
\begin{equation}\label{geomWE}
    E_r(\Phi)=\int_{[U_r]}\mathcal P_{H_r}(x)
                                   \chi_r(x)^{-1}\,dx .
\end{equation}
In particular $\mathcal W(\Phi)=\sum_{r=0}^n E_r(\Phi)$.
These expressions converge absolutely, including the
Poincar\'e average on compact sets of $g$.
\end{thm}

\begin{proof}
\emph{Cancellation.}
Unfold a single rational $U_N(k)$-orbit. Its stabilizer
modulo scalars is the exact stabilizer. Indeed
$s\bar u s^{-1}=\lambda u$ with $u$ unipotent gives
$\lambda=1$ by the eigenvalues. Write $H_s$ for this
stabilizer inside $U_N$, viewed over $F$. The orbit
integral is over $H_s(F)\backslash U_N(\A_k)$, with
integrand $\Phi(s\cdot u)\chi_N(u)^{-1}$. It vanishes if
$\chi_N$ is nontrivial on $H_s(\A_F)$.

Regard $U=U_N$
over $F$, so $U(R)=U_N(R\otimes_Fk)$ for a commutative
$F$-algebra $R$. On $M_N(R\otimes_Fk)$ put
$\sigma(x)=s\bar xs^{-1}$, the bar acting on $k$. Since
$s\bar s=1$, this is an involutive ring automorphism fixing
$\Q$. Also $H_s(R)=\{u\in U(R):\sigma(u)=u\}$. Let
$\mathfrak u$ be the $F$-space of strictly upper triangular
matrices over $k$. Let $\mathfrak u^j$ be its subspace
supported on superdiagonals of distance at least $j$, and
$\mathfrak d_j$ the subspace supported on distance exactly
$j$. Then $\mathfrak u^j=\mathfrak d_j\oplus\mathfrak u^{j+1}$,
$\mathfrak d_j\mathfrak d_l\subset\mathfrak d_{j+l}$ and
$\mathfrak u^N=0$. Write $\mathrm{pr}_j$ for the projection
to $\mathfrak d_j$, and $u_j=\mathrm{pr}_j(u-1)$ for
$u\in U(R)$. The truncated series $\exp$ and $\log$ are
inverse bijections between $\mathfrak u\otimes_FR$ and
$U(R)$. They are given by polynomials with rational
coefficients, and they carry $\mathfrak u^j\otimes R$ onto
$1+\mathfrak u^j\otimes R$. They commute with $\sigma$. Put
\[
       \mathfrak h=\{Z\in\mathfrak u:\sigma(Z)=Z\}.
\]
Taking the kernel of the $F$-linear map $Z\mapsto\sigma(Z)-Z$
commutes with $\otimes_FR$. Hence
$H_s(R)=\exp(\mathfrak h\otimes_FR)$.

Two expansions follow from
$\mathfrak d_j\mathfrak d_l\subset\mathfrak d_{j+l}$. For
$u,u'\in U(R)$,
\[
 (uu')_j=u_j+u'_j+\sum_{0<l<j}u_lu'_{j-l}.
\]
For $Z\in\mathfrak u\otimes R$, $(\exp Z)_j$ is
$\mathrm{pr}_jZ$ plus a polynomial in the $\mathrm{pr}_lZ$
with $l<j$. For each $j$ choose an $F$-subspace
$\mathfrak h'_j\subset\mathfrak h\cap\mathfrak u^j$
complementary to $\mathfrak h\cap\mathfrak u^{j+1}$. Then
$\mathfrak h=\bigoplus_j\mathfrak h'_j$, and $\mathrm{pr}_j$
is injective on $\mathfrak h'_j$. Let $\mathfrak c_j$ be an
$F$-complement of $\mathrm{pr}_j\mathfrak h'_j$ in
$\mathfrak d_j$, and put $\mathfrak c=\bigoplus_j\mathfrak c_j$.
Then $L_j(z,c)=\mathrm{pr}_jz+c$ is an $F$-linear isomorphism
$\mathfrak h'_j\oplus\mathfrak c_j\to\mathfrak d_j$. Write
$Z=\sum_lz_l$ and $c=\sum_lc_l$ with $z_l\in\mathfrak h'_l\otimes R$
and $c_l\in\mathfrak c_l\otimes R$. Since
$\mathrm{pr}_jz_l=0$ for $l>j$, the two expansions give,
for $u=\exp(Z)\exp(c)$,
\begin{equation}\label{triangcoord}
 u_j=L_j(z_j,c_j)+Q_j(z_1,\ldots,z_{j-1},c_1,\ldots,c_{j-1}),
\end{equation}
with $Q_j$ a polynomial map over $F$ independent of $R$.
Solving \eqref{triangcoord} for $j=1,\ldots,N-1$ in turn
shows the following. The map $(Z,c)\mapsto\exp(Z)\exp(c)$
is a bijection
$\mathfrak h\otimes R\times\mathfrak c\otimes R\to U(R)$,
with polynomial inverse over $F$. Equivalently
$H_s(R)\times\exp(\mathfrak c\otimes R)\to U(R)$ is
bijective. For $R=\A_F$ both directions are continuous.

Give $\mathfrak h'_j\otimes\A_F$ and $\mathfrak c_j\otimes\A_F$
the Haar measures whose rational quotients have volume one,
and their sums the product measures. The product of the
entry measures on $\mathfrak d_j\otimes\A_F$ also gives
the rational quotient volume one, by the normalization
above. Let $W,W'$ be finite dimensional over $F$, with
Haar measures $\mu,\mu'$ on the adelic points normalized
in this way. An $F$-linear isomorphism $L:W\to W'$ carries
$\mu$ to $\mu'$. Indeed $\mu'\circ L=c\mu$ for some $c>0$.
In a basis, the product of the additive regions above is
a measurable fundamental domain $E$ for $W(F)$ with
$\mu(E)=1$. Then $L(E)$ is a measurable fundamental domain
for $L(W(F))=W'(F)$. Any two measurable fundamental domains
of a discrete subgroup have equal Haar measure, by cutting
and translating. Hence $c=1$. By \eqref{triangcoord},
induction on $j$, translation invariance and Tonelli,
\begin{equation}\label{stabfubini}
 \int_{U(\A_k)}f(u)\,du=\int_{\mathfrak c\otimes\A_F}
  \int_{\mathfrak h\otimes\A_F}f(\exp(Z)\exp(c))\,dZ\,dc
\end{equation}
for Borel $f\ge0$. At step $j$, with the lower coordinates
fixed, $(z_j,c_j)\mapsto u_j$ is $L_j$ followed by a
translation. Thus the Jacobian is constant. Locally at
$v$ it is $\prod_j|\det L_j|_v$, and adelically it is one.

Transport $dZ$ to $dh$ on $H_s(\A_F)$ by $\exp$. Fix
$h_0\in H_s(\A_F)$ and write $\log(h_0\exp Z)=\sum_lz'_l$.
By the two expansions and induction on $j$, $\mathrm{pr}_jz'_j-\mathrm{pr}_jz_j$
is a polynomial in $\log h_0$ and $z_1,\ldots,z_{j-1}$.
Since $\mathrm{pr}_j$ is injective on $\mathfrak h'_j\otimes\A_F$,
$z'_j=z_j+T_j(\log h_0,z_1,\ldots,z_{j-1})$. This map is
triangular with identity diagonal, so it preserves $dZ$.
The same holds on the right. Hence $dh$ is a Haar measure,
and \eqref{stabfubini} reads $du=dh\,dc$ in the coordinates
$u=h\exp(c)$.

Choose half-open fundamental regions $E_j$ for
$\mathfrak h'_j$ modulo $\mathfrak h'_j(F)$ in
$\mathfrak h'_j\otimes\A_F$, with compact closure. Let
$h\in H_s(\A_F)$ have coordinates $z_l$. For $\zeta\in
\mathfrak h'_j$ over $F$, the product $\exp(\zeta)h$ has
the same $u_l$ for $l<j$, and $u_j$ increased by
$\mathrm{pr}_j\zeta$. By triangularity it has the same
$z_l$ for $l<j$ and $z_j+\zeta$ in place of $z_j$. Reducing
successively for $j=1,\ldots,N-1$ moves $h$ by $H_s(F)$
to $\exp(\sum_jE_j)$, uniquely by the same calculation at
the lowest nonzero level. Thus $\exp(\sum_jE_j)$ is a
fundamental domain, and $[H_s]=H_s(F)\backslash H_s(\A_F)$
is compact. Then $\exp(\sum_jE_j)\exp(\mathfrak c\otimes\A_F)$
is a fundamental domain for $H_s(F)$ in $U(\A_k)$. By
\eqref{stabfubini},
\[
 \int_{H_s(F)\backslash U(\A_k)}\varphi(u)\,du
  =\int_{\mathfrak c\otimes\A_F}\int_{[H_s]}
       \varphi(h\exp c)\,dh\,dc
\]
for $\varphi\ge0$ or integrable. For $h\in H_s(\A_F)$ we
have $s\cdot(hu)=s\cdot u$, and $\chi_N$ is a continuous
character of $H_s(\A_F)$ trivial on $H_s(F)$.

If it is
nontrivial at some $h_1$, right invariance of $dh$ on the
compact quotient gives $\int_{[H_s]}\chi_N(h)^{-1}dh
=\chi_N(h_1)^{-1}\int_{[H_s]}\chi_N(h)^{-1}dh$, so the
integral vanishes. For absolute integrability let $E$ be the
product of the additive regions above, a measurable fundamental
domain for $U_N(k)$ with compact closure $C$. Then
\[
 \int_{[U_N]}\sum_{[s]}|\Phi(s\cdot u)|\,du
     \le\sum_{[s]}\sup_{x\in C}|\Phi(s\cdot x)|<\infty .
\]
By the stabilizer calculation and $k^1$-invariance of $\Phi$, the
classes in the orbit of $[s]$ are the $[s\cdot\gamma]$,
$\gamma\in H_s(F)\backslash U_N(k)$, each occurring once. Since
$\bigsqcup_\gamma\gamma E$ is a fundamental domain for $H_s(F)$,
Tonelli gives
\[
 \int_{[U_N]}\sum_\gamma|\Phi(s\cdot\gamma u)|\,du
     =\int_{H_s(F)\backslash U(\A_k)}|\Phi(s\cdot u)|\,du .
\]
Summing over orbits, these absolute orbit integrals have finite
sum. So each orbit integral converges absolutely and the
coordinates $h\exp c$ apply to it, and by dominated convergence
$\mathcal W(\Phi)$ is the absolutely convergent sum of the orbit
integrals. The same holds for the $U_N(k)$-stable subsum of each
rank. Dropping the vanishing orbits, or restoring those in the
parametrized union below, does not change this sum.

\emph{A basis for the two flags.}
Let $\tau(v)=s\bar v$, a semilinear involution of $k^N$,
and $F_i$ the standard flag. Put $D_{ij}=F_i\cap\tau F_j$,
including $F_0=0$. The quotients
\[
          D_{ij}/(D_{i-1,j}+D_{i,j-1})
\]
have dimensions forming a symmetric permutation matrix.
Indeed the intersection of the two denominator spaces is
$D_{i-1,j-1}$, so row and column sums of the dimensions
telescope to one. The involution interchanges the two
indices. Choose representatives of nonzero classes exchanged
by $\tau$ in each pair, and fixed representatives on the
diagonal. For the latter, given a lift $v$ at least one of
$v+\tau v$ and $\delta(v-\tau v)$ works, where
$\bar\delta=-\delta\ne0$. The vector with first index $i$
lies in $F_i$ with nonzero $i$-th coordinate. Normalize
this coordinate to one, giving an upper unitriangular basis
change. The matrix of the semilinear involution in the new
basis is monomial,
\[
                s e_i=d_i e_{w(i)},\qquad
          w^2=1,\quad d_{w(i)}\bar d_i=1 .
\]
We have replaced $s$ by a rational unipotent translate,
which leaves the condition on the stabilizer character unchanged.

For each ascent $w(i)<w(i+1)$ the stabilizer contains
\[
     1+zE_{i,i+1}+(d_i/d_{i+1})\bar z E_{w(i),w(i+1)}
                     \qquad(z\in\A_k),
\]
since its off-diagonal part is fixed by $Z\mapsto
s\bar Zs^{-1}$. If the image gap exceeds one, its character
is $\psi(z)$. For gap one the character is
$\psi((1-\bar d_i/\bar d_{i+1})z)$.
A nonzero scalar in $k$ acts bijectively on the adeles.
Thus in a surviving orbit every ascent has gap one and
$d_i=d_{i+1}$.

Each maximal ascending run consequently occupies an interval of
values, with constant coefficient. These intervals are disjoint
and in decreasing order since each boundary is a descent.
Inversion reverses the sequence of run lengths. It is therefore
palindromic, and odd $N$ forces one middle run. On it $w$ is
the identity and the common coefficient is in $k^1$.
Divide by this coefficient. With $r$ the total length of runs
preceding the middle one, the representative is now $1$ for
$r=0$, and otherwise $S(a)$ for some $a\in\GL_r(k)$, by
$s\bar s=1$. Such a matrix has rank index $r$. Its $r$-th
minor is $\det\bar a$, while a larger minor of allowed order
$j$ includes a middle row with diagonal index $N-r>j$ and
hence has a zero row.

\emph{Parametrizing the entire contributing set.}
Let $Y$ consist of the block matrices $b$ above with unrestricted
middle unitriangular block, and $C_0$ of those with only
that block variable and fixed under conjugation. Thus $Y$
is understood over $k$ and $C_0$ over $F$. The union of
rational unipotent orbits of the $S(a)$ modulo $k^1$ is
in bijection with
\[
      \GL_r(k)\times\big(C_0(F)\backslash Y(k)\big)
                  \ \longrightarrow\ S(F)/k^1,\qquad
        (a,q)\longmapsto[S(a)\cdot q],
\]
where the displayed map is onto this union. For surjectivity
use the factorization with normal subgroup $Y$ and complementary
block matrices $d=\operatorname{diag}(x,1_m,z)$, $x,z\in U_r$.
Direct multiplication gives
\[
                   S(a)\cdot d=S(\bar z^{-1}ax).
\]

For injectivity suppose $y S(a')=\lambda S(a)\bar y$ with
$y\in Y(k)$. In row blocks one and two, columns one and
two, the equations force $B=A=C=0$ and the middle block
$v$ satisfies $v=\lambda\bar v$. Thus $\lambda=1$, $v=\bar v$
and $a=a'$. This proves the bijection. The union need not
exclude all the orbits with zero integral, but its complement
in rank $r$ contains only such orbits.

\emph{Unfolding.}
Write $u=y d$. In these coordinates Haar measure is the
product measure, because the conjugation action of $d$
has determinant one. To obtain representatives modulo rational
points, first reduce the two outside blocks $x,z$ and then
$y$, giving the product of fundamental regions. At fixed
$x,z,a$ unfold the sum over $C_0(F)\backslash Y(k)$,
replacing the integral over $[Y]=Y(k)\backslash Y(\A_k)$
by one over $C_0(F)\backslash Y(\A_k)$. Its integrand is left
invariant by $C_0(\A_F)$, which stabilizes $S(a)$ and is
killed by $\chi_N$.

The remaining quotient has section $\mathcal B_r$. Indeed,
write $y=\operatorname{diag}(1_r,h,1_r)b$ with
$h\in U_m(\A_F)$ and $b\in\mathcal B_r$. Solve
$v=h(1_m+V)$ along successive superdiagonals by taking the
fixed and anti-invariant parts of each residual entry.
This gives uniqueness and a triangular change of variables
with global Jacobian one by the additive splitting above.
The block $C$ is multiplied by $h$, also with determinant
one. Integrating over the rational quotient of $h$ leaves
volume one. For $r=0$ the same calculation for $s=1$ with
no outside blocks proves the stated identity term.

For $r>0$ use
\[
       S(a)\cdot(bd)=S(\bar z^{-1}ax)\cdot(d^{-1}bd).
\]
The change $b\mapsto d^{-1}bd$ takes the three rectangular
blocks to $x^{-1}A,x^{-1}Bz,Cz$ and leaves $V$ fixed.
It preserves the section, the measure and the character.
Since $|\det(\bar z^{-1}ax)|_{\A_k}=1$ by the product
formula, the integral is
\[
 \int_{[U_r]^2}
     \sum_{a\in\GL_r(k)} H_r(\bar z^{-1}ax)
                    \chi_r(x)^{-1}\chi_r(z)^{-1}\,dx\,dz .
\]
Replacing $z$ by $t=\bar z$ preserves rational points and
measure and changes the last character to $\chi_r(t)$.
This proves \eqref{geomWE}.

All sums and integrals in this unfolding admit the same
calculation with absolute values before summation under the
initial bound. For convergence of \eqref{geomH} and
\eqref{geomP} on compact sets use
$d=\operatorname{diag}(g,1_m,\bar t)$ in the absolute-value
unfolding over $[Y]$ alone. The Jacobian of $b\mapsto d^{-1}bd$
is now $|\det g|_{\A_k}^{-(m+r)}$. It and its inverse, and
the determinant power in \eqref{geomH}, are bounded there.
The initial bound is uniform as $y$ and $t$ vary over
fundamental regions with compact closure. The resulting
majorant bounds the whole sum of absolute integrals, and
in particular each one, taking $t=1$ and the rational matrix
$1$ for \eqref{geomH}. This proves all convergence assertions.
\end{proof}

\begin{prop}\label{geosize}
For an archimedean place $v$ of $k$ write
$\|s\|_v=\max_{ij}|s_{ij}|_v$ with the normalized complex
absolute value (squared modulus) and put
$A(s)=\prod_{v\mid\infty}\|s\|_v$. Suppose the test function of
\eqref{thetaW} satisfies
\[
           |\Phi(s)|\le B A(s)^{-\kappa}
\]
and the following conditions on its support, for an integer
$L_0\ge1$ and $y_r>0$.
\begin{enumerate}
\item Some idele $z$ with $z\bar z=1$ makes $L_0zs$
entrywise integral at all finite places.
\item Whenever $\Delta_r(s)$ is nonzero at every finite
place, the product of its absolute values at the finite
places is at most $y_r$.
\end{enumerate}
An infinite product in the second condition can be taken by
exhaustion with conjugation-stable sets of places. For every
$M>0$ and sufficiently large $\kappa$ in terms of $k,N,M$,
the convergence condition of Theorem~\ref{geomW} holds and
\begin{equation}\label{heightbound}
         |E_r(\Phi)|\ll_{k,N,\kappa,M} B L_0^{d_0} y_r^M
                                   \quad(1\le r\le n)
\end{equation}
for an exponent $d_0$ depending only on $k,N$.
\end{prop}
\begin{proof}
For $s\in S(F)$ the projective height of its entries is
$H([s])=\prod_v\max_{ij}|s_{ij}|_v$. If two such matrices
give the same projective point then their ratio as scalar
multiples belongs to $k^1$, so the map to projective
points is injective.

For $Z\ge1$ and some fixed $D_0$,
$\#\{[s]:H([s])\le Z\}\ll_{k,N}Z^{D_0}$. To see this,
divide by one nonzero coordinate, using the product formula.
Each coordinate $a$ now satisfies
$\prod_v\max(1,|a|_v)\le Z$. Its denominator ideal has
norm $d\le Z$ and contains the integer $d$, since the
additive quotient has $d$ elements. Thus $da$ is integral
and all its conjugates have ordinary modulus at most $Z^2$.
Counting in the fixed integral lattice and summing over the
integer $d$ bounds the possibilities by a fixed power of
$Z$. Use this for the finitely many coordinates and choices
of normalization.

Now let $x$ range over a fixed compact subset of
$\GL_N(\A_k)$. Then $A(s\cdot x)\asymp A(s)$ and
$A(s)\gg_{k,N}1$ by $s\bar s=1$. At finite places the
maximum entry norms of $s$ and $s\cdot x$ are comparable
with constants whose product is bounded, since $x$ and
its inverse are integral outside a fixed finite set.
Also $\prod_{v<\infty}|z_v|_v=1$ by the norm-one condition.
Hence if $\Phi(s\cdot x)\ne0$,
\[
             H([s])\ll L_0^{[k:\Q]} A(s).
\]
Taking dyadic intervals for $A(s)$ gives
\[
  \sum_{\substack{[s]:\ \exists x\ {\rm in\ the\ compact\ set}\\
                        \Phi(s\cdot x)\ne0}}
          A(s)^{-D_0-1}\ll L_0^{[k:\Q]D_0}.
\]
Both $A$ and the support condition are independent of the
representative of $[s]$. This proves the convergence for
$\kappa\ge D_0+1$.

For $x=u$ in the chosen fundamental region and rank $r>0$,
the minor is unchanged. Thus, for each term on the support,
the product formula and the determinant expansion give
\[
        1\le y_r\prod_{v\mid\infty}|\Delta_r(s)|_v
                          \ll_{k,N} y_r A(s)^r .
\]
For $\kappa\ge D_0+1+nM$, extract the factor $A(s)^{-rM}$
and use the preceding sum. Integrating on the fundamental
region proves \eqref{heightbound} with $d_0=[k:\Q]D_0$.
\end{proof}

The power of $T$ required in \eqref{geotrunc} has a simple
local origin. At a deep split pair suppose the entries of
the matrix after norm-one scaling satisfy
$|s_{ij}|_v\le q^{c+e(j-i)}$ at each of the two places.
Here $q$ is the common residue cardinality, $e$ the common
level, and $c$ is fixed. In every determinant term of the
minor the sum of the row indices minus the sum of the column
indices is $r(N-r)$. The nonarchimedean triangle inequality
therefore gives the bound $q^{rc-er(N-r)}$ per place, and
the pair contributes its square, with the scalars cancelling
in the product.

If all deep places are split, this gives
$T^{-r(N-r)}$ times a constant. At the other places a sufficient condition for the
remaining length bound is that the initial minors be
integral up to fixed denominators, followed by Hecke moves
of total length at most the monomial length. Indeed, multiplying on either side by integral matrices
does not increase the largest norm of its $r$-minors by
the minor expansion for a product. Multiplication by the
inverse of an integral diagonal matrix of nonnegative
elementary divisor exponents $a_j$ contributes at most $q^{\sum a_j}$.
For a twisted conjugation by such a diagonal at one
place, there is one inverse move there and one forward
move at the conjugate place, which may coincide with it.
The contribution of the product is thus at most $q^{\sum a_j}$. A local test function
satisfying these support conditions is constructed in
Proposition~\ref{adelictests}.

\subsection{Passing from monomials to arbitrary Hecke polynomials}\label{monolift}
\sectionopening{In this subsection, we represent every model polynomial linearly by centered trace monomials with controlled coefficients (Lemma~\ref{liftH}), and deduce that test functions whose Whittaker coefficients are the weighted sums over a class and which satisfy the bounds of Proposition~\ref{geosize} give the expansion \eqref{tracesplit} with the truncation bound \eqref{geotrunc} (Corollary~\ref{lifttrace}). Corollary~\ref{lifttrace} is applied to the adelic test functions of \S\ref{testassemble}.}

For one place group let $q_*$ be the norm of a prime upstairs
in it. Thus a local monomial of degree $d$ has length
$q_*^d$, including degree counted using conjugate variables.
Write $\mathcal V_d$ for the span of the local monomials of
degree at most $d$ in the centered variables $x_p$ of
\S\ref{corrtrace}, as functions on the model torus.

\begin{lem}\label{liftH}
There is a linear choice of a representative of every model
polynomial $F$ as a finite sum $\sum_\mu c_\mu m_\mu$ of
centered trace monomials, such that whenever $F$ belongs to
the span of monomials of length at most $\ell$,
\[
         c_\mu=0\quad(\mathrm{length}(m_\mu)>\ell),
    \qquad \sum_\mu |c_\mu|\ll \ell^{C_N}\|F\|_{2,0}.
\]
The choice works simultaneously at all lengths. The constants
are uniform in the phases and in which places are omitted.
\end{lem}
\begin{proof}
At each place group choose an orthonormal basis adapted to the
increasing spaces $\mathcal V_d$, starting with the constant one,
by extending the basis at each degree. Model norms are definite
on functions, since the densities are positive off finitely many translated
proper subtori and continuous functions are determined there. We
first show that a new basis vector $f$ at local degree $d\ge1$
has a representative of degree at most $d$ with coefficient
sum at most $C(1+d)^C$, $C=C(N)$.

Distinguish torus coordinates $y_i$ from trace variables.
The Fourier indices at a split pair are in
$\Z^N/\Z(1,\ldots,1)$, with $y_N=(\prod_{i<N}y_i)^{-1}$.
At an inert prime they are in $\Z^n$. In either case they
are images of indices of sum of absolute values at most
$d$, by multiplying out the traces.

In coordinates on the free torus, the Fourier support is
therefore in a box of side $O_N(d+1)$. Let $D(y)$ be the
determinant in the model density. The sum of squares of the
Fourier coefficients of $D f$ is $N!$ or $2^n n!$ by circle
orthogonality. Its Fourier coefficient sum in absolute value
is polynomially bounded by Cauchy--Schwarz and the box bound.

Up to a monomial and sign, $D$ is a product of a fixed
number of binomials $1-y^\alpha$ with $\alpha\ne0$. This
is Vandermonde at the split pair. At the inert place
factor $y_i-y_i^{-1}$ from each row. The quotients in the
columns are monic polynomials of consecutive degrees in
$y_i+y_i^{-1}$, by the two-term recurrence for the powers.
Apply Vandermonde and factor the differences as
$(y_j-y_i)(1-(y_i y_j)^{-1})$.
For each division by $1-y^\alpha$, write the coefficients
before division as $b_\nu-b_{\nu-\alpha}$. The sought
coefficients $b_\nu$ are obtained by telescoping on each
$\alpha$-line. At every step the quotient is the product
of $f$ with the still unused factors and has the same type
of box bound. Thus on a line there are at most $O_N(d+1)$
possibly nonzero coefficients $b_\nu$. Each has absolute value at most the sum of the
absolute values of the coefficients before division on the line. This proves the
polynomial bound for the Fourier coefficient sum of $f$.

It remains to return to traces with no increase of degree.
The Fourier coefficients are constant on permutation
orbits at the split pair, and on signed permutation orbits
at the inert place. Take an index representative with sum
of absolute values at most $d$. For a split orbit sum,
insert its nonzero entries at distinct indices and sum,
dividing by the repetition factor. Permuting one fixed
representative cannot introduce an extra common nonzero
shift, since the sum of its entries is unchanged.

In the inert case use positive entries and insert both signs,
again dividing by repetitions. Expand distinctness by
multiplying the indicators $1-\one_{i=j}$ for pairs of
positions. For each resulting partition into identified indices
the sum factors over blocks. A block gives a power sum at
the sum of its frequencies. At the inert place the sum over
signs pairs a frequency with its negative, giving sums of
$y_i^a+y_i^{-a}$. Zero frequencies give constants. This
uses boundedly many terms in terms of $N$, since there are
at most $N$ positions. Each power sum is a centered trace times
a phase and $\sqrt{|a|}$, plus a bounded constant, using
conjugates at negative powers. Since there are at most $N$ blocks
and $\sum|a|\le d$, these factors contribute at most $d^{N/2}$ per
partition, and the number of partitions and the
inclusion--exclusion coefficients are bounded in terms of $N$.
The total degree is at most
$d$ by the triangle inequality. Together with the Fourier
bound this proves the local assertion, including arbitrary
phases.

Tensor the local bases, using the constant except in finitely
many groups. By independence the products are orthonormal.
Those with $\prod q_*^{d}\le\ell$, using the degrees where the
vectors first occur, span exactly the stated length space,
by expansion at each group. Their number is $O_{k,N}(\ell^b)$
for some $b$. Indeed the local dimension through degree $d$
is polynomial by the Fourier box bound, so the sum of inverse
$b$-th powers of all basis lengths is at most
\[
    \prod_{\text{groups}}\left(1+
       \sum_{d\ge1} C(1+d)^C q_*^{-bd}\right)<\infty
\]
for $b$ sufficiently large. The product of the local coefficient
bounds for a basis vector of length at most $\ell$ is also
polynomial in $\ell$. Only groups with $d\ge1$ contribute,
and there $C(1+d)^C\le(2^d)^{C+\log_2C}\le(q_*^d)^{C+\log_2C}$,
using $C\ge1$, $q_*\ge2$ and $1+d\le2^d$. The product is thus at
most $\ell^{C+\log_2C}$. In particular $C$ is raised only to the
number of groups with $d\ge1$, which is at most $\log_2\ell$. Fix the representatives obtained this way once for
all basis vectors. Extend linearly and apply Cauchy--Schwarz
to the expansion of $F$ in this orthonormal basis.
\end{proof}

\begin{cor}\label{lifttrace}
Suppose the class points are in the model as in
\S\ref{elliptic}. For each class $i$ and each trace monomial
$f$ of length $l$, including $1$, suppose we have a test function
$\Phi_{i,f}$ such that
\[
 \mathcal W(\Phi_{i,f})=\sum_{\Pi\in\mathcal F_i}w_\Pi f(x(\Pi)),
 \qquad E_0(\Phi_{i,f})=\mathbb E_0 f .
\]
Suppose the hypotheses of Proposition~\ref{geosize} hold with
$\kappa$ sufficiently large for $M$ and with
\[
      B,L_0\ll(Xl)^b,\qquad y_r\ll l\,T^{-r(N-r)}
\]
uniformly, for a fixed $b\ge0$ independent of $M$ and
of the archimedean weights. Then
\eqref{tracesplit} and \eqref{geotrunc} hold for every model polynomial
of length at most $\ell$, with $\mu_g=(d_0+1)b+C_N$.
\end{cor}
\begin{proof}
Take the fixed linear section of Lemma~\ref{liftH} and define
$E_{i,r}(F)=\sum_\mu c_\mu E_r(\Phi_{i,m_\mu})$. The two
asserted evaluations on monomials extend to that section,
since equality in the model holds at the class points.
Theorem~\ref{geomW} gives \eqref{tracesplit}, and
\eqref{heightbound} summed with the coefficient estimate
gives \eqref{geotrunc}. This argument requires no separate
assertion that an individual orbital term annihilates
every relation among trace monomials.
\end{proof}

\subsection{Comparison of the lower-rank measures}\label{measurecompare}
\sectionopening{In this subsection, we give a local criterion for the common measures in \eqref{largeline}: a variation bound \eqref{unweightedTV} for $f=1$ and the comparisons \eqref{singleplace} when the test function changes at one place give \eqref{largeline} and \eqref{largeTV} (Proposition~\ref{measurecriterion}), with the local factors controlled by Lemma~\ref{meanfactors}. The variation bound is proved in \S\ref{specvariation} and the comparison at one place in \S\ref{singlevector}.}

Keep the notation of \S\ref{recovery}, with a fixed set of
exceptional places stable under conjugation and with deep
levels and local types allowed to vary. Fix $1\le r\le h$,
$N>4h^2$ and $\alpha=(h^2+1)^{-1}$. Use ordered lists
$\boldsymbol\rho$ of total rank $r$ with $l$ entries and
$s_j=M+i t_j$. We take $M$ sufficiently large in terms
of $k,N,h$. A datum $D=(i,f)$ consists of a class at any
level in the family and a trace monomial. Index place groups
by finite places $v$ of $k^+$ and write $f=\prod_v f_v$
with $f_v=1$ except at finitely many groups. For a fixed list
define
\[
 B_{D,v}(t)=\epsilon_{i,v}(\boldsymbol\rho,s)
       \mathcal L_{f_v}(J_{\boldsymbol\rho}(s)),\qquad
 B_D(t)=\epsilon_i(\boldsymbol\rho,s)
       M_{i,f}(\boldsymbol\rho,s).
\]
Here the first factor is the part of the finite epsilon
product of Proposition~\ref{epsfamily} at the group $v$,
and the second is the local continuation in
\S\ref{altcont}, taken to be one at an exceptional group.
We use the trace character convention of that proposition
in these definitions. The character of the orbital integral
in \S\ref{geomorbits} is fixed separately. Any comparison of
local formulas must include the effect of that choice.

\begin{lem}\label{meanfactors}
The functions $B_{D,v}$ are continuous and their product
converges to $B_D$ uniformly on compact height sets. Also,
uniformly in the data and lists,
\[
        |B_{(i,1)}(t)|\ge\tfrac12|\epsilon_i(\boldsymbol\rho,s)|.
\]
For fixed $i$ and fixed list this lower bound is positive
and independent of $t$.
\end{lem}
\begin{proof}
The epsilon factors are exponentials, equal to one outside
a finite set for fixed data and list. For the model factors
use the roots in Lemma~\ref{logcond}, multiplying each by
$q^{-1/2+s_j}$ on the dual side and by $q^{-1/2-s_j}$ on
the original side at the corresponding place. This is
\eqref{meanregion} with $\eta=\alpha$ and $\sigma=M$.
The proof of Theorem~\ref{meancontinuation} gives
$|\mathcal L_1-1|\ll q^{-M-N\alpha}$ locally and
$|M_{i,1}-1|\ll 2^{-M}$ globally. Since $N\alpha>1$ the
tails are summable uniformly. There are just finitely many
other factors, all continuous by the local formulas on this
domain. Now use the exact conductor modulus in the proof
of Proposition~\ref{epsfamily}.
\end{proof}

Here is the origin of $B_{D,v}$ at a nonexceptional group.
At first take $s_j=u+i t_j$ with $|\Re u|<\alpha/2$.
Use $\Pi(x)$ for the unramified parameter on that group of
the model, including the class phase. Write $L_v$ for the
product over its places. For the list $\boldsymbol\rho$ the ratio
\[
  \mathcal R_v(x,s)=\prod_j
       \frac{L_v(1/2-s_j,\Pi(x)\times\rho_j^*)}
            {L_v(1/2+s_j,\Pi(x)\times\rho_j)}
\]
has logarithm given by the absolutely convergent sum
\[
       \sum_{p\mid v}J_p\left(x_p+\frac{\mu_p}{\sqrt{m_p}}\right),
 \qquad J=J_{\boldsymbol\rho}(s).
\]
Here $p\mid v$ indexes every positive power at the places in
the group and $m_p$ is that power. This follows by expanding
the local logarithms, using the standard local roots of the
representation $\rho_j$ even when it is ramified, since the other parameter is unramified.
The dual on the numerator uses the interchange of conjugate
places in this product. Consequently
\begin{equation}\label{locaveraged}
  \epsilon_{i,v}\,\mathbb E_{0,v}\big[f_v\mathcal R_v\big]
      = A_{+,v}(J) B_{D,v},\qquad
  A_{+,v}(J)=\exp\left(
      \sum_{p\mid v}\frac{\mu_p J_p}{\sqrt{m_p}}
        +\tfrac12\sum_{p\mid v} J_p J_{\bar p}\right).
\end{equation}
The entire dependence on the phase and $f_v$ occurs in
$B_{D,v}$. On a line $\Re s=M$ far to the right,
$B_{D,v}$ always denotes the continued rational function of
\S\ref{altcont}. In general it differs there from the
direct integral $\mathbb E_{0,v}[f_v\mathcal R_v]$, whose
integrand acquires poles on the torus between the strip
and that line. For exceptional groups all local $L$-factors of
the rank-$N$ member paired with a representation are one by
Lemma~\ref{localell}, so only the epsilon factor remains.

In particular if local integrals $I_{D,v}$ equal the left
side of \eqref{locaveraged} times a common meromorphic
factor on this initial strip, then for any two choices of local data
\[
        I_{D,v} B_{D',v}=I_{D',v} B_{D,v}.
\]
Whenever the integrals continue meromorphically to a connected
domain from the strip to $M$, the equality continues as
well, with values at regular points. Indeed the normalized
local functions are rational expressions in the list entries
times exponentials by \S\ref{altcont}. The common factor
cancels before continuation.

\begin{prop}\label{measurecriterion}
Suppose there is at least one class. For every datum $D=(i,f)$
assume the orbital term of \eqref{geomWE} has a decomposition
\begin{equation}\label{unweightedmeasure}
       E_r(\Phi_{i,f})=\sum_{\boldsymbol\rho}
          \frac{1}{l!}\int_{\R^l} d\Lambda_D(\boldsymbol\rho,t)
\end{equation}
by finite complex Borel measures covariant under simultaneous
permutation of representations and heights. Assume the bound
\begin{equation}\label{unweightedTV}
  \sum_{\boldsymbol\rho}\int Q_{\boldsymbol\rho}(t)^{\eta_0 M}
      \,d|\Lambda_{(i,1)}|(\boldsymbol\rho,t)
                  \ll X^{\mu_0-rM}T^{C_0M}.
\end{equation}
Fix one reference $D_0=(i_0,1)$ over the entire family of
levels. For each $D$ and each list assume the following
finite comparisons.
\begin{enumerate}
\item For increasing finite sets $P$ exhausting the place
groups there are measures $\Lambda_{P,U}$ on the height space
for $U\subset P$. Use the data of $D$ at $U$ and those of
$D_0$ at $P\setminus U$, with the same convention outside $P$
for every $U$. The measures may be complex and need only be
locally finite. The endpoints $\Lambda_{P,\varnothing}$
and $\Lambda_{P,P}$ converge respectively to $\Lambda_{D_0}$
and $\Lambda_D$ against continuous compactly supported
functions, with uniformly bounded variation on each compact
set.
\item For $v\in P\setminus U$ there is equality of measures
on compact sets
\begin{equation}\label{singleplace}
        B_{D,v}\,d\Lambda_{P,U}
           = B_{D_0,v}\,d\Lambda_{P,U\cup\{v\}} .
\end{equation}
\end{enumerate}
Then \eqref{largeline} and \eqref{largeTV} hold for the
terms defined in Corollary~\ref{lifttrace}. In fact the
common measure is unique among measures representing each
$\Lambda_D$ by multiplication by $B_D$.
\end{prop}

\begin{proof}
Suppress the list and work on compact height sets. By induction
on $|U|$,
\[
    \left(\prod_{v\in U}B_{D,v}\right)d\Lambda_{P,\varnothing}
       =\left(\prod_{v\in U}B_{D_0,v}\right)d\Lambda_{P,U}.
\]
For a new place multiply both sides by $B_{D,v}$, then
use \eqref{singleplace} on the right. The induction starts
with the same measure on both sides. This argument permits
zeros of the individual multipliers. Set $U=P$ and integrate both sides
against an arbitrary compactly supported continuous function.
By Lemma~\ref{meanfactors} one can replace the two products
by the corresponding limiting products with an error tending
to zero, using the bounds on the variations of the endpoints.
Their convergence therefore gives
\begin{equation}\label{crossplaces}
          B_D\,d\Lambda_{D_0}=B_{D_0}\,d\Lambda_D .
\end{equation}
Indeed equality on continuous compactly supported functions
implies equality on bounded open sets by approximation with
$\min(1,j\,\mathrm{dist}(t,U^c))$ for an open set $U$,
and hence on Borel sets by uniqueness of finite measures on
each bounded open ball.

Put $d\Omega_{\boldsymbol\rho}^M=B_{D_0}^{-1}d\Lambda_{D_0}$.
By Lemma~\ref{meanfactors} this is finite for each list.
The definition preserves permutation covariance. By
\eqref{crossplaces} it gives $d\Lambda_D=B_D\,d\Omega^M$
for every datum, and the reference datum forces uniqueness.
In particular
\[
  |\epsilon_i(\boldsymbol\rho,s)|\,d|\Omega^M|
       \le 2 |B_{(i,1)}|\,d|\Omega^M|
       = 2\,d|\Lambda_{(i,1)}|.
\]
Here the variation formula follows first for a simple
multiplier by partitioning into its level sets, then by
uniform approximation on compact sets. Exhaustion proves
it on the full space. Thus \eqref{unweightedTV} implies
\eqref{largeTV}, including for classes far from the reference
level. For a general model polynomial form the finite linear
combination given in Lemma~\ref{liftH}. The factors $M_{i,f}$
combine to $M_{i,F}$ by linearity. The sums and integrals
are absolutely convergent by \eqref{meancontinuationbound}
and \eqref{largeTV}. This proves \eqref{largeline}.
\end{proof}

One sufficient way to verify the endpoint convergence in
this criterion is by determinant slices. For a place group
$v$ let $q_v$ here denote the common norm upstairs and write
\[
    \prod_{w\mid v}|\det a_w|_w=q_v^{-\nu_v}.
\]
The vector $\nu$ has finite support. If the full measure
is an absolutely summable series in variation over these
slices, the restriction of that series to
$\mathrm{supp}(\nu)\subset P$ converges in variation.
Indeed any finite subsum occurs eventually and the
complement has arbitrarily small variation.

There is a useful local fact about the zero slice. Suppose
$\nu_v=0$ and $z\bar z=1$ makes $z(S(a)\cdot b)$ integral
invertible at the group. Then $z$ is a unit there. This
is immediate at inert places. At a split pair put
$Z=|z_w|_w$ and $A=|\det a_w|_w$, so their partners have
norms $Z^{-1},A^{-1}$. The two bottom-left minors give
$Z^r A^{-1}\le1$ and $Z^{-r}A\le1$. The full determinant
at $w$ gives $Z^N A^{-2}=1$. Hence $Z^{N-2r}=1$ and
$Z=1$. Thus a local test function given by the integral invertible
indicator extended equivariantly by an unramified central
character is independent of that character on this slice.
For factorizable test functions of this type outside $P$, the
truncated kernels with identical data on $P$ coincide.
Passing from equality of kernels to equality of the
assigned measures requires a consistent spectral
construction, as in the endpoint hypothesis.

\subsection{A determinant slice and its level}\label{slicelevel}
\sectionopening{In this subsection, we state three size and invariance conditions on the function $\Phi_{i,1}$ and decompose the orbital terms $E_r(\Phi)$ into slices by the determinant; for each slice we bound the level (Lemma~\ref{sliceK}) and the $L^2$ norms of derivatives (Lemma~\ref{sliceL2}) of the resulting automorphic functions on $\GL_r$. These bounds are used in \S\S\ref{specvariation} and~\ref{singlevector} for the variation bound of Proposition~\ref{measurecriterion}.}

The following conditions on the test functions can be imposed
before any spectral decomposition.

Write $d_k=[k:\Q]$, $E=r(N-r)$, and extend the depths $e_w$
by zero off the deep split places. Thus $T=\prod_{w<\infty}
q_w^{e_w}$. For a finite place $v$ of $F$ let $q_v$ here
be the common residue cardinality upstairs. Put
$d_w=\operatorname{ord}_w L_0$ for a fixed positive integer
$L_0$. Use $d(p)=\operatorname{diag}(p,1_m,1_r)$ for a
matrix $p\in\GL_r$. For the function $\Phi=\Phi_{i,1}$
assume the following.
\begin{enumerate}
\item On the support there is a norm-one scalar idele $z$ with
\begin{equation}\label{gradedlevel}
             |(zs)_{ij}|_w\le q_w^{d_w+e_w(j-i)}
                             \quad(w<\infty).
\end{equation}
\item The test function is invariant under $s\mapsto s\cdot d(p)$ for
$p$ in the finite principal congruence group $K_r(L_b)$
of a positive integer $L_b\ll T^{d_k r}$. At a place where
$L_b$ is a unit use the whole integral general linear group.
\item For every archimedean differential word of order at
most $M/2$ in the right action of $d(p)$ the derivative
of $\Phi$ is bounded in modulus by
$C X^{c}A(s)^{-\kappa}$. The function is smooth in that
action and locally constant at finite places. The exponent
$c$ is fixed before $M,\kappa$ and the archimedean weights.
The constant $C$ may depend on these fixed choices. The
bound is uniform in levels and classes.
\end{enumerate}
All conditions include $1\le r\le h$. In the last condition
it suffices to use words in a fixed real basis of the Lie
algebra. We take $M$ large in terms of $k,N,h,c$, then
$\kappa$ sufficiently large also in terms of $M$.
For nonconstant monomials or mixed test functions only qualitative
versions are required here. For each test function allow $L_0,L_b,C$
to depend on it and put the depths equal to zero in the
three conditions, replacing $X,T$ by one there. These
weaker assumptions will give summability without uniform
control in the monomial. The invariance under $k^1$ of
\S\ref{geomorbits} is used for the actual orbital terms.
For intermediate mixed data we will use \eqref{geomH}
and \eqref{geomP} directly.

A slice $\nu$ specifies the integers
$\nu_v=\sum_{w\mid v}\operatorname{ord}_w\det a_w$,
zero almost everywhere. Write
\[
 Q=\prod_v q_v^{\nu_v},\quad
 Y=L_0^{r d_k} Q T^{-E},\quad
 h_\nu(a)=\one_{\nu}(a)|\det a|_{\A_k}^M H_r(a),
 \qquad P_\nu=\mathcal P_{h_\nu}.
\]
The $Q,Y$ in this subsection are finite determinant sizes.
By rational invariance of the determinant norm and unit
determinants of the two unipotents, the sum over slices
of the Whittaker coefficients of $P_\nu$ at one is
$E_r(\Phi)$, whenever the unfolding of Theorem~\ref{geomW}
applies. This identity uses the sum over all slices, since
a rational multiplication need not preserve an individual
slice.

\begin{lem}\label{sliceK}
For contributing slices $Y$ is a positive integer and
$\sum_{\nu}Y^{-2}$ over them is bounded in terms of $k$.
Both $h_\nu$ and $P_\nu$ are right invariant by $K_r(L)$
for an integer
\begin{equation}\label{blocklevel}
                 L\ll T^{(d_k+1)r}Y .
\end{equation}
\end{lem}
\begin{proof}
Consider $s=S(a)\cdot b$ on the support. The bottom
block row of $s$ is
$(\bar a,\bar a\bar A,\bar a\bar B)$. Thus
\[
 \delta_w=\operatorname{ord}_w\det(z\bar a)+rd_w-Ee_w
                \ \ge 0
\]
by expanding the bottom left minor in \eqref{gradedlevel}.
The integer $D_v=\sum_{w\mid v}\delta_w$ is fixed on
a slice, since the scalar valuations add to zero in
each group and the bar permutes the determinant valuations.
Consequently $Y=\prod_v q_v^{D_v}$ and the vector $(D_v)$
determines $\nu$. Choose one place upstairs per group,
and form the integral ideal with exponent $D_v$ there.
Its norm is $Y$. This injects the slices into integral
ideals, giving the bound by $\zeta_k(2)$. Alternatively
the product of their geometric series is at most
$\prod_p(1-p^{-2})^{-d_k}$.

By Cramer's rule, replacing column $j$ by the first column
of the second block in the same bottom minor gives
\[
          |\bar A_{j1}|_w\le q_w^{\delta_w+e_w(r+1-j)} .
\]
Indeed the change in the sum of column numbers is $r+1-j$.
Since $Y$ and $T$ as rational integers have local
valuations at least $\delta_w$ and $e_w$ respectively,
$YT^r$ clears every finite denominator in the first
column of $A$, also after conjugation.

We have $S(ap)=S(a)\cdot d(p)$. For finite integral
invertible $p$, change variables to $b'=d(p)b d(p)^{-1}$,
which takes $(A,B)$ to $(pA,pB)$ with Jacobian one and
fixes the other blocks. The integrand of $H_r(ap)$ now
uses $\Phi((S(a)\cdot b')\cdot d(p))$. Its character
differs from the one in $H_r(a)$ only through
$((p^{-1}-1)A')_{r1}$. Fix a positive integer $D$ so
that $\psi$ is trivial on $D\prod_{w<\infty}\mathcal O_w$
with zero infinite components. Such a $D$ exists by
continuity since a sufficiently small neighborhood of
one in the circle contains no nontrivial subgroup.
Taking $L=D L_b YT^r$ therefore gives invariance of
$h_\nu$ and then of $P_\nu$, with \eqref{blocklevel}.
\end{proof}

\begin{lem}\label{sliceL2}
With the preceding conditions every archimedean right
differential word $\mathcal D$ of order at most $M/2$
satisfies
\begin{equation}\label{sobolevP}
    \|\mathcal D P_\nu\|_{L^2(\GL_r(k)\backslash\GL_r(\A_k))}
                 \ll (XY)^{C_2}Q^{-M}
\end{equation}
where $C_2$ depends only on $k,N,c$. The sums and integrals
giving these derivatives converge locally uniformly and
absolutely in the sense of integrable majorants. For the
qualitative hypotheses the same bound holds with a
constant depending on $\Phi$ and $X=T=1$.
\end{lem}
\begin{proof}
First bound the finite coordinates of $a,a^{-1}$ and
$b$. Write $D=1_m+V$ and use block indices in $s$. Direct
multiplication gives
\begin{equation}\label{schurD}
 \begin{split}
  s_{21}&=-D^{-1}C\bar a,\\
  s_{22}-s_{21}s_{31}^{-1}s_{32}
       &=D^{-1}\bar D=2D^{-1}-1_m .
 \end{split}
\end{equation}
The last matrix is upper unitriangular. Adjoin the
same middle row and column to the bottom left minor
of $zs$. The absolute value of the new determinant is
that of the old one times $|z|_w$, by the diagonal
entry of \eqref{schurD}. The same bound for the new
minor as in Lemma~\ref{sliceK} has just one extra $d_w$
in the upper exponent. Thus $|z|_w\le q_w^{d_w+\delta_w}$
and $|z|_w^{-1}\le q_w^{d_{\bar w}+\delta_{\bar w}}$.
The entries of $s$ and the reciprocal determinant of
$s_{31}$ now have absolute values at most
$q_w^{C(d_w+e_w+D_v)}$ for some $C=C(N)$. The bottom row
first recovers $\bar a,\bar A,\bar B$ using that inverse
block, then \eqref{schurD} recovers $D^{-1}$ and
$C$ (the block of $b$). The inverse of an upper
unitriangular matrix is a polynomial in its entries.
Consequently the coordinates claimed have the same type
of bound with $d_w$ replaced by $d_w+\operatorname{ord}_w 2$
and a larger constant. In particular they all belong
to $J^{-1}\prod_w\mathcal O_w$ at the finite places for
an integer $J\ll (XY)^{C_3}$ with $C_3=C_3(k,N)$. One
may take a fixed power of $2L_0TY$. At almost every place
the conditions on $a,a^{-1}$ then give the integral
general linear group.

Use product Haar measure on the general linear group
with each finite integral group of mass one. The set
with both matrix and inverse entries bounded by the
denominators of $J$ has volume at most a fixed power
of $J$. Indeed at a divisor $w$ of $J$ the additive
matrix box has volume $q_w^{r^2\operatorname{ord}_w J}$,
and $|\det a|_w^{-r}\le q_w^{r^2\operatorname{ord}_w J}$.
The factor normalizing the additive integral on the
integral group is $\prod_{j=1}^r(1-q_w^{-j})^{-1}$,
by counting independent residue columns, bounded by
$2^r$. The product over divisors is again polynomial.
The finite additive volumes in $b$ have a similar bound
by dilation by $J^{-1}$, also on the anti-invariant
subspaces, using their compact open integral lattices.

Use ordinary complex modulus at infinity in the next
two sizes, separating the inverse determinant:
\[
 H=\prod_{v\mid\infty}\max(1,\max_{ij}|s_{ij,v}|_{\rm ord}),
 \qquad
 P=\prod_{v\mid\infty}\max(1,|\det a_v|_{\rm ord}^{-1}).
\]
We have $A(s)\asymp H^2$, since $s\bar s=1$ bounds
the entry maximum from below at each place.
Fix an archimedean place $v$ of $k$. Since $k$ is CM, $k_v=\C$
and the bar is complex conjugation. In this paragraph
$\|x\|$ denotes the maximum ordinary modulus of the
entries of a complex matrix $x$. Then $\|\bar x\|=\|x\|$,
and $\|xy\|\le N\|x\|\|y\|$ for matrices of size at most
$N$. A minor of order $j$ of $x$ has modulus at most
$j!\|x\|^j$. Put
\[
 H_v=\max(1,\|s_v\|),\qquad
 P_v=\max(1,|\det a_v|_{\rm ord}^{-1}),
\]
so that $H=\prod_vH_v$ and $P=\prod_vP_v$. The identities
$s_{31}=\bar a$, $s_{32}=\bar a\bar A$, $s_{33}=\bar a\bar B$
and \eqref{schurD} hold at $v$ by the same multiplication.
First $\|a_v\|=\|s_{31}\|\le H_v$. By Cramer's rule each
entry of $\bar a_v^{-1}$ is a minor of order $r-1$ of
$\bar a_v$ divided by $\det\bar a_v$. Also
$|\det\bar a_v|_{\rm ord}=|\det a_v|_{\rm ord}$. Hence
\[
           \|a_v^{-1}\|\le r!\,H_v^{r-1}P_v .
\]
Next $\bar A=\bar a^{-1}s_{32}$ and $\bar B=\bar a^{-1}s_{33}$
give $\|A_v\|,\|B_v\|\le N\,r!\,H_v^rP_v$. In particular
the first column of $A$ is $O(H^rP)$. Then
\[
 D^{-1}=2^{-1}\big(1_m+s_{22}-s_{21}\bar a^{-1}s_{32}\big)
\]
gives $\|D_v^{-1}\|\le\Lambda_v$ with
$\Lambda_v=N^2r!\,H_v^{r+1}P_v$, since $\Lambda_v\ge1+H_v$.
The matrix $N_1=1_m-D^{-1}$ is strictly upper triangular
with $\|N_1\|\le2\Lambda_v$. From $D=\sum_{j=0}^{m-1}N_1^j$
and $2N\Lambda_v\ge m$ we get
\[
 \|V_v\|\le\|D_v\|\le\sum_{j=0}^{m-1}(2N\Lambda_v)^j
                     \le(2N\Lambda_v)^N .
\]
Here $\|V_v\|\le\|D_v\|$ since $D$ is unitriangular.
Finally $C=-Ds_{21}\bar a^{-1}$ gives
$\|C_v\|\le N^2(2N\Lambda_v)^N r!\,H_v^rP_v$. Since
$r\le(N-1)/2$, the exponents of $H_v$ and $P_v$ in these
bounds are at most $(r+1)N+r\le N^2$. Hence there is
$c_4=c_4(N)\ge1$ with
\begin{equation}\label{archcoord}
 \max\big(\|a_v\|,\|a_v^{-1}\|,\|A_v\|,\|B_v\|,
          \|C_v\|,\|V_v\|\big)\le c_4(H_vP_v)^{C_4},
 \qquad C_4=N^2 .
\end{equation}
Since $H_v\le H$ and $P_v\le P$, every archimedean
coordinate of $a,a^{-1},b$ is at most $c_4(HP)^{C_4}$.

Fix integers $i,j\ge0$ and the dyadic box
$2^i\le H<2^{i+1}$, $2^j\le P<2^{j+1}$. Put $H_1=2^{i+1}$
and $P_1=2^{j+1}$, so that $H_1\le2H$ and $P_1\le2P$.
Let $\mathcal D_\infty$ be the set of archimedean
$a_\infty$ with
\[
 \|a_v\|\le H_1,\quad
 \|a_v^{-1}\|\le r!\,H_1^{r-1}P_1,\quad
 |\det a_v|_{\rm ord}^{-1}\le P_1
\]
at every archimedean place. Let $\mathcal D_f$ be the set
of finite $a$ such that $a_w$ and $a_w^{-1}$ have entries
in $J^{-1}\mathcal O_w$ for every finite $w$. Put
$\mathcal D_0=\mathcal D_f\times\mathcal D_\infty$. On the
support with sizes in this box, $a\in\mathcal D_0$ by the
two reconstructions. Also $b_\infty$ lies in the set
$\mathcal B_\infty$ of archimedean $b$ whose coordinates
are at most $R_1=c_4(H_1P_1)^{C_4}$ at each place.

At each archimedean place the additive measures are fixed
multiples, depending only on $k$, of Lebesgue measure on
$\C$ and on the anti-invariant line $i\R$. On $\GL_r(k_v)$
use $|\det a_v|_v^{-r}\,da_v$, with the normalized absolute
value and $da_v$ that additive measure on $M_r(\C)$.
Another fixed normalization changes only constants. A disc
of radius $R\ge1$ has measure $\pi R^2$ and an interval of
$i\R$ has length $2R$. The block $b$ has $r^2+2rm$ complex
and $m(m-1)/2$ anti-invariant coordinates, with
$r^2+2rm+m(m-1)/2\le N^2$. There are $d_k/2$ archimedean
places. Hence
\[
 \operatorname{vol}(\mathcal B_\infty)
   \ll R_1^{d_kN^2}\ll(HP)^{d_kN^2C_4} .
\]
On $\mathcal D_\infty$ the Haar density at $v$ is
$|\det a_v|_{\rm ord}^{-2r}\le P_1^{2r}$, and the entries
lie in discs of radius $H_1$. Hence
\[
 \operatorname{vol}(\mathcal D_\infty)
   \ll\prod_{v\mid\infty}P_1^{2r}(\pi H_1^2)^{r^2}
   \ll(HP)^{d_kN^2} .
\]
Both bounds are $O((HP)^{C_5})$ with $C_5=d_kN^4$, the
implied constants depending only on $k,N$. The volume of
$\mathcal D_f$ is at most a fixed power of $J$ by the
volume convention above.

To differentiate at $a$ replace $a$ by $ap$ at infinity
and make the same change of $b$ as in Lemma~\ref{sliceK}.
There is now the additional smooth factor
$|\det p|_\infty^{-(m+r)}$ from the change of variables.
The character depends on $p$ only through the indicated
first column. Each derivative on it contributes at most a
factor $O(1+H^r P)$, because differentiating $p^{-1}$
at the identity gives fixed matrices. The determinant
power in $p$ has bounded derivatives there for fixed
$M,N$. Put $c_0=(N-r-1)/2\ge0$. The remaining determinant
power at $a$ is bounded by
\[
 Q^{-M-c_0}|\det a|_\infty^{M+c_0}
       \ll Q^{-M} H^{2r(M+c_0)}P^{-2(M+c_0)} .
\]
Indeed the product of the factors of ordinary modulus
above one is bounded by a constant times $H^r$,
and $Q\ge L_0^{-r d_k}$. Thus for a derivative of
order $j\le M/2$ the integrand is bounded by
\begin{equation}\label{derivbox}
 X^c Q^{-M} H^{-2\kappa+2r(M+c_0)+rj}
                       P^{-2(M+c_0)+j}
\end{equation}
up to a fixed constant. For $p$ in a fixed small
archimedean neighborhood the sizes before and after the
right action are comparable. The same majorants with
larger constants therefore justify differentiation by
dominated convergence once summed. No derivative
requires a higher power of the inverse determinant than
the one from differentiating the character.

We give the quotient estimate for these
majorants. On one dyadic box of the two sizes let
$\mathcal D_0$ be the above enlarged box for $a$ in the
adelic group, including the bounds on $a^{-1}$. The
counting function
\[
           g\longmapsto
      \sum_{\gamma\in\GL_r(k)}\one_{\mathcal D_0}(\gamma g)
\]
has integral $\operatorname{vol}(\mathcal D_0)$ on the
quotient by unfolding. Its supremum is bounded by the
number of rational matrices in
$\mathcal D_0\mathcal D_0^{-1}$. Indeed, if $\gamma g$ and $\gamma'g$ lie in $\mathcal D_0$
then $\gamma'\gamma^{-1}=(\gamma'g)(\gamma g)^{-1}$ lies in
$\mathcal D_0\mathcal D_0^{-1}$. Now let
$\gamma=gh^{-1}\in\GL_r(k)$ with $g,h\in\mathcal D_0$.
At a finite place $\gamma_w=g_wh_w^{-1}$ has entries in
$J^{-2}\mathcal O_w$. Hence $J^2\gamma$ has entries in
$k\cap\prod_{w<\infty}\mathcal O_w=\mathcal O_k$. At an
archimedean place
$\|\gamma_v\|\le r\|g_v\|\|h_v^{-1}\|\le r\,r!\,H_1^rP_1$.
Thus each entry $x$ of $J^2\gamma$ lies in $\mathcal O_k$,
and $|\sigma(x)|\le R_2=J^2r\,r!\,H_1^rP_1$ for every
complex embedding $\sigma$. Embed $\mathcal O_k$ in
$\C^{d_k/2}$ by one embedding from each conjugate pair.
The image is a lattice of some covolume $c_k>0$. Let
$\delta_k$ be the diameter, in the maximum modulus, of a
fundamental parallelepiped $\Pi$.

The translates $x+\Pi$
over the counted $x$ are disjoint and lie in the polydisc
of radius $R_2+\delta_k$. Their number is therefore at most
$c_k^{-1}(\pi(R_2+\delta_k)^2)^{d_k/2}\ll R_2^{d_k}$, since
$R_2\ge1$. There are $r^2$ entries, $H_1\le2H$, $P_1\le2P$
and $\max(2,r)\le N$. Hence
\[
 \#\big(\GL_r(k)\cap\mathcal D_0\mathcal D_0^{-1}\big)
   \ll R_2^{d_kr^2}\ll(JHP)^{C_6},\qquad C_6=d_kNr^2 .
\]
Let $\Omega$ be the compact closure of the chosen
fundamental region for $[U_r]$. Its finite components lie
in $U_r(\mathcal O_w)$. Inversion is polynomial on
unitriangular matrices, so there is $c_\Omega\ge1$ with
$\|\omega_v\|,\|\omega_v^{-1}\|\le c_\Omega$ at the
archimedean places. Hence $\Omega\mathcal D_0$ satisfies
the finite conditions defining $\mathcal D_0$, and also
the archimedean ones with $(H_1,P_1)$ replaced by
$(Nc_\Omega H_1,Nc_\Omega P_1)$. The determinant is
unchanged. The volume and counting bounds therefore hold
for $\Omega\mathcal D_0$ with larger constants. Since
$H_r(t^{-1}ag)\ne0$ forces $ag\in t\mathcal D_0
\subset\Omega\mathcal D_0$, this accounts for the
insertion of $t^{-1}$ in \eqref{geomP}. The $L^2$ norm of the counting
function is at most the square root of the product of
the integral and supremum bounds.

Multiply these estimates and the $b$-volume estimate
by \eqref{derivbox}. The contribution besides \eqref{derivbox}
is at most $(XYHP)^{C_7}$ up to constants, with $C_7$
depending only on $k,N$. The geometric series in $P$
converges for large $M$, and then the one in $H$
converges for large $\kappa$. This proves \eqref{sobolevP}
and the convergence assertions, using also the supremum
bound for local convergence. The dyadic
partition is used only for the majorants of the formal
derivatives; no indicator in the archimedean variables is
differentiated.
\end{proof}

\subsection{Whittaker evaluation and variation}\label{specvariation}
\sectionopening{In this subsection, we bound Whittaker coefficients on $\GL_r$ by Sobolev norms (Lemma~\ref{WhittakerSob}), attach to each invariant vector a spectral measure through its Whittaker coefficients (Proposition~\ref{spectralmeasure9}) with moment bounds (Lemma~\ref{Qmultiplier}), and prove that under the three conditions of \S\ref{slicelevel} the decomposition \eqref{unweightedmeasure} and the variation bound \eqref{unweightedTV} hold (Theorem~\ref{TVproof}).}

Use the full group $G=\GL_r$ over $k$ and
$[G]=G(k)\backslash G(\A_k)$, retaining the norm of the
determinant. Take the Haar measure and quotient measure
as in Lemma~\ref{sliceL2}.
For right $K_r(L)$-invariant functions let
$\|F\|_j^2=\sum_{\deg D\le j}\|DF\|_2^2$, where $D$ ranges
over words in the basis used there, including the empty word.
Write
\[
  \mathcal W_r F(g)=\int_{[U_r]} F(xg)\chi_r(x)^{-1}\,dx.
\]

\begin{lem}\label{WhittakerSob}
Put $d=d_k r^2$. Uniformly in $L$ one has
\[
               |\mathcal W_r F(1)|\ll L^{d/2}\|F\|_d .
\]
The estimate extends to the space of vectors with these
square-integrable derivatives, with evaluation on continuous
representatives.
\end{lem}
\begin{proof}
In a smooth coordinate cube based at the identity of the
archimedean group use on each variable
$f(0)=\int_0^1 f(u)\,du-\int_0^1(1-u)f'(u)\,du$,
after scaling the cube. The resulting expression for
$F(g)$ involves derivatives of order at most $d$ on
the translate by $g$ of a fixed compact neighborhood.
All coordinate derivatives are combinations of right
action derivatives with bounded coefficients, and the
coordinate density is comparable to Haar density.
Average also over $K_r(L)$ on the right and apply
Cauchy--Schwarz. The reciprocal of its volume is at
most $L^d$, by reduction modulo $L$ and counting all
matrices. For $g$ in a fixed compact set the resulting
integrals on the group are bounded by a fixed multiple
of those on the quotient. Indeed the multiplicity is
bounded by the number of rational matrices in a fixed
compact set times its inverse. Take $g$ in the compact
closure of the unipotent region.

Right convolution at infinity with smooth compact
approximate identities gives convergence in all the
norms used. To see this, for a right translate by $p$
move each derivative past the translation by replacing
its Lie algebra element by $\operatorname{Ad}(p^{-1})$
of that element. These coefficients tend to those of
the original word as $p\to1$, and translations are
strongly continuous in $L^2$, first on continuous
compactly supported functions then by density. This
also applies to weak derivatives by testing against
smooth functions. The compact evaluation bound gives
locally uniform convergence of the smoothings, proving
the assertion.
\end{proof}

\topic{The spectral projections used here}
We use the spectral theorem of Langlands in the form
\cite[Theorems~6.1 and~7.8]{DelSpec}, with the induced
spaces and Weyl relations as in
\cite[\S3.1, Theorem~3.1]{LapSpec}. For this connected
reductive group over the number field $k$, the theorem
decomposes $L^2([G])$ into wave packets induced from the
discrete spectrum on block general linear groups, modulo
the real split center on each block. The continuous
variables are characters of these centers. We use
normalized induction with the characters
$|\det|^{it_j}$, $t_j\in\R$. In particular there is one
real variable per block, including the last one. The
normalization of Lebesgue measure is absorbed into the
spectral projection. The construction is equivariant
for right translation. Write $I_\lambda(g)$ for translation
in the compact picture of the inducing space and
$e_\tau$ for the projection to a compact type. On a
fixed compact-finite section $\varphi$ one has
\[
 e_\tau R_g E(\varphi,\lambda)
         = E(e_\tau I_\lambda(g)\varphi,\lambda).
\]
In the convergence chamber this follows by the defining
sum. The section on the right is entire in $\lambda$
by integration over the compact group, with values in
a fixed finite dimensional space by admissibility on
the fixed Levi representation. Indeed restriction of
the type to the Levi compact uses only finitely many
types there, each with finite multiplicity. The identity
therefore continues by \cite[\S2.3, Theorem, part (1)]{BLSpec}.
The same compact projection argument applies to
intertwining integrals. Integrate against smooth
compactly supported parameter functions away from
poles, sum the compact projections in Hilbert norm
and pass by density. For the last summation, finite
compact types are dense by the induced space description,
so their orthogonal projections exhaust the space,
also on the image by the packet isometry. This
argument needs continuation only for compact-finite
sections.

Multiplication by a bounded function of the inducing
data invariant under the Weyl relations defines a bounded
operator. In particular on the part induced from cusp
forms we may use the indicator of any permutation-invariant
Borel set of ordered lists and real coordinates. Indeed
a block permutation transports the inducing spaces of
the individual representations to those with the blocks
permuted. On the domain of convergence this follows by
writing the intertwining integral in the induced model,
where the integrations give linear combinations of
translates of the original block vectors after permuting
the blocks. The assertion extends by meromorphic
continuation and unitarity on the imaginary axes
\cite[\S2.3, Theorem, parts (3)--(5)]{BLSpec},
\cite[\S3.1]{LapSpec}. Multiplicity spaces, if present,
are taken in full.

This construction gives a projection
$\mathsf P_B$ for any Borel set $B$ of unordered cuspidal
data. Equivalently work with lexicographically sorted
tuples for a fixed numbering of the countable cusp
representations. The sorting map is Borel. Each projection
commutes with the right translations, hence also with
their infinitesimal generators on the domains of those
generators by difference quotients. Thus it preserves
finite level, and disjoint projections are orthogonal
in every derivative norm above. Countable additivity
in these norms follows by applying the corresponding
Hilbert space assertion to every derivative.

Only these cuspidal inducing data are needed for the
functional $\mathcal W_r$; in particular a residual block
cannot be absorbed as an additional representation. We prove this. In an Eisenstein series induced from
discrete blocks unfold the Whittaker integral in the
region of absolute convergence
\cite[\S2.2, pp.~5--6]{BLSpec}. For the standard
parabolic $P$ the double cosets of $P(k)$ and $U_r(k)$
are represented by permutation matrices $w$, up to
left permutation within the Levi blocks. This follows by
row reduction with upper triangular operations and
absorption of the diagonal torus on the left. Represent
column $i$ by the block containing row $w(i)$. If a
block number increases from $i$ to $i+1$, the root
group in position $(i,i+1)$ lies in
$U_r\cap w^{-1}Pw$ and maps into the unipotent radical
of $P$. The inner integral on the rational quotient
of this stabilizer vanishes. More explicitly, integrate
first over its normal subgroup mapping into the radical.
The inducing function is invariant there and the
character is nontrivial on that subgroup. The compact
rational quotients and product integration are justified
as in the proof of Theorem~\ref{geomW}.

Otherwise blocks occur in reverse order and are
contiguous. Choose $w$ preserving the order within each
block. The stabilizer maps to the product of the upper
unipotents of the blocks and the character restricts
to the nondegenerate one on each. The inner integral
therefore vanishes if any block is noncuspidal. Indeed a
noncuspidal discrete representation of a general linear group is
a residue $MW(\rho,k)$ with $k\ge2$ \cite[theorem, p.~606]{MWres}.
Its local components are the Langlands quotients
$\mathrm{Lg}(\rho_v,k)$ \cite[\S4.5, p.~25]{BadDS}. These are of
Speh type. At an unramified place such a component is the
unramified constituent of a reducible unramified principal series,
since its Zelevinsky segments are linked for $k\ge2$. So it is not
generic \cite[Theorems~4.2 and~9.7]{Zel80}. A nonzero nondegenerate
coefficient would give a nonzero Whittaker functional on each local
component, by factorization of the restricted tensor product, so it
vanishes. See also
\cite[Proposition~2.1]{JiangLiu}. Here we use the discrete
spectrum of a general linear group over a number field,
and twisting by a norm character does not change a
unipotent Fourier coefficient's vanishing. Rank one
has no residual block. This proof applies to finite
sums of decomposable inducing vectors and every translate.
Continuation as a smooth function on compact sets
\cite[\S2.3, Theorem, part (1)]{BLSpec} proves the
vanishing for all regular parameters.

One can pass to the corresponding closed spectral
subspace without evaluating an arbitrary $L^2$ vector.
Use smooth packets of compact parameter support off
the polar loci. Those loci have measure zero, since
they lie on proper root hyperplanes by
\cite[\S2.3, Theorem, part (6)]{BLSpec}. Finite sums
of packets with smooth compactly supported coefficients
and smooth compact-group-finite block vectors are
dense there, by the induced Hilbert space description
and the Weyl projection in \cite[\S6]{DelSpec}.
The identity just proved holds on their images and
all right translates. Average first by $K_r(L)$ and
convolve at infinity by any fixed smooth compactly
supported function. This maps $L^2$ continuously into
the norm of Lemma~\ref{WhittakerSob}, by putting the
derivatives on the convolution kernel and using the
triangle inequality. Consequently the same vanishing
holds after smoothing on the closed subspace. For
vectors of level $L$ in the derivative domain let the
smoothing tend to the identity, as in that lemma.

\begin{prop}\label{spectralmeasure9}
For a right $K_r(L)$-invariant vector $F$ with
$\|F\|_d<\infty$, the rule
\begin{equation}\label{projectW}
             \lambda_F(B)=\mathcal W_r(\mathsf P_B F)(1)
\end{equation}
on unordered cuspidal data gives a complex measure of
total mass $\mathcal W_r F(1)$. If $w$ is a nonnegative
measurable function of those data, and the corresponding
spectral multiplier $wF$ is of finite norm $\|\ \|_d$,
then
\begin{equation}\label{measureSob}
            \int w\,d|\lambda_F|\ll L^{d/2}\|wF\|_d .
\end{equation}
In this assertion extend multipliers by zero on data
with a residual block.
\end{prop}
\begin{proof}
We proved countable additivity and the assertion on
the total mass above. For a finite disjoint collection
$B_i$ multiply the vectors $\mathsf P_{B_i} F$ by
unit scalars aligning the Whittaker values. By
orthogonality the norm of the sum is at most $\|F\|_d$,
giving the result for $w=1$. For a bounded simple
function the new measure is exactly $w\lambda_F$ by
linearity of the projections. Approximate a nonnegative
$w$ increasingly by bounded simple functions, using
the derivative norm of $wF$ as an upper bound. This
proves \eqref{measureSob}.
\end{proof}

\topic{Conductor weights}
For the connection with the local integrals below, name
the point $(\boldsymbol\rho,t)$ by the \emph{dual} of the
inducing data of the right regular representation. Thus
the block representations in the spectral theorem itself
are $\rho_j^\vee|\det|^{-it_j}$. Passing to duals changes
neither the conductor nor the height bound. The variable
$M$ enters through the function $h_\nu$, independently of the
unitary spectrum.

\begin{lem}\label{Qmultiplier}
There exists $\eta_0>0$ depending only on $k,h$ such that
for all sufficiently large $M$ and $1\le r\le h$ one has
\begin{equation}\label{Qestimate}
 \int Q_{\boldsymbol\rho}(t)^{\eta_0 M}\,d|\lambda_F|
       \ll_M L^{d/2+d_k r\eta_0 M}\|F\|_{\lfloor M/2\rfloor}
\end{equation}
for vectors as before of finite norm on the right.
\end{lem}
\begin{proof}
We first bound the finite conductor on the support.
Suppose the local induced module at $w$ has invariants
under the principal subgroup of exponent $m_w=
\operatorname{ord}_w L$. In the induced realization
restrict a nonzero fixed function to the integral
general linear group. It is nonzero there since
$G(k_w)=P(k_w)G(\mathcal O_w)$, by reduction of a
flag of lattices. More explicitly intersect a flag of
subspaces with the standard lattice. The successive
intersections are saturated, hence the successive free
quotients admit bases lifting to a compatible basis
of the lattice. By normality of the principal subgroup,
a nonzero value of the function is invariant under
the corresponding principal subgroup in every Levi
block. A nonzero invariant component is necessary almost
everywhere on the support of a fixed vector, by compact
averaging in the induced decomposition.

Each cuspidal block is locally generic
\cite[\S1, p.~8]{Cog}. In its expression
as induction from essentially square integrable factors,
a principal invariant of level $m_w$ forces conductor
exponent at most $m_w$ times the dimension for each
factor by \cite[Theorem~1.2]{MYcond}. This applies over the
characteristic zero local field $k_w$, including exponent
zero. The conductor exponents add by
\cite[(2.16)--(2.17), Theorems~3.9--3.10]{Hum}, with additive character of
conductor zero. Duality and unramified twists preserve
the exponent. In dimension one the bound is immediate
by restriction to the unit group. The product of the
finite conductors is therefore at most $L^{d_k r}$.

At an infinite place use the two complex Lie algebra
factors of $\GL_r(\C)$ viewed as a real group. Put
$H$ equal to one plus the maximum modulus of the entries
in all infinitesimal-character lists of the dual
induced representations. These are the two lists
$\nu+it_j\pm b/2$, where $(b,\nu)$ runs through the
characters of $\rho_j$ at the place, by the normalized
induction convention of \eqref{complexexponent}.
The actual spectral lists have the same maximum
modulus. In each block $\sum\Im\nu=0$ summed over its
characters at all infinite places, by the choice of
representatives on the positive real factor. Therefore
$|t_j|\le H$, and all $|b|,|\nu|\le 3H$ by adding and
subtracting the two entries for each character.
Consequently \cite[(3.4)]{HT} gives, for a fixed integer
$B=B(k,h)$,
\[
                 Q_{\boldsymbol\rho}(t)\ll L^{d_k r} H^B .
\]

In each copy of the complex Lie algebra put
\[
    Z_a=\sum_{i_1,\ldots,i_a=1}^r
           E_{i_1 i_2} E_{i_2 i_3}\cdots E_{i_a i_1},
               \qquad 1\le a\le r ,
\]
where $E_{ij}$ are matrix units in the enveloping algebra.
They are central, since in the commutator with $E_{uv}$
the two terms acting on each contracted index cancel
between adjacent factors, also at the cyclic junction.
For the eigenvalue on a list $\lambda$ one has
\[
        z_a(\lambda)=\sum_i\lambda_i^a
                          +\text{a polynomial of degree }<a .
\]
To verify this formula use the normalized triangular
induction with this infinitesimal character as in
\eqref{complexexponent}. Commute the strictly upper
entries to the left, diagonals next, then strictly lower
ones to the right. All commutators reduce the degree.
At the identity the upper entries on the left kill by
left unipotent invariance. A monomial of weight zero
with no upper entries cannot have lower entries, since
all negative roots lie in a common open half-space.

Each diagonal acts there by the corresponding inducing
parameter plus the fixed shift from normalization.
In top degree only a cycle of identical indices can
remain. Centrality gives the formula at every point by
right translation, and hence on every subquotient.
Equivalently, for induction in stages one first performs
the same reordering for the off-block entries. The
remaining element is central in the Levi by equivariance
of the ordering into the two radicals and the Levi.
Evaluation there uses just the individual infinitesimal
characters and the block modulus shift, which is the
same as evaluating in the triangular induction.

There is a constant $C_r$ such that
\[
          H\le C_r(1+\max |z_a|),
\]
taking the maximum over the two factors and all places.
Otherwise for a sequence with $H\to\infty$ and
$\max |z_a|/H\to0$ divide the lists by $H$ and pass
to a convergent subsequence. One limit list has maximum
modulus one, yet its first $r$ power sums vanish after
division of the eigenvalues by $H^a$. Newton's identities
make all its elementary symmetric functions zero,
a contradiction.

Take $s=\lceil B\eta_0 M\rceil$, with $\eta_0$ small
enough that $d+rs\le\lfloor M/2\rfloor$ for large $M$
and $d_k h\eta_0<1/2$. We may estimate $H^{B\eta_0 M}$
by a constant depending on $M$ times $1+\sum|z_a|^s$.
In the spectral representation the multipliers $z_a^s$
act by $Z_a^s$, since the decomposition intertwines
right translations. More explicitly, each derivative
agrees with its fibre derivative by convergence of
difference quotients in the Hilbert norm, taking an
almost everywhere convergent subsequence and testing
against smooth vectors in the fibre. Iterating on the
indicated domain gives the same assertion for words.
Centrality permits applying the scalar bound also to
each of the derivatives of order at most $d$.
The norm of the weighted vector in \eqref{measureSob}
is thus at most a constant times
$L^{d_k r\eta_0 M}\|F\|_{\lfloor M/2\rfloor}$,
first for bounded truncations of the multiplier and
then in the limit. This gives \eqref{Qestimate}.
\end{proof}

\begin{thm}\label{TVproof}
Under the three assumptions of \S\ref{slicelevel},
the decomposition \eqref{unweightedmeasure} and
the bound \eqref{unweightedTV} hold. The construction is
linear on test functions satisfying common bounds. It gives
the endpoint convergence of Proposition~\ref{measurecriterion}
for factorizable test functions with a common archimedean factor
and the zero-slice property there, when the qualitative
assumptions hold for every mixed test function. The exponents $\eta_0,C_0$ in \eqref{unweightedTV}
depend only on $k,h$, and $\mu_0$ may depend also on
$N,c$. Implied constants may depend on the fixed
archimedean test function and the lines.
\end{thm}
\begin{proof}
Use the measure $\lambda_{P_\nu}$ of \eqref{projectW}.
Its integral against the conductor weight in
\eqref{Qestimate}, in absolute variation, is at most
\[
 \ll (XY)^{C_2} Q^{-M}
          (T^{(d_k+1)r}Y)^{d/2+d_k r\eta_0 M}
\]
by Lemmas~\ref{sliceK}, \ref{sliceL2}
and~\ref{Qmultiplier}. Now
\[
 Q^{-M}=L_0^{r d_k M}Y^{-M}X^{-rM}T^{r^2 M}.
\]
Since $d_k r\eta_0<1/2$, the net exponent of $Y$
is at most $-2$ for sufficiently large $M$. Sum
over $\nu$ by Lemma~\ref{sliceK}. The power of $T$
is at most
\[
      \bigl(h^2+(d_k+1)d_k h^2\eta_0\bigr)M
                    +(d_k+1)d_k h^3/2.
\]
One may absorb the last term into $\mu_0$ since
$T\le X$. All powers of $L_0$ are fixed constants.
This proves the uniform bound on unordered data.
It also proves absolute summability of the slice
measures in variation for each of the qualitative
test functions by setting $X=T=1$.

For each point on unordered data with $l$ entries
take the sum of its $l!$ permutations, counting all
repetitions. Integrating this discrete measure against
the sum of the slice measures gives the measures
$\Lambda_D$ on ordered data. This multiplies variation
by at most $h!$. The coefficient $1/l!$ in
\eqref{unweightedmeasure} restores the total mass,
which is the desired Whittaker integral by
\eqref{projectW} and \S\ref{slicelevel}. The projections
depend only on the group, and every step of the
construction is linear. For a finite set $P$ of place
groups use the mixed test function and restrict to slices
supported on $P$. At the endpoints this amounts to
truncation of the two full sums, by the zero-slice
property outside $P$ once all fixed exceptions are in
$P$. Equality of the kernels gives equality of their
projections. Hence both endpoints converge in variation
as claimed.
\end{proof}

The bound only needs a level estimate for the small
embedded block. A level with uncontrolled exponent of
$T$ depending on $N$ would also enter the power
$d_k r\eta_0 M$ in \eqref{Qestimate}, so could not in
general be absorbed into $\mu_0$ before the two lines
were chosen.

\section{Local comparison of Whittaker integrals}\label{whittakercompare}
\sectionopening{In this section, we reduce the comparison \eqref{singleplace} at one place to the local identity \eqref{shellcomparison} (Proposition~\ref{oneplaceproof}) and prove this identity for test functions with local model expansions: we compute the change of additive character (Corollary~\ref{rephase}), the local functional equations at a split group and over a quadratic algebra (Propositions~\ref{splitequal} and~\ref{quadFE}), the exchange of orbital integrals (Theorem~\ref{exchange9}) and the limit at the end orbits (Proposition~\ref{orbitlimit}), and obtain an average of gamma factors (Theorem~\ref{localshellthm} and Corollary~\ref{verifiedshell}).}

\subsection{A single local Whittaker vector for the comparison}\label{singlevector}
\sectionopening{In this subsection, we reduce the comparison \eqref{singleplace} at one place to the local identity \eqref{shellcomparison} for integrals of Whittaker vectors on the mirabolic subgroup (Lemma~\ref{miraline}), and prove that under this identity and the conditions of \S\ref{slicelevel} the measures of Theorem~\ref{TVproof} satisfy \eqref{singleplace} (Proposition~\ref{oneplaceproof}). Lemma~\ref{shellcontinuation} deduces \eqref{shellcomparison} from a meromorphic identity on a far right half-plane, which is established in \S\S\ref{addchange}--\ref{gammaaverage}.}

The comparison \eqref{singleplace} requires no pointwise
spectral expansion of a Whittaker distribution. Both the
sense of the local identity and the sign of the Whittaker
character matter.

First work over one nonarchimedean completion $K$ of $k$
with residue size $q$. Write $G_K=\GL_r(K)$ and let
$P_K$ denote its mirabolic subgroup, the matrices with
last row $(0,\ldots,0,1)$. Put $U=U_r(K)$ and use the
character $\chi$ induced from the local additive
character in \S\ref{geomorbits}. Write $c$ for the
largest integer such that the additive character is
trivial on $|x|\le q^c$. For a positive integer
$a>|c|+1$ put $b=2a+c$ and
\begin{equation}\label{miracompact}
 \begin{split}
  P_a&=\{p\in P_K: |p_{ij}-\delta_{ij}|
                        \le q^{-a+b(j-i)}\},\\
  \theta_a(p)&=\psi_K\left(\sum_{i<r}p_{i,i+1}\right).
 \end{split}
\end{equation}
This is the intersection of the mirabolic with a
diagonal conjugate of the principal group of exponent
$a$. In particular it is a compact subgroup. The
cross terms in each first superdiagonal of a product
are of size at most $q^{-2a+b}=q^c$ after subtracting
the two original first superdiagonals. Thus $\theta_a$
is a character. Every $p\in P_a$ is $u v$ with
$u\in U\cap P_a$ and $v\in P_a$ lower triangular,
congruent to one modulo the $a$-th power of the maximal
ideal. In fact undo the diagonal conjugation and eliminate
upper entries from the last column to the first, using
unit pivots and upper row operations congruent to one.
On conjugating back, entries below the diagonal only
get smaller. In particular $\theta_a(p)=\chi(u)$.

\begin{lem}\label{miraline}
Let $\sigma$ be an irreducible admissible smooth complex
representation of $G_K$ admitting a $\chi^{-1}$-Whittaker
model. In that model the space of smooth functions $W$
transforming on the right by $\theta_a^{-1}$ under $P_a$
has dimension at most one. For all sufficiently large
$a$ there is a unique such function $W_a$ with $W_a(1)=1$.
On $P_K$ it is supported on $UP_a$, with
\[
                  W_a(up)=\chi(u)^{-1}\theta_a(p)^{-1}.
\]
\end{lem}
\begin{proof}
For rank one this follows from the character description.
In general the Whittaker model is unique
\cite[Theorem~1.2]{Cog}, and restriction to $P_K$ is
injective by \cite[Theorem~1.1 and the paragraph following
it]{MMkir}. The latter applies in its complex specialization
to the Whittaker image. This image is admissible, generated
by any one nonzero vector by irreducibility, with twisted
coinvariants of dimension one since their full algebraic
dual is precisely the space of Whittaker functionals for
the chosen character. All nondegenerate characters in the
statement are conjugate by a diagonal matrix.

Suppose $W(g)\ne0$ for $g\in P_K$. Induct down the rows,
supposing rows below $i$ are already the standard ones.
For $k\le i$ use the right action of
$1+tE_{k,i+1}$ for $|t|\le q^{-a+b(i+1-k)}$.
Its conjugate by $g$ adds $t$ times column $k$ of $g$
to column $i+1$ of the identity and is upper unipotent,
since row $i+1$ of $g^{-1}$ is standard and the entries
of column $k$ below $i$ vanish. Comparing the two
characters gives
\[
 \psi_K((g_{ik}-\delta_{ik})t)=1,\qquad
 |g_{ik}-\delta_{ik}|\le q^{c+a-b(i+1-k)}
                            =q^{-a+b(k-i)} .
\]
Use left upper unipotents to clear entries of row $i$
to the right. The matrix obtained from the identity by
replacing just row $i$ with the resulting row belongs
to $P_a$ and is invertible by the bound for $k=i$.
Multiplying by its inverse on the right makes row $i$
standard and leaves lower rows unchanged. Each operation
preserves nonvanishing. Iteration gives $g\in UP_a$.
This proves the support assertion and the dimension
bound by injectivity.

Choose any Whittaker function with value one at the
identity. For large $a$ it is fixed on the right by
the lower factors $v$ above. Averaging its right
translates by $p\in P_a$ against $\theta_a(p)$ with
probability Haar measure gives the desired function.
At one each integrand is one by the factorization
$p=uv$. The average is a finite linear combination of
smooth vectors by compactness and local constancy.
\end{proof}

At a finite place group $v$ of $F$ take products over
$w\mid v$ of these groups and characters. Write
$G_v'=\prod_{w\mid v}\GL_r(k_w)$ and use $\chi_v$ for
the product character. At a spectral point
$\omega=(\boldsymbol\rho,t)$ let $\sigma_{\omega,v}$
be the smooth dual of the local action on the right
spectral representation. In our convention it is the
product, over $w\mid v$, of the normalized inductions of
\[
                  \rho_{j,w}|\det|_w^{it_j}.
\]
Indeed duality in unitary induction uses the invariant
pairing over the compact picture, in which the two
modulus half powers give the change of measure on the
flag space. Equivalently complex conjugation realizes
the dual on unitary representations and commutes with
normalized induction. The unitary block representations
factor by \cite[Theorem~3.6]{CogFields}. The induced
space itself separates the places of $v$ from all
others by the product compact realization.

In that realization impose equivariance for the
compact intersections with the parabolic by averaging.
The intersection and its projection factor across
the two sets of places, so the resulting Hilbert space
is the tensor product of the two images. The local
induction is irreducible by Bernstein's theorem
\cite[Theorem~1.1]{SechU}, applied successively to
unitary irreducible factors over $k_w$. Hence on a
generic fibre there is a common special vector $W_a$
for the group, the product of those of Lemma~\ref{miraline}
for large $a$. Here generic means admitting the
indicated local Whittaker models. The product version of
uniqueness follows by fixing one argument at a time in
a multilinear form on pure tensors. The smooth vectors
for the product are spanned by pure tensors since their
compact open fixed spaces are products of finite
dimensional fixed spaces.

\topic{The local integrals}
Suppose the test functions factor across finite place groups
and the infinite places, with fixed product measures
as in \S\ref{geomorbits} and a common archimedean test function.
At $v$ write $H_{D,v}(y)$ for \eqref{geomH} with the
local test function, unipotent coordinates and absolute values
at the group. Keep the determinant exponent $(N-r-1)/2$.
The shell at valuation sum $j\in\mathbb Z$ is
\begin{equation}\label{localshell}
 f_{D,j}(y;z)=\one_{|\det y|_v=q_v^{-j}}|\det y|_v^z
                          H_{D,v}(y),
 \qquad |\det y|_v=\prod_{w\mid v}|\det y_w|_w .
\end{equation}
Here $z\in\C$ is unrelated to central scaling. The exponent of $q_v$ in the shell is
$-j$. We take $H_{D,v}$ from the actual local factor
including its scalar normalization. A common local
measure factor for the two test functions may be absorbed into
the complementary coordinates.

Use the qualitative hypotheses of \S\ref{slicelevel}
for both test functions and their mixed products, including the
corresponding local size conditions. Each shell is
compactly supported by the finite-coordinate argument
of Lemma~\ref{sliceL2}. It is locally constant, for
the level argument of Lemma~\ref{sliceK} works with
fixed $j$. Moreover there is a single small mirabolic
congruence group fixing all the shells of both test functions
on the right. In the proof of that lemma take $p$
mirabolic in their common embedded invariance group.
The last row of $p^{-1}$ is standard, so the character
is unchanged without a bound on the first column of
$A$. This uniformity in $j$ is the reason to use
the mirabolic.

For $\delta=0,1$ use the old and new test functions at $v$
respectively. Denote their factors in
\S\ref{measurecompare} by $B_0(\omega), B_1(\omega)$.
For a generic fibre set
\[
         J_{\delta,j}(\omega,a;z)=
             \int_{G_v'} f_{\delta,j}(y;z)
                           W_a(y)\,dy .
\]
We will need just the following local assertion.
For almost all such $\omega$ and all sufficiently
large $a$ depending on $\omega$, whenever both series
converge absolutely at $M$,
\begin{equation}\label{shellcomparison}
       B_1(\omega)\sum_j J_{0,j}(\omega,a;M)
            = B_0(\omega)\sum_j J_{1,j}(\omega,a;M) .
\end{equation}
Here almost everywhere refers to the cuspidal parameter
measure in the spectral theorem, with counting of the
discrete representations. There are no arithmetic weights on
these parameters.

The following four lemmas supply the technical steps of the
next proof. In them $T(f)=\mathcal P_{h^v\otimes f}$ is the
function defined in that proof, and \eqref{Tactions} is the
identity proved there by a change of variables. Neither depends on
these lemmas.

\begin{lem}\label{slicesplit}
Suppose $\Phi_\delta=\Phi_{\delta,v}\otimes\Phi^v$ for $\delta=0,1$,
with one factor $\Phi^v$ outside $v$, and that the qualitative
hypotheses of \S\ref{slicelevel} hold for both test functions. Let $\nu$ be
a slice with $\nu_v=j$, and write $\nu^v$ for its other entries.
For every $a=(a_v,a^v)\in G_v'\times\GL_r(\A_k^v)$ the following
integrals converge absolutely, the second whenever some
$\Phi_{\delta,v}$ is nonzero:
\[
 I_{\delta,v}(a_v)=\int_{\mathcal B_{r,v}}
   \Phi_{\delta,v}(S(a_v)\cdot b_v)\chi_{N,v}(b_v)^{-1}\,db_v,
 \qquad
 I^v(a^v)=\int_{\mathcal B_r^v}
   \Phi^v(S(a^v)\cdot b^v)\chi_N^v(b^v)^{-1}\,db^v .
\]
Moreover $h_\nu=h^v\otimes f_{\delta,j}(\cdot;M)$
with
\[
   h^v(a^v)=\one_{\nu^v}(a^v)\,|\det a^v|^{M+(N-r-1)/2}\,I^v(a^v),
\]
which does not depend on $\delta$.
\end{lem}
\begin{proof}
Write $\A_k=k_v'\times\A_k^v$. Then $\mathcal B_r(\A_k)
=\mathcal B_{r,v}\times\mathcal B_r^v$ as locally compact groups,
also on the anti-invariant coordinates. A Haar measure on a
product is a product of Haar measures. Take $db_v$ to be the
local measure in \eqref{localshell} and choose $db^v$ so that
$db=db_v\,db^v$. Since $\psi=\psi_v\psi^v$ we have
$\chi_N=\chi_{N,v}\chi_N^v$. The action $s\cdot x=x^{-1}s\bar x$
is computed separately at each place of $F$. Hence
$S(a)\cdot b=(S(a_v)\cdot b_v,\,S(a^v)\cdot b^v)$, and
$\Phi_\delta(S(a)\cdot b)$ is the product of the two local values.

If $\Phi_{\delta,v}=0$ then $h_\nu=0$ and $f_{\delta,j}=0$. If
$\Phi^v=0$ then $h_\nu=0$ and $h^v=0$. Otherwise fix $s_v^0$ with
$\Phi_{\delta,v}(s_v^0)\ne0$ and $s^{v,0}$ with
$\Phi^v(s^{v,0})\ne0$. If $\Phi^v(s^v)\ne0$ then $(s_v^0,s^v)$
lies in the support of $\Phi_\delta$. Hence \eqref{gradedlevel}
holds for $s^v$ at every finite place outside $v$, with the
components of a norm-one scalar idele. In the same way it holds
for $s_v$ at the places over $v$ whenever $\Phi_{\delta,v}(s_v)\ne0$.
Condition~3 with the empty word gives
$|\Phi^v(s^v)|\le C|\Phi_{\delta,v}(s_v^0)|^{-1}A(s^v)^{-\kappa}$,
because $A$ depends only on the archimedean components.

Fix $a_v$, and let $j'$ be the valuation sum of $\det a_v$. The
integer $D_v$ of Lemma~\ref{sliceK} is determined by $j'$, and
$0\le\delta_w\le D_v$ for $w\mid v$. The first paragraph of the
proof of Lemma~\ref{sliceL2} uses only \eqref{gradedlevel} at the
places concerned. At the places over $v$ it confines $b_v$ to a
compact set on the support of the integrand. Then $S(a_v)\cdot b_v$
lies in a compact subset of $S(F_v)$. The function
$\Phi_{\delta,v}=\Phi_\delta(\cdot,s^{v,0})/\Phi^v(s^{v,0})$ is
locally constant, hence bounded on compact sets. Hence $I_{\delta,v}(a_v)$ converges
absolutely.

Fix $a^v$. Its determinant is a unit almost everywhere, so its
valuation sums have finite support. At finite places outside $v$
the same paragraph bounds $b^v$ in boxes that are integral almost
everywhere, of finite total volume by the second paragraph of that
proof. At infinity $P$ is fixed, and the third paragraph bounds
the archimedean coordinates of $b$ by $O((HP)^{C_4})$. The part
with $2^k\le H<2^{k+1}$ has volume $O((2^kP)^{C_5})$. Since
$A(s)\asymp H^2$, the integrand is $O(2^{-2\kappa k})$ there. The
sum over $k\ge0$ converges for $\kappa>C_5/2$, and $\kappa$ is
sufficiently large. Hence $I^v(a^v)$ converges absolutely.

Tonelli gives the absolute integral
$\int|\Phi_{\delta,v}|\,db_v\int|\Phi^v|\,db^v<\infty$.
By Fubini, the integral in \eqref{geomH} equals
$I_{\delta,v}(a_v)I^v(a^v)$ for every $a$. We have
$|\det a|_{\A_k}=|\det a_v|_v|\det a^v|$ and
$\one_\nu(a)=\one_{|\det a_v|_v=q_v^{-j}}(a_v)\one_{\nu^v}(a^v)$.
Multiply by $|\det a|^{M+(N-r-1)/2}$ and compare with
\eqref{localshell}. The factor $\Phi^v$ and the measure $db^v$
are common to $\delta=0,1$.
\end{proof}
\begin{lem}\label{sliceT}
Let $f$ be compactly supported and locally constant on $G_v'$.
Assume $f_{\delta,j}(\cdot;M)\ne0$ for some $\delta$; otherwise the
slice contributes zero to both measures. Then $h^v\otimes f$ and
$T(f)$ are right invariant under some $K_r(L')$, and
$\|T(f)\|_{\lfloor M/2\rfloor}<\infty$. In particular
$\|T(f)\|_d<\infty$.
\end{lem}
\begin{proof}
For each $y$ in the support choose a compact open $K_y$ with $f$
constant on $yK_y$. Finitely many $y_iK_{y_i}$ cover the support.
Put $K_f=\bigcap_iK_{y_i}$. If $f(x)\ne0$ and $k\in K_f$, then
$x,xk\in y_iK_{y_i}$ for some $i$, so $f(xk)=f(x)$. If $f(x)=0$
then $f(xk)=0$, by the same argument applied to $xk$ and $k^{-1}$.
So $f$ is right $K_f$-invariant.

Choose $y_0$ with $f_{\delta,j}(y_0;M)\ne0$. By Lemma~\ref{sliceK},
$h_\nu$ is right invariant under $K_r(L)$. Let $k$ lie in the
component of $K_r(L)$ outside $v$. By Lemma~\ref{slicesplit},
$h^v(a^vk)f_{\delta,j}(y_0;M)=h_\nu(y_0,a^vk)=h_\nu(y_0,a^v)
=h^v(a^v)f_{\delta,j}(y_0;M)$. Hence $h^v\otimes f$ is right
invariant under $K_f$ times that component. Choose $n$ with
$\prod_{w\mid v}(1+\varpi_w^nM_r(\mathcal O_w))\subseteq K_f$. Then this
group contains $K_r(L')$ for $L'=L\ell^n$, with $\ell$ the rational
prime below $v$. The definition
\eqref{geomP} preserves right invariance.

For the derivatives follow the proof of Lemma~\ref{sliceL2} with
these changes. First, there is no $b$-variable at $v$. By
compactness of the support there is $m\ge0$ such that $y$ and
$y^{-1}$ have entries in $\varpi_w^{-m}\mathcal O_w$ for $w\mid v$
on the support of $f$. Replace $J$ by $J\ell^m$, where $\ell$ is
the rational prime below $v$. At the other finite places the
coordinate bounds hold as in the proof of Lemma~\ref{slicesplit}.
Second, $|f|$ takes finitely many values. Third, an archimedean
word satisfies $\mathcal D(h^v\otimes f)=(\mathcal D h^v)\otimes f$.
Condition~3 for $\Phi^v$ follows by dividing by
$\Phi_{\delta,v}(s_v^0)$, since $d(p)$ at infinity acts only on
archimedean components. Differentiation under the $b^v$-integral is
then as before. The determinant factor is
$(Q^v)^{-M-c_0}|\det a|_\infty^{M+c_0}$, with
$Q^v=\prod_{v'\ne v}q_{v'}^{\nu_{v'}}$ fixed. Hence
\eqref{derivbox} holds with $X=1$, the factor $Q^{-M}$ being
replaced by a constant. Fourth, in the quotient estimate the
$v$-component of $\mathcal D_0$ is the compact open set defined by
the bounds on $y,y^{-1}$. Rational matrices in
$\mathcal D_0\mathcal D_0^{-1}$ become integral after multiplication
by $(J\ell^m)^2$, so the count is $O((J\ell^mHP)^{C_6})$. The
geometric series in $P$ and then in $H$ converge for large $M$ and
$\kappa$, exactly as before. This gives
$\|\mathcal D T(f)\|_2<\infty$ for every word of order at most
$M/2$. Since $d=d_kr^2\le d_kh^2$ and $M$ is large in terms of
$k,N,h$, we have $d\le M/2$.
\end{proof}
\begin{lem}\label{chamberrep}
For a sorted list $\boldsymbol\rho=(\rho_1,\ldots,\rho_l)$ let
$W_{\boldsymbol\rho}$ be the group of permutations $\varsigma$ with
$\rho_{\varsigma(i)}=\rho_i$ for all $i$, acting on $\R^l$. Put
\[
 C_{\boldsymbol\rho}=\{t\in\R^l:\ t_i<t_{i'}\text{ whenever }i<i'
                       \text{ and }\rho_i=\rho_{i'}\}.
\]
Let $V_{\boldsymbol\rho}$ be the compact-picture space of
$I_{\boldsymbol\rho,t}$, the induction from the blocks
$\rho_i^\vee|\det|^{-it_i}$. There is a unitary operator $\mathcal U$
from the cuspidal-induced subspace of $L^2([G])$ onto
$\bigoplus_{\boldsymbol\rho}L^2(C_{\boldsymbol\rho},
V_{\boldsymbol\rho};dt)$ with the following properties.
\begin{enumerate}
\item $\mathcal U R(g)\mathcal U^{-1}$ is multiplication by
$t\mapsto I_{\boldsymbol\rho,t}(g)$.
\item $\mathcal U\mathsf P_B\mathcal U^{-1}$ is multiplication by
$\one_B$.
\item $V_{\boldsymbol\rho}=V_{\boldsymbol\rho,v}\hat\otimes
V_{\boldsymbol\rho}^v$, where $g\in G_v'$ acts by
$\pi_{\omega,v}(g)\otimes1$.
\end{enumerate}
An orthonormal basis of the separable space $V_{\boldsymbol\rho}^v$
identifies $V_{\boldsymbol\rho}$ with a direct sum of copies of
$\pi_{\omega,v}$.
\end{lem}
\begin{proof}
Association classes of cuspidal data for $\GL_r$ correspond to
multisets of normalized representations, hence to sorted lists. For the
representative $(M_{\boldsymbol\rho},\pi_{\boldsymbol\rho})$ the
Weyl group of the datum is $W_{\boldsymbol\rho}$. By the spectral
theorem in the form of \cite[Theorems~6.1 and~7.8]{DelSpec} and
\cite[\S3.1, Theorem~3.1]{LapSpec}, wave packets give an isometry,
up to constants $c_{\boldsymbol\rho}$, from the space of
$\phi\in L^2(\R^l,V_{\boldsymbol\rho})$ with
$\phi(wt)=M(w,t)\phi(t)$ for $w\in W_{\boldsymbol\rho}$ onto the
part of $L^2([G])$ belonging to $\boldsymbol\rho$. This isometry
intertwines $I_{\boldsymbol\rho,t}(g)$ with $R(g)$, as in
\S\ref{specvariation}. The packets in \cite[\S6]{DelSpec} are integrals of Eisenstein
series $E_P(g,\phi(\lambda),\lambda)$ over $i\mathfrak a_P^*$, with
$\phi$ valued in the square-integrable forms on the Levi. Our
indexing of $I_{\boldsymbol\rho,t}$ by the blocks
$\rho_i^\vee|\det|^{-it_i}$ differs from
Delorme's notation by the passage from $\rho_i$ to $\rho_i^\vee$ and
the change of variables $t\mapsto-t$. The
substitution $t\mapsto-t$ preserves Lebesgue measure and maps the
chambers to the reversed chambers. On real $t$ the operators $M(w,t)$ are
unitary and continuous in $t$. They satisfy
$M(w_1w_2,t)=M(w_1,w_2t)M(w_2,t)$ and
$M(w,t)I_{\boldsymbol\rho,t}(g)=I_{\boldsymbol\rho,wt}(g)M(w,t)$
\cite[\S2.3, Theorem, parts (3)--(5)]{BLSpec}.

The complement of $\bigcup_wwC_{\boldsymbol\rho}$ lies in the
hyperplanes $t_i=t_{i'}$ with $i\ne i'$ and $\rho_i=\rho_{i'}$, so
it is null. Off these hyperplanes each point is $wt$ for a unique
$w$ and a unique $t\in C_{\boldsymbol\rho}$, by sorting within each
group of equal representations. Set
$\mathcal U(\phi)=(c_{\boldsymbol\rho}|W_{\boldsymbol\rho}|)^{1/2}
\phi|_{C_{\boldsymbol\rho}}$. Since $\|\phi(wt)\|=\|\phi(t)\|$,
this map is isometric. Given $\psi\in L^2(C_{\boldsymbol\rho},
V_{\boldsymbol\rho})$, put $\phi(wt)=(c_{\boldsymbol\rho}
|W_{\boldsymbol\rho}|)^{-1/2}M(w,t)\psi(t)$ for
$t\in C_{\boldsymbol\rho}$. This is well defined almost everywhere
and measurable, and the cocycle relation gives the Weyl relations.
So $\mathcal U$ is onto. Assertion (1) follows from the
equivariance of the packets. The intertwining relation for $M(w,t)$
shows that multiplication by $I_{\boldsymbol\rho,t}(g)$ preserves the
space of sections satisfying the Weyl relations. By definition $\mathsf P_B$ multiplies Weyl-invariant
sections by the symmetric indicator of $B$, which gives (2). The
factorization (3) is the product compact realization in
\S\ref{singlevector}, lines preceding the definition of $W_a$ on
generic fibres.
\end{proof}
\begin{lem}\label{fibrelinear}
Let $\mathcal S$ be the space of compactly supported locally
constant functions on $G_v'$, and let $\mathfrak D$ be the finite
set of archimedean words of order at most $d$. Write
$\mathsf P_{\rm cus}$ for the cuspidal-induced projection. There is
a null set $\mathcal N$ with the following property. For
$\omega\notin\mathcal N$ there is a linear map
$T_\omega:\mathcal S\to\bigoplus_{\mathcal D\in\mathfrak D}
V_{\boldsymbol\rho}$ such that:
\begin{enumerate}
\item for each $f$, $T_\omega(f)_{\mathcal D}
=(\mathcal U\mathsf P_{\rm cus}\mathcal DT(f))(\omega)$ for almost
every $\omega$;
\item $T_\omega(R_gf)=\pi_{\omega,v}(g)T_\omega(f)$ for all
$g\in G_v'$;
\item $T_\omega(L_uf)=\chi_v(u)^{-1}T_\omega(f)$ for all
$u\in U_r(k_v')$;
\item $T_\omega(f)$ is fixed by every compact open subgroup fixing
$f$ on the right.
\end{enumerate}
\end{lem}
\begin{proof}
Put $K_n=\prod_{w\mid v}(1+\varpi_w^n M_r(\mathcal O_w))$. Every
compact open subgroup contains some $K_n$. Since $G_v'$ is
$\sigma$-compact and $K_n$ is open, the set $\mathcal C$ of all
cosets $yK_n$, $n\ge1$, is countable. Put $\Gamma=\GL_r(k)$ and
$\Gamma_U=U_r(k)$, embedded diagonally. They are countable and,
by weak approximation, dense in $G_v'$ and in $U_r(k_v')$
respectively.

For $c\in\mathcal C$ and $\mathcal D\in\mathfrak D$ fix a Borel
representative $\tau_{c,\mathcal D}$ of
$\mathcal U\mathsf P_{\rm cus}\mathcal DT(\one_c)$. The map
$f\mapsto\mathcal DT(f)$ is linear. Archimedean derivatives commute
with right translation at $v$. $\mathsf P_{\rm cus}$ commutes with
right translations and their generators. Combined with
\eqref{Tactions} and Lemma~\ref{chamberrep}(1), this gives the
following identities, each almost everywhere.
\begin{enumerate}
\item[(R1)] For $n'\ge n$: $\tau_{yK_n,\mathcal D}
=\sum_{k\in K_n/K_{n'}}\tau_{ykK_{n'},\mathcal D}$.
\item[(R2)] For $\gamma\in\Gamma$: write $R_\gamma\one_c$ as a sum
of indicators $\one_{c_i}$ of $K_m$-cosets, where
$K_m\subseteq\gamma K_n\gamma^{-1}$. Then $\sum_i\tau_{c_i,\mathcal D}
=\pi_{\omega,v}(\gamma)\tau_{c,\mathcal D}$.
\item[(R3)] For $u\in\Gamma_U$: $\tau_{uc,\mathcal D}
=\chi_v(u)^{-1}\tau_{c,\mathcal D}$.
\item[(R4)] Let $c=yK_n$ and $H_c=U_r(k_v')\cap yK_ny^{-1}$. If
$\chi_v$ is nontrivial on $H_c$, then $\tau_{c,\mathcal D}=0$.
Indeed for $u\in H_c$ we have $L_u\one_c=\one_c$, so
\eqref{Tactions} gives $T(\one_c)=\chi_v(u)^{-1}T(\one_c)$. Taking
$\chi_v(u)\ne1$ gives $T(\one_c)=0$.
\end{enumerate}
These are countably many relations. Let $\mathcal N$ be the union
of their exceptional sets.

Fix $\omega\notin\mathcal N$. For $f=\sum_ia_i\one_{c_i}$ with
$c_i\in\mathcal C$, put $T_\omega(f)_{\mathcal D}
=\sum_ia_i\tau_{c_i,\mathcal D}(\omega)$. This does not depend on
the expression. By (R1), two expressions can be rewritten at a
common level $K_m$. At a fixed level the cosets are disjoint, so
the coefficients are the values of $f$. Hence $T_\omega$ is well
defined and linear. Assertion (1) holds because both sides are
finite linear combinations of the same classes.

By (R2) and linearity, (2) holds for $g\in\Gamma$. Let $f$ be right
$K$-invariant. For $\gamma\in\Gamma\cap K$ we have $R_\gamma f=f$,
hence $\pi_{\omega,v}(\gamma)T_\omega(f)=T_\omega(f)$. Now
$\Gamma\cap K$ is dense in $K$, and a strongly continuous unitary
representation has closed vector stabilizers. This proves (4). For
general $g$ choose $\gamma\in\Gamma\cap gK$, so that $g=\gamma k$
with $k\in K$. Then $R_gf=R_\gamma f$, and
$\pi_{\omega,v}(g)T_\omega(f)=\pi_{\omega,v}(\gamma)T_\omega(f)
=T_\omega(R_\gamma f)$. This proves (2).

For (3) take $f=\one_c$ with $c=yK_n$, and $u\in U_r(k_v')$. Choose
$u'\in\Gamma_U\cap uH_c$, say $u'=uh$ with $h\in H_c$. Then
$uc=u'c$, and by (R3)
$T_\omega(L_u\one_c)=T_\omega(\one_{u'c})
=\chi_v(u')^{-1}T_\omega(\one_c)$. If $\chi_v$ is trivial on $H_c$
then $\chi_v(u')=\chi_v(u)$. Otherwise $T_\omega(\one_c)=0$ by
(R4), and both sides vanish. Linearity gives (3) for all $f$. By
(4) each component of $T_\omega(f)$ in each copy of
$\pi_{\omega,v}$ is fixed by a compact open subgroup, hence smooth.
\end{proof}

\begin{prop}\label{oneplaceproof}
Under the hypotheses just stated, including
\eqref{shellcomparison}, the measures of
Theorem~\ref{TVproof} satisfy \eqref{singleplace}.
\end{prop}
\begin{proof}
Keep all places outside $v$ fixed and prescribe their
valuation sums, supported in $P\setminus\{v\}$. The
corresponding slice kernels for the two choices at $v$
are $h^v\otimes f_{\delta,j}(\cdot;M)$ with one common
complementary kernel $h^v$. This is Lemma~\ref{slicesplit}.
For a compactly supported locally constant $f$ on
$G_v'$ define
\[
                 T(f)=\mathcal P_{h^v\otimes f}.
\]
These functions have finite derivative norm of order
$d$ and some finite level by Lemma~\ref{sliceT}.
If the complementary kernel vanishes all conclusions
are immediate.

Write $R_g f(x)=f(xg)$ and $L_u f(x)=f(u^{-1}x)$
on the local group. Then
\begin{equation}\label{Tactions}
      T(R_g f)=R_g T(f),\qquad
      T(L_u f)=\chi_v(u)^{-1}T(f)\quad(u\in U_r(k_v')) ,
\end{equation}
where $k_v'=\prod_{w\mid v} k_w$. For the second identity
replace $t$ by $tu$ in \eqref{geomP}. The Whittaker
functional has the opposite transformation,
$\mathcal W_r(R_u F)(1)=\chi_v(u)\mathcal W_r F(1)$.

Choose $a$ large enough that the lower factors in
\eqref{miracompact} fix both families of shells
on the right. Define the averaging operator on the
right action by
\[
           \mathcal A_a F=\int_{P_a}\theta_a(p)^{-1}R_p F\,dp ,
\]
using product notation and probability Haar measure
at the group. For $F=T(f_{\delta,j})$, and every
Borel set $B$, the factorization $p=uv$ and the
transformation law of the Whittaker functional give
\begin{equation}\label{averagepreserves}
    \mathcal W_r(\mathsf P_B\mathcal A_a F)(1)
                 =\mathcal W_r(\mathsf P_B F)(1).
\end{equation}
Indeed $\mathsf P_B$ commutes with all right translations
including the lower factors. This average is finite on
each fixed smooth finite-place vector, even though
$P_a$ need not be open in $G_v'$.

\topic{Fibre comparison}
Represent the cuspidal inducing space on one measurable
chamber for block permutations as in Lemma~\ref{chamberrep},
with all multiplicities in the complementary Hilbert factor.
By Lemma~\ref{fibrelinear}, on a common set of full measure
the images of $DT(f)$, for all derivatives $D$ of order at
most $d$, give a linear map $T_\omega$ from the local
compactly supported locally constant functions into a direct
sum of copies of the local Hilbert representation
$\pi_{\omega,v}$, with \eqref{Tactions} in the fibre and
smooth images. No continuity statement for a linear
functional on the full direct integral is needed.

In any one copy write $\sigma=\pi_{\omega,v}^\vee$ for
the smooth dual and $\langle w,\cdot\rangle$ for the
bilinear pairing with a smooth vector $w$ of $\sigma$.
Write $e_K$ for the normalized indicator of a compact
open subgroup $K\subset G_v'$. Define
\[
             \ell(w)=\langle w,T_\omega(e_K)\rangle
                                  \qquad(w\in\sigma^K)
\]
in that copy. For a smaller compact open subgroup
$K'\subset K$, right averaging $e_{K'}$ over $K$
gives $e_K$, so \eqref{Tactions} proves independence
of $K$ by intersections. Since $G_v'$ is unimodular,
$L_y e_K=R_{y^{-1}}e_{yKy^{-1}}$ for $y\in G_v'$.
It follows that
\begin{equation}\label{Tfibre}
       \langle w,T_\omega(f)\rangle
             =\int_{G_v'} f(y)\ell(\sigma(y)w)\,dy .
\end{equation}
In fact partition the support into cosets $yK$ on
which both $f$ and $\sigma(y)w$ are constant, taking
$K$ small enough to fix $w$. Apply the translate identity
to each normalized indicator and multiply by its volume.
Taking $f=L_u e_K$ in this calculation shows
$\ell(\sigma(u)w)=\chi_v(u)^{-1}\ell(w)$ by
\eqref{Tactions}. Thus every copy vanishes in the
nongeneric case, by the separating smooth dual.
This dual separates since the local action is unitary
and averaging over a compact open subgroup fixing
a given vector preserves its inner product with that
vector.

In the generic case apply \eqref{Tfibre} after averaging
by $\mathcal A_a$. The transpose of this averaging sends
$w$ to
\[
        w'=\int_{P_a}\theta_a(p)^{-1}\sigma(p^{-1})w\,dp .
\]
This is a $\theta_a^{-1}$-vector. For all large $a$
the function $y\mapsto\ell(\sigma(y)w')$ is therefore
$\ell(w') W_a(y)$ by Lemma~\ref{miraline}, also when
$\ell=0$. Hence all projected derivative tuples for
the shells satisfy the cross identities
\[
 J_{\delta',j'}(\omega,a;M)\,
        \mathcal A_a T_\omega(f_{\delta,j})
  = J_{\delta,j}(\omega,a;M)\,
        \mathcal A_a T_\omega(f_{\delta',j'}) .
\]
Moreover a zero $J_{\delta,j}$ forces the corresponding
tuple to vanish. These assertions hold simultaneously
in all copies. The averages in this argument may be
computed as finite sums in the group, since the
shell functions have open right stabilizers and the
averaging group is compact.

\topic{Passing back to measures}
For each pair of averaged shell vectors choose a common
finite level. By Lemma~\ref{WhittakerSob} the evaluation
on their entire level space is a bounded linear functional
of the derivative tuple in the direct sum of $L^2$ spaces.
It extends to the closure of that subspace, and orthogonal
projection gives an extension to the whole direct sum.
Represent it by inner product with a vector there.
In spectral coordinates, evaluation after $\mathsf P_B$
is then integration over $B$ of the fibre inner products.
This proves that the shell measures have densities and,
by \eqref{averagepreserves}, their densities
$d_{\delta,j}(\omega)$ for the original vectors satisfy
the same cross identities and vanishing assertions.

There are only countably many pairs of shells and
integers $a$. Thus outside a single null set all densities
satisfy, at each generic point and each sufficiently
large $a$,
\[
            d_{\delta,j}(\omega)=
                    c_{\omega,a} J_{\delta,j}(\omega,a;M)
                         \qquad(\delta=0,1,\ j\in\mathbb Z)
\]
with a common scalar. To see this, use any nonzero
$J$ in the identities, or take scalar zero if they
all vanish. This is a pointwise argument, requiring
no measurable choice of Whittaker functional. The
possible changes of level used for pairs are harmless
by uniqueness of the density of the fixed measure in
\eqref{projectW}.

By Theorem~\ref{TVproof} the absolute densities of
the shell measures are summable in $j$ almost everywhere,
since their integrals sum to a finite number. Wherever
$c_{\omega,a}\ne0$, both series in \eqref{shellcomparison}
therefore converge absolutely. Multiplying that identity
by the common scalar proves the same identity with
the densities in place of $J$. It holds trivially at
the remaining points, including the nongeneric fibres.
Integrate, sum over complementary slices and return
to ordered data as in Theorem~\ref{TVproof}. This is
\eqref{singleplace}. The factors $B_0,B_1$ are symmetric
in block data, continuous and bounded on compact sets
of heights for each fixed list, which justifies these
measure comparisons.
\end{proof}

\begin{lem}\label{shellcontinuation}
Write $B_\delta(z)$ for the multiplier in
\eqref{shellcomparison} with $s_j=z+it_j$. Suppose
the shell sums for $\delta=0,1$ agree on a sufficiently
far right half-plane with meromorphic functions
$J_\delta(z)$, and
\[
             J_0(z) B_1(z)=J_1(z) B_0(z)
\]
meromorphically there. If both sums are absolutely
convergent at $M$, then \eqref{shellcomparison} holds.
\end{lem}
\begin{proof}
Write $S_\delta(z)$ for the shell sums.
\emph{The multipliers are entire.} At an exceptional group
$B_\delta(z)$ is the epsilon factor. At every group the epsilon part
is a finite product of local factors $c\,q_v^{-e(z+it_j)}$, as in
the proof of Proposition~\ref{epsfamily}, so it is entire and
nowhere zero. At a nonexceptional group the model part is
$\mathcal L_{f_v}=P/R$, with $P$ a polynomial in the list entries
by Lemma~\ref{imbalance}. The positive entries are
$\alpha_{\rho_j^*,\cdot}(w)\zeta' q_v^{-1/2+z+it_j}$ and the
negative ones are $\alpha_{\rho_j,\cdot}(w)\zeta''q_v^{-1/2-z-it_j}$,
with $|\zeta'|=|\zeta''|=1$. Thus $P$ is a polynomial in
$q_v^{\pm z}$. Each factor of $R$ is $1-xy$ with $x$ positive and
$y$ negative, and $xy$ does not depend on $z$. So $R(z)=R(M)$.

The first estimate of Lemma~\ref{logcond} gives
$|p_m(\alpha)|\le\rk(\pi)\,q^{m(1/2-\alpha)}$ for the power sums of
the roots. The series $\sum_mp_m(\alpha)X^m
=\sum_i\alpha_iX/(1-\alpha_iX)$ is rational. It has a pole at each
$\beta^{-1}$, $\beta$ a distinct nonzero root, with residue
$-c_\beta/\beta\ne0$, where $c_\beta$ is the multiplicity. By
Cauchy--Hadamard, $\max_i|\alpha_i|=\limsup_m|p_m|^{1/m}
\le q^{1/2-\alpha}$. Hence $|xy|\le q^{-2\alpha}$ and
$|1-xy|\ge1-2^{-2\alpha}>0$. So $R(M)\ne0$, which is also the
bound in the proof of Theorem~\ref{meancontinuation} under
\eqref{meanregion} with $\sigma=M$, $\eta=\alpha$. Therefore
$B_\delta(z)$ is entire. Moreover \eqref{meanregion} holds with
$\sigma=\Re z$ and $\eta=\alpha$ for every $z$ with $\Re z\ge0$.

\emph{The shells.} Let $\xi$ be the norm-one scalar of
\eqref{gradedlevel}. On the support of $f_{\delta,j}$ the proof of
Lemma~\ref{sliceK}, with depths zero, gives
$\operatorname{ord}_w\det(\xi\bar y)+rd_w\ge0$ for $w\mid v$. Sum
over $w\mid v$. The valuations of $\xi$ cancel since
$\xi\bar\xi=1$, and the bar permutes the places over $v$. Hence
$j\ge j_0=-r\max_\delta\sum_{w\mid v}d_w^{(\delta)}$. By
\eqref{localshell},
$J_{\delta,j}(\omega,a;z)=q_v^{-j(z-M)}J_{\delta,j}(\omega,a;M)$.
For $\Re z\ge M$ and $j\ge0$ the factor has modulus at most one,
and only finitely many $j$ lie in $[j_0,0)$. By the Weierstrass
criterion the sums $S_\delta(z)$ converge locally uniformly on
$\Re z\ge M$. They are continuous there and holomorphic on
$\Re z>M$.

\emph{Conclusion.} Put $F=S_0B_1-S_1B_0$. It is holomorphic on
the connected set $\Re z>M$. It vanishes on the far right
half-plane, where $S_\delta=J_\delta$. Hence $F=0$ on $\Re z>M$.
By continuity $F(M)=0$, which is \eqref{shellcomparison}.
\end{proof}

In particular a common factor in a far right formula
may have a zero or a pole at $M$. It need only be
nonzero as a meromorphic function for cancellation.

\subsection{The additive character in the place comparison}\label{addchange}
\sectionopening{In this subsection, we compute how Rankin--Selberg gamma and epsilon factors change when the additive character is scaled (Lemma~\ref{gammascale}), and deduce that in \eqref{shellcomparison} both multipliers may be computed with the character $\psi$ of \S\ref{geomorbits}, provided the same global scalar $\xi$ and archimedean type are used throughout the family (Corollary~\ref{rephase}). Corollary~\ref{rephase} is used in the proof of Corollary~\ref{verifiedshell}.}

Let $\psi^{\rm tr}$ denote the
trace character of Proposition~\ref{epsfamily}, so
$\psi=\psi^{\rm tr}(\xi\,\cdot)$ with
$\xi\in k^\times$, $\bar\xi=-\xi$. Lemma~\ref{gammascale}
holds over an arbitrary finite completion, with no condition
on the residue characteristic.

\begin{lem}\label{gammascale}
For smooth irreducible generic representations $\pi,\sigma$
of general linear groups over a nonarchimedean local field, of
ranks $N>r$ with
central characters $\omega_\pi,\omega_\sigma$, respectively,
and $\psi_\xi(x)=\psi_0(\xi x)$ for a nontrivial
additive character $\psi_0$ and $\xi\ne0$,
\[
 \gamma(u,\pi\times\sigma,\psi_\xi)
    =\omega_\pi(\xi)^r\omega_\sigma(\xi)^N
      |\xi|^{Nr(u-1/2)}\gamma(u,\pi\times\sigma,\psi_0).
\]
This also holds for the epsilon factors.
\end{lem}
\begin{proof}
Set $l=N-r$, $w_d$ the reverse permutation of size $d$,
$w=\operatorname{diag}(1_r,w_l)$, and
$\widetilde W(g)=W(w_N{}^tg^{-1})$ for rank $N$,
similarly in rank $r$. Use the local Rankin--Selberg
functional equation
\cite[Theorem~2.3, (2.1)--(2.2)]{JL}, with
self-dual additive measure on each rectangular entry.
For $W,W'$ transforming by $\psi_0,\psi_0^{-1}$
respectively on the upper groups, use
\begin{align}
 M_j(g,X)&=\begin{pmatrix}
 g&0&0\\ X&1_j&0\\0&0&1_{l-j}
             \end{pmatrix},\notag\\
 Z_j(u,W,W')&=\int_{U_r\backslash\GL_r}\int_{M_{j,r}}
   W(M_j(g,X))W'(g)|\det g|^{u-l/2}\,dX\,dg ,
                                                   \label{localZ}\\
 Z_{l-1-j}(1-u,R_w\widetilde W,\widetilde {W'})
      &=\omega_\sigma(-1)^{N-1}
           \gamma(u,\pi\times\sigma,\psi_0)Z_j(u,W,W').
                                                   \label{localFE}
\end{align}
Here $0\le j<l$, and $dg$ is any fixed common invariant
quotient measure. Both sides are continued from their
respective half-planes of absolute convergence. We use
the complex form of the theorem over the given local
field. Equation (4.4) cited above identifies the measure
convention, with positive square root of $q$ and variable
$q^{-u}$. If $d$ is the smallest integer with $\psi_0$
trivial on $\mathfrak p^d$, the volume of $\mathcal O$
is $q^{d/2}$, the self-dual convention since its
annihilator is $\mathfrak p^d$.

Take $j=0$ and put $t_d=\operatorname{diag}(\xi^{d-1},
\ldots,1)$ and $h=\operatorname{diag}(1_r,\xi^{-l}t_l)$.
The test functions for $\psi_\xi$ are $W_\xi(y)=W(t_N y)$
and $W'_\xi(g)=W'(t_r g)$. In the integral $Z_0$ use
\[
 t_N M_0(g,0)=\xi^l M_0(t_r g,0)h .
\]
This gives $Z_0(u,R_h W,W')$ times $\omega_\pi(\xi)^l$,
the $g$-measure change for $t_r g$, and the determinant
factor $|\det t_r|^{-u+l/2}$. For the dual integral,
$\widetilde{W_\xi}(y)=\omega_\pi(\xi)^{N-1}
\widetilde W(t_N y)$ and similarly for $W'$. Write
$X'$ for $X$ with row $i$ multiplied by $\xi^{l+1-i}$
for $1\le i<l$. Then
\[
 t_N M_{l-1}(g,X)w
   =\xi^{-1}M_{l-1}(\xi^{l+1}t_rg,X')w\,{}^th^{-1}.
\]
This gives the dual integral with $R_h W,W'$, since
$\widetilde{R_hW}(y)=\widetilde W(y\,{}^th^{-1})$.
The scalar character factors are now
$\omega_\pi(\xi)^N\omega_\sigma(\xi)^N$.
The change of quotient measure for $t_rg$ is common
to the two sides, because an additional central
translation has Jacobian one. The self-dual measure
for $\psi_\xi$ is $|\xi|^{1/2}$ times the old measure
in each entry. After division by the factor from
$Z_0$, the total power of $|\xi|$ is therefore
\[
 \tfrac{r(r-1)}2(2u-1)-r(l+1)(1-u-l/2)
   +\tfrac{r(l-1)}2-r\bigl(l(l+1)/2-1\bigr)=Nr(u-1/2).
\]
The integrals for $j=0$ are not identically zero as
the vectors vary by the fractional ideal assertion of
\cite[Theorem~2.3(1)]{JL}. This proves the identity
for $\gamma$, and the ratio of $L$-factors is unchanged.
\end{proof}

\begin{cor}\label{rephase}
In \eqref{shellcomparison} it suffices to obtain the
proportionality with the two $B$'s computed with $\psi$
in all epsilon factors, provided that the same fixed
global $\xi$ and the same archimedean type are used
throughout the family.
\end{cor}
\begin{proof}
Let $\omega_{i,w}$ denote the prescribed central character.
Write $\sigma_{\omega,w}$ for the product of the blocks
$\rho_{j,w}|\det|^{it_j}$ with $r_j<N$, so that
Lemma~\ref{gammascale} applies to each of them. The change from $\psi^{\rm tr}$ multiplies the factor
of class $i$ by
\[
       \kappa_{i,v}
       \prod_{w\mid v}\omega_{\sigma_{\omega,w}}(\xi)^N
                             |\xi|_w^{NrM},\qquad
       \kappa_{i,v}=\prod_{w\mid v}\omega_{i,w}(\xi)^r ,
\]
by Lemma~\ref{gammascale} applied to each block with
its imaginary twist. The second product is common,
and $\kappa_{i,v}$ is independent of the torus variable,
as the local determinant is fixed. For a split group
the central characters are inverse after identifying
the fields by conjugation, so
$\kappa_{i,v}=\omega_{i,w}(-1)^r$. All but finitely
many $\kappa_{i,v}$ equal one, since the conductor
support and the divisors of $\xi$ are fixed. Moreover
their product over finite groups is independent of $i$,
since each global central character is trivial on
$\xi\in k^\times$ and their infinite components agree.

In the proof of Proposition~\ref{oneplaceproof} first
use the changed multipliers. For a mixed datum on
$U\subset P$, multiply the resulting measure by
$\prod_{v\in U}\kappa_{i_0,v}/\kappa_{i,v}$.
The additional class factors now cancel in
\eqref{singleplace}. The phases have modulus one, and
at both endpoints the correction equals one once
$P$ includes the fixed exceptional groups and divisors
of $\xi$. Consequently Proposition~\ref{measurecriterion}
applies with the original multipliers and the same
endpoint measures.
\end{proof}

\subsection{Folding at a split group}\label{splitfold}
\sectionopening{In this subsection, we treat one of the local transformations needed for \eqref{shellcomparison} at a split group: the integrals $\mathcal Z_\Phi$ and $\mathcal I_\Phi$ continue meromorphically and differ by the Rankin--Selberg gamma factor $\gamma(2z,\sigma_2\times\sigma_1,\psi)$ up to a sign (Proposition~\ref{splitequal}). This computation explains the determinant exponents in the general comparison of \S\ref{quadraticfold}.}

Let $K$ be the local field at
a split group. Identify the two completions by the
involution, so the additive characters are $\psi$ and
$\psi^{-1}$. In this subsection write $G_j=\GL_j(K)$,
$U_j=U_j(K)$, $\chi(u)=\psi(\sum u_{i,i+1})$ in any
rank, $l=N-r$, $m=N-2r>0$. We take product self-dual
additive measures for $\psi$,
$dg=|\det g|^{-j}\prod dx_{ab}$ on $G_j$, and the
quotient by product measure on $U_j$. Put
$D(g)=\operatorname{diag}(g,1_l)$ for $g\in G_r$ and
\[
             w=\begin{pmatrix}0&1_l\\1_r&0\end{pmatrix}.
\]
Use $W_1,W_2$ in the Whittaker models of irreducible
generic $\sigma_1,\sigma_2$ on $G_r$ with characters
$\chi^{-1},\chi$, respectively. Denote the central
characters by $\omega_1,\omega_2$. We may work with
arbitrary such functions for this step.

At a split group the symmetric space identifies with
$G_N$ by the first component, the second being its inverse.
Let $\Phi$ be locally constant, compactly supported
modulo the center, and transform by a unitary character
of the center. Assume it is left and right invariant
under a sufficiently small compact open subgroup.
Use the transform
\begin{equation}\label{Wtransform}
   W_\Phi(g_1,g_2)=\int_{U_N}\Phi(g_1^{-1}u g_2)\chi(u)\,du .
\end{equation}
For fixed $g_1,g_2$ this is compactly supported in the
integration variable. Indeed the determinant fixes the
allowed valuations of the scaling, and then all entries
are bounded. The transform has left characters $\chi$
and $\chi^{-1}$. In terms of the difference of the
two split additive coordinates this fixes a Haar
normalization. A different fixed measure on that
difference multiplies every transform by the same
nonzero constant. Such constants must be used
consistently, and cancel in \eqref{shellcomparison}.

Write $\beta=z+(l-1)/2$, and put
\begin{equation}\label{splitdual}
 \mathcal Z_\Phi(z)=\int_{(U_r\backslash G_r)^2}
   W_\Phi(wD(a_1),wD(a_2)) W_1(a_1) W_2(a_2)
                   |\det(a_1a_2)|^\beta\,da_1\,da_2.
\end{equation}
Here $wD(u)w^{-1}=\operatorname{diag}(1_l,u)$ for
$u\in U_r$, so the quotient is well-defined.
Let $e_i$ denote the $i$-th coordinate row. For
$Y\in M_{l,r}(K)$ write $Y_i$ for its $i$-th row,
and put
\[
 \begin{split}
 \mathcal I_\Phi(z)=
   \int_{\substack{a_1\in G_r,\ a_2\in U_r\backslash G_r\\
                         Y_l=e_r,\ V\in U_l}}
 &\Phi\left(D(a_1)^{-1}
         \begin{pmatrix}1_r&0\\Y&V\end{pmatrix}D(a_2)\right)\\
 &{}\cdot\chi(V) W_1(a_1)W_2(a_2)
       |\det(a_1a_2)|^\beta\,dY_{<l}\,dV\,da_1\,da_2 .
 \end{split}
\]
For the $a_2$ quotient the other integrations are
understood first. Replacing $a_2$ by $u a_2$ is
compensated by replacing $a_1$ by $u a_1$ and $Y$
by $Yu^{-1}$, which preserves the fixed last row.

\begin{prop}\label{splitequal}
The integrals $\mathcal Z_\Phi$ and $\mathcal I_\Phi$
converge absolutely for $\Re z$ sufficiently negative
and sufficiently positive, respectively. Both continue
meromorphically, and
\begin{equation}\label{foldfactor}
        \mathcal Z_\Phi(z)=
             \omega_1(-1)^{r-1}
             \gamma(2z,\sigma_2\times\sigma_1,\psi)
                        \mathcal I_\Phi(z).
\end{equation}
\end{prop}
\begin{proof}
Use the auxiliary function
\[
    \varphi_g(x)=\int_{Y'_l=x,\ V\in U_l}
       \Phi\begin{pmatrix}g&0\\Y'&V\end{pmatrix}
                            \chi(V)\,dY'_{<l}\,dV .
\]
The integrand has compact support in $(g,Y',V)$.
In fact the diagonal entries of $V$ and $V^{-1}$
are one, so a scalar making the matrix and its inverse
bounded has both it and its reciprocal bounded. It
follows also that $(g,x)\mapsto\varphi_g(x)$ has
compact support. It is locally constant. Indeed let
$\operatorname{diag}(\kappa,1_l)$ and
$\left(\begin{smallmatrix}1_r&0\\X_0&1_l\end{smallmatrix}\right)$
lie in a compact open subgroup fixing $\Phi$ on the
right, where $X_0$ has last row $x_0$ and other rows zero.
Right translation by the first and $Y'\mapsto Y'\kappa^{-1}$
give $\varphi_{g\kappa}(x)=\varphi_g(x\kappa^{-1})$, since
$|\det\kappa|=1$. Right translation by the second adds
$x_0$ to the last row and $V_{il}x_0$ to row $i<l$. After
translating $Y'_{<l}$ this gives
$\varphi_g(x+x_0)=\varphi_g(x)$. It is a finite
linear combination of products of compact open
indicators in $g,x$, by a finite rectangular cover
of the compact support and disjoint refinement.
Use the Fourier transform
$\widehat\varphi(y)=\int\varphi(x)\psi(x\,{}^t y)\,dx$.
This preserves the space of locally constant compactly
supported functions, by direct integration on cosets
of lattices.

In \eqref{splitdual} conjugating $U_N$ by $w^{-1}$
gives the matrices
\[
             \begin{pmatrix}A&0\\Y&V\end{pmatrix},
       \qquad A\in U_r,\ V\in U_l,\quad
             \chi(A)\chi(V)\psi(Y_{l1})
\]
with the indicated character. Hold $a_2=h$ fixed
and unfold the $A$ integral against $U_r\backslash G_r$
in $a_1$. Specifically $a_1=A a_1'$ cancels $\chi(A)$
against $W_1$ and leaves $a_1'$ in $G_r$. Set
$g=(a_1')^{-1}h$, $Y'=Yh$. For fixed $h$ these
operations have compact support in the unfolded
variables by the bound just proved. The $Y$-measure
contributes $|\det h|^{-l}$, and the phase is
$\psi(Y'_l h^{-1}\,{}^te_1)$. Integrating in the last
row gives
\begin{equation}\label{splitFT}
\begin{split}
 \mathcal Z_\Phi(z)
   =\int_{U_r\backslash G_r}\int_{G_r}
      &|\det g|^{-\beta} W_1(hg^{-1})W_2(h)
               |\det h|^{2z-1}\\[-2pt]
      &{}\cdot\widehat\varphi_g(e_1\,{}^th^{-1})\,dg\,dh .
\end{split}
\end{equation}

To justify the integration over $h$, make the measure
preserving substitution $h'=w_r{}^th^{-1}$, where
$w_r$ reverses $r$ coordinates. It preserves the group
measure by inversion and transposition, and transforms
the left unipotent action by the involution
$u\mapsto w_r{}^tu^{-1}w_r$, which preserves Haar
measure. We obtain the equal-rank local zeta integral
of $\widetilde W_2$ and
$\widetilde{R_{g^{-1}}W_1}$, with test function
$\widehat\varphi_g(e_r h')$ and weight
$|\det h'|^{1-2z}$. Only finitely many vectors and
Schwartz functions occur as $g$ varies in the indicated
compact set, by smoothness and the rectangular expansion.
By \cite[Corollary~2.7.1 and Lemma~3.3.1]{BPequal}
these integrals converge absolutely for $\Re z$
sufficiently negative. This also bounds the absolute
integral in \eqref{splitdual}: perform the Fourier
integral at fixed $h,a_1,A$ first and apply the triangle
inequality before integrating over $A$. Taking absolute
values before this Fourier integral would lose its
support condition.

In this split case the integral is the equal-rank
Rankin--Selberg integral, and its functional equation is
also that of \cite{JPSSrs}. For uniformity with
Proposition~\ref{quadFE} we use the form of
\cite{BPequal}.
Now apply \cite[Theorem~3.4.1]{BPequal} with split
algebra $K\times K$, representation
$\sigma_2\boxtimes\sigma_1$ and character
$(x,y)\mapsto\psi(x-y)$. The trace-zero element in
that formula is $(-1)^r(1,-1)$ because the convention
of \cite[\S3.1]{BPequal} includes $(-1)^r$ in its
generic character. Its extra scalar sign disappears in
the central character raised to $r-1$ since $r(r-1)$
is even. Its absolute value is one and the split
quadratic constant is one. The Asai
factor is the factor of the tensor of the two local
parameters by \cite[\S3.2]{BPequal}. The Fourier
convention there is the positive one above. Thus the
equal-rank integral just obtained equals the multiplier
in \eqref{foldfactor} times
\[
       \int_{U_r\backslash G_r}
          W_2(h)W_1(hg^{-1})\varphi_g(e_r h)
                                    |\det h|^{2z}\,dh
\]
by meromorphic continuation. Here $g$ is fixed, so the
weight $|\det g|^{-\beta}$ of \eqref{splitFT} is not part
of this integral. Including the $g$ integration with this
weight preserves continuation by the finite decomposition,
also separating the finitely many values of $|\det g|$.

On a sufficiently far right half-plane the last
integral is absolutely convergent by the same result,
also for the majorant obtained by integrating $|\Phi|$
instead of $\Phi\chi(V)$. This majorant is again locally
constant of compact support in $(g,x)$. Put $a_2=h$,
$a_1=hg^{-1}$ and $Y'=Yh$ for the first $l-1$ rows,
fixing $Y_l=e_r$. The $l-1$ row Jacobians now give
$|\det h|^{l-1}$, and
\[
     |\det g|^{-\beta}|\det h|^{2z+l-1}
                        =|\det(a_1a_2)|^\beta .
\]
This is exactly $\mathcal I_\Phi(z)$, proving the claim.
\end{proof}

\subsection{Folding over a quadratic algebra}\label{quadraticfold}
\sectionopening{In this subsection, we fix common coordinates for a quadratic extension or split quadratic algebra $E/F$ and prove that the integrals $Z^\vee_\Phi$ and $I_\Phi$ continue meromorphically and satisfy $Z^\vee_\Phi(z)=G_\sigma(2z)I_\Phi(z)$, where $G_\sigma$ is an explicit multiple of the Asai gamma factor $\gamma(u,\sigma,\mathrm{As}^+,\psi_F)$ (Proposition~\ref{quadFE}). This functional equation is used in \S\S\ref{quadorbits} and~\ref{gammaaverage}.}

The following treats both kinds of finite place group
in one coordinate system, used also for the orbit changes.

Write $F$ for the local field downstairs, $E$ for the
quadratic field or split quadratic algebra, $\bar{\ }$
for the involution and $|x|_E=|\operatorname{Norm}_{E/F}x|_F$.
Take $\delta=(2\xi)^{-1}$ with $\xi$ as in
\S\ref{addchange}. Then $E=F+\delta F$ and
\[
              \psi_E(x+\delta y)=\psi_F(y),
                 \qquad \bar\delta=-\delta .
\]
Here $\psi_F$ is the trace character downstairs.
Use self-dual additive measures. In particular
$d_E(x+\delta y)=d_F x\,d_F y$ because the multiplication
pairing for $\psi_E$ has the two cross terms
$xy'+yx'$ in these coordinates. In the split algebra this
is also the product of the two self-dual measures.
On $G_j(E)=\GL_j(E)$ take
$|\det g|_E^{-j}\prod d_E g_{ab}$, on unipotents take
product measures and use the analogous choices over $F$.
Use quotient measures satisfying integration in stages.
For example for the unipotent quotient
$U_j(F)\backslash U_j(E)$ one can use the section
$1+\delta B$ with product $d_F$ on the upper entries
of $B$.

Indeed multiplication on the left by a real
unipotent, meaning one over $F$, gives new entries with
linear part $x+\delta y$ up to translations involving
earlier superdiagonals. The two triangular changes have
unit Jacobian. The same coordinates are used for the
anti-invariant part of $\mathcal B_r$ in \eqref{geomH}.
Different fixed Haar choices in \eqref{localshell} can
only multiply its integrals at this place by one common
scalar for the two test functions. These choices are the local
factors of the measures of \S\ref{geomorbits}. Since
$\delta\in k^\times$, the coordinate $d_Fy$ on $\delta F$
is the transport used there for the anti-invariant
part. The global volumes are checked in
\S\ref{testassemble}. In the split algebra write
$\delta=(\delta_1,-\delta_1)$. The map
$x+\delta y\mapsto(x+\delta_1y,x-\delta_1y)$ has Jacobian
$|2\delta_1|_F$. The self-dual measure for
$\psi_F(\cdot/2\delta_1)$ is $|2\delta_1|_F^{-1/2}d_F$. So
the product of the self-dual measures for this character
and its inverse is $d_Fx\,d_Fy$. This character is the
$\psi$ of \S\ref{splitfold}, as shown below, so the
choices also agree with those there.

Retain $l=N-r$, $m=N-2r>0$, $D(a)$, $w$ and
$\beta=z+(l-1)/2$ from \S\ref{splitfold}. Put
$b_0=-2\delta$. In each rank use the character
$\chi(u)=\psi_E(\sum u_{i,i+1})$ on upper unipotents over $E$.
At a split group, with $\delta=(\delta_1,-\delta_1)$ as
above, write $\xi=(\xi_1,-\xi_1)$, so $2\delta_1\xi_1=1$. Put
$\psi(a)=\psi_F(\xi_1a)$. This is the character $\psi$ of
\S\ref{splitfold}, since $\psi=\psi^{\rm tr}(\xi\,\cdot)$ in
\S\ref{addchange}. Also $\psi_E(a,b)=\psi(a)\psi(b)^{-1}$.
Thus $\chi$ is the character $\chi$ of \S\ref{splitfold}
on the first factor and its inverse on the second. Let $\Phi$ be a locally
constant function on $S(F)$ compactly supported modulo the
norm-one scalars, transforming by a unitary character under
them, and invariant for the action of an open compact
subgroup. Define
\begin{align}
 \mathcal V_\Phi(g)&=
   \int_{U_N(F)\backslash U_N(E)}
       \Phi((ug)^{-1}\overline{ug})\chi(u)^{-1}\,du ,
                                                \label{orbwhit}\\
 Z^\vee_\Phi(z)&=
   \int_{U_r(E)\backslash G_r(E)}
      \mathcal V_\Phi(wD(a))W'(a)|\det a|_E^\beta\,da .
                                                \label{orbdual}
\end{align}
Here $W'$ is in the $\chi^{-1}$-Whittaker model of an
irreducible generic unitary representation $\sigma$ of
$G_r(E)$. In the split case $\sigma=\sigma_1\boxtimes\sigma_2$
and $W'=W_1\otimes W_2$ with $W_1,W_2$ as in
\S\ref{splitfold}, by the description of $\chi$ above.
The integral
\eqref{orbwhit} transforms on the left under $U_N(E)$
by $\chi$ and intertwines the right translations of
the test function with those of $g$, by substitution. For fixed
$g$ it is absolutely convergent. Indeed the determinant
fixes the norms of allowable scalar multipliers up to
bounded factors, and $(1+\delta B)^{-1}(1-\delta B)$
recovers $B$ successively with nonzero diagonal
coefficient $-2\delta$ in increasing superdiagonal order.
At a split group \eqref{orbwhit} is \eqref{Wtransform} with the
unipotent measure multiplied by
$|2\delta_1|_F^{-1/2}$ in each coordinate. This follows
from the same triangular computation and
$d_{\psi_F}=|2\delta_1|_F^{1/2}d_\psi$ for the character
$\psi$ above.

For $Y\in M_{l,r}(F)$ use
\[
           T(Y)=\begin{pmatrix}1&0\\2\delta Y&1\end{pmatrix}
                     \in S(F).
\]
For $a\in G_r(E)$ and $x\in F^r$ set
\begin{align}
 F_a(x)&=\int_{\substack{Y_l=x,\ Y_{<l}\in M_{l-1,r}(F)\\
                         V\in U_l(F)\backslash U_l(E)}}
 \Phi\big(T(Y)\cdot\operatorname{diag}(a,V)\big)
                  \chi(V)^{-1}\,dY_{<l}\,dV ,
                                                \label{Faorb}\\
 I_\Phi(z)&=\int_{U_r(F)\backslash G_r(E)}
           F_a(e_r)W'(a)|\det a|_E^\beta\,da .
                                                \label{orbprimal}
\end{align}
Use the section $V=1+\delta V_0$ for the first
integral. Replacing $V$ by $vV$, $v\in U_l(F)$, is
compensated by replacing $Y$ by $vY$, preserving the
last row and the measure.

\begin{prop}\label{quadFE}
The two integrals $Z^\vee_\Phi$ and $I_\Phi$ converge
absolutely on sufficiently far left and right half-planes,
respectively, and continue meromorphically. They satisfy
\[
              Z^\vee_\Phi(z)=G_\sigma(2z) I_\Phi(z),
\]
where, writing $d_r=r(r-1)/2$,
\[
 G_\sigma(u)=
   \omega_\sigma(b_0)^{1-r}|b_0|_E^{-d_r(u-1/2)}
   \lambda_{E/F}(\psi_F)^{-d_r}
            \gamma(u,\sigma,\mathrm{As}^+,\psi_F).
\]
Here $\lambda_{E/F}$ is the local induction constant
in \cite[\S3.2]{BPequal}, equal to one for the split
algebra. In particular this multiplier is nonzero as
a meromorphic function and independent of $\Phi$.
\end{prop}
\begin{proof}
After conjugating the unipotent group by $w^{-1}$ as
above, representatives modulo its subgroup over $F$
are
\[
        \begin{pmatrix}1&0\\-\delta Y&V\end{pmatrix}D(u),
      \qquad u=1+\delta u_0,\quad V=1+\delta V_0 .
\]
Here $u_0,V_0$ are strictly upper triangular over $F$
and $Y$ is over $F$. Indeed after left multiplication
by a real block lower triangular matrix with diagonal
blocks $u_F,V_F$ unipotent and lower block $Y_F$, the
new lower block is $(Y_F-\delta V_FY)u$. This is
a measure preserving change of the lower coordinates
since both determinants are one and the sign has
absolute value one. The crossing simple root in the
inverse character contributes $\psi_F(Y_{l1})$, since
the first column of $u$ is standard.

The representative without $\operatorname{diag}(u,V)$
has inverse times conjugate equal to $T(Y)$.
Using the inverse character from $W'(ua)$ to absorb
the $u$-integration therefore gives
\begin{equation}\label{quadhat}
      Z^\vee_\Phi(z)=
         \int_{U_r(F)\backslash G_r(E)}
         \widehat F_a(e_1) W'(a)|\det a|_E^\beta\,da ,
\end{equation}
with the positive Fourier transform for $\psi_F$.
For $h\in G_r(F)$ we have
\[
  F_{hg}(x)=|\det h|_F^{-(l-1)}F_g(xh),\qquad
  \widehat F_{hg}(e_1)=|\det h|_F^{-l}
                           \widehat F_g(e_1{}^th^{-1})
\]
by changing the $l-1$ free rows and then the last
row. In particular \eqref{quadhat} and \eqref{orbprimal}
are functions on the stated quotient.

In the argument of $\Phi$ in
\eqref{Faorb} the diagonal blocks are $g^{-1}\bar g$
and $V^{-1}\bar V$. The latter and its inverse have
ones on the diagonal, so both scalar norms and their
reciprocals are bounded on the support. Thus
$g^{-1}\bar g$ ranges over a compact set, with bounded
inverse. The map $g\mapsto g^{-1}\bar g$ separates
the left $G_r(F)$-cosets. There are compact lifts of
this range in $G_r(E)$. Every $t\bar t=1$
has a lift, since for a scalar $z_0\in E^\times$ the
matrix $g=z_0 I+\bar z_0\bar t$ satisfies $gt=\bar g$
and is invertible outside finitely many exceptional
ratios $z_0/\bar z_0$. Infinitely many such ratios
are available by taking $z_0=1+\delta x$, $x\in F$.
Near a fixed $t_0=g_0^{-1}\bar g_0$ use the continuous
section $(g_0+\bar g_0\bar t)/2$. A finite cover by
compact open pieces with disjoint refinement suffices.
On these lifts the triangular coordinates recover $V$
in a bounded set, then $V^{-1}2\delta Y\bar g$
bounds $Y$. Consequently $(g,x)\mapsto F_g(x)$ on
the lifts is a finite sum of products of compact
open indicators with scalar coefficients. The same
is true for the majorant integrating $|\Phi|$.

Decompose $a=hg$ in \eqref{quadhat} over
$G_r(F)\backslash G_r(E)$ and $U_r(F)\backslash G_r(F)$.
On $G_r(F)\backslash G_r(E)$ use the invariant quotient
measure determined by integration in stages. Both groups
are unimodular. Its normalization does not matter, since
the same decomposition is used for \eqref{orbprimal}.
On the inner quotient the power of $|\det h|_F$ is
$2\beta-l=2z-1$. As in \eqref{splitFT}, the substitution
$h'=w_r{}^th^{-1}$ produces the dual zeta integral
of \cite[\S3.3]{BPequal} at $1-2z$, for
$\widetilde{R_g W'}$ and $\widehat F_g$.
Only finitely many translates of $W'$ occur.
By \cite[Corollary~2.7.1, Lemma~3.3.1]{BPequal}
the resulting expression converges absolutely for
$\Re z$ sufficiently negative. This bounds also
\eqref{orbdual} in absolute value with the absolute
value taken inside its $a$-integral, since the last
row Fourier integral can be performed before taking
absolute values in the quotient unfolding in $u$.
The corresponding primal integrals converge absolutely
far to the right, including for the majorant, since
$2\beta-(l-1)=2z$.

Apply \cite[Theorems~3.4.1 and~3.5.1]{BPequal}.
We use it in the following form, derived here. Let $\tau\in E^\times$ have trace zero,
and use the Whittaker character
$u\mapsto\psi_F(\operatorname{Tr}_{E/F}((-1)^r\tau\sum u_{i,i+1}))$.
Then the dual integral at $1-u$ equals
\[
 \omega_\sigma(\tau)^{r-1}|\tau|_E^{d_r(u-1/2)}
 \lambda_{E/F}(\psi_F)^{-d_r}
 \gamma(u,\sigma,\mathrm{As}^+,\psi_F)
\]
times the primal integral at $u$, both continued from
their half-planes of convergence, with the Asai factor
of \cite[\S3.2]{BPequal}. The factors in front of
$\gamma$ record the dependence on $\tau$ and $\psi_F$.
We obtained them from the normalization of
\cite[\S3]{BPequal} by the change of additive character
for $\epsilon$-factors and the Langlands constant.
The local field is nonarchimedean of characteristic
zero, and the representation is irreducible generic,
with no need for a smaller bound on its exponents.
Their trace-zero element here is
$\tau=(-1)^r/b_0$. Indeed
$\psi_F(\operatorname{Tr}_{E/F}((-1)^r\tau(x+\delta y)))
=\psi_F(-y)$, the inverse character used by $W'$.
This accounts for their factor $(-1)^r$ in the
Whittaker character and leaves
$\omega_\sigma(\tau)^{r-1}=\omega_\sigma(b_0)^{1-r}$.
Their Fourier convention is the one in \eqref{quadhat}.
The resulting multiplier is $G_\sigma(2z)$, and the
primal integral has test function $F_g(e_r h)$ and vector
$W'(hg)$. The integration over the compact lifts,
including $|\det g|_E^\beta$, is a finite combination
of the continued identities since determinant norms
are locally constant there. This gives the formula.
\end{proof}

\subsection{Exchanging rows and columns by a common stabilizer}\label{quadraticexchange}
\sectionopening{In this subsection, we prove that the orbital integral $O_{h-1}$ of a test function averaged with weight $\eta$ over a matrix row inserted in the lower left block equals, up to the factor $|\det a|_E$, the orbital integral $O_h$ of the test function averaged with weight the Fourier transform $\widehat\eta_-$ over a matrix column inserted in the upper right block, all these integrals converging absolutely (Theorem~\ref{exchange9}). This identity is used in \S\ref{quadorbits}.}

A change in the number of fixed rows changes the
stabilizer, and its extra coordinates are needed for
the Fourier inversion.

For $0\le h<l$ let $p=\max(0,h-m)$. Define the
$l$-by-$r$ matrix $E_h$ to have row $m+i$ equal to
$e_i$ for $i>p$, all other rows zero. Put $T_h=T(E_h)$.
Define $H_h$ to consist of matrices
\[
        k=\begin{pmatrix}u&C\\X&V\end{pmatrix},
       \quad u\in U_{p+1}(E),\quad V\in U_l(E),\quad
       X_{i,*}=0\ \ (i>h),\quad C_{*,j}=0\ \ (j\le h+1).
\]
Embed $U_{p+1}$ on the first coordinates in $G_r$.
Use the trivial group when the size is zero or one.
Order the basis by the first $h$ lower indices,
the upper $r$ and the remaining lower indices.
Then $H_h$ is upper unitriangular in this order,
with product measure on its displayed free entries.
The function $\theta(k)=\chi(u)\chi(V)$ is a
character on $H_h$ by block multiplication. Let $S_h$
be the stabilizer of $T_h$ in $H_h$. Set
\begin{equation}\label{Ohdef}
 O_h(\Phi,a)=\int_{S_h\backslash H_h}
         \Phi(T_h\cdot kD(a))\theta(k)^{-1}\,dk .
\end{equation}
We use the quotient of product Haar measures,
specifying the coordinates on the stabilizers below.

For $1\le h<l$ let $R(x)$ insert a row $x\in E^r$
in row $h$ of the lower left block of the identity,
and $C(z')$ a column $z'\in E^r$ in column $h+1$
of its upper right block. The use of $C$ for this
matrix is distinguished by its argument. Write
$\Phi^g(s)=\Phi(s\cdot g)$. If $\eta$ is locally constant
of compact support on $E^r$ put
\[
              \widehat\eta_-(z')=
           \int_{E^r}\eta(x)\psi_E(-xz')\,dx .
\]
Rows are paired with columns by matrix multiplication.

\begin{thm}\label{exchange9}
With the above conventions
\begin{equation}\label{rowtocol}
 O_{h-1}\left(\int\eta(x)\Phi^{R(x)}\,dx,a\right)
   =|\det a|_E\,
       O_h\left(\int\widehat\eta_-(z')\Phi^{C(z')}\,dz',a\right).
\end{equation}
All orbit integrals in this identity are absolutely
convergent.
\end{thm}
\begin{proof}
It suffices initially to take $a=1$. Let $K$ be
$H_h$ with column $h+1$ allowed in $C$. Let $K^0$
be its subgroup where $u\in U_p(E)$. Set $y=X_{h,*}$
and $z'=C_{*,h+1}$ in $K$. Block multiplication gives
\[
 \begin{split}
   y(kk')&=y u'+y(k'),\qquad
   z'(kk')=z'+u z'(k'),\\
   \theta(kk')&=\theta(k)\theta(k')
                       \psi_E\big(y z'(k')\big).
 \end{split}
\]
In fact $CX'=0$ and $XC'$ can affect a first
superdiagonal only at $(h,h+1)$ of the lower block.
Here $\theta$ is defined on $K$ by the same expression
as on $H_h$. We have decompositions
\[
                 K^0=H_{h-1}R(E^r),\qquad K=H_h C(E^r)
\]
with unique factors and unit Jacobian. In the first
take the last free row as parameter, and in the
second the column $u^{-1}z'$. All remaining changes
are triangular translations. Product Haar measure in
both groups follows also by ordering the free entries
by superdiagonal in the reordered basis.

\topic{Stabilizer equations and measures}
Let $L$ stabilize $T_h$ in $K$ and put $L^0=L\cap K^0$.
We have $S_h=L\cap H_h$. The equations $kT_h=T_h\bar k$
are
\begin{equation}\label{stabeqs}
 \begin{split}
 C=\bar C,\quad &\bar u-u=2\delta C E_h,\qquad
          V-\bar V=2\delta E_h\bar C,\\
          X-\bar X&=2\delta(E_h\bar u-VE_h).
 \end{split}
\end{equation}
For an entry $x+\delta y$ with $x,y$ over $F$ write
$\Re_\delta=x$, $\Im_\delta=y$. The following are
exactly the free coordinates of $L$, all over $F$.

\begin{itemize}
\item In $C$ only column $h+1$ is allowed, with a free
vector $w'\in F^p$ padded by zeros below. The real
part of $u$ is any element of $U_{p+1}(F)$, and
$\Im_\delta u=-w'e_{p+1}$, with $w'$ a column.
\item $V$ belongs to $U_l(F)$, with
$V_{i,m+j}=0$ for $i>h$, $i<m+j$, $j>p$.
\item In the first $h$ rows of $X$ the real part is
free and the imaginary part is $-(V-1)E_h$.
\end{itemize}
Indeed $CE_h$ reads the columns $m+j$ for $j>p$,
placing them in column $j$ of the upper left block.
The only possible nonzero one is for $j=p+1$,
with support in the first $p$ rows. When $h<m$,
$p=0$ and columns $h+1,\ldots,m$ of $C$ also vanish
since $E_h C$ has to be strictly upper triangular.
Thus $E_h C=0$ in every case, while $E_h\bar u=E_h$,
giving the other conditions. This also proves the
converse. In $S_h$ put $w'=0$, and in $L^0$ put
both $w'=0$ and the off-diagonal real entries of
column $p+1$ of $u$ equal to zero. In particular
$\theta$ is trivial on $S_h$ and $L^0$. For $h=0$
the same calculation for $H_0$ gives $C=0$, $X=0$,
$u=1$ and $V$ equal to an upper unipotent over $F$
in its first $m$ coordinates only.

Use product $d_F$ in the listed free coordinates.
These are Haar measures. For $u,V$ and the column
$w'$ the changes under a fixed left multiplication
are triangular with diagonal one by the group law.
For $V$ the extra term $XC'$ vanishes on $S_h,L^0$,
and on $L$ it can affect column $h+1$ by adding
$Xw'$ from the left factor, real since the imaginary
part of $X$ has zero first $p$ columns. The real
part of $X$ then changes by unitriangular operations
and translations. The free coordinates are consequently
preserved in measure. All groups are unipotent and
unimodular, as is also seen by the identical argument
for right multiplication using the block product.

The last free column of $u$ varies through $E^p$
already in $L$, so $K=LK^0$. The quotient
$L\backslash K$ identifies in measure with
$L^0\backslash K^0$, since the missing column is
measured by $d_E^p$ on the group and by its two
$d_F^p$ coordinates on the stabilizer. Choose the section in $L$ setting this column to
an arbitrary complex-algebra vector, with $w'$ minus
its imaginary part and all other free off-diagonal
coordinates zero. Multiplication on the left by this
section supplies the missing column, with triangular
translations of the other coordinates on both groups.
The quotient $S_h\backslash L$ has representatives
$l(w')$ given by
\[
 u=1-\delta w'e_{p+1},\qquad z'=w',\quad X=0,\quad V=1,
                    \qquad w'\in F^p .
\]
In this decomposition multiplication by the real
upper block in $S_h$ merely multiplies $w'$ by a
real unipotent, and the change in $V$ is a translation
once $X$ in its first $p$ columns is fixed. The
quotient measure is $dw'$. Define the row
$t=-\delta e_p$ if $p>0$, and $t=0$ otherwise.
Then $\theta(l(w'))=\psi_E(tw')$ and
$T_{h-1}=T_h\cdot R(t)$.

Next $R(t) S_{h-1} R(-t)$ is precisely the subgroup
of $L^0$ with $y=0$. Indeed conjugation by $R(t)$
preserves $H_{h-1}$, since $tu=t$ on $K^0$ and
$C$ has zero column $h$. The assertion follows from
the two stabilizer relations and the row condition
for $H_{h-1}$. The indicated conjugation preserves
the stabilizer measures. To see this, on $S_{h-1}$
there is no $C$ block, $u,V$ are unchanged, and
the change in the first $h-1$ rows of $X$ is a
translation determined by $V$. Setting $y=0$ removes
the real entries of row $h$ of $X$ and the entries
$V_{h,m+j}$ for $j>p$, exactly the extra restrictions
on $V$ and the real entries for $S_{h-1}$.

The left quotient by this subgroup in $L^0$ therefore
has coordinate $y=\zeta$ in the additive space
\[
           Y_0=F^r+\delta F^{\,r-p}_{>p},
\]
where the last summand is on the final $r-p$ coordinates.
Its imaginary entries are $-V_{h,m+j}$ for $j>p$.
The quotient measure is the product of $d_F$ on these
coordinates and on $F^r$. Indeed a left factor with
$y=0$ does not change the row of the product, and
multiplication by a section carrying just these free
coordinates changes the remaining free coordinates
by triangular translations. Equivalently, right
translation on the row space acts by $\zeta\mapsto
\zeta u+y$, preserving this product measure, and the
free-coordinate decomposition fixes its scale.

\topic{Support of the orbit integrals}
With the indicated reordering, the
action $s\mapsto k^{-1}s\bar k$ on matrices is linear
and triangular unipotent over $F$, by reading entries
from lower rows to higher ones and from left to right
in each row. In the split case read both components
of each entry before passing to the next. For a fixed
matrix the inverse image of a bounded set on its orbit
is relatively compact modulo its stabilizer.

Here is an elementary argument for the last fact.
Take the first nonconstant coordinate of the orbit map.
Its difference from the initial value is an additive
homomorphism on the group by triangularity, since
the earlier coordinates are fixed. It is onto $F$.
Indeed for any group element $k_0$ on which the
difference is nonzero, the polynomial
$\exp(x\log k_0)$ is in the group for every $x\in F$,
since the defining polynomial identities hold on the
integers. The exponential and logarithm are finite
unipotent sums. The coordinate difference there is
$x$ times its value at $k_0$, by the same integer
argument. This gives a polynomial section of the
homomorphism. Multiply on the right by the inverse
of the section at the observed difference to obtain
an element of its kernel. The transformed orbit point
is still bounded if the original point was bounded.
Repeat in this polynomially defined subgroup, with
strictly more fixed coordinates at each step. When
all coordinates are fixed the remaining element is
in the stabilizer. The finitely many bounded section
parameters give the desired compact set of representatives.

The determinant is fixed on each such orbit. At fixed
$a$ the allowed central scales for the support of
$\Phi$ thus range over a compact set, also in the split
case. Extra translates in a compact set do not affect
this conclusion. This proves absolute convergence of
\eqref{Ohdef} and of the two averaged orbit integrals,
and permits all the following changes of variables.

\topic{Fourier inversion}
We now integrate both sides over $L^0\backslash K^0$.
Use $k\in K^0$ with upper block $u$, row $y$, column
$z'$. For the left side at $a=1$ first substitute
$R(t)k'R(x)$ with $k'\in H_{h-1}$. The resulting row
is $t+x$ and the character picks up the factor
$\psi_E(tz')$. Passing next through the quotient
with row $\zeta$ transforms the row to $\zeta u+y$
and the character by $\psi_E(\zeta z')$.
In the first factor $t z'$ is unchanged by the
additional left upper block since $tu=t$ for
$u\in U_p$. Thus the left integrand, besides
$\Phi(T_h\cdot k)\theta(k)^{-1}$, has the factor
\begin{equation}\label{rowF}
     \int_{Y_0} \psi_E((t-\zeta)z')
                        \eta(\zeta u+y-t)\,d\zeta .
\end{equation}
For the right side write $k'C(z'')$ with $k'\in H_h$,
so $z''$ is the inverse upper block times the new
column and the extra character is $\psi_E(yz'')$.
Next insert the representative $l(w')$ on the left
of $k$. It leaves $y$ fixed, and the inverse upper
block times the new column is $u^{-1}(z'+w')$,
since $(1-\delta w'e_{p+1})^{-1}w'=w'$.
Thus the right integrand has the same common part
and the remaining factor is
\begin{equation}\label{colF}
     \int_{F^p}
       \psi_E\big(-tw'+yu^{-1}(z'+w')\big)
           \widehat\eta_-\big(u^{-1}(z'+w')\big)\,dw' .
\end{equation}

The annihilator of $Y_0$ for the given pairing is
$F^p$ in the first column coordinates, since
$\psi_E((x+\delta y)w')=\psi_F(yw')$ for $w'$ real.
The two measures are dual on the missing coordinates.
Keep $w'$ fixed in \eqref{colF}. In the defining
integral of the negative Fourier transform substitute
$x=\zeta u+y-t$ on the full space $E^r$. Its Jacobian
is one. Since $tu^{-1}=t$, the combined phase is
\[
 -tw'+(y-x)u^{-1}(z'+w')=(t-\zeta)z'-\zeta w' .
\]
We have the integral over $w'\in F^p$ of the negative
Fourier transform, evaluated at $w'$, of the
Schwartz--Bruhat function
\[
 \zeta\longmapsto\eta(\zeta u+y-t)\psi_E((t-\zeta)z').
\]
Partial Fourier inversion sets the first $p$ imaginary
coordinates of $\zeta$ to zero. This gives precisely
\eqref{rowF}, even when $u$ is defined only over $E$.
Inversion here follows already by integrating an
indicator of a product of additive lattice cosets.
The integral of a character on a lattice is its
volume times the indicator of the annihilator, and
the two volumes multiply to one. A finite linear
combination gives the assertion without applying
Fubini to an untruncated integral of a character.
The calculation also
covers $p=0$ with the integral over the zero space
of mass one.

Finally $D(a)R(x)=R(xa^{-1})D(a)$, so for general
$a$ apply the result at one to $\Phi^{D(a)}$ and
the function $x\mapsto|\det a|_E\eta(xa)$.
Its negative Fourier transform is
$z'\mapsto\widehat\eta_-(a^{-1}z')$.
Use $C(z')D(a)=D(a)C(a^{-1}z')$ and change variables
in this column to obtain the factor $|\det a|_E$ in
\eqref{rowtocol}.
\end{proof}

\subsection{The two end orbits}\label{quadorbits}
\sectionopening{In this subsection, we show that smooth Whittaker functions of unitary generic representations are bounded (Lemma~\ref{unitWbd}), and that on a far right half-plane the integral $I_{\Phi_l}$ of the test function averaged over the columns in \eqref{colavg} is a multiple of the truncated integral $J_{\Phi,L}$, which tends to $J_\Phi$ (Proposition~\ref{orbitlimit}). This links the functional equation of Proposition~\ref{quadFE} to the integral $J_\Phi$ evaluated in \S\ref{gammaaverage}.}

For $C\in M_{r,l}(E)$ put
$n(C)=\left(\begin{smallmatrix}1&C\\0&1\end{smallmatrix}\right)$.
Let $B_i=\prod_{w\mid v}(\mathfrak p_w^{-L_i})^r$
be product balls in $E^r$. Put
$L_1=L$ tending to infinity and let
\[
     L_{i+1}\ \ge\ 2L_i+n_0+\max_{w\mid v}|c_w|+2 ,
\]
where $\mathfrak p_w^{c_w}$ is the conductor ideal of
$\psi_w$ and the ambient principal subgroup of exponent
$n_0\ge1$ fixes $\Phi$ for the right action. Increase
$n_0$ for any further common invariance that is needed.
Write $\Phi_j$ for
\begin{equation}\label{colavg}
      \int_{C_i\in B_i,\ 1\le i\le j}
        \psi_E(-(C_1)_r)\Phi^{n(C)}\,dC_1\cdots dC_j ,
                  \qquad C_i=0\quad(i>j),
\end{equation}
where $C_i$ denotes column $i$. Each function is a
finite linear combination of translates for fixed
balls. In this section the subscript $j$ counts the
columns averaged.

Use the coordinates of \eqref{geomH} locally and write
$J_{\Phi,L}(z)$ for
\begin{equation}\label{Jtrunc}
 \int_{G_r(E)}\int_{\mathcal B_r(E),\ A_{*,1}\in B_1}
   \Phi(S(\alpha)\cdot b)\chi(b)^{-1}
        W'(\alpha)|\det\alpha|_E^\beta\,db\,d\alpha .
\end{equation}
Here $\mathcal B_r(E)$ means the indicated local
section, in particular with middle entries strictly
above the diagonal in $\delta F$. Write $J_\Phi(z)$
for the same expression without the truncation.

\begin{lem}\label{unitWbd}
A smooth Whittaker function of a unitary irreducible
generic representation of a general linear group over a
nonarchimedean local field is bounded.
\end{lem}
\begin{proof}
It suffices to treat one field factor. Write
$W'(g)=\Lambda(\sigma(g)v)$ with $v$ fixed by a
principal subgroup of positive exponent. By Iwasawa
decomposition it suffices to consider a diagonal
$D_0=\operatorname{diag}(\varpi^{n_i})$ and a finite
set of integral translates of $v$. Right invariance
in position $(i,i+1)$ implies $n_i-n_{i+1}\ge -c$
on the support for some fixed $c\ge0$, by comparing
with the left character. Modulo a central scalar of
unitary character, such diagonals are a fixed diagonal
$D_*$ with successive differences $-c$, times a
product of
$s_j=\operatorname{diag}(\varpi 1_j,1_{r-j})$,
$1\le j<r$, with nonnegative powers.

Take a smaller principal subgroup $K'$ of positive
exponent such that the character is trivial on
$D_0(U_r\cap K')D_0^{-1}$ for all these diagonals.
Let $e$ be the orthogonal averaging projection for
$K'$. If $v'$ is fixed by $K'$, then
\[
   \Lambda(\sigma(D_0 s_j)v')
                =\Lambda(\sigma(D_0)e\sigma(s_j)v').
\]
Indeed factor an element of $K'$ as upper unipotent
times lower triangular, both in $K'$, by elimination
from the last column. The upper factor conjugated
by $D_0$ acts by the trivial character and the lower
factor conjugated by $s_j^{-1}$ on the left and
$s_j$ on the right still belongs to $K'$. Averaging
proves the identity. Remove generators successively
on the right, each time applying the contraction
$e\sigma(s_j)$ in the fixed space. By admissibility
the functional $v'\mapsto\Lambda(\sigma(D_*)v')$ is
bounded on that finite dimensional space. This proves
the result including rank one, where there are no
generators.
\end{proof}

\begin{prop}\label{orbitlimit}
On a sufficiently far right half-plane we have absolute
convergence of \eqref{Jtrunc}, with or without the
cutoff, and
\begin{equation}\label{Ilimit}
        I_{\Phi_l}(z)
       =\omega_\sigma(b_0)^{-1}|b_0|_E^{-r\beta}
                            J_{\Phi,L}(z),\qquad
        J_{\Phi,L}(z)\longrightarrow J_\Phi(z).
\end{equation}
The half-plane can be taken independent of the radii.
Here $I_{\Phi_l}$ denotes the meromorphic continuation of
Proposition~\ref{quadFE} wherever its defining integral
does not converge.
\end{prop}
\begin{proof}
Put $D_0=|\det\alpha|_E$. We first bound the coordinates
on the support. In this proof write $\|x\|=|x|_E^{1/2}$
for $x$ in the field $E$, and
$\|x\|=\max(|x_1|_F,|x_2|_F)$ for $x=(x_1,x_2)$ in the
split algebra. For a matrix let $\|g\|$ be the maximum
of $\|\cdot\|$ over its entries. In both cases
$\|\bar x\|=\|x\|$, $\|x+y\|\le\max(\|x\|,\|y\|)$,
$\|xy\|\le\|x\|\|y\|$ and $|x|_E\le\|x\|^2$. For a unit
$x$ we have $\|x^{-1}\|=\|x\|/|x|_E$. Hence
$\|gh\|\le\|g\|\|h\|$, a minor of order $k$ of $g$ has
$\|\cdot\|$ at most $\|g\|^k$, and by Cramer's rule
\[
  \|g^{-1}\|\le\|g\|^{2j-1}|\det g|_E^{-1},
                 \qquad g\in G_j(E).
\]

Let $E^1$ be the group of norm-one scalars. Fix a compact
set $K_0\subset S(F)$ with $\operatorname{supp}\Phi\subset
E^1K_0$. Since $|\Phi|$ is invariant under $E^1$ and
locally constant, $\Phi$ is bounded. Choose $c_0\ge1$ with
$\max(1,\|s_0\|)^{r+1}\le c_0$ for $s_0\in K_0$. Then
$\|s_0\|\le c_0$ and every minor of $s_0$ of order $r$
or $r+1$ has $\|\cdot\|\le c_0$.

Now let $s=S(\alpha)\cdot b=\lambda s_0$ with $\lambda\in E^1$ and
$s_0\in K_0$. Write $D=1_m+V$ and use block indices in
$s$. Direct multiplication gives, as in \eqref{schurD},
\[
 s_{31}=\bar\alpha,\quad s_{32}=\bar\alpha\bar A,\quad
 s_{33}=\bar\alpha\bar B,\quad s_{21}=-D^{-1}C\bar\alpha,
\]
\[
 s_{22}-s_{21}s_{31}^{-1}s_{32}=D^{-1}\bar D=2D^{-1}-1_m .
\]
The last equality holds since the entries of $V$ lie in
$\delta F$, so $\bar D=2-D$. The last matrix is upper
unitriangular. Since $m>0$ we may fix a middle index $i$.
Let $\Delta_r(s)=\det s_{31}$, and let $\Delta'(s)$ be the
minor on the rows of $s_{31}$ and middle row $i$, and the
columns of $s_{31}$ and middle column $i$. Move the middle
row below the others and take the Schur complement of the
invertible block $s_{31}$. This gives $\Delta'(s)=\pm
\Delta_r(s)$ times the diagonal entry $i$ of $2D^{-1}-1_m$,
which is one. Thus
\[
 \det\bar\alpha=\lambda^r\Delta_r(s_0)=\pm \lambda^{r+1}\Delta'(s_0).
\]

If $E$ is a field then $\|\lambda\|=1$. Hence $\|s\|\le c_0$
and $D_0=|\Delta_r(s_0)|_E\le c_0^2$. In the split case
$\lambda=(t,t^{-1})$ with $t\in F^\times$, and
$\|\lambda\|=\max(|t|_F,|t|_F^{-1})$. Write
$\det\bar\alpha=(y_1,y_2)$, so that
$D_0=|y_1|_F|y_2|_F$. The two expressions give
\[
 |y_1|_F\le c_0\min(|t|_F^r,|t|_F^{r+1}),\qquad
 |y_2|_F\le c_0\min(|t|_F^{-r},|t|_F^{-r-1}).
\]
Multiplying the bounds with exponents $r$ and $-r-1$ gives
$D_0\le c_0^2|t|_F^{-1}$. The other pairing gives
$D_0\le c_0^2|t|_F$. Therefore $D_0\le c_0^2$ and
$\|\lambda\|\le c_0^2D_0^{-1}$.

In both cases put $R=1+D_0^{-1}$. We have shown
$D_0\le c_0^2$ and $\|s\|\le c_0^3R$. Now recover the
coordinates. First $\|\alpha\|=\|s_{31}\|\le c_0^3R$,
and $\|\alpha^{-1}\|=\|\bar\alpha^{-1}\|\le
(c_0^3R)^{2r-1}R$. Next $\bar A=\bar\alpha^{-1}s_{32}$
and $\bar B=\bar\alpha^{-1}s_{33}$. Then
\[
 D^{-1}=2^{-1}\big(1_m+s_{22}-s_{21}\bar\alpha^{-1}s_{32}\big).
\]
The matrix $N_1=1_m-D^{-1}$ is strictly upper triangular,
so $D=\sum_{k=0}^{m-1}N_1^k$ and $V=D-1_m$. Finally
$C=-Ds_{21}\bar\alpha^{-1}$. Each step only multiplies
the preceding bounds. Hence there are constants $c_1\ge1$
and $c_2\ge1$, depending only on $\Phi$, $N$ and $E/F$,
such that on the support
\begin{equation}\label{orbitcoord}
 \max\big(\|\alpha\|,\|\alpha^{-1}\|,\|A\|,\|B\|,\|C\|,\|V\|\big)
                       \le c_1R^{c_2}.
\end{equation}
These constants do not depend on the radii.

For an integer $n$ let $\Omega_n$ be the set of
$(\alpha,b)\in G_r(E)\times\mathcal B_r(E)$, without the
cutoff, with $D_0=q_F^{-n}$ and $S(\alpha)\cdot b$ in the
support of $\Phi$. Fix an integer $n_1\ge0$ with
$q_F^{n_1}\ge c_0^2$. Then $\Omega_n$ is empty unless
$n\ge-n_1$, and on $\Omega_n$ we have
$R\le2q_F^{n+n_1}$. For $X\ge1$ the set of $x\in E$ with
$\|x\|\le X$ has volume at most $\kappa X^2$, and the set
of $y\in F$ with $\|\delta y\|\le X$ has volume at most
$\kappa X$, for a constant $\kappa\ge1$. Indeed in the
field case the first set is a fractional ideal $x_0\mathcal
O_E$ with $\|x_0\|\le X$, of volume $|x_0|_E$ times that of
$\mathcal O_E$. In the split case it is a product of two
such balls in $F$. The second set is a ball in $F$ since
$\|\delta y\|=\|\delta\|\,|y|_F$. On $\Omega_n$ the Haar
density $|\det\alpha|_E^{-r}=q_F^{nr}$ is at most $R^r$.
The matrices $\alpha,A,B,C$ have $2r^2+2rm$ entries over $E$
and $V$ has $m(m-1)/2$ entries in $\delta F$. By
\eqref{orbitcoord} the measure of $\Omega_n$ is at most
\[
 R^r\big(\kappa c_1^2R^{2c_2}\big)^{2r^2+2rm}
   \big(\kappa c_1R^{c_2}\big)^{m(m-1)/2}
          \le c_3\,q_F^{c_4n},
\]
with $c_3,c_4$ independent of $n$ and of the radii.

Lemma~\ref{unitWbd} bounds $W'$. On $\Omega_n$ we have
$|\det\alpha|_E^{\Re\beta}=q_F^{-n\Re\beta}$. Hence the
integral of $|\Phi(S(\alpha)\cdot b)W'(\alpha)|
|\det\alpha|_E^{\Re\beta}$ over
$G_r(E)\times\mathcal B_r(E)$ is at most
\[
   \sup|\Phi|\,\sup|W'|\,c_3
       \sum_{n\ge-n_1}q_F^{n(c_4-\Re\beta)} .
\]
This is finite for $\Re\beta>c_4$, and the series converges
uniformly on compact subsets of this half-plane. The same
majorant dominates the integrand with the cutoff, for every
$L$. By Tonelli's theorem \eqref{Jtrunc} converges
absolutely on this half-plane, with or without the cutoff.
The half-plane does not depend on the radii. As $L$
increases the indicator of $A_{*,1}\in B_1$ increases
pointwise to one, since the balls exhaust $E^r$. Dominated
convergence gives $J_{\Phi,L}(z)\to J_\Phi(z)$.

For each $h=1,\ldots,l-1$ take $\eta$ in
\eqref{rowtocol} to be the normalized indicator
of $B_{h+1}^\perp$. Its negative Fourier transform
is the indicator of $B_{h+1}$. Every $R(x)$ in
this average fixes $\Phi_h$: conjugating the row
matrix through $n(C)$ in \eqref{colavg} changes the valuation by at
most $2L_h$ since $n(C)^{\pm1}$ is
linear in its entries. The annihilator has exponent
$L_{h+1}+c_w$ in each component. Hence
\begin{equation}\label{iterateO}
     O_0(\Phi_1,a)=|\det a|_E^{l-1} O_{l-1}(\Phi_l,a).
\end{equation}

At $h=l-1$ we have $p=r-1$, $E_h$ with just the last
row $e_r$, and representatives for $S_h\backslash H_h$
given by
\[
   \begin{pmatrix}1&0\\-\delta X&V\end{pmatrix}D(u),
    \qquad X_l=0,\quad X_{<l}\text{ over }F,\quad
       V=1+\delta V_0,\quad u=1+\delta u_0 ,
\]
with $V_0,u_0$ strictly upper over $F$. Indeed the
stabilizer has real diagonal blocks $u_F,V_F$ and
lower block $X_F-\delta(V_F-1)E_h$ with $X_F$ over
$F$ and last row zero. After multiplication, the
lower block is
$(X_F-\delta(V_F-1)E_h-\delta V_F X)u$.
This gives all lower blocks with last row zero by a
change of unit Jacobian. Removing the stabilizer thus
gives product measures on the indicated variables.
Acting on $T_h$ by the pure lower block $-\delta X$
replaces $E_h$ by $E_h+X$. Hence from \eqref{Faorb}
\[
    I_{\Phi_l}(z)=\int_{U_r(E)\backslash G_r(E)}
          O_{l-1}(\Phi_l,a)\,W'(a)|\det a|_E^\beta\,da .
\]
Here $\chi(u)^{-1}$ is accounted for by $W'(ua)$,
just as in \eqref{quadhat}.

At $h=0$ the representatives in $O_0(\Phi_1,a)$,
including $D(a)$ and the column in $\Phi_1$, are
\[
 g=\begin{pmatrix}
        a&P&Q\\0&A_0&B_0\\0&0&D_1
     \end{pmatrix},\qquad P_{*,1}=a z_1,\quad z_1\in B_1 .
\]
Here $A_0$ has diagonal one and anti-invariant strictly
upper entries, $D_1\in U_r(E)$, and $P_{*,j}$ for
$j>1$, $Q$ and $B_0$ are free. This follows from
the stabilizer at zero described after \eqref{stabeqs}:
only $U_m(F)$ is removed, with product quotient
measure since its action on $B_0$ has determinant
one. The character in the integral is
\[
            \bigl(\psi_E((z_1)_r+(B_0)_{m1})
                         \chi(A_0)\chi(D_1)\bigr)^{-1}.
\]
Define
\[
 U=\begin{pmatrix}
 b_0\bar D_1^{-1}&0&\bar D_1^{-1}\\
 0&1&0\\0&0&D_1^{-1}
 \end{pmatrix},\qquad
 \alpha=b_0\bar D_1^{-1}a .
\]
Direct multiplication gives $UT_0=S(1)\bar U$,
and
\[
 U g=D(\alpha)
 \begin{pmatrix}
   1&a^{-1}P&a^{-1}(Q+b_0^{-1}D_1)\\
   0&A_0&B_0\\0&0&1
 \end{pmatrix}=D(\alpha)b .
\]
Consequently $T_0\cdot g=S(\alpha)\cdot b$.
The first free column in $b$ is $z_1$, and changing
the other $l-1$ columns produces
$|\det a|_E^{l-1}$ in the old measure. This cancels
the factor used to solve \eqref{iterateO} for
$O_{l-1}$. Finally
$\chi(\bar D_1^{-1})=\chi(D_1)$ since $\psi_E$ is
trivial on $F$. Hence
\[
      \chi(D_1)^{-1}W'(a)
            =\omega_\sigma(b_0)^{-1} W'(\alpha).
\]
Combining $D_1$ and $U_r(E)\backslash G_r(E)$ gives
Haar measure in $\alpha$, since conjugation and
inversion preserve unipotent measure and $b_0$ is
central. The remaining factor of the determinant
is $|b_0|_E^{-r\beta}$. This proves \eqref{Ilimit}
first on an intersection of far right half-planes
for each fixed $L$, and then on the common half-plane
by continuation of $I_{\Phi_l}$ and absolute locally
uniform convergence of the truncated shell series.
\end{proof}

\subsection{The gamma factors from a local expansion}\label{gammaaverage}
\sectionopening{In this subsection, we evaluate the integral $J_\Phi$ for a test function whose Whittaker transform has an expansion \eqref{normexpansion} through one generic representation or an average of unramified ones, obtaining an average of the gamma factors $\gamma(1/2+z,\pi_o\times\sigma,\psi_E)$ (Theorem~\ref{localshellthm}). We deduce that for test functions with the local model expansions and the conditions of \S\S\ref{slicelevel}--\ref{singlevector} the orbital terms satisfy \eqref{largeline} and \eqref{largeTV} (Corollary~\ref{verifiedshell}); the test functions are constructed in \S\S\ref{sphericaltest}--\ref{testassemble}.}

Continue with the preceding local conventions. For
the following lemma work over one component field and
use its local additive character, still denoted by
$\psi_E$. Let $V$ be a smooth Whittaker function for
an irreducible generic representation $\pi$ of rank $N$,
with this character, $V(1)=1$ and fixed on the right by
the principal subgroup of exponent $n_0$. Write $V_l$
for the average on the right by the columns in
\eqref{colavg}, with the same phase and the balls at
this component. Use $W'=W_a$ of Lemma~\ref{miraline},
choosing its depth $a$ sufficiently large also for
the lower triangular factor of $P_a$ embedded by $D$
to fix $V$. Denote by $c_a$ the positive volume of the
image of $U_r P_a$ in $U_r\backslash P_K$, with measure
given by
\[
            |\det d|^{-1}\,d\dot d,\qquad
       p=\begin{pmatrix}d&v\\0&1\end{pmatrix},
                  \quad d\in U_{r-1}\backslash G_{r-1}.
\]
Take $c_a=1$ if $r=1$.

\begin{lem}\label{columnZ}
For sufficiently large $L$, depending on the right
level of $W'$ but uniform in $V$ as above,
\[
                  Z_{l-1}(u,V_l,W')=c_a .
\]
Consequently, as a meromorphic function of $z$,
\begin{equation}\label{gammaZ}
  \int_{U_r\backslash G_r}
       V_l(wD(g))W'(g)|\det g|^\beta\,dg
       =c_a\,\gamma(1/2+z,\pi\times\sigma,\psi_E).
\end{equation}
\end{lem}
\begin{proof}
Use \eqref{localZ} in its region of convergence with
$X$ viewed as having $l$ rows, the last zero. For fixed
$g$ the integrand before averaging is compactly supported
in the free rows, uniformly over the compact column
domain. Indeed, right translation by a
sufficiently small last column fixes $V$ even after
any of the column translations, since they commute.
At $M_{l-1}(g,X)$ this right translation by $z_l$
becomes a left upper unipotent whose character is
$\psi_E(X_{l-1}z_l)$. This bounds $X_{l-1}$ on
the support. The row can now be moved to the right,
giving only finitely many translated vectors by
compactness and smoothness. The same argument with
the preceding column, for a common smaller level of
these vectors, bounds the preceding row. Iterating
gives the claim. Thus one can integrate rows and
columns in pairs at fixed $g$.

The last column integral gives
$\operatorname{vol}(B_l)\one_{X_{l-1}\in B_l^\perp}$.
On this smaller row domain the row is removable by
right invariance after conjugation through the preceding
columns, exactly as in the proof of \eqref{iterateO}.
Integrating it gives $\operatorname{vol}(B_l^\perp)$,
the reciprocal of the column volume. Repeat from right
to left. Once the later rows have been removed, the
relevant row on the diagonal block is standard, so
multiplication by the next column again gives just
the character of the row immediately above. Only
the first column remains, leaving the integral
\[
 \operatorname{vol}(B_1)\int_{U_r\backslash G_r}
    \one_{e_r g-e_r\in B_1^\perp}
       V(D(g)) W'(g)|\det g|^{u-l/2}\,dg .
\]
For $y=e_r g$ in this ball about $e_r$, write $g=p k_y$
where $k_y$ is the identity with last row replaced by
$y$. For large $L$ it fixes $W'$ on the right and
$D(k_y)$ fixes $V$. In the displayed coordinates of
$p$ the quotient measure is
$|\det d|^{-1}d\dot d\,dy$ there. Indeed changing
the upper rows by $k_y$ multiplies additive measure
by $|y_r|^{r-1}=1$, the matrix density is $|\det d|^{-r}$,
and translation of the last column of $p$ by the
upper unipotent removes $dv$. This also proves the
measure formula in rank one with the empty matrix
of size zero.

On the support of $W'(p)$ write $p$ as upper
unipotent times a lower factor from $P_a$.
The two characters cancel, $|\det p|=1$, and
$V(D(p)) W'(p)=1$ by the chosen invariance. Integration
therefore gives $\operatorname{vol}(B_1)
\operatorname{vol}(B_1^\perp)c_a=c_a$. The first
identity follows by continuation. In \eqref{localFE}
take $j=l-1$, $u=1/2+z$, and substitute
$g=w_r{}^th^{-1}$ in the dual integral at $h$.
Indeed
\[
        w_N\,{}^t(D(h)w_{N,r})^{-1}=wD(g),
         \qquad w_{N,r}=\operatorname{diag}(1_r,w_l),
\]
and the determinant power becomes $\beta$.
The sign from \eqref{localFE} is one because $N$ is
odd. This gives \eqref{gammaZ}.
\end{proof}

\begin{thm}\label{localshellthm}
Suppose the test function of \S\ref{quadraticfold} admits an
expansion
\begin{equation}\label{normexpansion}
          \mathcal V_\Phi(g)
                =\int f(o) V_o(g)\,d\mu(o)
\end{equation}
of one of the following types.
\begin{enumerate}
\item A single point of mass one for a fixed irreducible
generic representation $\pi_o$ over $E$.
\item A probability measure of unramified parameters
of modulus one on each component, for the corresponding
irreducible generic normalized inductions $\pi_o$.
\end{enumerate}
Here $f$ is bounded measurable and each $V_o$ is a
smooth Whittaker function of $\pi_o$ with character
$\chi$, value one at one and a common open right
stabilizer. Use products in the split case and assume
pointwise measurable integrability of the expansion,
including of the individual $V_o(g)$ in the second
case. Then for $W'$ the product of the vectors of
Lemma~\ref{miraline} at sufficiently large common depth,
\begin{equation}\label{quadgamma}
 \begin{split}
     G_\sigma(2z)\,J_\Phi(z)
      ={}& c_a\,\omega_\sigma(b_0)|b_0|_E^{r\beta}\\
        &{}\cdot\operatorname{cont}
         \int f(o)\gamma(1/2+z,\pi_o\times\sigma,\psi_E)
                                                       \,d\mu(o)
 \end{split}
\end{equation}
on a sufficiently far right half-plane. Take the
product of the component volumes for $c_a$. The
integral on the right starts on a far left half-plane,
and $\operatorname{cont}$ denotes its meromorphic
continuation, which is part of the conclusion.
\end{thm}
\begin{proof}
Increase $n_0$ for the common stabilizer and take $a$
as required by Lemma~\ref{columnZ}. At fixed column
radii apply \eqref{normexpansion} after the averaging
\eqref{colavg}. The averaging commutes with the
expansion since it uses a finite number of translates
by common local constancy. In the one-point case
\eqref{gammaZ} immediately evaluates
$Z^\vee_{\Phi_l}$ on the far left, using a product
of two integrals at split places.

For the unramified families we justify the averaging
without absolute integrability in the family parameter
jointly with the unbounded group variables. Work coefficientwise
in $q_v^{-z}$, where $q_v$ as before is the common
residue size upstairs. For a fixed $L$ the averaged
Whittaker functions on the right have a common open
right stabilizer, since only finitely many translates
are used. At $wD(g)$ use
$g=u\operatorname{diag}(\varpi^{n_i})k$ at one
component, with $u$ upper unipotent and $k$ integral
invertible. The upper factor moves to the left and the
integral factor on the right gives finitely many
translates at a common level. The diagonal exponents
of the remaining matrix, after the final permutation
on the right, are
\[
                  0,\ldots,0,n_1,\ldots,n_r.
\]
Right invariance on small simple roots implies that
successive differences in this tuple are bounded below
on the support, by comparison with the left Whittaker
character. Thus all $n_i$ are bounded above uniformly
for these fixed radii. The sum of determinant valuations,
over both components in the split case, is bounded
above. Fixing it leaves only finitely many tuples.
The corresponding quotient domain is compact and
common local constancy reduces its coefficient integral
to finitely many evaluations. The family average
therefore commutes with coefficient extraction.

For each parameter the series from this calculation
is the Laurent expansion at $q_v^{-z}=\infty$ of
the product in \eqref{gammaZ}, by convergence for
$\Re z$ sufficiently negative and that meromorphic
identity. These Laurent expansions converge absolutely
and uniformly over the parameters sufficiently far
to the left. In fact the factor $L(1/2-z,\pi_o^\vee
\times\sigma^\vee)$ there is a finite product of
geometric series with ratios equal to fixed numbers
times unit circle parameters times $q_v^z$.
Here $L(s,\pi_o\times\sigma)$ is the product of the
factors $L(s,\sigma\otimes\alpha_i)$ over the unramified
characters $\alpha_i$ inducing $\pi_o$ \cite{JPSSrs}.
The reciprocal of the other $L$-factor is a fixed
degree polynomial with bounded coefficients, and the
epsilon factor is a monomial of fixed degree with
bounded coefficient. The latter is the unramified twisting
rule $\varepsilon(s,\sigma\otimes\alpha)=
\alpha(\varpi)^{a(\sigma)+n(\psi)\dim\sigma}\varepsilon(s,\sigma)$
for epsilon factors of parameters \cite[\S3.4]{Tate},
transported by the local Langlands correspondence
\cite{HaT,HenLLC}. Thus the averaged
coefficients sum to the indicated gamma integral.
Since $Z^\vee_{\Phi_l}$ itself converges absolutely
sufficiently far left by Proposition~\ref{quadFE},
this proves the equality there.

For every sufficiently large $L$ the same continued
integral multiplied by $c_a$ thus equals
$G_\sigma(2z) I_{\Phi_l}(z)$. Use
Proposition~\ref{orbitlimit} on the common right
half-plane and let $L$ tend to infinity, first at
regular points. This proves \eqref{quadgamma} and the
asserted continuation. In particular no limiting
operation through a pole of the local functional
equation is needed.
\end{proof}

\begin{cor}\label{verifiedshell}
Suppose at a nonexceptional group that
\eqref{normexpansion} uses exactly the local model
measure, the indicated Satake parameters and the
local polynomial $f_v$. At exceptional groups suppose
it uses the single prescribed representation with
$f=1$. Assume the remaining size, common archimedean
and zero-slice conditions of \S\S\ref{slicelevel}--\ref{singlevector}.
Then the orbital terms satisfy \eqref{largeline}
and \eqref{largeTV}, with the constants of
Theorem~\ref{TVproof}.
\end{cor}
\begin{proof}
Use the dual spectral data of \S\ref{singlevector}.
For each component the local gamma factor of a
product of blocks is the product of their factors
with the indicated imaginary shifts by
\cite[(2.5)--(2.6), (2.16)--(2.17)]{Hum}; for the
nonarchimedean factors see also \cite{JPSSrs}. In particular
the identity for the induced local representations
uses the direct sums of their parameters. At a
nonexceptional group the epsilon factor is independent
of the model variable by Proposition~\ref{epsfamily}.
The remaining ratio of Euler factors is
$\mathcal R_v$ from \S\ref{measurecompare}. The
gamma integral in \eqref{quadgamma} coincides with
this epsilon factor times the mean of $f_v\mathcal R_v$
also on the initial strip of \eqref{locaveraged}.
Indeed the numerator Euler series converge uniformly
from the far left up to each closed substrip there
by the local root bound in Lemma~\ref{logcond},
and the denominator is used reciprocally. Hence
\eqref{locaveraged} shows that the only additional
factor is $A_{+,v}(J)$, common to both test functions. At an
exceptional place both Euler factors are one by
Lemma~\ref{localell}, transported to Rankin--Selberg factors
by the local Langlands correspondence \cite{HaT,HenLLC}.
Alternatively, $L(s,\pi\times\rho)=1$ for a supercuspidal
$\pi$ of $\GL_N$ and a generic $\rho$ of smaller rank
\cite{JPSSrs}.

It follows by cross multiplication and meromorphic
continuation from that strip that the two gamma
integrals have the required ratio in the sense of
a cross identity with the two $B$'s computed using
$\psi_E$. The remaining factors in \eqref{quadgamma}
are common and nonzero meromorphically. Apply
Lemma~\ref{shellcontinuation}, Proposition~\ref{oneplaceproof}
and Corollary~\ref{rephase}, then Theorem~\ref{TVproof}
and Proposition~\ref{measurecriterion}.
\end{proof}

\section{Adelic test functions and their spectral coefficients}\label{adelictestsec}
\sectionopening{In this section, we construct local test functions at spherical, deep split and infinite places (Propositions~\ref{basicWhittaker}, \ref{deepschur} and~\ref{angularpsi}), assemble them into adelic test functions (Proposition~\ref{adelictests}), evaluate their spectral coefficients on full classes of conjugate self-dual cusps (Theorem~\ref{spectmass}), which gives item~1 of Theorem~\ref{familyrigid} for these classes when the prescribed data occur at unbounded levels, and count the transferred cusps in these classes (Proposition~\ref{countfull}).}

\subsection{Spherical test functions including a determinant phase}\label{sphericaltest}
\sectionopening{In this subsection, we construct at every nonexceptional finite group spherical test functions with a determinant phase whose Whittaker transforms \eqref{orbwhit} are averages of unramified Whittaker functions over the local model measures of \S\ref{weightroute} (Proposition~\ref{basicWhittaker}), and, for every local trace monomial $f$, a test function with coefficient $f$ in \eqref{normexpansion} and explicit invariance, size and support bounds (Proposition~\ref{allfiniteWhittaker}). These are the local test functions at nonexceptional places in Proposition~\ref{adelictests}.}

Use the notation and measures of \S\ref{quadraticfold}. Thus $E$ is
split or unramified quadratic, with uniformizer
$\varpi$ of $F$ also a uniformizer in each component.
Write $q$ for the residue size in a component upstairs,
$d=N(N-1)/2$, $D=\sum_{i<j}(j-i)$,
$K_N=\GL_N(\mathcal O)$ in one component.
For an integer tuple $\lambda$ of size $N$ put
\[
 A_\lambda=\operatorname{diag}(\varpi^{\lambda_i}),\qquad
 d_\lambda=\sum_{i<j}(\lambda_i-\lambda_j).
\]
Write $\lambda\downarrow$ when the entries are weakly
decreasing. Take $r_0\in F^\times$ generating the
conductor ideal of the character on one component.
At a split place both conductors agree, and at an
unramified quadratic place each integral power of the
maximal ideal has such a generator in $F$. Put
\[
       t=\operatorname{diag}(r_0^{N-i})_{i=1}^N,\qquad
       K_t=tK_N t^{-1}.
\]
Choose $r_0=1$ for the unit ideal.

For an $N$-tuple $z$ of unit circle parameters let
$W_z$ be the spherical Whittaker function for the
character scaled by $r_0$ in the chosen component,
normalized to take value one at one. Use the unramified
characters taking values $z_i$ at $\varpi$ in normalized
induction. These unitary inductions are irreducible
and generic by \cite[\S3.1, pp.~22--23]{BPequal}
(their real exponents all vanish). For the original
character take $W_z^t(g)=W_z(t^{-1}gt)$. Indeed
$t^{-1}$ divides each simple upper entry by $r_0$
under conjugation, and the left translation in the
Whittaker argument changes the character but leaves
the right representation unchanged. The function is
right $K_t$-invariant. One has
\begin{equation}\label{sphericalW}
 W_z^t(A_\lambda)
     =\one_{\lambda\downarrow} q^{-d_\lambda/2}s_\lambda(z),
 \qquad
 s_\lambda(z)=
      \frac{\det(z_i^{\lambda_j+N-j})}
           {\det(z_i^{N-j})} \quad(\lambda\downarrow).
\end{equation}
The quotient is a Laurent polynomial since removing a
common minimum exponent reduces to a polynomial alternant
divisible by the Vandermonde. For $\lambda_N=0$ this is
\cite[\S2, Theorem~4.1, Remark~4.3 and Corollary~4.4]{MiyWh},
with conductor $\mathcal O$, the positive simple-root
character for the chosen additive character and spherical
newvector. For other $\lambda_N$ translate by the
center, whose value at $\varpi$ is $\prod_i z_i$.
The formula supplies continuity in the parameters
also off the diagonal, by Iwasawa decomposition for
$K_t$ and left equivariance. In particular the
integrability requirement of \eqref{normexpansion}
holds for the probability distributions of
\S\ref{weightroute}.

\topic{The basic test function}
At a split place identify $S(F)$ with $G_N(F)$
by its first component as before, and write $\psi$
for the first additive character. Fix a phase $\zeta$,
and take the unramified character $\omega$ of
$F^\times$ with $\omega(\varpi)=\zeta^{-N}$. Set
\[
 \Phi_0(s)=
 \begin{cases}
      c\,\omega(b)&t^{-1}s t\in b K_N,\quad b\in F^\times,\\
      0&\text{otherwise},
 \end{cases}
 \qquad
 c^{-1}=|r_0|_F^D
        (|2\delta_1|_F^{-1/2}\operatorname{vol}_\psi(\mathcal O_F))^d .
\]
The ambiguity of $b$ is a unit. At an inert place
choose $\varepsilon\in\mathcal O_E$ whose residue
generates the quadratic residue extension and put
$a_0=(\varepsilon-\bar\varepsilon)/(2\delta)\in F^\times$.
Then take
\[
   \Phi_0(s)=c\,\one_{t^{-1}st\in K_N},\qquad
   c^{-1}=|r_0|_F^D
        (|a_0|_F\operatorname{vol}_{\psi_F}(\mathcal O_F))^d .
\]
Both test functions are invariant for the right action of
$K_t$ at all components. If the upstairs and downstairs
characters have conductor the unit ideal, $c=1$ in
both formulas. In fact at split places
$\psi_F(x)=\psi(2\delta_1 x)$, and at inert places
$b\mapsto\psi_E(\varepsilon b)=\psi_F(a_0 b)$
has the same conductor exponent as $\psi_E$. For
the last assertion use
$\mathcal O_E=\mathcal O_F+\varepsilon\mathcal O_F$,
by the unit determinant of the two conjugate basis
vectors, and triviality of $\psi_E$ on $F$.

\begin{prop}\label{basicWhittaker}
With the local probability measures of
\S\ref{weightroute} the transforms \eqref{orbwhit} are
\[
 \begin{array}{ll}
   \mathcal V_{\Phi_0}(g_1,g_2)=
     \mathbb E_{0,v}\bigl[W_z^t(g_1)W_{z^{-1}}^t(g_2)\bigr],
       &z=\zeta(x_1,\ldots,x_N)\quad\text{at split groups},\\
   \mathcal V_{\Phi_0}(g)=\mathbb E_{0,v} W_z^t(g),
       &z=(x_1,x_1^{-1},\ldots,x_n,x_n^{-1},1)
                    \quad\text{at inert groups}.
 \end{array}
\]
Here $z^{-1}$ means entrywise inversion and the second
split vector uses the inverse character.
\end{prop}
\begin{proof}
It suffices to evaluate at diagonal matrices, by
the common equivariance. At a split group the diagonal
of $A_\lambda^{-1}u A_\nu$ forces
$\lambda-\nu=b\mathbf1$ for some integer $b$,
since a triangular member of $K_N$ has unit diagonal.
The central factor in $\Phi_0$ is $\zeta^{Nb}$.
First change $u$ to $tut^{-1}$ in \eqref{Wtransform},
with Jacobian $|r_0|_F^D$, making the character of
conductor zero. The remaining variables satisfy
$u_{ij}\in\varpi^{\lambda_i-\lambda_j}\mathcal O_F$.
Orthogonality on each simple entry and the volume of
the box, including the factor of $|2\delta_1|_F^{-1/2}$
from \eqref{orbwhit}, give
\[
      \mathcal V_{\Phi_0}(A_\lambda,A_\nu)=
        \one_{\lambda\downarrow,\ \lambda-\nu=b\mathbf1}
                                      q^{-d_\lambda}\zeta^{Nb}
\]
when the integer exists and zero otherwise. This equals
the asserted mean. Indeed in the product of two Schur
alternants the denominators cancel the density. An
exponent tuple on the determinant-one torus integrates
to zero unless all entries are equal. The two exponent
lists for dominant $\lambda,\nu$ are strictly decreasing,
so the surviving terms require exactly the indicated
constant difference and equal permutations. There
are then $N!$ identical signs and the phases give
$\zeta^{Nb}$.

At an inert place replace the section $1+\delta B$
by $1+\varepsilon Y$ for $Y$ strictly upper over $F$.
Writing $1+\varepsilon Y=u_F(1+\delta B)$ successively
along the superdiagonals gives
$B_{ij}=a_0Y_{ij}$ plus polynomials in earlier entries.
The Jacobian is $|a_0|_F^d$. The character is now
$\psi_E$ applied to $\varepsilon$ times the simple
sum, with the inverse taken in the transform. Dilate
by $t$ as before, giving the same factor $|r_0|_F^D$
and conductor zero for the new character of $F$.
With $Z=A_\lambda^{-1}YA_\lambda$, the matrix
\[
           H=(1+\varepsilon Z)^{-1}(1+\bar\varepsilon Z)
\]
belongs to $K_N$ precisely when $Z$ is integral. The
reverse implication from membership follows successively
from
\[
 H_{ij}=(\bar\varepsilon-\varepsilon)Z_{ij}
               -\varepsilon\sum_{i<k<j}Z_{ik}H_{kj},
\]
since $\bar\varepsilon-\varepsilon$ is a unit, including
in residue characteristic two. Thus the same box
calculation over $F$ gives
\[
    \mathcal V_{\Phi_0}(A_\lambda)=
       \one_{\lambda\downarrow}q_F^{-d_\lambda}
                =\one_{\lambda\downarrow}q^{-d_\lambda/2}.
\]

For the inert mean write $Y=(x_1,x_1^{-1},\ldots,
x_n,x_n^{-1})$. First use $2n$ variables. The quotient
of the numerator of the inert density by the ordinary
decreasing Vandermonde at $Y$ is
$(-1)^n\prod_i(x_i-x_i^{-1})$. To see this, factor
$x_i-x_i^{-1}$ from each row of
$\det(x_i^j-x_i^{-j})$. The remaining columns are
monic polynomials of degrees $j-1$ in $x_i+x_i^{-1}$
by the two-term recursion. The product of the four
ordinary Vandermonde factors between two inverse pairs
is the square of the difference of their sums.
The remaining sign is from complex conjugation of
the $n$ rows.

Consequently for an even-size dominant tuple $\mu$
the constant term of $s_\mu(Y)$ times the density
can survive only by pairing the exponents
$\mu_j+2n-j$ at distance one. The largest exponent
must then be paired with the second largest, and
so on. This means $\mu_{2j-1}=\mu_{2j}$ for every
$j$. When this holds, each pair contributes $-2$
from its two orders and the factor $x_i-x_i^{-1}$,
and the $n!$ assignments of pairs all have positive
permutation sign. With the density normalization
the mean is therefore one in this case and zero in
all other cases. Finally
\[
           s_\lambda(Y,1)
              =\sum_{\lambda_i\ge\mu_i\ge\lambda_{i+1}}
                          s_\mu(Y).
\]
Indeed subtract column $j+1$ from column $j$ of the odd
alternant, in increasing order of $j$, expand along the
row at one, cancel each $Y_i-1$ with the corresponding
denominator factor and expand the finite geometric sums.
This works also for negative exponents. Exactly one
interlacing tuple has equal consecutive pairs, namely
$(\lambda_2,\lambda_2,\ldots,\lambda_{2n},\lambda_{2n})$.
Thus the odd Schur mean is one for every dominant
$\lambda$. This proves the required formula by
\eqref{sphericalW}.
\end{proof}

\begin{prop}\label{allfiniteWhittaker}
For each local trace monomial $f$ of local degree $D_f$
there is a test function $\Phi_f$ satisfying
\eqref{normexpansion} with measure and functions
as in Proposition~\ref{basicWhittaker} and coefficient
$f$. In particular $\mathcal V_{\Phi_f}(1)=\mathbb E_{0,v} f$.
Write $L_f=q^{D_f}$. The test function remains invariant for the
action of $K_t$ and has modulus at most $|c|L_f^{N+1}$.
On the support, after norm-one scaling, all entry norms
are at most $C_v L_f$ and the product over the group
of the norms of each bottom minor is at most $C_v L_f$.
Here $C_v$ is independent of phase and degree and equals
one where $t=1$.
\end{prop}
\begin{proof}
In one component let $T_j$ sum the right actions
by $t h t^{-1}$, taking one $h$ per coset in
\[
             K_N\operatorname{diag}(\varpi 1_j,1_{N-j})K_N/K_N.
\]
Put $H_j=q^{-j(N-j)/2}T_j$ for $1\le j\le N$ and
$H_j=0$ for $j>N$. The sum is independent of the
coset representatives and preserves $K_t$-invariance
by permutation of the cosets.

The eigenvalue of $H_j$ on the conjugated spherical
line of parameter $z$ is the elementary symmetric
function $e_j(z)$. Indeed before conjugation use the
compact model of normalized induction, in which the
spherical line is one-dimensional by Iwasawa decomposition.
The cosets correspond to lattices between the standard
lattice and its multiple by $\varpi$, with codimension
$j$ modulo $\varpi$. Put a residue basis into column
echelon form with the last nonzero entry of each basis
column as pivot. If $J$ is the set of nonpivot indices,
use $\varpi e_i^t$ in columns $i\in J$ and lift the pivot
columns with pivot one. This gives upper triangular
representatives with diagonal exponents
$\epsilon_i=\one_{i\in J}$, $|J|=j$. The free entries
are those in positions $i<k$, $i\in J$, $k\notin J$,
giving $q^{a(J)}$ representatives if their number is
$a(J)$. The normalized spherical section of value one
at one has value $q^{-d_\epsilon/2}\prod_{i\in J}z_i$
there. Since $2a(J)-d_\epsilon=j(N-j)$, summing proves
the eigenvalue identity. It also holds for a spherical
constituent of a possibly reducible normalized induction
with arbitrary nonzero parameters. Indeed compact
averaging is exact, so the spherical line descends with
its eigenvalues.

Use the operator
\[
 P_m=\sum_{j=1}^{m-1}(-1)^{j-1} H_j P_{m-j}
                             +(-1)^{m-1}m H_m .
\]
Newton's identities give eigenvalue $\sum z_i^m$.
Use $P_m/\sqrt m$ in either split component and
$(P_m-\one_{m\ {\rm odd}})/\sqrt m$ in the inert
case. The subtraction is used for every odd $m$,
including those beyond the range of
Lemma~\ref{gaussmom}. Apply the product for $f$
to $\Phi_0$ in any fixed order. By intertwining
of \eqref{orbwhit} and Proposition~\ref{basicWhittaker}
this gives the desired expansion.

Give each letter $H_j$ the weight $j$. All words have
total weight at most $D_f$. The sum of absolute coefficients
in a single $P_m$ is at most $2^m-1$ by the recursion
$m+\sum_{i<m}(2^i-1)=2^m-1$. Thus for the centered
normalized monomial it is at most $2^{D_f}$. There
are at most $q^{Nj}$ cosets in $T_j$, by counting
all maps onto residue spaces of dimension $j$, and
the normalizing factors are at most one. This gives
the asserted bound for $|\Phi_f|$.

In split coordinates a contributing word forces
$t^{-1}st=bH_1 k H_2^{-1}$ for two integral matrices
$H_i$, $k\in K_N$ and a scalar $b$. Here the matrices
$H_i$ denote products of representatives, with determinant
valuations $D_i$ and $D_1+D_2\le D_f$. In the other
component the matrix is its inverse. Every minor of
an integral matrix is integral and every minor of
its inverse is bounded by the reciprocal determinant
norm, by complementary minors. Thus after scaling by
$(b^{-1},b)$ the desired estimates follow by the
minor expansion of a product, using both determinant
valuations for the product of minors. At an inert place
one has $t^{-1}st=H k\bar H^{-1}$ with the single
determinant valuation at most $D_f$. This gives the same
bound. Undoing the fixed diagonal conjugation changes the bound
only by the indicated constant.
\end{proof}

In particular the adelic product of these local
bounds away from a fixed exceptional set has polynomial
entry denominators and contributes at most a constant times
the length for a product of minors. For a common
integer denominator one can take a fixed multiple of
$\prod_v q_v^{D_{f_v}}$, since $q_v$ as a rational
integer has valuation at least one at each place of
the group. The conjugation $t$ is trivial away from
the fixed character conductors.

\subsection{The elliptic test function at a deep split pair}\label{deepplace}
\sectionopening{In this subsection, we construct the test function at a deep split pair from the elliptic character of \S\ref{elliptic}, using the one-dimensional eigenspace of Lemma~\ref{elltype} and the Kirillov inner product of Lemma~\ref{deepKir}, and prove the orthogonality relation \eqref{schurdeep} with constants $b_v$ whose product over the deep pairs is $\asymp T^{-N(N-1)/4}$ (Proposition~\ref{deepschur}). We also record the support and invariance properties of the test function (Corollary~\ref{deepbounds}) and the analogue at fixed split pairs of $\Sigma_f$ (Proposition~\ref{fixedschur}); these enter \S\S\ref{testassemble} and~\ref{testprojection}.}

Suppose $E=F\times F$ and identify $S(F)$ with
$G=\GL_N(F)$ by the first component. We write $K$
for its integral subgroup, $U$ for its upper unitriangular
subgroup, $Z$ for its center, and $\psi$ for the first
split character of conductor ideal $\mathfrak p^c$.
Write $\chi$ for the corresponding character of $U$.
Use three additive measures on $F$,
\[
  \mu=d_\psi,\qquad \nu=|2\delta_1|^{1/2}\mu,\qquad
  \lambda=|2\delta_1|^{-1/2}\mu .
\]
Thus $\nu$ is the self-dual measure downstairs and
$\lambda$ the measure per unipotent coordinate in
\eqref{orbwhit} on the split quotient. These two
measures are dual for the pairing $\psi(xy)$.
A subscript on a group integral will specify the
underlying additive measure for the determinant
density and all upper unipotent coordinates.

Let $\pi$ be the given unitary supercuspidal of rank
$N$ and depth parameter $e\ge2$ from \S\ref{elliptic}.
By the proof of Proposition~\ref{classcount} it is
compactly induced from a type $\tau$ of $ZK$, trivial
on $K_e$ and elliptic on $K_{e-1}$. Give the inducing
model the inner product summing over the discrete
cosets, linear in its first variable. Put
\[
   t=\operatorname{diag}(\varpi^{(c-e)(N-i)})_{i=1}^N,
   \qquad J=t U(\mathcal O)t^{-1},\qquad
   R=\operatorname{vol}_\lambda(J)
       =\lambda(\mathcal O)^{d}q^{(e-c)D}
\]
with $d=N(N-1)/2$, $D=\sum_{i<j}(j-i)$ as before.

\begin{lem}\label{elltype}
In $\tau$ the simultaneous eigenspace of $U(\mathcal O)$
with character $u\mapsto\chi(tut^{-1})$ has dimension
one. In fact
\[
             \dim\tau=q^{ed}\prod_{j=1}^{N-1}(1-q^{-j}).
\]
\end{lem}
\begin{proof}
Work successively in columns $j=N,\ldots,2$, on the
subspace where the desired characters have already
been imposed in columns $>j$. This subspace is stable
under $\GL_{j-1}(\mathcal O)$ in the first coordinates
and the additive subgroup in column $j$ above its
diagonal, because their conjugations preserve the
prescribed last-coordinate characters in later
columns. Identify the additive characters of column
$j$ with rows over $\mathcal O/\mathfrak p^e$ via
$\psi(\varpi^{c-e}\,\cdot)$. Every row occurring is
primitive, that is, nonzero modulo $\mathfrak p$.

Indeed choose a nonzero vector of the given weight
and a nonzero component of it under
$K_{e-1}/K_e$. The characters of this last group
all have the form \eqref{ellchar} with $B$ elliptic
and with $\psi_0$ chosen by reduction of
$\psi(\varpi^{c-1}\,\cdot)$. Restrict to the entries
in rows $i<j$ and columns $k\ge j$, with valuation
at least $e-1$ off the identity. Every character already
imposed in columns $k>j$ is trivial there. If our row
at $j$ were nonprimitive the same would be true for
$k=j$. The projections to $K_{e-1}/K_e$-characters
commute with those entries, so $B_{ki}=0$ for $k\ge j$
and $i<j$. This would give an invariant subspace of
dimension $j-1$, a contradiction.

The integral group in rank $j-1$ acts transitively
on the primitive rows, by sending a unit entry to the
last position, making it one and clearing the rest.
Consequently the requested weight occurs and its
dimension is that of the previous subspace divided by
$q^{e(j-1)}(1-q^{-(j-1)})$. Continuing, the final
space is nonzero. To see that it has dimension one,
translate the copy of $\tau$ supported on $ZK$ by
$\pi(t)$. For each vector $v$ in the translated
eigenspace, $\pi(u)v=\chi(u)v$ on $J$, and
\[
       x\longmapsto
       \int_U\langle\pi(u)x,v\rangle\overline{\chi(u)}
                                  \,d_\lambda u
\]
is a Whittaker functional. The integral is compactly
supported in $u$ since the coefficients are compactly
supported modulo $Z$ and $U$ has determinant one.
On the translated copy this functional is
$R\langle x,v\rangle$, because that copy and its
translate by $u$ are orthogonal off $J$. Indeed their
support cosets coincide exactly for $u\in U\cap
tZKt^{-1}=J$. Independence and Whittaker uniqueness
\cite[Theorem~1.2]{Cog} give the assertion. Multiplying
the dimension ratios proves the formula.
\end{proof}

Choose $v$ of norm one in that translated line. For
smooth vectors put
\[
   W_x(g)=R^{-1}\int_U
           \langle\pi(ug)x,v\rangle\overline{\chi(u)}\,d_\lambda u,
   \qquad \Phi(s)=R^{-1}\langle v,\pi(s)v\rangle.
\]
Then $W_v(1)=1$. Uniqueness applied in each variable
and evaluation on $v,v$ give
\begin{equation}\label{perioddouble}
 \int_U\langle\pi(u)x,y\rangle\overline{\chi(u)}\,d_\lambda u
              =R\, W_x(1)\overline{W_y(1)} .
\end{equation}
Indeed taking the conjugate in the second variable
gives a linear Whittaker functional with the same
character after inversion in $U$.
On the split quotient use the representatives $(u,1)$.
The first component of $(ug)^{-1}\overline{ug}$ in
\eqref{orbwhit} then reads $g_1^{-1}u^{-1}g_2$.
Thus
\begin{equation}\label{deeptransform}
    \mathcal V_\Phi(g_1,g_2)
                  =W_v(g_1)\overline{W_v(g_2)} .
\end{equation}
This is the point mass in \eqref{normexpansion}
for $\pi\boxtimes\pi^\vee$. Its value at the identity
is one, although the value of $\Phi$ there is $1/R$.
The action of a scalar $z$ on $s$ multiplies $\Phi$
by $\omega_\pi(z)^{-1}$.

We will also need the exact scale of this test function in the
spectral pairing. For $m=N-1$ put
$\iota(h)=\operatorname{diag}(h,1)$, $h\in G_m=\GL_m(F)$,
and let $U_m$ be the corresponding unipotent group.
Use the quotient of $|\det h|^{-m}d_\nu h$ in matrix
coordinates by the product measure on $U_m$.

\begin{lem}\label{deepKir}
For smooth vectors $x,y$,
\[
 \int_{U_m\backslash G_m}
       W_x(\iota(h))\overline{W_y(\iota(h))}\,d_\nu\dot h
                =R^{-1}\langle x,y\rangle .
\]
\end{lem}
\begin{proof}
For a locally constant compactly supported function
$f$ on the mirabolic group of size $N$ (last row
$e_N$) write
\[
 A_f(h)=\int_U f(\iota(h)^{-1}u\iota(h))
                           \overline{\chi(u)}\,d_\lambda u .
\]
This integral is invariant on the left by $U_m$.
If $A_f$ is compactly supported modulo $U_m$, we claim
\begin{equation}\label{invermir}
         \int_{U_m\backslash G_m} A_f(h)\,d_\nu\dot h=f(1).
\end{equation}

Prove the claim by induction starting with the trivial
group of size one. Let $r=e_m h\ne0$. Choose $h_r$
with last row $r$, locally continuously on the charts
where a fixed entry is nonzero, by completing with the
other coordinate rows. Modulo $U_m$, write
$h=\operatorname{diag}(a,1)h_r$ with
$a\in U_{m-1}\backslash G_{m-1}$. Then
\[
        d_\nu\dot h=|\det h|^{-1}\,d_\nu r\,d_\nu\dot a .
\]
Indeed before quotienting take top rows $[a,b]h_r$,
of additive Jacobian $|\det h_r|^{m-1}$ for fixed $r$.
After division by $|\det h|^m$ the column $b$ is removed
by translations and the remaining density is the one
displayed. Use mass one in rank zero.

Write $u=\left(\begin{smallmatrix}u'&z\\0&1\end{smallmatrix}\right)$
and set $z=h z'$. The Jacobian $|\det h|$ cancels.
At fixed $r$ the remaining function of $a$ is exactly
the lower rank average for the function on the mirabolic
group of size $m$ given by
\[
   T\longmapsto
   \int_{F^m}
   f\left(\begin{pmatrix} h_r^{-1}T h_r&z'\\0&1\end{pmatrix}\right)
                       \overline{\psi(rz')}\,d_\lambda z'.
\]
It is compactly supported and locally constant. Its
average is compactly supported modulo $U_{m-1}$ since
it is $|\det h|^{-1}A_f(h)$ on the closed fibre of last
row $r$, identified by the displayed coordinates with
$U_{m-1}\backslash G_{m-1}$. Induction evaluates the
integral at $T=1$. Integration in $r$ is now Fourier
inversion at zero for the compactly supported locally
constant function of $z'$ there. The omitted row $0$
has measure zero. This proves \eqref{invermir}. All
outer quotient integrals used here are absolutely
convergent by the compact support hypotheses. Fourier
inversion uses the dual measures $\nu$ and $\lambda$.

Apply this to $f(g)=\langle\pi(g)x,y\rangle$ restricted
to the mirabolic. Compactness modulo the center gives
compact support there, because the last row is fixed.
Furthermore \eqref{perioddouble} gives
\[
           A_f(h)=R\,W_x(\iota(h))\overline{W_y(\iota(h))}.
\]
Each factor is compactly supported modulo $U_m$.
In fact $W_x$ is supported in $UZC$ for some compact
$C\subset G$, by its defining coefficient. If
$\iota(h)=uzk$ there with $k\in C$, the last row
$e_N=z e_N k$ bounds $z$ and $z^{-1}$. Thus
$u^{-1}\iota(h)$ lies in a compact part of the
mirabolic. Its upper left block represents $h$
modulo $U_m$ and ranges over a compact set.
Now \eqref{invermir} proves the lemma.
\end{proof}

Define
\[
   B_{x,y}(s)=\int_{U_m\backslash G_m}
            W_x(\iota(h))\overline{W_y(\iota(h)s)}\,d_\nu\dot h,
   \qquad
   (W_x,W_y)_\mu=\int_{U_m\backslash G_m}
             W_x(\iota(h))\overline{W_y(\iota(h))}\,d_\mu\dot h .
\]
In particular $B_{v,v}=\Phi$. On $Z\backslash G$ use
the quotient of the group measure for $\mu$ by central
multiplicative measure of unit volume on $\mathcal O^\times$.

\begin{prop}\label{deepschur}
For the above test function,
\begin{align}
  \int_{Z\backslash G}\Phi(s)\overline{B_{x,y}(s)}\,d_\mu\dot s
       &= b_v (W_v,W_x)_\mu (W_y,W_v)_\mu ,
                                          \label{schurdeep}\\
    b_v&=\mu(\mathcal O)^{N^2}|2\delta_1|^d
                             (1-q^{-N})q^{-ed}.       \notag
\end{align}
Across the deep split pairs the product of these
positive constants is $\asymp T^{-N(N-1)/4}$, when every
deep place lies in a split pair, as in \S\ref{testassemble}.
\end{prop}
\begin{proof}
Lemma~\ref{deepKir} gives
$B_{x,y}(s)=R^{-1}\langle x,\pi(s)y\rangle$.
The first coefficient restricts the integration to
$ZtKt^{-1}$ by the inducing support. The translated
copy of $\tau$ is its entire isotypic space under
$tKt^{-1}$ by the intertwining argument in
Proposition~\ref{classcount}. Thus compact
orthogonality gives for the left side of \eqref{schurdeep}
\[
        \frac{\operatorname{vol}_\mu(K)}{R^2\dim\tau}
                 \langle v,x\rangle\langle y,v\rangle .
\]
Indeed integrating the rank-one map
$w\mapsto\langle w,v\rangle y$ under conjugation by
$tKt^{-1}$ projects to intertwiners. On the translated
copy its average is scalar of trace $\langle y,v\rangle$
and its image there stays in this copy. Evaluate on $v$
against $x$. The quotient by central units has removed
a factor of volume one, and conjugation preserves Haar
measure by the matrix density.
Now $(W_x,W_y)_\mu=(\mu(\mathcal O)/\nu(\mathcal O))^d
R^{-1}\langle x,y\rangle$, since
$m^2-m(m-1)/2=d$. Finally
$\operatorname{vol}_\mu(K)=\mu(\mathcal O)^{N^2}
\prod_{i=1}^N(1-q^{-i})$ by counting independent
residue columns. Lemma~\ref{elltype} gives the desired
constant. A split pair contributes $q^{2e}$ to $T$.
\end{proof}

\begin{cor}\label{deepbounds}
The test function has the entry bound \eqref{gradedlevel}
at the pair, provided $d_w=\operatorname{ord}_wL_0\ge|c|(N-1)$. Its absolute
value is at most $R^{-1}$. It is invariant in both
split factors by the embedded principal congruence
subgroup of rank $r$ of level $re+|c|(r-1)$.
All its proper parabolic unipotent averages in either
factor vanish, including those of its translates.
\end{cor}
\begin{proof}
Remove the central scalar from $ZtKt^{-1}$. Both
the resulting matrix and its inverse have $(i,j)$
entry of norm at most $q^{(e-c)(j-i)}$. The bound
for $\Phi$ follows by unitarity. It is bi-invariant
by $tK_et^{-1}$. Conjugating an upper left block
of size $r$ back by $t$ loses at most
$(e+|c|)(r-1)$ in entry valuations off the identity.
This gives the level stated.

For the last assertion it suffices to kill the
integral of a matrix coefficient of $\pi$ over the
unipotent radical $V$ of a proper parabolic. This
integral is compactly supported on $V$ because $V$
has determinant one. The first vector is a sum of
translates of vectors in $\tau$, so after conjugation
and a constant change of measure take it in $\tau$.
Integral changes of basis put the conjugated flag in
standard position. Indeed the intersections with the
standard lattice are saturated submodules and successive
bases can be extended. At a proper block cut, average
the first vector over the subgroup of $K_{e-1}$ supported
off the identity in the upper right rectangle.
It averages to zero by \eqref{ellchar}, since no
occurring $B$ has the opposite rectangle zero.
Right invariance of Haar integration on $V$ proves
the vanishing. The argument applies also to the
complex conjugate coefficients.
\end{proof}

The integer level required by \S\ref{slicelevel}
at the deep places can thus be taken to divide a
fixed multiple of $\prod_{\rm pairs}q^{re}$.
The components of the test function under the two commuting
actions span $\pi\boxtimes\pi^\vee$. Indeed right
translation in the first factor moves $v$ in the
linear variable, and in the second factor in the
antilinear variable. The resulting coefficient map is
injective on the tensor product, for example by
the compact averaging used in \eqref{schurdeep}
and applying translates in both factors.

\begin{prop}\label{fixedschur}
At any fixed split pair of $\Sigma_f$ one can obtain
\eqref{deeptransform}, Lemma~\ref{deepKir} and
\eqref{schurdeep} with a positive $b_v$ bounded
above and below independently of the family, using
the prescribed pair $\pi,\pi^\vee$. The support
and invariance conditions of Corollary~\ref{deepbounds}
hold with fixed entry bounds and a fixed level, and
the same vanishing of proper unipotent averages.
\end{prop}
\begin{proof}
Every smooth coefficient of a supercuspidal is
compactly supported modulo the center and every
proper Jacquet module is zero
\cite[Definition~27.1 and Theorem~27.3, p.~59]{ZhuRep}.
Here $G$ is the group of $F$-points of the reductive
group $\GL_N$ and we are in the smooth complex
category. The second fact gives vanishing of all
proper unipotent averages. Indeed, for each unipotent
radical $V$, express the vector in the first argument as
a finite sum $\sum_i(\pi(u_i)x_i-x_i)$ with $u_i\in V$.
Integration over $V$ is finite by the first fact and
annihilates these differences.

Take any unit smooth vector $x$ and restrict
$f(g)=\langle\pi(g)x,x\rangle$ to the mirabolic as
in \eqref{invermir}. If $A_f$ vanished identically
that formula would apply with empty support and give
$1=0$. Thus for some $v=\pi(\iota(h))x$ the number
\[
       R=\int_U\langle\pi(u)v,v\rangle\overline{\chi(u)}
                                             \,d_\lambda u
\]
is nonzero. It is positive, since on a compact open
subgroup containing the support in $U$ the normalized
integral of $\pi(u)\overline{\chi(u)}$ is an orthogonal
projection by the group law and unitarity. Such
subgroups exhaust $U$ by expanding $U(\mathcal O)$
through diagonal conjugations. With these $v,R$ all
proofs from \eqref{perioddouble} through
Lemma~\ref{deepKir} apply unchanged.

In place of the compact orthogonality calculation
define
\[
      c_\pi=\int_{Z\backslash G}
                |\langle v,\pi(s)v\rangle|^2\,d_\mu\dot s>0 .
\]
It is finite by compact support. The integral with
integrand
$\langle a,\pi(s)b\rangle\langle\pi(s)y,x\rangle$
is $c_\pi\langle a,x\rangle\langle y,b\rangle$.
Indeed it is invariant under simultaneous action on
$a,x$ by left translation, and on $y,b$ by right
translation. Each invariant sesquilinear form on the
smooth representation is a multiple of its inner
product. To see this, fix a smooth first vector and
average the second over an open compact subgroup
fixing the first. Admissibility makes the resulting
space finite-dimensional, so the functional is the
inner product with a unique smooth vector. This gives
an intertwining endomorphism. On a nonzero space of
compact open invariants it has an eigenvector, so
irreducibility makes it scalar. Applying the argument
twice and evaluating at four copies of $v$ gives
the asserted formula. Consequently the measure
comparison in Proposition~\ref{deepschur} gives
$b_v=|2\delta_1|^d c_\pi$. This proof also gives
injectivity of the matrix coefficient map on the
algebraic tensor product by positive definiteness
of its product inner product.

As in Proposition~\ref{classcount}, bounded conductor
gives finitely many possibilities modulo unramified
twist. Choose one unitary representative and one
vector for each class. Their smoothness and compact
support modulo scalars give fixed entry bounds on
both components after scalar removal, a fixed
upper bound for $|\Phi|$ and a fixed open bi-invariance
level. On twisting by $\eta\circ\det$ with $\eta$
unramified and unitary the test function is multiplied by
$\eta(\det s)^{-1}$. Neither $R$ nor $c_\pi$ changes,
nor do these bounds or levels. The twists are unitary
by comparison of central characters. This proves the
uniform assertions.
\end{proof}

\subsection{Angular weights and decay at infinity}\label{archangular}
\sectionopening{In this subsection, we construct at an infinite place a smooth $K$-finite test function on $S(\R)$ that generates the Harish-Chandra module of the representation with parameter $\bigoplus_j(z/\bar z)^{\ell_j}$, has derivatives decaying like $|s|_*^{-L}$ when the weights $\ell_j$ are spaced by at least $L$, and has Whittaker integral one (Proposition~\ref{angularpsi}). This is the archimedean factor of the test functions in \S\ref{testassemble}, and its weights are used in \S\ref{definitecount}.}

Fix an infinite place of $F$, so $G=\GL_N(\C)$,
$H=\GL_N(\R)$, $K=\mathrm U(N)$. Use ordinary complex
modulus in this subsection, writing $|s|_*= \max_{ij}
|s_{ij}|$ so that $\|s\|_v=|s|_*^2$. On each compact
matrix group below use Haar probability, obtained by
normalizing its Riemannian volume for the Euclidean metric
on entries, since left and right multiplications are
isometries. Take integers
\[
      \ell_1<\cdots<\ell_N,\qquad
      \ell_{i+1}-\ell_i\ge L,\qquad L>N^2.
\]

\begin{prop}\label{angularpsi}
Let $\pi$ have parameter $\bigoplus_j(z/\bar z)^{\ell_j}$.
There is a smooth right $K$-finite test function on $S(\R)$ generating
the Harish-Chandra module of $\pi$ under the right action,
with all right derivatives bounded by constants times
$|s|_*^{-L}$. Its multiplier under $s\mapsto zs$ for
$|z|=1$ is $z^{-\sum_j\ell_j}$. For the specified character
and measures its integral \eqref{orbwhit} at one is one.
\end{prop}

\begin{proof}
\emph{An orthogonal integral.}
Realize the representation as normalized induction
of the given characters in the prescribed order.
For the irreducibility and the parameter see
\cite[\S2.4, Proposition~2.6 and its proof, pp.~4--5]{ATarch}.
Each ratio is $z^a\bar z^{-a}$ and therefore the two
exponents cannot be integers of the same strict sign.
Let $\Delta_r(g)$ be the lower left minor of order $r$,
$D_r(g)$ the trailing principal minor of $gg^*$ of
that order, and $h_r=\ell_{N-r+1}-\ell_{N-r}$. Set
\[
 Q(g)=(\det g)^{2\ell_1}\prod_{r=1}^{N-1}\Delta_r(g)^{2h_r},
 \qquad
 v(g)=|\det g|^{N-1-2\ell_1}Q(g)
                   \prod_{r=1}^{N-1}D_r(g)^{-1-h_r}.
\]
For upper triangular $b$,
\[
    v(bg)=\prod_{j=1}^N
       (b_{jj}/\bar b_{jj})^{\ell_j}|b_{jj}|^{N+1-2j}\ v(g).
\]
Indeed the last $r$ rows change by the trailing triangular
block. Its determinant acts once on $\Delta_r$ and its
squared modulus once on $D_r$, giving the angular
differences and a modulus exponent $-2$ on each affected
row. This is exactly the square root of the complex
modulus character times the inducing character.
All $D_r$ are positive and right $K$-invariant. The
translates of the minors span finite-dimensional spaces
by multilinearity, and the determinant power changes
only by a scalar. Hence $v$ is $K$-finite.

For any smooth section $v'$ of the induction put
\[
    F_{v'}(g)=\int_{\mathrm O(N)} v'(og)\,do .
\]
This function is left $H$-invariant. In fact write
$oh=b(o)o'$ by orthogonalizing real rows starting from
the last row, with $b(o)$ upper triangular of positive
diagonal. The map $o\mapsto o'$ is a diffeomorphism
with inverse given by $h^{-1}$. Its Jacobian with respect
to Haar probability is
\[
        \prod_j b(o)_{jj}^{N+1-2j}.
\]
To see this, use right-invariant tangent coordinates,
identified with real matrices modulo the upper triangular
ones by taking the strictly lower entries. Differentiate
$oh=b(o)o'$ after multiplying $o$ on the left by
$\exp(tY)$ for $Y$ skew. Modulo upper triangular
matrices the derivative is $b(o)^{-1}Y b(o)$. The
unitriangular part has determinant one, and the diagonal
acts on entry $i>j$ by $b_{jj}/b_{ii}$. Their product
is the displayed Jacobian, equal to the multiplier on
$v'$. Substitution proves the invariance.

The fibres of $g\mapsto s=g^{-1}\bar g$ are exactly
the left $H$-cosets. A local section is
$g=\bar z I+z\bar s$, choosing a nonzero scalar $z$
with $\bar z/z$ avoiding the finitely many roots of
$\det(XI+\bar s)$. Thus $F_{v'}$ defines a smooth
function of $s$. It transforms by $z^{-\sum_j\ell_j}$
under multiplication of $s$ by $z$ of modulus one,
by taking the scalar $w$ on $g$ with $\bar w/w=z$.
The map commutes with right translation and
differentiation. On the irreducible Harish-Chandra
module it is injective, since $F_v(1)>0$. Indeed on
real orthogonal matrices the integrand for $v$ is
nonnegative and strictly positive near the reversing
permutation.

\emph{Decay from the gaps.}
By left multiplication in $H$ we may suppose
$g=e^{iY}u$ with $Y$ real skew and $u$ unitary.
To prove this put $P=gg^*$ and use $(P+\bar P)^{-1/2}$
on the left to arrange $P+\bar P=I$ for the new
Gram matrix. It commutes with its conjugate. Both
are positive Hermitian, so the further real multiplier
$\exp(-(\log P+\log\bar P)/4)$ gives Gram matrix
$\exp((\log P-\log\bar P)/2)=e^{2iY}$, as desired.

In $F_v(g)$ change only $Q(og)$ to $Q(oe^{tY}g)$.
The resulting integral is entire in $t$, by compactness
and $\det e^{tY}=1$. For real $t$ it is constant,
because $e^{tY}$ is real orthogonal and commutes with
$gg^*$. Substitution in Haar probability therefore
changes none of the $D_r$ in this comparison. Use
$t=-i$ to replace $Q(og)$ by $Q(ou)$, of modulus
at most one by the row norm inequality for minors.

For $P_o=oe^{2iY}o^t$ we have $\bar P_o=P_o^{-1}$
and $\det P_o=1$. All principal minors are at least
one. Indeed for a block decomposition with diagonal
blocks $A,C$ and upper right block $B$, elimination
gives the corresponding first block of the inverse
as $(A-BC^{-1}B^*)^{-1}\ge A^{-1}$. Its determinant
is $\det A$ by conjugation and is also $\det C$
by the block determinant formula. Hence $\det A\ge1$
and complementary principal minors agree. Here
determinant monotonicity follows by conjugating the
smaller positive matrix to the identity. The same
elimination gives the upper bound $\det A\det C$
for a positive block matrix with these diagonal blocks.

In particular $(P_o)_{ii}$ equals the principal minor
on the complement of $i$ and so is at most the product
of the minors on indices below and above $i$. Complement
the initial segment to get a trailing minor. The resulting
two sizes are $N-i+1,N-i$, with sizes $0,N$ contributing
one. Thus
\[
        |P_o|_*\le\max_i(P_o)_{ii}
                   \le \prod_{r=1}^{N-1}D_r(og).
\]
The first bound follows from positivity on every pair
of indices. Since $s=u^{-1}e^{-2iY}\bar u$, its maximum
entry is at most $N|P_o|_*$ by invariance of the Euclidean
matrix norm under unitary factors and conjugation.
Using $1+h_r>L$ and $|\det g|=1$ in the shifted integral
now yields
\begin{equation}\label{angularbd}
           |F_v(g)|\ll |g^{-1}\bar g|_*^{-L}.
\end{equation}

For the derivative bounds use right translation $R$ and Haar measure
$|\det x|^{-2N}dx$ in ordinary real coordinates on $G$.
Take nonnegative smooth kernels of integral one
with supports tending to the identity and average them
by $K$-conjugation. Their supports still shrink to
the identity by compactness. Their integrated actions
$R(h)$ commute with $K$. On the finite-dimensional
$K$-span $V$ of $v$, a $K$-map to the space of sections
is determined by evaluation at one, since every $g$
is upper triangular times unitary by row orthogonalization.
The space of those maps has dimension at most $\dim V$.
Consequently all $R(h)v$ thus obtained span a fixed
finite-dimensional space, which contains their limit
$v$ in the topology of uniform convergence on $K$.
By taking a finite linear combination we have
$v=R(h)v$ for a smooth compactly supported $h$.
It follows that
\[
             F_v(g)=\int_G h(x) F_v(gx)\,dx_G .
\]
Each right derivative can be taken on the kernel,
by substitution. The argument of the test function on the
right becomes $x^{-1}s\bar x$, with maximum entry
comparable to $|s|_*$ on that compact support.
This proves \eqref{angularbd} for all right derivatives.
It gives the same estimates for any fixed right
translate and for compact averages of such translates,
by the bounded adjoint actions on compact sets.

\emph{A nonzero Fourier coefficient.}
Identify $U_N(\R)\backslash U_N(\C)$ with
$u=I+iB$ for $B$ real strictly upper triangular.
Indeed for $u'=A+iB'$ the real upper unitriangular
$A$ is invertible and $B=A^{-1}B'$. This triangular
change has determinant one. Thus quotient measure
is a fixed positive multiple of Lebesgue measure on
these entries. Write the inverse character as
$\exp(-ic\sum_{m=2}^N B_{m-1,m})$ for $c\ne0$.
For $1\le j\le N$ put
\[
     F_j(a)=\int F_v((I+iB)a)
        \exp\left(-ic\sum_{m>j} B_{m-1,m}\right)dB,
\]
integrating columns $m>j$ in Lebesgue measure
and setting the rest to zero. In particular $F_N=F_v$.

The integrals converge absolutely and locally uniformly
in $a$. In fact $u^{-1}\bar u=2u^{-1}-I$ and the
coordinates $-\Im(u^{-1})_{im}$ in columns $m>j$
are the $B_{im}$ plus polynomials in smaller
superdiagonals. This is a triangular diffeomorphism
of Jacobian one. The maximum entry of $u^{-1}\bar u$
bounds one and twice the maximum of these new
coordinates. Equation \eqref{angularbd} is integrable
in these variables since $L>N^2$. Compact right
translates contribute only a constant. In particular every
$F_j$ is continuous.

For $j<N$ and $A\in\GL_j(\R)$ take
$h=\operatorname{diag}(A,I_{N-j})$. Write $e_j$
as a row vector and $x$ as a column supported in
the first $j$ entries. Substituting $h B h^{-1}$
for $B$ gives
\[
 F_j(ha)=|\det A|^{N-j}
    \int_{\R^j} F_{j+1}((I+i x e_{j+1})a)
                  e^{-ic e_j A x}\,dx .
\]
Indeed $A$ acts on the first $j$ entries of each
column, and the character changes only in column
$j+1$. A matrix with strictly upper entries in
columns $>j+1$ annihilates $x$, giving the indicated
order of the two unipotent factors. Absolute
integrability just proved permits this integration.

If $F_j$ vanished identically the Fourier transform
on the right would vanish at every nonzero frequency,
hence everywhere by continuity. Its integrand before
the exponential is continuous and integrable. For
injectivity, multiply the zero
transform by $e^{-\epsilon|\zeta|^2}$ and integrate
against $e^{i\zeta y}$ with measure $d\zeta/(2\pi)^j$.
Absolute integrability and the elementary Gaussian
integral give convolution with
$(4\pi\epsilon)^{-j/2}e^{-|x|^2/(4\epsilon)}$.
These convolutions converge to the function at each
point by continuity near that point and integrability
off any neighborhood. Evaluating at $x=0$ now gives
$F_{j+1}(a)=0$. Since $F_N(1)>0$, we conclude that
$F_1(a)\ne0$ for some $a$.

The translated section need not be $K$-finite.
Let $p_b(k)$ be $(1+\Re\tr(k)/N)^b$ normalized to
have integral one on $K$, for positive integers $b$.
These polynomials are nonnegative and concentrate
at one, since the base has its unique maximum there
and on a sufficiently small neighborhood is larger
than its supremum outside any given neighborhood.
The section
\[
                 \int_K p_b(k) R(ka)v\,dk
\]
is $K$-finite. Indeed right translation by $h\in K$
replaces $p_b(k)$ by $p_b(h^{-1}k)$, and these
polynomials span a finite-dimensional space.
Its Fourier integral over all columns, in the
notation $F_1$, is
$\int_K p_b(k)F_1(ka)\,dk$, by the compact-uniform
integrability. It tends to $F_1(a)\ne0$. Take $b$
large enough and divide the resulting orthogonal
period by its nonzero integral at one, using the
specified quotient measure. The derivative bounds
were proved above and this nonzero vector generates
the irreducible module. This proves the proposition.
\end{proof}

Choosing $L\ge2\kappa$ gives the archimedean part
of \S\ref{slicelevel} for all orders required there.
There is no power of $X$ in the archimedean estimate,
so the gap can be chosen after the lines of integration.

\subsection{The adelic test functions and their identity terms}\label{testassemble}
\sectionopening{In this subsection, we take a CM extension $k/F$ unramified at all finite places, with exceptional places in split pairs, and assemble the local test functions of \S\S\ref{sphericaltest}--\ref{archangular} into factorizable adelic test functions $\Phi_{i,f}$ whose rank-zero terms are the model means and which satisfy the hypotheses of Proposition~\ref{geosize} and Corollary~\ref{verifiedshell} (Proposition~\ref{adelictests}). This reduces the expansion in item~1 of Theorem~\ref{familyrigid} to the spectral evaluation of $\mathcal W(\Phi_{i,f})$, carried out in \S\ref{testprojection}.}

Take $k/F$ CM and unramified at every finite place,
and take $\Sigma_d,\Sigma_f$ to consist of split
pairs. Let the levels be constant on the pairs.
Different classes may have different determinant phases.
For each class use a central character
$\omega$ as in \S\ref{elliptic}, with the prescribed
local parameters at infinity and the split pairs.
Use the inverse pairing at split groups and the tuple
of determinant one at inert groups. In particular
$\omega$ is trivial on $\A_F^\times$, since this
holds separately on a split pair, on the unit group
and uniformizer at an inert place, and on $\R^\times$
at infinity.

\begin{prop}\label{adelictests}
For lines $M$ sufficiently far right as above,
choose $\kappa$ sufficiently large and take the gaps
of the fixed weights larger than $N^2+2\kappa$.
There are factorizable test functions $\Phi_{i,f}$, for trace
monomials $f$ of length $l$, which satisfy
\begin{enumerate}
\item $\Phi_{i,f}(s\cdot a)=\omega(a)\Phi_{i,f}(s)$
for scalar ideles $a$ of $k$, and
$E_0(\Phi_{i,f})=\mathbb E_0 f$,
\item the hypotheses of Proposition~\ref{geosize}
with
\[
       B,L_0\ll (Xl)^b,\qquad
       y_r\ll l\,T^{-r(N-r)}
\]
for a $b$ depending only on $N,k$,
\item all the local, level, size and endpoint
hypotheses of Corollary~\ref{verifiedshell}.
\end{enumerate}
Consequently to obtain the expansion required in
Theorem~\ref{familyrigid}, item 1, it remains to prove
the spectral evaluation of $\mathcal W$ in
Corollary~\ref{lifttrace} with the prescribed family
and \eqref{massscalar}.
\end{prop}

\begin{proof}
Use Proposition~\ref{allfiniteWhittaker} with the
class phases outside $\Sigma$, the test functions in
\S\ref{deepplace} on its finite part and the same
test functions of Proposition~\ref{angularpsi} at infinity
in all classes. Use $f_v=1$ at every exceptional
group. For almost all groups the test function is one on
the integral invertible part of $S$, so its product
is defined on the restricted product.

At each split pair $(a_1,a_2)$ acts on the first
component of $S$ by $a_2/a_1$. Its multiplier is
$\omega_1(a_1/a_2)$, including in the spherical
test function where $\omega_1(\varpi)=\zeta^N$. At an inert
place the scalar action multiplies by a unit, with
trivial multiplier. These rules are preserved by
the commuting Hecke operators. At infinity
Proposition~\ref{angularpsi} gives precisely
$\omega_v(a_v)$. This proves the central rule. For
$z\in k^1$ write $z=\bar a/a$ using $a=1+\bar z$
if $z\ne-1$ and any nonzero trace-zero $a$ otherwise.
Since $\omega$ is an idele class character this
proves the rational invariance of \eqref{thetaW}.

The self-dual measures of \S\ref{quadraticfold}
have the required global normalization. For $F$,
the product of the volumes of $\mathcal O_v$ at
the finite places is $|\operatorname{disc}F|^{-1/2}$.
Indeed the annihilator of the lattice is its trace
dual, the index at each rational prime is the local
index of the trace matrix of an integral basis,
and dual volumes multiply to one by Fourier inversion
on a lattice indicator. The real embedding matrix
of that basis has absolute determinant
$|\operatorname{disc}F|^{1/2}$, by taking the Gram
matrix for the trace pairing. This cancels the
finite volumes. In the coordinates $x+\delta y$ the
same self-dual product on both copies of $F$ gives
volume one to the rational quotient upstairs, and
on the second coordinate to the anti-invariant
quotient. Thus the measures on $\mathcal B_0$ are
the product of exactly those used in \eqref{orbwhit}.

For the finite bounds apply Proposition~\ref{allfiniteWhittaker}.
On a deep pair Corollary~\ref{deepbounds} bounds each
entry after scalar removal by $C q^{e(N-1)}$. Every
term of the bottom left minor of order $r$ has sum of
column indices minus sum of row indices equal to
$-r(N-r)$, so its norm is at most $C' q^{-er(N-r)}$
at \emph{each} member of the pair. The scalar factors
cancel in the product. At fixed pairs use
Proposition~\ref{fixedschur}. Multiplication gives the
stated bound for $y_r$ and permits the integer
denominator to be a fixed multiple of
$l\prod_{\rm deep\ pairs}q^{e(N-1)}$. The scalar
choices are one almost everywhere and so form a
norm-one idele. The bounds on the test functions themselves,
including $R^{-1}$ at deep pairs, give
$B\ll l^{N+1}$, since $q^{-(e-c)D}$ is bounded there.
The same bounds hold up to fixed constants after
the required archimedean derivatives by
Proposition~\ref{angularpsi}. Here and below,
$|s|_*\ge N^{-1/2}$ for $s\bar s=1$, so a larger
decay exponent implies the required bound.

Thus Proposition~\ref{geosize} applies. The integral
for $E_0$ of Theorem~\ref{geomW} factors absolutely.
Outside a fixed finite set enlarged by
the monomial support, in the section $I+\delta B$
the condition that $u^{-1}\bar u$ be integral is
exactly integrality of $B$, by induction on
superdiagonals using leading coefficient $-2\delta$
a unit. At a split pair a unipotent lying in a
scalar times the integral invertible group forces
that scalar to be a unit by determinant. Thus outside
this enlargement the integrand is an indicator
of volume one, including its character. Let $S_0$ be this
enlarged finite set. The global measure on $\mathcal B_0$ is the
product of the local ones, which give $\mathcal B_0(\mathcal O_v)$
volume one for $v\notin S_0$. Hence by Fubini on
$\prod_{v\in S_0}\mathcal B_0(F_v)$,
$E_0(\Phi_{i,f})=\prod_{v\in S_0}\mathcal V_{\Phi_v}(1)$.
By Tonelli the product of the absolute local integrals is the
absolute integral of Theorem~\ref{geomW}. So if none of them
vanishes each is finite, and otherwise both sides are zero.
By \eqref{deeptransform} and Proposition~\ref{fixedschur} the
factor at an exceptional pair is $W_v(1)\overline{W_v(1)}=1$.
It is one at infinity by Proposition~\ref{angularpsi}, and
$\mathbb E_{0,v}f_v$ at the remaining places by
Proposition~\ref{allfiniteWhittaker}. Independence of the place
groups in the model gives $\prod_v\mathbb E_{0,v}f_v=\mathbb E_0 f$.

For $f=1$ one has the stronger
\eqref{gradedlevel}, with $L_0$ fixed, by
Corollary~\ref{deepbounds}, where the fixed $L_0$ is chosen with
$\operatorname{ord}_wL_0\ge|c|(N-1)$ at the deep pairs ($c$ is fixed and
nonzero at only finitely many places), and divisible by the
fixed denominators of Proposition~\ref{fixedschur} at fixed pairs
and of $tK_Nt^{-1}$ off the exceptional set.
The congruence condition follows from the same
results, since the product of $q^{re}$ over the
deep pairs is $T^{r/2}$. We also take $L_b$ divisible by the
fixed factors, namely $q^{|c|(r-1)}$ at the deep pairs, the
levels at the finitely many places where $r_0$ is not a unit,
and the fixed levels at the pairs of $\Sigma_f$. This keeps
$L_b\ll T^{d_kr}$.

The size conditions were verified in the
paragraph on item 2. All mixed test functions needed
in Theorem~\ref{TVproof} satisfy the qualitative
versions, by taking the union of their finite sets
of nontrivial operators and exceptional levels. At
almost all places the only variation of the basic
test functions is the unramified scalar character at split
pairs. The zero-slice calculation preceding
\S\ref{slicelevel} proves the required independence.
Outside the finite sets $P$ of Proposition~\ref{measurecriterion},
once $P$ contains the finitely many groups where the two data
differ otherwise, we may therefore use the phases of either class,
since by the zero-slice property the truncated kernels do not
depend on this choice.
The archimedean factors are fixed. The expansions
\eqref{normexpansion} have already been proved in
each finite case. This gives item 3.

The last assertion follows from Corollaries~\ref{lifttrace}
and~\ref{verifiedshell}. For the large-line identities
on polynomials use the linear section there, also
when representing the sum of small ranks. The model
and the evaluation points respect its polynomial
identities. The exponents in the finite bounds are
fixed before the lines. Hence the two lines and
the required derivative orders and decay can be
chosen in the order of Theorem~\ref{familyrigid}.
\end{proof}

\subsection{The spectral coefficient of the adelic test function}\label{testprojection}
\sectionopening{In this subsection, we evaluate $\mathcal W(\Phi_{i,f})$ on full classes of conjugate self-dual cusps with prescribed local data as $c_0$ times the sum of $b_\Pi s_\Pi^{-1}f(x(\Pi))$ over the class, with $c_0>0$ when the data occur at unbounded levels (Theorem~\ref{spectmass}), using the cuspidal projections of the theta series (Lemma~\ref{thetaspec}) and the local values of Lemma~\ref{Qvalue}. Consequently the first hypothesis of Theorem~\ref{familyrigid} holds for these full families when the data occur at unbounded levels.}

We use \emph{full} classes. We prescribe the central
character as above, the local unitary supercuspidals
on the split pairs, the angular parameters at infinity
and unramifiedness elsewhere. We include all conjugate
self-dual cusps with these data. The
unramified points automatically satisfy the model
conditions. Write $S$ in superscripts on $L$-functions
for the omitted places of $F$, namely infinity and
the groups of exceptional finite pairs. In the group
notation $S(F)$ we retain the symmetric space.

\begin{thm}\label{spectmass}
Under the assumptions of Proposition~\ref{adelictests}
there is a scalar $c_0$ independent of the levels and
classes such that
\begin{equation}\label{weightsactual}
   \mathcal W(\Phi_{i,f})=c_0
          \sum_{\Pi\in\mathcal F_i}
              \frac{b_\Pi}{s_\Pi} f(x(\Pi)),\qquad
          b_\Pi=\prod_{v\in S,\ v<\infty} b_v(\Pi).
\end{equation}
The factors are those of Propositions~\ref{deepschur}
and~\ref{fixedschur}, one per pair. In particular
$b_\Pi\asymp T^{-N(N-1)/4}$, and $c_0>0$ if the
data occur at unbounded levels. By item~3 of
Proposition~\ref{adelictests} and its proof the hypotheses of
Corollary~\ref{verifiedshell} hold for these data. Then the first numbered hypothesis of
Theorem~\ref{familyrigid} holds for such full families
with the indicated choices of parameters, provided the
data occur at unbounded levels.
\end{thm}

The local identity behind \eqref{largeline} is
Corollary~\ref{verifiedshell}. Its ingredients from the literature
are listed in \S\ref{familyroute}. For the
families of \S\ref{ordinarycount} the field is fixed by
Lemma~\ref{ground}. By \S\ref{ordchoices} the odd prime $N$
can be taken arbitrarily large, so $N>4h^2$ for each fixed $h$.
Proposition~\ref{countfull} gives nonemptiness at every large depth.
Theorem~\ref{ordmass} counts the subfamily satisfying both congruences.
The remaining
conclusions come from Corollary~\ref{lifttrace}
(\eqref{tracesplit} and \eqref{geotrunc}),
Corollary~\ref{verifiedshell} with Theorem~\ref{TVproof}
(\eqref{largeline} and \eqref{largeTV}),
Proposition~\ref{classcount} (the classes) and
Proposition~\ref{countfull} (nonemptiness).

\topic{Cuspidality and the global unfolding}
Use $G(\A)=\GL_N(\A_k)$, $G(\Q)=\GL_N(k)$ as
restriction of scalars notation, and similarly
$H(\A)=\GL_N(\A_F)$, $H(\Q)=\GL_N(F)$.
Write $Z_G,Z_H$ for their centers. Work first with the
function $\Phi_{i,1}$, putting
\[
      P(g)=\Phi_{i,1}(g^{-1}\bar g),\qquad
      \Theta=\Theta_{\Phi_{i,1}} .
\]
Then $P$ is left $H(\A)$-invariant and has central
character $\omega$. The indexing set of \eqref{thetaW}
identifies with $Z_G(\Q)H(\Q)\backslash G(\Q)$. For
a given $s$ the semilinear involution on row vectors
$x\mapsto\bar x s^{-1}$ has a fixed space spanning
$k^N$. Indeed every vector splits into fixed and
anti-fixed parts, and multiplying the latter by a
trace-zero generator makes it fixed. Taking $N$
independent fixed rows gives $s=g^{-1}\bar g$.
The ambiguity is exactly left multiplication by
$H(\Q)$, and scaling $s$ by $k^1$ is left central
multiplication by the scalar calculation above.
The same proof applies over every completion, with
the split case given by the two factors directly.

Each full class is finite by Harish-Chandra finiteness
\cite[Lecture~2, Theorem~2.1, p.~17]{CogFields}. Indeed
one fixes a single occurring compact type at infinity,
the kernel of the infinitesimal character and an open
compact subgroup fixing a nonzero vector at all finite
places, using the integral groups away from the fixed
ramification. The central character is prescribed.
Distinct cusps contribute independent vectors.

\begin{lem}\label{thetaspec}
The sum $\Theta$ is a finite sum of smooth cuspidal
vectors, with central character $\omega$. Its cuspidal
projections have exactly the prescribed local types at
the finite exceptional pairs and infinity, and are
unramified elsewhere. For a smooth vector $\phi$ in
one cuspidal representation of central character $\omega$
or a finite sum of such vectors, writing both
inner products and integrals with compatible quotient
measures and taking the inner product linear in its
first variable, one has
\begin{align}
  \beta(\phi)&=\int_{Z_H(\A)H(\Q)\backslash H(\A)}
                                       \phi(h)\,dh ,\notag\\
  \langle\Theta,\phi\rangle
   &=\int_{Z_G(\A)H(\A)\backslash G(\A)}
                   P(g)\overline{\beta(R(g)\phi)}\,d\dot g .
                                             \label{thetaperiod}
\end{align}
The integral unfolding is absolutely convergent. Every
nonzero cuspidal projection belongs to the full class.
\end{lem}
\begin{proof}
To check moderate growth write
\[
  D(g)=\prod_w \max(1,\max_{ij}|g_{ij}|_w,
                            \max_{ij}|(g^{-1})_{ij}|_w).
\]
For a contributing rational $s$, comparison of
$s=g(s\cdot g)\bar g^{-1}$ at each place gives
\[
    H([s])\ll D(g)^2 L_0^{[k:\Q]} A(s\cdot g)
\]
using the geometric denominator bound, fixed at the
given level. In fact the finite scalar norms have
product one, as they have norm one on each group.
The infinite entry factors are bounded below by
$1/N$. The projective count in Proposition~\ref{geosize}
therefore bounds the sum of absolute values and all
its right differentiated versions by
$O(D(g)^{2D_0})$ at that level, by summing in dyadic
intervals of $A(s\cdot g)$ with $\kappa>D_0$.
The same estimate bounds all tails uniformly on
compacta, on which large projective height forces
large $A(s\cdot g)$. Differentiation under the sum
is justified. Right finite smoothness and the central
rule follow from the local test functions.

The sum intertwines compact translations and the Lie
algebra at infinity, and all finite right translations.
The local generating modules at infinity and the
exceptional pairs are the irreducibles established
in \S\S\ref{deepplace}--\ref{archangular}. At the
other finite places the vector is fixed by $K_t$,
conjugate to the integral subgroup. In particular
$\Theta$ is compact-finite at infinity and killed by
the kernel of the prescribed infinitesimal character.
The center of the enveloping algebra acts by scalars
on each of the irreducibles here, since it preserves
each finite-dimensional compact isotypic component
and an eigenspace is a submodule.

For a proper parabolic with unipotent radical $V$
over $k$, the constant term at the identity defines
a functional invariant under right $V(\A_k)$, by
integration on $V(k)\backslash V(\A_k)$. The latter
is compact by the same filtration by entries as for
$U_N$. On the space generated at one deep place the
functional vanishes. Indeed the Jacquet quotient
there is zero by supercuspidality, and any functional
invariant by the local radical factors through that
quotient. Apply this argument to each right translate.
The new absolute convergence on compact sets follows
by translation, and the representation at the chosen
place is still a quotient of a sum of copies of the
same local representation. This proves cuspidality.

The positive real scalar center acts trivially.
We may therefore use the algebraic decomposition
\cite[\S4.5, (4.29), p.~25]{GZforms} with the
finite-codimensional infinitesimal-character ideal
above. This gives the asserted finite sum. Projections
are intertwiners, so the local representations at the
specified pairs and infinity are forced by irreducibility,
and the other finite components are spherical. We use
the multiplicity-one theorem for the cuspidal spectrum
of $\GL_N$ \cite[Lecture~4, Theorem~4.2, pp.~33--34]{CogFields}.

To check absolute unfolding, first note that $|P|$
is integrable on $Z_G(\A)H(\A)\backslash G(\A)$.
Use product measures normalized by volume one on
the image of the integral group away from a fixed
finite set. This is the quotient of local integral
groups there. Indeed if $zh$ is integral invertible,
$h$ defined over the base field and $z$ a scalar,
its determinant implies that $z$ has the same valuation
on the pair in the split case. In either case this
valuation may be removed by a scalar downstairs
since the extension is unramified. The two remaining
factors are integral invertible. This also verifies
the restricted product description of the quotient,
by choosing integral representatives almost everywhere.
All quotient integrations in stages use unimodular
groups.

The matrix density is bi-invariant, and the
subgroup $Z_G H$ is the direct product modulo its
central diagonal intersection. The latter subgroup
$Z_G(\A)H(\A)$ is closed. Indeed modulo scalars it
is the fixed subgroup under conjugation, by scalar
Hilbert 90 over each completion. For integral
representatives of a fixed class one can remove
the valuations of the scalar factors as just proved,
so the local solutions give ideles. Also the images
of the rational groups modulo scalars are closed
and discrete. Their faithful conjugation actions
on matrix algebras take values in endomorphisms with
rational entries, a discrete closed set in the
adelic endomorphism space.

The quotient is locally the space of $s$ modulo
norm-one scalars. In fact $g=\bar z I+z\bar s$
gives local sections just as at infinity, using
infinitely many possible values of $\bar z/z$
also over each finite completion. At split places
one can simply take $(1,s_1)$. Thus there is compact
support on each finite quotient. Away from finitely
many places the modulus of the basic test function is the
indicator of the image of the integral group. For
the only additional point, at an inert place suppose
$s=g^{-1}\bar g$ is integral invertible, so
$\Lambda=g\mathcal O_E^N$ is conjugation-stable.
For $x\in\Lambda$ write $x=a+\varepsilon b$ with
$b=(x-\bar x)/(\varepsilon-\bar\varepsilon)$ and
$a=x-\varepsilon b$. Both are fixed lattice vectors,
using the unit denominator of \S\ref{sphericaltest}.
The fixed lattice therefore has a base-field basis
over $\mathcal O_F$ spanning $\Lambda$ over
$\mathcal O_E$ (here $F,E$ are local). Thus $g$
lies in $H(F)K_N$ in local group notation. The same
reasoning with $t^{-1}gt$ shows that at \emph{every}
spherical place the basic test function on the quotient is
supported precisely on the image of $K_t$.

At an infinite place, $|g^{-1}\bar g|_*\le B$,
$B\ge1$, implies there is a representative with
$|g|_*,|g^{-1}|_*\ll\sqrt B$. Indeed use $e^{iY}u$
as in Proposition~\ref{angularpsi} and the equality
of the operator norms of $e^{2iY}$ and $e^{-2iY}$
by complex conjugation. The volume of this quotient
region is polynomial in $B$. Multiplying these
representatives on the left by a compact neighborhood
of the identity in $Z_G H$ of positive measure
keeps the same bounds up to constants. Every fibre
therefore contributes at least this fixed measure to
the volume upstairs of the enlarged region. The latter
is $O(B^{N^2})$ by the matrix density. Indeed the
polar representatives have determinant of modulus
one, so after this enlargement their determinants
are bounded away from zero.
The decay of the archimedean test function proves integrability,
increasing the required $\kappa$ by a fixed amount
if necessary.

Smooth cuspidal vectors are bounded by the Schwartz
property \cite[proof of Theorem~4.20, Steps~1--2,
especially (4.22), pp.~23--24]{GZforms}, using the
zeroth seminorm and the triviality on positive scalar
dilations. Also $Z_H(\A)H(\Q)\backslash H(\A)$ has
finite volume \cite[Lecture~2, before Definition~2.2,
p.~17]{CogFields}. In particular $\beta$ is well
defined since $\omega|_{Z_H(\A)}=1$.
Unfolding the absolute sum against $|\phi|$ gives an
integral over $Z_G(\A)H(\Q)\backslash G(\A)$.
Here $Z_G(\A)\cap G(\Q)=Z_G(\Q)$, and on the inner
$H$-group the quotient is by $Z_H(\A)H(\Q)$.
Integration in stages bounds it by the product of
the two preceding integrals with $\sup|\phi|$.
This proves absolute convergence and gives
\eqref{thetaperiod} on restoring the factors.

If a cuspidal projection to $\Pi$ is nonzero,
\eqref{thetaperiod} implies $\beta$ is nonzero on
$\Pi$. Thus $\Pi$ is distinguished and consequently
$\Pi^\vee=\Pi^c$ by the distinction theorem recalled
in \cite[Remark~8, pp.~976--977]{WZdist} (a result of Flicker and of Flicker--Zinoviev, recorded there). This uses
the ordinary untwisted period for the quadratic
extension. The split archimedean hypothesis of the
preceding theorem in that reference is not needed for
this implication. The infinity type is regular
algebraic. Indeed the two lists of exponents are
$\ell_j$ and $-\ell_j$, distinct integers in each
list. In decreasing order, subtracting
$((N+1-2j)/2)_j$ gives dominant integral weights
because $N$ is odd. This is the cohomological
condition for a conjugate self-dual cusp over a CM
field \cite[p.~2]{ShinCG}. Hence
\cite[Theorem~1.2, p.~2]{CaraTemp} applies in rank
$N\ge2$ and gives temperedness at every finite
place. At inert unramified places the Satake multiset
is invariant under inversion by conjugate
self-duality and has determinant one. The multiplicity
of $-1$ is even and that of $1$ odd, so this gives
exactly the prescribed inverse pairs and singleton.
At a split pair the two multisets are mutual inverses.
This proves membership in the class and verifies
the model condition for every member by the same
argument.
\end{proof}

\topic{The two period formulas}
Fix $\Pi$ in this full class. Let $S'\supseteq S$
be fixed so that outside $S'$ the additive characters,
measures and trace-zero scalings are unramified,
with $t=1$ and the basic constants $c=1$. At
the added places the representations remain spherical.
Use the residues in the variable $s$
\[
  R^{S'}=\operatorname*{Res}_{s=1}
               L^{S'}(s,\Pi\times\Pi^\vee),\qquad
  A^{S'}=\operatorname*{Res}_{s=1}
               L^{S'}(s,\Pi,\mathrm{As}^{+}) .
\]
The first product omits all places of $k$ over $S'$.
Both residues are positive. In fact \S\ref{asaimean}
gives a positive simple-pole residue $R^S>0$ for the first
product with $S$ omitted. Here the finite places of $\Sigma$
are those of $S$, so the two omissions agree. Indeed this product is
$D_{\Pi,\Pi}(s-1)$, positive for real $s>1$, with a simple
pole at one by Lemma~\ref{pole}. Taking residues in the
identity $A_+(\Pi;(s-1)/2)L_\Pi(s)=D_{\Pi,\Pi}(s-1)$ of
Lemma~\ref{signmass} gives
\begin{equation}\label{residuequot}
           A^S/R^S=1/s_\Pi .
\end{equation}
The local factors at the added places are real
positive at one, since their roots have modulus
one and are stable under conjugation. This follows
for the positive Asai product from the split pair
and inert inverse-pair descriptions. In particular
the pole criterion of \cite[Remark~8]{WZdist} (a result of Flicker and of Flicker--Zinoviev, recorded there) gives
a nonzero ordinary period for every $\Pi$ in the
class. This implication uses the partial positive
Asai product for the same quadratic extension.

Use the Whittaker model for $\chi_N$ and write
$W_\phi=\bigotimes_v W_v$ for decomposable smooth
vectors, grouping the components above $v$.
The identification is by the global Whittaker
coefficient with unipotent quotient of volume one.
It is injective and has the local models as factors
by \cite[Lecture~4, Corollaries~4.1.1--4.1.3,
p.~33]{CogFields}. Indeed a nonzero equivariant
map from the irreducible cusp is injective, and
factorization identifies the smooth decomposable
vectors, using spherical vectors of value one at one
outside a finite set.

Write $m=N-1$, $G_m=\GL_m$, $\iota(h)=\operatorname{diag}(h,1)$,
and use the local forms
\begin{align}
 \theta_w(W,W')&=
 \int_{U_m(k_w)\backslash G_m(k_w)}
      W(\iota(h))\overline{W'(\iota(h))}\,d\dot h ,
                                                     \notag\\
 \theta_v&=\bigotimes_{w\mid v}\theta_w,\qquad
 \beta_v(W_v)=
     \int_{U_m(F_v)\backslash G_m(F_v)}
                          W_v(\iota(h))\,d\dot h .   \label{twoforms}
\end{align}
Here $w$ always denotes a place of $k$ and $v$ one
of $F$. At $v\in S'$ use the group densities from
self-dual additive measures, so on split pairs the
first form uses $\mu$ and the second $\nu$ as in
\S\ref{deepplace}. For a product at a split pair
the integrand in the second form uses the same $h$
in both components.

For $\phi,\phi'$ spherical and normalized in Whittaker
coordinates outside $S'$ the two identities we use are
\begin{align}
 \langle\phi,\phi'\rangle
     &=C_R R^{S'}\prod_{v\in S'}\theta_v(W_v,W_v'), \notag\\
 \beta(\phi)&=C_A A^{S'}\prod_{v\in S'}\beta_v(W_v).
                                               \label{periodfactor}
\end{align}
The positive constants here depend only on the
fixed field, set, character $\chi_N$, rank and measures.
They do not depend on the central character $\omega$.
These are the Petersson and Flicker--Rallis formulas
of \cite[\S2.1, \S3, Propositions~3.1--3.2
and (3.10)--(3.19), pp.~10--18]{WZper}.
The cusp is unitary and generic at every place, with
central character trivial on $\A_F^\times$, and $N$
is odd. The period used there is therefore the
untwisted one. Both integrals in \eqref{twoforms}
converge absolutely by the assertions in \S3
there.

In that reference the character upstairs is
$\psi_F(\operatorname{Tr}_{k/F}(\cdot)/2)$.
Take the trace-zero generator there to be
$\tau=2\xi$ with $\xi$ as in \S\ref{quadraticfold},
and put $a=\operatorname{diag}(\tau^{N-i})_{i=1}^N$.
If $W^0_\phi$ uses that reference character then
\[
                  W_\phi(g)=W^0_\phi(ag).
\]
In fact conjugate the rational unipotent quotient by
$a$ and use rational invariance of $\phi$. This
multiplies the simple root entries by $\tau$, changes
the character to $\psi_F(\operatorname{Tr}_{k/F}(\xi\,\cdot))$
and preserves global volume. The diagonal $a$ is
precisely the insertion of $\tilde\epsilon_n$ in (3.15)--(3.16) of
\cite{WZper}. In the first integral of \eqref{twoforms}
its upper block multiplies $h$ on the left and
normalizes $U_m$, so only a fixed positive quotient
Jacobian occurs. This argument also transports the
local invariant inner products.

Outside $S'$ retain the measures of \cite[\S2.1]{WZper},
which include the local factor $\zeta_w(1)$ in the
general linear Haar density. For $G_j$ the volumes
are then $\prod_{i=2}^j(1-q_w^{-i})$, with absolutely
converging product over the places. At $v\in S'$
the change to the densities in \eqref{twoforms} contributes
only fixed positive constants. In both formulas the
omitted $L$-factors in the residue cancel the
denominators of the normalized local forms by (3.4)
and (3.16) of that reference. These factors are
regular and nonzero at one, also at the exceptional
places, by temperedness and the archimedean angular
parameters (at split places use the pair factor).
At the other places the normalized forms contribute
the indicated volumes by (3.3) and (3.15).
This gives \eqref{periodfactor}, with the same
argument if further spherical places are added.

In particular each $\beta_v$ is nonzero and invariant
under the local base-field group. To see this, first
choose a decomposable vector with nonzero global
period. The compact-finite vectors are dense in the
smooth cusp representation, and the period is
continuous there by the supremum seminorm on vectors
of fixed finite level, using \cite[(4.22) and
Theorem~4.30]{GZforms}. One can also approximate a
given smooth vector by convolution with the compact
polynomials of \S\ref{archangular} at each infinite
place. The uniform boundedness of its right derivatives
gives uniform convergence. A compact-finite vector
is a finite sum of decomposable ones. Apply
\eqref{periodfactor}, enlarging the finite set when
needed, and fix all but one factor of the chosen
vector. Varying that factor gives the asserted
invariance by the global $H(\A)$-invariance of
$\beta$. The nonvanishing used
here comes from \eqref{residuequot} and the pole
criterion, independently of the coefficient being
computed.

\topic{Local projections}
For a place $v$ of $F$ write $G_v=\GL_N(k\otimes_F F_v)$,
$H_v=\GL_N(F_v)$, $Z_v$ the center of $G_v$ and
$\mathcal D_v=Z_v H_v\backslash G_v$.
Let $P_v(g)=\Phi_{i,1,v}(g^{-1}\bar g)$. For $v\in S'$
define the vector $Q_v$ by
\begin{equation}\label{Qdefinition}
       \theta_v(Q_v,W)=\int_{\mathcal D_v}P_v(g)
                   \overline{\beta_v(\Pi_v(g)W)}\,d\dot g .
\end{equation}
The integrand descends by the equivariance just
checked. Use fixed quotient measures as in
Lemma~\ref{thetaspec}, taking the measure of
\S\ref{deepplace} on each exceptional split quotient,
identified with the scalar quotient of the first
component by representatives $(1,s)$. Any difference
in the global disintegration from these finite changes
is a fixed positive scalar, absorbed below.

The local functional in \eqref{Qdefinition} is
well defined. Fix the other factors of a global
vector with nonzero period as above, and vary
$g$ at this one place. The local period of the
translate is a fixed multiple of the global period
of the translate by \eqref{periodfactor}, hence
bounded by a fixed multiple of the supremum of the
global vector times the finite volume downstairs.
Now use the local integrability of $|P_v|$ proved
in Lemma~\ref{thetaspec}. For the smooth tensor realization
of an irreducible cuspidal representation use
\cite[Theorem~3.15, pp.~18--19, and Theorem~4.30]{GZforms},
applied to its smooth automorphic completion. Equivalently one may work with
compact-finite vectors and their translates, which
suffice throughout. Continuity under compact averages
also follows from this bound.

At finite places right invariance of the test function under
an open compact subgroup lets us project $W$ onto
the invariants by compact averaging. At infinity
replace $W$ by its projection onto the finitely many
compact types of $P_v$. Indeed substitute $gk$ for
$g$ in the integrand and average on the compact group.
Nonmatching types pair to zero by compact
orthogonality, which follows by averaging linear
maps between finite-dimensional irreducible spaces.
The remaining spaces are finite-dimensional by
admissibility, and the positive inner product
$\theta_v$ gives a unique representing vector there.
This constructs $Q_v$ in the smooth model, without
requiring point evaluation to be bounded on its
Hilbert completion. At infinity $Q_v(1)$ depends only
on the fixed local data.

\begin{lem}\label{Qvalue}
At exceptional split pairs $Q_v(1)=b_v(\Pi)$.
At a finite place of $S'\setminus S$ there is a
positive constant $c_v'$ independent of $\Pi$ such that
\begin{equation}\label{Qratio}
      Q_v(1)=c_v'
        \frac{L_v(1,\Pi,\mathrm{As}^+)}
             {\prod_{w\mid v}L_w(1,\Pi\times\Pi^\vee)} .
\end{equation}
\end{lem}
\begin{proof}
At an exceptional split pair write the local
Whittaker vectors as $W_x\otimes\overline{W_y}$,
using unitarity and the inverse additive character
in the second component. Their translated period at
$(1,s)$ is precisely $B_{x,y}(s)$. Thus
\eqref{schurdeep} and Proposition~\ref{fixedschur}
give $Q_v=b_v W_v\otimes\overline{W_v}$ with the
chosen local vector of value one at one.

At an additional spherical group $Q_v$ is on the
$K_t$-fixed line, whose generator $W^t$ from
\S\ref{sphericaltest} has value one at one (use
the product in the split case). On the image of
$K_t$ in $\mathcal D_v$ the scalar characters cancel,
so
\[
       Q_v(1)=c\,\operatorname{vol}(\operatorname{image}K_t)
                   \frac{\overline{\beta_v(W^t)}}
                        {\theta_v(W^t,W^t)} .
\]
The support assertion was checked in the proof of
Lemma~\ref{thetaspec}. Here $c>0$ is exactly the
basic constant of \S\ref{sphericaltest}. Conjugation
by $t$ in both mirabolic integrals gives fixed
positive measure changes and removes the conjugation
in $W^t$. We evaluate the two remaining
integrals directly, which avoids a conductor convention
at the dyadic places.

For a place $w$ above $v$, with parameter tuple $z$
and norm $q_w$, \eqref{sphericalW} gives the Petersson
factor, up to a positive measure constant, as
\[
       \sum_{\lambda\downarrow,\ \lambda_N=0}
                    |s_\lambda(z)|^2 q_w^{-|\lambda|},
                 \qquad |\lambda|=\sum_i\lambda_i.
\]
At a split pair $\beta_v$ has the same sum with
$q_w=q_v^F$, the residue cardinality downstairs,
and one of the two tuples. At an inert place the
sum for $\beta_v$ is
\[
       \sum_{\lambda\downarrow,\ \lambda_N=0}
                         s_\lambda(z)(q_v^F)^{-|\lambda|}.
\]
Indeed in the quotient of rank $m$ the cell
$U_mA_{\lambda'}K_m$, $\lambda'=(\lambda_1,\ldots,\lambda_m)$,
has volume proportional to
$q^{d_{\lambda'}}$, where $q$ is the norm in that
integral. This follows by dividing the volume of
$A_{\lambda'}K_m$ by that of
$U_m\cap A_{\lambda'}K_m A_{\lambda'}^{-1}$, the
latter scaled by $q^{-d_{\lambda'}}$. The cells
partition by triangular reduction, with uniqueness
of valuations from the ideals of trailing row minors.
Now $d_\lambda-d_{\lambda'}=|\lambda|$ and in the
inert period $q_w=(q_v^F)^2$. This proves the formulas.

Allowing all partitions, that is, $\lambda_N\ge0$,
multiplies each sum by $(1-q^{-N})^{-1}$ with
the norm used in that sum. This uses $|\det z|=1$
for the squared expression, and $\prod z_i=1$
in the inert period. The two identities required
for the resulting series are
\begin{align}
 \sum_{\lambda}s_\lambda(x)s_\lambda(y)
          &=\prod_{i,j}(1-x_i y_j)^{-1},\notag\\
 \sum_{\lambda}s_\lambda(x)
          &=\prod_i(1-x_i)^{-1}
                     \prod_{i<j}(1-x_ix_j)^{-1}.        \label{allSchur}
\end{align}
Here all variables have modulus less than one.
Convergence is locally uniform, for the interlacing
identity in \S\ref{sphericaltest} holds with last
variable $t$ by homogeneity, introducing
$t^{|\lambda|-|\mu|}$. Induction gives nonnegative
coefficients and at most $(1+|\lambda|)^{N^2}$
total coefficient mass, by counting all interlacing
entries, so geometric decay suffices.

For the first identity multiply through by the two
Vandermondes and use the determinant expansion by
minors on the two arrays of powers of $x_i,y_j$.
The result is $\det((1-x_i y_j)^{-1})$. On clearing
the full denominator its numerator alternates in
the two lists, of degree at most $N-1$ in each variable,
so is a constant times the Vandermondes. The least
total-degree term, from the first $N$ consecutive
powers starting with zero, gives constant one.
For the second identity write $S_N$ for the sum,
$X=\prod_i x_i$, and expand the numerator alternant
at $\lambda_N=0$ along the last column. This gives
\[
   (1-X)S_N(x)=
       \sum_j\left(\prod_{i\ne j}\frac{x_i}{x_i-x_j}\right)
                       S_{N-1}(x_{\widehat j}) .
\]
Indeed the remaining exponents each decrease by one
on passing to rank $N-1$.
Insert the proposed product in the
recursion and divide through by the rank $N$ product.
The right side is the value at zero of the polynomial
$P$ of degree $<N$ interpolating
$F(t)=\prod_i(1-tx_i)/(1+t)$ at the $x_j$. Since
$(1+t)(F(t)-P(t))$ vanishes at the $x_j$ and has
degree at most $N$, its value at $-1$ identifies it
as $(-1)^N\prod_j(t-x_j)$. Thus $P(0)=1-X$, as
required. Starting with the geometric series in rank
one and using continuity also for repeated variables
proves the second identity.

Use $x=q_w^{-1/2}z$ and $y=\bar x$ in the first
identity for each Petersson factor, also for the
split period. This gives the standard pair factors
at one, with one such factor giving the split positive
Asai value. At an inert place $x=(q_v^F)^{-1}z$
in the second identity gives the diagonal factors
at $(q_v^F)^{-1}$ and the pair factors at
$(q_v^F)^{-2}$ of the positive Asai product.
They are real positive by the inverse-pair rule.
All constants removed were fixed positive numbers,
giving \eqref{Qratio}.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{spectmass}]
Apply \eqref{thetaperiod} to a decomposable vector
of $\Pi$ normalized spherical outside $S'$. All
vectors needed for evaluating the projection can be
taken in the spherical lines there, by invariance
of $\Theta$. Normalize the quotient volumes to one
on the integral images there. On these images the
scalar characters cancel and the spherical vectors
are unchanged. Thus in the unfolding one may take
$g=1$ outside $S'$ in the translated local vectors
after dropping the central factors. The period
identity of \eqref{periodfactor} and integration in
stages give
\[
    \langle\Theta,\phi\rangle
         = C\,A^{S'} \prod_{v\in S'} \theta_v(Q_v,W_v)
\]
with a fixed positive constant. Here we used
$\overline{A^{S'}}=A^{S'}$. All factorizations use
absolute convergence as checked above.

By the first formula of \eqref{periodfactor} and
multiplicity one, the Whittaker vector of the
projection is consequently
\[
        \frac{C}{C_R}\frac{A^{S'}}{R^{S'}}
             \bigotimes_{v\in S'} Q_v
             \ \otimes\!\!\bigotimes_{v\notin S'} W_v^0 ,
\]
where $W_v^0$ are normalized spherical. This conclusion
uses equality of pairings against all pure vectors in
the relevant compact types, whose products span those
finite-dimensional spaces. Evaluate at the identity.
In Lemma~\ref{Qvalue} the extra ratios supply exactly
the missing local factors to turn $A^{S'}/R^{S'}$
into $A^S/R^S$. By \eqref{residuequot} the result
is $c_0 b_\Pi/s_\Pi$ with
\[
          c_0=\frac{C}{C_R}
                     \prod_{v\mid\infty} Q_v(1)
                     \prod_{v\in S'\setminus S}c'_v .
\]
Thus $c_0$ is also independent of $\omega$, since
$C$ ($C_A$ times fixed volumes), $C_R$ in \eqref{periodfactor} and the local factors
here do not depend on it.
This also shows why only one period enters the
answer. Evaluation at one is a linear Whittaker
coefficient of the projection. The archimedean
values here are common, and we have not yet used
any assertion on their signs.

The Whittaker coefficient of $\Theta$ at one is
$\mathcal W(\Phi_{i,1})$ by definition. Now the
sums of right translations of Proposition~\ref{allfiniteWhittaker}
commute with the map from the test function to $\Theta$.
On each projection they have eigenvalue $f(x(\Pi))$,
since the finite components off $S$ are on the
specified spherical lines. This proves
\eqref{weightsactual}. By Lemma~\ref{signmass}
every summand for $f=1$ before multiplication by
$c_0$ is positive. At unbounded inhabited levels,
Propositions~\ref{adelictests} and~\ref{geosize}
give $\mathcal W(\Phi_{i,1})=1+o(1)$, uniformly.
Here Proposition~\ref{geosize} is applied with $M$ large
compared with $(d_0+1)bN/(N-1)$, and $\kappa$ chosen
accordingly, so that the terms $E_r$ with $r\ge1$ are $o(1)$.
Thus $c_0$ is positive. The factors $b_v$ give
the asserted bounds by \S\ref{deepplace}, and
Propositions~\ref{classcount} and~\ref{adelictests}
now give the remaining conclusions.
\end{proof}

\subsection{Counting the unrestricted family on a definite group}\label{definitecount}
\sectionopening{In this subsection, we use Labesse's stable base change from the definite unitary group $J=\mathrm U(I_N)$ to show that, for large depths at a set of split primes, the full classes of Theorem~\ref{spectmass} contain exactly the number \eqref{exactcount} of distinct transferred cusps, in particular $\gg T^{N(N+1)/4}$ of them (Proposition~\ref{countfull}). This count does not provide members with the simultaneous restrictions of \S\ref{nillocal} required in item~2 of Theorem~\ref{familyrigid}.}

We give an independent count before requiring any
restriction to $M$ or its subfields. This is also a
dimension formula for translating a proportion estimate
in a space of forms into one for distinct cusps. Keep
the unramified CM extension $k/F$ of
\S\ref{testassemble}. Take a finite nonempty set
$\mathcal V$ of split primes of $F$, specifying a
choice of first place over each and a depth $e_v$
on both components. First suppose all $e_v$ tend to
infinity and there are no other exceptional finite
places. The weight at each infinite place is as in
Proposition~\ref{angularpsi}, with the larger gaps required by
Proposition~\ref{adelictests} when using the spectral expansion.

Let $J=\mathrm U(I_N)$ over $F$ for the hermitian
matrix $I_N$ and $K$ its standard integral group
at the finite adeles. For $v\in\mathcal V$ identify
$K_v$ with $\GL_N(\mathcal O_{F_v})$ by the chosen
first projection. Let $q_v$ now be the residue size
downstairs. Write $c_{N,q}$ for the proportion of
matrices in $M_N(\mathbb F_q)$ with irreducible
characteristic polynomial. This is positive. In fact
the $q^N$ distinct roots of $X^{q^N}-X$ in an algebraic
closure form a field, and since $N$ is prime any
element outside $\mathbb F_q$ has degree $N$.
Multiplication by it gives such a matrix.

Take the compact type $W$ at infinity of Harish-Chandra
parameters at each place given by the $\ell_j$ in
decreasing order. This type exists. In the compact
packet in \cite[\S5.3.1, pp.~12--13]{IchiU} take
$p=N,q=0$ and the component character with values
$(-1)^{i-1}$ on the ordered basis. The parameters
belong to $\Z+(N-1)/2$ because $N$ is odd. The
characters of $\C^\times$ in that description are
$(z/|z|)^{2\ell_j}$, the stable base change required
here.

\begin{prop}\label{countfull}
Choose representatives $x$ for
$J(F)\backslash J(\A_{F,f})/K$ and set
$\Gamma_x=x^{-1}J(F)x\cap K$ at the finite adeles.
For all $e_v$ sufficiently large there is a subfamily
of the full classes of Theorem~\ref{spectmass}
consisting of exactly
\begin{equation}\label{exactcount}
  \dim W\left(\sum_x\frac1{|\Gamma_x|}\right)
       \prod_{v\in\mathcal V}
        \left(c_{N,q_v}(1-q_v^{-N})\,
                         q_v^{e_v N(N+1)/2}\right)
\end{equation}
distinct transferred cusps. In particular the number
is $\gg T^{N(N+1)/4}$ with $T=\prod_{v\in\mathcal V}q_v^{2e_v}$.
A fixed positive fraction of the elliptic dimension
used below gives the same fraction of this cardinality
if the condition being imposed depends only on the
representation.
\end{prop}
\begin{proof}
\emph{Local and global hypotheses.}
The group $J$ is compact at every infinite place.
It has no proper rational parabolic, since the
real compact unitary groups have no nontrivial
unipotents. In particular all automorphic forms are
cuspidal. At a finite inert place the norm on
integral units is onto. Modulo the maximal ideal
this follows from cyclicity of the multiplicative
group of the finite field, and modulo successive
powers one corrects a norm by
\[
        \operatorname{Norm}(1+\varpi^j a)
               \equiv1+\varpi^j\operatorname{Tr}(a)
                         \pmod{\varpi^{j+1}},\quad j\ge1 .
\]
The residue trace is onto even in characteristic two,
since $X+X^q$ is not zero on the whole quadratic
residue field. Completeness gives the assertion.

Consequently each pair of lines of lengths $1,1$
can be scaled to lengths $1,-1$. The isotropic vector
$(1,1)$ has a partner of pairing one, for instance
$(1,0)$. Subtracting a multiple of the first vector
makes the partner isotropic as well, by surjectivity
of the integral trace. Thus the form has maximal
Witt index and its complete isotropic flag has stabilizer
a Borel subgroup, giving quasi-splitness. The integral
unitary group is hyperspecial. Its defining integral
model becomes $\GL_N$ over the finite unramified
\'etale quadratic ring, by projecting onto one factor
after splitting the quadratic algebra. Smoothness and
geometrically connected reductive fibres can therefore
be checked after this base extension. At the split
places both conclusions follow from projection onto
$\GL_N$ itself. Finally $[F:\Q]\ge2$. For $F=\Q$
an imaginary quadratic field has a prime dividing
its discriminant, ramified there, as follows also
by using the integral basis $1,\sqrt{-d}$ or
$1,(1+\sqrt{-d})/2$ for square-free $d>0$.

\emph{The elliptic dimension.}
Set
\[
    K(e)=\prod_{v\notin\mathcal V,\ v<\infty}K_v
                         \prod_{v\in\mathcal V}K_{v,e_v},
     \qquad Q(e)=K/K(e).
\]
Write $\mathcal A(J)$ for automorphic forms on $J$
and consider the $Q(e)$-module
\[
       \mathcal S(e)=
         \operatorname{Hom}_{J(F_\infty)}
                  (W,\mathcal A(J))^{K(e)} .
\]
For the discrete decomposition and finiteness of the
double quotient use \cite[\S2.2, p.~14]{GuerU}, which
applies to this totally definite group.
Each $\Gamma_x$ is finite because it lies in the
intersection of the discrete rational group with a
compact subgroup after adjoining the compact infinite
factor and conjugating. Its projection onto any one
split $K_v$ is injective, since a rational matrix is
determined by its entries in that completion.

Take all $e_v$ large enough for each $\Gamma_x$
to inject already in $Q(e-\mathbf1)$, possible by
finiteness. The summand at $x$ is then
$\operatorname{Ind}_{\Gamma_x}^{Q(e)}W^\vee$,
with $\Gamma_x$ acting through the rational matrices
at infinity. An intertwiner $T$ is read
off by $u\mapsto (w\mapsto T(w)(1,xu))$. Replacing
$u$ by $\gamma u$ with $\gamma\in\Gamma_x$ inserts
the inverse of the corresponding rational infinite
component on $w$, giving precisely the dual action.
Conversely this rule makes the extension by rational
invariance and infinite equivariance well defined.

The normal subgroup
\[
    D=K(e-\mathbf1)/K(e)
         \simeq\prod_{v\in\mathcal V} M_N(\mathbb F_{q_v})
\]
acts freely on each $\Gamma_x\backslash Q(e)$.
Indeed if a conjugate of an element of $D$ belongs
to $\Gamma_x$, normality and the preceding injection
make it trivial. The restriction of the summand to
$D$ thus consists on each orbit of $\dim W$ copies
of its regular representation, by translating a
basis in the fibre over one point. Project to the
characters of $D$ satisfying \eqref{ellchar} at
every $v$, and denote this projection by $P_{\rm ell}$.
The trace pairing on the residue matrices is perfect
by evaluating on elementary entries, so the fraction of
these characters equals the product of the $c_{N,q_v}$.
This gives
\begin{equation}\label{ellipticdim}
     \dim P_{\rm ell}\mathcal S(e)=
       |Q(e)|\dim W\left(\sum_x|\Gamma_x|^{-1}\right)
                         \prod_{v\in\mathcal V}c_{N,q_v}.
\end{equation}

\emph{Transfer and multiplicity.}
An irreducible automorphic representation $\sigma$
contributing here is spherical at every inert prime
and is discrete series at infinity by compactness.
The sign condition $(*)$ of Labesse holds by that
same compactness \cite[pp.~41--42]{LabCM}.
Hence Corollaire~5.3 of \cite[pp.~43--44]{LabCM}
gives a sum of conjugate self-dual discrete
representations on the general linear groups over
$k$, with prescribed local transfer at all split and
spherical places. See also \cite[\S2.4, Theorem~2.2
and Remarks~1--3, p.~17]{GuerU}. At a split place
\cite[p.~38]{LabCM} uses two copies of the unitary
group. In field coordinates the first projection gives
$\sigma_v$, and global conjugate self-duality gives
its contragredient at the second place. At a place in $\mathcal V$ the first
one is supercuspidal by Lemma~\ref{localell}.
There can therefore be just one discrete factor.
It is cuspidal by the M\oe glin--Waldspurger
description \cite[theorem, p.~606]{MWres}, in the
explicit form recalled in \cite[\S4.5, p.~25]{BadDS}.
Indeed a discrete noncuspidal representation has
local components occurring as subquotients of a
proper parabolic induction of the evenly spaced
norm twists of a lower-rank cusp. The case of several
factors is likewise excluded by proper induction.

Write $\Pi$ for this cusp. By the last assertion of
Labesse's corollary it has precisely the stable
base change at infinity, hence the angular parameters
specified above. It is cohomological and conjugate
self-dual, so Theorem~1.2 of \cite{CaraTemp} again
applies (see also \cite{ShinCG}). Its central character is trivial on $\A_F^\times$,
since stable base change gives $\omega_\Pi(z)=\omega_\sigma(z/\bar z)$.
Indeed the two central characters agree at the split and spherical
places by local transfer, and at the inert unramified places the
Satake multiset of $\Pi$ has determinant one (the unramified
base-change parameter $g\theta(g)$, with $\theta(g)=Jg^{-t}J^{-1}$,
has determinant one); Hecke characters that
agree at almost all places are equal.
The membership argument following \eqref{thetaperiod} now
applies. Thus it belongs to the full classes here.
All hypotheses of Th\'eor\`eme~5.4 of
\cite[pp.~45--46]{LabCM} now hold for this
$\sigma$ and $\Pi$, including finite unramifiedness
of $k/F$, local quasi-splitness, the sign condition
and spherical representations at all inert places.
Consequently $\sigma$ occurs with multiplicity one.

The map to the transferred cusps is injective on the
representations counted. It suffices to consider the
inert places, since the infinite type is fixed and
the split components can be read off directly.
There the unramified parameter is a semisimple
twisted conjugacy class represented by
$\operatorname{diag}(t_1,\ldots,t_N)\rtimes\mathrm{Fr}$,
by \cite[Proposition~6.1 and Theorem~7.1,
pp.~15--16]{HainS}. This uses a maximal special
parahoric of a quasi-split group, in our case
hyperspecial. Frobenius on the diagonal is inverse
reversal, since the Galois action preserving the
upper triangular system is inverse transpose
followed by reversal of the paired basis. On the
coinvariant torus the coordinates are
$t_i/t_{N+1-i}$, $1\le i\le n=(N-1)/2$.
Indeed the kernel of this map consists of symmetric
tuples. Each is a product of a tuple and its reversal,
taking a square root in the middle. The relative Weyl
group acts by permutations and inversions of the
coordinates. For the hyperbolic basis its paired
lines can be permuted and swapped independently,
and a normalizer must permute those weight lines
respecting the pairing.

Stable change of unramified parameters is restriction
by the Satake description of \cite[pp.~38--39]{LabCM}.
The Frobenius over the quadratic field is the square.
Thus its eigenvalues consist of $1$ and the indicated
coordinates together with their inverses. Removing
one $1$ recovers the signed permutation orbit, even
when some pairs coincide or consist of two copies
of $1$ or $-1$. The spherical type of $\sigma_v$
is therefore determined. This proves injectivity.
At each finite spherical place the integral fixed
space is a line by the trace assertion of
\cite[Theorem~7.1]{HainS} applied to the normalized
integral idempotent. This argument includes the split
general linear groups.

\emph{Division by the dimension per representation.}
At the specified split places the projection to
the elliptic characters on $K_{v,e_v}$-invariants
has dimension exactly
\[
          q_v^{e_v N(N-1)/2}
                        \prod_{i=1}^{N-1}(1-q_v^{-i}).
\]
Indeed it is the space of the unique elliptic
$K_v$-type occurring with multiplicity one, by the
proof of Proposition~\ref{classcount}. Each irreducible
$K_v/K_{v,e_v}$-summand meeting the projection consists
entirely of such characters by conjugation. Now
apply Lemma~\ref{elltype}. The infinite Hom contributes
one by irreducibility. Thus each contributing $\sigma$
accounts for the product of these same dimensions,
independently of its central character. Finally
$|K_v/K_{v,e_v}|=q_v^{e_v N^2}
\prod_{i=1}^N(1-q_v^{-i})$, by reduction and lifting
entries. Dividing \eqref{ellipticdim} by the common
dimension gives \eqref{exactcount} and the assertion
about fractions.
\end{proof}

One may keep a subset of the depths fixed once
they are sufficiently large, still requiring one
varying pair. In the growth estimate count these
fixed places in $\Sigma_f$ and absorb their factors
in the constant. With a single varying pair of norm
$q$, every sufficiently large interval $[x,2x]$
contains $2e\log q$ for an integer $e$ to which this
proof applies. Thus the unweighted supply at these
scales and the full-family spectral expansion are
both available. The dimension argument alone gives
no fraction for which the simultaneous restrictions
of \S\ref{nillocal} exist.

\section{Further criteria for rigidity}\label{rigiditytests}
\sectionopening{In this section, we give further criteria for the vanishing of a discrepancy $Ib-A$: a lower bound for a long sum of rank-one twists (Proposition~\ref{longtest} and Corollary~\ref{quant}), a criterion using two fixed characters (Proposition~\ref{fixed}), a lower bound for the total discrepancy (Theorem~\ref{sparse}), and continuation from Hankel determinants (Proposition~\ref{common} and Corollary~\ref{hpair}).}

\subsection{A concrete family and one long sum}\label{dirichletfamily}
\sectionopening{In this subsection, we study rigidity by means of rank-one twists. Assuming the summability estimate of \S\ref{rigid} and differences at infinitely many places, we show that the signed long sum \eqref{offdiagonal} cannot stay bounded along an unbounded sequence of scales (Proposition~\ref{longtest}) and give a quantitative lower bound for it (Corollary~\ref{quant}). Thus an upper bound for this sum would prove rigidity; both results are applied in \S\ref{onecase}.}

We prove the variation, the analytic bounds and a mean estimate
beyond the conductor scale of the twisting characters. This leaves
the single estimate \eqref{offdiagonal} at greater lengths, with
coefficients from the difference of the two proposed systems.

Suppose $d=Ib$, $\Delta=d-A$ and \eqref{gain} holds, with differences
at infinitely many places. Shrink $\beta$ so that $0<\beta<1/8$.
Choose a rational prime $l_0$ away from all fixed bad places and
ramification, and $v_0\mid l_0$ with $\Delta_{v_0}(a_0)\ne0$ for
some $a_0\ge1$. Put $n_0=q_{v_0}^{a_0}$. By
\cite[Theorem 2.2]{Wang} choose a finite character $\omega$ of $k$,
trivial at $v_0$ and ramified at every other $v\mid l_0$.
One may take $l_0$ odd and prescribe quadratic characters on the
other residue unit groups, trivial on uniformizers. Let $P$ be a
finite set of rational primes, excluding $l_0$, containing $2$,
all ramification of the fields and data away from $l_0$ and all
other discarded primes. In $\Sigma$ put all places over $P$ and
all $v\mid l_0$ except $v_0$. Define
\[
 c_n=\sum_{\substack{v\notin\Sigma,\ a\ge1\\ q_v^a=n}}
          \frac{\Delta_v(a)\omega_v(\varpi_v)^a}{a\sqrt n}.
\]
Then $c_{n_0}\ne0$ and $\sum_n |c_n|^2 n^{8\beta}<\infty$ by
\eqref{gain} and the bounded number of terms of any given norm.

Fix $M_0$ divisible by all primes in $P$, by $l_0$ and by all
primes up to $16$. Take the uniform family of all even primitive
Dirichlet characters $\chi$ of moduli $X\le m\le2X$,
$m\equiv1\bmod M_0$. Extend them by zero at nonunits. Regard
$\chi$ as the idele character of $\Q$ with these Frobenius values.
Explicitly on the finite units use the inverse of the residue
character and at infinity use the trivial character. Positive
rational scaling puts each idele into these groups and evenness
handles $-1$. Twist on $k$ by $\omega\chi_k$. Put
\[
 K_X(n,n')=\mathbb E\,\chi(n)\ol{\chi(n')},\qquad
 B_n=c_n n^{2\beta},\qquad Y=X^{2/(1-4\beta)}.
\]

\begin{prop}\label{longtest}
For any sufficiently large fixed $R$ the following upper bound
\emph{cannot} hold along an unbounded sequence of $X$.
\begin{equation}\label{offdiagonal}
 \sum_{\substack{Y<n,n'\le X^R\\n\ne n'}}
 B_n\ol{B_{n'}}K_X(n,n')
       \frac{\min(n,n')}{\max(n,n')}\ \ll\ 1 .
\end{equation}
In particular, under continuation condition 1 of \S\ref{rigid},
which gives \eqref{gain} for a difference of zero squared limit,
proving this bound for every such difference would prove rigidity. It is a signed
correlation estimate. Only an upper bound on the real sum is needed.
\end{prop}
\begin{proof}
\emph{Variation.} The family has size $\gg X^2$. Indeed inclusion
and exclusion on conductors gives
\[
 \#\{\text{primitive characters mod }m\}
 =m\prod_{p\parallel m}(1-2/p)\prod_{p^2\mid m}(1-1/p)^2 .
\]
To see this, each character has a unique conductor dividing $m$
by taking the least exponent on each prime-power factor. All
characters of each divisor inflate injectively. Inversion gives
$\sum_{d'\mid m}\mu(m/d')\varphi(d')$, which is the displayed
product. The difference of the even and odd counts is $\mu(m)$,
since the sum at $-1$ over all characters of any odd divisor greater
than one vanishes. In our progression the average of
$\sum_{p\mid m}1/p$ is at most
$\sum_{p>16} p^{-2}+O_{M_0}((1+\log X)/X)$ by counting multiples.
Thus a positive proportion have this sum at most $1/4$. For them
the product is at least $1-2\sum_{p\mid m}1/p\ge1/2$ before the
factor $m$. This proves the size claim. Also, for each such modulus
in the progression,
\[
 \sum_{\chi\ {\rm primitive,\ even}\bmod m}\chi(n_0)
  =\tfrac12\sum_{d'\mid m}\mu(m/d')\varphi(d')
      \big(\one_{d'\mid n_0-1}+\one_{d'\mid n_0+1}\big)=O_{n_0}(1).
\]
This uses character orthogonality and $(m,n_0)=1$. Hence
$\mathbb E\chi(n_0)=O(1/X)$. The coefficients of the logarithmic
difference are $C_\chi(n)=c_n\chi(n)$, since a norm gives the
power $q_v^a$ and ramified twists over $p\mid m$ have zero trace
on inertia invariants. In particular the mean squared difference
at $n_0$ for independent twists tends to $2|c_{n_0}|^2$.

\emph{Analytic conditions.} The two products in
Proposition~\ref{phasetest} are standard functions of twists of $A$
over $k$ and of $b$ over $L$, with finitely many factors removed,
by Proposition~\ref{factors}. At a prime dividing $m$, all local
fields in question are unramified over $\Q_p$ and all original
parameters and $\omega$ are unramified. The norm on residue units is
onto, and on each successive principal-unit quotient the norm is
the residue trace by expansion modulo the next power. That trace
is onto for a finite separable residue extension, since the sum of
the conjugate embeddings is nonzero by independence of distinct
field embeddings. Thus the conductor exponent of the pullback of
$\chi$ is precisely $\ord_p m$. The standard factors there are one,
as they are at the removed places above $l_0$ by the prescription
on $\omega$. No character constituent can be a pure norm power
since each is ramified above the primes dividing $m$.

For either product the full conductor $Q$ is $\ll X^D$, with $D$
the rank times the absolute degree of the field of the standard
function, namely $\rk(A)[k:\Q]$ or $\rk(b)[L:\Q]$, respectively.
Indeed at $p\mid m$ each unramified line acquires conductor exponent
$\ord_p m$ and the residue degrees sum to the field degree.
Elsewhere the varying twist is unramified. The factors at $P$ have
fixed degrees and fixed absolute values of their inverse roots since only unramified unitary twists vary.
With $s=1/2+u$ these are exactly the corrections $H$ of
Proposition~\ref{phasetest}, with some fixed $\delta>0$ by the strict
local bound in \cite[(3.1)--(3.3)]{HT}. The infinity products are
fixed. The functional equation for the full completion
$Q^{s/2}\Gamma_f(u)H_{f,\chi}(u)G_{f,\chi}(u)$ gives the required
real values, taking $\lambda_{f,\chi}=\tfrac12\log Q$ and
$\theta_{f,\chi}$ minus half the argument of its root number.
Here the dual completion equals the complex conjugate at the
conjugate point by unitarity.

These completions are entire and bounded on each fixed vertical strip
for each twist by \cite[Theorems 4.1--4.2]{Cog} and
\cite[\S3, pp.~7--9]{HT}. On $\Re s=6$ the absolute Euler series
and gamma products are uniformly bounded before the conductor factor.
For the latter use the gamma integral with fixed positive real parts.
Thus the completions are $O(X^{3D})$ there and on $\Re s=-5$ by
reflection. This bound holds inside by applying the maximum principle
on rectangles after multiplication by $\exp(\epsilon s^2)$, sending
their height to infinity and then $\epsilon$ to zero.
On $|u-2|\le3$ remove the conductor power, gamma factors and the
finite corrections. The latter reciprocals are uniformly bounded
there, as are the reciprocal gamma products. The contribution of the
conductor is at most $Q^{1/4}$. Taking $B$ greater than four times
both possible $D$ proves the first condition of
Proposition~\ref{phasetest}, also for the empty sum with completion one.

\emph{Short and intermediate lengths.} For coefficients supported on
$N\le n<2N$ we have
\[
 \mathbb E\left|\sum_n a_n\chi(n)\right|^2
       \ll (1+N/X^2)\sum_n |a_n|^2 .
\]
To prove this, put $S(x)=\sum_n a_ne^{2\pi i nx}$.
For primitive $\chi$ the sum of
$\ol{\chi(a)}e^{2\pi i na/m}$ over $a\bmod m$ equals $\chi(n)$
times its value at one, by substitution on units. For a nonunit $n$
it vanishes by multiplication by a unit congruent to one modulo
$m/(m,n)$ on which $\chi$ is nontrivial, which exists by primitivity.
Finite Fourier orthogonality then gives squared modulus $m$ at one.
Apply character orthogonality to bound the sum of the squared
character sums for this modulus by
$(\varphi(m)/m)\sum_{(a,m)=1}|S(a/m)|^2$, taking residues modulo $m$.
All these reduced fractions are separated on the circle by at
least $1/(4X^2)$. On disjoint arcs of length $1/(5X^2)$ about them,
each central $|S|^2$ is at most its arc average plus the integral
of $2|S||S'|$ there. Sum and use
$\int_0^1 |S|^2=\sum |a_n|^2$ and
$\int_0^1 |S'|^2\le(4\pi N)^2\sum |a_n|^2$. Dividing by the family
size proves the bound.

Taking $a_n=c_n n^{-u}$ for $\Re u\ge-2\beta$ and using the
triangle inequality over dyadic blocks gives
\[
 \left(\mathbb E\left|\sum_{n\le Y}c_n\chi(n)n^{-u}\right|^2\right)^{1/2}
 \ll\sum_{\substack{N\le Y\\N\ \mathrm{dyadic}}}
     \big((1+N/X^2)N^{-4\beta}\big)^{1/2}
       \left(\sum_n |c_n|^2n^{8\beta}\right)^{1/2}\ll1 ,
\]
since the dyadic sum is dominated by geometric series at both ends.
Here $Y^{1-4\beta}=X^2$ and the final block may be truncated.

\emph{The remaining correlations.} Write
$U_\chi(u)=\sum_{Y<n\le X^R}c_n\chi(n)n^{-u}$.
For $a>0$ put $P_a(t)=a/(\pi(a^2+t^2))$. This is a probability
density with Fourier transform $e^{-a|\xi|}$ in angular frequency,
by integrating $e^{it\xi}P_a(t)$ on a large semicircle in the
upper or lower half-plane according to the sign of $\xi$.
For $\xi=0$ integrate directly. Consequently
\[
 \int_\R \mathbb E |U_\chi(-2\beta+it)|^2 P_1(t)\,dt
   =\sum_{Y<n,n'\le X^R} B_n\ol{B_{n'}}K_X(n,n')
       \frac{\min(n,n')}{\max(n,n')}.
\]
The diagonal is bounded by $\sum |B_n|^2<\infty$. Suppose now
\eqref{offdiagonal} holds. Translation to the right by $a$ on a
Dirichlet polynomial amounts to convolution in $t$ with $P_a$ by
the same transform formula. By Cauchy--Schwarz the squared modulus
is bounded by the convolution of the squared modulus. Integrating
against $P_1$ amounts to integrating the original squared modulus
against $P_{1+a}$, as one sees termwise on its finite Fourier
expansion. Since $P_{1+a}\le(1+a)P_1$, the last integral bound
persists on $-2\beta\le\Re u\le4$.

Adding the estimate through $Y$ and integrating horizontally gives
exactly the weighted area bound in the proof of
Corollary~\ref{moment}. Together with variation it supplies
\eqref{long}. Choose $R$ greater than $2/(1-4\beta)$ and sufficiently
large for Proposition~\ref{phasetest}, which now gives a contradiction.
\end{proof}

Use $L_1,L_2$ as in the proof of Proposition~\ref{phasetest}, with
$t=\chi,t'=\chi'$. Write $J_1,J_2$ for the corresponding products
with the finite factors restored, $J_i=H_i L_i$. Their conductor
quotient is denoted by $Q$, in the order $1,2$. The gamma factors
agree. For $f^\#(u)=\ol{f(-\bar u)}$ the functional equations give
\begin{equation}\label{logphase}
 E+E^\#=-\log Q,\qquad
 E=\frac{J_1'}{J_1}-\frac{J_2'}{J_2}.
\end{equation}
In fact $Q^u J_1/J_2$ equals $(J_1/J_2)^\#$ times a nonzero
constant. Logarithmic differentiation gives \eqref{logphase}
since $(f^\#)'=-(f')^\#$. On $|\Re u|<\delta$ the difference
between $E$ and $L_1'/L_1-L_2'/L_2$ is the holomorphic function
$H_1'/H_1-H_2'/H_2$.

On every fixed vertical strip, for $i=1,2$,
\[
            |L_i|+|J_i|+|L_i'|+|J_i'|
                    \ll X^C(1+|\Im u|)^C ,
\]
with $C$ independent of $R$. To check this, take the lines
$\Re s=1/2\pm j$ for a sufficiently large fixed integer $j$.
The right line has the absolute Euler bound. On the left the
functional equation has conductor bounded by a power of
$X$, and the gamma quotient has polynomial growth. Indeed in
absolute value we compare the same gamma factors at $s$ and
$1-\bar s=s+2j$. Use the gamma recurrence, including at poles
by continuity. In the interior a preliminary bound exponential
in the height for each fixed twist follows from boundedness of
the completions on strips. For reciprocal gamma factors use
the reflection formula after shifting to bounded real parts
below one by the recurrence, then the gamma integral, handling
bounded heights by continuity
\cite[(5.5.1), (5.5.3)]{DLMF}. Divide by a sufficiently high
power of a linear factor with its zero to the left and damp by
$e^{\epsilon s^2}$ as before. Letting $\epsilon$ tend to zero
proves the polynomial bound. The removed Euler polynomials are
bounded on each strip. Apply Cauchy's formula on a slightly
larger strip to handle derivatives. These arguments also work
for any single pair of even primitive twists of sufficiently
large prime conductor away from the fixed primes and $l_0$.

For a Dirichlet polynomial $P$ put
\[
 D=L_1 L_2,\quad B=L_1'/L_1-L_2'/L_2,\quad
 F=L_1'L_2-L_1L_2'-PD.
\]
Suppose $B-P$ on $\Re u\ge3$ has an absolutely convergent
Dirichlet expansion supported on $n\ge Z$, allowing also a
term at a real $Z\ge1$. Then $F$ is entire, and if
$|P(-a+iy)|\le M(1+|y|)$ with $M\ge1$, $a>0$ fixed, we have
\begin{equation}\label{wronskian}
 \left|\frac{Z^u F(u)}{(1+a+u)^k}\right|
       \ll X^C M Z^{-a}\qquad (\Re u\ge-a)
\end{equation}
for fixed sufficiently large $k,C$ depending on the strip and
the original data. Indeed this holds on the boundary line.
For fixed data, twists, $P,Z$ the numerator has at most the
preceding polynomial growth in $-a\le\Re u\le3$ with a changed
constant. It is bounded on $\Re u\ge3$ by the support condition
and the absolute Euler bounds. The denominator makes the ratio
tend to zero on large semicircles, so the maximum principle
gives \eqref{wronskian}. The resulting constant is independent
of $Z,P$.

\begin{cor}\label{quant}
Under the discrepancy assumptions of Proposition~\ref{longtest},
for each $0<\epsilon<2\beta$ and all sufficiently large fixed
$R$ the real sum on the left of \eqref{offdiagonal} divided by
$X^{2R(2\beta-\epsilon)}$ tends to $+\infty$.
\end{cor}
\begin{proof}
Suppose instead that along an unbounded sequence of $X$ the
sum is bounded above by a constant times $M^2$, where
$Z=X^R$ and $M=Z^{2\beta-\epsilon}$. The weighted area estimate
of Proposition~\ref{longtest} is then $O(M^2)$. As in
Corollary~\ref{moment}, Markov's inequality gives two separated
twists at $n_0$ with this area bound. On $\Re u\ge-a$, where
$a=2\beta-\epsilon/4$, the difference polynomial $h_X$ of
\eqref{long} and its derivative are $O_\epsilon(M(1+|u|))$.
Use a disk inside the area strip up to $\Re u=3$ and absolute
convergence farther right. In \eqref{wronskian} take $P=h_X'$,
since differentiating the logarithms leaves a tail beyond $Z$.

Set $g'=h_X'+H_1'/H_1-H_2'/H_2$ and
\[
 \Phi=g'+(g')^\#+\log Q=-F/D-(F/D)^\# .
\]
The equality follows from \eqref{logphase} and holds
meromorphically. Its left side is holomorphic for
$|\Re u|<\min(a,\delta)$. Take
$0<r<\min(\delta/2,\epsilon/8,1/10)$.
Let $T=(\log X)^2$. On $|\Re u|\le r$, $|\Im u|\le2T$,
\eqref{wronskian} gives
\[
                 |F(u)|\ll X^{C-5\epsilon R/8+o(1)}.
\]
On every circle $|u-iy|=r$ with $|y|\le T$, the mean of
$\log^+(1/|D|)$ is $O_r(\log X)$, independently of $R$.
Indeed use the disk calculation of Proposition~\ref{phasetest}
centered at $2+iy$. The center has a uniform positive lower
bound by absolute Euler convergence, while the radius-three
disk has the polynomial bound above. The inner factors now
contribute at most $\log(6/r)$ each to the upper bound for
the mean, since the circle mean of $\log|u-z|$ is
$\log\max(r,|z-iy|)$, also for a zero on the circle by
integrability. The reflected denominator has the same bound.
Apply the mean inequality to $\log|\Phi|$ on this circle,
using $\log(x+y)\le\log 2+\max(\log x,\log y)$ for $x,y>0$.
It follows that
\[
             |\Phi(iy)|\le X^{C_r-5\epsilon R/8+o(1)}
                   \qquad(|y|\le T)
\]
for $C_r$ independent of $R$. Choose $R$ making the right
side tend to zero.

Integrate $\Phi(iy)e^{iy\log n_0}$ against the Gaussian density
$e^{-y^2/(2T)}/\sqrt{2\pi T}$. The tails are
$O((M+\log X)(1+T)e^{-T/2})=o(1)$ by the bounds on $h_X'$
and on the local logarithmic derivatives, so the integral tends
to zero. The Gaussian transform is $e^{-T\xi^2/2}$ by integration
by parts, which gives the differential equation $f'=-T\xi f$,
$f(0)=1$. Hence $\log Q=O(\log X)$ contributes $o(1)$.
The Dirichlet coefficients of $g'$ at frequencies $-\log n$ are
$O(\log n)$ uniformly, and those of its reflection occur at the
opposite frequencies. Both series are absolutely convergent on
the axis for fixed $X$. The factors
$e^{-T(\log n_0\pm\log n)^2/2}$ with $T\ge1$ provide a summable
majorant after multiplication by $\log n$. Only the matching
frequency survives, and $n_0$ is prime to the restored factors.
The integral therefore equals
\[
       -(\log n_0)\big(C_\chi(n_0)-C_{\chi'}(n_0)\big)+o(1),
\]
contradicting separation.
\end{proof}

Thus a fixed power saving from $X^{4\beta R}$ in the form of
Corollary~\ref{quant} suffices at suitably large $R$. The
elementary mean bound loses a factor of order $Z/X^2$ at length
$Z$, which \eqref{gain} absorbs only through the range already
proved. We do not obtain the required saving.

\subsection{An alternative with two fixed characters}\label{fixedpair}
\sectionopening{In this subsection, we give a criterion independent of the summability estimate of \S\ref{rigid}. For a discrepancy between $Ib$ and a proposed unitary sum $A$, twisted by the difference of two even primitive characters modulo a prime, the partial sums $S(x)$ satisfy the lower bound \eqref{osc} for their mean distance from any constant (Proposition~\ref{fixed}), and a smoothed sum equals $Y^\rho$ up to a rapidly decaying error (Corollary~\ref{signed}). Hence a signed $o(1)$ bound for such smoothed sums would give rigidity.}

The argument with two fixed characters does not require \eqref{gain}. Let
$d=Ib$ and $A$ be any proposed unitary sum. At one good
discrepancy choose $l_0,v_0,n_0,\omega,\Sigma,c_n$ as in
\S\ref{dirichletfamily}. The only bound on coefficients needed
here is $|c_n|\ll1$. Choose a prime $p>\max(5,n_0+1)$ outside
the fixed exceptional primes. Let $\chi$ generate the character
group of $\mathbb F_p^\times/\{\pm1\}$ and put
$\chi'=\chi^2$. Both are nontrivial, even and primitive modulo
$p$. Also $\chi(n_0)\ne\chi'(n_0)$ since $n_0\not\equiv\pm1\bmod p$.
Put
\[
 a_n=-(\log n)c_n\big(\chi(n)-\chi'(n)\big),\qquad
 S(x)=\sum_{n\le x}a_n .
\]

\begin{prop}\label{fixed}
For every fixed $0<\epsilon<1$ there is a $\theta\ge0$ such that
\begin{equation}\label{osc}
 \inf_{c\in\C}\frac1Y\int_{Y^{1-\epsilon}}^Y|S(x)-c|\,dx
                      \gg Y^\theta
\end{equation}
for all sufficiently large $Y$. One may take the same $\theta$
for all $\epsilon$, with the implied constant depending on
$\epsilon$ and the data.
\end{prop}
\begin{proof}
Use the two fixed characters in \eqref{logphase}. Here $Q=1$
since the conductor formula in Proposition~\ref{longtest} is
the same for both twists of $b$ and likewise for both twists of each constituent of $A$. The function $E$
has a pole in $\Re u\ge0$. Indeed otherwise reflection would
make it entire. For $\Re u\ge3$ it is bounded by absolute
convergence. In $0\le\Re u\le3$ it would have polynomial growth.
To prove this, center a disk of radius five at $4+iy$. The
Euler bound gives $|J_1J_2|\gg1$ at its center. On the boundary
the mean of $\log^+(1/|J_1J_2|)$ is $O(\log(2+|y|))$ by
the polynomial upper bound and the mean inequality for
$\log|J_1J_2|$. Writing $E$ as a quotient with this denominator
gives the same bound for the mean of $\log^+|E|$. The Poisson
kernel on the concentric disk of radius four is bounded, so
the subharmonic mean inequality gives the required growth there.
Reflection would then give polynomial growth on the whole plane,
making $E$ a polynomial by Cauchy's estimates. It decays on the
positive real axis and would be identically zero. But its
Dirichlet coefficient at $n_0$ is $a_{n_0}\ne0$, unchanged by
the restored factors. This contradicts uniqueness of absolute
Dirichlet series by the first nonzero coefficient argument.

Let $\rho$ be such a pole, $\theta=\Re\rho$.
The restored factors have no zero or pole there, so $B$ has
the same simple pole and nonzero integral residue. Write $r\ge1$
for the order of vanishing of $D$ there. Fix $a>1/\epsilon$
and take $Z=Y$ in \eqref{wronskian} with
\[
 P(u)=\sum_{n\le Y}a_n n^{-u}+(c-S(Y))Y^{-u}.
\]
This satisfies the support condition since $a_n$ are the
coefficients of $B$. On $\Re u=-a$ we have exactly
\[
                 P(u)=u\int_0^Y(S(x)-c)x^{-u-1}\,dx
\]
by integrating the step function. We may thus take
$M\ll_a1+\int_0^Y|S(x)-c|x^{a-1}\,dx$. Now $F=D(B-P)$ has
order $r-1$ at $\rho$ with a nonzero leading coefficient
independent of $Y,c$. The coefficient of order $r-1$ on
the left in \eqref{wronskian}, before taking absolute values,
therefore has modulus a positive constant times $Y^\theta$.
Cauchy's estimate on a fixed circle about $\rho$ gives
\[
            \int_0^Y |S(x)-c|x^{a-1}\,dx\gg Y^{a+\theta},
\]
with $X$ fixed.

In taking the infimum in \eqref{osc} we can project $c$ onto
a closed disk about zero of radius $O(Y\log Y)$ containing all
$S(x)$ for $x\le Y$. Radial projection cannot increase any
distance to this disk's points. The portion below
$Y^{1-\epsilon}$ is now $O(Y^{1+a(1-\epsilon)}\log Y)=o(Y^a)$.
On the remaining interval use $x^{a-1}\le Y^{a-1}$ to obtain
\eqref{osc}.
\end{proof}

In particular, if the left side of \eqref{osc} tends to zero
along a sequence $Y\to\infty$, the chosen discrepancy is ruled out.
This formulation needs neither continuation of the pair product
$Z(\Delta,\Delta;s)$ nor a growing family of characters. It
requires cancellation of a centered prime-power sum for the
particular proposed realization. The analytic argument supplies
the obstruction and leaves this arithmetic cancellation open.

\begin{cor}\label{signed}
For the same discrepancy there is a fixed smooth complex
function $W$ supported in $[0,1)$, flat at zero, such that
for every $0<\epsilon<1$ and every $A>0$
\begin{equation}\label{signedosc}
 \sum_{Y^{1-\epsilon}<n\le Y}a_n W(n/Y)
        =Y^\rho+O_{A,\epsilon}(Y^{-A}).
\end{equation}
Here $\rho$ is the pole in the preceding proof. With the
\emph{prescribed} function
$G(t)=\sum_{t/2<n\le t}(n/t)a_n$ one has
\begin{equation}\label{dyadicosc}
  \frac1Y\int_{Y^{1-\epsilon}}^Y |G(t)|\,dt\gg Y^{\Re\rho}.
\end{equation}
\end{cor}
\begin{proof}
Write $V=L_1'L_2-L_1L_2'$, so $V=BD$. It is entire and has
order of vanishing $r-1$ at $\rho$. Choose a smooth function
$\phi$ compactly supported in $(0,1)$ with
$U(u)=\int\phi(t)t^u\,dt/t$ nonzero at $\rho$, for example
a positive bump on a sufficiently small interval. Multiply
it by a scalar so that
\[
        \operatorname*{Res}_{u=\rho}
              \frac{U(u)V(u)}{(u-\rho)^r}=1 .
\]
For $x>0$ define
\[
 W(x)=\frac1{2\pi i}\int_{\Re u=3}
      x^{-u}\frac{U(u)D(u)}{(u-\rho)^r}\,du .
\]
The multiplier is entire. Repeated integration by parts gives
rapid vertical decay on strips, including after multiplication
by any fixed power of $u$, by the polynomial bounds above.
Shifting as far left as desired, also for derivatives, gives a
smooth extension by zero on $x\le0$. If $\phi$ is supported
below $b<1$, the same integrations by parts give
$U(u)\ll_j b^{\Re u}|u|^{-j}$ for $\Re u\ge3$.
There $D$ is bounded, so shifts to the right give $W(x)=0$
for $x>b$.

Interchange the absolutely convergent series with the integral.
For either the sum $\sum_n a_nW(n/Y)$ or the integral
$\int_0^\infty G(t)W(t/Y)\,dt/t$ we obtain
\[
 \frac1{2\pi i}\int_{\Re u=3}
       Y^u K(u)\frac{U(u)V(u)}{(u-\rho)^r}\,du
   =K(\rho)Y^\rho+O_A(Y^{-A}).
\]
Here $K=1$ for the sum. For the integral,
$K(u)=\int_1^2 z^{-u-1}\,dz/z=(1-2^{-u-1})/(u+1)$
by integrating from $n$ to $2n$. It is entire and nonzero
at $\rho$. The equality follows by shifting past the only
pole to $\Re u=-A$. In both cases the part up to
$Y^{1-\epsilon}$ is $O_{A,\epsilon}(Y^{-A})$ by flatness
and $a_n\ll\log(2n)$. Use $|W(x)|\ll x$ for the remaining
integral to obtain \eqref{dyadicosc}.
\end{proof}

Thus a signed $o(1)$ estimate for every fixed smooth $W$
as in Corollary~\ref{signed} would suffice. Even the unbounded
sequence of scales on which it holds can depend on $W$,
since the detecting function satisfies \eqref{signedosc} at
every sufficiently large scale. No uniformity in the order of
differentiation of the weight is required.

\subsection{How small can the total discrepancy be?}\label{sparsesec}
\sectionopening{In this subsection, we prove that if two finite sums of formal inductions of unitary sums to $k$ differ at infinitely many places, then the weighted sum $\mathcal M(Y)$ of absolute trace differences grows at least like $\exp(c(\log Y)^{1/3})$, and like a power of $Y$ under the square summability \eqref{sparseLtwo} (Theorem~\ref{sparse}). In particular $\mathcal M(Y)\ll_\epsilon Y^\epsilon$ for every $\epsilon>0$ implies weak equality.}

The pole in \S\ref{fixedpair} need not be away from the
imaginary axis. We now get growth of an absolute sum even
in that case. The device is an entire test function that
vanishes at the poles in a fixed rectangle while staying
close on the real line to a fixed bump. Its Fourier support
lets us vary the conductor in terms of the discrepancy alone.

\begin{thm}\label{sparse}
Let $d$ and $A$ each be a finite sum of formal inductions of
unitary sums to a number field $k$, with unrestricted source
fields. At good prime powers write $\Delta=d-A$ for the
difference of traces, and put
\[
     \mathcal M(Y)=\sum_{v,m\,:\,q_v^m\le Y}
                   \frac{|\Delta_v(m)|}{m\sqrt{q_v^m}}
\]
outside a fixed finite exceptional set. If the families differ
at infinitely many places then, for some $c>0$ and all large $Y$,
\begin{equation}\label{sparsebound}
              \mathcal M(Y)\ge \exp(c(\log Y)^{1/3}).
\end{equation}
If in addition
\begin{equation}\label{sparseLtwo}
          \sum_{v,m}
          \frac{(\log q_v)^2|\Delta_v(m)|^2}{q_v^m}<\infty ,
\end{equation}
then $\mathcal M(Y)\gg Y^{c'}$ for some $c'>0$. The constants $c,c'$
and the implied constant depend on $d$, $A$ and the exceptional set. In particular
$\mathcal M(Y)\ll_\epsilon Y^\epsilon$ for every $\epsilon>0$
implies weak equality, without assuming \eqref{sparseLtwo}.
\end{thm}
\begin{proof}
Choose $v_0,n_0,\omega$ as in \S\ref{dirichletfamily}, separating
one discrepancy. Use the quotient of standard finite functions
of the two sides twisted by $\omega$, grouping each induction
by its source, at $s=1/2+u$. Include the fixed bad factors
in this quotient. Write its logarithm far to the right as
$\sum c_n n^{-u}$. The contribution over $v_0$ at $n_0$
survives with a nonzero scalar and is alone at that norm.

Put
\[
 a_n=-(\log n)c_n,\quad M(Y)=\sum_{n\le Y}|c_n|,
 \quad S(Y)=\sum_{n\le Y}|a_n|^2,\qquad L=\log Y .
\]
We have $M(Y)\le\mathcal M(Y)+O(1)$ and $|c_n|\ll n^{-\delta}$
for some $\delta>0$. In fact the local roots at a source
place of norm $Q$ are bounded by $Q^{1/2-\delta}$, uniformly
in the finitely many source ranks, by \cite[(3.1)--(3.3),
p.~7]{HT}. Each source prime power of norm $n$ therefore
contributes $O(n^{-\delta})$, and their number for each $n$
is bounded. The fixed bad factors have absolutely summable
coefficients even with any fixed logarithmic weight. Also
\eqref{sparseLtwo} implies bounded $S(Y)$ by Cauchy--Schwarz
at each rational norm. We will prove
\begin{equation}\label{masked}
           L\ll (1+S(Y))\log(2+L+M(Y)).
\end{equation}

\emph{The varying quotient.}
Take $X=(2+L+M(Y))^{12}$. We may assume
$\log X<c_0 L$ for an arbitrarily small fixed $c_0>0$, as
otherwise \eqref{masked} follows. Choose a prime $\sqrt X<p\le X$
and two nontrivial even characters $\chi,\chi'$ modulo $p$.
Take $Y$ large enough that these primes are outside the fixed
exceptional primes, those ramifying in all the data and the
one below $v_0$. Twist the preceding quotient further by $\chi$
and divide by the one with $\chi'$ in its place. Write $H$
for the logarithmic derivative. Then
\[
 H(u)=-\overline{H(-\bar u)},\qquad
 H(2+it)=\sum_n a_n(\chi(n)-\chi'(n))n^{-2-it}.
\]

Indeed apply \eqref{logphase} on each source. The two twists
are both trivial at infinity and are both ramified of conductor
one at every place above $p$ by surjectivity of the finite
residue field norms. There each standard factor is one, while
the conductor changes in the same way for the two twists.
The remaining twist factors at rational norm $n$ are exactly
the indicated character values. No constituent can become
a norm power by the new ramification. Thus the numerator and
denominator are entire, with the polynomial strip bounds of
\S\ref{dirichletfamily} and the corresponding derivative bounds.

Fix a sufficiently large absolute constant $A_0$. In
$|\Re u|\le2$, $|\Im u|\le A_0+1$, the number of poles of $H$
is $O_{A_0}(\log X)$. There are horizontal edges at heights
in $[A_0,A_0+1]$ and $[-A_0-1,-A_0]$ on which
$|H|\ll X^{C_{A_0}}$. To check both statements apply the disk
factorization in Proposition~\ref{phasetest} to the product of
the entire numerator and denominator. Use center $2$ with
the absolute Euler lower bound, take radius $A_0+10$ and
factor out zeros up to a radius between $A_0+6$ and $A_0+7$
avoiding boundary zeros. Jensen's bound counts these zeros
with multiplicity by $O_{A_0}(\log X)$. The positive harmonic
bound on the inner rectangle gives for the negative logarithm,
uniformly on the horizontal segment at height $t$, an upper
bound
\[
       O_{A_0}(\log X)+
       \sum_j \log^+\frac{2(A_0+7)}{|t-\Im u_j|},
\]
where $u_j$ are the factored zeros. Integrate over each height
interval to find a segment with bound $O_{A_0}(\log X)$.
The derivative bounds now give the edge assertion. The
vertical edges have uniform bounds by the series and reflection.

\emph{Removing the poles.}
Let $m=\lfloor L/8\rfloor$, put
$v(z)=m^{-1/2}(e^{ijz})_{0\le j<m}$ as a column, and let $P$
be orthogonal projection in $\C^m$ onto the span of $v(-i\rho)$
over all poles $\rho$ in the chosen rectangle. The function
\[
                R(z)=v(\bar z)^*(1-P)v(z)
\]
is entire and vanishes at $-i\rho$ for each such pole.
It satisfies $|R(z)|\le\exp(m|\Im z|)$ by the two vector norms,
and $0\le R(t)\le1$ on the real axis. Therefore
\[
  \int_{-\pi}^{\pi}|1-R(t)|^2\,dt
   \le\int_{-\pi}^{\pi}v(t)^*Pv(t)\,dt
   =2\pi\frac{\rk P}{m}\ll_{A_0}\frac{\log X}{L}.
\]

Fix a smooth function $h_0$ supported in $[-1,1]$ with
$\widehat h_0(\log n_0)=1$, using
$\widehat h(\xi)=\int h(t)e^{-it\xi}\,dt$.
For instance multiply a bump of integral one by $e^{it\log n_0}$.
Define
\[
 K_m(z)=b_m\left(\frac{\sin z}{z}\right)^{2m},
      \qquad \int_\R K_m(t)\,dt=1,\qquad
 h(z)=R(z)\int_\R h_0(t)K_m(z-t)\,dt .
\]
Here $b_m\ll\sqrt m$ by integrating on $|t|\le m^{-1/2}$.
For $j=1,2$ one has $\int|t|^j K_m(t)\,dt\ll m^{-j/2}$.
Indeed on $|t|\le1$ bound the sinc by $e^{-c t^2}$ from
Taylor expansion and compactness, on $1\le|t|\le2$ by a
constant strictly below one, and farther out by $|t|^{-1}$.

In the norm $L^2((1+t^2)\,dt)$, translating $h_0$ by $x$
changes it by $O(|x|+x^2)$ by integrating its derivative.
Average this difference against $K_m$, use $|R|\le1$ on
the real axis, and use the projection bound on the support
of $h_0$. This gives
\begin{equation}\label{maskLtwo}
       \|h-h_0\|_{L^2((1+t^2)\,dt)}\ll_{A_0}\sqrt{\log X/L}.
\end{equation}
The transform $\widehat h$ vanishes outside $[-3m,3m]$.
Indeed $\sin z/z=\tfrac12\int_{-1}^1 e^{itz}\,dt$ gives the
bound $e^{|\Im z|}$, and $|\sin z|\le e^{|\Im z|}$ improves
it for $|z|>1$. Consequently on $\Im z=y$ the integral of
$|h|$ is $O(\sqrt m\, e^{3m|y|})$. Shifting the Fourier
integral arbitrarily far in the direction of decay proves
the support claim, since for $|\Re z|\ge A_0$ we have
\[
 |h(z)|\ll \sqrt m\,e^{3m|\Im z|}
                              (|\Re z|-1)^{-2m}.
\]

\emph{The contour identity.}
Integrate $H(u)h(-iu)$ around the rectangle. All poles of a
logarithmic derivative are simple, so the integral is zero.
The horizontal edges and the tails extending both vertical
edges to infinity contribute $O(e^{-c L})$ for some $c>0$.
Indeed choose $A_0$ first so that $6-2\log(A_0-1)<-2$,
and then $c_0$ small enough to absorb $X^{C_{A_0}}$.
On the right use the series, on the left its negative conjugate
at the same height. Termwise integration is justified by
absolute convergence. The integral of each term against the test function can be
shifted to the real axis.

For example
$\int h(t-2i)n^{-2-it}\,dt=\widehat h(\log n)$
and the conjugate series with $h(t+2i)$ gives
$\widehat h(-\log n)$. Put
\[
   V(t)=\sum_{n\le Y}a_n(\chi(n)-\chi'(n))n^{-it},\qquad
                  F(t)=V(t)+\overline{V(t)} .
\]
Since $3m<L$, the support bound gives
$\int h(t)F(t)\,dt=O(e^{-c L})$ exactly with this truncation.
By \eqref{maskLtwo},
\begin{equation}\label{maskedint}
 \left|\int h_0(t)F(t)\,dt\right|
   \ll_{A_0}\sqrt{\frac{\log X}{L}}
     \|F\|_{L^2(dt/(1+t^2))}+e^{-c L}.
\end{equation}
Here $h_0$ is independent of $p,\chi,\chi'$.

\emph{Averaging.}
Choose $p$ uniformly from the indicated primes, and given $p$
choose $\chi,\chi'$ independently and uniformly from the
nontrivial even characters. We have
$\#\{p\ \text{prime}:\sqrt X<p\le X\}\gg X/\log X$. For $r=\lfloor X/2\rfloor$ use
$\binom{2r}{r}\ge 4^r/(2r+1)$ and note that the power of each
prime dividing the binomial coefficient is at most $2r$.
Indeed each difference of floors in the factorial valuation
is at most one. This gives the lower bound even after deleting
the primes up to $\sqrt X$.

For $1\le n,n'\le Y$, $n\ne n'$, we have
\[
    \left|\mathbb E\,\chi(n)\overline{\chi(n')}\right|
                     \ll L/X+X^{-1/2}.
\]
At fixed $p$ the orthogonality sum for all even characters
vanishes unless $p\mid n-n'$ or $p\mid n+n'$. The principal
character removal contributes $O(1/p)$ and there are
$O(L/\log X)$ possible primes dividing the two nonzero
integers in our interval.

For $\mathbb E\,\chi(n)\chi(n')$ the same bound holds when
$nn'\ne1$, using $nn'\pm1$. In the terms with $\chi'$ paired
against $\overline{\chi(n_0)}$, conditional independence gives
$O(X^{-1/2})$ since eventually $p>n_0+1$.
As $\sum_{n\le Y}|a_n|\le L M(Y)$, our choice of $X$ gives
\[
 \mathbb E\|F\|_{L^2(dt/(1+t^2))}^2\ll S(Y)+o(1),\qquad
 \mathbb E\left(\overline{\chi(n_0)}
           \int h_0(t)F(t)\,dt\right)=a_{n_0}+o(1).
\]
For the first estimate bound the square by a constant times
the two single-character squares. The off-diagonal contribution
is $O((L/X+X^{-1/2})L^2 M(Y)^2)=o(1)$, uniformly before
integration. In the second estimate just the $n_0$ term
of the original $\chi$-sum has a main term. This proves
\eqref{masked} by \eqref{maskedint} and Cauchy--Schwarz
since $a_{n_0}\ne0$.

\emph{Conclusions.}
For any $Z\ge2$ one has $S(Z)\ll(1+\log Z)^2$. To see this
work source by source, away from the fixed bad primes.
For a unitary cusp with traces $b_v(j)$ take the difference
of the logarithms of its incomplete self-pair with its dual
at $1+t$ and $1+2t$. It is $O(1)$ by the simple pole of
Lemma~\ref{pole}, and is
\[
  \sum_{v,j}\frac{|b_v(j)|^2}{j q_v^j}
                 (e^{-t j\log q_v}-e^{-2t j\log q_v}).
\]
Take $t=1/\log Z$ and use $x^2\ll e^{-x}-e^{-2x}$ for
$0\le x\le1$.

This bounds the sum of the squares of the
individual logarithmic derivative coefficients through $Z$,
since $j\ge1$. Cauchy--Schwarz for the bounded number of
contributions at each norm and addition of the bad terms
give the assertion.

For $Z=(2+M(Y))^{2/\delta}$ the tail of $S(Y)$ is bounded by
$M(Y)\sup_{n>Z}(\log n)^2|c_n|\ll1$. Thus
\[
         S(Y)\ll (1+\log(2+M(Y)))^2.
\]
By \eqref{masked}, $L^{1/3}\ll\log(2+L+M(Y))$, giving
\eqref{sparsebound}. Under \eqref{sparseLtwo} the same
argument in \eqref{masked} with bounded $S(Y)$ gives
$L\ll\log(2+L+M(Y))$, proving the power bound.
Finally if $\mathcal M(Y)\ll_\epsilon Y^\epsilon$ for every
$\epsilon>0$, the series $\sum |a_n|^2$ converges. Indeed
on $Z<n\le2Z$ its contribution is
$O_\epsilon((\log Z)^2 Z^{-\delta+\epsilon})$, by the
coefficient bound and $M(2Z)$. Sum over powers of two with
$\epsilon<\delta$. Again \eqref{masked} gives a contradiction.
\end{proof}

In particular, \eqref{gain} implies \eqref{sparseLtwo} since
$m(\log q_v)^2 q_v^{-8\beta m}$ is bounded. In this situation
a subsequence on which $\log(2+\mathcal M(Y))/\log Y$ tends
to zero suffices for rigidity. The exponent $c'$ above can
depend on the discrepancy and the data. The proof does not
show that \eqref{gain} alone implies this subpower estimate.

\subsection{Continuation from determinants of smoothed sums}\label{hankel}
\sectionopening{In this subsection, we show that exponentially small Hankel determinants of a sequence of subexponential growth give a short linear recurrence up to an exponentially small error (Lemma~\ref{recurrence}), that under \eqref{htriv}--\eqref{hdet} one polynomial $p$ makes every $p(e^{-z})D_\alpha(z)$ holomorphic on a common half-plane $\Re z>-\gamma/(2\cdot5^h)$ (Proposition~\ref{common}), and conversely that uniform continuation makes large Hankel determinants small (Lemma~\ref{hconv}). Corollary~\ref{hpair} turns determinant hypotheses for $Z(Ib,\pi;1+z)$ and $Z(Ib,Ib;1+z)$ into the continuation and pole conditions of \S\ref{rigid}; the determinant bounds are studied in \S\S\ref{gridtransfer} and~\ref{flatsection}.}

We next isolate the analytic implication giving the
continuation conditions at the beginning of \S\ref{rigid}, together
with a restatement of the pole condition there. Conversely, uniform
continuation of the mixed functions with polynomial bounds makes the
smoothed sums $S_j$ defined below a linear recurrence up to an
exponentially small error, so large Hankel determinants are small
(Lemma~\ref{hconv}). Hence the determinant hypotheses below
reformulate the continuation conditions, up to the regularity of the
test functions and the values of the constants; they do not reduce them.

\begin{lem}\label{recurrence}
Let $F_j\in\C$, $j\ge0$, satisfy $F_j=O_\epsilon(e^{\epsilon j})$
for each $\epsilon>0$. Write
$D_m(j)=\det(F_{j+a+b})_{0\le a,b<m}$, $D_0=1$.
Suppose $D_h(j)=O(e^{-\gamma j})$ for some $h\ge1$, $\gamma>0$.
There is a polynomial $p$ of degree less than $h$ with $p(0)=1$
such that, putting $F_j=0$ for $j<0$,
\[
 (p*F)_j:=\sum_{k=0}^{\deg p}p_k F_{j-k}
       =O(e^{-(\gamma/5^h)j}),\qquad p(X)=\sum_k p_kX^k.
\]
\end{lem}
\begin{proof}
For $h=1$ take $p=1$. Set $m=h-1\ge1$ and $a_j=D_m(j)$.
If $a_j=O(e^{-\gamma j/5})$, apply induction with exponent
$\gamma/5$. Otherwise we claim $|a_j|\ge e^{-\gamma j/4}$ for
all sufficiently large $j$. The determinant identity
\[
 a_{j-1}a_{j+1}-a_j^2
       =D_{m+1}(j-1)D_{m-1}(j+1)=O(e^{-9\gamma j/10})
\]
follows by eliminating the middle $m-1$ rows and columns. For an
invertible middle block the four corner minors are the entries of
the two by two Schur complement times the middle determinant,
with the two off-diagonal entries carrying the same extra sign.
Taking determinants proves the identity. Polynomial continuity
extends it to singular blocks. The bound uses subexponential growth
of every fixed minor.

If $|a_j|\ge e^{-\gamma j/5}$ eventually there is nothing to prove.
Otherwise there are arbitrarily large upward crossings
$|a_{J-1}|<e^{-\gamma(J-1)/5}$, $|a_J|\ge e^{-\gamma J/5}$,
since the rescaled sequence is unbounded. At such a crossing the
identity forces $a_{J-1}\ne0$ for large $J$. Put
$r_j=a_j/a_{j-1}$. As long as $|a_j|\ge e^{-\gamma j/4}$,
\[
 |r_{j+1}|\ \ge\ |r_j|(1-Ce^{-2\gamma j/5}).
\]
Choose $J$ so large that the product of the last factors for $j\ge J$
exceeds $e^{-\gamma/20}$, possible by summability.
Since $|r_J|\ge e^{-\gamma/5}$, induction gives
$|r_j|\ge e^{-\gamma/4}$ for all $j\ge J$ and maintains the
required lower bound on $|a_j|$.

Now solve for $c^{(j)}=(c_0^{(j)},\ldots,c_{m-1}^{(j)})$ in
\[
 F_{j+b+m}+\sum_{k=0}^{m-1}c_k^{(j)}F_{j+b+k}=0
             \qquad(0\le b<m).
\]
The residual for $b=m$ is $D_{m+1}(j)/a_j$ by column addition,
hence $O(e^{-3\gamma j/4})$. For the system at $j+1$ this is
the only residual. Its inverse matrix is
$O(e^{(\gamma/4+\gamma/20)j})$ entrywise by the cofactor formula,
so $c^{(j+1)}-c^{(j)}=O(e^{-9\gamma j/20})$. The vectors converge
to $c$ with an error of the same order. The first row now gives
$F_{j+m}+\sum_k c_k F_{j+k}=O(e^{-2\gamma j/5})$, using
$F_{j+k}=O(e^{\gamma j/20})$. This proves the lemma with
$p(X)=1+\sum_{k=0}^{m-1}c_k X^{m-k}$.
\end{proof}

Consider a family
$D_\alpha(z)=\sum_{n\ge1}a_{\alpha,n}n^{-z}$ absolutely convergent
for $\Re z>0$, with weights $C_\alpha\ge1$. Let
\[
 S_j(\alpha,\eta)=\sum_{n\ge1}a_{\alpha,n}\eta(\log n-j),
 \qquad \|\eta\|_r=\max_{0\le k\le r}\|\eta^{(k)}\|_\infty .
\]
All test functions are $C^r$ with compact support. The following bounds are
assumptions, with fixed $h\ge1$, $r\ge0$ integral and $\gamma>0$.
For test functions supported in $[-h,h]$ and $j\ge0$ integral suppose
\begin{align}
 |S_j(\alpha,\eta)|&\ll_\epsilon (C_\alpha e^j)^\epsilon
                      \|\eta\|_r\quad(\epsilon>0),\label{htriv}\\
 \left|\det\big(S_{j+b}(\alpha_a,\eta_a)\big)_{0\le a,b<h}\right|
      &\ll e^{-\gamma j}\prod_{a=0}^{h-1} C_{\alpha_a}\|\eta_a\|_r .
      \label{hdet}
\end{align}
In particular the rows may come from different members of the family.

\begin{prop}\label{common}
Under \eqref{htriv}--\eqref{hdet} a single polynomial $p$ with
$p(0)=1$, $\deg p<h$, makes $p(e^{-z})D_\alpha(z)$ holomorphic on
$\Re z>-\gamma/(2\cdot5^h)$ for all $\alpha$. On each closed
vertical strip inside this half-plane it is
$O(C_\alpha(1+|z|)^r)$ with constant independent of $\alpha$.
\end{prop}
\begin{proof}
Index by $i=(\alpha,\eta)$ with $\eta$ supported on $[-1,1]$,
$\|\eta\|_r\le1$. For any absolutely summable $x=(x_i)$ form
$F_j(x)=\sum_i x_i S_j(\alpha,\eta)/C_\alpha$. These are bounded
linear forms on $\ell^1$ by \eqref{htriv}, and $F_j(x)$ grows
subexponentially in $j$. Expanding the Hankel determinant row by
row uses the functions $\eta(\cdot-a)$ in row $a$, all supported on
$[-h,h]$. Absolute convergence and \eqref{hdet} bound its modulus
by a constant times $e^{-\gamma j}\|x\|_1^h$.

Put $\kappa=\gamma/5^h$. By Lemma~\ref{recurrence} the series
$\sum_j F_j(x)X^j$ extends meromorphically to $|X|<e^\kappa$
with at most $h-1$ poles counted with multiplicity. Choose $x_0$
attaining the largest pole count. Every other member has poles
bounded by this same divisor. Otherwise $x_0+t x$ has more poles
for generic $t\in\C$, since cancellation of a leading Laurent
coefficient excludes at most one $t$ per pole. Take $p$ to vanish
at exactly that divisor, normalized at zero. Cauchy's formula on
$|X|=e^{\kappa/2}$ shows
$\sup_j e^{\kappa j/2}|(p*F(x))_j|<\infty$ for each $x$.

This bound is uniform on the unit ball. Indeed the closed sets where
that supremum is at most $m\in\mathbb N$ cover $\ell^1$. One contains
an open ball, for otherwise nested closed balls of positive radii
tending to zero avoiding successive sets give by completeness a point
outside the union. Completeness follows by coordinate limits of a
Cauchy sequence and the norm bound on every finite partial sum.
Subtract the center and rescale to obtain the uniform bound by
linearity. Evaluating on coordinate vectors and scaling gives
\[
 |(p*S(\alpha,\eta))_j|\ll e^{-\kappa j/2}C_\alpha\|\eta\|_r
\]
for test functions supported on $[-1,1]$.

Choose a smooth $\theta$ supported on $[-1,1]$ such that
$\sum_{j\in\Z}\theta(x-j)=1$, by dividing a smooth bump positive on
$(-1,1)$ by the sum of its translates. Use
$\eta_z(x)=\theta(x)e^{-zx}$. For $x=\log n$ no negative translate
index contributes. Absolute convergence for $\Re z>0$ gives
\[
 p(e^{-z})D_\alpha(z)=
       \sum_{j\ge0}e^{-jz}(p*S(\alpha,\eta_z))_j .
\]
Each coefficient at $j$ is a finite sum of entire functions of $z$.
The bound just proved and $\|\eta_z\|_r\ll(1+|z|)^r$ on each
vertical strip give the claimed continuation and estimate.
\end{proof}

It is enough to prove \eqref{hdet} on suitable scales. Suppose
\eqref{htriv} holds, and for every sufficiently large integer $j$
there is a scale $T\ge e^{c j}$, $c>0$ fixed, for which the
determinant is $O(T^{-\epsilon_0})$ when all $C_{\alpha_a}\le T$
and $\|\eta_a\|_r\le1$, with $\epsilon_0>0$ fixed. Homogeneity
gives \eqref{hdet} there with exponent $c\epsilon_0$. If any
weight exceeds $T$, the determinant bound by its expanded terms,
after division by $\prod_a C_{\alpha_a}\|\eta_a\|_r$, is
\[
 \ll_\epsilon \exp\big((h\epsilon-c(1-\epsilon))j\big).
\]
Take $\epsilon=c/(2(h+c))$, and handle the initial finite range by
\eqref{htriv}. The zero function gives a zero row. For example, if good
scales have $\log T\in[x,2x]$ for every large $x$ and $X=T^N$,
one can arrange
$\log X/40\le(n_0+1)j\le\log X/20$ for any fixed $N\ge1,n_0\ge0$
by taking $x=20(n_0+1)j/N$. This explains why the range of scales,
as well as the size of a family at one scale, matters.

A partial converse of Proposition~\ref{common} holds.

\begin{lem}\label{hconv}
Let $p$ be a polynomial with $p(0)=1$ and degree $m$, let $A\ge0$
and $\gamma''>0$, and let $r\ge A+2$ and $h\ge m+1$ be integers.
Suppose the $D_\alpha$ satisfy \eqref{htriv} for these $h$ and $r$.
Suppose that for every $\alpha$ the function $p(e^{-z})D_\alpha(z)$
extends holomorphically to a neighborhood of $-\gamma''\le\Re z\le1$
and is $\ll C_\alpha(1+|z|)^A$ there, with constant independent of
$\alpha$. Then \eqref{hdet} holds for these $h,r$ and every
$\gamma<(h-m)\gamma''$.
\end{lem}
\begin{proof}
For a test function $\eta$ supported on $[-h,h]$ put
$H_\eta(w)=\int\eta(t)e^{wt}\,dt$, an entire function. Integration
by parts gives $|w|^k|H_\eta(w)|\le 2he^{h|\Re w|}\|\eta\|_r$ for
$0\le k\le r$, hence
$|H_\eta(w)|\le 2^{r+1}he^{h|\Re w|}\|\eta\|_r(1+|w|)^{-r}$.
Fourier inversion applied to $\eta(t)e^{ct}$ gives, for every
real $c$,
\[
 \eta(x)=\frac1{2\pi i}\int_{(c)}H_\eta(w)e^{-wx}\,dw .
\]
Take $c=1$ and $x=\log n-j$. Since $\sum_n|a_{\alpha,n}|n^{-1}<\infty$
and $r\ge2$, summation and integration may be interchanged:
\[
 S_j(\alpha,\eta)=\frac1{2\pi i}\int_{(1)}H_\eta(w)D_\alpha(w)e^{jw}\,dw
\]
for every integer $j$. Hence, defining $S_j$ by the same series for
all integers $j$,
\[
 \sum_{k=0}^m p_kS_{j-k}(\alpha,\eta)
  =\frac1{2\pi i}\int_{(1)}H_\eta(w)\,p(e^{-w})D_\alpha(w)\,e^{jw}\,dw .
\]
On $-\gamma''\le\Re w\le1$ the function
$H_\eta(w)p(e^{-w})D_\alpha(w)$ is holomorphic and
$\ll C_\alpha\|\eta\|_r(1+|w|)^{A-r}$, uniformly in $\alpha$,
while $|e^{jw}|=e^{j\Re w}$. For fixed $j$ the integrand therefore
tends to zero on horizontal segments, since $A-r\le-2$, and the
contour moves to $\Re w=-\gamma''$, where $|e^{jw}|=e^{-\gamma''j}$.
Hence
\begin{equation}\label{hconvrec}
 \Big|\sum_{k=0}^m p_kS_{j-k}(\alpha,\eta)\Big|
   \ll e^{-\gamma''j}C_\alpha\|\eta\|_r .
\end{equation}

Now let $M=(S_{j+a+b}(\alpha_a,\eta_a))_{0\le a,b<h}$ with $j\ge0$.
For $b=h-1,h-2,\ldots,m$ in this order, replace column $b$ by
$\sum_{k=0}^m p_k$ times column $b-k$. At each step the columns of
index less than $b$ are still the original ones, and the coefficient
of column $b$ itself is $p_0=1$, so the determinant does not change.
Only indices $j+a+b-k\ge j\ge0$ occur. By \eqref{hconvrec} the new
entry in row $a$ and column $b\ge m$ is
$\ll e^{-\gamma''j}C_{\alpha_a}\|\eta_a\|_r$. By \eqref{htriv}, and
since $C_\alpha\ge1$, an entry in a column $b<m$ is
$\ll_\epsilon e^{\epsilon j}C_{\alpha_a}\|\eta_a\|_r$. Every term of
the expansion of the determinant takes one entry from each column,
so
\[
 |\det M|\ll_\epsilon e^{(m\epsilon-(h-m)\gamma'')j}
            \prod_{a=0}^{h-1}C_{\alpha_a}\|\eta_a\|_r .
\]
Choose $\epsilon$ with $m\epsilon<(h-m)\gamma''-\gamma$.
\end{proof}

By Proposition~\ref{common} and Lemma~\ref{hconv}, given
\eqref{htriv}, the estimate \eqref{hdet} for some $h,r,\gamma$ is
equivalent, up to losses in both directions, to a common
continuation, with one polynomial $p$ for all $\alpha$ and bounds
linear in $C_\alpha$ on closed strips. Proposition~\ref{common} gives the strip
$\Re z>-\gamma/(2\cdot5^h)$ with the order $r$ of the test functions, while the
lemma loses two orders of regularity and gives exponents below
$(h-m)\gamma''$. Thus Lemma~\ref{recurrence} and
Proposition~\ref{common} transfer no arithmetic information: a proof
of \eqref{hdet} for a fixed function contains the continuation of
that function.

\begin{cor}\label{hpair}
Put $d=Ib$ again. For each positive rank bound let
$\pi$ run through all unitary cusps over $k$ up to that rank with central
character trivial on the diagonal positive reals. Put
$D_\pi(z)=Z(d,\pi;1+z)$, $D_*(z)=Z(d,d;1+z)$.
Use a common fixed exceptional set for $d$ throughout, and set
the array of $\pi$ to zero also at places where $\pi$ is ramified. Imaginary
norm twists preserve these zero entries. For the self-product of
$\pi$ retain the same zero entries and the same fixed exceptional set.
The following hypotheses give the continuation conditions of
\S\ref{rigid}, and the pole condition in the form of the last clause
of the second hypothesis, which is equivalent to it (see the remark after the proof).
\begin{enumerate}
\item For each rank bound, \eqref{htriv} and \eqref{hdet} hold
for the $D_\pi$ with weights $C_\pi$.
\item For one such bound assume the following implication.
Whenever some nonzero polynomial $p$ makes $p(e^{-z})D_\pi(z)$
holomorphic for every such $\pi$ on a common strip $|\Re z|<a$, $a>0$,
with bound $\ll(C_\pi(1+|z|))^B$, the estimate \eqref{hdet}
holds for $D_*$ alone with weight one. When one can take $p=1$,
assume in addition that for some $h,r,\gamma$ and test functions as in
\eqref{hdet}, allowing repetitions among the functions,
\[
 \left|\prod_{i=1}^h S_j(*,\eta_i)\right|
       \ll e^{-\gamma j}\prod_{i=1}^h\|\eta_i\|_r .
\]
\end{enumerate}
The constants and orders of differentiability may change at each application.
\end{cor}
\begin{proof}
The coefficients for $D_\pi$ are explicit. For $p'=(v,a)$ write
$n_{p'}=q_v^a$ and $u_{p'}=d_v(a)\ol{\pi_v(a)}/(a n_{p'})$.
For $D_*$ replace $\pi$ by $d$. Then
\[
 a_{\pi,n}=\sum_{\prod_{p'}n_{p'}^{m_{p'}}=n}
                 \prod_{p'}\frac{u_{p'}^{m_{p'}}}{m_{p'}!},
\]
summing over finitely supported nonnegative integers. This follows
by absolute convergence of the exponential expansion. In particular
\eqref{htriv} is automatic for $D_*$ by using the absolute series at
$\epsilon>0$ and $n\le e^{j+h}$ in the sum. For $D_\pi$ the same
argument gives \eqref{htriv} if, for every $t>0$,
$\log Z(\pi,\pi;1+t)\ll_t 1+\log C_\pi$. Indeed Cauchy--Schwarz
bounds the logarithm of the absolute majorant at $t$ by
$\sqrt{\log Z(d,d;1+t)\log Z(\pi,\pi;1+t)}$,
which for $t=\epsilon$ is at most $\epsilon\log C_\pi+O_\epsilon(1)$.
This holds for example with
$\log C_\pi=\sup_{0<t\le1} t\log Z(\pi,\pi;1+t)$, finite by
Lemma~\ref{pole} and monotonicity away from one. The determinant
estimate must then hold with those weights.

Apply Proposition~\ref{common} to the mixed family. This gives the
premise of the second hypothesis, and the proposition applied again
gives continuation of $D_*$. Imaginary norm twists translate the
mixed functions vertically and account for all unitary cusps.
If none of the mixed products has a pole on $\Re z=0$, we can
take $p=1$ in that premise. Indeed the zeros of $p(e^{-z})$ form
finitely many progressions of period $2\pi i$. Narrow the strip so
that only zeros on the central line remain. Off small disjoint disks
of fixed radius about those points, the reciprocal is uniformly
bounded by periodicity. Inside the disks use the maximum principle
on each holomorphic $D_\pi$, retaining the polynomial growth bound
since $1+|z|$ is comparable throughout a disk. Now take all the $\eta_i$
equal in the product estimate and extract an $h$-th root.
This gives $|S_j(*,\eta)|\ll e^{-\gamma j/h}\|\eta\|_r$.
The partition of unity proof with polynomial one makes $D_*$
holomorphic at zero. This is exactly the contrapositive of the
required pole implication.
\end{proof}

The determinant and product estimates in Corollary~\ref{hpair}
are the missing arithmetic statements in this approach to
continuation. In particular the second hypothesis asks for
the diagonal estimate in addition to the mixed ones; by
Proposition~\ref{common} and Lemma~\ref{hconv} it is equivalent to
continuation of the diagonal function, up to the regularity of the test functions.
The recurrence lemma alone does not supply the diagonal estimate. The clause for $p=1$
does not give an independent proof of the pole condition. The coefficients of
$D_*$ are nonnegative, so by Landau's theorem the product estimate with
all $\eta_i$ equal holds exactly when $D_*$ is holomorphic on a
neighborhood of $\Re z\ge0$. Conversely the proof shows that $p=1$ is
available exactly when no mixed product has a pole on $\Re z=0$. That
clause is therefore a restatement of the pole implication of
\S\ref{rigid}, and the content of the corollary lies in the continuation.

\section{Determinant bounds on a grid of heights}\label{gridsec}
\sectionopening{In this section, we construct balanced matrices of trace polynomials (Theorem~\ref{balancedmatrix}), select a family member carrying one at all sampled heights (Proposition~\ref{gridpick}), and prove that moment and bias conditions give the determinant bound at one scale (Theorem~\ref{gridfinish}) and, under the geometric expansion, the continuation and pole conditions of \S\ref{rigid} (Corollary~\ref{afterflat}).}

\subsection{Matrices of trace polynomials of bounded length on a grid of heights}\label{gridbalance}
\sectionopening{In this subsection, we work on finite products of the model tori of \S\ref{corrtrace}, compare norms of trace polynomials of bounded length (Lemma~\ref{lengthLp}), construct a Hermitian matrix $P_0$ fixing scaled copies of given vectors of such polynomials, with small entries in $L^1$, and approximate it by a matrix $P$ with polynomial entries of bounded length (Theorem~\ref{balancedmatrix}). We deduce that under the moment bounds \eqref{pickmom} and \eqref{pickgrid} a single good family member carries one such matrix with the required bounds at all sampled heights (Proposition~\ref{gridpick}), which is applied in \S\ref{gridtransfer}.}

We prove a model estimate useful for passing from averages
to a single family member in a determinant bound. The problem
is to estimate a diagonal matrix at many heights while preserving its
action on a specified small collection of vectors. The
construction below uses the two weighted tori directly. It
does not require the diagonal of their ordinary polynomial
projection kernels to be constant.

Take any finite product of the place groups of \S\ref{corrtrace},
with model probability measure $\mu$, and write $E(Y)$ for
the span of the trace monomials of length at most $Y$. Write
$\|\,\|_p$ for the model norms. At one group of norm $q$
write $E_j=\mathcal V_j$ as in Lemma~\ref{liftH}. We have
\begin{equation}\label{torusdimension}
  E_j E_b\subset E_{j+b},\qquad
  \dim E_j\ll(1+j)^c,\qquad
  \|f\|_\infty\ll (1+j)^c\|f\|_2\quad(f\in E_j)
\end{equation}
with constants depending only on $N$. Indeed the Fourier
box and the coefficient bound before the return to traces
in the proof of Lemma~\ref{liftH} give these estimates.
The spaces contain the constants and are conjugation stable.

\begin{lem}\label{lengthLp}
For $Y\ge1$, $f\in E(Y)$ and every $\epsilon>0$,
\[
    \|f\|_\infty\ll Y\|f\|_2,\qquad
    \|f\|_8\ll_\epsilon Y^\epsilon\|f\|_1
\]
uniformly in the finite product. All constants here and
below may depend on $k,N$.
\end{lem}
\begin{proof}
Use orthonormal bases adapted to the local degree filtration
and the tensor basis $(e_a)$ of Lemma~\ref{liftH}, with $\ell_a$
the length of $e_a$. At every point $x$,
\[
  \sum_a\ell_a^{-2}|e_a(x)|^2\le
         \prod_q\left(1+\sum_{j\ge1}C(1+j)^Cq^{-2j}\right)
            \ll_{k,N}1
\]
by \eqref{torusdimension}, where the product indexes place
groups with multiplicities. Cauchy--Schwarz proves the first
assertion.

Let $P_j$ be orthogonal projection to $E_j\ominus E_{j-1}$
with $E_{-1}=0$. For $\delta>0$ the local multiplier
$\sum_{j\ge0}q^{-\delta j}P_j$ maps $a+h$ to $a+g$ for a
constant $a$ and a mean-zero $h$, where $\int g=0$ and
$\|g\|_\infty\le C_\delta q^{-\delta}\|h\|_2$ by
\eqref{torusdimension} and geometric summation. It is an
$L^2$ to $L^8$ contraction for all sufficiently large $q$.
In fact in the expansion of the eighth power the terms
linear in $g,\bar g$ integrate to zero. The remaining terms
other than $|a|^8$ are bounded by
\[
 C\sum_{b=2}^8 |a|^{8-b}(C_\delta q^{-\delta}\|h\|_2)^b
    \le (|a|^2+\|h\|_2^2)^4-|a|^8
\]
when $q$ is large. Bound each odd term by the average
of its neighboring even monomials after taking out the
small factor. The finitely many smaller groups give a
bounded norm. These bounds multiply on tensoring. For two
variables bound the joint $L^8$ norm first by the $L^8_y L^2_x$
norm after applying the second operator alone. Use
$\|G\|_{L^8_y L^2_x}\le\|G\|_{L^2_x L^8_y}$, which follows
from the integral triangle inequality applied to $|G|^2$
in $L^4_y$, and apply the second estimate. Iterate on the
finite product.

The inverse tensor multiplier on $E(Y)$ contributes at most
$Y^\delta$ on $L^2$. Thus $\|f\|_8\ll_\delta
Y^\delta\|f\|_2$. Since $\|f\|_2\le\|f\|_1^{3/7}
\|f\|_8^{4/7}$ by H\"older, take $\delta=3\epsilon/7$.
\end{proof}

\begin{thm}\label{balancedmatrix}
Let $I$ be a nonempty finite set, $Y,Z\ge1$, $\xi>0$ and
$w^1,\ldots,w^D\in E(Y)^I$ with $D\ge1$. There exist
numbers $0\le l_t\le1$ with $\max l_t=1$, a continuous
Hermitian matrix $P_0(x)$ with $0\le P_0(x)\le1$, and a
Hermitian matrix $P(x)$ with entries in $E(Z)$ such that
for each $x$ in the model and each $j$
\[
       P_0(x)(l_t w^j_t(x))_{t\in I}=(l_t w^j_t(x))_{t\in I}.
\]
Moreover for all $t,u\in I$,
\begin{equation}\label{balancedbounds}
   \|(P_0)_{tu}\|_1\ll_\xi DY^\xi/|I|,\qquad
   \|P_{tu}-(P_0)_{tu}\|_2\ll_\xi Z^{-\xi/8}.
\end{equation}
\end{thm}

\begin{proof}
\emph{Local normalization.}
Fix a group of norm $q$ and a finite degree cutoff $L$.
Set $d_j=\dim E_j-\dim E_{j-1}$ and
\[
   a_0=1,\qquad a_j=c_q q^{-\xi j}\ (j>0),\qquad
   S=\sum_{j=0}^L a_jd_j,
\]
where $0<c_q\le1$, equal to $1$ for large $q$, will be
chosen independently of $L$. For a continuous function
$1\le F\le2$ let
\[
     K_j(F)(x)=\sup_{0\ne f\in E_j}
         \frac{|f(x)|^2}{\int |f|^2\,d\mu/F}
\]
using the local measure. Thus $K_j(F)=\sum_a|u_a|^2$ for any
orthonormal basis $(u_a)$ of $E_j$ in $L^2(d\mu/F)$. In particular
$K_j(F)\in E_{2j}$. By \eqref{torusdimension} it is
$O((1+j)^{2c})$. The same bound holds for its Lipschitz
constant as a function of $F$ in the uniform norm, since
$F\le (1+\|F-G\|_\infty)G$ and conversely.

Solve
\begin{equation}\label{reproF}
 F=1+S^{-1}\sum_{j=1}^{L}a_j\big(K_j(F)-K_{j-1}(F)\big).
\end{equation}
Choose $c_q$ so that
$C c_q\sum_{j\ge1}(1+j)^{2c}q^{-\xi j/3}\le1/2$
with $C$ large enough for both preceding bounds on the
differences. This permits $c_q=1$ for large $q$. The
right side maps the interval $1\le F\le2$ into itself,
since the differences are nonnegative. It has Lipschitz
constant at most $1/2$. Its iterates from $1$ therefore
converge uniformly by geometric summation, and the limit
satisfies \eqref{reproF}. Integrating that equation against
$d\mu/F$ gives $\int d\mu/F=1/S$, since each kernel
difference integrates to $d_j$.

Choose an adapted orthonormal basis $e_a$ through degree
$L$ for $d\mu/F$, with degrees $j_a$. Put
\[
  b_a=e_a/\sqrt F,\qquad p_a=a_{j_a}/S,\qquad
  k(x)=(\sqrt{p_a}\,\overline{b_a(x)})_a .
\]
The $b_a$ are orthonormal for $\mu$, and $K_0(F)=S$.
Hence \eqref{reproF} is precisely $\|k(x)\|^2=1$.

\emph{Trace bound.}
Tensor the vectors $k$, probabilities $p_a$ and orthonormal
systems $b_a$, reusing the letters for the products. Let
$S_*$ be the product of the local $S$ and $L_a$ the product
of the local $q^{j_a}$. We have $p_a\le L_a^{-\xi}/S_*$.
Over the finite set of groups put
$S_\infty=\prod_q\sum_{j\ge0}d_j q^{-\xi j}$, finite by
\eqref{torusdimension}. Choose cutoffs large enough that
$S_\infty/S_*\ll_\xi1$. Without $c_q$ we can obtain ratio
at most two, and the finitely many modified groups contribute at
most $\prod_{c_q<1}c_q^{-1}$.

Let $R$ be orthogonal projection onto the span of
$k(x)\otimes w^j(x)$ over all $x,j$ in the tensor product
of the coordinate space of $k$ with $\C^I$. Compress $R$
by the isometry $v\mapsto k(x)\otimes v$, obtaining
$P_0(x)$. Initially $l_t=1$. This gives positivity,
contractivity and the fixing identity. Denote by $R_{aa}$
the diagonal block on $\C^I$ at index $a$. Orthonormality
gives
\[
         \int\tr P_0\,d\mu=\sum_a p_a\tr R_{aa}.
\]
For $V\ge1$, the projection of the range of $R$ onto
the coordinates $L_a\le V$ has dimension at most
$D\dim E(VY)$. Indeed for fixed $j$, all coordinates
of the projected generating vector are functions in
$E(VY)$ divided by the same positive function
$\prod_q\sqrt{F_q}$. Expanding in a basis of $E(VY)$
bounds their vector span. The trace of the compressed
contraction is at most this dimension. Integrating with
$\xi V^{-1-\xi}\,dV$ therefore gives
\begin{align*}
   \int\tr P_0\,d\mu
      &\le S_*^{-1}\sum_a L_a^{-\xi}\tr R_{aa}\\
      &\le D S_*^{-1}\int_1^\infty\dim E(VY)
                    \,\xi V^{-1-\xi}\,dV
       \le D Y^\xi S_\infty/S_*.
\end{align*}
The last inequality follows by expanding the dimension in
all product grades, including those beyond the cutoffs.
A grade of length $B$ contributes its dimension times
$\min(1,(Y/B)^\xi)$.

\emph{Equalizing the diagonal bounds.}
Let $B_0$ be the last upper bound and $\beta=2B_0/|I|$.
Whenever some integrated diagonal entries are greater than
$\beta$, multiply precisely their $l_t$ by $2^{-1/2}$ and
recompute $R,P_0$ with the scaled vectors, retaining $k$.
The trace bound still holds. For the diagonal contraction
$A$ giving this change, the new projection dominates
$(1\otimes A)R(1\otimes A)$ because the latter is a positive
contraction supported in its range. Thus diagonal masses
do not decrease on unchanged coordinates, and each newly
reduced mass stays above $\beta/2$. Inductively every
coordinate ever reduced has mass greater than $\beta/2$,
so at least one coordinate still has scale one.

If the procedure stops the required bound on the diagonal
holds. Otherwise the scales have limits and a subsequence
of the finite matrices $R$ converges. Take the limiting
compression and erase rows and columns for which the limiting
scale is zero. This operation preserves the fixing identity,
since the limiting scaled vectors are supported on the
remaining coordinates. Every positive limiting scale was
changed only finitely often, so its limiting mass is at most
$\beta$. Some scale is one. Positivity gives
$|(P_0)_{tu}|^2\le (P_0)_{tt}(P_0)_{uu}$, so the integral
Cauchy--Schwarz inequality gives the first bound of
\eqref{balancedbounds}.

\emph{Truncation.}
Each surviving entry has the form $k(x)^* B k(x)$ for
a contraction $B$. For $g\in L^2(\mu)$ the squared modulus
of its pairing with this function is bounded by
\begin{equation}\label{frameform}
  \sum_{a,b}\sqrt{p_a p_b}
      |\langle g,b_a\overline{b_b}\rangle|^2 .
\end{equation}
Indeed weighted Cauchy--Schwarz gives the additional factor
$\sum_{a,b}\sqrt{p_ap_b}|B_{ab}|^2\le1$, since row and
column squared norms are at most one, $\sum p_a=1$ and
$2\sqrt{p_ap_b}\le p_a+p_b$.

The positive operator of \eqref{frameform} is a tensor product.
Denote a local factor by $K$. Then $K1=1$ by orthonormality
and $\sum_a p_a|b_a|^2=1$. There is a uniformly convergent
expansion
\[
   F^{-1}=\sum_{d\ge0} f_d,\quad f_d\in E_d,\quad
            \sum_d q^{\xi d/3}\|f_d\|_\infty\le2 .
\]
In fact \eqref{reproF} writes $F-1$ as a sum in degrees
$2j$ of weighted norm at most $1/2$ by our choice of $c_q$.
The degrees add under multiplication of the expansions
by \eqref{torusdimension}, so sum the geometric series.
Consequently
\[
 \|P_j(b_a\overline{b_b})\|_2
   \ll (1+j_a)^c(1+j_b)^c
             q^{-\xi(j-j_a-j_b)_+/3}
\]
by expanding $e_a\overline{e_b}/F$ and using
$\|e_a\|_2\le\sqrt2$. In \eqref{frameform} at one place
this gives, for $g=P_j g$,
\[
 \langle Kg,g\rangle\ll_\xi q^{-\xi j/3}\|g\|_2^2 .
\]
Indeed with $l=j_a+j_b$ the exponent from the weights and
the two copies of the bound is at least
$\xi(l/2+2(j-l)_+/3)\ge \xi(j/3+l/6)$, leaving a summable
geometric series with polynomial multiplicities.

Since $K1=1$, the constants have no cross term. On the
other grades apply Cauchy--Schwarz to
$\sum_{j>0}\|K^{1/2}P_jg\|_2$ with weights $q^{-\xi j/24}$.
This gives
\[
       K\le P_0^{\rm deg}
             +C_\xi\sum_{j>0}q^{-7\xi j/24}P_j
       \le C_{\xi,q}\sum_{j\ge0}q^{-\xi j/4}P_j
\]
where $P_0^{\rm deg}$ is projection to constants and
$C_{\xi,q}=1$ at all sufficiently large $q$. The orthogonal
complement of the closure of the degree spaces is killed
by $K$, since $b_a\overline{b_b}$ belongs to that closure
by the expansion just given. The inequalities tensorize
because tensor products of positive operators are positive,
by applying their square roots. Hence \eqref{frameform}
is $O_\xi(Z^{-\xi/4}\|g\|_2^2)$ for $g\perp E(Z)$, by
the tensor description of the length filtration. Project
each entry of $P_0$ orthogonally to $E(Z)$. This gives the
second assertion of \eqref{balancedbounds} by duality,
and Hermitian symmetry by conjugation stability.
\end{proof}

\begin{prop}[Selection at all sampled heights]\label{gridpick}
Let $\mathbb E$ denote summation with nonnegative weights
over a finite family of model points. Let $T$ tend to
infinity and let a specified good set have mass at least
$T^{-\varepsilon/2}$, where $0<\varepsilon\le 1/2000$ and
$m=1/\varepsilon$ is an integer. Write $T^{o(1)}$ for
an upper bound by $O_\lambda(T^\lambda)$ for each
$\lambda>0$. Suppose $|I|\asymp T$ and we have at most
$T^{\varepsilon+o(1)}$ vectors $w^j\in E(T^c)^I$ for
some fixed $c>0$. Fix $C>0$. Let $Z=T^e$ for $e$
sufficiently large in terms of $\varepsilon,c,C$. Suppose
\[
        |\mathbb E g|\ll\|g\|_2 \qquad
           (g\in E((T^c Z)^2)).
\]
For each vector index $j$ and each $t\in I$
let $Q^j_t,H^j_t$ and a bounded number of $U^j_{t,b}$ be
functions at the family members. Assume the uniform bounds
\begin{align}
   \mathbb E|U^j_{t,b}|^{2m}&\le T^{o(1)},&
   \mathbb E|H^j_t|^{2m}&\le T^{-20m\varepsilon+o(1)},&
   \mathbb E|Q^j_t|^{2m}&\le T^{m/10+o(1)},\label{pickmom}
\end{align}
\begin{equation}
 \sum_{t,u\in I}
       |\mathbb E(g_{tu}Q^j_t\overline{Q^j_u})|
      \le T^{8/5+o(1)}
        \quad\big(g_{tu}\in E(Z^4),\ \|g_{tu}\|_2\le1\big).
        \label{pickgrid}
\end{equation}
The polynomials in the last estimate may vary with both
indices. There are a single good member $x$, scales $l_t$
as in Theorem~\ref{balancedmatrix} and one matrix $P$
at that member such that, for every $j,t,b$, writing
$v^j(x)=(l_t w_t^j(x))_t$,
\begin{align}
 \|P\|_{\rm HS}&\le T^{3\varepsilon},&
   |U^j_{t,b}(x)|&\le T^\varepsilon,&
   |H^j_t(x)|&\le T^{-9\varepsilon},&
   |Q^j_t(x)|&\le T,\label{chosenpoint}
\end{align}
\begin{equation}
 \|P\operatorname{diag}(Q^j(x))P\|_{\rm HS}\le T^{-1/10},
 \qquad
 \|(P-1)v^j(x)\|_{\ell^2}
     \le T^{-C}\sup_{x'}\|v^j(x')\|_{\ell^2}.\label{chosenmatrix}
\end{equation}
The supremum ranges over the model. Here
$\|M\|_{\rm HS}=(\sum_{t,u}|M_{tu}|^2)^{1/2}$.
\end{prop}
\begin{proof}
Take $\xi>0$ with $c\xi\le\varepsilon/2$, then
$e$ with $e\xi/8>C+4$. Apply Theorem~\ref{balancedmatrix}
to obtain a polynomial matrix $P$. By \eqref{balancedbounds}
and Lemma~\ref{lengthLp},
\[
         \|P_{tu}\|_8\le T^{-1+2\varepsilon+o(1)}
                       \qquad(t,u\in I).
\]
In fact at fixed $e$ the loss from $L^1$ to $L^8$ can be
taken to be $T^{o(1)}$. Thus
$\mathbb E\|P\|_{\rm HS}^2\ll T^{4\varepsilon+o(1)}$
by applying the short comparison to the squares, and the
mass failing its bound in \eqref{chosenpoint} is
$O(T^{-2\varepsilon+o(1)})$.

For a fixed $j$, expand the expected squared Hilbert--Schmidt
norm of $P\operatorname{diag}(Q^j)P$. At exterior indices
$a,b$ the polynomial multiplying $Q^j_t\overline{Q^j_u}$ is
$P_{at}P_{tb}\overline{P_{au}P_{ub}}$, of length at most
$Z^4$ and $L^2$ norm at most $T^{-4+8\varepsilon+o(1)}$
by H\"older. Thus \eqref{pickgrid} bounds the expectation
by $T^{2-4+8\varepsilon+8/5+o(1)}$. The mass failing the
first bound of \eqref{chosenmatrix} for some $j$ is at most
$T^{-1/5+9\varepsilon+o(1)}$.

Each component of $r^j=(P-1)v^j$ has model norm at most
$O(|I|Z^{-\xi/8}\sup_{x'}\|v^j(x')\|_{\ell^2})$ in $L^2$,
by pointwise fixation for $P_0$. Its length is at most
$T^c Z$. The short comparison for its squared modulus and
Lemma~\ref{lengthLp} thus give
\[
     \mathbb E\|r^j\|_{\ell^2}^2\ll
     T^{3-e\xi/4+o(1)}\sup_{x'}\|v^j(x')\|_{\ell^2}^2.
\]
A zero supremum needs no exceptional set. Otherwise
Chebyshev's inequality gives mass at most
$T^{3-e\xi/4+2C+\varepsilon+o(1)}$ failing the second
bound of \eqref{chosenmatrix} for some $j$. Finally the
three pointwise moment bounds in \eqref{pickmom} give
mass at most $O(T^{-2+o(1)})$ per index triple by Markov's
inequality. There are at most $T^{1+\varepsilon+o(1)}$
such triples. All the exceptional masses together are
$o(T^{-\varepsilon/2})$. This proves simultaneous selection.
\end{proof}

\subsection{From a single member to a determinant}\label{gridtransfer}
\sectionopening{In this subsection, we specify the arrays, cutoffs and functions to which Proposition~\ref{gridpick} is applied, with the shifted coefficients of Lemma~\ref{shiftfactor}, and prove that the growth bound \eqref{gridgrowth} on a good set and the bias condition \eqref{shortbias}, together with the moment conditions of Proposition~\ref{gridpick}, give $|S|\ll T^{-\varepsilon}$ for the determinant \eqref{gridscalar} at one scale (Theorem~\ref{gridfinish}). With the scale argument following Proposition~\ref{common}, this yields the determinant bound \eqref{hdet} of \S\ref{hankel}.}

We now give explicit functions for Proposition~\ref{gridpick}
and prove the deterministic part of the transfer to
\eqref{hdet}. The analytic hypotheses on the good members
are exactly of the kind proved in Proposition~\ref{gooddisk}.
We keep the moment and grid requirements separate.

\topic{Arrays and cutoffs}
Retain the good primes of the family. Use the normalization
\[
 \phi_p=\frac{(Ib)_v(m_p)}{\sqrt{m_p n_p}},\qquad
                p=(v,m_p),\quad n_p=q_v^{m_p},
\]
with zero at additional fixed omissions as in \S\ref{diskapp}.
Use either the coefficient arrays $\psi_i=d_{\pi_i}$ with the same
omissions and zero at primes where $\pi_i$ is ramified, or the
array $\phi$ for every row. They correspond to the products
of Corollary~\ref{hpair}. Hereafter a bar on an index
interchanges the conjugate places, and
\[
 \begin{split}
  a[z]_p&=a_p n_p^{-z},\quad a_p^*=\overline{a_{\bar p}},
       \quad [a,b]=\sum_p a_p b_{\bar p},\quad
          D(a,b)=\exp[a,b],\\
  n_\mu&=\prod_p n_p^{\mu_p},\qquad
  a^\mu=\prod_p a_p^{\mu_p},\qquad \mu!=\prod_p\mu_p!
 \end{split}
\]
for finitely supported indices $\mu$ in nonnegative integers.
The bracket here is bilinear. The involution does the
conjugation in $[a,b^*]$. At a good member $x$ put
\[
  L_x(u)=G_{Ib,x}(u)=\exp\left(\sum_p\phi_p n_p^{-u}
               (x_p+\mu_p^{\,0}/\sqrt{m_p})\right)
               \qquad(\Re u>1),
\]
where $\mu_p^{\,0}$ denotes the centering constant previously
written $\mu_p$ in \S\ref{corrtrace}. Use any positive
integer $C_0$ for which
\begin{equation}\label{gridgrowth}
   |L_x(u)|\ll_{m,N}[X(1+|u|)^N]^{C_0m}
     \qquad(\Re u\ge-m,\ m\ge1)
\end{equation}
holds for the entire continuation, uniformly on good members.
By Proposition~\ref{gooddisk}, $C_0=[k:\Q]\rk(b)[L:k]$
suffices for those satisfying the cyclic comparisons. The
constant $C_0$ in this subsection is separate from the one
in \eqref{largeTV}.

Fix an integer $d\ge0$; it will be the degree of a
polynomial cancelling poles of pair products. Put
\begin{align*}
 a&=2C_0+2,\quad A_1=5(a+1),\quad
       \delta=\frac1{10A_1},\quad\varepsilon=\frac{\delta}{200},
       \quad H=40(a+1)(d+1),\\
 X&=T^N,\quad L_X=\log X,\qquad
       \sigma=\delta/N,\quad\iota=1/\log T,\qquad
       L_X/40\le (d+1)j\le L_X/20 .
\end{align*}
Use $i=1,\ldots,H$ and let $\eta_i$ be supported in $[-H,H]$
with $\|\eta_i\|_r\le1$ for some $r\ge2$; further regularity
is specified where it is used. The scalar to be estimated is
\begin{equation}\label{gridscalar}
   S=\det_{i,\,0\le b<H}
      \left(\sum_{\mu}
        \frac{(\phi\overline{\psi_i})^\mu}{\mu!}
        \eta_i(\log n_\mu-j-b)\right).
\end{equation}
When $d=0$ we also treat the product of the $H$ entries in
column zero. The formula for $a_{\pi,n}$ in the proof of
Corollary~\ref{hpair} identifies these scalars with the
corresponding smoothed sums.

Fix a smooth decreasing function $\eta_0$ equal to one for
arguments at most zero and zero for arguments at least one.
For example take the normalized tail integral of the smooth
function $e^{-1/(t(1-t))}$ on $(0,1)$ extended by zero.
Put $h(t)=1-\eta_0(t)$ and define
\[
 \begin{split}
   c_s(t)&=h(t+1)\eta_0(t-sL_X)\quad(s\ge0),\\
   c_l(t)&=h(t+(2a+3)L_X+1)\eta_0(t-L_X/20),\\
   c_h(t)&=\eta_0(t-aL_X-1)(1-\eta_0(t-L_X/20)).
 \end{split}
\]
The subscripts $l,h$ index low and high frequencies. Use
$\widehat c(z)=\int_\R c(t)e^{zt}\,dt$ and $dz/(2\pi i)$
on upward vertical lines. For compactly supported $C^2$
cutoffs inversion gives $\int_{(\lambda)}\widehat c(z)
e^{-tz}\,dz/(2\pi i)=c(t)$. The same holds for $\eta_0$
if $\lambda>0$, since $\eta_0(t)e^{\lambda t}$ and its
first two derivatives are integrable. Put
$\mathcal K_c\big(\sum_\nu d_\nu e^{-\nu u}\big)
=\sum_\nu c(\nu)d_\nu e^{-\nu u}$.
Equivalently one convolves in the imaginary coordinate with
$\widehat c(i\theta)d\theta/(2\pi)$ using $u+i\theta$.

\topic{The bias}
For this step the only requirements on $\beta_p(x)$,
a function of the model point, are that it vanish for
$n_p\le\sqrt X$ and that for some fixed $C_\beta>0$,
\begin{equation}\label{shortbias}
 \beta_p\in E(T^{C_\beta})\quad(n_p\le X^{A_1}),\qquad
 \sum_{n_p\le X^{A_1}}|\phi_p|\|\beta_p\|_\infty
                 \ll T^{C_\beta}.
\end{equation}
Here and below constants in upper bounds may depend on $N$
while stated exponents such as $C_\beta$ must be chosen before
$N$. All model functions in a given finite calculation may
be taken on a single finite product.

For a formal array $Y$ set
\[
 \begin{split}
  V_x(Y)&=\exp\left(\sum_p(x_p-\beta_p(x))Y_p
                                     -\tfrac12[Y,Y]\right),\\
  F_x(Y)&=\exp\left(\sum_p(\mu_p^{\,0}/\sqrt{m_p}+\beta_p(x))Y_p
                                     +\tfrac12[Y,Y]\right),\\
  U_x(Y)&=V_x(Y)F_x(Y)
        =\exp\left(\sum_p(x_p+\mu_p^{\,0}/\sqrt{m_p})Y_p\right).
 \end{split}
\]
For any of these series put
\[
  [c,G]_x(u)=\sum_\mu c(\log n_\mu)[Y^\mu]G_x(Y)
                       \phi^\mu n_\mu^{-u}.
\]
The brackets on $Y^\mu$ denote coefficient extraction. Write
$f_s=[c_s,F]$, $B_s=[c_s,V]$, $A_s=[c_s,V^{-1}]$, taking
the formal inverse before applying the cutoff. We suppress
$x$ when possible. All three sums are finite.

For $s\le3a+5$ and $\Re u=\sigma$ there is an exponent
$C_s'$ independent of $N$ such that
\begin{equation}\label{cutshort}
 f_s(x,u)\in E(T^{C_s'}),\qquad
 \left|[c_s,\exp\{\textstyle\sum_p
       (\beta_p(x')-\beta_p(x))Y_p\}](u)\right|\ll T^{C_s'}
\end{equation}
for all $x,x'$. Indeed at most $2A_1+2$ bias factors can
occur because each has log-length greater than $L_X/2$.
Apply \eqref{shortbias} and multiply the lengths for the
first assertion, and sum the absolute majorant of the
exponential through that order for the second. We increase
$C_s'$ to work for all these $s$ and denote the result by
$C_{\rm sh}$. For $f_s,A_s,B_s$ a cruder bound $X^{O(1)}$
for the absolute coefficient sums follows by first weighting
each ordinary linear factor by $n_p^{-2}$ and quadratic factor
by $n_p^{-4}$, then removing these weights with an error at most
$(eX^s)^2$. The weighted exponential has bounded absolute
sum since $|\phi_p|,|x_p|\ll1$ and $\sum_p n_p^{-2}<\infty$.
Bias terms are bounded as before.

\topic{A centered kernel}
Write $w=u+v$, $Z_p=\sum_i(\psi_i^*)_p n_p^{-z_i}$ and
$t_p=n_p^{-\alpha'}$ for one further variable $\alpha'$.
For a fixed $e_4>0$ put
\[
  \Theta_p=(1-t_p)(\phi_p n_p^{-w}+Z_p n_p^w).
\]
On $\Re u=\sigma$ take
$\Re v=\iota-\sigma$, $\Re z_i=2\iota$ and
$\Re\alpha'=\iota$. For $c=c_l,c_h$ define
\begin{align}
 W_c&=\widehat c(v)\det(e^{b z_i})_{i,\,0\le b<H}
      \prod_i \big(\widehat{\eta_i}(z_i)e^{jz_i}\big)
       D(\phi,Z)T^{e_4\alpha'}\widehat{\eta_0}(\alpha'),\notag\\
 Q_c(x,u)&=\sum_\mu [Y^\mu]V_x(Y)
       \int W_c\Theta^\mu\,\frac{dv\,d\mathbf z\,d\alpha'}
                                    {(2\pi i)^{H+2}}
        -c(0)S .\label{gridkernel}
\end{align}
Omit the determinant factor in the product case. All
integrals of individual coefficients are absolutely
convergent. Indeed $D(\phi,Z)$ is absolutely majorized by
Cauchy--Schwarz at shift $\iota$, since the squared arrays
are summable after any positive shift by Lemma~\ref{logcond}
and the induction inequality \eqref{weight}. The transforms
are integrable on their lines. The constant term in $Y$
of the integral gives exactly $c(0)S$, by expanding $D$,
the determinant and the product of transforms and using
inversion.

Every nonvanishing coefficient has $\log n_\mu\le A_1 L_X$
for large $T$. In fact expand each $\Theta_p$ first by the
two directions $\phi[w]$ and $Z[-w]$. Let $P_+,P_-$ denote
the sums of log norms assigned to those directions. Inversion
in $v$ requires $P_+-P_-\le aL_X+2$. Inversion in $z_i$
requires nonnegative frequency at most $j+2H$ at that row
including the terms from $D$. Thus
\[
       P_++P_-\le aL_X+2+2H(j+2H)\le A_1 L_X
\]
eventually. This proves finiteness, including for the formal
coefficientwise prescription in \eqref{gridkernel}.

\begin{lem}\label{shiftfactor}
Take $N>4e_4+4$. There are coefficients $R_\rho(x)$,
independent of $u,c$, supported on finitely many real
frequencies satisfying
\[
     -(2a+5/2)L_X\le\rho\le-(a+1/2)L_X,\qquad
                  \sum_\rho |R_\rho(x)|\ll X^{O(1)},
\]
such that
\begin{equation}\label{shiftidentity}
    Q_c(x,u)+c(0)S
       =\sum_\rho R_\rho(x)e^{-\rho u}
                        [c(\cdot+\rho),V]_x(u).
\end{equation}
\end{lem}
\begin{proof}
Factor $V_x(\phi[w])$ out of $D(\phi,Z)V_x(\Theta)$.
With $b_p=x_p-\beta_p(x)$ the remaining exponent is
the sum over $p$ of
\begin{align*}
    &(2t_p-t_p^2)\phi_p Z_{\bar p}
       -t_p b_p\phi_p n_p^{-w}
       +(1-t_p)b_p Z_p n_p^w\\
    &\hspace{5mm}
       +(t_p-t_p^2/2)\phi_p\phi_{\bar p}n_p^{-2w}
       -\tfrac12(1-t_p)^2 Z_pZ_{\bar p}n_p^{2w}.
\end{align*}
This follows by multiplication, interchanging $p,\bar p$
in one of the two cross terms. Write the exponentials in
each of these terms as
$e^{-\rho w-\sum_i z_i m_i-\alpha' B}$, reserving $m_i$
here for log-frequencies. Then
\[
          m_i,B\ge0,\qquad
          0\le\rho+\sum_i m_i\le2B .
\]
Indeed the first term has total frequency in the corresponding variable $\log n_p$
and $B\ge\log n_p$, the second and fourth have positive
$w$-frequency at most $2B$ and no frequency in the corresponding variable, and in
the other terms the negative $w$-frequency balances the
frequency in the corresponding variable. Also each prime power used has
$\log n_p\le\max(B,\max_i m_i)$. These properties persist
on multiplying terms.

After expanding the row determinant, inversion imposes
\[
     |m_i-j-b_i|\le H,\qquad B\le e_4\log T+1
\]
where $b_i$ is the column at row $i$ or zero for the product.
Since $(a+1)L_X\le Hj\le2(a+1)L_X$, the inequalities give
the asserted interval for $\rho$ for all sufficiently large
$T$. Every prime power in this remaining exponential thus
has $\log n_p\le\max(e_4\log T+1,j+2H)\le L_X/2$.
All its bias terms vanish.

To justify the factorization, first restrict every array to
$n_p\le B_*$, so the exponentials can be expanded absolutely
and uniformly in the imaginary variables at fixed $B_*$.
The integral on the left stabilizes as $B_*$ tends to infinity
by the length argument after \eqref{gridkernel}, including
the frequency bound on terms from $D$. On the right the remaining
exponential stabilizes after inversions in the individual variables and in $\alpha'$
since $\sum m_i+B$ is bounded and every elementary term contributes
at least $\log 2$ in this sum. Its coefficients after these
inversions have absolute sum $\ll X^{O(1)}$. Indeed omitting
the now absent biases, weight each elementary term by
$e^{-2(\sum m_i+B)}$, making the sum of absolute values
$O(\sum_p n_p^{-2})$ by the preceding bounds on the frequencies and the
pointwise bounds for the arrays. Exponentiate and remove
the weight with an error $X^{O(1)}$ on the retained terms. The
cutoffs have modulus at most one and the number of column
permutations is fixed. Group by $\rho$. Inversion in $v$
applies $c(\rho+\log n_\mu)$ to the remaining factor
$V_x(\phi[w])$, also a finite prescription, giving
\eqref{shiftidentity}.
\end{proof}

\topic{Two equations at a good member}
We first check an analytic tail estimate. For fixed $M>0$,
take a smooth cutoff $g$ supported in $[(a-1)L_X,A_1 L_X]$
with derivatives bounded by fixed constants of each required
order. For every good member and $\Re u=\sigma$, $|\Im u|\le4T$,
\begin{equation}\label{analyticcut}
            [g,U]_x(u)\ll_M X^{-M}.
\end{equation}
Indeed use Mellin inversion on $\Re z=2$ with integrand
$\widehat g(z)L_x(u+z)$ and move to $\Re z=-m$ for an
integer $m>M$. On this strip \eqref{gridgrowth} gives
$O_m(X^{2C_0m}(1+|\Im z|)^{NC_0m})$. Integrating by parts
through order $NC_0m+2$ both permits the shift and bounds
the final transform by
$O_m(L_X X^{-(a-1)m}(1+|\Im z|)^{-NC_0m-2})$.
Since $a-1=2C_0+1$, this proves \eqref{analyticcut}.
The high derivative order here will apply only to the fixed
transition functions.

Put $y=3a+3$, $y'=y+1$, $Q_l=Q_{c_l}$ and $Q_h=Q_{c_h}$.
We claim that on the same range at a good member,
\begin{align}
    S f_a+\mathcal K_{c_a}\big((Q_l+Q_h)f_y\big)
          &=O_M(X^{-M}), \label{goodcutone}\\
    f_s-\mathcal K_{c_s}\big(A_{s+1}
          \mathcal K_{c_{a-1}}(B_a f_a)\big)
          &=O_M(X^{-M})\qquad (s=y,y').\label{goodcuttwo}
\end{align}
For the first identity sum \eqref{shiftidentity} over the
two cutoffs, multiply by $f_y$ and apply $\mathcal K_{c_a}$.
For frequencies $\lambda,\lambda'\ge0$ from $V,F$,
if $c_a(\rho+\lambda+\lambda')\ne0$, then
\[
   -(2a+3)L_X\le\rho+\lambda\le aL_X+1,\qquad
             \lambda'\le y L_X .
\]
Hence $(c_l+c_h)(\rho+\lambda)c_y(\lambda')=1$.
Since $(c_l+c_h)(0)=1$ and $\mathcal K_{c_a}f_y=f_a$,
the left side of \eqref{goodcutone} is exactly
\[
      \sum_\rho R_\rho(x)e^{-\rho u}
                  [c_a(\cdot+\rho),U]_x(u).
\]
The translated function $c_a(\cdot+\rho)$ has support in the interval for
\eqref{analyticcut}, by Lemma~\ref{shiftfactor}. The
coefficient and exponential losses are fixed powers of $X$,
so \eqref{analyticcut} at increased order suffices.

For the second equation nonnegative frequencies give exactly
\[
  \mathcal K_{c_{a-1}}(B_a f_a)=[c_{a-1},U],\qquad
  f_s=\mathcal K_{c_s}\big(A_{s+1}[c_{s+a},U]\big)
\]
since both inner cutoffs equal one on all terms retained
by the outer cutoff. Expand $A_{s+1}=\sum_\rho d_\rho e^{-\rho u}$.
Their difference as arranged in \eqref{goodcuttwo} becomes
\[
       \sum_\rho d_\rho e^{-\rho u}
       [c_s(\cdot+\rho)(c_{s+a}-c_{a-1}),U]_x(u).
\]
The difference of the two inner cutoffs is supported in
$[(a-1)L_X,(s+a)L_X+1]$, inside the permitted interval.
The bound on the coefficient sum following \eqref{cutshort}
and \eqref{analyticcut} prove the second equation.

\begin{thm}[Determinant criterion at one scale]\label{gridfinish}
Assume \eqref{gridgrowth} on a good set of mass at least
$T^{-\varepsilon/2}$ and \eqref{shortbias}. Take
$C=C_{\rm sh}+3$, and choose $e$ for
Proposition~\ref{gridpick} with this $C$ and $c=C_{\rm sh}$.
Take $N>4e_4+4$, $N\ge10$. Put
\[
 n=\lfloor(\log T)^2\rfloor,\quad I=[T,2T]\cap\Z,\qquad
 u_{tk}=\sigma+i(t+k/n)\quad(t\in I,\ k\in\Z).
\]
For $|k|\le n T^\varepsilon$ use the vectors
$w^k_t=f_y(x,u_{tk})$, and take $Q^k_t=Q_l(x,u_{tk})$,
$H^k_t=Q_h(x,u_{tk})$ and the three functions
$B_a,A_{y+1},A_{y'+1}$ at $u_{tk}$ as the $U$'s
of Proposition~\ref{gridpick}. Assume its short comparison,
\eqref{pickmom} and \eqref{pickgrid}. Then uniformly in the
rows, $|S|\ll T^{-\varepsilon}$.
\end{thm}

\begin{proof}
There are $T^{\varepsilon+o(1)}$ vectors of the required
length by \eqref{cutshort}. Choose a member $x$, scales $l_t$
and $P$ by Proposition~\ref{gridpick}. From now on all
functions are evaluated there unless a different point is
indicated. For any scalar function $f$ write
\[
   \mathbf v(f)(k)=(l_t f(u_{tk}))_{t\in I},\qquad v_s=\mathbf v(f_s).
\]
We will bound the determinant by comparing weighted maxima
of these vectors.

For $B>0$ fixed sufficiently large put
$W(k)=(1+|k|/n)^B$ and
$\|v\|_W=\sup_k \|v(k)\|_{\ell^2}/W(k)$.
For the fixed cutoffs used in \eqref{goodcutone} and
\eqref{goodcuttwo} the sampled multiplier is
\[
     (\kappa_c*v)(k)=\sum_{m\in\Z}\kappa_c(m)v(k+m),
    \qquad \kappa_c(m)=\frac{\widehat c(im/n)}{2\pi n}.
\]
Indeed the Fourier series of $c$ on $[-\pi n,\pi n]$,
extended periodically, gives this identity on exponentials
provided the support and the occurring frequencies lie in
the interior. This holds eventually since all these
frequencies have size $O(L_X)$, by the cutoff definitions
and \eqref{shiftidentity}, and $N$ is fixed. The series
converges absolutely by integration by parts. The series
represents $c$ since its Ces\`aro means convolve
with the normalized squared sums
$|\sum_{l=0}^{m-1}e^{ilt/n}|^2/m$, which have average
one and tend uniformly to zero away from any neighborhood
of zero by geometric summation at fixed $n$.

As $W(k+m)\le W(k)W(m)$ and likewise $W(k-m)\le W(k)W(m)$,
the multiplier contributes at most
\[
     \sum_m|\kappa_c(m)|W(m)\ll_B 1+L_X=T^{o(1)}
\]
in this norm, by integrating by parts more than $B+2$
times and summing. This holds also for $c_y,c_{y'}$ and
for a smooth $\chi$ supported in $(-1/4,1/4)$ with
$\chi(0)=1$.

All scalar functions in the two equations, their displayed
products and translations on the grid, and $S$, have uniform
bounds $T^{O(1)}$ on the full line for fixed $N$. For
$Q_l,Q_h$ this follows from \eqref{shiftidentity} and the
same absolute coefficient bound as for $B_s$, since the
translated cutoff uses only log-lengths $\le A_1 L_X$.
For $S$ apply the row lengths and the absolute exponential
majorant weighted first by $n_p^{-2}$ as for \eqref{cutshort}.
Thus, increasing $B$ after all these exponents, all vectors
formed by these products, also with $P$ or $1-P$ applied,
have weighted size at most $T^{-10}$ outside
$|k|\le nT^\varepsilon$. The same holds for vectors at
any other model point when only the crude bounds are used.
This uses $\|P\|_{\rm HS}\le T^{3\varepsilon}$ and
$W(k)\ge T^{B\varepsilon}$ outside that range. All uses
of the two approximate equations on the bounded grid are
legitimate since there $|\Im u_{tk}|\le3T$.

Set $Z_0=\|v_a\|_W$. The constant coefficient of $f_a$
is one and all other frequencies are at least $\log2$.
Hence $\kappa_\chi*v_a$ equals the constant vector $(l_t)_t$.
At $k=0$ this gives $1\le T^{o(1)}Z_0$, since one $l_t$
is one. In particular $Z_0\ge T^{-o(1)}$ and we can absorb
the $T^{-10}$ tails. Apply \eqref{goodcuttwo} first
multiplying $v_a$ by $B_a$ pointwise, convolving with
$\kappa_{c_{a-1}}$, multiplying by $A_{s+1}$ and convolving
with $\kappa_{c_s}$. Each multiplication contributes at most
$T^\varepsilon$ on the bounded grid by \eqref{chosenpoint},
and its result outside has the crude tail bound just proved.
The equation has error $O(\sqrt{|I|}\,X^{-10})$ on the
grid. Thus
\begin{equation}\label{weightedcompare}
      \|v_y\|_W+\|v_{y'}\|_W\ll
                         T^{2\varepsilon+o(1)} Z_0 .
\end{equation}

To handle the supremum in \eqref{chosenmatrix}, at an
arbitrary model point $x'$ use
\[
   f_y(x',u)=\mathcal K_{c_y}
          \left(E_{x'}(u) f_{y'}(x,u)\right),\qquad
   E_{x'}=[c_{y'},\exp\{\textstyle\sum_p
                  (\beta_p(x')-\beta_p(x))Y_p\}].
\]
This follows by multiplying formal series, as both inner
cutoffs are one where needed. In particular
$\|E_{x'}\|_\infty\ll T^{C_{\rm sh}}$ on the full line
by \eqref{cutshort}. The second inequality of
\eqref{chosenmatrix}, the outside tail estimate and
\eqref{weightedcompare} give
\[
    \|(P-1)v_y\|_W\ll T^{-3+2\varepsilon+o(1)}Z_0.
\]
Here the estimate for the supremum can be used at each
$k$ separately, since the bound in the weighted norm was
uniform in $x'$. Also $v_a=\kappa_{c_a}*v_y$, so the
same bound with an extra $T^{o(1)}$ holds for $(P-1)v_a$.
In particular $\|Pv_a\|_W\ge Z_0/2$.

At each grid index write $D_l,D_h$ for the diagonal
matrices of $Q_l,Q_h$. On the bounded grid use
\[
     P(D_l+D_h)v_y=PD_lPv_y+PD_l(1-P)v_y+PD_hv_y .
\]
By both parts of \eqref{chosenmatrix} and
\eqref{chosenpoint}, the weighted norm of the left side,
including the outside tail, is at most
\[
 \ll \left((T^{-1/10}+T^{-6\varepsilon})
                      T^{2\varepsilon+o(1)}
       + T^{1+3\varepsilon}T^{-3+2\varepsilon+o(1)}\right)Z_0
       +T^{-10}.
\]
Apply the scales and then $P$ to \eqref{goodcutone}.
Both are fixed matrices independent of $k$ and commute
with convolution. In the weighted norm we obtain
\[
     |S|Z_0/2\ll T^{-4\varepsilon+o(1)}Z_0
               + T^{-10+o(1)}
               + T^{3\varepsilon}\sqrt{|I|}\,X^{-10}.
\]
Here outside the bounded grid the first term of the equation,
including $S$, already has the crude tail bound, so we do
not extend the analytic approximation outside its range.
This proves the asserted saving. The lower bound used was
for a vector norm over the grid and required no division
by any individual value of $f_a$.
\end{proof}

For the mixed row weights one may take the ordinary
$C_\pi=C(\pi)$, since Lemma~\ref{logcond} gives the sufficient
condition for \eqref{htriv} in Corollary~\ref{hpair}. By the
scale argument following Proposition~\ref{common},
Theorem~\ref{gridfinish} gives \eqref{hdet} if its hypotheses
are available uniformly for auxiliary cusps of conductor at most $T$
at a fixed sufficiently large $N$ and scales with $\log T$
in every sufficiently large interval $[x,2x]$. The product
case gives the analogous estimate with the same choice
of scales. An arbitrary unbounded sequence, sufficient for
Theorem~\ref{familyrigid}, would need a further argument.

\subsection{Exponential means and estimates on the grid}\label{cutmom}
\sectionopening{In this subsection, we prove that the mean bound \eqref{biasedmean} for biased exponentials, together with bias symmetry, gives the moment bounds \eqref{pickmom} for the functions of Theorem~\ref{gridfinish} (Proposition~\ref{cutmoments}). Using the lattice bound of Lemma~\ref{taillattice}, we also bound one part of the quadratic expression in \eqref{pickgrid} (Proposition~\ref{gridtail}); the remaining part is treated in \S\ref{flatsection}.}

In this subsection we reduce the two statistical hypotheses
of Theorem~\ref{gridfinish} to a mean of biased exponentials
and a comparison for a modified quadratic expression. The
large power saving in \eqref{pickmom} for the high cutoff
will come from its positive lower frequency. A separate
estimate is needed for the low cutoff.

\begin{lem}\label{littlelog}
Fix a rank bound $R$ and put $\vartheta=(R^2+1)^{-1}$.
Let $C(\pi),C(\rho),1+|\Im z|$ be bounded by any fixed
power of $T$. Then for $|\Re z|\ll 1/\log T$ we have
\[
 \left|\left(\frac z{1+z}\right)^{\one_{\pi=\rho}}
                 D_{\pi,\rho}(z)\right|
    +\left|\frac{z}{1+z} A_\pm(\pi;z)\right|
            \le T^{o(1)} .
\]
At every fixed $b>0$,
\begin{equation}\label{littlelogsum}
    \sum_p |d_{\pi,p}|^2 n_p^{-(\log T)^{-b}}
                      =o(\log T).
\end{equation}
This last estimate holds also for $\phi$, its star, and
arrays obtained by deleting entries. All estimates are
uniform for the indicated ranges at fixed power bounds.
\end{lem}
\begin{proof}
For either product $D$ or $A_\pm$ without the pole multiplier,
the function is zero-free for $\Re z>0$. For $D$ this
follows from absolute convergence. For $A_\pm$ use
$A_+(\pi;z)A_-(\pi;z)=D_{\pi,\pi^*}(2z)$ and
Lemma~\ref{asbound}. Choose the holomorphic logarithm in
this half-plane given by the Euler series far to the right.
After a vertical translation of size bounded by a fixed
power of $T$, divide the logarithm by $\log T$. Its real
part is bounded above on every compact subset by
Proposition~\ref{polyedges} and Lemma~\ref{asbound}. It tends
to zero in modulus locally uniformly on $\Re z>3$, by
the absolutely convergent logarithm there.

These statements imply convergence of the
normalized logarithm to zero locally uniformly throughout
$\Re z>0$. On a disk where a holomorphic function $f$ has
$\Re f\le B$, subtract its central value $f_0$ and use
Schwarz's inequality on
$(f-f_0)/(2(B-\Re f_0)-(f-f_0))$, taking $B$ slightly
larger if necessary. Thus a bound at the center gives a
bound on every smaller disk. A finite chain of disks
from the right gives local boundedness. Cauchy's formula
then gives equicontinuity, so from any sequence we can
extract a subsequence converging uniformly on compacta
by taking a diagonal subsequence on countable dense sets
in a compact exhaustion. Its holomorphic limit vanishes
on $\Re z>3$ and hence everywhere in the connected domain.
This proves the uniform assertion by contradiction, allowing
the indices and translations to vary.

For the pole-cleared products use the strip from
$-\vartheta/2$ to fixed $0<\lambda<1$. At height $t_0$
multiply by $e^{(z-it_0)^2}$. The left boundary is bounded
by $T^{C}$ with $C$ independent of $\lambda$ and the right
boundary by $T^{o(1)}$. On either line the tails beyond
$|\Im z-t_0|>T$ are harmless by polynomial growth and
Gaussian decay. Interpolating by the maximum principle
after division by the exponential of the affine interpolation
of the two log bounds gives exponent
$O(\lambda)+o(1)$ on $|\Re z|\ll1/\log T$. Let
$\lambda$ decrease to zero after taking the limit superior.
For \eqref{littlelogsum} use this estimate for the diagonal
product if $b\ge1$, restoring its pole at a logarithmic
contribute $O_b(\log\log T)$ in the logarithm. For $0<b<1$
use monotonicity.

For the induced array, group terms by common norm. At a
retained place one has
\[
  |\phi_{v,m}|^2
    \le [L:k]\sum_{\substack{w\mid v\\f_w\mid m}}
        \frac{|b_w(m/f_w)|^2}{(m/f_w) q_w^{m/f_w}} .
\]
Indeed use the induction formula and weighted
Cauchy--Schwarz, with $\sum f_w=[L:k]$. This is dominated
in the sum by the fixed incomplete diagonal product over
$L$ after taking its logarithm. Its simple pole gives the
assertion. A fixed imaginary twist used in normalizing
$b$ leaves the diagonal unchanged.
\end{proof}

As consequences, for any fixed $B>0$, and any of these
arrays $a$,
\[
    \sum_{n_p\le T^B}|a_p|^2=o(\log T),\qquad
    \sum_p |a_p|^2 n_p^{-2\iota}=o(\log T).
\]
Indeed use \eqref{littlelogsum} with $b=1$. On any fixed
polynomial length range we can also multiply entries by
$n_p^{O(\iota)}$. The same bounds hold for a bounded number
of signed sums of such arrays, with norm intervals and
translations by nonnegative real parts, and with arbitrary
imaginary translations.

\topic{A single mean}
Set $m=1/\varepsilon$, fix an integer $A\ge2mA_1+1$,
and now take $R=2A+1$, increasing $A$ if necessary
to include the rank of the fixed inducing cusp and the representation ranks.
Use $\vartheta=(R^2+1)^{-1}$ and assume $N$ sufficiently
large in terms of these fixed quantities. For an array $a$
let
\[
    \mathcal C_U V_x(a)=
       \sum_\mu \eta_0(\log(n_\mu/U))a^\mu V_{x,\mu},\qquad
       V_{x,\mu}=[Y^\mu]V_x(Y) \quad(U>0).
\]
In addition to \eqref{shortbias}
suppose $\beta_p^*=\beta_p$ on the model. Consider the bound
\begin{equation}\label{biasedmean}
     \left|\mathbb E\,\mathcal C_{X^{A-1}}V_x(a)\right|
                     \le T^{o(1)}
\end{equation}
for every sum of a fixed bounded number of signed translates
of $\phi,\psi_i$ and their stars with nonnegative real
parts of translation, at conductors at most $T$, allowing
restriction to norm intervals. One may take sums with up to
$4m(H+1)$ terms in the following applications. The constants
are uniform in the translates and intervals. The letter $a$
as an array argument of $V$ is distinct from the fixed
integer $a=2C_0+2$.

\begin{lem}\label{integratedcut}
Assume \eqref{biasedmean}. Let $G$ be an integrable scalar
weight, $a(\omega)$ a measurable choice of permitted arrays
and suppose
$\int G(\omega)a(\omega)^\mu\,d\omega=0$
whenever $n_\mu>X^{A-1}$. Then
\[
  \left|\mathbb E\sum_\mu V_{x,\mu}
                   \int G(\omega)a(\omega)^\mu\,d\omega\right|
          \le T^{o(1)}\int |G|.
\]
\end{lem}
\begin{proof}
Insert the cutoff of \eqref{biasedmean}. It equals one on
all nonzero integrated coefficients. The cutoff makes the
sum finite and each fixed monomial in the arrays is bounded,
so interchange summation and integration and apply the
mean bound.
\end{proof}

We now treat products of such integrals. On finitely
many coordinates one has
\begin{equation}\label{multiplyV}
 \prod_{\nu=1}^{j}V_x(a_\nu)
     =\left(\prod_{\nu<\nu'}D(a_\nu,a_{\nu'})\right)
                      V_x\left(\sum_\nu a_\nu\right),\qquad
       V_x(a_1)^{-1}=D(a_1,a_1)V_x(-a_1).
\end{equation}
These follow by expanding the square in the exponent.
Conjugation acts by $a\mapsto a^*$ since the model and
the bias have that symmetry. If before taking products
each integrated monomial of the $\nu$-th array vanishes
beyond length $Y_\nu$, the product formula gives the
bound $\prod_\nu Y_\nu$ for the integrated terms on
the right. Indeed expand all pair contractions and the
remaining monomial in $\sum a_\nu$. A contraction at $p$
uses length $n_p$ on each of its two sides and leaves no
free index. Each surviving free index contributes its own length
on one side, proving the assertion by multiplication.
For this argument use the original weight of each block,
keeping the $D$'s inside a block with that weight. For
$V^{-1}$ the extra internal contraction uses length $n_p^2$
in its sole block, which can only reduce the remaining
length. Equivalently for the latter insert
$\eta_0(\log(n_\mu/Y))$ by inversion on $\Re z=\iota$
before expanding $D(a[z],a[z])$.

All the initial contours below have each array in
$\ell^2$ with squared norm $o(\log T)$ by
Lemma~\ref{littlelog}, uniformly in heights. The series
for each contraction has absolutely summable majorant
$T^{o(1)}$ by Cauchy--Schwarz followed by exponentiation.
Thus for a fixed free coefficient all contractions may
be integrated termwise. To verify equality with the
product, one can first truncate all arrays at a common
norm, including the original $D$'s, and then increase that
norm. The cutoff calculations bound the lengths before
and after the product identically for each truncation.
There are finitely many surviving free indices, and
dominated convergence for those coefficients suffices.
The integrated expression on the right of
\eqref{multiplyV} therefore has mean bounded by
$T^{o(1)}$ times the product of the $L^1$ norms of the
original weights whenever the resulting length is at most
$X^{A-1}$ and the sum of arrays is permitted.

\begin{prop}\label{cutmoments}
Assume \eqref{biasedmean} and the stated bias symmetry. Then
\eqref{pickmom} holds for all the functions specified in
Theorem~\ref{gridfinish}.
\end{prop}
\begin{proof}
For $B_s,A_s$ use inversion of the upper cutoff with scalar
weight $X^{sz}\widehat{\eta_0}(z)$ on $\Re z=\iota$, and
array $\phi[u+z]$, with sign and internal contraction as
in \eqref{multiplyV}. The lower cutoff is one at all
nonnegative frequencies. These weights contribute $T^{o(1)}$ in
$L^1$, since $X^{s\iota}=e^{sN}$ and
$\widehat{\eta_0}(z)=G(z)/z$ with $G$ the transform of
$-\eta_0'$, rapidly decreasing on bounded vertical strips.
The possible loss is $O(1+\log(1/\iota))$ near zero.
Each block has length at most $eX^s$. Thus $2m$ factors,
including conjugates, fit $X^{A-1}$ for large $T$ and
give the first estimate.

For the kernels in \eqref{gridkernel} write the centered
expression as the coefficientwise integral of
$V_x(\Theta)-1$. The same length and product argument
works with any of the blocks replaced by its constant
term. All arrays in the expansion of $\Theta$ are signed
translates on the permitted lines, including for the
conjugated blocks. Each block has length at most
$X^{A_1}$ by the support calculation after
\eqref{gridkernel}. All $L^1$ contributions except the $v$-integral
are $T^{o(1)}$ by the preceding estimates, since
$e^{2\iota j H}=O_N(1)$ and $T^{e_4\iota}=e^{e_4}$.
For large $T$, $\iota-\sigma<0$. The high cutoff is
supported above $L_X/20$, so integrating by parts twice
or bounding directly when the imaginary part is small gives
\[
 \int_\R|\widehat c_h(\iota-\sigma+i t)|\,dt
        \ll (1+L_X)e^{(\iota-\sigma)L_X/20}
        \le T^{-10\varepsilon+o(1)} .
\]
The low cutoff has lower endpoint $-(2a+3)L_X-1$, giving
$T^{(2a+3)\delta+o(1)}\le T^{1/20+o(1)}$ by the same
argument. Take the $2m$ factors and apply
Lemma~\ref{integratedcut} to each term to obtain the other
two estimates of \eqref{pickmom}.
\end{proof}

\topic{The error from truncating the pair factors}
Use two copies of \eqref{gridkernel} for the low cutoff,
conjugating the second. Write
\[
    A_p=(1-n_p^{-\alpha'})\phi_p n_p^{-w},\quad
    B_p=(1-n_p^{-\alpha'})Z_p n_p^w,\qquad
              \Theta=A+B,\quad \Theta'=A'+B',
\]
where the primes on $A',B',\Theta'$ include the star
operation in the second copy. The symbols $A,B$ in this
formula denote arrays. Define
\[
 D_{\le Y}(a,b)=\sum_{n_\mu\le Y}
           \frac{\prod_p(a_p b_{\bar p})^{\mu_p}}{\mu!},
 \quad P_{\rm tr}=\prod_{a'\in(A,B),\,b'\in(A',B')}
                            D_{\le T^e}(a',b'),\quad
     \mathcal T=D(\Theta,\Theta')-P_{\rm tr},
\]
where both choices are counted in each list. For the two
points $u=\sigma+i(t+\omega)$, $u'=\sigma+i(t'+\omega)$,
write $\mathcal T_{tt'}$ when the integration variables of
both kernels are fixed. Take $t,t'\in I$ and
$|\omega|\le T^\varepsilon$.

\begin{lem}\label{taillattice}
For $e$ sufficiently large in terms of the fields, the fixed inducing data
and rank bounds including $H$, independently of $N$,
\[
          \sum_{t,t'\in I}|\mathcal T_{tt'}|
                          \ll T^{3/2+o(1)}
\]
uniformly in the integration variables on the initial lines.
\end{lem}
\begin{proof}
There is a Dirichlet series $F(z)=\sum_n a_n n^{-z}$
with $a_n\ge0$ absolutely convergent for $\Re z>0$ such
that each full pair factor as a function of the grid
indices is of the form
\begin{equation}\label{pairmajor}
       \sum_n d_n n^{-i\tau},\quad
             |d_n|\le a_n n^{-2\iota},\qquad
        \tau=\pm(t-t')\ \text{or}\ \pm(t+t'+2\omega).
\end{equation}
Its truncated version keeps $n\le T^e$. Indeed all
height dependence within each of the four pairings is
through the indicated exponential. The coefficients in
its logarithm are bounded, after grouping by norm and
removing $n^{-2\iota}$, by the sums over $n_p=n$ of
\[
       4(H+1)\left(|\phi_p|^2+
                       \sum_{i=1}^H|\psi_{i,\bar p}|^2\right).
\]
This uses $|1-n_p^{-\alpha'}|\le2$ and Cauchy--Schwarz.
Conjugation permutes all indices over a given norm.
Use the pointwise induction bound in Lemma~\ref{littlelog}
for the first square. Thus take $F$ to be the product of
fixed integral powers of the diagonal functions
$D_{\pi_i,\pi_i}$ for cuspidal arrays and of the incomplete
diagonal function of $b$ over $L$ for each induced array,
with exponents multiplied by $[L:k]$ for the latter.
The diagonal for $b$ may omit only the fixed ramified
primes of $b$ and the field extension, since extra omitted
terms can only reduce the logarithmic majorant. Coefficient
comparison after exponentiation proves \eqref{pairmajor}.

By Proposition~\ref{polyedges} and Lemma~\ref{littlelog}
we have $F(z)=z^{-r_0}G(z)$, where $r_0$ is a fixed integer
and $G$ is holomorphic on a strip $-c\le\Re z\le 1$ with
\[
         |G(z)|\ll T^{C}(1+|z|)^C,\qquad
         \sup_{|z|\le\iota}|G(z)|+F(\iota)\le T^{o(1)} .
\]
Here $c>0,C$ can be fixed before $N$. For the fixed
diagonal over $L$ use the same Rankin--Selberg strip
argument from \cite[\S3.2, (3.5)--(3.11)]{HT}, valid
over that number field. A fixed set of additional deleted
places affects only the constants on the strip by the
local root bounds, or can be omitted from the deletions
in the majorant. No mixed product with $Ib$ is used.

For $n>T^e$ and any fixed $c_1>0$ the Gaussian integral
gives
\[
 \sum_s a_s e^{-c_1 T^2\log^2(s/n)}
  =\frac1{2iT\sqrt{\pi c_1}}
       \int_{(\iota)} F(z)n^z e^{z^2/(4c_1 T^2)}\,dz .
\]
Move to $\Re z=-c$. This line contributes
$O(T^{C'}n^{-c})$ by Gaussian decay and the strip bound.
The residue contributes at most
$T^{-1+o(1)}(1+\log n)^{r_0}$ by Cauchy's formula for
$G$ on radius $\iota$ and the Taylor coefficients of
the other factors through degree $r_0$. Thus for $ce>C'+2$
the whole expression is
$O(T^{-1+o(1)}(1+\log n)^{r_0})$.

For $H_0(t)=\sum_{n>T^e} d_n n^{-it}$ and any set of
unit-spaced real numbers in $[-6T,6T]$,
\[
   \sum_j|H_0(t_j)|^2
     \ll\int_\R e^{-(t/T)^2}
                  (|H_0(t)|^2+|H_0'(t)|^2)\,dt .
\]
To see this, compare each value to all values in the
interval of radius $1/2$ using the fundamental theorem of
calculus, square by Cauchy--Schwarz and average. These
intervals have disjoint interiors and the Gaussian is
bounded below on them. The series and its derivative
converge absolutely because of \eqref{pairmajor}.
Expanding the integral and taking absolute values bounds
it by
\[
  C T\sum_{s,n>T^e}|d_sd_n|(1+\log s)(1+\log n)
                       e^{-T^2\log^2(s/n)/4}.
\]
Apply the preceding Gaussian sum bound in $s$ using
$(1+\log s)s^{-2\iota}\ll\log T$. The remaining factors
of $(1+\log n)^{r_0+1}$ contribute a power of $\log T$ after
using $n^{-\iota}$, leaving $F(\iota)$. The result is
$T^{o(1)}$. Each sum or difference on the grid has
multiplicity $O(T)$, so the double sum of absolute values
of each tail is $O(T^{3/2+o(1)})$ by Cauchy--Schwarz.
Telescoping the product of four factors gives the result,
since every other full or truncated factor is bounded
by $F(\iota)$.
\end{proof}

Let $\mathcal I_{tt'}$ denote the coefficientwise integral
with weight $W_{c_l}$ times the conjugate second weight.
In the following definition a constant function of the
model variable is integrated in the ordinary way. Define
\begin{align}
  R_{tt'}(x)&=\mathcal I_{tt'}\big(\mathcal T_{tt'}
                                   V_x(\Theta+\Theta')\big),\notag\\
  F_{tt'}(x)&= Q_l(x,u)\overline{Q_l(x,u')}-R_{tt'}(x).
                                   \label{flatdef}
\end{align}
By \eqref{multiplyV}, the expression for $F_{tt'}$ inside
$\mathcal I_{tt'}$ is
\[
   P_{\rm tr} V_x(\Theta+\Theta')
          -V_x(\Theta)-V_x(\Theta')+1 .
\]
Both the full and the restricted contractions use positive
length from the original two blocks. The argument following
\eqref{multiplyV} therefore proves these identities for
finite integrated sums, even with the restriction on the
contraction indices.

\begin{prop}\label{gridtail}
Assume \eqref{biasedmean}, bias symmetry, and
$|\mathbb E g|\ll\|g\|_2$ on $E(T^{8e})$. Then uniformly
for any $g_{tt'}\in E(T^{4e})$ with $\|g_{tt'}\|_2\le1$,
\[
      \sum_{t,t'\in I}|\mathbb E(g_{tt'}R_{tt'})|
                 \ll T^{8/5+o(1)} .
\]
In particular it suffices for \eqref{pickgrid} to have
$|\mathbb E(g_{tt'}F_{tt'})|\ll T^{-1}$ for each pair.
\end{prop}
\begin{proof}
Cauchy--Schwarz in the nonnegative arithmetic measure
bounds a summand by
\[
 (\mathbb E|g_{tt'}|^2)^{1/2}
 (\mathbb E|R_{tt'}|^2)^{1/2}.
\]
The first factor is $T^{o(1)}$ by short comparison on
the square and Lemma~\ref{lengthLp}.
For the second expand two copies using
\eqref{multiplyV}. The original four blocks bound the
free length by $X^{4A_1}$, since for each choice of the
two tails the contracted indices also consume length.
Keep the two tails intact as scalar weights after this
support calculation. The extra contraction between copies
is $T^{o(1)}$ by Lemma~\ref{littlelog}. Applying
Lemma~\ref{integratedcut} gives
\[
    (\mathbb E|R_{tt'}|^2)^{1/2}
       \le T^{o(1)}\int|\mathcal T_{tt'}|\,
                                    |d\mathcal I_{tt'}|.
\]
The absolute weights are independent of $t,t'$ and have
mass at most $T^{1/10+o(1)}$ by the low cutoff estimate
in Proposition~\ref{cutmoments}. Consequently the last
display gives the asserted exponent $8/5$ after
summation, by Lemma~\ref{taillattice}.
\end{proof}

\subsection{The remaining quadratic expression}\label{flatsection}
\sectionopening{In this subsection, we prove the estimate $|\mathbb E(gF_{tt'})|\ll T^{-1}$ left in Proposition~\ref{gridtail}, assuming the geometric expansion of \S\ref{recovery}, the bias hypotheses of Theorem~\ref{gridfinish} and a pole-clearing condition for the pair functions $D_{\psi,\rho}$ (Proposition~\ref{flatgrid}); the model mean is bounded by Lemma~\ref{generalmodel}. Applying this first to mixed products and then to the induced array gives Corollary~\ref{afterflat}: under items 1 and 2 of Theorem~\ref{familyrigid} and a bias satisfying \eqref{shortbias} and \eqref{biasedmean}, the continuation and pole conditions of \S\ref{rigid} and both analytic hypotheses of \S\ref{analyticinput} hold for $b$.}

We now prove the last estimate required in
Proposition~\ref{gridtail} under the geometric expansion
and a precise pole-clearing condition. The order matters.
The mixed application will use only ordinary pair functions
of bounded-rank indices. Only the second application, with
all arrays induced, will use continuation proved for the
mixed products in the first application.

\begin{lem}\label{generalmodel}
For $|J_p|\le C n_p^{-\eta}$ with $\eta>0$ and $N\eta>1$,
the mean in \eqref{corrmean} exists and for $g\in E(Y)$
satisfies
\[
                |M_g(J)|\ll_{C,\eta,k,N}Y\|g\|_2.
\]
It varies holomorphically with holomorphic arrays in this
region, with uniform convergence of the defining limit on
compact parameter sets.
\end{lem}
\begin{proof}
The local exponential and its partial sums in the exponent
are bounded uniformly on the model by geometric summation
using $|x_p|\le N+1$. At groups where $g=1$, the constant
mean is $1+O(q^{-N\eta})$, uniformly also for finite cutoffs,
by the local Taylor argument in the proof of
Proposition~\ref{corr}. For a tensor basis element with
positive degrees at $s$ groups and unit local norms, the
corresponding local integrals are bounded by a constant
at each of these $s$ groups by Cauchy--Schwarz. Multiplication
gives a bound $C_1 C_2^s$ and convergence as asserted for
each element. For arbitrary $g$ expand as in
Lemma~\ref{liftH}. The sum of $C_2^{2s}$ over basis
elements of length at most $Y$ is $O(Y^2)$ by weighting
with inverse length squared and using the local dimension
bound as in Lemma~\ref{lengthLp}. Apply Cauchy--Schwarz.
\end{proof}

For two arrays $a,b$ write
\[
    D_{a,b}(z)=
           \exp\left(\sum_p a_p\overline{b_p}n_p^{-z}\right)
                             \qquad(\Re z>0).
\]
For a representation $\rho$ as second subscript take $b=d_\rho$
as in \eqref{pairD}, including standard roots at ramified
places. Suppose there is a polynomial $p_0$ of degree $d$
with $p_0(0)=1$ and a fixed $y_0>0$ such that for all coefficient
arrays $\psi$ and all normalized representations $\rho$ of rank
at most $R$,
\begin{equation}\label{rowclearing}
   p_0(e^{-z})D_{\psi,\rho}(z)
       \quad\text{is holomorphic on }|\Re z|<y_0,\qquad
   \ll (T C(\rho)(1+|z|))^b\quad (|\Re z|\le y_0/2)
\end{equation}
with an exponent $b$ independent of $N$. We use this
assumption for arrays of conductor at most $T$ and for
arrays given by the induced array $\phi$ for fixed $b$.

For mixed arrays $\psi=d_\pi$ with the indicated deletions
we may take $p_0(X)=1-X$. This follows from
Proposition~\ref{polyedges} since $(1-e^{-z})/z$ is
regular and bounded on fixed vertical strips about zero.
The additional deletions at the ramified primes of $\pi$
multiply the product by reciprocal local polynomials, of
bounded size per place on a small common strip by
Lemma~\ref{logcond}. There are $O(\log(2T))$ such primes.
For the induced array the mixed conclusion of
Proposition~\ref{common} gives \eqref{rowclearing}, subject
to adjusting omissions. In fact restoring the standard
roots at primes of ramification of $\rho$ where $\phi$
is retained introduces factors $(1-\lambda q^{-1-z})^{-1}$
with $|\lambda|\le q^{1-\delta_0}$ for a fixed $\delta_0>0$.
This follows for $\phi$ from induction of unramified roots
and the strict root bounds for the fixed $b$, and for
$\rho$ from Lemma~\ref{logcond}. Thus after narrowing the
strip each factor is bounded by $(1-2^{-\delta_0/2})^{-1}$.
The number of such places is $O(\log(2C(\rho)))$.
Further fixed deletions or restorations give constants
by the same calculation. Hence neither adjustment changes
the clearing degree. For this second use one must have
the mixed continuation through the rank bound used for
the new spectral indices. We discuss this dependence below.

\begin{prop}\label{flatgrid}
Assume the geometric expansion of \S\ref{recovery} through
rank $R=2A+1$, the bias hypotheses of
Theorem~\ref{gridfinish} including conjugation symmetry,
and \eqref{rowclearing}. Keep $C_\beta,e$ fixed. For
$e_4$ sufficiently large, then $N$ sufficiently large
and the two lines in the geometric hypothesis sufficiently
far to the right, one has
\[
          |\mathbb E(g F_{tt'})|\ll T^{-1}
                \quad(g\in E(T^{4e}),\quad \|g\|_2\le1)
\]
for the grid of Theorem~\ref{gridfinish}. Here one takes
sufficiently many bounded derivatives of the test functions in the rows,
with a fixed finite order.
\end{prop}
\begin{proof}
Write $\mathcal S=gF_{tt'}$ in this proof. Each of the two integrated blocks has length at
most $X^{A_1}$ by the cutoff argument. Each bias insertion
replaces an index of length greater than $\sqrt X$ by a
polynomial of length $T^{C_\beta}<\sqrt X$. The free trace
indices and all insertions together therefore contribute at most
the original length. Thus $\mathcal S$ has length at most
$T^{4e}X^{2A_1}\le X^A$. Its norm is bounded by a fixed
power of $X$. To check this directly, take absolute
majorants of the finitely many contributing terms in
the exponential expansions. In either block the sum of
log norms of all array occurrences, including contracted
ones, is at most $A_1 L_X$. Also the sum of the row
log norms from $D(\phi,Z)$ is at most $H(j+2H)$. Give each
ordinary occurrence the factor $n_p^{-2}$, with the same
factor for each logarithmic term in $D$. The resulting
absolute exponential sums are bounded by the pointwise
root bounds, $|x_p|\le N+1$ and $\sum n_p^{-2}<\infty$.
For the at most $2A_1$ bias insertions per block use
\eqref{shortbias}, as explained just below. Restoring
the weights contributes $X^{O(1)}$. The model sup norm of $g$
is $O(T^{4e})$ by Lemma~\ref{lengthLp}. Hence the terms of
ranks $>R$ in \eqref{tracesplit} total $O(T^{-1})$ by
\eqref{geotrunc} on taking $M_1$ sufficiently large, since
$(R+1)(N-R-1)>NA$ for large $N$.

For any $0<y\le\vartheta/20$ fixed, formulas
\eqref{smallrecover} and \eqref{recmoment} hold at $y$
with $C_1$ allowed to depend on $y$, independently of $N$.
Indeed in the proof following \eqref{actualmeasure} choose
the number of reserved powers with $\kappa L y$ larger than
the same numerical bound. The simultaneous contour shift
then ends at $y$. The count and the polynomial bounds used
there are unchanged. Thus it remains to bound
$M_{\mathcal S}(J)$ at $J=0$ and at
$J=J_{\boldsymbol\rho}(s)$ with $s_b=y+i t_b$ and
a nonempty list of total rank $r\le R$. The letters $t_b$
in a spectral list are independent of the sampled grid
indices $t,t'$.

\emph{Exact integral with the bias removed from the exponential.}
Use $y=0$ for the empty list. Start each copy on
\[
      \Re w=y+\iota,\qquad
      \Re z_i=2y+2\iota,\qquad
      \Re\alpha'=3y+\iota .
\]
These changes leave each integrated monomial unchanged,
by Mellin inversion with the same cutoffs. The second
copy may be conjugated throughout by using conjugate
spectral variables and the complex conjugates of the test functions in the rows, so that
it too is holomorphic in its own variables.
Define
\[
  B_x(w)=\sum_{\sqrt X<n_p\le X^{A_1}}\phi_p n_p^{-w}\beta_p(x),
        \qquad
  G_{kk'}(x)=
   g(x)\frac{(-B_x(w))^k(-\overline{B_x(w')})^{k'}}{k!\,k'!}.
\]
Here $w'$ denotes the argument before conjugation.
This use of $B_x(w)$ is local to the proof. Then
$M_{\mathcal S}(J)$ equals the sum for $0\le k,k'\le2A_1$
of the two-block integrals with the original scalar weights
on these lines and integrand
\begin{align}
    &P_{\rm tr}D(\Theta+\Theta',J)
                  M_{G_{kk'}}(J+\Theta+\Theta')\notag\\
    &\quad -D(\Theta,J)M_{G_{kk'}}(J+\Theta)
           -D(\Theta',J)M_{G_{kk'}}(J+\Theta')
           +M_{G_{kk'}}(J).                         \label{bracket9}
\end{align}
Here $D(a,b)=\exp[a,b]$ as in \S\ref{gridtransfer}.

To verify the formula, first work with a finite norm
cutoff on all arrays. A term containing a bias has
$\log n_p>L_X/2$. No term of a coefficient array can have that
size, since it contributes $\log n_p$ in its frequency in the corresponding variable,
bounded by $j+2H$. Nor can a term with $n_p^{-\alpha'}$,
by the upper cutoff $e_4\log T+1<L_X/2$ on that frequency.
Thus only the unshifted $\phi[w]$ occurrences can multiply
the bias, and the length bound allows at most $2A_1$.
Expanding that linear exponential gives exactly the
displayed $B_x(w)$ terms. In a one-sided term the extra
powers from the absent side integrate to zero whenever
positive, since they would impose positive $v$-frequency
greater than $L_X/2$ against a cutoff ending at $L_X/20+1$.
The remaining zeroth power gives the original constant
integral on that side. The same reasoning applies to the
last term. Finally multiplication by the exponential of
\eqref{corrmean} gives \eqref{bracket9} by \eqref{multiplyV}
with zero bias.

The passage to all primes is legitimate. On the starting
lines every pairing with $J$ has positive net shift at
least $\iota$ and hence converges absolutely. Each array
in the model arguments is $O(n_p^{-\vartheta/2})$, using
Lemma~\ref{logcond} and the corresponding bound for the
induced array. These inequalities hold also for finite
truncations. The functions $G_{kk'}$ are in
$E(T^{4e+4A_1 C_\beta})$ with norms
$\ll T^{4A_1 C_\beta}$ by \eqref{shortbias}. Use
Lemma~\ref{generalmodel} for uniform bounds and convergence,
and the absolute transform bounds on the initial lines
to pass under the integrals. On the other side of the
identity the polynomial stabilizes by the frequency bounds,
and \eqref{corrmean} converges by the same lemma.

\emph{Empty list.}
The factors $D(\cdot,J)$ are one. At $\alpha'=0$ in the
first block, $\Theta=0$, $P_{\rm tr}=1$ and the four terms
cancel. This removes the pole of
$\widehat{\eta_0}(\alpha')$, the transform of $-\eta_0'$
divided by $\alpha'$. Move just this line to
$\Re\alpha'=-c$ with $0<c<\vartheta/8$ fixed. Throughout
the shift the arguments of the model mean are
$O(n_p^{-\vartheta/2})$. The four truncated contractions
contribute $T^{O(e)}$ by putting the weight $n_p^{-2}$ on
each logarithmic term and then removing it with an error at
most $T^{2e}$ per factor. Here all individual array
entries are bounded and one can include the shift in
that bound. Lemma~\ref{generalmodel} gives $T^{O(1)}$
for the means, with exponent independent of $e_4,N$.
The other initial factors except the two low cutoffs
contribute $T^{o(1)}$ in the integral by
Lemma~\ref{littlelog}. The low cutoffs contribute at most
$T^{1/10+o(1)}$ together. The shift therefore gives
$O(T^{C-ce_4})$ with $C$ chosen before $e_4,N$. This is
$O(T^{-1})$ for sufficiently large $e_4$.

\emph{Nonempty list.}
Fix $0<y<\min(\vartheta/20,y_0/8)$ and let the list
length be $l$. In the two blocks we will reduce the real
parts of most of the $z_i$ to $2\iota$. Throughout this
range the $D(\phi,Z)$ in each original weight still
converges absolutely and is $T^{o(1)}$. In $D(A,J)$
and the corresponding starred factor all net real
shifts are at least $\iota$. The contribution
of row $i$ and index $b$ to $D(B,J)$ in the first block
is
\[
 \frac{D_{\psi_i^*,\rho_b}(z_i-w-s_b)
             D_{\psi_i^*,\rho_b^*}(z_i-w+s_b+\alpha')}
      {D_{\psi_i^*,\rho_b^*}(z_i-w+s_b)
             D_{\psi_i^*,\rho_b}(z_i-w-s_b+\alpha')}.
\]
In the second block replace $\psi_i^*$ by $\psi_i$ and
use the conjugated block variables. This follows from
$[a,b^*]=\sum a_p\bar b_p$, with the minus signs from
$J$ and $1-n_p^{-\alpha'}$.
All arguments except $z_i-w-s_b$ have real part at least
$\iota$, since $\Re\alpha'=3y+\iota$. Every factor
at such an argument and its inverse are bounded by
$(T Q_{\boldsymbol\rho}(t))^{O(1)}$. Indeed
$\sum_p |d_{\rho_b,p}|^2 n_p^{-\iota}=\log
D_{\rho_b,\rho_b}(\iota)\ll\log(2C(\rho_b)/\iota)$ by
Proposition~\ref{polyedges}, and the other arrays satisfy
the analogous estimates by Lemma~\ref{littlelog}.
Apply Cauchy--Schwarz to the logarithm. Thus the only
possible poles in the shift occur in the displayed first
numerator factors.

The identity $D_{\psi^*,\rho}(z)=
\overline{D_{\psi,\rho^*}(\bar z)}$ follows by reindexing.
Use $p_1$ with the coefficients of $p_0$ conjugated in
the first block, and $p_1=p_0$ in the second. In each
block the monic polynomial
\[
       P(x)=\prod_{b=1}^{l}x^d p_1(e^{w+s_b}/x)
\]
has degree $ld$ and works for every row. Its coefficients
are bounded on these contours, since $p_0$ is fixed and
the real parts are bounded. In the Vandermonde determinant
replace the columns $x^b$, $b\ge ld$, by $x^{b-ld}P(x)$,
where $x=e^{z_i}$ in row $i$. The change of basis is
triangular with diagonal one. If $ld\ge H$ no columns are
changed. Expand the determinant and in each term move the
variables $z_i$ whose factors contain $P$ to $\Re z_i=2\iota$. This is allowed by
\eqref{rowclearing}, since $-2y+\iota\le
\Re(z_i-w-s_b)\le\iota$ throughout. In terms of
\eqref{bracket9} with no such pairing the polynomial
creates no singularity. For the product case $d=0$ and
all contours move directly. The factors that stay on the
original line have argument of real part $\iota$ and
are estimated by absolute convergence.

All model arguments remain $O(n_p^{-\vartheta/2})$,
since $\Re(z_i-w)\ge\iota-y$. The bounds for $G_{kk'}$,
the model means and the truncated factors therefore remain
valid. The cleared products are bounded by fixed powers
of $T,Q_{\boldsymbol\rho}(t)$ and of one plus the absolute
imaginary parts of the integration variables. Here the
imaginary parts of $u,u'$ are at most $3T$. These polynomial
factors are integrable with the transforms once the derivative
order for the test functions in the rows is chosen large enough. In detail,
for each row we may use a bound
$O_b((1+|\Im z_i|)^{-b})$ through any required fixed
order $b$ allowed by these functions, since their supports
are fixed. The transforms in $\alpha'$ decay to all orders
on the fixed positive line, with an error $T^{(3y+\iota)e_4}$
per block from the explicit multiplier. For $v$ direct
estimation and repeated integration by parts give
\[
 |\widehat c_l(v)|\ll_j (1+L_X)
       e^{(y+\iota-\sigma)(L_X/20+1)}
                       (1+|\Im v|)^{-j}
\]
once $N$ is so large that $y>\sigma$. These bounds also
make the horizontal integrals vanish in the contour shifts.
The two $v$-transforms together contribute $X^{y/10}T^{o(1)}$,
since $X^\iota=e^N$. At most $ld$ variables per block remain
on the original lines. The factors $e^{jz_i}$ therefore
contribute at most
\[
         O_N(1)e^{4yldj}\le O_N(1)X^{yl/5}.
\]
Altogether there is a fixed $C$ independent of $N$ such
that
\[
 |M_{\mathcal S}(J_{\boldsymbol\rho}(s))|
       \ll T^C Q_{\boldsymbol\rho}(t)^C X^{y(l/5+1/10)}.
\]
Take the moment order in \eqref{recmoment} at least $C$.
As $l\le r$, the accepted error after summation at rank
$r$ is $O(T^{C+C_1}X^{-7y/10})$. Choose $N$ so large that
$7Ny/10>C+C_1+1$, respecting the earlier restrictions.
Summing over the finitely many ranks proves the proposition.
\end{proof}

\begin{cor}\label{afterflat}
Fix the fields of \S\ref{diskapp} and a unitary cusp $b$
over $L$. Assume items 1 and 2 of Theorem~\ref{familyrigid}
for each sufficiently large fixed $h$, with the levels in
item 2 satisfying $\log T\in[x,2x]$ for every sufficiently
large $x$ for each family chosen there. Only the two numbered
hypotheses are assumed, without \eqref{gain}. Assume also that a bias satisfying \eqref{shortbias},
conjugation symmetry and \eqref{biasedmean} is available for
the resulting classes for every fixed $A$ as above, with
its length and size exponent fixed before $N$. Then the
continuation and pole conditions of \S\ref{rigid} hold for
the induced datum. Both analytic hypotheses of \S\ref{analyticinput} follow
for $b$. In applying Theorem~\ref{hilbert} one still needs
its tensor assumptions and the analytic hypotheses for
its auxiliary twists and characters.
\end{cor}
\begin{proof}
Fix first a representation rank bound. Put $d=1$ and take $A$ sufficiently
large. The possibility of \eqref{rowclearing} for mixed products
was checked above. Choose $e$ sufficiently large for both
Theorem~\ref{gridfinish} and Lemma~\ref{taillattice}, then
$e_4$ large for Proposition~\ref{flatgrid}, then $N$ and
the lines as required. As in Theorem~\ref{familyrigid}
the weights are nonnegative and at each of the indicated
levels a class has good mass bounded below. On that class
\eqref{gridgrowth} holds for the good members, and
\eqref{shorttests} suffices for every short comparison used
since $T^{8e}$ and $T^{2(e+C_{\rm sh})}$ are at most
$X^{1/2}$ at large $N$. Proposition~\ref{cutmoments} gives
\eqref{pickmom}, and Propositions~\ref{flatgrid} and
\ref{gridtail} give \eqref{pickgrid}. Apply
Theorem~\ref{gridfinish} and the scale argument to prove
\eqref{hdet} for this rank bound.

There is no rank recursion in the diagonal stage. In the
mixed stage $H=80(a+1)$ independently of the representation rank bound.
Consequently the degree of the polynomial supplied by
Proposition~\ref{common} is less than $80(a+1)$. Choose the
integer $A$ for the diagonal stage to accommodate the fixed
inducing data and every possible degree up to that bound. Prove the
mixed assertion first through representation rank $2A+1$. The strip
and polynomial growth exponent obtained may depend on this
choice. Fix them before choosing the family for the second
stage. Changes in the fixed omitted primes of the two families
are harmless by the local calculation after \eqref{rowclearing}.
Take the resulting polynomial for $p_0$ in the diagonal stage
and repeat the argument to give \eqref{hdet} for the diagonal.
If the mixed products have no pole on the central line,
we may use $p_0=1$ by the disk argument in the proof of
Corollary~\ref{hpair}, and the same proof with the column
product gives its extra product bound. Thus both parts of
Corollary~\ref{hpair} hold.

The argument of \S\ref{rigid} now gives integral pairings
and \eqref{gain} at every zero squared limit. Apply
Theorem~\ref{familyrigid} to pass from such a limit to
weak equality. In particular the induced positive-rank
array cannot have zero squared limit against the empty sum,
and the pole implication supplies a positive cusp pairing.
These are the two asserted analytic conclusions.
\end{proof}

\section{The biased mean and a single nonnegative series}\label{biasedmeansec}
\sectionopening{In this section, we prove that under the geometric expansion of \S\ref{recovery} the bias satisfies \eqref{shortbias} and \eqref{biasedmean} (Theorem~\ref{biasproof}), using zeros of pair functions near the imaginary axis (Proposition~\ref{disjointzeros}) and an expansion over vertices (Proposition~\ref{vertexformula}); hence items 1 and 2 of Theorem~\ref{familyrigid} give both analytic hypotheses of \S\ref{analyticinput} (Corollary~\ref{geomtoanalytic}). We also give a second finite reduction through one Hankel determinant (Proposition~\ref{one}).}

\subsection{Near-edge zeros of the auxiliary pairs}\label{zeropairs}
\sectionopening{In this subsection, we show that for normalized unitary cusps $a,c$ of rank at most $R$ and conductor at most $U=T^b$, each $a$ has at most one zero, counted over all $c$, of the pair functions $F_{ac}$ in the region of Proposition~\ref{disjointzeros} near the imaginary axis. These zeros determine the vertices used in Proposition~\ref{vertexformula}.}

The denominators in \eqref{densityH} require some care
when moving individual contours. We supply the needed
estimates directly. They concern pairs of known cuspidal
indices. In particular no zero estimate for $Ib$ paired
with a cusp is assumed.

Retain $A,R=2A+1,\vartheta=(R^2+1)^{-1}$ from
\S\ref{cutmom}, and write $L_0=\log T$,
$\iota=1/L_0$, $U=T^b$ with fixed $b\ge1$.
Consider all normalized indices $a$ of rank at most $R$
and conductor at most $U$. This finite set is stable under
star. Use the same conjugation-stable deletions as in
\eqref{densityH}, including the standard roots at ramified
places outside the deletion set. Write
\[
     B_z(w)=\frac{w-z}{1+w-z},\quad
     F_{ac}(w)=B_0(w)^{\one_{a=c}}D_{a,c}(w).
\]
Thus $F_{aa}(0)=R_a$,
$D_{a^*,c^*}(w)=D_{c,a}(w)=\overline{D_{a,c}(\bar w)}$.
Use $T^{\pm o(1)}$ for a positive quantity bounded above
by $T^{o(1)}$ whose reciprocal has the same bound.

\begin{prop}\label{disjointzeros}
For all sufficiently large $T$, for each fixed first index
$a$ there is at most one zero, counted with multiplicity
over all second indices $c$, of $F_{ac}$ in
\[
        \Re w\ge-L_0^{-2},\qquad |\Im w|\le40U.
\]
Such a zero $z$ satisfies $-\Re z\gg T^{-C}$ for some
fixed $C$. In the smaller region
$|\Re w|\le L_0^{-3},\ |\Im w|\le20U$, write
\begin{equation}\label{edgefactors}
   D_{a,c}(w)=E_{ac}(w)
           \frac{B_z(w)}{B_0(w)^{\one_{a=c}}}.
\end{equation}
Use the zero of $F_{ac}$ in the first region if it exists,
and replace its factor by one otherwise. Then
$|E_{ac}(w)|=T^{\pm o(1)}$ uniformly, using removable
values.
\end{prop}
\begin{proof}
By absolute convergence and \eqref{edgelower} all the zeros
in question have negative real part. First we record the
following upper bound at $w=x+it$ with $0<x<1/20$ and
$|t|\le 100U$,
\begin{equation}\label{logderGram}
 x\Re\frac{-D_{a,c}'}{D_{a,c}}(w)
 \le\one_{a=c}\frac{x^2}{x^2+t^2}
       -\sum_\zeta\frac{x(x-\Re\zeta)}{|w-\zeta|^2}
       +O(xL_0).
\end{equation}
One may sum over any subset of the zeros of $F_{ac}$ at
distance at most $1/10$ from $it$, with multiplicities.

Indeed center a disk at $3+it$. The supremum of $|F_{ac}|$
out to radius $3.5$ is at most $T^{O(1)}$ by
Proposition~\ref{polyedges}, and the central value has
modulus bounded below by a positive constant by absolute
convergence and the root bounds. In centered coordinates
$z'$ the factor for a zero $\xi$ on a disk of radius $r$ is
\[
        \frac{r(z'-\xi)}{r^2-\bar\xi z'} .
\]
It has modulus one on the boundary and $|\xi|/r$ at the
center. Dividing out the zeros of radius at most $3.3$ on
the disk of radius $3.5$ and applying the maximum principle
at the center shows that there are $O(L_0)$ of them.
Now divide out all internal zeros on a disk of radius
between $3.2$ and $3.3$ with zero-free boundary. The
quotient is zero-free and its logarithm has real part
at most $O(L_0)$ and central real part bounded below.
Choose its central imaginary part in $[-\pi,\pi]$.
The disk estimate in the proof of Lemma~\ref{littlelog}
and Cauchy's formula bound the logarithmic derivative by
$O(L_0)$ out to radius $3.1$. Each denominator in
the removed factors has bounded logarithmic derivative
there. The numerators give the displayed zero terms,
each nonpositive. Restoring the pole multiplier adds the
first term and $O(x)$. This proves \eqref{logderGram}.

Suppose the asserted uniqueness fails on a sequence, with
two zeros of ordinates $t_1,t_2$ and second indices $c_1,c_2$.
Pass to a subsequence on which the logarithms of
$|t_1|,|t_2|,|t_1-t_2|$ divided by $\log L_0$ have limits
in the extended real line, with logarithm of zero taken as
$-\infty$. Choose $1<d<2$ avoiding the negatives of these
three limits and put $x=L_0^{-d}$. Then each distance is
$o(x)$ or has ratio to $x$ tending to infinity.
For the three pairs $(a_i,u_i)=(a,0),(c_1,-t_1),(c_2,-t_2)$
the matrix
\[
        x\Re\frac{-D'_{a_i,a_j}}{D_{a_i,a_j}}
                      (x+i(u_i-u_j))
\]
is positive semidefinite over the reals. Indeed its
quadratic form is the sum of the squared moduli of real
linear combinations of $d_{a_i,p}n_p^{-iu_i}$ weighted
by $x(\log n_p)n_p^{-x}$, by absolute convergence.

Identify pairs with the same index and height distance
$o(x)$, retaining a principal submatrix with one representative
per class. By \eqref{logderGram} the diagonal entries are
at most $1+o(1)$ and distinct off-diagonals at most $o(1)$.
For each of our zeros subtract another $1+o(1)$ from the
upper bound on the entry from the first pair to the
corresponding second pair, retaining multiplicities.
Indeed $-\Re\zeta\le L_0^{-2}=o(x)$ and the change in the
height difference in question is $o(x)$. If both other pairs
were identified with the first, its diagonal is negative.
If just one was, its diagonal is at most $o(1)$ and its
off-diagonal at most $-1+o(1)$, contradicting the two by
two determinant inequality. If just the other two merge,
the off-diagonal is at most $-2+o(1)$, again impossible.
With three classes, the quadratic form at $(1,1,1)$ is
at most $3-4+o(1)$. This proves uniqueness. The asserted
power lower bound on $-\Re z$ follows by comparing the
value at $i\Im z$ in \eqref{edgelower} with the zero,
using the polynomial derivative bound for $F_{ac}$ from
Cauchy's formula on a fixed small circle.

For \eqref{edgefactors} center a disk at $w_0=2L_0^{-3}+i\Im w$
with radius between $L_0^{-2}/3$ and $L_0^{-2}/2$, chosen
so that its boundary stays at distance $\gg L_0^{-2}$
from the possible zero. This is possible by taking one
of the endpoints of the radius interval. On this disk
$E_{ac}$ is holomorphic and zero-free and its maximum
modulus is $T^{o(1)}$ by Lemma~\ref{littlelog} and the
boundary estimate for $1/B_z$. At the center Cauchy--Schwarz
and \eqref{littlelogsum} at exponent three bound the Euler
logarithm by $o(L_0)$, and the elementary multipliers
contribute $O(\log L_0)$ in the logarithm. Thus the logarithm
of $E_{ac}$, with central imaginary part chosen in
$[-\pi,\pi]$, has central modulus $o(L_0)$ and real part
bounded above by $o(L_0)$ throughout. The same disk
inequality gives modulus $o(L_0)$ on the half disk which
contains $w$. This proves both bounds.
\end{proof}

A zero for $a=c$ is necessarily real by conjugation and
uniqueness. If it is $-\delta$, then
\begin{equation}\label{selfexception}
 R_a=\delta T^{\pm o(1)},\qquad
    |D_{a,a}(it)^{-1}|\le T^{o(1)}
                   \frac{|t|}{|it+\delta|}
          \quad (|t|\le 20U).
\end{equation}
In the absence of such a zero $R_a=T^{\pm o(1)}$.
The distinction will matter in the normalization of
integrals at a single vertex.

\subsection{A finite configuration integral and the bias}\label{biasedcfg}
\sectionopening{In this subsection, we assume the geometric expansion of \S\ref{recovery} through rank $R$, define the weights \eqref{singleweight}, the interaction factors \eqref{interaction} and the bias \eqref{truebias}, and prove that the arithmetic mean $\mathbb E g$ equals the integral of the model means $M_g(J)$ with respect to a measure $\nu$ of polynomially bounded variation up to $O(X^{-A}\|g\|_2)$, with the uniform bound \eqref{smallmoving} (Lemma~\ref{truncatedconfig}). Lemma~\ref{truncatedconfig} is the starting point of the proof of Theorem~\ref{biasproof}.}

Assume the geometric expansion of \S\ref{recovery}
through rank $R$. Continue to write $\mathbb E$ for its
arithmetic functional. Fix $y=\vartheta/20$. For an index
$a$ in the finite set above and $s$ near the positive
imaginary-axis boundary of the strip, set
\begin{align}
  \chi_U(s)&=\pi^{-1/2}\int_{-2U}^{2U}e^{(s-iv)^2}\,dv,\notag\\
  W_a(s)&=\chi_U(s)\epsilon_i(a,s)\gamma_a(s)
        \frac{A_+(a^*;-s) A_-(a;s)}{R_a},\label{singleweight}\\
  P_\alpha(a,s;c,t)
    &=\frac{D_{a^*,c}(\alpha-s-t)\,D_{a,c^*}(\alpha+s+t)}
          {D_{a,c}(\alpha+s-t)\,D_{c,a}(\alpha+t-s)}.
                                                    \label{interaction}
\end{align}
In $\chi_U$, $\pi=3.14159\ldots$. Our configuration functional $\nu$ is integration
over all ordered lists $(a_j,s_j)$ of total rank at most
$R$, including the empty list. For each list of $l$ indices,
take $\Re s_j=\iota$, $|\Im s_j|\le3U$, oriented upwards,
and use the measure
\begin{equation}\label{configmeasure}
  \frac1{l!}\prod_j W_{a_j}(s_j)\frac{ds_j}{2\pi i}
                    \prod_{j<k}P_0(a_j,s_j;a_k,s_k).
\end{equation}
Use mass one for the empty list. Write
$h_+(\xi)=\sum_jd_{a_j}[s_j]$,
$h_-(\xi)=\sum_jd_{a_j^*}[-s_j]$,
$J_\xi=h_-(\xi)-h_+(\xi)$ for a list $\xi$.
The same notation will be used for sublists. We have
$J_{\varnothing}=0$.

\begin{lem}\label{truncatedconfig}
Choose $b$ sufficiently large in terms of $k,A$ and the
constant $\kappa$ in \eqref{smalleps}, then $N$ sufficiently
large and $M_1$ sufficiently large in the geometric hypothesis.
Uniformly on $E(X^A)$,
\begin{equation}\label{cfgcompare}
      \mathbb E g=\nu_\xi M_g(J_\xi)
                     +O(X^{-A}\|g\|_2).
\end{equation}
The variation of $\nu$ is $O(T^{C_\nu})$ for an exponent
independent of $N$. Further, uniformly over the pool of indices $a$, levels
and classes
and $0\le\Re s\le2y$,
\begin{equation}\label{smallmoving}
       |\epsilon_i(a,s)\gamma_a(s)|
                          \ll X^{-(\rk a)\Re s}.
\end{equation}
\end{lem}
\begin{proof}
For \eqref{smallmoving} use the maximum principle on the
strip for $X^{(\rk a)s}\epsilon_i(a,s)\gamma_a(s)$.
On $\Re s=0$ the modulus is one by unitarity and the
gamma formula in Proposition~\ref{epsfamily}. Equivalently
the dual finite products in \eqref{pairfe} are conjugates
on this line, and continuity supplies the values at any
zeros. At $2y$ use \eqref{smalleps}. There is polynomial
growth for each index and level on this strip by the same
proposition. Multiplication by $e^{\delta s^2}$ and passage
to $\delta\downarrow0$ justify the assertion without any
uniform interior growth assumption.

At $\Re s_j=y$ the density is \eqref{actualmeasure} with
$\chi_U$ removed from the singleton factors. Apply
Theorem~\ref{recoverythm} and \eqref{geotrunc}, choosing
$M_1$ large enough to bound the terms with rank $>R$ by
$O(X^{-A}\|g\|_2)$ as in Proposition~\ref{flatgrid}. In
the proof following \eqref{actualmeasure} use half of
the $N$ powers in \eqref{smalleps} to dominate by
$Q^{-B_6-2}$ after accounting for the polynomial factors. Use
the remaining powers on the set with some
$C(a)>U$ or $|\Im s|>U$ to save
$U^{-\kappa Ny/3}$. This absorbs both the required
$X^{-A}$ and the factor $X^{A(y+1/2+\epsilon)}$ of
\eqref{meancontinuationbound} if $b\kappa y/3>
A(3/2+y+\epsilon)$. Also $\chi_U(s)=O(1)$ on the strip
and $\chi_U(s)=1+O(e^{-U^2/2})$ for $|\Im s|\le U$,
by the full Gaussian integral and the omitted tails.
Inserting the cutoffs and restricting the indices therefore
gives an admissible error.

With these indices move the common real part of the full
vertical lines to $\iota$, keeping all differences fixed
as in the proof of Theorem~\ref{recoverythm}. The Gaussian
decay beyond height $2U$ makes the shift absolutely
integrable. The difference denominators are bounded by
fixed powers of $Q$ by \eqref{edgelower}. Sum arguments
stay at distance at least $2\iota$ from zero. The remaining
possible poles in $A_\pm$ are at distance at least
$\iota$. Use \eqref{smallmoving} and the polynomial bounds
in Proposition~\ref{polyedges} and Lemma~\ref{asbound}.
Thus, after restricting to heights $\le3U$ in absolute
value, the omitted integrals are exponentially small.
The same polynomial estimates and the index count give
$\|\nu\|_{\rm TV}\ll T^{C_\nu}$ with exponent chosen before
$N$. Here we may use the edge bounds with field-dependent
omissions only, inserting each further fixed deletion using
the strict local bounds at the edge. For the upper bounds
the fixed extra polynomials contribute only constants on this
strip. This proves \eqref{cfgcompare}.
\end{proof}

Use $V^0_x(a)=\exp(\sum_p a_p x_p-[a,a]/2)$ for the
unbiased series. For two exponents $e_1,e_2$ to be chosen
put $Y=T^{e_1}, Z=T^{e_2}$, with $1<Y\le Z$ and
$eZ<\sqrt X$ for all large $T$, where $e=\exp(1)$ in $eZ$.
Define
\begin{equation}\label{truebias}
    \beta_p(x)=\one_{n_p>\sqrt X}\,
                  \nu_\xi\big(J_{\xi,\bar p}
                              \mathcal C_Z V_x^0(J_\xi)\big).
\end{equation}
This is a polynomial in the model variables of length at
most $eZ$, since a coefficient of index $\mu$ uses traces
of length at most $n_\mu$. We claim that it is invariant
under star and satisfies \eqref{shortbias}.

Indeed the involution $(a,s)\mapsto(a^*,\bar s)$ preserves
the ranges of indices and heights. It conjugates the density
in real coordinates. For the singleton epsilon-gamma product
this follows from \eqref{pairfe}, since
$\overline{L_{\Pi,a}(\bar s)}=L_{\Pi,a^*}(s)$ by conjugate
self-duality and the product over all places, so that the
ratios agree first away from zeros and hence by continuation.
For $A_\pm$ and the interactions this follows from their
defining expansions and continuation, using $R_a=R_{a^*}$.
The same involution sends $J_\xi$ to $J_\xi^*$, so
$\beta_{\bar p}=\overline{\beta_p}$.

For the size bound, $|J_{\xi,p}|\ll n_p^{-\vartheta+\iota}$
and
\[
     |\mathcal C_Z V_x^0(J_\xi)|\ll (eZ)^2 .
\]
Indeed weight the exponential series absolutely by
$n_\mu^{-2}$ and use $\sum_p n_p^{-2}<\infty$.
Moreover
$\sum_{n_p\le X^{A_1}}|\phi_p J_{\xi,\bar p}|
=o(\log T)$ by Lemma~\ref{littlelog} and Cauchy--Schwarz,
since $n_p^\iota\le e^{NA_1}$. This argument bounds the
sum also after taking the supremum in $x$ separately in
each bias. Use the variation bound to obtain
\eqref{shortbias}, for example with $C_\beta=C_\nu+2e_2+2$.

\subsection{Moving paired contours}\label{pairedcontours}
\sectionopening{In this subsection, we select the zeros near the imaginary axis given by Proposition~\ref{disjointzeros}, define vertices as single cusps or oriented pairs of cusps at shifted heights, and prove that the integral with respect to $\nu$ of a symmetric holomorphic function equals, up to $O_M(BX^{-M})$, a sum over ordered lists of vertices with weights $W(V)$ and interaction factors $P_0$ satisfying \eqref{vertexbounds} (Proposition~\ref{vertexformula}). This vertex expansion is used in \S\S\ref{regparts} and~\ref{biasexpansion}.}

Select the zeros $z=-\delta+i\tau$ of $D_{a,c}$ with
$a\ne c$, $0<\delta\le L_0^{-5}$ and $|\tau|\le7U$.
By Proposition~\ref{disjointzeros} and conjugation they
give disjoint unordered pairs. Choose one orientation $a\to c$
for each pair and use the zero of the corresponding
$D_{a,c}$. Put $\lambda=L_0^{-4}$. A vertex $V$ is one
of the following lists, parametrized by a real variable $t$.
\begin{enumerate}
\item A single index $a$ at $s=\iota+it$, displaced to
$s=\iota+\lambda+it$ if $a$ is a terminal index of an
oriented pair. Require $|t|\le3U$. Its weight is $W_a(s)$
and its scale is $\rho(V)=R_a$.
\item The pair $((a,s),(c,s-z))$ for $a\to c$, with
$s=\iota+it$ and $|t|,|t-\tau|\le3U$. Its weight is
\begin{equation}\label{doubleweight}
 W_a(s)W_c(s-z)
     \frac{D_{a^*,c}(-2s+z)D_{a,c^*}(2s-z)}
                         {D_{c,a}(-z)D'_{a,c}(z)}
\end{equation}
and its scale is $\rho(V)=\delta$.
\end{enumerate}
Write $W(V)$ for the weight in either case. Extend
$P_\alpha(V,V')$ by multiplying \eqref{interaction} over
all pairs of members in the two vertices. Always take
removable limits after combining factors. Use the positive
measure $d\Lambda(V)$ which sums over these vertex types
and integrates $dt/\rho(V)$ in their indicated ranges.
This temporary measure is unrelated to the spectral
measures in \S\ref{measurecompare}.

\begin{prop}\label{vertexformula}
Suppose a symmetric function on the lists is holomorphic in
each member on a neighborhood of
$\iota\le\Re s\le\iota+\lambda,\ |\Im s|\le3U$
and bounded there by $B$ for every allowed index list.
Then its integral against $\nu$ equals, up to
$O_M(B X^{-M})$ for each fixed $M$, the following sum.
Take all ordered lists of $l$ vertices, with total rank of
their members at most $R$, apply the function to their
concatenated members and use the measures
\[
     \frac1{l!}\prod_{j=1}^l W(V_j)\frac{dt_j}{2\pi}
                       \prod_{j<k}P_0(V_j,V_k).
\]
The formula holds also with any specified total rank.
We have
\begin{equation}\label{vertexbounds}
 \Lambda(1)+\sup_V\rho(V)^{-1}\ll T^{C},\qquad
 |W(V)|\le T^{o(1)}/\rho(V),\quad
 |P_0(V,V')|\le T^{o(1)}
\end{equation}
with $C$ chosen before $N$. The two numerator products
and the two reciprocal denominator products in
$P_0(V,V')$ separately meet the last bound.
\end{prop}

\begin{proof}
The scale and mass bounds follow from
Propositions~\ref{polyedges} and~\ref{disjointzeros}.
By \eqref{smallmoving} and Lemma~\ref{littlelog}
$|W_a(s)|\le T^{o(1)}/R_a$ in the movement rectangle,
since $|\chi_U|\ll1$ and $|s|\ge\iota$. At a selected
zero there is no self-exception for either index and
\eqref{edgefactors} gives
\[
      R_a,R_c,|D'_{a,c}(z)|=T^{\pm o(1)},\qquad
          |D_{c,a}(-z)|=2\delta T^{\pm o(1)}.
\]
The numerator factors in all these products are bounded by
$T^{o(1)}$ because their arguments have real parts of
absolute value at least $2\iota$ and $O(\iota)$, by
Lemma~\ref{littlelog}. This proves the weight bound.

For the denominators set
\[
    Q(V,V')=\prod_{(a,s)\in V,\,(c,t)\in V'}
                                  D_{a,c}(s-t)^{-1}.
\]
Among distinct singletons an unselected exceptional zero
gives an inverse distance at most $O(L_0^5)$, since both
indices then stay undisplaced and either its height is out
of range or its distance to the axis exceeds $L_0^{-5}$.
A selected pair on final lines has distances at least
$\lambda-\delta$ and $\lambda+\delta$ from the two
zeros. Identical singletons have equal real parts and
\eqref{selfexception} or \eqref{edgefactors} gives the
bound. If two vertex types have no indices in common and
at least one is double, disjointness excludes any exceptional
zero between them.

For a double $V=((a,s),(c,s-z))$, the following table
gives the singular parts in the remaining cases. More
precisely the omitted factors have modulus $T^{\pm o(1)}$
by \eqref{edgefactors}.
\[
\begin{array}{c|cc}
   V'&Q(V,V')&Q(V',V)\\ \hline
  (a,s+u)&u/(u-2\delta)&1\\
  (c,s-z+u)&1&u/(u+2\delta)\\
  ((a,s-u),(c,s-u-z))&u/(u+2\delta)&u/(u-2\delta)
\end{array}
\]
For example in the third row the two diagonal reciprocals
supply $u^2$ and the two distinct indices supply
$1/(u(u-z-\bar z))$. The first two rows follow by retaining
one diagonal and one off-diagonal in each direction.
The normalizing $1+w-z$ factors in the $B$'s give bounded
ratios here, since the imaginary parts relative to each zero
coincide up to sign. In the first and third rows $\Re u=0$.
In the second $\Re u\ge-\delta$ even during the displacement
of $c$. Thus every displayed ratio has modulus at most one.
This proves all estimates on the final contours.

Move each occurrence of a terminal index $c$ to the right
by $\lambda$, one occurrence at a time. For a free initial
index $a$ at $s$ paired with it, the crossed pole in the
variable $s_c$ is $s_c=s-z$. The reverse pole
$s_c=s+\bar z$ lies to the left. There are no other
crossings, by disjointness and the size of the movement,
as equal-index denominators at a terminal index have
no self-exception. The table shows that an already paired
$a$ contributes no further pole. With upward vertical
integrals, moving to the right subtracts residues. The
derivative of $s-s_c$ contributes a second minus sign,
giving the positive sign in \eqref{doubleweight} and
removing one integration factor $1/(2\pi i)$. The
interval for the double is exactly the condition that
the crossed pole be inside the height range.

We justify this contour calculation. For almost all other free heights the crossed poles are
distinct and avoid the endpoints, since coincidences lie
on finitely many affine hyperplanes. Intermediate vertical
integrals have polynomial bounds times $B$. Before the
displacement the two inverse distances for a selected pair
can contribute $\delta^{-2}$, still polynomial. For the horizontal
segments of the moving variable write its height as
$t_\pm=\pm3U$ and its displacement as $0\le v\le\lambda$.
A possible singularity against a free initial index of height
$t_a$ is bounded up to polynomial factors by
\[
    |v-\delta+i(t_\pm+\tau-t_a)|^{-1}
       \le |v-\delta|^{-\eta}|t_\pm+\tau-t_a|^{-1+\eta},
              \qquad \eta=1/(2(R+1)).
\]
The reverse factor has distance at least $\delta$.
Every $t_a$ integrates independently, and the total
exponent on $|v-\delta|$ is at most $R\eta<1$.
All other factors contribute polynomially by the table and
the preceding estimates. Since $\chi_U$ on the moving
endpoint is $O(U e^{-U^2})$, the total horizontal error
is $O_M(BX^{-M})$, including the polynomial numbers of
indices. These bounds justify the successive integrations
and the omission of the null hyperplanes.

Finally, with $m$ original positions and $d$ double residues
there are $m!/(d!(m-2d)!)$ ways of choosing disjoint
directed pairs of positions before assigning compatible indices.
Each choice is obtained once in the fixed order of moves,
since a terminal index can choose only a still free
initial index. The other slots remain single. Symmetry
and division by $m!$ give $\binom{m-d}{d}/(m-d)!$,
exactly the ordered vertex convention. Ranks add under
pairing, as asserted.
\end{proof}

\subsection{A mean square bound for long monomials}\label{longmon}
\sectionopening{In this subsection, we locate the possible pole of the pair functions $D(v[w],v')$ of halves of vertices (Lemma~\ref{halfpole}) and prove the mean square bound \eqref{longineq} for long monomial sums with respect to the vertex measure $\Lambda$ (Proposition~\ref{longgram}). Both results are used in \S\ref{regparts}.}

A half of a vertex will mean one of the arrays $h_+(V)$,
$h_-(V)$ or the star of either, and may be chosen by type.
Each is a sum $\sum d_a[s_a]$ of one or two translated
indices. The following pole calculation will be used twice.

\begin{lem}\label{halfpole}
Let $v,v'$ be halves of vertices $V,V'$. The continuation
of $D(v[w],v')$ has at most one pole, simple, in
$\Re w\ge-\vartheta/2$. Its real part has absolute value
at most $3\iota$, its residue has modulus at most
$T^{o(1)}\rho(V')$, and its ordinate, for fixed types and
first height, varies affinely with slope $1$ or $-1$
in the second height. For fixed $V$ at most eight types
of $V'$ give a possible pole. On $\Re w=-\vartheta/2$
the product is $O(T^C(1+|\Im w|)^C)$ for a fixed $C$
independent of $N$.
\end{lem}
\begin{proof}
For lists representing $v,v'$ replace the second list's
$(b,s_b)$ by $(b^*,-s_b)$. Then the product is
\[
          \prod_{a,b}D_{a,b}(w+s_a-s_b)
\]
with the new second list. This is the expansion of the
bilinear bracket on the far right. Each factor can have
a pole only at an equal-index coincidence. The growth
on the left line follows from Proposition~\ref{polyedges},
since $|\Re s_a|,|\Re s_b|\le\iota+\lambda$ and the
heights are at most $3U$. The same estimates hold on
bounded strips away from the possible poles.

Under the operations $(a,s)\mapsto(a^*,-s)$ and
$(a,s)\mapsto(a^*,\bar s)$ a double still corresponds to
a selected pair of indices. Ordered as $a,c$ with zero
$z=-\delta+i\tau$ of $D_{a,c}$, its parameter difference
$s_a-s_c$ belongs to $\{z,-\bar z\}$. Indeed changing both
indices by star replaces their zero by $\bar z$, negating
the parameters replaces their difference by its negative,
and exchanging the two indices reverses the difference and
conjugates the zero. These observations cover all choices
of the halves, whether or not the initial orientations are
preserved under star.

For two identical singleton indices the residue is $R_a$,
equal to the second scale also after star. For a singleton
and a double sharing an index let $d=w+s_a-s'_a$ for the
common index, ordering the other index second. The
diagonal gives $1/d$ up to a regular factor of size
$T^{\pm o(1)}$ near zero by \eqref{edgefactors}. There
is no self-exception here. The other factor supplies
$d$ or $d+2\delta$ according to the offset. Indeed it is
$d+v-z$ if the double is second with offset $v$, and
$d-t-\bar z$ if the double is first with offset $t$.
The residue, if present, therefore contributes
$O(\delta T^{o(1)})$, sufficient for either second scale
since the singleton has $R_a=T^{\pm o(1)}$.

Two doubles sharing one index share both. For respective
offsets $t,v\in\{z,-\bar z\}$ and the same difference $d$
the singular part is
\[
       \frac{(d+v-z)(d-t-\bar z)}{d(d-t+v)} .
\]
Substituting the four possibilities gives $(d+2\delta)/d$
in three cases and $d/(d-2\delta)$ when $t=-\bar z,v=z$.
At either candidate pole the remaining factors are regular
of size $T^{\pm o(1)}$ by \eqref{edgefactors}, since the
real differences from the relevant diagonal or exceptional
zero are at most $2\delta$ and the imaginary differences
there are zero. This proves the residue and simplicity
claims. The real parts and slopes follow from the possible
diagonal equations. The indices in $V$ and their stars give
at most four indices, each admitting a singleton and at most
one selected pair. This proves the count.
\end{proof}

\begin{prop}\label{longgram}
For $e_1$ sufficiently large in terms of $b,k,R$ and
$N$ sufficiently large after $e_1$, if the coefficients
$g_\mu$ are supported on $Y\le n_\mu\le X^A$ and
$v=v(V)$ is any choice of a half for each vertex type,
\begin{equation}\label{longineq}
 \int\left|\sum_\mu g_\mu \frac{v^\mu}{\sqrt{\mu!}}\right|^2
                              d\Lambda(V)
          \ll T^{o(1)}\sum_\mu |g_\mu|^2 .
\end{equation}
\end{prop}
\begin{proof}
Majorize the interval indicator by
\[
   c(t)=\eta_0(t-\log X^A)-\eta_0(t-\log Y+1),
                \qquad t=\log n_\mu .
\]
Then $c\ge0$, and $c=1$ on $[\log Y,\log X^A]$. Include $\sqrt{c(\log n_\mu)}$ in the operator on
the left, acting first on all multi-indices in the finite
support of this multiplier. Restriction to the specified
range recovers the desired operator. Composing that operator with its adjoint gives
the integral kernel
\[
   \sum_\mu c(\log n_\mu)\frac{v(V)^\mu\overline{v(V')^\mu}}{\mu!}
    =\int_{(2)}D(v(V)[w],v(V')^*)\,G(w)
        \frac{(X^A)^w-(Y/e)^w}{w}\,\frac{dw}{2\pi i},
\]
where $G=\widehat{-\eta_0'}$ is rapidly decreasing on fixed
vertical strips. This follows by the absolutely convergent
expansion at 2. Move to $\Re w=-\vartheta/2$. For fixed
vertices the horizontal integrals tend to zero by the strip
bounds and rapid decrease. The new line contributes
$O(T^C Y^{-\vartheta/2})$ by Lemma~\ref{halfpole}.
Take $e_1$ sufficiently large to absorb the total mass
in \eqref{vertexbounds} with room to spare.

The apparent pole of the multiplier at zero is removable.
At the possible pole $w_0$ of the product, the multiplier
is bounded by $O_{A,N,e_1}(L_0/(1+|\Im w_0|^2))$, since
the difference quotient is the integral of $e^{wt}$
between the two log endpoints and $|\Re w_0|\le3\iota$.
The residue bound in Lemma~\ref{halfpole} cancels the
factor $1/\rho(V')$ in $d\Lambda(V')$. There are at most
eight contributing types, with pole heights of slope
$\pm1$. Thus each row integral of the absolute kernel is
$T^{o(1)}$, and so is each column integral by Hermitian
symmetry. Cauchy--Schwarz against the absolute kernel,
followed by integration of the two bounds, proves the
same operator norm bound on $L^2(d\Lambda)$. Applying
this to the composition with the adjoint proves
\eqref{longineq}.
\end{proof}

The bound is unaffected by replacing $v$ by $-v$,
since this only changes the signs of coefficients of
odd total degree. For later use, for each fixed power
range $n_p\le X^A$ the squared sum of the entries of any
half is $o(\log T)$ by Lemma~\ref{littlelog}, as all
shifts have size $O(\iota)$ in real part. This is also
true after a further translation of nonnegative real part.

\subsection{Replacing interactions by finite sums}\label{regparts}
\sectionopening{In this subsection, we replace the interaction factors $D(v[\alpha],v')$ between vertices and the source exponentials $D(a_0,J_V[\alpha])$ by finite smoothed monomial sums, with mean errors with respect to $\Lambda$ bounded by $T^{o(1)}$ up to a power of $1+|\alpha|$ (Lemmas~\ref{pairreplacement} and~\ref{sourcereplacement}). These replacements are used in the proof of Theorem~\ref{biasproof}.}

Write $v=v(V)$ and $v'=v'(V')$ for two choices of halves.
Let $\alpha=0$ or $3\iota\le\Re\alpha\le9\iota$, with
arbitrary imaginary part in the second case. Put
\[
   D=D(v[\alpha],v'),\qquad
   U_\pm=\sum_\mu \eta_0(\log(n_\mu/Y))
                      \frac{\prod_p(\pm v_p n_p^{-\alpha}
                                    v'_{\bar p})^{\mu_p}}{\mu!}.
\]
For $\alpha=0$ use the meromorphic value. In the applications
we use $D$ only when finite, or use its reciprocal, assigning
zero to that reciprocal at a pole. At a pole define the
clipped difference $\min(1,|D-U_+|)$ to be one. For a fixed
first vertex the exceptional heights in the second variable
have measure zero. The finite sums are
$T^{o(1)}$ on the indicated lines by the squared sum bounds.

\begin{lem}\label{pairreplacement}
With $e_1$ sufficiently large, uniformly in the first
vertex,
\[
 \int\min(1,|D-U_+|)\,d\Lambda(V')
       \ll T^{o(1)}(1+|\alpha|)^C .
\]
The same holds with the vertices interchanged. For the
numerators in $P_0(V,V')$ use $U_+$ as a replacement,
and for reciprocal denominators use $U_-(2-U_-U_+)$.
Make the same replacements in $P_\alpha$ on the positive
lines, writing $\mathcal R_\alpha$ for the product of the
four replacements. Then
\begin{align}
  |P_\alpha|+|\mathcal R_\alpha|&\le T^{o(1)},\notag\\
  \int |P_\alpha(V,V')-\mathcal R_\alpha(V,V')|\,d\Lambda(V')
       &\ll T^{o(1)}(1+|\alpha|)^C .\label{pairLone}
\end{align}
The second assertion also holds in the first variable.
\end{lem}

\begin{proof}
Mellin inversion for $U_+$ has integrand
$D(v[w+\alpha],v')Y^w G(w)/w$ with $G$ as above. Move
the line from 2 to $-\vartheta/2$. The new line contributes
$O(T^C Y^{-\vartheta/2}(1+|\alpha|)^C)$, which suffices
as in Proposition~\ref{longgram}. The residue at zero is
$D$ and the only additional possibility is at $w_0-\alpha$
in the notation of Lemma~\ref{halfpole}. Coincidence with
zero is a null set of second heights, which we may omit.
The additional residue clipped at one is bounded by
\[
   \min\left(1,\frac{K\rho(V')}{|t|(1+t^2)}\right),
       \qquad t=\Im(w_0-\alpha),\qquad 1\le K=T^{o(1)} .
\]
Here $Y^{\Re(w_0-\alpha)}\le e^{3e_1}$. For a possible
second type the integral of this bound divided by its
scale $\rho'$ is
$O(K(1+\max(0,\log(1/\rho'))))$ by splitting at
$\min(1,K\rho')$ and at one. This proves the clipped
bound by \eqref{vertexbounds}. The order of the variables
can be reversed by the symmetry of the bracket.

Indeed, for $h_\pm=h_\pm(V)$, $h_\pm'=h_\pm(V')$,
\[
      P_\alpha(V,V')
        =\frac{D(h_-[\alpha],h_-')D(h_+[\alpha],h_+')}
               {D(h_+[\alpha],h_-')D(h_-[\alpha],h_+')}
\]
by continuation. The actual numerator and reciprocal
denominator factors are bounded by $T^{o(1)}$ at zero
by Proposition~\ref{vertexformula} and on the positive
lines by absolute convergence and Lemma~\ref{littlelog},
as the net shift is then at least $\iota-2\lambda$.
This proves the numerator replacement by the clipped
bound. For a reciprocal write
\[
   D^{-1}-U_-(2-U_-U_+)
        =D^{-1}(1-DU_-)^2+U_-^2(U_+-D).
\]
When $|D-U_+|\le1$ its modulus is at most
$T^{o(1)}(|1-U_-U_+|^2+|D-U_+|)$ by the bounds just
proved. On the complement the original difference has
modulus at most $T^{o(1)}$.

In the expansion of $1-U_-U_+$ all terms of length at
most $Y$ cancel by the formal inverse identity. All
remaining lengths are at most $e^2Y^2\le X^A$. As a
polynomial in $v'$ in the normalization of
\eqref{longineq}, the coefficient at $\mu$ is bounded by
\[
         2^{|\mu|}\prod_p|v_{\bar p}|^{\mu_p}/\sqrt{\mu!},
                \qquad |\mu|=\sum_p\mu_p ,
\]
by the binomial formula. Their squared sum is bounded by
$\exp(4\sum_{n_p\le e^2Y^2}|v_p|^2)=T^{o(1)}$.
Hence \eqref{longineq} gives the required integral of the
squared defect. Apply the same argument with the variables
interchanged. Telescoping the four factors proves
\eqref{pairLone}.
\end{proof}

We also need a replacement for the interaction with a
short array $a_0$, supported on $n_p\le Y$ and satisfying
\[
        |a_{0,p}|\ll n_p^{-\vartheta},
              \qquad \sum_p|a_{0,p}|^2=o(\log T).
\]
Let $\alpha=0$ or $\Re\alpha\ge0$. For one signed half
$v$ put $b_p=a_{0,\bar p}n_p^{-\alpha}$, $u=\sum b_pv_p$.
For $0\le t\le1$ define
\[
   E(t)=\sum_{n_\mu\le Y}\frac{t^{|\mu|}b^\mu v^\mu}{\mu!},
       \qquad g(t)=uE(t)-E'(t),\qquad
   R=E(1)+\int_0^1 E(1-t)g(t)\,dt .
\]
In this formula $R$ denotes just the local polynomial
replacement. Use the product of these polynomials over
$v=h_-(V),-h_+(V)$, denoted by $\mathcal R^0_\alpha(V)$.

\begin{lem}\label{sourcereplacement}
The exponential $D(a_0,J_V[\alpha])$ and its replacement
$\mathcal R^0_\alpha(V)$ are $T^{o(1)}$, and the integral
of the absolute difference against $d\Lambda(V)$ is
$T^{o(1)}$.
\end{lem}
\begin{proof}
The terms of $g(t)$ of length at most $Y$ vanish, by
formal differentiation. The others have length at most
$Y^2$, with normalized coefficients bounded by
$|\mu||b^\mu|/\sqrt{\mu!}$. Their squared sum is
$T^{o(1)}$ by the same exponential bound as before,
since $|\mu|\le2\log Y/\log 2$. Thus
$\|g(t)\|_{L^2(d\Lambda)}\le T^{o(1)}$
uniformly by Proposition~\ref{longgram}. The pointwise
bounds for $e^{tu},E(t),g(t)$ follow by taking absolute
majorants using $\sum |b_p v_p|=o(\log T)$. Integrating
the derivative of $e^{(t-s)u}E(s)$ gives
\[
       e^{tu}-E(t)=\int_0^t e^{(t-s)u}g(s)\,ds.
\]
Use this twice to write
$e^u-R=\int_{s+t\le1,\ s,t\ge0}
 e^{(1-s-t)u}g(s)g(t)\,ds\,dt$. Cauchy--Schwarz now
gives the claimed $L^1$ error, also for the product of
the two signs.
\end{proof}

We record two properties for subsequent shifts. Every
replacement is a finite sum of entire functions of the
parameters of the vertices and $\alpha$. The definitions
use the same formulas at $\alpha=0$ as at positive $\Re\alpha$.
In particular $\mathcal R_\alpha(V,V')$ is symmetric in
its two vertices, since interchanging them interchanges
the two reciprocal factors. For vertex parameters with
real parts of modulus at most $5y$ and $\Re\alpha\ge-5y$
the replacements contribute $O(T^{C e_1})$ for a fixed $C$
independent of $N,e_2$. Indeed each individual polynomial
$U_\pm,E(t),g(t)$ uses length at most $Y^2$ for large $T$.
Use absolute majorants weighted by inverse length squared
and restore that weight with an error at most $Y^4$ for each
such polynomial. The number of factors in the products
is bounded in terms of $R$, and further positive shifts
of $\alpha$ only decrease the majorants. This argument applies to $a_0$ translated
to the right as well.

\subsection{Expansion of the biased mean}\label{biasexpansion}
\sectionopening{In this subsection, we prove that, under the geometric expansion of \S\ref{recovery} for $R=2A+1$, the bias \eqref{truebias} satisfies \eqref{shortbias} and the mean bound \eqref{biasedmean} (Theorem~\ref{biasproof}), using Lemma~\ref{truncatedconfig}, Proposition~\ref{vertexformula} and the replacements of \S\ref{regparts}. Combined with Corollary~\ref{afterflat} this gives Corollary~\ref{geomtoanalytic}: items 1 and 2 of Theorem~\ref{familyrigid}, with levels in every interval $\log T\in[x,2x]$, imply the continuation and pole conditions of \S\ref{rigid} and both analytic hypotheses of \S\ref{analyticinput} for $b$.}

We now prove \eqref{biasedmean}. We state the choices to
make their dependence on the rank explicit.

\begin{thm}\label{biasproof}
Take $A,R=2A+1$ as in \S\ref{cutmom}. Assume the geometric
expansion for this $R$ through the two lines of
\S\ref{recovery}. Take $b$ as in Lemma~\ref{truncatedconfig},
then $e_1$ sufficiently large, then $e_2$ sufficiently
large, then $N$ sufficiently large and finally the two
lines sufficiently far right. The bias \eqref{truebias}
satisfies \eqref{shortbias} and \eqref{biasedmean}.
The conclusion for the mean holds in fact for all arrays
$a$ with
\begin{equation}\label{tamearray}
    |a_p|\le C n_p^{-\vartheta},\qquad
    \sum_{n_p\le X^A}|a_p|^2=o(\log T),
\end{equation}
uniformly for fixed $C$ and a uniform little-oh bound.
\end{thm}

\begin{proof}
The bias properties other than \eqref{biasedmean} were
proved after \eqref{truebias}. Arrays in \eqref{biasedmean}
satisfy \eqref{tamearray} by Lemmas~\ref{logcond}
and~\ref{littlelog}, taking $R$ at least the rank of the
fixed inducing cusp. Truncate all arrays under consideration at $X^A$ as the
outer cutoff ends at $eX^{A-1}\le X^A$.

\topic{Inversion and finite expansion}
Separate $a=a_0+a_m+a_l$ with ranges
\[
        n_p\le Y,\qquad Y<n_p\le\sqrt X,\qquad
               \sqrt X<n_p\le X^A.
\]
These ranges are stable under the index involution. For
an array $f$ write $L_f(x)=\sum f_p x_p$ and
$B_f(x)=\sum f_p\beta_p(x)$. Represent the outer
cutoff by Mellin inversion on $\Re u=3\iota$, with
weight $X^{(A-1)u}\widehat{\eta_0}(u)du/(2\pi i)$.
The integrand is
\begin{equation}\label{biasintegrand}
 V^0_x(a_0[u])\,
 \exp\left(-\frac{[a_m[u],a_m[u]]+[a_l[u],a_l[u]]}{2}\right)
   \exp\big(L_{a_m[u]}(x)+L_{a_l[u]}(x)-B_{a_l[u]}(x)\big).
\end{equation}
Retain the middle scalar exponential without expansion.
It has modulus $T^{o(1)}$ throughout $\Re u\ge0$
by \eqref{tamearray}. Expand the last exponential, keeping
at most $\lceil NA/e_1\rceil$ medium and $2A$ large linear
factors. Indeed any additional ones exceed the outer
cutoff by their original lengths, even if a large index
is replaced by its bias. This can be checked by expanding
all series before integrating. The finite prime ranges
make those expansions absolutely convergent on the inversion
line for fixed $T$, so discarded terms have integral zero
by inversion. The numbers of retained terms are bounded
for fixed $N$.

Expand each of the $l\le2A$ large factors by choosing
a subset $S\subset\{1,\ldots,l\}$ of positions to use the
bias, with sign $(-1)^{|S|}$. For a selected position $j$
with array $f_j=a_l[u]$ this inserts
\begin{equation}\label{insertgroup}
       \int_{(4\iota)} Z^{\alpha_j}\widehat{\eta_0}(\alpha_j)
               \nu_{\xi_j}\left([f_j,J_{\xi_j}]
                      V^0_x(J_{\xi_j}[\alpha_j])\right)
                                \frac{d\alpha_j}{2\pi i}.
\end{equation}
This is exactly \eqref{truebias} after integration,
by coefficient extraction. The expression without
a finite prime cutoff is understood in model norms,
as justified below.

\topic{Justifying the trace comparison}
First take \eqref{insertgroup} with finite prime cutoff
at least $\max(eZ,X^A)$. This already gives the exact bias after
integration. The polynomial $g=\mathcal C_{X^{A-1}}V_x(a)$
has length at most $X^A$, since the length of each bias
is below $\sqrt X$. We need a bound
\begin{equation}\label{biasnorm}
                    \|g\|_2\le T^{C+o(1)}
\end{equation}
with $C$ independent of $N$ and $e_1,e_2$. For an array
$h$ of finite support with $|h_p|\ll n_p^{-\vartheta/2}$
and $\sum |h_p|^2=o(\log T)$ one has
$\|V_x^0(h)\|_p\le T^{o(1)}$ for every fixed finite
$p\ge1$. Indeed for even $p$ multiply the copies and their
conjugates by \eqref{multiplyV}. The contractions contribute
$T^{o(1)}$ and the constant model mean is bounded by
Lemma~\ref{generalmodel}. All smaller norms follow by
H\"older. Also $\|L_f\|_p\le T^{o(1)}$ under the same
bounds by extracting the first Taylor coefficient in
$V_x^0(z f)$ for $|z|=1$. The constants can depend on $p$.

Apply these bounds to \eqref{biasintegrand} with the
finite expansion above. In \eqref{insertgroup} they
apply also to $J_{\xi_j}[\alpha_j]$ uniformly in truncation
by Lemma~\ref{littlelog}, since its real shifts are at
least $3\iota$. The bracket $[f_j,J_{\xi_j}]$ is
$o(\log T)$ by the same lemma and Cauchy--Schwarz on
the finite range. Both inversion weights contribute $T^{o(1)}$
in $L^1$, because $X^{3\iota(A-1)}$ and $Z^{4\iota}$
are constants in $T$. The variation in each insertion
is at most $T^{C_\nu}$ up to a constant, and there are
at most $2A$ insertions. H\"older on the finitely many
factors now gives \eqref{biasnorm} with $C=2A C_\nu$.
All estimates are uniform in the preliminary prime cutoff.

Apply \eqref{cfgcompare} to this finite polynomial, giving
error $O(X^{-A}T^{C+o(1)})=o(1)$ for large $N$.
This adds a main group $\xi_0$ integrated by $\nu$ with
$\alpha_0=0$. There is one auxiliary group for every
$j\in S$ as above. Use the notation
\[
        J_{\rm tot}=\sum_{j\in\{0\}\cup S} J_{\xi_j}[\alpha_j].
\]
Inside the model mean, multiply the normalized exponentials
of all groups and of $a_0[u]$ using \eqref{multiplyV}.
The scalar contractions give
\begin{equation}\label{sourcecontractions}
 D(a_0[u],J_{\rm tot})
          \prod_{\substack{j<k\\ j,k\in\{0\}\cup S}}
                     P_{\alpha_j+\alpha_k}(\xi_j,\xi_k).
\end{equation}
Here each cross product multiplies the factors of
\eqref{interaction} over members in its two groups. This
identity follows by expanding $J=h_--h_+$. The cross
products converge absolutely since at least one shift
has real part $4\iota$. The first exponential involves
only the short range $n_p\le Y$.

To make this multiplication rigorous also for the main
group, truncate its defining mean at the same cutoff as
in the auxiliary exponentials and take the limit only
after multiplication. On the polynomial side the
auxiliary inversion gives exactly the same polynomial
at every such cutoff. The main model mean converges by
Lemma~\ref{generalmodel}. On the expanded side the cross
contractions converge absolutely, and the short ones
stabilize. The remaining mean has argument
$J_{\rm tot}+a_0[u]$, with entries
$O(n_p^{-\vartheta/2})$ uniformly, hence converges by the
same lemma, also with any of the finitely supported linear
trace insertions. The integrable bounds on the lines
follow for fixed $T$ uniformly in imaginary parts and in
the cutoff, since all linear insertions are finite and
the scalar absolute majorants are independent of heights.
This justifies the limit and all exchanges without
requiring pointwise convergence of a translated exponential
at an arithmetic sample.

\topic{The remaining linear factors}
Let $f_1,\dots,f_m$ now denote the unselected medium and
large linear arrays, each translated by $u$. They vanish
on the support of $a_0$. In the normalized mean with
argument $J_{\rm tot}+a_0[u]$, inserting $\prod_j L_{f_j}$
is equivalent to taking the coefficient of $\prod z_j$ in
\[
 M_1\left(J_{\rm tot}+a_0[u]+\sum_j z_j f_j\right)
   \exp\left(\sum_j z_j[f_j,J_{\rm tot}]
       +\tfrac12\sum_{j,k}z_jz_k[f_j,f_k]\right).
\]
This follows by completing the quadratic form, first at
finite support and then by the preceding convergence.
Each bracket has size $o(\log T)$, uniformly, by
Cauchy--Schwarz on $n_p\le X^A$. On $|z_j|\le
Y^{\vartheta/2}$ the array inside $M_1$ is still
$O(n_p^{-\vartheta/2})$, since the $f_j$ are supported
above $Y$. Hence every nonconstant coefficient needed
from $M_1$ contributes $O(Y^{-\vartheta/2})$ by Cauchy's formula
and Lemma~\ref{generalmodel}. The coefficients used from
the second factor contribute $T^{o(1)}$ as the order is fixed
for fixed $N$. All other brackets and contractions in
\eqref{insertgroup}, \eqref{sourcecontractions} are also
$T^{o(1)}$. Thus using just the constant coefficient of
$M_1$ gives total error at most
\[
           T^{(2A+1)C_\nu+o(1)}Y^{-\vartheta/2},
\]
which is $o(1)$ by taking $e_1$ large before $N$.
The coefficient in the exponential is the sum over
partial pairings of positions, each pair contributing
$[f_j,f_k]$ and each unpaired position $[f_j,J_{\rm tot}]$.
Indeed the factor $1/2$ accounts for both orders of a
pair, and the factorials in the exponential cancel the
permutations of the chosen terms.

Fix one of these partial pairings of the original linear
positions. It can occur exactly when no selected large
position is paired. Thus the remaining sign sum is over
subsets $S$ of the unpaired large positions, with sign
$(-1)^{|S|}$. The scalar from the pairs and the middle
exponential of \eqref{biasintegrand} is independent of
$S$, holomorphic in $u$ and $T^{o(1)}$ on $\Re u\ge0$.
We must bound, in addition to \eqref{sourcecontractions},
the product of
\begin{equation}\label{graphinputs}
  M_1(a_0[u]+J_{\rm tot}),\qquad
  \prod_{j\in S}[f_j,J_{\xi_j}],\qquad
  \prod_{\substack{j\ {\rm unpaired}\\j\notin S}}
                                      [f_j,J_{\rm tot}].
\end{equation}
Here we return to the original indices of the linear
positions, with each $f_j$ translated by $u$.

\topic{Total rank above the cutoff}
First restrict the sum to configurations of total rank
$q>R$ over the groups. Each group separately has rank
at most $R$. Move $\Re u$ from $3\iota$ to $y+3\iota$,
then all auxiliary real shifts from $4\iota$ to $3y+4\iota$,
and finally each group's entire list together from
$\Re s=\iota$ to $y+\iota$. In the last step fix all
imaginary differences within that group. At the original
height bounds this means integrating one common height
over the intersection of translated intervals. At each
endpoint at least one member has imaginary part $\pm3U$,
giving $O(Ue^{-U^2})$ by \eqref{singleweight}. The endpoint
integrals are therefore $O_M(X^{-M})$ for every $M$. More explicitly the other factors on each
horizontal side grow at most polynomially in $T,X$ by
the same bounds as on the vertical lines below, and
all remaining height ranges have polynomial volume.

Indeed differences within a group stay fixed so their
denominators cause no singularities. The sum arguments
and the individual Asai factors stay away from their
poles by at least $\iota$. All cross contractions still
converge absolutely since the smallest auxiliary shift
exceeds the sum of the two member real parts by at least
$2\iota$ during the last step. All model arrays are
$O(n_p^{-\vartheta/2})$, and in the brackets involving
the medium and large arrays the shift of $u$ offsets
every possible growth of $J$. This also bounds the
short source contraction by $T^{o(1)}$. The scalar
bounds and Lemmas~\ref{littlelog}, \ref{generalmodel}
justify the shifts, with rapid decrease in the outer
transform variables by integration by parts.

In detail the reciprocal factors on the difference lines
and the inverse residues contribute at most powers of $T$ by
Proposition~\ref{polyedges}. The numerator factors of the
same group, and the two Asai factors, also contribute at most such
powers, since the real parts of their arguments are at
distance at least $\iota$ from zero, and of size at most
$4y$. These exponents depend only on $k,b,R$. There are
at most $(2A+1)R$ members, so even after summation over
the indices and integration over the height ranges the bound
from these factors is $O(T^C)$ with $C$ independent of
$N,e_1,e_2$. By \eqref{smallmoving} the singleton factors
supply $X^{-qy}$. The inversion weights contribute at most
$O(X^{(A-1)y}Z^{6Ay})$ in total. Thus the bound on the new
lines is
\[
 T^{C+6Ay e_2+o(1)} X^{(A-1-q)y}
    \le T^{C+6Ay e_2+o(1)}X^{-(A+3)y}=o(1)
\]
for $N$ sufficiently large. This treats the large total ranks
without moving through a zero in a difference variable.

\topic{The signed sum in the remaining ranks}
We now have $q\le R$. Apply Proposition~\ref{vertexformula}
to each group separately, keeping its total rank fixed.
The cross products still converge absolutely on all the
small displacement rectangles, since
$4\iota-2(\iota+\lambda)\ge\iota$ for large $T$.
Thus the functions given by \eqref{sourcecontractions} and
\eqref{graphinputs} meet the stated holomorphy assumption
with bound $T^{o(1)}$ by the same estimates on brackets and
arrays. Other groups have only polynomial variation, also
after the displacement by \eqref{vertexbounds}, so the total
error is $o(1)$.

Give the vertices a common numbering $1,\ldots,m'$ and
sum over maps $g$ from these numbers into $\{0\}\cup S$.
The coefficient is $1/m'!$, since the number of interleavings
of lists of lengths $m'_j$ preserving their orders is
$m'!/\prod_jm'_j!$. Empty groups are allowed. Now the rank
constraint on each group is automatic. Put
\[
   \sigma_{ik}=\begin{cases}
         0&g(i)=g(k),\\
         \alpha_{g(i)}+\alpha_{g(k)}&g(i)\ne g(k).
        \end{cases}
\]
In addition to the weights $W(V_i)dt_i/(2\pi)$ and the
factor $M_1$ in \eqref{graphinputs}, the integrand has
\begin{itemize}
\item an interaction $P_{\sigma_{ik}}(V_i,V_k)$ at each
unordered pair $i,k$ of distinct vertices,
\item a factor $D(a_0[u],J_{V_i}[\alpha_{g(i)}])$ at each
vertex,
\item one factor for each unpaired linear position. Expand
the corresponding bracket by assigning this position to one
vertex $i$. If $j\in S$ the assignment requires $g(i)=j$
and contributes $[f_j,J_{V_i}]$. Otherwise it contributes
$[f_j,J_{V_i}[\alpha_{g(i)}]]$.
\end{itemize}
Here and below a position means an unpaired one unless
otherwise specified. When there are no vertices, a nonempty
set of positions gives no terms. With no positions either,
only the bounded model mean remains in addition to the
common factors.

Each assigned factor has pointwise bound $T^{o(1)}$ and
squared integral $T^{o(1)}$ against $d\Lambda(V_i)$ with
the outer parameters fixed on their original lines. Indeed
apply \eqref{longineq} to the two halves of $J_{V_i}$
separately, using only multi-indices of degree one. The
coefficients are entries of $f_j$ with the index involution
and possibly an additional translation with nonnegative
real part, so have squared sum $o(\log T)$ and are supported
on $Y<n_p\le X^A$. The pointwise estimate follows by
Cauchy--Schwarz as before.

Expand each interaction into the replacement of
Lemma~\ref{pairreplacement} and its error. Do the same
at each vertex with Lemma~\ref{sourcereplacement} applied
to $a_0[u]$. Join two vertices by an edge when their
interaction uses its error, and mark a vertex when its
source factor uses its error. Isolated vertices count as
components. All of the factors just expanded are
$T^{o(1)}$ pointwise on the original lines, including
the errors.

\topic{Terms bounded by absolute integration}
Suppose each connected component has a mark or has at
least two assigned positions, possibly at the same vertex.
In each component retain the error factors along a spanning
tree. If there is a mark, root the tree there and retain
the marked factor. Otherwise retain two assigned factors
$b_1,b_2$ and use $|b_1 b_2|\le(|b_1|^2+|b_2|^2)/2$,
rooting in each summand at the corresponding vertex.
All other factors are estimated pointwise, using
\eqref{vertexbounds} to pass to $d\Lambda$ and bounding
$M_1$ by Lemma~\ref{generalmodel}. Integrate each tree
from its leaves to the root. At each nonroot vertex
\eqref{pairLone} gives $T^{o(1)}$ times a fixed polynomial
in the auxiliary heights, uniformly in the parent vertex.
The final integral is bounded by the marked error estimate
or the squared integral estimate, respectively. This gives
$T^{o(1)}$ after integration in $u,\alpha_j$ since their
transforms decrease faster than any power. There are only
boundedly many choices of graphs and assignments for fixed
$N$.

\topic{Shifting part of a component}
We can discard, with an error $o(1)$, any term satisfying either
of the following conditions, regardless of the number of
marks in other parts of its graph.
\begin{enumerate}
\item Some component meets an auxiliary group $j\in S$
but does not contain the vertex to which position $j$
was assigned.
\item Some component meets the main group, and its
intersection with that group has no mark, no assigned large
position and at most one assigned medium position.
\end{enumerate}
In either case let $I$ be the indicated nonempty intersection
of the component with the group. Move all auxiliary lines
to $3y+4\iota$ first, leaving $u$ fixed. Move the members
of all vertices in $I$ together to the right by $y$,
again fixing the differences. For a double vertex move
both members, preserving their specified relation.

We justify this operation. All
differences between members of $I$ stay fixed, so the
internal reciprocal products and the zero derivatives
in \eqref{doubleweight} do not vary. Removable values
in these products are taken before the shift, as in
Proposition~\ref{vertexformula}. The internal sum
arguments and Asai arguments have real parts of modulus
between $\iota$ and $4y$. Hence the same polynomial bounds
as in the large rank argument apply, also to double
weights by \eqref{edgefactors} and \eqref{vertexbounds}.
For same-group pairs leaving $I$ there is no edge by
definition of a component. Their replacements are entire.
For different groups every true interaction remains
absolutely convergent throughout, even in an error,
by the auxiliary shifts. A main-group vertex in $I$ is
unmarked, so that its source uses its entire replacement.
For an auxiliary vertex in $I$ the shifted $\alpha_j$
keeps the true source bounded by $T^{o(1)}$ by
Cauchy--Schwarz. The entire replacements in these
arguments contribute at most $T^{C'e_1}$ altogether, with
$C'$ independent of $N,e_2$, by the bounds following
Lemma~\ref{sourcereplacement}. The model factor stays
bounded since each array is $O(n_p^{-\vartheta/2})$
over this range. These estimates hold also during the
first movement of the auxiliary lines.

No selected position is assigned in $I$. All unselected
positions on moved auxiliary vertices have their growth
offset by $\Re\alpha_j$. On moved main vertices there is
at most one bracket, supported at $n_p\le\sqrt X$, so
that Cauchy--Schwarz contributes at most $X^{y/2}T^{o(1)}$.
Unmoved brackets contribute $T^{o(1)}$ altogether. The only
discarded endpoint integrals are again negligible since
at least one member has imaginary part $\pm3U$. For
double vertices the common height range includes the
restriction from both members. The saving from
\eqref{smallmoving} is at least $X^{-y}$ on the new
lines. Consequently the total bound is
\[
      T^{C+C'e_1+6Ay e_2+o(1)}X^{-y/2}=o(1)
\]
for sufficiently large $N$, with $C,C'$ independent of
$N,e_1,e_2$. In particular the number of medium positions,
which may grow with $N$, has affected only constants and
the little-oh exponent.

\topic{Cancellation of a single large position}
Suppose neither shifting condition holds and the absolute
integration argument does not apply. A component with no
mark and at most one position must contain a position. If
it meets an auxiliary group it must contain that group's
selected position by the first condition. If it meets the
main group it must contain a large position assigned
there by the second condition. As the assignments are
unique, the component is entirely in one group and has
exactly one position, necessarily large. If the group is
auxiliary then no other component meets it, by absence of
the first condition.

Among all such components take the one whose unique
position has least index, say $j$. Pair terms by toggling
$j$ in $S$ and moving this whole component between the
main group and group $j$. Preserve all vertex numbers,
assignments, choices of errors and ordered parameters.
Both terms are admissible since the total rank is at most
$R$. In the reverse direction no other vertex is in group
$j$. The two shifting conditions continue to fail, and the
choice of component depends only on the graph, marks and
assignments, so this is an involution. The sign reverses
and the factorials, including $1/m'!$, agree.

In the term with $j\in S$ move the line for $\alpha_j$
alone from $4\iota$ to $-y$. All interactions within the
component use parameter zero. All outgoing interactions
use the entire replacements, since there is no outgoing
edge, and all sources there use entire replacements since
there is no mark. The position $j$ contributes
$[f_j,J_{V_i}]$ independent of $\alpha_j$. No other
assigned factor depends on $\alpha_j$, and the argument
of $M_1$ still satisfies the uniform decay condition
of Lemma~\ref{generalmodel}. The only pole crossed is
therefore the simple pole at zero of
$Z^{\alpha_j}\widehat{\eta_0}(\alpha_j)$, with residue
one. At zero every outgoing parameter is precisely the
one for a vertex of the main group, including for pairs
with the other main vertices. The source replacements
agree, the argument of $M_1$ agrees and the unselected
factor in the main term has zero additional shift. Hence
the residue cancels the corresponding main term exactly.
The remaining integral is bounded by
\[
                T^{C+C'e_1-y e_2+o(1)}
\]
by the polynomial mass bound, the entire replacement
bounds and rapid decrease on the new line. The constants
$C,C'$ here can again be chosen before $e_1,e_2,N$.
Increase $e_2$ after $e_1$ to make this $o(1)$, then
take $N$ large for all preceding requirements. This
exhausts the sign sum and proves \eqref{biasedmean}.
\end{proof}

\begin{cor}\label{geomtoanalytic}
Fix the fields of \S\ref{diskapp} and a unitary cusp $b$
over $L$. Assume items 1 and 2 of Theorem~\ref{familyrigid}
for each sufficiently large fixed $h$, with the levels in
item 2 satisfying $\log T\in[x,2x]$ for every sufficiently
large $x$ for each family chosen there. Only the two numbered
hypotheses are assumed, without \eqref{gain}. Then the continuation
and pole conditions of \S\ref{rigid} and both analytic
hypotheses of \S\ref{analyticinput} hold for $b$.
\end{cor}
\begin{proof}
For each of the two applications in Corollary~\ref{afterflat}
choose $A$ first. Theorem~\ref{biasproof} supplies a bias
with the required exponent fixed before $N$. Thus the
choices of $e,e_4$ in that corollary and the bounds on
$N$ can be imposed in the indicated order. Apply the
corollary first with ordinary cuspidal arrays and then with the
mixed continuation already established. Within each application
the geometric comparison, weights and good-member count
concern the same family. Different applications may use different
families.
\end{proof}

In particular the square limit in \S\ref{rigid} is not
being used to derive a determinant estimate for the very
same function. For the CM fields and split exceptional data of
\S\ref{testassemble}, Theorem~\ref{spectmass}, using
Corollary~\ref{verifiedshell} (see \S\ref{familyroute}),
supplies the trace comparisons and arithmetic
weight bounds for Corollary~\ref{geomtoanalytic}.
Section~\ref{fromcount} supplies the tensor and
twist arguments of Theorem~\ref{hilbert} from the
same simultaneous restriction count. The count of
\S\ref{ordinarycount} imposes arithmetic congruences
on the family. Actual simultaneous restrictions
are a further requirement.

\subsection{An alternative with one nonnegative series}\label{onecase}
\sectionopening{In this subsection, we give a second finite reduction for one unitary cusp $b$ over $L$: for a longer list of twists of equal ranks and weak realizations of the specified products, the rounded average $A$ of the realizations satisfies $\limsup_{t\downarrow0}\|Ib-A\|_t<1$, and a single scalar Hankel determinant bound \eqref{scalarh} gives the summability estimate of \S\ref{rigid} (Proposition~\ref{one}). Hence either $A$ weakly realizes $Ib$ or the lower bound of Corollary~\ref{quant} holds for this discrepancy.}

This second finite reduction replaces all mixed determinants
for the original cusp by a single scalar determinant.
The price is a longer list and separate realizations of some
products. The argument uses only the following specified pairings.
Let $b$ be one unitary cusp over $L$, $d=[L:k]>1$, and put
$K_0=d(d-1)$. Use a list as before Theorem~\ref{hilbert} with
\[
       m>K_0(1+2d)^2,\qquad n_1=\cdots=n_m,\qquad
       \liminf_{t\downarrow0}\Re[I(\eta_i b),\pi_i]_t\ge1 .
\]
Retain the same conditions at the split places. Suppose the
following weak realizations exist.
\begin{itemize}
\item For every $i<j$, the character induction $I(\eta_i\bar\eta_j)$
is realized by a unitary cusp and its product with $\pi_j$ is
realized by a sum.
\item Each product $(I\bar\eta_i)\pi_i$ is realized by a sum $A_i$.
\end{itemize}
We impose no initial exponent condition on the sums. Write
$k_{i\rho}$ for the multiplicity of a cusp $\rho$ in $A_i$ and
$\bar k_\rho=m^{-1}\sum_i k_{i\rho}$. Round each $\bar k_\rho$
to a nearest nonnegative integer, breaking ties down, to obtain
the sum $A$.

\begin{prop}\label{one}
Under these assumptions, put $\Delta=Ib-A$. Then
\[
 \limsup_{t\downarrow0}\|\Delta\|_t
                  \le(1+2d)\sqrt{K_0/m}<1 .
\]
Write
\[
  Z(\Delta,\Delta;1+z)=\sum_{n\ge1}a_n n^{-z},\qquad
  F_j=\sum_{e^j\le n<e^{j+1}} a_n .
\]
If for some $h\ge1,\gamma>0$ one has
\begin{equation}\label{scalarh}
 \left|\det(F_{j+r+s})_{0\le r,s<h}\right|\ll e^{-\gamma j},
\end{equation}
then \eqref{gain} holds for some $\beta>0$. Hence either $A$
weakly realizes $Ib$ or the lower bound of Corollary~\ref{quant}
holds for this particular discrepancy and its prescribed twists.
\end{prop}
\begin{proof}
The bounded trace argument of Theorem~\ref{hilbert} gives
unitarity of the sums. Write $h_i=\bar\eta_i R\pi_i$ as there
and $e_i=h_i-b$. The local degree argument there uses precisely
the first set of realizations, and gives $[h_i,h_j]\le1$ for
$i\ne j$. Thus for $i\ne j$,
\[
 \limsup_{t\downarrow0}\Re[e_i,e_j]_t\le0,\qquad
 \limsup_{t\downarrow0}\|e_i\|_t^2\le d-1.
\]
For nonnegative $x_i$, expansion and \eqref{weight} give
\[
 \limsup_{t\downarrow0}
       \left\|\sum_i x_i I e_i\right\|_t^2\le K_0\sum_i x_i^2 .
\]
For real $x_i$ split into positive and negative parts and use
twice this bound. Since $I e_i=A_i-Ib$ at all good powers,
$x_i=1/m$ gives distance at most $\sqrt{K_0/m}$ in upper limit
from $Ib$ to the mean of the $A_i$.

For each $\rho$ take $x_i=k_{i\rho}-\bar k_\rho$. The $Ib$
terms disappear and pairing the resulting sum with $\rho$
gives $\sum_i x_i^2$ in the limit. By Cauchy--Schwarz this
is at most $(2K_0\sum_i x_i^2)^{1/2}$. Thus the variance is
at most $2K_0/m$. For integer data with mean of fractional part
$f$, variance is at least $f(1-f)$, by averaging
$(z-\lfloor\bar k_\rho\rfloor)(z-\lfloor\bar k_\rho\rfloor-1)\ge0$
over the data $z$. The rounding error
$\delta_\rho=\min(f,1-f)$ is therefore at most $4K_0/m$.
Moreover
\[
 \sum_\rho\delta_\rho\le\sum_\rho\bar k_\rho
 \le m^{-1}\sum_{i,\rho} k_{i\rho}^2\le d^2 ,
\]
by $A_i=Ih_i$ at the good powers and \eqref{weight}. Thus the
rounding has limiting squared norm $\sum_\rho\delta_\rho^2
\le4d^2K_0/m$. The triangle inequality proves the first assertion.

All $a_n$ are nonnegative by exponential expansion, and the
series converges absolutely for $\Re z>0$ by Cauchy--Schwarz.
In particular $F_j\ll_\epsilon e^{\epsilon j}$ for every
$\epsilon>0$. Under \eqref{scalarh} Lemma~\ref{recurrence}
makes $G(X)=\sum_j F_j X^j$ meromorphic on a disk of radius
greater than one. For some $\epsilon>0$ and small $t>0$,
\[
  0\le G(e^{-t})\le e^t Z(\Delta,\Delta;1+t)
  =e^t\exp\big(\|\Delta\|_t^2\log(1/t)\big)
  \ll t^{-1+\epsilon}.
\]
Thus there is no pole at one. The radius of convergence of
$\sum F_jX^j$ is at least one. It exceeds one. Indeed, by
Pringsheim's theorem for nonnegative coefficients, a radius equal to
one would make $X=1$ a singularity, whereas $G$ is meromorphic there
without a pole. Equivalently, choose a real center slightly
less than one so that the Taylor series there converges at
some $X>1$. Expanding $G$ at that center using its nonnegative
coefficients and interchanging the nonnegative sums gives
$\sum F_j X^j<\infty$. Hence $\sum_n a_n n^{8\beta}<\infty$
for sufficiently small $\beta>0$. Keeping just the linear terms
of the exponential expansion gives \eqref{gain}. If there are
infinitely many differing places, Proposition~\ref{longtest}
and Corollary~\ref{quant} apply. Otherwise equality of the
power traces gives the weak realization.
\end{proof}

The hypotheses here include the construction of the list. If the
two analytic hypotheses of Theorem~\ref{hilbert} and the uniform
tensor condition of Corollary~\ref{restricted} already hold,
the increasing-rank alternative for a list of this length is
excluded by the same negative squared norm argument. The point
of Proposition~\ref{one} is that its proof requires neither
integral mixed limits for $Ib$ nor a general pole implication.
It still requires positive pairings for the selected twists of $b$.

\paperpart{Descent along Galois extensions}\label{part:descent}
\section{A finite criterion for realization using cyclic extensions}\label{testing}
\sectionopening{In this section, we prove that a local family of rank $n$ over $F$ whose restrictions to $k\ge k(n)$ cyclic extensions of pairwise coprime degrees have weak realizations with exponents in $U$ has itself such a weak realization, strong when the given realizations are strong, and that these numbers of extensions are optimal (Theorem~\ref{finite}). The proof rests on a statement about multisets on a product of finite sets with prescribed projections (Lemma~\ref{marg}).}
Here is a different sufficient condition that works even for strong
matching. For a descent criterion using infinitely many cyclic fields
of a fixed prime degree see Ramakrishnan \cite[Proposition, p.~1]{Ram}.
We use a finite family with coprime degrees.

\begin{lem}\label{marg}
On a product of $k$ finite nonempty sets, two multisets of mass $m$
with equal projections deleting each single coordinate coincide if
$m<2^{k-1}$. Given one multiset of mass $m$ on each such projection,
agreeing on the pairwise overlaps, there exists a common multiset if
$k\ge m+2$.
\end{lem}
\begin{proof}
A nonzero difference with zero projections has positive mass at least
$2^{k-1}$, meaning the sum of its positive entries. This is clear for
$k=1$. Slicing along one coordinate gives at least two nonzero slices
because their sum is zero. Each has all projections zero on the remaining
coordinates, proving the bound by induction.

For existence use induction on $m$, starting with the empty multiset.
For $m=1$ the projections determine the single tuple by agreement on
each coordinate. In general, if every coordinate is constant, take $m$
copies of the resulting tuple. Otherwise choose a varying coordinate
$j$. Slice each supplied projection retaining $j$ by the value there.
The masses $m_a$ at the different values $a$ agree by compatibility,
and are less than $m$. For each slice we have $k-1\ge m_a+2$, so it
can be realized by induction. Combine the slices. Its projection omitting
$j$ agrees with the required multiset after each further deletion.
The first assertion applies since $m<2^{k-2}$.
\end{proof}

\begin{thm}[Optimal number of cyclic extensions]\label{finite}
Let $T$ be a local family of rank $n\ge1$ over $F$. Suppose its
restrictions to $k$ cyclic extensions $E_i/F$ of pairwise coprime
degrees $d_i>1$ have weak realizations with exponents in $U$.
If
\[
 k\ge k(n),\qquad
 k(1)=2,\qquad k(2)=3,\qquad k(n)=n\quad(n\ge3),
\]
then $T$ has a weak realization with exponents in $U$. If all
the realizations are strong, the conclusion is strong. These numbers
of extensions are optimal. For $F=\Q$ there are $k(n)-1$ cyclic extensions
$E_i$ of pairwise coprime degrees greater than one and a local family of rank $n$
whose restrictions to all $E_i$ have strong realizations with $U=\{0\}$,
but which has no weak realization over $\Q$.
\end{thm}

We will need a borderline case of Lemma~\ref{marg}. If the positive
mass of a nonzero integral array of zero deletions equals $2^{k-1}$,
the array is supported on the product of two values in each
coordinate, with entries alternately $1,-1$. Indeed the slicing
proof shows that exactly two slices are nonzero in each direction.
In the resulting cube each pair of neighbors has sum zero,
forcing this description by the mass. In particular two distinct
multisets of mass $2^{k-1}$ with the same deletions have no common
point, and each of their deletions has only simple entries.

\begin{proof}[Proof of Theorem~\ref{finite}, sufficiency]
Each supplied realization is invariant by weak uniqueness, so descends by
Theorem~\ref{cycthm} to $A_i$ over $F$ with the same exponents.
Write $X_i$ for the character group of $E_i/F$. The compositum $M$
has product group since the degrees are pairwise coprime
(each successive intersection has degree dividing both sides),
and this group is cyclic of order $D=\prod_i d_i$.
Over $E_i E_j$ the two restrictions agree by weak uniqueness.
Thus $A_i,A_j$ have the same multiset of cusp orbits modulo $X_i X_j$
by the cyclic fiber description.

On an orbit under $X=\prod_i X_i$, the stabilizer $H$ is the product
of $H\cap X_i$ by taking powers that project onto each coordinate by
the Chinese remainder theorem. Choosing an origin identifies this
orbit with $\prod_i X_i/(H\cap X_i)$. The images of $A_i$ modulo
$X_i$ are the coordinate deletions of Lemma~\ref{marg}, compatible
and of a common mass $m$ on each orbit. If $m\le k-2$, use that lemma.
Otherwise the orbit consists of characters. Indeed a cusp of rank at
least two would give $n\ge2(k-1)>n$ under the displayed thresholds.
The rank-one stabilizer is trivial. Since $k\ge n$, the only
remaining cases are $m=n$ and $m=n-1$ with $k=n\ge3$ in the
second case. For $k=2,n=1$ the only nonempty case is $m=n$.

Fix a generator $g$ of $\Gal(M/F)$ and use good primes $v$ with
Frobenius $g$, available outside any finite set by
\cite[V, Theorem 3.23]{Mil}. Evaluation at $g$ identifies $X$
with $\mu_D$, the group of $D$-th roots of unity, and $X_i$ with
$\mu_{d_i}$. Write $\tau$ for the origin of the large character
orbit, and divide the spectrum of $T_v$ by $\tau_v(\varpi_v)$.
Restriction to $E_i$ is raising to $d_i$ since $g$ projects to a
generator there. Equality of these power multisets is precisely
equality modulo $\mu_{d_i}$ with multiplicities.
If $m=n$, all normalized eigenvalues lie in $\mu_D$, since this
is true modulo $\mu_{d_i}$ and $\mu_{d_i}\subset\mu_D$. They
therefore supply the required joint multiset.

If $m=n-1$ the only other orbit has mass one. Its consistent
deletions specify a character $\lambda$ since $k\ge3$.
Put $\xi=\lambda/\tau$. If at even one such prime
$\xi_v(\varpi_v)\notin\mu_D$, the large orbit separates completely
from this extra eigenvalue under every deletion. The part of the
normalized spectrum in $\mu_D$ gives the desired solution.

Otherwise $\xi_v(\varpi_v)^D=1$ at every good generator prime.
In particular $\xi$ is unitary by absolute values. Put
$\psi=\xi^D$. Over good primes
\[
 \lim_{t\downarrow0}
 \frac{\sum_{\Phi_v|_M=g}\psi_v(\varpi_v)q_v^{-1-t}}
      {\log(1/t)}
  =\frac1D \sum_{\chi\in X:\,\psi\chi=1}\ol{\chi(g)} .
\]
Indeed expand the indicator of $g$ by characters and take logarithms
of the rank-one Euler products as in Section~\ref{analyticinput}.
The higher powers are bounded before division by comparison with
$\sum_v q_v^{-2}$ and Lemma~\ref{pole} gives the indicated limit.
The left side is the same as for the trivial character, namely $1/D$.
Thus some $\psi\chi=1$ with $\chi(g)=1$. Since $g$ generates the group,
$\psi=1$.

The character $\xi$ is now finite and is nontrivial on $\Gamma_M$
since the two orbits are distinct. Its values over $g$ therefore
form a coset of a nontrivial subgroup of $\mu_D$. Each value occurs
at good primes by Chebotarev in the finite abelian quotient defined
by $\xi$ and $M$. Choose two such values $x,y$ whose ratio has
prime order. Under $\mu_D=\prod_i\mu_{d_i}$ they differ in only
one coordinate $i$, by coprimality. Let $W_x,W_y$ be the normalized
spectra at corresponding primes, both supported in $\mu_D$.
For each deletion the two projections are the prescribed large
projection plus the projected singleton $x$ or $y$. Thus
$W_x+\{y\}$ and $W_y+\{x\}$ have equal deletions, of mass
$n+1=k+1\le2^{k-1}$. At equality $k=3$, the deletion omitting $i$
has a repeated point since $x,y$ agree there. The borderline
observation and Lemma~\ref{marg} therefore give equality of the
two multisets in every case. Now $W_x$ contains $x$, and removing
one copy gives the desired joint multiset.

Combining the orbits gives a sum $A$. Rank and real exponent are
constant on orbits, so $A$ has rank $n$ and exponents in $U$.
It realizes each prescribed restriction.

At any $v$ where all the restricted families agree, induce back and use
the regular representation calculation of Theorem~\ref{cycthm} to get
\[
 \sum_{\chi\in X_i} A_v\chi_v=\sum_{\chi\in X_i} T_v\chi_v
                       \qquad\text{for every }i .
\]
On a joint orbit of local irreducibles the same product description
applies. Each averaged multiplicity is a deletion multiplicity times
$|H\cap X_i|$, now with the local stabilizer. This accounts even for
repeated local characters. The uniqueness part of Lemma~\ref{marg}
therefore gives $A_v=T_v$, since $n<2^{k-1}$. The places considered are cofinite, or all
in the strong case.
\end{proof}

For example, to deduce induction from $K$ to $F$, choose such $E_i$
with each $E_i$ linearly disjoint from $K$. It suffices to establish
induction from $K E_i$ to $E_i$ after cyclic restriction to $K E_i$,
which is a field by linear disjointness. The local coset calculation in the proof of
Lemma~\ref{tag}, which uses no hypothesis, identifies the local families. Constructing these
auxiliary inductions remains necessary.

\begin{proof}[Proof of Theorem~\ref{finite}, optimality]
First let $n\ge3$, $k=n-1$ and $F=\Q$. Let $\chi_1$ and $\lambda$
be the quadratic characters modulo $5$ and $29$, respectively.
For $2\le i\le k$ take distinct odd primes $\ell_i$ different
from $5,29$ and characters $\chi_i$ of order $\ell_i$ modulo
$\ell_i^2$. For instance the exponent
$(u^{\ell_i-1}-1)/\ell_i\bmod\ell_i$ on units is additive under
multiplication and nonzero at $1+\ell_i$. We regard these residue
characters as idele class characters. Explicitly divide an idele
by the unique rational number making its finite components units
and its real component positive, then evaluate on the resulting
finite units. The unramified uniformizer value away from the
modulus is thus the inverse residue value. The characters with
disjoint conductors are independent by their restrictions to
local units. Let $E_i$ be the cyclic extension cut out by $\chi_i$.

Consider the signed sum of local parameters
\[
              T_v=\sum_{i=1}^k\chi_{i,v}-\one_v+
                             \lambda_v+(\lambda\chi_1)_v .
\]
It is effective everywhere. At $5$ the character $\lambda$ is
trivial since $5\equiv11^2\bmod29$, and at $29$ the character
$\chi_1$ is trivial since $29\equiv4\bmod5$. Both are even.
At every other finite place the two quadratic characters are
unramified, so at least one of them or their product is trivial.
This proves effectivity and gives rank $n$. Over each $E_i$ the
term $\chi_i$ cancels the negative term globally, so the restriction
has a strong unitary realization. A weak realization over $\Q$
would yield an equality of global sums after adding $\one$ by
Lemma~\ref{pole}. None of the positive characters is trivial,
a contradiction.

For $n=2$ take $k=2$, $\chi_1$ quadratic and $\chi_2$ cubic as above.
The two sums
\[
 A=\one+\chi_1\chi_2,\qquad B=\chi_1+\chi_2
\]
have identical restrictions over both fields. At the infinitely
many good primes of any fixed generator Frobenius for $M$ their
spectra differ by injectivity of evaluation on $X$. Split these
primes into two infinite sets. Take $A_v$ on one and $B_v$ on the
other, with $A_v$ elsewhere. Every weak realization must have the
same two cyclic restrictions, hence restricts to $2\one$ on $M$.
A cusp restricts to an orbit without repetition by the proof of
Theorem~\ref{cycthm}, so the realization must consist of two
characters in $X$. The two one-coordinate projections permit
only the two matchings $A,B$, both excluded. For $n=1$ take one
quadratic field and alternate in the same manner between $\one$
and $\chi_1$ on the generator primes. Again the single restriction
allows only these two possibilities. In both examples the given
restrictions have strong unitary realizations.
\end{proof}

\section{Orbits, positivity and the descent problem}\label{orbits}
\sectionopening{In this section, we fix a finite Galois extension $E/F$ with group $G$, introduce the condition $(\cond_E)$ that both weak unitary transfers exist between all intermediate fields, and prove with it a double coset formula for restriction of inductions together with a cuspidality criterion (Proposition~\ref{mackey}). We also describe the cusps over $F$ whose restrictions contain a cusp $\pi$ over $E$ and show that, by $(\cond_E)$, induction from the stabilizer field gives a length-preserving bijection from descents of $m\pi$ to descents of $m$ times its orbit (Proposition~\ref{fib}).}

Fix a finite Galois extension $E/F$ with group $G$. Put $F_H=E^H$.
Use $R_D^H$ and $I_D^H$ for restriction and induction between $F_H$
and $F_D$ when $D\le H$. We use the condition
\[
 (\cond_E)\qquad\text{both weak unitary transfers exist for every }
                      D\le H\le G .
\]
Applying (SH) and Proposition~\ref{trequiv} gives this condition. It also follows from Theorem~\ref{relthm} and \eqref{rat}. When $G$ is nilpotent it also follows directly. Indeed in a finite $p$-group
a proper subgroup is strictly contained in its normalizer, by adjoining
the center if possible and otherwise passing to the quotient by the
center and arguing by induction. The center is nontrivial by the class
equation. A finite nilpotent group is a direct product of its Sylow
groups (equivalently take this as the finite-group definition here),
and every subgroup splits across these factors by coprime powers.
Thus one has chains of normal steps with cyclic prime factors.
Use Theorem~\ref{cycthm}. All statements using $(\cond_E)$ concern
weak descent. They concern strong descent as well whenever the transfers
are strong, as in Theorem~\ref{mainthm09}(2).

\begin{prop}\label{mackey}
One has
\[
 R_D^G I_H^G b
  =\sum_{g\in D\backslash G/H} I_{D\cap gHg^{-1}}^D
          R_{D\cap gHg^{-1}}^{gHg^{-1}}(\tw{g}{b}).
\]
For a cusp $b$ over $F_H$, $I_H^G b$ is cuspidal exactly when for every
$g\notin H$ the restrictions of $b$ and $\tw{g}{b}$ to
$F_H\,g(F_H)$ have disjoint supports.
\end{prop}
\begin{proof}
The algebra $F_D\otimes_F F_H$ decomposes into the indicated composita
via $a\otimes b\mapsto a g(b)$. Indeed after extending to $E$ the
embeddings are indexed by $G/H$ over $F_D$, and a $D$-orbit of $gH$
has stabilizer $D\cap gHg^{-1}$. Equivalently, these are the irreducible
factors over $F_D$ of a separable defining polynomial of $F_H$.
The coset calculation of Lemma~\ref{tag} gives the identity at good
places, hence globally by uniqueness. Pair with $b$ for $D=H$ and
apply adjunction twice. The squared norm of the induction is one from
the identity coset plus the nonnegative inner products of precisely
the other pairs of restrictions. This proves the criterion.
\end{proof}

\begin{prop}\label{fib}
For a cusp $\pi$ over $E$ put $H=\Stab_G\pi$, $O=\sum_{gH}\tw{g}{\pi}$.
Assuming the two transfers for $E/F$, write
$I_1^G\pi=\sum_a m_a a$ on its distinct cusps. Then
\[
 R_1^G a=m_a O,\qquad \sum_a m_a^2=|H|.
\]
These are all cusps whose restrictions contain $\pi$.
By $(\cond_E)$ the map $I_H^G$ gives a length-preserving bijection
from descents of $m\pi$ to $F_H$ onto descents of $m O$ to $F$.
\end{prop}
\begin{proof}
The coset formula gives $R_1^G I_1^G\pi=\sum_g\tw{g}{\pi}$ using
only the two outer transfers. By positivity all restrictions are
supported on this orbit. Invariance and adjunction give the first
formula, and counting $\pi$ gives the second.

For the bijection put $X=I_1^H\pi$, $Y=I_1^G\pi$ and $p=I_H^G$.
Then $pX=Y$. For a cusp $\xi$ in $X$ of multiplicity $u$, $p\xi$
has rank $cu$ with $c=[G:H]\rk\pi$. Any cusp $a$ therein occurs in
$Y$ with multiplicity $v\ge u$, so has rank $cv\ge cu$.
It follows that $p\xi=a$, $v=u$, with no other contributor to $a$.
This gives a bijection of supports preserving the weights. Descents on
either side are precisely the sums on these supports of total weight
$m$, proving the claim.
\end{proof}

The same proof gives a useful tensor statement. Assume the two
outer transfers and suppose $R_1^G a=\pi_0$
is cuspidal, $\chi$ is an invariant cusp over $E$ of any rank, and
$\pi=\pi_0\otimes\chi$ is realized by a cusp. Suppose also the weak
tensor products $a\otimes\xi$ exist as sums for every cusp $\xi$
in $I_1^G\chi$. Take $X=I_1^G\chi$, $Y=I_1^G\pi$ and
$p\xi=a\otimes\xi$. The projection formula gives $pX=Y$ and the rank
constant is $\rk\pi$. Thus tensoring gives the same length-preserving
bijection for descents of $m\chi$ and $m\pi$.
We prove the required tensor existence for finite characters below.

\section{Invariant cusps over solvable extensions}\label{solvable}
\sectionopening{In this section, we assume $G$ solvable and prove, using only transfers along solvable Galois extensions, that two cusps over $F$ restricting to a $G$-invariant cusp and to its twist by an invariant finite character differ by a finite character, and that some invariant finite twist of every $G$-invariant cusp descends to $F$ (Theorem~\ref{solv}). This defines a class $o_G(\pi)$, independent of choices, whose vanishing is equivalent to descent (Corollary~\ref{solvclass}).}

In this section $G$ is solvable. All transfers used are for Galois
solvable extensions, hence available without $(\cond_E)$. We give the
finite-order argument in detail to specify exactly the twisting allowed.
Compare \cite[Theorem 3 and \S3]{CR}. A character killed by restriction
to $E$ is a character of $G$ by class field theory. A downstairs cusp
$a$ with cuspidal restriction to $E$ admits no nontrivial such self-twist.
Indeed restriction to the cyclic subfield cut out by that character
would be reducible by Theorem~\ref{cycthm}, and further restriction
preserves nonempty summands.

\begin{thm}\label{solv}
Let $\pi$ be a $G$-invariant cusp over $E$.
\begin{enumerate}
\item If cusps $a,b$ over $F$ restrict to $\pi,\pi\theta$ for an
invariant finite character $\theta$ over $E$, then $b=a\eta$ for
a finite character $\eta$ of $F$ with $\eta_E=\theta$.
\item Some invariant finite character $\nu$ of $E$ makes $\pi\nu$
the restriction of a cusp over $F$, unitary when $\pi$ is unitary.
\end{enumerate}
\end{thm}
\begin{proof}
Remove the common real exponent. Induct simultaneously on $|G|$,
the identity extension being immediate. Take $L/F$ cyclic of prime
degree $p$ inside $E$ with $E/L$ Galois, using a prime quotient of the
nontrivial abelianization. Let $\sigma$ generate $\Gal(L/F)$ and
$s\in G$ lift it.

For (1), the restrictions $a_L,b_L$ are cuspidal since further
restriction is. By induction $b_L=a_L\eta'$ with $\eta'_E=\theta$,
$\eta'$ finite. The ratio $\tw{\sigma}{\eta'}/\eta'$ fixes $a_L$
and is killed over $E$, hence is trivial. Cyclic descent in rank one
gives $\eta_0$ over $F$ restricting to $\eta'$. It is finite since
on diagonal idele classes its $p$-th power is the restriction of
$\eta'$. The cusps $a\eta_0,b$ have equal restriction to $L$,
so a cyclic character twist adjusts $\eta_0$ to the required $\eta$.

For (2), induction supplies a finite $\Gal(E/L)$-invariant character
$\chi$ with $\pi\chi$ the restriction of a cusp $b$ over $L$.
By (1) over $E/L$,
\[
 \tw{\sigma}{b}=b\eta,\qquad \eta_E=\tw{s}{\chi}/\chi
\]
for a finite character $\eta$ of $L$. The product of its $p$ conjugates
fixes $b$ and becomes trivial over $E$ by telescoping, since $s^p$
fixes $\chi$. Thus it is trivial. Equivalently $\eta|_{C_F}$ vanishes
on norms from $L$. If nontrivial, it generates the character group of
$L/F$ since $p$ is prime. This is exactly the case ruled out by
Lapid and Rogawski, as stated in Clozel and Rajan
\cite[Theorem 1, p.~2]{CR}: for $L/F$ cyclic of
degree $d$, a generator $\sigma$, and a character $\omega$ of $C_L$
whose restriction to $C_F$ has order $d$ and vanishes on norms, no
cuspidal $b$ over $L$ satisfies $\tw{\sigma}{b}\simeq b\otimes\omega$,
with no condition relating $d$ and the rank of $b$. Here $d=p$ and $\omega=\eta$. Therefore $\eta|_{C_F}=1$.

We need $\eta=\alpha/\tw{\sigma}{\alpha}$ with $\alpha$ finite.
Write $\mu_\infty$ for the
discrete group of complex roots of unity with trivial Galois action.
Tate's theorem gives
\begin{equation}\label{tate}
 H^2_{\mathrm{cont}}(\Gamma_F,\mu_\infty)=0
 \qquad\text{\cite[Theorem 2.1.1, p.~15]{Pat}},
\end{equation}
identifying coefficients abstractly with $\Q/\Z$.
Choose $t\in\Gamma_F$ lifting $\sigma^{-1}$ by geometric Frobenius
at an unramified prime avoiding the ramification of $\eta$,
by \cite[V, Theorem 3.23]{Mil}. It is inert in $L$, so $t^p$ is
upstairs Frobenius there and $\eta(t^p)=1$ by evaluation on a
downstairs uniformizer. On $\mu_\infty\times\Gamma_L$ define
\[
 T(z,h)T^{-1}=(z\eta(h),t h t^{-1}),\qquad T^p=(1,t^p).
\]
These relations are consistent. In the semidirect product by the first
automorphism its $p$-th power is conjugation by $(1,t^p)$ by the
product identity, and $(1,t^p)$ is fixed. Quotient by the central
element $T^p(1,t^p)^{-1}$. The result is a central extension of
$\Gamma_F$ with kernel $\mu_\infty$ and a continuous section on the
$p$ clopen cosets. By \eqref{tate} it admits a continuous retraction
to $\mu_\infty$ identical on that kernel. Indeed the defect of the
section is a continuous coboundary, so multiplying the section by the
inverse cochain gives a homomorphic section and a direct product.
Let $\alpha(h)$ be the retraction on $(1,h)$. Its image is finite by
compactness, and the first relation gives
$\alpha(h)=\eta(h)\alpha(t h t^{-1})$ as required.
Now $b\alpha$ is invariant and descends by Theorem~\ref{cycthm}.
Its restriction to $E$ is $\pi\nu$ with $\nu=\chi\alpha_E$.
The ratio formula for $\eta_E$ shows that $s$ fixes $\nu$, and it
is already fixed over $L$. This proves the assertion.
\end{proof}

For any finite Galois extension and invariant finite character $\theta$
of $E$, choose $s_g\in\Gamma_F$ above $g\in G$, $s_1=1$. Set
\[
 c_\theta(g,h)=\theta(s_g s_h s_{gh}^{-1}),\qquad
 \beta_\theta=[c_\theta]\in H^2(G,\C^\times).
\]
Here the action is trivial and $\delta u(g,h)=u(g)u(h)/u(gh)$.
Associativity and invariance give the cocycle identity
$c(g,h)c(gh,k)=c(h,k)c(g,hk)$. Changing section multiplies the
cocycle by a coboundary. Moreover $\theta$ extends to $\Gamma_F$
precisely when $\beta_\theta=0$. If $c_\theta=\delta u$, use
$n s_g\mapsto\theta(n)u(g)$, and conversely evaluate an extension
on the section. Such an extension is finite since the image on the
finite-index subgroup is finite.

\begin{cor}\label{solvclass}
For solvable $G$ define $o_G(\pi)=\beta_{\nu^{-1}}$ using
Theorem~\ref{solv}. This class is independent of choices.
An invariant cusp descends exactly when $o_G(\pi)=0$.
\end{cor}
\begin{proof}
Two possible twists have ratio extending to $F$ by part (1) of
Theorem~\ref{solv}, so give the same class. If $\pi$ descends take
$\nu=1$. If the class is zero, untwist the descent of $\pi\nu$ by
an extension of $\nu^{-1}$.
\end{proof}

\section{Projective multiplicities for a general Galois group}\label{general}
\sectionopening{In this section, we drop solvability and prove, using $(\cond_E)$, that every invariant cusp has a finite invariant twist that descends, that descents of $m$ times the orbit of a cusp $\pi$ with stabilizer $H$ correspond to $m$-dimensional projective representations of $H$ with multiplier representing $o_H(\pi)$, length counting irreducible summands, and that the length of the restriction of a cusp over $F$ divides $|G|$ (Theorem~\ref{main}). We first collect facts on restriction, induction, tensor products and cyclic extensions (Lemma~\ref{uncond}); the proof of Theorem~\ref{main} occupies the next four subsections. Solvable Galois groups are treated in Section~\ref{solvableobs}, and detection of obstructions by proper subgroups in Section~\ref{detectionsec}.}
We now drop solvability. Write $o_H$ for the obstruction relative
to $E/F_H$. A projective representation with multiplier $c$ means
matrices $P(g)\in\GL_m(\C)$ satisfying $P(g)P(h)=c(g,h)P(gh)$,
up to simultaneous linear conjugacy with the multiplier fixed.
Cohomologous multipliers give the same possible dimensions by scalar
rescaling. For dimension zero we allow the empty direct sum.

The following facts are used implicitly in this paper. They need no hypothesis.
In (i) and (v)--(vi), $E/F$ is finite Galois with group $G$, as in
\S\ref{orbits}.

\begin{lem}\label{uncond}
\begin{enumerate}
\item[(i)] Let $B$ be a unitary sum over $E$ and $B'$ a weak realization of
$I_1^GB$. Then $\sum_{g\in G}\tw{g}{B}$ is a weak realization of $R_1^GB'$, strong
if $B'$ is strong. Moreover $B'$ is cuspidal exactly when $B$ is a cusp
with trivial stabilizer in $G$.
\item[(ii)] Let $k\subset K$, $A$ a sum over $k$ and $B$ one over $K$, with any
exponents. Let $Y$ over $K$ and $Z$ over $k$ be isobaric sums whose Satake
multisets at almost all places are those of $(\res A)\otimes B$ and $A\otimes(\ind B)$,
formed from \eqref{loc}. Then $Z$ is a weak realization of $\ind_{K/k}Y$. If
$\ind Y$ has a strong realization, it is $Z$. If $Y$ and $Z$ have parameters
$(\res A)_w\otimes B_w$ and $A_v\otimes(\ind B)_v$ at every place, then $Z$ is a strong
realization of $\ind Y$.
\item[(iii)] Let $K/k$ be cyclic of degree $d$ with generator $\sigma$. There is a
character $\eta$ of $C_k$ of order $d$ with kernel $\Nm_{K/k}C_K$, corresponding
to the character of $\Gal(K/k)$ with value $e^{2\pi i/d}$ at $\sigma$. Its powers
are the characters of $C_k$ trivial on norms, and $\eta_K=\one$.
\item[(iv)] A continuous $\rho\colon\Gamma_F\to\GL_n(\C)$ has finite image, and its
restrictions to the local Weil groups form a family of rank $n$ in the
sense of \S\ref{parameters}. If $\rho,\rho'$ are continuous and $\rho(\Phi_v)$,
$\rho'(\Phi_v)$ have the same eigenvalues at almost all finite $v$, then
$\rho\simeq\rho'$. So an isobaric sum matched by $\rho$ at almost all finite places
is matched by $\rho'$ exactly when $\rho'\simeq\rho$.
\item[(v)] $\theta\mapsto\beta_\theta$ is a homomorphism from the finite invariant
characters of $E$ onto $H^2(G,\C^\times)$. Its kernel consists of the $\theta$
which extend to a finite character of $\Gamma_F$.
\item[(vi)] For a cusp $\pi$ over $E$ with $H=\Stab_G\pi$, the orbit of $\pi$ has
$[F_H:F]$ members. Where restriction exists it is additive. If $B$ is a sum
over $E$, $\chi$ a finite invariant character of $E$ and $B\chi$ a weak
realization of $R_1^GA$ for a sum $A$ over $F$, then $B$ is invariant.
\item[(vii)] Every isobaric sum has a parameter at every place, of its
rank, and two isobaric sums with the same Satake parameters at almost
all places are equal.
\end{enumerate}
\end{lem}
\begin{proof}
(i) Let $v$ be a finite place of $F$, unramified in $E$, with $B$
unramified above $v$. The places above $v$ have a common residue degree
$f$, and $|\Stab_Gw|=f$. By \eqref{pol} the Satake multiset of $R_1^GI_1^GB$
at $w\mid v$ is $f\sum_{w'\mid v}\beta_{w'}$. That of $\sum_g\tw{g}{B}$ is
$\sum_g\beta_{g^{-1}w}$, which is the same since $g^{-1}w$ runs over the places
above $v$, each $f$ times. This gives the weak statement. If $B'$ is
strong, fix $w\mid v$ at any place $v$, and put $N=W_{E_w}$ and $P=W_{F_v}$. The
place $g^{-1}w$ contributes $\Ind_N^P(\tw{g}{B})_w$ to $(\ind B)_v$, since changing
embeddings of completions conjugates the construction and the local
correspondence is compatible with isomorphisms of local fields. These
places are indexed by $\Stab_Gw\backslash G$. As $E_w/F_v$ is Galois, $N$ is normal
in $P$ with quotient $\Stab_Gw$, and Mackey's formula gives
$\Res_N\Ind_N^PU=\bigoplus_{h\in\Stab_Gw}\tw{h}{U}$. Summing gives
$(\res\ind B)_w=\sum_{g\in G}(\tw{g}{B})_w$, with $\SL_2(\C)$ acting throughout.

For the criterion, $B'$ is unitary by Lemma~\ref{automatic}, and so is
$C=\sum_g\tw{g}{B}$. At the good places \eqref{projection} and \eqref{pol} give
the local identity behind \eqref{Lpair}, for the families of $B'$, $C$ and
$B$. So $L^S(s,B'^\vee\times B')=L^{S_E}(s,C^\vee\times B)$ and Lemma~\ref{pole} gives
\[
 \pair{B'}{B'}=\sum_{g\in G}\pair{\tw{g}{B}}{B}\ \ge\ \pair{B}{B}.
\]
All terms are nonnegative. Write $B=\sum_im_i\pi_i$ on distinct cusps. If
$B$ is empty so is $B'$. Otherwise $\pair{B}{B}=\sum m_i^2\ge1$, and $B'$ is a
cusp exactly when $\pair{B'}{B'}=1$. This holds exactly when $B$ is a single
cusp and $\pair{\tw{g}{B}}{B}=0$ for $g\ne1$.

(ii) At almost all places \eqref{projection} and \eqref{pol} give
$\alpha_v\otimes(\ind\beta)_v=\ind(\res\alpha\otimes\beta)_v$, which is the first claim. A strong
realization of $\ind Y$ agrees with $Z$ at almost all places, so equals $Z$
by Lemma~\ref{pole}. Under the last hypothesis, \eqref{projection} gives
$\bigoplus_{w\mid v}\Ind(\Res A_v\otimes B_w)=A_v\otimes\bigoplus_{w\mid v}\Ind B_w$ at every place.

(iii) Artin reciprocity identifies $C_k/\Nm_{K/k}C_K$ with $\Gal(K/k)$
\cite[I, Theorem 1.1, and V, Proposition 5.2 and Theorems 5.3, 5.5]{Mil},
in the convention of \S\ref{parameters}. Compose with the isomorphism
$\Gal(K/k)\to\mu_d$, $\sigma\mapsto e^{2\pi i/d}$. The characters of a cyclic group are the
powers of a faithful one. Finally $\eta_K=\eta\circ\Nm_{K/k}=\one$.

(iv) The group $\GL_n(\C)$ has a neighbourhood of $1$ containing no
nontrivial subgroup, so $\ker\rho$ is open. Its fixed field $N$ is finite
Galois over $F$. At finite $v$ unramified in $N$ the restriction to $W_{F_v}$
is trivial on inertia. Finite image makes every $\rho(w)$ semisimple, and
at infinity averaging over the cosets of $\C^\times$ gives semisimplicity.
For the second claim choose $N$ for both $\rho$ and $\rho'$. Every element of
$\Gal(N/F)$ is the Frobenius at infinitely many unramified places
\cite[V, Theorem 3.23]{Mil}, hence outside any finite set. So the two
characters agree on $\Gal(N/F)$. Representations of a finite group are
semisimple by averaging, and Lemma~\ref{chardet} gives $\rho\simeq\rho'$.

(v) With one fixed section, $c_{\theta\theta'}=c_\theta c_{\theta'}$ pointwise. Surjectivity
is proved in \S\ref{compare}, and the kernel is identified after the proof
of Theorem~\ref{solv}.

(vi) The orbit is in bijection with $G/H$, and $[G:H]=[F_H:F]$ by Galois
theory. Additivity follows from that of \eqref{loc} and Lemma~\ref{pole}.
Restrictions are invariant, as noted before Theorem~\ref{cycthm}. Since $\chi$
is invariant, $\tw{g}{(B\chi)}=(\tw{g}{B})\chi$. So $(\tw{g}{B})\chi=B\chi$, and twisting by
$\chi^{-1}$ gives $\tw{g}{B}=B$.

(vii) The first claim is the construction in \S\ref{parameters}. The second
is Lemma~\ref{pole}.
\end{proof}

In (ii) the strong conclusion from weak tensor products needs strong
induction of $Y$. This holds for towers of cyclic extensions by
Theorem~\ref{cycthm}, and for every $K/k$ under (LG) by
Proposition~\ref{lgprop}. Without it only the weak conclusion is proved.

\begin{thm}\label{main}
Every invariant cusp admits a finite invariant
twist descending to a cusp, and Corollary~\ref{solvclass} holds.
For any cusp $\pi$ of $E$ put $H=\Stab_G\pi$.
Descents of $m\sum_{gH}\tw{g}{\pi}$ correspond, after choices,
to isomorphism classes of dimension $m$ projective representations
of $H$ with one fixed multiplier representing $o_H(\pi)$. Length counts the irreducible summands,
so cuspidal descent requires an irreducible representation of that
dimension. An arbitrary sum descends precisely when it is invariant
and each orbit multiplicity satisfies this dimension condition.
For a cusp downstairs the length of its restriction divides $|G|$.
\end{thm}

The construction of the finite twist for arbitrary $G$ must be
justified before projective representations are used to classify
the fibers.

\subsection{Finite character theory used in the proof}
\sectionopening{In this subsection, we recall the facts on complex representations of finite groups used in the proof of Theorem~\ref{main}, and prove that the integral character group of a finite group is spanned by inductions of linear characters of elementary subgroups (Lemma~\ref{brauer}).}
Call $D$ elementary if it is a direct product of a $p$-group and a
cyclic group of order prime to $p$, for some $p$. We recall proofs
of the induction facts we need. Complex representations of finite
groups split by averaging a projection. Schur's lemma follows by taking
an eigenspace of an endomorphism. Averaging on a Hom space projects
onto intertwiners, so taking traces identifies the inner product of
characters with the dimension of this space. Evaluation at the identity
coset gives the induction adjunction, since an intertwiner on induced
vectors is determined by $1\otimes v\mapsto f(v)$, extended by
$g\otimes v\mapsto gf(v)$. Restricting the coset sum and partitioning
into orbits proves the double coset formula as in
Proposition~\ref{mackey}. In particular irreducibles form an orthonormal
basis of the integral character group, and the regular representation
contains each with multiplicity its dimension.

\begin{lem}\label{brauer}
The integral character group of a finite group $J$ is spanned by
inductions of linear characters of elementary subgroups.
\end{lem}
\begin{proof}
First allow all characters of elementary subgroups. Their inductions
span an ideal $\mathfrak a$ in the character ring $R(J)$ by
\eqref{projection}. Embed $R(J)$ by evaluation into
$B=\prod_{g\in J}\Z[\zeta_{|J|}]$. This ring is a finite faithful
module over $R(J)$, being finitely generated over $\Z$.
If $\mathfrak a$ is proper choose a maximal ideal $\mathfrak m$
containing it. Then $\mathfrak m B\ne B$. Otherwise a finite generating
column of $B$ would be fixed by a matrix with entries in $\mathfrak m$,
and multiplying by the adjugate shows a determinant congruent to one
modulo $\mathfrak m$ annihilates $B$, impossible. A maximal ideal of
$B$ above $\mathfrak m B$ is evaluation at some $g$ followed by
reduction to a field of characteristic $p>0$ (a field finitely
generated as an abelian group cannot have characteristic zero).
The $p$-part of $g$ is invisible there since $p$-power roots reduce
to one. Let $h$ be the prime-to-$p$ part. Take
$D=\langle h\rangle\times P$ with $P$ a Sylow $p$-subgroup of
$C_J(h)$. Extend each character $\lambda$ of $\langle h\rangle$
trivially across $P$. Then
\[
 \sum_{\lambda}\lambda(h)^{-1}(\Ind_D^J\lambda)(h)
             =|\langle h\rangle|[C_J(h):D].
\]
In the coset trace only $xD$ with $x^{-1}hx\in D$ occur, and this
element lies in $\langle h\rangle$ by its order. The cyclic character
sum keeps exactly $x^{-1}hx=h$. The answer survives reduction modulo
$p$, contradicting membership of every induction in $\mathfrak m$.

It remains to treat an irreducible of an elementary group. The central
cyclic factor acts by scalars, so it suffices to treat a $p$-group.
Induct on the order, passing to the faithful quotient if necessary and
inflating the inducing subgroup and character. In the nonabelian
faithful case pick a noncentral element central modulo the center,
possible by the class equation in the quotient. It and the center
generate an abelian normal subgroup. Its weight spaces form one orbit
by irreducibility and there is more than one, by faithfulness and
noncentrality. The representation on one weight space is irreducible
under its proper stabilizer, since translates of any invariant subspace
would span a subrepresentation. Induction from this space gives the
original representation by the direct sum of its translates. Induct
on the stabilizer and use transitivity. Abelian irreducibles are linear.
\end{proof}

\subsection{Lifts when a single descent is known}
\sectionopening{In this subsection, we consider an invariant cusp $\pi_0$ over $E$ which is the restriction of a cusp $a$ over $F$, and show that the cusps over $F$ lying above a twist $\pi_0\theta$ by an invariant finite character correspond to the irreducible representations $r$ of a finite central extension of $G$ on which the kernel acts by $\theta$, each restricting to $\dim r$ copies of $\pi_0\theta$.}
Let $\pi_0$ be an invariant cusp over $E$ with $R_1^G a=\pi_0$. Every
$R_D^G a$ is cuspidal by positivity. It has no self-twist by a
nontrivial character of $D$ inflated to $F_D$. Indeed the corresponding
cyclic restriction would be reducible, contradicting the further
restriction to $E$ by $(\cond_E)$.

Let $\theta$ be a finite invariant character of $E$. The finite group
$J=\Gamma_F/\ker\theta$ is a central extension of $G$ by
$Z=\Gamma_E/\ker\theta$. Irreducibles of $J$ on which $Z$ acts by
$\theta$ are exactly irreducible projective representations of $G$
of multiplier $c_\theta$. Evaluate on $s_g$ in one direction, and use
$n s_g\mapsto\theta(n)P(g)$ in the other. In particular the multiplier
here has the positive sign.

\begin{lem}\label{labels}
For each such irreducible $r$ of $J$ there is a
distinct cusp denoted $a[r]$ with good parameters those of $a$ tensored
with $r(\Phi_v)$ and
\[
 R_1^G a[r]=(\dim r)\pi_0\theta.
\]
These are all cusps above $\pi_0\theta$.
\end{lem}
The proof uses $(\cond_E)$ for the extension $E/F$ at hand. When $G$ is
nilpotent this condition follows directly from Theorem~\ref{cycthm}, since every
inclusion of subgroups is then a tower of cyclic extensions.
\begin{proof}
Project the expression from Lemma~\ref{brauer} to the $\theta$-space
for $Z$. For a term $\Ind_L^J\lambda$, induction first to $LZ$
gives zero after projection if the characters disagree on $L\cap Z$,
and otherwise the one-dimensional extension $lz\mapsto
\lambda(l)\theta(z)$. Indeed in the coset basis indexed by $Z/(L\cap Z)$
each compatible central character occurs once. Induction from $LZ$
commutes with the projection by centrality. We thus have an integral
expression in $\Ind_{\widetilde D}^J\lambda$, with $\widetilde D$
the preimage of $D\le G$ and $\lambda|_Z=\theta$.

Replace each such term by
\begin{equation}\label{replace}
 I_D^G\big((R_D^G a)\lambda\big)
\end{equation}
where $\lambda$ denotes also the finite character of $F_D$.
The Gram matrix of the replacements is exactly that of the original
terms. Indeed apply both adjunctions and the double coset formula.
For each double coset one pairs two twists of the same restriction of
$a$ to the intersection field, since $a$ is defined over $F$.
Their ratio is a character trivial on $\Gamma_E$, as both restrict
there to $\theta$. The no-self-twist observation makes the pairing
one for identical characters and zero otherwise. This is also the
finite group calculation in $J$, whose double cosets are identical
since the subgroups contain $Z$.

It follows that all relations are respected (a relation goes to a
vector of squared norm zero), and we have an integral isometry.
An irreducible gives a virtual sum of norm one, hence a signed cusp.
Ranks in \eqref{replace} are $\rk(a)$ times the dimensions of the
induced representations, so the sign is positive. Restriction to $E$
in \eqref{replace} gives $[G:D]$ copies of $\pi_0\theta$.
The good parameter assertion follows by the coset formula and
\eqref{projection}, with cancellation of virtual terms in the
semisimple local category. If the intermediate transfers are strong, the identical replacement
argument gives tensor parameters at every place. Indeed finite
characters localize by reciprocity and \eqref{projection} holds on
all local groups. Equality of virtual representations on the finite group
remains equality on restriction to any local group, and cancellation
holds there. In particular this strengthening applies to nilpotent
$G$. Finally,
$\sum_r(\dim r)^2=|G|$ in this central character, since the
$\theta$-space of the regular representation has one dimension per
$Z$-coset. Proposition~\ref{fib} now gives exhaustion.
\end{proof}

For $\theta=1$ these are ordinary representations of $G$.
For virtual representations we extend additively. Restriction to $F_D$ replaces
$a$ and the representation by their restrictions. Conjugation transports both
and twisting by a character of $G$ twists the representation. In each case the
good Frobenius matrices give the assertion by uniqueness, using the
power $f_w$ under restriction. In particular all single descents of
$\pi_0$ differ by characters of $G$. Taking $a=\one$ gives the cusps
restricting to copies of $\theta$. For general $a$, tensoring these
with $a$ gives exactly $a[r]$ by their parameters, proving the tensor
existence asserted after Proposition~\ref{fib} in this case.

\subsection{Making the elementary descents compatible}
\sectionopening{In this subsection, we construct, using $(\cond_E)$, for a $G$-invariant cusp $\pi$ an invariant finite character $\nu$ such that $\pi\nu$ descends to $F$, by first making twists of $\pi$ descend over every Sylow and every elementary subgroup with Theorem~\ref{solv} and then combining single descents over elementary subgroups by means of Lemma~\ref{brauer}.}
Let $\pi$ be $G$-invariant. For each Sylow subgroup $P$ of $G$ choose
a $P$-invariant finite character $\nu_P$ making $\pi\nu_P$ descend
to $F_P$ by Theorem~\ref{solv}. For the construction take one $P$
for each prime divisor of $|G|$. The trivial group needs no argument.
Set
\[
 \Psi_P=\prod_{gP\in G/P}\tw{g}{\nu_P},\qquad
 \nu=\prod_P\Psi_P^{a_P},\qquad \sum_P a_P[G:P]=1.
\]
The integers exist because no prime divides every index.
Each $\Psi_P$ is invariant. For any Sylow subgroup $Q$, the ratio
$\Psi_P/\nu_Q^{[G:P]}$ extends to $F_Q$. To see this, group the
cosets by $Q$-orbits. At $gP$ the stabilizer is $D=Q\cap gPg^{-1}$.
Both twists $\pi\,\tw{g}{\nu_P}$ and $\pi\nu_Q$ descend to $F_D$.
By Theorem~\ref{solv}(1) their character ratio extends to $F_D$.
Induce this finite Galois character from $\Gamma_{F_D}$ to
$\Gamma_{F_Q}$ and take the determinant. On $\Gamma_E$ the matrix is
diagonal in the coset basis, giving exactly the product of the ratios
on that orbit. Multiplying the determinants proves the assertion.
Therefore $\nu/\nu_Q$ extends to $F_Q$, and $\pi_0=\pi\nu$ descends
over every Sylow subgroup.

For an elementary subgroup $H$ we claim that $\pi_0$ descends to
$F_H$. Use Theorem~\ref{solv}(2) to find an $H$-invariant finite twist
$\gamma$ of $\pi_0$ which descends. For each Sylow $Q$ of $H$,
$\pi_0$ already descends over $Q$ by restriction from a Sylow of
$G$ containing it. These restrictions are cyclic towers because
subgroups of $p$-groups are subnormal. For $H=1$ simply take $\pi_0$.
For $H\ne1$, by part (1) the character $\gamma$ therefore extends
to $F_Q$. The determinant construction extends $\gamma^{[H:Q]}$
to $F_H$. The indices have greatest common divisor one, so $\gamma$
extends, and we can untwist.

Choose a single descent $b_H$ of $\pi_0$ over each elementary subgroup.
They need not agree on intersections. Form the virtual sum
\[
 V=\sum_P a_P I_P^G b_P,\qquad R_1^G V=\pi_0.
\]
For each $H$ as above, every constituent in the expansion of
$R_H^G V$ lies over $\pi_0$ by positivity before taking signed sums.
By Lemma~\ref{labels} with $\theta=1$ write $R_H^G V=b_H[r_H]$
for a virtual ordinary representation $r_H$ of $H$ of dimension one.
Set
\[
                 d_H=b_H\det r_H .
\]
The determinant of a difference is the quotient of determinants.
Replacing $b_H$ by $b_H\lambda$ replaces $r_H$ by
$r_H\lambda^{-1}$ and its determinant by $(\det r_H)\lambda^{-1}$
because the virtual dimension is one. This proves independence of
the choice. By the compatibility following Lemma~\ref{labels},
$d_H$ restricts to $d_D$ for $D\le H$ and conjugates to
$d_{gHg^{-1}}$. Indeed the restriction of $V$ is transitive and
its conjugate is the same virtual sum over the conjugate field.
Subgroups of elementary groups are elementary by the coprime splitting.

Now write $\one_G=\sum_i n_i\Ind_{H_i}^G\lambda_i$ by
Lemma~\ref{brauer}. Replace this expression by
$\sum_i n_i I_{H_i}^G(d_{H_i}\lambda_i)$. Its squared norm is one.
For each double coset the two cusps over the intersection before
twisting are the same $d_D$ by compatibility. As in
Lemma~\ref{labels}, the pairing counts precisely the matching
characters. Its rank is $\rk\pi_0$ and its restriction is $\pi_0$
because $\sum_i n_i[G:H_i]=1$. Thus it is a genuine cusp descending
$\pi_0$. This argument used Lemma~\ref{labels} only where a single
descent had already been constructed.

\subsection{Conclusion and divisibility}
\sectionopening{In this subsection, we define $o_G(\pi)$ for a general Galois group from the descent of the previous subsection, show that it does not depend on the chosen twist, and complete the proof of Theorem~\ref{main}, including the criterion for sums and the divisibility of the length of a restriction by $|G|$.}
Choose the preceding descent $a$ of $\pi_0=\pi\nu$ and set
$o_G(\pi)=\beta_{\nu^{-1}}$. Lemma~\ref{labels} with
$\theta=\nu^{-1}$ proves the dimension criterion for invariant $\pi$.
For any other valid twist $\nu'$ apply the lemma with
$\theta=\nu'/\nu$. A one-dimensional representation exists, so
$\beta_{\nu'/\nu}=0$ and the class is independent. It follows also
that $o_G(\pi\theta)=o_G(\pi)+\beta_\theta$ for every invariant finite
character. Apply this construction over $F_H$ for a general orbit
and use Proposition~\ref{fib}. The orbit has size $[G:H]=[F_H:F]$
by the bijection of cosets with conjugates. Distinct orbits have
disjoint possible preimages by the same proposition. This proves the
criterion for sums, including the empty sum.

For completeness, let $r$ be an irreducible projective representation for $H$
of degree $b$, using the root-of-unity multiplier $c=c_\theta$.
We show $b\mid |H|$. Use the algebra with basis $e_g$,
$e_g e_h=c(g,h)e_{gh}$. Conjugation by $e_x$ permutes this basis up
to roots of unity. If a centralizer element scales $e_g$ nontrivially,
then $\tr r(e_g)=0$. Otherwise the sum of the conjugates of $e_g$
over $H/C_H(g)$ is central. Its scalar action is
$[H:C_H(g)]\tr r(e_g)/b$ and is an algebraic integer. Indeed its
multiplication matrix has entries in a cyclotomic integer ring, so its
monic characteristic polynomial annihilates the central element
by applying it to the identity. Each trace is also an algebraic integer
since the matrices have finite order. Averaging conjugation on
$\operatorname{End}(\C^b)$ projects onto the scalars. Taking traces
gives $\sum_g|\tr r(e_g)|^2=|H|$, as the matrices are unitarizable
by averaging over the finite central extension. Dividing by $b$ and
grouping into conjugacy classes expresses $|H|/b$ as a sum of the
central scalars times conjugate traces. This rational algebraic integer
is integral. The restriction length of a cusp is $[G:H]b$, hence divides
$|G|$. This finishes the proof of Theorem~\ref{main}.

\section{Projective multiplicities for solvable Galois groups}\label{solvableobs}
\sectionopening{In this section, we prove for solvable $G$ a recursion for restriction multiplicities (Theorems~\ref{recsol} and~\ref{soltwist}), compare obstructions on subgroups and along a normal nilpotent subgroup (Lemma~\ref{resab} and Proposition~\ref{obsdifference}), and prove the projective multiplicity criterion along a normal series with nilpotent factors without $(\cond_E)$ (Theorem~\ref{nilcyc} and Corollaries~\ref{class2} and~\ref{layerbound}).}

\subsection{An orbit recursion for every solvable Galois group}\label{orbitrec}
\sectionopening{In this subsection, we prove for solvable $G$, using only cyclic transfers, a recursion along an abelian normal subgroup for the multiset $\mathcal M_G(\pi)$ of restriction multiplicities of the cusps above $\pi$, which decides which sums over $E$ descend and counts descents by length (Theorem~\ref{recsol}). We also show that a suitable invariant finite-order twist, trivial at a given finite set of places whose decomposition groups have cyclic Sylow subgroups, makes the orbit sum of $\pi$ the strong restriction of a cusp over $F$ (Theorem~\ref{soltwist}).}

We give a criterion requiring only cyclic transfers. It applies to
all solvable $G$ and does not require any transfer from a nonnormal
stabilizer field. For a cusp $\pi$ over $E$ put
\[
 \mathcal M_G(\pi)
   =\big\{\!\big\{\pair{R_1^G a}{\pi}\ :\
        a\ \text{a cusp over }F,\ \pair{R_1^G a}{\pi}>0
     \big\}\!\big\}.
\]
Each distinct cusp contributes one entry. This is finite by Proposition~\ref{fib}.
Here $H=\Stab_G\pi$.

\begin{thm}\label{recsol}
Let $G$ be solvable. For $G=1$ the list is $(1)$. Otherwise choose
a nontrivial abelian normal subgroup $N$ of $G$ and put $Q=G/N$,
$D=H\cap N$. Construct the cusps $B$ over $E^N$ above $\pi$ by
decomposing $I_1^N\pi$. Retain one $B$ per $Q$-orbit meeting this
list and write
\[
 b_B=\pair{R_1^N B}{\pi},\qquad
 T_B=\Stab_Q B,\qquad S_B=\{h\in H:hN\in T_B\}.
\]
Then $S_B/D\simeq T_B$ and
\begin{equation}\label{solrec}
 \mathcal M_G(\pi)=
 \bigsqcup_B\big\{\!\big\{
           [H:S_B]\, b_B\,t\ :\ t\in\mathcal M_Q(B)
                   \big\}\!\big\}.
\end{equation}
Every entry divides $|H|$. The length of the restriction of any
cusp over $F$ divides $|G|$. An arbitrary sum over $E$ descends
exactly when it is invariant and its multiplicity on each orbit is
a nonnegative integral combination of the entries for that orbit.
The number of descents of $m$ copies of one orbit, sorted by length,
is given by
\[
 \sum_{a:\ R_1^G a=m O} y^{\operatorname{length}(a)}
   =[x^m]\prod_{j\in\mathcal M_G(\pi)}(1-y x^j)^{-1},
 \qquad O=\sum_{gH}\tw{g}{\pi},
\]
where the sum on the left is over isobaric sums.
\end{thm}
\begin{proof}
The last nontrivial derived subgroup supplies a choice of $N$.
All fields in the recursion are connected by solvable Galois
extensions. For each $B$ its restriction to $E$ is $b_B$ copies
of the $N$-orbit of $\pi$, by Proposition~\ref{fib}. Hence any
element of $G$ whose image fixes $B$ preserves that orbit and lies
in $NH$. This gives $T_B=S_B/D$. Among the distinct members of the
$Q$-orbit of $B$, precisely $[H:S_B]$ have restrictions containing
$\pi$, since these members are its translates under $H$.
A cusp downstairs above $B$ restricts to $t$ copies of its $Q$-orbit,
so further restriction gives the stated multiplicity. Distinct
$Q$-orbits give disjoint sets of downstairs cusps. Transitivity
shows they exhaust the possibilities.

Since $N$ is abelian, hence nilpotent, $(\cond_E)$ holds directly
for $E/E^N$, and the dimension and divisibility proof of
Theorem~\ref{main} over $E^N$ gives $b_B\mid |D|$.
Inductively $t\mid |S_B/D|$, so the displayed product divides $|H|$.
Multiplication by the orbit size gives the length assertion.
Finally each cusp downstairs contributes one multiple of one
upstairs orbit. Arbitrary multiplicities of this cusp give a
geometric series in $y x^j$. Multiplying these series proves
the criterion and count, including $m=0$.
\end{proof}

This recursion uses the actual action on the intermediate cusps.
It does not yet calculate the answer solely from a multiplier of $H$.
For example, at each step $N$ may be chosen as above even if
$F_H/F$ has no tower of cyclic subextensions.

\begin{thm}\label{soltwist}
Let $E/F$ be solvable Galois, $H=\Stab_G\pi$ and $P$ a finite set
of finite places of $F$ whose decomposition groups in $E/F$
have cyclic Sylow subgroups. This includes any finite set of
unramified places. There is an
$H$-invariant finite-order character $\theta$ of $E$, trivial at
all places over $P$, such that $\Stab_G(\pi\theta)=H$ and
\[
               \sum_{gH}\tw{g}{(\pi\theta)}
\]
is the strong restriction of a cusp over $F$. The real exponent
is unchanged. In particular one can assign finite characters
equivariantly to all cusps over $E$, once for each orbit,
so that twisting every occurrence by its assigned character makes
every invariant isobaric sum descend.
\end{thm}
\begin{proof}
Induct on $|G|$, starting with the trivial character for $G=1$.
By Theorem~\ref{solv} over $F_H$ choose an $H$-invariant finite
character $\mu$ such that $\pi\mu$ descends to a cusp $a$ there.
Take an odd place $v$ of $F$ outside $P$ split completely in $E$,
with $\pi$ unramified everywhere above it, by Chebotarev
\cite[V, Theorem 3.23]{Mil}. At the places over $P$ we can require
$\mu$ trivial. Over $v$ we can require it ramified at precisely
one $H$-orbit of places, trivial at the rest. Indeed at a place over $P$ the
local character of $\mu$ is fixed by the local decomposition
subgroup of $H$, whose Sylow groups are cyclic. Every multiplier
on that subgroup vanishes in cohomology by the cyclic and index
arguments in Section~\ref{compare}. Thus the local character
extends to a finite character of the underlying completion of
$F_H$ by the same section formula as for $\beta$ and local
reciprocity \cite[I, Theorem 1.1]{Mil}. The extension is continuous
since the subgroup of the local absolute Galois group is open.
Prescribe its inverse there. On all conjugate places over this
place the pullback also cancels $\mu$ by invariance. Over the
split prime $v$ prescribe on $F_H$ the quotient of the desired
character by the original one, using for the selected orbit a
nontrivial quadratic residue character with uniformizer value one.
Globalize by \cite[Theorem 2.2]{Wang}, allowing
the doubled exponent. Twist $a$ by this character and multiply
$\mu$ by its pullback. Since $G$ acts freely and transitively on
the places above $v$, the setwise stabilizer of the selected orbit
is exactly $H$. It is detected by the ramification of $\pi\mu$,
so the stabilizer of this cusp is precisely $H$.

Choose $N,Q,D$ as in Theorem~\ref{recsol}. Since $D$ is normal in
$H$, the restriction $a_D$ of $a$ to $F_D$ exists, is $H$-invariant,
and is cuspidal by positivity since it restricts further to $\pi\mu$.
Form $B=I_D^N a_D$ over $E^N$. Its restriction to $E$ is
$\sum_{nD\in N/D}\tw{n}{(\pi\mu)}$ by the coset formula. The terms
are distinct and form a single $N$-orbit. The restriction of each
constituent of $B$ is invariant under $N$ and nonempty, hence $B$
is a cusp. Its stabilizer in $Q$ is $NH/N$. Indeed $H$ preserves
$a_D$ and normalizes the induction data, and any element preserving
$B$ preserves that $N$-orbit.

The condition on $P$ persists in $E^N/F$ since its decomposition
groups are quotient groups of the original ones and Sylow groups
map onto Sylow groups. By induction for $E^N/F$ with $P\cup\{v\}$ there is a finite
$NH/N$-invariant character $\lambda$ of $E^N$, trivial above these
places, such that the full orbit sum of $B\lambda$ descends to
a cusp over $F$ with the prescribed stabilizer for $B\lambda$.
Set $\theta=\mu\lambda_E$. It is $H$-invariant, and the prescription
at $v$ keeps the stabilizer of $\pi\theta$ equal to $H$. Restrict
the downstairs cusp all the way to $E$. Representatives of $G/NH$
followed by representatives of $N/D$ give representatives of $G/H$,
so the resulting sum is the one claimed. The exponent assertion
follows from unitarity of the characters and preservation of real
exponents by cyclic transfers.

Choose one such $\theta$ per orbit representative and assign its
conjugate to each translate. The assignment is well-defined by
$H$-invariance. Addition of the descents, repeated with the given
multiplicities, gives the simultaneous assertion.
\end{proof}

\subsection{Comparing obstructions on subgroups}\label{compare}
\sectionopening{In this subsection, we study when the intermediate cusps in \eqref{solrec} can be replaced by the single class $o_H(\pi)$, introduce the Bogomolov multiplier $B_0(T)$ and the condition $\mathcal D(G,A)$, and prove for solvable $G$ that $o_A(\pi)=o_G(\pi)|_A$ for every abelian subgroup $A$ and every $q$-subgroup $A$ satisfying $\mathcal D(G,A)$ (Lemma~\ref{resab}).}

We next study when the intermediate cusps in \eqref{solrec} can be
replaced by the single finite-group datum $o_H(\pi)$. We use
\[
 B_0(T)=\ker\left(H^2(T,\C^\times)\longrightarrow
        \prod_{A\le T,\ A\ \mathrm{abelian}}H^2(A,\C^\times)\right),
\]
the Bogomolov multiplier. We recall two elementary tools.

First, a class with trivial restriction to $P\le T$ is killed by
$[T:P]$. In the twisted algebra $e_g e_h=c(g,h)e_{gh}$, the
subalgebra on $P$ has a one-dimensional module by the coboundary
condition. Inducing gives a projective representation of degree
$[T:P]$ since coset representatives give a free right module basis.
Taking determinants proves the assertion. In particular restriction
to the Sylow subgroups detects a class, by coprimality of the indices.
Classes on a cyclic group are trivial since the twisted algebra
is generated by one invertible element whose power of order the
group size is scalar, and choosing a root gives a one-dimensional
module.

Second, every class in $H^2(T,\C^\times)$ for a finite Galois group
$T$ is $\beta_\chi$ for a finite invariant character of the top field.
For a normalized cocycle $c$, multiplication of the cocycle identity
over the last variable gives $c^{|T|}=\delta u$ with
$u(g)=\prod_h c(g,h)$. Dividing by the coboundary of pointwise
$|T|$-th roots, taking $1$ at the identity, gives a cohomologous
cocycle with values in $\mu_{|T|}$. Inflate it to the absolute
Galois group of the bottom field and write it as $\delta b$ by
\eqref{tate}. On the absolute group of the top field $b$ is a finite
character by compactness. It is invariant because
$b(xn)=b(x)b(n)=b(xnx^{-1})b(x)$ for $n$ in that subgroup.
Evaluating on $s_g,s_h$ gives $[c]=\beta_\chi$ for $\chi$ the
inverse of this character.

We will use one further detection condition on a finite $q$-group $T$.
A section means a quotient of a subgroup. Write $(*)_T$ if, for
every section $J$ of $T$ with cyclic center, the map
\[
 H^2(J,\C^\times)\longrightarrow
                \prod_{B<J} H^2(B,\C^\times)
\]
is injective, with $B$ running over proper subgroups. This condition
passes to sections. It holds for abelian $T$ by the cyclic argument.
If $(*)_T$ holds, a $T$-invariant cusp known to descend over every
proper subgroup descends over $T$ whenever its center is cyclic.
Indeed choose a single twisted descent over $T$. Its restriction
to the fixed field of any subgroup is available by nilpotence
and is still cuspidal by positivity. Thus the obstruction computed
over that subgroup is the ordinary restriction of the class. Apply
injectivity and Corollary~\ref{solvclass}.

Only certain sections occur in this argument. For a finite group $X$
and a $q$-group $T$ write $\mathcal D(X,T)$ if the same injectivity
holds for every section $J$ of $T$ which occurs as follows.
Take $B\le X$ a $q$-group normalizing $V_0\triangleleft V_1\le X$,
with $V_1/V_0$ nonzero elementary abelian of exponent $p\ne q$.
Require that this is a simple $\mathbb F_p[B]$-module and that
$J$ is isomorphic to the image of $B$ acting by conjugation on it.
Thus $J$ acts faithfully and irreducibly. Its center is cyclic.
Indeed the commutative algebra generated by the center in the
endomorphisms of the module is a finite field, since each nonzero
element has invariant kernel and is therefore invertible by
taking powers. A finite subgroup of a field's units is cyclic,
having an element of order its exponent by taking prime parts
and at most that many roots of the corresponding polynomial.
In particular $(*)_T$ implies $\mathcal D(X,T)$ for every $X$.

The condition $\mathcal D$ passes to sections in \emph{both}
variables. In a quotient of a subgroup of $X$, lift the two
normalized groups to their preimages in that subgroup. A Sylow
$q$-subgroup of the preimage of $B$ maps onto $B$ by the order
formula, so the action lifts with unchanged image. We use
\emph{a single descent} for a cusp whose restriction consists of
one copy of the specified cusp. There is no uniqueness assertion.

\begin{lem}\label{resab}
Let $G$ be solvable and $\pi$ a $G$-invariant cusp. For every
$q$-subgroup $A\le G$ satisfying $\mathcal D(G,A)$, and also for every
abelian $A\le G$, one has
\[
                  o_A(\pi)=o_G(\pi)|_A .
\]
In particular a single descent to $F$ implies a single descent
to $F_A$.
\end{lem}
\begin{proof}
Restriction of $\beta$ uses the same character and a restricted
section. By twisting it suffices to prove the assertion about
single descents. Let $a$ over $F$ restrict to $\pi$.
First let $A$ be a $q$-group as stated. Induct lexicographically
on $(|A|,|G|)$, starting with $A=1$. If restriction to proper subgroups detects classes on
$A$, induction gives the claim on all proper subgroups and the
obstruction argument preceding the definition of $\mathcal D$
finishes.

Otherwise take a minimal nontrivial normal subgroup $V$ of $G$.
It is elementary abelian of some prime exponent $p$, since its
derived group is proper by solvability, and its elements killed by
$p$ then form a nontrivial characteristic subgroup. The restriction
of $a$ to $E^V$ is cuspidal since $\pi$ is. By induction on $G/V$
this cusp descends to $F_{VA}$ because $VA/V$ is a quotient of $A$.
If $VA<G$ use induction on $VA$ to finish. If $p=q$ and $VA=G$,
use nilpotence of $G$.

Suppose $VA=G$, $p\ne q$. Then $G=V\rtimes A$ with $V$ an
irreducible $\mathbb F_p[A]$-module by minimality. Write $C$
for the kernel of the action. If $C=1$ the action on $V$
realizes $A$ itself, so $\mathcal D(G,A)$ gives the detection
just treated. Thus $C\ne1$. It is normal in $G$
since it centralizes $V$. Restrict to $F_C$ and apply induction for
the smaller subgroup $A/C$ of $G/C$. This gives the descent.

Finally for abelian $A$, apply this result on every Sylow subgroup
of $A$, both for the ambient group $G$ and for $A$. Sylow detection
proves equality over $A$.
\end{proof}

For a general subgroup $S\le G$ the difference
$o_S(\pi)-o_G(\pi)|_S$ thus lies in $B_0(S)$ by applying the lemma
to both groups. Moreover it is killed by $\rk\pi$. In fact after
twisting to $o_G(\pi)=0$, the central character of $\pi$ comes
from $F$ by the norm, by the unramified determinants and
Lemma~\ref{pole}. Its restriction formula factors through the
norm to $F_S$. If $\pi\nu$ descends over $S$, comparison of
central characters shows that $\nu^{\rk\pi}$ extends to $F_S$.
The extension has finite order since its $|S|$-th power on ideles
is the value of that finite character on diagonal ideles. This
proves the claim.

\subsection{The obstruction at one step}\label{onestep}
\sectionopening{In this subsection, for solvable $G$ and a normal nilpotent subgroup $N$, we define the discrepancy $e_\rho$ in \eqref{discrep} between the obstruction of a cusp over $E^N$ above $\pi$ and the multiplier of a projective extension, and prove that $nm\,e_\rho=0$ and that for elementary abelian $N$ the class $e_\rho$ lies in $B_0(U)$ (Proposition~\ref{obsdifference}). We also prove two descent statements, for tensor products with finite-image representations (Lemma~\ref{blocks}) and for inductions of cusps with free orbit (Lemma~\ref{freeorbit}).}
Let $G$ be solvable, $N$ a normal nilpotent subgroup, $Q=G/N$,
$\pi$ a cusp over $E$, $n=\rk\pi$, $H=\Stab_G\pi$ and $D=H\cap N$.
Remove a real twist if necessary. By Theorem~\ref{solv} over $F_H$ choose
a finite $H$-invariant character $\theta$ and a cusp $a$ restricting
to $\pi\theta^{-1}$. Thus $o_H(\pi)=\beta_\theta$.
Put $J=\Gamma_{F_H}/\ker\theta$ with central subgroup
$Z=\Gamma_E/\ker\theta$, and denote preimages in $J$ by tildes.
Since $D$ is normal in $H$, restriction of $a$ to $F_D$ is available
and gives an $H$-invariant cusp $a_D$ by positivity.

Apply Lemma~\ref{labels} to $D$ and Proposition~\ref{fib} to $N$,
both nilpotent. The cusps over $K=E^N$ whose restrictions contain
$\pi$ are exactly
\[
 B_\rho=I_D^N(a_D[\rho]),\qquad
 \rho\in\Irr(\widetilde D),\quad \rho|_Z=\theta\cdot 1_{\dim\rho}.
\]
Each restricts to $\dim\rho$ copies of the $N$-orbit sum of $\pi$.
An element $h$ of $H$ carries $B_\rho$ to $B_{{}^h\!\rho}$, with
the representation conjugated by a lift of $h$ in $J$. Indeed the good tensor
parameters defining the representation have this property since $a_D$ is
invariant. Transport commutes with induction by the coset model,
and uniqueness gives the assertion. Changing the lift by $Z$ has
no effect. An element of $G$ preserving the $N$-orbit of $\pi$
belongs to $NH$. Thus $Q$-orbits meeting this list are indexed by
$H$-orbits of representations. If $S$ stabilizes $\rho$ in $H$, the stabilizer
of $B_\rho$ in $Q$ is $U=NS/N\simeq S/D$.

Choose intertwiners for the conjugations of $\rho$ by lifts of
$U$ to $\widetilde S$, with the identity over $1$. Extend them
by $\rho$ on $\widetilde D$. This gives a projective extension
$\widehat\rho$ with multiplier $\alpha$ on $U$. Indeed the factors
from $\widetilde D$ commute past an intertwiner by the conjugation
identity, and the discrepancy on two section elements is scalar by
Schur's lemma. Normalize the chosen intertwiners to determinant one.
Then $\alpha$ has finite order since determinants on $\widetilde D$
are roots of unity. Different choices change $\alpha$ by a
coboundary. Put
\begin{equation}\label{discrep}
     e_\rho=o_U(B_\rho)+[\alpha],\qquad
     m=[N:D]\dim\rho,\qquad \rk B_\rho=nm .
\end{equation}

\begin{prop}\label{obsdifference}
One has $nm\,e_\rho=0$. If $N$ is elementary abelian,
$e_\rho$ restricts trivially to every $q$-subgroup $A\le U$
satisfying $\mathcal D(G,A)$, for every prime $q$. In particular
$e_\rho\in B_0(U)$.
\end{prop}

\begin{proof}[Proof of the annihilator assertion]
Write $k=F_{NS}$, $P=F_S$, $L=F_D$. Then $K/k$ and $L/P$
are Galois with group $U$, and $L=KP$ since $N\cap S=D$.
The degree identity $[L:P]=[K:k]$ gives $K\otimes_kP=L$.
View the finite representation $\rho$ on $\Gamma_L$ and the
projective extension on $\Gamma_P$. The representation
\[
                     R=\Ind_{\Gamma_L}^{\Gamma_K}\rho
\]
has a projective extension to $\Gamma_k$ with multiplier
$\alpha$ inflated from $U$. To construct it take coset representatives
$t_x$ for $\Gamma_k/\Gamma_P$ in $\Gamma_K$, possible by disjointness.
On the block from $g^{-1}x$ to $x$ use
$\widehat\rho(t_x^{-1}g t_{g^{-1}x})$. Each argument has the same
image in $U$ as $g$, so in multiplication the same scalar
$\alpha(\bar g,\bar h)$ occurs on every block. On $\Gamma_K$ this
is ordinary induction. Taking determinants gives an invariant finite
character satisfying
\[
                   \beta_{\det R}=-m[\alpha].
\]
Indeed if $f$ denotes the determinant of the projective extension,
then $\delta(f(s_g))=\alpha^m c_{\det R}$ on $U$, in the section
notation of Section~\ref{solvable}.

For a cusp $b$ denote its central character by $\omega_b$.
Let $\lambda$ be the restriction to $C_k$ by diagonal insertion
of $\omega_a\circ\Nm_{P/F_H}$ on $C_P$. We have
\begin{equation}\label{detformula}
 \omega_{B_\rho}=(\det R)^n\,(\lambda\circ\Nm_{K/k})^{\dim\rho}.
\end{equation}
At a good prime of $K$ of residue degrees $f_w$ in $L$, the
permutation signs in induction are
$\prod_w(-1)^{(f_w-1)n\dim\rho}$, already included in
$(\det R)^n$. On the last block of each cycle the determinant
of the tensor is the product of the two determinants raised to
the other ranks. The remaining factor is thus $\omega_{a_D}$
on the diagonal idele from $K$, raised to $\dim\rho$. The former
character equals $\omega_a\circ\Nm_{L/F_H}$ by good parameters
and uniqueness. The norm from $L$ to $P$ on $K$ is the diagonal
insertion of the norm to $k$, by taking determinants after extension
of scalars in $K\otimes_kP=L$, also on completions. This proves
\eqref{detformula} by rank-one uniqueness. The definition of
$\lambda$ uses only Hecke characters on $P$, without requiring
a restriction of $a$ to $P$.

Choose $\nu$ with $B_\rho\nu$ descending over $U$ by
Theorem~\ref{solv}. By \eqref{detformula}, $(\det R)^n\nu^{nm}$
comes by norm from $k$. Its extension is finite by the diagonal
idele argument. Taking $\beta$ gives
$0=-nm[\alpha]-nm\,o_U(B_\rho)$ as required.
\end{proof}

We prepare two constructions for the second assertion. Here $p$
is a prime, and $A$ is a $q$-group for a prime $q\ne p$.

\begin{lem}\label{blocks}
Suppose $E/P$ is Galois with $L/P$ an intermediate Galois
extension of group $A$, and $D=\Gal(E/L)$ elementary abelian of
exponent $p$ or trivial. Assume $\mathcal D(\Gal(E/P),A)$.
Let $a_L$ be a cusp over $L$ restricting
cuspidally to $E$, with a single descent to $P$. Let $r$ be a
finite-image representation of $\Gamma_P$ whose restriction to
$\Gamma_L$ is irreducible and whose restriction to $\Gamma_E$
is scalar. Then the cusp over $L$ with good parameters
$a_L\otimes r|_{\Gamma_L}$ descends to $P$.
\end{lem}
\begin{proof}
Existence over $L$ follows from Lemma~\ref{labels} over $E/L$.
Indeed the scalar on $\Gamma_E$ is an invariant finite character,
and $r|_{\Gamma_L}$ factors through the corresponding central
extension. We will use this observation repeatedly for nilpotent
extensions. This cusp is invariant under $A$ by its good parameters
since $a_L$ descends and $r$ is defined over $P$. Induct on $|A|$,
starting with $A=1$. If restriction to proper subgroups detects
classes on $A$, apply induction over each proper subgroup,
using the available restriction of the given descent and of $r$.
Then apply the obstruction argument of Section~\ref{compare}.
Suppose henceforth that this detection fails for $A$.

Let $V$ be the quotient of $D$ by the elements acting by scalars,
so $V$ is the projective image over $L$. For each $v\in V$ choose
a matrix $T_v$ from that image before projectivizing, with $T_0=1$.
Their commutators define a nondegenerate alternating pairing
$V\times V\to\mu_p$. Indeed commutators are scalar, hence bilinear
by the commutator identities, and a matrix commuting with all others
is scalar by irreducibility. Identify $\mu_p$ additively with
$\mathbb F_p$ by choosing a generator. Conjugation by $r$ induces
a symplectic action of $A$ on $V$ since $D$ is abelian.

There is an orthogonal decomposition $V=\bigoplus_i V_i$ into
nondegenerate $A$-stable spaces on each of which the action has
a nontrivial kernel. Indeed the action is completely reducible
by averaging projections since $q\ne p$. Group isotypic components
in pairs with their dual, counting a self-dual component once.
Distinct groups pair trivially by irreducibility and invariance
of the form, so each group is nondegenerate. The kernel on each
is the kernel on a single simple module since dualizing preserves
the kernel. If it were trivial, a simple constituent would
realize $A$ in the definition of $\mathcal D$. Indeed its preimage
in $D$ is normalized by a Sylow $q$-subgroup mapping onto $A$.
This would give the excluded detection on $A$.

The $T_v$ form a basis of the full matrix algebra. For $v\ne0$
conjugating by a suitable $T_w$ shows $\tr T_v=0$. Multiplying
by $T_v^{-1}$ and taking traces proves independence. Spanning
follows from character orthogonality on the finite image, since
averaging $gXg^{-1}$ gives $\tr(X)/\dim(r)$ times the identity.
Applying this to matrix units in a unitary basis shows the
matrix entries as functions of $g$ are nonzero and mutually
orthogonal. Thus no linear functional on matrices annihilates
the image.

Let $\mathcal A_i$ be the algebra spanned by $T_v$, $v\in V_i$.
These algebras commute and their tensor product maps isomorphically
onto the full algebra by the basis just proved. Each is a full
matrix algebra. Indeed it is spanned by a finite subgroup (the
preimage of $V_i$ in the finite image over $L$). Its action splits
as a direct sum of irreducibles, each isotypic space invariant under
all other factors, hence there is only one type. On one copy of
that type its image is full by the preceding averaging argument,
and restricting to a copy is faithful by isotypy. Identify the full
representation space with the tensor product of these simple modules.
Here we use the elementary description of a module over a full
matrix algebra. The diagonal matrix units split it into spaces
identified by the off-diagonal units, so it is a sum of copies of
the column module. In particular every algebra automorphism is
inner by applying this description to the twisted column module.

Conjugation by $r$ preserves each $\mathcal A_i$, and hence gives
a finite projective action of $\Gamma_P$ on its column module.
Choose determinant-one lifts on the finite quotient, with identity
over $1$. The resulting scalar multiplier has values in roots of
unity, so \eqref{tate} supplies a finite continuous scalar correction
on $\Gamma_P$ to an ordinary finite representation $r_i$. Since
$r$ and $\bigotimes_i r_i$ give the same conjugation on the whole
matrix algebra, they differ by a finite character of $\Gamma_P$.
On $\Gamma_L$ the projective action for $r_i$ is precisely that of
the component $v_i$ of $v$, since the other factors commute with
$\mathcal A_i$. In particular for any subset of factors the
restricted tensor is irreducible on any subgroup of $\Gamma_L$
mapping onto the indicated product of the $V_i$. Its matrix span
contains the tensor basis up to nonzero scalars.

Let $E_i$ be the fixed field of the kernel of $D\to V_i$, and
$C_i$ the kernel of the action of $A$ on $V_i$. The field $E_i$
is Galois over $P$, $r_i$ is scalar on $\Gamma_{E_i}$, and
$E_i/L^{C_i}$ has nilpotent group. In fact its group is an
extension of $C_i$ by the central subgroup $V_i$ and is a direct
product. For an additive cocycle $c$ of a section, the cocycle
identity gives $|C_i|c=\delta(\sum_{z\in C_i}c(\,\cdot\,,z))$.
Division by $|C_i|$ is permitted on $V_i$, yielding a splitting.
Write $\check C_i$ for the complement isomorphic to $C_i$ in
this product. It is the unique Sylow $q$-subgroup there, hence
normal in $\Gal(E_i/P)$ since $C_i$ is normal in $A$.
Put $E_i'=E_i^{\check C_i}$. Then $E_i'/P$ has quotient $A/C_i$
over the intermediate field $L^{C_i}$ and
$\Gal(E_i'/L^{C_i})=V_i$.

In fact $r_i$ is scalar over $E_i'$. Its projective image on
$\Gamma_{E_i'}$ is a quotient of $\check C_i$ centralizing the
projective $V_i$. The centralizer of the latter in the projective
linear group is $V_i$ itself. Indeed a centralizing lift conjugates
each matrix $T_v$ of this factor to a scalar times itself, and
the scalars define a character of $V_i$ by multiplication. By
nondegeneracy, every such character arises from a commutator
with a matrix $T_w$ of this factor, since the pairing injects a
group of cardinality $|V_i|$ into a dual of the same size. Removing
$T_w$ leaves a scalar by the full matrix span. Thus the projective
image is both a $q$-group and a $p$-group, proving the assertion.

Starting with a descent of $a_L$, construct a cusp over $P$ whose
restriction to $L$ has the required tensor parameters for the first
$i$ factors, successively. Suppose the first $i-1$ are in place.
The current cusp restricts cuspidally to $E_i$. Indeed the good
parameters there are $a_L$ restricted to $E_i$ tensored with the
first $i-1$ factors. That restriction of $a_L$ is a cusp by further
restriction to $E$. The indicated tensor of finite representations
on $\Gamma_{E_i}$ is irreducible because $\ker(D\to V_i)$ maps
onto the preceding factors, and is scalar over $E$. Lemma~\ref{labels}
for $E/E_i$ and weak uniqueness give the claim. All restrictions
just used exist by solvable Galois transfer.

Apply induction to $E_i'/P$ with intermediate field $L^{C_i}$,
group $A/C_i$ and finite representation $r_i$. The current cusp
restricts cuspidally to $E_i'$ since it does so further to $E_i$.
The representation $r_i$ is irreducible over $L^{C_i}$ since it
already is over $L$. The conclusion supplies a new cusp over $P$
with the required tensor parameters over $L^{C_i}$, hence over $L$.
Iteration works because $C_i\ne1$. After all steps twist by the
finite character correcting the tensor product to $r$. The same
argument covers $V=0$ by taking no steps and just this character.
\end{proof}

\begin{lem}\label{freeorbit}
Suppose $L/k$ is Galois with group $W\rtimes A$, with $W$
elementary abelian of exponent $p$ or trivial. Assume
$\mathcal D(\Gal(L/k),A)$. If a cusp $b$
over $L$ has free $W$-orbit and descends to $L^A$, then its
induction to $L^W$ is a cusp descending to $k$.
\end{lem}
\begin{proof}
The induced sum is a cusp since its restriction back to $L$ is
a single $W$-orbit without repetitions. It is $A$-invariant by
the induction formula. Induct on $|A|$, starting with $A=1$.
If restriction to proper subgroups detects classes on $A$, apply
induction to all proper subgroups using restrictions of the given
descent, and conclude as in Lemma~\ref{blocks}.

Suppose this detection fails. Decompose $W$ into irreducible
$A$-modules by averaging projections. It suffices to perform one
summand $W_1$ at a time. The induction to $L_1=L^{W_1}$ is cuspidal
by the same orbit argument. It still has free orbit for $W/W_1$,
since equality of two translates would imply equality of the two
$W_1$-orbits on restriction.

Put $C=\ker(A\to\operatorname{Aut}(W_1))$. Then $C\ne1$, since otherwise
$\mathcal D(\Gal(L/k),A)$ gives detection on $A$ via $W_1$.
Apply induction to
\[
              L^C/L_1^A,\qquad
      \Gal(L^C/L_1^A)=W_1\rtimes(A/C).
\]
Over $L^C$ start with the restriction of the given descent
from $L^A$. Its $W_1$-orbit remains free by further restriction
to $L$. We obtain a descent to $L_1^A$ of its induction to $L_1^C$.
Restriction of that induction to $L_1$ gives exactly the induction
of $b$ by the direct product coset formula for $W_1\times C$.
Thus the cusp over $L_1$ has the required descent and iteration
over the summands proves the lemma.
\end{proof}

\begin{proof}[Proof of the second assertion of Proposition~\ref{obsdifference}]
Let $N$ be elementary abelian of exponent $p$. For $N=1$ the
claim follows directly from $\rho=\theta$ on $Z$ and the
section formula, which gives $[\alpha]=-\beta_\theta$.
Fix a $q$-subgroup $A\le U$ with $\mathcal D(G,A)$. We can use
this condition with any section of $G$ in the first variable. By
Lemma~\ref{resab}, applied with $U$ as the ambient group, $o_U(B_\rho)|_A=o_A(B_\rho)$.
Let $S_A$ be the preimage of $A$ in $S$, and in this proof put
\[
 k=F_{NS_A},\qquad P=F_{S_A},\qquad L=F_D,\qquad K=F_N .
\]
The cusp $a_D$ over $L$ has a single descent $a_P$ to $P$ by
Lemma~\ref{resab} for $H/D$ and $S_A/D$. In particular we do
not need to restrict $a$ from $F_H$ to $P$.

Choose an $A$-invariant finite character $\chi$ of $K$ with
$\beta_\chi=[\alpha]|_A$ using Section~\ref{compare}.
Over $L/P$ the character $\chi_L$ has the same class by using
section elements in $\Gamma_P$ also as lifts for $K/k$.
Thus $\rho\chi_L$ extends to an ordinary finite representation
$r$ of $\Gamma_P$. Explicitly on $n s_g$, $n\in\Gamma_L$, multiply
$\widehat\rho(n s_g)$ by $\chi_L(n)u(g)$, where
$\delta u=c_{\chi_L}/(\alpha|_A)$. The multiplier of this scalar
cochain is $\delta u/c_{\chi_L}$, giving cancellation. The result
has finite image because it does on a finite-index subgroup.
By the projection formula,
\[
      B_\rho\chi=\ind_{L/K} b,\qquad b=a_D[\rho]\chi_L .
\]
The good parameters of $b$ are $a_D\otimes r|_{\Gamma_L}$.
Its distinct $N/D$-translates are detected by restricting to $E$,
where its support is the single cusp $\pi\chi_E$ and $\chi_E$
is $N$-invariant.

If $A$ is a $p$-group then $NS_A$ is a $p$-group.
Lemma~\ref{labels} for $E/P$ gives $a_P[r]$, since $a_P$
restricts cuspidally to $E$, $r$ is scalar there and is
irreducible already over $L$. Its restriction to $L$ is $b$.
Induce $a_P[r]$ from $P$ to $k$. The restriction to $K$ is
$B_\rho\chi$ by $K\otimes_k P=L$ and the coset formula.
All these transfers are available by nilpotence.

If $|A|$ is prime to $p$, Lemma~\ref{blocks} gives a single
descent of $b$ to $P$. Here $D$ is normal in $NS_A$ since
$N$ is abelian and $S_A$ normalizes $D$. Thus $L/k$ has group
$(N/D)\rtimes A$ with complement $S_A/D$. Lemma~\ref{freeorbit}
gives a descent of $B_\rho\chi$ to $k$ in this case too.
Consequently $o_A(B_\rho)+\beta_\chi=0$, as required. For an
abelian subgroup all its Sylow subgroups satisfy $(*)$, so the
index argument gives the last assertion.
\end{proof}

\subsection{Projective multiplicities without nonnormal transfer}
\sectionopening{In this subsection, we prove for solvable $G$ that the projective multiplicity criterion and the length-preserving correspondence of Theorem~\ref{main} hold for strong descent of multiples of an orbit by a direct argument avoiding $(\cond_E)$, provided Sylow conditions hold along a normal series with nilpotent factors (Theorem~\ref{nilcyc}). Corollary~\ref{class2} gives group-theoretic sufficient conditions, for instance that every Sylow subgroup has nilpotency class at most two or order at most the fourth power of its prime.}

\begin{thm}\label{nilcyc}
Let $G$ be solvable, $\rk\pi=n$, $H=\Stab_G\pi$,
and choose a series
$1=G_0\triangleleft G_1\triangleleft\cdots\triangleleft G_s=G$
of subgroups normal in $G$, with nilpotent successive factors.
For each $i\ge1$ and each prime $q$ dividing both $n|G_i|$ and
$[H:H\cap G_i]$, require the following for a Sylow $q$-subgroup
$T$ of $HG_i/G_i$.
\begin{itemize}
\item If $G_i/G_{i-1}$ is elementary abelian, assume
$\mathcal D(G/G_{i-1},T)$. In particular $(*)_T$ suffices.
\item Otherwise assume $T$ cyclic.
\end{itemize}
Then the projective multiplicity criterion and length-preserving
correspondence in Theorem~\ref{main} hold for strong descent of
multiples of the orbit of $\pi$; the proof does not use $(\cond_E)$.
For general sums one may check the hypothesis separately on
each orbit, using different series.
\end{thm}
\begin{proof}
Use induction on the series, starting with the trivial group.
Set $N=G_1$ and retain the notation of Section~\ref{onestep}.
For each representation, $\dim\rho$ divides $|D|$ by the projective degree
argument in Theorem~\ref{main}. Hence $m\mid |N|$. At primes
dividing $n|N|$, Proposition~\ref{obsdifference} or cyclic vanishing
gives zero restriction of $e_\rho$ on the corresponding Sylow
subgroup of $U$, contained in a Sylow subgroup of $HN/N$. At other primes the annihilator assertion suffices, since
a class on a $q$-group is killed by the order of that group.
By Sylow detection,
\[
                         o_U(B_\rho)=-[\alpha].
\]
The remaining series on $Q$ satisfies the required assumptions for
each $B_\rho$, because its rank $nm$ times $|G_i/N|$ divides
$n|G_i|$, and the image of its stabilizer $U=S/D$ in
$G/G_i$ lies inside $HG_i/G_i$. Thus the cusps over $F$ above this $Q$-orbit are in
bijection with irreducible projective representations $\delta$
of $U$ with multiplier $\alpha^{-1}$. Their restrictions to $K$
have orbit multiplicity $\dim\delta$. Of the distinct members of
this $Q$-orbit precisely $[H:S]$ have restrictions containing $\pi$.
Hence the multiplicity on the full $G$-orbit is
\begin{equation}\label{degcount}
          [H:S]\dim\rho\dim\delta .
\end{equation}
As in \eqref{solrec}, this accounts for all cusps over $F$ whose
restriction contains $\pi$.

These are precisely the degrees with counts of the irreducibles
of $J$ of central type $\theta$. Indeed each $\widetilde S$-module
isotypic of type $\rho$ on $\widetilde D$ is
$\widehat\rho\otimes\delta$, where $\delta$ acts on the space of
$\widetilde D$-intertwiners by conjugation using $\widehat\rho$.
Composition of two such actions contributes $\alpha^{-1}$ from
the inverse intertwiner, so this space has precisely the required
projective action of $U$. Evaluation gives the decomposition
since it does on every copy of $\rho$. Conversely the opposite
multipliers cancel in the tensor product. Induce to $J$. Distinct
cosets give distinct isotypic spaces on $\widetilde D$. A submodule
splits across these spaces and is determined by its part at the
identity coset, so induction is irreducible for irreducible $\delta$.
Conversely in any irreducible above $\rho$ the translates of its
$\rho$-space span by invariance, giving this same induced model.
Recovering the orbit and the intertwiner space proves the count.
Pass from $J$ to projective representations of $H$ by the section
formula preceding Lemma~\ref{labels}, and then take sums.
\end{proof}

\begin{cor}\label{class2}
The conclusion holds in all ranks if $G$ is solvable and
each Sylow subgroup has nilpotency class at most two, has order
at most the fourth power of its prime, or contains an abelian
normal subgroup with cyclic quotient. The same conclusion on
a given orbit follows if these conditions hold on the Sylow
subgroups of its stabilizer. More generally
one may impose this condition on the quotient by a normal
elementary abelian subgroup. One can also take any normal nilpotent
subgroup with solvable quotient having cyclic Sylow subgroups.
\end{cor}
\begin{proof}
We verify $(*)$ for the three kinds of Sylow subgroups, whose
respective conditions pass to sections. Suppose a section $J$ has
cyclic center and a class vanishing on proper subgroups. We can
assume $J$ nonabelian by cyclic vanishing. Represent the class by
a central extension by a finite group of roots of unity as above.
Commuting elements lift to commuting elements, since they generate
a proper abelian subgroup, on which the class vanishes. The commutator
of their lifts is $\omega(x,y)/\omega(y,x)$ for a representing cocycle
$\omega$, and this is $1$ when $\omega$ is a coboundary on $\langle x,y\rangle$. It suffices to show the derived group of the extension
meets the scalar kernel trivially. Then the identity character of
the kernel extends across the finite abelianization by adjoining
one generator at a time and taking roots. Evaluating this character
on section elements expresses the original multiplier as a
coboundary with complex coefficients.

For class two the lifted group also has class at most two, since
the center lifts centrally. Thus commutators downstairs and
upstairs are alternating bilinear maps on $J/Z(J)$. Write them
as $c,\tilde c$ with $[x,y]=xyx^{-1}y^{-1}$. Since $J'$ is cyclic
of prime-power order and, in class two, generated by commutators,
a commutator $c(x,y)$ of maximal order generates $J'$. Every element is a product of
powers of $x,y$ and one orthogonal to both, by cancelling its
two commutators with these powers. The same orthogonalities hold
upstairs. For $u,v$ orthogonal to $x,y$ put $c(u,v)=c(x,y)^j$.
The pair $u x^{-j},v y$ commutes, so
$\tilde c(u,v)=\tilde c(x,y)^j$. Moreover $\tilde c(x,y)$ has
the order of $c(x,y)$ by applying the commuting condition to
$x$ raised to that order and $y$. Bilinearity proves the required
injectivity on the lifted derived group.

It remains to consider order at most $q^4$ and class at least
three. In a nonabelian $q$-group the abelianization is noncyclic.
Otherwise a lift of a generator generates the group, since a
proper subgroup lies in a maximal subgroup which is normal
of index $q$ by the normalizer argument. Thus $|J'|\le q^2$.
The strictly decreasing nontrivial terms of the lower central
series force order $q^4$, class three and $|J'|=q^2$.
The center has order $q$ since a quotient of order at most $q^2$
is abelian, by the class equation and the cyclic central quotient
criterion. A noncentral $x\in J'$ has commutators in the center.
Its centralizer $B$ has index $q$, and is abelian since its center
contains $x$ and $Z(J)$ and thus has index at most $q$ in $B$.
This subgroup is normal.

It therefore suffices in the remaining cases to treat $J$ with
an abelian normal subgroup $B$ and cyclic quotient. Its inverse image $\widetilde B$ is
abelian. For a lift $t$ of a generator of $J/B$ the lifted derived
group consists of $[t,b]$, $b\in\widetilde B$. Indeed the map
$b\mapsto[t,b]$ is a homomorphism with normal image and abelian
quotient. If such an element projects to the identity it is
trivial by the commuting condition. This proves $(*)$.

Now take a series of minimal normal steps in the successive
solvable quotients. Their factors are elementary abelian as in
Lemma~\ref{resab}, and Sylow subgroups of the stabilizer map onto
Sylow subgroups of its images by the order formula. Alternatively start with the
normal subgroup specified in the corollary and use such a series
in its quotient. Apply Theorem~\ref{nilcyc}.
\end{proof}

Under the stabilizer hypothesis of Corollary~\ref{class2} the descent
of $m$ copies of the orbit is equivalent to the descent of
$m\pi$ over $F_H$. Indeed the corollary for $H$ and for $G$
gives the same projective representations and length on both sides.
This gives a bijection after choices. Identifying it with actual
induction from $F_H$ requires that transfer, as in
Proposition~\ref{fib}.

The examples include $S_3,A_4,S_4$ and arbitrary finite products
of these groups. Indeed the Sylow subgroups are products
of the corresponding Sylow subgroups, which have order at most
eight and class at most two. The conclusion counts actual descents
by degree. It supplies no induction theorem for arbitrary nonnormal
intermediate fields.

\subsection{Bounds in terms of the dimensions of the layers}\label{smallchief}
\sectionopening{In this subsection, we show that a multiplier class of a $q$-group acting faithfully and irreducibly on an $\mathbb F_p$-space of dimension less than $d(p,q)$ vanishes if it is trivial on every proper subgroup (Lemma~\ref{lowdegree}), and deduce that the conclusion of Theorem~\ref{nilcyc} holds when the elementary abelian layers satisfy \eqref{layerineq}, in particular in every rank when their dimensions are at most seven for odd primes and at most seventeen for the prime two (Corollary~\ref{layerbound}).}

For distinct primes $p,q$ put
\[
 d(p,q)=
 \begin{cases}
  8 & q=2,\\
  q^2\ord_q(p) & q\text{ odd},
 \end{cases}
\]
where $\ord_q(p)$ is the multiplicative order modulo $q$.

\begin{lem}\label{lowdegree}
Let $p\ne q$ be primes and $J$ a $q$-group acting faithfully and irreducibly on an
$\mathbb F_p$-space of dimension less than $d(p,q)$. A class in
$H^2(J,\C^\times)$ trivial on every proper subgroup is zero.
\end{lem}
\begin{proof}
We may take $J$ nonabelian: otherwise $J$ equals its center, which is
cyclic by faithfulness and irreducibility, so $H^2(J,\C^\times)=0$.
Over $\overline{\mathbb F}_p$ the representation splits by averaging.
The isomorphism types of its simple constituents form a single
Frobenius orbit. Indeed the sum of the isotypic spaces in any such
orbit is Frobenius-stable and hence defined over $\mathbb F_p$,
as its unique reduced row echelon basis is fixed by Frobenius.
Each constituent is thus faithful since all have the same kernel.
The number of types is at least $\ord_q(p)$, since a central element
of order $q$ acts on each by a primitive $q$-th root.

Each constituent is induced from a character of a subgroup, so
its degree is a power of $q$. To see this in the present
characteristic, induct on group order, factoring out the kernel
when necessary and pulling the inducing character back to the
preimage of its subgroup. For a nonabelian group acting faithfully
take a noncentral element central modulo the center, available by
the class equation. It generates with the center a normal abelian
subgroup, with at least two distinct weights since the element is
nonscalar. The weight spaces are permuted transitively by
irreducibility. Each is simple for its proper stabilizer since
translating a proper nonzero submodule would give a proper nonzero
submodule of the whole space. Their direct sum is the induced
module and induction is transitive by the coset description.

If the degree is $q$, the inducing subgroup has index $q$ and
is normal. Its derived group acts trivially on the inducing
line and all translates. Faithfulness makes this subgroup
abelian, so the cyclic quotient argument in the proof of
Corollary~\ref{class2} applies. Degree one is impossible.
This proves the result for odd $q$.

For $q=2$ only degree four remains. Replace the roots of unity in
the inducing character by complex roots via an isomorphism of
the groups of $|J|$-th roots. The induced complex representation
on $V$ is faithful, since its monomial matrices have the same
permutations and the same entries equal to one. By Kang and
Prokhorov \cite[Theorem~1.4]{KP}, $\C(V)^J$ is purely transcendental
over $\C$. The group is a finite $2$-group, the dimension is at
most five and all elements of the characteristic-zero ground field
have square roots. Bogomolov's formula, as proved in
\cite[Theorem~6.6.12, Step~2, pp.~165--166]{GS}, identifies
\[
 \ker\left(H^2(J,\C^\times)\longrightarrow
       \prod_{B\ \mathrm{bicyclic}} H^2(B,\C^\times)\right)
 \simeq \operatorname{Br}_{\mathrm{nr}}(\C(V)^J/\C).
\]
Here the action is linear and faithful over an algebraically
closed field of characteristic zero. The right side is
$\operatorname{Br}(\C)=0$ by \cite[Corollary~6.6.7]{GS}.
Every abelian subgroup generated by at most two elements is
proper in $J$, proving the assertion.
\end{proof}

\begin{cor}\label{layerbound}
Suppose $G$ has a series as in Theorem~\ref{nilcyc} with
elementary abelian factors of orders $p_i^{w_i}$. Its conclusion
holds on the orbit of $\pi$ if, for each $i$ and each prime
$q\mid\gcd(n|G_i|,[H:H\cap G_i])$, one has
\begin{equation}\label{layerineq}
    w_j<d(p_j,q)\qquad (j\ge i,\ p_j\ne q).
\end{equation}
In particular the projective multiplicity classification for
strong descent holds in every rank if the dimensions are at
most seven for odd $p_i$ and at most seventeen for $p_i=2$.
\end{cor}
\begin{proof}
To check $\mathcal D(G/G_{i-1},T)$ take a simple section
$V_1/V_0$ as in its definition. Intersect $V_1$ with the
successive groups $G_j/G_{i-1}$ and take images in $V_1/V_0$.
These are invariant for the acting group. They pass from zero
to the whole module in a single step by simplicity. At that
step $V_1/V_0$ is a quotient of a subgroup of $G_j/G_{j-1}$.
Hence it has characteristic $p_j$ and dimension at most $w_j$.
Apply Lemma~\ref{lowdegree}. For $p_j=2$ the least possible
bound is $3^2\ord_3(2)=18$, since $q\ge5$ gives at least $25$.
For odd $p_j$ all bounds are at least eight.
\end{proof}

A chief series of a solvable group, formed by taking successive
minimal normal subgroups in the quotients, is one such series
with elementary abelian factors. The corollary permits Sylow
subgroups of arbitrarily high class. For example a $q$-group
acting on a direct sum of simple modules of dimensions at most
seven in a different characteristic gives such a semidirect
product, by using the summands first and central factors of order
$q$ in the quotient.
Proposition~\ref{sharpthree} below shows that for every $q$ the
dimension bound of Lemma~\ref{lowdegree}, and hence this method
of detection, cannot be improved.

\section{Detection of obstructions by proper subgroups}\label{detectionsec}
\sectionopening{In this section, we extend Corollary~\ref{class2} to Sylow subgroups of class three (Proposition~\ref{clthree}), omit Sylow conditions at steps with a suitable local type (Proposition~\ref{localobs}), show that the bound of Lemma~\ref{lowdegree} is sharp (Proposition~\ref{sharpthree}), and discuss which obstructions occur.}

\subsection{Detection in class three}\label{classthree}
\sectionopening{In this subsection, we bound the dimension of affine spaces of nonsingular alternating forms over a finite field (Lemma~\ref{affinesymp}) and deduce that a $q$-group of class three with cyclic center carrying a nonzero multiplier class trivial on all proper subgroups is large, so that the conclusion of Corollary~\ref{class2} extends to Sylow subgroups of class at most three with $|T'|\le q^3$ or $|T|\le q^7$, and to $2$-groups of order at most $32$ (Proposition~\ref{clthree}).}

For a finite abelian $q$-group $W$ put $d(W)=\dim_{\mathbb F_q} W/qW$.
We need a dimension estimate for alternating forms over a finite
field. Compare de Seguins Pazzis \cite[Theorem 3, p.~4]{SdP} for
the maximum dimension when the field has at least $2m-1$ elements.
Here the field can be small.

\begin{lem}\label{affinesymp}
Over a finite field, an affine subspace of alternating forms on a
space of dimension $2m$ consisting entirely of nonsingular forms has
dimension at most $m(m-1)$.
\end{lem}
\begin{proof}
Write the subspace as $E+\mathcal L$, using forms as maps to the
dual by inserting a vector in the first argument. The assertion for
$m=0$ is immediate. Choose $x\ne0$ minimizing
$h=\dim\mathcal L x$ and set $H=\ker(Ex)$. For each $B\in\mathcal L$
put $y_B=(E+B)^{-1}Ex$. Then $y_B\in H$ by alternation and
$y_B\ne0$. If the field has $Q$ elements, each fiber of this map
has at most $|\mathcal L|/Q^h$ elements. In fact the equation for
a fixed nonzero $y$ prescribes $By$, imposing at least $h$ linear
conditions. Thus the $y_B$ span a space of dimension at least
$h+1$, since an $h$-space has only $Q^h-1$ nonzero vectors.

For $B$ with $Bx=0$, restrict $E+B$ to $H$ and pass to $H/\langle
x\rangle$. The resulting alternating form is nonsingular because
the orthogonal complement of $H$ for $E+B$ is exactly the line
of $x$. By induction the affine image has dimension at most
$(m-1)(m-2)$. The kernel on the translation space consists of
$B$ vanishing on $H\times H$ with $Bx=0$. Such a form is
$(Ex)\wedge f$ for $f\in H^*$, extended in any way to the
ambient space, with $f(x)=0$. Indeed, evaluate $B$ on one vector
on which $Ex$ takes value one and one vector of $H$ to obtain $f$.

Every such $f$ vanishes on each $y_A$ for $A\in\mathcal L$.
Otherwise $B y_A=-f(y_A)Ex$, so some $E+A+tB$ kills $y_A$,
impossible. The kernel dimension is therefore at most
$2m-1-(h+1)$. Adding $h$ for the evaluation at $x$ gives
\[
 \dim\mathcal L\le h+2m-2-h+(m-1)(m-2)=m(m-1).
\]
This proof also applies in characteristic two.
\end{proof}

\begin{prop}\label{clthree}
Let $J$ be a $q$-group of class three with cyclic center.
Set $D=[J,J']$, $A=J/J'$ and $W=J'/D$. If a nonzero multiplier
class of $J$ vanishes on every proper subgroup, then one of
the following holds.
\begin{enumerate}
\item $d(A)=4$, $d(W)\ge3$ and $|J|\ge q^8$.
\item $d(A)=3$, $d(W)=2$, $|D|\ge q^2$ and $|J|\ge q^{10}$.
\end{enumerate}
Thus the projective conclusion of Corollary~\ref{class2} also
holds if each Sylow subgroup $T$ in its hypotheses has class at
most two or satisfies one of the following conditions.
\begin{enumerate}
\item $T$ has class at most three and either $|T'|\le q^3$ or
$|T|\le q^7$.
\item $T$ has order at most $32$ for $q=2$.
\end{enumerate}
More generally in class at most three it suffices to exclude
sections of class three with cyclic center satisfying the first
or second list of numerical restrictions above.
\end{prop}

\begin{proof}
Take a class of order $q$ by taking a suitable power, using the
group-order annihilator. Represent it by a central extension
$\widetilde J$ of $J$ by $\mu_q$. Indeed its $q$-th power is a
coboundary, so remove the coboundary of a pointwise $q$-th root
of the corresponding cochain. As in Corollary~\ref{class2},
commuting elements have commuting lifts. In particular the
center lifts centrally, and $\widetilde J$ has class three.
The subgroup $\widetilde J'$ is abelian. For $c\in\widetilde J'$
the map $x\mapsto[x,c]$ takes central values, so is a homomorphism
and vanishes on the derived group.

The group $\widetilde D=[\widetilde J,\widetilde J']$ maps
isomorphically to $D$. The commutator pairings downstairs and
upstairs are bilinear on $A\times J'$ with values in $D$ and
$\widetilde D$. Upstairs use any lifts, which are immaterial
by centrality of the kernel and commutativity of the lifted
derived group. Since $D$ is cyclic of prime-power order some
$[x_0,c_0]$ generates it. Fixing either entry gives a homomorphic
section from $D$ to $\widetilde D$, since a trivial commutator
lifts trivially. The two sections agree on a generator. For any
$x$ such that $[x,c_0]$ generates $D$, the section obtained by
fixing $x$ is again the same. For any other $x$ apply this to
$xx_0$ and divide by the formula for $x_0$. Thus every lifted
commutator of this pairing belongs to the image of one section,
proving the isomorphism.

Modulo the third terms we have surjective maps
\[
 f:\bigwedge^2 A\longrightarrow W,\qquad
 \tilde f:\bigwedge^2 A\longrightarrow\widetilde J'/\widetilde D .
\]
Exterior powers here are of abelian groups. Both maps are
well-defined by the class-two commutator formula in the quotients,
and different lifts of entries from $A$ give the same commutator
there. Put $K=\ker f$. On $K$ the lifted map gives a nonzero
homomorphism $\ell:K\to\mu_q$. Indeed the kernel of the map
$\widetilde J'/\widetilde D\to W$ is identified with
$\widetilde J'\cap\mu_q$ by the isomorphism just proved. If that
intersection were trivial, a character on the abelianization
would split the multiplier as in Corollary~\ref{class2}.

Put $V=A/qA$, of dimension $d=d(A)$, and let $w=d(W)$.
The support of a bivector in $\bigwedge^2 V$ means the image in
$V$ of contraction by $V^*$. Its dimension is even, since the
associated alternating form on $V^*$ splits into nondegenerate
planes and a radical by successively splitting off a pair with
nonzero pairing. Put
\[
 C_0=\{\bar x\in V:[x,J']\subset D^q\}.
\]
This is a well-defined proper subspace by bilinearity. We claim
that $\ell(k)=1$ if the reduced support of $k\in K$ is contained
in a hyperplane $H$ of $V$ distinct from $C_0$.

Lift a basis adapted to $H$ to $A$, with first vector $a_1$
outside the hyperplane. The lifts generate $A$, since otherwise
their quotient would be a nonzero finite $q$-group equal to
its $q$-multiple. Express $k$ in their wedges. Each coefficient
at $a_1\wedge a_j$ is divisible by $q$, so one need only use
vectors in the inverse image of $H$, using $q a_1$ in place of
$a_1$. The corresponding product of commutators in $J$ belongs
to $D$, with entries all in the proper subgroup above $H$.
Since $H\not\subset C_0$, this subgroup also contains $x,c$
with $c\in J'$ and $[x,c]$ generating $D$. Correct the product
to one by a power of this commutator. Its lift is in $\widetilde D$.
The corrected relation lifts identically, since triviality of
the restricted multiplier means that the character of the kernel
extends to the preimage of this subgroup and kills its derived
group. This proves the claim.

In particular $\ell$ kills elements reducing to zero, since
$d\ge2$. Identify $\mu_q$ additively with $\mathbb F_q$ and
write $\bar K$ for the image of $K$ in $\bigwedge^2 V$. Then
$\ell$ induces a nonzero linear form on $\bar K$ and
\[
               \dim\bar K=\binom d2-w,\qquad w\le d+1 .
\]
For the equality, reduction of $\bigwedge^2 A$ modulo $q$
is $\bigwedge^2 V$ by its alternating presentation. Any element
of $\bigwedge^2 A$ mapping into $qW$ differs from one in $K$ by
a $q$-multiple by surjectivity. For the inequality, put
$Z'=J'\cap Z(J)$ and $R=J'/Z'$. The commutator gives an
injection $R\hookrightarrow\operatorname{Hom}(A,D)$.
The group $\operatorname{Hom}(A,D)$ has at most $d$ generators, as do its subgroups,
by counting elements killed by $q$. Now $Z'/D$ is cyclic.

If $d=2m$, any singular reduced bivector has support in at least
two hyperplanes, hence $\ell$ vanishes on it when it belongs
to $\bar K$. The affine slice $\ell=1$ in $\bar K$ consists of
nonsingular bivectors. By Lemma~\ref{affinesymp} applied on $V^*$,
\[
               \binom{2m}2-w-1\le m(m-1),
               \qquad m^2-1\le w\le2m+1 .
\]
Thus $m\le2$, and $m=1$ is excluded by $w>0$ and $\bar K\ne0$.
This proves the even case, since $|J|=|A||W||D|$ and $D\ne1$.

If $d=2m+1$, each member of $\ell=1$ has support a hyperplane
equal to $C_0$, since otherwise there is a different hyperplane
containing it. Hence the affine slice lies in $\bigwedge^2 C_0$
and is nonsingular there. We get
\[
              \binom{2m+1}2-w-1\le m(m-1),
               \qquad m^2+2m-1\le w\le2m+2 .
\]
This forces $m=1$, $w=2$, using also $\dim\bar K\ge1$.

We show that $R$ cannot be cyclic. Otherwise $C=C_J(J')$
has cyclic quotient by evaluating commutators on a generator
of $R$. Write $J/C=\langle xC\rangle$. We have $J'\le Z(C)$
and $C'\le Z(J)$, since conjugation changes elements of $C$
by elements of $J'$ which are central in $C$. For the full
preimage $\widetilde C$ the analogous assertions hold by
preservation of commuting pairs. Thus $B=[x,C]$ and its
upstairs version $\widetilde B=[\tilde x,\widetilde C]$ are
images of homomorphisms. The latter maps injectively to the
former by preservation of commuting pairs. These images are
normal, being centralized by $C$ or $\widetilde C$ and stable
under $x$ or $\tilde x$. The map $\widetilde C'\to C'$ is also
injective by the class-two argument in Corollary~\ref{class2},
which only uses cyclicity of the derived group in that case.

Since $\widetilde J'=\widetilde B\widetilde C'$ by taking
the quotient by this product, we need the two inverse sections
to coincide on $B\cap C'$. Suppose this intersection is nontrivial.
Choose $u,v\in C$ with $[u,v]$ generating $C'$. In the cyclic
$q$-group $R$ one of the images of $[x,u],[x,v]$ generates a
subgroup containing the other. Swap the entries if necessary
and replace $v$ by $vu^j$ for a suitable integer $j$ to arrange
$[x,v]\in Z(J)$, retaining $[C,v]=C'$. Choose $w_0\in C$ with
$[x,w_0]$ generating $B\cap Z(J)$. Among $v,w_0,vw_0$ there
is $t$ with $[C,t]=C'$ and $[x,t]$ generating $B\cap Z(J)$.
Indeed if neither $v$ nor $w_0$ works, $[x,v]$ and $[u,w_0]$ are nongenerators of
$B\cap Z(J)$ and $C'$ respectively. Thus $[x,vw_0]$ and $[u,vw_0]$
generate the respective groups, since in each cyclic $q$-group the product of a generator and a nongenerator generates. For $z\in B\cap C'$ write
$z=[x,t]^a=[t,b]$ with $b\in C$. These commutators are central,
so $x^a b$ commutes with $t$. Their lifts commute, and the lifted
commutators are central as well. Hence
$[\tilde x,\tilde t]^a=[\tilde t,\tilde b]$. This proves agreement
on the intersection, contradicting $\widetilde J'\cap\mu_q\ne1$.

Write $|D|=q^e$. If $e=1$, the image of $R$ in
$\operatorname{Hom}(A,D)$ annihilates the hyperplane $C_0$
and therefore is cyclic, impossible. Thus $e\ge2$. Since one
commutator with $J'$ generates $D$, the exponent of $R$ is
$q^e$. Noncyclicity gives $|J'|\ge |D||R|\ge q^{2e+1}$.
Also $W$ has exponent at least $q^e$. Its presentation as a
quotient of $\bigwedge^2 A$ forces at least two cyclic factors
of $A$ of order at least $q^e$, since the order of a wedge
divides both factor orders. With $d=3$, this gives
$|A|\ge q^{2e+1}$ and $|J|\ge q^{4e+2}$.

This proves the desired detection for the indicated class-three
groups since the upper bounds on order and derived order pass
to sections. For a group of order at most $32$, the only remaining
case is a section $J$ of order $32$ and class four by the strict
lower central series and noncyclic abelianization. The quotient
$H=J/Z(J)$ must have order $16$ and class three by the same
bounds. Similarly $|Z(H)|=2$. Now $H/Z(H)$ is nonabelian of order
eight, so it has an element of order four, since a group of
exponent two is abelian. The preimage $B$ of the resulting
cyclic subgroup is abelian of order eight. Conjugation by any
element outside $B$ acts by an involution on $B$ with fixed
subgroup $Z(H)$ of order two.

If $B$ is not cyclic it must be $C_4\times C_2$ with generators
$a,b$, as it has a cyclic quotient of order four. Its characteristic
subgroup of squares is $\langle a^2\rangle=Z(H)$. Thus the
involution sends $b$ to $a^2 b$ and $a$ to $a^{\pm1}b^j$.
Squaring the action forces $j$ even. But then $a$ or $ab$ is
fixed, a contradiction. Hence $B$ is cyclic. Its preimage in
$J$ is abelian of index two, so Corollary~\ref{class2} applies.
In all cases use the series argument in that corollary.
\end{proof}

\topic{Sharpness of the class-three order bound}
We give examples for every prime $q$, including $q=2$, as
successive extensions, so that the orders can be checked.
In both examples $k$ denotes a central element of order $q$,
$\epsilon=1$ for $q=2$ and $\epsilon=0$ otherwise.
A step adjoining $s$ with power $s^n=b$ and action $\alpha$ is
valid when $\alpha$ is an automorphism of the preceding group,
$\alpha(b)=b$ and $\alpha^n$ is conjugation by $b$. Indeed the
infinite cyclic semidirect product is then quotiented by the
central element $s^n b^{-1}$. Its powers meet the old group
trivially, and the index is $n$.

First take an abelian group of order $q^5$ on $a,b,c,z,k$,
with $a,b,z,k$ of order $q$ and $c^q=z^\epsilon$, with no
other relations. Use the following steps, each action by the
new generator fixing the earlier generators except as shown.
\[
\begin{array}{ccl}
 s & s^q & \multicolumn{1}{c}{\text{conjugation by }s}\\ \hline
 x_3 & 1 & c\mapsto zc\\
 x_2 & c^\epsilon & a\mapsto za,\quad x_3\mapsto ka^{-1}x_3\\
 x_1 & 1 & b\mapsto zb\\
 t & c^\epsilon & x_1\mapsto a^{-1}x_1,\quad
        x_2\mapsto b^{-1}x_2,\quad x_3\mapsto c^{-1}x_3 .
\end{array}
\]
The first and third steps just multiply a commuting generator
by a fixed central element of order $q$, preserving all relations.
In the second step $ka^{-1}$ commutes with $x_3$ and the old
abelian group. Thus conjugation by the new image of $x_3$
on that group is unchanged, and its $q$-th power is one.
The prescribed action iterated $q$ times multiplies $x_3$ by
$z^{-\binom q2}$ and fixes the other generators, which is
conjugation by $c^\epsilon$. For the last step the new images
of the $x_i$ have unchanged actions on the initial abelian group.
The extra factors in $[a^{-1}x_1,b^{-1}x_2]$ are $z$ and
$z^{-1}$, cancelling each other. The other two mutual
commutators are unchanged, since $a,b$ commute with $x_3$ and
$c$ commutes with $x_1,x_2$. The first two powers are unchanged
and $(c^{-1}x_3)^q=z^{-\epsilon-\binom q2}=1$. Iterating
the action $q$ times multiplies $x_3$ by $z^{-\epsilon}$ and
fixes the remaining generators, as required. Every action
fixes the prescribed power and is onto since the original
generators can be recovered from its images. This constructs
$\widetilde J$ of order $q^9$.

Take $J=\widetilde J/\langle k\rangle$. Its derived subgroup
is generated by $a,b,c,z$, its third group by $z$, and its
center by $z$. Indeed commuting with $a,b,c$ removes
$x_2,x_1,x_3$, respectively, from an ordered normal form.
Commuting with $x_1$ modulo $z$ then removes $t$. Commuting
with $x_2,x_1,x_3$ removes $a,b,c$ modulo $z$. The multiplier
from a faithful character of $\langle k\rangle$ is nonzero,
since $[x_1,t]=a$ and $[x_2,x_3]=ka^{-1}$ put $k$ in the
lifted derived group.

Modulo $z$ the commutator pairing factors through
$\bigwedge^2\mathbb F_q^4$ on $x_1,x_2,x_3,t$. A product
giving a nonidentity power of $k$ must have bivector
\[
              u e_{12}+v e_{13}+s(e_{14}+e_{23}),\qquad s\ne0 ,
              \qquad e_{ij}=e_i\wedge e_j .
\]
Indeed the three coordinates on $a,b,c$ must vanish and the
one on $k$ is the coefficient on $e_{23}$. Its alternating
matrix has determinant $s^4$, so it cannot be supported in a
hyperplane. Every proper subgroup of $J$ maps inside a
hyperplane of $J/J'$ by the maximal subgroup argument above.
Its preimage therefore has derived subgroup disjoint from
$\langle k\rangle$. Extending the kernel character to that
preimage as in Corollary~\ref{class2} proves that the multiplier
vanishes on all proper subgroups. This gives the claimed sharp
order $q^8$.

The three-generator exception in Proposition~\ref{clthree}
can also occur. Start with commuting $z,d,k$ of orders
$q^2,q^2,q$. Adjoin commuting $y,a$ of order $q^2$ acting by
$z\mapsto dkz$ and $z\mapsto d^{-q}z$, respectively, fixing
$d,k$. These commuting automorphisms have orders dividing
$q^2$. Finally adjoin $x$ by
\[
 x^{q^2}=z^{q\epsilon},\qquad
 y\mapsto ay,\quad z\mapsto z^{1+q},\quad a\mapsto da,\quad
 d\mapsto d,\quad k\mapsto k .
\]
The images preserve the orders and the commutations and
\[
 [ay,z^{1+q}]=(d^{1-q}k)^{1+q}=dk,\qquad
 [da,z^{1+q}]=d^{-q}.
\]
The action is onto, fixes $z^{q\epsilon}$ and iterated $q^2$
times multiplies $y$ by $d^{\binom{q^2}2}$ and fixes all other
generators. This is conjugation by $z^{q\epsilon}$.
The resulting group has order $q^{11}$.

In the quotient $J$ by $\langle k\rangle$ the derived subgroup
is $\langle a,z^q,d\rangle$, and the third group and center both
equal $\langle d\rangle$. Indeed commuting with $y$ first
eliminates the exponent of $x$ by comparison modulo $d$ and
then the exponent of $z$. Commuting with $x$ eliminates $y,a$.
The equations $[y,z]=dk$ and $[x,a]=d$ upstairs give a nonzero
multiplier. Modulo $d$ and $a^q$, commutators are bilinear on
the elementary quotient on $x,y,z$ obtained by reducing the
abelianization modulo $q$. Their values for $(x,y),(x,z),(y,z)$
are $a,z^q,k$ in this quotient of the lifted group. Thus a
product giving a nonidentity power of $k$ would require a
nonzero $y\wedge z$ coefficient and zero $x\wedge y,x\wedge z$
coefficients. The only maximal subgroup to check lies over
the $y,z$ plane. Its preimage is generated by
$x^q,y,z,a,d,k$, and its derived subgroup is generated by
\[
                 dk,\qquad d^q,\qquad a^q d^{\binom q2}.
\]
Indeed these give all pair commutators up to inversion or
trivial factors, and are central in that subgroup. Cancelling
the $a$-component forces the last exponent to be divisible by
$q$, then cancelling $d$ forces the first exponent to be
divisible by $q$. Thus this derived subgroup too misses
$\langle k\rangle$. This proves restriction-triviality of
the class on every proper subgroup and realizes the order
$q^{10}$ in the second case.

\subsection{Local information on a discrepancy}\label{localdet}
\sectionopening{In this subsection, we use the local parameters at a finite place to show that the discrepancy $e_\rho$ of \eqref{discrep} is killed by $h$ on the stabilizer $C$ of an irreducible local type of multiplicity $h$, and by $h[U:C]$ on $U$ (Proposition~\ref{localobs}), so that a Sylow check required in Theorem~\ref{nilcyc} can be omitted at a step where this local condition holds.}

One can also use the actual local parameters at a ramified place.
Keep the notation of \eqref{discrep}. In particular $N$ need
only be nilpotent. Write $k=F_{NS}$, $P=F_S$, $K=F_N$ and
$L=F_D$. For a finite place $v$ of $K$ let $A\le U=\Gal(K/k)$
be its decomposition group. It acts on isomorphism classes of
irreducible representations of $W_{K_v}\times\SL_2(\C)$ by
conjugation on the Weil group.

\begin{prop}\label{localobs}
For each irreducible type of multiplicity $h>0$ in $(B_\rho)_v$
with stabilizer $C\le A$, one has
\[
             h\,e_\rho|_C=0,\qquad h[U:C]\, e_\rho=0.
\]
Thus at each prime $q$ dividing both $nm$ and $|U|$, it suffices
for vanishing of the $q$-part to find a place and type for which
$C$ contains a Sylow $q$-subgroup and $q\nmid h$. In particular
an irreducible local parameter at such a decomposition group
suffices.
\end{prop}
\begin{proof}
Choose an invariant finite character $\chi$ of $K$ with
$\beta_\chi=[\alpha]$ as in \S\ref{compare}. Use the scalar
correction in the proof of Proposition~\ref{obsdifference}
now over the whole $U$ to extend $\rho\chi_L$ to an ordinary
finite representation $r$ of $\Gamma_P$. This correction uses
only $K\otimes_kP=L$ and the section formula, independent of
the elementary abelian assumption. At all places of $K$ the
parameter of $B_\rho\chi$ extends locally from $k$, since it
is the restriction of the formal family
\[
                 \ind_{P/k}\big((\res_{P/F_H}a)\otimes r\big).
\]
Indeed after restriction we get induction from $L$ of
$a_D\otimes(\rho\chi_L)$ by the coset formula. This is the
prescribed parameter by the all-place version of the representation identity,
proved for strong intermediate transfers in Lemma~\ref{labels}, for the
nilpotent group $D$, nilpotent induction
and projection. No automorphy of the displayed family is required.

Choose an invariant finite $\nu$ so that $B_\rho\chi\nu$
descends over $U$. Then $\beta_\nu=-e_\rho$ by the definition
of the obstruction. We have two local extensions to compare,
one of $(B_\rho\chi)_v$ and one of its twist by $\nu_v$. The second
is the local component of the descent over $U$, whose restriction to
$W_{K_v}$ is $(B_\rho\chi\nu)_v$ by local--global compatibility of
solvable base change (Theorem~\ref{cycthm}).
The exact sequence of the Weil groups for $K_v/k_{v|k}$
has quotient $A$. Pull it back to $C$ and allow the same
$\SL_2$ factor throughout. For the indicated irreducible type
twisted by $\chi_v$, choose intertwining operators for the
section elements of $C$, extending by the representation on
the kernel. This gives a projective representation with
multiplier $c$ on $C$ by Schur's lemma as in \S\ref{onestep}.
The action on its multiplicity space in the first local
extension has multiplier $c^{-1}$, by acting on the codomain of
an intertwiner and composing on the right with the inverse
projective action. The kernel acts trivially on this space.

Using the scalar operators one on section elements to extend
$\nu_v$ projectively gives multiplier $c_{\nu_v}^{-1}$ by
the section formula. Thus in the second local extension the
multiplicity space for the further twist has multiplier
$c^{-1}c_{\nu_v}$. Both multiplicity spaces have dimension $h$
since the characters are invariant and twisting is invertible.
Taking determinants and dividing gives $h[c_{\nu_v}]=0$.
The section may be taken in the local Weil group and then
mapped to the absolute Galois group, so that
$[c_{\nu_v}]=\beta_\nu|_C$. The index annihilator of
\S\ref{compare} gives the second assertion.
\end{proof}

In Theorem~\ref{nilcyc} one may consequently omit any required
Sylow check at a step if the local condition in
Proposition~\ref{localobs} holds for that prime for each
intermediate representation there whose stabilizer order it divides.
This follows by substituting the local vanishing in the proof,
keeping the subsequent steps of the induction unchanged.

\subsection{A limit of detection by proper subgroups}\label{detectionlimit}
\sectionopening{In this subsection, we show that the bound in Lemma~\ref{lowdegree} is sharp: for primes $p\ne q$ there are a $q$-group $J$ with center of order $q$, a faithful simple $\mathbb F_p[J]$-module of dimension $d(p,q)$, and a nonzero multiplier class of $J$ trivial on every proper subgroup, so that $\mathcal D(V\rtimes J,J)$ fails (Proposition~\ref{sharpthree}).}
For every prime $q\ge5$ there are groups of order $q^5$ with cyclic
center where the injectivity in $(*)$ fails. We give the construction to distinguish
this finite-group issue from the arithmetic comparison
\eqref{discrep}.

Over $\mathbb F_q$ let $B$ have basis $b,c,d,e,z$ and product
\[
 x*y=x+y+\tfrac12(x_b y_c-x_c y_b)(e+z).
\]
The correction is alternating bilinear, vanishing on its own
image in either argument. Thus both associations of three factors add
the three pairwise corrections, inversion is negation, and
$[b,c]=e+z$. Let $t$ act by
$b\mapsto b+c,\ c\mapsto c+d,\ d\mapsto d+e$, fixing $e,z$.
This preserves the alternating correction. It has order $q$ by
the binomial theorem, since the nilpotent part has fourth power
zero and $q$ divides $\binom q1,\binom q2,\binom q3$ for $q\ge5$. Set $\widetilde J=B\rtimes\langle t\rangle$
and $J=\widetilde J/\langle z\rangle$. In $J$ the derived group
is generated by $c,d,e$, using $[t,d]=e$, $[t,c]=d$ and
$[t,b]=c$ modulo $e$. No element outside the image of $B$
centralizes $d$, and inside that image the fixed space of $t$
is exactly $\langle e\rangle$. Thus the center is cyclic.
Evaluation on $z$ by a primitive $q$-th root gives a nonzero
class of $J$, since a coboundary would extend this character,
whereas both $e$ and $e+z$ are commutators upstairs.

Nevertheless commuting pairs lift to commuting pairs. Within $B$
this follows from the correction formula. Otherwise multiply the
second element by a power of the first to make the second lie in
the image of $B$, arranging the first to have $t$-exponent
$i\ne0$. Conjugation acts on the second element by $t^i$ followed
by an inner automorphism of $B$. Comparing the $c,d$ coordinates
modulo $z$ successively forces the $b,c$ coordinates of the second
element to vanish. The inner automorphism then does nothing.
Comparing $e$ forces the $d$ coordinate to vanish too. Its lift
is central.

Each maximal subgroup contains $J'$ and corresponds to a line
in $J/J'$. For the image of $B$ the lifted derived group lies
in $\langle e+z\rangle$ and misses the kernel. For each other
line its inverse image in $J$ has the abelian normal subgroup
$J'$ of cyclic index. The final commutator argument of
Corollary~\ref{class2} applies. Thus our class vanishes on every
proper subgroup. This example obstructs the detection argument.
It gives no automorphic example with $e_\rho\ne0$.
The bound of Lemma~\ref{lowdegree} cannot be improved for any prime $q$;
for $q=3$ there are groups of order $3^5$ with the same property, given
below.
In the next statement and its proof we write $[x,y]=x^{-1}y^{-1}xy$.

\begin{prop}\label{sharpthree}
Let $q$ and $p\ne q$ be primes. There is a $q$-group $J$ with center of order $q$, a faithful
simple $\mathbb F_p[J]$-module $V$ of dimension exactly $d(p,q)$, and a
nonzero class in $H^2(J,\C^\times)$ trivial on every proper subgroup.
In particular $\mathcal D(V\rtimes J,J)$ fails, with $V_0=0$,
$V_1=V$ and $B=J$ in its definition. One can take $|J|=2^8$
for $q=2$ and $|J|=q^5$ for odd $q$; for $q\ge5$ this is the group
of order $q^5$ above.
\end{prop}

\begin{proof}
First let $q=3$. Let $\widetilde A=\langle c\rangle\times\langle d\rangle
\times\langle k\rangle$ be abelian with $c$ of order nine and $d,k$ of
order three, and put $e=c^{-3}$. Let $\alpha$ and $\beta$ be the
endomorphisms with
\[
 \alpha:\ c\mapsto cd,\ \ d\mapsto de,\ \ k\mapsto k,
 \qquad
 \beta:\ c\mapsto cek,\ \ d\mapsto d,\ \ k\mapsto k,
\]
well defined since $de$ has order three. Both fix $e$,
since $(cd)^{-3}=(cek)^{-3}=c^{-3}$. Hence $\alpha^2(c)=cd^2e$,
$\alpha^3(c)=c$, $\alpha^3(d)=d$ and $\beta^3=1$, so both are
automorphisms of order three. They commute, as both send $c$ to $cdek$ and $d$ to $de$.

Let $E=\widetilde A\rtimes\langle t\rangle$ with $t$ of order three and
$t^{-1}at=\alpha(a)$, of order $3^5$. For $a\in\widetilde A$ one has
$at=t\alpha(a)$, hence $(ta)^3=t^3\alpha^2(a)\alpha(a)a$. Define $\beta$
on $E$ by $\beta$ on $\widetilde A$ and $\beta(t)=tc^{-1}$. This respects
the relations of $E$: $(tc^{-1})^3=(\alpha^2(c)\alpha(c)c)^{-1}
=(c^3d^3e)^{-1}=1$, and conjugation by $tc^{-1}$ on $\widetilde A$ is
$\alpha$, which commutes with $\beta$. The image of the resulting
endomorphism contains $\widetilde A$ and $t$, so it is an automorphism.
Its cube is the identity on $\widetilde A$, and
$\beta^3(t)=t\,c^{-1}\beta(c)^{-1}\beta^2(c)^{-1}=tc^{-3}e^{-3}k^{-3}=te$.
Conjugation by $d^2$ has the same effect, since it fixes $\widetilde A$
and sends $t$ to $t\,\alpha(d)^{-2}d^2=te^{-2}=te$. Finally
$\beta(d^2)=d^2$. Hence there is an extension $\widetilde J$ of $\Z/3$
by $E$ generated by $E$ and $b$ with $b^{-1}gb=\beta(g)$ and $b^3=d^2$.
It has order $3^6$, and
\[
 [b,t]=c,\qquad [c,t]=d,\qquad [d,t]=e,\qquad [c,b]=ek,\qquad
 [d,b]=1,\qquad t^3=1,\qquad b^3=d^2 .
\]
The element $k$ is central. Put $J=\widetilde J/\langle k\rangle$,
of order $3^5$, and let $A$ be the image of $\widetilde A$.

\emph{The class.} Let $\chi$ be a faithful character of
$\langle k\rangle$ and $\xi$ the class of $J$ obtained by evaluating
$\chi$ on the cocycle of a section, as above. For a subgroup
$M\le J$ with preimage $\widetilde M$ one has $\xi|_M=0$ precisely
when $\chi$ extends to a character of $\widetilde M$. Indeed if the
restricted cocycle is $\delta u$, then $z s_g\mapsto\chi(z)u(g)$ is
such an extension, and conversely an extension evaluated on the
section trivializes the cocycle. Since $\C^\times$ is divisible,
$\chi$ extends exactly when $\langle k\rangle\cap\widetilde M'=1$,
by extending through the finite abelianization. Since
$k=[c,b][d,t]^{-1}$, the element $k$ lies in $\widetilde J'$ and
$\xi\ne0$.

The generators $c,d,k$ of $\widetilde A$ lie in $\widetilde J'$. The
quotient $\widetilde J/\widetilde A$ is generated by the images of
$t,b$, which commute and have cubes in $\widetilde A$. It is elementary
of order nine. Hence $\widetilde A=\widetilde J'$ is the Frattini
subgroup, and the maximal subgroups are $M=\langle r\rangle\widetilde A$
with $r=t^ib^j$ for the four lines spanned by $(i,j)\ne(0,0)$. They all
contain $k$, and every proper subgroup of $J$ lies in the image of one
of them. In $M$ the group $\widetilde A$ is abelian and normal with
cyclic quotient. Hence the map $a\mapsto[a,r]$ on $\widetilde A$ is a
homomorphism whose image is normal with abelian quotient, so it equals
$M'$. Write $\widetilde A$ additively, so that $e=-3c$, and
$\rho=\beta^j\alpha^i$ for conjugation by $r$. From
$\alpha^i(c)=c+id+\binom i2e$ and $\beta^j(c)=c+j(e+k)$,
\[
 (\rho-1)c=id+jk+\big(j+\tbinom i2\big)e,\qquad (\rho-1)d=ie,\qquad
 (\rho-1)k=0 .
\]
Every element of the image is $m(\rho-1)c+ne$, with $d$- and
$k$-coordinates $mi$ and $mj$ in $\mathbb F_3$. If it is a nonzero
multiple of $k$ and $i\ne0$, then $mi=0$ forces $mj=0$, which is
impossible. If $i=0$ then the image is $\langle e+k\rangle$, and
$m(e+k)$ has $c$-coordinate $-3m$ modulo nine, which vanishes only
when its $k$-coordinate $m$ does. Thus $M'\cap\langle k\rangle=1$ and
$\xi$ vanishes on every proper subgroup.

\emph{The center.} For $g\in J\smallsetminus A$ in the coset of
$t^ib^j$, conjugation sends $d$ to $d+ie$ and, when $i=0$, sends $c$
to $c+je$. So it is nontrivial on $A$, and the center lies in $A$,
where it is the common kernel of $\alpha-1$ and $\beta-1$ modulo $k$.
For $v=xc+yd$ one has $(\alpha-1)v=xd+ye$, which vanishes only if
$3\mid x$ and $y=0$. So the center of $J$ is $\langle e\rangle$, of
order three. Also $J'=A$, which is not cyclic.

\emph{A criterion.} Let $N$ be an abelian normal subgroup of a finite
group $G$, let $\kappa$ be a field of characteristic prime to $|G|$,
and let $\lambda:N\to\kappa^\times$ be a character whose conjugates
under $G/N$ are pairwise distinct. Then $\Ind_N^G\lambda$ is simple,
and stays simple after any extension of $\kappa$. Indeed its
endomorphism algebra is the direct sum over $g\in G/N$ of
$\operatorname{Hom}_N(\lambda,\lambda^g)$, by adjunction and the double
coset formula, which hold over any field. Thus it is $\kappa$. The
module is semisimple by averaging a projection, hence simple.

\emph{The module.} Let $\bar\kappa$ be an algebraic closure of
$\mathbb F_p$ and $\omega\in\bar\kappa$ a primitive cube root of unity.
For a character $\lambda$ of $A$ with $\lambda(e)=\omega$ and $g$ in
the coset of $t^ib^j$, the conjugate $\lambda^g$ differs from $\lambda$
at $d$ by $\omega^{\pm i}$, and when $i=0$ at $c$ by $\omega^{\pm j}$.
So the nine conjugates are distinct, and $\Ind_A^J\lambda$ is simple
over $\bar\kappa$ by the criterion. A simple $\bar\kappa[J]$-module $X$
on which $e$ acts by $\omega$ contains such a $\lambda$ on restriction
to $A$, hence is a quotient of $\Ind_A^J\lambda$ by adjunction. So
$X\simeq\Ind_A^J\lambda$ has dimension nine.

Let $f=\ord_3(p)$ and $\kappa=\mathbb F_{p^f}=\mathbb F_p(\omega)$.
The subgroup $H=\langle b,e\rangle$ is abelian of order $27$, since
$b^3=d^2$ gives $\langle b\rangle\cap A=\langle d\rangle$, which meets
$\langle e\rangle$ trivially. Let $\mu$ be the character of $H$ over
$\kappa$ with $\mu(b)=1$ and $\mu(e)=\omega$. Put $W=\Ind_H^J\mu$ over
$\kappa$, of dimension nine, on which the central element $e$ acts by
$\omega$. Since $p\nmid|J|$, the module $W\otimes_\kappa\bar\kappa$ is
semisimple, and by the preceding paragraph each simple summand has
dimension nine. Hence $W$ is simple, and stays simple after any
extension of $\kappa$.

Let $V$ be $W$ regarded as a space over $\mathbb F_p$, of dimension
$9f=d(p,3)$. Via $z\otimes w\mapsto(z^{p^i}w)_{0\le i<f}$ one has
$\kappa\otimes_{\mathbb F_p}\kappa\simeq \kappa^f$, so $V\otimes_{\mathbb F_p}\kappa$ is
the direct sum of the Frobenius twists $W^{(i)}$, $0\le i<f$. The
central element $e$ acts on $W^{(i)}$ by $\omega^{p^i}$, and these
scalars are distinct since $f=\ord_3(p)$. Hence the $W^{(i)}$ are
pairwise nonisomorphic simple modules, and every submodule of the sum
is a sum of some of them. The extension of scalars of a nonzero
submodule of $V$ is stable under $1\otimes\mathrm{Frob}$, which
permutes the twists cyclically, so it is everything. Thus $V$ is
simple. It is faithful, because a nontrivial normal subgroup of a
$3$-group meets the center, and $e$ acts without fixed vectors.

\emph{The case $q\ge5$.} Take the group $J$ of order $q^5$ constructed
above. Its center $\langle e\rangle$ has order $q$ and its class is
trivial on every proper subgroup. The images of $c,d,e$ generate an
elementary abelian normal subgroup $\Psi$ of order $q^3$, abelian
since the correction vanishes when both $b$-coordinates vanish. It
has index $q^2$, with coset representatives $t^ib^j$. Let
$f=\ord_q(p)$ and choose a character $\lambda$ of $\Psi$ with values
in $\mathbb F_{p^f}^\times$ and $\lambda(e)$ a primitive $q$-th root
of unity. Conjugation by $t^i$ sends $d$ to $d+ie$, and
conjugation by $b^j$ changes $c$ by $\pm je$. Hence the
conjugates of $\lambda$ are pairwise distinct, and $W=\Ind_\Psi^J\lambda$
over $\mathbb F_{p^f}$ is simple, also after any extension, by the
criterion above. The last paragraph of the case $q=3$ then applies
with $\omega$ replaced by $\lambda(e)$, nine by $q^2$ and $3$ by $q$.
It gives a faithful simple module of dimension $q^2f=d(p,q)$.

\emph{The case $q=2$.} Let $\widetilde A$ be the abelian group
$\Z/4\times(\Z/2)^4$ with generators $n_2,\dots,n_6,k$, where
$n_2^2=k$ and $n_3,\dots,n_6,k$ have order two. Let $u$ be the
automorphism
\[
 n_2\mapsto n_2n_5n_6,\quad n_3\mapsto n_3n_6,\quad
 n_4\mapsto n_4n_6,
\]
fixing $n_5,n_6,k$. It preserves $n_2^2=k$, satisfies $u^2=1$ and
fixes $n_3n_4$. Let $\widetilde N$ be generated by $\widetilde A$
and $n_1$ with $n_1^{-1}xn_1=u(x)$ and $n_1^2=n_3n_4$. This is the
extension of $\Z/2$, generated by the image of $n_1$, by $\widetilde A$
attached to these data, since $u$ fixes $n_1^2$ and $u^2=1$ is
conjugation by $n_1^2\in\widetilde A$. It has order $2^7$, and the
relations listed present it, since every word collects to $n_1^{\epsilon}x$ with $x\in\widetilde A$.
Define $\tau$ on generators by
\[
 n_1\mapsto n_1n_2n_6,\quad n_2\mapsto n_2n_4k,\quad
 n_3\mapsto n_3n_5k,\quad n_4\mapsto n_4n_6,\quad
 n_5\mapsto n_5n_6,
\]
fixing $n_6,k$.

On $\widetilde A$ the images commute and have the
required orders, with $(n_2n_4k)^2=k$. Conjugation by $n_1n_2n_6$
acts on $\widetilde A$ as $u$, and $u\tau=\tau u$ on $\widetilde A$.
For instance both send $n_2$ to $n_2n_4n_5k$ and $n_3$ to $n_3n_5n_6k$.
Finally $(n_1n_2n_6)^2=n_1^2\,u(n_2n_6)\,n_2n_6=n_3n_4n_5n_6k=\tau(n_3n_4)$.
Thus $\tau$ is an endomorphism. It is onto, hence an automorphism.
One computes
\[
 \tau^2:\ n_1\mapsto n_1n_4,\quad n_2\mapsto n_2n_6,\quad
 n_3\mapsto n_3n_6,
\]
fixing $n_4,n_5,n_6,k$, so $\tau^4=1$. Let
$\widetilde J=\widetilde N\rtimes\langle t\rangle$ with $t^4=1$,
$t^{-1}xt=\tau(x)$, of order $2^9$, and $J=\widetilde J/\langle k\rangle$.
The element $k$ is central. Since $[n_1,t]=n_2n_6$ has square
$n_2^2=k$, the class defined by a faithful character of
$\langle k\rangle$ is nonzero.

Put $\Phi=\widetilde A\langle t^2\rangle$, of order $2^7$. It is
normal, since $\widetilde A$ is normal and
$n_1^{-1}t^2n_1=t^2\,\tau^2(n_1)^{-1}n_1\in t^2\widetilde A$. Its
generators lie in the Frattini subgroup. Indeed
$n_6=[n_3,n_1]$, $n_5n_6=[n_2,n_1]$, $n_2n_6=[n_1,t]$,
$n_4=[n_1,t^2]$, $n_3=n_1^2n_4$, and $k,t^2$ are a commutator
square and a square. Conversely $\widetilde J/\Phi$ is elementary of
order four on $n_1,t$. Hence the maximal subgroups are
$\langle n_1\rangle\Phi$, $\langle t\rangle\widetilde A$ and
$\langle tn_1\rangle\widetilde A$. In the last two, $\widetilde A$
is abelian and normal with cyclic quotient, so as for $q=3$ the
derived subgroup is the image of $z\mapsto[z,r]$ for the generator $r$.
For $r=t$ the values on $n_2,\dots,n_6,k$ are
$n_4k,\ n_5k,\ n_6,\ n_6,\ 1,\ 1$.

For $r=tn_1$, conjugation is
$z\mapsto u(\tau(z))$ and the values are $n_4n_5k,\ n_5n_6k,\ 1,\ n_6,\ 1,\ 1$.
A product of these values equal to a power of $k$ has trivial
$n_4$- and $n_5$-coordinates, which forces the power of $k$ to be
trivial in both cases. In $\langle n_1\rangle\Phi$ put $I=\langle
n_4,n_5,n_6\rangle$. It is normal, it consists of commutators by the
list above, and all commutators of the generators $n_1,t^2$ and
$\widetilde A$ lie in it. For example $[n_2,t^2]=[n_3,t^2]=n_6$ by
the formula for $\tau^2$. Thus the derived subgroup is $I$, which
misses $k$. Every proper subgroup of $J$ lies in the image of one of
the three maximal subgroups, all of which contain $k$. By the criterion
in the class paragraph of the case $q=3$, the class therefore vanishes
on every proper subgroup.

Let $\bar A$ be the image of $\widetilde A$, elementary abelian of
order $2^5$ and index eight. For $g=n_1^at^b\notin\bar A$ some
generator is moved by $n_6$ under conjugation: $n_3$ for $(1,0)$,
$n_4$ for $(0,b)$ with $b$ odd, $n_2$ for $(0,2)$, $n_5$ for $(1,b)$
with $b$ odd, and $n_4$ for $(1,2)$. The same computation shows
that the centralizer of $\bar A$ is $\bar A$, and the fixed points
of $u$ and $\tau$ there form $\langle n_6\rangle$, the center of
$J$. Take a character $\lambda$ of $\bar A$ with values $\pm1$ in
$\mathbb F_p$ and $\lambda(n_6)=-1$. Its eight conjugates are
distinct, so the induced module of dimension $8=d(p,2)$ is simple
by the criterion in the case $q=3$, already over $\mathbb F_p$, and it is
faithful since $n_6$ acts by $-1$ and a nontrivial normal subgroup
of a $2$-group meets the center $\langle n_6\rangle$.
\end{proof}

For odd $q$ the order $q^5$ is the least possible. Indeed let $J$ be a
$q$-group acting faithfully and irreducibly on an $\mathbb F_p$-space,
with a nonzero class trivial on every proper subgroup. By the proof of
Lemma~\ref{lowdegree} every simple constituent $X$ over
$\overline{\mathbb F}_p$ is faithful, of degree a power of $q$, and
neither of degree one nor of degree $q$, so $\dim X\ge q^2$. On the
other hand $(\dim X)^2\le[J:Z(J)]$: with $\psi$ the central character
of $X$, the induced module $\Ind_{Z(J)}^J\psi$ has dimension $[J:Z(J)]$
and, being semisimple, contains $X$ with multiplicity $\dim X$ by
adjunction. As $Z(J)\ne1$, we get $|J|\ge q^5$. For $q=2$ the same
argument, with degree four excluded as in that proof, gives only
$|J|\ge2^7$.

In each case the class vanishes on every abelian subgroup, so it
lies in the Bogomolov multiplier of $J$. Consequently
proper-subgroup detection, the hypothesis $(*)$ and the dimension
bound of Lemma~\ref{lowdegree} cannot be improved for any $q$.
In particular the bounds seven for odd $p_i$ and seventeen for
$p_i=2$ in Corollary~\ref{layerbound} are the best this method gives:
for $p_i=2$ the group of order $3^5$ acts faithfully and irreducibly
on $\mathbb F_2^{18}$, since $d(2,3)=18$. For each of the three groups
the local criterion of Proposition~\ref{localobs} needs a place above
$q$. Indeed none of them is metacyclic, since its derived group is not
cyclic: for $q=3$ it is the group $A\simeq\Z/9\times\Z/3$ of that
proof, for $q\ge5$ it contains the images of $c,d,e$, and for $q=2$ it
contains the elementary abelian group $\langle n_4,n_5,n_6\rangle$ by the
listed commutators. A finite $q$-group quotient of the Galois group of
a local field of residue characteristic different from $q$ is tamely
ramified, hence metacyclic, and archimedean decomposition groups have
order at most two. So no decomposition group at a place prime to $q$
maps onto $J$. As before this concerns
only the finite-group method. It does not produce a cusp with
$e_\rho\ne0$, and Proposition~\ref{localobs} remains available at
such a step.

\subsection{Which obstructions occur?}
\sectionopening{In this subsection, we give an example over $\Q(i,\sqrt2)$ of an invariant finite character that does not descend while twice it has a cuspidal descent, and discuss when a single invariant finite twist makes a sum of invariant cusps descend and when the obstruction is additive under tensor products.}
For instance $E=\Q(i,\sqrt2)$ has group $(\Z/2)^2$ since the two
quadratic fields are distinct. The cocycle
$c((a,b),(a',b'))=(-1)^{ba'}$ is bilinear in the exponent, hence
satisfies the cocycle identity. It is nonsymmetric, so cannot be a
coboundary on this abelian group. It is realized by the matrices
$P(a,b)=X^a Z^b$ with $X$ interchanging two basis vectors and
$Z=\operatorname{diag}(1,-1)$. There is no common invariant line
since $X$ exchanges the two eigenspaces of $Z$. Take a finite invariant
character $\theta$ with $\beta_\theta=[c]$ supplied by
Section~\ref{compare}. Then $\theta$ is invariant and does not
descend, whereas $2\theta$ has a cuspidal descent. This follows directly
by nilpotence.

For every $G$, by Theorem~\ref{recsol} for solvable $G$ and by $(\cond_E)$ in general, a single invariant finite twist
works on a multiplicity-free sum of invariant cusps exactly when
all their classes agree. This follows by additivity under twisting,
surjectivity of $\chi\mapsto\beta_\chi$ and the single descent
criterion. For an arbitrary sum, invariance is necessary since
a common invariant character can be cancelled from the invariance
of a twisted sum. For an invariant sum it suffices to consider one
character per class of $H^2(G,\C^\times)$, a finite list by the
$\mu_{|G|}$ normalization in Section~\ref{compare}. Indeed two
characters of the same class differ by one from $F$, and twisting
downstairs bijects their descents. For each twist use
Theorem~\ref{recsol} in the solvable case or the projective
criterion by $(\cond_E)$.

If the character may depend equivariantly on the individual cusp,
Theorem~\ref{soltwist} handles every solvable $G$. By $(\cond_E)$
one can instead choose a valid twist over each stabilizer field
by Theorem~\ref{main} and transport it to all conjugates, using
the same twist on every occurrence. Stabilizer invariance makes
the choice well-defined. Inducing the single descent from that
field and then restricting gives the whole twisted orbit with
its original multiplicity by the coset formula, even if twisting
makes some terms coincide.

Finally let $\pi,\pi'$ and
their tensor product be invariant cusps. Then
$o_G(\pi\otimes\pi')=o_G(\pi)+o_G(\pi')$ provided the tensor of the
two chosen downstairs descents of $\pi\nu,\pi'\nu'$ exists.
Its restriction is the single cusp $(\pi\otimes\pi')\nu\nu'$ by
the good parameters, so the tensor downstairs is itself cuspidal,
proving the formula.

Even without that downstairs tensor, if the two ranks are $r,s$
the difference between the two sides is annihilated by $rs$.
Indeed after the two twists, each central character comes by norm
from $F$. The central character of the twisted tensor cusp is
their product with exponents $s,r$ by the determinant identity
at good places and rank-one uniqueness. It too comes by norm.
A further invariant finite twist giving descent thus has its
$rs$-th power coming by norm, by comparing central characters.
Its extension is finite by the diagonal idele argument. This
proves the annihilator assertion and hence additivity when $rs$
is coprime to $|G|$. It also suffices that each Sylow subgroup
for a prime dividing $rs$ be cyclic, by the index argument of
Section~\ref{compare}.

\paperpart{All-place comparison and a single induction hypothesis}\label{part:allplace}
\section{An all-place reduction to induction of characters}\label{upgrade}
\sectionopening{In this section, we prove that both weak transfers on unitary sums for all inclusions of number fields, together with strong induction of every unitary Hecke character, condition $(\mathsf M)$, give both strong transfers in all ranks (Theorem~\ref{upgradeT}), and determine local parameters from a single weak induction (\S\ref{weaklocal}). Strong transfers for cubic and quartic extensions and the agreement at every place of a weak match of total rank at most nine are proved in Section~\ref{smalldegree}, base change through cyclic complements and CM fields is treated in Section~\ref{cmdescent}, and $(\mathsf M)$ is removed in Section~\ref{characterhyp} (Theorem~\ref{exact}).}

We give a further reduction. Consider both weak transfers
on unitary sums for all number fields and all inclusions, and
the condition
\[
 (\mathsf M)\qquad
 \text{induction of every unitary Hecke character from every finite
 extension is strong.}
\]
In this section a monomial sum means such an induction or a sum of
them. Restriction of a monomial sum is strong when these two hypotheses hold.
Indeed the tensor product of the two fields decomposes into fields.
On each factor pull the character back by the norm and use
$(\mathsf M)$ to induce from that factor. The coset proof of
Lemma~\ref{tag} identifies these parameters at every place, and
weak uniqueness identifies the sum. Induction in a further tower is
also strong on these sums.

\subsection{A single character at the infinite places}\label{sarch09}
\sectionopening{In this subsection, we show that two archimedean families of rank $n$ with the same exponent bound agree at every infinite place once the total multisets of real shifts of their twists by a suitable unitary character $\xi$ and by $\xi^{-1}$ agree, and likewise for their duals (Lemma~\ref{oneshift09}).}

We use the conventional real shifts of a gamma
product, replacing each complex gamma factor with
the corresponding two real ones. At a real or
complex place these are the shifts in
Proposition~\ref{factors}. The argument below
uses the strict inequality $|\Re t|<1/2$ for the
tempered exponents.

Let $T=(T_u)_{u\mid\infty}$ be a family of local
Weil parameters of common rank $n$ over a
number field $D$. Assume each irreducible summand
has one of the following forms with $|\Re t|<1/2$.
\begin{itemize}
\item At a complex place, choose an embedding
and write the character $(z/|z|)^m |z|_\C^t$,
$m\in\Z$.
\item At a real place use real characters
$\operatorname{sgn}^\epsilon |\cdot|^t$,
$\epsilon\in\{0,1\}$, and inductions of the
above complex characters with $m>0$.
\end{itemize}
We use compatibility with contragredients at
infinity as in \cite[Theorem~1.3 and (1.4),
pp.~2--3]{AV09}. For the split real group
the Chevalley involution is inverse transpose
on the dual general linear group. For the
complex group viewed by restriction of scalars
to $\R$ the dual group has two factors,
interchanged by complex conjugation. The same
involution in both factors commutes with the
interchange. More explicitly, the complex
Weil parameter $r$ is the first projection on
$\C^\times$ in the description
\[
       z\longmapsto (r(z),r(\bar z)),\qquad
       j\longmapsto(1,r(-1))\rtimes c,
\]
where $c$ interchanges the two factors.
Indeed one may normalize the first component
at $j$ to one by conjugating in the second
factor, and then $j^2=-1$ and
$jzj^{-1}=\bar z$ force this form. Thus the
theorem gives $r^\vee$ in the complex case too.
Both real algebraic groups are connected
reductive, with singleton packets in the
general linear classification.

The displayed list of summands includes the
archimedean parameters of
unitary sums by the tempered block bound
\cite[\S3.1]{BB} and archimedean classification
\cite[Theorems 2, 3, 5, 6]{Kn}. It also includes
their formal restrictions and inductions, by
the coset formulas over $\C/\R$. Write
$d_u=1$ for a real place and $d_u=2$ for a
complex place. For an irreducible summand $V$
denote the above exponent by $t(V)$ and set
\[
             R(T)^2=\sum_{u\mid\infty}d_u
                \sum_{V\subset T_u}(\dim V)
                         (\Im t(V))^2,\qquad R(T)\ge0,
\]
counting summands with multiplicity. Choose a positive
integer $a$ at least as large as every $|m|$
at a \emph{complex} place of $D$ in this family.
Call a unitary Hecke character $\xi$ suitable
for $T$ if $\xi_u=|\cdot|_u^{ib_u}$ at real $u$ and
$\xi_u=(z/|z|)^a|z|_\C^{ib_u}$ at complex $u$, with $b_u\in\R$, and
\begin{equation}\label{faspace09}
                    |b_u-b_{u'}|>2 R(T)
                      \quad\text{whenever }u\ne u'.
\end{equation}

Such characters exist. First choose finite unit characters
to cancel the prescription on global roots of unity. Reduction at one
sufficiently large prime embeds these roots in the residue field, where
a character on a subgroup of a cyclic group extends. As in
Lemma~\ref{units}, choose imaginary norm exponents to cancel
the remaining character on global units. The permissible vectors
$b$ are a translate of the set pairing into $2\pi\Z$ with the
discrete logarithm group of global units. This set contains a
full lattice in the ambient real vector space, by taking a dual basis
in the span and adjoining a basis of the orthogonal complement.
A full lattice has a vector with pairwise different coordinates.
In basis coordinates the product of the differences is a nonzero
polynomial, which cannot vanish on all integer tuples by induction
on the number of variables. Moving far along this vector gives
\eqref{faspace09}. Extension from the product of archimedean
components and finite units to an idele class character is as in
Lemma~\ref{units}.

\begin{lem}\label{oneshift09}
Let $A$ be another archimedean family of rank
$n$ over $D$ with the same bound on its exponents.
Choose $\xi$ suitable for $T$ alone. Suppose
the total multisets of real shifts agree for
\[
             A\otimes\xi^\delta,\quad
             T\otimes\xi^\delta \qquad(\delta=1,-1)
\]
and likewise on replacing $A,T$ by $A^\vee,T^\vee$.
Then $A_u\simeq T_u$ at every infinite place.
\end{lem}
\begin{proof}
For the two signs and the original families sum
the squares of the imaginary parts of all real
shifts. For each irreducible $V$ at $u$ there are
$d_u\dim V$ shifts for each sign with imaginary
part $\Im t(V)+\delta b_u$. Thus the sum for
$A$ is
\[
                   2R(A)^2+2n\sum_u d_u b_u^2,
\]
and likewise for $T$. It follows that $R(A)=R(T)$,
so every exponent on both sides has imaginary
part bounded in absolute value by $R(T)$. This
also holds for the dual exponents. For either
sign and either dual choice, the intervals
$[\delta b_u-R(T),\delta b_u+R(T)]$ are disjoint
by \eqref{faspace09}. We therefore have all
four equalities place by place. Remove the
common imaginary translation $i\delta b_u$.

At a complex place pass from real shifts to
complex shifts by removing pairs $\mu,\mu+1$
in order of increasing real part. This is
unambiguous since a shift of least real part
must be the start of a pair. We now know
equality of the multisets of
\[
                       t+\tfrac12|m+\delta a|
\]
for both signs of $\delta$, also on replacing
$(m,t)$ by $(-m,-t)$ by duality. Sum the real
parts in all four comparisons. Each actual
term contributes
\[
                    |m+a|+|m-a|=2\max(a,|m|).
\]
On the prescribed side each term contributes
$2a$. Thus every actual $|m|$ is at most $a$.
Remove $a/2$ in the original two comparisons.
We have equality both of the lists of $t+m/2$
and of the lists of $t-m/2$.

These lists determine the pairs even without
knowing which terms should be paired. Cancel
common pairs $(m,t)$ with multiplicity.
If any remain, take a largest $m$ occurring
on either side and a term $(m,t)$ there.
For $\Re t\ge0$ use the plus list. The real
part is at least $m/2$, while every smaller
angular weight gives a real part strictly less
than $m/2$ since $|\Re t'|<1/2$. The matching
term must have the same $m$ and then the same
$t$, contrary to cancellation. For $\Re t<0$
use the minus list. The real part is less than
$-m/2$, while every smaller angular weight gives
real part greater than $-m/2$. This gives the
same contradiction.

At a real place each two-dimensional term with
$m>0$ gives the pair
\[
                        t+m/2,\quad t+m/2+1,
\]
and a character gives $t+\epsilon$. On dualizing,
$t$ becomes $-t$, with $m$ or $\epsilon$ unchanged.
Indeed the conjugate complex character with
angular weight $-m$ gives the same induced
representation as the one of weight $m$ at
fixed exponent. Cancel the common two-dimensional
terms in both comparisons. If any two-dimensional
term remains choose a largest $m$ on either side.
In the original or dual comparison we can take
the corresponding exponent to have nonnegative
real part. The second shift then has real part
at least $m/2+1$. Every character shift has
real part strictly below $3/2\le m/2+1$.
Every first shift and every second shift of
a smaller weight likewise has real part strictly
below $m/2+1$. Thus the matching term must be
a second shift with the same $m$, and then
the same exponent, a contradiction. For the
remaining characters, the real parts of the
shifts lie in the disjoint intervals
$(-1/2,1/2)$ and $(1/2,3/2)$ according to
parity. This recovers each character.
\end{proof}

\subsection{Local comparison by monomial twists}
\sectionopening{In this subsection, we prove Theorem~\ref{upgradeT}: given the two hypotheses of this section both transfers are strong in all ranks, by comparing a weak realization with the prescribed local family after tensoring both with monomial sums at each place.}

\begin{thm}\label{upgradeT}
Suppose weak base change and weak induction exist for unitary sums over every finite extension of number fields. If induction of unitary Hecke characters is strong for every such extension, both transfers are strong in all ranks.
\end{thm}
\begin{proof}
Write $D$ for the field of definition of the weak realization
$A$ and the prescribed local family $T$. For every monomial sum
$B$ over $D$, the products of standard pair factors for $A\otimes B$
and $T\otimes B$ have meromorphic functional equations with
reflected dual and nonvanishing exponential factor. Indeed in the
restriction case compare
\[
 L_K(s,A\times B)\quad\text{and}\quad
 L_F(s,\pi\times\ind_{K/F}B),\qquad T=\res_{K/F}\pi.
\]
In the induction case compare
\[
 L_F(s,A\times B)\quad\text{and}\quad
 L_K(s,\sigma\times\res_{K/F}B),\qquad T=\ind_{K/F}\sigma .
\]
The second product in each line gives the factors of $T\otimes B$
grouped by places of $F$, by the strong assertions for $B$,
\eqref{projection} and Proposition~\ref{factors}.
Here use \cite[Theorem 4.1]{Cog} for completed pairs and local
compatibility \cite[\S2.1, Theorem 1, and \S2.4, pp.~200--202]{Car},
\cite[\S3.2]{Cog} and \cite[pp.~403--406, 408]{Kn}. For the argument at infinity it suffices
to twist by characters, with the corresponding induced characters
in the restriction case and the ordinary archimedean tensor convention.

\emph{Recovering the underlying Weil representations.}
Fix a finite place $v$ of $D$ over $l$. Twist $B$ further by a character
of $D$ chosen as in Lemma~\ref{units} to kill all inertia invariants
above $l$ away from $v$ for both pairs and their duals. The twist
is again monomial. On the $v$-factor the remaining unramified scalar
simply replaces $X$ by $cX$ and $X^{-1}$ by $c^{-1}X^{-1}$ for a
nonzero scalar $c$.
Dividing the functional equations as in Lemma~\ref{iso}, using only
the vertical progression argument before separation by half-planes,
gives equality of divisors on $\C^\times$ for
\[
 \frac{P(V,X)}{P(V^\vee,q_v^{-1}X^{-1})},
 \qquad V=A_v\otimes B_v\quad\text{or}\quad V=T_v\otimes B_v ,
\]
where $P$ denotes the inverse standard factor. No bound for the pair
is needed here.

Denote the Weil representation of the pair $(r_V,N_V)$ by $r_V$,
and put $D_V(X)=\det(1-X\Phi_v\mid r_V^{I_v})$.
The displayed divisor equals that of $D_V(X)/D_V(q_v X)$.
To see this, split the parameter as a sum of
$U\otimes\operatorname{Sym}^{j-1}$ for irreducible Weil modules $U$.
The simple algebraic $\SL_2$-modules have this form on the second
factor. Indeed for a highest weight vector $u$ of weight $h$ the
raising and lowering operators satisfy
$e f^a u=a(h-a+1)f^{a-1}u$ by the commutator relations.
The first zero of the sequence $f^a u$ is thus at $a=h+1$,
and its span is invariant and has the symmetric-power matrices.
Only unramified $U$ contribute to the determinant, hence $U$ is a
character with Frobenius value $b$. Put $h=j-1$. The sequence of
eigenvalues on $r_V$ is $b q_v^{-h/2+i}$ for $0\le i\le h$.
The quotient telescopes to
$(1-bq_v^{-h/2}X)/(1-bq_v^{1+h/2}X)$, and replacing the denominator
by $1-b^{-1}q_v^{-1-h/2}X^{-1}$ changes no divisor on $\C^\times$.
A finite divisor on $\C^\times$ invariant under dilation by $q_v$
is zero. Therefore the two $D_V$ agree since both equal one at zero.

Any local monomial representation induced from a finite character of
a finite extension of $D_v$ can occur as $B_v$. Here we need $(\mathsf M)$ for the global extension constructed below, which need not be a cyclic tower. To globalize the
extension, approximate the monic minimal polynomial of a primitive
element $z$ by a monic polynomial over $D$ of the same degree.
Simple-root lifting inside $D_v(z)$ supplies a root closer to $z$
than any other conjugate is. More explicitly, after scaling $z$ integral,
choose the new value at $z$ arbitrarily small with the derivative of
unchanged absolute value. Newton iteration then squares the error
relative to the derivative bound by the integral Taylor formula and
converges to such a root. Any local Galois element fixing that root
fixes $z$ by the ultrametric inequality, so the root generates the
same field. The polynomial is irreducible locally, hence globally,
with one place over $v$. Globalize the unit character there by
Lemma~\ref{units} and adjust the unramified value by an imaginary
norm power. Lemma~\ref{brauer} on finite Galois quotients now permits
tensoring with every finite-image local Galois representation,
by multiplying and dividing the equal determinants. The local Weil
subgroups in those inductions are exactly the inverse images of
the corresponding subgroups of the finite quotient.

Every irreducible Weil module with finite inertia and semisimple
Frobenius is an unramified twist of such a finite-image module. A power
of Frobenius centralizes inertia and hence is scalar by Schur's lemma.
Twist it to one. A finite-image continuous Weil representation extends
to the absolute Galois group. Indeed its open kernel on inertia is
normal in the whole group by density. Modulo that kernel the inertia
is finite, and the closure of the powers of the chosen Frobenius maps
isomorphically to $\widehat\Z$ (the map from $\widehat\Z$ given by
that element is a section). The semidirect product action extends by
continuity since the matrix has finite order. Tensoring with the dual
of a finite module $U$ gives the Frobenius polynomial on
$\operatorname{Hom}_{I_v}(U,r_V)$ for the original, untensored $V$.
The eigenspace for $b$ is precisely the space of Weil maps from
$U$ twisted by the unramified character with value $b$.
Semisimplicity therefore identifies $r_{A_v}$ and $r_{T_v}$.

\emph{Recovering monodromy.}
For both parameters, each block $U\otimes\operatorname{Sym}^{j-1}$
has $U=U_0\nr{x}$ with $U_0$ unitary and $|x|<1/2$.
For an actual unitary cusp use the decomposition of its generic
unitary local component into tempered blocks with real exponents
strictly between $-1/2$ and $1/2$ \cite[\S3.1, pp.~9--10]{BB}.
The local correspondence for normalized induction puts these exponents
on the bounded Weil parts of the tempered blocks
\cite[\S2.4]{Car}.
The argument applies to each constituent separately. The same bound
holds on the prescribed family, since restriction and induction
preserve unitarity of the $U_0$ and commute with the norm twist.

For each fixed unitary Weil type $U_0$, group the irreducible
constituents $U_0\nr{y}$ of the Weil representation by $y$ modulo $\Z$;
a block $U_0\nr{x}\otimes\operatorname{Sym}^{j-1}$ contributes the
points $y=x-(j-1)/2+i$, $0\le i<j$, an interval of $j$ points in
the lattice $x-(j-1)/2+\Z$ with midpoint $x\in(-1/2,1/2)$. For each $j$ there is at most one
possible interval since midpoints differ by integers. These intervals
are nested. Indeed for lengths differing by one the centers differ
by a half-integer of absolute value below one, hence by $\pm1/2$.
For a greater length difference their distance is below one and
at most half the length difference. In a finite chain of nested
intervals the multiplicities are determined by the point counts,
starting at a point of the largest interval outside the next smaller
one and subtracting. This determines the blocks, hence $N$, at every
finite place.

\emph{Archimedean parameters.}
For the pair convention at infinity see also
\cite[\S3.2, opening paragraphs]{Cog}. Each irreducible archimedean
summand is a unitary Weil module twisted by a real exponent of absolute
value below $1/2$. This is again the tempered block decomposition
\cite[\S3.1]{BB} with \cite[Theorems 2, 3, 5, 6]{Kn}.
Restriction and induction preserve this condition. Thus for any
twist by a unitary Hecke character of $D$, the two archimedean products
have poles strictly left of $1/2$, and the reflected dual products
strictly right. All finite factors already match, so dividing
functional equations shows equality of the archimedean divisors on
the original side. Expand complex gamma factors into two real ones.
This determines the multiset of shifts. Indeed a shift $\mu$ contributes
poles $-\mu-2j$ for $j\ge0$. The multiplicity at $-\mu$ minus that
at $-\mu+2$ recovers its count.

We can apply the comparison to $\xi$ and
$\xi^{-1}$ for a character suitable for $T$,
and repeat it for $A^\vee$ and $T^\vee$. Hence
Lemma~\ref{oneshift09} gives the assertion.
We record a further formula for use when
angular characters can vary. Prescribing all
angular powers and taking the imaginary
translations sufficiently far apart by the
construction of \S\ref{sarch09} separates
the places as before.

At a complex place the two real shifts of each complex gamma factor
are $\mu,\mu+1$. Their combined multiset determines the $\mu$'s
by subtracting in increasing real part. Write the original local
characters as $(z/|z|)^{m_j}|z|_\C^{t_j}$. For each $a\in\Z$ we
therefore know the formal sum
$F_a=\sum_j X^{t_j+|a+m_j|/2}$, where $X^z X^w=X^{z+w}$.
The identity
\[
 (1+X)F_a-X^{1/2}(F_{a-1}+F_{a+1})
                   =(1-X)\sum_{m_j=-a}X^{t_j}
\]
follows term by term. Multiplication by $1-X$ is injective on finite
sums by inspection of the least real part. This recovers the characters.

\end{proof}

\subsection{What one weak induction determines}\label{weaklocal}
\sectionopening{In this subsection, we study a weak match $B$ of a sum $T$ of inductions of unitary cusps and prove equality of their determinants and archimedean parameters. At each finite place their standard $L$- and epsilon factors agree after tensoring with a Weil representation induced from a character along a cyclic tower (Lemma~\ref{ratlocal}). We deduce agreement at a finite place on all blocks induced along cyclic towers, in particular for tame parameters, and in small remaining rank (Theorem~\ref{tamelocal}), and determine the local components of a sum over $\Q$ matching an induction twisted by the characters of an abelian field (Corollary~\ref{upm}).}

We now assume only a given weak match. The conclusions below are
independent of $(\mathsf M)$ and of general weak transfer. Later uses of Hypothesis $(\mathrm{Gan}_3)$ are indicated separately. We allow a product of fields because it stays in this
class after cyclic base change. Set
\[
                    T=\sum_j\ind_{K_j/F}\tau_j ,
\]
where $K_j/F$ are arbitrary finite extensions and $\tau_j$ are
unitary sums. Let $B$ be a unitary sum over $F$ realizing $T$
weakly. We do not assume the existence of such a $B$ for other families.

\begin{lem}\label{ratlocal}
The determinant of $B$ agrees with that of $T$ at every place.
Their parameters agree at infinity, and their standard $L$- and
epsilon factors agree at each finite place. The assertions hold
after any common unitary Hecke twist of $F$. Moreover at a finite
place $v$ the standard $L$- and epsilon factors agree after
tensoring both parameters with any representation
\[
                    M=\Ind_{W_D}^{W_{F_v}}\xi ,
\]
where $D/F_v$ is a tower of cyclic local extensions and $\xi$
is a finite-order character of $D^\times$. This also holds for
any unramified twist of $M$, and for dual parameters.
\end{lem}
\begin{proof}
The determinant of $T$ is the Hecke character
\[
 \prod_j\left[(\omega_{\tau_j}|_{C_F})\,
           \det(\Ind_{\Gamma_{K_j}}^{\Gamma_F}\one)^{\rk\tau_j}\right].
\]
Indeed the coset determinant is the permutation sign to the indicated
power times the product of the determinants on the returning blocks.
The latter is evaluation on the group transfer, corresponding
by class field theory to inclusion of multiplicative groups
\cite[\S1, axiom (W3), and (2.3.4)]{Tate}. The permutation
characters localize by the same coset decomposition. Weak
uniqueness in rank one compares this character to the central
character of $B$.

Fix a finite place $v\mid l$ and a unitary character $\theta$ of
$F_v^\times$. By Lemma~\ref{units} choose a unitary Hecke character
$\chi$ agreeing with $\theta$ on units at $v$ and sufficiently ramified
elsewhere over $l$ to kill inertia invariants for both families and
their duals there. Compare the standard functions of $B\chi$ and the
$\tau_j(\chi\circ\Nm_{K_j/F})$. By Proposition~\ref{factors} the latter
give the factors of $T\chi$ after grouping. The strict standard bounds
apply before grouping, so Lemma~\ref{iso} gives equality over $l$.
Only $v$ contributes. Removing the unramified quotient $\chi_v/\theta$
by translating $s$ gives the local identity, also for duals.

Now let $\chi$ be any unitary Hecke character. Write $G$ for the
archimedean product. Dividing the standard functional equations
and cancelling finite Euler factors gives
\[
 \frac{G_{B\chi}(s)}{G_{T\chi}(s)}
 =e^{a+bs}\frac{G_{B^\vee\chi^{-1}}(1-s)}{G_{T^\vee\chi^{-1}}(1-s)} .
\]
By \S\ref{sarch09} the possible divisors lie strictly left and
strictly right of $\Re s=1/2$, respectively. Thus the original
pole divisors agree. Splitting complex gamma factors into real
ones, let $m(z)$ count poles with multiplicity at $s=-z$ in either
product on the left. The multiplicity of shift $z$ is
$m(z)-m(z-2)$. Apply this to $\xi^{\pm1}$ for $\xi$ suitable for
$T$ and repeat with $B^\vee,T^\vee$ and the same two twists.
Lemma~\ref{oneshift09} gives equality at every infinite place.

The product of the induction constants $\lambda_{w/v}$ of
Proposition~\ref{factors} over all places is one for each $K_j/F$.
Apply \cite[(3.5.1)--(3.5.4)]{Tate} to the permutation representation
and the trivial representation over $K_j$. Their standard factors
agree after grouping, as do the duals, so the products of epsilon
factors agree. Use trace-compatible additive characters and self-dual
measures. For the standard trace character at the finite places the
self-dual volumes of the integer rings are inverse square roots of
the different norms. At infinity the measure is Lebesgue at a real
place and twice Lebesgue at a complex place. This gives covolume
$|\operatorname{disc}K_j|^{1/2}$ for the integer lattice at infinity
by the determinant definition of discriminant, hence adelic covolume
one. The same normalization applies to $F$.

Consequently the functional equations for the $\tau_j$ give that
of $T$ with its own local epsilon factors. Dividing by the equation
for $B$, for every unitary Hecke character $\chi$ we get
\[
 \prod_{u\in S}
 \frac{\eps_u(s,B_u\chi_u,\psi_u)}
      {\eps_u(s,T_u\chi_u,\psi_u)}=1 ,
\]
where $S$ is a finite set containing the finite places of disagreement
and $v$. Prescribe $\theta$ on units at $v$ as before and take $\chi$
sufficiently ramified at every other $u\in S$. There the determinant
identity and Deligne's stability formula
\cite[\S3.3, before Proposition~3.3]{CST} make the ratio one.
The monodromy correction disappears since the full inertia invariants
vanish. Here we use local compatibility \cite[\S2.1]{Car}.
The remaining ratio at $v$ is one identically in $s$, so removing
the unramified shift again gives the prescribed local identity.

For a cyclic tower $D/F_v$, apply \cite[Theorem~2.3, p.~7]{Wang}
successively at the chosen completion to obtain a global cyclic
tower $F'/F$ with a place above $v$ giving $D$. In the exceptional
case the global degree of a step may double while the prescribed
completion stays unchanged. Restrict $B$ along this tower. At each
step, tensoring a field over the base with a cyclic extension gives
a product of cyclic extensions of that field, possibly trivial.
Thus Theorem~\ref{cycthm} also restricts each $\tau_j$ to every
factor of $K_j\otimes_F F'$. The resulting family of inductions
matches the restriction of $B$ weakly. Indeed the cosets indexing
each local induction split under the smaller Weil group into orbits,
one per factor of the local tensor product, with stabilizer the
Weil group of that factor. Each orbit contributes the induction
of the corresponding restriction. This uses only formal local
induction and cyclic automorphic restriction.

Apply the local identities just proved over $F'$ to $\xi$ at $D$.
Induce back to $F_v$ and use \eqref{projection} and
Proposition~\ref{factors}. The induction constants have equal
exponents on both sides. This proves the assertion for $M$, and
translation of $s$ gives every unramified twist. Dualizing the
initial match gives the same proof for duals.
\end{proof}

\begin{thm}\label{tamelocal}
For a weak match $B,T$ as above, fix a finite $v$ of residue
characteristic $p$ and cardinality $q$. In the decompositions
into $U\otimes\operatorname{Sym}^{j-1}$ the multiplicities agree
for every irreducible $U$ induced from a character along a tower
of cyclic local extensions. This includes every $U$ on which
wild inertia acts by scalars. In particular if either local
parameter is tame, the two agree.

Remove the common blocks just described and denote the remaining
rank by $a$. If for some integer $h\ge1$
\[
   a\le 2h+1,\qquad h<p,\qquad
   q\equiv1\bmod \ell\quad\text{for every prime }\ell\le h,
\]
then the entire parameters agree. Thus the bound on $a$ can
always be taken to be three, and at odd residue characteristic
it can be taken to be five.
\end{thm}
\begin{proof}
Let $V$ be either parameter and $r_V$ its underlying Weil module.
For $U$ as in the first assertion we can take $M=U^\vee$ in
Lemma~\ref{ratlocal}. Indeed the inducing character is an unramified
twist of a finite character, and the twist extends downstairs by
taking a root of degree equal to the residue degree. Thus the
standard factors of $V\otimes U^\vee$ and of its dual agree for
the two choices of $V$. The telescoping identity in the proof of
Theorem~\ref{upgradeT} gives the same polynomial
\[
 \det(1-X\Phi_v\mid\operatorname{Hom}_{I_v}(U,r_V))
\]
for both. Since Frobenius is semisimple, the order at $X=1$ is
$\dim\operatorname{Hom}_{W_{F_v}}(U,r_V)$. This determines the
point counts on every lattice of real norm twists of $U$, since
these twists are again induced along the same tower. The nested
interval argument in the proof of Theorem~\ref{upgradeT} now
recovers the block multiplicities on each such lattice. It uses
only the strict exponent bound for the unitary sums and their
local inductions. Neither calculation requires global induction
of arbitrary characters.

We determine which Weil modules arise by induction along cyclic towers.
After an unramified twist an irreducible Weil module has finite
image, as proved in Theorem~\ref{upgradeT}. Take a finite Galois
quotient $J$ through which it factors, with inertia $I$ and wild
inertia $P$. Recall that $P$ is a $p$-group, $I/P$ is cyclic and
arithmetic Frobenius acts on it by the $q$-power. Indeed on a
uniformizer $\varpi$ of the finite extension the character
$g\mapsto g(\varpi)/\varpi$ reduced in the residue field is
independent of $\varpi$ on inertia, giving the cyclic image and
the Frobenius action. Its kernel is $P$. The filtration of this
kernel by $g(\varpi)\equiv\varpi\bmod\varpi^{i+1}$ for $i\ge1$
has successive quotients embedding additively in the residue
field by the coefficient of $\varpi^{i+1}$ in $g(\varpi)-\varpi$.
This follows by substitution since $g$ fixes the residue field
and $g(\varpi)/\varpi\equiv1$. The filtration terminates since
inertia fixes the maximal unramified subfield and a uniformizer
generates the remaining totally ramified extension, by its
valuation. This proves the assertions.

If $P$ acts by scalars, the image of $I$ is abelian, being
generated by scalars and a single element. The inertia characters
form a single orbit by irreducibility, and the stabilizer of one
character contains $I$ with cyclic quotient over $I$. Each
weight space is one-dimensional. Otherwise an eigenline for
a lift of a quotient generator would be a proper submodule for
the stabilizer, whose translates give a proper submodule of the
whole representation. Thus $U$ is induced from a character of
a subgroup containing $I$, corresponding to an unramified
extension. This proves the assertion for tame parameters as well.

Under the hypotheses on $h,p,q$ we claim that every irreducible
Weil module of dimension at most $h$ is induced from a character along a cyclic tower.
Indeed the constituents on $P$ are characters, since irreducible
representations of a $p$-group have $p$-power degree by the last
paragraph of the proof of Lemma~\ref{brauer}, and the dimension
is below $p$. Their orbit has size at most $h$.
On this orbit the permutation group has a cyclic normal subgroup
$C$ from $I/P$, with cyclic quotient generated by the image $f$
of arithmetic Frobenius. For any prime $\ell$ dividing $|C|$,
one has $\ell\le h$ by the permutation action. On the
$\ell$-primary part $C_\ell$, raising to $q$ has order a power
of $\ell$, since $q\equiv1\bmod\ell$ and the kernel of reduction of units
from any $\ell$-power modulus to $\ell$ has
$\ell$-power order. Hence the primary components of $f$ at other
primes centralize $C_\ell$. The permutation group is therefore
nilpotent. Indeed the subgroups generated for each prime by the
two components of $C$ and $\langle f\rangle$ are prime-power
groups by normality of $C$, commute across primes and generate.

The stabilizer of a character of $P$ thus has a chain to $J$
of cyclic normal steps, by pulling back a chain from that
permutation group as at the start of \S\ref{orbits}.
The weight space is irreducible under its
stabilizer by the translate argument, and its restriction to
$P$ is scalar. The stabilizer has inertia subgroup its intersection
with $I$, still cyclic modulo $P$, and cyclic quotient by inertia.
The preceding eigenline argument thus gives induction from a
character through one more cyclic step. Transitivity proves the
claim.

Each remaining Weil type now has dimension at least $h+1$.
If $0<a\le2h+1$, the remaining parameters must both be irreducible
Weil modules with trivial monodromy. Their determinants agree by
Lemma~\ref{ratlocal} after cancelling the common blocks. Their
gamma factors against every irreducible Weil representation of dimension
at most $\lfloor a/2\rfloor$ agree by that lemma, the claim and
multiplicativity. Each remaining module is a real norm twist of
a unitary one, and equality of determinants makes the real
exponents equal. Remove this common twist by translating $s$.
The unitary modules correspond to unitarizable supercuspidals
with the same central character by the local correspondence
\cite[\S2.1, Theorem 1, and \S2.4]{Car}. In fact the unitary
central character gives an invariant norm by integrating the
square of a matrix coefficient modulo the center, where it has
compact support, fixing a nonzero dual vector and varying the
vector in the representation space. Irreducibility makes this a norm. Apply the local converse
theorem in its unitarizable supercuspidal form
\cite[pp.~2--3, Conjecture~1.2 and Theorem~1.3]{JL}.
Indeed all supercuspidal twists through rank $\lfloor a/2\rfloor$
are covered by the irreducible Weil modules just used as twists, with
the same nontrivial additive character on both sides. Hence the
remaining representations agree, as required.
\end{proof}

\begin{cor}\label{upm}
Let $K$ be a number field, $\sigma$ a unitary cusp over $K$, $k/\Q$ a
finite abelian extension linearly disjoint from $K$, and $A$ a unitary
isobaric sum over $\Q$ such that
\[
 \mathrm{Sat}_v(A)=t_v(\sigma)\cdot\{\chi(v):\chi\in\widehat{\Gal(k/\Q)}\}
\]
at almost all primes $v$. Here $t_v(\sigma)$ is the Satake multiset of
$(\ind_{K/\Q}\sigma)_v$ given by \eqref{pol}, $\chi(v)$ is the value of
$\chi$ on Frobenius at $v$ (the multiset $\{\chi(v)\}$ is closed under
inversion, so the Frobenius convention does not matter), $\mathrm{Sat}_v(A)$
is the Satake multiset of $A_v$ when $A$ is unramified at $v$, and
$t_v(\sigma)\cdot\{\chi(v)\}=\{a\chi(v):a\in t_v(\sigma),\ \chi\in\widehat{\Gal(k/\Q)}\}$
as multisets. Then at every prime $v$ unramified in $K$
and in $k$ such that $\sigma$ is unramified at every place of $K$ above
$v$, the sum $A$ is unramified at $v$ and the displayed equality holds at
$v$. More generally, at every prime $v$ unramified in $K$ such that
$\sigma$ is unramified above $v$, even if $v$ ramifies in $k$, the
Weil--Deligne parameter of $A_v$ is $\bigoplus_\chi
(\ind_{K/\Q}\sigma)_v\otimes\chi_v$, a sum of characters with trivial
monodromy.
\end{cor}
\begin{proof}
View each $\chi$ as a finite-order Hecke character of $\Q$ by class
field theory and put $\chi_K=\chi\circ\Nm_{K/\Q}$. Then
$\tau=\boxplus_\chi\sigma\chi_K$ is a unitary sum over $K$, and
\[
 T=\ind_{K/\Q}\tau=\bigoplus_\chi(\ind_{K/\Q}\sigma)\otimes\chi
\]
locally at every place, because
$\Ind_{W_{K_w}}^{W_{\Q_v}}(S\otimes\chi|_{W_{K_w}})=
(\Ind_{W_{K_w}}^{W_{\Q_v}}S)\otimes\chi$. First take $v$ unramified in both
$K$ and $k$, with $\sigma$ unramified above $v$. Each $\chi$ is then unramified
at $v$, and by \eqref{pol} the
parameter $T_v$ is unramified with Frobenius eigenvalues
$t_v(\sigma)\cdot\{\chi(v)\}$. By hypothesis $A$ realizes $T$ weakly.
At almost all $v$ both parameters are unramified with trivial
monodromy, so equal Satake multisets give isomorphic parameters
there. Thus $A,T$ is a weak match as above with $F=\Q$ and the single field $K$.
Since $T_v$ is tame, Theorem~\ref{tamelocal} gives $A_v\simeq T_v$. Hence
$A_v$ is unramified and its Satake multiset is
$t_v(\sigma)\cdot\{\chi(v)\}$. For the general assertion, at such $v$
the parameter $T_v$ is a sum of characters of $W_{\Q_v}$ with trivial
monodromy, of total rank equal to that of $A_v$. By the first paragraph
of Theorem~\ref{tamelocal}, applied to characters $U$ (induced along the
trivial tower), each character occurs in $A_v$ and $T_v$ with the same
multiplicity in each $U\otimes\operatorname{Sym}^{j-1}$; since these
blocks fill the rank of $T_v$, the two parameters agree. Linear
disjointness is not used.
\end{proof}

\begin{supplem}[Varying auxiliary fields]\label{vary09}
Fix $K,\sigma$ as in Corollary~\ref{upm}. Let $S_0$ consist of the
rational primes ramified in $K$ or below a ramified place of $\sigma$.
For each finite abelian $k/\Q$ in a family linearly disjoint from $K$
individually, take the strong base change of $\sigma$ to $Kk$.
Suppose each of its cuspidal summands has a weak unitary induction
to $\Q$, and denote their sum over $\Q$ by $A_k$. Then for every
$v\notin S_0$ unramified in $k$, $A_k$ is unramified at $v$ and
\[
 \mathrm{Sat}_v(A_k)=t_v(\sigma)\cdot
 \{\chi(v):\chi\in\widehat{\Gal(k/\Q)}\}.
\]
In particular, this holds simultaneously on any fixed finite set
outside $S_0$ for every member unramified on that set.
\end{supplem}
\begin{proof}
The extension $Kk/K$ is abelian, so Theorem~\ref{cycthm} gives the
base change. Fix $k$ first and omit the finitely many exceptional
primes of its weak inductions as well as $S_0$ and the primes ramified
in $k$. For $w\mid v$ in $K$ write $D_w$ for the parameter of
$\sigma_w$. At each place $u$ of $Kk$ over $w$, the sum of the
parameters to be induced is the restriction of $D_w$.
By transitivity and the projection formula the contribution over $w$
to the parameter of $A_k$ is therefore
\[
 \Ind_{W_{K_w}}^{W_{\Q_v}}\!
 \left(D_w\otimes\bigoplus_{u\mid w}
          \Ind_{W_{(Kk)_u}}^{W_{K_w}}\one\right).
\]
Since $K\otimes_\Q k=Kk$, the embeddings of $Kk$ extending the
chosen embedding of $K$ correspond, by restriction, to all the
embeddings of $k$. Their permutation representation is thus the
restriction to $W_{K_w}$ of the regular representation of
$\Gal(k/\Q)$ pulled back to $W_{\Q_v}$. Decomposing the latter
into its characters and applying the projection formula once more
gives the asserted multiset after summing over $w$.
This proves the almost-everywhere hypothesis of Corollary~\ref{upm}
for this particular $A_k$. Its conclusion removes every exception
from the weak inductions before $k$ varies. No common bound on those
exceptional sets is needed.
\end{proof}

By Theorem~\ref{tamelocal}, a single weak induction in total rank at most three
is strong, with no simultaneous existence assertion needed.
In any rank only the remaining wild types require additional
twists in this argument.

\section{Strong transfers in small degree and small rank}\label{smalldegree}
\sectionopening{In this section, we prove strong transfers for cubic and quartic extensions (Theorems~\ref{cub} and~\ref{quartic}) and prove that a weak match of total rank at most nine agrees at every place, assuming $(\mathrm{Gan}_3)$ above $3$ in ranks six through nine (Theorems~\ref{morelocal} and~\ref{nine}).}

\subsection{A nonnormal transfer in small degree}\label{cubicsec}
\sectionopening{In this subsection, we prove for every extension $D/F$ of degree three strong induction of Hecke characters from $D$ and strong restriction to $D$ of sums of cusps of rank at most three, and determine when the induction of a character from a nonnormal cubic field is cuspidal (Theorem~\ref{cub}).}

The unrestricted converse theorem in ranks two and three requires
only character twists. This gives a useful nonnormal case and more
local twists for any weak induction.

\begin{thm}[Cubic transfer]\label{cub}
Let $D/F$ have degree three. There is strong induction of every
Hecke character from $D$, and strong restriction to $D$ of every
sum whose cusps have rank at most three. If $D/F$ is nonnormal
and $\eta$ is a character of $D$, its induction is cuspidal
unless $\eta$ comes by norm from $F$. In the exceptional case
$\eta=\chi_D$ the induction is
\[
                   \chi+\chi\Pi_2,
\]
where $\Pi_2$ is the dihedral cusp corresponding to the standard
two-dimensional representation of the Galois group of the closure.
\end{thm}
\begin{proof}
Cyclic extensions were treated in Theorem~\ref{cycthm}. Assume $D/F$
nonnormal. The Galois closure $M/F$ has group $S_3$ by transitivity
on three letters. Let $P$ be its quadratic subfield. The standard
representation is induced from either nontrivial character of
$\Gal(M/P)$, since their conjugation orbit has size two and the
resulting traces are $2,0,-1$ on the identity, transpositions and
three-cycles, respectively. These are the permutation traces minus
one. Induce the corresponding Hecke character from $P$ by cyclic
transfer. It gives a cusp $\Pi_2$ by the orbit condition. The
coset formula gives the stated exceptional induction at all places.

Remove real exponents and first take $\eta$ unitary, outside this
exceptional case. Form the restricted tensor product for the local
parameters $\ind_{D/F}\eta$. This is an irreducible admissible
representation by the restricted product formalism
\cite[\S1, pp.~159--160]{CPS}, \cite{Flath}, with canonical unramified members
almost everywhere. Its central character is automorphic by the
coset determinant formula of Lemma~\ref{ratlocal}. Its standard
product converges far to the right by the same induction formula
as in Proposition~\ref{factors}. For every Hecke character $\xi$
of $F$ the twist has standard function $L_D(s,\eta\xi_D)$, and
the analogous identities hold for duals. These functions are
entire and bounded on finite vertical strips since neither
$\eta\xi_D$ nor its inverse is a norm power, because $\eta$ is not
a norm pullback. They have the required functional
equation, including the epsilon product, by
\cite[Theorems 4.1--4.2]{Cog}, Proposition~\ref{factors} and
the product of the induction constants in Lemma~\ref{ratlocal}.
Real norm powers in the twisting character simply translate the identities.
The global converse theorem \cite[\S2, Theorem 3.3 with
$S=\varnothing$]{PSCT}, equivalently \cite[Theorem 5.2]{Cog},
applies since $3-2=1$; see also \cite[Theorem~1]{CPSicm}. This proves cuspidal induction at every
place. Its central character is unitary, hence so is the cusp.

For restriction take a unitary cusp $\pi$ of rank $r=2$ or $3$
over $F$. Again form the restricted product for the prescribed
local parameters. Its central character is $\omega_\pi\circ\Nm_{D/F}$. Each local member is generic. Indeed the
blocks of the restricted parameters have the same real exponents as
those of $\pi_v$, strictly between $-1/2$ and $1/2$ as in the proof of
Theorem~\ref{upgradeT}. By the nested-interval observation there, two
segments on the same line are nested, hence not linked, so the
standard module is irreducible and generic. At an archimedean place the
same bound gives exponent differences below one, and a standard module
of $\GL_n(\R)$ or $\GL_n(\C)$ whose exponents differ by less than one is
irreducible, since every reducibility condition in Speh's criterion
\cite[\S5.2, pp.~52--53]{WuZh} requires two exponents differing by at
least one; hence it is generic.
(In the induction case above the parameters are tempered.) 
For every unitary Hecke character $\eta$ of $D$ we have
\[
 L_D(s,(\res_{D/F}\pi)\eta)
        =L_F(s,\pi\times\ind_{D/F}\eta)
\]
by the projection formula, the just proved strong induction and
local pair compatibility \cite[\S2.1, Theorem 1, and \S2.4]{Car},
\cite[\S3.2]{Cog} and \cite[Theorems 2, 3, 5, 6, pp.~403--406, 408]{Kn}.

The induction constants again have product one, now raised to
power $r$. This proves convergence in a right half-plane and
the required functional equation with the analogous dual product.
By the Rankin--Selberg theorems
\cite[Theorems 4.1--4.2]{Cog}, \cite[\S3, pp.~7--9]{HT},
all these twisted functions and their duals are entire and bounded on finite
vertical strips unless $\pi$ is a twist of $\Pi_2$ in rank two
or is itself induced from a character of $D$ in rank three.
Indeed a pole requires a contragredient up to an imaginary norm
twist, which can be absorbed into the inducing character. In the
absence of exceptions apply \cite[\S2, Theorems 3.1 and 3.3 with
$S=\varnothing$]{PSCT} in ranks two and three respectively.

In the rank-two exception restriction of the standard representation
to $\Gal(M/D)$ is the sum of the trivial and sign characters,
giving the required two Hecke characters after twisting. In rank
three use $D\otimes_FD\simeq D\times M$, since the subgroup of order
two has one fixed point and one orbit of size two on the embeddings.
Restriction of the induction is the original character plus
induction along $M/D$ of its pullback along the other embedding,
by the coset formula. This is strong by cyclic transfer. Finally
use ordinary norm pullback in rank one, addition and real twists.
\end{proof}

\subsection{Further twists in small rank}\label{lowranktests}
\sectionopening{In this subsection, we extend Lemma~\ref{ratlocal} and the proof of Theorem~\ref{tamelocal} to matches with finite-image Galois representations, so that a weak match to a two-dimensional finite-image representation is strong, and prove that every two-dimensional finite-image representation with solvable projective image has a strong automorphic realization, with every irreducible two-dimensional finite-image local Weil representation occurring as a component (Lemma~\ref{binary}).}

First, Lemma~\ref{ratlocal} and the proof of Theorem~\ref{tamelocal}
apply also if $T$ is the local family of a finite-image Galois
representation. Indeed write that representation as an integral
combination of inductions of finite-order characters by
Lemma~\ref{brauer}. Move all negative terms to the automorphic
side as formal inductions. Both sides are now direct sums of
formal inductions of unitary sums, with the original automorphic
side contributing an identity induction. The proof of
Lemma~\ref{ratlocal} applies verbatim to these two sides.
More explicitly, all function comparisons use products of the
standard functions of the sources, the determinant formula on each
side, and cyclic transfer of the sources after scalar extension.
No automorphy of an induced term itself is used in those comparisons.
Cancel the added local factors, including after the stated twists,
and apply the same local argument to the original rank.
In particular any weak match to a two-dimensional finite-image
representation is strong.

We give the needed solvable rank-two argument, following the
tetrahedral and octahedral descent strategy of Langlands and Tunnell
(compare \cite[\S\S4--5]{Hu}). We include the choice of the correct
descent to make the use of the cubic theorem explicit.

\begin{lem}\label{binary}
Every two-dimensional finite-image representation of $\Gamma_F$
with solvable projective image has a strong automorphic realization.
Moreover every irreducible two-dimensional finite-image Weil
representation at a finite place $v$ occurs as the $v$-component
of such a representation.
\end{lem}
\begin{proof}
Reducible representations are handled by characters. For the
irreducible case we classify the projective image. A nontrivial finite solvable subgroup of $\operatorname{PGL}_2(\C)$
has a minimal nontrivial normal subgroup which is elementary abelian.
A nonidentity projective element has just two eigenlines, since
a finite-order representative up to scalars is diagonalizable.
If their unordered pair is preserved by the group, irreducibility
makes the permutation transitive, and the representation is
induced from the character on one line over a quadratic extension.
This is covered by Theorem~\ref{cycthm}. In particular this handles
a cyclic minimal normal subgroup.

For a noncyclic minimal normal subgroup, its elements commute
projectively with any chosen nonidentity member. In a coordinate
where this member acts by $z\mapsto u z$, commuting elements
preserve $\{0,\infty\}$. There must be one interchanging the
points since a finite diagonal group is cyclic. Hence $u=-1$,
and rescaling the coordinate makes the interchanging element
$z\mapsto1/z$. Their common centralizer consists just of these
two involutions, their product and the identity, by checking the
maps $z\mapsto c z,c/z$. Thus the normal subgroup is the Klein
four group $V$.

The whole group embeds in $S_4$ with $V$ the normal Klein group.
Indeed conjugation on traceless matrices is faithful modulo
scalars, preserves the trace pairing and has determinant one
(as on all matrices by the tensor determinant). The three
nonidentity elements of $V$ have lifts
\[
 X=\begin{pmatrix}0&1\\1&0\end{pmatrix},\qquad
 Z=\begin{pmatrix}1&0\\0&-1\end{pmatrix},\qquad iXZ .
\]
They give orthogonal axes of equal squared length for that
pairing. The group acts by determinant-one signed permutations
of this basis. These act faithfully on the four opposite pairs
of sign vectors, since a linear operator preserving the four
lines is scalar (three form a basis and the fourth has all
coefficients nonzero), and $-1$ has determinant $-1$. The three
involutions act without fixed pairs. Conjugation must be transitive
on them by minimality of $V$ and has kernel $V$ by the centralizer
calculation. Thus the group has order $12$ or $24$, giving $A_4$
or $S_4$ (the only index two subgroup is the sign kernel since
transpositions are conjugate and generate).

\emph{Projective image $A_4$.} Let $r$ be the given representation
and $P/F$ the cyclic cubic field fixed by $V$ in the projective
extension. Its restriction to $\Gamma_P$ is irreducible, since
a reducible finite-image representation has cyclic projective
image. It is induced from a character of a quadratic field by the
two-line argument for $V$. Its associated cusp is invariant over
$F$ by its parameters, hence descends to a cusp $a$. Arrange
$\omega_a=\det r$ by twisting with a character of $\Gal(P/F)$.
The discrepancy is killed over $P$, and squaring is invertible
on these characters.

There is no nonidentity self-twist of $a$. Such a twist would
be quadratic by the determinant, and remain nontrivial over $P$.
On $\Gamma_P$ it would give a self-twist of $r|_{\Gamma_P}$,
by good-prime equality and Chebotarev for finite representations.
Conjugation on endomorphisms decomposes there as the scalar line
and the three axes above, carrying the three nontrivial characters
of $V$ as is seen by conjugating the matrices. None of these
three characters is fixed by $\Gal(P/F)$, excluding such a twist.

Apply Gelbart--Jacquet
\cite[Theorem 9.3(2)--(3), p.~534, and \S3.5, p.~490]{GJ}
to the unitary cusp $a$. Its adjoint lift is a cusp over $F$
with good eigenvalues $1,x/y,y/x$ for eigenvalues $x,y$ of $a$.
Over $P$ it restricts to the sum of the three characters above
by weak uniqueness. This orbit has a unique cuspidal descent.
Indeed it is induced from any one character, and all twists
by characters of $\Gal(P/F)$ fix the induction. Thus at good
primes the adjoint parameters agree with those of $r$ since
the action on the three axes is induced from any one of them.

At split primes the rank-two parameters already agree. At a good
inert prime the eigenvalues of $r$ have ratio a primitive cube
root since every element of $A_4$ outside $V$ has order three.
The adjoint equality makes the eigenvalue pair of $a$ the same
up to order and common scalar. That scalar squares to one by
the determinants and cubes to one by equality over $P$, since
the cubes of the two eigenvalues of $r$ coincide. This proves
the weak match, hence the strong match by the first paragraph
of this subsection.

\emph{Projective image $S_4$.} Let $P$ be the quadratic field
of $A_4$, and $D$ the cubic field of a Sylow two-subgroup.
The composite $PD$ corresponds to their intersection $V$.
Over $P$, over $D$ and over $PD$ the restrictions of $r$ are
irreducible as their projective images contain $V$. Their
automorphic realizations are available by the preceding cases,
since a Sylow two-subgroup preserves one of the three axes and
hence the two eigenlines of a lift of the corresponding involution.
Descend the invariant cusp over $P$ to $a$ over $F$.
By Theorem~\ref{cub}, $a$ restricts to $D$, and its further
restriction to $PD$ is the prescribed cusp by transitivity.
Thus its restriction to $D$ is cuspidal and, by the quadratic
fiber theorem over $PD/D$, differs from the one prescribed there
by at most the character of $PD/D$. This character comes from
$P/F$ by restriction. Twist $a$ accordingly.

Now the parameters match over both $P$ and $D$. Every element
of $S_4$ lies in $A_4$ or a conjugate of the chosen Sylow
two-subgroup, since the odd permutations have order two or four.
Thus at any good prime at least one of the two fields has a
place of residue degree one by the action on cosets. Therefore
$a$ matches $r$ weakly over $F$, and hence everywhere.

\emph{Globalizing the local Weil representations.} The finite-image local module
extends to the local absolute Galois group as above. Its projective
image is solvable by the wild inertia and cyclic quotient description
in Theorem~\ref{tamelocal}. In the two-line case globalize the
quadratic extension and character by \cite[Theorem 2.2]{Wang}
as in Lemma~\ref{ratlocal}. For a quadratic prescription the
degree can be taken exactly two, also by choosing a global square
class in the specified open local square class. Induce the global
finite character to get the required representation.

Otherwise write the local projective group as $A_4$ or $S_4$
inside the determinant-one signed permutations constructed above.
The local projective field is the splitting field of a quartic,
by taking the field fixed by a point stabilizer on the four
pairs. Approximate its separable defining polynomial over $F$
so closely at $v$ that all four roots in the local splitting
field lift to distinct nearby roots. Simple-root lifting and
the separation of the old roots, as in Theorem~\ref{upgradeT},
give an equivariant bijection of the two root sets. Thus the
global Galois action on the new roots restricts to the given
permutation action.

All the determinant-one signed permutations come from projective
matrices. The lifts of $V$ give the four diagonal signs, while
$X+Z$ interchanges the $X,Z$ axes and $\operatorname{diag}(1,i)$
interchanges the $X,iXZ$ axes by conjugation. They thus realize
all $24$ elements, identifying the permutation group on the four
pairs with this projective group. This extends the prescribed
projective action to $\Gamma_F$. Choose determinant-one lifts
on the finite quotient. Their sign multiplier has a continuous
scalar correction by \eqref{tate}, giving a finite-image
two-dimensional representation. At $v$ its ratio with the
original lift is a finite scalar character by projective equality.
Correct it by a global finite character with the prescribed local
value by \cite[Theorem 2.2]{Wang}. This proves the lemma.
\end{proof}

\subsection{Three-dimensional twists in residue characteristic three}
\sectionopening{In this subsection, we assume Hypothesis $(\mathrm{Gan}_3)$ of \S\ref{gan3sec} and show that every primitive finite-image three-dimensional Weil representation at a place above $3$ is the local component of a finite-image representation of $\Gamma_F$ with a strong cuspidal realization over $F$ and after restriction to each field in a given finite list (Lemma~\ref{ternary}).}

Call a three-dimensional irreducible representation \emph{primitive}
if it preserves no unordered decomposition into three lines. A
nonprimitive one is induced from a character of an index-three
subgroup, by transitivity on the lines. We construct primitive
global representations with one extra local condition so that Hypothesis $(\mathrm{Gan}_3)$
of \S\ref{gan3sec} applies simultaneously over several fields.
For the adjoint descent see also Goel
\cite[Lemma 6.1, pp.~16--17]{GoelG}. We give the local
globalization and the comparison for all the source fields.

\begin{lem}\label{ternary}
Assume Hypothesis $(\mathrm{Gan}_3)$ of \S\ref{gan3sec}. Let $v\mid3$ in $F$ and let $K_j/F$ be any finite list of finite
extensions. Every primitive finite-image three-dimensional Weil
representation at $v$ is the local component of a finite-image
representation $r$ of $\Gamma_F$ which has a strong cuspidal
realization over $F$ and after restriction to every $K_j$.
\end{lem}
\begin{proof}
\emph{The projective group.}
Write $H$ for the local projective image. It is solvable by
Theorem~\ref{tamelocal}. A minimal nontrivial normal subgroup $V$
is elementary abelian, since its derived subgroup and its primary
subgroups are characteristic, as is the subgroup killed by a prime.
Commutators of lifts of $V$ are scalar cube roots of unity by the
determinant. They give an alternating bilinear pairing. If it were
trivial, the commuting lifts would decompose the space into joint
eigenspaces permuted transitively by the group. There would be more
than one since $V$ is nontrivial projectively, hence three, contrary
to primitivity. The radical is normal, hence zero. Thus $V$ is over
$\mathbb F_3$ and has positive even dimension by splitting off
symplectic planes. The lifts $T_x$ of $x\in V$ are linearly
independent. Indeed conjugation by another lift shows that
$\tr T_x=0$ for $x\ne0$, and multiplying a relation by $T_y^{-1}$
and taking traces isolates its $y$-coefficient. Thus $|V|=9$ and
these lifts span the matrix algebra.

The projective centralizer of $V$ equals $V$. The scalars by which
a centralizing element conjugates the lifts form a character of
$V$, realized by one of the $T_x$ by nondegeneracy. Dividing this
out leaves an element commuting with the full matrix algebra.
Consequently $S=H/V$ embeds in $\SL_2(\mathbb F_3)$ by preservation
of the pairing. This embedding gives a split description of $H$.
Take lifts $X,Z$ of a symplectic basis with $X^3=Z^3=1$,
$XZ=\zeta ZX$ for a primitive cube root $\zeta$. Set
\[
 T_{(a,b)}=\zeta^{-ab/2}X^aZ^b,\qquad
 T_{(a,b)}T_{(c,d)}=\zeta^{(ad-bc)/2}T_{(a+c,b+d)},
\]
with exponents in $\mathbb F_3$. For $s\in \SL_2(\mathbb F_3)$ the
map $T_x\mapsto T_{sx}$ is an algebra automorphism, hence inner
by the matrix unit argument of Lemma~\ref{blocks}. The implementing
projective matrices give a homomorphic section on the whole
symplectic group. Its restriction to $S$ lies in $H$ since the
kernel in the normalizer is $V\subset H$. Thus $H=V\rtimes S$.

The subgroup $S$ preserves no line of $V$, as the eigenlines of a
generator of such a line would be permuted by $H$. There are three
distinct eigenlines by trace zero and $T_x^3=1$ for $x\ne0$.
The image of wild inertia in $S$ is therefore trivial. A normal
three-subgroup has nonzero fixed vectors by counting its orbits
on $V$ modulo three, and the fixed space is $S$-stable. Hence $S$
has cyclic prime-to-three inertia $C$ with cyclic quotient.
Any prime-to-three element in $\SL_2(\mathbb F_3)$ has order
dividing four. Its two eigenvalues are reciprocal, lying either
in $\mathbb F_3^\times$ or in the norm-one group of
$\mathbb F_9^\times$. If $|C|\le2$ then $C$ is scalar, so $S$
is generated by scalars and one element. That element must have
irreducible characteristic polynomial and order four. Otherwise
$|C|=4$ and the centralizer of its generator is the norm-one
group of order four, by viewing the space as $\mathbb F_9$.
Its normalizer has order at most eight. In the noncyclic case an
element outside $C$ inverts a generator and squares to $-1$,
since $-1$ is the only involution. Thus $S=C_4$ or $Q_8$. Every
nonidentity element acts without a nonzero fixed vector.

\emph{Globalizing the quotient.}
Realize the prescribed local map onto $S$ by a global map
$\Gamma_F\to S$. For $C_4$ use \cite[Proposition 2.1, its
following remark and Theorem 2.2, pp.~6--7]{Wang}. The exceptional
case requires an exponent divisible by eight. For $Q_8$ the
arithmetic Frobenius inverts tame inertia of order four, so
$q_v\equiv3\bmod4$. In particular $2$ reduces to $-1$ and is a
nonsquare unit. Choose $\alpha\in F$ with $v(2+\alpha^2)=1$
for the normalized valuation. Indeed $-2$ has a square root
locally by simple-root lifting, and it suffices to approximate
that root plus a uniformizer modulo the square of the maximal
ideal. The orthogonal vectors
\[
                  u=(1,1,0),\qquad y=(1,-1,\alpha)
\]
have squared lengths $d=2$ and $e=2+\alpha^2$ representing
independent local square classes.

In the Hamilton quaternion algebra over $F$ with $i^2=j^2=-1$,
$ij=-ji$, identify pure quaternions with coordinates on $i,j,ij$.
Their product is minus the dot product plus the cross product.
Over $\bar F$ the assignment
\[
                   i\longmapsto u/\sqrt d,\qquad
                   j\longmapsto y/\sqrt e
\]
gives an algebra automorphism by the defining relations and linear
independence of the images of $1,i,j,ij$. The algebra there is
$M_2(\bar F)$, as seen by taking $i=\operatorname{diag}(\sqrt{-1},
-\sqrt{-1})$ and $j=\left(\begin{smallmatrix}0&1\\-1&0\end{smallmatrix}\right)$.
Thus the automorphism is conjugation by some quaternion $z$ of
norm one, on dividing an implementing matrix by a square root
of its determinant.
For $\sigma\in\Gamma_F$, conjugation by $z^{-1}\sigma(z)$ takes
$i,j$ to their two signed values. The norm-one elements doing
this are exactly $\{\pm1,\pm i,\pm j,\pm ij\}$ since the kernel
of conjugation consists of scalars. As all these elements are
$F$-rational, the cocycle $\sigma\mapsto z^{-1}\sigma(z)$ is a
homomorphism to $Q_8$.

Its local reduction modulo the center is onto by independence
of $d,e$, hence its local image is $Q_8$ since every proper
subgroup is cyclic. The biquadratic quotient is unique locally
up to automorphism. Indeed the local square-class group has order
four by valuation, cyclic residue units and square roots on the
principal units by simple-root lifting. Every quadratic extension
is generated by a square root by completing the square. Permutations
of the three nonzero classes in $Q_8/\{\pm1\}$ lift to automorphisms
of $Q_8$ by sending $i,j$ to representatives of any two distinct
nonzero classes. After such an adjustment the local homomorphisms
differ by a central quadratic character. Globalize this character
by \cite[Theorem 2.2]{Wang} and multiply to get the prescribed map.

\emph{Globalizing the projective group.}
Let $P/F$ be the resulting $S$-field. It has a unique prime over
$v$. Choose an auxiliary finite place $w\nmid3$ split completely
in $P$, in the normal closures of all $K_j$ and in $F(\zeta)$,
by \cite[V, Theorem 3.23]{Mil}. At $w$ there is a surjection to
$V$ by local reciprocity, using valuation modulo three and a cubic
residue-field character since $q_w\equiv1\bmod3$.

Prescribe on $\Gamma_P$ the local map into $V$ over $v$ obtained
by restricting the original projective representation. Over $w$
use the chosen surjection at one prime and transport it to the
other primes by $S$, acting also on $V$. These data are
equivariant. At $v$ this follows from the semidirect product law
and surjectivity of the local quotient, and at $w$ the primes
are permuted simply transitively. Globalize both coordinates
by \cite[Theorem 2.2]{Wang} with exponent three and average over
$S$ to get an equivariant $\lambda:\Gamma_P\to V$. Explicitly
the action on homomorphisms is
$(s\lambda)(n)=s\cdot\lambda(\tilde s^{-1}n\tilde s)$, independent
of the lift by commutativity of $V$. Averaging preserves all
prescribed values since $|S|$ is invertible in $\mathbb F_3$.

For a normalized section $s\mapsto\tilde s$ put
\[
 c(s,t)=\lambda(\tilde s\tilde t\widetilde{st}^{-1}),\qquad
 b(s)=|S|^{-1}\sum_{u\in S}c(s,u).
\]
Associativity and equivariance give
$c(s,t)+c(st,u)=s c(t,u)+c(s,tu)$, hence
$c(s,t)=b(s)+s b(t)-b(st)$ by summation. Thus
$n\tilde s\mapsto(\lambda(n)+b(s),s)$ gives a global projective
map into $H$. Its first coordinate differs locally at $v$ from
the required one by a crossed homomorphism $f:S\to V$, since
the maps already agree on the kernel. Averaging
$f(st)=f(s)+s f(t)$ gives $f(s)=a-sa$ with $a$ its average.
Conjugation by a translation therefore corrects the discrepancy
without changing the map above $w$. Choose determinant-one lifts
and apply \eqref{tate} to their scalar multiplier as in
Lemma~\ref{binary}. A final finite character twist by
\cite[Theorem 2.2]{Wang} corrects the local linear lift at $v$.
This constructs $r$.

\emph{Choosing the correct automorphic descent.}
Let $k$ be $F$ or any $K_j$, and let $L=kP$. By the auxiliary
place the projective image over $k$ contains $V$, hence equals
$V\rtimes S'$ for $S'=\Gal(L/k)\le S$. Over $L$ the image is
projectively $V$. Thus $r|_{\Gamma_L}$ is irreducible by the
matrix basis calculation. It is induced from a character over
a cyclic cubic extension. Indeed the three eigenlines of a
nonidentity $T_x$ are permuted transitively by the lifts of $V$
by the commutator pairing, and a stabilizer has cyclic quotient
of order three. This gives a strong realization over $L$ by
Theorem~\ref{cycthm}, cuspidal by the orbit of the three distinct
characters on restriction to the inducing field.

This cusp is $S'$-invariant by its good parameters. Its central
character comes from $\det r|_{\Gamma_k}$. By Theorem~\ref{solv}
some invariant finite twist $\nu$ gives a descent. Comparing
central characters shows that $\nu^3$ extends to $k$. Its class
$\beta_\nu$ is killed by three and also by $|S'|$ (multiply
the cocycle identity over its last variable), hence is zero.
Thus the cusp itself descends by Corollary~\ref{solvclass}. Fix
the determinant of the descended unitary cusp $\pi$ to equal
$\det r|_{\Gamma_k}$ by twisting through $S'$, possible since
cubing is bijective on these characters.

At a place $w'$ of $k$ above $w$ the extension $L/k$ splits completely
and the local projective image is $V$. Hence the component of $\pi$ at $w'$ is the component of
$\pi_L$ at a place above it, by compatibility of cyclic base change at
split places, and the twist through $S'$ is trivial there. It
corresponds to $r|_{W_{F_w}}$, irreducible with projective image $V$.
Thus $\pi$ has a supercuspidal component there by the local
correspondence. To compare the parameters of $\pi$ and $r$ at almost all places, including nonsplit ones, we use the adjoint lift. Hypothesis $(\mathrm{Gan}_3)$ applies to $\pi$ over $k$.
It gives an automorphic representation of $\GL_8(\A_k)$ with the
adjoint parameters at almost all places. Taking
cuspidal support as in \cite[\S12, pp.~204--205]{CPS} gives
a sum on $\GL_8$ with the adjoint parameters at good places.

Over $L$ this sum is the sum of the eight distinct nontrivial
characters of $V$ by weak uniqueness. Indeed the lines of the
$T_x$ for $x\ne0$ are the conjugation eigenlines on traceless
matrices, with those characters by nondegeneracy. The $S'$-action
on the characters is free. Since $S'$ is a subgroup of $C_4$ or $Q_8$, every inclusion of intermediate fields is a tower of cyclic extensions. Thus the transfer hypotheses hold by cyclic transfer alone. By Proposition~\ref{fib} for $L/k$
each orbit has exactly one cuspidal descent, namely the induction
of a representative character. The adjoint Galois representation
over $k$ is the sum of those same inductions, by the action on
these lines with trivial stabilizer in $S'$. Thus the adjoint
parameters agree at good places over $k$.

For a good Frobenius $g$ let $m$ be the order of its image $s$
in $S'$. The two Satake triples for $\pi$ and $r$ agree after
taking $m$-th powers, by restriction to $L$. If $m>1$ then
$m=2$ or $4$ and $1-s$ is invertible on $V$. Hence the projective
image of $g$ is conjugate to $(0,s)$ and $r(g)^m$ is scalar.
Divide both triples by one common $m$-th root of this scalar,
obtaining triples of $m$-th roots of unity. For each
$1\le j<m$ the squared absolute value of the sum of the $j$-th
powers is one for both triples. Indeed this is the trace on
endomorphisms. Equality of the adjoint eigenvalue multisets at $g$ gives equality of the sums of their $j$-th powers. The latter trace on the Galois side vanishes by the
fixed-point-free permutation of the eight lines. Thus the sum
of squares of the root multiplicities in each triple equals
$(9+m-1)/m$ by character orthogonality. The multiplicities are
$2,1$ for $m=2$ and $1,1,1,0$ for $m=4$. In either case the
triples differ by a common $m$-th root of unity. Their determinants
agree and $(3,m)=1$, so this root is one. This proves the weak
match. The argument at the start of \S\ref{lowranktests}, using
Theorem~\ref{tamelocal} in rank three, makes it strong.
\end{proof}

\subsection{A single weak match in higher ranks}\label{gan3sec}
\sectionopening{In this subsection, we state Hypothesis $(\mathrm{Gan}_3)$, the existence of an adjoint lift to $\GL_8$ for unitary cusps on $\GL_3$ with a supercuspidal component, which is not proved here, and prove that a weak match $B,T$ as in Lemma~\ref{ratlocal} agrees at every finite place in total rank at most seven, and through rank nine at odd residue characteristic, assuming $(\mathrm{Gan}_3)$ only at places above $3$ in ranks six through nine (Theorem~\ref{morelocal}).}

To obtain automorphic realizations of primitive three-dimensional twists above the prime three
we use the following hypothesis.

\smallskip
\noindent\textbf{Hypothesis $(\mathrm{Gan}_3)$.} Let $k$ be a number field and let
$\pi$ be a unitary cuspidal representation of $\GL_3(\A_k)$ with a
supercuspidal component at some finite place. Then there is an
automorphic representation of $\GL_8(\A_k)$ whose parameter at almost
every finite place is the adjoint of the parameter of $\pi$.
\smallskip

Only the parameters at almost all places are used. No compatibility
with the local correspondence at the places above $3$, or at any other
ramified place, is needed. Lemma~\ref{ternary} uses the hypothesis over
$F$, over each source field $K_j$, and over the fields of the auxiliary
cyclic towers, and only there; $(\mathrm{Gan}_3)$ is stated for every
number field. Gan \cite{Gan}
announces a result implying this in a preprint; we do not use it.
The announced statement asks for a discrete series component at some
finite place. A supercuspidal component is discrete series, by the
compact support modulo center of its coefficients, since it is unitary.

We record why a known special case of $(\mathrm{Gan}_3)$ does not help
here. Let $\sigma$ be a cusp on $\GL_2(\A_k)$ with central character
$\omega$, let $\chi$ be a Hecke character, and let $\pi$ be a cusp
with $\pi\cong\mathrm{Sym}^2\sigma\otimes\chi$ at almost all places,
the symmetric square being the lift of Gelbart and Jacquet \cite{GJ}.
At almost all places the adjoint parameter of $\pi$ is
$\mathrm{Sym}^4\sigma\otimes\omega^{-2}\oplus\mathrm{Sym}^2\sigma\otimes
\omega^{-1}$. With Kim's symmetric fourth power lift
\cite[Theorem~B]{Kim03}, this gives the adjoint lift required by
$(\mathrm{Gan}_3)$ for such $\pi$. No such $\pi$ arises in
Lemma~\ref{ternary}. Indeed such a $\pi$ satisfies
$\pi\cong\pi^\vee\otimes\omega^2\chi^2$, by strong multiplicity one,
since this holds at almost all places. In the proof of
Lemma~\ref{ternary}, before the hypothesis is used, $\pi$ has a
component at a place $w'$ corresponding to an irreducible
three-dimensional representation $\rho$ of $W_{k_{w'}}$ whose
projective image is elementary abelian of order nine.

By the local
correspondence, which is compatible with duals and twists, $\rho$
would be isomorphic to its dual twisted by a character. The
resulting pairing is symmetric, because a nondegenerate alternating
form needs even dimension. So the projective image of $\rho$ would
lie in $\mathrm{PGO}_3\cong\mathrm{SO}_3$. A finite subgroup of $\mathrm{SO}_3(\mathbb C)$ is conjugate into
$\mathrm{SO}_3(\mathbb R)$, whose finite abelian subgroups are cyclic
or Klein four groups. So this is impossible. The same argument excludes every $\pi$ that is
isomorphic to its dual up to a twist. Independently, the lemma asks $\pi_v$ to correspond to a primitive
representation at $v\mid3$. A primitive three-dimensional
representation of the local Weil group that is self-dual up to a twist
would have projective image a finite irreducible subgroup of
$\mathrm{SO}_3(\mathbb C)$,
that is, $A_4$, $S_4$ or $A_5$. The first two preserve three
orthogonal axes, so they are not primitive. The group $A_5$ is not
solvable, so it is not a quotient of a local Weil group. So the
known symmetric square case of $(\mathrm{Gan}_3)$ does not cover the cusps to which
$(\mathrm{Gan}_3)$ is applied.

\begin{thm}\label{morelocal}
With $B,T$ as in Lemma~\ref{ratlocal}, equality holds at every
finite place for total rank at most seven, and through rank nine
at odd residue characteristic. The same bounds apply after
removing the common blocks detected by the twists below. In
particular a single weak induction of total rank at most seven
is strong, assuming Hypothesis $(\mathrm{Gan}_3)$ in ranks six and
seven at places above $3$. For ranks six through nine at places above $3$ the conclusion assumes
Hypothesis $(\mathrm{Gan}_3)$; elsewhere, in particular through rank five, the argument does not use it. The hypothesis enters only through primitive
three-dimensional twists, hence only above the prime three, and there
only when the rank under comparison is at least six.
\end{thm}
\begin{proof}
At a finite place $v$ the following twists also give the factor equalities
of Lemma~\ref{ratlocal}, including all their unramified twists.
\begin{enumerate}
\item Every two-dimensional irreducible finite-image local Weil
representation.
\item Every induction from a finite-order character of any cubic
local field extension.
\item At $v\mid3$, every primitive three-dimensional irreducible
finite-image local Weil representation.
\end{enumerate}
Indeed the first type globalizes by Lemma~\ref{binary} and
restricts strongly to every $K_j$, since the same lemma applies
to the restriction of the global finite representation. For the
second, globalize the cubic field with the given completion by
polynomial approximation as in Theorem~\ref{upgradeT}, and the
character by \cite[Theorem 2.2]{Wang}. Theorem~\ref{cub} gives
strong realization. Its restriction to any $K_j$ is also realized
strongly. Factor the cubic algebra over $K_j$ and induce the
pulled-back characters from fields of degrees at most three.
The coset formula gives the required local equality. For the
third type assume Hypothesis $(\mathrm{Gan}_3)$ and apply Lemma~\ref{ternary} with the
given list of fields.

Write $C$ for the resulting global automorphic sum. Compare
\[
 L_F(s,B\times C),\qquad
 \prod_j L_{K_j}(s,\tau_j\times\res_{K_j/F} C).
\]
We have meromorphic functional equations and their local
compatibility as in Theorem~\ref{upgradeT}. The second side uses
the local factors of $T\otimes C$ after grouping, with the
induction constants cancelling globally by Lemma~\ref{ratlocal}.
These statements persist on twisting $C$ by any unitary Hecke
character. The twisting representation has bounded Weil image and trivial monodromy
at every finite place even after twisting. Thus each tensor
satisfies the strict standard bound and its dual bound by the
tempered block argument of Theorem~\ref{upgradeT}. Isolating
places gives equality of the individual standard factors by
Lemmas~\ref{iso} and~\ref{units}. The archimedean parameters of
$B,T$ already match. Their determinants agree, so after tensoring
they still agree. The comparison of epsilon products with a
highly ramified twist in Lemma~\ref{ratlocal} therefore applies
unchanged. This proves the factor equalities for the additional twists.

These equalities persist on inducing any of these twists along
cyclic towers. Globalize the tower and restrict the weak match
as in Lemma~\ref{ratlocal}, apply the factor equalities just proved over the
top field, then induce the factor identities back. The fields
in Lemma~\ref{ternary} are now the finitely many factors of
the scalar extensions of the $K_j$.

In dimension three a nonprimitive irreducible finite-image
representation is of the second type. For $p\ne3$, restriction to
wild inertia has constituents of dimension dividing three by
the single isotypic orbit and equal multiplicities. Their
dimensions are powers of $p$, so they are characters. An orbit
of size one was treated in Theorem~\ref{tamelocal}, while an
orbit of three gives induction of one character from a subgroup
of index three. For $p=3$ the third type handles the primitive
case. Thus we have all irreducible twists through dimension
three up to unramified twist.

More generally take an irreducible Weil module of dimension $r$ prime
to $p$. Use $J,I,P$ as in Theorem~\ref{tamelocal}. Again the wild
constituents are characters. The weight space argument there,
first for a wild character stabilizer, then for an inertia
character stabilizer inside it, realizes the module as induction
of a character from $R\supseteq P$ of index $r$. No normality
of the first stabilizer is needed to obtain this expression.
Put $f=[J:RI]$, $e=[I:I\cap R]$, so $ef=r$. Going from $J$ to
$RI$ is cyclic. For $d\mid e$ put $I_d=\{g\in I:\ gP\in(I/P)^d\}$. Thus $RI_1=RI$ and
$RI_e=R$. If $d\ell\mid e$ for a prime $\ell$, then
$RI_{d\ell}\le RI_d$ has index $\ell$ and is normal when
$q^f\equiv1\bmod\ell$. Indeed $I_d/I_{d\ell}$ is cyclic of
order $\ell$ and is centralized by $R$, whose image in $J/I$
is generated by the $f$-th power of Frobenius. This proves
normality after quotienting by $I_{d\ell}$. Consequently the
twist is available whenever
\[
          \prod_{\substack{\ell\mid e,\ \ell\ {\rm prime}\\
                     q^f\not\equiv1\bmod\ell}}
                     \ell^{\ord_\ell(e)}\ \in\ \{1,3\}.
\]
Indeed put a possible exceptional cubic step last and apply the
second type of twist over the preceding cyclic tower.

For odd $p$ this includes dimension four. We now have all
irreducible classes through dimensions $h=3$ everywhere and
$h=4$ for odd $p$. As in Theorem~\ref{tamelocal}, recover their
blocks, cancel the common blocks so obtained and apply local converse to
the unique possible irreducible remainder for residual rank at
most $2h+1$. For rank $a\le5$ after cancellation of independently known common blocks one needs only twists of rank at most $\lfloor a/2\rfloor\le2$ for local converse. Taking $h=2$ throughout, including in the initial block comparison, therefore suffices
through rank five without any appeal to the adjoint lift. This proves the theorem.
\end{proof}

The same argument works with any $h<p$ for which every integer
$r\le h$ satisfies the displayed criterion for all factorizations
$r=ef$. For instance $p\ge7$ and $q\equiv1\bmod5$ give $h=6$,
hence residual rank thirteen. With $p\ge11$ and
$q\equiv1\bmod35$ one obtains $h=8$, hence rank seventeen.

\subsection{Quartic extensions}
\sectionopening{In this subsection, we prove for every extension $E/F$ of degree four strong induction of Hecke characters from $E$ and strong restriction to $E$ of sums of cusps of rank at most three, and describe cuspidality when the closure group is $S_4$ (Theorem~\ref{quartic}); we then note that imprimitive four-dimensional Weil modules can be used as twists in Theorem~\ref{morelocal}.}

We give proofs of the quartic cases of Wang
\cite[v2, \S3, Propositions 3.2 and 3.7]{WangJ} and Goel
\cite[\S3.1, pp.~9--10]{GoelG}, independently of those preprints. In the alternating case we need
only the weak exterior square and recover the local parameters
from Theorem~\ref{morelocal} through its argument in ranks at most five, which is free of Hypothesis $(\mathrm{Gan}_3)$. In the symmetric case a repeated
character at the top can be treated by a finite twist and the
binary argument.

\begin{thm}\label{quartic}
Let $E/F$ have degree four. Every Hecke character of $E$ has
strong automorphic induction to $F$. Every sum over $F$ with
cusps of ranks at most three has strong restriction to $E$.
If the closure group is $S_4$, a rank-two cusp restricts
cuspidally and character induction is cuspidal precisely for
characters not pulled back by norm from $F$.
\end{thm}
\begin{proof}
We work with unitary characters and unitary cusps and restore norm powers at the end.
An intermediate field gives a tower of two quadratics. Otherwise
the closure $L/F$ has group $G=A_4$ or $S_4$ on the four
embeddings. Indeed $4\mid |G|$ and $|G|\mid24$. A two-group,
such as $D_8$, $C_4$ or $V_4$, has a chain of normal steps above the point
stabilizer, giving an intermediate field. Order
twelve gives the unique index-two subgroup of $S_4$.
Write $H=\Gal(L/E)$.

We use the converse theorems with empty exceptional set as
in Theorem~\ref{cub}. We spell out the two uses. For character
induction in rank four it suffices, when proving cuspidality, to
have strong restriction $\tau_E$ for the rank-one and rank-two
cuspidal twists $\tau$ and entireness of
\[
                  L_E(s,\chi\times\tau_E)
             = L_F(s,(\ind_{E/F}\chi)\times\tau)
\]
and its dual for every such $\tau$. For restriction in rank two
or three it suffices to have strong induction of characters
and entireness of
\[
                  L_F(s,\pi\times\ind_{E/F}\chi)
             = L_E(s,(\res_{E/F}\pi)\times\chi)
\]
and its dual. In both identities the prescribed local product
on the right uses the projection formula and pair compatibility
as in Theorem~\ref{cub}. The induction constants have product
one by Lemma~\ref{ratlocal}, with exponent the downstairs
rank $\rk\tau$ or $\rk\pi$, respectively.

The left products therefore
supply precisely the functional equations for the right products,
and vertical strip boundedness when entire by
\cite[Theorems 4.1--4.2]{Cog}. The restricted products of
representations and their automorphic central characters are
obtained just as in the cubic proof. Their standard products
converge sufficiently far to the right by induction of standard
factors in the first case and the identity with $\chi=1$ in the
second. Thus \cite[\S2, Theorems 3.1 and 3.3, $S=\varnothing$]{PSCT}
applies in the indicated ranks. Twists by norm powers translate $s$.
Explicitly, in rank four we twist by all unitary cusps of ranks one
and two over $F$, whose restrictions to $E$ are strong at every place
by the cases treated below (this is used only in the $S_4$ case; for
$A_4$ the induction is proved directly first), and in ranks two and three characters
suffice. In each case the central character is automorphic and the
local members are generic, as in the proof of Theorem~\ref{cub}.
In each exceptional case we construct the answer directly.

\emph{Alternating closure.}
Let $G=A_4$, $V$ the normal Klein four, $P=L^V$ and
$\lambda=\chi_L$. The character $\lambda$ is fixed by $H$ of
order three. First suppose it is not $G$-invariant. The four
conjugates $\lambda_i$ are distinct by maximality of $H$.
Over $P$ the required restriction of the induction is
$\ind_{L/P}\lambda$ by the coset formula since $VH=G$, $V\cap H=1$.
This is a cusp by Proposition~\ref{fib} as $V$ acts regularly
on the four characters. It is invariant over $F$ since $H$
normalizes $V$ and fixes $\lambda$. Descend to a cusp $a$
over $F$ by cyclic transfer. Make its central character equal
to the prescribed determinant of Lemma~\ref{ratlocal} by twisting
through $\Gal(P/F)$. The two characters agree on restriction
to $P$ and fourth powering is invertible on the cubic characters.

Apply Kim's exterior-square theorem in its weak form
\cite[p.~1, statement of Kim's Theorem A]{AR} to $a$. This gives
a sum $W$ of rank six with good parameters the six pair products.
Its restriction to $L$ is the sum of the $\lambda_i\lambda_j$,
$i<j$, by weak uniqueness. The three partitions into two pairs
give three disjoint sets of characters, because equality of
products sharing one index would contradict distinctness.
The two products for opposite pairs may coincide. The group
$V$ preserves each set, while $G/V$ cycles the three sets.
By Proposition~\ref{fib}, each cusp of $\res_{P/F}W$ restricts
over $L$ to multiples of one $V$-orbit. Thus no such cusp is
fixed by the cubic group. By cyclic transfer every constituent
of $W$ is induced from $P$ and $W$ is fixed by the cubic twists.

At good split primes of $P/F$ the required rank-four parameters
already agree. Otherwise the Frobenius acts on the four embeddings
by a three-cycle and a fixed point. The required multiset is
$\{x\}\sqcup y\mu_3$ with $\mu_3$ the cube roots of unity.
The actual multiset for $a$ has the same cubes and determinant.
Its six pair products are stable under $\mu_3$ by the self-twist
of $W$. If $x^3\ne y^3$ then the three products involving
the unique root over $x^3$ have cube $x^3 y^3$, distinct from
$y^6$. Hence they fill a triple and the three roots over $y^3$
fill $y\mu_3$. The determinant gives $x$. If $x^3=y^3$, divide
the four entries by $y$. The six products must have multiplicity
two at each cube root. For entry multiplicities $4,0,0$ or
$3,1,0$ the three products among equal entries already preclude
this. For $2,2,0$ the mixed product occurs four times. This
leaves $2,1,1$, and the determinant gives the repeated root.
Thus the match is weak, hence strong by Theorem~\ref{morelocal}
using only its argument in ranks at most five, which is free of Hypothesis $(\mathrm{Gan}_3)$.

If $\lambda$ is invariant, Theorem~\ref{solv} gives a character
$\eta$ of $F$ such that $\lambda/\eta_L$ has finite order.
Then $\chi/\eta_E$ is finite, since restriction to $L$ followed
by evaluation on $C_E$ cubes a character. Remove $\eta$. The
required induction is now the finite representation
$r=\Ind_{\Gamma_E}^{\Gamma_F}\chi$, scalar over $\Gamma_L$.
Each irreducible summand of dimension $d$ has $d^2\le12$. Indeed
$r$ is scalar on $\Gamma_L$, so a summand is an irreducible projective
representation of $\Gal(L/F)$, of order $12$, for some cocycle $\alpha$.
The squares of the dimensions of the irreducible $\alpha$-representations
sum to $12$, so $d^2\le12$.
Ranks one and two are covered by reciprocity and
Lemma~\ref{binary}. For a three-dimensional summand $u$,
$\det r/\det u$ extends the common scalar character on
$\Gamma_L$. Dividing by this character gives an irreducible
three-dimensional representation of $A_4$. Its $V$-weights
form a union of $A_4$-orbits on the characters of $V$, of sizes one and
three. They must be the three nontrivial characters, since the trivial
weight alone would give a representation of the cyclic quotient.
It is therefore induced from a character of $V$, realized by
cyclic induction from $P$. Restoring the twists gives the whole
strong induction.

Now restrict in ranks two and three by the second converse
argument. A pole can occur only against a constituent of
matching rank up to contragredient and a norm twist. The
cuspidal induction of rank four cannot supply one. In the
invariant case every constituent is a twist of a finite
representation scalar on $\Gamma_L$. Thus the exceptional
source itself is such a twist. Its restriction to $\Gamma_E$
after removing the twist has abelian image, since $H$ is
cyclic and the subgroup over $L$ is scalar. The resulting sum
of finite characters, with the twist restored, gives strong
restriction.

\emph{Symmetric closure.}
Let $G=S_4$, $H=S_3$ fixing the fourth point. Write $Q=L^{A_4}$,
$M=EQ$, $U=L^{\langle(12)\rangle}$, and $P_0=L^{D_8}$ with
$D_8$ stabilizing the partition $12|34$. Thus $M/Q$ is an
alternating quartic and $M/E$ is quadratic. The field $U$ is
cubic over $E$ and is reached by the cubic $P_0/F$ and two
quadratic steps through $L^{\langle(12),(34)\rangle}$.

First let $\tau$ be a unitary binary cusp over $F$. If
$\tau_L$ is cuspidal, the prescribed restrictions to $M$ through
$Q$ and to $U$ through $P_0$ are available by the preceding
case and Theorem~\ref{cub}, and both are cuspidal by further
restriction to $L$. Descend the invariant cusp over $M$ to $E$.
Its change to $U$ exists by Theorem~\ref{cub} and agrees with
$\tau_U$ over $L$. Thus a quadratic twist at most is needed
over $U$, and the character of $L/U$ comes from $M/E$ since
$MU=L$. Correct the descent by this twist so that it agrees
over both $M$ and $U$.

These two comparisons imply the required local equality over
$E$. Indeed the conjugates in $H$ of $A_3$ and
$\langle(12)\rangle$ cover $H$. Fix a place of $L$ with
decomposition group $D$ in $H$. The local subgroups for the
completions of $L^{H'}$ are inverse images of
$D\cap hH'h^{-1}$ for $h$ in $D\backslash H/H'$, by the
orbits on embeddings. Their local conjugates therefore cover
the local Weil group for the two choices of $H'$, with the
entire auxiliary $\SL_2$ included at finite places. The two
local traces agree everywhere. Semisimplicity and the elementary
trace argument in \S\ref{geometric} prove the assertion.

If $\tau_L$ consists of two distinct characters, they form a
single orbit by the first assertion of Proposition~\ref{fib}. This uses only the two transfers for $L/F$, supplied by the cyclic steps of the series $S_4\supset A_4\supset V\supset C_2\supset1$. Their permutation is
sign. Thus $\tau_Q$ is a sum of two characters, since no cusp
over $Q$ can have both distinct fixed characters in its change
to $L$. Hence $\tau$ is induced from one of these characters
over $Q$. Use the coset formula and cyclic induction from $M/E$.
The character over $M$ and its conjugate are still distinct on
restriction to $L$, so the result is cuspidal.

If $\tau_L=2\mu$, remove a twist over $F$ so that $\mu$ is
finite, again by Theorem~\ref{solv}. Then $\tau$ is realized
by an irreducible finite representation scalar over $L$.
Indeed, descend the known realizations of the
cusps one cyclic prime step at a time. Rank-one cusps restricting
to finite characters are finite by powering. A rank-two cusp
splitting at a step is a quadratic induction of one of these
characters. In the cuspidal case the known finite representation
above is invariant by Chebotarev. It extends across a cyclic
step of degree $p$. Take a lift $s$ of the generator and an
intertwiner implementing conjugation by $s$. Its $p$-th power
differs from the matrix of $s^p$ by a scalar by Schur's lemma.
Rescale to remove the scalar, obtaining a representation with
finite image since the subgroup has finite image and finite
index. Throughout these steps the restriction to $\Gamma_L$
is scalar with character $\mu$. Induction preserves this by the
invariance of $\mu$, extension leaves it unchanged, and correction
characters from the step are trivial there. Thus every projective
image is a quotient of a subgroup of $S_4$ and is solvable.
Lemma~\ref{binary}
realizes it strongly by a cusp. The cyclic fiber theorem corrects
it to the required cusp by a character of the step. This proves
the assertion by induction.

The projective image of the resulting representation is a noncyclic
quotient of $S_4$, thus $S_4$ or $S_3$. Indeed an irreducible
representation cannot have cyclic projective image, and the
proper nontrivial normal subgroups of $S_4$ are $V$ and $A_4$
by the class sizes $1,6,3,8,6$. The subgroup $H$ maps to a
nonabelian group in both cases. Hence the restricted binary
representation remains irreducible, since a reducible finite
binary representation has abelian image. Apply Lemma~\ref{binary}
over $E$ and restore the twist. This proves cuspidal restriction
in all binary cases.

The first converse argument now applies to any unitary $\chi$
which is not a norm pullback. Indeed we have already proved that the rank-two twisting cusps restrict to
cusps over $E$, and the rank-one twists have no pole, since
a norm power discrepancy can be absorbed downstairs. In the
pullback case it suffices to realize the permutation representation
of $S_4$ on four points. Its complement to the constants has
dimension three, and on $V$ it has the three distinct nontrivial
weights by regularity of the action on the points. They are
permuted transitively, so this is an irreducible induction
of one line from its stabilizer of index three. Apply
Theorem~\ref{cub}. Its realization is cuspidal since a norm
pullback would give a reducible permutation twist, impossible
by Chebotarev. Thus character induction has precisely the claimed
exception.

Finally the second converse argument for rank three has a possible
pole only for twists of this three-dimensional representation
or its dual. Its restriction to $H$ is the permutation
representation on three points, by subtracting the constant
line from the restriction on four points. Its two constituents
are realized by reciprocity and Lemma~\ref{binary}. This settles
the exception and proves the theorem.
\end{proof}

We record two consequences. Restriction
through rank three holds up any tower whose individual steps
are cyclic, cubic or quartic, by applying the theorems to the
constituents at each step. In the comparison of
Theorem~\ref{morelocal} one can now also twist by every
imprimitive irreducible Weil module of dimension four, even at
a dyadic place. After an unramified twist it has finite image.
It either permutes four lines, in which case the quartic
character induction is globalized exactly as for cubics and remains
strong over each $K_j$ by factoring the quartic algebra, or
permutes two planes, giving a binary representation induced over a
quadratic step. The representations on the chosen blocks are
irreducible under their stabilizers by the translate argument.

\subsection{Four-dimensional twists at dyadic places}\label{dyadicsec}
\sectionopening{In this subsection, we describe primitive four-dimensional Weil representations at dyadic places (Lemmas~\ref{fourwild} and~\ref{tamefive}), realize two of their types as twists over several fields at once (Lemma~\ref{fourglobal}), and show that a weak match $B,T$ of total rank at most nine, assuming $(\mathrm{Gan}_3)$ above $3$ in ranks six through nine, agrees at every finite place except possibly in one rank-eight situation at dyadic places of odd residue degree (Lemma~\ref{eightresidual}).}

Here primitive means irreducible with no nontrivial permuted
direct sum decomposition. The following argument for the group
with quotient of order five uses Martin's exterior-square method
\cite[Theorem 1, p.~2]{Martin}. We include the construction
of a twisting representation which works over several fields at once.

\begin{lem}\label{fourwild}
At a dyadic place of residue cardinality $q$, let $R$ be a primitive finite-image four-dimensional Weil
representation. Its projective wild image is a symplectic space
$V$ of dimension four over $\mathbb F_2$. The projective quotient
$S$ by $V$ acts faithfully and preserves no nonzero totally
isotropic subspace. If $q\equiv1\bmod5$, the full projective image
is $V\rtimes S$ and either $S$ is cyclic of order
five acting irreducibly, or $S=C_3\times C_3$ acting independently
on two orthogonal symplectic planes.
\end{lem}

\begin{proof}
Write $J$ for the projective image and $P$ for its wild subgroup.
If $P=1$ the scalar wild case of Theorem~\ref{tamelocal}
contradicts primitivity. Put $V=Z(P)[2]$, the subgroup of the
center killed by two. It is nonzero by the class equation and
normal in $J$. Commutators of lifts of its elements define an
alternating form with values in $\{\pm1\}$, bilinear since the
commutators are scalar and of order dividing two since the
squares of lifts are scalar. There can be no nonzero $J$-stable
totally isotropic subspace. Otherwise its preimage in the linear
image would be abelian normal, and its distinct simultaneous
eigenspaces would be permuted by the whole group. A single
eigenspace would mean that the subspace was projectively trivial.
In particular the radical vanishes.

Use one lift $T_v$ for each $v\in V$. Conjugation by these lifts
gives distinct characters on the lines $\C T_v$ by nondegeneracy.
Thus $|V|\le16$, and the only possibilities are dimension two
and dimension four. Their span is a matrix algebra $M_{\sqrt{|V|}}$
acting with multiplicity $4/\sqrt{|V|}$. Indeed it is an algebra
by the product rule, and its center consists of scalars by the
same character argument. Its action is a sum of irreducibles
of the finite preimage of $V$. If more than one isotypic type
occurred, the character projectors onto these types would be
central nonscalar elements of the span. These projectors are
obtained by averaging the matrices with the conjugate character
times its degree, by Schur's lemma and character orthogonality.
On a single type the matrix span is full by the matrix-entry
averaging argument of Lemma~\ref{blocks}.

In dimension two, the space of $R$ would be a tensor of two planes.
The group $J$ acts projectively on each, since it preserves the
first matrix algebra by conjugation, its automorphisms are inner,
and its commutant is the second matrix algebra. Thus
$J\le\operatorname{PGL}_2\times\operatorname{PGL}_2$,
with $V$ in the first factor. The projective centralizer of $V$
in that factor is $V$ itself, by the commutator character
argument of Lemma~\ref{blocks}. Consequently
$V\le P\le V\times\operatorname{PGL}_2$, and $P$ is the direct
product of $V$ and its projection to the second factor.
A nontrivial projection would enlarge $Z(P)[2]$, impossible.
The resulting second projective action has cyclic inertia and
cyclic quotient by inertia, so preserves an unordered pair of
lines or one line. Indeed use the eigenlines of a generator of
the projective inertia if nontrivial, and otherwise of Frobenius.
The resulting decomposition or invariant subspace contradicts
primitivity or irreducibility.

Thus $\dim V=4$, and its projective centralizer is itself by
the same argument. This gives $P=V$ and embeds $S=J/V$ in
$\operatorname{Sp}(V)$. Its tame subgroup is cyclic of odd order,
necessarily one, three or five. The eigenvalues of
an odd-order element occur in orbits under squaring and also
under inversion, with multiplicities. In dimension four an orbit
of size two has order three, one of size three has order seven
and needs a separate inverse orbit, and one of size four has
order five or fifteen. The latter order needs a separate inverse
orbit as well. This proves the assertion. For the remaining assertion $q$ is a power
of $16$, so Frobenius acts trivially on the tame subgroup.
Thus $S$ is abelian. A nontrivial involution $s$ would give the
nonzero invariant totally isotropic space $(s-1)V$, since $s$
is self-adjoint and $(s-1)^2=0$. This is excluded.

Decompose $V$ into simple $S$-modules by averaging since $|S|$
is odd. Each simple submodule is nondegenerate, as its radical
would otherwise be a nonzero invariant totally isotropic space.
On a simple module the commutative algebra generated by $S$
is a finite field, acting in dimension one over that field by
simplicity. Thus the image there is cyclic. In dimension four
it must have order five by the eigenvalue argument, since a
generator of order three has simple modules of dimension at
most two. Otherwise there are two orthogonal planes, with cyclic
images of order three. Their combined image is the full product.
Indeed if it had order three the planes would be isomorphic,
since the irreducible polynomial of degree two dividing $X^3-1$
is unique. An intertwining isomorphism preserves the alternating
forms, as a nonzero alternating form on a binary plane is unique.
Its graph would be invariant totally isotropic. Finally $J$ splits
over $V$ by the section and averaging calculation in
Lemma~\ref{ternary}, since $|S|$ is odd.
\end{proof}

\begin{lem}\label{tamefive}
In Lemma~\ref{fourwild} one of the following holds.
\begin{enumerate}
\item There is an $S$-invariant unordered decomposition into
orthogonal symplectic planes. If these are interchanged, tame
inertia acts on each through a group of order three.
\item $S$ is cyclic of order five.
\item Tame inertia in $S$ has order five and
\[
 S=C_5\rtimes C_h,\qquad h=\ord_{5}^{\times}(q)\in\{2,4\},
\]
where $\ord_{5}^{\times}(q)$ denotes the multiplicative order.
The second factor acts by the $q$-power map.
\end{enumerate}
\end{lem}

\begin{proof}
With trivial tame subgroup, $S$ is cyclic. The exclusion of
involutions in the abelian case and the final argument of
Lemma~\ref{fourwild} apply unchanged. With tame subgroup
$\langle t\rangle$ of order three, a nonzero fixed space is a
stable symplectic plane. Indeed it is orthogonal to $(t-1)V$
and complementary to it. Otherwise $1+t+t^2=0$, so the action
of $t$ makes $V$ a two-space over $\mathbb F_4$. Some line
over this field is a symplectic plane over $\mathbb F_2$.
If not, writing $B$ for the pairing we have $B(x,tx)=0$ for
all $x$, whence polarization gives $t=t^{-1}$, impossible.
Take this plane and its orthogonal complement as coordinate
axes. On each, $B(x,tx)=1$ for each nonzero $x$. Thus on a
vector with both components nonzero this value is zero.
Consequently the axes are exactly the two nondegenerate
$t$-stable planes. Their unordered pair is preserved because
$S$ normalizes $\langle t\rangle$.

Finally let $t$ have order five. Identify $V$ with $\mathbb F_{16}$
so that $t$ acts by field multiplication. Its linear centralizer
consists of field scalars since $t$ generates the field. The
adjoint map on this field sends $t$ to $t^{-1}=t^4$, so the
symplectic centralizer consists of scalars $z$ with $z^5=1$.
Frobenius acts by $q$ on $\langle t\rangle$, yielding the stated
quotient of order $h$ when $h>1$. Its $h$-th power lies in
$\langle t\rangle$ and is fixed by the nontrivial $q$-power
action, hence is trivial. When $h=1$ we get just $C_5$.
\end{proof}

\begin{lem}\label{fourglobal}
Suppose $v,R$ are as in Lemma~\ref{fourwild}. Assume either
that $S$ preserves an unordered orthogonal decomposition into
symplectic planes or that $S$ is cyclic
of order five. For any finite list
$K_j/F$, there is a finite-image representation $r$ of $\Gamma_F$
inducing $R$ at $v$ and admitting a strong isobaric realization
over $F$ and after restriction to each $K_j$.
\end{lem}
\begin{proof}
\emph{A preserved nondegenerate plane.}
The orthogonal complement is also stable. As in
Lemma~\ref{blocks}, the lifts of the vectors in each plane
span a copy of $M_2$, the two copies commute, and their products
span $M_4$. The two matrix algebras are preserved by conjugation,
so the projective action is the tensor of the projective actions
on their column modules. Each of these binary projective images
contains the corresponding Klein four, and induces on it a group
containing a three-cycle. Indeed otherwise the action would fix
one of the three nonzero vectors, giving a stable totally isotropic
line. As in Lemma~\ref{binary} the projective centralizer is the
Klein four itself, so the images are $A_4$ or $S_4$.

The quartic polynomial construction in Lemma~\ref{binary}
globalizes each projective action and lifts it to a finite binary
representation. The tensor product of these global lifts differs
locally from $R$ by a finite scalar character. Globalize that
character by \cite[Theorem 2.2]{Wang} and adjust the tensor by it.
Over $F$ and each $K_j$ both binary factors are strongly realized
by Lemma~\ref{binary}. Ramakrishnan's theorem
\cite[Theorem M, p.~54, existence and $(L_v)$]{RamTensor} gives
an isobaric realization of their tensor at good places. It is
stated for representations in $\mathcal A(2,F)$, including isobaric sums. For such sums the tensor is
the sum of the products of the constituents, each given by that theorem
or, when a constituent is a character, by twisting.

The good tensor factors are precisely the Rankin--Selberg
ones, and the additional scalar twist is a Hecke character.
A weak realization of a finite-image representation is unitary
by the proof of Lemma~\ref{automatic}, since traces are bounded.
It is strong in rank four by the Brauer comparison at the start
of \S\ref{lowranktests} with the binary twists of
Theorem~\ref{morelocal}. Indeed after moving negative terms,
each auxiliary binary representation admits strong restriction to every source field
by Lemma~\ref{binary}, so that the same product comparison and
local cancellation apply. We allow a sum if the restriction of
the finite representation becomes reducible.

\emph{Two interchanged planes.}
The same two commuting algebras are now permuted. With the
corresponding tensor product coordinates, the projective action
lies in
\[
   (\operatorname{PGL}_2\times\operatorname{PGL}_2)\rtimes C_2
\]
where $C_2$ interchanges the factors. Indeed composing an
interchanging operator with the flip preserves both algebras,
and innerness and the commutant argument then apply.
Let $D/F_v$ be the quadratic field of the permutation action.
On the subgroup for $D$, take the projective action $u$ on
the first factor. The image contains the Klein four and acts
on it through a group containing a three-cycle by
Lemma~\ref{tamefive}, so it is $A_4$ or $S_4$.

We use the following tensor induction convention. Take coset
representatives $s_1=1,s_2$ of the subgroup. For $g$ sending
$i$ to $j$ by left translation, send the $i$-th tensor factor
to the $j$-th via $u(s_j^{-1}gs_i)$. This is a projective
representation by the multiplication law. It is the given
projective action, since one can use the action of $s_2$ from
the first plane's matrix algebra to the second to identify their
column spaces projectively. The action on both algebras determines
the operator up to scalars, as their products span $M_4$.

Choose a global quadratic field with completion $D$ by square
class approximation. Over this field globalize $u$ and lift it
to a finite binary representation by the polynomial and scalar
correction argument of Lemma~\ref{binary}. Tensor induce by the
same formula with genuine matrices. The local Galois group is
transitive on the two cosets, so local representatives can be
used globally and this prescription restricts to the given
projective action. Correct the finite scalar ratio by
\cite[Theorem 2.2]{Wang}. The global representation so obtained
is solvable, since the binary image is solvable, and preserves
up to scale a nondegenerate symmetric form. Take the tensor
product of the two standard alternating forms. The flip preserves
it and the two matrices scale it by the product of their
determinants. Both properties persist over each $K_j$.
Ramakrishnan's solvable orthogonal theorem
\cite[Theorem A, p.~1, and (3.29), p.~16]{RamGO}
allows reducible representations and gives an isobaric sum that is
cuspidal exactly when the representation is irreducible. It therefore gives isobaric realizations with the correct individual
good factors. For a split quadratic algebra this also follows
from the tensor case above. Again the binary comparison gives
strong realization.

\emph{Simultaneous globalization for $S=C_5$.}
The action is irreducible by the order of two modulo five, and
$J$ splits by averaging as in Lemma~\ref{fourwild}.
Choose one extra prime, split completely
in all the normal closures of the $K_j$, by
\cite[V, Theorem 3.23]{Mil}. Globalize the local quotient map to
$S$ by \cite[Proposition 2.1 and Theorem 2.2]{Wang}. At the extra prime prescribe the unramified map
sending Frobenius to a generator of $S$. These maps
have exponent five. Write $P/F$ for the resulting $S$-field.
There is one prime of $P$ over $v$ by local surjectivity. At this
prime the prescribed map on $\Gamma_P$ locally has values in
$V$, equivariantly for $S$. Globalize its four binary coordinates
by the same theorem, now with exponent two. Average over $S$
to preserve the prescribed local map. The section formula and
crossed homomorphism calculation of Lemma~\ref{ternary} apply
with $V$ over $\mathbb F_2$ since $|S|$ is odd. They give a
map to $V\rtimes S$ with the correct projective action at $v$.
Lift to determinant-one matrices on the quotient, correct the
multiplier in $\mu_4$ by \eqref{tate}, and correct the remaining
scalar character at $v$ by \cite[Theorem 2.2]{Wang}.
This constructs $r$.

Its projective image over $F$ is all of $J$ by the local image.
The image over the compositum of the normal closures of the
$K_j$ is normal in $J$ and surjects onto $S$ by the extra prime.
Its commutators with $V$ generate $V$, since $[S,V]=V$ by
irreducibility. Thus the projective image over each
$K_j$ is still $J$.

\emph{Choosing a descent.}
Write $k=F$ or $K_j$ and $L=kP$. Over $L$ the projective image
is $V$. The linear representation there is irreducible by the
matrix span computation. A maximal totally isotropic plane in
$V$ gives four distinct simultaneous eigenlines. In fact the
preimage is abelian and conjugation by $V$ moves each weight by
all four characters of the plane by nondegeneracy. Such a plane
is obtained by taking lines in the two summands of any orthogonal
decomposition into symplectic planes. The stabilizer of one
eigenline has elementary abelian quotient of order four, so
induction of that character gives a strong realization over $L$
by Theorem~\ref{cycthm}. It is cuspidal by the four distinct
conjugates and transitivity on them.

This cusp is invariant over $k$. Comparing its central character
with $\det r$, as in Lemma~\ref{ternary}, kills its descent
obstruction by four. It is also killed by $|S|$, so we have a
unitary cuspidal descent $a$ to $k$ by
Corollary~\ref{solvclass}. Twist by a character of $S$ to fix
$\omega_a=\det r|_{\Gamma_k}$, using $(4,|S|)=1$.

\emph{The exterior square.}
Let $s\ne1$ be the image of a good Frobenius in $S$.
All eigenvalues of both rank-four parameters have the same
fifth power. Indeed they agree after powering by restriction to
$L$, and the projective Frobenius is conjugate to $(0,s)$
since $1-s$ is invertible. Divide both spectra by the same
fifth root of the common scalar.

Over $L$ the exterior square of $r$ is a sum of six distinct
characters. To see this first tensor $r$ with itself. The
commutators on $V$ are signs which square away, so this tensor
splits into characters. Its trace vanishes away from the scalar
subgroup because each nonscalar lift is conjugate to its negative.
On a common finite image the squared norm of the tensor character
is $16^2/16=16$, forcing sixteen distinct characters. They agree
on the scalar subgroup and are a principal homogeneous space
under the sixteen characters of $V$. The action of $s$ has at
most one fixed character, since no nontrivial character of $V$
is fixed. The six in the exterior square consequently form one
orbit of length five and a singleton.

Apply Kim's theorem in the form \cite[p.~1]{AR} to the cusp
$a$.
Its weak exterior square restricts to those same six characters
over $L$ by uniqueness. By Proposition~\ref{fib} the full orbit
comes from induction of a single character over $L$, as it does
in the Galois exterior square by permuting its character lines.
Thus at the chosen prime the six pair products in each normalized
spectrum contain a
full set of fifth roots and one further root.

All four roots must be distinct. Three
equal entries would give an equal pair product three times.
Two equal entries and two other distinct entries give two
different pair products at least twice each, and two equal
pairs give one product at least four times. All contradict the
stated count. The determinant therefore specifies the missing
fifth root. This proves equality at good primes also in these
cases. For $s=1$ it follows directly from restriction to $L$.

The same binary comparison as in the first case gives strong
agreement.
\end{proof}

\begin{lem}\label{fourindex}
Let $U$ be an irreducible four-dimensional Weil module at a
dyadic place not covered by the imprimitive twists after
Theorem~\ref{quartic} or by Lemma~\ref{fourglobal}, allowing
unramified twists. Its restriction to wild inertia is irreducible.
For a local extension $D$ of degree $d$ it cannot occur in an
induction from any module of dimension $r<4$ with $dr\le9$.
\end{lem}
\begin{proof}
We may twist to finite image. Use $J,V,S$ of
Lemma~\ref{fourwild}. The wild assertion follows from the full
matrix span. The action of $S$ on $V$ is irreducible, since a
proper invariant subspace would be nondegenerate and thus a
plane, already covered. Let $M$ be the image of $W_D$ in $J$,
$A$ its image in $S$ and $W=M\cap V$. Then
\[
             [V:W][S:A]=[J:M]\mid d .
\]
If the index $[S:A]$ is at most two, $A$ cannot fix a nonzero
vector. Indeed its fixed space would be $S$-stable, hence all of
$V$, and an involution in characteristic two has a fixed vector.
Nor can such $A$ stabilize a totally isotropic plane. Otherwise
the plane and its distinct conjugate form an unordered pair
preserved by $S$, with zero intersection by irreducibility.
Call the planes $X,Y$. The pairing identifies $Y$ with $X^*$.
There is a canonical third plane, the graph from $X$ to $Y$ of
the unique nonzero alternating form on the binary plane $X$.
This graph is totally isotropic, since the alternating form
is symmetric in characteristic two. Interchanging $X,Y$ gives
the same graph, as the inverse alternating isomorphism is
alternating for the dual pairing. Thus $S$ preserves it, a
contradiction.

By local induction adjunction, occurrence would give a nonzero
$W_D$-map from $U$ to the inducing module. In particular $W\ne V$
since the lifts of $V$ act irreducibly. For $r=1$, the lifts of
$W$ must commute, since their scalar commutators act trivially
on a quotient line. Hence $\dim W\le2$. An index of sixteen is
too large, index eight would give an $S$-stable line, and index
four requires a totally isotropic plane for $[S:A]\le2$. For
$r=2,3$ one has $d\le4$. If $[V:W]=4$ then $A=S$, impossible.
If $[V:W]=2$ its orthogonal line would be fixed by $A$ with
$[S:A]\le2$. This proves the lemma.
\end{proof}

\begin{lem}\label{eightresidual}
Let $B,T$ be as in Lemma~\ref{ratlocal}, of total rank at most
nine. At places above $3$ and for total rank six through nine
assume Hypothesis $(\mathrm{Gan}_3)$ of \S\ref{gan3sec}. At a finite place $v$ their parameters agree except
possibly in the following situation.
\begin{enumerate}
\item The residue cardinality is $2^f$ with $f$ odd.
\item After cancellation of common blocks, the remaining rank is
eight. The prescribed part is irreducible on wild inertia and is
induced from a binary Weil module over a quartic local extension
whose normal closure has group $S_4$. The actual part can only
be its unramified quadratic twist.
\item The contributing global source is a binary cusp over a
quartic extension, or a character over an extension of degree
eight or nine. In the character case the local field of degree
eight is quadratic over the quartic field in (2).
\end{enumerate}
In particular the comparison is strong through rank nine over
any field with even residue degrees above two. For the exceptional
situation to give a discrepancy, the conductor exponent of the
remaining prescribed part tensored with every finite-image Weil representation
of dimensions one, two and three must be even. Some primitive
Weil representation of dimension four of the last type in Lemma~\ref{tamefive}
must give an odd exponent.
\end{lem}
\begin{proof}
At odd places use Theorem~\ref{morelocal}. Above $3$ in total ranks
six through nine this assumes Hypothesis $(\mathrm{Gan}_3)$. Over a dyadic field
with $q\equiv1\bmod5$, Lemmas~\ref{fourwild} and
\ref{fourglobal} and the imprimitive twists after
Theorem~\ref{quartic} give every irreducible twist of dimension four. The
proof of Theorem~\ref{morelocal} applies to each such finite-image
representation and to its unramified twists. Here the residue characteristic is two, so the three-dimensional twists come from cyclic towers or cubic character induction. Hence we have the result there
through rank nine by the local converse theorem. At any dyadic
place we can therefore assert equality after restriction to the
unramified extension of degree four, globalizing it as in
Lemma~\ref{ratlocal}. The new residue cardinality is a power of
$16$.

Remove all matching blocks at $v$. If a discrepancy remains, all
remaining irreducible Weil types have dimension at least four,
and in dimension four they are of the kind in
Lemma~\ref{fourindex}. Indeed all other types of dimensions at
most four occur among the available twists, which determine their
blocks. The remaining rank is eight or nine by the local
converse argument with twists through rank three. The wild restrictions
of the two remaining parameters agree by the preceding unramified
comparison. Their determinants and their gamma factors against
all available twists agree by cancellation.

We use the following elementary facts for restriction to a normal
subgroup of finite cyclic quotient. On restriction of an
irreducible module the isotypic subspaces form one orbit.
Each constituent occurs once. Indeed a representative admits an
extension to its stabilizer by choosing a generator lift, an
intertwiner for it and rescaling to give its prescribed power,
which differs initially by a scalar. The multiplicity space is
then irreducible under a cyclic quotient, hence a line. In
particular an odd-dimensional irreducible stays irreducible
over a cyclic quartic extension. Two irreducibles with a common
constituent on restriction differ by a quotient character.
In fact induction of the restriction of either is its sum of
twists by all quotient characters, so this follows by adjunction.
These arguments for Weil modules apply after unramified twists,
since inertia is finite and a power of Frobenius acts by scalars.

If the remaining rank is nine, the only possibilities are a
single irreducible or two of dimensions four and five, with
trivial monodromy. In either case all stay irreducible over
the unramified quartic, using Lemma~\ref{fourindex} in dimension
four. Thus the dimensions on both sides are the same and the
corresponding modules differ by quartic characters. The determinant
forces the character in odd dimension to be trivial, since the
four-dimensional determinant does not change. If anything remains
it has rank four and is determined by the binary twists. This
rules out remaining rank nine.

Suppose now the remaining rank is eight. A contribution of two
four-dimensional types on the prescribed side, counting also
a block of length two, would use at least eight ranks from
global sources of rank at least four by Lemma~\ref{fourindex}.
Here one applies the lemma to the underlying Weil modules, which
have dimension the full local rank. Each such global source
induces by a field extension of degree at most two. Any other
source has total contribution at most one. All these inductions
are already strong by Theorem~\ref{cycthm}, so uniqueness would
give agreement everywhere. The prescribed remainder $U$ is
therefore an irreducible Weil module of dimension eight. The
actual side cannot contain a remaining four-dimensional type.
Its restriction to the unramified quartic would be an irreducible
constituent invariant under the quotient, whereas the restriction
of $U$ has multiplicity one and a single orbit. Consequently the
actual side is $U\lambda$ for an unramified character with
$\lambda^4=1$.

We claim that $U$ is irreducible on inertia. Otherwise the
irreducible constituents on inertia have dimensions at most four,
as they occur once in one orbit, by the same cyclic argument
with Frobenius in place of a finite generator. A finite unramified
extension separates these constituents, making each an irreducible
Weil summand. The prescribed $U$ comes from one local induction
and the corresponding global source has rank at most three.
Indeed a higher rank source would use at least eight ranks by
itself, in the already settled case of global degree at most
two. After the unramified extension the local induction splits
as inductions with the same source rank by the coset formula.
Thus any four-dimensional summand is also available as a twist by
Lemma~\ref{fourindex}.

The smaller ones are available as well.
These twists are available over that unramified extension by
globalizing the cyclic extension. They give equality of the
remaining parameters there, after cancelling the previously
common blocks. The original type itself serves as a twist:
induce a constituent back from the unramified extension of
degree equal to its orbit length, using its extension on the
corresponding subspace of $U$. It gives $U$ by transitivity on
the subspaces, and twists induced along cyclic towers are
available by Theorem~\ref{morelocal} and its proof, here at a dyadic
place and so without Hypothesis $(\mathrm{Gan}_3)$. This is a
contradiction. Finally wild inertia has cyclic odd index in
the finite inertia image. The same orbit argument gives
irreducibility there, since the dimension is a power of two.

Let $D/F_v$ be the local inducing field, of degree $d$, with
source rank $r\le3$. We have $8\le dr\le9$. An odd $d$ would
put wild inertia inside $W_D$ because its index of intersection
divides $d$ by normality. The restriction of the whole induction
to wild inertia would then be a sum of modules of dimension
at most three, impossible. Hence $dr=8$, giving exactly the
source possibilities in (3), with the quartic subfield still
to be justified. Wild inertia acts transitively on the cosets
by irreducibility, so $D$ is totally ramified.

If $D$ contains a quadratic field over $F_v$, use a twist of
dimension four over that field and induce back. For $d=8$ that
twist is quartic induction of a character, and for $d=4$ it is
quadratic induction of a binary representation. Such twists
are available. If $d=8$ has a quartic intermediate field but
no quadratic one, first induce along the quadratic step to
that quartic. Thus we are left with induction of a binary
module from a primitive quartic, or induction of a character
from a primitive octic. Here a primitive field has no proper
intermediate fields.

For the octic case let $J$ be the local closure group in its
faithful action on eight letters. It is solvable by the
ramification sequence. A minimal nontrivial normal subgroup
is elementary abelian, transitive by primitivity and regular
since it is abelian. Hence $J=V_8\rtimes H$ with
$V_8=\mathbb F_2^3$, and $H$ acts faithfully and irreducibly
on $V_8$. Indeed centralizing the translations and fixing a
point forces the identity, and a proper invariant subspace
would give an intermediate subgroup. The image of wild inertia
is $V_8$. It contains $V_8$ since that group acts trivially on
the unramified quotient by commutators $[H,V_8]=V_8$ and then
trivially on the odd tame quotient. The image in $H$ of wild
inertia is a normal two-group, hence trivial by the fixed vector
theorem and irreducibility. The fixed vector theorem here follows
by counting the orbits on the seven nonzero vectors.

Thus $H$ has cyclic odd normal subgroup and cyclic quotient.
If the normal subgroup is trivial, $H$ acts by field scalars
on $\mathbb F_8$ as in Lemma~\ref{fourwild}. Otherwise the
normal subgroup has no fixed vector by irreducibility of $H$.
A generator acts irreducibly, since a reducible semisimple
operator in dimension three has a one-dimensional summand.
Its centralizer is $\mathbb F_8^\times$, and its normalizer
acts on the field by field automorphisms, of order dividing
three because a generator has three conjugates under squaring.
In either case $|H|$ is odd.

Pass to the field fixed by $V_8$. This is a solvable Galois
extension of odd degree, and $D$ becomes the elementary abelian
extension given by the full closure, by the two complementary
subgroups. Thus the restricted $U$ is induced from a character along a cyclic tower.
The restricted comparison is available by globalizing the
tower, so $U$ and $U\lambda$ agree there. Their determinants
and rank alone would not identify the twist. Instead, the
restriction is irreducible as wild inertia is still present.
An intertwiner between the two restricted modules commutes
with wild inertia and is therefore scalar. Consequently $\lambda$
is trivial on that subgroup of odd index, hence trivial.

For the primitive quartic the closure group is $A_4$ or $S_4$
as in Theorem~\ref{quartic}. The wild group is the normal Klein
four, by the same translation and fixed vector proof in
dimension two. Over its fixed field $U$ is induced from a
binary module along a biquadratic extension, so again the
restricted comparison applies and the wild intertwiner forces
$\lambda$ to factor through the quotient. In the alternating
case this quotient has order three, giving $\lambda=1$.
In the symmetric case it is $S_3$. Tame inertia in the quotient
is cyclic of odd order with cyclic quotient, hence has order
three, and Frobenius inverts it. Thus $2^f\equiv-1\bmod3$,
so $f$ is odd and the only possible nonidentity $\lambda$ is
the unramified quadratic character.

Finally the epsilon factors agree against the indicated twists
by the argument of Theorem~\ref{morelocal}. For a tensor of
dimension $8r'$ with a Weil representation of rank $r'$ the unramified
quadratic twist translates $s$ by $\pi i/\log q$. Thus its
epsilon factor changes by the sign raised to the conductor
exponent, since the additive-character contribution is a
multiple of $8r'$ \cite[(3.4.5), \S3.4]{Tate}. This proves
the parity condition.

In fact, if the twist is nontrivial some four-dimensional
primitive Weil representation $R$ of the last type of Lemma~\ref{tamefive}
must give an odd conductor exponent. Otherwise all gamma
factors through rank four agree. To see this, the tensor of
either remaining part with a Weil representation of rank at most four has
no inertia invariants, by irreducibility in rank eight on
inertia and adjunction, so only the epsilon factor occurs.
The parity condition suffices for equality, also after an
unramified twist of the Weil representation. The other twists are available
by Lemma~\ref{fourglobal} and the imprimitive constructions.
Local converse would give equality, impossible for a
nontrivial unramified twist of a module irreducible on inertia.
Thus such an $R$ is necessary, with $h=4$ since $f$ is odd.
\end{proof}

\subsection{Swan conductors and the last dyadic case}\label{dyadicswan}
\sectionopening{In this subsection, we exclude the remaining dyadic case of Lemma~\ref{eightresidual} through an arithmetic condition on two breaks of a binary representation forced by an odd Swan conductor (Lemma~\ref{binarybreak}), and prove that every weak match $B,T$ of Lemma~\ref{ratlocal} of total rank at most nine agrees at every place, assuming $(\mathrm{Gan}_3)$ above $3$ in total rank six through nine (Theorem~\ref{nine}).}

We remove this ambiguity. A twist detecting a discrepancy can
be chosen anew after each cyclic change of the ground field.
Its existence forces an arithmetic condition on two breaks of
the \emph{given} binary representation. We move one break
relative to the other to contradict that condition.

For this subsection let $k$ be a dyadic local field, $e=v_k(2)$
with $v_k(k^\times)=\Z$, $P_k$ wild inertia and $G_k^x$ the
upper ramification groups. We use $x>0$, with the larger
group at a break. In a finite Galois extension with group $G$
interpolate the lower groups by $G_t=G_{\lceil t\rceil}$ for
$t>0$. Apply the inverse $\psi$ of
$t\mapsto\int_0^t[G_0:G_s]^{-1}\,ds$ to pass from upper to
lower indices. Lower groups commute with intersection by the
valuation definition, upper groups with quotients by Herbrand's
theorem \cite[\S9, p.~44]{Tom}. Thus for a finite extension
$D/k$, possibly nonnormal,
\begin{equation}\label{herb9}
   G_D^{\psi_{D/k}(x)}=G_k^x\cap W_D,
 \qquad
   \psi_{D/k}=\psi_{M/D}^{-1}\circ\psi_{M/k}
\end{equation}
with $M/k$ any Galois overfield containing $D$. Indeed take the
intersection at the common lower index in a Galois overfield
containing all the representations in question. Independence
of the overfield and transitivity are
\cite[(1.1.1)--(1.1.3), pp.~1966--1967]{BH}. For a tame extension
this multiplies the index by the ramification index.

For a finite-image Weil representation $X$, put
\[
 \operatorname{sw}_k(X)=\sum_{i\ge1}
       \frac{|G_i|}{|G_0|}\operatorname{codim}X^{G_i}
   =\int_0^\infty\operatorname{codim}X^{G_k^x}\,dx .
\]
This is the Artin exponent minus $\operatorname{codim}X^{G_0}$
\cite[(3.4)]{BK}. The second formula follows by changing variables.
For totally ramified $D/k$,
\begin{equation}\label{swanind}
 \operatorname{sw}_k(\Ind_{W_D}^{W_k}X)
  =\operatorname{sw}_D(X)+
      \dim X\cdot\operatorname{sw}_k(\Ind_{W_D}^{W_k}\one)
\end{equation}
where now $X$ is a module over $D$. Indeed subtract $\dim X$
copies of the trivial module before inducing. In dimension zero
each term in the lower sum is minus the sum of character values
on $G_i$ divided by $|G_0|$. The induced character formula and
normality of $G_i$ multiply the sum of values on $G_i\cap H$
by $[G:H]$, where $H=\Gal(M/D)$. Total ramification gives
$[G:H]=[G_0:G_0\cap H]$, proving the identity.

A positive break of $X$ is an index where the dimension of the
invariants increases immediately to the right. Each irreducible
summand has at most one, by normality. Grouping by break gives
the break decomposition, with a tame summand at zero.
Two summands with unequal breaks have tensor product of the
larger break only, since at that index the smaller is trivial
on the group and the larger has no invariants.

We use one result of Bushnell and Henniart
\cite[\S3.5, Corollary 2, p.~1986]{BH}. Suppose $X$ has
dimension $2^r>1$, is irreducible on $P_k$ and has odd Swan
exponent. If $A,B$ are the first and last positive breaks of
$\operatorname{End}X$, allowing $A=B$, then
\begin{equation}\label{endjump}
                 \operatorname{sw}_k(X)=2^r B+A .
\end{equation}
These are precisely their totally wild representations of
Carayol type \cite[\S3.2, p.~1979]{BH}. Indeed their decomposition
function has slope
$\dim(\operatorname{End}X)^{G_k^x}/(\dim X)^2$ away from
breaks by \cite[(2.2.2), p.~1974]{BH}. Thus the first and last
jumps in the cited corollary are the ones specified here.

\begin{lem}\label{binarybreak}
Let $D/k$ be a totally ramified quartic with $S_4$ closure
and let $\sigma$ have dimension two over $W_D$. Suppose
$U=\Ind_{W_D}^{W_k}\sigma$ is irreducible on $P_k$. Suppose
also that a finite-image $R$ of the last type in
Lemma~\ref{tamefive} has $\operatorname{sw}_k(U\otimes R)$ odd.
Unramified twists can be removed from $U$ in computing this parity,
since an unramified twist does not change the restriction to inertia,
hence not the Artin or Swan exponents.
Then $\operatorname{End}\sigma$ has two distinct positive
breaks $a<b$, rational with denominators prime to five, and
\begin{equation}\label{arithmeticfive}
              4b+a\in\Z,\qquad 5\nmid(4b+a),
                 \qquad a<\psi_{D/k}(2e).
\end{equation}
\end{lem}
\begin{proof}
We take the modules to have finite image by unramified
twisting. In particular $\sigma$ occurs on restricting $U$.
The transitivity of $P_k$ on the four cosets and the direct
sum there show that $\sigma$ is irreducible on $P_D$.

The projective wild image of $R$ over $D$ is still the entire
four-space $V$. In fact $P_D=P_k\cap W_D$ has index four in
$P_k$. Its image is nonzero and is invariant under the full
tame inertia image of order five, as $W_D$ maps onto the tame
quotient $W_k/P_k$ by transitivity. The tame action on $V$ is
irreducible. The same reasoning works over a totally ramified
quadratic extension of $D$, with total index eight in $P_k$.
Over each of these fields, $\operatorname{End}R$ has only one
positive break. Every positive ramification group has projective
image a tame-stable subspace of $V$, hence all or nothing.
The commutant when the image is all of $V$ consists of scalars.

We record the value of such a break. In the projective Galois
extension the wild subgroup is constant through a last positive
lower index $t$, so its upper break is $t/5$. Also $5\nmid t$.
Indeed with $\varpi$ a uniformizer upstairs the last lower group
injects into the residue field by
\[
       g\longmapsto (g\varpi-\varpi)/\varpi^{t+1}\pmod{\varpi}.
\]
Conjugation by an inertia element $s$ multiplies this coordinate
by $(s\varpi/\varpi)^t$ in the residue field. This follows by
substituting $s^{-1}\varpi$ in the difference and applying $s$,
expanding in the uniformizer with coefficients fixed by inertia.
The linear term contributes the inverse of the residue of
$s\varpi/\varpi$ and all higher terms in the difference disappear.
The residue map on tame inertia is faithful by the definition of
the first lower group. Since tame inertia acts nontrivially,
$t$ cannot be a multiple of five.

The analogous calculation for the $S_4$ closure gives a single
positive upper break $d_0=j/3$, $3\nmid j$, since the tame
image of order three acts irreducibly on the wild Klein four.
The group fixing one letter meets this four trivially. Thus
the extension of the closure over $D$ is tame of ramification
index three. By \eqref{herb9},
\begin{equation}\label{quarticpsi}
 \psi(x)=\psi_{D/k}(x)=
 \begin{cases}x& x\le d_0,\\4x-j&x\ge d_0.\end{cases}
\end{equation}
The permutation module has Swan exponent $3d_0=j$, since the
Klein four acts regularly.

Write $c_0$ for the projective break of $R$ over $k$ and
$c=t/5$ for that over $D$. Then $c=\psi(c_0)$. Indeed
$G_k^{c_0}\cap W_D$ still maps onto $V$, since the image is
tame-stable and has index at most four. Above $c_0$ the image
is trivial. Also $c_0<2e$. To see this take the field fixed by
$V$ in the projective extension. It has absolute ramification
index $5e$, and every quadratic subextension of the elementary
abelian extension above it has break $5c_0$ by the lower
intersection and upper quotient rules. For a ramified quadratic
extension $P/M$ with break $w$, write $P=M(\sqrt u)$ with
$v_M(u)\in\{0,1\}$. The nontrivial automorphism changes the
integral element $\sqrt u$ by $-2\sqrt u$, so
$w+1\le v_P(2\sqrt u)\le 2v_M(2)+1$.
Hence $5c_0\le10e$, with equality excluded by nondivisibility
by five.

Put $\tau=\sigma\otimes R|_{W_D}$. We claim that its restriction
to $P_D$ is irreducible. By the conjugation argument of
Lemma~\ref{fourwild}, $\operatorname{End}R$ on $P_D$ is the sum
of all sixteen characters of $V$. The fifteen nontrivial ones
form orbits of size five under tame inertia, so none occurs in
$\operatorname{End}\sigma$ of dimension four. The invariant
space of $\operatorname{End}\tau$ therefore has dimension one,
as asserted. By \eqref{projection} and \eqref{swanind},
\[
 n=\operatorname{sw}_D(\tau)
   =\operatorname{sw}_k(U\otimes R)-8j
\]
is odd.

The positive breaks of $\operatorname{End}\sigma$ have
denominators prime to five. Indeed its image is the projective
image of $\sigma$, of order prime to five. By the classification
in Lemma~\ref{binary} it is $A_4$, $S_4$, or preserves a pair
of lines. In the last case its diagonal subgroup is cyclic
and wild inertia contains an element interchanging the lines
by irreducibility. Conjugation by this element inverts the
diagonal subgroup. Thus all squares of the diagonal subgroup
belong to the wild two-group by normality, proving the claim.
The upper indices are therefore rational with the asserted
denominators by the integral defining $\psi^{-1}$.

It follows that the positive breaks of $\operatorname{End}\tau$
are exactly those of $\operatorname{End}\sigma$ together with
$c$. Indeed these come from the two scalar lines tensored with
the other factor, and the unequal-break rule gives no others.
There are at most two from $\operatorname{End}\sigma$, since the
commutant of a semisimple binary representation has dimension
one, two or four. Neither endpoint for $\operatorname{End}\tau$
can be $c$, by \eqref{endjump}. The term of denominator five
would have coefficient $1$, $8$ or $9$, impossible as $n$ is
an integer. Hence there are exactly two breaks $a,b$ of
$\operatorname{End}\sigma$ and
\[
                   a<c<b,\qquad n=8b+a.
\]
Between them $\sigma$ splits on a ramification group into two
distinct characters. The lines are permuted transitively by
$P_D$ and preserved as a pair by $W_D$. Thus
$\sigma=\Ind_{W_E}^{W_D}\xi$ for a totally ramified quadratic
extension $E/D$ and a character $\xi$. Its quadratic character
has break $a$. Indeed the two diagonal endomorphisms give
the full commutant between the two breaks and their sum space
is the permutation module on the two lines.

Apply \eqref{swanind} once more to $\tau$. The module
$\xi\otimes R|_{W_E}$ is irreducible on wild inertia as proved
above for the full image $V$, and has odd Swan exponent $n-4a$,
since $a$ is the integral lower break of a ramified quadratic.
Its endomorphisms have just one positive break $2c-a$. Indeed
the upper groups strictly above $a$ lie in $W_E$ and their
indices change by $x\mapsto2x-a$ by \eqref{herb9}.
Therefore \eqref{endjump} gives
\[
                      8b-3a=n-4a=5(2c-a).
\]
This gives $4b+a=5c=t$ as claimed. The remaining inequality
follows from $a<c=\psi(c_0)$ and $c_0<2e$.
\end{proof}

\begin{thm}\label{nine}
Every weak match $B,T$ of Lemma~\ref{ratlocal} of total rank at
most nine agrees at every place. At places above $3$ and for
total rank six through nine this assumes Hypothesis $(\mathrm{Gan}_3)$ of
\S\ref{gan3sec}.
\end{thm}
The hypothesis enters only through Theorem~\ref{morelocal}, used at
odd places in Lemma~\ref{eightresidual}. The dyadic argument below
does not use it.

\begin{proof}
Suppose otherwise. Lemma~\ref{eightresidual} leaves a discrepancy
over a dyadic field $k$ of odd residue degree. After cancellation
it is $U$ versus $U\lambda$, with $U$ as in
Lemma~\ref{binarybreak} and $\lambda$ unramified quadratic.
There is a twisting representation $R$ as in that lemma. Indeed
$U\otimes R$ has no inertia invariants and its dimension is
even, so odd Artin exponent gives odd Swan exponent.
Thus \eqref{arithmeticfive} holds.

The conclusion \eqref{arithmeticfive} must hold afresh after
any tower of cyclic local extensions over which the same residual
description persists. Globalize the steps and restrict the weak
match as in Lemma~\ref{ratlocal}, including the factorization of
all source algebras. The rank stays the same. The common blocks
still cancel. If $U$ stays irreducible on wild inertia and
$\lambda$ stays nontrivial, the restricted modules remain
different since a wild intertwiner must be scalar. The proof
of Lemma~\ref{eightresidual} supplies a new twist with odd conductor exponent,
without requiring the previous twisting representation to stay primitive. Lemma~\ref{binarybreak}
holds for any presentation of the residual module as an induction
from a quartic algebra, so it applies to the restricted presentation
rather than to one handed back by Lemma~\ref{eightresidual}. We may use
the original inducing field after compositum whenever the
restricted induction is still from a quartic with $S_4$ closure.

Consider the open interval
\[
     \left(\psi^{-1}(a),\,\min\{\psi^{-1}(b),2e\}\right).
\]
It is nonempty by \eqref{arithmeticfive}. Choose inside it a
nonempty open subinterval avoiding $d_0$ and every positive
break of $\operatorname{End}U$, a finite set. Let the cardinality
of the residue field be $q$. Make an unramified extension of
arbitrarily large odd degree $\ell$ prime to three, then adjoin an $m$-th
root of a uniformizer for $m=q^\ell-1$. The second extension
is totally ramified of degree $m$ by Eisenstein and cyclic since
all $m$-th roots of unity are present by simple-root lifting
from the residue field. This tower does not change wild inertia,
and the odd residue degree keeps $\lambda$ nontrivial. The
$S_4$ closure remains full. Indeed $m$ is prime to $6$ since $q^\ell$
is two to an odd power, so the tower is Galois of odd order $\ell m$
prime to three. Its intersection with the $S_4$ closure is Galois with
group a common quotient of $S_4$ and a group of order prime to $6$,
hence trivial. Thus the quartic remains totally ramified,
with binary module the restriction of $\sigma$ by the coset
formula.

All positive breaks in use and $e$ are multiplied by $m$. For
the binary module this follows because the induced extension
on $D$ is tame of ramification index $m$, by the unramified
first step and coprimality of $m$ with four. The new quartic
function is $x\mapsto m\psi(x/m)$ by \eqref{herb9}.
Use the same letters for the new data. We have therefore made
the chosen subinterval longer than ten while retaining all
its exclusions. On this subinterval $\psi$ is affine with
integral constant term and slope one or four by
\eqref{quarticpsi}. Choose an odd integer $y$ in it such that
\begin{equation}\label{modfive}
                   8b-4\psi(y)+a\equiv0\pmod5.
\end{equation}
Indeed $8b+a$ is integral by the proof of Lemma~\ref{binarybreak},
the two possible slopes are units modulo five, and an odd
solution occurs in each interval of length greater than ten.

Take
\[
       k'=k\big(\sqrt{1+\varpi^{2e-y}}\big),
       \qquad D'=Dk'
\]
with $\varpi$ a uniformizer of $k$. This is a ramified quadratic
over $k$ of break $y$. In fact for $i=(2e-y-1)/2$ the element
$(\sqrt{1+\varpi^{2e-y}}-1)/\varpi^i$ has Eisenstein polynomial
$X^2+2\varpi^{-i}X-\varpi$. It is a uniformizer and its
difference from its conjugate has valuation $2e-2i=y+1$
upstairs. This computes the lower break since the uniformizer
generates the integer ring, also directly by expansion with
residue representatives from $k$. The upper break is the same.

The quadratic character on $P_k$ cannot be a self-twist of
$U|_{P_k}$. Otherwise a line with this character in
$\operatorname{End}U$ would force a break at $y$, excluded by
the subinterval. Since $P_{k'}$ is its kernel, restriction of
$U$ to $P_{k'}$ is irreducible. Indeed its endomorphism dimension
there is the sum of the multiplicities of the trivial character
and this character in $\operatorname{End}U|_{P_k}$, hence one.
The $S_4$ closure remains full because its unique quadratic
subfield is unramified. Since $k'/k$ is totally ramified,
$\lambda$ remains nontrivial. Thus the discrepancy persists
with the binary module restricted to $D'$.

The extension $D'/D$
is quadratic of break $z=\psi(y)$. For $y>d_0$ the group
$G_k^y$ already fixes $D$, so this follows from \eqref{herb9}.
For $y<d_0$, the group just above $y$ still maps onto the Klein
four acting regularly on the embeddings of $D$. We can therefore
multiply an element of $G_k^y$ nontrivial in the quadratic
quotient by an element just above $y$ so that the product fixes
$D$, without changing its quadratic character. This proves the
claim in the second case as well.

By construction $a<z<b$. The two positive breaks after restriction
of $\operatorname{End}\sigma$ to $D'$ are
\[
                        a'=a,\qquad b'=2b-z .
\]
For the first break summand, $G_D^z$ acts trivially and
surjects onto $\Gal(D'/D)$. Thus intersecting $G_D^a$ with
$W_{D'}$ preserves its entire action there, and the index
stays $a$. For the second, $G_D^b$ is already contained in
$W_{D'}$ and the new index is $2b-z$ by \eqref{herb9}.
This accounts for both summands. Applying
\eqref{arithmeticfive} over $k'$ gives $5\nmid(4b'+a')$.
Equation~\eqref{modfive} gives the opposite conclusion.
This proves the theorem.
\end{proof}

\section{Base change through cyclic complements and CM fields}\label{cmdescent}
\sectionopening{In this section, we give an analytic criterion for strong base change of binary cusps to nonnormal fields with groups as in \eqref{affgroups} (Theorem~\ref{affcriterion}), prove strong restriction and induction of regular unitary cusps of CM fields (Theorem~\ref{regular} and Corollary~\ref{regdes}), and prove that finite sums of inductions from totally real or CM fields agreeing almost everywhere agree everywhere (Theorems~\ref{cmfull} and~\ref{compos09}).}

\subsection{A cyclic complement and a nonnormal field}\label{affbc}
\sectionopening{In this subsection, for a Galois extension $L/F$ with group as in \eqref{affgroups}, a setting which includes nonnormal prime-degree fields with solvable Galois closure, we give an exact analytic criterion for strong base change of a unitary binary cusp $\pi$ over $F$ to $E=L^H$ when $\pi_L$ is cuspidal (Theorem~\ref{affcriterion}). Along the way we treat reducible $\pi_L$ (Lemma~\ref{affsplit}), construct a binary cusp over $E$ with restriction $\pi_L$ and central character $(\omega_\pi)_E$ (Lemma~\ref{affdet}), and prove strong restriction of the character twists of adjoints of binary cusps for extensions with generalized dihedral Galois closure (Corollary~\ref{dihedral}).}

The criterion below includes all nonnormal prime-degree fields with solvable
Galois closure and separates a choice of determinant from a
choice of sign at the individual places.

Let $L/F$ be Galois and assume
\begin{equation}\label{affgroups}
 G=N\rtimes H,\quad N\ne1\text{ nilpotent},\quad
 H=C_d,\quad d>1,\quad C_N(h)=1\quad(1\ne h\in H).
\end{equation}
Set $K=L^N$, $E=L^H$. Write $\eta$ for a generator of the
characters of $K/F$, so $\eta_E$ generates those of $L/E$.
In the prime-degree case the assertion about closure groups
follows directly. A transitive solvable group on a prime
number $p$ of letters has a minimal normal elementary abelian
subgroup. Its orbits form a partition into sets of equal
size, hence it is transitive by faithfulness. An abelian
transitive subgroup is regular, so has order $p$. The point
stabilizer acts faithfully by conjugation on it, since any
commuting permutation fixing a point fixes all points. Thus
it is a subgroup of $\mathbb F_p^\times$, acting freely off zero.
A nonnormal field requires $p$ odd and nontrivial stabilizer.

Let $\pi$ be a unitary binary cusp over $F$. Restrictions to
$K$ and $L$ are available. By freeness $d\mid|N|-1$, so even $|N|$ implies odd $d$.

\begin{lem}\label{affsplit}
If $\pi_L$ is reducible, strong change to $E$ exists.
\end{lem}
\begin{proof}
If $\pi_K$ is reducible, $\pi$ is induced from a character
of the quadratic subfield of $K/F$ by Theorem~\ref{cycthm}.
Change to $E$ follows from the coset formula and quadratic
induction. If $\pi_K$ is cuspidal and $|N|$ is odd, the
odd-degree cyclic steps from $K$ to $L$, given by a normal series of the
nilpotent group $N$, cannot split a binary cusp, since any self-twist
has square one by the central character. This case therefore
contradicts the hypothesis and does not occur.

Suppose now $|N|$ is even and $\pi_K$ cuspidal. For $1\ne h\in H$
the map $x\mapsto xh(x)^{-1}$ on $N$ is bijective, by freeness.
Thus $G^{\mathrm{ab}}=H$ has odd order. The two characters of
$\pi_L$ form a single orbit with multiplicity by
Proposition~\ref{fib} applied to $L/F$. As $G$ has no quotient
of order two, $\pi_L=2\chi$ with $\chi$ invariant. By
Theorem~\ref{solv}(2) a unitary twist of $\pi$ over $F$ makes
$\chi$ finite. We remove the twist by its norm pullback at the end.

By Lemma~\ref{labels} over the nilpotent extension $L/K$,
with the trivial cusp downstairs and central type $\chi$,
the parameters of $\pi_K$ at good places are those of a finite
irreducible representation $r$ of $\Gamma_K$ scalar on
$\Gamma_L$. This is invariant under $\Gamma_F$ up to equivalence
by invariance of $\pi_K$, Chebotarev \cite[V, Theorem 3.23]{Mil}
in a common finite quotient, and character orthogonality.
For a lift $x$ of a generator of $H$, choose an intertwiner
$T$ for conjugation by $x$. Then $T^d r(x^d)^{-1}$ is scalar.
Rescale $T$ so $T^d=r(x^d)$, giving an extension to $\Gamma_F$.
Its image is finite and solvable, being cyclic over a group
central-by-nilpotent. Lemma~\ref{binary} applies both over $F$
and after restriction to $K$ and $E$. Over $K$ the strong
realization is $\pi_K$ by weak uniqueness. Over $F$ it differs
from $\pi$ by a character of $H$ by Theorem~\ref{cycthm}.
This proves the result.
\end{proof}

Henceforth suppose $\pi_L$ is cuspidal.

\begin{lem}\label{affdet}
There is a unitary binary cusp $b$ over $E$ with
\[
                 b_L=\pi_L,\qquad \omega_b=(\omega_\pi)_E .
\]
\end{lem}
\begin{proof}
Cyclic descent gives the first equality. The discrepancy of
determinants is a character of $H$, by class field theory.
We must show it is a square in $\widehat H$, automatic for
odd $d$. For even $d$ this is equivalent to triviality on the
subgroup $J$ of order two. Put $F'=L^{N\rtimes J}$, $M=L^J$.
Write $\eta'$ for the character cutting out $K/F'$ and
$\epsilon=\eta'_M$ for that of $L/M$. Compare $\pi_{F'}$
and $b_M$ following Goel
\cite[\S3.3, Proposition 3.1, pp.~10--11]{GoelG}; the argument below is
self-contained and does not depend on that preprint.
Both are cuspidal since their further restrictions to $L$ are.

In the action of $N\rtimes J$ on $N$ every element outside $N$
has a unique fixed point and all other cycles of length two.
In fact the nonidentity element $h$ of $J$ has only the identity
fixed and its conjugates by $N$ exhaust $Nh$ by its trivial
centralizer in $N$. Suppose that the determinant discrepancy
over $M$ is $\epsilon$. At a good inert place of $K/F'$ the
Satake matrices $A,B$ of $\pi_{F'}$ and $b_M$ at the base
place and the unique degree-one place above it in $M$ have
conjugate squares by equality over $L$ and opposite determinants.
For each odd $r$,
\[
             |\tr A^r|^2+|\tr B^r|^2=4 .
\]
Indeed unitarity gives $|\tr A^r|^2=2+x^r+x^{-r}$ for the
eigenvalue ratio $x$. After pairing the squares, the ratio
for $B$ is $-x$ up to inversion. This works also with repeated
squares.

For a cusp $a$ and quadratic character $\chi$ write
\[
 R(a,\chi)=
  \frac{L^S(s,a\times a^\vee)}
       {L^S(s,a\times(a^\vee\chi))},
\]
using one set of omitted places and all places above it.
Taking Euler logarithms far to the right gives
\[
 R(\pi_{F'},\eta') R(b_M,\epsilon)
              =\left(\frac{\zeta^S_{F'}(s)}
                               {L^S_{F'}(s,\eta')}\right)^4 .
\]
Only odd powers over inert places contribute. The other places
of $M$ above them have even residue degree and trivial local
$\epsilon$. Neither cusp has the indicated self-twist by
cuspidality over $L$, so Lemma~\ref{pole} gives pole orders
two and four respectively, a contradiction. Thus a twist of
$b$ by a character of $H$ corrects its determinant.
\end{proof}

\begin{cor}\label{dihedral}
For any extension with generalized dihedral Galois closure,
the adjoint of a binary cusp, and every character twist of
that adjoint, admits strong restriction. Here generalized
dihedral means $N\rtimes C_2$ with $N$ abelian and the
involution acting by inversion.
\end{cor}
\begin{proof}
First recall that the adjoint is strongly automorphic.
We give the comparison with our parameter convention. A
nontrivial self-twist of a binary cusp is quadratic. In that
case write the cusp as a quadratic induction of $\chi$ by
Theorem~\ref{cycthm}. The adjoint is the quadratic character
plus induction of $\chi/\chi^s$, where $s$ is the nonidentity
automorphism. This follows at each place by taking endomorphisms
of the two character lines and removing scalars. For a sum of
two characters the adjoint has the trivial character and both
ratios. In the other cuspidal case use Gelbart--Jacquet
\cite[Theorem 9.3, p.~534, Definition 3.1.3, p.~485]{GJ}.

Their lift is a cusp of trivial central character with all
character-twisted standard and epsilon factors given by those
of the twisted endomorphism pair divided by those of the
twisted scalar line. These are the factors of the prescribed
adjoint by local pair compatibility
\cite[\S\S2.1, 2.4]{Car}, \cite[\S3.2]{Cog},
\cite[Theorems 2, 3, 5, 6, pp.~403--406, 408]{Kn}.

At finite places, twists by characters identify the
parameters here. The adjoint of the original binary parameter has
tempered block exponents of absolute value below $1/2$.
This is immediate for a tempered binary parameter. Otherwise it
is a sum with exponents $0,2x,-2x$ and trivial unitary parts,
since the two original characters of exponents $x,-x$ have the
same unitary part by unitarity. The factor for the positive
pole $2|x|$ in the standard function of this adjoint must occur
also in that of the unitary lift, so $2|x|<1/2$.
The telescoping, block recovery and local converse argument
of Theorem~\ref{tamelocal} with $h=1$ now applies. At infinity
the character twists determine the shifts, as in
Theorem~\ref{upgradeT}. For a real place the additional complex
comparison there is available over $F(i)$. Indeed over that
field the lift and the adjoint of the restricted binary parameter agree
at good places and hence as sums by Lemma~\ref{pole}, and the
complex comparison uses only character twists. This proves
the claimed strong interpretation.

Take now $|N|$ odd with $E$ fixed by the reflection.
In the nonsplit cuspidal case of Lemma~\ref{affdet} the desired
binary parameter $A$ over $E$ and that of $b$, say $B$, have
equal determinants and become equal over $L$. For every element
$g$ of the local parameter group its square belongs to the
group over $L$, including when there is a monodromy factor.
Thus
\[
 \tr(\operatorname{Ad}A)(g)
   =1+\frac{\tr A(g^2)}{\det A(g)}
   =1+\frac{\tr B(g^2)}{\det B(g)}
   =\tr(\operatorname{Ad}B)(g).
\]

Traces distinguish these semisimple modules. Indeed for any
finite list of pairwise distinct simple complex modules of
finite dimensions $r_i$, take $r_i$ copies of each and the
vector whose entries there form a basis. Its translates span
the sum. Otherwise a nonzero map to a simple constituent killing
that span would give a nontrivial scalar relation on one basis
by Schur's lemma. Thus linear combinations of group elements
realize arbitrary simultaneous matrices on the simple modules,
so their traces are independent. This proves strong adjoint
change. The split case followed already from quadratic induction.

For a general intermediate field, a subgroup of $N$ is normal
and gives solvable Galois change. Otherwise quotient by the
intersection of its subgroup with $N$, normal by inversion,
leaving a reflection subgroup. Adjoin the Sylow two-subgroup of
the rotations to this reflection. Its fixed field is reached by
the odd case just proved, quotienting by that Sylow subgroup,
or is $F$ itself. The remaining inclusion is under a two-group
and is a tower of cyclic steps. Twists restrict by the norm.
\end{proof}

\begin{lem}\label{affglue}
Take the cusp $b$ of Lemma~\ref{affdet}. For one representative
$\lambda$ of each $H$-orbit on $\Irr(N)\setminus\{\one\}$ put
\begin{equation}\label{virtualbinary}
 \Xi=\sum_{[\lambda]}(\dim\lambda)
                 \ind_{K/F}(\pi_K\otimes\lambda),\qquad
 P=\ind_{E/F} b-\Xi .
\end{equation}
The first sum has a strong realization by a unitary sum of cusps
of ranks at least two. There is a family $C$ of binary parameters
over $F$ with $\res_{K/F}C=\pi_K$ and $\det C=\omega_\pi$.

Outside finitely many exceptional dyadic places $P_v=C_v$ and
$\res_{E/F}C$ agrees with $b$ there. At an exceptional place
$A=\pi_v$ has projective image $A_4$, and, writing $\delta$ for
a character of order three of its abelianization, one has
\begin{equation}\label{dyadicvirtual}
                C_v=A,\qquad P_v=A\delta+A\delta^{-1}-A .
\end{equation}
This case requires $|N|$ even and $3\mid d$. At every place
$C_v$ and $P_v$ have equal standard $L$- and epsilon factors
after any character twist, and so do their duals.
Any family with the two restrictions $\pi_K,b$ must equal $P$.
\end{lem}
\begin{proof}
We first investigate the restrictions. A local decomposition
subgroup is conjugate to $U\rtimes J$ with $U\subset N$,
$J\subset H$.

Indeed take a lift of a generator $h$ of its image $J$.
When $h\ne1$ every element of $Nh$ is conjugate by $N$ to
$h$ by \eqref{affgroups}. After such a conjugation take $U$
to be the intersection with $N$. On the embeddings indexed
by $N$, only the orbit of the identity can have nontrivial
stabilizers. In fact every element $uh$ with $u\in U$,
$1\ne h\in J$ is conjugate to $h$ already by $U$, by counting
conjugates, so its only fixed point lies in $U$.

Take inverse images in the local parameter group, writing
$\mathcal D$ for the whole group, $\mathcal T$ for the kernel
of its projection to $U\rtimes J$, and $\mathcal U,\mathcal J$
for the preimages of $U,J$. Use the full Weil group, with
$\SL_2$ at a finite place. Write $A=\pi_v$ in parameter
notation and let $B$ be the parameter of $b$ at the place
with subgroup $\mathcal J$. On $\mathcal T$ the two agree,
say with $T$. We need a module with restrictions $A|_{\mathcal U}$
and $B$. At all other orbits of the embeddings of $E$, agreement
on $\mathcal T$ suffices by the preceding observation and the
known equality over $L$. All places of $K$ impose the indicated
restriction to $\mathcal U$ by normality and the fact that
$\pi_K$ is restricted from $F$.
For $J=1$ take $A$, and for $U=1$ take $B$.

If $T$ is irreducible, $B$ differs from $A|_{\mathcal J}$
by a character of $J$ by Schur's lemma. Inflate that character
through the projection to $J$ and twist $A$. If $T$ consists
of two distinct characters, $U$ preserves both lines in $A$.
Indeed the permutation action gives a $J$-invariant map from
$U$ to $C_2$. It is trivial since $x\mapsto xh(x)^{-1}$ maps
$U$ onto itself for each $1\ne h\in J$. The action of $J$ on the two types is determined
by conjugation, hence the same for $A$ and $B$.

If the lines are preserved, adjust each independently by a
character of $J$. If they are interchanged, over the stabilizer
$J_0$ of one line the two actions on that line differ by a
character of $J_0$. Extend it to $J$ by taking a root on a
generator and twist $A$. The restriction to $\mathcal J$
agrees with $B$ since both are induced from that line.

It remains that $T$ is scalar. If $\mathcal U$ acts by scalars
in $A$, its scalar character is invariant and extends to
$\mathcal D$ by choosing the value on a lift of a generator
of $J$ with the prescribed power. Divide $B$ by this extension,
inflate the resulting $J$-module and restore the character.
Otherwise consider the nontrivial projective image $V$ of
$U$. Every nonidentity member of $J$ acts freely off the
identity on any equivariant quotient of $U$. Indeed for such
an element $h$, on any invariant subgroup the map
$x\mapsto xh(x)^{-1}$ is bijective by freeness. Its induced
map on a quotient is surjective and hence bijective as well.

If $V$ is cyclic, its normalizer preserves the pair of
eigenlines, hence acts on it only by identity or inversion.
We conclude $J=C_2$ with the nonidentity element interchanging
the lines. On $\mathcal J$ the module $A$ is therefore the
sum of the two distinct extensions of the scalar character of
$\mathcal T$, since a lift of this element has trace zero.
Equality of determinants forces $B$ to use both extensions
as well. Thus $A$ works.

If $V$ is noncyclic, its center is nontrivial by nilpotence.
A central element of order greater than two would force $V$
into the diagonal torus in its eigenbasis, impossible. Thus
the center has exponent two, and cannot have order two by the
free $J$-action. Two independent central involutions have
projective centralizer precisely the Klein four group by the
calculation in Lemma~\ref{binary}. Hence $V$ is that group,
$J=C_3$ permutes its nonidentity elements transitively and
the projective image of $A$ is $A_4$. Indeed the image of a
generator of $J$ has order three since $\mathcal T$ acts by
scalars, and $V\rtimes C_3$ with this action is $A_4$.

The place must be dyadic. At infinity no such finite quotient
exists, and at a finite place the projective wild image must
be $V$, since $A_4$ has no nontrivial cyclic normal subgroup
and the quotient by inertia is cyclic. Let $\delta$ be a
generator of $\widehat J$, inflated to $\mathcal D$.
On $\mathcal J$, $A$ is the sum of two distinct extensions
of the scalar character on $\mathcal T$, its projective
generator having order three. Write these as
$\chi\delta,\chi\delta^{-1}$ using the third extension $\chi$.
Then $B$ has determinant $\chi^2$ and the same scalar restriction.
It is either $A|_{\mathcal J}$ or $2\chi$. In the latter case
call the place exceptional. In both cases put $C_v=A$.
There are finitely many exceptional places since all ramify
in $L$.

These constructions preserve continuity and the algebraic
$\SL_2$ action, since all subgroup indices are finite and the
connected factor lies in $\mathcal T$. Frobenius semisimplicity
is inherited from a power. The determinant equals that of $A$
on both generating subgroups, hence everywhere, and inertia
is trivial at almost all places already by equality on
$\mathcal T$.

For \eqref{virtualbinary}, each nonidentity $h\in H$ fixes
only the identity conjugacy class of $N$. If $hxh^{-1}$
is conjugate to $x$ by $u\in N$, then $x$ centralizes
$u^{-1}h$, conjugate to $h$ by $N$. Thus $x=1$. Equivalently
$h$ fixes just the trivial irreducible character. Indeed it
has the same trace on class functions in the class indicator
basis and in the character basis. For the latter basis,
orthogonality suffices together with the equality of the
number of characters and classes. The center of the group
algebra has a basis of class sums and embeds by scalar actions
into one copy of $\C$ for each simple, since its action on
the regular module is faithful. This gives the other dimension
inequality. Therefore
\[
  \C[G/H]=\one+\sum_{[\lambda]}(\dim\lambda)\Ind_N^G\lambda .
\]
On $N$ both sides are regular, while off $N$ their traces
are one. If the two restrictions are realized by a family,
tensoring with it and applying the projection formula gives
\eqref{virtualbinary} with that family equal to $P$.
In particular $P_v=C_v$ at the nonexceptional places.
This computation also proves $\res_{K/F}P=\pi_K$, either
locally by the coset formula or by restriction of the
permutation identity and $b_L=\pi_L$.

At an exceptional place compute $P_v-A$ by replacing $B$
by $A|_{\mathcal J}$ in the induction and taking the difference.
Only the orbit with stabilizer $J$ changes. On $\mathcal U$
the difference has trace zero, since the two entries agree on
$\mathcal T$ and nonidentity elements of $U$ fix no embeddings.
Off $\mathcal U$ each element fixes one embedding and is
conjugate to an element $g\in\mathcal J$ projecting nontrivially
to $J$. The trace difference there is
\[
       2\chi(g)-\tr A(g)=3\chi(g)
       =\tr A(g)\big(\delta(g)+\delta^{-1}(g)-2\big).
\]
This proves \eqref{dyadicvirtual} by character independence.
It also shows why a family with the two restrictions cannot
exist in the exceptional case. The restriction of $A$ to wild
inertia is irreducible, as a finite reducible binary image
would be diagonalizable with cyclic projective image.
Therefore $A,A\delta,A\delta^{-1}$ are pairwise distinct by
Schur's lemma, since $\delta$ is tame.

For any local character twist of $A$, including the complex
norm powers, the resulting module $V'$ is still irreducible
on wild inertia. Its $\SL_2$ acts trivially. All three twisted
$L$-factors are one by the absence of inertia invariants.
Apply Deligne--Henniart \cite[Theorem~4.6 and Lemma~4.7]{DH} to
$V'$ and the virtual module $\delta+\delta^{-1}-2$.
The former has no tame constituent and positive break. The
latter has dimension zero, determinant one and largest break
at most zero, strictly less than half that of $V'$. The
epsilon factor of the tensor product is thus one. The same
argument applies to the dual. This proves the asserted factor
identities.

Each irreducible of $N$ is induced from a character of a subgroup.
Apply the $p$-group proof in Lemma~\ref{brauer} to the Sylow
factors and tensor. Irreducibles of a direct product are such
tensors, as seen by taking an isotypic component for one factor
and its multiplicity space for the others. Every intermediate
inclusion for $L/K$ is a tower of cyclic steps by
\S\ref{orbits}. For the inducing subgroup with fixed field $D$,
first restrict $\pi_K$ to $D$, twist by that character and
induce to $K$. This gives the required strong product.

Over $L$ the result is a sum of copies of $\pi_L$, by the
parameter identity and uniqueness. Thus no character constituent
occurs over $K$.
\end{proof}

The sum $\Xi$ in \eqref{virtualbinary} is an actual unitary
sum over $F$ by cyclic transfer. It too has no rank-one
constituents, as its strong restriction to $L$ has only binary
ones. For a unitary Hecke character $\chi$ over $F$ put
\[
 D_\chi(s)=\Lambda_F(s,\Xi\chi),\qquad
 Q_\chi(s)=\frac{\Lambda_E(s,b\chi_E)}{D_\chi(s)} .
\]
The completions are as in Proposition~\ref{completed}.

\begin{thm}\label{affcriterion}
Under \eqref{affgroups} with $\pi_L$ cuspidal, the following
are equivalent.
\begin{enumerate}
\item The strong change of $\pi$ to $E$ exists.
\item There is a unitary character $\xi$ of $F$ and a finite
list of triples $(\mathfrak p_i,\alpha_i,m_i)$ of finite primes,
nonzero complex numbers and positive integers, respectively,
such that for every unitary character $\omega$ unramified at
all finite places and every $s\in\C$,
\begin{equation}\label{divisorcrit}
 \big(\ord_s D_{\xi\omega}
       -\ord_s\Lambda_E(b(\xi\omega)_E)\big)_+
 \ \le\ \sum_i m_i\,
   \one_{\{\omega_{\mathfrak p_i}(\varpi_i)
                   (\Nm\mathfrak p_i)^{-s}=\alpha_i\}}.
\end{equation}
\item For some $j$ with $\eta^{2j}=1$ and every $\epsilon>0$ one has
\begin{equation}\label{tracecrit}
 \sum_{q_v\le Y}\frac{
         |\tr C_v(\Phi_v)-\eta_v(\varpi_v)^j
                                    \tr\pi_v(\Phi_v)|}{\sqrt{q_v}}
                    \ll_\epsilon Y^\epsilon
\end{equation}
outside a fixed finite set of places.
\end{enumerate}
In particular for $F=\Q$ it suffices that $Q_\xi$ have only
finitely many poles for a single unitary twist.
\end{thm}

\begin{proof}
If strong change exists it is cuspidal since $\pi_L$ is.
Its restriction to $L$ coincides with that of $b$, so a twist
by $\eta_E^j$ gives $b$ by Theorem~\ref{cycthm}. Thus
$P=\pi\eta^j$ by Lemma~\ref{affglue}. Since this is an actual
family, there are no exceptional places and $C=P$. Equality of determinants
gives $\eta^{2j}=1$. Every $Q_\chi$
is the entire completion of $\pi\eta^j\chi$ by
\eqref{virtualbinary} and the induction formula for local factors.
Thus the other conditions hold, with the empty list in
\eqref{divisorcrit}.

We first note that any weak isobaric realization $C'$ of $C$
suffices. Its cyclic change to $K$ is $\pi_K$ by uniqueness,
so $C'$ is cuspidal and equals $\pi\eta^j$ for some $j$.
Moreover the actual sum $C'+\Xi$ weakly realizes $\ind_{E/F}b$.
By the binary twists in the proof of Theorem~\ref{morelocal},
the multiplicity of every irreducible binary Weil module in
the underlying Weil representations agrees on both sides at
every finite place. Indeed one tensors with the dual of the Weil module in question, using the
telescoping argument of Theorem~\ref{tamelocal}. At any exceptional
place cancel $\Xi$ in this comparison. The multiplicity of
$A$ in $C'_v$ would be $-1$ by \eqref{dyadicvirtual}, impossible.
Thus $P=C$ everywhere.

Now apply Lemma~\ref{ratlocal} to $C'+\Xi$ and $\ind_{E/F}b$.
At infinity cancel $\Xi$ in the parameter equality. At finite
places cancel its factors and those of its dual in every
character twist, including epsilon factors. The remaining
comparison is between the rank-two parameters of $C'$ and
$C$. The strict exponent bound for $C$ follows by its restriction
to $K$, which preserves the real exponents of each tempered
block. Hence the argument with character twists in the proof of
Theorem~\ref{tamelocal} with $h=1$ proves $C=C'$. Untwisting
$b$ gives strong change.

Suppose \eqref{divisorcrit} holds. Form the restricted product
of the representations with parameters $C$, and twist it by
$\xi$. It is irreducible admissible by \cite[\S1, pp.~159--160]{CPS}, \cite{Flath}
and has central character $\omega_\pi\xi^2$. It is generic.
At infinity $C_v$ equals a component of $\pi$ or of $b$,
since the decomposition group there has order at most two
and hence $U$ or $J$ is trivial. Cuspidal components have Whittaker
models \cite[\S1, discussion following Theorem 1.2,
pp.~7--8]{Cog}.

At a finite place any infinite-dimensional irreducible admissible
representation of $\GL_2$ is generic: it has a Kirillov model, hence a
Whittaker model \cite[\S2, Theorems 2.13 and 2.14(i)]{WJL09}. A
finite-dimensional smooth irreducible factors through the
determinant, since the common stabilizer of a basis is open
and its normal kernel therefore contains both full elementary
unipotent subgroups by conjugation. A determinant character has
parameter $\chi_v\nr{1/2}+\chi_v\nr{-1/2}$. Indeed for the
trivial character take the spherical constituent containing
the constants in unnormalized induction from the trivial
character, then twist. This parameter would remain of the same
form over $K$, impossible for the local component of the cusp
$\pi_K$.

All unitary twists of our product have standard functions
$Q_{\xi\omega}$ by the factor identities of Lemma~\ref{affglue}.
They and their duals converge absolutely far to the right
and continue meromorphically. Their functional equations have
the correct local epsilon products by the same lemma and
the product of induction constants in Lemma~\ref{ratlocal}.
Each numerator and denominator is entire of finite order by
\cite[\S3.1, pp.~7--8]{HT}, translating by imaginary powers
and removing conductor powers. For $\omega$ unramified at
all finite places, \eqref{divisorcrit} makes
\[
 Q_{\xi\omega}(s)
   \prod_i\left(1-\frac{\omega_{\mathfrak p_i}(\varpi_i)}
                             {\alpha_i(\Nm\mathfrak p_i)^s}
           \right)^{m_i}
\]
entire of finite order. Indeed each vanishing factor has
simple zeros before taking its indicated power. For the order,
an entire quotient of two entire functions of finite order
has finite order. On large circles about a point where the
denominator is nonzero, the mean of the positive logarithm of
its reciprocal is at most the mean of its positive logarithm
plus a fixed constant, by the mean inequality. Thus the mean
of the positive logarithm of the quotient is bounded by a
power of the radius. The Poisson bound on the concentric disk
of half the radius gives the required order.

Expand the finite product over ideal divisors of
$\prod_i\mathfrak p_i^{m_i}$. It has constant term one and is
of the twisted Dirichlet polynomial form of Booker and
Krishnamurthy \cite[Theorem 1.1, pp.~1--2]{BKconv}, absorbing
the factors $\Nm(\mathfrak c)^{1/2}$ into the coefficient
normalization. The dual twisted functions have the same form, with the
triples $(\mathfrak p_i,(\alpha_i\Nm\mathfrak p_i)^{-1},m_i)$, by the
functional equation. Their converse theorem therefore gives automorphy;
\cite[Theorem 1.1]{BKconv} allows restricted poles among unramified twists.
After removing $\xi$, its cuspidal support gives a weak isobaric
realization by \cite[\S12, proof of Theorem 4, pp.~204--205]{CPS}.
Indeed at spherical places the inducing multisets give precisely
the parameters of the spherical constituent. This suffices as
proved above. Over $\Q$ every character unramified at all finite
places is an imaginary norm power. This follows by scaling
ideles to finite units and using $-1\in\Q^\times$. For each
pole $\rho$ of $Q_\xi$ take a triple at any fixed rational prime
$p$ with $\alpha=p^{-\rho}$ and $m$ the order of the pole.
The translates then satisfy \eqref{divisorcrit}.

Finally suppose \eqref{tracecrit} holds. The eigenvalues of
$C_v$ and of $\pi_v\eta_v^j$ are bounded by $M_v=q_v^{1/2-\delta}$
at good places for some fixed $\delta>0$, by applying the
standard bound \cite[(3.2)--(3.3)]{HT} over $K$ and taking
roots. Their determinants coincide since $\eta^{2j}=1$. Let $\Delta_m$ be the trace difference at the $m$-th
power. The common determinant gives
\[
            |\Delta_m|\le m^2 M_v^{m-1}|\Delta_1| .
\]

Indeed the generating series $\sum_{m\ge1}\Delta_m z^m$
is
\[
        \frac{\Delta_1 z(1-d_v z^2)}
        {\det(1-z C_v(\Phi_v))\det(1-z(\pi_v\eta_v^j)(\Phi_v))}
\]
by logarithmic differentiation, with $d_v$ the common
determinant on Frobenius. The quotient of $1-d_v z^2$
by the second polynomial has constant one and coefficients
the traces of the positive powers of that second matrix,
bounded by $2M_v^i$ in degree $i$. The inverse first polynomial
has coefficients bounded by $(i+1)M_v^i$. Convolution gives the
asserted bound, as $m+\sum_{i\le m-2}2(i+1)=m^2$. Hence the sum of
$|\Delta_m|/(m q_v^{m/2})$ over $m\ge1$ is bounded by a
constant times $|\Delta_1|/\sqrt{q_v}$. Use
Theorem~\ref{sparse} for $\ind_{E/F}b$ and $\Xi+\pi\eta^j$.
Outside the omitted places, including the exceptional
ones, the trace differences of this pair are exactly those
just bounded. Thus \eqref{tracecrit} proves weak equality, and we
have already shown that this suffices.
\end{proof}

\topic{The pole condition and its limitation}
For fixed $\chi$ and $s$ put
\[
 d_0=\ord_s D_\chi,\quad
 z_j=\ord_s\Lambda_E(b(\chi\eta^j)_E),\quad
 z=\ord_s\Lambda_K(\pi_K\chi_K).
\]
They are nonnegative integers. Each summand defining $\Xi$
is induced from $K$, so $D_{\chi\eta^j}=D_\chi$. By
\eqref{virtualbinary}, the product of the $d$ quotients is the
completion over $K$ since $\res_{K/F}P=\pi_K$ and the regular
representation of $H$ is the sum of the $\eta^j$. Thus
\[
                   \sum_{j=0}^{d-1} z_j=d d_0+z .
\]

A pole of $Q_\chi$ forces $d_0\ge1$ and some companion
$z_j\ge d_0+1\ge2$. For $d=2$ it forces
$z_1-z_0=2(d_0-z_0)+z$. Over $\Q$, for instance, it suffices
for one fixed $\chi$ that there be only finitely many locations
where the denominator vanishes and a companion has a multiple
zero.

There is a precise limitation to an argument just by positivity
on subgroups. In the dihedral case $N=C_p$ with $p$ an odd
prime take a nontrivial character $\lambda$ of $N$. The
virtual character
\[
                    -\one+\eta+\Ind_N^G\lambda
\]
has negative trivial coefficient. On $N$ it is
$\lambda+\lambda^{-1}$, on each reflection subgroup twice the
sign, hence effective on every proper subgroup. Its inner
product with any character induced from a proper subgroup
is therefore nonnegative. This agrees with the numerical
possibility $d_0=1$, $z_0=0$, $z_1=2$, $z=0$ in the preceding
identity. It gives no example of actual zeros with that pattern.
The missing assertion is that the quotient poles satisfy
\eqref{divisorcrit}, or equivalently that the discrepancy satisfies
\eqref{tracecrit} for one of the permitted choices.

\subsection{Regular descent and auxiliary CM fields}\label{cmtests}
\sectionopening{In this subsection, for an inclusion $K/F$ of CM fields inside a solvable Galois CM extension of $F$, we prove that restriction and induction of unitary cusps satisfying \eqref{regcm} exist strongly when the attached Galois representations over that extension are irreducible (Theorem~\ref{regular}), and describe descents in this regular case (Corollary~\ref{regdes}). We also prove that two finite sums of inductions of unitary cusps whose sources of rank greater than one are totally real or CM agree everywhere once they agree at almost all finite places, with no solvability assumption (Theorem~\ref{cmfull}), together with a version for restrictions of such inductions (Corollary~\ref{mixed}).}

Here there is an all-rank argument. We give details because
the normal closure needed for an auxiliary induction can be much
smaller than the one needed to cover the original extension.
We use regular descent and twists by characters following Goel
\cite[\S\S2--3 and 6, especially Proposition 3.1, Corollary 3.2
and Lemmas 6.2--6.3]{Goel}. We prove the version we need, including
a comparison for a given induction from \emph{arbitrary} CM source
fields. Only the auxiliary normal closures in that comparison
require solvability.

A CM field is a totally imaginary quadratic extension of a totally
real field. Complex conjugation on one induces the same involution
for every embedding, as the only nonidentity automorphism over
its totally real subfield. Thus a compositum of CM and totally
real fields containing a CM field is CM. Indeed on all the generators
conjugation acts independently of the embedding and the fixed field
is totally real. Further, a subfield of a CM field is totally real
or CM. To see stability under conjugation pass to the normal
closure, still CM by the compositum assertion. Its conjugation is
central by independence of embedding, so preserves every subfield.
The restriction is trivial exactly in the totally real case.

Over a CM field, write the complex parameters at an embedding
as characters $z^a\bar z^b$, meaning
$(z/|z|)^{a-b}|z|_\C^{(a+b)/2}$ with $a-b\in\Z$.
The first exponents at the conjugate embedding are the second
ones. For $t\in\R$ impose on the combined
infinite parameters of a unitary sum or family the condition
\begin{equation}\label{regcm}
      \text{at every embedding the first exponents plus $t$
      are distinct integers.}
\end{equation}
For each rank-$m$ cusp $a_0$ in such a sum, apply
Harris--Lan--Taylor--Thorne \cite[Theorem A, p.~1]{HLTT}
to $a_0\nr{t+(m-1)/2}$. Its infinitesimal character is regular
algebraic. Indeed the two lists of exponents at a complex place
are the two infinitesimal characters of normalized principal
series in the Harish-Chandra parametrization
\cite[\S2.3, pp.~12--14]{BG}.
Subtracting
$((m+1-2i)/2)_{1\le i\le m}$ from each decreasing shifted list
gives a dominant integral weight, since successive gaps are at
least one. The theorem applies over a CM field without a
self-duality condition. Fix a prime $\ell$ and a field
isomorphism $\iota:\ol\Q_\ell\to\C$. Denote the resulting
continuous semisimple representation by $r_t(a_0)$, suppressing
$\ell,\iota$. Its geometric Frobenius polynomials at almost all
places correspond to the parameters of $a_0\nr{t}$, since the
theorem inserts a further twist $(1-m)/2$. At every $u\nmid\ell$ the semisimplified Weil representation
of $r_t(a_0)$ at $u$ is the underlying Weil representation of the
same local parameter. No monodromy assertion is needed. This is
Varma's theorem \cite[Theorem 1 and (1.1)]{Varma} when the field,
$\ell$ and the rank satisfy his standing assumptions. Below,
Varma's theorem means the general statement, deduced after the
next paragraph.

We take sums of these attachments. Good polynomials determine
the representation up to isomorphism by Chebotarev and trace
comparison, whose algebraic proof is given in
\S\ref{geometric} below. Restriction to a finite-index subgroup
preserves semisimplicity by the argument there. So does induction.
Indeed on a normal core the induction is a sum of conjugate
restrictions and one can average a projection over the finite
quotient. Restriction and induction preserve the common shift
$t$ by \eqref{pol}, and twisting by a finite character commutes
with attachment by good comparison. The same applies to
transport by an automorphism of the field, with $\iota$ fixed.
In particular two cusps with isomorphic attachments at the same
$t$ are equal by Lemma~\ref{pole}.

Varma's proof is written under the standing assumptions of \cite{Varma}
(\S2 of the arXiv version, in its notation): the field is $F_0F^+$ with $F_0$ imaginary
quadratic and $F^+$ totally real, the coefficient prime splits
in $F_0$, and the rank exceeds two when $F^+=\Q$. We reduce the general
case to that one. Let $a_0$ have rank $m$ over the CM field $X$, and let
$u\nmid\ell$ have residue characteristic $p$. Choose an imaginary
quadratic field $E$ and a real quadratic field $E'$ in which both
$p$ and $\ell$ split. They exist by the Chinese remainder theorem
and Dirichlet's theorem. Put $X'=XE$. Put $X''=X'E'$ if $X'^+=\Q$,
and $X''=X'$ otherwise. Then $X''$ is CM by the compositum assertion
above. Its complex conjugation is nontrivial on $E$, so
$X''=E\cdot X''^+$ by degrees, and $X''^+\ne\Q$. Each step
$X\subseteq X'\subseteq X''$ is trivial or cyclic of degree two.
Since $p$ splits in $E$ and in $E'$, the place $u$ splits completely
in $X''$. Fix $u''\mid u$. Then $X''_{u''}=X_u$, and the
decomposition groups agree.

By Theorem~\ref{cycthm} the restriction of $a_0$ to $X''$ exists
strongly. It is a sum of cusps $b$. Its component at $u''$ is
$a_{0,u}$, since the local field does not change. Its infinity lists
are those of $a_0$ pulled back, so each $b$ satisfies \eqref{regcm}
with the same $t$. By good comparison
$r_t(a_0)|_{\Gamma_{X''}}\cong\bigoplus_b r_t(b)$. The field $X''$,
the prime $\ell$ and each $b$ of rank at least two satisfy Varma's
assumptions, since $X''^+\ne\Q$. For a constituent of rank one, an
algebraic Hecke character, the assertion is classical, by the
construction of its $\ell$-adic character and local class field theory. Apply his theorem to each $b$ at $u''$.
The local correspondence takes the sum to the direct sum of the
parameters. This gives the assertion for $a_0$ at $u$, with the same
$\ell$ and $\iota$. Each later use of the theorem is at a place prime
to the coefficient prime then in force, so the reduction applies there.

\begin{thm}\label{regular}
Let $K/F$ be an inclusion of CM fields with a finite solvable
Galois overfield $J\supseteq K$ of $F$ which is CM. Consider either restriction
of a unitary cusp from $F$ to $K$ or induction of a unitary cusp
from $K$ to $F$. Impose \eqref{regcm} on the prescribed result
with some common $t$. Over $J$ realize that result by cyclic
transfer of the source and its conjugates. Suppose for some
$\ell,\iota$ that the attachment $r_t$ of each resulting cusp
over $J$ is irreducible. Then the prescribed transfer exists
strongly. Its constituents correspond to the orbits on the
cusps over $J$ under the Galois group of $J$ over $K$ for restriction and over $F$ for induction.
In particular induction here is cuspidal.

At fixed $\ell,\iota$ the irreducibility condition is equivalent
to irreducibility of the attachment of the source. It holds
at a suitable prime if there is a supercuspidal finite component
of the source. In particular
the theorem gives, for extensions as in its hypotheses,
strong induction of characters
satisfying \eqref{regcm} on their combined lists above $F$.
\end{thm}
\begin{proof}
Let $D=K$ for restriction and $D=F$ for induction. Write $T$ for the prescribed family
and $R$ for the result of the same operation on the attachment of the source.
The latter exists since the source lists are sublists of the
prescribed ones at extending or underlying embeddings.
Over $J$ the family $\res_{J/D}T$ is realized by a sum $C$ by
the coset calculation and Theorem~\ref{cycthm}. Its cusps are
distinct by \eqref{regcm}, and
\[
                   R|_{\Gamma_J}=\bigoplus_{b\in C}r_t(b)
\]
up to isomorphism by good comparison. This is a multiplicity-free
sum by irreducibility and weak uniqueness. The action of
$\Gamma_D$ on the types coincides with its action on $C$.
For induction it is transitive. In fact the embeddings of $K$
in $J$ over $F$ form one orbit, and over each embedding the
cusps obtained by solvable Galois restriction form one orbit
under its stabilizer by the first assertion of Proposition~\ref{fib}. Only restriction and induction between $J$ and the embedded copy of $K$ enter here. Both follow by refining the derived series of the solvable Galois group into cyclic steps.

For $J\supset X\supset D$ and each $\Gamma_X$-orbit on $C$
the corresponding sum of subspaces in $R$ is irreducible over
$\Gamma_X$, since a submodule must be a sum of types over
$\Gamma_J$. Descend along a tower of prime cyclic steps from
$J$ to $D$, realizing each of these orbit modules by one unitary
cusp over the field reached, with strong restriction to $J$ the
corresponding orbit sum. Suppose this has been done over $X'$
where $X'/X$ is the next cyclic step of degree $p$. The smaller
orbits in an $X$-orbit are permuted compatibly with their cusps
by uniqueness from good polynomials.

If there are $p$ smaller orbits, induce the cusp of one of them
to $X$. This gives a cusp by cyclic transfer and has the
prescribed restriction to $J$. In particular it satisfies
\eqref{regcm}, since all archimedean completions are complex.
Its attachment is the induction of the module over $X'$ by
good comparison. This is the prescribed orbit module by the
direct sum of translates. If there is one smaller orbit, descend
its invariant cusp by the cyclic theorem. Again its infinity
lists satisfy \eqref{regcm}. Its attachment and the prescribed
module have isomorphic irreducible restrictions to $\Gamma_{X'}$.
On identifying these restrictions the two actions differ by a
character of $\Gal(X'/X)$ by Schur's lemma. Twist the descended
cusp by this character in the appropriate direction. This realizes
the prescribed module and preserves the restriction to $X'$.
The induction on the steps is complete.

We now have a sum with the right good polynomials and infinity
types. To compare at a finite place choose a coefficient prime
different from its residue characteristic. For this new choice
both attachments again agree after the prescribed operation
by good comparison. This step uses no irreducibility hypothesis
at the new prime. Restrict to the decomposition group and apply
the coset formula, then Varma's theorem. Here semisimplifying
the Weil action on an $\ell$-adic representation gives the
semisimple support in its Weil--Deligne parameter. The correcting
unipotent exponential in the definition of the Weil--Deligne parameter acts trivially on the
successive quotients for the filtration by kernels of powers of
the monodromy $N$. Indeed $N$ maps $\ker N^{k+1}$ into $\ker N^k$,
hence so does $\exp(tN)-1$ for every scalar $t$. Since each element $w$ of the
Weil group conjugates $N$ to $\|w\|N$, each $\ker N^k$ is stable under
the Weil action.
The Weil group has the same finite coset sets by density.
Restriction and induction are exact and preserve semisimplicity
on semisimple modules, so this yields equality of underlying
Weil representations after cancelling the common norm twist.
The nested intervals in Theorem~\ref{upgradeT} recover monodromy. That
step is local and uses only the bound $|x|<1/2$ on the exponents of both
parameters, none of the hypotheses of Theorem~\ref{upgradeT}.

Finally suppose the original attachment is irreducible. At a
prime cyclic step $Y'/Y$ in the restriction of a cusp $a$
with irreducible attachment $U$, the endomorphism dimension of
$U|_{\Gamma_{Y'}}$ is the number of characters $\chi$ of the
cyclic quotient with $U\chi\simeq U$. Indeed adjunction and
the projection formula insert its regular representation.
These are exactly the characters with $a\chi=a$ by good
comparison in both directions. Automorphic adjunction gives
the same number as the sum of squares of the multiplicities
in $\res_{Y'/Y}a$. This sum is multiplicity-free by the
infinity lists. Its attached representation is the restriction
of $U$, so equality forces each constituent attachment to be
irreducible and distinct. Indeed each nonzero summand contributes at least one dimension to the endomorphism algebra. A reducible semisimple summand contributes at least two, and two isomorphic simple summands also give nonzero maps between different summands. Iterate up to $J$ and use conjugation.
Conversely the cusps from the restriction of the source to
$J$ form one orbit over its field of definition, by
Proposition~\ref{fib}. Irreducibility of their attachments gives
a transitive set of distinct simple subspaces on restriction
to $\Gamma_J$, proving irreducibility over the source field.

More generally let the rank of the source be $m$. At each of
finitely many finite places list the dimensions of the irreducible
constituents of its underlying Weil representation, with
multiplicity. If no integer in $[1,m-1]$ is a subset sum in every
one of these lists, choose $\ell$ away from the indicated places.
A proper nonzero subrepresentation of the source attachment would
have just such a dimension by Varma's theorem and exactness on
composition factors. This criterion applies to a supercuspidal
place, whose list is $(m)$ by \cite[\S2.1, Theorem 1]{Car}.
For characters irreducibility is immediate.
\end{proof}

\begin{cor}[Descent in the regular case]\label{regdes}
Keep the fields of Theorem~\ref{regular}. Let $B$ be a unitary
sum over $K$ satisfying \eqref{regcm} on the combined lists,
and suppose that at one fixed $\ell,\iota$ the attachment of
each cusp in $B$ is irreducible. Strong descents of $B$ to $F$
are in length-preserving bijection with isomorphism classes of
continuous representations of $\Gamma_F$ over $\ol\Q_\ell$
restricting to $r_t(B)$, with length on this side counting
irreducible factors. The same holds for weak descents.
No Galois hypothesis on $K/F$ is needed.
\end{cor}
\begin{proof}
Let $C=\res_{J/K}B$. Any weak descent $A$ has strong change
to $J$ equal to $C$, by weak uniqueness and cyclic transfer.
In particular every constituent has zero real norm shift and
the combined infinity lists satisfy \eqref{regcm}, since
completions are complex. Good comparison makes $r_t(A)$ an
extension of $r_t(B)$ and determines $A$ uniquely from it.

Conversely let $R$ be any such extension. It is semisimple, since its
restriction to the finite-index subgroup $\Gamma_J$ is semisimple, as
shown next, and one can average a projection over $\Gamma_F/\Gamma_J$. Its restriction to
$\Gamma_J$ is the sum of the distinct irreducible attachments
of the cusps of $C$ by the last part of Theorem~\ref{regular}.
This makes the list $C$ invariant over $F$, by conjugating the
attachments and using uniqueness from good polynomials.
The cyclic descent argument in that theorem, starting with
$R$ and this list over $J$, constructs a cusp over $F$ for
each $\Gamma_F$-orbit and realizes $R$ by their sum $A$.
Indeed that argument uses only the action on distinct types
and their attachment over $J$. Each orbit gives a simple
$\Gamma_F$-module because an invariant subspace is a sum of
whole types. They exhaust $R$, proving the length assertion.

Over $K$ the good parameters of $A$ restrict to those of $B$
and infinity agrees after comparison on $J$. For any finite
place choose a coefficient prime away from it and compare the
attachments of $A$ and $B$ afresh using their good polynomials.
The semisimple comparison and nested intervals in
Theorem~\ref{regular} give strong equality at that place.
This argument also upgrades the original weak descents and
finishes the bijection.
\end{proof}

\begin{lem}\label{cmglobal}
Let $B$ be CM, $v$ finite, and $k/B_v$ any finite extension.
There is a CM extension $D/B$ inside a solvable Galois CM
extension of $B$ with $D_w=k$ for some $w\mid v$. Over $D$
one can choose a unitary Hecke character $\theta$ with all
first exponents distinct integers across all embeddings, and
any prescribed finite-order characters on local units at a
finite set of places.
\end{lem}
\begin{proof}
Compare \cite[Lemmas 6.2--6.3, pp.~24--25]{Goel}; the argument below is
self-contained.
Let $A$ be the maximal totally real subfield of $B$ and
$u=v|_A$. Enclose $k$ in a finite local Galois extension of
$A_u$. Its group is solvable by the inertia filtration in
Theorem~\ref{tamelocal}. Realize a tower of cyclic prime order
steps to this field as a tower of completions over $A$ by
\cite[Proposition 2.1 and Theorems 2.2--2.3]{Wang} and class field theory, prescribing the
trivial local character at every real place at each step.
The prime orders avoid the exceptional case. The resulting
field is totally real, as is its normal closure $M/A$.
The latter has solvable group, since adjoining the conjugate
fields of one step to the preceding normal closure gives an
abelian extension. As $M\cap B=A$, the chosen local embeddings
of $M$ and $B$ are compatible in $J=MB$. This is CM and
solvable Galois over $B$. For the chosen place $z$ the field
$J_z$ contains $k$. Take $D$ fixed by $\Gal(J_z/k)$ viewed
inside the decomposition group. Then $D_w=k$ since the local
subgroup for $J/D$ is exactly this group, and $D$ contains $B$.

For one representative of each pair of embeddings of $D$ use
the character $(z/\bar z)^{m}$ with distinct positive $m$ divisible
by the order of the roots of unity in $D$. The product is
trivial on global units. For any unit $a$, the algebraic unit
$a/\bar a$ has all conjugates of absolute value one and is a
root of unity. Indeed its powers have bounded degrees and the
coefficients of their monic minimal polynomials are bounded
integers by the elementary symmetric functions, hence two powers
coincide. This same argument shows finiteness of the roots of
unity. The inverse infinity character on principal ideals extends
to the fractional ideal group, since one can successively adjoin
prime ideals and take a root in the circle when a first positive
power already belongs to the group constructed. This gives a
Hecke character unramified at every finite place. Multiply by a
finite character from \cite[Theorem 2.2]{Wang}, extending the
specified unit characters by value one on local uniformizers; that
theorem realizes any finite set of local prescriptions, at the expense of
possibly doubling the global order in the special case.
The complex infinity types are unchanged.
\end{proof}

The following unitary form of Weil group induction enlarges the
class of comparisons. Its new terms have rank one even over fields of mixed signature.

\begin{lem}\label{weil09}
Let $L/F$ be a finite Galois extension of number fields. The family
of localizations of a finite-dimensional continuous unitary complex
representation $\rho$ of the relative Weil group $W_{L/F}$ is an
integral virtual sum of the families $\ind_{H/F}\chi$, where
$F\subset H\subset L$ and $\chi$ is a unitary Hecke character of $H$.
The equality is simultaneous at all places and uses zero monodromy
at finite places.
\end{lem}

\begin{proof}
We use the relative Weil group with its standard structure as in
\cite[Introduction, p.~v, and Ch.~1, pp.~1--5]{WLang09}
and \cite[\S12, p.~203]{WJL09}. In particular $W=W_{L/F}$ is an
extension of $\Gal(L/F)$ by $C_L$, the inverse image of
$\Gal(L/H)$ is $W_{L/H}$, and the continuous abelianization of the
latter identifies with $C_H$. For $w\mid v$ the localization
$W_{F_v}\to W_{L_w/F_v}\to W$ induces the usual map to the
decomposition group. On abelianizations over any intermediate field
the local map is insertion of the component at the given place in
the ideles, followed by passage to classes. This last compatibility
also follows by composing the morphisms of Ch.~1 with the map to
$W_{H/H}$. We identify local and global abelianizations by the same
reciprocity convention, inverting both identifications if necessary
to use geometric Frobenius. This leaves insertion unchanged.

We give a finite central extension argument for the
unitary assertion, cf.\ \cite[Ch.~2, Lemma 2.2, pp.~8--9]{WLang09}.
Orthogonal complementation reduces to an irreducible $\rho$.
Simultaneously diagonalize $C_L$. Its character spaces form a
single orbit under $W$ since an orbit sum is invariant. Choose
one such space $V$, with character $\lambda$ and stabilizer $U$,
and let $s$ be the representation of $U$ on $V$. The translates of
$V$ identify $\rho$ with $\Ind_U^W s$. For $d=\dim V$, put
\[
 \widetilde U=\{(u,z)\in U\times S^1\mid z^d=\det s(u)\},
 \qquad N=\{(c,\lambda(c))\mid c\in C_L\}.
\]
Invariance of $\lambda$ makes $N$ closed and normal. The projection to
$U/C_L$ gives an exact sequence
\[
 1\longrightarrow \mu_d\longrightarrow A=\widetilde U/N
 \longrightarrow U/C_L\longrightarrow1,
\]
since above $c$ the possible second coordinates are
$\lambda(c)\mu_d$. Thus $A$ is finite with central subgroup
$Z=\mu_d$. The representation $(u,z)\mapsto z^{-1}s(u)$ factors
through $A$ and $Z$ acts by $\nu(z)=z^{-1}$.

Apply Lemma~\ref{brauer} (finite Brauer induction, cf.\
\cite[p.~31]{Bolt09}) to this representation of $A$ and project the resulting identity to the
$\nu$-space. For a term $\Ind_J^A\beta$, right translation by
$z\in Z$ equals translation on the left by $z$. Hence the conditions
on a function $f$ in that space are exactly
\[
                    f(jza)=\beta(j)\nu(z)f(a).
\]
They force zero unless $\beta=\nu$ on $J\cap Z$. If the restrictions
agree, the right hand scalar defines a character of $JZ$ and the
projected term is induced from this character. Inflate the identity
to $\widetilde U$ and tensor by $(u,z)\mapsto z$. This tensors
each inducing character by the restriction, by multiplying functions
by the same character of their argument. Each now kills the kernel
of $\widetilde U\to U$ and each inducing group contains this kernel.
The characters therefore descend continuously to subgroups of $U$
containing $C_L$. Indeed the projection is an open map by local
continuous choices of a $d$-th root. They are unitary because
the original finite characters and $z$ are unitary. The induced
functions themselves descend, being constant on kernel cosets.
This expresses $s$ by an integral virtual sum of such inductions.
Inducing to $W$ gives the required global identity, since the
subgroups in question are $W_{L/H}$ and their characters factor
through $C_H$.

To localize a term, use the induced function model on
$W_{L/H}\backslash W$ with right translation. The map sending the
coset of $g$ to $g^{-1}|_H$ identifies the cosets with the embeddings
of $H$ in $L$ over $F$. The orbits under $W_{F_v}$ correspond to
places $u$ of $H$ over $v$ by the decomposition group action.
For a representative $g$, the stabilizer is $W_{H_u}$ with the
embedding into $L_w$ so obtained. On it the multiplier is
$\chi(g\,\cdot\,g^{-1})$ via localization. By the conjugation and
insertion compatibilities above this is $\chi_u$. Restricting a
function to the orbit, by evaluating at $g$ times the local group,
therefore gives precisely $\Ind_{W_{H_u}}^{W_{F_v}}\chi_u$.
Extending by zero on the other orbits gives the direct sum in
\eqref{loc}. This works as well for the real and complex groups.
At finite places the localizations are unitary and hence Frobenius
semisimple. The identity after moving negative terms also gives
finite inertia image and unramifiedness almost everywhere, since
each Hecke term has these properties. All these identities concern
Weil representations with the extra $\SL_2$ acting trivially.
\end{proof}

\begin{thm}[Determination in all ranks]\label{cmfull}
Suppose two families over $F$ agree at almost all finite places,
where each family is a finite sum of formal inductions
$\ind_{K_j/F}\tau_j$ of unitary cusps, including identity
inductions. If each $K_j$ carrying a cusp of rank greater than
one is totally real or CM, the families agree everywhere.
There is no solvability assumption on any $K_j/F$.
On either side one may also add localizations of finite-dimensional
continuous unitary representations of relative Weil groups $W_{L/F}$
for arbitrary finite Galois extensions $L/F$. This includes finite-image
Galois representations by inflation and averaging a Hermitian form.

If $F$ and $K$ are totally real or CM and the normal closure
of $K/F$ is solvable over $F$, a weak unitary realization of
a restriction to $K$ of a unitary sum over $F$ is strong.
\end{thm}
\begin{proof}
For induction first use Lemma~\ref{weil09} and move any terms
with negative coefficients to the opposite side. It will
suffice to cancel the added summands locally at the end. The
determinant and archimedean arguments of Lemma~\ref{ratlocal}
apply verbatim to the two formal families as explained at the
start of \S\ref{lowranktests}. For restriction one has equality
at infinity by passing to the normal closure. Indeed both sides
are realized there by cyclic transfer and are equal by weak
uniqueness. Every complex place of $K$ stays complex, and if
$K$ is totally real its normal closure is totally real.

Fix a finite place for comparison and let $l$ be the rational
prime below it. Suppose first some source of rank greater
than one occurs, so $F$ is totally real or CM, or we are in
the restriction assertion. We can make all the totally real
fields CM by composing with an imaginary quadratic field split
at $l$. For instance use $\Q(\sqrt{1-l})$ for odd $l$ and
$\Q(\sqrt{-7})$ at two, by simple-root lifting of the quadratic
polynomial for $(1+\sqrt{-7})/2$ in the latter case. Cyclic
base change of each cusp $\tau_j$ by Theorem~\ref{cycthm}, together
with the coset argument of Lemma~\ref{ratlocal} applied to each field
factor separately, restricts the two formal families.
In the restriction assertion take a field factor of the tensor
product with $K$ at the chosen place and use transitivity. The
solvable normal closure condition persists by scalar extension.
All the local fields at the chosen place stay unchanged. It
therefore suffices to treat CM fields in these roles.

Write $B$ for the comparison field, $F$ in the induction case
and $K$ in the restriction case, and $v$ for the chosen place
of $B$. Take any finite extension $k/B_v$ and any finite character
$\xi$ of $k^\times$. Use Lemma~\ref{cmglobal} with these data,
prescribing $\xi$ on units at $w$. At every other place of $D$
above $l$ prescribe ramification deep enough to kill the inertia
invariants of both restricted families and their duals after
the respective twists. This is possible since both underlying
inertia images are finite and the unit characters have unbounded
conductors. Write $C=\ind_{D/B}\theta$. By
Theorem~\ref{regular} this is a strong cusp with unitary local
parameters at finite places and trivial monodromy.

For a term induced from $K_j$ of rank greater than one,
the restriction $\res_{K_j/F}C$ is also realized strongly. Factor
$D\otimes_F K_j$ into fields $M$. Each is a compositum of copies
of $D$ and $K_j$, hence CM, and lies in the compositum of $K_j$ with the solvable
Galois closure of $D/F$, a CM field solvable and Galois over $K_j$,
as Theorem~\ref{regular} requires. The first
exponents of $\theta_M$ above each embedding of $K_j$ are
distinct, since such embeddings of $M$ are distinguished by
their restrictions to $D$. Apply Theorem~\ref{regular} to each
$M/K_j$ and add by the coset formula. This is the step that
allows the normal closure of $K_j/F$ to be arbitrary.
For a character source $\eta$ the required product is simply
\[
                   \prod_{M} L_M(s,\eta_M\theta_M)
\]
by the same formula, even for arbitrary $K_j$. When every source
on both sides has rank one, the whole argument works over
arbitrary $F$. Take $D/F$ by polynomial approximation as in
Theorem~\ref{upgradeT} (an elementary step that uses none of the
hypotheses of that theorem), choose a finite character by Wang with
the stated unit prescriptions, and use just these Hecke
products, with $C$ now a formal family.

For restriction, $D$ lies in a solvable Galois CM extension of
$F$ as well. Indeed over the normal closure of $K/F$ take the
compositum with all conjugates of the solvable Galois overfield
used for $D/K$. Its group over that closure embeds in a product
of solvable groups. Thus $\ind_{D/F}\theta$ is also realized
strongly, by separation at all embeddings and
Theorem~\ref{regular}. Compare the pair of the given realization
with $C$ to the pair of the source with $\ind_{D/F}\theta$.

In each case the products compared are the products of the
standard factors of the two families restricted to $D$ and
twisted by $\theta$, by Proposition~\ref{factors}. They agree
almost everywhere and have the meromorphic functional equations
used in Theorem~\ref{upgradeT}, including the analogous dual
identities. At $l$ all places except $w$ give trivial factors.
Thus the same isolation and telescoping argument identifies
the Frobenius polynomials on underlying inertia invariants at
$w$ after twisting by $\xi$, since the extra unramified character
only rescales the variable. By induction of the underlying
Weil representations, equivalently by the cycle determinant
with no monodromy, this gives the polynomials at $v$ for the
twist by $\Ind_{W_k}^{W_{B_v}}\xi$. All local monomial twists are
therefore available. The Brauer argument and the nested intervals
of Theorem~\ref{upgradeT} now give equality at $v$ with monodromy.
The steps borrowed from the proof of Theorem~\ref{upgradeT}, namely
isolation of $l$, telescoping, the Brauer argument and the nested
intervals, are local or analytic. They use only the functional
equations of the products compared here and the bound $|x|<1/2$ on
the exponents of generic unitary local components, and none of the
hypotheses of Theorem~\ref{upgradeT}. Those hypotheses enter that proof
only to supply its auxiliary automorphic sums, which are supplied here by
Theorem~\ref{regular} and by Hecke products. The condition that $K_j$
be totally real or CM is used only to make the auxiliary inductions
$\ind_{M/K_j}\theta_M$ automorphic; the given cusps $\tau_j$ need no
temperedness or Galois representation.
\end{proof}

In particular a weak unitary automorphic realization of an Artin
representation over any totally real or CM field has all the
prescribed parameters. Likewise, a given weak unitary induction
of a Hecke character from \emph{any} number field down to $\Q$
is strong. Neither conclusion constructs the weak realization.

\begin{cor}\label{mixed}
Let $B$ be totally real or CM, and allow different subfields
$F_i\subset B$. Compare two sums of local families over $B$ of the form
\[
          \res_{B/F_i}\ind_{K_i/F_i}\tau_i.
\]
Here $K_i/F_i$ is any finite extension and $\tau_i$ is a unitary
cusp. For each term with $\rk\tau_i>1$ suppose $K_i$ totally
real or CM and $B/F_i$ of solvable normal closure. We also allow $\res_{B/F_i}\rho_i$ with $\rho_i$ as in
Lemma~\ref{weil09} over $F_i$. Weak equality implies equality at
every place.
\end{cor}
\begin{proof}
By Lemma~\ref{weil09} and additivity of restriction, moving
negative coefficients across reduces to the displayed terms.
For a character source write $K_i\otimes_{F_i} B=\prod M$.
The coset formula replaces the term by the sum over $M$ of
$\ind_{M/B}(\tau_i\circ\Nm_{M/K_i})$. Thus for all rank-one terms
we may take $F_i=B$.
At infinity take the compositum $L$ of the normal closures of
$B/F_i$. It is solvable Galois over $B$ since each closure is,
and if $B$ is totally real so is $L$. Each $L/F_i$ is a tower
of cyclic extensions, passing first to its indicated normal
closure of $B$ and then to $L$. Thus over $L$ the two sums are
formal inductions of actual unitary sums by factoring
$K_i\otimes_{F_i}L$ and using cyclic transfer. The argument
of Lemma~\ref{ratlocal} gives equality at infinity over $L$
and hence over $B$.

For a given finite place first adjoin an imaginary quadratic
field split at its rational prime, as above, to all fields,
retaining all tensor factors over the new base. The fields $B$
and $F_i$ are now CM. Take the character $\theta$ over $D/B$ of
Lemma~\ref{cmglobal}. For the term displayed in the statement
the representation paired with $\tau_i$ is
\[
             \res_{K_i/F_i}\ind_{D/F_i}\theta
\]
by the two projection identities. The normal closure of $D/F_i$
is solvable by the compositum argument in Theorem~\ref{cmfull}.
Thus, when $K_i$ is CM, each factor of $D\otimes_{F_i} K_i$
gives a strong character induction to $K_i$ by
Theorem~\ref{regular}. For rank-one sources one simply multiplies
Hecke functions on those factors. This gives exactly the same
functional equations and isolation over $D$ as in
Theorem~\ref{cmfull}, proving finite-place equality.
\end{proof}

\subsection{Comparison after forming the individual composita}
\sectionopening{In this subsection, we compare, over a totally real or CM field $B$, finite sums of families $\ind_{M/B}\res_{M/K}\tau$ with $K$ totally real or CM and $M/K$ of solvable normal closure, and prove that agreement almost everywhere implies agreement at every finite and complex place and of the restrictions to $\C^\times$ at real places (Theorem~\ref{compos09}); Corollary~\ref{realcompos09} gives a condition for full comparison over a totally real $B$.}

For complex places one can avoid simultaneous solvability over
the original ground fields. We give the more general statement
because it allows us to compare the factors of a tensor product
separately, before summing them.

\begin{thm}\label{compos09}
Over a totally real or CM field $B$ compare two finite sums of
families of the form
\begin{equation}\label{comterm09}
                 \ind_{M/B}\res_{M/K}\tau,\qquad M=BK ,
\end{equation}
where $B,K$ are given as subfields generating $M$, the field $K$
is totally real or CM, $M/K$ has solvable normal closure, and
$\tau$ is a unitary cusp over $K$. Allow also arbitrary inductions
of unitary Hecke characters and the Weil terms of Lemma~\ref{weil09}
over $B$. Suppose the sums agree almost everywhere. Then they
agree at every finite and every complex place. At real places their
restrictions to $\C^\times$ agree. In particular the comparison
is complete over a CM field $B$.
\end{thm}
\begin{proof}
Use Lemma~\ref{weil09} first, moving negative coefficients across.
For an imaginary quadratic field $E$ put $B'=BE$. Restrict the
weak identity to $B'$. Each factor $M'$ of $M\otimes_B B'$ is
generated by $B'$ and the image of $K$, and hence by $B'$ and
$K'=KE$ inside that factor. The term on this factor is
\[
             \ind_{M'/B'}\res_{M'/K'}\tau_{K'} ,
\]
where $\tau_{K'}$ is an actual unitary sum by cyclic base change.
This follows from the coset formula and transitivity. In particular,
when $E\subset M$, the $K'$ in different factors are interpreted
using their corresponding embeddings. The fields $B',K',M'$ are
CM. The normal closure of $M'/K'$ is solvable since one can adjoin
$E$ to the normal closure of $M/K$. Arbitrary character terms remain
sums of character terms, by the same coset formula.

We describe the functional equations available over $B'$. Take
$D/B'$ and $\theta$ as in Lemma~\ref{cmglobal}, or take $D=B'$
and the characters specified below. Write $M'\otimes_{B'}D=\prod P$.
For the term just displayed the product of its local standard factors
after tensoring by $\ind_{D/B'}\theta$ is
\begin{equation}\label{comprod09}
       \prod_{P} L_{K'}\big(s,\tau_{K'}\times
                     \ind_{P/K'}(\theta\circ\Nm_{P/D})\big).
\end{equation}
Indeed at each step use \eqref{projection}, the coset formula and
Proposition~\ref{factors}. The dual factors obey the same identity
on replacing both representations by their duals. For a character term induced from $H/B'$,
the analogous product uses the Hecke functions of the products of
the two norm pullbacks on the factors of $H\otimes_{B'}D$.

Each $P$ is a compositum of the indicated images of $K'$ and
$D$, and has a solvable Galois CM overfield over $K'$. In fact take
a CM normal closure of $M'/K'$ and adjoin to it a solvable Galois
CM overfield of $D/B'$ and all its conjugates over $K'$. Each
conjugate is solvable Galois over the corresponding conjugate of
$B'$, already contained in the first normal closure. Therefore the
additional extension embeds on Galois groups in a product of
solvable groups. The embeddings of $P$ above a fixed embedding of
$K'$ are distinguished by their restrictions to $D$. For $\theta$
as in Lemma~\ref{cmglobal} this proves \eqref{regcm} on the induced
list. Thus the inductions in \eqref{comprod09} exist strongly by
Theorem~\ref{regular}. In particular we have the functional equations
of actual pairs, as in Theorem~\ref{upgradeT}.

For a finite place of $B$ take $E$ split at its underlying rational
prime, so it suffices to compare at one place of $B'$ above it. Use
the local prescriptions of Lemma~\ref{cmglobal} at the places above
that prime, just as in Theorem~\ref{cmfull}. Equation~\eqref{comprod09}
and its character analogue supply the required two products of
functional equations, with matching factors almost everywhere.
Killing all other places over the prime and applying the divisor and
monodromy argument of Theorem~\ref{cmfull} gives the assertion.

At infinity take $E=\Q(i)$ and $D=B'$. The families now agree at
every finite place. Fix one embedding per conjugate pair of $B'$,
and a place $v$ from this list. We want a unitary character with
angular powers $a_\sigma$ at these embeddings, no imaginary norm
shift, and $a_v$ any given integer, including zero. Choose the other
$a_\sigma$ distinct, positive and arbitrarily large, all integers in
the list having the same parity $e\in\{0,1\}$.

On a
global unit $u$ the product of the desired angular characters is
\[
 \left(\prod_\sigma \sigma(u)\right)^e
 \prod_\sigma \sigma(u/\bar u)^{(a_\sigma-e)/2}.
\]
Indeed $\prod_\sigma|\sigma(u)|=1$. The first product is a unit
in the normal closure and has absolute value one under every
embedding, since composition permutes the conjugate pairs and
still selects one member of each. Thus it is a root of unity by
the bounded polynomial argument in Lemma~\ref{cmglobal}, as are
the factors in the second product. At a sufficiently large rational
prime $q$ reduction at any one prime of the normal closure above
$q$ separates these finitely many possible roots. If
$u\equiv1\bmod q\mathcal O_{B'}$, all factors reduce to one.
Hence the inverse of the product is a character of the image of the
units in $(\mathcal O_{B'}/q\mathcal O_{B'})^\times$. Extend to the
whole group by adjoining one generator at a time and taking roots
in the circle. Use this finite character at the primes above $q$,
trivial characters on units elsewhere. The resulting character of
the archimedean factors times the finite units is trivial on global
units. Extend it trivially on principal ideles and then to all
ideles as in Lemma~\ref{cmglobal}. The extension is continuous
since the initial subgroup is open.

For each $M'/K'$ the embeddings over a fixed embedding of $K'$
restrict to distinct embeddings of $B'$, no two conjugate because
they coincide on $E$. The first exponents from the character are
therefore distinct, even for $a_v=0$. They become integers on adding
$e/2$. This verifies \eqref{regcm} and hence \eqref{comprod09}
with its functional equation also for these character twists.

Divide the functional equations. The finite factors cancel and
the separation of original and reflected poles in the proof of
Theorem~\ref{upgradeT} recovers equality of the combined complex
gamma shifts. A character
$(z/|z|)^m|z|_\C^t$ contributes $t+|m+a_\sigma|/2$.
The real parts at all other places can be made strictly larger
than all those at $v$ on both sides. We thus have the shift
multiset at $v$ separately for each $a_v$. The three consecutive
angular powers identity in that proof gives equality of the
characters there. This proves the assertions over $B$ by restriction
at infinity.
\end{proof}

For example, in Corollary~\ref{mixed} with $B$ CM it suffices to
require, for each higher rank term, solvability of the normal
closure of each field factor of $K_i\otimes_{F_i}B$ over $K_i$.
Each factor is generated by the two images, so the coset formula
and Theorem~\ref{compos09} apply directly. At a real place
restriction to $\C^\times$ forgets the sign on one-dimensional
real parameters. The real-place conclusion of Corollary~\ref{mixed}
uses the additional comparison over a common totally real field.

\begin{cor}\label{realcompos09}
Suppose $B$ is totally real in Theorem~\ref{compos09}. For full
comparison it suffices to have a totally real finite extension
$P/B$ such that every factor of $M\otimes_B P$ for the higher
rank terms is reached from its image of $K$ by a tower of cyclic
extensions. In particular, Corollary~\ref{mixed} holds over a
totally real $B$ with a common $F_i=F$ if one replaces solvability
over $F$ by solvability of the normal closure of each field factor
of $K_i\otimes_F B$ over $K_i$ for the higher rank terms.
\end{cor}

\begin{proof}
Restrict the weak match to $P$ by the local coset formula. The
higher rank sources over the resulting factors exist by cyclic
transfer and their fields are totally real or CM by compositum.
For rank one just use norms, also on terms obtained by
Lemma~\ref{weil09}. Theorem~\ref{cmfull} applies over $P$.
Every real place below a real place of $P$ then gives full equality,
and these exhaust the real places of $B$.

For the second assertion choose $P$ the normal closure of $B/F$,
which is totally real. Each tensor factor $M$ for a given $K_i$
is generated over $K_i$ by the image of one embedding of $B$.
Every embedding of $B$ over $F$ occurs this way on allowing the
embeddings of the factors over $K_i$. Their compositum over $K_i$
is therefore $K_iP$. Its Galois group over $K_i$ embeds into the
product of the groups of the corresponding normal closures, all
solvable. Each factor of $M\otimes_B P$ is a copy of $K_iP$
over $K_i$, since $P/F$ is normal. A solvable Galois extension is
obtained by a tower of cyclic steps by refining the derived series.
This proves the required condition.
\end{proof}

\section{Removing the hypothesis on Hecke characters}\label{characterhyp}
\sectionopening{In this section, we prove that weak induction of all unitary cusps implies $(\mathsf M)$ (Theorem~\ref{exact}), characterize the strong Artin assertion $\mathsf{SA}(D)$ (Proposition~\ref{sa09}), and prove, using $\mathsf{SA}(F)$ and $\mathsf{SA}(K)$, that given weak inductions from $K$ to $F$ are strong and given weak restrictions to $K$ are correct at all finite places (Theorem~\ref{satest09}).}

\subsection{Discharging the character hypothesis}\label{finiteartin}
\sectionopening{In this subsection, we prove that weak induction by unitary sums for all inclusions of number fields and all unitary cusps implies that all these inductions are strong, so that $(\mathsf M)$ holds and, with \eqref{rat}, both transfers are strong in all ranks (Theorem~\ref{exact}). We also show that if every finite-order character of every finite extension of $D$ has weak unitary induction to $D$, then every finite-image Galois representation over $D$ matches a unitary sum at all places (Corollary~\ref{art}).}

In fact $(\mathsf M)$ follows from weak induction. We prove this separately so that
the local argument does not use the assertion it is intended to prove.

\begin{thm}\label{exact}
If weak induction by unitary sums exists for all number field inclusions
and all unitary cusps, then all these inductions are strong. In
particular, with \eqref{rat} both transfers are strong in all ranks.
\end{thm}
\begin{proof}
We start with induction of \emph{finite-order} characters. Over a
number field $D$ consider pairs $(a,A)$ where $a$ is a finite-image
representation of $\Gamma_D$ induced from a finite-order character
of a finite extension, and $A$ its weak unitary automorphic induction.
The local Artin parameter of $a$ is the prescribed local induction by
the coset formula. We have equality off a finite set. In addition
$\det a$ corresponds to the central character of $A$ at every place,
since these two Hecke characters agree almost everywhere and
Lemma~\ref{pole} applies in rank one. Here and below we use central
character, dual and pair compatibility for local Langlands
\cite[\S2.1, Theorem 1, and \S2.4, pp.~200--202]{Car}.

\emph{Step 1. A local isometry.}
Fix a finite place $v$ and two pairs $(a,A),(b,B)$ over $D$. Write
$U_A,U_B$ for the underlying semisimple Weil representations of their
local Weil--Deligne pairs at $v$, retaining the norm powers from the
diagonal torus of $\SL_2$. For a local Weil representation $U$ let
$d_U(X)=\det(1-X\Phi_v\mid U^{I_v})$. We claim that
\begin{equation}\label{artpair}
 d_{U_A\otimes U_B^\vee}(X)=d_{a_v\otimes b_v^\vee}(X).
\end{equation}
Compare the completed Rankin--Selberg function of $A\times B^\vee$
with the Artin function of $a\otimes b^\vee$. For a common global
additive character and self-dual local measures, both have meromorphic
functional equations with the product of local epsilon factors
\cite[\S4.1, Theorem 4.1]{Cog}, \cite[(3.4.1)--(3.5.4)]{Tate}.
These measures give the required global normalization by the product
formula, equivalently by the trace character with the local different
factors and the discriminant covolume. Only meromorphy is used.
Twist $A$ and $a$ by the same finite-order
character, trivial at $v$ and sufficiently ramified at all other places
above the same rational prime to kill inertia invariants of both tensors
and their duals. Such simultaneous prescriptions are possible by
Grunwald--Wang \cite[Theorem 2.2]{Wang}. Each prescribed local
character can be taken finite by setting its uniformizer value to one,
and we allow exponent $2m$ if the common local exponent $m$ encounters
the special case.
The finite divisor comparison and telescoping argument of
Theorem~\ref{upgradeT} now give \eqref{artpair}. They use only the
functional equations and weak agreement of these two products and their
duals, independent of $(\mathsf M)$.

The multiplicity of the eigenvalue one in \eqref{artpair} is
$\dim\operatorname{Hom}_{W_{D_v}}(U_B,U_A)$ on one side and the
analogous dimension for $b_v,a_v$ on the other. Indeed the inertia invariants of the tensor identify with inertia-equivariant maps. Frobenius acts semisimply there, and its fixed maps commute with the whole Weil group since inertia and Frobenius generate it. Thus the assignment
$a_v\mapsto U_A$ is an isometry of the integral spans with the
irreducibles orthonormal. Indeed every integral relation maps to a
virtual representation of squared norm zero. The dimensions and
determinants also agree, extending determinants by division on
differences.

The source span contains every finite-image local Galois representation.
Apply Lemma~\ref{brauer} to the finite quotient and the polynomial
approximation argument of Theorem~\ref{upgradeT} to each inducing
extension. At its unique place above $v$ globalize the finite character
by \cite[Theorem 2.2]{Wang}. The global induced representation has
exactly the desired local induction. This construction uses no
automorphic base change. Denote the resulting isometry by $J_v$.

For a finite-image irreducible $u$, the image $J_v u$ has norm one
and positive dimension, hence is an actual irreducible Weil module.
Its determinant has finite order, so it has finite image. Indeed a
positive power of Frobenius centralizes inertia and acts by a scalar,
whose power given by the dimension is a root of unity.
Consequently $U_A=J_v a_v$ has finite image for every actual pair.
The monodromy satisfies
$U_A(\Phi_v) N U_A(\Phi_v)^{-1}=q_v^{-1}N$, forcing $N=0$ by
iteration. This conclusion precedes the comparison of epsilon factors.

\emph{Step 2. Local constants.}
We prove
\begin{equation}\label{artgamma}
 \gamma(s,J_v u\otimes J_v w,\psi_v)=
 \gamma(s,u\otimes w,\psi_v)
\end{equation}
for finite-image irreducibles, with
$\gamma(s,V,\psi)=\eps(s,V,\psi)L(1-s,V^\vee)/L(s,V)$.
Start with actual pairs over $D$. Use $A\times B$ and $a\otimes b$,
twisting $A$ and $a$ by the same finite-order Hecke character $\omega$.
Outside a fixed finite set of places the untwisted parameters agree,
so the twisted ones agree even at new ramified places. Dividing the
two functional equations now gives a finite product of local gamma
ratios equal to one. More explicitly, the two original Euler products
have a common incomplete product, as do their duals. Cancelling them
leaves at the exceptional places precisely the ratios of the above
gamma factors. This uses the local normalization of the product in
\cite[\S4 before Theorem 4.1]{Cog} and \cite[(3.5.2)]{Tate}.

Take the exceptional set to include $v$ and infinity. Compare two
choices of $\omega$, both trivial at the exceptional places other
than $v$. At $v$ let one be trivial and the other sufficiently highly
ramified, again by Grunwald--Wang \cite{Wang}. The local ratio for the highly
ramified choice is one. Indeed the two Weil representations have
equal dimension and equal determinant by the tensor determinant formula
and Step 1. Deligne's stability formula
\cite[\S3.3, formula preceding Proposition 3.3]{CST} identifies their
epsilon factors under this twist. Their local $L$-factors and duals
are one since the twist is nontrivial on the common inertia kernel.
All factors at the other exceptional places are identical in the two
comparisons, so the ratio at $v$ for the trivial twist is also one.
This proves \eqref{artgamma} on generators. Multiplicativity in both
variables extends it to their integral spans.

\emph{Step 3. The local converse theorem.}
Prove $J_v u=u$ on finite-image irreducibles by induction on their
dimension $n$. The determinant gives $n=1$. Both $u$ and $J_v u$
correspond to unitarizable supercuspidals with the same central
character. Irreducible Weil parameters correspond to
supercuspidals, and their unitary central character makes the
supercuspidal unitarizable by integrating matrix coefficients squared
over the quotient by the center. Such coefficients have compact
support modulo center, and translating a nonzero coefficient gives
a positive invariant norm by irreducibility. For an irreducible
supercuspidal twist of rank $r\le\lfloor n/2\rfloor$, its parameter is
a finite-image irreducible $w$ times an unramified norm power, by the
scalar Frobenius argument in Theorem~\ref{upgradeT}. Now $J_v w=w$
by induction, and the norm power simply translates $s$ in
\eqref{artgamma}. Thus all required pair gamma functions agree.
The local converse theorem of Jacquet and Liu
\cite[Theorem 1.3, i.e.\ Conjecture 1.1, and its consequence Conjecture 1.2, pp.~1--3]{JL} applies over
the nonarchimedean characteristic-zero field $D_v$ with the same
nontrivial $\psi_v$. As in Theorem~\ref{tamelocal}, multiplicativity of
pair gamma factors reduces its generic twists to supercuspidal ones. This proves the induction and identifies every
finite local parameter of $A$ with $a_v$.

\emph{Step 4. General induction first.}
For arbitrary unitary $\sigma$ over $K$, compare its weak induction
to $F$ with the local prescription. In the finite-place part of
Theorem~\ref{upgradeT} use only inductions $B$ of finite-order
characters from finite extensions of $F$. The auxiliary sum over $K$ is
obtained by factoring the tensor product of the fields and inducing
the pulled-back finite characters. These inductions to $K$ exist weakly by hypothesis, independently of any restriction of $B$. Step 3 ensures that this sum and
$B$ match the required parameters at all finite places. At infinity
the comparison of finite progressions needs only gamma products with
finitely many imaginary parts, so no matching at infinity is being
assumed. For the additional twists isolating a place and for the
globalization of each local monomial use the finite characters of
\cite[Theorem 2.2]{Wang}, as in Step 1. The determinant and interval
arguments of Theorem~\ref{upgradeT} therefore prove the complete finite
parameter assertion for $\sigma$.

Lemma~\ref{ratlocal} supplies the archimedean assertion directly.
This proves strong induction and in particular $(\mathsf M)$.
With \eqref{rat}, Theorem~\ref{relthm} supplies the weak transfers and
Theorem~\ref{upgradeT} now gives strong restriction as well.
\end{proof}

In particular the all-place question has been reduced to
\eqref{rat}. The following byproduct clarifies the direction of
dependence on finite Galois representations.

\begin{cor}\label{art}
For a fixed $D$, suppose every finite-order character of every finite
extension of $D$ admits weak unitary induction to $D$.
Then every finite-image Galois representation
over $D$ matches a unitary sum at all places, cuspidal when irreducible.
\end{cor}
\begin{proof}
Steps 1--3 of Theorem~\ref{exact} apply over $D$, giving the finite
parameters of these character inductions. Although Theorem~\ref{exact}
is stated under a global hypothesis, those steps use only weak inductions
to $D$ of finite-order characters of finite extensions of $D$, which the
hypothesis here provides, and the local arguments of the proof of
Theorem~\ref{upgradeT}. The sum is unitary, its constituents being
constituents of the unitary character inductions. The archimedean comparison is Lemma~\ref{ratlocal}.

Use Lemma~\ref{brauer} on a finite Galois quotient and replace each
induced character by its matching sum. Their incomplete pair products
coincide with the Artin products for the tensor with the dual.
For any finite-image representation the pole order of the incomplete
Artin function at one is the multiplicity of the trivial representation.
Indeed expand by Lemma~\ref{brauer}, use induction of standard factors
and apply the rank-one pole and nonvanishing result of Lemma~\ref{pole}
to each Hecke factor. Finite deletion is harmless and the resulting
signed count is the desired multiplicity by finite group adjunction.
Thus by Lemma~\ref{pole} the replacement is an isometry of integral
spans. An irreducible gives a virtual sum of norm one and positive
rank, so is a cusp. The signed local identities hold everywhere by
cancellation, proving the assertion.
\end{proof}

\subsection{The scope of strong Artin}\label{fa09}
\sectionopening{In this subsection, we prove that the strong Artin assertion $\mathsf{SA}(D)$ is equivalent to weak induction to $D$ of finite-order Hecke characters of finite extensions and to matching of finite-image representations at every place, and that when it holds over $F$ and $K$ the matched sums have strong transfers in both directions for $K/F$ (Proposition~\ref{sa09}).}

We record the distinction between finite-image
automorphy and the transfer assertions. Write
$\mathsf{SA}(D)$ for the assertion that every
irreducible finite-image complex representation
of $\Gamma_D$ is matched at almost every finite
place by a unitary cusp over $D$. We take all
representations of Galois groups to be continuous.

\begin{prop}\label{sa09}
For a number field $D$ the following conditions
are equivalent.
\begin{enumerate}
\item $\mathsf{SA}(D)$ holds.
\item Every finite-order Hecke character over a finite
extension $E/D$ admits weak induction to $D$ by
an isobaric sum.
\item Every finite-image representation over $D$
matches a unitary sum at every place, cuspidal
for an irreducible representation.
\end{enumerate}
If the conditions hold over both $F$ and $K$,
then \eqref{loc} gives strong transfers in both
directions on the matched sums for $K/F$, namely the
sums matching finite-image representations as in condition~3.
Restriction also works after twisting a downstairs
match by any Hecke character of $F$, and induction
after twisting an upstairs match by $\eta\circ N_{K/F}$ for a Hecke
character $\eta$ of $F$.
\end{prop}
\begin{proof}
Given the first condition, use class field theory
in the convention of \S\ref{parameters} to view the
finite-order character as a character of $\Gamma_E$.
Its induction to $\Gamma_D$ has finite image.
In fact a finite-index open kernel in $\Gamma_E$
has only finitely many conjugates in $\Gamma_D$,
and their intersection acts trivially in the
coset model. Decompose by averaging over the
finite quotient and add the matches of the
irreducibles. Restricting to a decomposition
group and then to the local Weil group gives
the prescribed direct sum, by partitioning the
cosets into orbits. This uses the local-global compatibility of class
field theory \cite[Chapter~V]{Mil}. Thus the matched sum
gives condition 2. Next, condition 2 implies condition 3:
the sums in condition 2 are unitary by Lemma~\ref{automatic},
and Corollary~\ref{art} applies. Finally condition 3
implies condition 1 trivially.

For the last assertions, under the
first condition a sum matching a finite-image
representation at almost all places equals, by
Lemma~\ref{pole}, the sum given by condition 3,
so it has the parameters of that representation at
every place. Make the finite-image
restriction or induction on Galois representations
first. In the induction case again take the
intersection of the conjugates of the kernel.
Apply condition 3 over $K$ for restriction and over $F$ for induction. The coset
argument works at the ramified and infinite places
as well, and the monodromy is zero throughout.
The twist statements follow from compatibility
of local reciprocity with norm and from
\eqref{projection}.
\end{proof}

The twist qualification matters even in a
quadratic extension. Take $K=\Q(i)$ and let
$\chi_\infty(z)=(z/|z|)^4$ where $|z|$ is the
Euclidean absolute value. The character extends
to a unitary Hecke character $\chi$ unramified
at all finite places. Indeed $\Z[i]$ is Euclidean
for the squared absolute value, since rounding
the real and imaginary parts gives squared error
at most $1/2$. For a finite idele take the
fractional ideal given by its valuations and
put the finite character equal to
$\chi_\infty(a)^{-1}$ for a generator $a$ of that
ideal. The four units have fourth power one, so
this is independent of the generator, multiplicative,
continuous and cancels the infinite factor on
principal ideles.

Theorem~\ref{cycthm} gives strong induction of
$\chi$ to $\Q$. The restriction of its real
parameter to the circle in $\C^\times$ is the
sum of angular characters of weights $4,-4$,
by the two cosets of $\C^\times$ in $W_\R$.
Every finite-image parameter is trivial on this
connected circle. The same holds for any twist
by a character of $W_\R$, since conjugation by
$j$ inverts the circle, all its elements are
squares, and a character is invariant under
conjugation. Thus even allowing arbitrary
downstairs character twists of finite-image
matches cannot give this induction. A weak
realization by such a sum would give equality
everywhere by Lemma~\ref{pole} and the cyclic
result, contradicting the circle calculation.
This illustrates the limit of the construction
in Proposition~\ref{sa09}. It is no obstruction
to transfer by other methods.

\subsection{A comparison using one character induction}
\sectionopening{In this subsection, we prove that, since $\mathsf{SA}(F)$ and $\mathsf{SA}(K)$ hold (Proposition~\ref{trcondlist}(i)), every given weak induction from $K$ to $F$ is strong and every given weak restriction to $K$ is correct at all finite places, and that, independently, a given weak restriction is correct at infinity using weak induction to $F$ of one suitable unitary Hecke character of $K$ (Theorem~\ref{satest09}), which Theorem~\ref{mainthm09}(2) supplies. A direct argument gives this induction when some $L$ with $F\subseteq L\subseteq K$ has $[K:L]\le4$ and $L/F$ a tower of cyclic extensions (Corollary~\ref{wicases09}).}

We now apply Lemma~\ref{oneshift09} to a
given weak restriction. The auxiliary twist
is a character of $K$.

\begin{thm}\label{satest09}
Fix $K/F$.
\begin{enumerate}
\item By Proposition~\ref{trcondlist}(i), $\mathsf{SA}(F)$ and $\mathsf{SA}(K)$ hold.
Every given weak induction to $F$ of a
unitary sum over $K$ is strong.
\item Every given weak
restriction to $K$ of a unitary sum over
$F$ is correct at all finite places.
\item Independently, let a weak restriction of
a unitary sum $\pi$ over $F$ to $K$ be given.
Take one unitary Hecke character $\xi$ of $K$
suitable in the sense of \S\ref{sarch09} for
the archimedean parameters of $\res_{K/F}\pi$.
By Theorem~\ref{mainthm09}(2) this
$\xi$ admits weak induction to $F$, Hypothesis $(\mathrm{WI}_\xi)$. Then the
given restriction is correct at infinity.
\end{enumerate}
Part 3 requires no assertion of strong Artin.
\end{thm}
\begin{proof}
By Lemma~\ref{automatic} all weak matches in
the statement are unitary. For the first two
parts use the finite-place argument in
Theorem~\ref{upgradeT}. We detail how to supply
the auxiliary representations without the transfer hypotheses
of that theorem. In part 1, a finite-image
representation over $F$ is realized there, and its
restriction is realized over $K$, by
Proposition~\ref{sa09}. In part 2, a finite-image
representation over $K$ and its induction to $F$ are
realized by the same proposition. Thus each
of the two displayed pair comparisons at the
beginning of that proof, in its respective
direction, has the asserted functional equations
and local factor identities on the prescribed
side for these twists. This includes their duals.

To isolate the prime in that proof use a
finite-order twist trivial there and sufficiently
ramified at the other places above the same
rational prime, as in Step 1 of
Theorem~\ref{exact}. For the local twisting
representations use the finite quotient,
polynomial approximation and finite character
globalization in the same step. In particular
the twists and induced representations used
throughout this comparison have finite image.
No realization theorem for the fields over
which the inducing characters are chosen
is needed. The divisor comparison and the
recovery of the underlying Weil representation
and monodromy in Theorem~\ref{upgradeT} now
apply unchanged. The infinite places of part 1
follow from Lemma~\ref{ratlocal} alone.

For part 3 write $A$ for the weak realization
over $K$ and $B$ for the weak induction of $\xi$.
Then $B^\vee$ is a weak induction of $\xi^{-1}$
by compatibility of induction with duals. Also,
$A^\vee$ weakly realizes $\res_{K/F}\pi^\vee$.
Compare
\[
                  L_K(s,A\times\xi),\qquad
                  L_F(s,\pi\times B).
\]
Use the same comparison with $(A,\pi)$ replaced
by $(A^\vee,\pi^\vee)$ and independently with
$(\xi,B)$ replaced by $(\xi^{-1},B^\vee)$.
For each of these four comparisons we claim
that the archimedean shifts of the first
product are exactly those prescribed by
$(\res_{K/F}\pi)\otimes\xi$ with the indicated
replacements. At good places the products agree
by \eqref{projection} and
Proposition~\ref{factors}, also for the duals.
By Lemma~\ref{ratlocal} the parameter of $B$
at infinity is correct, so the second product
has the prescribed archimedean factors.
Divide the functional equations as in
Lemma~\ref{iso}. At each exceptional rational
prime the combined ratio of local factors and
reflected dual factors has zero divisor, since
a nonempty divisor would contain a vertical
progression which the other factors cannot
cancel. This uses no separation of the finite
poles of the original and reflected products.
Consequently the ratio of the corresponding
archimedean terms has zero divisor as well.
On the original side the shifts have real
parts strictly greater than $-1/2$ by the
tempered exponent bound used in
Theorem~\ref{upgradeT}, applied to $A$ and
to the prescribed family, with just a unitary
character twist. The reflected poles are
strictly to the right of $1/2$. Equality of
the original gamma divisors therefore follows.
Taking successive differences of pole
multiplicities as in that theorem gives
the claim, with complex gamma factors written
as pairs of real ones.
Applying Lemma~\ref{oneshift09} over $K$ now gives
part 3. In particular, there is no need for a
second induction hypothesis for the opposite
angular shift.
\end{proof}

\begin{cor}\label{wicases09}
Let $K/F$ be finite. Suppose there is a field $L$ with
$F\subseteq L\subseteq K$ such that $[K:L]\le4$ and $L/F$ is a
tower of cyclic extensions, the case $L=F$ included. This holds in
particular when $K/F$ is Galois with solvable group, with $L=K$,
and when $[K:F]\le4$, with $L=F$. Then every unitary Hecke
character $\xi$ of $K$ has a strong, hence weak, induction to $F$.
So Hypothesis $(\mathrm{WI}_\xi)$ holds for every such $\xi$ by this
direct argument, which gives part~3 of Theorem~\ref{satest09} for $K/F$
without Theorem~\ref{mainthm09}(2).
\end{cor}

\begin{proof}
If $K/F$ is Galois with solvable group, a composition series of
$\Gal(K/F)$ has cyclic quotients. By Galois theory its fixed fields
form a tower of cyclic extensions from $F$ to $K$. For the induction
from $K$ to $L$ there are four cases. If $L=K$ there is nothing to
do. If $[K:L]=2$ the extension is cyclic and
Theorem~\ref{cycthm} applies. If $[K:L]=3$ use Theorem~\ref{cub},
and if $[K:L]=4$ use Theorem~\ref{quartic}. In each case $\xi$ has
a strong induction $\Pi$ to $L$. It is an isobaric sum of cusps
over $L$, unitary by Lemma~\ref{automatic}. Theorem~\ref{cycthm}, applied to each cyclic step of $L/F$
and to each cusp of $\Pi$ in turn, gives a strong induction of
$\Pi$ to $F$. At every place the local parameters compose by
transitivity of induction in towers, proved after \eqref{projection}. So the result
is a strong induction of $\xi$ from $K$ to $F$. Matching at every
place includes matching at almost all finite places, so the
induction is also weak.
\end{proof}

When $K/F$ is itself a tower of cyclic extensions, or $[K:F]\le4$ and
the cusps have rank at most three, strong restriction is already known
by Theorems~\ref{cycthm}, \ref{cub} and~\ref{quartic}. A given weak
restriction then equals the strong one by strong multiplicity one, so
part~3 adds nothing. Restriction through rank three also holds along
any tower of cyclic, cubic and quartic steps, so the new cases are sums
containing cusps of rank at least four. Moreover in every case of the
corollary the normal closure $M$ of $K/F$ is solvable. Restricting to $M$
by Theorem~\ref{cycthm} and using strong multiplicity one, as in the proof
of Theorem~\ref{cmfull}, already identifies the given restriction at the
complex places of $K$ and at the real places of $K$ that stay real in
$M$. Part~3 adds only the remaining real places.

For a general unitary Hecke character $\xi$ of $K$, the scope of the
tower argument in Corollary~\ref{wicases09} is limited for the following
reasons. Global automorphic induction is known for cyclic extensions:
in the weak sense, for representations induced from cuspidal ones, by
Arthur and Clozel \cite[Chapter~III, Definition~6.1 and Theorem~6.2,
p.~215]{AC}, whose theorem allows any cyclic degree, and with local
information at every place by Henniart \cite{Hen}, whose abstract
states it for $E/F$ cyclic. To continue down a tower, each successive step
must handle the cuspidal constituents obtained at the previous step. These can have rank greater than one.

Thus this argument places the step of
degree at most four at the top, where only character induction is needed. Clozel and Rajan
\cite{CR} treat solvable base change, that is, restriction. Over a
solvable Galois extension, which is itself a tower of cyclic
extensions, induction is already given by Theorem~\ref{cycthm}.
When no field $L$ as in the corollary exists, the cyclic results
and Theorems~\ref{cub} and~\ref{quartic} alone do not furnish induction by this tower argument for a general
$\xi$. An example is a quintic $K/F$ whose closure group is the
dihedral group of order $10$, the Frobenius group of order $20$, $A_5$ or $S_5$. The restriction of the
expected induction to the normal closure $M$ is
$\sum_{g:K\hookrightarrow_F M}({}^g\xi)\circ N_{M/gK}$, a $\Gal(M/F)$-invariant sum of
$[K:F]$ Hecke characters of $M$. Recovering a sum over $F$ with the
induced parameters at every place from it is a descent problem for
this non-cuspidal sum. Theorem~\ref{solv} treats a single invariant
cusp, only up to a finite twist, and needs $M/F$ solvable.

This holds
for the dihedral and Frobenius groups but not for $A_5$ or $S_5$. The Galois group acts transitively on the five embeddings, and the map from embeddings to the indicated characters is equivariant. Its fibers have equal size, so there are either one or five distinct characters. The first case occurs, for instance, when $\xi=\eta\circ N_{K/F}$, since each term is then $\eta\circ N_{M/F}$ by transitivity of norms. In the second, none is invariant.
In neither case is the sum a single cusp. For $F=\Q$,
Proposition~\ref{icos} and Corollaries~\ref{s5}, \ref{icoscomp}
and~\ref{strongicos9} give strong induction of characters
$\xi\circ N_{K/\Q}$ pulled back from $\Q$, and of $\psi\circ N_{Kk/k}$ on
composita $Kk$ with cyclic towers, in some of these cases,
but not of a general $\xi$. Corollary~\ref{quintic9} extends
this, for quintic $K/\Q$ in the cases listed there, including closure
group $D_5$, to the characters $\chi\cdot(\psi\circ
N_{K/\Q})$ with $\chi$ a character of $\Gal(M/K)$, and records what
remains.

For general $\xi$ we know no published
result that identifies the induction. When $\xi$ has finite order,
Proposition~\ref{sa09} gives its weak induction under
$\mathsf{SA}(F)$. A character suitable for the archimedean parameters
has infinite order unless $K=\Q$, since its angular power at complex
places is positive and its imaginary exponents at distinct real places
differ. So this does not give $(\mathrm{WI}_\xi)$. Nor do the characters
of Proposition~\ref{icos}, Corollaries~\ref{s5}, \ref{icoscomp}
and~\ref{quintic9}: their imaginary exponents agree at the archimedean
places of $K$ over one place of $\Q$ or of $k$.

The argument for a general
extension in Theorem~\ref{singlethm} below
has two distinct tasks. It first constructs
weak realizations, using rational weak induction,
the converse theorem and Theorem~\ref{relthm}.
It then identifies their parameters at the
remaining places by Theorem~\ref{exact}.
The finite-character inductions in that step
are supplied by the first task. No global
parameter correspondence or
assertion of strong Artin enters either implication.

\section{A single weak induction criterion suffices}\label{single}
\sectionopening{In this section, we prove that if the induction to $\Q$ of every unitary cusp over every number field has a weak realization by an isobaric sum, then strong restriction and induction exist for every finite extension of number fields and every exponent set (Theorem~\ref{singlethm}). The proof uses the converse theorem with twists unramified on a fixed set of finite places and a finiteness statement for local parameters at a fixed prime (Lemma~\ref{uniform}).}

Applying Theorem~\ref{varymainthm} with \cite[Theorem~FB.6]{LiuSA} and the proportion statement of \cite[Definition~X.3\,(iv)]{LiuSA} supplies the premise of the following implication. We use the converse theorem with
twists unramified on a fixed set of finite places. We give the
argument in a form that includes rank two without a separate converse
theorem for that rank.

\begin{thm}\label{singlethm}
Suppose for every number field $K$ and unitary cusp $\sigma$ over
$K$, $\ind_{K/\Q}\sigma$ has a weak realization by an isobaric sum.
Then strong restriction and induction exist for every finite extension
of number fields and every exponent set.
\end{thm}

Lemma~\ref{automatic} gives unitarity of all the supplied sums.
We first work with one $K$ and only this hypothesis over $\Q$.
In particular we cannot apply Theorem~\ref{exact} yet. Let $B$ be
the weak unitary induction to $\Q$ of a unitary cusp $\tau$ of
rank $m$ over $K$, and $T$ the formal induced local family.

\begin{lem}\label{uniform}
Fix $p,K$ and an upper bound on $m$. If $\tau$ is unramified above
$p$, then $B_p$ and $T_p$ range over finitely many possible sums of
Weil--Deligne blocks up to independent unramified twists on each block.
Consequently for any fixed local parameter $V$ there is an integer
$c$ such that for every character $\xi$ of $\Q_p^\times$ with conductor
exponent $a(\xi)\ge c$, the two tensors
\[
 V\xi\otimes B_p,\qquad V\xi\otimes T_p
\]
have trivial standard Euler factors, also for their duals, and equal
epsilon factors. The same holds with $\xi^{-1}$, which has the same
conductor exponent, so the dual twists are covered.
\end{lem}
\begin{proof}
For $T_p$ each local summand is a sum of unramified twists of
$\Ind_{W_{K_w}}^{W_{\Q_p}}\one$, since an unramified character
extends by taking a root of its Frobenius value. For $B_p$ the
conductor exponent is bounded by Lemma~\ref{ratlocal}. Indeed the
power in the $s$-dependence of epsilon, after removing the common
additive-character term, is
\[
 a(r)+\dim r^{I_p}-\dim(\ker N)^{I_p}
\]
by \cite[(3.4.5) and (4.1.6), pp.~15, 20--21]{Tate} and the monodromy determinant.
The second contribution is nonnegative. Thus $a(r)$ is bounded.

We prove the finiteness for Weil constituents.
Remove unramified twists from each irreducible to give it finite
image, as in Theorem~\ref{upgradeT}. This preserves Artin conductors,
which add and are nonnegative. For an irreducible of degree $b$ let
$G$ be its faithful finite Galois image. By Jordan's theorem
\cite[Theorem 1.1]{Jor} it has an abelian normal subgroup $H$
of index bounded in terms of $b$. The field $L$ fixed by $H$
has bounded degree over $\Q_p$, so belongs to a finite list.
For this last fact first take the maximal unramified subextension,
unique for a given residue degree by lifting residue roots of unity.
The remaining totally ramified extension is generated by a
uniformizer since its valuation already requires the full ramification
degree. Its polynomial is Eisenstein by the valuations of the
conjugates and their product. Monic Eisenstein polynomials of fixed
degree form a compact set in the coefficient space. The extension
is locally constant up to isomorphism there by the simple-root
approximation argument above. Compactness and the finite number of
embeddings give the assertion.

Using the lower ramification groups $G_i$, the Artin exponent is
\[
 a_G(U)=\sum_{i\ge0}\frac{|G_i|}{|G_0|}\operatorname{codim} U^{G_i}
             \qquad\text{\cite[(3.4)]{BK}}.
\]
Since $H_i=H\cap G_i$ by the valuation definition,
$a_H(U)\le [G:H]a_G(U)$. The restriction to $H$ is a sum of
characters. Their conductors are bounded, so on inertia each factors
by local reciprocity through the units of $L$ modulo a fixed higher
unit group, by local class field theory. This bounds the order of the
image of inertia in $H$, hence in $G$. To see finiteness of the
Weil types up to twist, let $h$ be a common multiple of the orders of
the automorphism groups of all groups of at most this bounded inertia
order. Frobenius to power $h$ centralizes inertia, so acts by a scalar.
Twist it to one. The whole finite image now has order at most $h$
times the inertia bound. The same finite-extension argument and
finite group character theory give only finitely many irreducibles.
The possible symmetric powers are bounded by rank.

After tensoring with fixed $V$ we still have finitely many blocks
up to unramified twists. Choose the maximum of the finitely many
thresholds for killing inertia invariants and applying the formula
of \cite[\S3.3, before Proposition 3.3]{CST} to their Weil parts and
duals. Unramified twists translate $s$ in that formula and do not
change the threshold. In detail, the formula for $\xi$ above
the threshold for $U$ is $\eps(s,U\xi,\psi)=\det U(y)^{-1}
\eps(s,\xi,\psi)^{\dim U}$, with $y$ depending only on $\xi,\psi$.
The monodromy factor is trivial here, since the inertia invariants
vanish above the threshold.
Include $\one$ and $\nr{1}$ in the finite list used to choose the
threshold. Applying the formula to $\nr{1}$ identifies
$|y|^{-1}=\eps(s+1,\xi,\psi)/\eps(s,\xi,\psi)$. By
\cite[(3.4.5)]{Tate} the ratio for a general shift $z$ is then
$|y|^{-z}$. Hence translating $s$ by $z$ has exactly the effect of
including $\nr{z}$ in the determinant for each dimension.
Multiplying yields equality by the common dimension and determinant
of the two tensors before twisting: $\det B_p=\det T_p$ by
Lemma~\ref{ratlocal}, hence $\det(V\otimes B_p)=\det(V\otimes T_p)$.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{singlethm}]
Let $\pi$ be a unitary sum over $\Q$ of rank $n\ge3$.
Form the irreducible admissible restricted tensor product $\Pi$ over
$K$ of the irreducible local Langlands quotients with parameters
$\res_{K/\Q}\pi$, using spherical lines almost everywhere
\cite[\S1, pp.~159--160]{CPS}, \cite{Flath}. Its central character is the norm pullback of
the product of the central characters, hence trivial on $K^\times$.
Its standard Euler product converges absolutely in a right half-plane
by \eqref{pol} and \cite[(3.3)]{HT}. Indeed at a good place $w$ over
$p$ the roots are $f_w$th powers, of modulus at most $q_w^{1/2}$,
so $\Re s>3/2$ suffices there.

By \cite[Theorem~2.1, pp.~170--171]{CKPS}, for such an irreducible
admissible $\Pi$ with automorphic central character and absolutely
convergent standard product in a right half-plane, it suffices to find
one finite set $S$ of finite places and one Hecke character $\eta$ with
the following property. For every cusp $\tau$ of rank $1\le m\le n-1$
unramified at $S$ before twisting, the completed products for
$\Pi\times(\tau\eta)$ and its dual must be entire, bounded in vertical
strips and related by the prescribed functional equation. The conclusion
is an automorphic representation agreeing with $\Pi$ outside $S$.
It suffices to consider unitary $\tau$, since a real norm twist translates
$s$ and translates the dual variable $1-s$ in the opposite direction.

Take a nonempty finite set $P$ of rational primes containing all
finite ramification of $\pi$, and let $S$ consist of all places
above $P$. At each $p\in P$ apply Lemma~\ref{uniform} with
$V=\pi_p$ in parameter notation and $m\le n-1$. The threshold $c_p$
is independent of $\tau$ and its weak realization. Choose integers
$d_p\ge\max(c_p,3)$ and a character of $(\Z/p^{d_p}\Z)^\times$
nontrivial on $1+p^{d_p-1}$. Such a character exists even for $p=2$,
since characters of a finite abelian group separate points by its
decomposition into cyclic groups. Their Chinese remainder product has
conductor $\prod_{p\in P}p^{d_p}$. Take the corresponding finite-order
Hecke character $\xi$ of $\Q$ and put $\eta=\xi_K$.
Only now let $\tau$ vary among the indicated unitary cusps unramified at $S$, and let $B$ be its weak unitary induction to $\Q$.
We claim
\begin{equation}\label{testeq}
 L_K(s,\Pi\times(\tau\eta))= L_\Q(s,(\pi\xi)\times B)
\end{equation}
for completed products, also for duals, with identical global epsilon
factors. Here pair compatibility includes nonsupercuspidal parameters
\cite[\S\S2.1, 2.4]{Car} at the
finite places, and at the archimedean places it is \cite[\S3.2]{Cog} and
\cite[pp.~403--406, 408]{Kn}, as in the proof of
Theorem~\ref{upgradeT}.
By \eqref{projection} and Proposition~\ref{factors}, grouping the
left-hand Euler factors over $v$ gives the factor for
$(\pi_v\xi_v)\otimes T_v$. With trace-compatible additive characters,
\[
 \eps_v(s,(\pi_v\xi_v)\otimes T_v)=
 \prod_{w\mid v}\lambda_{w/v}^{nm}
       \eps_w(s,\Pi_w\times(\tau_w\eta_w)).
\]
The product of the $\lambda_{w/v}$ over all $v,w$ is one by
Lemma~\ref{ratlocal} and its proof. To replace $T_v$ by $B_v$ use
that lemma at infinity and Lemma~\ref{uniform} at $p\in P$.
Elsewhere $\pi_p\xi_p$ is a sum of unramified characters, so
Lemma~\ref{ratlocal} applies after translating $s$ for each summand.
This proves the claim.

The right side is a product of Rankin--Selberg functions of unitary
cusps. No constituent of $B$ can be contragredient up to an imaginary
norm power to a constituent of $\pi\xi$. Otherwise at any $p\in P$
their tensor would contain a one-dimensional unramified summand,
as a representation paired with its dual contains the identity line
also for the $\SL_2$ action. This contradicts the trivial Euler factor
there in Lemma~\ref{uniform}, since standard reciprocal polynomials
multiply. The pair functional equations therefore have no pole terms
\cite[Theorems~4.1--4.2]{Cog}.

For the strip bound, remove imaginary norm twists from both cusps
of each pair as in Lemma~\ref{pole}. They merely translate the argument.
The normalized cusps are not contragredient, so the completed pair
function $H$, including the conductor power, is entire of order one
by \cite[(3.7)--(3.8), p.~8]{HT}. On a line $\Re s=A$ sufficiently
far right, absolute convergence and the gamma integral
$|\Gamma(x+iy)|\le\Gamma(x)$ for $x>0$ give boundedness for $H$ and
the dual. The functional equation gives the same on $\Re s=1-A$.
Apply the maximum principle on rectangles between these lines to
$H(s)e^{\epsilon s^2}$ for $\epsilon>0$. On the horizontal sides
at height $\pm T$ the bound is
$\exp(O(T^{3/2})-\epsilon T^2+\epsilon A^2)$ by order one.
Let $T\to\infty$ and then $\epsilon\downarrow0$. This bounds $H$
throughout the strip, and likewise its dual. Removing conductor
powers preserves boundedness there. Taking $A$ arbitrarily large
and multiplying the finitely many factors proves the required bounds.
The converse theorem now gives an automorphic representation over
$K$ agreeing with $\Pi$ outside $S$.

Take its cuspidal support, with real exponents allowed, to get a sum
$A$ with the specified good parameters. Here we use the subquotient
statement of Langlands as recorded in \cite[\S12, proof of
Theorem 4, pp.~204--205]{CPS}. At almost all places the inducing data are
spherical, and the one-dimensional spherical line of normalized
parabolic induction has the union of their Satake multisets.
Indeed taking maximal compact invariants is exact by averaging, and
evaluation at the identity identifies this line with the tensor of
the inducing spherical lines by the Iwasawa decomposition. The
normalized Satake character is the product under block embedding,
equivalently the spherical constituent of the corresponding induction
from unramified characters \cite[\S12, proof of Theorem 4]{CPS}.

Since $A$ weakly realizes the restriction of a unitary sum, Lemma~\ref{automatic}
shows that all its real exponents vanish. This point matters for the
range of ranks needed above. In that lemma the trace bound for
restriction follows by reindexing the self-pair series of $\pi$,
and the pole argument takes place entirely over $K$. Thus we
never need to induce a constituent of $A$ to $\Q$, even if it
has rank $n$ or is ramified at a place of $S$.
This proves weak restriction in rank $n\ge3$.

For a rank-two cusp $\pi$ apply the argument to $\pi+\one$ of rank
three. Its unitary realization $A$ contains $\one_K$. In fact the
incomplete standard function is the product of the incomplete
$\zeta_K$ and the incomplete pair function of $\pi$ with the weak
induction of $\one_K$. The first has a simple pole at one and the
second cannot vanish there by Lemma~\ref{pole}. Thus the multiplicity
of $\one_K$ is at least one. Remove one copy and cancel at the good
places. Rank one is norm pullback. We have proved the second assertion
of \eqref{rat} using only the first. Apply Theorems~\ref{relthm}
and~\ref{exact}, in that order, to finish.
\end{proof}

\noindent\textbf{A fixed-field consequence.}
Fix $K/\Q$, an integer $n\ge3$ and a nonempty finite set $P$ of
rational primes. Put $S=\{w:w\mid p,\ p\in P\}$ in $K$.
Suppose weak isobaric induction to $\Q$ exists for every unitary
cusp of $K$ of rank at most $n-1$ unramified at $S$.
Then every unitary sum over $\Q$ of rank at most $n$ unramified
outside $P$ at the finite places has weak unitary restriction to $K$.

Indeed for each rank $3\le d\le n$ the preceding converse argument
uses only these inductions through rank $d-1$, with this same $S$.
The character $\xi$ may be chosen once for each given sum, before
choosing the twisting cusp. Lemma~\ref{uniform} concerns each supplied
weak match separately, with a bound uniform in that family.
For rank two the rank-three argument needs only ranks one and two,
and the additional induction of $\one_K$ is included since it is
unramified at $S$. Apply the argument to each cuspidal summand and
add the results. This conclusion concerns weak restriction for the
fixed field. The passage to arbitrary extensions in the theorem uses
the hypotheses for all fields and ranks.

\paperpart{Induction from counting and varying towers}\label{part:count}
\section{Induction from a simultaneous restriction count}\label{fromcount}
\sectionopening{In this section, we prove that the hypothesis $\mathcal C(k,k',L,M)$, a lower bound for the number of members of the full classes at suitable levels that have weak restrictions to $L$, to $M$ and to the fixed fields of all cyclic subgroups of $G=\Gal(M/k')$, implies weak unitary induction from $L$ to $k$ for every unitary cusp, without the tensor hypothesis of Theorem~\ref{hilbert} (Theorem~\ref{countind}). Corollary~\ref{auxcount} deduces both strong transfers for all finite extensions of number fields when, for the fields of Theorem~\ref{auxthm}, the data $k_0,k,k',M$ can be chosen so that $\mathcal C(k,k',L,M)$ holds.}

We isolate a sufficient arithmetic assertion. This
section removes the tensor hypothesis of
Theorem~\ref{hilbert} in the situation of
\S\ref{testassemble}. In particular the argument
will not assume that restrictions have already been
constructed over arbitrary fixed fields.

Let $k/F$ be CM unramified at all finite places.
Fix a finite Galois extension $M/k$ and
$k\subseteq k'\subseteq L\subseteq M$, with $k'/k$
a tower of cyclic steps. Write
\[
    A=\Gal(M/k),\qquad G=\Gal(M/k'),\qquad
    H=\Gal(M/L),\qquad P_D=M^D\quad(D\le G).
\]
Call the following hypothesis $\mathcal C(k,k',L,M)$.
For each sufficiently large fixed $h$, one can take
arbitrarily large odd primes $N$, then the two lines
of \S\ref{recovery} as far right as required, then
fixed angular gaps sufficiently large for
Theorem~\ref{spectmass} and split exceptional data
as in \S\ref{testassemble}, so that the following
holds. For every sufficiently large $x$ there is a level with
$\log T\in[x,2x]$ at which at least
\[
               \delta T^{N(N+1)/4}
\]
distinct members of the full classes at that level
have weak restrictions to $L$, to $M$, and to $P_C$
for every cyclic $C\le G$. Here $\delta>0$ may
depend on the fixed choices but is independent of
$x$. All restrictions in the condition concern
the same members. We may equivalently count
a subfamily meeting this lower bound. In particular
a uniform positive fraction in \eqref{ellipticdim}
at the indicated levels suffices by
Proposition~\ref{countfull}. The hypothesis makes no
assertion on the automorphy of a given cusp of $L$
after transfer.

\begin{thm}\label{countind}
Assume $\mathcal C(k,k',L,M)$. Weak unitary induction
from $L$ to $k$ exists for every unitary cusp. The
same is true from $P_D$ to $k$ and to $k'$ for
every elementary $D\le G$. For every unitary sum
$a$ over $k$ and finite-order character $\chi$ of
$L$ the pointwise product of the good-place arrays
of $a$ and $I_{L/k}\chi$ has a weak unitary realization
over $k$.
\end{thm}

The proof uses Theorem~\ref{spectmass} through
Lemma~\ref{elemcount}. For the role of Corollary~\ref{verifiedshell}
in the spectral estimate see \S\ref{familyroute}.

\subsection{The elementary fixed fields and a separating twist}\label{elemfixed}
\sectionopening{In this subsection, we show that under $\mathcal C(k,k',L,M)$ the two analytic hypotheses of \S\ref{analyticinput} hold for $L/k$ and for $P_D/k$ for every nilpotent $D\le G$ (Lemma~\ref{elemcount}), and that the induction to $k$ of a unitary cusp over such a $P_D$, twisted by a separating character at a large place of $k$ split completely in $M$, has a weak realization by one unitary cusp (Lemma~\ref{separateind}).}

Throughout the proof, operations $R,I$ on power
traces initially mean the formal operations of
\S\ref{analyticinput}, or the corresponding actions
on semisimple local parameters. An identity on
arrays means equality at every positive power outside
a finite set of places. We explicitly indicate when
an array has an automorphic realization. The formal
operations are transitive and satisfy the double
coset formula, by the coset computation for \eqref{loc}.
We write $R_D^J,I_D^J$ for the operations between
$P_D$ and $P_J$ when $D\le J\le G$, using the lower
index for the smaller subgroup.

\begin{lem}\label{elemcount}
Under $\mathcal C(k,k',L,M)$ the two analytic
hypotheses of \S\ref{analyticinput} hold for $L/k$
and for $P_D/k$ for every nilpotent $D\le G$.
\end{lem}
\begin{proof}
For $L/k$ this follows from Theorem~\ref{spectmass}
and Corollary~\ref{geomtoanalytic}. To check the
same assumptions with $P_D$ replacing $L$ it suffices
to exhibit a weak restriction of each counted member
$\Pi$ to $P_D$. Choose $N>[M:k]$. Write $B_M$ for
its weak restriction to $M$. It is cuspidal. Indeed
apply Proposition~\ref{simstrong} with middle field
$M$ at a deep place. There the parameter is irreducible
of prime rank, remains irreducible upon restriction
and is the actual parameter of $B_M$. This is impossible
for a sum with more than one constituent. The cusp is
$A$-invariant by uniqueness. Its central character is
the norm pullback of $\omega_\Pi$ by rank-one
uniqueness at the good primes.

For a nilpotent $D$ use a chain
$1=D_0\subset\cdots\subset D_j=D$ of subgroups normal
in $D$ with successive prime cyclic quotients. Indeed
a nontrivial finite nilpotent group has nontrivial
center, in which we can choose a subgroup of prime
order and continue on the quotient. Descend $B_M$
successively, requiring the prescribed norm pullback
of $\omega_\Pi$ as determinant at each stage.
Inductively the preceding cusp is $D$-invariant.
Cyclic descent gives a cusp by Theorem~\ref{cycthm}.
Its determinant differs from the required one by
a character killed upstairs, hence a character of
the cyclic quotient by reciprocity. Raising to the
$N$-th power is invertible on this character group.
Therefore exactly one of the cyclic twists has the
required determinant. By the description of the
fibres this determines the descent uniquely, and
this uniqueness restores $D$-invariance since $D$
acts on both fields and preserves the prescribed
determinant.

Denote the resulting cusp by $B_D$. For cyclic
$C\le D$, the extension $P_C/P_D$ is a tower of
cyclic steps by the normalizer argument in
\S\ref{nillocal}. Restrict $B_D$ to $P_C$. The
result is cuspidal because its further restriction
is $B_M$. It has the prescribed determinant and
is therefore the given weak restriction $B_{P_C}$
by the same uniqueness, now using $M/P_C$ cyclic.
Here the given weak restriction also has restriction
$B_M$ by weak uniqueness and so is itself cuspidal.
For a good place of $P_D$ choose a place above it
in $M$ and let $C$ be the decomposition subgroup
in $D$. It is cyclic and the completion of $P_C$
is unchanged. Only finitely many $C$ occur, so one
may discard the bad places for all these comparisons.
The equality on $P_C$ then gives the required good
parameters on $P_D$ at every remaining place.
Thus the count for $P_D$ is at least the same, and
Corollary~\ref{geomtoanalytic} applies.
\end{proof}

\noindent\textbf{Reducing the list of fixed fields.}
In $\mathcal C(k,k',L,M)$ it suffices to require weak restrictions
of the same counted members to $L$ and to one $P_C$ for each
$G$-conjugacy class of maximal cyclic subgroups $C$ of $G$.
Here maximal means maximal under inclusion among cyclic subgroups,
so for $G=1$ we include $C=1$. If $H$ is nilpotent the separate
requirement at $L$ can also be omitted.

Indeed, transport a realization over $P_C$ by $g\in G$ to
$P_{gCg^{-1}}$. It still realizes the prescribed restriction
at almost all places since $g$ fixes $k$ and permutes the places
over each place of $k$. Every cyclic subgroup $B$ lies in some
such $gCg^{-1}$. The extension $P_B/P_{gCg^{-1}}$ is cyclic,
so cyclic base change gives the desired realization over $P_B$
by transitivity of local restriction at the good places. This
includes $B=1$, giving the comparison over $M$.

If $H$ is nilpotent, discard the finitely many ranks $N\le[M:k]$.
The descent in the proof of Lemma~\ref{elemcount} with $D=H$
only uses these cyclic comparisons. In particular the application
of Proposition~\ref{simstrong} there takes $M$ as middle field,
so it needs no prior comparison over $L$. This gives the restriction
to $P_H=L$. All these operations apply member by member, preserving
the level and the constant $\delta$. The reverse implication follows
by dropping requirements.

For example, suppose at each chosen level a common finite set of
members has size $m\ge cT^{N(N+1)/4}$ with $c>0$ fixed.
If the fractions failing the respective requirements in the reduced
list sum to at most $1-\epsilon$ for a fixed $\epsilon>0$, at least
$\epsilon m$ members meet all of them, by the union bound. This gives
$\delta=c\epsilon$ with the same order of choices. Separate positive
fractions without control of their intersection do not suffice
for this counting argument.

Fix a nilpotent $D\le G$, set $P=P_D$ and let
$v$ be a sufficiently large finite place of $k$
splitting completely in $M$. Call a twist $\eta$
of $P$ separating at $v$ if its characters on the
unit groups at the places of $P$ over $v$ are
pairwise distinct. We may take them all nontrivial,
and prescribe simultaneously trivial characters at
any other fixed finite set. For finite-order twists
this follows by choosing distinct residue characters,
extending trivially on a uniformizer and applying
\cite[Theorem~2.2]{Wang}. Any additional finite local
characters of finite order away from $v$ can likewise
be prescribed. We can always find such a $v$ off
a fixed finite set by \cite[V, Theorem~3.23]{Mil}.

\begin{lem}\label{separateind}
Under $\mathcal C(k,k',L,M)$ let $\tau$ be a unitary
cusp over $P$ unramified above $v$ and let $\eta$
be a finite-order separating twist there. Then
$I_{P/k}(\tau\eta)$ has a weak realization by one
unitary cusp.
\end{lem}
\begin{proof}
Put $u=\tau\eta$. Apply \eqref{weight} and the
formal double coset formula before passing to the
limit. This gives
\[
 [I_{P/k}u,I_{P/k}u]_t=
   \sum_{x\in D\backslash A/D}
     [R^{D}_{J_x}u,\ R^{xDx^{-1}}_{J_x}({}^{x}u)]_t,
       \qquad J_x=D\cap xDx^{-1},
\]
using the same notation over the subgroups of $A$.
Both restrictions on each intersection are genuine
unitary sums by cyclic towers inside the two
nilpotent groups. At a place of the intersection
field above $v$, the two inducing places of $P$
are distinct if $x\notin D$. Indeed the decomposition
group in $A$ is trivial, and for a lift $y$ the
two restrictions of $y$ and $x^{-1}y$ to $P$
agree precisely when $x\in D$. The two local inertia
actions are distinct scalar characters, by the strong
cyclic transfers and unramifiedness of $\tau$ there.
Hence the two sums have no common cusp. Orthogonality
leaves only the identity double coset, with limit
one. By Lemma~\ref{elemcount} some unitary cusp
$\pi$ has $[I_{P/k}u,\pi]\ge1$. Cauchy--Schwarz
forces equality and $\|I_{P/k}u-\pi\|_t^2\to0$.
The second analytic hypothesis gives actual weak
agreement.
\end{proof}

\subsection{Two applications of the converse theorem}\label{twoconverse}
\sectionopening{In this subsection, we apply the converse theorem \cite[Theorem~2.1]{CKPS} twice under $\mathcal C(k,k',L,M)$: first to show that for every nilpotent $D\le G$ the restriction to $P_D$ of every unitary sum over $k$ has a weak unitary realization (Proposition~\ref{selectres}), whose local components are compared with those of the original in Lemma~\ref{selectlocal}, and then to obtain weak unitary induction from $P_D$ to $k$ (Proposition~\ref{selectind}).}

We will use \cite[Theorem~2.1, pp.~170--171]{CKPS}
in the following form. For a rank $n\ge3$ candidate
one fixes a finite set of finite places and one
Hecke character. The twists must be nice for all
cusps of ranks $1,\ldots,n-1$ unramified on the set,
multiplied by that one character. Here niceness
requires both completed products to be entire and
bounded in vertical strips, with their prescribed
functional equation. In both applications we use
the restricted tensor product of the irreducible
local representations of the candidate parameters
\cite[\S1, pp.~159--160]{CPS}, \cite{Flath}. Its central character
is automorphic, by norm pullback in the first
application and the transfer determinant formula
of Lemma~\ref{ratlocal} in the second. The standard
Euler product converges absolutely sufficiently far
right by \eqref{pol} and the local cusp bounds of
\cite[(3.1)--(3.3)]{HT}. We twist by unitary cusps
since twisting one by a real power just translates
the variable. The local factors used by the converse
theorem are the pair factors of the parameters, as
in the proof of Theorem~\ref{singlethm}. In both
applications all induction constants cancel globally
by Proposition~\ref{factors} and the proof of
Lemma~\ref{ratlocal}.

In each case the converse theorem gives automorphy
away from finitely many places. Take the cuspidal
support as in \cite[\S12, pp.~204--205]{CPS}. Its
isobaric sum has precisely the required unramified
multisets, by exactness of compact invariants on the
spherical parabolic induction as explained after
\eqref{testeq}. Lemma~\ref{automatic} then gives
unitarity. We will need no assertion about the
cuspidal support at the exceptional places of this
construction.

\begin{prop}\label{selectres}
Assume $\mathcal C(k,k',L,M)$. For every nilpotent
$D\le G$ and unitary sum $\pi$ over $k$ the array
$R_{P_D/k}\pi$ admits a weak unitary realization.
\end{prop}
\begin{proof}
Write $P=P_D$ and $n=\rk\pi$. First assume $n\ge3$.
Use a finite set $U$ of finite places of $k$ containing all
finite ramification of $\pi$, and a further split
place $v$ as in Lemma~\ref{separateind}, outside $U$.
For the converse theorem over $P$ use all places
above $U\cup\{v\}$. Choose $\eta$ separating over
$v$, nontrivial on every residue unit group there
and trivial above $U$. For every unitary cusp $\tau$ of rank at most $n-1$
unramified above this set, let $B$ denote the
weak unitary induction of $\tau\eta$ from
Lemma~\ref{separateind}, $T$ the formal induction.

At each $u\in U$ apply Lemma~\ref{uniform}, now
over $k_u$, to $B_u,T_u$ and $V=\pi_u$ for the
whole range of ranks $\rk\tau\le n-1$. That lemma
applies here: $T_u$ is a sum of
unramified twists of the finitely many local
permutation modules of $P/k$, as $\tau\eta$ is
unramified there. Lemma~\ref{ratlocal} gives equality
of conductor exponents and determinants with $B_u$.
The bounded-degree finite-extension, inertia and
stability arguments in Lemma~\ref{uniform} apply
word for word with local field $k_u$. In particular
the thresholds are independent of $\tau$. Choose
a finite-order character $\xi$ of $k$ above these
thresholds and trivial at $v$ by \cite[Theorem~2.2]{Wang}.
Use $\eta\xi_P$ as the single fixed twist, where
the subscript denotes norm pullback.

For the restriction candidate $\Pi_P$ we have
\[
   L_P(s,\Pi_P\times(\tau\eta\xi_P))
                    =L_k(s,(\pi\xi)\times B),
\]
also for duals and with the same global epsilon
factors. Indeed the restriction and induction formulas
turn the left side into the pair with $T$.
At $u\in U$ the stability just proved compares the
tensors with $B_u,T_u$, including triviality of both
Euler factors. At every other finite place use
Lemma~\ref{ratlocal} after twisting by $\xi$ and
translating by the unramified characters of $\pi$.
At infinity that lemma gives the parameters themselves.
The right side has no pole. At $v$, the local parameter
of $B$ is the prescribed tame one by
Theorem~\ref{tamelocal}, since the finite characters
there were taken on residue units. Inertia has no
trivial summand, whereas every constituent of
$\pi\xi$ is unramified at $v$. This excludes every
contragredient match up to imaginary twist. The
required entireness, boundedness and functional
equation for both products follow from
\cite[Theorems~4.1--4.2]{Cog} and \cite{GelSha}. This proves the weak
restriction assertion in ranks at least three.

Rank one is norm pullback. For $n=2$ take two
characters $\lambda_1,\lambda_2$ with distinct
pullbacks to $P$, for instance two different
imaginary powers of the norm. Let $A_i$ realize
the restriction of $\pi+\lambda_i$. Then weak
uniqueness gives
$A_1+\lambda_{2,P}=A_2+\lambda_{1,P}$.
The first sum must therefore contain $\lambda_{1,P}$
in $A_1$. Remove it and cancel the identified
multisets at all good places. The empty sum needs
no argument.
\end{proof}

\begin{lem}\label{selectlocal}
Let $\rho$ be a unitary cusp over $k$ and let
$B_D$ be the weak restrictions of Proposition~\ref{selectres}.
Fix a nilpotent $D\le G$ and $P=P_D$. At a place
$w$ of $P$ over $v$ of $k$ the following hold.
\begin{enumerate}
\item The parameters of $(B_D)_w$ and $\rho_v|_{P_w}$
agree at infinity. They agree at any finite $w$
where $\rho_v$ is unramified.
\item If $v$ is unramified in $M/k$, the two standard
$L$- and epsilon factors agree after any common
finite-order local character twist, also for duals
and after translation by any unramified character.
\end{enumerate}
\end{lem}
\begin{proof}
For infinity apply Lemma~\ref{cycprobe} with
$P$ as middle field. All its cyclic comparisons are
provided by Proposition~\ref{selectres}, and $k$ is
totally imaginary.

At a finite place where $\rho_v$ is unramified,
its restriction to the completion of $k'$ still has
trivial inertia. Proposition~\ref{selectres} supplies
all the nilpotent comparisons, with $P$ as middle
field. Proposition~\ref{simstrong} proves part 1.

For part 2 fix $y$ above $w$ in $M$ and let
$u=y|_{k'}$. The decomposition group $C$ of
$y$ in $G$ is cyclic. Put
$U_C=(B_C)_{y|_{P_C}}$ over $M_y^C=k'_u$,
and $a=R_{k'/k}\rho$ by cyclic towers. Use the
\emph{integral} expression of Lemma~\ref{brauer}
\[
    \one_G=\sum_j n_j\Ind_{D_j}^G\lambda_j ,
    \qquad
    a\ \sim\ \sum_j n_j I_{D_j}^G(B_{D_j}\lambda_j).
\]
Here the $D_j$ are elementary, the $\lambda_j$ are
linear characters, also viewed as finite characters
of $P_{D_j}$ by reciprocity, and the second equality
is weak by the projection formula. No automorphy of
these inductions has been used.

At $u$ the \emph{formal} right side is $U_C$ in the
group of virtual local parameters. Indeed, partition
$G/D_j$ into $C$-orbits as in \eqref{UJ}. At $xD_j$
the group $C_x=C\cap xD_jx^{-1}$ gives the common
intersection. The restrictions of $B_C$ and $\tw{x}{B_{D_j}}$
to $P_{C_x}$ are strong by cyclic towers and agree
by weak uniqueness, since both are weak restrictions
of $\rho$. Their local parameters at the chosen place
are therefore the restriction of $U_C$ to $M_y^{C_x}$.
The orbit contributes
\[
          U_C\otimes
              \Ind_{C_x}^{C}(({}^x\lambda_j)|_{C_x}) .
\]
Summing gives $U_C$ by the finite-group identity
restricted to $C$.

Move the negative terms to the other side before
applying Lemma~\ref{ratlocal}, which applies to
two sums of formal inductions by the argument
following \eqref{artinprobe}. Tensor locally with a
finite character of $P_w$ induced to $k'_u$, possible
since $P_w/k'_u$ is unramified and cyclic. Cancel
the common factors in this multiplicative equality
of meromorphic functions. We obtain equality for
$a_u$ and $U_C$ after tensoring with this induced character, including
epsilon factors and duals. The integral coefficients
above matter, since using a multiple of the trivial
character would compare only powers of epsilon
factors. Restricting to $P_w$ and twisting there
gives the desired comparison by \eqref{projection}
and Proposition~\ref{factors}, as the lambda factors
have the same dimension exponents. Indeed $a_u$ is
the restriction of $\rho_v$ and the restriction of
$U_C$ to $P_w=M_y^{C\cap D}$ equals $(B_D)_w$
by the same strong intersection comparison, now
with $C,D$. Here the completion of $P_{C\cap D}$
above $w$ is $P_w$ itself. Unramified characters
translate the variable. This proves part 2.
\end{proof}

\begin{prop}\label{selectind}
Under $\mathcal C(k,k',L,M)$, weak unitary induction
exists from $P_D$ to $k$ for every nilpotent $D\le G$.
\end{prop}
\begin{proof}
Write $P=P_D$ and take a unitary cusp $b$ over $P$,
with induction candidate $\Pi_k$ of rank $n$.
If $P=k$ there is nothing to prove. For $n=2$
and $P\ne k$ the extension is quadratic, covered by
Theorem~\ref{cycthm}. Assume $n\ge3$.

Take as exceptional set the places of $k$ under
finite ramification of $b$, the finite ramification
of $M/k$, and a further place $v_0$ of $k$ split
completely in $M$ outside the two preceding sets. Choose one
finite character $\xi$ of $k$ ramified at $v_0$.
For each unitary cusp $\rho$ over $k$ of rank at most $n-1$ unramified
on the exceptional set use Proposition~\ref{selectres}
and write $B_D$ for the weak restriction to $P$.
We claim
\[
         L_k(s,\Pi_k\times(\rho\xi))
                 = L_P(s,b\times (B_D\xi_P)),
\]
also for duals and with the same global epsilon
factors. The left side uses the formal restriction
of $\rho$ by induction of parameters. At the
exceptional places and infinity that restriction
is exactly the parameter of $B_D$ by part 1 of
Lemma~\ref{selectlocal}. Elsewhere $M/k$ is
unramified and the local parameters of $b$ are
sums of unramified characters. Part 2 of that lemma
therefore gives the claim, including at any additional
ramification of $\xi$.

Above $v_0$ all components of $B_D$ and $b$ are
unramified and the twist remains ramified, since
$v_0$ splits completely. This excludes a contragredient
match up to imaginary norm twist. As before the pair
functional equations and strip bounds of
\cite[Theorems~4.1--4.2]{Cog} and \cite{GelSha} verify the converse
hypotheses, now over $k$. This proves the proposition.
\end{proof}

\subsection{Induction to intermediate fields in a cyclic tower}\label{moveup}
\sectionopening{In this subsection, we show that if $P/U'/U$ is a tower with $U'/U$ cyclic, then weak unitary induction from $P$ to $U$ for every unitary cusp implies weak unitary induction from $P$ to $U'$ (Lemma~\ref{moveind}); with Proposition~\ref{selectind} this gives, under $\mathcal C(k,k',L,M)$, weak unitary induction from $P_D$ to $k'$ for every nilpotent $D\le G$.}

\begin{lem}\label{moveind}
Let $P/U'/U$ be a tower with $U'/U$ cyclic.
If weak unitary induction exists for every unitary
cusp from $P$ to $U$, it exists from $P$ to $U'$.
\end{lem}
\begin{proof}
The assertion is clear for $U'=U$. Put
$J=\Gal(U'/U)$ and $m=|J|$. Fix a unitary cusp
$b$ over $P$. For each $x\in J$ write $Y_x$ for
the conjugate by $x$ of the formal family $I_{P/U'} b$.
Then
\[
       W(\chi)=R_{U'/U} I_{P/U}(b\chi_P)
               \ \sim\ \sum_{x\in J}Y_x\,{}^x\chi
\]
is an actual unitary sum for every unitary character
$\chi$ of $U'$, using cyclic restriction. This is the
local coset identity. At a finite place of $U$ where
$P/U$ is unramified and $b$ unramified above it,
the identity is valid on the full parameters whenever
$\chi$ has tame components there. Indeed the formal
induced parameters are tame there, so
Theorem~\ref{tamelocal} gives equality before the
strong cyclic restriction. All $Y_x$ are unramified
there before twisting.

At such a place of sufficiently large norm $q$ one
can choose $\chi$ with the $m$ representations $\tw{x}{\chi}$
distinct on inertia at any fixed place of $U'$ above
it, and unramified at all finite places of $U'$
outside those above this place.
To see this let $f$ be the residue degree and index
the places over it by $j=1,\ldots,m/f$. Via embeddings
in a fixed residue field use the $j$-th power of
a common primitive character of its multiplicative
group. The representations have exponents $jq^a$,
$0\le a<f$, modulo $q^f-1$. When $q>m+1$ they lie
strictly between zero and $q^f-1$, and are distinct
since $q$ divides none of the $j$.
Lemma~\ref{units} globalizes these prescriptions.

The finite differences in Lemma~\ref{normal} now
apply with $U',U$ in place of the normal closure
and ground field there. Explicitly, choose $m$
distinct such places and corresponding characters
$\eta_i$ and put $\eta=\prod_i\eta_i$. For any
bijection $i\mapsto x_i$ onto $J$, the alternating
sum \eqref{difference}, with
$(\eta_i)_{x_i}={}^{x_i}\eta_i$, vanishes:
the coefficient of every $Y_x$ contains a zero
factor. Fix one place upstairs over each selected
place to read the representations. Require $\chi$ to be
unramified at \emph{every} place of $U'$ over the
selected places of $U$. Then any constituent
of $W(\eta\chi)$ has a nonempty set of inertia representations
at each place. In each bijection some set must be
the singleton $\{x_i\}$, by the local assertion for
the terms missing $i$ and weak uniqueness. Averaging
over bijections gives at most one such match, with
equality only for singleton sets at every place.
Since two different singleton representations would permit
two matches, all are equal. Fix $x$ and denote this
part by $W_x(\chi)$. Taking the alternating sum on
$m-1$ indices assigned all representations other than $x$,
keeping the last twist fixed, leaves only the formal
$Y_x$ term. Hence the sum at $\chi$ is the sum at
one twisted by $\tw{x}{\chi}$. Comparing cusps with
representation $x$ at all places gives
$W_x(\chi)=W_x(1)\tw{x}{\chi}$.

Set $B_x=W_x(1)(\tw{x}{\eta})^{-1}$. At a fresh
large good place where all $B_x$ are unramified
choose $\chi$ separating there as above. The full
local comparison for $W(\eta\chi)$ identifies
$B_x$ with $Y_x$ there by the distinct inertia
characters and cancellation. This works at every
place above each such base place. Taking $x=1$
proves the result.
\end{proof}

In particular Proposition~\ref{selectind} and
iteration along $k'/k$ give weak unitary induction
$I_D^G$ for all nilpotent $D\le G$.

\subsection{Positive integral bases for the formal arrays}\label{formalbasis}
\sectionopening{In this subsection, we show, without using the transfers just constructed, that the integral span $\Lambda_J$ of the formal inductions $I_D^Jb$ from elementary subgroups $D\le J$ carries a positive definite integral form for which restriction and induction are adjoint (Lemma~\ref{cyclicdetect}), and that it has an integral orthonormal basis of positive ranks in which restriction and induction have nonnegative integer entries (Proposition~\ref{positivelattice}). We then complete the proof of Theorem~\ref{countind} and prove Corollary~\ref{auxcount}.}

This step is independent of the existence of the
weak transfers just constructed. For $J\le G$ let
$\Lambda_J$ be the integral span of the good-place
arrays
\[
                I_D^J b,\qquad
          D\le J\ \text{elementary},\quad
          b\ \text{a unitary cusp over }P_D .
\]
As before we identify two arrays only when they
agree at all powers almost everywhere. Rank is an
additive function on this group. Indeed at a good
prime an integral sum of arrays defines a quotient
of reciprocal polynomials with nonzero leading
coefficients, determined by the power traces, using
\eqref{pol}. Rank is the numerator degree minus
the denominator degree. This remains unchanged on
cancelling common factors.

\begin{lem}\label{cyclicdetect}
The limits $[u,v]$ give a positive definite integral
form on $\Lambda_J$. Restriction and induction for
subgroups preserve the respective groups of arrays
and are adjoint for these forms.
\end{lem}
\begin{proof}
Formal induction preserves these groups by transitivity.
In restricting to $J'\le J$ apply the double coset
formula to $I_D^J b$. Each summand comes from
$J'\cap xDx^{-1}$, an elementary group, with actual
restriction from $xDx^{-1}$ by a cyclic tower.
Hence it belongs to $\Lambda_{J'}$. Adjointness
holds before taking limits by \eqref{weight}.
On generators it gives
\begin{equation}\label{formalgram}
 [I_D^J b,I_{D'}^J b']
  =\sum_{x\in D\backslash J/D'}
     \big\langle R_{D_x}^D b,
         R_{D_x}^{xD'x^{-1}}(\tw{x}{b'})\big\rangle ,
    \qquad D_x=D\cap xD'x^{-1},
\end{equation}
by applying both adjunctions and Mackey at each $t$,
then taking limits for the actual cyclic-tower
restrictions. The ordinary cusp pairing on the right
is integral, and the limiting form is positive
semidefinite.

If $[u,u]=0$, \eqref{weight} implies that $R_C^J u$
has norm zero for every cyclic $C\le J$. These
restrictions are actual virtual sums, since even
the remaining inductions in $C$ are through cyclic
towers. Hence they vanish by cusp orthogonality.
Discard the finitely many bad places for all such
equalities and the ramification of $M$. At a remaining
place of $P_J$ take the decomposition group $C$ of
a lift to $M$ inside $J$. This $C$ is cyclic and
the completion of $P_C$ at the place below the lift
is unchanged. Thus $u$ vanishes there at every power.
This proves positive definiteness with precisely
the claimed equivalence of arrays.
\end{proof}

\begin{prop}\label{positivelattice}
Each $\Lambda_J$ has an integral orthonormal basis
of positive ranks. In these bases restriction and
induction have nonnegative integer entries. A twist
by a unitary character of $P_J$ permutes the basis.
\end{prop}
\begin{proof}
\emph{Compatible elementary descents.}
Choose a unitary cusp $\beta$ over $M$ and put
$S=\Stab_G\beta$. We need a finite $S$-invariant
character $\nu$ of $M$ and coherent single descents
$d_D$ of $\beta_0=\beta\nu$ to $P_D$ for the elementary
subgroups $D\le S$. Here coherence means compatibility
under further restriction and conjugation by $S$.
We explain why the construction in the proof of
Theorem~\ref{main} applies with no assumption
$(\cond_M)$ on all transfers.

For each Sylow $P$ of $S$ chosen one per prime,
take $\nu_P$ by Theorem~\ref{solv} over $M^P$,
and form $\nu=\prod_P(\prod_{gP\in S/P}
\tw{g}{\nu_P})^{a_P}$ with $\sum_P a_P[S:P]=1$.
For $S=1$ take its one subgroup, $a_1=1$ and
$\nu_1=1$.
The determinant argument in the subsection
on making elementary descents compatible first gives
single descents $b_D$ of $\beta_0$ to every such $P_D$.
Indeed that part uses only twists over Sylows,
their intersections and elementary subgroups, the
extension criterion of Theorem~\ref{solv} on those
groups, and induction of finite Galois characters
followed by determinant. These are available since
all these groups are nilpotent. In particular each
twist at intersections is compared after restricting
by a cyclic tower.

Use the \emph{formal} element $V=\sum_P a_P I_P^S b_P$
of $\Lambda_S$. For elementary $D\le S$,
\[
    R_D^S V=\sum_P a_P\sum_{x\in D\backslash S/P}
        I_{D\cap xPx^{-1}}^D
        R_{D\cap xPx^{-1}}^{xPx^{-1}}(\tw{x}{b_P})
\]
is an actual virtual sum. All transfers on the right
are through cyclic towers. Before the signs, each
cuspidal constituent restricts to copies of $\beta_0$
by positivity and further restriction to $M$.
Moreover $R_1^S V=\beta_0$ by the index identity.
Use Lemma~\ref{labels} only over $M/P_D$ to write
this virtual sum as $b_D[r_D]$ for a virtual
ordinary representation $r_D$ of $D$ of dimension
one. The condition $(\cond_E)$ used in its proof holds here directly, since
every inclusion between subgroups of the nilpotent
$D$ gives a tower of cyclic extensions. As in
Theorem~\ref{main} put $d_D=b_D\det r_D$.
Replacing $b_D$ by a twist by a character $\alpha$
of $D$ twists $r_D$ by $\alpha^{-1}$, multiplying
its determinant by $\alpha^{-1}$. This proves
independence since all single descents are of that
form. Transitivity of formal restriction on $V$ and
transport of these restrictions under $S$, followed
by weak uniqueness on the elementary groups, give
the stated coherence.

\emph{The orthonormal basis.}
Put $\theta=\nu^{-1}$ and use the central extension
$\widetilde S=\Gamma_{P_S}/\ker\theta$ by
$Z=\Gamma_M/\ker\theta$, writing $\widetilde D$ for
a preimage in this extension. Let $R(\widetilde D\mid\theta)$
denote the integral character group with prescribed
central character on $Z$. Lemma~\ref{labels} now
identifies $d_D[r]$, for $r$ irreducible of
$\widetilde D$ with this character, with the
cusps restricting to copies of $\beta$, when
$D$ is elementary in $S$. The representations are compatible
under restriction and conjugation. This follows
from the corresponding properties of $d_D$ and
the good tensor formula in Lemma~\ref{labels}.
Conjugation within $S$ uses any lift to $\widetilde S$,
with the same result by centrality.

For $J\le G$ and $S_J=S\cap J$ define a map
on generators of $R(\widetilde S_J\mid\theta)$ by
\begin{equation}\label{formallabel}
       \Ind_{\widetilde D}^{\widetilde S_J} r
                      \longmapsto I_D^J d_D[r],
            \qquad D\le S_J\ \text{elementary}.
\end{equation}
These elements generate integrally. In fact apply
Lemma~\ref{brauer} on $\widetilde S_J$ and project
to central character $\theta$ as in Lemma~\ref{labels}.
A subgroup $B$ there is replaced by $BZ$, and the
image $BZ/Z$ of an elementary $B$ is elementary by
the coprime splitting. Thus the required preimages
and representations suffice.

The map preserves Gram matrices. In \eqref{formalgram}
for the images, any term with $x\notin S$ vanishes
since a common constituent would restrict to a
nonempty sum supported on both $\beta$ and
$\tw{x}{\beta}$. The remaining double cosets to consider are
precisely those for $S_J$ and also those upstairs,
since both preimages contain $Z$. For each such
intersection the two untwisted descents agree by
coherence. The inner product of the two resulting cusp
sums is exactly that of the restricted transported
finite representations by Lemma~\ref{labels} over
the elementary intersection. This proves the
Gram identity by the finite-group double coset
formula. Lemma~\ref{cyclicdetect} shows that all
relations go to actual weak equalities.

Use one $\beta$ for each $J$-orbit of upstairs cusps.
The images from distinct orbits are orthogonal by the
same intersection argument. They span $\Lambda_J$.
Indeed for a generator $I_D^J b$ choose a constituent
$\beta$ of $R_1^D b$, conjugating $D,b$ by $J$ to
use the chosen representative. Proposition~\ref{fib}
inside $D$ gives $b=I_{D\cap S}^D d_{D\cap S}[r]$
for a suitable representation by Lemma~\ref{labels}.
Transitivity gives the assertion. Therefore
\eqref{formallabel} over the different orbits is
an integral isometry onto $\Lambda_J$. The image
of an irreducible representation $r$ at $S_J$ has rank
\[
              [J:S_J]\,\rk(\beta)\dim r ,
\]
since this rank formula holds on the generators
and is additive. Thus the irreducible representations give
an orthonormal basis of positive ranks.

\emph{Positivity.}
Such an integral basis is unique as a set. In
orthonormal integral coordinates a unit vector is
a signed basis vector, and the rank fixes its sign.
For $J\le J'\le G$ use the same representative
$\beta$ and compatible data to compute induction
of a single representation from $J$ to $J'$. On the
generators of \eqref{formallabel}, transitivity
identifies this operation with ordinary induction
from $\widetilde S_J$ to $\widetilde S_{J'}$.
Hence the identity holds integrally on all representations.
Ordinary induction preserves positivity and the
central character. The uniqueness just proved
allows the representatives for this calculation
to be chosen separately for each representation. Restriction
is positive by adjunction. Finally a unitary
character twist sends $I_D^J b$ to the induction
of $b$ twisted by its norm pullback. It is an
integral isometry with inverse the dual twist
and preserves ranks, so permutes the basis.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{countind}]
Under the counting hypothesis, Lemma~\ref{moveind}
and Proposition~\ref{selectind} give actual unitary
realizations of all generators of $\Lambda_G$.
This embeds $\Lambda_G$ in the ordinary virtual
cusp group over $k'$ by weak uniqueness. The
embedding preserves inner products by construction.
The basis of Proposition~\ref{positivelattice}
therefore maps to distinct genuine cusps, since
each image is an integral vector of norm one and
positive rank. In particular any genuine sum
lying in this image has nonnegative coordinates
in the basis.

For a unitary sum $a$ over $k$, let $a'=R_{k'/k}a$,
available by cyclic towers. We have $a'\in\Lambda_G$.
Indeed use $\one_G=\sum_j n_j\Ind_{D_j}^G\lambda_j$
as in Lemma~\ref{selectlocal}. At all good powers
the projection formula gives
\[
               a'=\sum_j n_j I_{D_j}^G
                     \big((R_{P_{D_j}/k}a)\lambda_j\big)
\]
with the restrictions supplied by Proposition~\ref{selectres}.
Consequently $a'$ has nonnegative integral coordinates.
For any finite-order character $\chi$ over $L$, form
\[
                I_H^G\big(\chi\,R_H^G a'\big)
                       \quad\text{in }\Lambda_G.
\]
All three operations preserve positivity by
Proposition~\ref{positivelattice}. The resulting
element is thus a genuine unitary sum over $k'$,
although we made no automorphy assertion about the
intermediate element over $L$. Its good array is
$a'(I_{L/k'}\chi)$. Inducing down the cyclic tower
to $k$ gives precisely $a(I_{L/k}\chi)$. This is
the claimed tensor realization.

Lemma~\ref{elemcount} supplies the two analytic
hypotheses for $L/k$. All tensor products needed in
Theorem~\ref{hilbert} have just been constructed,
including those in the aggregate of its equal-rank
case. That theorem gives weak unitary induction from
$L$ to $k$, with the identity extension immediate.
This completes the proof.
\end{proof}

\begin{cor}\label{auxcount}
Both strong transfers exist for all finite extensions
of number fields under the following hypothesis.
For each $K,\sigma$ as in Theorem~\ref{auxthm}
there is a finite $S$ such that for every finite
$P\supset S$ and each sufficiently large prime
$p>\max P$ depending on $P$, one can choose
$k_0,k,k',M$ with these properties.
\begin{enumerate}
\item The field $k_0/\Q$ is abelian, linearly disjoint
from $K$, and satisfies the first condition of that
theorem.
\item The CM field $k\subseteq k_0$ is unramified at
all finite places over its maximal real subfield.
With $L=Kk_0$, there is a tower of cyclic steps
$k'/k$ inside $L$, and $M/k$ is finite Galois
containing $L$.
\item Hypothesis $\mathcal C(k,k',L,M)$ holds.
\end{enumerate}
\end{cor}
\begin{proof}
Restrict $\sigma$ through the abelian extension
$K k_0/K$. Apply Theorem~\ref{countind} to each
unitary constituent, then induce through the abelian
extension $k/\Q$. The calculation following
Theorem~\ref{auxthm} gives its second condition.
That theorem supplies weak induction to $\Q$, so
Theorem~\ref{singlethm} concludes. In particular
neither implication assumes the desired general
transfers when constructing the formal arrays.
By Corollary~\ref{auxdens09} the same conclusion holds if,
for fixed $K,\sigma$, the admissible primes $p$ have upper
Dirichlet density bounded below by a positive constant independent
of $P$. This relaxes the choice of $p$ only. The simultaneous
restriction count at the chosen fields is still required.
\end{proof}

\section{A positive proportion with prescribed congruences}\label{ordinarycount}
\sectionopening{In this section, we choose the abelian fields, the levels and the weights for Corollary~\ref{auxcount} (Lemma~\ref{ground}), and prove that for every sufficiently large depth $e$ a proportion, bounded below independently of $e$, of the distinct cusps counted in \eqref{exactcount} satisfy prescribed congruences at all split places away from $p$ and ordinarity congruences at seven places above $p$, so that at least $\delta T^{N(N+1)/4}$ of them do (Theorem~\ref{ordmass}). The existence of the weak restrictions required in $\mathcal C(k,k',L,M)$ is not addressed here.}

For Corollary~\ref{auxcount} we now construct the fields,
the levels, the weights and an explicit family meeting
the numerical lower bound. We impose the congruences
at \emph{all} split primes away from $p$ and ordinarity
at seven pairs above $p$. These conditions are distinct
from the existence of the weak restrictions in
$\mathcal C$.

\subsection{The abelian fields}\label{groundchoices}
\sectionopening{In this subsection, we prove that for a finite Galois extension $M_0/\Q$, a finite set $P$ of rational primes containing $2$ and the primes ramified in $M_0$, and every sufficiently large prime $p$, there are abelian fields $k\subset k'=k(\mu_p)$ with $k$ a CM field unramified over $k^+$ at every finite place, $k'$ linearly disjoint from $M_0$ and unramified on $P$, and prescribed decomposition of the places above $p$ (Lemma~\ref{ground}).}

\begin{lem}\label{ground}
Let $M_0/\Q$ be finite Galois and let $P$ be a finite
set of rational primes containing $2$ and the primes
ramified in $M_0$. For every sufficiently large prime
$p$ depending on $M_0,P$ there are abelian fields
$k\subset k'=k(\mu_p)$ with these properties.
\begin{enumerate}
\item $k'$ is linearly disjoint from $M_0$, unramified
on $P$ and has residue degree $\ord_{\mathbb F_p^\times}(l)$
at $l\in P$. We have
$[k:\Q]=32(p-1)$ and $[k':k]=p-1$.
The cyclotomic character on the absolute Galois group
of $M_0k$ has image $\Z_p^\times$.
\item $k$ is CM and $k/F$, $F=k^+$, is unramified
at every finite place. An imaginary quadratic subfield
$E$ contains an algebraic integer $a$ with $a\ol a=p$.
There is a second imaginary quadratic subfield $E_0$
and a totally real multiquadratic subfield $D$ of
degree eight.
\item There are sixteen places of $k$ above $p$,
one over each place of $ED$ above $p$. The prime
$p$ splits completely in $ED$ and is inert in $E_0$.
Each completion of $k$ above $p$ is the compositum
of the unramified quadratic extension of $\Q_p$ and
$\Q_p(\mu_p)$. The places of $F$ above $p$ split in
$k$, and those of $k$ split completely in $k'$.
\end{enumerate}
\end{lem}

\begin{proof}
We recall the facts on cyclotomic fields used here.
Their Galois group is the full unit group of the
modulus, a prime power conductor gives total
ramification at that prime, and Frobenius at a prime
away from the modulus acts by raising roots of unity
to that prime power \cite[Theorem~6.4, Example~8.18]{MilANT}.
In particular each invertible residue class contains
arbitrarily large primes by Chebotarev
\cite[V, Theorem~3.23, PDF p.~173]{Mil}.

First, there is a \emph{finite} set of positive
integers $x$, depending on $P$, such that for every
$(u_l)_{l\in P}\in\prod_{l\in P}\Z_l^\times$ some
$x$ in this set makes $x^2-u_l$ a nonzero square in
$\Q_l$ for all $l$. Indeed, for each $l$ choose
$v\in\Z_l^\times$ with $v^2\ne u_l$. Then
\[
    x_l=(v+u_l/v)/2\in\Z_l,\qquad
    x_l^2-u_l=((v-u_l/v)/2)^2\ne0 .
\]
At $2$ the two units in the numerator are both odd.
Nonzero squares form an open subgroup. For odd $l$
this follows by lifting the root $1$ for units
congruent to $1$ modulo $l$ by
\cite[Proposition~7.31]{MilANT}. At $2$ start with
a unit congruent to $1$ modulo $8$ and a root modulo
$2^m$, $m\ge3$. Adding $2^{m-1}$ to an odd root
changes its square by $2^m$ modulo $2^{m+1}$, so the
successive choices converge to a root. Thus a positive
integer sufficiently close to all the $x_l$ works on
an open neighborhood of $(u_l)_l$. Use the Chinese
remainder theorem and a finite subcover of the compact
product.

Take $p>\max(P\cup\{7,[M_0:\Q]\})$ greater than
every $x^2$ so obtained and choose $x$ for $u_l=p$.
Write
\[
           p-x^2=d y^2,\qquad d>0\text{ squarefree}.
\]
Then $-d$ is a local square at all $l\in P$. Since
$d$ is squarefree it is a unit there and $d\equiv7
\pmod8$. The field $E=\Q(\sqrt{-d})$ splits at all
these primes. It splits at $p$ as well because $x$
and $y$ are nonzero modulo $p$ and $-d\equiv(x/y)^2$.
Now $a=x+y\sqrt{-d}$ has the required norm. In
particular it is a unit at every finite prime away
from $p$.

Put $B=8\prod_{l\in P}l$. Choose a prime $s>p$
congruent to $-1$ modulo $B$ with $-s$ nonsquare
modulo $p$. This is possible by the two coprime
moduli. Take $E_0=\Q(\sqrt{-s})$. It splits on $P$
and is unramified quadratic locally at $p$. Choose
three further distinct primes $t_j$ congruent to
$1$ modulo $Bp$ and set
\[
         D=\Q(\sqrt{t_1},\sqrt{t_2},\sqrt{t_3}),
         \qquad H=EE_0D.
\]
All three quadratic fields split on $P$ and at $p$.
For these local assertions, at an odd prime a square
unit modulo the prime lifts, and a nonsquare unit
gives a quadratic residue extension by reducing its
monic equation. Odd valuation forces ramification by
the valuation of the square root. At $2$ we have only
used the criterion for squares just proved.

Choose another fresh prime $r$ splitting completely
in the splitting field
\[
        \Q(\mu_{p-1},l^{1/(p-1)}:l\in P\cup\{p\}),
\]
by the same Chebotarev theorem. Require $r$ larger
than all primes used so far. The cyclic group
$\mathbb F_r^\times$ has order divisible by $p-1$,
and every $l\in P\cup\{p\}$ is a $(p-1)$-st power
modulo $r$. Here cyclicity follows since the exponent
of a finite subgroup of a field's multiplicative
group is attained by multiplying elements with maximal
prime-power orders, and the polynomial for that
exponent must have at least as many roots as the group
order. Composing the mod $r$ cyclotomic character with
a surjection onto $\mathbb F_p^\times$ gives a
character $\nu$ trivial on the decomposition groups
at these places. Write $V$ for its field and $\omega$
for the mod $p$ cyclotomic character. Define
\[
       k=H\,\ol\Q^{\ker(\omega/\nu)},\qquad
       k'=k(\mu_p)=HV\Q(\mu_p).
\]
The last equality follows since knowing $\omega$
and $\omega/\nu$ determines $\nu$.

For every $b\ge1$ the five quadratic fields defining
$H$, the field $V$, and $\Q(\mu_{p^b})$ are independent
over $M_0$. Indeed each has a prime outside $P$ at
which it is totally ramified and every other factor
including $M_0$ is unramified. For $E$ take any prime
dividing $d$, which is possible since $d\equiv7\bmod 8$.
The other primes are $s,t_j,r,p$, respectively.
The inertia group in the compositum maps onto the
entire corresponding factor and trivially to all
others. Equivalently, locally, adjoining unramified
extensions cannot decrease the ramification index
over the original ground field, and that index is
bounded above by the degree of the ramified factor
over the unramified compositum. These independent
factors together with surjectivity on $M_0$ give the
full direct product. This proves the degrees and
disjointness. To realize any cyclotomic value modulo
$p^b$ while fixing $M_0k$, take the identity on
$M_0H$ and choose the $\nu$-coordinate equal to its
reduction modulo $p$. Compactness gives the claimed
$p$-adic surjectivity. At $l\in P$ only the cyclotomic
factor of $k'$ contributes, giving exactly the stated
residue degree.

Complex conjugation $c$ is central and acts nontrivially
both on $E$ and on $E_0$. Its fixed field in $k$ is
totally real because every embedding commutes with $c$,
and $k$ has no real place. Since the two quadratic
fields have disjoint finite ramification, $c$ belongs
to no finite inertia group. This proves the assertion
about $k/F$. Finally, on a decomposition group at $p$
the character $\omega/\nu$ is $\omega$, and $H$
contributes only the unramified quadratic field.
This gives the asserted completions and the splitting
in $k'/k$. Their degrees are $2(p-1)$, so there are
sixteen places, with distinct restrictions to $ED$
by complete splitting there. Complex conjugation
interchanges the two places of $E$ and fixes $D$.
This proves the last splitting assertion.
\end{proof}

\subsection{Weights and ordinary eigenvalues}\label{ordchoices}
\sectionopening{In this subsection, we fix an isomorphism $\iota:\ol\Q_p\to\C$, the place $w_1$ and the seven places $W_0$ of $k$ above $p$, the odd prime $N$ and the weights \eqref{angularshift}, and state the main result of the section: for every sufficiently large depth $e$, a positive proportion independent of $e$ of the counted cusps satisfy the split congruences \eqref{splcong} and the ordinary congruences \eqref{ordcong} (Theorem~\ref{ordmass}).}

Fix these fields. Use the notation $J,K,\mathcal S(e)$
of \S\ref{definitecount}, so $K$ now denotes the
compact integral group. Fix an isomorphism
$\iota:\ol\Q_p\longrightarrow\C$. Such an isomorphism
exists by matching transcendence bases and extending
to algebraic closures. Both fields are algebraically
closed of cardinality the continuum, so both bases
have that cardinality, since the algebraic closure of
a field generated over $\Q$ by an infinite set has
cardinality at most that of the set.

View the fields inside the algebraic numbers in
$\C$ and put $j=\iota^{-1}|_{\ol\Q}$. Choose
the place of $E$ above $p$ induced by $j$. Exactly
eight places of $k$ lie over it. Let $w_1$ be the
one induced by $j$ and call the other seven $W_0$. These places
represent the eight pairs over $F$. Vary the depth $e$
only at $w_1$ and its conjugate, so that, with $q=p^2$,
\[
                     T=q^{2e}.
\]
Every other finite place is spherical. To choose one
archimedean embedding per pair take all
$\tau:k\hookrightarrow\C$ for which $\iota^{-1}\tau$
induces one of the eight chosen places of $k$.
Choose the $p$-adic embedding $j c|_{E_0}$.
It differs from $j|_{E_0}$ by the nontrivial
unramified quadratic automorphism.
Set $\delta_\tau=1$ if $\iota^{-1}\tau$ induces
$w_1$ and restricts to this embedding on $E_0$, and
zero otherwise. Among the embeddings over $w_1$
there are $p-1$ of each kind.

Choose an odd prime $N>p$ with $N\equiv1\bmod(p-1)$.
Such primes can be taken arbitrarily large as in the
proof of Lemma~\ref{ground}. Write
$\rho_i=(N+1-2i)/2$, $1\le i\le N$. Let $\kappa>0$
and $w\ge0$ be multiples of $2(p^2-1)$. Use the lists
\begin{equation}\label{angularshift}
    \ell_{\tau i}=\kappa\rho_i+
             w\delta_\tau\one_{i=1},\qquad
    \ell_{\ol\tau,i}=-\ell_{\tau,N+1-i}
\end{equation}
at the chosen embeddings and their conjugates.
The gaps are at least $\kappa$, which may be made
arbitrarily large after fixing the two analytic
lines. Throughout this section require
$\kappa>N^2+2\kappa_{\rm an}$, with $\kappa_{\rm an}$
the sufficiently large analytic parameter denoted
by $\kappa$ in Proposition~\ref{adelictests}.
Use the compact representation $W$ with these
parameters in the chosen orientations.

For an unramified split place $z$ of $k$ write
$\alpha_z$ for the normalized Satake multiset of
a transferred cusp as in Proposition~\ref{countfull}
and $e_i$ for elementary symmetric functions. Write
$q_z$ for the residue cardinality at $z$. We read
scalar congruences via $\iota^{-1}$, reducing modulo
the maximal ideal of the ring of integers of
$\ol\Q_p$. Write $b_i=i(N-i)/2$, an integer.

\begin{thm}\label{ordmass}
For every sufficiently large $e\ge3$ a positive proportion
independent of $e$ of the distinct cusps counted in
\eqref{exactcount} satisfy \emph{both}
\begin{align}
   e_i(\alpha_z)&\equiv e_i((q_z^{\rho_j})_{j=1}^N)
          &&(z\text{ split},\ z\nmid p,\ 1\le i\le N),
              \label{splcong}\\
   q^{\kappa b_i} e_i(\alpha_z^{-1})&\equiv 1
          &&(z\in W_0,\ 1\le i\le N). \label{ordcong}
\end{align}
The congruences include integrality of the
displayed expressions; in particular the left sides
of \eqref{ordcong} are units. The number of these cusps satisfying
\eqref{splcong} and \eqref{ordcong} is at least $\delta T^{N(N+1)/4}$,
with $\delta>0$ independent of $e$.
\end{thm}

We prove this by producing a residual character of a
commuting Hecke algebra at depth two. The projection to
this character at higher depth commutes with the action
of the finite congruence group. Freeness over its group
ring controls precisely the proportion surviving the
elliptic projection.

\subsection{An integral model}\label{ordmodel}
\sectionopening{In this subsection, we construct an integral model of the forms of depth $e$, a free $\mathcal O$-module $\mathcal L_e$ of functions with values in a lattice in the dual weight representation and with the rule \eqref{padicform9}, and integrally normalized Hecke operators on it at the split places away from $p$ and at the places of $W_0$, whose eigenvalues are given by \eqref{ordhecke9}.}

For $e\ge2$ the rational stabilizer at every coset
of $K(e)$ is trivial. Indeed it is finite by the
argument for $\Gamma_x$ in \S\ref{definitecount},
and its $w_1$-projection is injective. In matrices
over $k_{w_1}$ take a nonidentity element $1+X$ of
prime order $l$ congruent to $1$ modulo $\varpi^2$,
where $\varpi$ denotes a uniformizer. Write $u\ge2$
for the minimum of the valuations of the entries of
$X$, with $v(\varpi)=1$. In $(1+X)^l-1$, the term
$lX$ has minimum valuation $u$ if $l\ne p$, strictly
less than the remaining terms. If $l=p$ it has
minimum valuation $p-1+u$. The intermediate terms
have minimum valuation at least $p-1+2u$, and the
last at least $pu>p-1+u$. This excludes all prime
orders, as required.

We use the algebraic action on the dual of $W$.
At each chosen embedding its highest weight is
\begin{equation}\label{dualhighest9}
     \lambda_{\tau i}=-\ell_{\tau,N+1-i}-\rho_i
       =(\kappa-1)\rho_i-w\delta_\tau\one_{i=N}.
\end{equation}
Here the dominant compact Harish-Chandra parameter
is highest weight plus $\rho$ \cite[\S7, p.~28]{HeU}.
Duality negates and reverses the highest weight.
Indeed negating gives the weights of the dual, and
reversal by the longest permutation takes the
highest weight to the lowest. For the indicated
$\lambda=\lambda_\tau$ use the subrepresentation
generated by the product of initial wedge vectors
in
\begin{equation}\label{wedgelat9}
  (\det)^{\lambda_N}\otimes
       \bigotimes_{j<N}
           (\wedge^j)^{\otimes(\lambda_j-\lambda_{j+1})}.
\end{equation}
By \cite[Proposition~27.1 and \S\S27.2--27.3,
pp.~145--147]{EtingofGL} this gives the irreducible
with this highest weight. Its restriction to the
compact group is still irreducible, since the Lie
algebra of $\mathrm U(N)$ spans $\mathfrak{gl}_N(\C)$
over $\C$ and invariance under this Lie algebra
implies invariance under its exponentials. The latter
generate the connected group, or just use elementary
unipotents and diagonal matrices. The compact packet
description used in \S\ref{definitecount} thus
identifies this restriction with the required dual
factor.

Take a finite extension of $\Q_p$ containing the
images of all the local embeddings under
$\iota^{-1}$, with integer ring $\mathcal O$,
uniformizer $\pi_0$ and residue field $\mathbf f$.
Tensor the representations over the chosen embeddings,
evaluating the factor for $\tau$ on the corresponding
split projection at $p$ via $\iota^{-1}\tau$.
Denote the resulting representation of the product
of the eight local groups by $\xi$. Its value on a
rational matrix corresponds via $\iota$ to the
action of its infinite component on $W^\vee$.
The construction is defined over the indicated
field since the cyclic spaces of the top vectors
are defined over $\Q$ before applying the embeddings.
For instance their spans are generated by products
of matrix units acting through the differential,
since the resulting spaces are stable under the Lie
algebra and hence under the complex group as above.

Intersect the tensor of these subrepresentations
with the ambient tensor lattice in the exterior
bases, using a generator of each determinant factor.
This gives a saturated lattice $\Lambda$, stable by
the integral groups. A scalar multiple of a group
action preserving the ambient lattice also preserves
this intersection. The product $v_*$ of the top
vectors is primitive with top coordinate one. We
denote reduction by a bar. At all eight places the
upper triangular integral invertible group fixes
$\ol v_*$ under $\ol\xi$. Indeed
$\lambda_{\tau i}\equiv-\rho_i\bmod(p^2-1)$, and
the reductions of the embeddings of each completion
are the two residue embeddings, each repeated $p-1$
times. On any one diagonal unit the total exponent
is therefore
\[
                  -\rho_i (p-1)(1+p)
                          \equiv 0\bmod(p^2-1).
\]
Also a tuple of diagonal matrices with $p$-th roots
of unity as entries acts trivially on \emph{all} of
$\ol\Lambda$. This follows first in the ambient
lattice, since the roots reduce to one, then by
saturation.

At depth $e$ take the $\mathcal O$-module $\mathcal L_e$
of functions on $J(\A_{F,f})$ with values in $\Lambda$
and rule
\begin{equation}\label{padicform9}
      f(\gamma g u)=\xi(u_p)^{-1} f(g)
           \qquad (\gamma\in J(F),\ u\in K(e)).
\end{equation}
It is free of finite rank by arbitrary evaluation on
representatives of the finite set of double cosets,
using freeness of the rational action just proved.
Reduction gives \emph{all} functions with the reduced
rule. Extension to $\C$ via $\iota$ gives $\mathcal S(e)$.
Indeed in the model used for \eqref{ellipticdim} a
function $F_*(g)$ on finite adeles takes values in
$W^\vee$ with rule
$F_*(\gamma g u)=W^\vee(\gamma_\infty)F_*(g)$.
Changing coordinates to
$f(g)=\xi(g_p)^{-1}F_*(g)$ gives exactly
\eqref{padicform9}. Thus right translation by $x$
on the characteristic zero model has action
\[
                     R(x)f(g)=\xi(x_p) f(gx),
\]
with averaging on cosets when necessary to return
to the original level.

At any split $z\nmid p$ take the operator summing
$R(x)$ over representatives of
$K_z t_i K_z/K_z$, $1\le i\le N$, where
$t_i=\operatorname{diag}(\varpi_z 1_i,1_{N-i})$
in the $z$ projection. Here and below $K_z$ denotes
the integral subgroup of the split group downstairs.
For $z\in W_0$ instead take $K_z t_i^{-1} K_z/K_z$
and multiply by $q^{A_i}$, where
\[
                       A_i=(\kappa-1)b_i,\qquad 1\le i\le N.
\]
Always choose representatives supported only at the
indicated split pair. By the calculation in
Proposition~\ref{allfiniteWhittaker} their eigenvalues
on the spherical lines are respectively
\begin{equation}\label{ordhecke9}
        q_z^{b_i}e_i(\alpha_z),\qquad
        q^{\kappa b_i}e_i(\alpha_z^{-1}).
\end{equation}
For the inverse use the complementary double coset
times the inverse central uniformizer, dividing
$e_{N-i}$ by $e_N$. In particular the cardinality
of the first coset set is
$q_z^{b_i}e_i((q_z^{\rho_j})_j)$ by application to
the trivial representation. Its Satake list follows
from the constant function in normalized induction
with inducing character the inverse square root of
the upper triangular modulus.

These operators preserve $\mathcal L_e$, termwise
as regards integrality. The only denominators to
check come from $t_i^{-1}$ over $W_0$. For one
embedding over such a place the largest denominator
exponent on \eqref{wedgelat9}, in uniformizer units,
is
\[
   i\lambda_N+
       \sum_{j<N}\min(i,j)(\lambda_j-\lambda_{j+1})
            =\sum_{j\le i}\lambda_j=A_i.
\]
All $2(p-1)$ embeddings together therefore give
a denominator of $p$-adic valuation at most
$2A_i$, canceled by $q^{A_i}$. The two integral
multipliers on either side preserve the lattice.
The level rule on the sum follows by permuting
cosets, moving the remaining right integral factor
onto $f$. The operators commute with $K/K(e)$
at the distinguished place and commute with one
another. Indeed on extending to $\C$ the automorphic
decomposition at this level has a spherical line
at each place used for these operators on each representation, on
which these operators act by scalars. This also
proves simultaneous semisimplicity in characteristic
zero.

\subsection{A residual character at fixed depth}\label{ordresidual}
\sectionopening{In this subsection, we construct a subgroup $\Delta\simeq(\Z/p)^m$ of $J(F)$, integral away from $p$, and use it to define a character $\theta$ of the Hecke algebra at depth two with values in the residue field $\mathbf f$, through the identity \eqref{evaluation9} and without showing that the auxiliary form used is an eigenvector; its eigenvalue systems are those of \eqref{splcong} and \eqref{ordcong}.}

Put $m=(N-1)/(p-1)$. We construct a subgroup
$\Delta\simeq(\Z/p)^m$ of $J(F)$ which is integral
away from $p$ and has distinct simultaneous
eigencharacters at each of the eight split factors
above $p$. Start with the standard basis indexed as
\[
            f_0,\quad e_{j,s}\quad
       (0\le j<m,\ s\in\mathbb F_p^\times)
\]
and recursively put
\[
           f_{j+1}=a^{-1}\Big(f_j+\sum_{s\ne0}e_{j,s}\Big).
\]
The $p$ vectors inside the parentheses are orthonormal
and $a\ol a=p$. Their span is the orthogonal sum of
the line on $f_{j+1}$ and the space $D_j$ of
coefficient sum zero. We obtain the orthogonal
decomposition into all $D_j$ and the last line
on $f_m$. On the $j$-th block cyclically translate
the $p$ vectors, indexed by $\mathbb F_p$ with $f_j$
at zero, acting trivially on the orthogonal complement.
This acts only on $D_j$ and the $m$ actions generate
the indicated direct product. They are integral away
from $p$, since the matrix for a permutation $P_*$ of
the block is $1+V_j(P_*-1)V_j^*$, where $V_j$ is
the matrix of the $p$ columns and $a$ is a unit
away from $p$.

Each selected completion contains $\mu_p$. The
eigencharacters on $D_j$ are the nontrivial characters
of its coordinate in $\Delta$, once each, by the
Fourier basis of the regular permutation action.
These are all distinct, and the last line supplies
the trivial character just once. Choose $g_0\in
J(\A_{F,f})$, equal to one off $p$, diagonalizing
$\Delta$ in these eight projections. Thus
\[
          d_\gamma=g_0^{-1}\gamma g_0\in K
          \quad(\gamma\in\Delta),\qquad
          D_*=\{d_\gamma:\gamma\in\Delta\},
\]
and $\ol\xi((d_\gamma)_p)=1$. In this basis every
rational element centralizing $\Delta$ is diagonal
above $p$, since it preserves every eigenline.

Put $U=K(2)$, $U_*=D_* U$, a group since $U$ is
normal in $K$. Consider
\[
    Y=\{y\in J(\A_{F,f}):\
             y^{-1}\gamma y\in d_\gamma U
                         \text{ for all }\gamma\in\Delta\}.
\]
Then $g_0\in Y$ and $YU_*=Y$, by commutativity modulo
$U$. If $y,\beta y\in Y$ with $\beta\in J(F)$, then
$y^{-1}(\gamma^{-1}\beta^{-1}\gamma\beta)y\in U$
for each $\gamma\in\Delta$. The trivial stabilizers
proved above give $\beta\in C_{J(F)}(\Delta)$.

On the entire finite adelic group define a function
$\psi$ with values in $\ol\Lambda$ by
\[
          g_p=g_{0,p} b u,\qquad
          \psi(g)=\ol\xi(u^{-1})\ol v_*,
\]
where $b$ is upper triangular and $u$ integral
invertible in the product of the eight split
groups. Such a factorization follows by integral
column operations on the bottom row to leave its
entry of smallest valuation in the last position
and zero out the rest, then induction on the size.
The upper triangular invariance of $\ol v_*$ gives
independence of the choices. This function obeys the
right equivariance rule even for $K$, and is left
invariant by $C_{J(F)}(\Delta)$ because of the
diagonalization. Hence $\psi|_Y$ extends by rational
left translation to $J(F)Y$, and by zero elsewhere,
as a well-defined residual function $f_*$ of level
$U_*$. It belongs in particular to
$\mathcal L_2/\pi_0\mathcal L_2$ and has value
$\ol v_*$ at $g_0$.

All of our Hecke sums act on functions satisfying
just the right rule for $U_*$. Indeed $U_*$ is the
product of its image at $w_1$ and the full integral
groups at every other finite place. Each sum is
supported outside $w_1$, and each scaled matrix is
integral, so coset permutations prove the assertion
also after reduction. On $\psi$ the eigenvalue at a
split $z\nmid p$ is the cardinality of the coset
set reduced in $\mathbf f$. At $z\in W_0$ the
eigenvalue is one, as we now show.

Right $K$-equivariance of the sum on $\psi$ reduces
the check to $g_p=g_{0,p} b$. The representatives
of $K_z t_i^{-1}K_z/K_z$ correspond to the lattices
between the standard lattice and its multiple by
$\varpi_z^{-1}$ with quotient of dimension $i$ over
the residue field. Modulo the standard lattice
choose column echelon bases with last nonzero
coordinate as pivot. If $I$ is the set of pivot
rows, take the lifted columns divided by $\varpi_z$
in positions $I$ and standard columns elsewhere.
This gives upper triangular representatives with
diagonal $\varpi_z^{-1}$ precisely in positions $I$,
and $1$ elsewhere. On $\psi$ the corresponding
term is the reduction of the top eigenvalue after
scaling by $q^{A_i}$, times $\ol v_*$. Its valuation
before reduction is
\[
              2(\kappa-1)\Big(b_i-\sum_{j\in I}\rho_j\Big).
\]
Only $I=\{1,\ldots,i\}$ gives zero, and there is
just one subspace with these pivots. Choose
$\varpi_z=1-\zeta_p$, which is a uniformizer by
total ramification, or by
$\prod_{j=1}^{p-1}(1-\zeta_p^j)=p$ and equality
of the valuations. Its norm from $k_z$ to $\Q_p$
is $p^2=q$. The remaining term has scalar
$(q/\Nm_{k_z/\Q_p}\varpi_z)^{A_i}=1$.

The values on $\psi$ give a character on the Hecke
algebra of actual forms, although $\psi$ need not be
left $J(F)$-invariant. For every product $\mathcal T$
of the specified operators we show
\begin{equation}\label{evaluation9}
           (\mathcal T f_*)(g_0)=(\mathcal T\psi)(g_0).
\end{equation}
Expand the product using tuples of coset representatives
$x_1,\ldots,x_l$ in the order of the right action.
Let $x=x_1\cdots x_l$ and $s_*$ be the product of
the scalings. The matrix $s_*\xi(x_p)$ is integral
as a product of the individually scaled matrices.
For $d=d_\gamma\in D_*$ move $d$ across the tuple
successively by
\[
          d_{j-1}x_j=x'_j d_j,\qquad d_0=d,
                   \quad d_j\in U_* .
\]
Here $x'_j$ is the unique representative prescribed
by the coset, and the $w_1$-projection of each $d_j$
is that of $d$. This is a group action on tuples by
uniqueness at each step. For $x'=x'_1\cdots x'_l$
we have $d x=x'd_l$. The summands for $x,x'$ of
the difference in \eqref{evaluation9} agree.
Indeed $D_f=f_*-\psi$ is left $\Delta$-invariant
and right $U_*$-equivariant, so
\[
     D_f(g_0x')=\ol\xi((d_l)_p)D_f(g_0x),\qquad
     s_*\xi(x'_p)\xi((d_l)_p)=
                       \xi(d_p)s_*\xi(x_p).
\]
Reduce the second identity and use $\ol\xi(d_p)=1$.
Moving orbits now contribute zero since their sizes
are divisible by $p$. On a tuple fixed by $D_*$ we
have $x^{-1}d x\in dU$ for every $d$, as the
$w_1$-component is unchanged. Hence $g_0x\in Y$,
where $D_f$ is zero. This proves \eqref{evaluation9}
including products involving repeated places.

Let $\mathcal H_e\subset\operatorname{End}_{\mathcal O}
(\mathcal L_e)$ be the unital $\mathcal O$-algebra
generated by our operators. It is commutative and
finite as a module, being a submodule of a finite
free module over a discrete valuation ring. Evaluating
any polynomial in the generators at the computed
residual eigenvalues of $\psi$ gives a well-defined
homomorphism
\[
                      \theta:\mathcal H_2\longrightarrow
                              \mathbf f.
\]
Indeed any relation on $\mathcal L_2$ reduces to a
relation on $f_*$, which lifts by the free level
property. By \eqref{evaluation9} this polynomial
in the eigenvalues annihilates $\ol v_*\ne0$.
This does not require $f_*$ to be an eigenvector.

\subsection{Lifting and the exact proportion}\label{ordproportion}
\sectionopening{In this subsection, we use the freeness of $\mathcal L_e$ over $\mathcal O[K(2)/K(e)]$ to show that, for all sufficiently large $e$, exactly \eqref{ordexact} distinct cusps satisfy \eqref{splcong} and \eqref{ordcong}, which completes the proof of Theorem~\ref{ordmass}, and we note that the levels $T=q^{2e}$ meet every range $\log T\in[x,2x]$ for large $x$.}

\begin{proof}[Proof of Theorem~\ref{ordmass}]
For $e\ge3$ put $P_e=K(2)/K(e)$. This is a finite
$p$-group of order $q^{N^2(e-2)}$ by the successive
matrix quotients. As an $\mathcal O[P_e]$-module,
$\mathcal L_e$ is free. In fact, for each level-two
representative $g$ the values
\[
                u\longmapsto \xi(u_p) f(gu),
                    \qquad u\in P_e ,
\]
in any lifts of $u$, are arbitrary functions on $P_e$
with values in $\Lambda$. The lifts give the same
values by \eqref{padicform9} and the level-two
stabilizer is trivial. The action is right
translation on the arguments, the regular module
by using inverse indices. The invariant space
is $\mathcal L_2$. Thus restriction gives a
surjection $\mathcal H_e\to\mathcal H_2$, since
each operator preserves this subspace and acts by
the same formula. Pull back $\theta$ to $\theta_e$
and put $\theta_2=\theta$.

For each $e\ge2$ there is an idempotent $a_e\in\mathcal H_e$
selecting exactly the maximal ideal $\ker\theta_e$.
Indeed every maximal ideal contains $\pi_0$, since
$1-\pi_0 x$ has inverse given by a convergent
geometric series in this finite free complete algebra.
The finite ring modulo $\pi_0$ is a product of its
local factors. To see this, let $I$ be the intersection
of its maximal ideals. Its descending powers stabilize
and $I^m=I I^m$ implies $I^m=0$ by the determinant
argument. Writing generators in terms of themselves
with entries in $I$ gives an annihilator congruent
to $1$ modulo $I$, hence a unit. Now use the Chinese
remainder theorem on powers of the pairwise comaximal
ideals. The idempotent equal to one on the desired
factor and zero elsewhere lifts uniquely. Starting
with a lift $x$, the derivative $2x-1$ is a unit
because its square is $1+4(x^2-x)$. Subtracting
$(x^2-x)/(2x-1)$ squares the order of the error
ideal. Completeness gives the lift, and the difference
of two such lifts is killed by their sum minus one,
a unit. Comparing residues at the maximal ideals of $\mathcal H_2$ and using uniqueness, we see that
$a_e$ restricts to $a_2$.

The direct summand $a_e\mathcal L_e$ of the free
$\mathcal O[P_e]$-module is free; the following
argument allows noncommutative $P_e$. The augmentation
ideal of $\mathbf f[P_e]$ is nilpotent, by induction
on the group order. A nontrivial $p$-group has a
central element $z$ of order $p$ by counting conjugacy
classes and taking a power. Modulo $(z-1)$ we have
the group algebra of the quotient by $\langle z\rangle$,
and $(z-1)^p=0$. Nilpotence follows since $z-1$ is
central. Write $\mathfrak a$ for the ideal generated by
$\pi_0$ and the augmentation ideal over $\mathcal O$.
If $B$ is finite over $\mathcal O$ and $\mathfrak a B=B$,
nilpotence gives $B=\pi_0 B$, hence $B=0$ by the same
determinant argument over $\mathcal O$. Lifts of a
basis of the summand modulo $\mathfrak a$ therefore
generate. The resulting surjection from a free module
splits by projectivity of the summand. Its kernel
vanishes modulo $\mathfrak a$ by dimension, and so
vanishes. This proves freeness.

The rank is
\[
             r_*=\rk_{\mathcal O}(a_2\mathcal L_2)>0
\]
for every $e$, by taking $P_e$-invariants, which
have rank one per regular module. Positivity holds
since $a_2$ is nonzero in the algebra of endomorphisms.
Over $\ol\Q_p$ all simultaneous eigencharacters are
integral, since each generator acts on the lattice.
The idempotent $a_e$ selects exactly those whose
reductions equal $\theta_e$. Indeed its value is
zero or one and is determined by reduction. The
selected maximal ideal has residue field $\mathbf f$,
so a reduction at that ideal is $\theta_e$ even if
we enlarge the coefficient field. By \eqref{ordhecke9}
and the invertibility of $q_z$ for $z\nmid p$ these
are exactly \eqref{splcong} and \eqref{ordcong}.

Restriction of a regular module to $K(e-1)/K(e)$
is a sum of regular modules. Thus the elliptic
dimension of the selected part is
$r_* c_{N,q} q^{N^2(e-2)}$. This calculation may be
made in characteristic zero, after extending scalars
via $\iota$. The congruences depend only on the transferred
representation by split compatibility. Dividing by
the common dimension per representation as in
Proposition~\ref{countfull}, for all sufficiently
large $e$ we get exactly
\begin{equation}\label{ordexact}
     \frac{r_* c_{N,q}\, q^{-2N^2}}
            {\prod_{j=1}^{N-1}(1-q^{-j})}
                      \,T^{N(N+1)/4}
\end{equation}
distinct cusps in that subfamily satisfying the
congruences. This proves the theorem.
\end{proof}

\noindent\textbf{The constant in the count.}
Write $\mathcal F_e$ for the set counted in \eqref{ordexact} and
$r_2=\rk_{\mathcal O}\mathcal L_2$. For all sufficiently large $e$,
\[
  \#\mathcal F_e=C_*T^{N(N+1)/4},\qquad
  C_*=\frac{r_*}{N}\,q^{-2N^2}(1-q^{1-N}).
\]
Indeed $N$ is prime, so Frobenius on
$\mathbb F_{q^N}\setminus\mathbb F_q$ has orbits of size $N$.
These orbits correspond bijectively to the monic irreducible
polynomials of degree $N$ over $\mathbb F_q$. For each such
polynomial $f$, a matrix with characteristic polynomial $f$
makes the underlying space a line over $\mathbb F_q[X]/(f)$,
with $X$ acting by that matrix. Hence there is one conjugacy class
and its invertible centralizer has order $q^N-1$. Counting ordered
bases by choosing each vector outside the span of its predecessors
therefore gives
\[
 c_{N,q}=\frac{q^N-q}{N}\,
     \frac{\prod_{j=0}^{N-1}(q^N-q^j)}{q^{N^2}(q^N-1)}
   =\frac{1-q^{1-N}}{N}\prod_{j=1}^{N-1}(1-q^{-j}).
\]
Substitution gives the formula. Moreover the fraction of the cusps
in \eqref{exactcount} lying in $\mathcal F_e$ is exactly $r_*/r_2$.
Indeed the full free module has rank $r_2$ over $\mathcal O[P_e]$
by taking invariants. Its elliptic dimension is therefore
$r_2 c_{N,q}q^{N^2(e-2)}$, and the same dimension per cusp divides
both elliptic dimensions. Neither fraction nor constant needs to be
uniform as the fields, rank or weights vary.

For $T=q^{2e}$ the choice $e=\lceil x/(2\log q)\rceil$
puts $\log T$ in $[x,2x]$ for all large $x$.
Thus neither the range of levels nor the number of
simultaneously congruent cusps entails any further
hypothesis. For $\mathcal C$ we still need the
specified weak restrictions on a positive proportion.

The following averaged bound suffices for that last step.
Keep the choices in $\mathcal C(k,k',L,M)$ fixed through the weights,
with $N>[M:k]$, and let $\mathcal J$ be the reduced list of fields
after Lemma~\ref{elemcount}. For $J\in\mathcal J$ let $b_J(e)$ be
the fraction of $\mathcal F_e$ having no weak restriction to $J$.
Put
\[
  I_x=\{e\in\Z:x\le 2e\log q\le 2x\}.
\]
It suffices, for choices in the order required there, to prove
\[
 \limsup_{x\to\infty}
 \frac{1}{\# I_x}\sum_{e\in I_x}\sum_{J\in\mathcal J} b_J(e)<1.
\]
Indeed $\# I_x=x/(2\log q)+O(1)$ and the smallest depth tends to
infinity. For some fixed $\epsilon>0$ and every sufficiently large
$x$, at least one depth in $I_x$ has total failure fraction at most
$1-\epsilon$, counting failures with multiplicity. At that depth
at least $\epsilon C_*T^{N(N+1)/4}$ distinct members satisfy every
required comparison by the union bound and the reduction of the
list. This gives the desired count with $\delta=\epsilon C_*$.
The congruences alone give no estimate for the fractions $b_J(e)$.

\section{The Galois representations selected by the count}\label{ordgalois}
\sectionopening{In this section, we attach to each cusp $\Pi$ counted in \eqref{ordexact} a finite-order Hecke character $\chi$ of $p$-power order with $\chi^c=\chi^{-1}$ and a conjugate self-dual representation $R$ of $G_k$, absolutely irreducible, unramified away from $p$ and de Rham above $p$, which is compatible with $\Pi\chi$ at every finite place, has reduction $\bigoplus_{j=-b}^{b}\ol\epsilon^j$, is crystalline and upper triangular at the places of $W_0$, and satisfies the inequality \eqref{nocontact9} at $w_1$ (Theorem~\ref{eligible9}). The proof uses known results on Galois representations attached to conjugate self-dual cusps over the CM field $k$.}

We translate Theorem~\ref{ordmass} into conditions
on $p$-adic representations. For a number field or a local field $B$
write $G_B$ for its absolute Galois group and $I_B$
for inertia in the local case. Write $\epsilon$ for
the $p$-adic cyclotomic character and
$b=(N-1)/2$. Use $v_p(p)=1$, $|p|_p=p^{-1}$,
geometric Frobenius and Hodge--Tate weight $-1$
for $\epsilon$. A bar on a representation means
actual reduction in a specified stable lattice,
modulo the maximal ideal in $\ol\Z_p$.

\begin{thm}\label{eligible9}
For each cusp $\Pi$ counted in \eqref{ordexact}
there is a finite order Hecke character $\chi$ of
$k$ of $p$-power order, with $\chi^c=\chi^{-1}$,
unramified outside $w_1,\ol w_1$, and a continuous
representation
\[
                  R:G_k\longrightarrow
                     \GL_N(\ol\Q_p)
\]
defined over a finite extension of $\Q_p$, with the
following properties.
\begin{enumerate}
\item $R^c\simeq R^\vee$, $R$ is absolutely
irreducible and its matrices span the full matrix
algebra over $\ol\Q_p$. It is unramified away from
$p$, de Rham above $p$, and at every finite place
$z$ it has
\begin{equation}\label{wdnine}
      \iota\,\mathrm{WD}(R_z)^{\mathrm{F\text{-}ss}}
                        \simeq\operatorname{rec}(\Pi_z\chi_z).
\end{equation}
All geometric Frobenius roots away from $p$ have
complex absolute value one under $\iota$.
The labelled Hodge--Tate numbers at
$\sigma:k\to\ol\Q_p$ are
$\{-\ell_{\iota\sigma,i}\}_{i=1}^N$.
\item After a choice of lattice, with enlargement of
the coefficient field allowed,
\begin{equation}\label{actualred9}
      \ol R\simeq\bigoplus_{j=-b}^{b}\ol\epsilon^j.
\end{equation}
In particular every matrix on $G_{k'}$ reduces to
the identity.
\item At each $z\in W_0$, $R_z$ is crystalline and
is upper triangular in some basis, with diagonal
characters on inertia in order
$\epsilon^{\kappa\rho_1},\ldots,\epsilon^{\kappa\rho_N}$.
\item At $B=k_{w_1}$ the Weil determinant is
unramified. Fix any compatible roots
$a_n=p^{1/p^n}$, $n\ge1$. There is a finite Galois
extension $B_1/B$ over which $R_{w_1}$ is crystalline
and an element $s\in I_{B_1}$ fixing all $a_n$ with
$v_p(\epsilon(s)-1)=1$. In particular
$\epsilon(I_{B_1})=1+p\Z_p$. If $f$ is the residue
degree of $B_1$ over $\Q_p$, each eigenvalue of
$\varphi^f$ on a coefficient component of its
crystalline module has valuation $-fw/(2N)$.
For every submultiset $J$ of these eigenvalues of
size $0<j<N$ this gives
\begin{equation}\label{nocontact9}
       \left|\prod_{\alpha\in J}\alpha\right|_p^2
            <p^{f(w+\kappa j(N-j))}.
\end{equation}
\end{enumerate}
\end{thm}

\subsection{Reciprocity with the centered normalization}\label{centerrec9}
\sectionopening{In this subsection, we recall the facts from $p$-adic Hodge theory used in the proof of Theorem~\ref{eligible9}, apply \cite{BLGchange} and \cite{BLGlocal} to obtain $r=r_{p,\iota}(\Pi)\epsilon^b$ satisfying \eqref{wdnine} without twist, purity away from $p$ and $r^c\simeq r^\vee$, and prove that $r$ is irreducible at $w_1$, hence absolutely irreducible with matrices spanning the full matrix algebra.}

We recall the results of $p$-adic Hodge theory used in
the proof. Over a finite extension $B/\Q_p$ a
de Rham representation becomes semistable over a
finite Galois extension $B'/B$, by
\cite[Theorem~5.19, pp.~56--57]{BergerDiff}.
Write $B'_0$ for the maximal unramified subfield and
$f'=[B'_0:\Q_p]$. We use the covariant module
\[
  D_{\rm st,B'}(V)=(B_{\rm st}\otimes_{\Q_p}V)^{G_{B'}}
\]
with descent data. Its Frobenius $\varphi$ is
semilinear for the arithmetic Frobenius on $B'_0$
and linear on coefficients. The associated Weil
action is $g\varphi^{-\alpha(g)}$ on one embedding
component of $B'_0$, where $g$ acts on the residue
algebraic closure by the $\alpha(g)$-th power of
absolute arithmetic Frobenius
\cite[\S4, pp.~14--15, Proposition~4.1]{BSwd}.

Thus on inertia it is just the descent action,
and on a geometric Frobenius over $B'$ it is
$\varphi^{f'}$. Enlarging $B'$ tensors the module
up on unramified scalars and gives the same Weil
representation. Indeed the inclusion of periods
is an isomorphism after this scalar extension by
the comparison isomorphism and equality of ranks.
For a finite order Galois character the construction
gives the original character on the Weil group,
as is seen by taking $B'$ in its kernel. For
$\epsilon$ the invariant period is the cyclotomic
basis times $t^{-1}$, where $g(t)=\epsilon(g)t$
and $\varphi(t)=pt$ \cite[pp.~61--62, 132--133]{BCperiods}. Thus its Weil character sends
a geometric Frobenius over $B$ to
$|\mathbb F_B|^{-1}$, with $\mathbb F_B$ the
residue field. These computations respect tensor
products.

We use the following consequences of the comparison
theorems. The period functors are
exact, preserve tensor products and preserve
admissibility of subquotients
\cite[Theorem~5.2.1, p.~68, and \S9.2]{BCperiods}.
A semistable representation with zero monodromy is
crystalline since $B_{\rm st}^{N_{\rm mon}=0}
=B_{\rm cris}$ \cite[p.~146]{BCperiods}. A
potentially semistable representation with zero
monodromy and trivial Weil inertia is already
crystalline. Indeed the crystalline module over
$B'$ then has trivial inertia descent action on
every embedding component, since these are permuted
by powers of $\varphi$. The remaining descent is
semilinear for the cyclic unramified quotient.
Its invariants have full rank over $B_0$ by the
field descent argument in \S\ref{geometric},
and they are exactly the original crystalline periods.

We now apply \cite[pp.~8, 32--34, Theorem~2.1.1]{BLGchange}
and \cite[pp.~3--6, Theorem~1.1]{BLGlocal}. We verify
their hypotheses and record their shifts.
The representation $\Pi$ is cuspidal and conjugate
self-dual by Proposition~\ref{countfull}. The
polarizing character over $F$ can be the quadratic
character of $k/F$. It has trivial norm pullback
and takes $-1$ to $-1=(-1)^N$ at each real place.
The highest weight $a$ in the cited conventions is
\[
            a_{\tau i}=-\ell_{\tau,N+1-i}-\rho_i
\]
for \emph{every} embedding $\tau$. Indeed the two
infinitesimal-character lists are the two exponent
lists of $z^{\ell_i}\bar z^{-\ell_i}$, by
\cite[\S2.3, pp.~11--14]{BG}, using restriction
of scalars at the complex place. The dual of the algebraic
representation of highest weight $a_\tau$ has
infinitesimal character
$(-a_{\tau,N+1-i}+\rho_i)_i$. The gaps make $a$
dominant integral and $a_{\tau i}+a_{\ol\tau,N+1-i}=0$.
This verifies regular algebraicity. Odd $N$ implies
Shin regularity by \cite[p.~5]{BLGlocal}. Thus
the second reference gives full Frobenius-semisimple
compatibility at $w_1$ and $\ol w_1$ even though
these places need not admit Iwahori invariants. The
first gives crystallinity at the other places over
$p$. We use no ordinarity theorem requiring ordinary
eigenvalues at \emph{every} place above $p$.

Put
\[
                  r=r_{p,\iota}(\Pi)\epsilon^{b}.
\]
The shift $|\det|^{-b}$ in the cited compatibility
formula is canceled at every finite place, by the
preceding period calculation at $p$ and by
$\epsilon(\Phi_z)=q_z^{-1}$ elsewhere. Thus
\eqref{wdnine} holds for $r$ with trivial twist,
and $r$ is unramified off $p$ since the parameters
there are unramified with zero monodromy. The
Hodge--Tate numbers are
$a_{\iota\sigma,i}+N-i-b=-\ell_{\iota\sigma,N+1-i}$.
Before twisting the purity weight is $2b$ by the
relation between conjugate Hodge--Tate lists in
\cite[Theorem~2.1.1(3)]{BLGchange}. Indeed their
combined extremes are symmetric about $b$. Part~(2)
therefore gives precisely absolute value one after
twisting at every prime away from $p$. The
polarization in part~(1) likewise gives
$r^c\simeq r^\vee$, since $1-N+2b=0$ and the
quadratic character becomes trivial over $k$.

A continuous representation of a
profinite group in $\GL_N(\ol\Q_p)$ has image in
a finite coefficient extension. There are only
countably many finite subfields over $\Q_p$ in
$\ol\Q_p$. Indeed, for an algebraic generator $u$
take a monic rational polynomial sufficiently close
to its minimal polynomial over $\Q_p$, of degree
$d$ the same. Factoring at $u$ shows that some root
$u'$ is arbitrarily close to $u$, since the product
of the $d$ distances tends to zero. Take the distance
less than that from $u$ to any distinct conjugate.
Any automorphism fixing $u'$ fixes $u$ by the
ultrametric inequality, so $\Q_p(u)\subseteq\Q_p(u')$
and equality holds by degree. The degree-one case
is immediate. Finite extensions are simple since
the base is infinite and the conjugates of a general
linear combination of generators separate the
embeddings. Intersections of the compact image with
the groups over these fields give a countable closed
cover by subgroups. One has interior, since otherwise
we could choose nested nonempty relatively open sets
whose closures avoid the successive closed sets and
lie inside the preceding open sets, contrary to
compactness. Thus that subgroup is open and of finite
index. Adjoin the entries of finitely many coset
representatives.

At $w_1$ the parameter is an irreducible Weil module
with zero monodromy by the supercuspidal condition.
Hence the local Galois representation is
absolutely irreducible: after any finite
coefficient enlargement an invariant subspace would
give a Weil--Deligne subspace of the same dimension
by exactness over a semistabilizing extension,
keeping descent data. It is also stable under
semisimplification of Frobenius, since the semisimple
part of a matrix is a polynomial in it by interpolation
on its generalized eigenspaces. This proves the
assertion, hence global irreducibility. The matrix
span assertion follows by the simple-module argument
in \S\ref{geometric} and is unchanged by any character
twist.

\subsection{Actual reduction and the determinant}\label{redproof9}
\sectionopening{In this subsection, we prove that the reduction of a stable lattice for $r$ has the characteristic polynomials \eqref{redpoly9} and becomes $\bigoplus_{j=-b}^{b}\ol\epsilon^j$ after a change of lattice, and we choose the twist $\chi$ that makes the Weil determinant unramified, completing the proof of parts~1 and~2 of Theorem~\ref{eligible9}.}

Take a stable lattice for $r$. Such a lattice is
the sum of the orbit of an initial lattice since
its stabilizer is open and the image compact. We
claim
\begin{equation}\label{redpoly9}
          \det(X-\ol r(g))=\prod_{j=-b}^{b}
                           (X-\ol\epsilon(g)^j)
                      \qquad(g\in G_k).
\end{equation}
This holds at the geometric Frobenius elements
of split places away from $p$ by \eqref{splcong},
since the exponents are symmetric. Every conjugacy
class in the finite joint quotient for
$(\ol r,\ol\epsilon)$ is met at such places.
Indeed apply \cite[V, Theorem~3.23]{Mil}, inverting
classes for geometric reciprocity. Primes of $k$
inert over $F$ have Dirichlet density zero. Their
norms are squares and their series at $1$ is bounded
by $[F:\Q]\sum_{n\ge2} n^{-2}$. In particular
$\det\ol r=1$ everywhere.

Every residual matrix on $G_{k'}$ is unipotent.
Their image is a finite $p$-group, since every
unipotent matrix has $p$-power order. Indeed, if a prime $l$
divides the group order, cyclic rotation on $l$-tuples
with product one shows the number of solutions of
$x^l=1$ is divisible by $l$, hence exceeds one.
On every nonzero residual subquotient there are
nonzero fixed vectors for this $p$-group, by counting
orbits on the vectors over a finite field of definition.
That fixed space is stable under $G_k$ by normality,
and its action factors through the cyclic group
$\Gal(k'/k)$. Taking an eigenline and proceeding
on the quotient gives an upper triangular basis for
the residual action of all $G_k$. The diagonal
characters are the indicated powers of
$\ol\epsilon$ by \eqref{redpoly9} on a lift of a
generator.

The remaining entries above the diagonal may be
removed by changing the lattice. Lift the basis and
let $u>0$ be a lower bound for valuations of all
nonzero entries strictly below the diagonal. Such
a bound exists in a fixed finite coefficient field.
After a finite extension choose $t_0$ with
$0<v_p(t_0)<u/N$. Conjugate the matrices by
\[
               \operatorname{diag}
            (1,t_0^{-1},\ldots,t_0^{-(N-1)})
\]
on the left and its inverse on the right. Entry
$ij$ increases by $(j-i)v_p(t_0)$ in valuation, so every
off-diagonal entry now has positive valuation.
This proves \eqref{actualred9} for $r$ as an
identity of representations, and it persists under
every $p$-power order twist.

Let $\omega$ be the central character of $\Pi$ and
put $d_\tau=\sum_i\ell_{\tau i}$ at every embedding.
Thus $d_{\ol\tau}=-d_\tau$. For a finite idele $x$
form
\[
       \Theta(x)=\iota^{-1}\omega_f(x)
             \prod_{\tau:k\hookrightarrow\C}
              (\iota^{-1}\tau)(x_{z(\tau)})^{d_\tau},
\]
where $z(\tau)$ is the place over $p$ corresponding
to $\iota^{-1}\tau$ and the embedding is extended
to that completion. The product on principal ideles
is exactly the image of the infinite central character,
by the angular parameters. Thus $\Theta$ is trivial
on principal ideles. It is continuous, since the smooth
finite character is locally constant and the algebraic
factors are continuous. On the group of finite units
it has unit values, hence everywhere by finiteness of
the ideal class group \cite[Theorem~4.4]{MilANT}.
Its reduction factors through a finite ray class
group. Indeed the kernel on finite units is open
by continuity and compactness gives finite index
there. At each split uniformizer away from $p$ the
algebraic factor is absent and the determinant
congruence gives value one after reduction. Global
reciprocity \cite[V, Proposition~5.2 and
Theorems~5.3, 5.5]{Mil} and the same density argument
therefore give $\ol\Theta=1$.

On finite units the algebraic product reduces to one
by $p^2-1\mid d_\tau$. It follows that $\omega_f$
has $p$-power order there, since it has finite image
on this compact group and prime-to-$p$ roots of unity
reduce injectively. For the latter claim, if a root
of order dividing $m$ reduces to one with $p\nmid m$,
the geometric sum of length $m$ reduces to a unit.
The unit character is supported at the deep pair by
sphericity elsewhere.

It is also trivial on global units. In fact for a
global unit $u$,
\[
      \iota^{-1}\omega_f(u)^{-1}
          =\prod_\tau(\iota^{-1}\tau)(u)^{d_\tau}
\]
is fixed by inertia at $p$ in $G_{\Q_p}$. This
inertia permutes the embeddings above each given
place, preserving the restriction to $E_0$ since
$E_0$ is unramified at $p$. Therefore it preserves
$d_\tau$, including at the conjugate place. A
$p$-power root of unity fixed by this inertia is
one, since $\Q_p(\mu_p)$ is totally ramified of
degree $p-1>1$.

Use modulus $(w_1\ol w_1)^e$. The corresponding
principal local units are in the kernel of the unit
character because their central matrices fix the
level vectors at the split pair. The inverse unit character descends
to the image of finite units in this ray class
group, since the extra principal relations on
units are precisely those of global units. Extend
it to a $p$-power order character $\eta$ of the
finite group. For instance, when adjoining a
generator of order $m$ modulo the old subgroup,
take an $m$-th root of its prescribed $m$-th power
in $\mu_{p^\infty}$, possible because powering by a
prime to $p$ is an automorphism there and $p$-th
roots still lie in this group. Regard $\eta$ as a
Hecke character trivial at infinity. Let $p^a$ kill
its image.

Since $p\nmid 2N$, choose $d$ with
$2Nd\equiv1\bmod p^a$, and set
\[
               \chi=(\eta/\eta^c)^d,\qquad
               R=r\,\chi_p .
\]
Here $\chi_p$ is the Galois character obtained by
$\iota^{-1}$ and geometric reciprocity. On finite
units $\eta=\omega_f^{-1}$ and
$\eta^c=\omega_f$ by conjugate self-duality. Hence
$\omega_f\chi^N$ is unramified, as required for
the Weil determinant. The twist is conjugate
self-dual. It preserves the Hodge--Tate numbers
since it becomes trivial on a finite extension.
It preserves purity off $p$ and gives exactly
\eqref{wdnine}, by compatibility with finite-order
twists. This proves parts 1 and 2 of
Theorem~\ref{eligible9} and its assertion about
the determinant.

\subsection{The ordinary flags}\label{ordflag9}
\sectionopening{In this subsection, we recall the conventions for filtered $\varphi$-modules and use the valuations \eqref{ordnewton9} given by the congruences \eqref{ordcong}, together with weak admissibility, to construct the ordinary flags at the places of $W_0$, proving part~3 of Theorem~\ref{eligible9}.}

We explain the numerical convention for filtered
modules. Let $B/\Q_p$ have residue degree $f_B$
and maximal unramified subfield $B_0$. Use a finite
coefficient field $E_*$ containing all embedding
images and all roots needed in the calculation. For
a crystalline representation $V$ let
$D=D_{\rm cris,B}(V)$. It is free over
$B_0\otimes_{\Q_p}E_*$, and $\varphi$ carries its
embedding components cyclically into one another.
For a $\varphi$-stable coefficient submodule $D'$
of constant rank, with induced filtration, use
\begin{align*}
  t_N(D')&=\frac1{f_B}\,
      v_p\big(\det(\varphi^{f_B}|D'_{\sigma_0})\big),\\
  t_H(D')&=\frac1{[B:\Q_p]}
      \sum_{\sigma:B\hookrightarrow E_*}
      \sum_h h\,\dim_{E_*}
          \operatorname{gr}^h(D'\otimes_{B_0} B)_\sigma ,
\end{align*}
where $\sigma_0$ is any embedding of $B_0$.
These are the ordinary Newton and Hodge numbers
of the underlying $\Q_p$-coefficient object divided
by $[E_*:\Q_p]$. Indeed computing the determinant
over $\Q_p$ multiplies the valuation on one
component by $f_B[E_*:\Q_p]$, by the norm formula
and conjugacy of the component matrices. Passing
from determinant over $\Q_p$ to determinant over
$B_0$ divides by $f_B$, and passing from
$\varphi^{f_B}$ to $\varphi$ divides by $f_B$
again. For the filtration the sum of dimensions over
$E_*$ is multiplied by $[E_*:\Q_p]/[B:\Q_p]$ to
obtain dimensions over $B$. We use the covariant
convention, so the labelled jumps of the filtration
are the labelled Hodge--Tate numbers. See
\cite[Theorem~5.2.1, \S6.3, \S8.2 and
Theorem~9.3.4, p.~147]{BCperiods} and
\cite[\S4, (4)--(5), p.~15]{BSwd}.

Weak admissibility gives $t_H(D')\le t_N(D')$,
with equality on $D$. Equality for $D'$ makes it
weakly admissible even after forgetting coefficients,
since every Frobenius-stable subspace of $D'$,
without $E_*$-structure, is a subspace of $D$ with the induced filtration. Thus
it comes from a crystalline subrepresentation.
Here we use the weakly admissible equivalence
\cite[Theorem~4.3 and corollary, pp.~23--24]{CFadm},
\cite[\S2.1, Theorem~2.1.2, pp.~15--16]{PQordinary}
with identical local fields and zero monodromy.
Full faithfulness lifts the inclusion,
and exactness and faithfulness make its lift
injective. The operation respects the $E_*$-action
by full faithfulness. Exactness for the de Rham
filtration \cite[Proposition~6.3.3, p.~77]{BCperiods}
gives the graded jumps on quotients.

Take $B=k_z$ for $z\in W_0$, so $f_B=2$. The
representation $R_z$ is crystalline. Its labelled
jumps at each embedding, in increasing order, are
\[
                      h_i=-\kappa\rho_i .
\]
Write $\beta$ for the multiset of eigenvalues of
$\varphi^{f_B}$ on one component. By \eqref{wdnine}
these are $\iota^{-1}\alpha_z$ up to a common
root of unity. Thus by \eqref{ordcong}, including
the determinant,
\begin{equation}\label{ordnewton9}
            v_p(e_i(\beta^{-1}))
                   =-f_B\kappa b_i\qquad (0\le i\le N).
\end{equation}
Their successive differences are the strictly
increasing numbers $f_B h_i$. To see that these
are the valuations of the individual inverse roots,
sort those valuations increasingly and take partial
sums. Each partial sum is at most the corresponding
valuation in \eqref{ordnewton9}, with equality at
the endpoints and at every strict break in the
sorted list, because the smallest product is then
unique as a term. A tie would give a linear segment
of partial sums between two such equalities,
contradicting strict convexity of the right hand
side. Thus there are no ties. The list is symmetric
under negation, so it is also the ordered list of
valuations of the roots themselves.

Take the sum of the first $i$ eigenlines in one
component and transport to every other by $\varphi$.
This gives a $\varphi$-stable submodule $D_i$ with
$t_N(D_i)=\sum_{j\le i}h_j$. At each embedding the
$j$-th smallest jump of the induced filtration is
at least $h_j$, since intersection induces injections
on associated graded spaces. Therefore
$t_H(D_i)\ge\sum_{j\le i}h_j$. Weak admissibility
forces equality and hence the first $i$ jumps
at \emph{each} embedding. The submodules give the
desired flag. Its $i$-th graded character has
constant labelled weight $h_i$, so it agrees with
$\epsilon^{-h_i}$ on inertia by uniqueness up to
unramified twist of crystalline characters with
given labelled weights
\cite[Lemma~5.1.6(i), p.~26]{GHSweight}. This
lemma applies over every finite $B/\Q_p$.
Only equality of the indices of the two characters
is used, so simultaneous reversal of the weight
convention has no effect. This proves part 3.

\subsection{Inertia and slopes at the exceptional place}\label{deepcrys9}
\sectionopening{In this subsection, we study the Weil--Deligne representation of $R$ at $w_1$, construct the finite extension $B_1$ over which $R$ becomes crystalline together with an inertia element $s$ fixing the roots $p^{1/p^n}$ with $v_p(\epsilon(s)-1)=1$, and compute the common valuation of the Frobenius eigenvalues, completing the proof of Theorem~\ref{eligible9}.}

Let $B=k_{w_1}$ and write $(A,0)$ for the
Weil--Deligne representation of $R_B$. The Weil
module before Frobenius semisimplification is
irreducible as proved in \S\ref{centerrec9}.
A positive power of Frobenius centralizes the
finite inertia image, hence is scalar by Schur's
lemma. Thus Frobenius is already semisimple. The
unramified self-twist of order $N$ proved at the
end of Proposition~\ref{simstrong} persists after
the twist by $\chi$. Its intertwiner splits the
space into $N$ inertia-stable lines cyclically
permuted by any geometric Frobenius $\Phi$ over
$B$. In particular for every $s_0\in I_B$,
\begin{equation}\label{orbitinert9}
          \prod_{j=0}^{N-1} A(\Phi^j s_0\Phi^{-j})
                 =\det A(s_0)\cdot1=1.
\end{equation}
Indeed the factors are diagonal with cyclically
permuted entries. The second equality uses the
determinant correction.

Put $E_\infty=\Q_p^{\rm nr}(\mu_{p^\infty})$,
where the unramified extension is algebraic.
The polynomial $X^{p^n}-p$ is irreducible over
$E_\infty$ for every $n$. First $a_1$ cannot be in
this abelian extension of $\Q_p$, since $\Q_p(a_1)$
has degree $p$ by valuation and is not normal.
Otherwise it would contain $\mu_p$, of degree
$p-1$ over $\Q_p$. Now the extension
$E_\infty(a_n)/E_\infty$ is Galois, and the ratios
of conjugates to $a_n$ identify its group with a
subgroup of $\mu_{p^n}$. A proper subgroup would
fix $a_1$, which we just excluded.

Consequently every automorphism of $E_\infty$
fixing $B$ lifts to one fixing the specified
$a_n$ simultaneously. In fact at each stage extend
the automorphism on the power basis by fixing $a_n$.
These extensions agree by compatibility, and extend
to the algebraic closure. The maximal unramified
extension of $\Q_p$ is disjoint from the totally
ramified cyclotomic tower. Thus we can take
$s_0$ trivial on $\Q_p^{\rm nr}$ of cyclotomic value
$1+p$, and $\Phi$ acting by geometric Frobenius of
degree two on $\Q_p^{\rm nr}$ and trivially on the
cyclotomic tower, both fixing the $a_n$. They fix
$B=\Q_{p^2}(\mu_p)$, where $\Q_{p^2}$ denotes the
unramified quadratic extension. Put
\[
                  s=\prod_{j=0}^{N-1}
                               \Phi^j s_0\Phi^{-j}.
\]
This element lies in inertia, fixes every $a_n$,
has $A(s)=1$ by \eqref{orbitinert9}, and has
cyclotomic value $(1+p)^N$ with valuation one
after subtracting one, since $p\nmid N$.

Next we find a finite extension $B_1$ with
$s\in I_{B_1}$ and $A|_{I_{B_1}}=1$. Twist $A$ temporarily by an unramified
Weil character making a scalar power of Frobenius
equal to one. The result has finite image since
inertia has finite image. It extends continuously
to $G_B$. Indeed, the chosen lift $\Phi$
gives a continuous splitting of the unramified
quotient $\widehat\Z$, by sending one to $\Phi$
in the compatible finite quotients. Extend its
matrix by the same rule using its finite order,
and keep the action of inertia. The conjugation
relation extends from integer powers by continuity.
Let $B_1$ be the fixed field of the kernel.
Then $s\in I_{B_1}$ and $A$ restricted to $I_{B_1}$
is trivial since the temporary twist was unramified.
By the comparison above $R_{w_1}$ becomes crystalline
over $B_1$. The closed cyclotomic image of $I_{B_1}$
is contained in $1+p\Z_p$ and contains $(1+p)^N$,
so equals $1+p\Z_p$. Indeed the binomial expansion
shows $v_p((1+p)^{Np^j}-1)=1+j$ by induction,
giving a generator in every finite quotient.

Over $B_1$, all eigenvalues of $\varphi^f$ on one
component have the same valuation. A geometric
Frobenius there acts under $A$ by a matrix with
a scalar power, by the finite twist construction.
The Hodge lists over $B_1$ are pulled back from $B$
by extension of filtered scalars. Each embedding
of $B$ has the same number of extensions, so half
of the lists have sum $-w$ and half sum zero.
Thus the normalized $t_H$ is $-w/2$. Equality
with $t_N$ makes the common valuation $-fw/(2N)$.
In particular the left side of \eqref{nocontact9}
is $p^{fwj/N}$, strictly less than the stated bound
since $\kappa>0$ and $0<j<N$. This completes the
proof of Theorem~\ref{eligible9}.

\noindent\textbf{Corollary to Theorem~\ref{eligible9} (irreducibility after finite extension).}
Let $B=k_{w_1}$ as in Theorem~\ref{eligible9}. For every finite
extension $B'/B$, the restriction of $R_{w_1}$ to
$G_{B'}\cap\ker\epsilon$ is absolutely irreducible. Consequently,
for every finite extension $J/k$, both $R|_{G_J}$ and
$R|_{G_J\cap\ker\epsilon}$ are absolutely irreducible.

\begin{proof}
Work over $\ol\Q_p$. We first give a group argument in prime
dimension $N>p$. If a group acts irreducibly and a normal subgroup
has cyclic quotient of order $p$, the restriction remains
irreducible. Indeed choose a nonzero simple submodule for the
normal subgroup. Its at most $p$ translates span the whole space
by irreducibility. Each translate is simple of the same dimension,
so it meets the sum of the preceding ones either trivially or in
the whole translate. The common dimension therefore divides $N$.
Dimension one would give a span of dimension at most $p<N$.

By \eqref{actualred9} the image of $G_{k'}$ lies in the first
principal congruence subgroup over a finite coefficient field.
This group is pro-$p$, since successive quotients for powers of
the maximal ideal embed in the additive group of residue matrices
and the ring of integers is complete. The field $B$ contains
$\mu_p$, so the local image $U=R_{w_1}(G_B)$ is also pro-$p$.
It acts irreducibly by the argument at the end of
\S\ref{centerrec9}, since twisting by a character preserves
irreducibility. The image of $G_{B'}$ is open in $U$: it is
compact of finite index and its other cosets are closed.
Its normal core is open as the intersection of finitely many
conjugates. The quotient by the core is a finite $p$-group,
with a series of cyclic factors of order $p$ by successively
taking central subgroups of order $p$ in the quotients.
Applying the preceding argument down the inverse images of this
series gives irreducibility on the core, hence on $G_{B'}$.

Finally $G_{B'}/(G_{B'}\cap\ker\epsilon)$ is a closed subgroup
of $1+p\Z_p$, hence procyclic. Indeed $1+p$ generates modulo
each $1+p^m\Z_p$ by the binomial calculation above, and these
finite cyclic quotients have compatible generators for the
images of any closed subgroup, by lifting generators successively.
Choose a lift of a topological generator. Its matrix has an
eigenline, which would be invariant under all of $G_{B'}$ if
the kernel acted by scalars, by density and continuity.
Thus the kernel does not act by scalars. Its simple submodules
again span by conjugacy, and the same dimension argument leaves
only the case of a sum of lines if the restriction is reducible.
The distinct characters would then form a single orbit with
equal multiplicities, hence an orbit of size $N$ since the
action is not scalar. The permutation action is continuous:
the stabilizer of each character space is closed of finite
index. It factors through the pro-$p$ quotient, so its orbit
size must be a power of $p$, a contradiction.

For the global assertion choose a place of $J$ above $w_1$ and
use its decomposition group with $B'$ the corresponding completion.
Both global subgroups contain the local cyclotomic kernel.
\end{proof}

In contrast, the same lattice has trivial reduction on $G_J$
whenever $J$ contains $k'$. If $[J:k']$ is prime to $p$, even
the joint image of $(R,\epsilon)$ on $G_J$ equals that on $G_{k'}$.
Indeed the latter image is pro-$p$, and the index of the former
divides $[J:k']$ and is a power of $p$ by passage to its open
normal core. These facts concern Galois representations only
and give no automorphic match over $J$.

\section{Descent from varying towers of auxiliary fields}\label{varytowers9}
\sectionopening{In this section, we prove that a unitary sum with prescribed Satake parameters over a number field exists once suitable sums exist at the ends of towers of cyclic prime steps chosen after fixing finitely many places (Proposition~\ref{flextower9}), and deduce that both strong transfers for all finite extensions of number fields follow from automorphic matches of the representations $R$ over the ends of totally real towers, for a fraction of the cusps in \eqref{ordexact} bounded below independently of the level (Corollary~\ref{matchweak9} and Theorem~\ref{potential9}). When the normal closure is totally real or CM, Proposition~\ref{cmitem2} reduces this hypothesis to the hypothesis $\mathrm{(RT}_\Omega\mathrm)$ over CM fields $\Omega$.}

We use arithmetic information over larger fields,
varying the fields \emph{after} fixing the places of
comparison. This descent is separate from the
existence of the automorphic sums at the ends of
the towers.

\subsection{A finite generation argument}
\sectionopening{In this subsection, we prove that if, for every finite set $T$ of rational primes outside $S$ and every sufficiently large finite set $T'$, there are towers $B=U_0\subset\cdots\subset U_h$ of cyclic steps of prime degree, split above $T$ and with each step ramified above a prime outside $T'$, carrying unitary sums with Satake multisets $a_v^{[f(w/v)]}$ at almost all places and at every place above $T$, then there is a unitary sum over $B$ with Satake multiset $a_v$ at every finite place $v$ not over $S$ (Proposition~\ref{flextower9}).}

Let $B$ be a number field. Fix a finite set $S$
of rational primes and multisets $a_v$ of $n>0$
nonzero complex numbers at the finite places
$v$ of $B$ not over $S$. Write $a^{[d]}$ for
entrywise $d$-th powers with multiplicities.

\begin{prop}\label{flextower9}
Suppose that for each finite set $T$ of rational
primes outside $S$ and every sufficiently large
finite set $T'$ of rational primes, ordered by
inclusion after choosing $T$, the following data
exist.
\begin{enumerate}
\item There is a tower $B=U_0\subset\cdots\subset
U_h=U$ of cyclic steps of prime degree. Every place
over $T$ splits completely at each step. Each step
ramifies at some finite place above a rational prime
outside $T'$.
\item There is a unitary sum $X_U$ over $U$ whose
components are spherical with Satake multisets
$a_v^{[f(w/v)]}$ at all but finitely many finite
places $w$ of $U$ not over $S$ ($w$ over $v$), and
also at \emph{every} $w$ over $T$.
\end{enumerate}
Then there is a unitary sum $J_B$ over $B$,
spherical at every $v$ not over $S$ with Satake
multiset $a_v$.
\end{prop}

\begin{proof}
Use the hypothesis once for $T=\varnothing$ and
call the resulting endpoint and sum $L,X_L$.
By Theorem~\ref{cycthm} there is a unitary sum
\[
                       P=\ind_{L/B}X_L .
\]
Suppose no subsum of $P$ has the required property.
There are only finitely many subsums, retaining
multiplicities. Choose one place of failure for
each, counting a ramified component as a failure.
Let $T$ contain the rational primes below all the
chosen places and no prime in $S$. Choose $T'$
large enough for the hypothesis, containing $S,T$
and all primes below finite ramification of $P$
or of the normal closure $D/B$ of $L/B$.
Take $U_i,X_U$ as there.

At a place exhibiting ramification of
$U_{i+1}/U_i$ outside $T'$, the extension
$DU_i/U_i$ is unramified. Indeed unramified local
extensions stay unramified after scalar extension,
as also follows by restricting the inertia action.
The prime cyclic extension $U_{i+1}/U_i$ therefore
has trivial intersection with $DU_i$ over $U_i$.
Inducting on $i$ gives $[DU:U]=[D:B]$. In
particular $L\otimes_B U=LU$ is a field, and
the two other sides of the compositum square are
also towers of cyclic steps. By transitivity of
residue degrees the two restrictions to $LU$
agree at almost all places, hence by
Lemma~\ref{pole}
\[
                  \res_{LU/L} X_L=\res_{LU/U} X_U .
\]
Consequently
\begin{equation}\label{positiveP9}
    \res_{U/B}P
      =\ind_{LU/U}\res_{LU/L} X_L
      =\ind_{LU/U}\res_{LU/U} X_U
      \ \ge X_U
\end{equation}
in the ordering by subsums. The first equality is
the local restriction-induction formula. There is
one global orbit on the embeddings of $L$ over
$U$ by linear disjointness. Its local orbits at a
place of $U$ give the completions of $LU$ there,
so the formal families agree, and all four transfers
are along cyclic towers. For the inequality, the
formula for $\ind\res$ in Theorem~\ref{cycthm}
contains the trivial character at each step, and
induction preserves nonnegative multiplicities.

Put $P_i=\res_{U_i/B}P$. Every constituent of $P_i$
is spherical at the chosen ramification place for
the next step, by the strong local formula and
the choice of $T'$. Every nontrivial character of
that step ramifies at this place. Indeed inertia
surjects onto the Galois group of prime order, and
local reciprocity identifies the unit character.
Twisting a spherical parameter by such a character
introduces nontrivial scalar inertia. Thus no two
constituents of $P_i$, even allowing equality, are
related by a nontrivial character of the step.
By the cusp and fibre criteria in
Theorem~\ref{cycthm} the distinct cusps of $P_i$
restrict to distinct cusps and keep their
multiplicities. Every subsum of $P_{i+1}$ therefore
restricts from a subsum of $P_i$. By \eqref{positiveP9}
and downward iteration $X_U=\res_{U/B} J_B$ for
some subsum $J_B$ of $P$.

At its chosen place of failure all the completions
above it are the original completion, by splitting.
The strong cyclic formula and the match at these
places make that failure impossible. This
contradiction proves the claim.
\end{proof}

Only the first chosen tower supplied a finite list
of candidates. The second supplied a subsum
simultaneously matching the prescribed local parameters. The match
at the places above $T$ is essential to this proof.
Agreement at almost all places in the two towers
suffices for the identity over $LU$ alone.

\noindent\textbf{Prescribing one place at a time.}
In Proposition~\ref{flextower9} the following weaker premise also
suffices. For each single place $v$ of $B$ not over $S$ and every
sufficiently large finite set $T'$ of rational primes, require a
tower with the same ramification condition and a unitary sum matching
the prescribed powers at almost all places of its endpoint. Require
only one place $w$ above $v$ with $U_w=B_v$ at which the sum is
spherical with multiset $a_v$. No splitting at other places is needed.

\begin{proof}
Choose any one such tower to obtain $L,X_L$ and form $P$ as before.
Let $E$ contain $S$ and all rational primes below ramification of
$P$ or of the normal closure of $L/B$. For any subsequent tower
with $T'\supseteq E$ the proof of \eqref{positiveP9} and the
ramification argument following it give
\[
               X_U=\res_{U/B}Y_U,\qquad Y_U\le P .
\]
In particular restriction to $U$ is injective on subsums of $P$.
Neither step uses the comparison at $w$.

Fix one such subsequent tower with endpoint $U_0'$ and put
$Y=Y_{U_0'}$. Now take any $v$ as in the assertion and choose a
tower for $v$ with $T'$ also containing all rational primes below
ramification of $U_0'/B$. Write $U_i$ for its steps and $U$ for
its endpoint. Restriction to $U_0'U$ is still injective on subsums
of $P$. Indeed start with the tower to $U_0'$, and continue through
$U_0'U_i$. At the chosen ramified place of each new step,
$U_0'U_i/U_i$ is unramified. A ramified cyclic extension of prime
degree is totally ramified at that place, so after this unramified
scalar extension its degree and ramification index remain the same.
The restricted $P$ is spherical there. Thus the same argument with
ramified character twists preserves distinctness and cuspidality
at every step.

The compositum is also reached from $U$ by cyclic steps, by base
change of the tower to $U_0'$ and omission of trivial steps.
On it the restrictions of $X_U$ and $X_{U_0'}$ have identical
good parameters by multiplication of residue degrees. Weak
uniqueness and the injectivity just proved give $Y_U=Y$.
At the chosen $w$ the strong cyclic formula now gives $Y_v$
spherical with multiset $a_v$, since the local extension has degree
one. This holds for every $v$ in question with the same $Y$.
\end{proof}

\subsection{The fields and the image after restriction}\label{fieldimage9}
\sectionopening{In this subsection, we fix the fields $k_0=k'$, $M=M_0k'$ and $L=Kk'$ for a number field $K$ with normal closure $M_0$, show that the restriction of $R$ to $G_{M_0k}\cap\ker\epsilon$ is absolutely irreducible with matrices spanning the full matrix algebra (Lemma~\ref{cyclspan9}), and construct totally real towers $F_*/F$ of cyclic prime steps, split above $T$ and ramified above primes outside $T'$, over which the joint image of $(R,\epsilon)$ and the local restrictions above $p$ are unchanged (Proposition~\ref{realtower9}).}

Fix a number field $K$, write $M_0$ for its normal
closure over $\Q$, and take $P,p,k,k',F$ as in
Lemma~\ref{ground}, with $p>[M_0:\Q]$. Put
\[
       k_0=k',\qquad M=M_0k',\qquad L=Kk'.
\]
These fields meet the first two requirements of
Corollary~\ref{auxcount}. Fix $R$ from
Theorem~\ref{eligible9}. In what follows the fields
$J$ to which we seek a match will satisfy
$k'\subseteq J\subseteq M$.

\begin{lem}\label{cyclspan9}
The restriction of $R$ to
$\Gamma=G_{M_0k}\cap\ker\epsilon$ is absolutely
irreducible. Its matrices span the full matrix
algebra over $\ol\Q_p$.
\end{lem}
\begin{proof}
Put $H=G_{M_0k}$. For an irreducible representation
of a group, its restriction to a normal subgroup is
spanned by conjugates of a simple submodule. Selecting
independent conjugates until they span gives a direct
sum of equal-dimensional simple modules, since each
new simple module intersects the preceding sum in
itself or zero. Here $H$ is normal in $G_k$ and
$[G_k:H]\le[M_0:\Q]<N$. Since $N$ is prime a
reducible restriction would be spanned by fewer
than $N$ conjugate lines. This proves irreducibility
on $H$.

Apply the same argument to $\Gamma$ normal in $H$.
If reducible we have a direct sum of characters,
and the distinct characters form one orbit, of
size dividing $N$ since their multiplicities agree.
The action factors through $H/\Gamma=\Z_p^\times$
by Lemma~\ref{ground}. This group is $N$-divisible
because $N>p$ is prime and hence powering by $N$
is bijective modulo every $p^j$. A transitive
abelian permutation group on $N$ points has order
$N$, as a point stabilizer fixes all points.
Such an image cannot be $N$-divisible. Thus
$\Gamma$ acts by scalars. In this case commutators
of matrices from $H$ are scalar $N$-th roots of
unity, by determinants. For every $g\in H$ write
$g=u^N v$ with $v\in\Gamma$. Its matrix commutator
with any other element is the $N$-th power of the
corresponding commutator for $u$, hence trivial.
Commutativity contradicts irreducibility in dimension
$N>1$. The assertion about the span follows as in
\S\ref{geometric}.
\end{proof}

Lemma~\ref{cyclspan9} is a characteristic zero statement. In contrast, by \eqref{actualred9} the residual
image of $\Gamma$ is trivial, so no lifting result
requiring residual irreducibility on $\Gamma$ applies.

We next realize the required local fields by a
totally real tower. A choice of a place over $p$
on each of the eight selected sides gives
identifications $F_v\simeq k_z\simeq B$ with
$B=\Q_{p^2}(\mu_p)$. At the distinguished place
take the embedding of $k$ obtained from $j$ by an
unramified quadratic Frobenius on $\Q_{p^2}$ and
the identity on $\Q_p(\mu_p)$. Thus in the local
coordinates at this place the extra Hodge shift
occurs at the embeddings fixing $\Q_{p^2}$,
by the definition of $\delta_\tau$.

\begin{prop}\label{realtower9}
Let $B_2$ be obtained from the field $B_1$ of
Theorem~\ref{eligible9} by a finite tower of finite
Galois extensions with $\epsilon(I_{B_2})=1+p\Z_p$.
One may take $B_2=B_1$. By a further finite
unramified extension choose $B_*\supseteq B_2$
containing a completion of $M_0$ at $p$, with
$[B_*:\Q_p]$ as large as desired. In particular
one may impose $[B_*:\Q_p]\ge100(3N)^4$.

Given finite sets $T,T'$ of rational primes with
$p\notin T$ and $T'$ containing $p$, $T$ and all
primes ramified in $M_0k'$, there is a totally
real tower $F=F_0\subset\cdots\subset F_l=F_*$
of cyclic prime steps, split over $T$ and with
each step ramified at some place above a prime outside $T'$, such that
every completion of $F_*$ above $p$ is $B_*$
over the chosen completion of $F$. Here the
notation $F_*$ for a field is independent of the
function used in \S\ref{ordmodel}. The following
properties hold.
\begin{enumerate}
\item $M_0 k F_*/F_*$ is Galois of degree
$2[M_0:\Q]$ prime to $p$. It splits completely at
all places above $p$, as does $M F_*/F_*$. On
$G_{M_0 k F_*}$ the cyclotomic image is
$\Z_p^\times$. On inertia at each $p$-adic
place of $F_*$ it is $1+p\Z_p$.
\item For every $J$ as above, $J F_i/J$ gives a
tower with the same prime degrees, splitting over
$T$ and with each step ramified at some place above a prime outside $T'$.
The joint image of $(R,\epsilon)$ on
$G_{M_0 k F_*}$ is that on $G_{M_0 k}$.
In particular the matrices on
$G_{M_0 k F_*}\cap\ker\epsilon$ still span the
full matrix algebra.
\item At each place of $J F_*$ over $p$, the
local restriction of $R$ is the restriction from
the corresponding completion of $k$. Over the
chosen seven places this gives the ordinary flags
of Theorem~\ref{eligible9}. Over $w_1$ it gives
the restriction of the single crystalline
representation over $B_1$, and over the conjugate
places the corresponding duals under conjugation.
\end{enumerate}
The properties persist under further totally real
steps of the same kind split also at $p$.
\end{prop}

\begin{proof}
The initial unramified enlargement is possible
since $M_0/\Q$ is unramified at $p$. All its
completions there are isomorphic since $M_0$ is
normal. Increasing the residue degree by any
multiple of their common degree suffices and
does not change inertia. The existence and
uniqueness inside a fixed algebraic closure of
the unramified extension of any residue degree
also follow by lifting a generator of the finite
residue field by its separable minimal polynomial.
The other roots then lift in that same extension,
giving cyclic Galois group.

Every finite Galois extension of local fields in
this tower has solvable Galois group by the
ramification filtration \cite[Corollary~7.59,
PDF p.~133]{MilANT}. Refine to a sequence of cyclic
prime steps. At a global stage with next prime
degree $l$, prescribe this next local step at
all places over $p$, using the inherited
identifications of completions with the current
local field. Prescribe trivial extensions at all
real places and all places over $T$. Add one
further finite place above a rational prime
$r\notin T'$ with $r\equiv1\bmod l$,
$r\ne l$, available by the cyclotomic argument
in Lemma~\ref{ground}. Its completion contains
$\mu_l$ by the simple-root lifting criterion.
Adjoining an $l$-th root of a uniformizer there
gives a totally ramified cyclic extension of
degree $l$, as seen by valuation and the roots
of unity. By the Grunwald--Wang theorem
\cite[Proposition~2.1 and Theorem~2.3,
pp.~6--7]{Wang} these local prescriptions occur
in a cyclic extension of the number field of
degree $l$. The exceptional case requires degree
divisible by eight, impossible here. Since the
extension is Galois the specified local type
holds at every place above each specified place.
Proceed up the sequence. One may insert a step
split also at $p$ with ramification at an extra
place if a nonempty tower is desired.

We verify the global assertions. At the chosen ramified
place of any step $F_{i+1}/F_i$ the base extension
$M F_i/F_i$ is unramified. Its compositum with
the step therefore still has ramification index
$l$ over $M F_i$ there. This follows from the
valuation tower law, since the ramification index
is at least $l$ over $F_i$ and the relative degree
over $M F_i$ is at most $l$. The same holds on
each intermediate field. In particular $M,F_*$
are linearly disjoint over $F$ by induction on
$i$, and the assertions about degrees and
splitting over $T$ follow. We have
$[M_0 k:F]=2[M_0:\Q]$ by Lemma~\ref{ground} and
$[k:F]=2$. Both $M_0 k$ and $M$ are normal over
$F$. The local splitting at $p$ follows because
$B_*$ contains the local fields of $M_0$,
$k$ and $\mu_p$, which are all normal over
$\Q_p$. The identifications above $F_v$ then
give part 3 by restriction and $R^c\simeq R^\vee$.
For the ordinary conjugate flag use the dual flag
in reverse order. For the distinguished place
the chosen embedding selects the same side at
every completion, since $k_{w_1}=F_v$ under that
identification.

Finally consider the cyclic prime step on
$M_0 k F_i$. An inertia group at a chosen ramified
place maps onto the cyclic quotient. It is
in the kernel of $(R,\epsilon)$ by unramifiedness
away from $p$. Any element of $G_{M_0 k F_i}$
may therefore be multiplied by an element of that
inertia group to lie in $G_{M_0 k F_{i+1}}$ without
changing its two images. This proves the assertion
about joint images step by step, including the
global cyclotomic assertion by Lemma~\ref{ground}
and the span by Lemma~\ref{cyclspan9}. The local
cyclotomic assertion is the choice of $B_2$ and
the invariance of inertia under unramified extension.
All these arguments apply also to the further
steps in the statement.
\end{proof}

\subsection{The remaining automorphic occurrence problem}\label{arithmatch9}
\sectionopening{In this subsection, we define automorphic matches of $R$ over finite extensions $J$ of $k'$ and show that they are unitary sums, prove that matches over the ends of suitable totally real towers give a match over $J$ and a weak unitary restriction of $\Pi$ to $J$ (Corollary~\ref{matchweak9}), and deduce that both strong transfers for all finite extensions of number fields follow if, for a fraction of the cusps in \eqref{ordexact} bounded below independently of the level, such matches exist simultaneously for the fields \eqref{matchlist9} (Theorem~\ref{potential9}).}

For a cusp in \eqref{ordexact}, choose $\chi,R$ as
in Theorem~\ref{eligible9}. For a field $J$ between
$k'$ and $M$, or more generally a finite extension $J$ of $k'$ such as the
composita $JF'$ used below, and a place $v\nmid p$ of $J$, write
\[
          a_v(R)=\iota\,\operatorname{Eig} R(\Phi_v)
\]
with $\Phi_v$ geometric Frobenius over $J$.
An automorphic match over $J$ will mean an isobaric
sum, initially allowing arbitrary real exponents,
spherical at \emph{every} such $v$, with Satake
multiset $a_v(R)$. These multisets consist of
numbers of absolute value one by purity and the
residue-degree formula for Frobenius. Thus a match
is automatically a unitary sum. Indeed choose
a place where all constituents are unramified.
The Satake roots of each constituent form a
sub-multiset of $a_v(R)$, so all have absolute
value one.
For a unitary cusp of rank $d$ with real twist $t$
the product of the absolute values of its roots
is $q_v^{-dt}$ by unitarity of the original
central character. This forces $t=0$ separately
on every constituent.

\begin{cor}\label{matchweak9}
Suppose that, for each finite $T$ away from $p$ and
all sufficiently large finite $T'$, there exists
a totally real tower over $F$ of cyclic prime steps
split over $T$, each ramifying outside $T'$, whose
endpoint $F'$ admits an automorphic match over
$JF'$. Then there is an automorphic match over $J$
and $\Pi$ has a weak unitary restriction to $J$.
It suffices in particular to have the matches
after towers as in Proposition~\ref{realtower9},
including the allowed further steps.
\end{cor}
\begin{proof}
Take $T'$ to include the primes ramified in $M$ or in $J$,
and $p$. Each $JF_i/F_i$ is unramified above
primes outside $T'$. Hence each prime step
$F_{i+1}/F_i$, ramified at such a prime, is
disjoint from $JF_i$. Over $JF_i$ it keeps its
prime degree and stays ramified there. Places
over $T$ stay split.
As $R$ is unramified away from $p$, Frobenius at
$w$ above $v\nmid p$ acts with the $f(w/v)$-th
powers of the original eigenvalues, even if the
tower ramifies at $v$. Proposition~\ref{flextower9}
applies with $B=J$, $S=\{p\}$. Untwist the match
over $J$ by $\chi^{-1}\circ\Nm_{J/k}$. By
\eqref{wdnine} and the residue-degree formula this
is the required weak restriction. The map
$\Pi\mapsto\Pi\chi$ need not be injective on the family.
\end{proof}

\begin{thm}[Reduction to potential matches for the counted cusps]\label{potential9}
The following hypothesis suffices for strong
restriction and induction for all finite extensions
of number fields.

For each $K$ take $M_0$ as above and every finite
set $P$ containing $2$ and the primes ramified in
$K$ (equivalently in $M_0$).
For each sufficiently large $p$ depending on $K,P$,
choose the fields of Lemma~\ref{ground} with
$k_0=k'$, $L=Kk'$ and $M=M_0k'$.
For every sufficiently large fixed $h$, one can
choose arbitrarily large primes $N>\max(p,[M:k])$
as in \S\ref{ordchoices}, the two analytic lines
as far right as required in \S\ref{fromcount},
then $\kappa$ sufficiently large and $w$ as in
\eqref{angularshift}, with the following property.
Returning to $T=q^{2e}$ as size parameter, at
some level $e$ with $\log T\in[x,2x]$ for each
sufficiently large $x$, a fraction bounded below
independently of $x$ of the cusps in
\eqref{ordexact} satisfy the hypothesis of
Corollary~\ref{matchweak9} \emph{simultaneously}
for
\begin{equation}\label{matchlist9}
       J=L,\qquad J=M,\qquad
       J=M^C\quad(C\le\Gal(M/k')\text{ cyclic}).
\end{equation}
The towers and their endpoints may depend on
the cusp, $J$, and the two finite sets in that
corollary.
\end{thm}
\begin{proof}
Each of the selected original cusps has all the
required weak restrictions by
Corollary~\ref{matchweak9}. The lower bound
\eqref{ordexact} supplies $\mathcal C(k,k',L,M)$: the congruences of
\S\ref{ordinarycount} are admissible split exceptional data in the sense of
\S\ref{testassemble}, the two analytic lines are those of \S\ref{recovery},
chosen in the order required there, and \eqref{ordexact} gives the count at
some level in each dyadic range $\log T\in[x,2x]$, which is what
$\mathcal C(k,k',L,M)$ asks for.
Apply Corollary~\ref{auxcount}. The choice of $P$
is legitimate there because a fixed finite set
of primes may be included at the outset.
\end{proof}

\paragraph{How often the arithmetic construction is needed.}
For each $K$ fix any increasing sequence $P_j$ of the allowed
finite sets exhausting the rational primes. Let $\mathcal P_j$
consist of the primes $p>\max P_j$ for which one can make all
the choices in Theorem~\ref{potential9} for $P_j$, including the
simultaneous matches. It suffices that
\[
 \limsup_{j\to\infty}\ \limsup_{s\downarrow1}
 \frac{\sum_{p\in\mathcal P_j}p^{-s}}{\log(1/(s-1))}>0 .
\]
Indeed choose $\eta>0$ below the outer limit superior. For any
finite $P$ one can choose $j$ with $P\subseteq P_j$ and inner
limit superior greater than $\eta$. For each of those admissible
primes the preceding proof gives $\mathcal C(k,k',L,M)$ at the
chosen fields. The residue degree and ramification requirements
on $P_j$ imply those on $P$, so the density version of
Corollary~\ref{auxcount} applies. Only $\eta$ must be uniform in
$j$ for fixed $K$. The lower bound for the fraction of cusps can
depend on $j,p$ and the fixed choices through the weights. It
must hold throughout the required range of $x$ for those choices.

\noindent\textbf{A sufficient condition using fewer fields and places.}
Keep the choices of Theorem~\ref{potential9} through the weights.
Use the reduced list $\mathcal J$ following Lemma~\ref{elemcount}
and the sets $\mathcal F_e,I_x$ at the end of \S\ref{ordinarycount}.
For $\Pi\in\mathcal F_e$ fix one pair $\chi,R$ as above. For a field
$J\in\mathcal J$ consider the following requirement. For each
$v\nmid p$ of $J$ and every sufficiently large finite set $T'$ of
rational primes there is a totally real tower as in
Corollary~\ref{matchweak9}, with splitting required only above the
rational prime below $v$. Over $JF'$ require an isobaric sum with
the prescribed Frobenius multisets of $R$ at almost all places and
at one place above $v$, spherical at those places.

Let $d_J(e)$ be the fraction of $\mathcal F_e$ failing this requirement.
It suffices for the conclusion of Theorem~\ref{potential9} that
\[
 \limsup_{x\to\infty}\frac{1}{\# I_x}
                 \sum_{e\in I_x}\sum_{J\in\mathcal J}d_J(e)<1 .
\]
Indeed purity at good places forces unitarity as above. The proof
of Corollary~\ref{matchweak9} preserves the ramification condition
after adjoining $J$, and the specified completion is unchanged by
splitting. The one-place argument following Proposition~\ref{flextower9}
therefore gives a match over $J$. Untwisting gives weak restriction,
so $b_J(e)\le d_J(e)$ in the notation of \S\ref{ordinarycount}.
Its averaged bound yields $\mathcal C(k,k',L,M)$, and
Corollary~\ref{auxcount} applies. The fraction $d_J(e)$ counts a
cusp as failing if even one place fails the requirement. The
endpoint may depend on the place. In the density criterion above
one may therefore count a prime in $\mathcal P_j$ whenever the
reduced list and this averaged bound work for the required choices
through the weights. The limit over $x$ is taken at fixed $j,p$,
before either limit in the density criterion. This argument
supplies no bound on the failure fractions.

The hypothesis concerns particular ranks, local
types and congruences. A result for \emph{all}
cusps of \eqref{ordexact} for one suitable $w$
after fixing $N,\kappa$ would suffice, even if
the available $w$ were restricted to a subsequence
of
\[
                2(p^2-1)p^{m+j}(4b\kappa+1),
                          \qquad j\ge0 ,
\]
with $m$ as in Corollary~\ref{lastlocal9}.
The essential issue is existence of the matches
before descent. The fields $J$ may fail to be CM.
The theorems used to construct $R$ from $\Pi$ do
not produce automorphic forms from $R|_{G_{JF'}}$
on those fields. The cyclotomic image and local
properties in Proposition~\ref{realtower9} allow
one to formulate a more specific occurrence
question but do not prove it.

The proof of Theorem~\ref{potential9} uses
Theorem~\ref{spectmass} through Theorem~\ref{countind}.
For the local ingredient, Corollary~\ref{verifiedshell}, see
\S\ref{familyroute}. We describe what is
missing. For the cusps
selected by \eqref{splcong}, the Frobenius characteristic
polynomials at the unramified split places away from $p$
are congruent to those of a sum of powers of the cyclotomic
character. These places have density one, so by the
Chebotarev density theorem and the Brauer--Nesbitt theorem
the attached residual representations are, up to
semisimplification, sums of powers of the mod $p$ cyclotomic
character. Thus the hypothesis of
Theorem~\ref{potential9} asks for automorphy of restrictions
of $p$-adic representations ordinary at the seven designated pairs above $p$ and potentially crystalline at the exceptional pair, residually reducible
in this strong sense, over the totally complex fields $JF'$.
These fields need not be CM, and the towers $F'$ are
restricted to cyclic prime steps. When $JF'$ is CM, the
restriction is still of unitary type. Automorphy lifting for
such representations with an arbitrary number of residual
constituents is proved in \cite[Theorem~1.1]{ANT11}. That
theorem does not apply here.

It requires the residual
constituents to be pairwise non-isomorphic, and also their
restrictions to $G_{F(\zeta_p)}$, with $p$ the residual prime.
Here the $N$ constituents are the powers
$\bar\epsilon^{\rho_i}$, $1\le i\le N$, up to a common twist.
Since $N>p$ and the mod $p$ cyclotomic character has order
dividing $p-1$, these constituents repeat. Moreover every one
of them is trivial on $G_{F(\zeta_p)}$. Lifting without
self-duality over CM fields \cite{ACCplus11} likewise assumes
hypotheses on the residual representation that we have not
checked in this setting. Thus the open hypothesis is
automorphy lifting for representations with these local conditions whose
residual semisimplification is a sum of $N$ powers of
the cyclotomic character, with repetitions, over the CM fields $JF'$, together
with the corresponding statement over the remaining totally
complex fields. We know of no published result giving the
required matches.
The hypothesis of Theorem~\ref{potential9} therefore remains
open. Section~\ref{item2hyp9} isolates the required automorphy assertion as Hypothesis $\mathrm{(RT}_\Omega\mathrm)$.

\subsection{Item 2 as a named hypothesis}\label{item2hyp9}
\sectionopening{In this subsection, we isolate the automorphy assumption of Theorem~\ref{potential9} as the hypothesis $\mathrm{(RT}_\Omega\mathrm)$, a residually trivial case of the automorphy of geometric Galois representations that is not proved here, and show that for a number field whose normal closure is totally real or CM it implies, over the relevant CM fields, the hypothesis of Theorem~\ref{potential9}, hence $\mathcal C(k,k',L,M)$ and item~2 of Theorem~\ref{familyrigid} for these families (Proposition~\ref{cmitem2}).}

Item~2 of Theorem~\ref{familyrigid}, for the families of
\S\ref{ordinarycount}, is implied by $\mathcal C(k,k',L,M)$. The fields
in $\mathcal C$ are those of the cyclic comparisons of
\S\ref{nillocal}, and $\mathcal C$ asks in addition for the count at
levels in every dyadic range $\log T\in[x,2x]$. By the proof of
Theorem~\ref{potential9}, $\mathcal C$ follows from simultaneous weak
restrictions to the fields \eqref{matchlist9} of a fraction of the
cusps in \eqref{ordexact}, bounded below independently of $x$, at some
level with $\log T\in[x,2x]$ for each large $x$. By
Corollary~\ref{matchweak9} these restrictions follow from automorphic
matches of $R|_{G_{JF'}}$ over $JF'$, for towers $F'/F$ as in that
corollary. Their endpoints $F'$ are totally real. We isolate this assumption
as a hypothesis on a single field.

\smallskip
\noindent\textbf{Hypothesis $\mathrm{(RT}_\Omega\mathrm)$.} Let $\Omega$
be a number field containing $k'$. For every cusp $\Pi$ counted in
\eqref{ordexact}, with $\chi,R$ as in Theorem~\ref{eligible9}, the
restriction $R|_{G_\Omega}$ has an automorphic match over $\Omega$,
defined as in \S\ref{arithmatch9} with $\Omega$ in place of $J$.
\smallskip

By Theorem~\ref{eligible9} the representation $R|_{G_\Omega}$ is de
Rham above $p$ and unramified away from $p$, with labelled
Hodge--Tate numbers at $\tau:\Omega\to\ol\Q_p$ those of
Theorem~\ref{eligible9} at $\tau|_k$. In the lattice of
\eqref{actualred9} its reduction is trivial, since
$\Omega\supseteq k'$ and every matrix on $G_{k'}$ reduces to the
identity. When $\Omega$ is CM, complex conjugation of $\Omega$
restricts to that of $k$, so $R^c\simeq R^\vee$ makes $R|_{G_\Omega}$
conjugate self-dual. Thus $\mathrm{(RT}_\Omega\mathrm)$ is a residually
trivial case of the conjectured automorphy of geometric Galois
representations, with local--global compatibility at every place
not above $p$. It is not proved here, and we know of no published
theorem that gives it. Residually irreducible automorphy lifting
theorems do not apply, since the trivial representation of dimension
$N>1$ is reducible; in particular its image is not adequate. The
residually reducible theorem \cite[Theorem~1.1]{ANT11} assumes pairwise
non-isomorphic residual constituents, and here all $N$ constituents
are trivial on $G_\Omega$.

We record why the other residually reducible results fall short.
First, the semisimplified reduction of $R|_{G_\Omega}$ does not depend
on the lattice, and it is trivial for every $\Omega\supseteq k'$. So no
further base change, solvable or not, makes the constituents distinct.
Over $k$ itself they are the characters $\bar\epsilon^j$,
$-b\le j\le b$, and they repeat since $N>p$. Second, the
residually reducible theorems for two-dimensional representations
\cite{SW99,Pan22} concern rank two, while here $N$ is a large prime.
Finally, if there is a prime $l\ne p$ at which the residual image of
$\Pi$ is large (adequate), one could try to work at $l$. Then
automorphy lifting over $\Omega$ would need the residual
representation to be automorphic over $\Omega$. For $\Omega/k$ not
solvable this is a mod~$l$ form of non-solvable base change, which is
not known in general. The residually trivial choice of
\S\ref{ordinarycount} has the effect of avoiding this step, at the
expense of assuming $\mathrm{(RT}_\Omega\mathrm)$.

\begin{prop}\label{cmitem2}
Let $K$ be a number field whose normal closure $M_0$ over $\Q$ is
totally real or CM. Take the fields of \S\ref{fieldimage9}. Then
every field $J$ in \eqref{matchlist9} and every compositum $JF'$
with a totally real field $F'$ is CM. Suppose
$\mathrm{(RT}_\Omega\mathrm)$ holds for all these CM fields
$\Omega=JF'$. Then the hypothesis of Theorem~\ref{potential9} holds for
$K$, with fraction one at every level. In particular
$\mathcal C(k,k',L,M)$ holds, and hence item~2 of
Theorem~\ref{familyrigid} for these families.
\end{prop}

\begin{proof}
The field $k'=k(\mu_p)$ is CM, being an abelian extension of $\Q$
containing the CM field $k$. A compositum of two fields, each
totally real or CM and Galois over $\Q$, is totally real or CM. So
$M=M_0k'$ is CM, since it contains $k$. A subfield of a CM field is
totally real or CM. Each $J$ in \eqref{matchlist9} lies between
$k'$ and $M$, so it is totally imaginary and hence CM. Write
$J=J^+(\sqrt{-\alpha})$ with $\alpha\in J^+$ totally positive. For
$F'$ totally real, $J^+F'$ is totally real and $\alpha$ is totally
positive in it. So $JF'=J^+F'(\sqrt{-\alpha})$ is CM. Under
$\mathrm{(RT}_\Omega\mathrm)$ for these fields, every cusp counted in
\eqref{ordexact} has the matches required in
Corollary~\ref{matchweak9}, after any of the towers allowed there
(such towers exist by Proposition~\ref{realtower9}), for each $J$ in
\eqref{matchlist9} at once. This is the hypothesis of
Theorem~\ref{potential9} with fraction one. Its proof then supplies
$\mathcal C(k,k',L,M)$, which implies item~2.
\end{proof}

The proposition does not prove item~2. It replaces it, in the case
of a totally real or CM normal closure, by $\mathrm{(RT}_\Omega\mathrm)$
over CM fields. When $M_0$ is neither totally real nor CM, the field
$J=M$ is not CM, since complex conjugation is then not central in
$\Gal(M/\Q)$. The argument of Proposition~\ref{cmitem2} then requires
$\mathrm{(RT}_\Omega\mathrm)$ also over fields that are not CM, where
$R|_{G_\Omega}$ is not polarized in the usual sense. The method offers
no sub-case with bounded rank or level. The rank $N$ must exceed
$\max(p,[M:k])$ and the bound required by \S\ref{recovery}, and the
levels must be unbounded. When $K$ is obtained from a proper subfield
by a tower of cyclic extensions, in particular when the normal closure
of $K$ has nilpotent Galois group, the reduction in \S\ref{needs}
replaces $K$ by a field of smaller degree, using Theorem~\ref{cycthm}.
A solvable normal closure is not enough for this; a non-Galois cubic
field is an example.

\paperpart{Cohomological and deformation criteria}\label{part:deform}
\section{Recovering a match from classical cohomology}\label{classicalmatch9}
\sectionopening{In this section, we prove that a system of Hecke eigenvalues away from a finite set $S$ that occurs in the cohomology $\mathcal H^s(P,K_n,W)$ of a standard parabolic subgroup $P$ of $\GL_n$ over a totally complex field $E$, with coefficients in all $W$-valued functions on $G_n(\A_{E,f})/K_n$, comes from an isobaric sum of rank $n$ spherical off $S$, with at least as many cuspidal summands as $P$ has diagonal blocks (Theorem~\ref{parsystem9}). Corollary~\ref{classicalcriterion9} deduces a sufficient condition for the automorphic matches required in Theorem~\ref{potential9}.}

The endpoint fields $JF'$ of
Corollary~\ref{matchweak9} are totally complex,
since they contain $k$. We prove a sufficient
condition for a match, valid also for a proper
parabolic; it is an occurrence in characteristic zero.

Let $E$ be a totally complex number field and let
$S$ be a nonempty finite set of finite places of $E$.
Put $G_n=\GL_n$ over $E$, $K_n^0=\prod_{v<\infty}
G_n(\mathcal O_v)$ and $K_n=K_n(\mathbf m)$, the
principal level of depths $m_v\ge0$ with $m_v=0$
off $S$. Here depth zero means the whole integral
group. Take a standard upper block parabolic $P$
of $G_n$, including $G_n$ itself, and a
finite-dimensional complex algebraic representation
$W$ of $\Res_{E/\Q}G_n$. Define
\[
  \mathcal H^s(P,K_n,W)=H^s\left(P(E),
   \operatorname{Maps}\big(G_n(\A_{E,f})/K_n,W\big)\right),
      \qquad
  (\gamma f)(x)=W(\gamma) f(\gamma^{-1}x).
\]
These are all functions, without any support
condition. For $v\notin S$ let $T_{n,j,v}$ act
by summing right translations by representatives
of
\[
      K_{n,v}\operatorname{diag}
          (\varpi_v 1_j,1_{n-j})K_{n,v}/K_{n,v}
                  \qquad(0\le j\le n).
\]
Their actions commute with $P(E)$. The operators
commute with one another. At one place transpose
is an anti-involution of convolution preserving
each double coset by elementary divisors. Indeed
transpose is inversion followed by inverse transpose,
and both preserve Haar measure with the integral
group of volume one, as seen also from additive
matrix measure divided by $|\det|_v^n$. Thus the
convolution algebra is commutative. Write $T_{n,0,v}=1$.

A system $\theta$ occurs if localization at its
kernel in the polynomial algebra on these operators
is nonzero. The cohomology spaces here are finite
dimensional, as will be shown below. In finite
dimension occurrence means a common character on
a composition factor, or equivalently a nonzero
simultaneous eigenvector. Indeed the image algebra
is finite dimensional and splits as a product of
local Artin algebras by the argument in
\S\ref{ordproportion}. On each nonzero factor the
last nonzero power of its maximal ideal applied to
the module gives simultaneous eigenvectors. Thus
passing to subquotients can only remove characters.

\begin{thm}\label{parsystem9}
If $\theta$ occurs in $\mathcal H^s(P,K_n,W)$
then there is an isobaric sum $A$ of rank $n$
over $E$, each of its cusps spherical at every
$v\notin S$, with
\begin{equation}\label{parvalue9}
        \theta(T_{n,j,v})=
        q_v^{j(n-j)/2}e_j(\operatorname{Sat}(A_v)),
                    \qquad 1\le j\le n .
\end{equation}
If $P$ has $l$ diagonal blocks the sum can be
taken to have at least $l$ cuspidal summands.
\end{thm}

\subsection{Finiteness and the case of the full group}\label{fullcoh9}
\sectionopening{In this subsection, we prove that the double coset spaces $P(E)\backslash G_n(\A_{E,f})/K_n$ are finite, count the coset representatives of the Hecke operators compatibly with a block decomposition \eqref{latticecount9}, and prove Theorem~\ref{parsystem9} for $P=G_n$ by passing to automorphic eigenforms.}

For every $P$ the set
\[
                P(E)\backslash G_n(\A_{E,f})/K_n
\]
is finite. Indeed $G_n(\A_{E,f})$ is the product
of the upper triangular group and $K_n^0$, by
integral column elimination. The upper triangular
group over $E$ removes the finite adelic unipotent
coordinate modulo any prescribed open subgroup,
by density of the rational points of this affine
space. The density here follows by clearing
denominators and applying the Chinese remainder
theorem, imposing the divisibilities at any extra
primes in the denominator. The diagonal coordinates
modulo rational and integral elements give a
product of finite ideal class groups by
\cite[Theorem~4.4]{MilANT}. Finally $K_n$ has
finite index in $K_n^0$. More explicitly, for
a diagonal representative $t$ and an element $u$
of the upper unipotent group we approximate $u$
by a rational element modulo the intersection of
that group with $tK_n^0t^{-1}$ in the product
$utK_n^0$.

For each double coset represented by $x$ the
stabilizer $P(E)\cap xK_n x^{-1}$ is arithmetic
in $\Res_{E/\Q}P$. Indeed the compact subgroups
before and after conjugation are commensurable
by openness and compactness, and in the standard
rational representation on $\mathcal O_E^n$
the integral condition is just stabilization of
this lattice. On each orbit the module of all
maps to $W$, with no support condition, is the
module coinduced from the stabilizer. Shapiro's lemma
\cite[Lemma~3.7, p.~24]{GrpNotes} on the finitely
many orbits gives a direct sum of the cohomologies
of these stabilizers with coefficients $W$. This
identification is restriction followed by evaluation
at $x$. It follows also by using a free group
resolution, which remains free after restriction,
and evaluating each equivariant cochain on the
orbit at $x$.

At some prime in $S$ deepen the level if required
to make the stabilizers torsion free. The argument
of \S\ref{ordmodel} works at residue characteristic
$l$ with depth greater than $v(l)/(l-1)$ in
uniformizer units, by the identical binomial
inequality. A torsion-free arithmetic group has
a finite CW model for its classifying space by
Borel--Serre, in the formulation recalled in the
proof of \cite[Theorem~2.12]{Kupers}. For the
stabilizers attached to a proper parabolic subgroup $P=MU$, which are
arithmetic subgroups of the non-reductive group $P$, the same holds: the
intersection with $U(E)=(\operatorname{Res}_{E/\Q}U)(\Q)$ is a torsion-free finitely generated nilpotent
group, which has a finite classifying space, its image in $M$ is a
torsion-free arithmetic group, and an extension of groups with finite
classifying spaces has one. The cellular
chains of the universal cover then give a resolution
by finite rank free modules, proving the asserted
finiteness at this level. The deeper principal
congruence subgroup is normal in $K_n$. Passing
back to the original level therefore amounts to
taking invariants of the finite quotient group
on cochains. This is exact by
averaging in characteristic zero and commutes with
the operators away from $S$. In particular the
finiteness assertion holds at every stated level.

We will use the following count twice. Divide
$n$ into consecutive blocks of sizes $n_r$,
$1\le r\le l$, and fix a place $v\notin S$.
Write $q=q_v$ and omit $v$ on the Hecke
operators. Representatives in $T_{n,j}$ may
be taken block upper triangular. For fixed
diagonal right cosets in $T_{n_r,j_r}$, with
$\sum j_r=j$, the number of representatives is
\begin{equation}\label{latticecount9}
                    q^{\sum_{r<t}j_r(n_t-j_t)} .
\end{equation}
Indeed, each right coset is determined by the
image lattice between the standard lattice and
its multiple by $\varpi_v$, or equivalently a
codimension $j$ subspace of the reduction. In
two blocks record its intersection with the first
and projection to the second. The remaining
choice is a linear map from that projection to
the first block modulo the intersection. It has
$j_1(n_2-j_2)$ entries. Lifting a basis of the
projected lattice into the lattice and adjoining
a basis of the intersection gives the claimed
representatives with any specified diagonal
bases. Iteration, peeling off the first block,
gives \eqref{latticecount9}.

\begin{proof}[Proof of Theorem~\ref{parsystem9} for $P=G_n$]
Write $G=\Res_{E/\Q}G_n$, $K_\infty=\prod_{v\mid
\infty}\mathrm U(n)$, $D=\R_{>0}1_n$ diagonally
at infinity and
\[
           X=G(\R)/(D K_\infty).
\]
The space $X$ is contractible by taking the
logarithm of the positive Hermitian matrices
at each archimedean place, modulo simultaneous
scalar translation. We choose one embedding in
each conjugate pair. The map before taking
logarithms is
$g_v\mapsto g_vg_v^*$. At torsion-free level the
stabilizers above act freely and properly on $X$.
They are discrete by the lattice description, and
their determinants have product of archimedean
absolute values one, by the finite integral
condition and the product formula. Thus one can
work in the determinant norm-one real group, with
compact isotropy $K_\infty$. In particular only
finitely many elements of a stabilizer take a
fixed compact set to meet itself. Point stabilizers
are then trivial.

So the cohomology in the assertion is ordinary
cohomology of the adelic locally symmetric space
with coefficient system $W$. Indeed on each component
the singular chains of $X$ give a free resolution.
Restriction and evaluation as above identify the
cochains equivariantly, also under change of level
and pullback by finite translations at a common
finer level. For the Hecke sums one adds these
pullbacks and descends by finite invariants. We
can therefore take the direct limit of the
\emph{cohomologies} over all small levels, then
$K_n$-invariants. To see the last assertion,
a class and its translates at any finite stage
can be taken at a level normal in $K_n$ below
that stage. Descent and injectivity both follow
by finite averaging there.

Split $W$ according to the algebraic scalar action
of $D$. On a summand with $W(t1_n)=t^d$ put
$c=d/(n[E:\Q])$ and $\nu=|\det|_{\A_E}$. We use
Franke's comparison of ordinary cohomology with
relative Lie algebra cohomology of automorphic
forms (the comparison is induced by the inclusion of automorphic forms into
smooth functions, so it is $G(\A_f)$-equivariant, and taking invariants
under the level subgroup it commutes with the Hecke operators), \cite[Theorem~4, (2.3.17), p.~198,
and Theorem~18, pp.~255--256]{Franke9}. The
group $G$ is connected reductive over $\Q$,
$D$ is the real identity component of its maximal
$\Q$-split central torus, the coefficient
system is algebraic and its action on $D$ is
a single character. The Lie algebra used is that
of the determinant norm-one real group, with
compact group $K_\infty$. To see the finite
action explicitly, in the conversion from a
$W$-valued equivariant form $u$ to automorphic
coefficients the coefficient factor is
\[
                \nu(g)^c W(g_\infty)^{-1}u(g)
\]
in left-invariant tangent coordinates. It removes
the $D$-action since $\nu(t1_n)=t^{n[E:\Q]}$
for the simultaneous infinite dilation. It is
left rationally invariant by the product formula.
Hence finite translation by $h$ on the original
cohomology corresponds to $\nu_f(h)^{-c}$ times
right translation on the automorphic side.
This includes the case of a scalar central
Hecke operator.

Choose a simultaneous eigenclass and a cocycle
lifting it. Averaging over $K_n$ a cocycle in
the limit complex, which commutes with $d$ and
with the Hecke operators, we may take the
cocycle at the given level. It has finitely
many scalar automorphic coefficients, since the
tangent exterior powers and $W$ are finite
dimensional. For each, its span under the spherical
Hecke operators in question is finite dimensional
by \cite[Corollary~3.10 and proof, p.~17]{GZforms}.
Indeed these are $K_\infty$-finite automorphic forms
annihilated by a finite-codimensional ideal in the
center of the enveloping algebra, and the Hecke
operators preserve their finite level and their
finite set of compact types. Thus the Hecke span
of the cocycle maps onto the character of the
class and embeds by coordinate evaluation into
a finite sum of these spaces with the indicated
twist. By the finite-dimensional observation above
there is a nonzero scalar automorphic eigenform
$\phi$ whose untwisted right action has character
\[
              \theta_0(T_{n,j,v})=
                        q_v^{-jc}\theta(T_{n,j,v}).
\]
This step does not require any equivariant
splitting of cohomology.

Choose a standard parabolic $Q=MU$ minimal for
inclusion with nonzero constant term $\phi_Q$,
allowing $G_n$ itself. We use the unnormalized
integral over $U(E)\backslash U(\A_E)$ with
total mass one. It is a form on the parabolic
automorphic quotient. Transitivity of the integrals
gives cuspidality in the Levi by minimality.
See \cite[\S2.2, p.~5, and \S6.2,
(6.2)--(6.6), pp.~16--17]{BLSpec}. Write
$M=\prod_r G_{n_r}$ and let $\delta_Q$ be the
absolute determinant of conjugation on $\operatorname{Lie}U$.
For a suitable $k$ in the product of the maximal
compact groups at infinity and $S$,
\[
             f(m)=\delta_Q(m)^{-1/2}\phi_Q(mk)
\]
is nonzero by Iwasawa decomposition, left
$U(\A_E)$-invariance and right invariance off $S$.
Here the archimedean decomposition is unitary
triangularization of a basis by orthogonalization.
The function $f$ on $M$ is a cuspidal automorphic
form, with possibly generalized eigencharacters
of its positive split center. In the parabolic
description of \cite[\S2.2 and \S6.2]{BLSpec} these are the
restrictions to the Levi at a fixed compact
argument, with the normalization of (6.2).

We check finiteness under the Levi
infinitesimal center. Right translation by $k$
and constant term commute with the full
infinitesimal center. Order Lie algebra factors
in the order $\mathfrak u,\mathfrak m,
\overline{\mathfrak u}$ for this parabolic,
using $XY=YX+[X,Y]$. A central element has
weight zero for a block scalar grading strictly
positive on $\mathfrak u$. Thus every term
involving the opposite radical also involves
$\mathfrak u$. All terms with a leftmost
$\mathfrak u$ vanish upon restriction to $M$
after differentiation, since the remaining
right derivatives are still left $U$-invariant
and $M$ normalizes $U$. What remains is the
Levi projection of the central element. By
\cite[Theorem~7(4), p.~209, and its proof,
p.~211]{Franke9} the projected annihilating
ideal generates an ideal of finite codimension
in the Levi center.

Indeed on Harish--Chandra
polynomials this is restriction of Weyl invariance
to the Levi Weyl group and a fixed translation,
and the ideal generated contains a power of
the ideal of a finite set. The modulus twist
preserves this finiteness by translating the
infinitesimal character. Compact finiteness
follows by restricting the compact action, and
the moderate growth bounds follow by integration
over a compact set of representatives for the
unipotent quotient. Such a set exists by filtering
the upper unipotent group by successive diagonals
and using the compactness of $E\backslash\A_E$.

The constant term commutes with right translation.
Right multiplication by a representative of
\eqref{latticecount9} at $v\notin S$ commutes
with $k$ and the unipotent coordinate disappears
by left invariance. Its diagonal contributes the
extra factor
$q^{\sum_{r<t}(-j_r n_t+j_t n_r)/2}$ from
$\delta_Q^{1/2}$. Consequently
\begin{equation}\label{cthecke9}
 \theta_0(T_{n,j})f=
 \sum_{\sum j_r=j}
 q^{\{j(n-j)-\sum_r j_r(n_r-j_r)\}/2}
                  \left(\prod_r T_{n_r,j_r}\right)f.
\end{equation}
Indeed twice the total exponent is the sum over
$r<t$ of $j_r n_t+j_t n_r-2j_rj_t$.

The split central translates of $f$ span a finite
dimensional space by \cite[(6.2)--(6.3), p.~16]{BLSpec}.
In fact the polynomial degrees in the logarithms
are bounded independently of the argument, and
evaluation at finitely many central elements
recovers the coefficient functions by polynomial
interpolation on each generalized character space.
The projections to those spaces also belong to
the translate span, by separating the finitely
many characters with translations and using
polynomial projections on their generalized
eigenspaces. Hence a nonzero form with honest
split central characters still satisfies all of
\eqref{cthecke9}. Remove those characters by
powers of the respective adelic determinant norms,
which restrict on $t1_{n_r}$ to $t^{n_r[E:\Q]}$.
Each removed power simply rescales the operators
in its block.

At this point the forms are trivial on the
positive split center. The joint span under the
individual spherical operators of all blocks
is finite dimensional by the same admissibility
result, applied to $M$ at a fixed compact level.
All these operators commute. Take a simultaneous
eigenvector and restore the removed powers.
It satisfies \eqref{cthecke9}, with each
$T_{n_r,j_r,v}$ acting by a scalar. For each
block, freeze all other arguments at a tuple
giving a nonzero restriction. The resulting
form is cuspidal in that block, since its constant
terms are among the smaller parabolic constant
terms. Its compact and infinitesimal finiteness
follow by restriction from the product, and the
block eigenvalues are unchanged. After removing
the block's split central character again, project
onto a nonzero irreducible cuspidal summand by
\cite[(4.29), p.~25]{GZforms}. The projection
commutes with the block Hecke action. Restoring
the character gives a cusp $A_r$ in our sense,
a determinant norm power times a unitary cusp,
spherical off $S$. The imaginary part of such a
power can always be included in the unitary cusp.

By the minuscule Satake formula
\cite[(3.14), p.~8, and (6.6)--(6.7), p.~12]{GrossSat9},
the block eigenvalues are
$q_v^{j_r(n_r-j_r)/2}e_{j_r}(\operatorname{Sat}(A_{r,v}))$.
The integral subgroup has volume one, the double
coset uses positive uniformizer powers, and the
standard Euler polynomial uses the same Satake
roots, as seen directly in (6.7) there. Now
\eqref{cthecke9} and multiplication of elementary
symmetric generating polynomials give
\eqref{parvalue9} for $\theta_0$ and $\boxplus_r A_r$.
Twist all blocks by $\nu^{-c}$ to recover $\theta$.
\end{proof}

\subsection{The exterior powers and the unnormalized action}\label{unipotent9}
\sectionopening{In this subsection, we prove Theorem~\ref{parsystem9} for proper parabolic subgroups $P$ by induction on the number of diagonal blocks, comparing the cohomology of $P(E)$ with that of the Levi factor of a two-block parabolic subgroup through the exterior powers of the dual of the unipotent Lie algebra and following the unnormalized Hecke action.}

\begin{proof}[Proof of Theorem~\ref{parsystem9} for proper $P$]
We argue by induction on the number of blocks.
Write $a$ for the first block size and $b=n-a$.
Let $Q=U\rtimes M$ be the two-block parabolic,
$M=G_a\times G_b$ and $U=\operatorname{Mat}_{a,b}$
in the upper right corner. Thus $P=U\rtimes M'$
for $M'=G_a\times P_b$, with $P_b$ defined by
the remaining blocks.

First filter $W$ by the sums of weight spaces
of weights at least a given integer for the cocharacter
$\operatorname{diag}(t1_a,1_b)$ simultaneously
at all embeddings. The action of $M$ preserves
this filtration and $U$ acts trivially on each
graded piece. Indeed conjugating a unipotent
matrix by the cocharacter multiplies its upper
right entries by $t$. The constant term of the
resulting polynomial action is the identity and
the other terms raise weight. The functor of all
maps into the coefficients is exact. The long
cohomology sequences therefore reduce the
assertion on characters to a graded piece $V$,
an algebraic representation of the restriction
of scalars of $M$. This argument uses only that
localization is exact, since denominators in any
finite relation can be cleared simultaneously.

We have a finite disjoint union of copies of
\[
       Q(\A_{E,f})/(J_U\rtimes K_M),\qquad
       J_U=K_n\cap U(\A_{E,f}),\quad
       K_M=K_a\times K_b,
\]
for the left $Q(\A_{E,f})$-action on
$G_n(\A_{E,f})/K_n$. Indeed choose representatives
in $K_n^0$ supported in $S$ by Iwasawa decomposition,
and use normality of $K_n$ in $K_n^0$. The given
spherical operators preserve each copy since
their representatives may be taken in $Q$ at the
place in question. Write $\mathcal F$ for maps
from one copy into $V$. For
$m\in M(\A_{E,f})$ the fiber over $mK_M$ is
\[
              U(\A_{E,f})/(mJ_Um^{-1}) .
\]
It is transitive under $U(E)$ by additive density.
Its stabilizer $\Lambda_m=U(E)\cap mJ_Um^{-1}$
is a full integral lattice in the rational vector
space $U(E)$, since it is commensurable with the
standard lattice of integral entries. It depends
only on $mK_M$.

For $d\ge0$ put
\[
    V_d=V\otimes_{\C}\bigwedge^d
              \big(U(E)\otimes_\Q\C\big)^\vee .
\]
The second factor has the dual of the conjugation
action, so $V_d$ is still algebraic on the Levi.
We claim an $M'(E)$-equivariant identification
\begin{equation}\label{unipes9}
 H^d(U(E),\mathcal F)=
 \operatorname{Maps}\big(M(\A_{E,f})/K_M,V_d\big).
\end{equation}
Apply Shapiro on each fiber with base point $m$.
Arbitrary products commute with cohomology of
modules computed by a fixed free resolution,
since Hom into a product is the product of the
Hom spaces and products of surjections are
surjective. Each factor is $H^d(\Lambda_m,V)$
with trivial action. The canonical description
of this cohomology is the exterior algebra on
$\operatorname{Hom}(\Lambda_m,\C)$ tensored with
$V$. We verify this. For each basis
element $z$ of a free abelian group the resolution
in degrees one and zero has differential $z-1$
on its Laurent ring. Tensor over $\C$ to obtain
a free resolution, exact in positive degrees
by splitting the underlying complexes of vector
spaces. Applying Hom into a trivial module gives
zero differentials. The comparison with the bar
resolution sends an ordered exterior basis element
to the signed sum of the bars of its permutations.
The interior faces of the bar boundary cancel
in pairs by commutativity. The two outer faces
of cyclically shifted permutations combine to
the exterior (Koszul) differential with
coefficients $z-1$. Thus cup products of degree-one
homomorphisms evaluate by the determinant on this
basis. This proves the canonical identification
and its naturality. In using comparisons of free
resolutions here, lift the identity on degree zero
homology recursively using freeness and exactness,
and lift the difference of two such comparisons
in the same way to a chain homotopy.

Each homomorphism extends uniquely by rational
linearity, identifying this factor with $V_d$.
Restriction to smaller lattices induces the identity
in this description. A change of the point in
the fiber is given by an element of $U(E)$ and
induces the identity as well. Indeed in the free
resolution restricted to the stabilizer, translation
by this element is a linear chain map over the
stabilizer since $U$ is abelian. It lifts the
identity and is homotopic to it, and the coefficient
action is trivial. Finally rational Levi translation
acts on the lattice by conjugation and on the
values by the action on $V$, which gives just
the claimed action in \eqref{unipes9}.

On the right of \eqref{unipes9} the operator
$T_{n,k,v}$ acts by
\begin{equation}\label{nohalf9}
               \sum_{i+j=k} q_v^{i(b-j)}T_{a,i,v} T_{b,j,v},
       \qquad 0\le i\le a,\quad 0\le j\le b .
\end{equation}
Indeed choose the representatives $h$ used for
\eqref{latticecount9} and refine the level in
$Q$ at $v$ into the intersection of the original
level and its conjugates by all $h$. We can use
a sufficiently deep principal level intersected
with $Q$. This refined level is principal at
$v$, so \eqref{unipes9} applies at it with $v$
added to $S$. Pullback by right translation by any
one $h$ now makes sense from functions at the
original level to functions at the finer level.
In the base this uses the diagonal blocks of
$h$. On the fiber it is the pullback under a
translation and quotient. In fact for
$h=u_h m_h$ it sends $u$ to $u+m u_h m^{-1}$
in the fiber over $m m_h$, and the refined
lattice at $m$ is contained in the original
one at $m m_h$. Thus we get restriction to
a smaller lattice after a change of point.
Both give the identity on $V_d$. Summing over
the $q_v^{i(b-j)}$ representatives with given
diagonal blocks, as in \eqref{latticecount9},
gives \eqref{nohalf9} after pullback to the
finer level. Pullback to the finer
level in \eqref{unipes9} is injective, proving
the formula at the original level.

Use the Lyndon--Hochschild--Serre spectral sequence
\cite[\S5, pp.~34--37]{GrpNotes} for
$U(E)\triangleleft P(E)$. Its terms
\[
    H^r\big(M'(E),H^d(U(E),\mathcal F)\big)
                 \ \Longrightarrow\ H^{r+d}(P(E),\mathcal F)
\]
on the second page carry \eqref{nohalf9} by
naturality in the coefficient module. In
particular a character of the abutment occurs
on this page, since each total degree has a
finite filtration with subquotients of those
terms.

Decompose $V_d$ into external tensors of
algebraic representations $V_1\otimes V_2$
of the two factors of $M$ after restriction
of scalars. To justify this, average an inner
product over the product of the unitary compact
groups in the complex algebraic factors.
An invariant complement for that compact group
is invariant for its complexified Lie algebra
and hence for the whole connected group.
The first-factor isotypic components are then
tensors of that irreducible representation
with its multiplicity space by evaluation.
The second factor acts algebraically on the
multiplicity space as it commutes with the
first. For such a tensor the terms above are
sums of
\begin{equation}\label{twolayers9}
       \mathcal H^{r_1}(G_a,K_a,V_1)
          \otimes\mathcal H^{r_2}(P_b,K_b,V_2),
                     \qquad r_1+r_2=r .
\end{equation}
Here we use the cohomological product, since a
function on a Cartesian product need not be a
finite sum of simple tensors.
Take the external cochain product followed by
the pointwise tensor of functions. At small
levels Shapiro on both sides makes this the
external product on the finitely many pairs
of stabilizers. There it is an isomorphism in
the stated direct sum, since the tensor product
over $\C$ of the finite rank free resolutions
constructed in \S\ref{fullcoh9} resolves the
product, and the Hom complex is the tensor of
the two Hom complexes. Splitting boundaries and
cycles over a field proves the cohomology formula.
One may compute the original external product by
tensoring any two free resolutions, so restriction
and evaluation do give these stabilizer products.
Finite invariants of the two separate deck groups
descend the result to the original levels.
The construction commutes with the separate
Hecke operators since it is natural in the maps
on functions for each factor.

The terms \eqref{twolayers9} are finite dimensional.
Triangularize the commuting Hecke operators in
each factor. A character of \eqref{nohalf9}
is therefore obtained from two simultaneous
characters, one on each factor, independently
of $v$. Let $A_1,A_2$ be their sums by induction.
Writing $\nu$ on each factor for its determinant
norm, the required sum is
\[
        (A_1\otimes\nu^{-b/2})
               \boxplus (A_2\otimes\nu^{a/2}).
\]
In fact
\[
 i(b-j)+\tfrac12\{i(a-i)+j(b-j)\}
    =\tfrac12\{k(n-k)+ib-ja\}.
\]
The two sets of roots are multiplied by
$q_v^{b/2}$ and $q_v^{-a/2}$ respectively.
This proves \eqref{parvalue9} and adds the two
lower bounds for length. The difference between
\eqref{cthecke9} and \eqref{nohalf9} is exactly
the modulus factor in the normalized constant
term.
\end{proof}

\subsection{The required Frobenius polynomial}\label{polycoh9}
\sectionopening{In this subsection, we deduce from Theorem~\ref{parsystem9} that in Theorem~\ref{potential9} it suffices that, for each required endpoint $E=JF'$, a system whose Hecke polynomials equal the characteristic polynomials of $R$ as in \eqref{geopoly9} occurs in the cohomology of \S\ref{classicalmatch9} with $n=N$ and $S$ the places above $p$ (Corollary~\ref{classicalcriterion9}), and we determine the scalar weight \eqref{scalarweight9} forced by this condition.}

\begin{cor}\label{classicalcriterion9}
In Theorem~\ref{potential9} it suffices that for
each required endpoint $E=JF'$ the following
system occurs for some $s,P,\mathbf m,W$, which
may all depend on the endpoint. Take $n=N$,
$S=\{v:v\mid p\}$ and require at every $v\notin S$
\begin{equation}\label{geopoly9}
    \sum_{j=0}^N(-1)^j q_v^{\binom j2}
            \theta(T_{N,j,v})X^j =
                  \iota\det(1-XR(\Phi_v)).
\end{equation}
Here $\iota$ acts on coefficients. One may
also start at any compact open product level
equal to the full integral group off $S$, with
any smooth finite-dimensional level representation
trivial there, using equivariant functions at
that level.
\end{cor}
\begin{proof}
In the last case pass to a principal level inside
the kernel at $S$, possible by smoothness and
finite dimension. The equivariant functions form
a direct summand of the larger space of functions
tensored with the level representation. Indeed
first take an open normal subgroup of the original
compact group inside the kernel and equal to the
full integral group off $S$. Average the
diagonal action of the finite quotient at this
level. Then inject into a principal sublevel
by pullback, split by averaging. These splittings
are equivariant for the rational group and all
operators off $S$. Thus the character occurs at
principal level.

Apply Theorem~\ref{parsystem9}. Since
$\binom j2+j(N-j)/2=j(N-1)/2$,
the Satake multiset at $v$ for the resulting
sum is $q_v^{-(N-1)/2}a_v(R)$ by equality of
the characteristic polynomials. The twist by
$\nu^{-(N-1)/2}$ therefore gives an automorphic
match. Purity removes all real exponents in
the resulting sum as in \S\ref{arithmatch9}.
\end{proof}

The scalar weight in this criterion is determined
as follows. On a contributing summand
with $W(t1_N)=t^d$, take a rational prime
$l\ne p$ and $a>0$ with $l^a1_N$ in the
chosen principal level at $p$. Such an $a$
exists by finiteness of the congruence quotients.
Write $e_v$ for the absolute ramification index.
On the cohomology
\[
         \prod_{v\mid l} T_{N,N,v}^{a e_v}
                               = l^{ad} .
\]
Indeed the left side is right translation by
the rational scalar $l^a$ modulo level.
On functions it is $l^{ad}$ times the rational
group action of $l^{-a}1_N$. This last action
induces the identity on cohomology since the
element is central, by the resolution comparison
used in \S\ref{unipotent9}. On the other hand
\eqref{geopoly9} and purity give absolute value
$l^{-a[E:\Q]N(N-1)/2}$, using
$\prod_{v\mid l}q_v^{e_v}=l^{[E:\Q]}$.
Consequently
\begin{equation}\label{scalarweight9}
                 d=-[E:\Q]\,N(N-1)/2 .
\end{equation}

The corollary allows a parabolic occurrence and
makes no assertion of cuspidality or regularity
of the resulting match. Its hypothesis requires
one system at all the indicated places at once.
It would not suffice to construct its reductions
modulo the maximal ideal at arbitrarily deep
levels, or to obtain an unrelated system for
each individual place.

\noindent\textbf{A criterion at fixed level.}
Fix the endpoint and the cohomology space
$V=\mathcal H^s(P,K_N,W)$ in Corollary~\ref{classicalcriterion9}.
Write $d=\dim_\C V$, unrelated to the scalar weight above.
For $i=(v,j)$, $v\notin S$, $1\le j\le N$, put
\[
   T_i=T_{N,j,v},\qquad
   t_i=q_v^{-\binom j2}e_j(a_v(R)).
\]
For $d=0$ there is no occurrence. For $d>0$ the system in
\eqref{geopoly9} occurs if and only if, for every choice of
$r\le d$ distinct indices $i_1,\ldots,i_r$ and integers
$0\le c_h\le d$, the single operator
\[
               A=\sum_{h=1}^r c_h(T_{i_h}-t_{i_h}1_V)
\]
is singular. One may allow the kernel vector to depend on $A$.
The bound concerns the number of indices in each combination,
not the norms of the primes that need to be considered.

\begin{proof}
A common eigenvector gives necessity. Conversely take a composition
series for $V$ over the image algebra of all the operators. There
are $d$ one-dimensional factors, with characters $\lambda_a$,
$1\le a\le d$, counted with multiplicity. If none gives the
desired system, choose for each $a$ one index at which it differs
and list the distinct chosen indices as $i_1,\ldots,i_r$.
The determinant of $A$ as a polynomial in the coefficients is
\[
         \prod_{a=1}^d\left(\sum_{h=1}^r c_h
                  (\lambda_a(T_{i_h})-t_{i_h})\right).
\]
Every linear factor is nonzero as a polynomial, hence so is their
product. Its degree in each variable is at most $d$. It cannot
vanish throughout $\{0,\ldots,d\}^r$, since fixing the other
variables and using the univariate root bound successively forces
every coefficient of a polynomial vanishing there to be zero.
This contradicts the asserted singularity.
\end{proof}

There is a version allowing torsion in integral cohomology.
Suppose a fixed complex $C^\bullet$ of finite free modules over
the ring of integers $\mathcal O$ of a finite extension of $\Q_p$
computes $V$ in degree $s$ after extension of scalars via $\iota$.
Assume the $T_i$ are induced by integral cochain maps and
$\iota^{-1}(t_i)\in\mathcal O$. The latter integrality follows
for the displayed values if the coefficient field contains the
coefficients of $R$, by its stable lattice and $v\nmid p$.
Let $\varpi$ be a uniformizer. For each combination above it
suffices that the kernel of the corresponding operator on
\[
              H^s(C^\bullet/\varpi^m C^\bullet)
\]
contain elements of unbounded $\varpi$-power order as $m$ varies.
Explicitly, for every $b$ some such element must survive
multiplication by $\varpi^b$.

Indeed, if $A$ were invertible in characteristic zero, its kernel
on these groups would have bounded exponent. To see this, put
$H^j=H^j(C^\bullet)$ and use the equivariant exact sequence
\[
 0\longrightarrow H^s/\varpi^m H^s
 \longrightarrow H^s(C^\bullet/\varpi^m C^\bullet)
 \longrightarrow H^{s+1}[\varpi^m]\longrightarrow0
\]
from multiplication by $\varpi^m$ on the complex. Choose $u$
killing the torsion in both degrees by $\varpi^u$, possible by
finite generation. On the free quotient of $H^s$ the determinant
of $A$ has finite valuation $a$ in uniformizer units. For a class
$x$ killed by $A$, the class $\varpi^u x$ comes from a unique
$y$ in the left term, also killed by $A$. On reducing the free
quotient modulo $\varpi^m$, the adjugate identity shows that the
image of $\varpi^a y$ vanishes. Thus $\varpi^a y$ comes from
torsion, and $\varpi^{2u+a}x=0$ independently of $m$.
This proves sufficiency. Conversely a nonzero characteristic-zero
kernel on the free quotient yields a primitive integral kernel
vector there by scaling. Lift it to $H^s$ and multiply by
$\varpi^u$ to kill the error in torsion. Its images have order
at least $\varpi^{m-u}$ for $m>u$, in the sense that their
annihilator is contained in $(\varpi^{m-u})$.

For the one-place variant following Theorem~\ref{potential9}
one may enlarge $S$ by any finite set avoiding the chosen place
of the endpoint. Indeed Theorem~\ref{parsystem9} and the same norm
twist give the prescribed multisets at every place outside this
enlarged set, hence at almost all places and at the chosen one.
The scalar weight calculation uses a rational prime below none
of the places of $S$, choosing its power to be scalar in the
level at all of $S$. The space and the added exceptional places
may vary with the endpoint. The integral criterion still requires
a single complex for all precisions at that endpoint. It does
not establish the required occurrence.

\section{Passing Hecke equations through integral complexes}\label{throughcx9}
\sectionopening{In this section, we give criteria, with explicit hypotheses on the complexes and the deformations, for passing from Hecke equations satisfied by matrix coefficients over local Artin rings to simultaneous eigenclasses in characteristic zero (Proposition~\ref{spreadprop9}, Proposition~\ref{uniformrad9} and Theorem~\ref{twochart9}). The arithmetic existence of such complexes and deformations is not addressed.}

Corollary~\ref{classicalcriterion9} singles out
a simultaneous occurrence problem in characteristic
zero. In a deformation argument the available data
may instead be matrix coefficients over local
Artin rings.

Use a commutative coefficient ring $A$, a cochain
complex $Y$ of $A$-modules and a possibly infinite
set of endomorphisms $T_i$ of the complex, indexed
by $i\in I$. We write $Y_R$ for termwise tensor
product with an $A$-algebra $R$. The operators
need only commute on the cohomology groups on
which commutativity is specified. We use polynomials
in \emph{ordered} words in the $T_i$, and evaluate
the same expressions at commuting scalars $t_i$.
For the arithmetic system of \eqref{geopoly9}
one may use $i=(v,j)$ and either the operators
$T_{N,j,v}$ there or their multiples by
$(-1)^j q_v^{\binom j2}$, provided the same factor
is applied to the scalar. These factors are
$p$-adic units when $v\nmid p$.

\subsection{A finite rank identity with a uniform exponent}\label{ranklift9}
\sectionopening{In this subsection, we introduce the finite rank identity \eqref{rankform9} for a complex with operators over a coefficient ring $A$, and show that identities in two adjacent degrees up to a high power of a nilpotent element $q$ give an exact identity for a fixed power of $q$, with rank at most the sum of the ranks (Lemma~\ref{exactrank9}); we also record when such identities pass to products and scalar extensions.}

Let $D_j:Y^j\to Y^{j+1}$ denote the differential.
The finiteness condition in degree $j$ at the
scalar $c$ will be an identity
\begin{equation}\label{rankform9}
 c\,1_{Y^j}=D_{j-1}a_j+b_jD_j+t_js_j,\qquad
        Y^j\xrightarrow{s_j} A^{r_j}
                      \xrightarrow{t_j}Y^j,
               \quad r_j<\infty.
\end{equation}
The maps in different degrees need not agree on
the common differential. Such an identity implies
that $H^j(Y_L)$ has dimension at most $r_j$ at
any field point $A\to L$ where $c$ survives.
Indeed $t_js_j$ sends cycles to cycles and represents
$c$ on their classes. It also sends boundaries to
boundaries by the same identity. No cohomology
base change theorem is needed.

\begin{lem}\label{exactrank9}
Suppose $q\in A$ is nilpotent, $e\ge0$, and in
degrees $j-1,j$ we have \eqref{rankform9} for $q^e$
up to addition on the right of $q^b$ times a
linear endomorphism, with $b>2e$. Then in degree
$j$ we have the exact identity \eqref{rankform9}
for $q^{4e}$ with rank at most $r_{j-1}+r_j$.
\end{lem}
\begin{proof}
Put $X_0=Y^{j-1}, X_1=Y^j$, and denote the
three successive differentials by $P,N,M$,
so $NP=MN=0$. Write $z=q^e$, $h=q^{b-2e}$,
$S=z^2$. The hypotheses read
\[
 z1_{X_0}=PH+\beta N+F_0+Shg_0,\qquad
 z1_{X_1}=N\alpha+BM+F_1+Shg_1 .
\]
Here $H$ and $B$ are the outer homotopy maps and
$F_i$ factor through the two given finite free
modules. The two middle homotopy maps $\alpha$
and $\beta$ are unrelated. Set
\[
 \begin{aligned}
 K&=z(\alpha+\beta)-\alpha N\beta,\\
 U_0&=1-h(z-\alpha N)g_0,&
 \Phi_0&=(z-\alpha N)F_0,\\
 U_1&=1-hg_1(z-N\beta),&
 \Phi_1&=F_1(z-N\beta).
 \end{aligned}
\]
The $U_i$ are invertible by finite geometric
series since $h$ is nilpotent. Left multiplication
of the first relation by $z-\alpha N$ and right
multiplication of the second by $z-N\beta$ give
\[
 SU_0=zPH+KN+\Phi_0,\qquad
 SU_1=NK+zBM+\Phi_1.
\]
Write $V_i=U_i^{-1}$. Subtract the second identity
composed on the right with $N$ from the first
composed on the left with $N$. Thus
\[
 S(N U_0-U_1 N)=N\Phi_0-\Phi_1 N .
\]
Multiplying on the left by $V_1$ and on the right
by $V_0K$ gives the substitution needed in
$S^2 1_{X_1}=S V_1(NK+zBM+\Phi_1)$. Explicitly,
\[
 S^2 1_{X_1}=N(S V_0 K)+(Sz V_1B)M
       +V_1\Phi_1(S-N V_0K)+V_1N\Phi_0 V_0K .
\]
The last two summands together factor through
the direct sum of the two finite free modules.
This proves the lemma.
\end{proof}

Two details make this estimate useful for
products of complexes. First, suppose the left side carries an
extra factor $u$ in $R=A$ or in the ring $R$ of $A$-linear chain
endomorphisms of $Y$. If its image in $R/q^bR$ is a unit, we can
divide out this factor before applying the lemma. Indeed $q^bR$ is
nilpotent, so a lift of the inverse modulo this ideal gives left and
right inverses by finite geometric series in $R$. Second,
suppose the rings and complexes are indexed by
$\lambda$, with $q=p$ nilpotent separately in
each ring. If the same $e$ works at each precision
$b$ and the ranks at that precision are uniform
in $\lambda$, it suffices to use $b=2e+1$.
The rank bound may depend arbitrarily on $b$.
The exact identities then pass to the product
over $\lambda$ since a product of free modules
of the same finite rank is free of that rank
over the product ring. Pad smaller ranks by zero.
If the estimates hold only on a member of a
filter, restrict to that member. This has the
same effect after tensoring by any ring map
sending its indicator idempotent to one, since
the complementary factor tensors to zero.
Finally \eqref{rankform9} survives arbitrary
termwise scalar extension.

This uses an error of the form $q^b g$ on the
original module. An estimate on the reduced
complex yields this form for free terms if all
maps on the reduction are linear over the reduced
ring. Lift the values on basis elements, then
choose preimages of the remaining error on the
basis under multiplication by $q^b$. Without a
lifting argument one must impose the displayed
integral condition itself.

\subsection{A single equation after every scalar extension}\label{spread9}
\sectionopening{In this subsection, we show that if \eqref{rankform9} holds in degrees $j$ and $j+1$ with scalars nonzero at a field point $x$, and the operators have no common eigenvector with eigenvalues $\lambda$ on $H^j(Y_L)$, then a polynomial in ordered words in the operators, not vanishing at $\lambda$ under $x$, annihilates $H^j(Y_R)$ for every $A$-algebra $R$ (Proposition~\ref{spreadprop9}).}

\begin{prop}\label{spreadprop9}
Suppose $x:A\to L$ is a map to a field,
$\lambda\in L^I$, and \eqref{rankform9} holds
in degrees $j,j+1$ with respective scalars
$c_0,c_1$ nonzero under $x$. Suppose the $T_i$
commute on $H^j(Y_L)$ and there is no nonzero
common eigenvector there with eigenvalues
$\lambda_i$. Then there is a polynomial $Q$
in ordered words over $A$ such that
\[
        x(Q)(\lambda)\ne0,\qquad
        Q(T)\,H^j(Y_R)=0
                  \quad\text{for every $A$-algebra $R$}.
\]
The notation $x(Q)$ means applying $x$ to the
coefficients.
\end{prop}

\begin{proof}
First choose a polynomial $W$ over $A$ annihilating
$H^j(Y_L)$ with $x(W)(\lambda)\ne0$. To see
existence over $L$, let $H=H^j(Y_L)$, finite
dimensional as above. If $H=0$ take $W=1$.
Otherwise the commutative image algebra in
$\operatorname{End}_L(H)$ is finite dimensional.
If every relation vanished at $\lambda$, evaluation
would give a character of this algebra with
residue field $L$. For its kernel $\mathfrak m$
the sequence $\mathfrak m^r$ stabilizes.
At stabilization a finite list of generators
of $\mathfrak m^r$ is a matrix with entries
in $\mathfrak m$ times that same list. The
determinant of identity minus the matrix annihilates
$\mathfrak m^r$ and has residue one. Acting by
this determinant on $H$ therefore gives a nonzero
space killed by $\mathfrak m^r$, by faithfulness.
The last nonzero power of $\mathfrak m$ applied
to this space gives simultaneous eigenvectors
over $L$. This contradiction supplies the
polynomial over $L$.

Let $K=\operatorname{Frac}(A/\ker x)$. Express
the finitely many coefficients in a linearly
independent family over $K$ and write the polynomial
as a linear combination of polynomials over $K$.
Since extension of vector spaces from $K$ to
$L$ preserves kernels and images, each of those
polynomials kills $H^j(Y_K)$, as is seen by
applying the combination to vectors defined over
$K$. At least one has nonzero evaluation at
$\lambda$, even if the entries of $\lambda$ do
not lie in $K$. Clear a common denominator and
lift the coefficients to $A$, giving $W$ with
the required properties over both fields. This
first argument needs only finite dimensionality
in degree $j$.

Write $D_-=D_{j-1}$, $D=D_j$, and denote the
maps of \eqref{rankform9} in the two degrees by
$a,s,t$ and $a',s',t'$ when the other maps are
irrelevant. Write $F,F'$ for the corresponding
finite free modules. Put
\[
          c=c_0c_1,\qquad
          d=s'Dt:F\longrightarrow F',\qquad
          t_0=c_1t-a'Dt:F\longrightarrow Y^j .
\]
Then $Dt_0=t'd$ by applying the second identity
to $Dt$. At every scalar extension and on each
cycle $y$ we have
\begin{equation}\label{ret9}
          dsy=0,\qquad
          t_0sy=c y-D_-(c_1ay).
\end{equation}
Indeed $tsy=c_0y-D_-ay$ and $Dtsy=0$.

Over $K$ it follows that $s W(T)t_0$ maps
$\ker d$ into $\operatorname{im}(sD_-)$. Lift
its restriction to that kernel through $sD_-$
and extend the lift linearly to $F_K$. The
remaining difference factors through the image
of $d$, and the resulting map extends to $F'_K$.
Clearing a common denominator $u\in A$ with
$x(u)\ne0$ thus gives maps
$\alpha:F\to Y^{j-1}$ and $\beta:F'\to F$ over
$A$ such that the matrix
\[
              M=u s W(T)t_0-sD_-\alpha-\beta d
\]
vanishes over $K$. One denominator suffices even
for infinite modules $Y^i$, since the sources of
the two lifted maps are finite free. Each image of a basis element is a finite
sum of simple tensors with coefficients in $K$.

For every $A$-algebra $R$, \eqref{ret9} gives
\[
           Msy\in s\big(uc W(T)y+\operatorname{im}D_-\big)
                     \qquad(Dy=0)
\]
on the base changed modules. This can be iterated
because $W(T)$ preserves both cycles and boundaries.
By linear combination, for any polynomial $f$
in one variable we get
\[
       f(M)sy\in s\big(f(uc W(T))y+\operatorname{im}D_-\big).
\]
Take $f=\det(X-M)$. The left side is zero by
Cayley--Hamilton, valid over $A$ by expanding
$(X-M)\operatorname{adj}(X-M)=f(X)1$ and
summing the coefficient identities multiplied
by the appropriate powers of $M$ on the left.
Apply $t_0$ and use \eqref{ret9} on the cycle
inside $s$. We obtain the required universal
annihilator
\begin{equation}\label{spreadpoly9}
                 Q=c\, f(uc W).
\end{equation}
Its evaluation is
$x(c)\{x(uc)x(W)(\lambda)\}^{\rk F}$ since $M_K=0$.
This is nonzero. The outer scalar in
\eqref{spreadpoly9} was retained because no
cancellation is available on a general fiber.
\end{proof}

The next degree matters even when the degree-$j$
module is free of rank one. For instance take
$A=\Z_p[X]$ and the complex $A\to\operatorname{Frac}(A)$
in degrees zero and one, with no operators.
Degree zero satisfies \eqref{rankform9} with
$c=1$. Over the fraction field the zeroth
cohomology vanishes. Under $X\mapsto n$ in
$\Q_p$, for every integer $n$, the second term
tensors to zero since $X-n$ was invertible on
it. No nonzero element of $A$ annihilates all
these zeroth cohomology groups.

\subsection{Matrix coefficients on Artin rings}\label{artcoeff9}
\sectionopening{In this subsection, we give a criterion \eqref{coeff9} for an eigenvalue system over a local Artin ring by a cycle and a functional, and prove for a $\Z_p$-algebra $A$ with the rank identities for powers of $p$ that if $r\in A$ vanishes at every characteristic-zero field point at which the system $t$ occurs, then a fixed power of $pr$ lies in the intersection of the kernels of all maps to Artin rings satisfying this criterion (Proposition~\ref{uniformrad9}).}

For an $A$-algebra $R$ and prescribed $t\in R^I$
a sufficient condition for a universal equation to
vanish at $t$ is a cycle $v\in Y_R^j$ and an
$R$-linear functional $\ell:Y_R^j\to R$ such that
\begin{equation}\label{coeff9}
 \ell D_{j-1}=0,\qquad \ell(v)=1,\qquad
 \ell(Z T_i v)=t_i\,\ell(Zv)
       \quad (i\in I,\ Z\text{ any word in the operators}).
\end{equation}
The empty word is included. Starting with the
last letter and repeating gives
$\ell(Q(T)v)=Q(t)$ for any polynomial over $R$.
Thus any operator polynomial acting by zero
on $H^j(Y_R)$ evaluates to zero. The functional
need not detect an eigenvector over $R$, and no
condition on the dimension of the residue
eigenspace is imposed.

\begin{prop}\label{uniformrad9}
Let $A$ be a $\Z_p$-algebra and suppose the
scalars of \eqref{rankform9} in degrees $j,j+1$
are powers of $p$. Let $t\in A^I$, and assume
the $T_i$ commute on degree $j$ cohomology at
every characteristic-zero field point. For each
index $\alpha$ choose any collection of maps
$g:A\to R$ to local Artin rings (we call such maps \emph{Artin points}) such that
\eqref{coeff9} holds in the corresponding
complex with scalars $g(t_i)$. (The proof uses
only that each $g$ is a ring map for which
\eqref{coeff9} holds.) Write
\[
             I_\alpha=\bigcap_{g\text{ in collection }\alpha}
                          \ker g,\qquad
             I_*=\bigcap_\alpha I_\alpha .
\]
Suppose $r\in A$ has the following property.
For every field $L$ of characteristic zero and
$x:A\to L$, existence of a nonzero common
eigenvector of character $x(t)$ in $H^j(Y_L)$
implies $x(r)=0$. Then
\begin{equation}\label{rad9}
             (pr)^k\in I_*\quad\text{for some fixed }k\ge1 .
\end{equation}
\end{prop}

\begin{proof}
If \eqref{rad9} fails, invert $pr$ in $A/I_*$,
which leaves a nonzero ring. Take its quotient
by a maximal ideal and call the composite
$x:A\to L$. Since $p$ survives, $\Z_p\to L$
is injective, as each nonzero element is a unit
times a power of $p$. Thus $L$ has characteristic
zero. We have $x(r)\ne0$, so the eigenvector
is absent. Proposition~\ref{spreadprop9} produces
a universal polynomial $Q$ with $x(Q(t))\ne0$.
But \eqref{coeff9} gives $g(Q(t))=0$ for every
map defining the ideals. Thus $Q(t)\in I_*$,
a contradiction.
\end{proof}

\noindent\textbf{Separate matrix coefficients of bounded degree.}
Let $m=r_j$ in \eqref{rankform9}. In Proposition~\ref{uniformrad9}
one may replace \eqref{coeff9} at each $g:A\to R$ by the following
condition. For each operator
\[
       H=\sum_{h=1}^l b_h(T_{i_h}-t_{i_h}1),\qquad
       0\le l\le m,\quad 0\le b_h\le m,\quad b_h\in\Z ,
\]
including the empty sum, there are a cycle $v\in Y_R^j$ and an
$R$-linear functional $\ell:Y_R^j\to R$ with
\[
       \ell D_{j-1}=0,\qquad \ell(v)=1,\qquad
       \ell(H^a v)=0\quad(1\le a\le m).
\]
Here the coefficients of $H$ act through $g$. The cycle and functional
may depend on the entire combination. No mixed moments involving
different combinations are required.

\begin{proof}
At the characteristic-zero point $x$ in the proof of
Proposition~\ref{uniformrad9}, some such $H$ acts invertibly on
$H^j(Y_L)$. Indeed the dimension is at most $m$. Absence of a
common eigenvector persists over an algebraic closure: the linear
forms defining the common kernel span a finite-dimensional space,
so a finite subsystem suffices and its rank is unchanged. Now use
the determinant argument at the end of \S\ref{classicalmatch9}
over that closure, where the integers $0,\ldots,m$ are distinct.
On zero cohomology take the empty sum.

We construct $Q(X)\in A[X]$ of degree at most $m$ such that
$x(Q(0))\ne0$ and $Q(H)$ kills degree-$j$ cohomology after every
scalar extension. Use $K,F,F',d,c,s,t_0,D_-$ from the proof of
Proposition~\ref{spreadprop9}. Invertibility on cohomology holds
over $K$ by extension of vector spaces to $L$. Over $K$ put
\[
 B_0=s(\operatorname{im}D_-),\qquad B_1=s(\ker D_j),
 \qquad B_0\subseteq B_1\subseteq\ker d\subseteq F_K .
\]
The map $s$ identifies cohomology with $B_1/B_0$: if $sy=sD_-z$
for a cycle $y$, applying \eqref{ret9} to $y-D_-z$ proves its
class is zero since $c\ne0$ in $K$.

Consider $M_0=c1_F+s(H-1)t_0$. On $\ker d$ its difference
from $c1_F$ takes values in $B_1$, since $D_jt_0=t'd$.
On $B_1/B_0$ it acts by $cH$ under the identification just
proved, by \eqref{ret9}. It preserves $B_0$ by the same identity
on boundaries. Add a map $sD_-\alpha_K$ to make the action on
$B_0$ equal to $c1_{B_0}$, lifting the required correction on a
basis and extending to $F_K$. This leaves the two succeeding
quotients unchanged. On a complement to $\ker d$ correct the
result to $c$ times the identity by adding $\beta_K d$: on that
complement $d$ is injective, so the required map on its image
extends to $F'_K$. The resulting matrix is invertible, since it
is invertible on all four successive quotients.

Clearing denominators as in Proposition~\ref{spreadprop9} gives
a matrix $M=uM_0+sD_-\alpha+\beta d$ over $A$, with $x(u)\ne0$
and $M_K$ invertible. For every scalar extension and cycle $y$,
\eqref{ret9} gives
\[
             Msy\in s(ucHy+\operatorname{im}D_-).
\]
Thus for $f(X)=\det(X1_F-M)$ the same iteration and
Cayley--Hamilton argument as for \eqref{spreadpoly9} gives
$Q(X)=c f(ucX)$. Its constant term survives at $x$ since it
is $c(-1)^m\det M$. This also covers $m=0$ with determinant one.

Applying the stipulated functional to $Q(H)v$ now gives
$g(Q(0))=0$ for every defining map, so $Q(0)\in I_*$,
contradicting $x(Q(0))\ne0$. This proves the same uniform
conclusion \eqref{rad9}. The degree bound concerns the moments,
not the exponent $k$ in that conclusion.
\end{proof}

The order of intersection and taking the radical
is crucial. In $\Z_p[[X]]$ take
$I_m=(X^m)$ for $m\ge1$. Every characteristic-zero
field point of every individual quotient kills
$X$, but no fixed power of $pX$ belongs to their
intersection. Even requiring maps to Artin rings does
not by itself repair the inference. These very
ideals are the kernels of the maps into
$\Q_p[X]/X^m$ given by truncation. The extra
information in the proposition is the existence
of one integral complex with the two finite rank
identities and the compatible matrix coefficients.

\subsection{Separation at a single point by Artin quotients}\label{jetsep9}
\sectionopening{In this subsection, we show that for a Noetherian local domain $B$ over the integers of a finite extension of $\Q_p$ with a point $b_0$ in $\ol\Q_p$, the kernels of the jets at $b_0$ intersect in zero (Lemma~\ref{separate9}), and that maps from a power series ring over a $p$-adically complete ring to a finite-dimensional local algebra are determined by their values on the coefficients and the variables when the variables have small residues (Lemma~\ref{seriesext9}).}

Let $E/\Q_p$ be finite with ring of integers
$\mathcal O$. Let $B$ be a Noetherian local
domain over $\mathcal O$ with an $\mathcal O$-map
$b_0:B\to\overline{\Q}_p$ and let $C$ be a field
containing $\overline{\Q}_p$. A jet at $b_0$
means an $\mathcal O$-map $f:B\to R$ to a local
finite-dimensional $C$-algebra with residue
field $C$, reducing to $b_0$ under the given
embedding.

\begin{lem}\label{separate9}
The intersection of the kernels of the jets at
$b_0$ is zero. It suffices to use the jets
$B\to R_n$, $n\ge1$, constructed below.
\end{lem}
\begin{proof}
Localize at $\mathfrak p=\ker b_0$ and write
$D=B_{\mathfrak p}$. This is injective on $B$
since $B$ is a domain. The Noetherian local ring
$D$ contains $E$ because $\mathfrak p$ misses
the nonzero elements of $\mathcal O$. Its residue
field $F$ is the fraction field of $b_0(B)$,
hence algebraic over $E$. For each $n\ge1$
put $D_n=D/\mathfrak p^n D$. The residue map
of $D_n$ admits a canonical section on $F$
over $E$. In fact each $\alpha\in F$ has
separable minimal polynomial over $E$. Starting
at any representative, Newton correction modulo
successive powers of the nilpotent maximal ideal
gives a root lifting $\alpha$, unique because
the derivative is a unit. These roots give
compatible field embeddings. To check addition
and multiplication, first adjoin one element
to $E$ by its root, then adjoin the other over
that field by the same construction. In the
resulting finite extension all elements lifted
by the field map must be the unique roots of
their respective minimal polynomials over $E$
with the specified residues.

The successive quotients of powers of the maximal
ideal of $D_n$ are finite dimensional over $F$
by Noetherianity. Here $C$ is an $F$-algebra via
$F=\operatorname{Frac}b_0(B)\subset\overline{\Q}_p\subset C$.
Hence $R_n=D_n\otimes_F C$
is finite dimensional over $C$, and is local
since the expanded maximal ideal is nilpotent
with quotient $C$. The map $D_n\to R_n$ is
injective by scalar extension over a field.
The composite $B\to R_n\to C$ is $b_0$, since
the section is compatible with residues.
Thus the map $B\to R_n$ is a jet whose kernel
is the preimage of $\mathfrak p^n D$. Their
intersection is zero by Krull's intersection
theorem \cite[Lemma~10.51.4]{Krull9} applied
to the finite module $D$ over itself.
\end{proof}

This proof uses that $b_0$ has algebraic values,
but no bound on the degree of the field of
values. A separate issue occurs when
a coefficient ring parametrizes the local
coordinates by power series. An algebra map
to a characteristic-zero Artin ring need not
be given with continuity in any topology.

\begin{lem}\label{seriesext9}
Let $\mathcal O_0$ be a commutative ring complete
and separated for the $p$-adic topology, with
a fixed map $\Z_p\to\mathcal O_0$. Put
$U=\mathcal O_0[[X_1,\ldots,X_s]]$.
Suppose two homomorphisms $U\to R$ to a
finite-dimensional local $C$-algebra with
residue $C$ agree on $\mathcal O_0$ and
the variables. Suppose on $\Z_p$ the maps are
the given coefficient embedding in $C$, and
each variable has residue in $\overline{\Q}_p$
of absolute value strictly less than one.
Then the two maps agree.
\end{lem}
\begin{proof}
For each variable its residue has a monic
minimal polynomial over $\Q_p$ with every
nonleading coefficient in $p\Z_p$, since all
conjugates have absolute value less than one.
Some power $P_i$ of this polynomial kills the
common image of $X_i$, since the maximal ideal
of $R$ is nilpotent, $R$ being Artinian local.
Still $P_i\equiv X_i^{d_i}\pmod p$ for
$d_i=\deg P_i$. Every power series is a
polynomial modulo the ideal of these $P_i(X_i)$.
Indeed split off all monomials in the finite box
of degrees less than $d_i$ in each variable.
In the remaining terms choose the first index
$i$ having exponent at least $d_i$ and remove
a factor $X_i^{d_i}$. Replace the factor by
$P_i(X_i)$ plus $p$ times a polynomial. Repeating
on the remainder with its next factor of $p$
removed gives convergent sums for the finite
box coefficients and for the power series
multipliers of the $P_i$. The resulting identity
is inside $U$. Both maps now evaluate the same
polynomial representative.
\end{proof}

\paragraph{Comparing ratios under infinitesimal twists.}
There is a useful distinction between varying the character in a
comparison and reducing its coefficients to the residue field. We give
the calculation for power series on a character disc. It works
simultaneously at countably many orders.

Let $A$ be a finite-dimensional commutative algebra over a complete
extension $F$ of $\Q_p$, with a nilpotent ideal $J$, and let
$a,b,a',b'$ be $A$-valued power series converging on the open
unit polydisc in $d$ variables. Write $u^\dagger=u^{-1}$ for a unit
and $u^\dagger=0$ otherwise. There is a dense set of
$t\in(p\Z_p)^d$ on which the following implication holds. If
\[
 b(t)\in A^\times,\qquad
 a(t)b(t)^\dagger=a'(t)b'(t)^\dagger ,
\]
then the same two assertions hold at every
$t'_i=(1+t_i)(1+z_i)-1$ with $z_i\in J$. The dense set can be
chosen in common for countably many quadruples, allowing $A,F,J$
to vary. Here the coordinates $1+t_i$ are the values on generators
of a character of $\Z_p^d$. The factors $1+z_i$ give a continuous
character by the finite binomial expansions of $(1+z_i)^s$ for
$s\in\Z_p$.

Indeed, for each of the two series $a$ and $ab'-a'b$ which is
not identically zero, exclude the zeros of one nonzero scalar
coordinate. Such a zero set is closed with empty interior in
$(p\Z_p)^d$. In one variable a sequence of distinct zeros converging
to an interior point forces every Taylor coefficient there to vanish,
by dominance of the first nonzero term. Translation back recovers
the original series, since on every smaller closed disc containing
the translation point the binomial expansions converge uniformly
when its radius is strictly greater than the absolute value of that
point. In several variables apply the one-variable argument in
succession on a product of open balls. To avoid countably many
such closed sets inside any initial ball, choose nested closed balls
of radii tending to zero, avoiding the next set at each step, and
use completeness.

At any surviving $t$ the substitutions at $t'$ are finite Taylor
expansions in $t'-t$ and preserve products. Unit status is unchanged
modulo $J$ by the finite geometric series. If $b'(t)$ is a unit,
the cross product difference vanishes at $t$, hence identically,
and can be evaluated at $t'$ before dividing. Otherwise $a(t)=0$,
so $a$ vanishes identically and both expressions at $t'$ are zero.
This second case gives no quotient with invertible denominator.
For comparisons requiring actual division one must verify both units.

The exceptional set matters for this convention. For example
take $(a,b,a',b')=(t,1,t^2,t)$ in one variable over
$F[\epsilon]/(\epsilon^2)$ with $J=(\epsilon)$. The expressions
agree at every scalar $t$, but twisting $t=0$ to $\epsilon$
gives $\epsilon$ on the left and zero on the right.
Even with unit denominators the initial comparison must use
the full Artin algebra. Equality modulo $J$ would not suffice,
as the constant elements $0$ and $\epsilon$ in
$F[\epsilon]/(\epsilon^2)$ show. In particular this argument
does not supply the initial jet comparisons.

\paragraph{One set of characters for all jets at a fixed centre.}
For the denominator there is a stronger uniform assertion.
Let $D$ be a nonzero scalar power series over $F$ on the same
polydisc. For every comparison indexed by $\lambda$, let $A_\lambda$
be a commutative $F$-algebra with nilpotent ideal $J_\lambda$.
Suppose its denominator $B_\lambda(t)$ satisfies
\[
 B_\lambda(t)\bmod J_\lambda
    = u_\lambda(t)D(t),\qquad
 u_\lambda(t)\in(A_\lambda/J_\lambda)^\times .
\]
Then on the single dense open set $D(t)\ne0$ all the denominators
are units. Indeed a lift of the inverse modulo $J_\lambda$ gives
an inverse after a finite geometric correction. There is no
cardinality restriction on the comparisons and no common bound on
the orders of nilpotence. For example, if a common series in
an additional variable $Y$ reduces to
$(Y-\beta)U(Y,t)$ and $U(\beta,t)$ is a nonzero series in $t$,
the first Taylor coefficient at any lift of $\beta$ reduces to
$D(t)=U(\beta,t)$, provided reduction commutes with Taylor
expansion. For polynomials this follows by formal differentiation.
One needs nonvanishing as a series only once at the centre.
Separate nonvanishing for each comparison would be insufficient, as
the denominators $t-\lambda$ for $\lambda\in p\Z_p$ illustrate.

Here is the corresponding calculation for the numerator. Take
one comparison, write $A=A_\lambda$, $J=J_\lambda$, and let
$\mathcal G$ be a unital $A$-subalgebra of functions on the
common open set, identified when they agree on a dense open
subset. Suppose $b_0$ is everywhere invertible there and the
functions $a_i/b_0,b_i/b_0$ for $0\le i\le m$ belong to
$\mathcal G$ in this sense. For $r_i\in A$, $s_0\in A^\times$
and $s_i\in J$ for $i>0$, the ratio
\[
       \frac{\sum_{i=0}^m r_i a_i}{\sum_{i=0}^m s_i b_i}
       \quad\text{belongs to }\mathcal G .
\]
Indeed after division by $b_0$ the denominator is $s_0(1+v)$
with $v\in J\mathcal G$. If $J^h=0$, its inverse is
$s_0^{-1}\sum_{i=0}^{h-1}(-v)^i$. Only finitely many identities
are used for this comparison. Their dense open subsets may depend on
the comparison, while the set on which division is possible does not.
This distinction leaves the normalized coefficient memberships
and the common nonzero series to be proved in each application.

\paragraph{Testing the nonzero coefficient at a sum of characters.}
We spell out the numerical part of an order bound for the series
$D$ above. Let $K/\Q_p$ be finite with embedding set $\Sigma$,
let $\Sigma_0\subseteq\Sigma$, and let $h_i$ be distinct integer
weights with $|h_i|\le H$. For integers $m_\sigma$ and $e\ge0$,
count an index $i$ if
\[
 \sum_{\sigma\in\Sigma}(m_\sigma+e+h_i)=0,\qquad
 m_\sigma+e+h_i\le0\quad(\sigma\notin\Sigma_0).
\]
Suppose that for some $j$ and $\epsilon\in\{0,1\}$ the character
\[
 x\longmapsto |x|_K^\epsilon
       \prod_{\sigma\in\Sigma}\sigma(x)^{m_\sigma-h_j}
\]
takes values of $p$-adic norm one at $x=p$. Here
$|x|_K=|N_{K/\Q_p}(x)|_p$ is viewed in $\Q^\times$.
Evaluating at $p$ gives
$\sum_\sigma m_\sigma=[K:\Q_p](h_j+\epsilon)$.
Thus only $h_i=-h_j-\epsilon-e$ can contribute.

Take $b\ge H+2$ and $m_\sigma\ge b$ on $\Sigma_0$.
For $\epsilon=0$ suppose $m_\sigma\le-b$ off $\Sigma_0$.
At $e=0$ the count is exactly one if $-h_j$ occurs, and zero
otherwise. For $e>2H$ it is zero. For $\epsilon=1$ suppose instead
that some $m_\sigma\ge b$ off $\Sigma_0$. The count is then zero
for every $e\ge0$ by the second inequality. In both cases the
weights $m_\sigma$ are nonconstant, since their mean lies in
$[-H,H+1]$ and a constant in that interval violates the indicated
bounds.

For the vanishing, suppose that on a one-variable
analytic path through the character under consideration a
specialization of $D$ has expansion $U(X)\prod_i f_i(X)$ over a
field, with $U(0)\ne0$. Require $f_i(0)\ne0$ for each uncounted
index, and $(f_i(0),f_i'(0))\ne(0,0)$ for each counted index.
Then its order is at most the count, by multiplication of the
first nonzero coefficients. In particular the series is nonzero.
This conclusion also holds before specialization if the
specialization is a ring map on the coefficients. In a family
given by a quotient one must additionally check that the
denominator is nonzero at the path centre before dividing there.
The weight calculation alone supplies neither the factorization
nor the required rank-one nonvanishing.

\paragraph{A determinant criterion for the possible simple zero.}
We check the elementary divisors in such a factorization
without testing individual vectors. Work over
$R=F[[X]]$ and take a $2r$ by $r$ matrix $J$ with $r\ge1$.
Suppose an $(r+1)$ by $(r+1)$ matrix $M=[v\mid B]$ satisfies
\[
 B=v\alpha+ZJ,\qquad
 \operatorname{ord}_X\det M\le c,\qquad c\in\{0,1\},
\]
where $\alpha$ is a row and $Z$ has entries in $R$. This includes
$B=v\alpha+Z_0L$ with $J=DL$ for an invertible matrix $D$ over
$R$, by taking $Z=Z_0D^{-1}$.

Then invertible row and column operations over $R$ put $J$ in
diagonal form with entries $1,\ldots,1,X^e$ and $r$ zero rows,
where $0\le e\le c$. Indeed subtract the first column times
$\alpha$ from the remaining columns. Expanding
$\det[v\mid ZJ]$ in the last $r$ columns and grouping the terms
by their distinct column indices in $Z$ gives
\[
 \det M=\sum_{|I|=r}\det[v\mid Z_{*,I}]\det J_{I,*}
\]
with $I$ in increasing order. Hence some maximal minor of $J$
has order at most $c$. To diagonalize, place a nonzero entry of
least order first, scale it by a unit to a power of $X$, and
clear its row and column since it divides every entry. Repeat
on the remaining rectangle. The ideal of maximal minors stays
unchanged by multilinearity and invertibility of the operations.
Thus there are $r$ pivots and the sum of their orders is at most
$c$, proving the assertion after reordering.

In particular $Jy\in X^2R^{2r}$ implies $y\in XR^r$.
For any $r$ by $2r$ matrix $H$ over $R$, write $P$ for the
first $r$ columns of the inverse row operation and $Q$ for the
inverse column operation. Then
\[
                   \det(HJ)=X^e\det(HP)\det Q .
\]
Consequently the order bound passes to this determinant if
$H(0)P(0)$ is invertible. This last condition is substantive:
even for $J=(1,0)^t$, the choice $H=(X^2,1)$ gives order two.

The same calculation works for a complementary alternating
form, without assuming it is a determinant. Complete $P$ by
the remaining columns of the inverse row operation to
$W=[P\mid P']$. Let $f_1,\ldots,f_{2r}$ lie in an $R$-module,
let $\xi$ be alternating $r$-linear on it and let $g=W^{-1}f$,
using column notation. Then
\[
 \sum_{|I|=r}\operatorname{sgn}(I,I^c)\det J_{I,*}\,
      \xi(f_{I^c})
   = X^e\det Q\det W\,\xi(g_{r+1},\ldots,g_{2r}).
\]
Both lists in the shuffle are increasing. Indeed each minor
of $J$ contributes $X^e\det Q$ times the corresponding minor
of $P$. Expand $f=Wg$ by multilinearity and group by the
increasing list $L$ of indices of $g$ used. After removing the
common factor, the coefficient of $\xi(g_L)$ is the Laplace
expansion of $\det[P\mid W_{*,L}]$. Repeated columns kill every
term except the last $r$ indices, giving the formula. Thus the
remaining condition is nonvanishing of this last alternating value
modulo $X$, even when the original matrix loses rank at zero.

\paragraph{Retractions and the alternating value.}
We give a criterion for the last nonvanishing condition when its
dependence on a retraction is through measures. Let $B$ be a
complete separated local domain for its maximal ideal $\mathfrak m$,
with $p\in\mathfrak m$, and let $A$ be a field containing $B$.
Let $H$ be a profinite abelian group and $G=\Z_p^d$, written
additively. Fix a continuous character $\rho:G\to1+\mathfrak m$,
a vector $v\in G$ with $\rho(v)$ of infinite order, finitely many
$B$-valued measures $\mu_i$ on $H$ and $a_i\in A$. A measure here
is finitely additive on clopen sets. Integrate continuous functions
to $B$ by summing on a finite clopen partition modulo each
$\mathfrak m^n$ and passing to the limit. Compactness gives the
partitions and refinement gives independence.

Consider continuous group retractions $r:H\to G$ of a fixed inclusion $G\hookrightarrow H$,
with the topology of uniform convergence, and write
\[
                  L(r)=\sum_i a_i\int_H\rho(r(x))\,d\mu_i(x).
\]
\begin{supplem}[Density of nonvanishing]\label{dense09}
Suppose $L(r_0)\ne0$. The locus $L(r)\ne0$ is open and dense.
This also holds on any subspace containing $r_0$ which, at each
$r_1$ in it, contains for all sufficiently large $N$ the maps
\[
 r_1+p^N v\,\psi\circ(r_1-r_0)
 \qquad(\psi:G\to\Z_p\text{ continuous and linear}).
\]
\end{supplem}
\begin{proof}
These maps are retractions since $r_1-r_0$ vanishes on the fixed subgroup.
A prescribed composite with a homomorphism killing $v$ is unchanged,
as are common vanishing conditions on subgroups.

Choose a basis of the span of the $a_i$ over $\operatorname{Frac}B$
and clear the finitely many denominators in their coordinates.
The zero condition becomes simultaneous vanishing of finitely
many single integrals with $B$-valued measures. Each is continuous
modulo every $\mathfrak m^n$ by uniform continuity of $\rho$,
proving openness without a topology on $A$. Fix one such measure
$\mu$ giving a nonzero integral at $r_0$.

If the zero locus contained a neighborhood of $r_1$, choose $N$
so large that all displayed perturbations lie there, since their
differences from $r_1$ lie in $p^NG$. Write $y=r_1-r_0$ and form
\[
 F(T)=\int_H\rho(r_1(x))\prod_{j=1}^d(1+T_j)^{y_j(x)}\,d\mu(x)
                       \in B[[T_1,\ldots,T_d]] .
\]
Integrate coefficientwise using the continuous integral binomial
coefficients on $\Z_p$ (by density of the nonnegative integers).
Evaluation at tuples in $\mathfrak m\times\cdots\times\mathfrak m$ commutes with integration since
modulo $\mathfrak m^n$ only degrees below $n$ matter. Taking
$\psi$ with arbitrary nonnegative integer coordinates shows that
$F$ vanishes on the product of $d$ copies of the infinite set
$\{\rho(v)^{p^N k}-1:k\ge0\}$.

A univariate series over $B$ vanishing at $a\in\mathfrak m$ is
divisible by $T-a$, by subtracting its value term by term and
summing the geometric quotients coefficientwise. At every other
root the quotient still vanishes since $B$ is a domain. Thus
infinitely many distinct roots in $\mathfrak m$ force divisibility
by products of arbitrarily many such factors. The coefficient of
$T^j$ then belongs to $\mathfrak m^{n-j}$ for every $n>j$, hence
is zero. Applying this successively to the variables gives $F=0$.
But setting $T_j=\rho(-e_j)-1$ for the standard basis $e_j$ gives
the nonzero integral at $r_0$, by continuity from integer powers.
This proves density.
\end{proof}

\begin{supplem}[Specialization of a common determinant]\label{specdet09}
Keep $H,G$ and the retractions of Lemma~\ref{dense09}.
Let $(D,\mathfrak n)$ be a complete Noetherian local ring with
$p\in\mathfrak n$, let $[\,\cdot\,]:G\to1+\mathfrak n$ be a
continuous character and let $f:D\to A$ be a unital homomorphism to
a field. Suppose $f([v])$ has infinite order. For a $D$-valued
measure $\lambda$ on $H$ put
\[
 E_r(\lambda)=\int_H [r(x)]\,d\lambda(x)\in D .
\]
Let $M(r)$ be a square matrix whose entries are finite $A$-linear
combinations of $f(E_r(\lambda))$ with coefficients and measures
independent of $r$. If $\xi(r)=u(r)\det M(r)$ with $u(r)\in A^\times$
and $\xi(r_0)\ne0$, then $\xi$ is nonzero on an open dense set
of the retractions, also with the restrictions of Lemma~\ref{dense09}.
\end{supplem}
\begin{proof}
For two measures define their convolution on a clopen $U$ by
summing $\lambda(C)\lambda'(C')$ over the rectangles $C\times C'$
in a finite disjoint clopen rectangle decomposition of the inverse
image of $U$ under addition. Such a decomposition exists by compactness
and refinement of the two coordinate partitions. Refinement also
proves independence and finite additivity. Since
$[r(x+y)]=[r(x)][r(y)]$, summation on these partitions modulo
$\mathfrak n^j$ gives
$E_r(\lambda*\lambda')=E_r(\lambda)E_r(\lambda')$ for every $j$
after reduction, hence in $D$. Thus the determinant expansion is
a finite sum $\sum_i a_i f(E_r(\lambda_i))$. Each permutation and
choice of one summand per row contributes its signed product of
coefficients and the convolution of its measures. Neither depends
on the retraction.

The map induced by $f$ on the quotient $B=D/\ker f$ embeds this local domain
in $A$. Its maximal ideal is the image of $\mathfrak n$.
Krull's intersection theorem \cite[Lemma~10.51.4]{Krull9} applied
to the finite $D$-module $B$ gives separatedness. For completeness,
lift compatible residues modulo successive powers of the maximal
ideal to $D$, adjusting each successive lift by an element of
$\ker f$ so that its difference from the preceding lift lies in
$\mathfrak n^j$ at step $j$. The limit in $D$ gives the desired lift.
Reduction to $B$ commutes with the integrals by their finite partition
definition. Applying Lemma~\ref{dense09} with the reduced character
and measures proves the claim, since $u(r)$ never vanishes.
\end{proof}

In particular a change of basis over $D$ before specialization
contributes only a unit. The common matrix description still has to
be justified for the arithmetic family, and a first nonzero
specialization is essential.

\paragraph{A sufficient condition for the first nonzero value.}
We give the local calculation separately, since a density argument
cannot produce its own starting point.

\begin{supplem}[Reduction of a symbol with prescribed slopes]\label{slope09}
Let $\Gamma$ act on a set $Y$ with a nonempty stable subset $Z$,
and on a finite free module $V$ over a discrete valuation ring $O$
with fraction field $L$ and residue field $\kappa$. Write $\bar V$
for the reduction and $\Gamma_w$ for a stabilizer. Fix $z\in Z$.
A symbol is an equivariant function $b:Y^2\to V_L$ satisfying
$b(x,y)+b(y,w)=b(x,w)$. Suppose
\begin{enumerate}
\item $\bar V^{\Gamma_w}=0$ for $w\in Z$, and
$V_L^{\Gamma_w}=0$ for $w\in Y\setminus Z$.
\item For each of finitely many commuting pairs
$(\tau_i,\phi_i)$ (commutation within each pair suffices), the
actions on $V$ are scalar $1+ut_i,1+u$, respectively, where
$0\ne u$ lies in the maximal ideal of $O$ and $t_i\in O$.
\item Among a specified class $\mathcal C$ of $\bar V$-valued
cocycles, every $c$ satisfying
$c(\tau_i)=\bar t_i c(\phi_i)$ for all $i$ is a coboundary.
\end{enumerate}
Suppose vanishing of a scalar $\xi$ would give a nonzero symbol
whose values on $Z^2$ have bounded denominators and for which,
whenever $s\in L^\times$ makes $sb$ integral on $Z^2$,
$g\mapsto\overline{sb(z,gz)}$ belongs to $\mathcal C$.
Then $\xi\ne0$.
\end{supplem}
\begin{proof}
If $b$ vanishes on $Z^2$, then $b(z,w)$ is fixed by $\Gamma_w$,
since for $g\in\Gamma_w$ we have
$b(z,w)=b(z,gz)+g b(z,w)$. Thus it vanishes also for $w$ outside
$Z$, forcing $b=0$. Otherwise the nonzero coordinates on $Z^2$ in
an integral basis have a least valuation. Scale by $s$ of opposite
valuation to obtain a nonzero reduced symbol $a$ on $Z^2$.

Write $C(g)=sb(z,gz)$. Additivity and equivariance give
$C(gh)=C(g)+gC(h)$. Computing $C(\tau_i\phi_i)$ in both orders
gives $ut_i C(\phi_i)=u C(\tau_i)$. Cancel $u$ in $V$ before
reducing. Thus $\bar C(g)=gx-x$ for some $x\in\bar V$ by the third
hypothesis. On $\Gamma_z$ the left side vanishes, so $x=0$.
For $w\in Z$ and $g\in\Gamma_w$ we now have
$a(z,w)=\bar C(g)+g a(z,w)=g a(z,w)$. The first hypothesis forces
$a(z,w)=0$ for every $w\in Z$, a contradiction.
\end{proof}

The scalar conditions have a simple construction when the untwisted
actions on the marked pairs are trivial. Suppose $O$ is complete
of residue characteristic $p$ and for each $i$ we have additive
characters $\alpha_i,\beta_i:\Gamma\to\Z_p$ vanishing on the other
pairs, with values $(1,b_i)$ and $(0,1)$ on $(\tau_i,\phi_i)$.
Then $\delta_i=\alpha_i-b_i\beta_i$ has values $(1,0)$, and the twist
\[
 g\longmapsto\prod_i(1+ut_i)^{\delta_i(g)}(1+u)^{\beta_i(g)}
\]
has the required values. The binomial series converge since $u$ is
in the maximal ideal, and multiplicativity follows by continuity
from nonnegative integer exponents. This computation requires actual
characters. For example, a relation
$\phi\tau\phi^{-1}=\tau^q$ with an integer $q>1$ forces
$(q-1)\alpha(\tau)=0$ for every additive $\Z_p$-valued character,
so the prescribed inertia value $1$ is then impossible. The
construction of independent characters in a limiting group and
the coboundary assertion in the third hypothesis remain separate
requirements.

\begin{supplem}[Choosing a slope after enlarging the level]\label{slopedrop09}
Let $W$ be a finite-dimensional irreducible representation of
$\Gamma$ over $\kappa$, let $\epsilon:\Gamma\to\kappa^\times$
be a character. Let $N$ be a normal subgroup contained in
$\ker(\Gamma\to\GL(W))\cap\ker\epsilon$. Suppose $z_*\in\ker\epsilon$
acts by a scalar $\lambda$ on $W$ with $\lambda^2\ne1$ and has
central image in $\Gamma/N$. For example one may take $N$ to be
the intersection above, or intersect it further with the kernel
of any homomorphism to an abelian group. Let $h,b$ be cocycles in $W$ and
$W^\vee\otimes\epsilon$, respectively, neither a coboundary.
There is $g\in N$ with $b(g)(h(g))\ne0$, identifying the underlying
line of $\epsilon$ with $\kappa$.

Fix such a $g$. Let $U\subset U^+$ be finite-dimensional spaces of
$W$-valued cocycles, with $h\in U$. Suppose a new pair
$\tau,\phi\in N$ satisfies
\[
 U=\ker(c\mapsto c(\tau):U^+\to W),\qquad
 h(\phi)=h(g),\qquad b(\phi)=b(g),\qquad
 b(\phi)(c(\tau))=0\quad(c\in U^+).
\]
For all but finitely many $t\in\kappa^\times$ the subspace of
$U^+$ cut out by $c(\tau)=t c(\phi)$ has dimension strictly below
$\dim U$.
\end{supplem}
\begin{proof}
On $N$ both cocycles are additive and respect conjugation by
$\Gamma$, by the cocycle identity and triviality of the two actions
on $N$. Neither restriction vanishes. Indeed if one vanishes, the
corresponding cocycle $d$ takes the same value at $xz_*$ and $z_*x$
since these elements agree modulo $N$. Thus
$(\mu-1)d(x)=(x-1)d(z_*)$ with $\mu=\lambda$ or $\lambda^{-1}$,
making $d$ a coboundary.

Suppose $b(x)(h(x))=0$ throughout $N$. Expanding at $xy$ gives
\[
 b(x)(h(y))+b(y)(h(x))=0\qquad(x,y\in N).
\]
Replacing $x$ by $z_*xz_*^{-1}$ multiplies the first term by
$\lambda^{-1}$ and the second by $\lambda$. The two equations
force both terms to vanish. But the span of $h(N)$ is a nonzero
stable subspace, hence all of $W$. This contradicts $b|_N\ne0$.

Put $P=\{c\in U^+: b(\phi)(c(\phi))=0\}$. Every solution for
$t\ne0$ lies in $P$ by the last hypothesis, whereas $h\notin P$.
On $P$ the map $c\mapsto c(\tau)-t c(\phi)$ has rank at least
its rank at zero outside a finite set. Indeed a minor realizing
the latter rank is a polynomial nonzero at zero, with the empty
minor interpreted as $1$. Hence the solution space has dimension
at most $\dim(P\cap U)=\dim U-1$.
\end{proof}

If these hypotheses can be met anew whenever the current space
contains a nontrivial class, and the available slopes form an
infinite set at each step, iteration terminates with only
coboundaries, as required in Lemma~\ref{slope09}. Coboundaries
vanish on $N$, so the new slope preserves them. The pairing argument
does not itself produce a dual class $b$ or a prime realizing the
two evaluations and the orthogonality on the enlarged space.

\begin{supplem}[A one-sided dimension bound for the dual class]\label{dualbound09}
Use the representations of Lemma~\ref{slopedrop09}, of dimension $n$.
Let $C,C'$ be finite-dimensional spaces of global cocycles for these
representations containing their respective coboundaries. Write
$f:C\to X$ and $f':C'\to X'$ for localization in finite-dimensional
spaces of local cocycles. Let $B:X\times X'\to\kappa$ be the sum of
local pairings. Let $R$ be any subspace of $X$ such that
$B(R,f'C')=0$. Suppose also that $B(fC,f'C')=0$.
For a local condition $L\supseteq R$ put
\[
 U=f^{-1}L,\qquad U'=\{b\in C': B(L,f'b)=0\}.
\]
If $U$ contains the coboundaries and
\[
 \dim C'+\dim R\ \ge\ \dim f^{-1}R+\dim L ,
\]
then $\dim U'\ge\dim U$. In particular a non-coboundary in $U$
gives a non-coboundary in $U'$.

Suppose now that every $c\in U^+$ at the enlarged level has old
localizations $x_c\in L$ and that reciprocity there reads
\[
 B(x_c,f'b)+B_q(c,b)=0\qquad(b\in C').
\]
If at the new pair in $N$ we have $b(\tau)=0$ and
\[
 a B_q(c,b)=b(\phi)(c(\tau))-b(\tau)(c(\phi))
\]
for a fixed scalar $a$, then $b(\phi)(c(\tau))=0$ for all
$c\in U^+$ and $b\in U'$ satisfying these local identities.
\end{supplem}
\begin{proof}
The map $C'\to L^\vee$ defined by the pairing annihilates
$R+fU$ in the sense that every functional in its image vanishes
on this sum. The map $U\to (R+fU)/R$ is onto with kernel
$f^{-1}R$. Hence
\[
 \dim C'-\dim U'\le
 \dim L-\dim R-\dim U+\dim f^{-1}R .
\]
This proves the inequality. The scalar $z_*$ acts by
$\lambda\ne1$ on $W$, so $W^\Gamma=0$ and its coboundaries have
dimension $n$. The dual coboundaries have dimension at most $n$.
Thus $\dim U>n$ suffices. Finally $B(x_c,f'b)=0$ by the definition
of $U'$, even if $c$ does not belong to $C$. Reciprocity gives
$B_q(c,b)=0$, and substitution gives the assertion without dividing
by $a$.
\end{proof}

In particular we may take $R$ to be the local coboundaries for
a pairing obtained by applying local invariants to cup products.
Indeed, for the equivariant evaluation pairing and a dual cocycle
$b$, set $a(g)=\langle x,b(g)\rangle$. Then
\[
 (da)(g,h)=g a(h)-a(gh)+a(g)
          =\langle gx-x,g b(h)\rangle .
\]
Thus the cup of a coboundary with $b$ is exact. The calculation
commutes with reduction and scalar extension, so the vanishing
persists for pairings obtained by compatible finite reductions
and clearing denominators. No assertion about the full radical
after specialization is needed.

It even suffices to have a bilinear pairing on $X_0\times f'C'$,
where $X_0$ is the span of $R$, $fC$ and the old localizations
$x_c$ of all the enlarged spaces under consideration. Indeed,
choose projections onto $X_0$ and $f'C'$ and compose the pairing
with them. All specified evaluations are unchanged. Equivalently
one can replace $L$ by $L\cap X_0$, which leaves $U$ unchanged,
preserves every $x_c$ and only weakens the dimension requirement.
The pairing on $X_0$ must respect all linear relations among
these localizations, including relations across different
enlargements. A separate choice of dual class for each new prime
would not justify choosing that prime by Lemma~\ref{slopedrop09}.

For example, suppose $L=\bigoplus_{v\in S}L_v$ and
$2\dim L_v\le(2+d_v)n$ with $\sum_v d_v=2r$. Then
$\dim L\le(|S|+r)n$, so it suffices to establish the single count
\[
 \dim C'-\dim f^{-1}R\ge (|S|+r)n-\dim R .
\]
This formulation counts cocycles before quotienting by coboundaries.
It separates the global count and the local pairing formula from the
linear algebra. The rank-one argument in Theorem~\ref{sxdsel09}
uses the bound \eqref{sxdbal09} in its own setting.

\begin{supplem}[Two ways to obtain the count]\label{dualcount09}
In Lemma~\ref{dualbound09} suppose $S$ is nonempty, and $R$ is
the sum of the local coboundary spaces at the places of $S$.
Write $C_0=f^{-1}R$. For $v\in S$ let $\Gamma_v$ be the local
subgroup and $a_v=\dim W^{\Gamma_v}$. Then
$\dim R=|S|n-\sum_v a_v$. The required count holds with equality
in the form
\[
             \dim C'-\dim C_0=rn+\sum_{v\in S}a_v
\]
in either of the following situations.
\begin{enumerate}
\item $C'$ and the space of $W$-valued symbols on
$Y=\coprod_{v\in S}\Gamma/\Gamma_v$ whose associated cocycles
belong to $C$ are the kernels of $D$ and $D^t$, respectively,
where $D$ has $(r+1)n$ more columns than rows.
\item $\kappa$ is finite of odd characteristic $p$, the field is
totally imaginary of degree $2r$, $S$ consists of the finite places
of a level as in \eqref{gwfin9}, and $C,C'$ are the full continuous
cocycle spaces there for $W$ and its Tate dual.
\end{enumerate}
\end{supplem}
\begin{proof}
The formula for $R$ is rank-nullity for each local coboundary map.
For the first assertion fix $z\in Y$ and let $y_v$ be the identity
coset. A symbol as in Lemma~\ref{slope09} gives the cocycle
$g\mapsto b(z,gz)$. Changing $z$ adds a coboundary, so membership
in $C$ is independent of $z$. Consider tuples
\[
 (c,(x_v)_v),\qquad c\in C,\quad x_v\in W,\quad
 c(g)=gx_v-x_v\quad(g\in\Gamma_v).
\]
Projection onto $C_0$ has kernel of dimension $\sum_v a_v$.
Equivalently the tuples are a symbol and one vector of $W$.
Indeed put $P(gy_v)=c(g)-gx_v$, well defined by the local equations.
Then $P(gy)=c(g)+gP(y)$, so $b(y,w)=P(w)-P(y)$ is equivariant.
Conversely recover $P(y)=P(z)+b(z,y)$ from $b$ and the free vector
$P(z)$. Take $x_v=-P(y_v)$ and $c(g)=P(gz)-gP(z)$.
Equivariance and additivity give $P(gy)=c(g)+gP(y)$, hence the
cocycle and local equations, and $c$ belongs to $C$ since it differs
from $b(z,gz)$ by a coboundary. These constructions are inverse.
The symbol space therefore has dimension
$\dim C_0+\sum_v a_v-n$. Subtracting the two kernel dimensions
cancels the common matrix rank and gives the result.

For the second assertion take the zero local condition on classes
in \eqref{gwfin9}. Its orthogonal is unrestricted. Multiplying the
two class counts by the respective coboundary orders
$|W|/h^0(W)$ and $|W|/h^0(W^*)$ cancels the global invariants.
Each complex place contributes $|W|^{-1}$ to the primal-to-dual
ratio. Thus
\[
              |C'|/|C_0|=|W|^r\prod_{v\in S}|W^{\Gamma_v}|.
\]
Here the additive Tate dual identifies with the linear Tate dual
by composing linear forms with the finite field trace. Indeed the
trace polynomial is nonzero of degree less than $|\kappa|$, so
the trace pairing is nondegenerate by multiplication by any nonzero
element. Taking logarithms to base $|\kappa|$ proves the formula.
\end{proof}

A common matrix and its transpose retain the same rank as one
another under every field specialization. To use the first argument
after specialization, the specialized kernels must still describe
the two spaces. Equality of their dimensions at a single point
does not establish this compatibility. The finite count by itself
also makes no assertion about an infinite coefficient field.

\begin{supplem}[Specializing the difference of dimensions]\label{stablecount09}
Let $\Lambda$ be a commutative profinite $\Z_p$-algebra with a
decreasing countable basis of open ideals $I_j$. On finite continuous
$\Lambda$-modules $P$ consider two functors $\mathcal D,\mathcal S$
given by kernels of fixed finite matrices over $\Lambda$. Write
$P^*=\operatorname{Hom}(P,\Q_p/\Z_p)$ with the transposed scalar
action $(a\ell)(x)=\ell(ax)$. Suppose for every such $P$
\[
             |\mathcal D(P^*)|=|P|^e|\mathcal S(P)|,\qquad e\ge0
\]
with $e$ an integer. Then for every ring map $\Lambda\to k$ to
a field, the two matrix kernels over $k$ satisfy
$\dim_k\mathcal D(k)-\dim_k\mathcal S(k)=e$.
\end{supplem}
\begin{proof}
Let $D$ defining $\mathcal D$ have $m$ rows and $l$ columns.
The dual of the cokernel of $D^t:P^m\to P^l$ is the kernel of
$D$ on $(P^*)^l$. A finite abelian $p$-group has the same order as
its dual, by cyclic decomposition. Computing the order of the image
of $D^t$ gives
\[
 |\ker(D^t:P^m\to P^l)|\,|P|^l
             =|\mathcal S(P)|\,|P|^{m+e}.
\]
Both sides count maps into $P$ from finitely presented modules.
Indeed a matrix kernel is represented by the cokernel of the
transpose on free modules, and a factor $|P|^a$ adds a free summand
of rank $a$ to the representing module.

Call the resulting modules $M_1,M_2$. For every $P$, induction on
its order gives equality of the numbers of surjections onto $P$:
subtract the surjection counts onto all proper submodules from
the total map counts. The reductions $M_i/I_jM_i$ are finite.
Taking each in turn as target therefore gives mutual surjections
of the two reductions, hence isomorphisms. These isomorphisms
can be chosen compatibly. A choice at any larger index induces
choices at all smaller indices, and the closed compatibility
conditions on the product of the finite isomorphism sets have
the finite intersection property. Each $M_i$ is its inverse limit,
since the relation image in the finite free cover is compact and
closed and the images of $I_j$ times that cover form a neighborhood
basis of zero. Thus $M_1\simeq M_2$. Applying $\operatorname{Hom}_\Lambda(-,k)$
gives $\dim\ker D^t+l=\dim\mathcal S(k)+m+e$ over $k$.
Rank-nullity for $D$ and $D^t$ proves the result.
\end{proof}

In Lemma~\ref{dualcount09} take $\mathcal D$ for the dual cocycles
and $\mathcal S$ for the original symbols. The required exponent
is $(r+1)n$. Indeed, at an ordinary finite level as there, with
finite coefficient module $P$ and original representation on $P^n$,
the zero local condition in \eqref{gwfin9} gives the ratio of dual
cocycles to locally split cocycles as
$|P|^{rn}\prod_v |(P^n)^{\Gamma_v}|$. The tuple bijection in
Lemma~\ref{dualcount09} gives the ratio of symbols to locally split
cocycles as $\prod_v |(P^n)^{\Gamma_v}|/|P|^n$. Here the representation
on $(P^*)^n$ must include the inverse transpose and the cyclotomic
twist. The finite counts must hold for the same two functors at
every precision.

Suppose the finite kernel descriptions are natural
and the objects are continuous cocycles or symbols on compact
domains with finitely many local representatives. Let $\Lambda\to B$
be continuous with $B$ a complete separated local domain in its
maximal ideal topology. Modulo any power of that ideal the scalar
image is finite by compactness. Each reduced object has finite image
in the discrete target and hence takes values in a finite
$\Lambda$-submodule, as does every finite tuple of coordinates.
Thus the descriptions extend by unions, then by inverse limits to
$B$, since continuity and the defining identities are tested on
all reductions. Over $\operatorname{Frac}B$ they describe precisely
the objects made integral and continuous by one common nonzero
denominator, by clearing denominators on the matrix side as well.
This gives the count for these bounded objects without requiring
a square presentation. The existence of the natural finite
presentations and the transport of the finite counts to the level
in question are still needed.

\subsection{Two applications of the annihilator}\label{double9}
\sectionopening{In this subsection, we show that occurrence of a system of eigenvalues transfers from a complex $Y$ to a second complex $Z$ at every characteristic-zero point of $B$, provided occurrence on $Y$ implies occurrence on $Z$ at field points and every jet of $B$ at $b_0$ factors compatibly through the given maps to Artin rings on $Y$ (Theorem~\ref{twochart9}); a variant replaces the jets by a dense set of points of occurrence.}

We can now separate the algebra of support from
the construction of the complexes. Use $A,Y,T,t$
and $I_\alpha$ as in Proposition~\ref{uniformrad9},
with all its hypotheses on ranks, commutation and
the defining matrix coefficients. Take a second complex
$Z$ over a $\Z_p$-algebra $U$, with operators
$S_i$ indexed by the same $I$ and satisfying the
analogous two rank identities for powers of $p$.
Require commutation on degree $j$ cohomology at
all characteristic-zero field points. Let
\[
           U\xrightarrow{\gamma}A,\qquad
           U\xrightarrow{\psi}B,\qquad
           y=(y_i)_{i\in I}\in B^I ,
\]
where $B,b_0,C$ are as in \S\ref{jetsep9}. A
character occurs in degree $j$ over a field if
there is a nonzero simultaneous eigenclass with
those values.

\begin{thm}\label{twochart9}
Assume the following two comparisons.
\begin{enumerate}
\item For every characteristic-zero field point
$x:A\to L$, occurrence of $x(t)$ on $Y_L$
implies occurrence of $x(t)$ on $Z_L$ at
$x\gamma$.
\item For every jet $f:B\to R$ at $b_0$ there
exist $\alpha$ and $g:A\to R$ such that
\begin{equation}\label{jetn9}
       g(I_\alpha)=0,\qquad
       g\gamma=f\psi,\qquad g(t_i)=f(y_i)\quad(i\in I).
\end{equation}
It suffices to impose this for the jets of
Lemma~\ref{separate9}.
\end{enumerate}
Then for every $b:B\to L$ to a characteristic-zero
field, $b(y)$ occurs in degree $j$ on $Z_L$ at
$b\psi$.
\end{thm}

\begin{proof}
If not, Proposition~\ref{spreadprop9} applied
to $Z$ at $b\psi$ gives a polynomial $Q$ over $U$ such that
$Q(S)$ annihilates the indicated cohomology after
every scalar extension and
$b(\psi(Q)(y))\ne0$. Put
\[
                  r=\gamma(Q)(t),\qquad r_B=\psi(Q)(y).
\]
Whenever $x(t)$ occurs on $Y_L$ as in the first
comparison, apply the annihilator to a nonzero
eigenclass on $Z_L$ to obtain $x(r)=0$. Thus
Proposition~\ref{uniformrad9}, which used the
second application of Proposition~\ref{spreadprop9}
on $Y$, gives $(pr)^k\in I_*$ for one $k$.
For any of the required jets choose $g$ as
in \eqref{jetn9}. Then
\[
                f((p r_B)^k)=g((p r)^k)=0 .
\]
By Lemma~\ref{separate9} the element $(p r_B)^k$
is zero in $B$, contradicting its nonzero value
at $b$.
\end{proof}

For the first comparison it suffices to have a Hecke-equivariant
injection $H^j(Y_L)\hookrightarrow H^j(Z_L)$ on each characteristic-zero
field fiber, with $Z_L$ taken at $x\gamma$. For example a
chain homotopy equivalence between $Y[1/p]$ and
$(Z\otimes_{U,\gamma} A)[1/p]$ intertwining the
operators up to homotopy gives such a comparison,
since the homotopy identities survive tensoring
with any such field. An isomorphism just on
cohomology over $A[1/p]$ need not do so. For
example take $U=A=\Z_p[[X]]$, $\gamma$ the
identity and the complex
$A\xrightarrow{X}A\to A/(X)$ in degrees zero
through two, with the quotient as second map.
It is exact, including after inverting $p$,
but has nonzero zeroth cohomology at $X=0$ in
$\Q_p$.

The actions of identity and zero agree
on the original cohomology and differ there.
No integral isomorphism is required in the theorem. In the second,
$g$ itself need not carry a normalized matrix
coefficient. It need only kill the intersection
ideal for one collection, which can vary with
the jet. For example the collections can be
indexed by a fixed residue kernel and an order
$m$ to which a specified weight coordinate
vanishes. When $U$ is as in Lemma~\ref{seriesext9},
$\psi$ takes the variables to the maximal ideal
of $B$ and $b_0$ takes this ideal to elements of
strictly positive valuation, one can check the
middle equality in \eqref{jetn9} on the coefficient
ring and just those variables, provided the stated
scalar condition holds. This still requires
equality on the \emph{whole jet}.

The same theorem holds with the bounded moments above in place
of \eqref{coeff9} on the defining maps for $Y$. Indeed the proof
uses these maps only through \eqref{rad9}. The compatibility of
the jets in \eqref{jetn9} is still required.

There is a useful variant without maps to Artin rings.
In the notation of the theorem suppose only that
$Z$ and $B,\psi,y$ are given, and the field points
$b$ of $B$ where occurrence holds are dense in the
sense that the intersection of their kernels is
zero. Then occurrence holds at every characteristic-zero
field point. Indeed the first application of
Proposition~\ref{spreadprop9} alone would give
a nonzero $r_B$ vanishing at all those points.

Neither version produces the jets or the dense
set. In the application to \eqref{geopoly9} a
further comparison to classical cohomology is
required if the complex on which these arguments
produce a class contains locally analytic
coefficients.

\section{Detecting a classical class from a product of reductions}\label{discrete9}
\sectionopening{In this section, we prove that for a complex of free modules over a discrete valuation ring with finitely generated homology in two adjacent degrees, an ordered polynomial annihilating its homology in characteristic zero gives, after multiplication by a power of $q$, a chain homotopy \eqref{dvrhom9} on the integral complex (Proposition~\ref{discnull9}), so that support on a specialized product of reductions \eqref{prodred9} implies support in characteristic zero (Corollary~\ref{prodclass9}). We apply this to complexes built from flags to obtain automorphic matches from support on such products (Theorem~\ref{prodmatch9}).}

A complex constructed from reductions of one
integral object at fixed level admits a converse
criterion. We first prove a version that applies
also to chain modules of infinite rank. Here we
use homological grading, with $\partial_k:C_k\to
C_{k-1}$, so its cochain degree is $-k$.

\begin{prop}\label{discnull9}
Let $\mathcal O$ be a discrete valuation ring
with fraction field $K$, and let $q\ne0$ be
in its maximal ideal. Let $C_\bullet$ be a
complex of free $\mathcal O$-modules with
chain endomorphisms $T_i$ (commuting with the
differential), and assume $H_k(C)$
and $H_{k-1}(C)$ are finitely generated.
Suppose that for some field extension $L/K$
and scalars $\lambda_i\in L$ an ordered polynomial
over $L$ annihilates $H_k(C_L)$ with nonzero
value at $\lambda$. Then there is an ordered
polynomial $P$ over $\mathcal O$ with
$P(\lambda)\ne0$, an integer $m\ge0$ and
$\mathcal O$-linear maps $h_k:C_k\to C_{k+1}$,
$h_{k-1}:C_{k-1}\to C_k$ satisfying
\begin{equation}\label{dvrhom9}
          q^m P(T)|_{C_k}
            =\partial_{k+1}h_k+h_{k-1}\partial_k .
\end{equation}
In particular the hypothesis on the polynomial
holds if the operators act commutatively on
$H_k(C_L)$ and the common eigenvalues $\lambda$
are absent.
\end{prop}

\begin{proof}
Scalar extension to $K$ is localization and hence
exact. Extension to $L$ then preserves homology
as well. The coefficient descent in the proof
of Proposition~\ref{spreadprop9} gives an integral
$P$ with $P(\lambda)\ne0$ killing $H_k(C_K)$.
It also proves the last assertion since
$H_k(C_L)$ is finite dimensional. Thus $P(T)$
sends $H_k(C)$ into its torsion. Choose $a,b$
such that $q^a,q^b$ kill the torsion in the
two given homology groups respectively. Indeed
the torsion submodules are finitely generated
over the Noetherian ring $\mathcal O$, and
each generator is killed by a power of $q$.
Write $U=q^aP(T)$.

We use the cycles $Z_i$ and boundaries $B_i$.
Every submodule of a free module over $\mathcal O$
is free. For arbitrary rank, well order the
basis and filter by initial segments. In the
induced filtration of a submodule, successive
quotients are ideals in $\mathcal O$ by projection
on the new coordinate. Lift a generator of each
nonzero such ideal. The lifts are independent by
their largest coordinates and span by induction
on the filtration, which is a union at limits
because supports are finite. A finitely generated
torsion-free module is free as well, by embedding
it into a finite-dimensional $K$-vector space
and clearing common denominators of generators.

Let $B_{k-1}^{\rm sat}$ be the preimage in
$Z_{k-1}$ of the torsion in $H_{k-1}(C)$.
The surjection $C_{k-1}\to B_{k-2}$ splits by
freeness of its image. The quotient
$Z_{k-1}/B_{k-1}^{\rm sat}$ is free by the
preceding argument. Thus $B_{k-1}^{\rm sat}$
is a direct summand of $C_{k-1}$. Project onto
it and multiply by $q^b$, landing in $B_{k-1}$.
Lift this map along $\partial_k$ to
$\sigma:C_{k-1}\to C_k$ by freeness of the
source. In particular $\partial_k\sigma$
equals $q^b$ on $B_{k-1}$. The image of
$q^b-\sigma\partial_k$ consists of cycles,
so $U(q^b-\sigma\partial_k)$ lands in boundaries.
Lift the last map through $\partial_{k+1}$ to
obtain $h_k$. With $h_{k-1}=U\sigma$ and
$m=a+b$ this is \eqref{dvrhom9}.
\end{proof}

For a collection of $\mathcal O$-algebras $A_\lambda$
let $\mathcal P=\prod_\lambda A_\lambda$. Given
$\xi:\mathcal P\to L$ agreeing on diagonal scalars
with the chosen inclusion of $\mathcal O$, form
\begin{equation}\label{prodred9}
        C^\xi_\bullet=
        \left(\prod_\lambda C_\bullet\otimes_{\mathcal O}
                    A_\lambda\right)\otimes_{\mathcal P,\xi}L ,
\end{equation}
where the product is taken after forming the
individual tensor products. Use componentwise
Hecke operators, which are chain endomorphisms. Call a prescribed list of values
\emph{in the support} on an $L$-space if no
ordered polynomial over $L$ with nonzero prescribed
value annihilates that space. This condition is
implied by a common eigenvector and, for commuting
operators on a finite-dimensional space, is
equivalent to its existence by
Proposition~\ref{spreadprop9} and the first part
of its proof.

\begin{cor}\label{prodclass9}
Under the finiteness and freeness assumptions of
Proposition~\ref{discnull9}, support in degree
$k$ on \eqref{prodred9} implies support on
$H_k(C_L)$.
\end{cor}
\begin{proof}
Otherwise \eqref{dvrhom9} holds with
$P(\lambda)\ne0$. Reduce the identity in each
$A_\lambda$, take the product of the resulting
maps and apply $\xi$. This gives the same identity
on $C^\xi$, since the polynomial contains only
finitely many words and the scalars are diagonal.
Now $q^m$ can be canceled, so the resulting
polynomial contradicts support.
\end{proof}

\noindent\textbf{The diagonal comparison.}
In fact under the same assumptions the natural map
\[
       H_k(C_L)\longrightarrow H_k(C^\xi)
\]
is an isomorphism compatible with every chain endomorphism over
$\mathcal O$. On chains it sends $z\otimes l$ to
$(z\otimes1)_\lambda\otimes l$, which is well defined by the
condition on diagonal scalars. No flatness of $\xi$ is needed.

\begin{proof}
Let $D$ be $H_k(C)$ modulo torsion, viewed as a complex concentrated
in degree $k$. This module is finite free. Lift a basis to cycles
to obtain a chain map $i:D\to C$. The projection $Z_k\to D$
extends to a chain map $r:C\to D$ by choosing a complement to
$Z_k$ in $C_k$, possible since $B_{k-1}$ is free. It vanishes
on boundaries and $ri=1_D$.

The endomorphism $1-ir$ sends homology in degree $k$ into torsion.
Indeed, with $a,b,\sigma$ as in the proof of
Proposition~\ref{discnull9}, the map
\[
          q^a(1-ir)(q^b-\sigma\partial_k)
\]
takes values in $B_k$. Lifting it along $\partial_{k+1}$ gives
a map $h_k$ with
\[
 q^{a+b}(1-ir)|_{C_k}
    =\partial_{k+1}h_k+q^a(1-ir)\sigma\partial_k .
\]
This identity and $ri=1_D$ persist under both constructions
$C\mapsto C_L$ and $C\mapsto C^\xi$, which preserve sums and
compositions of maps. Since $q$ survives, $i$ and $r$ induce
mutually inverse maps on degree-$k$ homology in each construction.
For $D$ the diagonal map is an isomorphism already on chains,
since a finite basis identifies the product before specialization
with $\mathcal P^{\rk D}$. Naturality with respect to $i$ now
proves the assertion for $C$. The diagonal map itself commutes
with the operators, irrespective of the choices of lifts and
complement.
\end{proof}

One may, for instance, take $A_\lambda$ to be
reductions of $\mathcal O$ modulo powers of the
uniformizer going to infinity along an ultrafilter
when the residue field is finite and $\mathcal O$
complete. At each fixed precision choose the unique
class attained on a member of the ultrafilter.
The classes are compatible by uniqueness, and
their limit defines a ring homomorphism to
$\mathcal O$ by compatibility with addition and
multiplication. Compose it with $\mathcal O\to L$.
No cohomology of a single torsion complex is
being tensored with $L$.

Support also passes through finite filtrations
and cones in the following sense. In an equivariant
exact sequence $M'\to M\to M''$, if a list is in
the support of $M$ it is in the support of at
least one of $M',M''$. Otherwise multiply the
two annihilators with the one for $M''$ on the
right. The assertion follows by exactness,
without commutativity of the operators. This
applies to long exact sequences, including those
for mapping cones. For the product and scalar
extension step it suffices that the original
sequences of complexes be split on modules in
each degree, since products and tensor product
then preserve exactness. The splittings need
not commute with the operators. Mapping cones
have this property. Finally in a Hecke-equivariant
retract support passes from the retract to the
larger space, by restricting annihilators.

\subsection{Flags and fixed integral coefficients}\label{flagchains9}
\sectionopening{In this subsection, we define two complexes of coinvariants, built from ordered lists of pairs of elements of $\GL_n(E)$ and flags of subspaces of $E^n$, with free integral terms compatible with base change, and prove that support of the coefficients \eqref{chainpoly9} of the characteristic polynomials of $R$ on the homology of a product of their reductions gives an automorphic match over $E=JF'$ (Theorem~\ref{prodmatch9}).}

Let $E,S,G_n$ be as in \S\ref{classicalmatch9},
with $S$ the places over $p$. Write $\Gamma=G_n(E)$,
$G_f=G_n(\A_{E,f})$, and $G_p=\prod_{v\mid p}G_n(E_v)$.
At an arbitrary subset of $S$ apply the inverse
transpose automorphism, and use the identity at
all other places. Write $\alpha$ for this involution
of $G_f$. It preserves all the principal levels
considered above. Let $J=J_p K^S$, with $J_p$
compact open in $G_p$ and $K^S$ the full integral
group off $S$.

Let $\mathcal O$ be the integers of a finite
extension of $\Q_p$, and let $V$ be finite free
over $\mathcal O$ with a continuous representation
$\rho$ of $J_p$, extended trivially to $K^S$.
Suppose after extension to $\overline{\Q}_p$ it
is given on a sufficiently small open subgroup
by an algebraic representation of
$(\Res_{E/\Q}G_n)_{\overline{\Q}_p}$, evaluated
on $G_p$. We allow $J_p$ to couple several places.
For an $\mathcal O$-algebra $R$ put
\[
 \mathcal M_R=\left\{f:G_f\to V_R :
 f(gk)=\rho(k)^{-1}f(g),\ k\in J,\
       \#(\operatorname{supp}(f)/J)<\infty\right\}.
\]
Take the rational action
$(\gamma f)(g)=f(\alpha(\gamma)^{-1}g)$.
As a module this is a direct sum of copies of
$V_R$ indexed by $G_f/J$. It therefore commutes
with any change of $R$ from $\mathcal O$.
Over each finite residue ring these are exactly
compactly supported equivariant locally constant
functions, since the reduced representation has
open kernel. Over $\mathcal O$ the definition
allows the full given action of $J_p$.

For $v\notin S$ use the chain operator
\begin{equation}\label{inversehecke9}
     \mathcal T_{v,i} f(g)=
       (-1)^i q_v^{\binom i2}
           \sum_h f(gh),\qquad
     h\in K_{n,v}^0
       \operatorname{diag}(\varpi_v^{-1}1_i,1_{n-i})
                         K_{n,v}^0/K_{n,v}^0 ,
\end{equation}
where $1\le i\le n$, $K_{n,v}^0=G_n(\mathcal O_v)$,
and we use any representatives. The sum is finite
and independent of representatives. It preserves
the equivariance at $v$ by permutation of cosets
and commutes with the remaining level and rational
actions. These operators commute with one another
by the same transpose argument as in
\S\ref{classicalmatch9}.

For the algebraicity condition it is enough to
have matrix entries given on a small subgroup by
polynomials in entries and inverse determinants
formed using continuous field embeddings of the
$E_v$ into $\overline{\Q}_p$, $v\mid p$. Indeed,
after scalar extension, the product of the
restrictions of scalars splits into those
embedding factors. This follows by factoring the
separable minimal polynomials of field generators.
The open subgroup is Zariski dense, as one sees
in rational matrix coordinates by testing a
polynomial on a product of infinite open balls
and using the one-variable root bound successively.
Thus the multiplication law holds for the
extended matrices on the whole group by density
on the product, and the identity and inverse
laws follow. One can also allow continuous
unital ring maps $\A_{E,f}\to\overline{\Q}_p$
in this description. The finite partial sums of
local idempotents tend to one, so exactly one
local idempotent maps to one. This gives a field
embedding at a single place. Only a place over
$p$ can occur by continuity applied to powers of
its rational residue prime.

Let $\mathcal V$ be the set of pairs $(g,\mathcal F)$
with $g\in\Gamma$ and $\mathcal F$ a possibly
empty flag of subspaces of $E^n$. The action of
$\Gamma$ is by left multiplication and transport
of subspaces. In particular it is free. In
$D_\bullet$ take the free abelian groups on
nonempty ordered lists of such vertices, allowing
repetitions, with a list of length $k+1$ in
degree $k$ and alternating deletion boundary,
zero in degree zero. Let $D_\bullet^\partial$
be the subcomplex spanned by lists whose flags
have a common nonzero proper subspace, and
$D_\bullet^{\rm rel}$ the quotient. We use the two
complexes
\[
 C_\bullet^{\rm all}(R)=(D_\bullet\otimes_\Z\mathcal M_R)_\Gamma,
 \qquad
 C_\bullet^{\rm rel}(R)=
      (D_\bullet^{\rm rel}\otimes_\Z\mathcal M_R)_\Gamma
\]
with diagonal coinvariants and Hecke action on
the second factor. Each term is a direct sum of
copies of $\mathcal M_R$ by freeness on lists.
The copies are indexed by orbits of the corresponding
lists, since the quotient discards a subset of
the basis permuted by the group. The sequence
with subcomplex $D_\bullet^\partial$ stays exact
after tensoring and taking coinvariants, by the
same degreewise splitting. In particular these
complexes have free integral terms and agree
termwise with their base changes.

\begin{thm}\label{prodmatch9}
Take $n=N$, $L=\overline{\Q}_p$ and a field
$E=JF'$ as in Corollary~\ref{classicalcriterion9},
using $J$ in that field expression in its earlier
sense. Use either of the two complexes just
defined with coefficients over $\mathcal O$
and any level as above. If on a product
\eqref{prodred9} the list
\begin{equation}\label{chainpoly9}
       \lambda_{v,i}=[X^i]\det(1-XR(\Phi_v)),
       \qquad v\nmid p,\qquad 1\le i\le N ,
\end{equation}
is in the support of the homology in some
degree for \eqref{inversehecke9}, there is an
automorphic match over $E$.
\end{thm}

\begin{proof}
First shrink $J$ to a principal level $K$ deep
enough that the algebraic representation gives
$\rho$ on it, and that all the arithmetic
stabilizers at this level are torsion free, as
in \S\ref{fullcoh9}. The inclusion of functions
at $J$ into those at $K$ admits a reverse map
\[
             f(g)\longmapsto
                \sum_{k\in J/K} \rho(k) f(gk).
\]
Replacing $k$ by $ku$, $u\in K$, leaves the
summand unchanged, and replacing $g$ by $gh$,
$h\in J$, multiplies the sum by $\rho(h)^{-1}$.
Taking representatives supported over $p$, we
see that these maps commute with rational and Hecke
actions and their composite at $J$ is $[J:K]$.
They induce maps on both chain complexes, on
every reduction and on the product. After
applying $\xi$ divide by $[J:K]$ to get a
retraction even when $p$ divides the index.
We may thus work at $K$. In particular the level
may be shrunk after fixing a list in the support.

For each standard parabolic $P$, including the
whole group, consider the homology of $P(E)$
with coefficients $\mathcal M_{\mathcal O}$ at
the new level. It is finitely generated in each
degree. Indeed $\alpha^{-1}$ on the argument
identifies the orbits on $G_f/K$ with the usual
orbits, since $\alpha(K)=K$. They are finite
in number by \S\ref{fullcoh9}. Each orbit
module is induced from its fiber $V$ with
the action of its arithmetic stabilizer.
Explicitly a vector supported on one coset
is specified by its value there, and translation
gives exactly one such copy for each coset
in the orbit. For a group $H$, subgroup $H'$
and $H'$-module $V$, the coinvariants of a
free resolution tensored with the induced
module are the $H'$-coinvariants of the
restriction of that resolution tensored with
$V$, by moving each translate onto the resolution
factor. The restricted resolution is still free.
This reduces the assertion to finite generation
for each stabilizer acting on a finite module.
It follows from the finite CW resolutions used
in \S\ref{fullcoh9} and the Noetherian property
of $\mathcal O$.

We give the reduction of both chain complexes
to this calculation, retaining the Hecke action.
The augmented complex of all lists is contractible
by prefixing any fixed vertex, since the extra
terms in the two deletion sums cancel. Thus
$C_\bullet^{\rm all}$ computes the homology of
$\Gamma$. For $D_\bullet^\partial$ resolve its
lists by also choosing an increasing chain of
$r+1$ common nonzero proper subspaces. Use
the alternating deletion of a subspace as
the second differential, with the sign $(-1)^k$
in list degree $k$ for the total complex.
For each list the augmented horizontal row is
exact. It is the simplex on its nonempty set of
common proper subspaces, ordered by dimension,
and one contracts by adjoining the smallest
of these subspaces at the beginning when it is
not already present and by zero otherwise.
This contraction is equivariant and commutes
with action on the coefficients. It gives row
exactness even after tensoring and taking
coinvariants.

In each column the possible dimension sequences
give finitely many $\Gamma$-orbits of the extra
flags, since an adapted basis carries a flag to
the standard one. Fix that representative and
take coinvariants by its stabilizer $P(E)$.
We get all lists whose vertices have flags
containing the fixed extra flag. This is a free
resolution for $P(E)$ by the same prefix
contraction, since there are such vertices
and the first coordinate of a vertex has free
action. Hence column homology is a finite sum
of the stated parabolic group homologies. All
identifications commute with \eqref{inversehecke9}
because that operator acts on the coefficient
factor alone.

The double complex lies in the first quadrant
with at most $n-1$ columns. Filtering its total
complex in the two directions therefore identifies
its homology on the one hand with that for the
boundary lists, and on the other with a finite
filtration of subquotients of the parabolic
homologies, by the first quadrant argument of
\cite[\S5, pp.~34--37]{GrpNotes} with arrows
reversed. When $n=1$ the boundary is empty.
The long exact sequence of the relative complex
now proves finite generation in each degree of
both integral complexes. Over $L$ the same proof
and the support observation after
Corollary~\ref{prodclass9} show that support
in either complex implies support in some
$H_s(P(E),\mathcal M_L)$. In particular,
Corollary~\ref{prodclass9} applied at the fixed
integral level gives such a parabolic and degree
from the hypothesis of the theorem.

Transport scalars by $\iota:L\to\C$ and take
the complex linear dual. The dual of group
homology is group cohomology with dual coefficients,
as seen by applying Hom to the resolution with
coinvariants. Linear duality over a field is
exact by splitting, and the dual coefficient
module is now the space of \emph{all} equivariant
functions
\[
        h(gk)=\rho^\vee(k)^{-1}h(g),\qquad k\in K ,
\]
with values in the dual space, by the pairing
$\sum_{gK}\langle f(g),h(g)\rangle$.
The transpose of \eqref{inversehecke9} is
\[
                     (-1)^i q_v^{\binom i2}T_{n,i,v}
\]
on this space. Indeed pairs of cosets $(x,y)$
with $y$ obtained from $x$ by the inverse
double coset at $v$ are precisely the reversed
pairs for the positive double coset. Other local
coordinates can be kept fixed when grouping the
sum at $v$, so the coefficient pairing contributes
no action. Every neighbor is counted once in
each direction.

Write $\rho_{\rm alg}$ for the algebraic extension
at the smaller level and put
$W=\iota(\rho_{\rm alg}^{\vee}\circ\alpha_p)$,
where $\alpha_p$ acts on the $p$-components.
This is an algebraic representation of
$(\Res_{E/\Q}G_n)_\C$, since inverse transpose
on any chosen embedding factors is algebraic.
The map
\[
       h\longmapsto
       \big[gK\longmapsto
          \iota\big(\rho_{\rm alg}^{\vee}
                   (\alpha_p(g_p))\big)\,h(\alpha(g))\big]
\]
identifies the dual coefficients with the ones
in \S\ref{classicalmatch9}. The two factors
cancel the right $K$-action by construction.
For rational $\gamma$, substituting $\gamma^{-1}g$
in the expression gives the factor $W(\gamma)^{-1}$
in front of the expression with argument
$\alpha(\gamma)^{-1}\alpha(g)$ in $h$.
This gives exactly the left action used there.
The map is invertible by the inverse matrix and
$\alpha^2=1$, and intertwines every operator in the comparison
because $v\nmid p$.

The homology space was finite dimensional by the
same stabilizer calculation. Dualizing retains
the simultaneous character since a commuting
polynomial annihilates the action if and only
if it annihilates the transpose. Thus
$\mathcal H^s(P,K,W)$ has the system with
\[
       \theta(T_{n,i,v})=(-1)^i q_v^{-\binom i2}
                         \iota(\lambda_{v,i}).
\]
This is \eqref{geopoly9}. Apply
Corollary~\ref{classicalcriterion9}.
\end{proof}

\noindent\textbf{Separate moments on products.}
Fix the field, degree, coefficient representation and level in
Theorem~\ref{prodmatch9}. Choose once a smaller principal level
$K$ as in its proof and let $d$ be the dimension of degree-$k$
homology over $L$ there, for the chosen complex. Assume $d>0$.
For each combination
\[
    H=\sum_{h=1}^r b_h(\mathcal T_{v_h,i_h}-\lambda_{v_h,i_h}1),
     \qquad 0\le r\le d,\qquad b_h\in\{0,\ldots,d\},
\]
suppose that on degree-$k$ homology of a product
\eqref{prodred9} at the original level there are a vector $z$
and a linear functional $\ell$ with
\[
               \ell(z)=1,\qquad \ell(H^a z)=0
                          \quad(1\le a\le d).
\]
The product, its specialization to $L$, the vector and the
functional may all depend on $H$. Then the conclusion of
Theorem~\ref{prodmatch9} holds.

\begin{proof}
The retraction in that proof transports these identities to the
smaller level: apply the inclusion to $z$ and precompose $\ell$
with the retraction. The diagonal comparison applies there by
freeness and finite generation in the two adjacent degrees.
Consequently each set of moments holds on the same
$d$-dimensional characteristic-zero homology space. For each $H$,
apply $\ell$ to its characteristic polynomial evaluated at $H$
on $z$. Cayley--Hamilton and the moment identities give zero
constant term. Thus every such $H$ is singular. The determinant
argument of \S\ref{classicalmatch9} over $L$ supplies a simultaneous
eigenvector for the prescribed values. The parabolic comparison
and duality in the proof of Theorem~\ref{prodmatch9} finish the
argument. No uniformity in the products is used beyond their
coming from the same integral complex before specialization.
\end{proof}

\section{Changing the coefficient ring and removing auxiliary primes}\label{strip9}
\sectionopening{In this section, we give two further reductions to Theorem~\ref{prodmatch9}: specialization from a complete Noetherian local family ring to a point through products of reductions of one valuation ring (Proposition~\ref{famprod9}), and removal of moving auxiliary places at which the specialized tame parameter is zero (Proposition~\ref{chartzero9} and Corollary~\ref{removeaux9}).}

\subsection{From a family to reductions of one valuation ring}\label{famspec9}
\sectionopening{In this subsection, we take a complete Noetherian local $\Z_p$-algebra $B$, a point $b$ of $B$ in $\ol\Q_p$ and an ultrafilter on the precisions, and prove that specializing at $b$ a product of modules over the quotients $B/\mathfrak m^{n_\lambda}$ agrees with specializing the product of their reductions to quotients of one valuation ring $\mathcal O$ (Proposition~\ref{famprod9}).}

Let $B$ be a complete Noetherian local
$\Z_p$-algebra with maximal ideal $\mathfrak m$,
finite residue field of characteristic $p$, and
let $b:B\to\overline{\Q}_p$ be a $\Z_p$-map
taking $B$ into the valuation ring and
$\mathfrak m$ into its maximal ideal.
Let $\mathcal U$ be an ultrafilter on an index
set $\Lambda$, and take positive integers
$n_\lambda$ tending to infinity along $\mathcal U$.
For example with indices $(j,m)$ one may take
$n_{j,m}=j+1$ and require a condition first for
almost every $m$ at fixed $j$, then for almost
every $j$, using nonprincipal ultrafilters on
the two copies of $\mathbb N$. This defines
an ultrafilter on the product by the rules
for complements and finite intersections.
Write
\[
              B_\lambda=B/\mathfrak m^{n_\lambda},
              \qquad B_*=\prod_\lambda B_\lambda .
\]
There is a map $\ell_B:B_*\to B$ by taking
the ultralimit at each fixed precision. Indeed
$B/\mathfrak m^a$ is finite for all $a$ by
finite generation of the successive quotients
over the finite residue field, and $B$ is
complete and separated.

\begin{prop}\label{famprod9}
The image of $b$ lies in the integers $\mathcal O$
of a finite extension of $\Q_p$. Fix any such
$\mathcal O$, with uniformizer $\pi$, and set
$\mathcal O_\lambda=\mathcal O/(\pi^{n_\lambda})$,
$\mathcal O_*=\prod_\lambda\mathcal O_\lambda$.
Let $L=\overline{\Q}_p$. Via $b$ there are
componentwise maps $B_\lambda\to\mathcal O_\lambda$.
For arbitrary modules $M_\lambda$ over $B_\lambda$
the natural map
\begin{equation}\label{famchange9}
 \left(\prod_\lambda M_\lambda\right)
             \otimes_{B_*,b\ell_B}L
    \longrightarrow
 \left(\prod_\lambda
        (M_\lambda\otimes_{B_\lambda}\mathcal O_\lambda)\right)
             \otimes_{\mathcal O_*,\ell_{\mathcal O}}L
\end{equation}
is an isomorphism. On the right the structure
map to $L$ includes $\mathcal O$ in $L$.
\end{prop}

\begin{proof}
Put $D=b(B)$, a Noetherian local ring with
finite residue field. Every element is integral
over $\Z_p$ since it is algebraic and has
absolute value at most one. Indeed its conjugates
have the same absolute value and the coefficients
of the minimal polynomial are integral. Thus in
$D/pD$ every prime is maximal, because a domain
algebraic over a field is a field by the minimal
polynomial applied to a nonzero element. The
maximal ideal there is nilpotent. In fact every
element of the maximal ideal is nilpotent, since
otherwise inverting it would give a nonzero
ring with a prime ideal contradicting uniqueness
of the prime of $D/pD$. The ideal is finitely
generated, and sufficiently high products of its
nilpotent generators vanish. Consequently $D/pD$
is finite by filtering by powers of this ideal.

Choose finitely many representatives $a_i\in D$
spanning $D/pD$ over $\mathbf F_p$. Successive
subtraction of their digit combinations and
division of the remainder by $p$ gives
$D=\sum_i\Z_p a_i$. Indeed the remainder after
$n$ digits lies in $p^nD$ and has norm at most
$p^{-n}$. Each digit series for a coefficient
converges in $\Z_p$. The limiting linear combination
is already in $D$. The field generated over
$\Q_p$ by the $a_i$ is finite and gives the first
assertion.

The image of $\mathfrak m^n$ is contained in
$\pi^n\mathcal O$, proving existence of the
maps of quotients and compatibility
\[
           \ell_{\mathcal O}\circ
           \left(\prod_\lambda b_\lambda\right)
                                      = b\ell_B
\]
at each precision. It suffices now to compare
products before the last tensor product with
$L$. The ring $\mathcal O$ is finite over $B$
since it is finite over $\Z_p$, so it has a
finite presentation as a $B$-module by
Noetherianity. Here finiteness over $\Z_p$
also follows by enclosing the ring of integers
in a fixed lattice in the finite-dimensional
$\Q_p$-space, by equivalence of norms, and
taking a submodule. Reduce the presentation
modulo $\mathfrak m^{n_\lambda}$. Its cokernel
is $\mathcal O/\mathfrak m^{n_\lambda}\mathcal O$.
To present $\mathcal O_\lambda$, add at most
one relation per generator of $\mathcal O$,
expressing vanishing of its multiple by
$\pi^{n_\lambda}$. These relations are available
by expressing the products in the fixed generator
list. This gives presentations
\[
             B_\lambda^u\longrightarrow B_\lambda^v
                           \longrightarrow\mathcal O_\lambda
                                    \longrightarrow0
\]
of common finite sizes, padding by zero.

Take the product. Right exactness gives a
presentation over $B_*$ by the product matrix.
Tensor either this presentation with
$\prod_\lambda M_\lambda$ or the individual
presentations with $M_\lambda$ before taking
products. The resulting cokernels agree because
the sizes $u,v$ are fixed finite integers, and
images of the product maps are the products of
their images. This proves \eqref{famchange9}
by associativity of tensor products. The
isomorphism is natural in the $M_\lambda$, so
it applies degree by degree to complexes and
their operators.
\end{proof}

The comparison is for a point factored through
the indicated ultralimit. Knowing only the
values of a homomorphism $B_*\to L$ on diagonal
elements does not give this proof. To use the
comparison for a particular family, one also
has to check that the stage construction after
tensoring agrees with the construction at the
specialized parameters. For coset modules,
for the two list complexes of \S\ref{flagchains9}
and for cones this follows from the direct sums
already described. For a quotient by the images
of finitely many specified operators it follows by tensoring
the presentation, with the same indexing set of
relations. These verifications use right exactness,
without a flatness assumption at the point.

\noindent\textbf{Lowering the precision before specialization.}
Let $1\le m_\lambda\le n_\lambda$ tend to infinity along
$\mathcal U$, and write $R_\lambda=\mathcal O/(\pi^{m_\lambda})$,
$R_*=\prod_\lambda R_\lambda$. For arbitrary
$\mathcal O_\lambda$-modules $N_\lambda$ reduction gives
\[
 \left(\prod_\lambda N_\lambda\right)
   \otimes_{\mathcal O_*,\ell_{\mathcal O}} L
 \ \xrightarrow{\ \sim\ }\
 \left(\prod_\lambda N_\lambda/\pi^{m_\lambda}N_\lambda\right)
   \otimes_{R_*,\ell_R} L ,
\]
where $\ell_R$ is the ultralimit followed by inclusion in $L$.
Indeed $\ell_{\mathcal O}$ factors through $\ell_R$ since
both precisions eventually exceed any fixed bound along $\mathcal U$.
The kernel of $\mathcal O_*\to R_*$ is generated by the single
element $u=(\pi^{m_\lambda}\bmod\pi^{n_\lambda})_\lambda$.
The module on the right before tensoring is exactly the quotient
of $\prod_\lambda N_\lambda$ by $u\prod_\lambda N_\lambda$,
by choosing preimages componentwise. Associativity of scalar
extension proves the formula. It is natural for all stage maps,
hence applies to complexes before taking homology. In particular
it requires no bound on the number of module generators.

\subsection{The lattice module at zero tame parameter}\label{tamechart9}
\sectionopening{In this subsection, for $\GL_n$ over a local field of residue characteristic different from $p$, we define the quotient \eqref{chartrel9} of the coset module of $I_d$ attached to a tame parameter $\eta$, and prove that when $q=1$ and $2$ is invertible in the coefficient ring, at $\eta=0$ this quotient is the spherical coset module and the sums of the translation operators descend to the spherical Hecke operators (Proposition~\ref{chartzero9}).}

Let $F$ be a nonarchimedean local field of
residue cardinality $q$, residue characteristic
different from the odd prime $p$, with ring of
integers $\mathfrak o$ and uniformizer $\varpi$.
Put $G=\GL_n(F)$, $K=\GL_n(\mathfrak o)$,
$I$ the upper Iwahori subgroup, and let
$I_d\subset I$ impose in addition that the
diagonal entries be $p^d$-th powers of units,
where $d\ge0$. This is a normal subgroup of
$I$, since the principal units are $p^d$-th
powers by successive lifting with invertible
derivative. The diagonal residues consequently
give the quotient
\[
         I/I_d\simeq
  \left(\mathbf F_q^\times/(\mathbf F_q^\times)^{p^d}\right)^n.
\]
Choose a unit $\tau$ generating the indicated
quotient in one factor. The multiplicative group
of a finite field is cyclic, since in any finite
abelian group the exponent is attained by combining
elements of maximal order at each prime, and the
root bound for the polynomial of that exponent
then forces an element of full order. When this
quotient is nontrivial it suffices to generate
the quotient by $p$-th powers.

For a commutative ring $A$ write $A[G/J]$
for finite sums of basis elements $[xJ]$.
The Hecke operator $H_J(g)$ takes $[xJ]$
to the sum of $[xyJ]$ for $yJ$ running over the
orbit of $gJ$ under $J$. Here $J=I_d,I$ or $K$.
Write $u_i$ for the diagonal matrix with $\tau$
in spot $i$ and ones elsewhere. For a subset
$D\subseteq\{1,\ldots,n\}$ let $t_D$ be diagonal
with $\varpi$ at the spots of $D$ and ones
elsewhere. At a polynomial parameter
$\eta(X)\in A[X]$ take the quotient of
$A[G/I_d]$ by the sum of the images of
\begin{equation}\label{chartrel9}
   H_{I_d}(u_i)-1-\eta\big(H_{I_d}(t_{\{i\}})-1\big),
      \qquad H_{I_d}(s)-1
\end{equation}
for all $i$ and all permutation matrices $s$.
This construction as a module commutes with
scalar extension by the indicated presentation.
For the next result we use only $\eta=0$.

\begin{prop}\label{chartzero9}
Suppose $q=1$ in $A$ and $2$ is invertible
in $A$. At $\eta=0$ projection of cosets
identifies the quotient \eqref{chartrel9}
with $A[G/K]$. Under this identification the
operator
\[
                \sum_{|D|=j} H_{I_d}(t_D)
\]
descends and equals $H_K(t_{\{1,\ldots,j\}})$.
\end{prop}

\begin{proof}
First impose the unit relations. The $u_i$
normalize $I_d$ and generate $I/I_d$, so this
just identifies the basis elements above each
$I$-coset. In general the quotient of a free
module by the differences within fibers is the
free module on the fibers, by choosing one
representative in each. Next the image of
$H_{I_d}(s)$ at this level is $H_I(s)$.
Indeed $I=I_d T$ for the diagonal unit group $T$,
and $s$ normalizes $T$. Hence $I_d$ acts
transitively on $IsI/I$. Also
$I_d\cap s I s^{-1}=I_d\cap s I_d s^{-1}$
because conjugating by $s$ permutes diagonal
entries. There is therefore no multiplicity
in the projection of this orbit.

The size of $IsI/I$ is $q^{\ell(s)}$, where
$\ell(s)$ counts inversions. This is the index
of $I\cap sIs^{-1}$ in $I$, computed on reducing
modulo $\varpi$ by setting to zero just the upper
triangular entries permuted below the diagonal.
It is one in $A$, so $H_I(s)-1$ vanishes upon
projection to $A[G/K]$. Conversely, consider one
fiber of $G/I\to G/K$, the full flags of a
residue space. For a simple transposition the
neighbors of each flag are the other flags in
the set obtained by allowing just the intermediate
subspace of that index to vary. Indeed there
are $q+1$ possibilities, the lines in the
two-dimensional subquotient, and the upper
unipotents are transitive on the $q$ alternatives
to the standard line. Thus the relation says
twice the class of any one of these flags equals
the sum of all $q+1$ classes. They are equal
since two is invertible. These elementary changes
connect the whole fiber. Indeed, the upper
triangular subgroup and adjacent transpositions
generate $\GL_n(\mathbf F_q)$ by row elimination,
and right multiplication by the former leaves
the standard flag unchanged while an adjacent
transposition gives such a change in any
translated flag. Thus the quotient identifies
the whole fiber. No division by its cardinality
has been made.

It remains to check the diagonal sum. Work at
$[I_d]$ by equivariance. A coset in
$K t_{\{1,\ldots,j\}} K/K$ amounts to a lattice
between $\varpi\mathfrak o^n$ and $\mathfrak o^n$
with reduction a subspace of codimension $j$.
The $I_d$-orbits on these subspaces have precisely
the representatives spanned by the coordinate
vectors with index outside $D$, $|D|=j$.
In fact, intersections with the successive
standard coordinate spaces determine the pivot
indices, and a basis with distinct last nonzero
coordinates can be scaled to have last entries
one. Taking these as columns at the pivot indices
and the standard columns at the remaining indices
gives an upper unitriangular matrix carrying the
coordinate space to the given subspace. It lifts
to $I_d$.

For fixed $D$ the multiplicity of each projected
coset in its orbit is
\[
      [I_d\cap t_DKt_D^{-1}:I_d\cap t_D I_d t_D^{-1}] .
\]
Put $\delta_i=1_{i\in D}$. In both groups the
diagonal conditions are the same. For $(i,k)$
off the diagonal the required valuation is at
least, respectively,
\[
  \max(1_{i>k},\delta_i-\delta_k),\qquad
  \max(1_{i>k},\delta_i-\delta_k+1_{i>k}).
\]
Indeed conjugation by $t_D^{-1}$ subtracts
$\delta_i-\delta_k$ from that valuation,
and determinant units are already assured.
These independent entry conditions can be counted
modulo $\varpi^2$, since no lower bound exceeds
two and both groups contain the second principal
level. The index is a power of $q$, hence one
in $A$. Each subspace consequently occurs with
coefficient one in the projected sum. This
proves the asserted operator identity before
passing to the quotient, with projection on
the left. It proves descent as well.
\end{proof}

For example, if $v_p(q-1)\ge2$, take
$d=\lfloor v_p(q-1)/2\rfloor$ and a local Artin
$\Z_p$-algebra $A$ with maximal ideal $\mathfrak a$
satisfying $\mathfrak a^d=0$ and $p\in\mathfrak a$.
Then $q-1$ vanishes in $A$ and $2$ is invertible.
For moving primes it suffices to have this at
each fixed precision on a member of the inner
ultrafilter of \S\ref{famspec9}. There need be
no bound on all the nilpotence indices at once.
For several distinct places take tensor products
of the permutation modules. Imposing the separate
relations gives the tensor product of the quotients
by right exactness, so the proposition applies
at each place.

\subsection{Application to varying places}\label{auxplaces9}
\sectionopening{In this subsection, we form the complexes with coefficients \eqref{coefwild9} at varying stages, replacing the tame modules at finite sets of moving places by the quotients \eqref{chartrel9} and allowing a bounded number of mapping cones, and prove for odd $p$ that when the tame parameters specialize to zero and $q_v=1$ at these places, support on the specialized product implies support without these replacements, which gives automorphic matches in the setting of Theorem~\ref{prodmatch9} (Corollary~\ref{removeaux9}).}

For a smooth $G_p$-module $V$ over a stage ring
$A$ use the coefficients
\begin{equation}\label{coefwild9}
     V\otimes_A A[G^S/K^S],\qquad
               G^S=\GL_n(\A_{E,f}^{\,S}),
\end{equation}
where the finite adeles in $G^S$ omit the
places over $p$. Use $\alpha(\Gamma)$ on the
product as in \S\ref{flagchains9}, with $G_p$
acting on $V$ and $G^S$ on the lattice module.
For the full and relative list complexes this
construction commutes with arbitrary changes of
coefficients for $V$ by freeness on lists. Apply
it also to bounded complexes of such modules,
using the total complex with chain degree $k$
counted as cochain degree $-k$. The two differentials
are combined with the usual sign on the second
one, $(-1)$ to the power of the first degree.

When $V$ is the compact induction of a smooth
module $V_0$ from $J_p$, \eqref{coefwild9}
is precisely the space $\mathcal M_A$ with
$V_0$ as inducing module. In the compact induction
we use finite support modulo $J_p$, right
equivariance by the inverse of the action of
$J_p$ and left translation. The identification
sends a function times the basis vector $[xK^S]$
to that function on the indicated tame coset,
extended by zero elsewhere. In particular the
signed action in \eqref{inversehecke9} is
$(-1)^i q_v^{\binom i2}$ times $H_{K_v}$ of the
\emph{positive} diagonal matrix on the lattice
basis, since the indicator of a coset is sent
to the sum of indicators of its forward neighbors.
The same formula defines the Hecke operators
on \eqref{coefwild9} for general $V$.

Consider the following situation at stages
$\lambda$ as in \S\ref{famspec9}. There are
bounded coefficient complexes $V_\lambda$ on
$G_p$ over $B_\lambda$ and finite sets
$Q_\lambda$ of places off $p$ of bounded
cardinality. Assume that each fixed $v\nmid p$
lies outside $Q_\lambda$ on a member of
$\mathcal U$. For the places of $Q_\lambda$
replace the local lattice modules in
\eqref{coefwild9} by the quotients
\eqref{chartrel9}. This factorization of the
tame coset module is simply the decomposition
of the coset set as a Cartesian product separating
these finitely many places. One may additionally
take a uniformly bounded number of successive
mapping cones, each of a degree-zero endomorphism
of the preceding complex that acts only on the factors at $p$ and at the
places of $Q_\lambda$ and as the identity on the other lattice factors, so
that it commutes with the Hecke operators at the other places.

For instance this
includes a Koszul complex for the \emph{Koszul operators}, diagonal sums minus
prescribed scalars when those sums descend and
commute on the actual stage modules; being local Hecke operators at a
place of $Q_\lambda$, such sums act through the factor at that place and as
the identity on the other lattice factors. Theorem~\ref{tamefree9} below
proves this property for nonzero parameters
under a depth hypothesis. Proposition~\ref{chartzero9}
checks it in the stated zero case, where the
spherical operators commute.
Here by a Koszul complex of commuting maps we
mean iterating the cone of each map acting on
the preceding complex, by the induced action on
every summand. We require that the operators
away from $p$ and $Q_\lambda$ act on both
summands of each cone through the untouched
lattice factors. On stages
where a fixed $v$ is in $Q_\lambda$, put
its operator equal to zero, or choose any chain
map. Such choices agree on the final specialized
product since a difference supported outside
a member of $\mathcal U$ tensors to zero.

\begin{cor}\label{removeaux9}
Suppose the polynomials $\eta$ at the moving
places specialize to zero over $\mathcal O_\lambda$,
and $q_v=1$ in $\mathcal O_\lambda$ for
$v\in Q_\lambda$, on a member of $\mathcal U$.
Take $p$ odd. On taking the product of the
resulting stage complexes with cones and then
tensoring by $b\ell_B$, support on homology in
some degree implies support in some degree for
the product built from
$V_\lambda\otimes_{B_\lambda}\mathcal O_\lambda$
with \eqref{coefwild9}, without the auxiliary
replacements or the added cones, and specialized
by $\ell_{\mathcal O}$. This holds for either
choice of list complex.

In particular, in the setting of
Theorem~\ref{prodmatch9}, if these new
coefficient modules are the reductions of one fixed compact induction
from an integral level representation as in
\S\ref{flagchains9}, placed in one fixed degree,
then support of \eqref{chainpoly9} in the first
product gives an automorphic match.
\end{cor}
\begin{proof}
The ultrafilter selects one of the finitely
many possible numbers of cones. Restrict to
that member and the member in the hypotheses.
The specialized product is unchanged since
their intersection has indicator mapping to
one. Forget the cones one by one using the
support observation following
Corollary~\ref{prodclass9}. Their defining
sequences are split on modules in each degree.
For each fixed place away from $p$ the sequences
are equivariant on a member of the ultrafilter,
hence equivariant after specialization. An
identity after specialization is obtained for
each operator separately, without intersecting
infinitely many members.

Apply Proposition~\ref{famprod9} degree by
degree. Formation of the local quotients commutes
with this change by the presentation
\eqref{chartrel9}. The list chains and total
direct sums do also. Proposition~\ref{chartzero9}
now identifies the specialized modules with the
lattice modules at the moving places, by maps
equivariant for the local groups. These maps
commute with the Hecke operators for every
fixed $v$ off an exceptional set depending on
$v$. Consequently they induce an isomorphism
on the final products with all the indicated Hecke
operators. This proves the first statement.
For the last, the compact induction description
identifies the latter complex, up to shift, with
\eqref{prodred9}. Apply Theorem~\ref{prodmatch9}.
\end{proof}

\noindent\textbf{Auxiliary congruences at each fixed precision.}
The conclusion of Corollary~\ref{removeaux9} still holds if
its two congruences are replaced by the following condition.
For every integer $a\ge1$, on a member of $\mathcal U$ one has
$n_\lambda\ge a$ and, simultaneously for every $v\in Q_\lambda$,
\[
     q_v-1\equiv 0,\qquad b_\lambda(\eta_v)\equiv 0
                           \pmod{\pi^a},
\]
where the second congruence concerns all coefficients.
Here $b_\lambda$ denotes the map of stage rings in
Proposition~\ref{famprod9}. All stage complexes and cone maps
must still be defined at their original precision.

\begin{proof}
Restrict to the member for $a=1$. At each remaining stage take
$m_\lambda$ to be the largest $a\le n_\lambda$ for which these
simultaneous congruences hold, taking $n_\lambda$ for an empty
set of places. For every fixed $a$ the set where $m_\lambda\ge a$
belongs to $\mathcal U$. Remove the cones and change scalars by
Proposition~\ref{famprod9} as above. Lower the precision to
$m_\lambda$ by the preceding comparison in \S\ref{famspec9}.
Now \eqref{chartrel9} reduces to the presentation at zero and
Proposition~\ref{chartzero9} applies at every moving place.
The resulting lattice complex at this stage is the reduction
of the unmodified lattice complex over $\mathcal O_\lambda$,
by the direct sum description of the chains. Apply the precision
comparison in reverse to these unmodified complexes.
For each fixed Hecke operator the two comparisons commute with
it on the member where its place is absent, which suffices
after specialization. This proves the same support implication
at the original precision and hence also the last assertion
of the corollary.
\end{proof}

For example the element $\pi^{\lfloor n_\lambda/2\rfloor}$
is nonzero at every stage but satisfies the condition on an
individual coefficient. The comparison identifies the two
specialized products even for varying $V_\lambda$. The diagonal
comparison of the preceding section only enters once the
unmodified complexes come from one integral complex with the
required freeness and finiteness, possibly after passage to the
smaller principal level there.

This removal exploits the zero value of the
tame polynomials at the point. A family with
nonzero tame parameters cannot be replaced in
this manner throughout the family. The result
also leaves the $p$-adic coefficient complex
to be identified.

\section{Removing the ordinary principal series at the places over the prime}\label{ordinaryremove9}
\sectionopening{In this section, we treat coefficients at the places above $p$ that are ordinary principal series of fixed algebraic weight: we resolve the principal series $\mathcal P(\chi)$ by Koszul complexes on translation operators acting on a compact induction from the Iwahori subgroup, up to a power of $p$ independent of the precision and of the unit parameters (Theorem~\ref{resps9}), and deduce that such coefficients may be used in Corollary~\ref{removeaux9} to obtain automorphic matches (Corollary~\ref{psfull9}).}

The proof gives a bound
independent of the precision of the reductions.
An algebraic representation on an Iwahori subgroup
enters through its \emph{row} action. We keep the
unit part of the determinant in this action.

\subsection{A uniform comparison for the total complex}\label{uniformcone9}
\sectionopening{In this subsection, we show that an equivariant map of complexes of $G_p$-modules whose cone has projective terms in a fixed range of degrees and cohomology killed by a fixed power of $p$ at all stages induces an isomorphism on cohomology after forming the complexes of \S\ref{auxplaces9}, taking products and specializing to a field of characteristic zero, compatibly with the Hecke operators away from $p$; we also show that the cone of a map with a reverse map whose two composites are a scalar $d$ has cohomology killed by $d$.}

Suppose that at all stages of \S\ref{auxplaces9}
there is an equivariant map of complexes of
$G_p$-modules. Suppose the cone is supported in
a fixed interval of $\ell$ consecutive degrees,
its terms are projective over the respective
stage ring, and its cohomology is killed by
$p^a$ with the same $a$ at all stages.
Then the map induces an isomorphism on cohomology
after forming the list complexes with
\eqref{coefwild9}, taking products and specializing
to a field of characteristic zero. The same is
true after tensoring at each stage by another
complex of modules for a disjoint set of places
of uniformly bounded degree range, using the
product group. These comparisons commute with
the Hecke operators away from $p$.

In fact $p^{a\ell}$ already contracts the total cone, independently
of the length of the additional complex. Work at a single stage
over $A$. Let $C$ be the cone of the given map and $P$ either
list complex of \S\ref{flagchains9} over $A$, in cochain degrees
$-k$ for lists of length $k+1$. Put
\[
 X=\operatorname{Tot}(C\otimes_A P),\qquad
 D(c\otimes x)=d_Cc\otimes x+(-1)^j c\otimes d_Px
                    \quad(c\in C^j).
\]
Give $X$ the right $A[\Gamma]$-action
$(c\otimes x)\gamma=\gamma^{-1}c\otimes\gamma^{-1}x$.
Every term of $X$ is projective over $A[\Gamma]$. Indeed for
each orbit of lists with representative $x$ the corresponding
summand in bidegree $(j,t)$ is the image of the isomorphism
\[
 C^j\otimes_A A[\Gamma]\longrightarrow
 C^j\otimes_A A[\Gamma x],\qquad
 c\otimes\gamma\longmapsto\gamma^{-1}c\otimes\gamma^{-1}x .
\]
Freeness of the orbit gives bijectivity, also for the surviving
lists in the relative complex. Extension of scalars preserves
projectivity by the direct summand description. Moreover, at
each fixed $t$ the vertical cohomology is killed by $p^a$,
since in these coordinates the vertical maps are induced by $d_C$.

We construct a right $A[\Gamma]$-linear homotopy. Start with
$E=1_X$. Suppose the chain endomorphism $E$ takes values in
$C$-degrees at most $j$, initially the largest such degree.
In total degree $n$ write $E_j^n$ for its projection to
$C^j\otimes_A P^{n-j}$. The component of $DE=ED$ in
$C$-degree $j+1$ gives $d_C E_j^n=0$. Thus $p^a E_j^n$
takes values in vertical boundaries. By projectivity of $X^n$
lift it through the vertical differential to a map
\[
 h^n:X^n\longrightarrow C^{j-1}\otimes_A P^{n-j}
                       \subseteq X^{n-1}.
\]
Then $p^aE-Dh-hD$ commutes with $D$ and takes values in
$C$-degrees at most $j-1$. Indeed only the vertical part of
$Dh$ contributes in degree $j$, where it cancels $p^aE_j$.
Iterate down the interval. After $\ell$ steps the map is zero,
and each step multiplies the preceding homotopy by $p^a$ and
adds the new $h$. Hence $p^{a\ell}1_X=DH+HD$ for a right
$A[\Gamma]$-linear $H$. The list degree need not be bounded.

Let $W$ contain the remaining coefficients, including the tame
lattice module, with their left $\Gamma$-action. The total cone
on the lists is $X\otimes_{A[\Gamma]}W$. Indeed the balancing
relation is exactly diagonal coinvariance. To put the lists
before $W$ one interchanges homogeneous terms of degrees $t,s$
with sign $(-1)^{ts}$. With the cone first, the convention
\[
 \operatorname{Cone}(f)^j=B^j\oplus A_0^{j+1},\qquad
 (b,c)\longmapsto(d_B b+f c,-d_{A_0}c)
 \quad(f:A_0\to B)
\]
gives the cone of the induced map literally, since $(-1)^j$
on the shifted summand equals $-(-1)^{j+1}$. Tensoring $H$
with the identity therefore contracts this cone up to the same
scalar. On $X^n$ the two terms involving $d_W$ cancel by
$(-1)^{n-1}+(-1)^n=0$. No flatness of $W$ is required.

Products preserve the homotopy identity componentwise, and
specialization preserves it by linearity. Both operations
commute with the two summands of the cone. The scalar becomes
invertible in characteristic zero, so the specialized map
induces an isomorphism on cohomology. Hecke compatibility
follows from the original map. In particular the comparison
applies to the unmodified product of Corollary~\ref{removeaux9}
after removing its auxiliary cones. It requires no lift of the
homotopy through those cones.

We will also use the following direct check
for changes of scale. Write $\mathcal K(M;T_i)$
for the Koszul complex with summand $M$ in
degree $-|D|$ for each subset $D$ of a finite
ordered index set. The differential deletes one
index $i\in D$, applying $T_i$ with alternating
sign in the increasing order. For scalars $d_i$
the chain map
\[
       \mathcal K(M;d_i T_i)\longrightarrow
                          \mathcal K(M;T_i)
\]
multiplies the $D$-summand by $\prod_{i\in D}d_i$.
There is a reverse map multiplying by
$\prod_{i\notin D}d_i$. Both identities with
the differentials follow by separating the
deleted factor. Both composites are multiplication
by $d=\prod_i d_i$. If $F,S$ denote the forward
and reverse maps, the homotopy $(b,a)\mapsto(0,Sb)$
on $\operatorname{Cone}(F)$ has anticommutator
with the differential equal to $d$ times the
identity, using $FS=SF=d$. In particular
the cone cohomology is killed by $d$. This suffices
when $d$ divides a fixed power of $p$. No scalar
is divided out in a torsion coefficient ring.

\subsection{The ordinary character}\label{ordchar9}
\sectionopening{In this subsection, we fix a finite extension $F$ of $\Q_p$, relate the cyclotomic character to the norm by local reciprocity \eqref{cycnorm9}, and define the principal series $\mathcal P(\chi)$ attached to ordinary data, as they arise from Theorem~\ref{eligible9}, by the character \eqref{ochi9}, proving that it is free over $\mathcal O/(\pi^r)$ and compatible with change of precision.}

In this section $F$ is a finite extension of
$\Q_p$, $q=p^f$ its residue cardinality,
$\mathfrak o$ its ring of integers, $v$ its
valuation with $v(\varpi)=1$. Fix a finite
coefficient extension containing the images
of all embeddings of $F$, with ring of integers
$\mathcal O$ and uniformizer $\pi$. Write
\[
          \omega(x)=q^{-v(x)}\Nm_{F/\Q_p}(x)
                          \in\Z_p^\times .
\]
Indeed the $p$-adic valuation of the norm of
$\varpi$ is $f$ by the index of multiplication by
$\varpi$ on $\mathfrak o$. For geometric local
reciprocity $\operatorname{rec}_F$ one has
\begin{equation}\label{cycnorm9}
             \epsilon(\operatorname{rec}_F x)=\omega(x).
\end{equation}
Use norm compatibility and explicit reciprocity
for $\Q_p$ in \cite[Theorem~2.1(2)--(3), p.~6,
and Theorem~10.15, pp.~60--61]{Oh9}. There the
Artin map takes a uniformizer to arithmetic
Frobenius. For $\Q_p$ take the multiplicative
formal group, with $[p](X)=(1+X)^p-1$ and
torsion coordinates $\zeta_{p^a}-1$ as in
\cite[Examples~10.2, 10.5 and Theorem~10.6,
pp.~52--54]{Oh9}. Here one needs the binomial series only
over $\Z_p$. For $u\in\Z_p$ approximate $u$ by nonnegative
integers. For each $j$ the polynomial $\binom uj$ is continuous
over $\Q_p$, so its value lies in the closed subset $\Z_p$.
The endomorphism identities for $[u](X)=(1+X)^u-1$ follow
coefficientwise from the integer identities. On $X=\zeta_{p^a}-1$
the same approximation gives $[u](X)=\zeta_{p^a}^{u}-1$,
since the series tails are uniformly bounded by powers of
$|X|_p<1$ and the exponents eventually agree modulo $p^a$.
Thus arithmetic reciprocity for $p^t u$, $u\in\Z_p^\times$,
acts on these roots by $u^{-1}$, independently of $t$.
Inverting the map and restricting along the norm gives
\eqref{cycnorm9}, since
$\Nm_{F/\Q_p}(x)=p^{f v(x)}\omega(x)$.

In particular it is $p$ over $\Q_p$ that acts trivially on the
$p$-power roots of unity. A uniformizer of $F$ can contribute
a unit. For example, in $F=\Q_p(\sqrt p)$ the uniformizer
$\sqrt p$ has norm $-p$ and residue degree one, so its geometric
reciprocity image acts by inversion. Indeed $p$ has odd valuation
and is not a square, and writing an element as $a+b\sqrt p$
with $a,b\in\Q_p$ shows that its valuation extending $v_p$
is $\min(v_p(a),v_p(b)+1/2)$, since the two finite valuations
cannot agree. This gives the claimed uniformizer and residue field.

Use indices $0,\ldots,N-1$ here and put $l=N-1$.
Let $H_0>\cdots>H_l$ be integer exponents,
\[
         \lambda_i=H_i-H_l-(l-i),\qquad
         k_+=H_l+l,\quad k_-=H_l .
\]
These are exponents of cyclotomic characters
on one chosen side. In the application to
Theorem~\ref{eligible9}, $H_i=\kappa(b-i)$,
the negative of the Hodge--Tate number on that
graded line. The sequence $\lambda$ is decreasing
in the weak sense and ends at zero. Choose
$s=+1$ on the side where the involution $\alpha$
of \S\ref{flagchains9} is inverse transpose and $s=-1$ on the other side, and put
$k=k_s$. Assume the diagonal characters
$\delta_i$ of $G_F$ take values in
$\mathcal O^\times$ and on inertia satisfy
$\delta_i=\epsilon^{sH_i}$. With geometric
Frobenius $\Phi$ define
\[
        a_i=\big(\delta_i(\Phi)^s
                             \epsilon(\Phi)^{-H_i}\big)^{-1}.
\]
These units are independent of the Frobenius
lift. If the diagonal characters are taken on
the dual at the other side, the flag there is
written in lower triangular order so that its
indices correspond to the original lines.

Put $G=\GL_N(F)$, let $B^+$ be upper triangular,
$K=\GL_N(\mathfrak o)$, and $I$ upper Iwahori.
On $B^+$ the character in upper triangular
coordinates is
\begin{equation}\label{ochi9}
      \chi(b)=\prod_{i=0}^l
         \omega(b_{ii})^{k+\lambda_i}
                           a_i^{-v(b_{ii})}.
\end{equation}
Formula \eqref{ochi9} is a normalization: it
\emph{defines} the principal series attached to
the ordinary data $(\delta_i,s)$. It is the
inverse of the singleton character $\xi$ of
\eqref{partialpar9}, as specified after that
equation in \S\ref{ress9}. Namely, put
$x=b_{ii}$ and $y=x^{-s}$. The contribution of
$x$ to $\xi$ is
$\delta_i(\operatorname{rec}_F y)\,\omega(y)^{m_i}$,
with
\[
        m_i=\begin{cases}i&s=+1,\\ l-i&s=-1.\end{cases}
\]
Since $\mathcal P(\chi)$ below and \eqref{partialpar9}
use $f(gb)=\chi(b)f(g)$ and $F(gb)=\xi(b)^{-1}F(g)$,
the factor of $\chi=\xi^{-1}$ at $x$ is
$\delta_i(\operatorname{rec}_F x)^s\omega(x)^{s m_i}$.
On inertia $\delta_i^s=\epsilon^{H_i}$, so
$\delta_i^s\epsilon^{-H_i}$ is unramified with
value $a_i^{-1}$ at $\Phi$. Moreover
$\operatorname{rec}_F x$ maps to $\Phi^{v(x)}$ in
the unramified quotient. With \eqref{cycnorm9}
and $H_i+s m_i=k+\lambda_i$ this gives
\eqref{ochi9}. These formulas specify the
inducing character without a modulus twist.

No comparison with ordinary automorphic forms
at $p$ is used. The conclusion of
Theorem~\ref{phipsi9}(2) depends on \eqref{ochi9}
only through Corollary~\ref{psfull9}, which
allows arbitrary units $a_i$. Thus only the
weights $k+\lambda_i$ matter there. The choice of
orientation is the one compatible with
\eqref{scalarweight9}, by the central weight
check after Corollary~\ref{psfull9}. The same
normalization is used in \eqref{uroots9},
Corollary~\ref{permord9} and \eqref{startmark9}.

Work for the moment over
$A=\mathcal O/(\pi^r)$, $r\ge1$, reducing all
integral characters. The principal series in
our convention is the left $G$-module
\[
    \mathcal P(\chi)=
    \{f:G\to A\text{ locally constant}\mid
                 f(gb)=\chi(b)f(g),\ b\in B^+\}.
\]
Here and below the left action on functions is
by inverse left translation. By $G=KB^+$
such a function is given by its restriction to
$K$ with the indicated right equivariance under
$B^+\cap K$. This decomposition follows by
integral row operations. Move an entry of least valuation in
the first column to the top, clear the entries below it by
integral multiples of the first row, and repeat on the remaining
square block. Conversely the equivariance on $B^+\cap K$ makes
the extension from $K$ well defined, and the open translates
$Kb$ show that it is locally constant.

Write $K_m=1+\varpi^m M_N(\mathfrak o)$ for $m\ge1$ and put
$e_F=v(p)$ and $e_{\mathcal O}=v_\pi(p)$. One may start at
\[
                m_0=e_F\lceil r/e_{\mathcal O}\rceil .
\]
Indeed for $m\ge m_0$ a diagonal entry of $K_m\cap B^+$ belongs
to $1+p^{\lceil r/e_{\mathcal O}\rceil}\mathfrak o$.
Its norm is congruent to one modulo $p^{\lceil r/e_{\mathcal O}\rceil}$
by taking the determinant of multiplication on a $\Z_p$-basis
of $\mathfrak o$. Its valuation is zero. Thus $\chi$ is trivial
on $K_m\cap B^+$ over $A$, even for negative weights, independently
of the units $a_i$.

For $m\ge m_0$ evaluation at representatives of
$K_m\backslash K/(B^+\cap K)$ identifies the left $K_m$-invariants
with a finite free $A$-module. The stabilizer condition at every
representative is the one just checked, by normality of $K_m$.
Compactness of $K$ puts every locally constant function in one
of these spaces. At level $m+1$ retain each old representative
in its own finer class and choose representatives of the remaining
classes. Projection onto the retained coordinates splits the
inclusion, with kernel free on the remaining coordinates. The
union is therefore the direct sum of the initial free module
and these successive kernels, hence free.

In fact for any commutative $A$-algebra $A'$ with the discrete
topology, the canonical $G$-map
\[
 \mathcal P_A(\chi)\otimes_A A'
       \longrightarrow \mathcal P_{A'}(\chi_{A'})
\]
is an isomorphism, where $\chi_{A'}$ denotes the image character.
The same representatives work at every $m\ge m_0$ on both sides,
and the map is scalar extension in these coordinates. Passing to
the union proves the assertion by the direct sum description.
A smaller conductor after reduction only changes which earlier
levels could have been used. This comparison concerns compatible
characters, even though different stages of Corollary~\ref{psfull9}
may use unrelated unit parameters.

\subsection{Integral translation operators and their relations}\label{ordacts9}
\sectionopening{In this subsection, we construct the compact induction $M$ from the Iwahori subgroup of an integral lattice in the dual of the algebraic representation attached to $\lambda$, define the translation operators $U_{\mathbf n}$ by the convolution \eqref{normu9}, and prove the multiplicativity \eqref{umult9} together with the action of large translations on the highest vector through $\chi$ \eqref{toprow9}.}

At each embedding $\sigma:F\hookrightarrow
\operatorname{Frac}(\mathcal O)$ take the tensor
\[
     \bigotimes_{j=1}^{N-1}
       \left(\bigwedge\nolimits^j \mathcal O^N\right)^{
                          \otimes(\lambda_{j-1}-\lambda_j)} .
\]
Use the tensor product over $\sigma$ of these
modules, with $g$ acting by $\sigma(g)$ in
the corresponding factor. Denote the tensor
of the initial exterior basis vectors by $v_+$.
Its individual factors are the wedges of the
first $j$ standard vectors. One can use the whole
module or its saturated submodule spanned over
the fraction field by translates of $v_+$ under
the product of the general linear groups at the
embeddings. By this we mean the intersection of
the indicated span with the displayed integral
tensor. Both are free, since they are submodules
of a finite free module over a discrete valuation
ring. The top coordinate functional $e_+$ takes
$v_+$ to one in either case. Write $W$ for the
chosen module and $\rho_\lambda$ for its matrix
action. Integral matrices of nonzero determinant
preserve $W$ by the description as an intersection.
Over the fraction field the subrepresentation
in the second choice is algebraic, since invariance
is an identity of regular functions, tested on
a Zariski dense product of matrix groups.

Use row vectors in $W^\vee$, with action on the
right. On integral $g\in G$ put
\[
             A^{\rm raw}(g)r'=
             \omega(\det g)^k r'\rho_\lambda(g).
\]
This is an action in reverse order for composition
of endomorphisms. On $I$ it is the inverse of
a left representation, algebraic because the
determinant has unit norm there. We will use
the compact induction
\[
  M=\{ f:G\to W^\vee_A\mid
        f(gi)=A^{\rm raw}(i)f(g),\ i\in I,\
                              \#(\operatorname{supp}f/I)<\infty\}.
\]
The reduced action is smooth and $M$ is free
over $A$ by choosing coset representatives.

For $\mathbf n\in\mathbb N^N$ write
\[
 d_i=\sum_{j=0}^i n_j,\quad
 t_{\mathbf n}=\operatorname{diag}(\varpi^{d_i}),\quad
 D_{\mathbf n}=I t_{\mathbf n} I,\quad
 X_{\mathbf n}=K t_{\mathbf n} I,\quad
 b_{\mathbf n}=\prod_i(q^{\lambda_i}a_i)^{d_i}.
\]
Define $A_{\mathbf n}(g)=b_{\mathbf n}^{-1}
A^{\rm raw}(g)$ for $g\in D_{\mathbf n}$,
first in the fraction field. These matrices
are integral, so reduce them only after this
division. In fact, for the diagonal $t_{\mathbf n}$
every exterior basis wedge has sum of the selected
$d_i$ at least that for the initial wedge.
The corresponding product over all embeddings
for the initial tensor contributes
$\Nm_{F/\Q_p}(\varpi)^{\sum_i\lambda_i d_i}$.
This is $q^{\sum_i\lambda_i d_i}$ times a unit.
All other entries are divisible by this scalar,
and the assertion passes to the saturated
submodule by intersection. Multiplication on
the two sides by elements of $I$ proves it
throughout $D_{\mathbf n}$.

Write $\ell(r')=r'v_+$. We will need three
consequences of this calculation.
\begin{enumerate}
\item For $b\in B^+\cap t_{\mathbf n} I$,
\[
             \ell(A_{\mathbf n}(b)r')=\chi(b)\ell(r').
\]
Indeed each initial wedge is an eigenvector
of an upper triangular matrix with eigenvalue
its initial principal minor. After division by
$b_{\mathbf n}$ and multiplication by the
determinant unit part this gives \eqref{ochi9}.
\item For either choice of lattice, the identity
\begin{equation}\label{toprow9}
        A_{\mathbf n}(t_{\mathbf n})r'
          =\chi(t_{\mathbf n})\ell(r') e_+
                                    \quad\text{over }A .
\end{equation}
holds for every row $r'$ if and only if
\[
    h(d_j-d_{j-1})\ge r
    \quad\text{whenever }1\le j<N,\quad \lambda_{j-1}>\lambda_j,
    \qquad h=e_{\mathcal O}/e_F .
\]
In particular gaps of size at least $r$ suffice. Indeed
$v_\pi(\sigma(\varpi))=h$ at every embedding, by writing
$p$ as a unit times $\varpi^{e_F}$. A noninitial subset in
a wedge of size $j$ replaces at least one index below $j$
by an index at least $j$. Relative to the initial wedge this
contributes at least $h(d_j-d_{j-1})$ in valuation. Every other
factor has nonnegative extra valuation. Such a wedge occurs
only for $\lambda_{j-1}>\lambda_j$. Thus under the displayed
inequalities the normalized operator on columns agrees with
$\chi(t_{\mathbf n})v_+e_+$ modulo $\pi^r$ on the full tensor.
It does so on $W$ as well, since both operators preserve $W$
and its intersection with $\pi^r$ times the full tensor is
$\pi^r W$. Passing to rows gives \eqref{toprow9}.

For necessity fix one such $j$ and one embedding $\sigma$.
Act at this embedding alone by $1+E_{j,j-1}$, with $E_{j,j-1}$
the elementary matrix in zero-based indices, and subtract
$v_+$ from the resulting translate of $v_+$. The difference
$w$ belongs even to the saturated lattice and $e_+(w)=0$.
In one specified size-$j$ factor replace the last initial
basis vector by the next one, keeping every other factor
initial. The coordinate of $w$ there is exactly one, since
the tensor factors are distinguished. Let $r'$ be that
coordinate functional restricted to $W$. Then
\[
 (A_{\mathbf n}(t_{\mathbf n})r')w
   =\chi(t_{\mathbf n})\sigma(\varpi)^{d_j-d_{j-1}} .
\]
The right side of \eqref{toprow9} evaluated on $w$ is zero.
As $\chi(t_{\mathbf n})$ is a unit, this forces the claimed
inequality. If no such $j$ exists the tensor has rank one
and the identity holds integrally.
\item For $i\in I$ lower triangular,
$A_{\mathbf 0}(i)e_+=\chi(\operatorname{diag} i)e_+$.
A lower triangular matrix cannot send a noninitial
wedge into the initial coordinate. On the initial
coordinate the product of diagonal entries gives
the claimed factor since all are units.
\end{enumerate}
Here $\operatorname{diag}i$ in the third assertion
is the diagonal part of $i$.

For each $\mathbf n$ use the convolution
\begin{equation}\label{normu9}
       (U_{\mathbf n}f)(g)=
        \sum_{\substack{xI\in G/I\\x^{-1}g\in D_{\mathbf n}}}
                   A_{\mathbf n}(x^{-1}g) f(x).
\end{equation}
For $i,j\in I$ and $y\in D_{\mathbf n}$ the reverse
composition law gives
\[
 A_{\mathbf n}(i^{-1}yj) A_{\mathbf 0}(i)
      =A_{\mathbf 0}(j) A_{\mathbf n}(y).
\]
This holds integrally before reduction. Taking $y=x^{-1}g$
checks both independence under $x\mapsto xi$ and the required
equivariance under $g\mapsto gj$. The result has
finite support modulo $I$ by compactness of the
double coset. The operators commute with left
translations. We claim
\begin{equation}\label{umult9}
     U_{\mathbf 0}=1,\qquad
     U_{\mathbf m}U_{\mathbf n}=U_{\mathbf n+\mathbf m}.
\end{equation}
To check the geometry, write $I=I^- I^+$,
with $I^-$ lower unitriangular congruent to the
identity modulo $\varpi$, and $I^+=B^+\cap K$.
This follows by triangular elimination with
unit pivots. Conjugation by $t_{\mathbf n}$
takes $I^-$ into itself and conjugation by
$t_{\mathbf n}^{-1}$ takes $I^+$ into itself.
In particular
\[
           D_{\mathbf n}=I^-t_{\mathbf n} I,
           \qquad X_{\mathbf n}=K t_{\mathbf n} I^+ .
\]
For the first equality use $I=I^- I^+$ on the
left of $t_{\mathbf n}$, for the second use it
on the right. The quotient $D_{\mathbf n}/I$
is parametrized by
$I^-/(t_{\mathbf n} I^-t_{\mathbf n}^{-1})$
via multiplication by $t_{\mathbf n}$. Indeed
the intersection with $I^-$ of
$t_{\mathbf n} I t_{\mathbf n}^{-1}$ is exactly
that subgroup. Multiplying representatives for
$\mathbf n$ and $\mathbf m$ therefore gives
representatives without repetitions for
$\mathbf n+\mathbf m$, by the chain of subgroups
\[
 I^-\supset t_{\mathbf n} I^-t_{\mathbf n}^{-1}
    \supset t_{\mathbf n+\mathbf m} I^-
                          t_{\mathbf n+\mathbf m}^{-1}.
\]
Here we use
$ut_{\mathbf n}u't_{\mathbf m}
=u(t_{\mathbf n}u't_{\mathbf n}^{-1})t_{\mathbf n+\mathbf m}$.
Also $D_{\mathbf n}D_{\mathbf m}=D_{\mathbf n+\mathbf m}$
by these factorizations, and
$A_{\mathbf m}(y)A_{\mathbf n}(x)=
A_{\mathbf n+\mathbf m}(xy)$ on the respective
double cosets by multiplicativity of the
normalizing scalars. More explicitly, choose the representatives
$R_{\mathbf n}$ and $R_{\mathbf m}$ just described. For a
source $xI$ the possible intermediate cosets are precisely
$xzI$ with $z\in R_{\mathbf n}$. The condition for such a coset
to contribute at $g$ is $x^{-1}gI=zz'I$ for some
$z'\in R_{\mathbf m}$. The subgroup chain gives exactly one
pair when $x^{-1}g\in D_{\mathbf n+\mathbf m}$ and none
otherwise. Its coefficient is
$A_{\mathbf m}(z^{-1}x^{-1}g)A_{\mathbf n}(z)
=A_{\mathbf n+\mathbf m}(x^{-1}g)$.
For $\mathbf n=\mathbf 0$ only $xI=gI$ contributes and one
may take $x=g$. This proves \eqref{umult9}.

\subsection{The ordinary resolution}\label{psresolution9}
\sectionopening{In this subsection, we prove that the Koszul complex of $M$ on the operators $U_j-1$ is quasi-isomorphic to the principal series $\mathcal P(\chi)$ over every $\mathcal O/(\pi^r)$, and that the Koszul complex on $c_jU_j^{\rm raw}-r_j$ maps to it with cone cohomology killed by a power of $p$ independent of $r$ and of the units $a_i$ (Theorem~\ref{resps9}); Corollary~\ref{psfull9} then allows such principal series at the places above $p$ in Corollary~\ref{removeaux9}.}

Write $\mathbf e_j$ for the $j$-th coordinate
vector, $U_j=U_{\mathbf e_j}$. The following
statement holds for the entire family of rings
$A=\mathcal O/(\pi^r)$.

\begin{thm}\label{resps9}
There is a $G$-equivariant quasi-isomorphism
\[
       \mathcal K(M;U_j-1,\ 0\le j\le l)
                              \longrightarrow \mathcal P(\chi)
\]
with target in degree zero. Let $U_j^{\rm raw}$
be the convolution \eqref{normu9} for
$\mathbf e_j$ with $A^{\rm raw}$ in place of
$A_{\mathbf e_j}$, so that
$U_j^{\rm raw}=b_{\mathbf e_j}U_j$. Put
\[
            x_i=q^{\lambda_i+l-i}a_i,\qquad
            r_j=\prod_{i\ge j}x_i,\qquad
            c_j=q^{\binom{N-j}{2}}.
\]
For the Koszul complex on $c_j U_j^{\rm raw}-r_j$
there is a $G$-equivariant map to the same
target whose cone has cohomology killed by a
power of $p$ independent of $r$ and the units
$a_i$.
\end{thm}

\begin{proof}
For $u\in I$, $b\in B^+$ put
\[
       \mathcal L(ub)r'=\chi(b)\ell(A_{\mathbf0}(u)r')
\]
and put $\mathcal L=0$ outside $IB^+$. This is well defined
by the first property of $\ell$ at $\mathbf n=0$
applied to $I\cap B^+$. It is locally constant
since $IB^+$ is open and closed, and
the reduced character and the action on $I$
have open kernels. Indeed $IB^+=I^-B^+$ is the image of the open
embedding $I^-\times B^+\to G$ (big cell), hence open, and it is one of the
finitely many disjoint open sets $IwB^+$ of the decomposition
$G=\bigsqcup_w IwB^+$, hence also closed. Near a point $ub$ one varies $u$
and $b$ together through the product chart $I^-\times B^+$. Define
\[
          \Phi(f)(g)=\sum_{xI\in G/I} \mathcal L(x^{-1}g) f(x).
\]
The sum is finite. Replacing $x$ by $xu$ cancels
the two actions of $u$ by the reverse composition
law. Right $B^+$-equivariance and $G$-linearity
follow respectively from the character formula
and reindexing the cosets.

We use the following coset identities. First,
\[
           B^+\cap X_{\mathbf n}=t_{\mathbf n} I^+ .
\]
In $X_{\mathbf n}=Kt_{\mathbf n}I^+$ an upper
triangular element requires the left $K$-factor
to lie in $I^+$ and it can then be absorbed on
the right. This proves disjointness of the
$X_{\mathbf n}$ by comparing diagonal valuations
after translating on the left by $K$, and gives
\begin{equation}\label{phiform9}
       \Phi(f)(k')=\chi(t_{\mathbf n})^{-1}
                              \ell(f(k't_{\mathbf n}))
             \quad(k'\in K,\ \operatorname{supp}f
                                      \subset X_{\mathbf n}).
\end{equation}
Indeed the only contributing coset can be
$k't_{\mathbf n}I$, by the intersection identity
and right $I$-invariance of $X_{\mathbf n}$.

We have $\Phi U_{\mathbf n}=\Phi$. By equivariance
it suffices to take $f$ supported on $I$.
The convolution \eqref{normu9} then has support
in $D_{\mathbf n}$, and on that double coset
its value at $g$ is $A_{\mathbf n}(g)f(1)$.
In \eqref{phiform9} it contributes only for
$k'\in I$. Indeed $k't_{\mathbf n}\in I t_{\mathbf n}I$
implies $k'\in I(t_{\mathbf n} I t_{\mathbf n}^{-1}
\cap K)$. This intersection lies in $I$ since
strictly lower entries remain divisible by
$\varpi$. For $k'\in I$, apply the first property
of $\ell$ to $t_{\mathbf n}$ and cancel
$\chi(t_{\mathbf n})$. This gives
$\ell(A_{\mathbf0}(k')f(1))$ as desired.
For $k'\notin I$ both sides vanish since
$K\cap IB^+=I$. Thus $\Phi$ augments the
stated Koszul complex.

Let $M_{\mathbf n}$ consist of functions supported
in $X_{\mathbf n}$ and put
$M^+=\bigoplus_{\mathbf n\ge0} M_{\mathbf n}$.
The sum is direct and
$U_{\mathbf m}M_{\mathbf n}\subset M_{\mathbf n+\mathbf m}$
by \eqref{umult9} and its double coset calculation.
Every $f\in M$ is carried into $M^+$ by some
$U_{\mathbf m}$. In fact one may take all
coordinates of $\mathbf m$ sufficiently large.
Write every point in the compact support of $f$
as $kb$ with $k\in K$, $b\in B^+$. These $b$
range in a compact set, namely a subset of
$K\operatorname{supp}(f)\cap B^+$. The diagonal
valuations $d'_i=v(b_{ii})$ are bounded and all
entry valuations are bounded below. When the
initial exponent and successive gaps for
$t_{\mathbf m}$ are large enough,
$b t_{\mathbf m}$ is a diagonal matrix with
exponents $d'_i+d_i(\mathbf m)$ times an element
of $I^+$. Indeed the new exponents are nonnegative
and increasing, the diagonal units are obtained
by division, and for $i<j$ the resulting
off-diagonal entry has valuation
$v(b_{ij})-d'_i+d_j(\mathbf m)-d_i(\mathbf m)\ge0$.
This handles the support after multiplication
by $I t_{\mathbf m} I$, since the original
support was already right $I$-invariant.

Regard $M$ as a module over
$A[Z_0,\ldots,Z_l]$ by $Z_j=U_j$. Localizing
at all the $Z_j$ does not change the cohomology
of the Koszul complex on $Z_j-1$. Indeed each
$Z_j-1$ acts nullhomotopically by exterior
multiplication by the corresponding generator,
as is checked by deleting the inserted letter
and canceling the other deletions in pairs.
Thus $Z_j$ acts as the identity on cohomology,
so every monomial acts there as the identity. Localization
commutes with cohomology even if some $U_j$ have kernel.
Indeed a fraction whose differential vanishes becomes a fraction
with closed numerator after multiplying numerator and denominator
by a monomial killing that differential. Likewise a closed
numerator gives a boundary after localization exactly when some
monomial multiple is a boundary, by clearing the denominator of
a primitive and then multiplying by a monomial giving
equality of fractions. Thus localization has the stated effect.
The preceding support
argument shows that the localization of $M$ is
the localization of $M^+$.

This is a
$\Z^N$-graded module on which multiplication
by each $Z_j$ is bijective of degree $\mathbf e_j$.
If $P$ denotes its degree zero part, multiplication
of homogeneous elements gives an isomorphism
\[
           A[Z_0^{\pm1},\ldots,Z_l^{\pm1}]
                  \otimes_A P \ \longrightarrow\ M[Z_j^{-1}:0\le j\le l] .
\]
To see directness, put any finite relation among distinct
degrees over a common monomial denominator. Multiply the
numerator by one more monomial so that it vanishes in $M^+$.
Its terms still have distinct degrees, so each vanishes separately.
On each homogeneous component multiplication by the inverse
monomial of its degree identifies it with $P$.
On such a Laurent module the Koszul
cohomology is just $P$ in degree zero. In one
variable multiplication by $Z-1$ has zero kernel
by comparing the last nonzero coefficient, and
its cokernel is evaluation at one by telescoping.
The cone exact sequences iterate this calculation
over the remaining Laurent variables, without
any flatness condition on $P$.

Concretely $P$ is the direct limit of the
$M_{\mathbf n}$ by the maps $U_{\mathbf m}$
shifting degree by $\mathbf m$, with
$f\in M_{\mathbf n}$ represented by
$Z^{-\mathbf n}f$. The augmentation on this
limit is induced by \eqref{phiform9}, and it is
an isomorphism, as we now show.

For injectivity one needs uniqueness of the
intermediate coset also for $X_{\mathbf n}$.
If $x\in X_{\mathbf n}$ contributes to
$U_{\mathbf m}f(k't_{\mathbf n+\mathbf m})$,
write
\[
      x=k't_{\mathbf n+\mathbf m}u^-b
                     t_{\mathbf m}^{-1}i ,
       \quad u^-\in I^-,\quad b\in I^+,\quad i\in I .
\]
Moving $u^-$ to the left of $t_{\mathbf n+\mathbf m}$
produces an element of $K$. Hence the triangular
factor $t_{\mathbf n+\mathbf m}b t_{\mathbf m}^{-1}$
belongs to $B^+\cap X_{\mathbf n}=t_{\mathbf n} I^+$.
The moved lower factor can now be passed back
to the right of $t_{\mathbf n}$, becoming
$t_{\mathbf m}u^-t_{\mathbf m}^{-1}\in I^-$.
Thus the sole source coset is $k't_{\mathbf n}I$
and we have
\[
       (U_{\mathbf m} f)(k't_{\mathbf n+\mathbf m})
                      =A_{\mathbf m}(t_{\mathbf m})
                                 f(k't_{\mathbf n}).
\]
If $\Phi(f)=0$, the last quantity is zero for all
$k'\in K$ and sufficiently large gaps for
$\mathbf m$ by \eqref{phiform9} and \eqref{toprow9}.
This proves vanishing in the direct limit.

For surjectivity take $\phi\in\mathcal P(\chi)$.
Choose $m\ge1$ so that $\phi$ is left $K_m$-invariant.
With $h=e_{\mathcal O}/e_F$ take all successive gaps
$d_j-d_{j-1}\ge\max(m,\lceil r/h\rceil)$ for $1\le j<N$.
Prescribe
\[
              f(k't_{\mathbf n})=
               \chi(t_{\mathbf n})\phi(k') e_+,\qquad k'\in K,
\]
and extend by right equivariance and zero off
$X_{\mathbf n}$. To verify consistency take
$y\in K\cap t_{\mathbf n}I t_{\mathbf n}^{-1}$
and $i=t_{\mathbf n}^{-1}y t_{\mathbf n}\in I$.
For $a>b$ the entry $y_{ab}$ has valuation at least
$1+d_a-d_b$, and for $a<b$ the entry $i_{ab}$ has valuation
at least $d_b-d_a$. Their diagonals
coincide and consist of units. Replacing $y$ by
its upper triangular part preserves $\phi(k'y)$
uniformly in $k'$, since the quotient of the two matrices
lies in $K_m$ and $K_m$ is normal in $K$. Thus
$\phi(k'y)=\chi(\operatorname{diag}y)\phi(k')$.
Replacing $i$ by its lower triangular part also
preserves its action modulo $\pi^r$.

Indeed the two matrices
agree modulo $\pi^r$ at every embedding, by the bound on the
upper entries. Their exterior powers and determinant unit powers
therefore agree, also for negative exponents since both determinants
are units. Saturation gives the same congruence on the smaller
lattice. The
third property of $\ell$ gives
$A_{\mathbf 0}(i)e_+=\chi(\operatorname{diag}y)e_+$.
These equalities prove consistency. The support
is compact and \eqref{phiform9} gives $\Phi(f)=\phi$.
For fixed $m$ this even gives a $K$-equivariant linear section
on $\mathcal P(\chi)^{K_m}$, since left translation by $K$
preserves both the prescription and $X_{\mathbf n}$. This proves
the first assertion.

Finally $U_j^{\rm raw}=b_{\mathbf e_j}U_j$
and $\sum_{i\ge j}(l-i)=\binom{N-j}{2}$.
Consequently $c_j U_j^{\rm raw}-r_j=r_j(U_j-1)$.
The product $\prod_j r_j$ is the reduction of
a unit times $p$ to the fixed power
\[
                  f\sum_{i=0}^l(i+1)(\lambda_i+l-i).
\]
In fact the product $d=\prod_j r_j$ contracts the cone over $A$
after forgetting the group action. Write $X$ for the scaled
Koszul complex and $Y$ for the normalized one. The maps
$F:X\to Y$ and $S:Y\to X$ of \S\ref{uniformcone9} satisfy
$FS=d\,1_Y$ and $SF=d\,1_X$. The augmentation $\Phi$ of $Y$
has an $A$-linear section $s$ and a homotopy $H$ with
\[
 \Phi s=1,\qquad \partial H+H\partial=1_Y-s\Phi .
\]
Indeed the augmented complex is exact and its terms, including
$\mathcal P(\chi)$, are free over $A$. Split the surjection
onto $\mathcal P(\chi)$, then the surjection onto its projective
kernel, and continue downwards. In each degree take $H$ to be
the chosen lift on the kernel and zero on its chosen complement.
This gives the displayed identities.

Put $\alpha=\Phi F$, $T=Ss$ and $J=SHF$. Then
$\alpha T=d\,1$, $\partial J+J\partial=d\,1_X-T\alpha$
and $\alpha J=0$ since $X$ is concentrated in nonpositive
degrees. With the cone convention of \S\ref{uniformcone9} set
\[
                 h_0(b,x)=(0,Tb-Jx).
\]
In $Dh_0+h_0D$ the first component is $db$ and the second is
$(\partial J+J\partial+T\alpha)x=dx$. This proves the bound
without dividing by any $r_j$. The identities survive arbitrary
extension of scalars from $A$, with the induced modules identified
by the coset bases and \S\ref{ordchar9}. Only the original
augmentation and scaling map are needed equivariantly. The
exponent is independent of the gaps used in the direct limit.
\end{proof}

For later use if $H_i+1\ne H_j$ for all $i,j$,
the roots $x_j$ and all differences $q x_i-x_j$
divide one fixed power of $p$ over the reductions,
with exponent depending only on $f$ and $H$.
Indeed $x_j$ is $q^{H_j-H_l}$ times a unit,
and the two terms in the difference have distinct
valuations before reduction. Factoring out the
smaller power of $q$ leaves a unit.

\begin{cor}\label{psfull9}
In Corollary~\ref{removeaux9}, for the final
assertion take $\mathcal O$ large enough
to contain the integers in all the local
embedding images. It suffices that the coefficient
complexes over $\mathcal O_\lambda$ after
specialization are identified with the tensor
product over the places above $p$ of modules
of the following types, in a single fixed degree.
\begin{enumerate}
\item Reductions of fixed compact inductions
from continuous integral level representations
as in \S\ref{flagchains9}.
\item The principal series \eqref{ochi9} for fixed
integer weights and arbitrary unit parameters
at each precision.
\end{enumerate}
In that case support of \eqref{chainpoly9} on
homology in some degree of the first product
in Corollary~\ref{removeaux9} gives an
automorphic match over $E$.
\end{cor}
\begin{proof}
First apply Corollary~\ref{removeaux9}. Work henceforth with
the resulting product without auxiliary cones or modified tame
factors. Shift the common coefficient degree to zero, and let
$T$ be the set of places of the second kind. At each such place
replace the principal series by the normalized resolution of
Theorem~\ref{resps9}. Make these replacements one at a time.
The terms of the local augmentation cone are free over the
stage ring by the descriptions of compact
induction and $\mathcal P(\chi)$. The cone lies in degrees
$-N-1,\ldots,0$ and is exact. The other factors are bounded
complexes, with total range contained in $[-N|T|,0]$. Thus
\S\ref{uniformcone9} applies at each step and gives an
isomorphism on cohomology after taking lists, products and
specializing. It commutes with every Hecke operator away from
$p$ since the augmentation acts only at the chosen place.
One may equally use the scaled resolution at any subset of
$T$, since the exponents in Theorem~\ref{resps9} have a
common upper bound over this finite set and all stages.
All the underlying compact inductions are
reductions of fixed integral ones. Indeed their
$I$-actions use $A^{\rm raw}$ at units, independent
of the $a_i$. The tensor product of these
inductions over the finitely many places is
the compact induction from the product subgroup
by the coset bases. For the first kind of place use the
algebraicity on an open subgroup in \S\ref{flagchains9}.
At the remaining places the level representation
extends algebraically after extension of scalars,
by the polynomial exterior powers, inverse
matrices and determinant powers on units.

Put $D=N|T|$. Let $C_\bullet$ denote the specialized product
of the list complexes with this fixed compact induction in
degree zero, and $Y$ the specialized total complex with all the
resolutions. Filter before specialization by retaining coefficient
degrees $\ge -j$ for $0\le j\le D$, starting with $F_{-1}=0$.
These are subcomplexes because the coefficient differential
raises degree. The projections onto individual coefficient
degrees commute with the group action and the Hecke operators
away from $p$. They split the filtration on modules in every
degree, so the short exact sequences remain exact after forming
lists, taking products and specializing. The number of copies
in each quotient is fixed across the stages. Indeed choosing
$j$ of the $D$ Koszul indices gives
\[
 H^t(F_jY/F_{j-1}Y)
     \simeq H_{-t-j}(C_\bullet)^{\oplus\binom Dj},
\]
since list degree $k$ contributes total degree $-k-j$ and the
remaining differential is the list differential up to sign.

Consequently support in $H^t(Y)$ implies support in some
$H_{-t-j}(C_\bullet)$ with $0\le j\le D$. Explicitly, if each
of these latter spaces had an annihilating ordered polynomial
$P_j$ nonzero at the prescribed values, the long exact sequence
would send $P_j H^t(F_jY)$ into the image of $H^t(F_{j-1}Y)$.
Hence $P_0P_1\cdots P_D$, with $P_D$ applied first, would
annihilate $H^t(Y)$ and still have nonzero prescribed value.
This includes $D=0$ and uses no commutation between different
operators. Theorem~\ref{prodmatch9} now gives the match.
\end{proof}

Only places at which neither description of
Corollary~\ref{psfull9} has been obtained require
a further local coefficient comparison.

\noindent\textbf{A necessary condition on the weights.}
Suppose all places over $p$ are of the second kind and write
$H_{v,i}$ and $s_v$ for the local data. Set $c=N(N-1)/2$.
At one embedding of $E_v$ the right row action of a scalar
has exponent
\[
 \sum_i(\lambda_{v,i}+k_{s_v})
      =\sum_i H_{v,i}+s_v c ,
\]
by summing $H_{v,i}+i$ on the positive side and
$H_{v,i}-(N-1-i)$ on the negative side. The left coefficient
action negates this exponent and passage to the dual in
Theorem~\ref{prodmatch9} negates it again. The involution
$\alpha$ on scalars raises them to the power $-s_v$.
Thus each embedding contributes $-c-s_v\sum_i H_{v,i}$.
Every summand of the fixed coefficient representation has
this same scalar action. Summing over embeddings and comparing
with \eqref{scalarweight9} shows that support as in the
corollary requires
\[
            \sum_{v\mid p}[E_v:\Q_p]\,s_v\sum_i H_{v,i}=0.
\]
In particular the local condition $\sum_i H_{v,i}=0$ at every
place gives the required weight $-c$ at each embedding.
The scalar comparison alone imposes only the displayed sum.

\section{Critical coefficients and the strict slope inequality}\label{critsec9}
\sectionopening{In this section, we give a third local comparison for Corollary~\ref{psfull9}, in which one exponent at some embeddings may vary. We construct a completed coefficient lattice with an integral action of a monoid containing the Iwahori subgroup (Lemma~\ref{cract9}), bound the action on its quotient by the algebraic part (Lemma~\ref{decay9}), and show that under the strict inequality \eqref{strictsm9} the corresponding Koszul complexes differ by a cone killed by a fixed power of $p$ (Theorem~\ref{critcompare9}), so that they may be used in Corollary~\ref{psfull9} (Corollary~\ref{critfinish9}).}

The order of
the roots matters for the translation operators at $p$.
Only the first two operators enter the comparison.

\subsection{The integral domain for the ratios}
\sectionopening{In this subsection, we fix the local data, a set $S$ of embeddings over one embedding of the unramified quadratic field $F_0$ and a lattice $J$ of small coordinates, define the $p$-adic power function $[t]_W$, which equals $(p^{-m}t)^w$ at integers $w$ divisible by $p^2-1$ \eqref{pwint9}, and introduce the matrix tuples $Y$ with the coordinates \eqref{clearcol9} on which the coefficients of \S\ref{crlat9} are functions.}

Keep $F,\mathfrak o,\varpi,q=p^f,\mathcal O,\pi$,
$I,G,\lambda,k$ of \S\ref{ordchar9}, and take
$N\ge2$ and $p>2$. Assume that $F$ contains the
unramified quadratic field $F_0$ over $\Q_p$.
Write $E=\operatorname{Frac}\mathcal O$,
$d=[F:\Q_p]$ and $e_F=v(p)$. Use $|p|=p^{-1}$
on the completion $\C_p$ of $\ol\Q_p$. Of the
$d$ embeddings $\Sigma$ of $F$ in $E$, let $S$
be all those extending one fixed embedding of
$F_0$. Either choice is allowed for the local
comparison. For the two orientations, index
the embeddings of $F_0$ by $+$ and $-$ using
one reference embedding and its Frobenius
conjugate, respectively. At a place of sign $s$
take $S$ over the embedding of sign $-s$. Let
\[
     J=\left\{\left(\sum_{a=1}^d t_a\sigma(b_a)\right)_{\sigma}
          \ \middle|\ |t_a|\le1,\quad t_a\in\C_p\right\},
\]
where $b_1,\dots,b_d$ is a $\Z_p$-basis of
$\varpi\mathfrak o$. Indeed $\mathfrak o$ is
a full $\Z_p$-lattice, as is seen by bounding
coordinates in a $\Q_p$-basis using equivalence
of norms in finite dimension. For this last
fact the norm of a linear combination has
positive minimum on the compact unit sphere
in the maximum norm. The embedding matrix
is invertible by separability, or by using
the powers of a primitive element and the
Vandermonde determinant. Thus the $t_a$ are
independent unit ball coordinates.

This lattice is stable under multiplication
by $(\sigma u)_\sigma$ for $u\in\mathfrak o$
and under products of its own elements. Its
coordinates have absolute value at most
$|\varpi|$. In particular $(1+c)^{-1}\in1+J$
for $c\in J$, by the geometric series and
closedness. A sharper bound holds for the
product over $S$,
\begin{equation}\label{halfunit9}
         \left|\prod_{\sigma\in S}(1+c_\sigma)-1\right|
                              \le |p|,\qquad c\in J .
\end{equation}
More precisely, put
\[
 B(X)=\prod_{\sigma\in S}\left(1+\sum_a \sigma(b_a)X_a\right).
\]
This is the determinant of multiplication by $1+\sum_a b_aX_a$
on $F$ over $F_0$, evaluated at the chosen embedding of $F_0$.
Indeed after extending scalars to $E$ this multiplication is
diagonal in the embedding coordinates. Thus its coefficients
lie in that copy of $F_0$. Each term contributing to total
degree $j>0$ has valuation at least $j/e_F$, as it contains
$j$ factors from $\varpi\mathfrak o$ in the various embeddings.
Since $F_0$ is unramified, the coefficient has valuation at
least $\lceil j/e_F\rceil$. This proves \eqref{halfunit9}
even in the maximum coefficient norm, before evaluating at
the possibly nonalgebraic $t_a$. In particular $B-1$ is
divisible by $p$ as an integral polynomial.

For $t\in\C_p^\times$ with
$v_p(t)=m\in\Z$ and
$|(p^{-m}t)^{p^2-1}-1|\le |p|$, put
\[
        [t]_W=\exp\!\left(\frac{W}{p^2-1}
                     \log\big((p^{-m}t)^{p^2-1}\big)\right)
                        \qquad (|W|\le1).
\]
The domain is a multiplicative group and
the function is multiplicative in $t$. Here
$\log(1+x)$ and $\exp(x)$ are their usual
power series. On $|x|\le |p|$ they converge
uniformly since $v_p(n!)=\sum_{j\ge1}\lfloor
n/p^j\rfloor\le n/(p-1)$ by counting factors,
and $v_p(n)\le\log_p n$. Their formal inverse
and addition identities, obtained by formal
differentiation and the constant terms, apply
there by convergence. In particular $|[t]_W|=1$.
The domain contains $F_0^\times$, by reduction of unit parts.
For $w\in(p^2-1)\Z$ (for $w<0$ by inversion) one has
\begin{equation}\label{pwint9}
                      [t]_w=(p^{-m}t)^w .
\end{equation}

The following uniform approximation also applies to the
change of coordinates in Lemma~\ref{cract9}. Write $b=p^2-1$ and $x=(p^{-m}t)^b-1$. Then
\[
        [t]_W=\sum_{n\ge0}\binom{W/b}{n}x^n .
\]
Indeed as a formal series in $x$ the exponential defining the
left side has constant coefficient one and satisfies
$(1+x)\partial_x f=(W/b)f$. Comparing coefficients gives
$(n+1)f_{n+1}=(W/b-n)f_n$, proving the identity.
For convergence one may work in the completion of the
polynomial ring for the maximum coefficient norm, which is
submultiplicative by the coefficient formula for a product.
Substituting $x=pX$ gives a logarithm of norm at most $|p|$,
so the defining exponential converges there by the factorial
bound. Thus the formal identity holds on the whole closed
polydisc, including its boundary.

More generally take $x$ to be any polynomial independent of
$W$ with coefficients in $p\mathcal O$. For $n\ge1$ the
$n$th summand is divisible by $W$ and every coefficient has
valuation at least
\[
            n-v_p(n!)\ \ge\ n(p-2)/(p-1).
\]
Indeed $b$ is a unit and the numerator of the binomial
polynomial is a product of integral linear factors, one of
which is $W/b$. In particular the series differs from one
by a multiple of $pW$ in the completed integral polynomial
ring. Modulo $p^a$ for an integer $a\ge1$ it suffices to retain
$n<\lceil a(p-1)/(p-2)\rceil$. This applies in particular
to $x=B(X)^b-1$ and gives one truncation for all the choices
of coordinates in $J$. The same bound holds pointwise for
$x\in p\mathcal O_{\C_p}$.

Use tuples of matrices $Y_\sigma$ over $\C_p$
satisfying the following conditions for some
$z\in\mathfrak o\setminus\{0\}$,
\[
    |Y_{\sigma,ij}|\le |z|,\qquad
       \big(Y_{\sigma,i0}/\sigma(z)-\mathbf 1_{i=0}\big)_\sigma
                   \in J\quad(0\le i<N).
\]
Then $T(Y)=\prod_{\sigma\in S} Y_{\sigma,00}$
belongs to the indicated domain by
\eqref{halfunit9}. Indeed it is the product of the relative
norm of $z$ in the chosen embedding with a value of $B$.
In particular $v_p(T(Y))=(d/2)v(z)/e_F=(f/2)v(z)$ is an
integer, since the residue field contains $\mathbf F_{p^2}$.
Set $a_\sigma=Y_{\sigma,00}$ and, within each
embedding, write
\begin{equation}\label{clearcol9}
 Y=\begin{pmatrix}
      a&h\\ au&Z+uh
    \end{pmatrix},\qquad u_i=Y_{i0}/a\quad(i>0).
\end{equation}
Writing the first column as $\sigma(z)(1+c_0,c_1,\ldots,c_{N-1})$
componentwise, we have $u_i=c_i/(1+c_0)\in J$. Moreover
$|a_\sigma|=|z|$ and $Z_{ij}=Y_{ij}-u_i h_j$ for $i,j>0$
has absolute value at most $|z|$. Conversely, choose $c_0$
and the $u_i$ independently in $J$, put
$a_\sigma=\sigma(z)(1+c_{0,\sigma})$, and choose all entries of
$h,Z$ independently in the balls of radius $|z|$. Then
$(1+c_0)u_i\in J$, and \eqref{clearcol9} recovers an admissible
tuple. In particular for $z=1$ the $h,Z$ coordinates range
over full unit balls.

\subsection{The completed coefficient lattice}\label{crlat9}
\sectionopening{In this subsection, we define the completed coefficient lattice $\mathcal V$ from the functions \eqref{crgen9}, describe it modulo $\pi^r$ as a direct sum of free modules over $(\mathcal O/\pi^r)[W]$ compatibly with the specializations $W=w$, and prove that a monoid containing $I$ and every $t_{\mathbf n}$ acts integrally on it, smoothly on $I$ modulo $\pi^r$ (Lemma~\ref{cract9}).}

For a weight $\mu_0\ge\mu_1\ge\cdots\ge\mu_{N-1}=0$
use the polynomial vector
$v_\mu(Y)=\rho_\mu(Y)v_+$ in the exterior
tensor of \S\ref{ordacts9} at one embedding.
Its entries are products of minors in the
initial columns. Write $L=\sum_{i>0}\lambda_i$.
Each coordinate of $v_\lambda(Y)$ is
$a^{\lambda_0}$ times a polynomial in $u,Z$,
homogeneous of degree $L$ in $Z$. Indeed one
subtracts multiples of the first column to
clear $h$ in all the initial wedges. The
number of first columns is $\lambda_0$ and
the other columns contribute $L$.

Take the $E[W]$-linear span of
\begin{equation}\label{crgen9}
 [T(Y)]_W
 \prod_{\sigma\in\Sigma}
   r_\sigma v_\lambda(Y_\sigma)
 \prod_{\sigma\in S}\prod_{i>0} u_{\sigma,i}^{m_{\sigma,i}}
          \qquad(m_{\sigma,i}\ge0),
\end{equation}
where $r_\sigma$ are coordinate rows. Complete
in the supremum norm in $Y$ and $W$ in
the full closed unit ball of $\C_p$,
and take the closed unit ball $\mathcal V$.
Removing the common factor
$[T(Y)]_W\prod_\sigma a_\sigma^{\lambda_0}$
leaves polynomials in $W$, the independent
coordinates of $u_i\in J$, and the $Z$ entries.
The norm is exactly the maximum coefficient
norm of these polynomials. For $z=1$ the common
factor has absolute value one, and a polynomial
of maximum coefficient norm one has a nonzero
value modulo the maximal ideal somewhere on the
unit polydisc, by infinitude of the residue field
of $\C_p$. This infinitude already follows from
the distinct reductions of roots of unity of
orders prime to $p$, since a nontrivial such
root cannot be congruent to one by the binomial
formula. Scaling proves the general norm identity.
The other $z$ cannot increase it by homogeneity.

After removing the common factor and omitting
$W$, the polynomial span is graded by total
degree $m$ in $u$. Indeed scaling $u$ by a
common scalar acts on each minor through the
diagonal acting on its lower rows, after the
fixed contribution from $Z$ is taken out.
Equivalently, each initial minor after clearing
is either independent of $u$ or linear homogeneous
in $u$, according as it contains row zero or
does not. The linear change to the independent
coordinates preserves degrees. In degree $m$ the
span is finite dimensional by the fixed degrees
in $Z$. Let $V_m$ be its unit ball. This is a
finite free $\mathcal O$-module by intersection
with the polynomial lattice, spanning the given
space by clearing denominators.

The independent coordinates of $J$ are used to measure the norm.
They do not enlarge the polynomial span. For instance, when
$\lambda=0$, its part of degree one in a fixed $u_i$ is spanned
by the $|S|$ forms $u_{\sigma,i}$ for $\sigma\in S$. They are
independent rows of the embedding matrix, but there are $d$
independent ball coordinates. Thus intersecting the actual
span with the integral polynomial lattice is essential.

Choose an $\mathcal O$-basis of each $V_m$. The unit ball
$\mathcal V$ of the completion
is described by coefficients in
$\mathcal O\langle W\rangle=\{\sum_n c_nW^n:c_n\in\mathcal O,\ c_n\to0\}$,
one series for each basis vector, tending to
zero in maximum norm as $m\to\infty$. Indeed
a lattice basis gives the maximum norm on each
piece, since a vector of norm $<1$ is divisible
by $\pi$ there. Distinct pairs of degrees in
$W,u$ have disjoint monomials. In particular,
modulo $\pi^r$ the module is a direct sum of
free copies of $(\mathcal O/\pi^r)[W]$. Indeed only finitely
many coefficients survive at any fixed precision, every finite
list lifts, and dividing a family of coefficients divisible by
$\pi^r$ by this scalar preserves convergence to zero.

For $w\in\mathcal O$, evaluation gives an isomorphism
\[
  \mathcal V/(W-w)\mathcal V \ \longrightarrow\ \mathcal V_w ,
\]
where the right side denotes the completed unit ball of the
specialized functions. The norm computation on $z=1$ still
applies since the common factor at $w$ has absolute value one
there. Thus the right side has the same description by the
chosen bases with scalar coefficients tending to zero. They
lift by constant series. To identify the kernel, on each
coefficient series $F=\sum_n c_n W^n$ use
\[
 \frac{F(W)-F(w)}{W-w}
     =\sum_{j\ge0}\left(\sum_{n>j}c_n w^{n-1-j}\right) W^j .
\]
The coefficient at $j$ has norm at most $\sup_{n>j}|c_n|$.
Hence this division preserves both convergence in $j$ and
decay across the basis, proving the kernel assertion.
Reduction and specialization agree with this
description for every $r$. The direct sum
description also defines the coefficient module
over any $\mathcal O$-algebra with nilpotent $p$
and a chosen image of $W$. Indeed if $p^a=0$ in that
algebra, the scalar extension over $\mathcal O[W]$ factors
through reduction modulo $\pi^{a e_{\mathcal O}}$. The same
basis therefore works without a flatness hypothesis.

\begin{lem}\label{cract9}
For $g\in G$ with $0<|g_{00}|\le1$,
$|g_{ij}|\le |g_{00}|$ and $|g_{i0}|<|g_{00}|$
for $i>0$, define
\[
           A(g)P(W,Y)=\omega(\det g)^k
                  P\bigl(W,(\sigma(g)Y_\sigma)_\sigma\bigr).
\]
These matrices form a monoid containing $I$
and every $t_{\mathbf n}$. The formula gives
an integral right action on $\mathcal V$,
smooth on $I$ modulo $\pi^r$ with a single
congruence subgroup acting trivially on the
whole reduction.
\end{lem}
\begin{proof}
Dividing by $g_{00}$ gives an integral matrix
whose first column is the initial basis vector
modulo $\varpi$. Multiplication proves the
monoid assertion and multiplicativity of
$|g_{00}|$. The domain of $Y$ is preserved
with $z$ replaced by $g_{00}z$ because the new
errors in the first column are integral matrix
combinations of elements of $J$ plus elements
of $J$. Hence the action is norm decreasing.

For preservation of the completed span, put
$\gamma=g/g_{00}$ and
$D_\sigma=1+\sum_{j>0}\sigma(\gamma_{0j})u_{\sigma,j}$.
The new ratios are
\[
           \frac{\sigma(\gamma_{i0})+
                    \sum_{j>0}\sigma(\gamma_{ij})u_{\sigma,j}}
                        {D_\sigma}.
\]
For $\sigma\in S$ these are uniform limits of
polynomials in the allowed ratio coordinates
by the geometric series. The quotient of the
weight factors is
\[
       [\Nm_{F/F_0}(g_{00})]_W
                          \left[\prod_{\sigma\in S}D_\sigma\right]_W
\]
using the selected embedding on the norm.
The second argument is in $1+p\mathcal O_{\C_p}$
by \eqref{halfunit9}, since $(D_\sigma-1)_\sigma\in J$.
Apply the binomial truncation following \eqref{pwint9}
directly to $x=(\prod_{\sigma\in S}D_\sigma)^{p^2-1}-1$.
The pointwise bound is uniform, and every truncation is
a polynomial over $E$ in $W$ and the ratios indexed by $S$
alone. The norm factor is approximated in the same way using
its unit part. No independent ball coordinate outside the
allowed span has been adjoined.
At every embedding, including those outside $S$, one has
$v_\lambda(\sigma(g)Y_\sigma)=
 \rho_\lambda(\sigma(g))v_\lambda(Y_\sigma)$ by exterior
multiplication. These facts prove the assertion
on generators and then by continuity.

More explicitly, for every integer $a\ge1$ we claim
\[
  (A(g)-1)\mathcal V\subset p^a\mathcal V
     \qquad\bigl(g\equiv 1\bmod p^a\varpi\mathfrak o\bigr).
\]
Work on the $z=1$ polydisc. Then
$\gamma_{ij}-\mathbf 1_{i=j}\in p^a\varpi\mathfrak o$,
so $D-1\in p^aJ$. Subtracting $D_\sigma u_{\sigma,i}$
from the numerator of the transformed ratio gives a tuple
in $p^aJ$, since the constant term is in the embedded
$p^a\varpi\mathfrak o$ and $J$ is closed under multiplication.
Division by $D$ preserves $p^aJ$. Thus the independent ball
coordinates change by at most $|p|^a$. The entries of $Y$
change by at most this amount as well, so the formula
$Z_{ij}=Y_{ij}-u_i h_j$ gives the same bound for $Z$.
Each $a'_\sigma/a_\sigma=\sigma(g_{00})D_\sigma$ differs
from one by at most $|p|^a$. The weight factor ratio has
the same property by the logarithm and exponential, as does
$\omega(\det g)^k$ by the determinant formula for the norm.
An integral monomial changes by at most $|p|^a$ by telescoping
its factors. This persists for integral polynomials and their
uniform limits. The norm identity on $z=1$ proves the claim.
In particular $K_{1+e_F\lceil r/e_{\mathcal O}\rceil}$ acts
trivially on the entire reduction modulo $\pi^r$.
\end{proof}

\subsection{The algebraic subspace and decay on the quotient}
\sectionopening{In this subsection, we define the algebraic sublattice $\mathcal A_w$ of $\mathcal V_w$ obtained by intersecting with the rational span of \eqref{algslice9}, show that it is a direct summand invariant under the monoid of Lemma~\ref{cract9}, and prove the bounds \eqref{decaybound9} for $A(\Delta_{\varpi^n})$ on the quotient $\mathcal V_w/\mathcal A_w$ together with a finiteness property modulo $\pi^r$ (Lemma~\ref{decay9}).}

Fix $w\in(p^2-1)\Z_{\ge0}$ as in \eqref{pwint9}. Use at $\sigma$
the weight
$\mu_\sigma=\lambda+w\mathbf 1_{\sigma\in S}
(1,0,\ldots,0)$. Let $\mathcal A_w$ be the intersection
of $\mathcal V_w$ with the $E$-span of
\begin{equation}\label{algslice9}
     [T(Y)]_w\, T(Y)^{-w}
               \prod_{\sigma} r_\sigma v_{\mu_\sigma}(Y_\sigma).
\end{equation}
This span is in $\mathcal V_w[1/p]$, because
the additional factors in the exterior tensor
are $w$ copies of the first column for each
$\sigma\in S$. After dividing by $a_\sigma^w$
these give polynomials in precisely the allowed
ratios. In particular $\mathcal A_w$ is
a saturated finite lattice supported in degrees
$m\le d\lambda_0+|S|w$. Indeed at each embedding there
are $\lambda_0$ original wedges, with at most one ratio
from each, and the additional first columns at the selected
embeddings give at most $|S|w$ further ratios. Each coordinate
product is homogeneous in the ratios after removing the common
factor, since each cleared minor is homogeneous of degree
zero or one. Thus every degree projection preserves the
algebraic span and, being norm decreasing, its lattice.
Consequently $\mathcal A_w$ is a finite direct sum of its
intersections with the $V_m$. It is a direct summand
as an $\mathcal O$-module, since the quotient
inside that finite sum is torsion free. The
quotient $\mathcal V_w/\mathcal A_w$ is the
completed direct sum of a finite free module
and the $V_m$ of large degree, so its reduction
modulo $\pi^r$ is free over $\mathcal O/\pi^r$.

This lattice is invariant under the monoid of
Lemma~\ref{cract9}. Indeed \eqref{pwint9} identifies
the initial scalar in \eqref{algslice9} with
$p^{-w v_p(T(Y))}$. On replacing $Y$ by $gY$
the ratio of these scalars is
$p^{-w v_p(\Nm_{F/F_0}(g_{00}))}$ by the
formula for $D_\sigma$. It is independent of
$Y$ and is one on $I$. The span is therefore
stable by the tensor action with this scalar
and the determinant character, and intersecting
with the unit ball proves invariance. On $I$
this is an integral lattice in an algebraic
representation over $E$. To see this directly,
on restriction to the $z=1$ polydisc the initial
scalar is one. The tuples there contain a
product of small open balls in all matrix
entries by invertibility of the embedding
matrix. A polynomial vanishing there is zero
by induction on its variables. Thus all linear
relations between the displayed coordinates
are polynomial identities and persist under
left multiplication by arbitrary invertible
matrices at the embeddings. The determinant
character on units is the corresponding product
of determinant powers. Passing from the right
to the left action uses inversion.

For $t\in\mathfrak o\setminus\{0\}$ put
$\Delta_t=\operatorname{diag}(1,t,\ldots,t)$ and
write
\[
             g_*=\lambda_0-\lambda_1+w+1
                         = H_0-H_1+w .
\]
Let $P_{<g_*}$ denote projection onto degrees
less than $g_*$ in the ratios after removal
of the common factor, then reinserting that
factor.

\begin{lem}\label{decay9}
The image of $P_{<g_*}$ on $\mathcal V_w$ lies
in $\mathcal A_w$. With the quotient norm on
$\mathcal V_w[1/p]/\mathcal A_w[1/p]$ one has
\begin{equation}\label{decaybound9}
 \begin{aligned}
 (|q|^L|\varpi|^{g_*})^n
       &\le \big\|A(\Delta_{\varpi^n})\big\|_{\rm quot}\\
       &\le |q|^{n L}|p|^{g_*\lfloor n/e_F\rfloor}
       \le p^{g_*}\big(|q|^L|\varpi|^{g_*}\big)^n
                       \qquad(n\ge0).
 \end{aligned}
\end{equation}
Moreover, for each $r$ some power of $A(\Delta_\varpi)$
on $\mathcal V$ modulo $\pi^r$ factors through
a finite free module over $(\mathcal O/\pi^r)[W]$.
\end{lem}
\begin{proof}
Consider a generator in \eqref{crgen9} of ratio
degree $m<g_*$. It is homogeneous by the minor
description. At each $\sigma\notin S$ keep its
original factors. At each $\sigma\in S$ expand
any initial minor omitting row zero along the
first column of the cleared matrix. After taking
out $a_\sigma$ each resulting term is a single
ratio times a minor of $Z_\sigma$ in its initial
columns. A minor containing row zero gives just
such a minor of $Z_\sigma$, including the empty
minor. In the raised tensor at that embedding
there are $\lambda_0-\lambda_1+w$ factors of
exterior degree one. In all higher exterior
degrees use row zero together with the rows
of the required $Z_\sigma$ minor. Use one
degree-one factor per ratio, including the
extra powers in \eqref{crgen9}, and take row
zero in the unused factors. There are enough,
since at each embedding at most $m$ ratios occur.
After division by $a_\sigma^w$ this reproduces
the given term, with the powers of $a_\sigma$
restored. Thus the generator is a linear
combination of \eqref{algslice9}. The degree
projection has norm at most one. Passing to the
closure and intersecting with the unit ball
gives the asserted inclusion.

Under $\Delta_{\varpi^n}$ each $Z_\sigma$ scales
by $\sigma(\varpi)^n$ and each $u_i$ by the
tuple of these scalars. The common factor is
unchanged and the determinant character has
norm one. The $Z$ degrees give the scalar of
norm $|\varpi|^{ndL}=|q|^{nL}$. On each
copy of $J$ multiplication by $\varpi^n$
has matrix divisible by $p^{\lfloor n/e_F\rfloor}$
in the chosen coordinates, since
$\varpi^n\varpi\mathfrak o\subset
p^{\lfloor n/e_F\rfloor}\varpi\mathfrak o$.
Thus on $V_m$ the additional factor in the
operator norm is at most
$|p|^{m\lfloor n/e_F\rfloor}$. The map preserves
each degree by the linear substitution. Since
$A(\Delta_{\varpi^n})$ preserves $\mathcal A_w$ and
$P_{<g_*}x\in\mathcal A_w[1/p]$, applying
this estimate to $1-P_{<g_*}$ and taking the infimum
over representatives gives \eqref{decaybound9}.
The same calculation works with $W$ variable.
For $n=e_F$ the part in degree $m$ has norm at most
$|p|^{e_F fL+m}$. Thus modulo $\pi^r$ it suffices to retain
\[
      0\le m<\max\{0,\lceil r/e_{\mathcal O}\rceil-e_F fL\}.
\]
Projection to these degrees followed by the restricted action
gives the asserted factorization, by the basis description in
\S\ref{crlat9}. An empty range means the zero map.

For the lower bound choose one $\sigma_*\in S$.
Use the top coordinate in every tensor and the
extra factor $u_{\sigma_*,1}^{g_*}$ in
\eqref{crgen9}. This is an eigenvector for
$A(\Delta_\varpi)$ with eigenvalue of absolute value
$|q|^L|\varpi|^{g_*}$, by the same scaling.
It has nonzero image in the quotient. Indeed
restrict to $a_\sigma=1$, $h_\sigma=0$,
$Z_\sigma=1_{N-1}$, with all ratios zero except
$u_{\sigma_*,1}=t$. All sufficiently small $t$
are allowed because $J$ contains a neighborhood
of zero. On this line the top minors are one,
so the function becomes $t^{g_*}$. In the raised
tensor all initial wedges of size at least two
are constant there, since adding $t$ times the
second vector to the first leaves those wedges
unchanged. Hence every function in the algebraic
span has degree at most $g_*-1$ on this line.
This proves the lower bound.
\end{proof}

For $e_F\mid n$ the first two bounds in \eqref{decaybound9}
coincide, so the exponential rate is exact. The factor
$p^{g_*}$ on the far right accounts for ramification.

\noindent\textbf{Dependence on the residue class of the power.}
In fact after dividing by the exponential rate the norms are
eventually periodic. Put $R=|q|^L|\varpi|^{g_*}$ and let
$Q_m$ be the image of $V_m[1/p]$ in the quotient with its
quotient norm. For $0\le b<e_F$ put
\[
 C_b=R^{-b}\big\|A(\Delta_{\varpi^b})|_{Q_{g_*}}\big\|.
\]
Then $1\le C_b\le p^{b g_*/e_F}$ and
\[
 \big\|A(\Delta_{\varpi^n})\big\|_{\rm quot}=C_bR^n
 \quad\text{if}\quad n=e_F a+b,\qquad a\ge b g_*/e_F .
\]

\begin{proof}
Since the degree projections preserve the algebraic span,
the quotient is the completed direct sum of the $Q_m$ with
the maximum norm. Indeed only finitely many degrees need
adjustment by algebraic vectors, so taking the infimum in
those degrees separately gives the same quotient norm.
Each $Q_m$ is stable under $\Delta_t$ by the scaling formulas.
For $t\in\mathfrak o^\times$ this action is an isometry since
the inverse is also norm decreasing. For $t=p$ the action on
degree $m$ is multiplication by $p^{dL+m}$, since every
embedding fixes $p$ and $\omega(p)=1$. Writing
$\varpi^{e_F}=p u$ with $u$ a unit therefore gives
\[
 \big\|A(\Delta_{\varpi^n})|_{Q_m}\big\|
 =|p|^{a(dL+m)}\big\|A(\Delta_{\varpi^b})|_{Q_m}\big\|.
\]
The degrees below $g_*$ vanish in the quotient. In degree
$g_*$ the eigenvector in the proof of Lemma~\ref{decay9}
gives the lower bound for $C_b$, and \eqref{decaybound9}
gives the upper bound. Since $d=e_F f$, this degree contributes
exactly $C_bR^n$. For $m>g_*$ the preceding norm divided by
$R^n$ is at most
\[
                p^{b g_*/e_F-a(m-g_*)}
\]
by the degree estimate for the remaining $b$ steps. Under the
stated condition this is at most one. Taking the supremum over
the degrees proves the formula.
\end{proof}

\subsection{A comparison uniform in the depth of reduction}
\sectionopening{In this subsection, we define the Koszul complexes $\mathcal D(V)$ on the rotated operators of \eqref{critshift9}, prove that under \eqref{strictsm9} the map $\mathcal D(\mathcal A_w)\to\mathcal D(\mathcal V_w)$ has cone cohomology killed by a power of $p$ independent of the precision (Theorem~\ref{critcompare9}), and deduce that the complexes $\mathcal D(\mathcal V_w)$, also when obtained by specialization of a family, may be used in Corollary~\ref{psfull9} (Corollary~\ref{critfinish9}).}

Use the construction of $M$ in \S\ref{ordacts9}
with the right action just defined, and write
$M(V)$ for the compact induction of the
reduction of an $I$-lattice $V$. Write $U_j$
for \eqref{normu9} at $\mathbf n=\mathbf e_j$
using $A(g)$ itself, without division by
$b_{\mathbf n}$. The convolution calculation
\eqref{umult9} applies to these operators by
Lemma~\ref{cract9}.

Choose $e\ge0$, $z_i\in E^\times$ and
$x_i\in\mathcal O$ with
\begin{equation}\label{critshift9}
 x_i z_i=p^e q^{\lambda_i+l-i},\qquad
 y_0=x_l,\qquad y_i=x_{i-1}\quad(1\le i\le l).
\end{equation}
Put
\[
       c_j=p^{e(N-j)}q^{\binom{N-j}{2}},
       \qquad r_j=\prod_{i=j}^l y_i,
       \qquad T_j=c_j U_j-r_j .
\]
We fix this rotation throughout. We make no
assumption of invariance of the Koszul complex
under reordering the roots. For each reduction
define $\mathcal D(V)=\mathcal K(M(V);T_0,\ldots,T_l)$.

\begin{thm}\label{critcompare9}
Suppose
\begin{equation}\label{strictsm9}
                |\varpi|^{g_*}<
                |z_l|\,|q|^{H_0-H_l}.
\end{equation}
Then the map
$\mathcal D(\mathcal A_w)\to\mathcal D(\mathcal V_w)$
has cone cohomology killed by $p^a$ for a fixed
$a$, independent of $r$ in the reductions
$\mathcal O/\pi^r$. More precisely, put
\[
 b_0=eN+f\left(\binom N2+\lambda_0+L\right),\qquad
 b_1=e(N-1)+f\left(\binom{N-1}2+L\right).
\]
One may take $a=b_0+(e_F-1)(b_0-b_1)$, independently
of the roots and of $w$.
\end{thm}
\begin{proof}
Set $V=\mathcal V_w/\mathcal A_w$ with its
quotient lattice. It is torsion free. Quotient
norms have values in $|E^\times|\cup\{0\}$,
since the norms upstairs do and the subspace
is closed. Thus a quotient class of norm at
most one has an integral representative.
The short sequence before compact induction
is split on modules at every precision and
remains exact on compact induction by coset
coordinates. It suffices to kill cohomology
of $\mathcal D(V)$, since that complex is
quasi-isomorphic to the cone by projecting
to the quotient, with remaining kernel the
cone of the identity.

For estimating divisions, use the integral
direct sum in coset coordinates before reduction.
The functions here have finite support modulo
$I$ and the given right transformation law.
No discreteness of the integral representation
is required. Give them the maximum norm, which
is independent of representatives since $I$
acts isometrically. The formula for $U_j$
still makes sense, by the finite coset sums.
Two bounds suffice.
\begin{enumerate}
\item $U_0$ is a translation times a scalar of
absolute value $|q|^{\lambda_0+L}$. Indeed its
double coset is central modulo $I$, and scaling
$Y$ by the embeddings of $\varpi$ multiplies
\eqref{crgen9} at $w$ by the scalar
\[
             [\Nm_{F/F_0}(\varpi)]_w
                     \Nm_{F/\Q_p}(\varpi)^{\lambda_0+L},
\]
apart from the unit determinant character.
\item For every $n\ge0$ we have
\[
 \|U_1^n\|\le |q|^{nL}|p|^{g_*\lfloor n/e_F\rfloor}.
\]
In fact the power is given by one convolution
on $I \Delta_{\varpi^n} I$ by \eqref{umult9}.
Every summand satisfies the bound by
Lemma~\ref{decay9} and isometry on $I$.
The number of summands changes nothing in
the nonarchimedean maximum norm. The lower
bound from \eqref{decaybound9} applies as well.
Take the function supported on $I$ with value
at one the nonzero quotient vector constructed
in the proof of Lemma~\ref{decay9} and evaluate
its image at $\Delta_{\varpi^n}$. Only the coset $I$ as argument
contributes there.
\end{enumerate}

Write $\beta$ for the central scalar including
$c_0$ and the determinant unit, so
$|\beta|=|c_0 q^{\lambda_0+L}|$. Thus
$v_p(\beta)=b_0$ and $v_p(c_1q^L)=b_1$.
Write $c_0U_0=\beta\tau$, where $\tau$ translates the
coset argument by the inverse central uniformizer. If
$|r_0|<|\beta|$, then $T_0$ is $\beta$
times an invertible operator on every reduction.
Indeed after extracting the translation the
remaining factor is one minus a multiple of
its inverse by $r_0/\beta$, and that multiple
is nilpotent modulo $\pi^r$. The inverse of the remaining
factor is the finite geometric sum in $(r_0/\beta)\tau^{-1}$.
It commutes with every $T_j$ because the translation is central.
Multiplying by $\tau^{-1}$ gives an inverse up to $\beta$.
In the other case $|r_0|\ge|\beta|$ use
$\lambda_0+l=H_0-H_l$ and $\lambda_l=0$ to get
\[
       |y_0\varpi^{g_*}|
            < |p^e q^{\lambda_0+l}|,\qquad
       |r_1|=\frac{|r_0|}{|y_0|}
            >|c_1 q^L\varpi^{g_*}|.
\]
Here $c_0/c_1=p^e q^l$.
Choose $n_0=e_F$. For this power the floor in
\eqref{decaybound9} is exact.

The same estimate
on every double coset summand gives
$\|(c_1 U_1/r_1)^{n_0}\|\le
|c_1 q^L\varpi^{g_*}/r_1|^{n_0}<1$.
Then
$B=(c_1U_1)^{n_0}/r_1^{n_0}$ sends the integral
direct sum into $\pi$ times itself and preserves
finite support modulo $I$. It commutes with the
other translations since the integral module
is torsion free. On reduction $B^r=0$, so $1-B$ has
inverse $\sum_{i=0}^{r-1}B^i$. To keep track of the
denominators put $s=v_p(r_1)$. We have
$0\le s\le b_0$ since $|r_1|\ge |r_0|\ge|\beta|$.
For $0\le j<n_0$ the preceding convolution bound gives
\[
 \left\|p^a\,\frac{(c_1 U_1)^j}{r_1^{j+1}}\right\|
       \le p^{-a+s+j(s-b_1)}\le1 .
\]
Indeed $b_0-b_1=e+f(\lambda_0+l)\ge0$ and
$j\le e_F-1$. Thus each of these fractions, first formed
over $E$, preserves the integral direct sum. Denote their
sum by $P$. Telescoping before reduction gives
\[
               T_1 P=P T_1=-p^a(1-B).
\]
On reduction, $-P\sum_{i=0}^{r-1}B^i$ is an inverse up to
$p^a$, commuting with all the $T_j$. No infinite series
of translates is required on the integral direct sum.

In the first case $\beta$ divides $p^a$, so rescaling the
partial inverse there gives the same scalar. In either case
let $S$ denote the resulting endomorphism and $i$ the chosen
index. Insert $i$ by left exterior multiplication and apply
$S$ to the coefficients. In the anticommutator with the
Koszul differential, deleting an index other than $i$ cancels
between the two orders, since $S$ commutes with that operator.
Deletion of $i$ gives $T_iS=ST_i=p^a$ on the summands without
and with $i$, respectively. This contracts $\mathcal D(V)$
up to $p^a$ and proves the assertion for the cone.
\end{proof}

\begin{cor}\label{critfinish9}
In Corollary~\ref{psfull9} one may also use
the complexes $\mathcal D(\mathcal V_w)$ at
finitely many places, for the fixed data
of Theorem~\ref{critcompare9}. In particular
the data may arise by specialization in
Proposition~\ref{famprod9} of the coefficient
lattice $\mathcal V$ with the weight and the
$x_i$ in the family ring $B$, using a coefficient
map $\mathcal O\to B$ compatible with the
point. It suffices that
\eqref{critshift9} and \eqref{strictsm9} hold
at the point. For $N=2b+1$ and $H_i=\kappa(b-i)$, the latter
condition is precisely
\[
               \frac{|z_l|}{p^{2fb\kappa}}>|\varpi|^{\kappa+w}.
\]
In particular it suffices to have the stronger
lower bound $|z_l|p^{-2fb\kappa}>|\varpi|$.
\end{cor}
\begin{proof}
Apply Corollary~\ref{removeaux9} first. To check the
identification of its resulting coefficients, write $W_B$ for
the weight in $B$. At a given stage both routes from
$\mathcal O[W]$ to $\mathcal O_\lambda$ send $W$ to the
reduction of $w$, one via $W_B$ and the other by evaluation.
Thus by associativity of scalar extension and \S\ref{crlat9},
\[
 (\mathcal V\otimes_{\mathcal O[W]} B_\lambda)
       \otimes_{B_\lambda}\mathcal O_\lambda
     \simeq\mathcal V_w/\pi^{n_\lambda}\mathcal V_w .
\]
The maps respect the monoid action because substitution
in $Y$ commutes with evaluation in $W$. Compact induction
commutes with this change by its direct sum over cosets.
The sums defining each translation are finite on a given
function, and the coefficients of the Koszul differentials
are polynomial in the roots. Thus the comparison holds for
the complexes, without dividing by a root over $B$. The
divisions in Theorem~\ref{critcompare9} are made over $E$
at the fixed point before reducing its integral operators.
The coefficient maps are equivariant, the
cones are bounded with free terms, and the
bounds in Theorem~\ref{critcompare9} apply at
all precisions. Use \S\ref{uniformcone9} at
one place at a time, leaving the other bounded complexes
in the tensor product. Each inclusion has cone in degrees
$-N-1,\ldots,0$ and acts away from the Hecke places in
\eqref{chainpoly9}. The resulting complexes
have terms induced from the fixed algebraic
lattices $\mathcal A_w$, so the same finite
filtration as in Corollary~\ref{psfull9} proves
the assertion. Each additional critical place contributes
$N$ indices to the integer $D$ in that filtration. Finally
$H_0-H_l=2b\kappa$ and $g_*=\kappa+w\ge1$ in the indicated
special case, giving both stated inequalities.
\end{proof}

At a conjugate pair with the same local field
and opposite choices of side $s$ in
\S\ref{ordchar9}, take the varied embeddings
over the corresponding opposite embeddings
of $F_0$. The central exponent at one embedding
in cohomology changes by $-s w$ on the varied
half and stays unchanged on the rest, by
\eqref{algslice9}. Indeed the first-column factors contribute
$w$ to the right scalar exponent and the normalizing factor
is one on units. The two inversions from the left action and
duality cancel, leaving the sign $-s$ from $\alpha$. Hence
for weights $w_+,w_-$ at the two places the change in the
total exponent is $d(w_--w_+)/2$. In particular equal weights
preserve the central condition whenever it held before the
change. For several pairs it is the sum of these changes
that enters \eqref{scalarweight9}.

A necessary condition for support at any
such point is $\prod_i|z_i|=1$. In fact on the
full coefficient module the same scalar
calculation for $U_0$ applies. If $|r_0|\ne
|\beta|$, extract the larger of the two scalars
and use the finite geometric series on each
reduction, extracting the translation as well
if its coefficient is the larger. This gives
a contraction up to the larger scalar on the whole Koszul
complex, which precludes support after taking
products and specializing by \S\ref{uniformcone9}.
Indeed its terms are free by \S\ref{crlat9} and the coset
description, so one may apply that comparison to the map
from zero. By \eqref{critshift9} one has
$|r_0|=|\beta|/\prod_i |z_i|$, proving the claim.

For all $1\le j\le l$ support also requires
\begin{equation}\label{ordbound9}
        |r_j|\le |c_j|\,|q|^{\sum_{i\ge j}\lambda_i}.
\end{equation}
Indeed on the full coefficient lattice
$A(t_{\mathbf e_j})$ is bounded by the last
power of $|q|$. In a cleared minor of size $a$,
the $a-1$ columns from $Z$ use at least
$\max(a-j,0)$ rows with index at least $j$.
Consequently each surviving monomial at a
given embedding contains at least
\[
        \sum_{a=1}^{N-1}(\lambda_{a-1}-\lambda_a)
                   \max(a-j,0)=\sum_{i\ge j}\lambda_i
\]
entries of $Z$ in those rows. This property
persists in linear combinations and in the
closure by the coefficient norm. Scaling the
rows by $\sigma(\varpi)$ contributes the required
factor over the embeddings. Substitution on the
ratio coordinates preserves their unit balls
in the lattice coordinates, so cannot increase
the remaining norm. By the same coset argument
as before the bound holds also for $U_j$.
In fact this operator bound is attained. Take the top
coordinate of every initial wedge in \eqref{crgen9} with
no extra ratios at weight $w$. Its norm is one, as seen
at the identity. In the top minors of size $a$ exactly
$\max(a-j,0)$ rows are scaled by $\sigma(\varpi)$.
The first entry and the weight factor are unchanged for
$j\ge1$. This function is therefore an eigenvector of
$A(t_{\mathbf e_j})$ of the asserted norm. Using it as
the value at one of a function supported on $I$ and
evaluating the convolution at $t_{\mathbf e_j}$ proves
attainment for $U_j$ as well.

If \eqref{ordbound9} failed, division of
$c_j U_j$ by $r_j$ would give a strict contraction
on the integral direct sum. Its $r$th power vanishes
modulo $\pi^r$, so the finite geometric sum gives an inverse
of $T_j$ up to $r_j$, commuting with all the translations.
Exterior insertion as in Theorem~\ref{critcompare9} then
excludes support.

In the original ordering the entire set of inequalities
\eqref{ordbound9} is equivalent to
\[
 \prod_{i=j-1}^{l-1}|z_i|
       \ \ge\ |q|^{H_{j-1}-H_l}
                   \qquad (1\le j\le l).
\]
Indeed $r_j=\prod_{i=j-1}^{l-1}x_i$ for $j\ge1$. On substituting
\eqref{critshift9} the powers of $p^e$ cancel. The difference
of the two exponents of $|q|$ is
\[
 \sum_{i=j-1}^{l-1}(H_i-H_l)
       -\sum_{i=j}^{l}(H_i-H_l)=H_{j-1}-H_l,
\]
where the second sum equals
$\binom{N-j}{2}+\sum_{i\ge j}\lambda_i$.
In particular $z_l$ is omitted from every product on the left.
Taking $j=1$ and
using the central equality shows that at a
supported point in \eqref{strictsm9} one has
\[
      |\varpi|^{g_*} < |z_l|\,|q|^{H_0-H_l}\le 1.
\]
Conversely, with $F,H_i$ fixed, for any lower
bound $|z_l|\ge c>0$ independent of $w$,
the strict lower inequality is automatic at
all sufficiently large $w$. This observation
is not uniform in the ramification of $F$.

The comparison starts with support for the
complex with the specified roots and a
classical weight. Neither the strict inequality
alone nor the existence of a crystalline module
asserts that support.

\section{Permutation of the roots}\label{permsec9}
\sectionopening{In this section, we prove integral relations in the Iwahori double coset algebra and use them to show that, under divisibility conditions on the roots, permuting the roots in the Koszul complexes $\mathcal T_e$ changes them only up to chain maps in both directions whose composites are homotopic to a bounded power of $p$ (Theorem~\ref{perm9}); for the ordinary character this relates the principal series to the rotated operators of \eqref{critshift9} (Corollary~\ref{permord9}).}

The integral comparison of this section connects the rotation in
\eqref{critshift9} with the ordinary resolution.
We specify which permutations are available
before passing to algebraic coefficients.

\subsection{Integral relations for double cosets}
\sectionopening{In this subsection, we work in the algebra of Iwahori double cosets, prove the length formula \eqref{mlen9} and the quadratic relation \eqref{quadperm9}, and construct integral elements $X_i$ satisfying the tail identities \eqref{tailperm9} with the translation operators $U_j$ and the relations $S_iX_iS_i=qX_{i+1}$.}

Work first in the free abelian group on $I$
double cosets of $G$. Write $[g]$ for the
double coset of $g$. If $x$
runs through representatives of $IgI/I$
and $y$ through those of $IhI/I$, the
multiplicity of $aI$ in the list $xyI$ is
independent of the representatives and constant
on $IaI/I$. Use this multiplicity as coefficient
of $[a]$ in $[g][h]$. Independence follows by
permutation of the second list, and associativity
by enumerating triples. In this algebra
\begin{equation}\label{lengthadd9}
   [g][h]=[gh]\quad\text{if}\quad
    n(gh)=n(g)n(h),\qquad n(g)=[I:I\cap gIg^{-1}].
\end{equation}
Indeed every right coset in $IghI$ occurs,
and this accounts for the entire list.

For a monomial matrix with
$g e_j=\varpi^{d_j}e_{\sigma(j)}$ put
$D_a=d_{\sigma^{-1}(a)}$. Then
\begin{equation}\label{mlen9}
 n(g)=q^{\ell(g)},\quad
 \ell(g)=\sum_{a<b}
   |D_a-D_b+\mathbf 1_{\sigma^{-1}(a)>\sigma^{-1}(b)}|.
\end{equation}
In $I$ an entry in position $(a,b)$ off the
diagonal must have valuation at least
$\mathbf 1_{a>b}$. The second subgroup imposes
the bound $D_a-D_b+\mathbf 1_{\sigma^{-1}(a)>
\sigma^{-1}(b)}$. The two differences from
the original bounds for the pair of opposite
positions are negatives of each other.
For $a<b$ write $m$ for the signed quantity inside the
absolute value in \eqref{mlen9}. The two increases in the
lower bounds upon intersection are $\max(m,0)$ and
$\max(-m,0)$. Both groups require diagonal units, and the
off-diagonal bounds impose no further determinant condition
because the reduction in $I$ is upper triangular. Modulo
$\varpi^h$ with $h$ larger than all the bounds, both $I$
and the intersection contain the kernel of reduction and
these entries vary independently. The pair therefore contributes
$q^{|m|}$ to the index, proving \eqref{mlen9}.

Let $S_i=[s_i]$ where $s_i$ exchanges $i$ and
$i+1$, for $0\le i<l$. Then
\begin{equation}\label{quadperm9}
                     S_i^2=(q-1)S_i+q.
\end{equation}
Indeed $1+S_i$ is the sum for the subgroup
stabilizing all parts of the standard residue
flag except the intermediate subspace of
dimension $i+1$. Over the residue field there
are $q+1$ such intermediate subspaces, and
the upper triangular subgroup is transitive
on those different from the standard one by
the elementary two by two action. This proves
the description and $(1+S_i)^2=(q+1)(1+S_i)$
by counting, which gives \eqref{quadperm9}.

Write $U_i=[t_{\mathbf e_i}]$ for $0\le i\le l$
and $U_N=1$. They commute by \eqref{umult9}.
Define $c_i$ here to be the permutation fixing
positions below $i$, sending $i$ to $l$ and
$j>i$ to $j-1$. Let $y_i$ be its monomial
matrix with the $i$th column multiplied by
$\varpi$. Set $C_i=[c_i]$, $Y_i=[y_i]$.
These $c_i,y_i,C_i,Y_i$ are unrelated to the
scalars in \eqref{critshift9}. We have
\begin{align}
 C_l&=1,\qquad C_{i+1}S_i=C_i,\qquad
                    Y_i S_i=Y_{i+1},\label{cywords9}\\
 Y_i U_{i+1}&=C_i U_i,\qquad
                 S_i U_j=U_j S_i\quad(j\ne i+1).
                                                    \label{cycomm9}
\end{align}
Here the relations with $S_i$ use $i<l$,
and the other product with $Y_i$ holds also
at $i=l$. We give the counts. Formula
\eqref{mlen9} gives lengths $l-i,i,i(N-i)$
for $c_i,y_i,t_{\mathbf e_i}$ respectively.
For $y_i$ the only nonzero contributions are
the pairs $(a,l)$ with $a<i$. The products
in \eqref{cywords9} agree as matrices with
the stated ones and the lengths add. In the
first relation of \eqref{cycomm9} the common
matrix has permutation $c_i$ and row exponents
one on rows $i,\dots,l$ and zero elsewhere.
The length is
\[
              i(N-i)+(l-i)=i+(i+1)(N-i-1).
\]
The last relation uses equal diagonal entries
in the adjacent positions, giving length one
more than the translation on either side.
These verifications prove the relations by
\eqref{lengthadd9}.

We carry out the cancellations in the free abelian group
of double cosets. Put $R_i=S_i-(q-1)1$. Then
$R_iS_i=S_iR_i=q\,1$ by \eqref{quadperm9}. In particular
left multiplication by $S_i$ is injective, since a free
abelian group has no $q$-torsion. So is left multiplication
by $C_i=S_{l-1}\cdots S_i$. Also $Y_0$ is a unit with
inverse $[y_0^{-1}]$. Indeed $y_0^{-1}$ sends $e_l$ to
$\varpi^{-1}e_0$ and $e_j$ to $e_{j+1}$ for $j<l$, so
\eqref{mlen9} gives length zero for both matrices.
By \eqref{cywords9} we have $Y_i=Y_0 S_0\cdots S_{i-1}$,
and hence $Y_i R_{i-1}\cdots R_0 Y_0^{-1}=q^i\,1$.

For each $i$ there is an integral element $B_i$ of the full
double coset algebra such that
\[
         U_i B_i=q^{h_i}\,1,\qquad
         h_i=\sum_{a=i}^l a .
\]
Start with $B_N=1$. Given $B_{i+1}$, set
$D=B_{i+1}R_{i-1}\cdots R_0Y_0^{-1}$, with an empty
reflection product for $i=0$. Then \eqref{cycomm9} gives
$C_iU_i D=Y_i U_{i+1} D=q^{h_i}\,1$. Multiply on the
right by $C_i$ and cancel $C_i$ on the left to obtain
the assertion with $B_i=D C_i$. Thus $Z U_i=0$ implies
$Z=0$ by multiplying on the right by $B_i$.

Define directly in this algebra
\[
             X_i=R_i\cdots R_{l-1}Y_i .
\]
For $i=l$ this means $X_l=Y_l$. In particular
\[
 X_i U_{i+1}=R_i\cdots R_{l-1} C_i U_i=q^{l-i} U_i .
\]
Any element $Z$ commuting with $U_i,U_{i+1}$ commutes
with $X_i$, since
$(ZX_i-X_iZ)U_{i+1}=q^{l-i}(ZU_i-U_iZ)=0$.
Apply this first to every $U_j$ and then to every $X_j$.
The resulting commuting elements satisfy
\begin{equation}\label{tailperm9}
         \prod_{a=j}^l X_a=q^{\binom{N-j}2} U_j .
\end{equation}
Indeed the empty tail is $U_N=1$, and multiplying the
tail beginning at $j+1$ by $X_j$ adds $l-j$ to the
exponent of $q$. Further, $Y_iS_i=Y_{i+1}$ gives
$S_iX_iS_i=qR_{i+1}\cdots R_{l-1}Y_{i+1}$.
For $j\ne i,i+1$, $S_i$ commutes with $U_j,U_{j+1}$
by \eqref{cycomm9}, hence with $X_j$. This proves
\[
       S_i X_i S_i=q X_{i+1},\qquad
       S_i X_j=X_j S_i\quad(j\ne i,i+1).
\]
All factors in the formula for $X_i$ have integral matrix
representatives. For $i>0$ the reflections used and $y_i$
fix the first basis vector and belong to the monoid of
Lemma~\ref{cract9}, as does $I$. Double cosets in a monoid
containing $I$ span a subalgebra, since every endpoint in
a product is represented by a product of elements of the
monoid. Thus identities involving only these elements hold
in that subalgebra even though $B_i$ was constructed in the
full algebra. All cancellations precede extension of scalars.
In particular the identities remain valid when $q$ becomes
zero, without any assertion of cancellation in that ring.

\subsection{Intertwiners on the coefficient complexes}
\sectionopening{In this subsection, we let these double coset relations act on compact inductions of smooth right actions, construct the intertwiners $J_i$ of \eqref{swapperm9}, and prove that under divisibility conditions on the roots, permuting them in the Koszul complexes $\mathcal T_e$ changes these complexes only up to a power of $p$ depending on $B$ and $N$ (Theorem~\ref{perm9}); for the ordinary character this gives the comparison of Corollary~\ref{permord9}.}

Suppose we have a right action, smooth on $I$,
either of all integral matrices in $G$, or of
the monoid of Lemma~\ref{cract9}. Its coefficient
ring $R$ may be any commutative ring. In the
compact induction, use \eqref{normu9} for any
double coset in the given monoid, using the
action itself. These operators represent the
\emph{opposite} algebra, since a path of right
multiplications by $x,y$ acts by the composition
$A(y)A(x)$. Indeed a coefficient supported at
$gI$ contributes at the cosets $gxI$, with
values $A(x)f(g)$, and a second step enumerates
the paths used to define multiplication. The
identities for $S_i,X_i,U_j$ just obtained
remain valid as written for composition since
they are symmetric under reversal. Use the same
letters for the resulting operators. For
example the integral expression for the operator
$X_i$ is $Y_i(S_{l-1}-t)\cdots(S_i-t)$
with $t=q-1$, allowing an empty product.

Fix an adjacent pair for which the operators
are defined and write $a=X_i$, $b=X_{i+1}$,
$S=S_i$, $t=q-1$. We have
\[
            Sa=bS-tb,\qquad Sb=aS+tb.
\]
Indeed multiply $SaS=qb$ on the right and then, separately,
on the left by $S-t$. Cancel $q$ in the integral algebra
using $S(S-t)=(S-t)S=q$ from
\eqref{quadperm9}. The two resulting relations are exchanged
by reversal, so both hold for the operators as well.
Thus
\begin{equation}\label{swapperm9}
       J_i=(a-b)S+tb,\qquad
       J_i X_j=X_{s_i(j)}J_i,\qquad
       J_i^2=(qa-b)(qb-a).
\end{equation}
Indeed the two mixed relations give the
intertwining identities by substitution and
commutativity of $a,b$. In squaring, use
$S(a-b)=-(a-b)S-2tb$ and $S^2=tS+q$.
Writing $d=a-b$, the coefficient of $S$ is
$-td^2-2tdb+tda+tbd=0$, and the
constant term is $-q(a-b)^2+t^2ab$.
The operator $J_i$ also commutes with $U_j$
for $j\ne i+1$ by \eqref{cycomm9} and the
commutation of $X$ with $U$.

For $x=(x_0,\ldots,x_l)\in R^N$, write $\mathcal T_e(x)$ for the Koszul
complex on the compact induction with operators
\begin{equation}\label{permtail9}
     F_j=p^{e(N-j)}q^{\binom{N-j}2}U_j-r_j,
     \qquad r_j=\prod_{j\le i\le l}x_i,\qquad r_N=1.
\end{equation}
In particular the critical case uses
$\mathcal T_e(y)$ with $y$ from \eqref{critshift9}.

\begin{thm}\label{perm9}
Assume $x_i\mid p^B$ and $qx_i-x_j\mid p^B$
in $R$ for all $i\ne j$. In the first
action case one can permute all indices. In
the second one can permute the indices other
than zero. For every allowed permutation there
are equivariant chain maps between the original
and permuted $\mathcal T_e$ in both directions
whose two composites are homotopic to a common
$p^C$ times the identity. The exponent may
be taken depending only on $B,N$, independently
of the coefficient ring and $e$. More precisely, let $M_0$
be the number of permutable positions and $k$ the inversion
number of the permutation on these positions. One can take
\[
                   C=B\big(M_0(M_0-1)+2k\big).
\]
Only the roots in these positions need satisfy the first
divisibility, and only the pairs whose relative order changes
need satisfy the second, in both orders.
\end{thm}
\begin{proof}
Let $h=0$ in the first case and $h=1$ in the
second. For $j\ge h$ put $Z_j=p^e X_j$,
$F_N=0$. Then
\begin{equation}\label{permtri9}
                F_j-Z_j F_{j+1}=r_{j+1}(Z_j-x_j)
                       \qquad(h\le j\le l),
\end{equation}
by \eqref{tailperm9}. This is a unit triangular
change of the operators. It leaves $F_0$ unchanged
if $h=1$. It gives a chain isomorphism on Koszul
complexes, since the entries are commuting
endomorphisms. Explicitly send each degree
$-1$ generator for a new operator to its displayed
linear combination of old generators and use
the exterior powers for the other degrees,
with entries acting on the coefficient module.
The Leibniz rule gives the chain identity,
and the inverse triangular matrix gives the
inverse chain map. The change of scale in
\S\ref{uniformcone9} now compares to the operators
$Z_j-x_j$ for $j\ge h$, retaining $F_0$ when
necessary, with composites the scalar
$\prod_{j\ge h}r_{j+1}$ dividing
$p^{B M_0(M_0-1)/2}$, since the exponent of $x_i$
in this product is $i-h$ for $i\ge h$.

On the latter complexes an adjacent exchange
uses $p^e J_i$ on the module and the same
transposition on exterior generators. In particular a
wedge containing both exchanged indices acquires a minus
sign on reordering. For the list $x'$ after the swap one has
\[
 (Z_{s_i(j)}-x'_{s_i(j)})p^eJ_i=p^eJ_i(Z_j-x_j)
                      \qquad(j\ge h).
\]
Deleting the image of the $a$th exterior factor before
reordering gives sign $(-1)^{a-1}$ on both sides, so the
intertwining in \eqref{swapperm9} gives the
chain identity. If present, $F_0$ is unchanged
since $r_0$ is symmetric and $U_0$ commutes
with $J_i$. The reverse exchange gives as
both composites the operator
\[
                (qZ_i-Z_{i+1})(qZ_{i+1}-Z_i).
\]
This is homotopic to the scalar
$(qx_i-x_{i+1})(qx_{i+1}-x_i)$, unchanged
under the exchange. In fact the difference
is a sum of multiples of $Z_j-x_j$ with
commuting polynomial coefficients, by
subtracting the evaluations one variable at
a time. Exterior insertion for $j$ contracts
the corresponding operator. Each of these homotopies
commutes with the group action.

Index the roots by their original positions, even for equal
values. Insert each desired index in order by moving it left
to the first unfilled position. This crosses exactly the pairs
whose order changes, once each, using $k$ exchanges.
Compose the maps in one order and return in reverse order.
The two composites are homotopic to the same product of
scalars. Indeed, if the successive forward maps are $f,g$
and reverse maps $f',g'$, then
$f'g'gf\simeq d_g f'f\simeq d_g d_f$ and
$gff'g'\simeq d_f gg'\simeq d_f d_g$, by composing each
homotopy with the outer chain maps. Apply this also to the
two changes of scale at the ends. The resulting scalar divides
$p^C$ by the two endpoint bounds and the factor $p^{2B}$ per
exchange. In particular $C\le 2BN(N-1)$.
Multiplying the composite
return map by a complementary factor gives the
claimed homotopies. This makes sense even if the
resulting scalar vanishes at a particular
precision.
\end{proof}

\noindent\textbf{A comparison for a single adjacent exchange.}
There is also a direct comparison with scalar
\[
             r_i(qx_i-x_{i+1})(qx_{i+1}-x_i)
\]
for the exchange at $i\ge h$, $i<l$. In particular no
divisibility condition to the left of $i$ is needed. With the
divisibilities on the suffix and the exchanged pair one may
take exponent $B(N-i+2)$.

\begin{proof}
Make the triangular change \eqref{permtri9} only in rows
$i,i+1$ on both sides. The unchanged operators commute with
$J_i$ and are identical on both lists. Write $u=x_i$,
$v=x_{i+1}$, $r=r_{i+2}$. In the two rows the old list now
has operators $vr(Z_i-u),r(Z_{i+1}-v)$ and the exchanged list
has $ur(Z_i-v),r(Z_{i+1}-u)$. On an exterior subset $D$
use the preceding signed exchange and $p^eJ_i$, multiplied by
\[
               m_D=u^{\mathbf1_{i+1\notin D}}
                        v^{\mathbf1_{i\in D}} .
\]
For deletion of $i$ the required scalar identity is
$m_D r=m_{D\setminus\{i\}}vr$. For deletion of $i+1$ it is
$m_D ur=m_{D\setminus\{i+1\}}r$. All other deletions leave
$m_D$ unchanged. These identities prove the chain condition.
In the reverse map exchange $u,v$ in the multiplier.
The product on $D$ and its transposed subset is $uv$, so
both composites act by $uv\,P(Z_i,Z_{i+1})$, where
$P(A,B)=(qA-B)(qB-A)$.

Multiply the reverse map by $r$. Now $ruv=r_i$ is a multiple
of both row scalars on each list. Consequently the difference
between $r_iP(Z_i,Z_{i+1})$ and $r_iP(u,v)$ is a sum of the
two changed operators times commuting polynomials, by the
same subtraction as above, using $P(v,u)=P(u,v)$ on the
other list. Exterior insertion gives the required homotopies.
Undo the triangular changes. There are $N-i$ factors in $r_i$
and two difference factors, proving the exponent bound.
\end{proof}

\begin{cor}\label{permord9}
For the ordinary character \eqref{ochi9}, suppose
$H_{l-1}-H_l>1$. Take the saturated
highest vector choice of $W$ in \S\ref{ordacts9}.
Let $x_i=q^{H_i-H_l}a_i$ and rotate the list by
$y_i=x_{i-1\bmod N}$. In the setting of
\S\ref{critsec9} there is a diagram
\[
 \mathcal P(\chi)\ \longleftarrow\
 \mathcal T_0(y;W^\vee)\
 \longrightarrow\ \mathcal T_0(y;\mathcal V_0),
\]
where the semicolon indicates the lattice
used in the compact induction. The left arrow
has cone cohomology killed by a fixed power of
$p$ at all precisions. More precisely, writing
$d_i=f(H_i-H_l)$, one may use $p^A$ with
\[
                A=lf+\sum_{i=0}^{l-1}(3i+2)d_i .
\]
The right arrow is the
natural inclusion of the polynomial functions
on the zero weight slice, with possible
lattice index. Here the arrow terminology
refers to the map before reduction, since
reduction can introduce a kernel. In the operators
one may also replace $e=0$ and $y$ together
by $e$ and $p^e y$, at the expense of another
bounded scalar if $e$ is fixed.
\end{cor}
\begin{proof}
We first compute a cone bound for the chain maps in
Theorem~\ref{perm9}. Use the proof with two triangular changes
and the intermediate complexes on individual roots. Consider
one adjacent exchange $F:X\to Y$ between the latter complexes,
with reverse exchange $G$. Put $P(A,B)=(qA-B)(qB-A)$ and
$c=P(u,v)$ for the exchanged roots $u,v$. On $X$ write
\[
 c-P(Z_i,Z_{i+1})=(Z_i-u)Q_i+(Z_{i+1}-v)Q_{i+1}
\]
by subtraction in one variable at a time. Use the sum of
left exterior insertions with these polynomial coefficients
as $H_X$. On $Y$ use the same expression with the indices
transposed, including the indices of the exterior factors,
as $H_Y$. Symmetry of $P$ and \eqref{swapperm9} give
\[
 \partial H_X+H_X\partial=c-GF,\qquad
 \partial H_Y+H_Y\partial=c-FG,\qquad FH_X=H_YF .
\]
For the last equality the signed permutation takes insertion
of a generator to insertion of its image, and $p^eJ_i$ moves
each polynomial through by permuting its variables. Hence
\[
            (b,a)\longmapsto (H_Y b,Gb-H_Xa)
\]
contracts the cone of $F$ up to $c$. Indeed the off-diagonal
terms in the anticommutator are $H_YF-FH_X$ and
$G\partial-\partial G$, both zero. This avoids squaring the
annihilator. For a change of scale use the cone homotopy in
\S\ref{uniformcone9}. For composable maps $f,g$ the bounds
on cone cohomology multiply. To see this directly, the maps
on cones $(b,a)\mapsto(gb,a)$ and $(c,a)\mapsto(c,fa)$
give an exact sequence on cohomology at the middle term
$\operatorname{Cone}(gf)$. Indeed if $(c,fa)$ is the boundary
of $(z,b)$, subtract the boundary of $(z,0)$ from $(c,a)$.
The resulting pair $(gb,a)$ comes from the cycle $(b,a)$,
since $\partial b=-fa$ and $\partial a=0$.

Now pass from $y$ to $x$ by moving $x_l$ to the last position.
Only pairs $(x_l,x_i)$ with $i<l$ cross. The valuations of
$qx_l-x_i$ and $qx_i-x_l$ are $f$ and zero, respectively,
since $x_l$ is a unit and $d_i>f$. These factorizations as
powers of $p$ times units are made before reduction.
The two endpoint scale products have valuations
$\sum_{i<l}(i+1)d_i$ and $\sum_{i<l}i d_i$ in the orders
$y$ and $x$. The raw augmentation of Theorem~\ref{resps9}
adds $\sum_{i<l}(i+1)d_i$. Together with the $l$ exchanges
this gives exactly the asserted bound. There is no need
to compare differences between two roots that never cross.

On the right send a row to its evaluation on
$\bigotimes_\sigma v_\lambda(Y_\sigma)$.
The vectors on the unit polydisc span after
extension to $\C_p$ the cyclic space defining
$W$, by the polynomial identity argument following
\eqref{algslice9}. The row map thus identifies
$W^\vee$ over $E$ with the coordinate span
and is integral because the vector lies in the
integral exterior tensor and in the cyclic span.
More explicitly the saturated submodule is a
direct summand as a module over $\mathcal O$,
so an integral row extends to the full tensor.
This gives an inclusion in $\mathcal A_0$ of
finite index. Both actions agree on the monoid
of Lemma~\ref{cract9}, since $[T(Y)]_0=1$.
Consequently the map induces the asserted
right arrow on complexes. For the final claim
the $j$th operator is multiplied by $p^{e(N-j)}$,
so \S\ref{uniformcone9} gives the additional scalar
$p^{eN(N+1)/2}$ for the change of scale.
\end{proof}

The right arrow in this diagram is not asserted
to be an isogeny. Indeed for these rotated
ordinary roots in \eqref{critshift9} one has
$|z_l|=1$ at $e=0$, and the strict inequality
\eqref{strictsm9} at $w=0$ fails since
$g_*=H_0-H_1\le H_0-H_l$ and
$|q|\le|\varpi|$. Propagation of a class
from the ordinary term to the critical term
requires an additional argument.

\noindent\textbf{The obstruction after specialization.}
The finite index in the right arrow can be separated from
this question. Write $j:W^\vee\to\mathcal A_0$ for the row
map and choose $m$ with $p^m\mathcal A_0\subset j(W^\vee)$.
The map $j^{-1}p^m$ is integral and intertwines the monoid,
since $j$ does so and is injective before reduction. The two
composites are $p^m$ before and after reduction, hence also
on compact inductions and Koszul complexes. They remain so
after forming the list complexes, taking products and
specializing to characteristic zero. Thus this part is
invertible there, even if individual reduced maps have kernels.

In the setting of \S\ref{uniformcone9} denote the resulting
specialized complexes for $\mathcal A_0,\mathcal V_0$ and
$\mathcal V_0/\mathcal A_0$ by $D_a,D_v,D_q$, respectively,
with the same other bounded local factors. The sequence is
exact since the coefficient sequence splits on modules by
\S\ref{crlat9} and the degree decomposition in the proof of
Lemma~\ref{decay9}. Coset and list bases preserve degreewise
splittings, as do products and scalar extension. The left
arrow of the corollary gives a cohomology isomorphism by
\S\ref{uniformcone9}. Transporting an ordinary class to
$H^t(D_a)$ by these isomorphisms, its image in $H^t(D_v)$
vanishes exactly when it belongs to
\[
            \operatorname{im}\big(H^{t-1}(D_q)
                         \longrightarrow H^t(D_a)\big)
\]
by the long exact sequence. In particular a prescribed list
in the support of $H^t(D_a)$ survives in the support of
$H^t(D_v)$ if absent from that of $H^{t-1}(D_q)$, by the
annihilator argument after Corollary~\ref{prodclass9}.
No such absence follows from the lattice index calculation.

\section{Moving places with nonzero parameters}\label{nonzerotame9}
\sectionopening{We prove the monomial multiplication law at the subgroup $I_d$ and determine its exact depth requirement in rank at least two. We then construct a basis for the quotient with a nilpotent tame parameter and prove descent of the symmetric translation operators.}

To form the complexes in families one needs freeness
while the tame polynomial is allowed to vary.
The zero parameter computation by itself only
describes the special fiber. We give an integral
calculation using monomial matrices.

Use the notation of \eqref{chartrel9}, in
particular $F$ has residual characteristic
different from $p$. Suppose $p$ is odd,
$d\ge1$ and $m=p^d$. Put $H=I_d$. Let $A$ be a
commutative ring, and assume for some $c\ge1$ that
\[
                  p^c=0\text{ in } A,\qquad p^{d+c}\mid q-1 .
\]
For the freeness assertion we also use
an ideal $\mathfrak a$ of $A$
satisfying
\begin{equation}\label{depth9}
 p\in\mathfrak a,\qquad \mathfrak a^{d+1}=0,\qquad
                         \eta\in\mathfrak a[X].
\end{equation}
The earlier sufficient conditions $m^2\mid q-1$ and
$\mathfrak a^d=0$ with $p\in\mathfrak a$ give $c=d$.
We distinguish the size $m$ of each diagonal quotient
from the order $p^c$ used in counting orbits.
Let $C_A(\eta)$
be the quotient of $V=A[G/H]$ in \eqref{chartrel9}.

\begin{lem}\label{tameproduct9}
For monomial matrices $M,M'\in G$ one has
\[
                 H_H(M')H_H(M)=H_H(MM')
                          \qquad\text{on }V .
\]
\end{lem}
\begin{proof}
Every double coset has a monomial representative.
Choose an entry of minimum valuation, breaking
ties first by the smallest column, then by the
largest row in that column. Clear the rest of its
column by row additions and the rest of its row
by column additions. The multipliers are integral
and for a strictly lower elementary matrix they
belong to $\varpi\mathfrak o$. Indeed below the
pivot in its column, or to the left of the pivot
in its row, the original entry has strictly
larger valuation. All these operations belong
to $H$. Repeat on the remaining rows and columns
in their original orders.

There is exactly one right coset represented by
a monomial matrix in each double coset. To see
this let $hM=M'h'$ with $h,h'\in H$ and
$M e_j=a_j e_{w(j)}$, $M'e_j=a'_j e_{w'(j)}$.
For $b=(w')^{-1}w(j)$ comparison in row $w(j)$
of column $j$ gives
\[
                 h_{w(j),w(j)}a_j=a'_b h'_{bj}.
\]
Thus $v(a_j)\ge v(a'_b)$, with equality for all
$j$ since the determinant valuations agree.
Hence $h'_{bj}$ is a unit and $b\le j$.
A permutation with this property is the identity.
Now the ratios $a_j/a'_j$ are $m$th powers of
units by the diagonal restrictions. This proves
$MH=M'H$.

Take $\Delta=\mu_{p^c}(F)^n$ acting diagonally by
left multiplication. Since $p^{d+c}\mid q-1$,
\[
 \mu_{p^c}(F)\subset(\mathfrak o^\times)^m,\qquad
 |\mu_{p^c}(F)|=p^c .
\]
Indeed the
residue group is cyclic and each root of the
polynomial $X^{p^{d+c}}-1$ lifts uniquely by
successive solution modulo increasing powers of
$\varpi$ using its invertible derivative. Thus
$\Delta\subset H$, and each coset represented
by a monomial matrix is fixed by $\Delta$.

Each coordinate subgroup has just free or
one-point orbits on $G/H$. In fact if a
nonidentity $\zeta$ in coordinate $i$ fixes
$xH$, then
\[
           1+(\zeta-1)P_i\in H,\qquad
                            P_i=x^{-1}E_{ii}x.
\]
Since $\zeta-1$ is a unit, $P_i$ is integral
and upper triangular modulo $\varpi$. Its
diagonal residues are zero or one by idempotence.
Consequently $1+(\xi-1)P_i\in H$ for every
$\xi\in\mu_{p^c}(F)$ by the power condition on
the residues and the principal units.
If $xH$ is fixed by all the coordinate subgroups,
every $E_{ii}$ preserves the lattice
$x\mathfrak o^n$ and its full residual flag.
The lattice therefore splits into the coordinate
fractional ideals, and each subspace of the
flag into coordinate lines. An ordered coordinate
basis adapted to the flag gives a monomial matrix
differing from $x$ on the right by an element
of $I$. Absorbing a diagonal unit into that
matrix leaves a right factor in $H$. This
proves the converse fixed-point description.

Compute the coefficient of a monomial endpoint
in $H_H(M')H_H(M)[H]$. The intermediate cosets
form a finite $\Delta$-stable set because the
two endpoints are fixed. In $A$ its cardinality
is the cardinality of the common fixed set.
Indeed discard the free orbits of the first
coordinate, then those of the second on the
first fixed set, and continue using commutativity
and $p^c=0$. The first step has exactly one
monomial intermediate, $MH$. From it the
unique monomial endpoint is $MM'H$, by the
same uniqueness after left multiplication by
$M^{-1}$. This proves the formula on monomial
endpoints. Both vectors evaluated at $[H]$
are $H$-invariant, so it holds on all endpoints
by the first paragraph and then everywhere
by $G$-equivariance.
\end{proof}

\noindent\textbf{Necessity for monomial multiplication.}
Let $n\ge2$, let $A$ have characteristic exactly $p^c$, and
assume initially just $m\mid q-1$. Write $s$ for the
transposition of the first two coordinates and $u(a)=1+aE_{12}$,
numbering them from one. The cosets in $HsH/H$ are $u(a)sH$
as $a$ ranges over lifts of the residue field. Indeed
$H\cap sHs^{-1}$ imposes just the extra condition that the
$(1,2)$ entry vanish modulo $\varpi$. Subtracting a unique
residue multiple of row two from row one achieves this.
In the first two coordinates
\[
  s^{-1}u(a)s u(b)s=
       \begin{pmatrix} b&1\\1+ab&a\end{pmatrix}.
\]
Thus the coefficient of $[sH]$ in $H_H(s)^2[H]$ counts
pairs with $1+ab=0$ in the residue field and both residues
$m$th powers of units. Each such $b$ gives exactly one $a$,
since $-1$ is an $m$th power for odd $m$. The coefficient
is $(q-1)/m$. Multiplicativity would give $[H]$ alone, so
$p^c$ divides this count. Hence $p^{d+c}\mid q-1$ is necessary
as well as sufficient for Lemma~\ref{tameproduct9} under
$m\mid q-1$. This argument concerns the product on $V$,
before imposing the relations of the quotient.

\begin{thm}\label{tamefree9}
For any section of $G/H\to G/K$, the classes
of its representatives give an $A$-basis of
$C_A(\eta)$. The sums
\[
                         S_j=\sum_{|D|=j} H_H(t_D)
\]
induce commuting $G$-equivariant operators on
this module. Both the module and the operators
commute with arbitrary scalar extension from
$A$. Modulo $\mathfrak a$ the identification
with the spherical lattice module in
Proposition~\ref{chartzero9} applies.
\end{thm}
\begin{proof}
Define on $V$
\[
 \begin{aligned}
       D_i&=H_H(u_i),& X_i&=H_H(t_{\{i\}}),\\
       W_s&=H_H(s^{-1}),& E_i&=1+\eta(X_i-1).
 \end{aligned}
\]
Lemma~\ref{tameproduct9} gives a symmetric
group action $W_s$ whose conjugation permutes
the indices of the mutually commuting $D_i,X_i,E_i$.
Also $D_i^m=1$, since $u_i^m\in H$.
One has $E_i^m=1$ as well. If $Z$ maps $V$
into $\mathfrak a^r V$ for $r\ge1$, the binomial
formula shows that $(1+Z)^p-1$ maps it into
$\mathfrak a^{r+1}V$ since $p\in\mathfrak a$.
After $d$ iterations with $Z=E_i-1$ the difference
$E_i^{p^d}-1$ takes values in $\mathfrak a^{d+1}V=0$
by \eqref{depth9}. This does not require $m=0$ in $A$.

Put $Y_i=D_i E_i^{-1}$ and form
\[
       \mathcal N=\left(\prod_{i=1}^n
                         \sum_{a=0}^{m-1}Y_i^a\right)
                              \left(\sum_{s\in S_n}W_s\right).
\]
The two factors commute since the first is
symmetric. Multiplication on the right by
$W_s-1$ gives zero as does multiplication by
$D_i-E_i$, in the second case by placing the
first factor on the right and using $Y_i^m=1$.
Thus $\mathcal N$ gives a map
$\overline{\mathcal N}:C_A(\eta)\to V$.
Modulo $\mathfrak a$ we have $Y_i=D_i$, whence
\begin{equation}\label{twistnorm9}
         \mathcal N[xH]\equiv
                 \sum_{yH\in xK/H}[yH]
                               \pmod{\mathfrak a V}.
\end{equation}
In fact $H$ double cosets inside $K$ have
representatives $s^{-1}\operatorname{diag}
(\tau^{a_1},\dots,\tau^{a_n})$, $0\le a_i<m$,
without repetitions. This follows by monomial
reduction and uniqueness in the proof of the
lemma, since the nonzero entries of a monomial
matrix in $K$ are units and the residue quotient
by $m$th powers has order $m$. Now expand the
product using the lemma.

Let $\iota:A[G/K]\to C_A(\eta)$ send basis
vectors to the chosen lifts, and $\rho:V\to A[G/K]$
extract the coefficients on those lifts. Then
$\rho\overline{\mathcal N}\iota$ is the identity
modulo $\mathfrak a$ by \eqref{twistnorm9}.
Its difference from the identity has $(d+1)$st power
zero, so the composite is invertible. Thus
$\iota$ is injective. It is also onto modulo
$\mathfrak a$ by Proposition~\ref{chartzero9},
since $q=1$ there and $2$ is invertible.
Its cokernel is therefore equal to its multiple
by $\mathfrak a$, hence zero by nilpotence,
even for this infinite set of generators.

Finally $S_j$ is the $j$th elementary symmetric
polynomial in the $X_i$ by Lemma~\ref{tameproduct9}.
These polynomials preserve the relations since
they commute with $D_i,E_i$ and every $W_s$.
They commute pairwise and descend. The cokernel
presentation \eqref{chartrel9} commutes with
extension of scalars by right exactness and
the same coset formulas give the operators
after extension. This proves all assertions.
\end{proof}

The basis need not identify the group action
with the spherical one. In rank one, take
$A=\mathbf F_p[\epsilon]/(\epsilon^2)$,
$d\ge2$, $p^{2d}\mid q-1$ and $\eta=\epsilon$.
The tame unit acts by $1+\epsilon$ on the free
quotient. In rank one the group is commutative
so right translation by that unit is also its
left action. For comparison, if $d=0$ and
$p\mid q-1$, the same parameters force
$\epsilon$ to annihilate the whole lattice
module since $I_0=K$. The resulting nonzero
module is not free over $A$. Thus $q=1$ in
the coefficient ring alone does not imply
the theorem for nonzero parameters.

For application to \S\ref{auxplaces9}, one
may take $d=\lfloor v_p(q_v-1)/2\rfloor$.
At precision $B_\lambda=B/\mathfrak m^{n_\lambda}$
take $\mathfrak a$ to be the maximal ideal.
It suffices that all the polynomials have
coefficients in that ideal and
\[
                  v_p(q_v-1)\ge 2n_\lambda
                               \quad(v\in Q_\lambda)
\]
on a member of the ultrafilter. In fact one can relax
$2n_\lambda$ to $2n_\lambda-1$ when $n_\lambda\ge2$.
Indeed take $c=n_\lambda$, since $p^{n_\lambda}=0$ at
this stage. With the same floor choice of $d$ we have
$d+1\ge n_\lambda$ and $v_p(q_v-1)-d\ge n_\lambda$.
The restriction $n_\lambda\ge2$ holds on a member because
the precisions tend to infinity. With iterated
ultrafilters this asks for the indicated
congruence on an inner member separately at
each fixed precision. In particular, it suffices that for each fixed
precision the cyclotomic values of the finitely many Frobenius elements
converge to one along the inner ultrafilter.
Indeed the torsion coordinates of order $p^a$
are unramified at $v\nmid p$, by unique lifting
of simple roots over the maximal unramified
extension, and arithmetic Frobenius acts there
by $q_v$, geometric Frobenius by $q_v^{-1}$.
Their being one modulo $p^a$ is the same
condition. The chosen generators of units and
uniformizers enter only at the individual
stages.

\section{Arithmetic homology for a parabolic at the wild places}\label{ress9}
\sectionopening{We bound the homology of compactly induced coefficients at a fixed level and pass to parabolic induction. We give an integral description of the sections and track exactness and scalar extension before taking products.}

We return to a fixed number field $E$, the
rational group $\Gamma=\GL_n(E)$, and
$G_p=\prod_{v\mid p}\GL_n(E_v)$. Use either
the full or the relative list complex of
\S\ref{flagchains9}, now with \eqref{coefwild9}.
The arguments in this section apply in
characteristic $p$. We start with finite
dimension in each degree, allowing the
dimension bound to depend on the degree.

\begin{lem}\label{rescompact9}
For a fixed compact open subgroup of $G_p$,
compact induction of a smooth finite dimensional
representation over a field $k$ gives finite
dimensional list homology in every degree. At a
fixed degree its dimension is bounded by a
constant times the dimension of the inducing
space, independently of $k$ and the action.
The constant depends only on the degree, the
compact open subgroup and the chosen complex.
\end{lem}
\begin{proof}
Use the full and boundary resolutions in the
proof of Theorem~\ref{prodmatch9}, now without
shrinking the level in the coefficient module.
For any standard parabolic, the double cosets
are finite in number by \S\ref{fullcoh9}. For
an arbitrary compact open level $J_p$, first
untwist the action via $\alpha^{-1}$, which
changes $J_p$ to $\alpha^{-1}(J_p)$, and use
commensurability with the standard level.
The homologies reduce to those of finitely
many arithmetic stabilizers $\Delta$ on finite
dimensional modules $V$. The orbit argument
using free resolutions there works over any
field. To check arithmeticity, realize the restriction
of scalars of the parabolic on the underlying rational space
of $E^n$, using the lattice $\mathcal O_E^n$. Its rational
points stabilizing the lattice at every finite place are
precisely its integral points in this realization. Intersecting
with a conjugate of the chosen compact open level gives a
commensurable group, since the two compact opens have
intersection of finite index in each. This applies after
untwisting as above.

Choose a torsion-free finite-index subgroup
$\Delta_0$ by deepening the level for this
stabilizer. It has a finite free resolution
of the trivial module, obtained from the
finite classifying space as in
\cite[Definition~2.11 and proof of Theorem~2.12,
p.~2286]{Kupers}. This includes the nonreductive
parabolics here. For $\Delta_0$ the required
bound follows from the number of cells in
each degree. To deduce it for $\Delta$ use
\[
     \operatorname{Ind}_{\Delta_0}^\Delta
                      (V|_{\Delta_0})\longrightarrow V,
               \qquad a\otimes v\longmapsto av.
\]
This map is onto with kernel of dimension
$([\Delta:\Delta_0]-1)\dim V$. The homology
of the source is that for $\Delta_0$ by the
same orbit argument. The long exact sequence
and induction on the degree, simultaneously
for every $V$, now give the bound. In degree
zero use the quotient defining coinvariants. More explicitly,
let $c_j$ count the $j$-cells and $b=[\Delta:\Delta_0]$.
Starting with $D_0=1$, take $D_j=c_j+(b-1)D_{j-1}$ for
$j>0$. The exact sequence bounds the dimension in degree $j$
by $c_j\dim V$ plus the dimension in degree $j-1$ for the
kernel, hence by $D_j\dim V$. These constants are independent
of the characteristic, even when it divides $b$.
The finite flag filtration and the relative
long exact sequence finish the proof. No
index has been inverted.
\end{proof}

\subsection{Block coefficients}
\sectionopening{We identify parabolic induction of a compact induction on the distinguished blocks with functions supported compactly modulo a closed subgroup. We also record the character shifts under this identification.}

At some of the places above $p$ choose one
distinguished contiguous diagonal block.
Take all other diagonal blocks, including
all those at the remaining places, to be of
size one. A distinguished block may also have
size one. Write $P$ for the product of the
upper block parabolics and $G_*$ for the product
of the distinguished general linear groups,
with projection $\operatorname{pr}:P\to G_*$
and block embedding $\iota_*$. Choose a compact
open subgroup $J$ of $G_*$ and put
\[
       Q=\operatorname{pr}^{-1}(J)\subset P .
\]
For no distinguished blocks use $G_*=J=1$.
Let $\xi$ be a smooth character of $P$ trivial
on the unipotent radical. For a smooth left
representation $W$ of $J$ put
$\sigma(q)=\xi(q)\rho_W(\operatorname{pr}q)$.
For any closed subgroup $D\subset Q$ let
\[
 X_D=\{f:G_p\to W\text{ locally constant}\mid
   f(gd)=\sigma(d)^{-1}f(g),\
         \operatorname{supp}f\text{ compact modulo }D\}.
\]
Use the left action by inverse left translation.
Here compact modulo $D$ means
$\operatorname{supp}f\subset CD$ for some compact $C$. An open subgroup
fixes each such function on the left. Indeed
on $C$ finitely many neighborhoods suffice for
local constancy, giving a common compact open
subgroup $U$ with $f(uc)=f(c)$ for $u\in U$,
$c\in C$. Right equivariance extends the equality
to $CD$, then to all of $G_p$ by using inverses
for points with nonzero translate.

If $V$ is a smooth $G_*$-module, use the
unnormalized induction
\begin{equation}\label{partialpar9}
 \mathcal I(V)=
 \{F:G_p\to V\text{ locally constant}\mid
           F(gb)=\xi(b)^{-1}
              \rho_V(\operatorname{pr}b)^{-1}F(g),\ b\in P\}.
\end{equation}
The quotient $G_p/P$ is compact by triangular
elimination with integral row operations. For
$V=\mathrm{c\mbox{-}Ind}_J^{G_*} W$, evaluation
$F(g)\mapsto F(g)(1)$ identifies
$\mathcal I(V)$ with $X_Q$. Its inverse is
\[
               F(g)(y)=\xi(\iota_* y) f(g\iota_* y).
\]
To verify the inverse, write $b=\iota_*(\operatorname{pr}b)n$
with $n\in\ker(\operatorname{pr})\subset Q$. Moving $n$
past $\iota_* y$ on the right preserves its character under
conjugation, so the proposed formula gives
\[
 F(gb)(y)=\xi(b)^{-1}F(g)((\operatorname{pr}b)y).
\]
For $j\in J$ the two factors involving $\xi(\iota_*j)$
cancel in $F(g)(yj)$, leaving $\rho_W(j)^{-1}F(g)(y)$.
Conversely evaluating the first identity at $y=1$ for
$b\in Q$ gives the required $Q$-equivariance, and taking
$b=\iota_* y$ in that identity recovers the inverse formula.
The support of an evaluated
function is compact modulo $Q$, because $F$
takes only finitely many values on a compact
set of representatives of $G_p/P$, and each
value has finite support modulo $J$. Conversely
if $\operatorname{supp} f\subset C Q$ then the
support in $y$ is contained in
$\operatorname{pr}(g^{-1}C\cap P)J$, compact
modulo $J$. The left invariance proved above
makes the resulting $V$-valued function locally
constant. All these identifications are natural
in the coefficient maps.

Over a stage ring $\mathcal O/(\pi^r)$, in
particular over the residue field, the
following characters are smooth.
For the character normalization, index the
positions $0,\ldots,n-1$ as in \S\ref{ordchar9}.
At sign $s$ write an ordinary diagonal entry
$x$ as $u^{-s}$. Its contribution to $\xi$
is
\[
      \delta_i(\operatorname{rec}u)\,\omega(u)^{m_i},
      \quad m_i=i\ \text{if }s=+1,\quad
            m_i=n-1-i\ \text{if }s=-1.
\]
Here $\delta_i(\operatorname{rec}u)$ can be
any specified smooth unit character in the
coefficient ring. For a distinguished block
$y$ of size $a$ starting at position $o$, take
the contribution
\[
       \omega((\det y)^{-s})^{m_*},\qquad
       m_*=\begin{cases}
             o &s=+1,\\
             n-a-o&s=-1.
          \end{cases}
\]
These products use the corresponding local
$\omega$ at each place. With no block the
factor of $\xi^{-1}$ at $x$ is
$\delta_i(\operatorname{rec}x)^s\omega(x)^{s m_i}$.
For the reductions of the integral characters
satisfying the inertia condition of
\S\ref{ordchar9} this agrees with \eqref{ochi9}.
That formula is derived from this one in
\S\ref{ordchar9}, so the two are one normalization.
At a full block $m_*=0$.
The shift $m_*$ adds precisely the difference
between the ambient exponent and the exponent
within the block. In particular making the
$\delta_i$ trivial modulo the maximal ideal
still leaves the indicated norm factors.

\subsection{From compact open induction to a closed subgroup}
\sectionopening{We pass first to the subgroup on which all ordinary valuations vanish. A contracting diagonal element realizes its coefficient space as a direct limit at one fixed compact open level. Each remaining valuation contributes a two-term exact sequence.}

We give the finiteness argument for $X_Q$
without requiring division by $p$.
First, if $D$ is open in a closed subgroup
$D'\subseteq Q$, projection with summation
\begin{equation}\label{closepush9}
        P_{D,D'}f(g)=\sum_{a\in D'/D}\sigma(a)f(ga)
\end{equation}
is a surjection $X_D\to X_{D'}$. The sum is
finite since $\operatorname{supp} f\subset C D$
and $g^{-1}C\cap D'$ is compact. The result
has the required transformation and support
and inherits open left invariance. To prove
surjectivity take $f'\in X_{D'}$ supported in
$C D'$ and a compact open subgroup $U$ fixing
$f'$ on the left. Shrink $U$ so that
$c^{-1}Uc\cap D'\subset D$ for all $c\in C$.
This is possible by openness in $D'$ and
compactness of $C$. Cover the support by
finitely many disjoint $UcD'$ with $c\in C$.
On $UcD$ use $f'$ and elsewhere take zero,
doing this on each chosen piece. These sets
are open and closed, being unions of cosets
$Ux$. At $c$ only the identity coset
contributes in \eqref{closepush9}, proving the
claim by equivariance.

\begin{prop}\label{partres9}
Fix the block data and $J$. Suppose $W$ is
finite dimensional over $k$. For the coefficients
\eqref{coefwild9} built from $X_Q$ the list
homology in each degree is finite dimensional.
The bound can be taken proportional to $\dim W$,
with a constant depending only on the block data,
$J$, the degree, the complex and the neighborhood
below, uniformly for $k,\sigma$ if the
kernel of $\sigma$ contains a fixed neighborhood
of one in $Q$.
\end{prop}
\begin{proof}
At each distinguished block the projection of
$J$ stabilizes a lattice. Indeed sum the
translates of any lattice, of which there are
only finitely many by compactness. Conjugating
inside the Levi, assume $J$ integral. This
conjugation changes the inducing data by
right translation on the functions and gives
isomorphic left modules. Let $K$ be the product
of the standard integral maximal compacts.
Let $Q_0$ impose valuation zero on each of the
ordinary size-one blocks, and put $H=Q\cap K$.
Then $H$ is compact and open in $Q_0$. Choose
a diagonal $t$ having a scalar uniformizer
power on each block, with exponents strictly
decreasing from top to bottom at each place,
and zero at a distinguished block. Thus $t\in Q$,
it normalizes $Q_0$, and
\[
        tHt^{-1}\subset H,\qquad
        Q_0=\bigcup_{j\ge0} t^{-j}Ht^j.
\]
Conjugation multiplies each entry in a strictly
upper block by a positive power of its
uniformizer and leaves diagonal blocks unchanged.

Take $C$ a sufficiently deep principal congruence
subgroup of $K$. Require $\sigma$ trivial on
$H\cap C$ and require the principal level on
distinguished blocks to be contained in $J$.
Put $I'=HC$. The representation on $H$ extends
to $I'$ trivially on $C$, since $C$ is normal
in $K$. With $\overline U_C$ the lower block
unipotent subgroup in $C$, we have
\begin{equation}\label{opfact9}
          I'=H\overline U_C,\qquad
 I'\cap t^j I't^{-j}=(t^j Ht^{-j})\overline U_C.
\end{equation}
For the first equality perform elimination
from the last block using right lower unipotent
multipliers on a matrix in $C$. All diagonal
pivots are units and the multipliers are
congruent to one at this level. The remaining
upper block matrix belongs to $H\cap C$.
For $j\ge0$ write $H_j=t^jHt^{-j}$ and
$L_j=I'\cap t^jI't^{-j}$. Conjugation by $t^{-j}$
contracts the lower blocks, so $\overline U_C\subset
t^j\overline U_Ct^{-j}$. If $h\bar u\in L_j$ with
$h\in H$ and $\bar u\in\overline U_C$, removing $\bar u$
leaves $h\in Q\cap t^jI't^{-j}=H_j$, since $t$ normalizes
$Q$ and $Q\cap I'=H$. The converse follows from
$H_j\subset H$, proving the second identity.
In particular the map of finite coset sets
\[
            H/H_j\longrightarrow I'/L_j,\qquad
            hH_j\longmapsto hL_j
\]
is onto by $I'=H\overline U_C$ and injective by
$H\cap L_j=H_j$. Thus left translation by $c\in C$
permutes these cosets, even though $H_j$ need not be
normal in $H$.

Consider $B=\mathrm{c\mbox{-}Ind}_{I'}^{G_p}W$
as a subspace of $X_H$ and define
\[
       Uf(g)=\sum_{h\in H/tHt^{-1}}
                            \sigma(ht)f(ght),\qquad
       P_0=P_{H,Q_0}.
\]
The first operator preserves $X_H$ by
reindexing, and the formula for $U^j$ uses
$t^j$ in place of $t$ by the nested cosets.
For $a\in Q$ normalizing a subgroup under
consideration write $R_a f(g)=\sigma(a)f(ga)$.
Then $P_0 U=R_t P_0$, since the two coset
lists in the composition enumerate
$Q_0/tHt^{-1}$ followed by right multiplication
by $t$.

We have $U B\subset B$, and each $f\in X_H$
satisfies $U^j f\in B$ for large $j$.
Indeed, in the formula for $U^j f(gc)$ with
$c\in C$, decompose $ch=h'\bar u$ using
\eqref{opfact9}. As $h$ runs through the
coset representatives, $h'$ gives another
set of representatives by the second identity
of \eqref{opfact9}. Also $\sigma(h')=\sigma(h)$
by congruence modulo $C$. The extra right
factor $t^{-j}\bar u t^j$ belongs to $C$ and
tends uniformly to one. This gives the claimed
invariance for $f\in B$ and for large $j$ for
any $f\in X_H$, since such a function has
compact support and is right invariant under a
sufficiently small open subgroup, by a finite
cover of that support.

If $P_0 f=0$, then $U^j f=0$ for large $j$.
In fact the compact set
$(\operatorname{supp}f)^{-1}\operatorname{supp}f
\cap Q_0$ is then contained in $t^{-j}Ht^j$
for all sufficiently large $j$, by the increasing
open cover above. The sum for $U^j f(g)$,
after extracting $\sigma(t^j)$, is that for
$P_0 f(gt^j)$ restricted to
$t^{-j}Ht^j/H$. If any nonzero summand occurs
in the restriction, every nonzero summand of
the full sum occurs there by the compact set
condition. This proves vanishing.

It follows that
\[
            X_{Q_0}\simeq\varinjlim(B\xrightarrow{U}
                                      B\xrightarrow{U}\cdots),
\]
via $R_t^{-j}P_0$ at stage $j$. Injectivity
follows from eventual vanishing, and surjectivity
by lifting first to $X_H$ using \eqref{closepush9}
and applying a sufficiently high power of $U$.
List homology commutes with this limit. Indeed
the terms consist of direct sums in the
coefficient module, and a finite cycle equation
or a boundary relation in the limit holds at
a sufficiently late stage for chosen lifts.
A finite independent tuple of classes therefore
has independent lifts at a common stage.
More precisely, write $M_i$ for the list homology of $B$
in chain degree $i$, and $u_i$ for the endomorphism induced
by $U$. The images of the powers of $u_i$ stabilize by
Lemma~\ref{rescompact9}. On their stable value $S_i$ the
operator is bijective. The map from $S_i$ at stage zero to
the limit is injective since no nonzero element is killed by
a power. Every class moves into $S_i$ at some stage $m$,
where it comes from stage zero by applying
$(u_i|_{S_i})^{-m}$ to its representative.
Lemma~\ref{rescompact9} gives the desired bound
for $X_{Q_0}$.

Let $r$ count all ordinary size-one blocks, with each place
counted separately. Their normalized valuations give a continuous
surjection $Q\to\Z^r$ with kernel $Q_0$, since a uniformizer
can be placed in any one such block with identity elsewhere.
Take inverse images of the successive coordinate subgroups,
enlarging $Q_0$ by one ordinary
valuation at a time. If $D\triangleleft D'$
is one step, with $D'/D\simeq\Z$ generated
by $aD$, we have an exact sequence
\[
    0\longrightarrow X_D \xrightarrow{1-R_a}
      X_D\xrightarrow{\ P_{D,D'}\ } X_{D'}\longrightarrow0 .
\]
For each $g$ the sum
$\sum_{j\in\Z} R_a^j f(g)$ is finite on its
support in the index and equals the projection.
Thus the first arrow is injective and the
composite is zero. For $f$ in the kernel of
the projection put
\[
                 h=\sum_{j\ge0}R_a^j f
                    =-\sum_{j<0}R_a^j f .
\]
This function has the same open left invariance
and right equivariance and satisfies
$(1-R_a)h=f$. To check support let
$\operatorname{supp} f\subset C' D$ with $C'$
compact. If $h(g)\ne0$, there are indices
$j\ge0>i$ with $ga^j,ga^i\in C'D$. Their
quotient in $D'$ has valuation $j-i$ in the
new direction. Such differences are bounded
since the image of $(C')^{-1}C'\cap D'$ in
$D'/D$ is finite. Hence $j$ is bounded and
$g$ lies in finitely many $C'a^{-j}D$.
This proves exactness.

Write $H_i(D)$ for the list homology with $X_D$ in chain
degree $i$. Since the list terms are direct sums, the long
exact sequence gives
\[
 0\longrightarrow \operatorname{coker}(1-R_a\mid H_i(D))
 \longrightarrow H_i(D')
 \longrightarrow \ker(1-R_a\mid H_{i-1}(D))
 \longrightarrow 0 .
\]
Thus $\dim_k H_i(D')\le\dim_k H_i(D)+\dim_k H_{i-1}(D)$.
Iteration and Pascal's identity give
\[
       \dim_k H_i(Q)\le
       \sum_{\ell=0}^r \binom r\ell\dim_k S_{i-\ell},
       \qquad S_j=0\quad(j<0).
\]
This includes $r=0$. The level $C$ for
the initial bound can be fixed under the
uniform kernel hypothesis, which finishes
the proof.
\end{proof}

\subsection{Integral sections at fixed level}\label{sectensor9}

Let $A$ be a commutative ring,
and $\xi$ as in \eqref{partialpar9} now over
$A$. Let $J_1$ be an open normal subgroup of
$J$ and let $\Lambda=A[J/J_1]$. For left
$\Lambda$-modules $W$, the functor $W\mapsto X_Q(W)$
is given by
\begin{equation}\label{blocktensor9}
 X_Q(\Lambda)\otimes_\Lambda W
                   \simeq X_Q(W).
\end{equation}
Here $J$ acts by left multiplication on the
regular module, and $X_Q(\Lambda)$ is a free
right $\Lambda$-module. The construction
commutes with scalar extension from $A$.

In fact divide $G_p$ into the sets $K g Q$
for the standard maximal compact $K$. These
sets are open and closed and only finitely many
occur in the support of any one function.
On one piece use the coordinate function on
$K$ given by $k\mapsto f(kg)$. Its right
equivariance group is $K\cap gQg^{-1}$ and
the transformation is obtained by conjugation.
On this compact subgroup the character and
the map to $J/J_1$ are trivial on intersection
with some sufficiently deep principal subgroup
$C$ of $K$. Thus at every deeper principal
level the left invariant sections are just
arbitrary values on representatives for the
finite double quotient, since the left level
is normal in $K$. Refining the level splits
the old coordinate space off the new one by
retaining the old representatives, with a free
complement for the regular module, given by
functions vanishing on these representatives.
This calculation gives \eqref{blocktensor9}
by taking the union and then the direct sum
over the pieces. The natural map evaluates
$t\otimes w$ at $x$ as $t(x)w$, so the
isomorphism respects translations. The same
coordinates give the scalar extension assertion.

For arbitrary smooth $V$ the functor $\mathcal I$ is additive,
exact and commutes with scalar extension and directed limits.
Moreover if $V$ is free or projective over $A$, so is
$\mathcal I(V)$. We give a single proof without imposing a
common open kernel on $V$.

Put $L=K\cap P$ and $X=K/L$. Multiplication gives a continuous
choice of representatives in the following sense. Let $K_m$
be a decreasing basis of open normal principal levels in $K$.
The coset sets $X_m=K/(K_m L)$ are finite. The natural map
$X\to\varprojlim X_m$ is a homeomorphism. Indeed
$\bigcap_m K_m L=L$ by closedness, and a compatible sequence
gives nested compact cosets with nonempty intersection. This
proves bijectivity, and the source is compact and the target
Hausdorff. For each class at the first level choose a representative
in $K$. If a class at level $m+1$ lies over one represented by
$k$, it has a representative $ku$ with $u\in K_m$, by normality
of $K_m$ and the inclusion $L\subset K_{m+1}L$. Choose these
recursively. Along a point of $X$ the representatives stabilize
modulo every $K_m$, so by compactness they determine a unique
limit. This defines a continuous section $s:X\to K$, since
its reduction modulo $K_m$ depends only on the class in $X_m$.

By $G_p=KP$, restriction to $K$ determines a section of
\eqref{partialpar9}. Evaluating it on $s$ identifies its
underlying $A$-module with the locally constant functions
$X\to V$. Indeed $k=s(kL)\ell(k)$ with $\ell(k)$ continuous
in $L$, and the inverse sends $v:X\to V$ to
\[
 k\longmapsto \xi(\ell(k))^{-1}
       \rho_V(\operatorname{pr}\ell(k))^{-1}v(kL).
\]
This is locally constant by smoothness on each fixed value
of $v$. Right equivariance extends it to $KP$, locally
constantly on every open translate $Kb$. The identification
is natural in $V$ and need not respect translations on $X$
without the inducing action.

Every locally constant function factors through some $X_m$
by compactness. The passage from $V^{X_m}$ to $V^{X_{m+1}}$
repeats each coordinate over its fiber. Choosing one point
per fiber splits this inclusion, with complement one copy of
$V$ for each remaining point. Thus the underlying functor is
a direct sum of copies of $V$ indexed independently of $V$
and $A$. This proves all assertions. In particular the canonical
scalar extension map, which is equivariant by its pointwise
definition, is bijective even for nonflat scalar extension.
This argument is for individual modules and directed limits.
It does not commute an infinite product with induction.

\subsection{A uniform range of degrees}\label{highrange9}
\sectionopening{At an auxiliary level we construct a homotopy over the integral group ring before inserting the coefficient module. Transfer to maximal level requires a bounded power of $p$, independent of the coefficient differential.}

Finite dimensionality in each degree leaves
a separate issue for products of complexes
with supports at varying places. Let $S$ now
be any finite set of finite places containing
the places over $p$, with $|S|\le s$. Use
maximal integral level outside $S$, and in
place of \eqref{coefwild9} take
\[
     V\otimes_A A[G^S/K^S],\qquad
            G^S=\GL_n(\A_{E,f}^{\,S}),
\]
where $V$ is free over a commutative local
Artinian ring $A$ of residue characteristic
$p$ and has an action of $\prod_{v\in S}\GL_n(E_v)$
(any action; smoothness is not needed). Here
$G^S$ omits all places of $S$, not only those
over $p$. Use $\alpha(\Gamma)$ as before.

\begin{prop}\label{highnull9}
There exist $b,a\ge0$ depending only on
$E,n,s,p$ such that on either list complex
there is a degree-one map $h$ for the chain
grading satisfying
\[
               \partial h+h\partial=p^a
                      \quad\text{in chain degrees }>b.
\]
The same holds, with constants also depending
on a fixed finite interval, for the total with
a coefficient complex in that interval with
such free terms. In this case use total chain
degree, reversing coefficient cochain degrees.
In fact $A$ may be any commutative $\Z_{(p)}$-algebra
and the coefficient modules may be arbitrary. With the
levels fixed the homotopy can be chosen natural in
equivariant coefficient maps.
\end{prop}
\begin{proof}
Choose $s+1$ distinct places of odd residue
characteristic away from $p$, and at each fix
a principal level with depth greater than the
local ramification index divided by the residue
characteristic minus one, as in \S\ref{fullcoh9}.
One such place $v_0$ lies outside $S$. First
use the prescribed smaller level there.

At this smaller level write $\Omega$ for the set of
off-$S$ cosets with the action twisted by $\alpha$. Write
$D$ for either integral list complex before coinvariants and put
$C=D\otimes_\Z\Z[\Omega]$ with diagonal action.
We will prove for every left $\Z[\Gamma]$-module $M$ that
\[
 H^i\bigl(\operatorname{Hom}_{\Z[\Gamma]}(C,M)\bigr)=0
                  \qquad(i>b).
\]
For each standard rational parabolic $P(E)$, including
$\Gamma$, let $\Delta$ be the stabilizer in $P(E)$ of an
element of $\Omega$. Applying $\alpha^{-1}$ to the cosets
removes the twist since inverse transpose preserves both
maximal and principal levels. We first bound the integral
cohomological dimension of $\Delta$.

For $v\in S$ form the simplicial complex with
simplices the chains of lattices in $E_v^n$
\[
       L_0\subsetneq L_1\subsetneq\cdots
            \subsetneq L_j\subseteq \varpi_v^{-1}L_0 .
\]
Its dimension is at most $n$ by the dimension
of $\varpi_v^{-1}L_0/L_0$. Its augmented chains
are exact. To prove this let $D$ be a fixed
lattice and use the map $L\mapsto L+D$.
It sends a simplex to a possibly degenerate
simplex, with chains having a repetition
interpreted as zero. The maps for $D$ and
$\varpi_v^{-1}D$ are homotopic on chains by
the ordered prism. Explicitly, sum with signs
$(-1)^i$ the lists
\[
        L_0+D,\ldots,L_i+D,\ 
        L_i+\varpi_v^{-1}D,\ldots,L_j+\varpi_v^{-1}D.
\]
These are valid since the last term is contained
in $\varpi_v^{-1}(L_0+D)$. Deletions away from
the transition cancel with the prism on the
boundary, and deletions at it telescope to the
two endpoint maps. Repetitions give zero in
the quotient by degenerate lists, a subcomplex
since the adjacent deletions cancel. For any
finite cycle start with $D$ contained in all
its vertices and iterate to a lattice containing
them all. On that cycle this connects the
identity to a constant map, proving the claim
in reduced homology.

Tensor the local nonaugmented complexes over $\Z$ to
obtain a complex $Y$ augmented to $\Z$. This is a resolution
as each augmented factor splits over $\Z$. Indeed its
boundaries are subgroups of free abelian groups and hence
free. Alternatively, well order a basis of each chain group
and filter a subgroup by the corresponding initial segments.
At each successor step the new quotient embeds in $\Z$,
so one can extend the previous basis by at most one lift.
At limit steps take unions. The length of $Y$ is at most $ns$.
Each term is a permutation module for $\Delta$
since the order of the lattices is preserved.
Any cell stabilizer is a subgroup of the
group obtained by imposing also at every
$v\in S$ the stabilizer of the first lattice
of that cell. The resulting full arithmetic
stabilizers are among finitely many conjugacy
classes independent of $S$. In fact a lattice
stabilizer is conjugate to maximal level, so
the assertion is just the full double coset
finiteness of \S\ref{fullcoh9} for $P$, with
the extra level at $v_0$ from the fixed finite
list. Those full stabilizers are torsion free
by the choice of this level. Their finite CW
resolutions give one upper bound $d$ for
the length of free resolutions of the trivial
module, also for all the cell stabilizers by
restriction. This last step uses only that a
group algebra is free over the group algebra
of a subgroup.

Take a free $\Z[\Delta]$-resolution $F$ of $\Z$. The
total of $F\otimes_\Z Y$ with diagonal action is another
free resolution. Exactness follows by the integral splitting
just proved, and in each term $\Delta$ acts freely on the
product basis. Apply $\operatorname{Hom}_{\Z[\Delta]}(-,M)$.
For a cell orbit with stabilizer $T$ in degree $j$ of $Y$,
evaluation at the chosen cell identifies the corresponding
column with $\operatorname{Hom}_{\Z[T]}(F,M)$. The inverse
at a translated cell $gT$ sends $x$ to $g f(g^{-1}x)$ for
a $T$-map $f$. Restriction of $F$ is a free resolution,
so column cohomology vanishes above $d$. Products over
orbits preserve exactness by coordinatewise lifting. The
finite column filtration gives vanishing above $d+ns$
for $\Delta$.

For the full list complex, evaluate at one coset in
each $\Gamma$-orbit of $\Omega$ by the same formula.
The restricted lists resolve $\Z$ freely over the
corresponding $\Delta$, giving the required bound.
For the boundary use the extra flags of the proof of
Theorem~\ref{prodmatch9}. Tensor the rows with $\Z[\Omega]$
and apply equivariant Hom into $M$. The row contractions
remain valid since they are equivariant. In each column
choose first a standard extra flag and then representatives
of the $P(E)$-orbits on $\Omega$. Evaluation on these pairs
gives a product of cochain complexes for the groups $\Delta$,
since the lists containing the chosen flag are free under
$\Delta$ and contract by prefixing a vertex before taking
equivariant Hom. Thus the boundary bound is $d+ns+n-2$
when $n\ge2$. For $n=1$ the boundary is zero. The boundary
inclusion splits in each degree by its complementary lists,
so applying Hom to the relative sequence adds at most one
degree. We may take $b=d+ns+n$ for both choices of $D$.

To turn this vanishing into a homotopy, let
$B_i=\partial C_{i+1}$. For $i\ge b$ the map
$\partial:C_{i+1}\to B_i$ is a cocycle. Vanishing with
$M=B_i$ gives $r_i:C_i\to B_i$ with
$r_i\partial=\partial$, hence a retraction. For $i>b$
the quotient map $C_i\to C_i/B_i$ is also a cocycle,
so it factors through $\partial:C_i\to C_{i-1}$.
Consequently $\ker\partial=B_i$ in these degrees.
Now $\partial:\ker r_{i+1}\to B_i$ is bijective for
$i\ge b$. It is onto by subtracting $r_{i+1}$ from a
lift, and its kernel is $\ker r_{i+1}\cap B_{i+1}=0$.
Define $h_i$ by composing $r_i$ with this inverse and set
$h_i=0$ below $b$. For $i>b$ the two terms
$\partial h_i$ and $h_{i-1}\partial$ are the projections
onto $B_i$ and $\ker r_i$ respectively. All maps are
$\Gamma$-equivariant. Tensoring this identity with $V$
and taking diagonal coinvariants therefore gives a
contraction above $b$ without any flatness assumption.

Return to the original level by lifting each
basis coset to the sum over its fiber and
then projecting. These equivariant maps
compose to multiplication by the index of
the smaller level. Choose $a$ at least the
$p$-adic valuation of each of the finitely
many possible indices, using that their
prime-to-$p$ parts are invertible in $A$.
If the chosen index is $p^e w$ with $p\nmid w$, compose
the lift, the smaller-level homotopy and the projection,
then multiply by $p^{a-e}w^{-1}$. This proves the
identity at the original level.

For a coefficient complex in cochain degrees $[u,v]$
use the same map in each coefficient degree. In list
degree $j$ the total differential is
$\partial+(-1)^j d_V$. The mixed terms cancel since
the homotopy raises $j$ by one and commutes with $d_V$.
In total chain degree $t>b-u$ every summand has list
degree $j=t+i>b$ for $i\in[u,v]$. Thus
$\max(0,b-u)$ suffices with the same exponent $a$.
\end{proof}

In particular products followed by extension
to a ring in which $p$ is invertible are
contractible in all sufficiently high chain
degrees in the sense of Proposition~\ref{highnull9}.
Only a finite interval can contribute homology,
since list degrees are nonnegative and the
coefficient range is bounded. Indeed take the product
of the homotopies before extending scalars and divide
by $p^a$ afterwards. No interchange of a product with
scalar extension is needed.

\section{Uniform finite rank in the critical comparison}\label{blockrank9}
\sectionopening{We prove \eqref{rankform9} for the arithmetic complexes with the local Koszul operators of \S\ref{auxplaces9}. We keep a compact subgroup fixed while allowing the congruence subgroups acting trivially on the coefficients to shrink. The dimensions before applying the Koszul operators may be infinite.}

\subsection{A group ring calculation}
\sectionopening{We split off contractible pairs in every degree at once. The remaining free modules have ranks determined by homology after reduction to the trivial residue representation.}

Let $A$ be a commutative local Artinian ring
with maximal ideal $\mathfrak m$ and residue
field $k$ of characteristic $p$, and let $P$
in this paragraph denote a finite $p$-group.
Put $\Lambda=A[P]$ and
$\mathfrak n=\ker(\Lambda\to A\to k)$, the kernel of
augmentation followed by reduction. It is nilpotent.
Indeed over $k$ use induction on $|P|$. For a
nontrivial group choose a central element $z$
of order $p$. Such an element exists since all
noncentral conjugacy classes have cardinality
divisible by $p$, and one can take a suitable
power in the center. Write $I$ for the augmentation ideal
in $k[P]$. The kernel of passage to $k[P/\langle z\rangle]$
is $(z-1)$, since in each coset the differences
$gz^i-g$ generate the kernel on that coset. Induction
starting with the trivial group gives $I^{|P|/p}\subseteq
(z-1)$, hence $I^{|P|}=0$ by centrality and $(z-1)^p=0$.

Let $D$ be the stable power of
$\mathfrak m$, which exists by the descending chain
condition. If $D\ne0$, choose an ideal $J$ minimal with
$DJ\ne0$. Some $x\in J$ has $Dx\ne0$, forcing $J=Ax$.
Also $D\mathfrak m J=DJ\ne0$, so $J=\mathfrak m J$.
Then $x=ax$ for some $a\in\mathfrak m$, impossible
since $1-a$ is a unit. Thus $\mathfrak m^t=0$ for
some $t\ge1$. We obtain
\[
 \mathfrak n^{|P|}\subseteq\mathfrak m\Lambda,\qquad
 \mathfrak n^{t|P|}=0 .
\]
The exponent may vary with the coefficient ring and group.

\begin{lem}\label{groupmin9}
For a complex $C$ of free right $\Lambda$-modules,
of arbitrary ranks and degree range, there is
a direct sum decomposition into a contractible
complex and a complex of free right modules of
ranks
\[
              \dim_k H^j(C\otimes_\Lambda k)
                         \quad\text{in degree }j .
\]
The differential of the latter complex is zero modulo
$\mathfrak n$. This complex is unique up to isomorphism.
\end{lem}
\begin{proof}
In each degree modulo $\mathfrak n$, choose a
basis of a complement to cycles, then its image
basis of boundaries in the next degree. Also
choose complementary cycles representing a
basis of homology. Lift the first and last
families and use the actual differentials of
the first as lifts of the boundaries. These
form bases. In fact a map of free modules
invertible modulo $\mathfrak n$ is invertible,
by lifting an inverse on bases and correcting
the two composites by geometric series in
nilpotent endomorphisms. Indeed on a free
module $F$ such a correction $\nu$ satisfies
$\nu(F)\subseteq F\mathfrak n$, so
$\nu^N(F)\subseteq F\mathfrak n^N=0$ when
$\mathfrak n^N=0$, by right linearity. This works also for
infinite bases since each map on a basis has
finitely supported values.

Denote the resulting decomposition by
$C^j=B^j\oplus T^j\oplus L^j$ in boundary, homology and
complement order. Write $\beta_j$ for projection to $B^j$.
We have $dB^j=0$ and an isomorphism
$\delta_j=d|_{L^j}:L^j\to B^{j+1}$. Define a degree $-1$
map $s$ by $s^j=\delta_{j-1}^{-1}\beta_j$, with values
in $L^{j-1}\subset C^{j-1}$. Then $s^2=0$ and $sds=s$.
Consequently
\[
       e=1-ds-sd,\qquad e^2=e,\qquad de=ed .
\]
Indeed $ds$ and $sd$ are idempotents whose products in
both orders vanish. Their images are $B^j$ and $L^j$
in degree $j$, so their sum projects onto the contractible
pairs with contraction $s$. The complementary subcomplex
$M=eC$ has terms
\[
 M^j=\{x-\delta_j^{-1}\beta_{j+1}dx:x\in T^j\}.
\]
Projection to $T^j$ inverts this parametrization. Since
the chosen lifts in $T^j$ reduce to cycles, the correction
vanishes modulo $\mathfrak n$ and the reduced differential
of $M$ is zero. This gives the claimed ranks.

Two such summands are homotopy equivalent by composing
inclusion and projection through $C$ in both directions.
After reduction the homotopies between the composites and
the identities have zero differential terms, so the maps
are mutually inverse there. The lifting argument above
makes either comparison a degreewise isomorphism, hence
an isomorphism of complexes. No canonical choice of bases
or splitting is asserted.
\end{proof}

\subsection{The horizontal complexes}\label{horiz9}
\sectionopening{We apply the splitting to one complex of right modules for the regular representation. Tensoring this fixed splitting with the inducing module keeps the homotopies compatible with changes of coefficients.}

Fix $E,n,p$, block data and a choice of lists
as in \S\ref{ress9}. Work over commutative
local Artinian rings $A$ with residue field of
characteristic $p$, for instance the stage
rings of \S\ref{famspec9}. Use smooth $\xi$ in
\eqref{partialpar9} whose reductions have a
fixed common open kernel on a neighborhood
of one. For instance the characters displayed
there satisfy this if each $\delta_i$ is
trivial modulo $\mathfrak m$. Use at boundedly
many places off $p$ the modules $C_A(\eta)$ of
Theorem~\ref{tamefree9} under its hypotheses,
and the spherical modules at the other places.
Take, if desired, a bounded number of Koszul
operators on these tame factors, given by the indicated
symmetric operators minus scalars. All such
operators act on the tame modules alone.

For a smooth $G_*$-module $V$ let
$\mathcal C(V)$ denote the resulting list complex
with wild coefficient $\mathcal I(V)$, including
the tame Koszul operators and totalized as before. We
use the cochain grading. It is additive and
functorial in $V$. For the moment put
$V=\mathrm{c\mbox{-}Ind}_J^{G_*}W$ with a fixed
compact open pro-$p$ subgroup $J$ of $G_*$.
This means that all its finite continuous
quotients are $p$-groups. Take $J_1$ open
normal acting trivially on $W$, write
$\Lambda=A[J/J_1]$, and put
\[
             C=\mathcal C(\mathrm{c\mbox{-}Ind}_J^{G_*}
                                                  \Lambda).
\]
Then $C$ has free right $\Lambda$-terms by
\eqref{blocktensor9}, Theorem~\ref{tamefree9}
and freeness on list orbits. By the same
calculation,
\begin{equation}\label{ctensor9}
       \mathcal C(\mathrm{c\mbox{-}Ind}_J^{G_*} W)
                          = C\otimes_\Lambda W
\end{equation}
up to natural isomorphism, including the
differentials. In particular the dimensions
$\dim_k H^j(C\otimes_\Lambda k)$ have bounds
$g(j)$ independent of $A,J_1$ and the tame
places and scalars. Indeed before applying the tame
Koszul operators the reductions are the ordinary spherical
lattice modules off $p$ and the coefficient
$X_Q(k)$ of Proposition~\ref{partres9} with
trivial $J$-action on $k$. Apply that proposition
and then the long exact sequence at each tame
cone, bounding a dimension by the sum of the
two adjacent dimensions for the preceding
complex. The number of cones is bounded.

It follows in particular that if
$\kappa:W\to W'$ is $J$-equivariant with
a common $J_1$ as above, and modulo $p^b$
it factors linearly through $(A/p^b)^r$,
the induced map on \eqref{ctensor9} is homotopic
to a chain map factoring modulo $p^b$ in
degree $j$ through $(A/p^b)^{rg(j)}$.
Indeed, take $e,s,M$ for $C$ as in Lemma~\ref{groupmin9}.
For the two left $\Lambda$-modules $W,W'$ the identity
\[
  1\otimes\kappa-e\otimes\kappa
      =d(s\otimes\kappa)+(s\otimes\kappa)d
\]
holds before reduction. It requires only $\Lambda$-linearity
of $\kappa$ and no flatness of either module. The chain map
$e\otimes\kappa$ factors by projection, $1_M\otimes\kappa$
and inclusion. In degree $j$ the middle map is a direct
sum of at most $g(j)$ copies of $\kappa$. Reducing these
copies modulo $p^b$ and inserting the given linear
factorizations proves the bound. The intermediate free
modules need carry neither a group action nor a differential.
The same $e,s$ work for every such $\kappa$ at this level,
without requiring compatible choices for different $J_1$.

\subsection{Factoring the translation}
\sectionopening{We express the translation as a composite through compact induction from a fixed pro-$p$ subgroup. Only the index inside the intersection of the two Iwahori subgroups enters the denominator.}

Use the Iwahori subgroup $I$ in the product $G_*$
and a fixed diagonal translation $t$ from
the monoids of \S\ref{critsec9} in the local
blocks. Write $W$ for the tensor of their
coefficient spaces, with right action denoted
by $A_g$ to distinguish it from the coefficient
ring $A$. The left $I$-action is $A_{i^{-1}}$.
Suppose an open subgroup acts trivially on all
of $W$ at the given stage. Denote by $U_t$
the convolution \eqref{normu9} on the compact
induction, formed with the action $A_g$ in use,
so that it agrees with the translation operators $U_j$ used in the Koszul operators.

\begin{lem}\label{ufact9}
Suppose for each $b\ge1$ the map $A_t$ modulo
$p^b$ factors through a free module of rank at
most $r(b)$ independently of the stage. Then
$\mathcal C(U_t)$ is homotopic to a chain map
of rank at most $r(b)g(j)$ modulo $p^b$ in
degree $j$, in the factorization sense just
used. Here $g$ is the bound for the pro-$p$
subgroup $J$ of $I\cap t^{-1}It$ of elements
with diagonal entries one modulo the local
uniformizers.
At a given stage a single chain map and homotopy
work for all $b$ and $j$.
\end{lem}
\begin{proof}
Put $H'=I\cap t^{-1}It$. On $H'$ the map to the
diagonal residues is a homomorphism since reduction
is upper triangular. It is onto the product of the
diagonal residue tori since every diagonal unit matrix
commutes with $t$. Thus its kernel $J$ has index
\[
      m=[H':J]=\prod_v(q_v-1)^{N_v},
\]
where $N_v$ is the distinguished block size and $q_v$
the residue cardinality at that place. This is a unit
in $A$. The image of $J$ modulo the uniformizers is
upper unipotent. The successive quotients obtained by
intersecting $J$ with principal levels embed in additive
matrix groups over the residue fields. Since these
intersections form a neighborhood basis, every finite
continuous quotient of $J$ is a $p$-group.

Write $W_t$ for the value space with right $H'$-action
$h\mapsto A_{tht^{-1}}$. The untwisted space $W$ has
action $h\mapsto A_h$. With the right action convention
$A_{ab}=A_b A_a$, the equality
\[
       A_t A_{tht^{-1}}=A_{th}=A_h A_t
\]
makes $A_t:W_t\to W$ an intertwiner. This only uses
the action of $I$ and $ItI$, even when $A_t$ is
noninvertible. Use the following three maps:
\[
 \begin{aligned}
    (Lf)(x)&=f(xt^{-1}),\\
    (K F)(x)&=A_t F(x),\\
    (R F')(x)&=m^{-1}\sum_{i\in I/J} A_{i^{-1}}F'(xi).
 \end{aligned}
\]
Here $L$ goes from induction from $I$ to induction
from $J$ on $W_t$, $K$ changes the values to $W$ at
level $J$, and $R$ returns to level $I$. Indeed for
$h\in H'$ we have $(Lf)(xh)=A_{tht^{-1}}(Lf)(x)$.
Replacing $i$ by $ij$ for $j\in J$ in $R$ leaves the
summand unchanged since $A_{j^{-1}i^{-1}}A_j=A_{i^{-1}}$.
For $u\in I$ the substitution $i'=ui$ gives
$(RF')(xu)=A_u(RF')(x)$. These maps commute with
left translation and preserve local constancy and
compact support, by translation and finite summation.

In $RKL$ the function $K L f$ already transforms under
$H'$. Thus every coset in $I/H'$ contributes $m$ equal
terms in the sum over $I/J$, cancelling the denominator.
We obtain
\[
          (RKLf)(x)=\sum_{i\in I/H'} A_{ti^{-1}}f(xit^{-1}).
\]
The cosets $yI$ in \eqref{normu9} satisfy $y^{-1}x\in ItI$,
equivalently $y\in xIt^{-1}I$. Two representatives
$xit^{-1}$ and $xi't^{-1}$ agree modulo $I$ precisely
when $i'^{-1}i\in H'$. This proves $RKL=U_t$ with
no division by $[I:H']$.

The intersection $J_1$ of the two action kernels in $J$
is open and normal by the stage hypothesis and continuity
of conjugation by $t$. Apply the argument following
\eqref{ctensor9} to $K$ with this $J_1$ and $\kappa=A_t$.
The projection and homotopy there are chosen before
reducing modulo any $p^b$. Compose them on the two sides
with $\mathcal C(L)$ and $\mathcal C(R)$, respectively.
The degreewise factorizations retain their bounds under
this composition. Only the intermediate factorizations
need vary with $b$. Since $J$ is fixed by $I,t$, the
bound $g(j)$ is independent of the stage even as $J_1$
shrinks.
\end{proof}

\subsection{Uniform ranks after totalization}
\sectionopening{We combine the horizontal homotopies using the finite range of the Koszul degrees. We then remove the error modulo a power of $p$ at each stage before forming the product.}

Assume at each distinguished place the block
size $N$ is at least two and its field contains
the unramified quadratic field. Take for it
a fixed coefficient lattice of the following
kinds, with all necessary local coefficient
maps to $A$.
\begin{itemize}
\item The critical lattice of \S\ref{crlat9}
with arbitrary image of $W$ there, the weight
variable, in $A$.
\item The algebraic rows of \S\ref{ordacts9},
or the fixed raised algebraic lattice with its
monoid action in \S\ref{critsec9}.
\end{itemize}
The local coefficient maps in this paragraph
are from the integer rings of the fixed finite
coefficient fields. Each critical specialization
is taken as in \S\ref{crlat9}, first reducing
to a sufficiently high precision since $p$
is nilpotent in $A$. Take the tensor product
of the resulting value modules over $A$.
It is free at each stage.
Use at each block the Koszul operators \eqref{permtail9}
with fixed $e$ and roots in $A$. Assume that
the scalar $r_{v,1}$ at each distinguished
place $v$ divides a fixed $p^c$. This follows
if each root divides a uniformly bounded
power of $p$. No distinctness or slope
inequality is needed here.

Let $T$ denote the tensor of the Koszul complexes
on $G_*$. Also allow a mapping cone between
two such complexes from an equivariant map
of the value modules intertwining the
monoid actions, with the same Koszul operators and
parameters on both sides. This includes the
right arrow of Corollary~\ref{permord9}. For
no distinguished places use $T=A$ in degree
zero. Let $Y$ be the total complex obtained by
applying $\mathcal C$ to the terms of $T$.

\begin{thm}\label{critbetti9}
There is an exponent $a$ independent of the
stage and for each $j$ an integer $r(j)$
independent of the stage such that $Y$ satisfies
\eqref{rankform9} in degree $j$ with scalar
$p^a$ and rank at most $r(j)$. Moreover there
is a fixed finite interval outside which a
single fixed power of $p$ times the identity
is homotopic to zero in the sense of
Proposition~\ref{highnull9}. These conclusions
hold on the product, and after arbitrary
extension of scalars from that product. In fact the
finite rank terms in \eqref{rankform9} are the components
of one chain map homotopic to $p^a$ times the identity.
\end{thm}
\begin{proof}
For $v$ distinguished put
$n_v=e_{E_v}$, the ramification index over
$\Q_p$, and take
\[
       t_v=\operatorname{diag}
                    (1,\varpi_v^{n_v},\ldots,\varpi_v^{n_v}).
\]
Here and below use the data at that block for
each local expression. On the critical lattice
$A_{t_v}$ factors modulo $p^b$ through the
finite sum of the ratio pieces of degrees
$m<b$. Indeed the proof of Lemma~\ref{decay9}
gives divisibility by $p^m$ on degree $m$
uniformly in the weight variable, and the
operator preserves the degrees. On a fixed
algebraic lattice the rank bound is immediate.
Their tensor for $t=(t_v)_v$ therefore has the
factorization in Lemma~\ref{ufact9}, with rank
bounded independently of the stage at each
fixed $b$. All the actions are trivial on some
open subgroup at any one stage by
Lemma~\ref{cract9} and continuity on finite
algebraic lattices.

Choose $\gamma\in A$ with
\[
       \gamma\prod_v r_{v,1}^{n_v}=p^{a_0},
                    \qquad a_0=c\sum_v n_v.
\]
Write $N_v$ for the block size, $q_v$ for the residue
cardinality and $c_{v,1}=p^{e(N_v-1)}q_v^{\binom{N_v-1}{2}}$
for the multiplier in \eqref{permtail9} at that block.
On $T$ the operator
\[
         U=\gamma\left(\prod_v c_{v,1}^{n_v}\right)U_t
\]
is homotopic to $p^{a_0}$ times the identity.
In fact $U_t=\prod_v U_{v,1}^{n_v}$ by the
coset multiplication. Put $B_v=c_{v,1}U_{v,1}$.
Left exterior multiplication $s_v$ by the corresponding
exterior generator satisfies
\[
 d_Ts_v+s_vd_T=B_v-r_{v,1}.
\]
Indeed the deletion of that generator contributes its operator
and the other deletions cancel in pairs. Use the sign of the
sum of preceding factor degrees in the tensor. Multiplying
$s_v$ by $\sum_{i=0}^{n_v-1} B_v^{n_v-1-i}r_{v,1}^i$
therefore gives the homotopy for $B_v^{n_v}-r_{v,1}^{n_v}$.
Order the places and sum these homotopies multiplied by
$\gamma$, by $B_w^{n_w}$ at earlier places and by
$r_{w,1}^{n_w}$ at later places. The differences telescope
to $U-p^{a_0}$. For a cone of a map $f:T_1\to T_2$
with differential $\left(\begin{smallmatrix}d_2&f\\0&-d_1\end{smallmatrix}\right)$
use the homotopy on $T_2$ and its negative on $T_1[1]$.
The off-diagonal terms cancel by naturality under $f$.
If there are no distinguished places use $U=1$, $a_0=0$.

Write $a$ temporarily for Koszul degree and $j-a$ for
horizontal degree in total degree $j$. Use
$D=d_T+(-1)^a d_{\rm hor}$. Reversing the order of
the two factors amounts to conjugation by $(-1)^{a(j-a)}$,
since increasing either degree changes this sign by the
sign of the other degree. Applying $\mathcal C$ to the
Koszul homotopy gives a map $k$ with
$Dk+kD=U-p^{a_0}$. The horizontal terms cancel because
$k$ lowers Koszul degree by one and commutes with the
unsigned horizontal differential.

Let $l$ be the number of integers in a fixed interval
containing the degrees of $T$, including the
possible shift. At each such degree apply
Lemma~\ref{ufact9} to the finitely many
summands in that degree and multiply by
the scalar in $U$. For the empty case use
\eqref{ctensor9} with $J=1$. Thus on each
horizontal complex we have a homotopy from
$U$ to a map of bounded rank modulo $p^b$
in every degree. The bound may depend on $b$
and the degree. Combine these homotopies, with
the sign of the Koszul degree, into a map $h$
of total degree $-1$. With $D$ the total
differential let $G=U-Dh-hD$. Then
\[
              G=N_0+F+p^b E_0,\qquad N_0^l=0 .
\]
Explicitly $N_0=-d_T h-hd_T$ raises Koszul degree by
one. The horizontal part of $Dh+hD$ has no sign left,
since both horizontal maps carry $(-1)^a$. If $\rho_a(i,b)$
bounds the sum of the ranks for the summands at Koszul
degree $a$ and horizontal degree $i$, then $F^j$ factors
through a free module of rank at most
$\sum_a\rho_a(j-a,b)$. Indeed the factorizations
modulo $p^b$ can be lifted on bases and any
remaining map with image in $p^b Y$ is $p^b$
times a map by choosing preimages on a free
basis. Freeness of the total terms follows
from the coset descriptions, \eqref{blocktensor9},
Theorem~\ref{tamefree9} and the list orbits.
There is no requirement that $F$ or $E_0$
commute with the differentials.

The chain map $G^l$ is homotopic to
$z=p^{a_0l}$ times the identity and
\[
       G^l=\sum_{i=0}^{l-1}
                 G^{l-1-i}(F+p^b E_0)N_0^i .
\]
This follows by expanding the differences of consecutive
$G^{l-i}N_0^i$, without commuting the two operators. Put
$u=p^{a_0}$. Since $u-G=D(h-k)+(h-k)D$ and $G$ commutes
with $D$, we have
\[
 h'=\sum_{i=0}^{l-1}u^{l-1-i}G^i(h-k),\qquad
 z=Dh'+h'D+F'+p^b E'.
\]
Here $F'$ and $E'$ are the displayed sums with the middle
factor replaced by $F$ and $E_0$ respectively. Both outside
factors have degree zero, so a bound for the rank of $F'^j$ is
\[
          R(j,b)=l\sum_a\rho_a(j-a,b).
\]
In particular $z$ is independent of $b$ and the homotopy
identity holds in all degrees at once.

Lemma~\ref{exactrank9} already gives exact
identities. In the simultaneous situation
we give a shorter correction with smaller
exponent. Take $b=a_0 l+1$ and
$V=(1-pE')^{-1}$ by the finite geometric
series at the given stage. Commuting
$zV^{-1}=Dh'+h'D+F'$ with $D$ cancels the homotopy
terms since $D^2=0$. Multiplication on both sides by $V$
gives, without cancelling $z$,
\[
                z(VD-DV)=V(DF'-F'D)V.
\]
Multiplying the identity for $zV^{-1}$ on
the left by $zV$ and substituting yields
\begin{equation}\label{simrank9}
 z^2=D(zVh')+(zVh')D+
                  VF'(z-DVh')+VDF'Vh'.
\end{equation}
The last terms factor in degree $j$ through
a free module of rank at most
$R(j,b)+R(j-1,b)$. This proves \eqref{rankform9}
with $a=2a_0l$. Their sum is a chain map because
it is the difference between $z^2$ and the displayed
nullhomotopic map. This argument does not require the
individual finite rank terms to commute with $D$.

For the degree bound combine the distinguished
and ordinary places above $p$ and the finitely
many moving places into $S$ in
Proposition~\ref{highnull9}. Their number
is bounded and the tame modules are free by
Theorem~\ref{tamefree9}. The Koszul operators commute
with the local group actions. Thus one can group the
bounded tame and distinguished Koszul operators into the coefficient
complex of Proposition~\ref{highnull9}, using the sign
change above to put the lists first. Conjugating back
preserves the homotopy identity. Finally take products of
the exact identities, with the inverses $V$ already formed
at each stage. No common nilpotence index for $p$ in
the product is required. In each degree
pad the finite ranks by zeros to the common
bound, so that the intervening product is
finite free of this rank over the product ring.
The same identities then survive arbitrary
extension of scalars.
\end{proof}

When the assumptions on the stages hold on a
member of an ultrafilter, restrict to that
member for any specialization sending its
indicator to one. In particular every such
field specialization in characteristic zero
has finite dimensional total cohomology, by
the observation following \eqref{rankform9}
and the degree bound in Theorem~\ref{critbetti9}.
At every degree there is then no distinction
between occurrence of a character as a
subquotient for commuting operators and the
existence of a joint eigenvector. Indeed their
image algebra is finite dimensional and
commutative. If the subquotient affords a
character $\theta$, choose finitely many
operators generating the image algebra and
intersect their generalized eigenspaces for
the specified values. This intersection is
nonzero, since for each operator the splitting
by a high power of the operator minus that
value into kernel and image is preserved by
the others and the corresponding projection
is polynomial by coprimality of the primary
factor and its complement. In particular it
induces the identity on the subquotient. On
the intersection the differences are commuting
nilpotents. Taking their kernels successively
gives a common nonzero vector.

These estimates verify the finiteness needed
for applying the support arguments to the
displayed Koszul operators. They supply no lower bound
on the dimension of a specified eigenspace.

\section{A coefficient comparison without flatness}\label{nfsec9}
\sectionopening{We compare scalar extension of a product with the product of the scalar extensions. The simultaneous identity \eqref{simrank9} controls the comparison even when the new coefficient rings have additional formal variables. The uniform bound on the ranks enters degree by degree.}

\begin{prop}\label{nftensor9}
For each index $\lambda$ let
$A_\lambda\to B_\lambda$ be a map of commutative rings and
$Y_\lambda$ a complex over $A_\lambda$.
Write $A_*=\prod A_\lambda$, $B_*=\prod B_\lambda$.
Suppose that the scalar $z_\lambda$ times the
identity of $Y_\lambda$ is homotopic to a
chain map $F_\lambda$ with a factorization
in degree $j$ through $A_\lambda^{r(j)}$,
where $r(j)$ is independent of $\lambda$.
Let $z=(z_\lambda)$. Then the natural map
\begin{equation}\label{natchange9}
 f:X=\left(\prod_\lambda Y_\lambda\right)
                 \otimes_{A_*} B_*
        \longrightarrow D=\prod_\lambda
                (Y_\lambda\otimes_{A_\lambda} B_\lambda)
\end{equation}
admits a chain map $v:D\to X$ with
$vf\simeq z^2 1_X$ and $fv\simeq z^2 1_D$, using the
image of $z$ in $B_*$. Moreover $z^2$ times the identity
on the cone of $f$ is nullhomotopic. These conclusions
persist under every further scalar extension. In particular
$f$ becomes a homotopy equivalence wherever $z$ is a unit.
\end{prop}
\begin{proof}
Let $F_X,F_D$ be the two induced maps, each
homotopic to multiplication by $z$. In degree
$j$ write $F_\lambda^j=t_\lambda s_\lambda$
using the given factorizations. There is a
degree-preserving map $u:D\to X$ obtained by
applying the $s_\lambda$ after extension, then
using
\[
       \prod_\lambda B_\lambda^{r(j)}
         =B_*^{r(j)}
         =\left(\prod_\lambda A_\lambda^{r(j)}\right)
                              \otimes_{A_*} B_* ,
\]
then the extension of the product of the
$t_\lambda$. To check $uf=F_X$, take an elementary tensor
$(y_\lambda)_\lambda\otimes(b_\lambda)_\lambda$.
The middle identification above sends the tuple of
$s_\lambda(y_\lambda)\otimes b_\lambda$ to
$(s_\lambda(y_\lambda))_\lambda\otimes(b_\lambda)_\lambda$.
Applying the last map proves the identity by linearity.
In the other direction each coordinate of $fu$ is obtained
by applying $t_\lambda s_\lambda$ after scalar extension.
Thus $fu=F_D$ on the whole product.

The separate factorizations need not be chain maps.
For $\epsilon=d_Xu-ud_D$ we have $f\epsilon=0$ because
$F_D$ is a chain map. Hence $F_X\epsilon=uf\epsilon=0$
and $v=F_Xu$ is a chain map. Associativity gives
$vf=F_X^2$ and $fv=F_D^2$.

Choose the given homotopies $h_\lambda$ with
$d h_\lambda+h_\lambda d=z_\lambda-F_\lambda$.
Form $h_X,h_D$ by the same two operations as for $F$.
Naturality in each degree gives $fh_X=h_Df$, just as
$fF_X=F_Df$. Put $H_X=(z+F_X)h_X$ and similarly for $D$.
Then $d_XH_X+H_Xd_X=z^2-vf$, the corresponding expression
on $D$ equals $z^2-fv$, and $fH_X=H_Df$. On
$D\oplus X[1]$ put
\[
 \partial=\begin{pmatrix}d_D&f\\0&-d_X\end{pmatrix},
 \qquad
 S=\begin{pmatrix}H_D&0\\v&-H_X\end{pmatrix}.
\]
The off-diagonal entries of $\partial S+S\partial$ vanish
by the last compatibility and the chain map property of $v$.
Both diagonal entries equal $z^2$. All these identities
remain true on tensoring because they are identities of
maps. When $z$ is invertible the inverse up to homotopy
is $z^{-2}v$.
\end{proof}

For endomorphisms extended termwise, $f$ intertwines
the actions. After inverting $z$ its inverse therefore
intertwines them in the homotopy category and on cohomology.
This does not require $u$ to be equivariant. For a subset
$L$ of the index set let $e_L$ be its indicator idempotent.
Multiplication by $e_L$ restricts both sides to the
corresponding products over $L$. Any specialization
sending $e_L$ to one kills $(1-e_L)$ times every module,
so it suffices to carry out the comparison over $L$.

The uniformity in $r(j)$ cannot simply be dropped. For
a field $k$ take $A_n=k$, $B_n=k[T]$, $Y_n=k^n$ in degree
zero and $F_n=1$, $z_n=1$ for $n\ge1$. The tuple with
$n$th component $(1,T,\ldots,T^{n-1})$ is outside the
image of $f$. Indeed a sum of $m$ elementary tensors
has all entries of its $n$th component in the $k$-span
of at most $m$ polynomials, whereas the displayed entries
are independent for every $n$. Taking $n>m$ proves the claim.

\begin{cor}\label{arbc9}
Take the stages of Theorem~\ref{critbetti9}
and any componentwise maps of coefficient
rings for which the target data are obtained
by scalar extension on a common member of the
ultrafilter. Use the same list choice, moving
places, uniformizers, unit generators, block
positions and orderings on that member. Then
at any further specialization with $p$ invertible
and this member of indicator one, the product
complex with the extended data is homotopy
equivalent to the scalar extension of the
original product, compatibly on cohomology with all
selected Hecke operators defined and matched on that member.
If the specialization sends every ultrafilter member's
indicator to one, the member on which an operator is
matched may depend on that operator.
\end{cor}
\begin{proof}
At each stage extension of coefficients is
termwise. For the critical lattice use the
basis description of \S\ref{crlat9}, for
the algebraic lattice use its finite basis,
and for compact induction use coset coordinates.
The parabolic extension is treated in
\S\ref{sectensor9}. For the moving places use
Theorem~\ref{tamefree9}. The lists use direct
sums, and the cone construction uses finite
sums and given maps. All formulas for the
Koszul operators commute with these operations. The
terms of the target complexes therefore give
the right side of \eqref{natchange9}. In the
proof of Theorem~\ref{critbetti9} the same
map $zVh'$ in \eqref{simrank9} supplies the
homotopy simultaneously in every degree.
Thus Proposition~\ref{nftensor9} applies with scalar
$z^2$ from \eqref{simrank9}, so the cone is contracted
up to $z^4$ before inverting $p$. After specialization,
naturality of $f$ gives the stated compatibility.
For the last assertion intersect the common member with
the member for a single operator. The intersection has
indicator one after specialization, and the argument
applies separately to each operator.
\end{proof}

\subsection{A universal ring for the local data}\label{univ9}
\sectionopening{We construct the coefficient ring for the first comparison of Theorem~\ref{twochart9}. We keep the torsion in the principal units and distinguish continuous substitution from algebraic uniqueness at integral coordinates.}

Keep a fixed number field $E$,
$N=2b+1$, $H_i=\kappa(b-i)$ and the side
choices of \S\ref{ordchar9}. Use full blocks
at a fixed set of places above $p$ and
ordinary characters at the rest. Fix one
finite extension of $\Q_p$ large enough for
the coefficient lattices, with integer ring
$\mathcal O$. Take the same tame data as in
\S\ref{horiz9} with a fixed number of moving
places, each indexed in the same way at all
stages. The variables to be specified in a
complete local $\mathcal O$-algebra $D$ (complete
and separated for the $\mathfrak m_D$-adic
topology, without a Noetherian hypothesis) with
maximal ideal $\mathfrak m_D$ of residue
characteristic $p$ are the following.
\begin{enumerate}
\item A weight $W\in\mathfrak m_D$.
\item For each $v\mid p$ and each index $i$,
a continuous character
$\delta_{v,i}:E_v^\times\to1+\mathfrak m_D$,
with the adic topology on $D$.
\item For each tame index a polynomial $\eta$
of degree less than $N$ with coefficients
in $\mathfrak m_D$ and entries $s_j$,
$1\le j\le N$, satisfying
$s_j-\binom Nj\in\mathfrak m_D$.
\end{enumerate}
Here $s_j$ is used in the Koszul operator $S_j-s_j$ at
that index. In a Frobenius polynomial
$\det(1-XM)$ the corresponding value is
$(-1)^j[X^j]\det(1-XM)$, which is $\binom Nj$ at $M=1$;
hence the residue $\binom Nj$ when $M$ reduces to the identity.

At an ordinary place use \eqref{partialpar9}
with the specified character in the singleton
formula. At a distinguished place choose a
fixed uniformizer $a_v$ for evaluating the
characters. Equivalently, for characters from
the Galois group by geometric reciprocity take
a Frobenius lift with the corresponding abelian
image. Use the critical complex at $W$, with
$e=0$, $x$ given by
\begin{equation}\label{uroots9}
       x_{v,i}=q_v^{H_i-H_l}
             \left(\delta_{v,i}(a_v)^s
                       \omega_v(a_v)^{-H_i}\right)^{-1}
\end{equation}
and $y$ its rotation as in \eqref{critshift9}.
Even if the character on units has changed,
the chosen evaluation argument is kept fixed.
Write $q_v=p^{f_v}$. Since $H_i-H_l=\lambda_i+l-i$
is nonnegative, $x_{v,i}$ divides $p^{f_v(H_i-H_l)}$,
with the complementary factor the unit in parentheses
in \eqref{uroots9}. Thus the products in \eqref{permtail9}
admit a common bound as required in Theorem~\ref{critbetti9}.
At a bounded point the corresponding $z_i$
in \eqref{critshift9} are units. More general
root parameters in that equation will require
a separate continuation of the support.

\begin{lem}\label{unichar9}
The data above are represented for continuous
local maps by a quotient $U$ of a power series
ring in finitely many variables over $\mathcal O$.
The variables can be taken to be the weight,
the tame coefficients and deviations
$s_j-\binom Nj$, and the characters minus one
on finitely many chosen elements of $E_v^\times$.
The ring is complete and separated and has
finite quotients by all powers of its maximal
ideal. More precisely one may take $U=R[P]$, where
$R$ is a formal power series ring over $\mathcal O$ on
the free coordinates and $P$ is the product, over the
character indices $(v,i)$, of the torsion subgroups of
the principal units of $E_v$. Hence $U$ is finite free
over $R$. Two $\mathcal O$-algebra maps to any commutative
ring agreeing on all the chosen coordinates agree everywhere
if the common coordinate values are integral over $\mathcal O$.
\end{lem}
\begin{proof}
For $F=E_v$ write $F^\times$ as the product
of the powers of a uniformizer, the group of
roots of unity of order dividing $q_v-1$ and
the principal units. The middle factor is
obtained by unique lifting from the residue
field. Indeed the derivative of $X^{q_v-1}-1$ at each
nonzero residue is a unit, so at each successive precision
the linear correction is unique. Completeness gives the
lifts and uniqueness makes them multiplicative.
Every character here kills this factor. In
fact $1+\mathfrak m_D$ has no prime-to-$p$
torsion by factoring a difference of powers
and observing that the other factor is a unit.
If $x\in\mathfrak m_D^j$ with $j\ge1$, then
$(1+x)^p-1\in\mathfrak m_D^{j+1}$ by the binomial
formula and $p\in\mathfrak m_D$. Hence integer powers of
$u\in1+\mathfrak m_D$ modulo $\mathfrak m_D^{a+1}$
depend only on the exponent modulo $p^a$. Passing to
the inverse limit defines a continuous homomorphism
$\Z_p\to1+\mathfrak m_D$ sending $1$ to $u$, unique by
density. This uses no finiteness of the target quotients.

Apply the same construction to the principal units $V$
of $F$, making them a $\Z_p$-module in multiplicative
notation. The group $1+p^2\mathfrak o_F$ is free of
rank $d=[F:\Q_p]$ over $\Z_p$. Choose a $\Z_p$-basis
$b_1,\ldots,b_d$ of $\mathfrak o_F$ and put $u_i=1+p^2b_i$.
For $j\ge2$ one has
\[
          (1+p^j b)^p\equiv 1+p^{j+1}b
                             \pmod {p^{j+2}\mathfrak o_F}
\]
since the terms of degree at least two lie in $p^{2j}\mathfrak o_F$.
Thus the $u_i^{p^a}$ give a basis of the quotient of
$1+p^{a+2}\mathfrak o_F$ by $1+p^{a+3}\mathfrak o_F$ over
$\mathbf F_p$. Successive digits therefore determine uniquely
the exponents of the $u_i$ in $\Z_p$ for every deep unit.
The resulting continuous bijection is a homeomorphism by
compactness. This works also for $p=2$.

Adjoin lifts of generators of the finite quotient
$V/(1+p^2\mathfrak o_F)$ to obtain a continuous surjection
$\Z_p^h\to V$. To diagonalize its kernel, if nonzero,
choose a coordinate of least valuation among all coordinates
of all its nonzero vectors. Permuting coordinates, scaling
by a unit and subtracting multiples of the first coordinate
puts the chosen vector in the form $p^a e_1$. Every first
coordinate in the kernel is divisible by $p^a$, so this
cyclic submodule splits off. Repeat in the remaining
coordinates. This yields
\[
                V\simeq \Z_p^d\times P_v
\]
with $P_v$ a finite abelian $p$-group. The free rank is $d$
by the finite-index calculation above, and the isomorphism
is topological by compactness. In particular $P_v$ consists
exactly of the roots of unity of $p$-power order in $F$,
since their reductions have order dividing $q_v-1$.

Choose generators for these cyclic torsion factors and a
basis of the free factor, together with the chosen uniformizer.
The latter has arbitrary character value in $1+\mathfrak m_D$
since the valuation group is discrete. Each free generator
likewise has arbitrary value by the continuous power formula.
A torsion generator of order $p^a$ has exactly the constraint
$(1+X)^{p^a}=1$ on its value $1+X$. Thus for each character
there are $d+1$ free variables. Include also the weight and
the specified tame variables in $R$, and put $P=\prod_{v,i}P_v$.

Let $\mathfrak b$ be the maximal ideal of $R$ and let
$\mathfrak n$ be the kernel of augmentation of $R[P]$
followed by reduction modulo $\mathfrak b$. The augmentation
calculation of \S\ref{blockrank9} over the residue field gives
\[
      \mathfrak n^{|P|}\subseteq\mathfrak b R[P]\subseteq
      \mathfrak n .
\]
The power series ring $R$ is compact, complete and separated
with finite quotients by powers of $\mathfrak b$, by recording
each coefficient to the precision remaining after its total
degree. The same follows for the $\mathfrak n$-adic topology
on $U=R[P]$ by the inclusions and the finite group basis.
Every $1-x$ for $x\in\mathfrak n$ is invertible by geometric
summation, so $\mathfrak n$ is the unique maximal ideal.

The map from the power series ring with the additional
torsion variables to $U$ sending them to the respective
group generators minus one is surjective since its image
contains $R$ and the group basis. Continuous local maps
out of $U$ are precisely the indicated substitutions on
$R$ and homomorphisms $P\to1+\mathfrak m_D$, by the group
ring multiplication law. This proves representability.
If each character must kill torsion, it must send every
group basis element of $P$ to one. The representing map
then factors uniquely through augmentation $R[P]\to R$,
so this restricted family is represented by $R$ itself.
For nontrivial $P$ the unrestricted ring has zero divisors. Indeed,
if $g$ has order $m>1$, the nonzero group ring elements
$g-1$ and $1+g+\cdots+g^{m-1}$ have product zero.

Finally, suppose the common values of the free coordinates
are integral. Choose a monic annihilating polynomial over
$\mathcal O$ for each such value and let $I$ be the ideal
of $R$ generated by these polynomials in their respective
variables. This ideal is closed, being the image of a finite
power of the compact ring $R$ under the map taking linear
combinations of its generators. In $R/I$ every polynomial
reduces to a linear combination of the finitely many monomials
with each exponent below the corresponding polynomial degree.
Their $\mathcal O$-span is compact, hence closed, and contains
the dense polynomial image. It is therefore all of $R/I$.
Both maps kill $I$ and agree on these monomials, so agree on
$R$. Agreement on the group generators finishes the proof
without continuity of either map.
\end{proof}

Fix an ultrafilter and integers $n_\lambda$
as in \S\ref{famspec9}. Require
$v_p(q_v-1)\ge2n_\lambda$ for the moving places
on a member, as in \S\ref{nonzerotame9}, and
require each fixed place off $p$ to be outside
the moving set on a member. Write
$U_\lambda=U/\mathfrak m_U^{n_\lambda}$ and
$U_*=\prod U_\lambda$. Let $Z_\lambda$ be
the complex of Theorem~\ref{critbetti9} for
the universal data reduced into $U_\lambda$,
with fixed choices as above. Put
\[
          Z=(\prod Z_\lambda)
                         \otimes_{U_*,\ell_U} U ,
\]
where $\ell_U$ is the ultralimit at each fixed
precision. Explicitly let $\mathcal U$ be the ultrafilter
and let $\Delta:U\to U_*$ be diagonal reduction.

For each $a\ge1$ the set where $n_\lambda\ge a$ belongs
to $\mathcal U$. Reducing a tuple there modulo
$\mathfrak m_U^a$ gives a unique value on a member,
since the quotient is finite. These values are compatible
as $a$ varies, by intersecting two members at a time.
Completeness and separation give $\ell_U$, which respects
addition and multiplication by the same intersection argument.
Thus $\ell_U\Delta=1_U$ and
\[
 I_U:=\ker\ell_U=
 \left\{x\in U_*:
   \{\lambda:x_\lambda\in\mathfrak m_{U_\lambda}^{a}\}
     \in\mathcal U\ \text{for every }a\ge1\right\}.
\]
The member may depend on $a$. We work on the common member
where the level hypotheses hold. For $v\nmid p$ use the
signed operators of \eqref{inversehecke9} where
$v$ lies outside the moving set and zero
otherwise. They commute by the spherical
calculation there.

\begin{prop}\label{utest9}
Let $A_\lambda$ be commutative local Artinian
$\mathcal O$-algebras with maximal ideal of
$n_\lambda$th power zero and residue characteristic
$p$. Take local $\mathcal O$-algebra maps
$\phi_\lambda:U_\lambda\to
A_\lambda$, and form $Y_\lambda$ with the
corresponding data. Suppose the unital ring
map $\ell:\prod A_\lambda\to A$ to a commutative
ring kills every tuple whose entries are in
the $a$th powers of their maximal ideals on
an ultrafilter member for each fixed $a$.
Put $Y=(\prod Y_\lambda)\otimes_\ell A$.
Then we have a map $\gamma:U\to A$ induced by
the $\phi_\lambda$, and for every $A$-algebra
$L$ with $p$ invertible a comparison
\begin{equation}\label{ucomp9}
          Z\otimes_{U,\gamma}L
                     \longrightarrow Y\otimes_A L
\end{equation}
which is a homotopy equivalence intertwining
the signed operators. More generally it suffices that
$\ell$ kill $\Phi(I_U)$, where $\Phi=\prod_\lambda\phi_\lambda$.
This weaker condition is necessary and sufficient for the
coefficient identity $\ell\Phi=\gamma\ell_U$.
\end{prop}
\begin{proof}
Set $A_*=\prod_\lambda A_\lambda$ and
$\gamma=\ell\Phi\Delta$. Any factorization through
$\ell_U$ must have this form by the section identity.
For $x\in U_*$ we have $x-\Delta\ell_U(x)\in I_U$,
so killing $\Phi(I_U)$ suffices and is plainly necessary.
Under the original hypothesis this vanishing follows
from $\phi_\lambda(\mathfrak m_{U_\lambda}^a)
\subseteq\mathfrak m_{A_\lambda}^a$ for every $a$.
Even under the weaker condition the indicator $e_M$ of
every $M\in\mathcal U$ maps to one under $\ell$, since
$1-e_M$ in $U_*$ lies in $I_U$ and $\Phi$ preserves indicators.

Now give $L$ its $A_*$-structure through $\ell$.
The identity of coefficient maps identifies the two
$U_*$-structures on $L$. In particular
\[
 Z\otimes_{U,\gamma}L
   \simeq \big((\prod_\lambda Z_\lambda)
                   \otimes_{U_*,\Phi}A_*\big)\otimes_{A_*} L .
\]
At each stage the bases, character formulas and Koszul operators
of Corollary~\ref{arbc9} identify $Y_\lambda$ with
$Z_\lambda\otimes_{U_\lambda} A_\lambda$.
Consequently \eqref{ucomp9} is the natural comparison
of that corollary extended to $L$. Theorem~\ref{critbetti9}
supplies the uniform ranks over $U_\lambda$, and $p$ is
invertible in $L$, so the comparison is a homotopy
equivalence. Each fixed signed operator is matched on
a member, whose indicator acts as one. This proves the
intertwining for every operator without taking a common
intersection over all primes.
\end{proof}

This includes $A_\lambda=B/\mathfrak m_B^{n_\lambda}$
for a complete local $B$ with finite quotients
and $\ell=\ell_B$. Infinite residue fields
are also possible on the target side. For
example one can take the quotient of the
product by the ideal of tuples tending to
zero at every fixed precision along the
ultrafilter, followed by any ring map.

Agreement on a member alone does not give the coefficient
identity, even after inverting $p$. Take $A_\lambda=U_\lambda$
and $\phi_\lambda=1$. Let $J$ consist of tuples vanishing
on some member and take for $\ell$ the quotient followed by
localization into $(U_*/J)[1/p]$. Every member has indicator
one there. Nevertheless the tuple
\[
                x_\lambda=p^{\lfloor\sqrt{n_\lambda}\rfloor}
                              \pmod{\mathfrak m_U^{n_\lambda}}
\]
belongs to $I_U$ and survives this map. Indeed set the free
variables of Lemma~\ref{unichar9} to zero and augment the
group ring to obtain a local map $U\to\mathcal O$.
For each fixed $m\ge0$ the image of $p^m x_\lambda$
in $\mathcal O/\mathfrak m_{\mathcal O}^{n_\lambda}$ is
nonzero on a member, since
$e_{\mathcal O}(m+\lfloor\sqrt{n_\lambda}\rfloor)<n_\lambda$
there, with $e_{\mathcal O}$ the valuation of $p$ normalized
by a uniformizer. Thus no $p^m x$ belongs to $J$. This
example concerns the factorization of the coefficient map,
independently of the choice of complexes.

\subsection{Reduction to equations on the local coordinates}
\sectionopening{We transfer occurrence by testing equations in finitely many Hecke variables. Only the subalgebra generated by these variables and the local coordinates needs to map to the separating jets.}

Use $U,Z$ and $A,Y,\gamma$ as in Proposition~\ref{utest9}.
Let $B$ be a complete Noetherian local domain
over $\mathcal O$ with finite residue field,
with local data of Lemma~\ref{unichar9} giving
$\psi:U\to B$. Suppose $b_0:B\to\ol\Q_p$ is a
bounded $\mathcal O$-map taking the maximal ideal
into the maximal ideal of the valuation ring.
Use $C$ and the jets of \S\ref{jetsep9}.
Index the selected operators by
$I=\{(v,i):v\nmid p,\ 1\le i\le N\}$.
Fix a cochain degree $j$ and lists
$t\in A^I$ and $y\in B^I$. The data
$A_\lambda,\phi_\lambda,\ell,A$ of
Proposition~\ref{utest9}, the degree $j$ and
$t$ may be chosen freely, depending on $B$.

\begin{thm}\label{ujets9}
For the complex $Y$ and list $t$, choose
collections of Artin points satisfying
\eqref{coeff9} in degree $j$, and define
$I_\alpha$ as in Proposition~\ref{uniformrad9}.
Suppose that for each of the separating jets
$f:B\to R$ at $b_0$ there exist $\alpha$ and
a map $g:A\to R$ with the following properties.
\begin{enumerate}
\item $g(I_\alpha)=0$ and $g(t_i)=f(y_i)$ for
all $i\in I$.
\item The maps $g\gamma$ and $f\psi$ agree on
$\mathcal O$, the weight, the coefficients of
each $\eta$ and the entries $s_j$, and
the values of every indexed local character
on the finite lists of generators, including
the chosen uniformizers, in Lemma~\ref{unichar9}.
\end{enumerate}
Then for every characteristic-zero field
point $b:B\to L$, the list $b(y)$ occurs in
degree $j$ of the complex for the $B$ data,
formed using the product and $\ell_B$ followed
by $b$.

More generally, let $d$ be a uniform bound for the
dimension of degree-$j$ cohomology of $Z$ at
characteristic-zero field points, as supplied by
Theorem~\ref{critbetti9}. It suffices to use the following
condition for every finite $J\subseteq I$ with $|J|\le d$,
including $J=\varnothing$. Take the collections with
\eqref{coeff9} required only for the operators in $J$,
and let $K_J$ be the intersection of the kernels of all
maps in these collections. Require
\[
 \ker\bigl(U[X_i:i\in J]\longrightarrow A/K_J\bigr)
   \ \subseteq\
 \ker\bigl(U[X_i:i\in J]\longrightarrow B\bigr),
\]
where the first map uses $\gamma,t_i$ and the second
uses $\psi,y_i$. The collections may depend on $J$.
\end{thm}
\begin{proof}
First assume the stated jet hypotheses. For a fixed
$J$ keep the original collections, so $K_J=\bigcap_\alpha
I_\alpha$. For each jet, the two maps $g\gamma,f\psi$
agree on the free coordinates and group generators of
Lemma~\ref{unichar9}. The residue of each common value
belongs to $\overline{\Q}_p$ and is integral over
$\mathcal O$, by the boundedness of $b_0$ and locality of
$\psi$. A monic polynomial killing the residue takes
the value into the nilpotent maximal ideal of the jet
ring. A power of that polynomial kills the value itself.
Hence Lemma~\ref{unichar9} gives $g\gamma=f\psi$ without
any continuity assumption on $g$.

If $Q$ belongs to the first kernel, then
$\gamma(Q)(t)\in K_J\subseteq I_\alpha$, so
$f(\psi(Q)(y))=g(\gamma(Q)(t))=0$ for every separating
jet. Lemma~\ref{separate9} gives the inclusion. In fact
this inclusion is equivalent to the existence, for
each separating jet $f$, of a map from the image of
$U[X_i:i\in J]$ in $A/K_J$ to its jet ring carrying
the indicated coefficients and variables to their
$f$-values. In one direction factor the evaluation
through that image, and in the other use separation
as above. There is no need to extend this map to all
of $A/K_J$. Even the canonical jets of unbounded orders
from Lemma~\ref{separate9} suffice, since their kernels
are the contractions of nested ideal powers with zero
intersection.

Now assume only the kernel inclusions. Fix $b:B\to L$
as in the statement and put $M=H^j(Z\otimes_{U,b\psi}L)$.
If the common eigenspace were zero, start with $M$ and
successively intersect with $\ker(S_i-b(y_i))$, where
$S_i$ is the signed operator on $M$. Whenever the current
space is nonzero some intersection strictly reduces its
dimension, since otherwise it lies in the common eigenspace.
Thus at most $d$ indices suffice to give zero intersection.
If $M=0$, use the empty set.

For this $J$ apply Proposition~\ref{spreadprop9} to $Z$
at $b\psi$ with just these operators. The two adjacent
rank identities for both complexes follow from
Theorem~\ref{critbetti9}, and the operators commute by
the spherical calculation before Proposition~\ref{utest9}.
We obtain a polynomial $Q$ over $U$ annihilating
degree-$j$ cohomology under every scalar extension with
$b(\psi(Q)(y))\ne0$. For any characteristic-zero field
point $x$ of $A$ where the restricted list $x(t)$ occurs
on $Y$, Proposition~\ref{utest9} transfers a nonzero
eigenclass to $Z$ at $x\gamma$. Evaluating $Q$ on it
gives $x(\gamma(Q)(t))=0$. Proposition~\ref{uniformrad9}
now gives an integer $k\ge1$ with
\[
                 (p\,\gamma(Q)(t))^k\in K_J .
\]
Apply the inclusion to $(pQ)^k$. Its value in $B$ is
zero, contradicting the nonzero value under $b$ since
$L$ has characteristic zero. This proves occurrence on
$Z$ for the full list. Apply Proposition~\ref{utest9}
to the reductions of $B$ with their ultralimit to
transport this class to the asserted complex.
\end{proof}

The statement permits $j=-[E:\Q]\binom N2$,
the degree of interest for the relative lists.
The Artin conditions still have to be supplied.
For instance, let an algebra of operators
contain the signed operators and let $v$ be a cycle.
Suppose $\ell$ is a linear functional vanishing
on boundaries with $\ell(v)=1$. If
$\ell(T T_i v)=t_i\ell(Tv)$ for every operator
$T$ of that algebra then \eqref{coeff9} follows
by taking $T$ to be a word.
Extra conditions on that algebra may be imposed
in selecting the collections. Shrinking a
collection enlarges its intersection ideal and
thus strengthens the required jet condition.
In particular the argument does not construct
the jets in a prescribed family merely from
the existence of one eigenclass.

\section{Closed support at variable Frobenius parameters}\label{closedsec9}
\sectionopening{To vary Frobenius parameters we first need one integral normalization valid at all points. We obtain it from the maximal ideals of the coefficient ring after inverting $p$.}

\subsection{Points and units}
\sectionopening{We show that every algebraic point is automatically bounded and continuous. The resulting criterion for units gives a common denominator for a finite list of marks.}

Keep the integer ring $\mathcal O$ of a finite
extension of $\Q_p$ embedded in $\ol\Q_p$.
Consider a complete Noetherian local domain
$B$ of characteristic zero with a local
$\mathcal O$-algebra structure and finite
residue field. Its points are $\mathcal O$-maps
$b:B\to\ol\Q_p$ satisfying
\[
           |b(a)|\le1\quad(a\in B),\qquad
           |b(a)|<1\quad(a\in\mathfrak m_B).
\]
A set $Z$ of points is dense if
$\bigcap_{b\in Z}\ker b=0$. We use the
same definition on $B[1/p]$, equivalently
after clearing powers of $p$. A mark is a
function on points of the form $b\mapsto
p^{-k}b(a)$, $a\in B$, $k\ge0$, which is
nowhere zero.

\begin{lem}\label{mark9}
The points are dense and every point has
image in the integers of some finite extension
of $\Q_p$. In fact every $\mathcal O$-algebra map
$B\to\ol\Q_p$ is such a point and is continuous. Evaluation
identifies $B[1/p]^\times$ bijectively with the marks.
\end{lem}
\begin{proof}
First fix a nonzero multiple $d$ of $p$ in
$B$ and a maximal ideal of $B[1/d]$. Let $R$
be $B$ divided by its contraction. This is
a local domain in which the only prime
avoiding $d$ is zero, since $R[1/d]$ is the residue
field of the chosen maximal ideal and $R$ injects into it.
In particular $p$ is nonzero in $R$ and the map from
$\mathcal O$ is injective, since every nonzero ideal of
$\mathcal O$ contains a power of $p$.
We show $\dim R=1$.

There are finitely many minimal primes over
$d$, and every prime over $d$ contains one.
Indeed in a Noetherian ring each radical
ideal is a finite intersection of primes,
allowing the empty intersection for the unit
ideal. A maximal counterexample $J$ would
be nonprime, and choosing $u,v\notin J$ with
$uv\in J$ expresses $J$ as
$\sqrt{J+(u)}\cap\sqrt{J+(v)}$, a contradiction.
Now each minimal prime over $d$ has height
one by the principal ideal theorem
\cite[Lemma 10.60.11(1)]{StPIT9}, applied in
the Noetherian domain $R$ to the nonzero
nonunit image of $d$. If the maximal ideal
were larger than all these incomparable
primes, it would contain an element $t$
outside their union. For one prime this is
immediate. For several take the sum, over
these primes $P$, of products of one element
of $Q\setminus P$ for each of the others
$Q$. Each product belongs to the maximal
ideal and only its own summand survives
modulo $P$. A minimal prime over $t$ would
again have height one, and would contain
$d$ since it is nonzero. It would thus equal
one of the primes avoided by $t$. This proves
the dimension assertion.

Consequently a power of $\mathfrak m_R$ is
contained in $pR$, by taking powers of a
finite set of generators in $\sqrt{pR}$.
The ring $B$ is compact since its finite
residue field and finite generation of
$\mathfrak m_B$ give finite quotients at
all precisions. Its ideals are closed as
images of finite powers of $B$. Thus $R$ is
compact, complete and separated also for
the $p$-adic topology. The ring $R/pR$ is
finite. Lift an $\mathbf F_p$-basis to $u_1,\ldots,u_h$.
For $x\in R$ subtract its first digit $\sum_i a_{i,0}u_i$,
with $0\le a_{i,0}<p$, and repeat on the difference
divided by $p$. After $m$ steps the error is in $p^mR$.
Thus $x=\sum_i c_i u_i$ with
$c_i=\sum_{j\ge0}a_{i,j}p^j\in\Z_p$, proving finiteness.

In particular every element of $R$ satisfies a monic
polynomial over $\Z_p$, by taking the characteristic
polynomial of a matrix expressing multiplication on these
generators and applying the adjugate identity.
The finite-dimensional $\Q_p$-domain $R[1/p]$ is a field,
since multiplication by any nonzero element is injective
and hence surjective. It equals $R[1/d]$ and embeds into
$\ol\Q_p$ over $\operatorname{Frac}(\mathcal O)$ by adjoining
finitely many generators successively. Under any such
embedding the monic equations force absolute values at
most one, since otherwise the leading term strictly
dominates. Every element of $\mathfrak m_R$ has a power
in $pR$, giving strict inequality there. This constructs
a point with the prescribed kernel and nonzero value on $d$.

Taking $d=pa$ for any $0\ne a\in B$ proves
density, and taking $d=p$ realizes every
maximal ideal of $B[1/p]$ by a point. Thus a fraction
nonzero at every point generates the unit ideal, and
density makes the representing fraction unique.

Conversely start with any $\mathcal O$-algebra map
$b:B\to\ol\Q_p$ without assuming bounds. The image
$b(B)[1/p]$ contains $\Q_p$ and is algebraic over it,
so is a field. Indeed the inverse of each nonzero element
is a polynomial in it by its minimal polynomial.
Consequently the kernel on $B[1/p]$ is maximal.
Apply the preceding argument with $d=p$ and this kernel.
The original $b$ uses one of the embeddings of $R[1/p]$
just considered. Hence its entire image lies in one
finite extension's integer ring $\mathcal O'$, and
$b(\mathfrak m_B^j)\subseteq\mathfrak m_{\mathcal O'}^j$
for every $j$, proving continuity.
\end{proof}

The same reasoning detects equations on closed subsets.
For any ideal $I\subset B[1/p]$ the fractions vanishing
at all points killing $I$ form $\sqrt I$. Indeed if
$x\notin\sqrt I$, localizing the quotient by $I$ at $x$
gives a nonzero ring. Contract a maximal ideal there
to a prime of $B[1/p]$ and then to $\mathfrak q$ in $B$.
The quotient $B/\mathfrak q$ is again a complete local
domain of characteristic zero with finite residue field,
by closedness of ideals as above. Density on this domain
gives a point where the image of $x$ is nonzero, after
clearing its denominator. The reverse inclusion follows
because a field has no nonzero nilpotents.

Given finitely many marks $z_{v,i}$,
we can choose common integers $e,c\ge0$ such
that
\begin{equation}\label{markroot9}
        x_{v,i}=p^e q_v^{H_i-H_l}/z_{v,i}
        \ \in B,\qquad x_{v,i}\mid p^c
          \quad\text{in } B .
\end{equation}
Indeed write $z_{v,i}=p^{-k_{v,i}}a_{v,i}$ with
$a_{v,i}\in B$ and choose $h_{v,i}\ge0$ and $b_{v,i}\in B$
with $a_{v,i}b_{v,i}=p^{h_{v,i}}$ by the unit criterion.
Set $d_{v,i}=f_v(H_i-H_l)$ where $q_v=p^{f_v}$.
Take $e\ge0$ with $e+d_{v,i}+k_{v,i}\ge h_{v,i}$ for
every index, then $c\ge e+d_{v,i}+k_{v,i}$ for all of them.
Explicitly,
\[
 x_{v,i}=p^{e+d_{v,i}+k_{v,i}-h_{v,i}}b_{v,i},\qquad
 x_{v,i}\,p^{c-e-d_{v,i}-k_{v,i}}a_{v,i}=p^c .
\]
Thus each product of $r$ such roots divides $p^{rc}$,
as needed for the first condition in Theorem~\ref{critbetti9}.
Nonvanishing merely on a dense set would not suffice.
For example in $\mathcal O[[T]]$ the points where $T$
is nonzero are dense, since any element vanishing there
has product with $T$ vanishing everywhere. Yet evaluation
at zero shows that $T$ divides no power of $p$.

\subsection{Support for the two coefficient systems}
\sectionopening{We compare the support condition given by the critical Koszul complexes with the separate support condition defined using algebraic coefficients alone. We prove that each condition is independent of the auxiliary coefficient field, and that rescaling the critical roots preserves occurrence in each degree.}

Use the number field $E$, signs, embeddings,
weight $\kappa$, list choice and stage data
of \S\ref{univ9}. Take odd $p$ and a full
block of size $N=2b+1\ge3$ at each distinguished
place, whose field contains the unramified quadratic extension $F_0$, as
required in \S\ref{critsec9}. Here $b$ in $2b+1$ denotes an integer,
distinct from the letter for a point. There are
only singletons at the other places above $p$.
Take $\mathcal O$ large enough for all the
fixed coefficient embeddings.
We will also need the following enlargement
of the index set of the signed operators.
A place index $\nu$ can be a sequence
$(v_\lambda)$ of places of $E$ away from $p$,
outside the moving places on a member of
$\mathcal U$, modulo agreement on a member.
Use an arbitrary fixed set of these indices,
including all constant ones, and use the operators
$\mathcal T_{\nu,i}$ for $1\le i\le N$, with
the formula \eqref{inversehecke9} at
$v_\lambda$ at each stage of definition,
zero elsewhere. These act on the specialized
products independently of representatives.

For each pair of these operators the spherical
commutation holds on a member whether or
not the two places coincide. Every comparison
using these operators in
Propositions~\ref{nftensor9} and \ref{utest9}
and Theorem~\ref{ujets9} still applies.
Indeed coefficient change intertwines the
operators on this same member for a fixed
operator, each polynomial uses just finitely many
operators and no intersection over the whole set
of indices was used. One can in particular
take every such sequence. Write
$\mathbf t=(t_{\nu,i})$ for the prescribed
list of eigenvalues.

At a point take ordinary characters at the
singleton places, the tame coefficients
$\eta,s_j$ as in \S\ref{univ9} and an integral weight
parameter $W$ with $|W|\le1$ ($W$ need not lie
in the maximal ideal here),
all defined over the integers $\mathcal O'$
of a common finite extension of
$\operatorname{Frac}(\mathcal O)$ in $\ol\Q_p$.
Use $z_{v,i}\in\operatorname{Frac}(\mathcal O')^\times$
at the distinguished places and $\mathbf t$
in $\ol\Q_p$. Use the reductions of
$\mathcal O'$ modulo the $n_\lambda$-th
powers of its maximal ideal, and specialize
the product by the ultralimit into $\mathcal O'$
followed by inclusion into $\ol\Q_p$.
We define two conditions.
\begin{enumerate}
\item $\Phi(W,z)$ holds for these data when
$\mathbf t$ occurs on cohomology in some degree
with the critical complexes of
\S\ref{critsec9}, at weight $W$ and roots
\eqref{markroot9} rotated as in \eqref{critshift9}.
Here $e$ is any common sufficiently large
integer to make the roots integral. The
operators $T_j$ include the factor $p^{e(N-j)}$
on $U_j$.
\item $\Psi_w$ holds when $\mathbf t$ occurs
in some degree with the compact inductions
of the fixed raised algebraic lattices
$\mathcal A_w$ at the distinguished places
in degree zero, without their Koszul operators $T_j$.
Here $w\in(p^2-1)\Z_{\ge0}$ is fixed as in \eqref{pwint9}.
\end{enumerate}
In both conditions retain all ordinary
singleton inductions, moving modules and
their symmetric Koszul operators. An occurrence means
a nonzero simultaneous eigenvector. We
suppress the common ordinary, tame and
eigenvalue data in the notation.

For families take indices, local data as above
over $B$, with $\mathbf t$ in $B$, $W\in B$ and marks as in
Lemma~\ref{mark9}. In the algebraic case
$W,z$ are irrelevant. Form the complexes
over $B/\mathfrak m_B^{n_\lambda}$, their
product, and extend by $\ell_B$ to $B$.
Denote each resulting complex by $C_B$
when the choice is clear.

\begin{lem}\label{algfree9}
For either choice the complex $C_B$ satisfies
\eqref{rankform9} with a power of $p$ in
each degree. Only a fixed finite interval
of degrees can contribute after extension
to fields of characteristic zero. The support
conditions at any point $b$ are equivalent
to occurrence of $b(\mathbf t)$ in the
corresponding complex $C_B\otimes_b\ol\Q_p$.
They do not depend on the choice of
$\mathcal O'$ or $e$ in the point definition.
The comparisons preserve each cohomological degree
and the signed Hecke actions. For the algebraic choice
one can take scalar one in \eqref{rankform9} simultaneously
in all degrees, with the finite rank maps forming a chain map.
\end{lem}
\begin{proof}
For the critical complex use \eqref{markroot9} and
Theorem~\ref{critbetti9}. At every stage $p$ is nilpotent,
so the direct sum description of \S\ref{crlat9} permits
any image of $W$, even if it is a unit. The same applies
after specialization. The assumption on the weight in
Lemma~\ref{unichar9} is needed for substitution into the
formal parameter ring, which we do not use here.

For the algebraic complex without the Koszul operators at $p$,
let $[u,v]$ contain all the remaining coefficient cochain
degrees, including the tame Koszul operators. An entry in total
degree $i$ has list degree $a-i$ for $a\in[u,v]$,
so there are no terms for $i>v$. Proposition~\ref{highnull9}
gives a homotopy for a fixed power of $p$ in total chain
degrees above a uniform bound $b'$, hence in cochain
degrees $i<-b'$. The local actions commute with the tame
Koszul operators, the number of moving places is bounded and the
coefficient interval is fixed. The product of these
homotopies remains a homotopy after extension by $\ell_B$.

For the ranks restrict the compact inducing
module from the product of Iwahori subgroups
$I$ to a fixed open pro-$p$ subgroup $J$ of
index prime to $p$, for instance the inverse
image of the upper unipotent group on reduction.
Write $W_\lambda$ for the algebraic value module
of fixed rank $m$ at a stage and $A$ for its stage ring.
For a compact subgroup $H=I,J$ let $C_H$ be the result
of applying $\mathcal C$ to compact induction from $H$
with values in $W_\lambda$. There are chain maps
$i:C_I\to C_J$ and $r:C_J\to C_I$ induced by forgetting
part of the equivariance and by the normalized sum
\[
             f(x)\longmapsto
       [I:J]^{-1}\sum_{a\in I/J} A_{a^{-1}} f(xa).
\]
The index is a unit and $ri=1$, since on an $I$-equivariant
function every summand before division equals $f(x)$.
This is the calculation of Lemma~\ref{ufact9} at $t=1$.

The kernel of the action on $W_\lambda$ contains an
open normal $J_1$ by continuity of the fixed lattice
action and reduction to finite precision. Apply
\eqref{ctensor9} and Lemma~\ref{groupmin9} at this level.
Writing $D$ for the respective differentials, we have
$1_{C_J}=Ds+sD+P$ with $P$ a chain projection whose
image in degree $j$ is free over $A$ of rank at most
$m g(j)$. Indeed the free right $A[J/J_1]$-module in
that degree of the minimal summand has rank at most
$g(j)$ by \S\ref{horiz9}, and tensoring with $W_\lambda$
replaces each copy by $A^m$. Thus
\[
             1_{C_I}=D(rsi)+(rsi)D+rPi .
\]
The map $rPi$ need not be a projection. It is a chain
map and factors degreewise through the indicated free
modules. Padding by zeros gives a common rank in each
degree, so products and scalar extension preserve the
identity. In particular Proposition~\ref{nftensor9} applies
to these algebraic stages with scalar one, even before
inverting $p$.

For a point use Lemma~\ref{mark9} to choose
$\mathcal O'$ containing $b(B)$. The marked
values then lie in $\operatorname{Frac}(\mathcal O')$.
The local map $b$ induces
$B/\mathfrak m_B^{n_\lambda}\to
\mathcal O'/\mathfrak m_{\mathcal O'}^{n_\lambda}$,
because $b(\mathfrak m_B)\subseteq\mathfrak m_{\mathcal O'}$.
Choose first an $e$ valid over $B$. Reducing the identity
$x_{v,i}z_{v,i}=p^e q_v^{H_i-H_l}$ is unnecessary:
evaluate it first in the fraction field via $b$ on
$B[1/p]$. Since $b(z_{v,i})\ne0$, the value of the
integral $x_{v,i}$ is exactly the point root. Only
these integral roots need be reduced.

At the same stage the basis and section arguments of
Corollary~\ref{arbc9} identify the extended terms with
the point construction, also when the Koszul operators at $p$ are
omitted. Proposition~\ref{famprod9} applies termwise to
the total complex. Its naturality intertwines the
differentials and each signed operator, including the
zero maps at the excluded places. Thus it gives an
isomorphism of the specialized complexes for this $e$.
For an enlargement of $\mathcal O'$ use the very same
argument with $B=\mathcal O'$ and the inclusion as point.
It only requires containment of the powers of maximal
ideals, so ramification causes no change of precision
in this comparison. Two choices embed into the integers
of their finite compositum. This also compares two
families inducing the same point data with the same
stage choices.
Finally let $h\ge0$. Increasing $e$ by $h$ multiplies
every root, including each rotated root, by $p^h$.
The tail product at index $j$ has $N-j$ factors, so
both terms in $T_j$ acquire the same factor
$c_j'=p^{h(N-j)}$. Index the critical Koszul operators across all
blocks by a finite set $P$, writing $c_i'$ for the
corresponding multiplier. On the exterior summand $D\subseteq P$
map the new complex to the old by the scalar
$\prod_{i\in D}c_i'$. For deletion of $i\in D$, this equals
$c_i'\prod_{k\in D\setminus\{i\}}c_k'$, which proves
compatibility with the signed differentials. In the
opposite direction use $\prod_{i\in P\setminus D}c_i'$,
which satisfies the reverse identity. Both composites
are multiplication by the same fixed $\prod_{i\in P}c_i'$,
a power of $p$ independent of the stage. Both maps commute
with the remaining differentials and the signed operators.
They therefore give inverse isomorphisms after rescaling
one of them on the specialized product. Any two admissible
exponents can be compared at their maximum.
\end{proof}

\begin{thm}\label{closed9}
Fix either coefficient system and the prescribed list
$\mathbf t$ over $B$. In each degree the locus of
occurrence is the simultaneous vanishing set of finitely
many elements of $B$. One finite subset of the signed
operators suffices to detect occurrence of this list in
every degree at every point. The same equations and operators
detect occurrence on $C_B\otimes_b L$ for any map
$b:B\to L$ to a characteristic-zero field.

The locus of occurrence in some degree is closed.
If it contains a dense set of points, there is a single
degree in which occurrence holds at every point.
\end{thm}
\begin{proof}
Write $I$ for the given index set, including any chosen
sequences of places. By Lemma~\ref{algfree9} we need
only consider a fixed finite interval $D$ of degrees,
and for $j\in D$ there is a uniform bound $d_j$ on
$\dim_L H^j(C_B\otimes_b L)$ by \eqref{rankform9}.
For each $j$ consider the ideal $\mathfrak a_j\subset B$
generated by the values $Q(\mathbf t)$ of polynomials
in ordered words over $B$ satisfying both conditions
\[
 \begin{gathered}
 Q\text{ uses at most }d_j\text{ distinct indices of }I,\\
 Q(\mathcal T)\, H^j(C_B\otimes_B R)=0
                  \qquad\text{for every }B\text{-algebra }R.
 \end{gathered}
\]
Evaluation at $\mathbf t$ replaces each letter by its
specified scalar. At a point of occurrence in degree $j$,
applying these equations to a nonzero simultaneous
eigenclass gives $\mathfrak a_j\subseteq\ker b$.

Conversely, suppose the prescribed list does not occur
in this degree. In the specialized cohomology intersect
successively with kernels of $\mathcal T_i-b(t_i)$,
choosing at each step an index that decreases the dimension.
If the current space is nonzero such an index exists,
since otherwise every vector in it is a common eigenvector
or zero. Thus a subset of at most $d_j$ indices already
has zero common eigenspace. Use the empty subset if the
cohomology vanishes. For these indices the operators
commute on the fiber, since each pair commutes on a member
of the ultrafilter. The rank identities in degrees $j,j+1$
have scalars nonzero in $L$. Proposition~\ref{spreadprop9}
therefore supplies an allowed $Q$ with $b(Q(\mathbf t))\ne0$.
This proves the asserted equivalence for all such field maps.

By Noetherianity each $\mathfrak a_j$ is generated by a
finite subcollection of the indicated values. Indeed,
express each member of a finite generating set as a finite
linear combination of those values. Let $I_0$ be the union
of the indices of the resulting polynomials over $j\in D$.
If the restricted list occurs on $I_0$ in degree $j$,
evaluation on a corresponding eigenclass kills every
chosen generator of $\mathfrak a_j$. Hence the full list
occurs in degree $j$. The converse is restriction. This
detects existence and does not assert that every eigenclass
for $I_0$ has the full prescribed character. The subset
$I_0$ can depend on the family and on $\mathbf t$.

Finally the union over degrees is cut out by
$\prod_{j\in D}\mathfrak a_j$, since a field kernel
is prime. The empty product is the unit ideal.
If this locus contains a dense set then the product
ideal is zero. As $B$ is a domain at least one
$\mathfrak a_j$ is zero, proving the last assertion.
\end{proof}

In particular a point outside the locus has a proof
of nonoccurrence using at most $\sum_{j\in D}d_j$ indices,
by taking one such polynomial per degree. This bound
is for a single point. The finite set for the entire family
may be larger. Closedness alone supplies no point of
occurrence.

\subsection{From the slope inequality to an automorphic match}
\sectionopening{We first pass from critical to algebraic coefficients while retaining the tame Koszul operators. The automorphic conclusion then uses the zero tame parameters, ordinary inertia characters and the prescribed Frobenius polynomials at the constant places.}

\begin{thm}\label{phipsi9}
Keep the point data above, with $w\ge0$ divisible by
$p^2-1$ and $l=N-1=2b$. Let $m$ be the total number of
block Koszul operators, counting all distinguished places.
\begin{enumerate}
\item Suppose $W=w$ and
\begin{equation}\label{markineq9}
           \frac{|z_{v,l}|}{p^{2f_v b\kappa}}>
                       |\varpi_v|^{\kappa+w}
                  \qquad\text{at every distinguished $v$},
\end{equation}
where $f_v$ is the residue degree. Then
$\Phi(w,z)$ implies $\Psi_w$, with no
vanishing hypothesis on the tame parameters.
More precisely, occurrence in degree $j$ for $\Phi(w,z)$
gives occurrence in some degree $j+r$ for $\Psi_w$,
where $0\le r\le m$.
\item Suppose $\eta=0$ at every moving index,
and at every singleton place the ordinary
characters are those of \S\ref{ordchar9},
with values in $\mathcal O'^\times$ and restriction $\epsilon^{sH_i}$ to inertia as in \S\ref{ordchar9}.
Assume the field $E=JF'$ and representation $R$
satisfy the hypotheses of Theorem~\ref{prodmatch9}.
Suppose for every constant place $v\nmid p$ and
$1\le i\le N$ that
\[
      t_{v,i}=[X^i]\det(1-XR(\Phi_v))
\]
with geometric Frobenius as in \eqref{chainpoly9}.
Then $\Psi_w$ implies an automorphic match for $R$ over $E$.
\end{enumerate}
\end{thm}
\begin{proof}
At a distinguished place write $e_v$ for the ramification
index, reserving $e$ for the normalization of the Koszul operators.
Normalize $v_p(p)=1$. Since $l=2b$ and
$\lambda_i=H_i-H_l-(l-i)$, we have
\[
 \lambda_0-\lambda_1+w+1=\kappa+w,\qquad
 \lambda_0+l=2b\kappa,\qquad x_{v,l}z_{v,l}=p^e .
\]
The rotation puts $x_{v,l}$ in position zero. Thus
\eqref{markineq9} is equivalent to each of
\[
 |x_{v,l}|\,|\varpi_v|^{\kappa+w}
        < |p^e q_v^{2b\kappa}|,\qquad
 v_p(z_{v,l})+2f_v b\kappa < (\kappa+w)/e_v .
\]
Here $|\varpi_v|=p^{-1/e_v}$ and $|q_v|=p^{-f_v}$.
In particular the comparison is independent of $e$,
and gives exactly \eqref{strictsm9}. We use no conclusion
at equality.

Enlarge $\mathcal O'$ as in Lemma~\ref{algfree9} and use
Theorem~\ref{critcompare9} one block at a time with all
Koszul operators still present. Its inclusion goes from the
algebraic to the critical complex. Each local cone has
free terms by the lattice and coset descriptions, and its
cohomology is killed by a fixed $p^{a_v}$ independent of
precision. With $N$ Koszul operators the local degrees lie in
$[-N,0]$ and the cone degrees in $[-N-1,0]$. Thus
\S\ref{uniformcone9} gives a contraction up to
$p^{a_v(N+2)}$ on the corresponding total cone.
For the other factors recall that
the ordinary singleton factors are free
over the finite stage rings by the section
description of \S\ref{sectensor9}. In the full
block case the induction is simply the tensor
of the ordinary inductions and the given block
representations, since the distinguished character shift
$m_*$ is zero at a full block.

Indeed on a compact set of
representatives of the ordinary flag space a
locally constant function has finite image,
and the transformation property involves only
the ordinary characters. This also follows by
refining the finite quotients as in
\S\ref{sectensor9}. The moving modules too
are free by Theorem~\ref{tamefree9}. Their
bounded Koszul complex can be included among
the factors tensored with the scalar homotopy,
since its differential acts on a disjoint
factor. The contractions pass to products and then to the
point, where the indicated powers of $p$ are units. Thus
each inclusion gives an isomorphism on cohomology. Its
inverse carries the prescribed eigenclass to the algebraic
side in the same degree, since the inclusion commutes with
each signed operator on a member of the ultrafilter.

Filter this algebraic complex by allowing at most $r$
exterior generators from the block Koszul operators. The differential
deletes generators and preserves the filtration. The
graded piece at $r$ is a direct sum over subsets of size
$r$ of copies of the complex defining $\Psi_w$, with
cochain degree $j$ corresponding to degree $j+r$ there.
Indeed each generator has degree $-1$ and the remaining
differential is the shifted differential when these
generators are placed first. The tame Koszul operators remain.
These sequences split on modules by exterior coordinates,
so remain exact after products and specialization.

Suppose the list occurs in none of the indicated degrees
for $\Psi_w$. By Lemma~\ref{algfree9} each corresponding
cohomology space is finite dimensional. The commuting
operators therefore admit an annihilating polynomial $Q_r$
on degree $j$ of the graded piece with nonzero evaluation
on the list, by the first argument of
Proposition~\ref{spreadprop9}. The long exact sequence
shows that $Q_r$ carries degree-$j$ cohomology of the
$r$th filtration term into the image from the preceding
term. Applying these polynomials in descending order
therefore kills the original eigenclass, yet multiplies it
by a product of nonzero scalars. This contradiction proves
the first assertion, including the case $m=0$.

For the second assertion restrict the eigenclass to the
constant place indices, meaning that we retain just those
eigenvalue equations. For each fixed $v\nmid p$ the operator
is the signed one on a member. Every polynomial involves
only finitely many such comparisons, so the nonzero class
gives support for the whole list \eqref{chainpoly9}.
At a moving place the polynomial $\eta$ reduces to zero.
Also $p^{n_\lambda}=0$ in the stage ring, so
$v_p(q_v-1)\ge2n_\lambda$ implies $q_v=1$ there.
These are precisely the local conditions of
Corollary~\ref{removeaux9} for odd $p$. Its added cones are
here only the tame symmetric Koszul operators, which act
on the factors at $Q_\lambda$ alone and as the
identity on the other lattice factors
(\S\ref{horiz9}). The remaining ordinary
factors are the singleton inductions of
\eqref{partialpar9} prescribed in \S\ref{univ9}.
For a diagonal entry $x$ let $m_i=i$ for $s=+1$ and
$m_i=l-i$ for $s=-1$. Since $\delta_i^s\epsilon^{-H_i}$
is unramified, its value $a_i^{-1}$ at geometric Frobenius
gives
\[
  \delta_i(\operatorname{rec}x)^s\omega(x)^{s m_i}
   =a_i^{-v(x)}\omega(x)^{H_i+s m_i}
   =a_i^{-v(x)}\omega(x)^{k_s+\lambda_i}.
\]
This is the factor of $\xi^{-1}$, giving exactly
$\mathcal P(\chi)$ of \eqref{ochi9}. The
remaining block factors are compact inductions
of the fixed algebraic lattices. On $I$ the
valuation correction in \eqref{algslice9}
is one, so their actions are algebraic on an
open subgroup as required in
\S\ref{flagchains9}. All these factors are in degree
zero after removal of the tame Koszul operators. We have thus
checked the two coefficient alternatives of
Corollary~\ref{psfull9}, which applies the auxiliary
place removal and the ordinary resolution to give the
match over $E$. Descent to a smaller field is a separate
step requiring its own hypotheses.
\end{proof}

In a fixed family as in Theorem~\ref{closed9}
a single lower bound on $w$ suffices for
\eqref{markineq9} at \emph{every} point of
weight $w$. Indeed by Lemma~\ref{mark9} we can
write $z_{v,l}^{-1}=p^{-a_v}d_v$ with
$d_v\in B$, $a_v\ge0$. Thus $|z_{v,l}|\ge
p^{-a_v}$ everywhere. It suffices that
\begin{equation}\label{uniformw9}
     \kappa+w>e_{E_v}\left(a_v+2f_v b\kappa\right)
          \qquad\text{at every distinguished }v .
\end{equation}
For instance, suppose the base is
$\mathcal O[[T]]$, $W=T$, and the equations of
$\Phi$ hold along a sequence of distinct
parameters tending to zero in the open unit
disc. Then $\Phi$ holds on the entire disc
of algebraic points. In fact if a nonzero
power series vanishes there along that sequence,
divide by its first nonzero power of $T$.
The remaining nonzero constant term strictly
dominates all higher terms for all sufficiently
small nonzero $T$, a contradiction. Use
Theorem~\ref{closed9}. Thus $\Psi_w$ holds
for every sufficiently large $w$ divisible by
$p(p^2-1)$, at the point $T=w$. Here $w$
must vary in a \emph{single} family. A bound
on the inverses of the marks for a family
chosen after $w$ need not be uniform in $w$.

The transfer of support also works in the
following order. Let an algebraic family with
fixed $w$ have a dense subset of points whose
ordinary characters, tame data and prescribed
eigenvalues all agree, point by point, with
critical data at weight $w$ satisfying
\eqref{markineq9} and $\Phi$. Then $\Psi_w$
holds on the entire algebraic family by
Theorems~\ref{phipsi9} and \ref{closed9}.
At a point of that family with the conditions
of the second assertion of
Theorem~\ref{phipsi9} one obtains the match
without a slope condition at that point.
This last implication requires the indicated
dense set. A single ordinary eigenclass at
weight zero does not meet this requirement.

\section{Joining the ordinary local representations}\label{trjoin9}

At an ordinary place one must allow both the
flag and the extension classes between its
successive characters to change. We construct
one integral domain carrying two specified
triangular representations over each point
of an arbitrary base. The two points over
that base point can be different. One
parameter suffices for all the diagonal
characters. To recover the off-diagonal entries
at the two ends we use a grading.

\subsection{A local annihilator}

Let $F/\Q_p$ be finite, $G_F$ its absolute
Galois group and $\epsilon$ the $p$-adic
cyclotomic character giving the action on
$p$-power roots of unity. Take
$A=\mathcal O[[T]]$ with maximal ideal
$\mathfrak n=(\pi,T)$ where $\pi$ is a
uniformizer of $\mathcal O$. For a continuous
character $\alpha:G_F\to A^\times$ let
$A(\alpha)$ denote the additive module with
this action. All cochains with these coefficients
are continuous for the $\mathfrak n$-adic
topology, using the inhomogeneous differential.
Thus for a one-cochain $h$,
\[
   (\partial h)(g,g')=\alpha(g)h(g')-h(gg')+h(g).
\]

\begin{lem}\label{h2tr9}
The annihilator in $A$ of $H^2(G_F,A(\alpha))$
computed with continuous cochains is exactly
\[
 I=(\alpha(s)-\epsilon(s):s\in G_F).
\]
In particular, for any two-cocycle $C$ with values in $A(\alpha)$
and any $s\in G_F$ there is a one-cochain $h$
such that
\[
             \partial h=(\alpha(s)-\epsilon(s))C .
\]
\end{lem}
\begin{proof}
The module $M_r=A(\alpha)/\mathfrak n^r$ is
finite of $p$-power order with continuous action.
We use local Tate duality as stated in
\cite[Chapter I, Theorem 2.1 and Corollary 2.3,
pp.~26--28]{MilADT9}. The local field $F$ has
characteristic zero, so these orders are
permitted including at the residue prime.
Write $R_r=A/\mathfrak n^r$. The dual of
$H^2(G_F,M_r)$ is
$\operatorname{Hom}_{G_F}(M_r,\mu_{p^\infty})$
and $H^1(G_F,M_r)$ is finite. Indeed any character
into $\overline F^\times$ takes values in the finite
group of roots killed by the exponent of $M_r$, so
completion of the dual invariants changes nothing.
For an additive character $f$ into $\mu_{p^\infty}$,
equivariance means precisely that for all $s,x$,
\[
                    f(\alpha(s)x)
                     =\epsilon(s) f(x)
                     =f(\epsilon(s)x).
\]
The last equality uses the $\Z_p$-linearity
automatic on finite abelian $p$-groups. Thus the
dual consists of all additive characters of $R_r/IR_r$.
Scalars act by precomposition by naturality of the
cup product. Since characters separate points of a finite
abelian $p$-group (project onto cyclic factors and send
generators to primitive roots), the annihilator at this
level is exactly $IR_r$. Indeed a scalar outside $IR_r$
is detected by some character on its product with $1$.

At precision $r$ the set of continuous one-cochains
$h:G_F\to M_r$ with $\partial h=(\alpha(s)-\epsilon(s))C$
modulo $\mathfrak n^r$ is therefore nonempty and finite. The difference
of two is a one-cocycle, and there are only
finitely many such by the finiteness of both
$H^1$ and the group of coboundaries. In the
product of these finite sets impose compatibility
of each pair of successive reductions. Every
finite subsystem has a solution by reduction
from a common higher precision. Compactness
gives a compatible system. Its limit is a
continuous cochain since all the reductions
are continuous, and satisfies the required
identity by separation. This proves the inclusion of
$I$ in the annihilator.

Conversely the reduction maps on $H^2$ between successive
finite levels are surjective. Their dual maps include
the characters of the smaller quotient into those of the
larger one by pullback. Every finite-level cocycle thus
lifts to a continuous cocycle over $A$. At each step lift
its class, then correct a representative by a coboundary
to obtain exact reduction to the preceding cocycle. The
one-cochain needed for this correction lifts continuously
by any section of the surjection of finite sets. Taking
the limit as above proves the claim. Hence any annihilator
belongs to every $I+\mathfrak n^r$. Their intersection
is $I$, since $A$ is compact as an inverse limit of finite
rings and $I$ is closed as the image of a finite power of
$A$ under a linear map ($A$ is Noetherian).
\end{proof}

Take continuous characters $a,b:G_F\to A^\times$
and a continuous function $D:G_F^2\to A$ satisfying
\[
 a(g)D(h,k)-D(gh,k)+D(g,hk)-D(g,h)b(k)=0.
\]
Dividing by $b(ghk)$ makes $C(g,h)=D(g,h)/b(gh)$
a cocycle for $\alpha=a/b$. If $u$ is the one-cochain
in the lemma for $C$ and $s$, put $Y(g)=b(s)b(g)u(g)$.
Multiplying the cochain identity by $b(s)b(gh)$ gives
\[
 (a(s)-\epsilon(s)b(s))D(g,h)
 =a(g)Y(h)-Y(gh)+Y(g)b(h).
\]
Thus the character on the right of the matrix entry
contributes a factor $b(s)$ to the cyclotomic term.

\subsection{An integral family through both endpoints}

Call a continuous representation $\rho$ over $B$ a
lift of the identity if $\rho(g)\equiv1\pmod{\mathfrak m_B}$
for all $g$.
Use the same language at an algebraic point
over the integers of a finite extension.
Let $D_F$ be the maximal abelian pro-$p$
quotient of $G_F$ and denote its torsion
subgroup by $D_F^{\rm tors}$. A continuous
character with values in $1+\mathfrak m_B$
factors through $D_F$, since the congruence
filtration gives successive quotients which
are finite abelian $p$-groups. We call it
trivial on torsion when it kills $D_F^{\rm tors}$.

\begin{thm}\label{trfam9}
Let there be finitely many local fields
$F_v/\Q_p$ and at each one a choice of upper
or lower triangular orientation. For $a=0,1$
let $C_{a,v}$ be triangular lifts of the
identity of rank $N$ over $\mathcal O$ with
diagonal characters $d_{a,v,i}$ trivial on
torsion. Suppose that
\begin{equation}\label{noeps9}
        d_{a,v,i}\ne\epsilon d_{a,v,j}
               \qquad (i\ne j)
\end{equation}
as characters at both ends. For any domain
$L$ as in Lemma~\ref{mark9}, there exist a
domain $B$ of the same kind, a local
$\mathcal O$-algebra injection $L\to B$,
and triangular lifts of the identity $C_v$
over $B$ in the prescribed orientations
with diagonals trivial on torsion, such that
for every point of $L$ and each $a=0,1$
there is a point of $B$ above it where all
$C_v$ specialize to $C_{a,v}$.
In fact there are continuous local $L$-algebra
retractions $r_a:B\to L$ giving the specified
matrices, with joint image
\[
 (r_0,r_1)(B)=L\times_{L/\pi L}L
 =\{(x,y)\in L^2:y-x\in\pi L\}.
\]
\end{thm}
\begin{proof}
Reverse the order of coordinates where necessary
so that all matrices are upper triangular.
At first suppress $v$.
By local reciprocity
\cite[Chapter I, \S2, p.~26]{MilADT9},
$D_F$ is the pro-$p$ completion of $F^\times$.
It is a finitely generated $\Z_p$-module
by the principal-unit calculation in
Lemma~\ref{unichar9}. Its quotient by torsion
is free of finite rank, by elementary divisors
over the discrete valuation ring $\Z_p$.
Here and below the basis description is
topological by compactness. On a basis
element of this quotient, if $u_0,u_1$ are
the two given values of the $i$th character,
use
\[
                        u_0+T(u_1-u_0)/\pi .
\]
This belongs to $1+\mathfrak n$ since $u_0,u_1$
are both one modulo $\pi$. Write $w_j$ for these interpolated
values on the basis elements. At precision
$\mathfrak n^r$, the group $(1+\mathfrak n)/
(1+\mathfrak n^r)$ is a finite $p$-group by its
successive additive quotients. If its exponent is
$p^e$, the product $\prod_j w_j^{x_j}$ at that
precision depends only on the basis coordinates
$x_j$ modulo $p^e$. These continuous homomorphisms
are compatible by agreement on the dense integral
lattice. Their limit gives $d_i$ over $A$, trivial
on torsion by construction. Specialization at
$T=0,\pi$ recovers the two characters by continuity
and agreement on the basis. The parameter $T$ is
common to all places.

Let $\mathcal S=\{a\in A:a(0)\ne0,\ a(\pi)\ne0\}$,
the elements nonzero under both evaluations, and use
$A'=\mathcal S^{-1}A$. A cochain over $A'$ will
mean one with a common denominator in
$\mathcal S$ and continuous numerator over $A$.
It has continuous endpoint values in
$\operatorname{Frac}(\mathcal O)$. By
Lemma~\ref{h2tr9}, for each $i<j$ every
two-cocycle of this kind for
$\alpha=d_i/d_j$ is a coboundary over $A'$.
In fact the kernels of the two nontrivial
characters obtained from $\alpha/\epsilon$
at the ends are two proper subgroups. Their
union cannot be the group. If one contains the
other, take $s$ outside the larger. If neither
contains the other, a product of elements in the two
opposite differences is in neither. Thus a
single $s$ has $\alpha(s)-\epsilon(s)\in
\mathcal S$. Clear the denominator of the
cocycle, apply the lemma, then divide back
and invert this additional factor.

Construct matrices $H$ over $A'$ with this
diagonal in order of increasing distance
$j-i$, keeping both endpoints prescribed.
Write $h_{ij}=H_{ij}/d_j$ and
$\alpha_{ij}=d_i/d_j$. At distance $j-i$,
the multiplication equation is
\[
 \partial h_{ij}=-C_{ij},\qquad
 C_{ij}(g,g')=\sum_{i<k<j}
     h_{ik}(g)\alpha_{kj}(g)h_{kj}(g'),
\]
where $\partial$ uses $\alpha_{ij}$. This
is a two-cocycle. Indeed put
$h_{ik}\smile h_{kj}$ for the displayed
summand. In
\[
 \partial C_{ij}=\sum_{i<k<j}
 \left(\partial h_{ik}\smile h_{kj}
              -h_{ik}\smile\partial h_{kj}\right)
\]
the identity follows by expanding the four
terms of the two-cochain differential and
using $\alpha_{ij}=\alpha_{ik}\alpha_{kj}$.
For example the first cup product on the
right at $(g,g',g'')$ uses
$\alpha_{kj}(gg')h_{kj}(g'')$, and the
second uses $\alpha_{kj}(g)\partial
h_{kj}(g',g'')$. Substitution of the earlier
equations gives opposite terms for each
$i<k_1<k_2<j$.

Interpolate the two desired normalized entries
by the same affine formula as for the diagonal,
obtaining $u:G_F\to A$. Both entries are in
$\pi\mathcal O$, so this is continuous and
integral. Then $\partial u+C_{ij}$ vanishes
at both endpoints. It is divisible as a cochain
over $A'$ by $P=T(T-\pi)$. Indeed after
clearing the common denominator its values
belong to $PA$. Divide first by $T$, then
use that the remaining series vanishes at
$\pi$ and that $T\mapsto T+\pi$ defines a
continuous automorphism of $A$. Division
on $PA$ is continuous since multiplication
by $P$ gives a continuous bijection of the
compact $A$ onto this closed submodule.
The quotient is still a two-cocycle since
$P$ is a nonzerodivisor. By the preceding
paragraph on coboundaries there is a cochain
$v$ over $A'$ with
\[
              \partial v=(\partial u+C_{ij})/P .
\]
Taking $h_{ij}=u-Pv$ gives the required
equation and both prescribed values.
This proves the induction. The matrices are
invertible by their diagonal entries.

We pass to an integral family. Choose one
$D\in\mathcal S$ by multiplying one denominator
for each strictly upper entry at each place
(the empty product is $1$). This is a finite
product even though $g$ varies. Indeed addition
and cup products use products of denominators,
division by $P$ above acts on the cleared numerator,
and the primitive from Lemma~\ref{h2tr9} introduces
only the single additional factor chosen for the
pair. Thus $D H_{v,ij}$ is a continuous integral
cochain for every $i<j$. The upper entries
\[
             a_{v,ij}(g)=D^{j-i}H_{v,ij}(g)
                        \quad (i<j)
\]
are continuous over $A$. At an endpoint
$T=t\pi$, $t\in\{0,1\}$, they take the values
$D(t\pi)^{j-i} C_{t,v,ij}(g)$. Multiplication
of matrices still holds after this change
since the distances add. For each positive
distance $d$ choose finitely many of these
actual entries, as $v,i,j,g$ vary with
$j-i=d$, generating their ideal in $A$.
This uses Noetherianity. Index the chosen
entries by $\nu$ and denote them by $a_\nu$
with their respective distances $d_\nu$.
Take $B$ to be the image of
\begin{equation}\label{weightedmap9}
 L[[T,(Z_\nu)_\nu]]\longrightarrow L[[T,Y]],
      \qquad T\mapsto T,\qquad
       Z_\nu\mapsto a_\nu(T)Y^{d_\nu}
\end{equation}
over $L$. These power series rings are
Noetherian by \cite[Lemma 10.31.2]{StNoeth9},
and compact by expansion in the finitely
many variables and compactness of $L$.
The map is continuous, its image is a local
domain and the quotient topology is the
subspace topology by compactness. The
quotient is complete for its maximal ideal,
as in Lemma~\ref{unichar9}, with the same
finite residue field as $L$, and it contains
$L$.

Take the upper entries of $C_v(g)$ to be
$a_{v,ij}(g)Y^{j-i}$ and retain the diagonal
characters. These elements lie in $B$ by
the generation of the ideals. They depend
continuously on $g$ by the subspace topology,
and the strictly upper entries belong to the
maximal ideal. The earlier multiplication
identity still applies.

For each $t$ we have a local retraction
$B\to L$ induced on the source of
\eqref{weightedmap9} by
\[
        T\longmapsto t\pi,\qquad
        Z_\nu\longmapsto
                    a_\nu(t\pi)D(t\pi)^{-d_\nu}.
\]
Each prescribed value for $Z_\nu$ is a
strictly upper entry at that endpoint, hence
in $\pi\mathcal O$. To verify factorization
through $B$, give $Z_\nu$ weight $d_\nu$.
In a relation in the kernel each homogeneous
part in the $Z_\nu$ of weight $m$ is a
polynomial over $L[[T]]$. Its image is zero
separately by comparison of $Y^m$. Evaluate
the coefficient at $t\pi$ and cancel the
nonzero common factor $D(t\pi)^m$. This
proves that the specified map kills each
part. The sum of their evaluations converges
in $L$, since weight $m$ requires ordinary
degree at least $m/N$. The same argument
with the expression for any $a_{v,ij}(g)$
in the ideal shows that the corresponding
entry goes to $C_{t,v,ij}(g)$. In particular
one has never had to substitute $D(t\pi)^{-1}$
for $Y$ in an arbitrary power series.
Denote the resulting retractions by $r_t$.
They agree modulo $\pi L$ on $L$, on $T$ and
on all the $Z_\nu$. They therefore agree modulo
$\pi L$ on every series by continuity, since
$\pi L$ is compact and hence closed. Conversely
$x+Tz$ has images $x$ and $x+\pi z$ for all
$x,z\in L$. This proves the joint image assertion.
Undo the coordinate reversals and compose the
two retractions with any point of $L$ to finish.
\end{proof}

For the ordinary target characters,
\eqref{noeps9} follows already on inertia
when $\kappa>1$. Indeed the exponents there
are $s H_i$, whose pairwise differences
cannot be one, and $\epsilon$ has infinite
image on inertia. To see the latter, use
\eqref{cycnorm9} on the rational units
$1+p^2\Z_p\subset F^\times$, where the
norm is the $[F:\Q_p]$-th power. Moreover $D_F^{\rm tors}$
is represented by roots of unity of $p$-power
order in $F^\times$. Indeed the valuation
part after pro-$p$ completion is $\Z_p$,
and the pro-$p$ unit factor consists of the
principal units. Such roots have norm one
in $\Q_p^\times$ for odd $p$, so the inertia
formula also proves triviality on torsion.

\section{Changing basis without changing the residual matrices}\label{frame9}

We use the following observation for a finite
tuple of representations of profinite groups
$G_v$. Point representations here are continuous
lifts of the identity over the integers of
some finite extension of $\Q_p$ in $\ol\Q_p$.
The extension may depend on the tuple. In
particular for a fixed tuple $c$ there is $r<1$ with
$|(c_v(g)-1)_{ij}|\le r$ for all $v,g,i,j$.
Indeed these entries lie in the maximal ideal
of the integers of the finite extension, so
the absolute value of its uniformizer works.

\begin{lem}\label{framecl9}
Let $\mathcal H$ be a property of point tuples
satisfying the following conditions.
\begin{enumerate}
\item It is preserved by conjugation separately
at each $v$ by any matrix congruent to one
modulo the maximal ideal of the valuation ring
of $\ol\Q_p$.
\item For every sufficiently large finite
coefficient field, and every domain family
of lifts of the identity as in
Lemma~\ref{mark9} over its ring of integers,
if $\mathcal H$ holds at a dense set of points
then it holds at every point.
\end{enumerate}
Then $\mathcal H$ is preserved by arbitrary
conjugations over $\ol\Q_p$ between point
tuples.
\end{lem}
\begin{proof}
Work at one index with the others constant.
All finite extensions required below can be
taken to contain any one prescribed finite
extension. First consider a matrix $1+D$
where $D=a e_{ij}$, $i\ne j$, $|a|\le1$.
Take an algebraic number $\theta$ with
$r<|\theta|^2<1$, using roots of $p$.
Conjugate by $1+TD/\theta$ over the disc
with coordinate $T$. Writing $A=c(g)-1$,
the difference from the identity is
\[
        A+(T/\theta)(DA-AD)-(T/\theta)^2 DAD .
\]
Its coefficients have absolute values at
most $r,r/|\theta|,r/|\theta|^2$, respectively.
This gives a continuous lift of the identity
over $\mathcal O'[[T]]$ for suitable integers
$\mathcal O'$. At all $|T|<|\theta|$ it is a
small conjugation. These points are dense by
the power series argument following
\eqref{uniformw9}, so the conclusion holds at
$T=\theta$.

This proves invariance under all integral
invertible changes of basis. Indeed multiply
by a scalar unit so the determinant becomes
one, enlarging the field if necessary.
Elimination over the valuation ring reduces
a determinant-one matrix to a diagonal by
integral elementary row additions. To choose
a unit pivot one may add a row with unit
entry if necessary and then clear the column
using its inverse. Continue in the remaining
invertible block and then clear above the
diagonal. A determinant-one diagonal is a
product of two-position matrices with entries
$u,u^{-1}$, each given in those positions by
\[
 w(u)w(-1),\qquad
 w(u)=(1+u e_{12})(1-u^{-1}e_{21})(1+u e_{12}).
\]
All intermediate tuples are still lifts of
the identity since the matrices and their
inverses are integral.

By diagonal reduction over a discrete valuation
ring, it remains to conjugate by
$\operatorname{diag}(\pi^{n_i})$, where $\pi$
is a uniformizer in a sufficiently large
finite extension and $n_i\in\Z$. Indeed after
clearing an overall denominator one puts a
nonzero entry of smallest valuation first
by integral permutations, divides every other
entry in its row and column by the pivot to
clear them, and iterates in the lower block.
Units are absorbed in the integral factors.
The tuples at both ends of this diagonal step
are lifts of the identity, since the other
two factors are integral invertibles.

Here is a single family for this diagonal
step. Let $r<1$ bound all entries of the
differences from the identity at both ends
and choose $\theta$ with
\[
                r<|\theta|^{1+\max_{i,j}|n_i-n_j|}<1 .
\]
Take $\mathcal O'$ containing the data, $\theta$ and $\pi$; below we
use only $\theta,\pi\in\mathcal O'$ with $0<|\theta|<1$ and
$0<|\pi|<1$. Use the annulus
\begin{equation}\label{xyann9}
        B=\mathcal O'[[X,Y]]/(XY-\theta^2\pi).
\end{equation}
The two points $(\theta,\theta\pi)$ and
$(\theta\pi,\theta)$ will give the endpoints.

We verify the domain and density
claims. The power series ring
is compact Noetherian as in \eqref{weightedmap9},
so its principal ideal is closed and the
quotient is complete local. Each class can
be represented by
\[
                \sum_{i\ge0}a_i X^i+\sum_{i>0}b_iY^i
\]
with integral coefficients, by replacing
$XY$ by $\theta^2\pi$ and taking convergent
sums. The substitution
\[
                  X=\theta(1+T),\qquad
                  Y=\theta\pi/(1+T)
\]
embeds $B$ in $\mathcal O'[[T]]$. Indeed if
some coefficient in the displayed representative
is nonzero, scale the substituted sum by the
inverse of a coefficient of largest absolute
value among $a_i\theta^i,b_i(\theta\pi)^i$.
These sequences tend to zero. The reduction
is a nonzero Laurent polynomial in $1+T$
over the residue field. It stays nonzero as
a formal series, by multiplication by a power
of $1+T$ and invertibility of translation on
polynomials. This proves injectivity and also
density in $B$ of the points of the substitution
for $T$ in any sequence of distinct algebraic
parameters tending to zero, with $|T|<1$, by the power-series
argument following \eqref{uniformw9}.

For $m=n_i-n_j$ multiply $A_{ij}$ by
$(X/\theta)^m$ if $m\ge0$ and by
$(Y/(\theta\pi))^{-m}$ otherwise. The resulting
entries are integral with coefficients of
absolute value less than one. For $m\ge0$
this follows from the first endpoint bound,
and for $m<0$ use $|\pi^m A_{ij}|\le r$
at the second endpoint. The formulas are
continuous and give a representation, since
after inverting $p$ they amount to conjugating
by $\operatorname{diag}((X/\theta)^{n_i})$.
At the dense points just obtained, these
conjugating matrices are $\operatorname{diag}((1+T)^{n_i})$
and are congruent to one, including for negative powers.
At the second endpoint $X/\theta=\pi$, so the closure
hypothesis gives $\mathcal H$ for the desired tuple.
Repeating at each index proves the lemma.
\end{proof}

\paragraph{Testing closure on discs alone.}
In Lemma~\ref{framecl9} it suffices to impose the second
condition for $B=\mathcal O'[[T]]$, even just for
families varying at one index, with entries polynomial
of degree at most two in $T$. Here is a second proof
of the diagonal step giving this refinement.

Use the maximum absolute value of the entries as matrix
norm. It is submultiplicative by the ultrametric inequality.
Suppose $\|c(g)-1\|\le R$ for all $g$, and
$D=a e_{ij}$ with $i\ne j$, $|a|\le t$ and $t\ge1$.
If $Rt^2<1$, the disc argument at the start of the proof
still applies. Choose $Rt^2<|\theta|^2<1$. The three
coefficient bounds become $R,Rt/|\theta|,Rt^2/|\theta|^2$,
and at $|T|<|\theta|/t$ the conjugation is small.
Indeed these points are dense since for a nonzero integral
series the first nonzero term strictly dominates the tail
at all sufficiently small nonzero arguments. The new
bound at $T=\theta$ is $Rt^2$.

Let the rank be $N\ge2$, the scalar case being immediate.
Multiply the desired diagonal by a scalar to make its
determinant one and denote its entries by $d_i$. Keep
the bound $r<1$ at the two endpoints. Set $q=6(N-1)$
and choose $t>1$ so close to one that $rt^{2q}<1$.
For a sufficiently large positive integer $m$, choose
$m$th roots $u_i$ of $d_i$ for $i<N$ and set
$u_N=(\prod_{i<N}u_i)^{-1}$. Then $u_N^m=d_N$ and
all $|u_i|,|u_i^{-1}|$ are at most $t$, since their
values are $|d_i|^{\pm1/m}$. Only a finite coefficient
extension is required.

Put $U=\operatorname{diag}(u_i)$. At every complete
step $0\le k\le m$ the $(i,j)$ entry of
$U^k(c(g)-1)U^{-k}$ has absolute value
\[
 |(c(g)-1)_{ij}|\, |u_i/u_j|^k \le r.
\]
Indeed this expression is monotone in $k$ for each
pair, so one of the two endpoint bounds applies.
For a single step factor $U$ into the $N-1$ diagonal
pairs $(u_i,u_i^{-1})$ in positions $(i,N)$.
The formula $w(u_i)w(-1)$ above expresses these
pairs together as $q$ transvections with parameters
of absolute value at most $t$. Apply them from right
to left. After $\ell$ transvections the bound is
$rt^{2\ell}$, so the next disc is permitted whenever
$\ell<q$. After all $q$ we again have the bound $r$
by the complete-step calculation. Iterating gives the
desired conjugation using only the stated disc conditions.

\section{A common global family through a residual arc}\label{branchsec9}

We now give the algebraic part of the
argument which lets one test support on
a family of local representations. Its
hypothesis is a lifting condition for linear
functionals on equations. The ring of
local parameters need not be regular.

\subsection{Global equations and incidence}

Use a profinite group $\Gamma$ with continuous
homomorphisms $\iota_v:G_{E_v}\to\Gamma$
at the places $v\mid p$. Fix a finite set of
indices $Q$ with elements $\phi_a,\tau_a\in\Gamma$
for $a\in Q$. Think of the quotient imposing
unramifiedness away from the chosen places as
already taken. For now $\Gamma$ and these
elements are part of the data. In particular
this setup allows Frobenius and inertia at
varying primes to be specified separately
from the fixed local maps. We require
\begin{equation}\label{genGamma9}
       \dim_{\mathbf F_p}\operatorname{Hom}_{\rm cont}
                       (\Gamma,\mathbf F_p)<\infty .
\end{equation}
For a complete Noetherian local ring $D$
over $\mathcal O$ with finite residue field,
a solution consists of the following data.
\begin{enumerate}
\item Continuous lifts of the identity
$x:\Gamma\to\GL_N(D)$ and
$c_v:G_{E_v}\to\GL_N(D)$.
\item Intertwining matrices $j_v\in1+M_N(\mathfrak m_D)$
with
\begin{equation}\label{frcond9}
        x(\iota_v(g)) j_v=j_v c_v(g)
                              \qquad(g\in G_{E_v}).
\end{equation}
\item Polynomials $\eta_a$ of degree less
than $N$ with coefficients in $\mathfrak m_D$
and
\begin{equation}\label{inceta9}
        x(\tau_a)=1+\eta_a(x(\phi_a)-1).
\end{equation}
A scalar constant term is multiplied by the
identity matrix.
\end{enumerate}
The same equations are used for point data
over the integers of a finite coefficient
extension, and for power series over fields
of characteristic $p$ with the variable ideal
topology. Tame indices not in $Q$, if used,
have zero polynomials and trivial inertia in
the quotient. No lift of Frobenius is varied
in these equations.

For any complete Noetherian local
$\mathcal O$-algebra $L$ with finite
residue field fix a tuple $c$ of
local lifts of the identity over $L$.
Here the base may have nilpotents
and $p$-torsion.
Write $\mathfrak m=\mathfrak m_L$ and
$k=L/\mathfrak m$. There is a ring
\begin{equation}\label{presg9}
        U=P/I,\qquad P=L[[X_1,\ldots,X_m]]
\end{equation}
carrying the universal solution with the
specified $c$ after base change. Over $k$ the unique
solution has identity representations and intertwining matrices and
zero polynomials. Here all the variables map into the
maximal ideal, and the residue field of $U$
is $k$. Maps representing solutions are local
$L$-algebra maps.

Indeed the maximal pro-$p$ quotient of
$\Gamma$ is topologically finitely generated
by \eqref{genGamma9}. Choose finitely many
elements on which evaluation detects all
the indicated additive characters. If their
images fail to generate a dense subgroup,
they fail to generate some finite $p$-group
quotient. A maximal proper subgroup there is
normal of index $p$. To see this, the center
is nontrivial by counting conjugacy classes.
If it lies in the subgroup, pass to the quotient
by the center and use induction. Otherwise
the subgroup and center generate the group,
which gives normality and a simple abelian
quotient. This would give an undetected
character.

The kernel of reduction of $\GL_N(D)$ is
pro-$p$ by the congruence filtration. Assign
a matrix $1+$ a matrix of variables to each
generator just chosen. These assign a
continuous representation of the free pro-$p$
group on the generators, obtained by taking
all finite $p$-group quotients of the free
group and their inverse limit. Set to zero
the entries of the difference from the identity
on the kernel of the surjection to the pro-$p$
quotient of $\Gamma$. Include variables for
$j_v-1$ and for the coefficients of $\eta_a$
and impose \eqref{frcond9} and \eqref{inceta9}
by evaluating at lifts of the group elements.
Different lifts give the same equations modulo the
kernel relations. Every equation vanishes at the
residual solution, so the resulting ideal $I$ is
proper. It is finitely generated by Noetherianity of
$P$ and closed since it is the image of a continuous
linear map from a finite power of the compact ring $P$.
Thus $U$ is complete local. Its representation descends
continuously because the surjection of profinite groups
above is a quotient map.

Conversely a solution over a complete Noetherian local
$L$-algebra $D$ with finite residue field and local
structure map determines the images of the generator
variables, matrix variables and polynomial coefficients.
These images determine a unique continuous substitution
$P\to D$. On the free pro-$p$ group the resulting
representation and the given one agree on generators,
hence everywhere by continuity. Thus the substitution
kills $I$, and every local map $U\to D$ recovers its
own substitution. In particular no change of basis
is divided out and no choice of polynomial is forgotten.
The ideal $I$ is even the intersection of the kernels
of the solution maps from $P$ to finite local rings.
Indeed the maps to $U/\mathfrak m_U^n$ alone have this
intersection by separation.

This also works for continuous solution maps
to $\ol{\mathbf F}_p[[t]]$ or
$\ol{\mathbf F}_p[[t,Z]]$ with their variable
ideal topologies. Indeed the compact image
of a lift of the identity has finite images
in every discrete reduction, which are
$p$-groups by the filtration. Substitution
of the variables in the maximal ideal defines
the unique continuous map from the power
series ring. Here we take local coefficient
maps from $L$ killing $\mathfrak m$ in these
two particular targets.

\paragraph{Change of the coefficient ring.}
For a local map $L\to L'$ of complete Noetherian
local rings with finite residue fields, write $c'$ for
the induced tuple. Its solution ring is canonically
\[
 U'=L'[[X_1,\ldots,X_m]]/I L'[[X_1,\ldots,X_m]].
\]
Indeed a local $L'$-map from this quotient to any
such target amounts to a local $L$-map from $U$
compatible with the specified $L'$-structure, by
substituting the same variables. This represents
precisely the solutions with local tuple $c'$.
Applying this correspondence to the two universal
solutions gives mutually inverse maps by uniqueness.

When $L'$ is module finite over $L$, the ordinary
tensor product $U\otimes_L L'$ already equals $U'$.
To see this, choose a finite presentation
$L^a\to L^b\to L'\to0$, possible by Noetherianity.
Writing $X$ for the list of variables, the sequence
\[
 L[[X]]^a\longrightarrow L[[X]]^b
             \longrightarrow L'[[X]]\longrightarrow0
\]
is exact by lifting each coefficient separately.
This identifies the natural ring map
$P\otimes_L L'\to L'[[X]]$ as an isomorphism.
Quotienting by the image of $I$ gives the assertion,
with no flatness condition. This calculation concerns
the equations. It does not assert that a domain
remains a domain under extension of coefficients.

Fix a residual arc
\[
           y:\Gamma\to\GL_N(\mathbf F_p[[t]])
\]
continuous and congruent to the identity
modulo $t$, with $y\circ\iota_v=1$ for
all $v\mid p$. Require that \eqref{inceta9}
be satisfied by $y$ with some polynomials
over $t\mathbf F_p[[t]]$ which are zero if
$y(\tau_a)=1$. We call a local map
\begin{equation}\label{arcmap9}
                g:U\longrightarrow\ol{\mathbf F}_p[[t]]
\end{equation}
an arc map when it kills $\mathfrak m$,
takes $x$ to $y$ and takes each $\eta_a$ to
zero if $y(\tau_a)=1$. It need not have the
particular polynomials chosen in stating
existence. There is at least one map
$f:U\to k[[t]]$ with these properties using
the natural coefficient map and $j_v=1$,
since $c_v$ reduces to the identity.

We say that a point solution $Q_*$ is
\emph{incident to $y$} if it is the
specialization of a solution on some
domain $D$ of Lemma~\ref{mark9} such that
\begin{enumerate}
\item each entry of every $c_v(g)$ belongs
to the constant coefficient ring of $D$,
the integers in its chosen finite coefficient
field, and
\item there is a local specialization
$D\to\ol{\mathbf F}_p[[t]]$ giving $y$ on
$x$ and zero on $\eta_a$ if $y(\tau_a)=1$.
\end{enumerate}
The constant coefficient field may be
enlarged. No constraint is imposed on the
images of the intertwining matrices except those forced
by the equations and locality. The local
specialization in characteristic $p$ kills
the maximal ideal of the constant coefficient
ring because a power of a uniformizer is divisible
by $p$. This notion concerns the existence
of two specializations of a domain. A
congruence between reductions of two points
alone would not establish it.

\begin{lem}\label{incref9}
The domain exhibiting incidence can be
replaced by one with any larger prescribed
finite coefficient field containing the
original one. More precisely, given the point
on $D$, one can choose a finite local injection
$D\hookrightarrow D'$ of domains and a point
above it respecting the enlarged constants.
For this same $D'$ every local map $D\to R$ to
a local domain over $\ol{\mathbf F}_p$ extends
locally to $D'$. In particular the residual arc
extends without changing its parameter.

Incidence is preserved when
$j_v$ is replaced by $j_v h_v$ and $c_v$
by $h_v^{-1}c_v h_v$ for constant matrices
$h_v$ with entries in the integers $\mathcal O'$
of a finite extension and $h_v\equiv1$ modulo
the maximal ideal of $\mathcal O'$.
\end{lem}
\begin{proof}
Let $\mathcal O_1\subset\mathcal O_2$ be
the two integer rings and take
$D_2=D\otimes_{\mathcal O_1}\mathcal O_2$,
finite free over $D$. Indeed if $\pi_1$ is a
uniformizer of $\mathcal O_1$, then
$\mathcal O_2/\pi_1\mathcal O_2$ is finite since
$\pi_1$ is a unit times a positive power of a
uniformizer of $\mathcal O_2$. Lifts of the finitely
many residue classes generate $\mathcal O_2$ over
$\mathcal O_1$ by successive expansion in $\pi_1$
and completeness. Take a minimal generating list.
Any nonzero relation could be divided by the largest
common power of $\pi_1$ by torsion freeness,
leaving a unit coefficient and contradicting minimality.
Combine
the point of $D$ with inclusion on $\mathcal
O_2$ to obtain a prime kernel $\mathfrak p$
on $D_2$. There is a prime below it contracting
to zero on $D$. In fact the nonzero elements
of $D$ act injectively on $D_2$ by freeness,
hence on its nonzero localization at
$\mathfrak p$. Inverting these elements there
still gives a nonzero ring. Contract a maximal
ideal of that ring. The quotient of $D_2$
by the resulting prime is a finite domain
$D'$ over $D$, complete local by
\cite[Lemma 10.160.2]{StFin9}. Indeed a product
decomposition has just one nonzero factor for a
domain. The injection $D\to D'$ is local since
the contraction of a maximal ideal under a finite
map is maximal. To see this, if a field is finite
as a module over a subring then each inverse of a
nonzero element of the subring satisfies a monic
equation there by the determinant argument on
module generators. Clearing denominators puts that
inverse in the subring. The residue field of $D'$
is therefore a finite extension of that of $D$.
The map $\mathcal O_2\to D'$
is local, since a power of a uniformizer of
$\mathcal O_2$ lies in
$\mathfrak m_{\mathcal O_1}D'\subset\mathfrak m_{D'}$. The original point extends
to a point of $D'$ by the prescribed map,
which is bounded by the bounds on the factors
and local since the residue kernel is maximal
over $\mathfrak m_D$. More explicitly, the
elements of absolute value less than one
form a prime over $\mathfrak m_D$ and any
such prime is maximal by finiteness.

Fix this $D'$ and let $f:D\to R$ be as in
the assertion. Put $\mathfrak q=\ker f$ and
$S=D\setminus\mathfrak q$. The finite
$D_{\mathfrak q}$-algebra $S^{-1}D'$ is nonzero
by injectivity. Its reduction modulo $\mathfrak q$
is nonzero as well.
Here we use the elementary local generator
argument. If a finite module were equal to
the maximal ideal times itself, a generating
list would be fixed by a matrix of entries
in that ideal. The determinant of one minus
that matrix is a unit annihilating the list.
A maximal quotient field of this reduction
is finite over $\operatorname{Frac}(D/\mathfrak q)$.
Via $f$ the latter embeds in $\operatorname{Frac}(R)$.
Extend this embedding to the finite extension in an
algebraic closure of $\operatorname{Frac}(R)$ by
adjoining roots successively. Composition gives a
map on $D'$ restricting to $f$. The image of
$\mathcal O_2$ factors through its finite residue
field since the kernel is prime and contains $p$.
It lies in the copy of $\ol{\mathbf F}_p$ already
in $R$. Since $D'$ is generated as a ring by $D$
and $\mathcal O_2$, the whole image lies in $R$.
The preimage of $\mathfrak m_R$ is prime over
$\mathfrak m_D$, hence maximal by finiteness.
This proves locality. For $R=\ol{\mathbf F}_p[[t]]$
the constructed map agrees with the original series
on every element of $D$, including the entries of
$x$ and coefficients of $\eta_a$.

Finally enlarge to contain the $h_v$. Each determinant
is one modulo the maximal ideal, so the inverse also
has integral entries and reduces to the identity.
With $j'_v=j_vh_v$ and $c'_v=h_v^{-1}c_vh_v$ we have
\[
 x(\iota_v(g))j'_v=j_v c_v(g)h_v=j'_v c'_v(g).
\]
The new local matrices are constant, the intertwining matrices still
reduce to the identity, and $x,\eta_a$ are unchanged.
Applying the inverse changes of basis gives the converse.
\end{proof}

In a family of local lifts of
the identity over a domain as in
Lemma~\ref{mark9}, triviality of each $\det c_v$
on $D_{E_v}^{\rm tors}$ holds everywhere as
soon as it holds at a single point of
characteristic zero. Indeed
the determinant factors through the pro-$p$
abelianization. If a torsion value $u$ of
order dividing $d$ specializes to one,
the second factor of
\[
                 (u-1)(1+u+\cdots+u^{d-1})=0
\]
specializes to $d\ne0$, so $u=1$.

\subsection{The derivative condition}

For an arc map $g$ of \eqref{arcmap9} put
$\mathfrak q=\ker g$ and $D_g=U/\mathfrak q$.
View $D_g$ as a $P$-module by \eqref{presg9}.
Consider the following condition at this arc.
\begin{quote}
For every $P$-linear map $h:I\to D_g$
there are $u\in D_g\setminus\{0\}$ and an
$L$-derivation $\Delta:P\to D_g$ such that
\begin{equation}\label{testder9}
                   \Delta(a)=u h(a)\quad (a\in I).
\end{equation}
\end{quote}
Here a derivation vanishes on constants and
satisfies the ordinary Leibniz identity with
the indicated module structure. Multiplication
by $u$ allows the denominators to depend on
the functional and the arc.

\begin{lem}\label{jacreg9}
Under \eqref{testder9} the localization
$R=U_{\mathfrak q}$ is flat over $L$ and
$R/\mathfrak m R$ is a regular local ring.
Moreover there is a single $w\in U\setminus\mathfrak q$
such that, for every $U$-module $M$ and every $P$-linear
$h:I\to M$, the map $wh$ extends to an $L$-derivation
$P\to M$. Here $M$ has its $P$-action through $U$.
\end{lem}
\begin{proof}
Let $\mathfrak a$ be the inverse image of
$\mathfrak q$ in $P$, and write
$K=\operatorname{Frac}(D_g)$, the residue field
of $P_{\mathfrak a}$. Choose $a_1,\ldots,a_r\in I$
whose images form a basis of
\[
        I_{\mathfrak a}/\mathfrak a I_{\mathfrak a}
          \quad\text{over }K .
\]
They generate $I_{\mathfrak a}$ by the local
generator argument just given. Each dual
basis functional gives a $P$-linear map
$I\to K$ by restriction. Multiply by a nonzero
element of $D_g$ clearing its values on a
finite generating list of $I$. Apply
\eqref{testder9} and divide in $K$ by both
nonzero multipliers. This gives derivations into $K$
whose value matrix on the $a_i$ is the identity.

We first obtain the uniform assertion. Each of the
derivations just constructed is a scalar multiple
over $K$ of a derivation $\delta:P\to D_g$. The latter
satisfies the formal chain rule
\[
 \delta(F)=\sum_{j=1}^m
       \overline{\partial F/\partial X_j}\,\delta(X_j),
\]
where the bar denotes reduction to $D_g$. Indeed the
Leibniz rule sends $(X_1,\ldots,X_m)^n$ into
$t^{n-1}\ol{\mathbf F}_p[[t]]$ under $D_g\hookrightarrow
\ol{\mathbf F}_p[[t]]$, since each variable maps into
$(t)$. Polynomial truncations therefore prove the formula
without a continuity assumption on $\delta$.
It follows that the matrix of partial derivatives of
the $a_i$ has a right inverse over $K$. Choose $r$
columns giving a square matrix $J$ over $P$ with
$d=\det J\notin\mathfrak a$.

Write $I_0=(a_1,\ldots,a_r)$. Since the finite module
$I/I_0$ vanishes at $\mathfrak a$, multiplying the
annihilators outside $\mathfrak a$ of a finite list
of generators gives $b\notin\mathfrak a$ with
$bI\subset I_0$. For the given $M,h$ form the
linear combination $E$ of the selected partial
derivatives with coefficient column
$\operatorname{adj}(J)(h(a_i))_i$ in $M^r$.
It is an $L$-derivation, and $E(a_i)=d h(a_i)$.
Its restriction to $I$ is $P$-linear since $IM=0$.
Hence for $a\in I$,
\[
 (bE)(a)=E(ba)=d h(ba)=bd h(a).
\]
This proves the assertion with $w$ the image of $bd$.
For $r=0$ take $d=1$ and $E=0$. Conversely, applying
the uniform assertion to $M=D_g$ gives \eqref{testder9}.

Return to the derivations into $K$ with identity value
matrix. They extend to $P_{\mathfrak a}$ by the quotient
rule, kill $\mathfrak m P_{\mathfrak a}$ since they vanish
on $L$ and $\mathfrak m$ acts by zero on $K$, and kill
$(\mathfrak a P_{\mathfrak a})^2$ by the Leibniz rule.
Consequently the $a_i$ have independent images in the
cotangent space of the special fibre.

The latter fibre of $P_{\mathfrak a}$ is a
localization of $k[[X_1,\ldots,X_m]]$.
Indeed $\mathfrak m$ is finitely generated
so a series with coefficients in $\mathfrak m$
belongs to $\mathfrak m P$. This localization
is regular by
\cite[Remark 10.160.9 and Lemma 10.110.6]{StReg9}.
Thus the images of $a_1,\ldots,a_r$ extend
to a minimal set of generators of its maximal
ideal. They form a regular sequence, and the
quotient by them is regular by
\cite[Lemma 10.106.3]{StReg9}. This proves
the special fibre assertion.

For the flatness assertion first recall the
criterion in \cite[Lemma 10.39.5]{StFlat9}.
A module $M$ is flat over $L$ if and only
if the map $J\otimes_L M\to M$ is injective
for every ideal $J$ of $L$. For $M=P$ this
holds coefficient by coefficient. Indeed
$J$ is finitely presented over $L$ by
Noetherianity, so tensoring $J$ with the
product of copies of $L$ commutes with this
product, by applying a finite presentation
and taking cokernels. Hence $P$ is flat over
$L$ and so is $P_{\mathfrak a}$ by exactness
of localization.

Suppose $A$ is one stage of the successive
quotients of $P_{\mathfrak a}$, flat over
$L$, and $a$ is the next element of the
sequence. Multiplication by $a$ is injective
on $A/JA$ for every proper ideal $J$ of $L$.
In fact the successive quotients for the
$\mathfrak m$-adic filtration on $A/JA$
are, by flatness,
\[
 \left((\mathfrak m^i+J)/(\mathfrak m^{i+1}+J)\right)
                            \otimes_k(A/\mathfrak m A).
\]
The element acts injectively on these by
regularity of the sequence in the special
fibre. The filtration is separated by
\cite[Lemma 10.51.4]{Krull9} for the proper
ideal $\mathfrak m A$ of the Noetherian
local ring $A$ and its finite module $A/JA$.
Indeed any nonzero element killed by $a$ would have
a first nonzero graded class killed by $a$. Taking $J=0$
also gives injectivity on $A$ itself. For arbitrary $J$,
if $ax\in JA$ then $x\in JA$, whence
$aA\cap JA=aJA$. By flatness of $A$ and
right exactness of tensor product,
$J\otimes_L(A/aA)=JA/aJA$. The intersection
identity gives injectivity into $A/aA$.
The criterion proves flatness at the next
stage, completing the induction.
\end{proof}

\subsection{Specialization of the branch}
\sectionopening{In this subsection, we specialize the branch while keeping $b$ nonzero (Theorem~\ref{vers9}).}

\begin{thm}\label{vers9}
Let $L$ be a domain as in Lemma~\ref{mark9}.
Suppose \eqref{testder9} holds at every
arc map for the fixed $L,c$. Then there
is a domain $B$ as in Lemma~\ref{mark9}
over $L$, with an injective local structure
map $L\to B$ and a solution having the
prescribed $c$ over $B$, with the following
properties.
\begin{enumerate}
\item For every point $l$ of $L$, every point
solution incident to $y$ with local tuple
$l(c)$ occurs above $l$ on $B$.
\item For each dense set $Z$ of points of
$L$, the points of $B$ above $Z$ at which
the solution is incident to $y$ are dense
in $B$.
\item For each nonzero $b\in B$ there exists a
nonzero $a\in L$ such that above every point $l$
with $l(a)\ne0$ there is a point incident to $y$
where $b$ is nonzero.
\end{enumerate}
\end{thm}

\begin{proof}
Use the fixed map $f:U\to k[[t]]$ above,
$\mathfrak q_0=\ker f$, $R=U_{\mathfrak q_0}$
and $J=\ker(U\to R)$. We prove that
$B=U/J$ works. In fact $J$ is the unique minimal
prime below the kernel of any given arc map, independent
of the arc map realizing $y$. Put $A=R/\mathfrak mR$.
By Lemma~\ref{jacreg9}, $A$ is regular local
and $R$ is flat over $L$, since composing $f$
with any embedding of $k$ into
$\ol{\mathbf F}_p$ gives an arc map.

For each point $l:L\to\mathcal O_l$ use an
integer ring of a finite coefficient extension
containing its image by Lemma~\ref{mark9}.
Write $k_l$ for its residue field,
$\bar l:k\hookrightarrow k_l$ for the induced
embedding and $\pi_l$ for its uniformizer.
All tensors with $k_l$ over $k$ in this
argument use $\bar l$. The ring
\[
                     R_l=R\otimes_L\mathcal O_l
\]
is flat over $\mathcal O_l$, since tensoring
over $\mathcal O_l$ with $R_l$ amounts to
tensoring over $L$ with $R$. It is finite
over $R\otimes_L l(L)=R/(\ker l)R$, hence over
$R$, because $\mathcal O_l$ is finite over
$\mathcal O\subset l(L)$. Its reduction modulo
$\pi_l$ is $A\otimes_k k_l$. This is a domain,
as we verify next.

The residue field $\kappa$ of $A$ embeds
over $k$ in $k((t))$, being the fraction
field of $U/\mathfrak q_0$. Thus
$\kappa\otimes_{k,\bar l} k_l$ embeds in $k_l((t))$.
Indeed tensoring the inclusion with $k_l$ is exact,
and a $k$-basis of $k_l$ stays linearly independent
over $k((t))$ by comparing Laurent coefficients.
The tensor product of the two residue fields is a
field since it is a nonzero finite dimensional
domain over $\kappa$. In particular the
extension of the maximal ideal of $A$ to
$A\otimes_k k_l$ is maximal. It is the unique
maximal ideal since the algebra is finite over
$A$ and all maximal ideals contract to the
maximal ideal of $A$. For this last fact
recall that if a field is integral over a
subring then the subring is a field, by a
monic equation for the inverse of a nonzero
element. By \cite[Lemma 10.106.1]{StReg9}
the associated graded ring of $A$ is a
polynomial ring over $\kappa$. Tensoring its
graded pieces over $k$ with $k_l$ gives
the associated graded ring of $A\otimes_k k_l$
by exactness, so this too is a polynomial
ring over a field. Nonzero elements have
first nonzero graded pieces by
\cite[Lemma 10.51.4]{Krull9}. Their products
thus cannot vanish. This proves the domain
claim.

Every maximal ideal of $R_l$ contains
$\pi_l$ since it contains $p$ by finiteness
over the local $R$. Thus $R_l$ is also local,
and $\pi_l$ acts injectively by flatness.
The $\pi_l$-adic filtration is separated by
\cite[Lemma 10.51.4]{Krull9}. For nonzero
elements remove their largest powers of
$\pi_l$ and multiply the remaining nonzero
residues. This proves $R_l$ is a domain.

We now show for every dense set $Z$ that
\begin{equation}\label{cap9}
       \bigcap_{l\in Z}\ker(R\longrightarrow R_l)
           =\bigcap_{l\in Z}(\ker l)R=0 .
\end{equation}
The first equality follows from flatness over
$L$ by tensoring the injection $L/\ker l\to\mathcal O_l$.
For the second we prove more generally that
\[
          \bigcap_\lambda I_\lambda R
             =\left(\bigcap_\lambda I_\lambda\right)R
\]
for any family of ideals of $L$. Put $H=\bigcap_\lambda I_\lambda$.
Every ideal of $L$ is closed as the image of a finite
power of $L$ under a linear map. For each $i\ge1$,
the compact set $L\setminus(H+\mathfrak m^i)$ is
covered by the complements of the $I_\lambda$.
A finite subcover gives a finite intersection contained
in $H+\mathfrak m^i$. Flatness preserves finite
intersections by tensoring the map from $L$ to
the finite sum of quotients. Hence the left side
lies in $HR+\mathfrak m^iR$ for every $i$. Apply
\cite[Lemma 10.51.4]{Krull9} to the finite module
$R/HR$ over the Noetherian local ring $R$ with
proper ideal $\mathfrak mR$. This gives the asserted
equality, and density gives $H=0$ for the kernels in
\eqref{cap9}.

In particular every $x\in R$ has a smallest ideal
$\mathfrak c(x)=\bigcap\{I\subseteq L:x\in IR\}$ of $L$
with $x\in\mathfrak c(x)R$. For $s\notin\mathfrak mR$
one has $\mathfrak c(sx)=\mathfrak c(x)$.
Indeed multiplication by $s$ is injective on $R/IR$
for each proper ideal $I$ of $L$. As in the flatness
proof of Lemma~\ref{jacreg9}, each graded piece for
the $\mathfrak m$-adic filtration is a direct sum of
copies of the domain $A$, on which the image of $s$
is nonzero, and the filtration is separated. Thus
$sx\in IR$ implies $x\in IR$. In particular
\[
 x\mapsto 0\text{ in }R_l
      \quad\Longleftrightarrow\quad
          \mathfrak c(x)\subseteq\ker l .
\]

It follows that $R$ is a domain. If $ab=0$,
each point $l$ has $a$ or $b$ vanishing in
$R_l$. One of these two sets of points is
dense since $L$ is a domain and all its
points together are dense. Indeed otherwise
the product of two nonzero vanishing elements
of $L$ contradicts Lemma~\ref{mark9}. Now
use \eqref{cap9}. Also $L\to R$ is injective
since $R$ is nonzero and flat over the domain
$L$. Consequently $B$ is the desired type
of complete local domain, as a quotient of
$U$ by the prime $J$.

To prove the density assertion take the image
$B_l$ of $U\otimes_L\mathcal O_l$ in $R_l$.
It is a finite domain over the image of $U$
and so is complete local by
\cite[Lemma 10.160.2]{StFin9}. The map from
$\mathcal O_l$ is injective and local since
$R_l$ is nonzero flat over $\mathcal O_l$
and $p$ is in the maximal ideal. Combine $f$
and reduction on $\mathcal O_l$ to get a map
of $U\otimes_L\mathcal O_l$ to $k_l[[t]]$,
using the residue embedding induced by $l$.
This map factors through $B_l$. Indeed its
kernel contains the kernel of localization
at the image of $U\setminus\mathfrak q_0$,
since those denominators have nonzero image
in $k_l[[t]]$. It is local, as on reduction
modulo $t$ the image is a field and $B_l$
is local. It gives the prescribed residual
arc. Also $c$ becomes constant over $B_l$
by construction. Thus every point given by an
$\mathcal O_l$-algebra map
$B_l\to\ol\Q_p$ as in Lemma~\ref{mark9}
gives a point incident to $y$. These points
are dense there and restrict to points of
$B$ over $l$, since the map $U\to B_l$
kills $J$. For locality of $U\to B_l$ use
finiteness and locality as above. Given $0\ne b\in B$
view it in $R$ and choose $0\ne a\in\mathfrak c(b)$,
possible since $b\ne0$. If $l(a)\ne0$, the image of
$b$ in $R_l$ is nonzero, hence so is its image in
$B_l$. Density of the points of $B_l$ now gives the
third assertion. Every dense $Z$ contains such an $l$,
which proves the second assertion.

It remains to prove that all the specified
incident points occur. Take the chosen
domain $D$ of any such point above $l$ and
use Lemma~\ref{incref9} with the compositum
of the coefficient field and
$\operatorname{Frac}(\mathcal O_l)$ to include
$\mathcal O_l$ among the constants. Give $D$
its $L$-algebra
structure by $l$. Its constant local matrices
are exactly $l(c)$ since the point is injective
on constants. Thus we obtain $U\to D$, and
the residual specialization gives an arc
map $g$ on $U$ killing $\mathfrak m$.
Write $\mathfrak q=\ker g$.

The maps $f,g$ have a common prime below
their kernels containing $\mathfrak m U$.
To construct it, embed $k$ in
$\ol{\mathbf F}_p$ by $g$ and extend $f$
on coefficients. The image of $k$ under $g$
does consist of constants since its elements
are fixed by the $|k|$-th power map.
This change of residue embedding leaves the
kernel of $f$ unchanged and fixes all the
coefficients of $y$ in $\mathbf F_p$.
The two solutions have identical $x=y$
and $c_v=1$. Their intertwining matrices and polynomial
coefficients may differ, but the differences
are multiples of $t$. In
$\ol{\mathbf F}_p[[t,Z]]$ interpolate these
coordinates by
\[
                    u_f+Z(u_g-u_f)/t .
\]
Indeed subtracting the endpoint equations with
$x,c$ fixed gives homogeneous linear equations
for the differences. They still hold after division
by $t$ since the series ring has no $t$-torsion.
The new intertwining matrices reduce to the identity modulo
$(t,Z)$ and hence are invertible. The polynomial
coefficients lie in $(t,Z)$, and any prescribed
zero polynomial stays zero. We thus obtain a
continuous local map from $U$ whose
kernel $\mathfrak r$ is prime. The substitutions
$Z=0,t$ show that
$\mathfrak m U\subset\mathfrak r\subset
\mathfrak q_0\cap\mathfrak q$.

We compare the two localizations even after
quotienting by any proper ideal $H$ of $L$.
For $\mathfrak p=\mathfrak q_0$ or $\mathfrak q$ put
$V=U_{\mathfrak p}$. We claim that
\[
          V/HV\longrightarrow U_{\mathfrak r}/HU_{\mathfrak r}
             \quad\text{is injective}.
\]
Indeed each $s\in U\setminus\mathfrak r$ has nonzero
image in $V/\mathfrak mV$. Otherwise some
$d\notin\mathfrak p$ would satisfy
$ds\in\mathfrak mU\subseteq\mathfrak r$, contradicting
primality since $\mathfrak r\subseteq\mathfrak p$.
By Lemma~\ref{jacreg9} at the corresponding arc,
$V$ is flat over $L$ and its special fibre is a
regular local domain by \cite[Lemma 10.106.2]{StReg9}.
Thus $s$ acts injectively on $V/HV$ by the same
separated filtration argument used for $\mathfrak c(x)$.
Inverting all such $s$ proves the claim. Consequently
\[
 \ker(U\to U_{\mathfrak q_0}/HU_{\mathfrak q_0})
 =\ker(U\to U_{\mathfrak r}/HU_{\mathfrak r})
 =\ker(U\to U_{\mathfrak q}/HU_{\mathfrak q}).
\]

Taking $H=0$ identifies all three kernels with $J$.
This argument works for every arc map $g$ since the
interpolation used only its defining conditions.
For any prime $\mathfrak b\subseteq\mathfrak q$
and $a\in J$ some $s\notin\mathfrak q$ kills $a$
in $U$, so $a\in\mathfrak b$. As $J$ is itself
prime and contained in $\mathfrak q$, it is the
unique minimal prime below $\mathfrak q$.

In particular take $\mathfrak b=\ker(U\to D)$,
which is prime since $D$ is a domain and is
contained in $\mathfrak q$ since $g$ factors
through $D$. The whole map to $D$ factors through
$B$. Composing with the prescribed point of $D$
recovers the solution above $l$, including its
intertwining matrices and polynomials. This proves the first assertion.
\end{proof}

\section{Propagation from an ordinary point to the required endpoint}\label{propx9}

We state
the local continuation hypothesis explicitly
to distinguish the change of $p$-adic weights
from variation of the global representation.
At the end we specify precisely which global
support assertion is needed at the starting
point.

\subsection{Local tuples and the data on the global group}

Use the setting of \S\ref{closedsec9} with
the group, local maps and indices of
\S\ref{branchsec9}, assuming \eqref{genGamma9}.
Identify the moving indices with $Q$. For each
selected index $\nu$ outside the moving places
fix an element $\Phi_\nu$ of $\Gamma$. For a solution take
\begin{equation}\label{extvalues9}
 \begin{aligned}
     t_{\nu,i}(x)&=[X^i]\det(1-X x(\Phi_\nu)),\\
     s_{a,i}(x)&=(-1)^i[X^i]\det(1-X x(\phi_a)).
 \end{aligned}
\end{equation}
Here $1\le i\le N$. For a matrix $M$ write
$e_i(M)$ for the sum of its principal minors of
size $i$, with $e_0(M)=1$. Expanding the determinant
by choosing $i$ columns from $-XM$ and the others
from the identity gives $[X^i]\det(1-XM)=(-1)^i e_i(M)$.
Thus the signed operators in \eqref{inversehecke9}
use $(-1)^i e_i$, whereas the symmetric Koszul operators
$S_i-s_{a,i}$ of \S\ref{univ9} use $e_i$.
For instance the first values are minus the trace
and the trace, respectively. At a moving index
$M=x(\phi_a)$ reduces to the identity, so
$s_{a,i}\equiv\binom Ni$ modulo the maximal ideal.

The comparison is integral even in the translated
coordinate of \eqref{inceta9}. Put $A=M-1$ and
$P(T)=\det(T-A)$. Then
\[
 \det(1-XM)=X^N P(X^{-1}-1)
   =\sum_{j=0}^N(-X)^j(1-X)^{N-j}e_j(A).
\]
The first equality follows by multiplying the matrix
inside the determinant by $X$, and the second by
expanding $\det((1-X)1-XA)$. Consequently
\[
 s_{a,i}=\sum_{j=0}^i\binom{N-j}{i-j}e_j(A).
\]
The coefficient of $e_i(A)$ is one, so successive
subtraction recovers all translated coefficients
over any commutative ring. With $M$ fixed, imposing
either list of coefficient equalities therefore gives
the same ideal, including over rings with nilpotents.
The inertia equation is still $x(\tau_a)=1+\eta_a(A)$.
Changing the coordinates for the characteristic
polynomial leaves $\eta_a$ unchanged.

Write $V$ for the distinguished places above
$p$ and $V^o$ for the other places above $p$.
For each $v\in V$ identify $E_v$ with one
fixed $p$-adic field $F$ containing the
unramified quadratic field $F_0$. Use
the induced identifications of the absolute
Galois groups, preserving the cyclotomic
character, inertia and the geometric
Frobenius coset. Denote by $C^\sharp_v$
the tuple entry on $G_F$ obtained from a
local matrix representation $C_v$ by this
identification, followed for sign $s=-1$ by
inverse transpose. For an invertible matrix $M$ write
$M^\vee=(M^{-1})^{\mathsf t}$. Since
$(MN)^\vee=M^\vee N^\vee$ and $(M^\vee)^\vee=M$,
this operation preserves the representation law and
is its own inverse. It commutes with scalar extension
and takes a conjugating matrix $h$ to $h^\vee$.
It preserves reduction to the identity and inverts
the determinant, hence preserves triviality of the
determinant on torsion. In particular a lower
triangular matrix becomes upper triangular with
reciprocal diagonal entries in the same order.
Thus the two inertia lists $\epsilon^{sH_j}$ both
become $\epsilon^{H_j}$ on the distinguished side.

Use a finite index set $I$ and a map
$\pi:V\to I$. One can take $I=V$ without
requiring $\pi$ to be a permutation. For a
tuple $U=(U_i)_{i\in I}$ on $G_F$ and $o$
a tuple at $V^o$, write $[U,o]$ for the
local tuple with
\[
            [U,o]^\sharp_v=U_{\pi(v)}\quad(v\in V),
       \qquad [U,o]_v=o_v\quad(v\in V^o).
\]
For marks $z$ indexed by $I$ write $\pi^*z$
for the tuple at $V$ obtained by the same
copying rule. More explicitly, for an upper triangular
$U_i$ with diagonal characters $d_{i,j}$, the original
diagonal at $v$ is $d_{\pi(v),j}^{\,s}$ after transport.
Its value on a geometric Frobenius lift after removing
$\epsilon^{sH_j}$ is
\[
 \big(d_{\pi(v),j}(\Phi_F)\epsilon(\Phi_F)^{-H_j}\big)^s .
\]
The marks use the characters after applying $\sharp$,
so the exponent $s$ disappears on returning to that
side. This explains why $\pi^*z$ simply copies values
even when two places of opposite signs have the same
image. For an oriented triangular tuple $o$ at $V^o$
use $\delta(o)$ for the diagonal characters read in
the original order and pulled back by geometric
reciprocity.

\subsection{The continuation requirement on the local group}

Fix an ordinary tuple $U^0$ on $G_F$ indexed
by $I$. Its entries are upper triangular
point lifts of the identity of rank $N$ with
diagonal restrictions $\epsilon^{H_j}$ on
inertia. We use a collection of families
through $U^0$, which can be chosen separately
for a given ordinary tuple. A member has
\begin{enumerate}
\item a domain $L$ as in Lemma~\ref{mark9},
a point $l_0$, and $W\in\mathfrak m_L$ with
$l_0(W)=0$,
\item lifts $U_i$ of the identity on $G_F$
over $L$, specializing at $l_0$ to $U_i^0$,
and marks $z_{i,j}$,
\item continuous characters $d_{i,j}$ over
$L$, congruent to one modulo $\mathfrak m_L$,
specializing at $l_0$ to the diagonal characters
of $U_i^0$ and satisfying
\begin{equation}\label{startmark9}
      d_{i,j}|_{I_F}=\epsilon^{H_j},\qquad
      z_{i,j}=d_{i,j}(\Phi_F)\epsilon(\Phi_F)^{-H_j}
                    \quad\text{in } L[1/p].
\end{equation}
Here $\Phi_F$ is any geometric Frobenius lift.
\end{enumerate}
The ratio $d_{i,j}\epsilon^{-H_j}$ is trivial on
inertia. Its value is therefore independent of the
lift of geometric Frobenius, and belongs to $L^\times$.
Conversely, if the formula for the mark holds at
every point for every such lift, compare $\Phi_F$
with $h\Phi_F$ for $h\in I_F$. Cancelling the
common nonzero value gives $d_{i,j}(h)=\epsilon(h)^{H_j}$
at every point, hence in $L$ by Lemma~\ref{mark9}.
Equality of the marks in $L[1/p]$ follows likewise
after clearing a power of $p$.

The families in the collection need not
exhaust such data. For example further
restrictions may be imposed on their
determinants and periods. In the argument
below the initial global support condition
is needed for pullbacks of the chosen families.

Fix $w\in2(p^2-1)\Z_{\ge0}$, as in \eqref{angularshift}. For the
weight specialization \eqref{pwint9} only
$(p^2-1)\mid w$ is needed. We give three rules for two sets
$\mathcal P$ and $\mathcal A$. Elements of
$\mathcal P$ are triples $(W,U,z)$ of point
data with $|W|<1$, each $U_i$ a lift of the
identity, and all marks nonzero. Elements of
$\mathcal A$ are tuples $U$ alone.
\begin{enumerate}
\item Include in $\mathcal P$ all points of
each of the specified families through $U^0$.
\item In any family over a domain as in
Lemma~\ref{mark9} with $W$ in the maximal
ideal, lifts $U$ of the identity and arbitrary
marks, membership in $\mathcal P$ on a dense
set implies membership everywhere. Apply
the same rule for $\mathcal A$ using only
lifts $U$. The characters in
\eqref{startmark9} are not required in this
rule.
\item For $(w,U,z)\in\mathcal P$ with
\begin{equation}\label{pathineq9}
             |z_{i,l}|p^{-2f_F b\kappa}>
                      |\varpi_F|^{\kappa+w}
                     \qquad(i\in I),
\end{equation}
include $U$ in $\mathcal A$.
\end{enumerate}
Here $l=N-1$, $f_F$ is the residue degree
and $\varpi_F$ a uniformizer of $F$. In the
second rule take the coefficient fields to
contain one sufficiently large finite extension
of $\Q_p$, specified in advance. Use this same
lower bound on the coefficient fields of the
starting families.

Say that a tuple $U^1$ is reached if it is
in $\mathcal A$ for every pair satisfying
these rules. To separate the two closure operations,
let $C_1$ and $C_2$ denote closure under the second
rule on triples and tuples respectively. Each is
defined by intersecting all sets containing the given
one and satisfying the corresponding implication.
The full set is eligible and the implication is
preserved by intersections, since the same dense
subset works for every member of the intersection.

Let $S$ be the union of the point images of the
chosen starting families. For a real number $c<1$
put
\[
 T_c(P)=\{U:\ \exists z,\ (w,U,z)\in P,\quad
      |z_{i,l}|p^{-2f_F b\kappa}>c\ \text{for all }i\in I\}.
\]
With $c_0=|\varpi_F|^{\kappa+w}$, the smallest
admissible pair is exactly
\[
        \big(C_1(S),\ C_2(T_{c_0}(C_1(S)))\big).
\]
Indeed this pair fulfills all three rules. Every
admissible first set contains $C_1(S)$, so its
second set contains $T_{c_0}(C_1(S))$ and hence
the displayed closure. Thus enlarging $S$ or
decreasing the threshold can only enlarge the
set of reached tuples. In particular reachability
proved with a larger collection of starts does
not automatically persist on restricting it.
For example, if all starts have $W=0$, then so
does $C_1(S)$, since a weight vanishing on a
dense set vanishes in the domain. For $w>0$ this
gives no endpoints, since the empty set of tuples
is closed by nonemptiness of the point sets.

For the same starting collection, requiring the
endpoint for every pair admitting \emph{some}
uniform threshold $c<1$ in the third rule amounts
to membership in
$\bigcap_{c<1}C_2(T_c(C_1(S)))$: apply the preceding
argument for each fixed $c$. Here one threshold
suffices. With $e_F$ the ramification index and
$v_p(p)=1$, the strict inequality at $c_0$ is precisely
\[
 v_p(z_{i,l})+2f_F b\kappa < (\kappa+w)/e_F ,
\]
since $|\varpi_F|=p^{-1/e_F}$. The first term
is zero on the starting families by \eqref{startmark9}.
For the closure rule one must use the actual marks.
Finally $|W|<1$ at every point, so $T_{c_0}(C_1(S))$
is empty unless $p\mid w$. We require this divisibility
when using the criterion.

\subsection{A criterion for the endpoint}

Fix $E=JF'$ and $R$ as in
Theorem~\ref{prodmatch9}. Let $Q_0,Q_1$
be two point solutions incident to the
\emph{same} residual arc $y$ of
\S\ref{branchsec9}. Use the following
conditions.
\begin{enumerate}
\item The tuple of $Q_0$ is $[U^0,o^0]$,
and its local representations are triangular
in the specified orientations, with diagonal
characters trivial on torsion. The characters
of $o^0$ satisfy \eqref{noeps9}.
\item The solution $Q_1$ has $\eta=0$. Its
values \eqref{extvalues9} on the constant
place indices agree with \eqref{chainpoly9}
for $R$. There is an oriented triangular
point tuple $o^1$ with inertia characters
$\epsilon^{sH_j}$ at $V^o$, with $\kappa>1$.
The actual local tuple of $Q_1$ is isomorphic
place by place over $\ol\Q_p$ to $[U^1,o^1]$.
\item For every domain $L$ over the coefficient
integers of condition~4 and every collection
of local lifts $c$ of the identity on it
with determinants trivial on torsion,
condition \eqref{testder9} holds at all arc
maps \eqref{arcmap9} of the ring \eqref{presg9}.
\item The tuple $U^1$ is reached by the
preceding rules from a collection through
$U^0$. Use coefficient fields containing
the constants of $Q_0,Q_1,o^1,U^0,U^1$
and the fixed coefficient embeddings. Fix
one such finite field extension as the lower
bound in the second rule. All starting
families are over its integers or those
of finite extensions of it. Condition~3
applies over each of these coefficient rings.
\item For every family in the collection,
with base $L$, take every local algebra map
$L\to B$ over its coefficient integers to a
domain as in Lemma~\ref{mark9}. Consider any
global solution
on $B$ with a point $b_0$ over $l_0$
giving $Q_0$, and local tuple
$[U,o]$ where $U$ denotes the pullback and
$o$ is oriented triangular with diagonals
trivial on torsion. Require that on this
family at every point we have
\begin{equation}\label{seedprop9}
               \Phi(W,\pi^*z)
       \quad\text{with }\delta(o),\ \eta,\
                     s_{a,i}(x),\ t_{\nu,i}(x) .
\end{equation}
All quantities here are evaluated at the
point in question. The ordinary characters
in this condition vary with the family.
\end{enumerate}

\begin{thm}\label{propagate9}
Under these conditions $R$ has an automorphic
match over $E$.
\end{thm}
\begin{proof}
Fix the characters $\delta=\delta(o^1)$
throughout the rest of the proof. For an
arbitrary local tuple $c$ of point lifts
of the identity, define $\mathcal H_\Theta(c)$,
with $\Theta=\Phi(W,z')$ or $\Psi_w$, by
the following two requirements.
First $\det c_v$ is trivial on torsion at
each place. Second, for \emph{every} point
solution $Q_*$ incident to $y$ with local
tuple $c$, the condition $\Theta$ holds
with $\delta$ and with the tame parameters
and \eqref{extvalues9} of $Q_*$. We do not
require $c$ to be triangular in this definition.
In particular $\delta$ is independent of the
intertwining matrix used to describe $c$. The universal
quantifier alone would impose no support condition
on an empty fibre. In fact under condition~3
each tuple satisfying the determinant condition
has an incident solution. Take as base the integers
of a sufficiently large finite extension over which
the tuple is defined, with the tuple constant.
Apply Theorem~\ref{vers9} with the singleton dense
set consisting of the inclusion of these integers.
Its second conclusion gives a dense set of incident
points on a nonzero domain, hence at least one.
This argument uses no support assertion.

Each of these properties extends from dense
sets to all points in families of $c$, including
families of the allowed $W,z'$ in the critical
case. Indeed take a dense set $Z$ over the
domain $L$ of such a family. It is nonempty,
and the determinant condition extends from
one of its points by the observation after
Lemma~\ref{incref9}. Condition~3 now gives
the derivative hypothesis of Theorem~\ref{vers9}.
Use its second conclusion to obtain a global family
over $B$ whose incident points over $Z$ are dense.
At each such point the specialized global solution
is among those quantified over at its restriction
to $L$, so $\Theta$ holds there. The marks
pull back to marks by evaluation, or by
Lemma~\ref{mark9}, and the fixed ordinary
characters are defined over the constants.
Hence Theorem~\ref{closed9} gives $\Theta$
everywhere on $B$. As every incident solution
over each point of $L$ occurs on $B$, this
gives precisely the claimed property on $L$.

Test now the rules with the two sets defined by
\[
 \begin{aligned}
        (W,U,z)\in\mathcal P
           &\ \Longleftrightarrow\
            \mathcal H_{\Phi(W,\pi^*z)}([U,o^1]),\\
        U\in\mathcal A
           &\ \Longleftrightarrow\
            \mathcal H_{\Psi_w}([U,o^1]).
 \end{aligned}
\]
The second rule holds by the preceding
paragraph. The third holds by
Theorem~\ref{phipsi9}(1) for each incident
solution, since each copied inequality
\eqref{pathineq9} gives \eqref{markineq9}
with the same local invariants.

To verify the first rule take a starting
family on $L$, and any point $l_1$ of $L$.
Apply Theorem~\ref{trfam9} to $o^0,o^1$ over
this $L$, using the check at the end of
\S\ref{trjoin9} for $o^1$. Obtain a domain
$M$ over $L$, a family $o$ on $M$ and points
$m_0,m_1$ over $l_0,l_1$ with the respective
values $o^0,o^1$. On $M$ take the tuple
$c=[U,o]$. Its specialization at $m_0$ is
the tuple of $Q_0$. The determinant condition
holds at that point by triangularity and the
given torsion condition on the diagonal.
It therefore holds on $M$. Condition~3 applies
again, now to $M,c$. Choose the domain $B$ of
Theorem~\ref{vers9} for these data. Its first
conclusion gives a point $b_0$ over $m_0$ giving
$Q_0$. It also gives, for each incident solution
with local tuple $[l_1(U),o^1]$, a point $b_1$
over $m_1$ giving that solution, including all
its tame data. Both assertions use the same $y$.

The composite $L\to M\to B$ is local over the
original coefficient integers and $b_0$ restricts
to $l_0$. The triangular family on $M$ retains
its orientation and triviality on torsion over
$B$. Hence condition~5 applies to this composite.
At $b_1$ it gives \eqref{seedprop9} with
$W,z$ evaluated at $l_1$ and $\delta(o)$
evaluated at $m_1$, namely $\delta(o^1)$.
The determinant condition also specializes to
$m_1$. This proves membership of
$(l_1(W),l_1(U),l_1(z))$ in $\mathcal P$,
as required in the first rule.

By the local continuation condition we obtain
$\mathcal H_{\Psi_w}([U^1,o^1])$. Finally,
$\mathcal H_{\Psi_w}$ is invariant under
small changes of basis. Conjugation preserves
the determinant and, by Lemma~\ref{incref9},
the incident solutions correspond under
the inverse change of basis, preserving
$x,\eta$ and thus the data used for support.
The extension from a dense set proved above
allows us to apply Lemma~\ref{framecl9}.
It follows that $\mathcal H_{\Psi_w}$ holds
for the actual tuple of $Q_1$. This solution
is incident by hypothesis, so it satisfies $\Psi_w$
with the fixed characters $\delta(o^1)$. Their
inertia restrictions are $\epsilon^{sH_j}$.
Condition~2 supplies both $\eta=0$ and the
equalities for all constant place indices.
Theorem~\ref{phipsi9}(2) now gives the claimed
match over $E$.
\end{proof}

\begin{cor}\label{seedjets9}
In Theorem~\ref{propagate9} condition
\eqref{seedprop9} may be replaced by the
following. For each indicated global family
through $Q_0$ on $B$, write $\mathcal J$ for
the fixed set of selected pairs $(\nu,i)$, distinct
from the local copying index set $I$. Put
$y_{\nu,i}=t_{\nu,i}(x)\in B$. Choose a degree
$j$, possibly depending on the family. Require
data $A_\lambda,\phi_\lambda,\ell,A$ as in
Proposition~\ref{utest9}, a list $t\in A^{\mathcal J}$
and collections of Artin points satisfying
\eqref{coeff9} in degree $j$, with both jet
conditions of Theorem~\ref{ujets9} at $b_0$ for
the list $y$ and the map $\psi$ below.

It suffices even to make these choices separately
for finitely many finite subsets of $\mathcal J$
specified in the proof, keeping $j$ fixed. For each
subset the choices must work for all separating
jets as in that theorem.
\end{cor}
\begin{proof}
Use the weight $W$ and ordinary characters
of \eqref{seedprop9}. The characters $\delta(o)$
take values in $1+\mathfrak m_B$, since $o$ is
a lift of the identity, the global solution
reducing to the identity. At a distinguished
place $v$ of sign $s$ use the characters
$d_{\pi(v),i}^s$ transported back to its
local group, then to $E_v^\times$ by geometric
reciprocity. These characters also reduce to one
by the starting family hypothesis, and $W$ remains
in the maximal ideal by locality. The coefficients
of $\eta_a$ lie in this ideal by the solution
equations, and $s_{a,i}(x)$ reduces to $\binom Ni$
by \eqref{extvalues9}. These are precisely the
conditions for the map $\psi$ of Lemma~\ref{unichar9}.

Let $g_v$ be the image in the abelianization of
$G_F$ of the reciprocity class of $a_v$. It is a
geometric Frobenius class. Since $s^2=1$,
\eqref{cycnorm9} and \eqref{startmark9} give
\[
 \delta_{v,i}(a_v)^s\omega_v(a_v)^{-H_i}
   =d_{\pi(v),i}(g_v)\epsilon(g_v)^{-H_i}
   =z_{\pi(v),i}.
\]
Hence \eqref{uroots9} gives the roots
$q_v^{H_i-H_l}/z_{\pi(v),i}$. All these marks
are units, so one can take $e=0$ in
\eqref{markroot9}. The rotation in \eqref{critshift9}
puts the last root first in both complexes.

For the full list, Theorem~\ref{ujets9}, including
the enlargement of indices in
\S\ref{closedsec9}, now supplies the
occurrence on the global family, and
Lemma~\ref{algfree9} identifies it with
\eqref{seedprop9}.

For the finite version use the degree-$j$ ideal
$\mathfrak a_j$ in the proof of Theorem~\ref{closed9}
for this critical complex over $B$ and the full
list $y$. Take $j$ in the fixed interval there,
as is necessary for occurrence. Select a finite
generating list $Q_h(y)$ from the defining
evaluations, possible by Noetherianity. For each
$h$ take the set $J_h$ of indices used by $Q_h$,
including the empty set if $Q_h$ is constant.
Each has size at most the dimension bound $d_j$
there. These are the finite subsets in the statement.

For each $h$ apply Theorem~\ref{ujets9} with just
$J_h$ as its entire operator list. Its proof uses
only the comparison and commutation for those
operators, leaving the underlying complex unchanged.
At every point $b$ of $B$ there is consequently a
nonzero degree-$j$ eigenclass for that restricted
list. The annihilator $Q_h$ evaluated on this
class gives $b(Q_h(y))=0$. Hence
$\mathfrak a_j\subseteq\ker b$, and the converse
in the proof of Theorem~\ref{closed9} gives
occurrence for the full list at $b$. The classes
for distinct $h$ need not agree. This reduction
neither computes the generating list nor supplies
the required Artin points.
\end{proof}

\begin{lem}\label{onefamily9}
In Theorem~\ref{propagate9}, for each starting
family it suffices to require condition~5 on
a single global family, namely the family over the
domain $B$ given by Theorem~\ref{vers9} in the
proof of the first rule. On it, it suffices to
have \eqref{seedprop9} on a dense set of its
points, or the hypotheses of
Corollary~\ref{seedjets9} for this family.
In particular one may test just the incident points
of $B$ over any dense set of points of the intermediate
domain $M$ of that proof.
The selected indices are one fixed set, the same for every starting family.
In the finite version the subsets $J_h$ may depend on the family,
but the full list used to define the annihilator ideal stays fixed.
It contains the constant place indices. This set is used in condition~5
and in the sets $\mathcal P,\mathcal A$ by which the proof of
Theorem~\ref{propagate9} verifies the rules. Condition~4 itself does not
involve selected indices.
\end{lem}
\begin{proof}
In the proof of the first rule, condition~5
enters only through \eqref{seedprop9} on the
global family of Theorem~\ref{vers9} for $M$
and $c=[U,o]$. The two retractions in
Theorem~\ref{trfam9} give $m_0$ and all $m_1$
on the same $M$, and Theorem~\ref{vers9} works
simultaneously for all these points. So this
one family carries all the incident solutions
used there. Its incident points over any dense
set in $M$ are dense in $B$ by the second conclusion
of Theorem~\ref{vers9}. If \eqref{seedprop9} holds on a
dense set of its points, Theorem~\ref{closed9},
applied with the ordinary characters allowed
to vary, gives it at every point. Under the
hypotheses of Corollary~\ref{seedjets9} for
this family, the proof of that corollary gives
\eqref{seedprop9} on it for the full list, even if
only the finite subsets were tested by jets.
The full list must include the constant place indices,
since they are used at the end, in
Theorem~\ref{phipsi9}(2).
\end{proof}

The first rule requires support on families
through the point even when only one other
value of the family is desired. A comparison
of the cohomology of the single specialization
at $W=0$ does not imply this. Conversely
Theorem~\ref{propagate9} does not need period
conditions away from those used to select
the starting families. It also requires no
choice of triangular flags on the final
distinguished representations.

\section{Choosing a common residual arc}\label{aninc9}

The two points in Theorem~\ref{propagate9}
must be incident to the same arc. Here we
prove the selection step for a polarized
point under a lifting hypothesis on orders
in matrix algebras. This step applies when
one already has several independent arcs
incident to the other point. The number
needed can be bounded by the dimension of
a space of linear functionals on a single
order.

\subsection{Groups, markings and the lifting hypothesis}

Let $H$ be a profinite group with an involutive
automorphism $\sigma$, $K\subset H$ a closed
subgroup with a continuous surjection onto
$\Gamma$, and $\Delta\subset K$ normal in $H$
and stable under $\sigma$. A polarized
representation on $H$ means one satisfying
\begin{equation}\label{polarann9}
                   r(\sigma h)r(h)^t=1 .
\end{equation}
Use a set $\mathcal J$ of inertia elements
required to map to one, and require that
any representation used below trivial on
$\mathcal J$ descends on restriction to $K$
to a representation of $\Gamma$. For
example one can take $\Gamma$ to be $K$
modulo the closed normal subgroup generated
by the required inertia elements of $K$
and include these elements in $\mathcal J$.
For each $v\mid p$ fix a subgroup $D_v$ of
$K$ mapping onto $\iota_v(G_{E_v})$, and
use a collection of wild subgroups of $H$
including these $D_v$. Take tame markings
$(\phi,\tau)$ in $H$ including chosen lifts
in $K$ of the pairs $(\phi_a,\tau_a)$,
$a\in Q$. Group the markings into classes
according to the prescribed symmetries of
the level.

In a complete Noetherian local ring $B$ with
finite residue field of characteristic $p$,
fix proper ideals $\mathfrak b\subseteq
\mathfrak c_a$ with $\mathfrak c_a$ constant
on each class of markings. The subscript
$a$ here may denote any marking. The exact
conditions on a continuous lift of the
identity on $H$ are multiplicativity,
\eqref{polarann9}, triviality on $\mathcal J$
and, at every marking,
\begin{equation}\label{chartorder9}
          r(\tau)=1+P_a(r(\phi)),\qquad
                   P_a\in\mathfrak c_a B[X].
\end{equation}
Polynomials here need not have prescribed
degree.

We state explicitly the lifting property
used in this section. Given an exact $r$,
a unital $B$-subalgebra $\mathcal A\subset
M_N(B)$ generated as a module by at most
$2N^2$ elements, stable under transpose and
normalized by $r(H)$, put
\[
           M\sim M'\quad\text{if}\quad
           M=(1+D)M'\quad\text{for some }
                        D\in\mathfrak b\mathcal A .
\]
Take a continuous matrix function $x$ on
$H$ congruent to one modulo the maximal
ideal, satisfying all the exact conditions
with equalities replaced by $\sim$, with
$x(gh)$ on the left for multiplicativity.
Require
\begin{equation}\label{orderreq9}
   x(h)r(h)^{-1}\in\mathcal A,\qquad
   \sum_{\gamma\in\Delta}B x(\gamma)=\mathcal A ,
\end{equation}
and $x=r$ on all the wild subgroups.
The lifting hypothesis is that there exists
an exact $x'$ with $x'(h)\sim x(h)$ and,
for every $v\mid p$, some $a_v\in H$ and
$D'_v\in\mathfrak b\mathcal A$ such that
\begin{equation}\label{ordfrw9}
        x'(g)(1+D'_v)=(1+D'_v)r(g)
                   \qquad(g\in a_v D_v a_v^{-1}).
\end{equation}
It is enough to have this property for the
annular rings and data constructed below.

If $g\in\mathcal J$ has a power $g^m\in K$
mapping to one in $\Gamma$ with $(m,p)=1$,
triviality of $r$ on $g$ follows from that
on $g^m$ by the pro-$p$ congruence filtration.
Also, suppose all inertia at a tame marking
has image topologically generated by
$r(\tau_0)$ for one chosen marking, and other
choices of $\phi$ differ from $\phi_0$ by
this inertia. Over $\mathcal O$,
\eqref{chartorder9} at the chosen marking
with coefficients in $\pi\mathcal O$ implies
it at these other markings with the same
coefficient bound. Indeed $D=\mathcal
O[r(\phi_0)]$ is a finite $\mathcal O$-module
by Cayley--Hamilton, and $1+\pi D$ is a
closed subgroup under multiplication by
completeness. Thus the whole inertia image
belongs to it, and
$r(\phi)\equiv r(\phi_0)\bmod\pi D$.
The powers of $r(\phi)$ generate $D/\pi D$,
so they span $D$ by the local generator
argument. The assertion follows, including
after conjugation by an element of $H$.
Similarly, if the marking classes arise from
conjugation, $\sigma$ and changes of topological
generator of the inertia image, a polarized
representation trivial on one such generator
is trivial on every one in its class.

\subsection{Selection on an annulus}

Let $\rho:H\to\GL_N(\mathcal O)$ be a
polarized lift of the identity trivial on
$\mathcal J$, satisfying \eqref{chartorder9}
with coefficients in $\pi\mathcal O$.
Use $\pi$ again for a uniformizer. Assume
\begin{equation}\label{ordspan9}
     \mathcal L=\sum_{\delta\in\Delta}\mathcal O\rho(\delta)
                    \quad\text{has rank }N^2 .
\end{equation}
The algebra $\mathcal L/\pi\mathcal L$ has
an augmentation $\mathcal L/\pi\mathcal L\to k$
given by reduction of the actual matrices
in $M_N(\mathcal O)$, whose reductions are
scalar. Let $J$ be its kernel. Then
\[
               d_\rho=\dim_k J/J^2\le N^2-1.
\]

\begin{thm}\label{arcsel9}
Assume $p\nmid N$ and the lifting property
of \eqref{orderreq9}--\eqref{ordfrw9}.
Let $Q_0$ be a point solution over $\mathcal O$
whose global representation pulled back to
$K$ is $\rho|_K$. Exempt any classes of
markings on which $\rho(\tau)=1$ throughout
and the prescribed polynomials of $Q_0$ are
all zero. At every chosen tame marking in
the other classes suppose the minimal polynomial of
$\rho(\phi)$ over $\operatorname{Frac}\mathcal O$
has degree $N$. In particular it suffices
that its characteristic polynomial have
distinct roots.

Take $m$ polarized lifts of the identity
$y_i:H\to\GL_N(\mathbf F_p[[t]])$, trivial
on $\mathcal J$ and the wild subgroups,
satisfying \eqref{chartorder9} with coefficients
in $(t)$. For each $i$, triviality on $\tau$
is to be constant on each class of markings.
Assume joint independence in the following
sense. For every choice of trace-zero matrices
$A_i\in M_N(\mathbf F_p)$ there is a
$\delta\in\Delta$ with
\[
                     [t]y_i(\delta)=A_i\quad(1\le i\le m).
\]
Then $Q_0$ is incident to the induced arc
on $\Gamma$ for all but at most $d_\rho$
of these indices. In particular $N^2$
arcs suffice to select one.
\end{thm}
\begin{proof}
Choose $0\ne c\in\pi\mathcal O$ with
$c^2 M_N(\mathcal O)\subset\mathcal L$,
by clearing denominators in a lattice basis.
Use the annular domain \eqref{xyann9} with
$\theta=c$,
\[
       B=\mathcal O[[X,Y]]/(XY-\pi c^2),\qquad
       \beta=Y-c^2,\quad e=\pi-X.
\]
The two maps we need are
\[
  b:(X,Y)\mapsto(\pi,c^2)\ \text{over }\mathcal O,
       \qquad
  f:(X,Y)\mapsto(0,t)\ \text{over }k .
\]
Both kill $e$, and $\beta$ has values $0,t$.
Put
\[
                \mathcal A=B\mathcal L+\beta M_N(B).
\]
This is a unital algebra since $\mathcal L$
is one, generated as a module by at most $2N^2$
elements. It is normalized by $\rho(H)$ by
normality of $\Delta$ and stable under
transpose since $\rho(\delta)^t=\rho(\sigma
(\delta^{-1}))$. The crucial inclusion is
\begin{equation}\label{anninc9}
      \pi\beta M_N(B)\subset e\mathcal A .
\end{equation}
Indeed $\pi\beta=eY=e(\beta+c^2)$.

Choose lifts to $\mathcal O$ of the individual
elements of $\mathbf F_p$, preserving zero and
one, and lift power series coefficient by
coefficient. Define
\[
         x_i(h)=\rho(h)+\widetilde y_i(h)(\beta)-1.
\]
Each matrix function is continuous since each
fixed precision uses finitely many locally
constant coefficients. It reduces to one,
agrees with $\rho$ on the wild subgroups
and satisfies $x_i(h)\rho(h)^{-1}\in\mathcal A$.
In particular $x_i(\Delta)$ is contained in
$\mathcal A$.

We bound the number of $i$ for which this
set fails to span $\mathcal A$. For each
such $i$ the local generator argument gives
a nonzero linear functional $\lambda_i$ on
$\mathcal A/\mathfrak m_B\mathcal A$ over $k$
killing the classes of $x_i(\Delta)$. Let
$\alpha_i$ be its restriction by the map
from $\mathcal L/\pi\mathcal L$, and define on
$M_N(k)$
\[
                   \omega_i(Z)=\lambda_i(\beta\widetilde Z)
\]
using any lift of the entries to $\mathcal O$.
This is well-defined and $k$-linear since
$\pi\beta M_N(B)\subset\mathfrak m_B\mathcal A$.
Since terms in $\beta^2M_N(B)$ vanish in
this quotient we have
\begin{equation}\label{badalpha9}
              \alpha_i([\rho(\delta)])
                    +\omega_i([t]y_i(\delta))=0
                              \qquad(\delta\in\Delta).
\end{equation}
Here brackets on $\rho(\delta)$ denote its
class in the abstract lattice quotient, which
need not be the identity there. If $\omega_i=0$
then $\alpha_i=0$ by generation, and the two
restrictions determine $\lambda_i$ by the
definition of $\mathcal A$, a contradiction.
Also $\omega_i(1)=0$ since $1\in\mathcal L$.
As $p\nmid N$, the trace-zero matrices over
$\mathbf F_p$ together with scalars span
$M_N(k)$ over $k$. Thus $\omega_i$ detects
a trace-zero matrix over $\mathbf F_p$.

Equation \eqref{badalpha9} implies
$\alpha_i(1)=0$. Since $\delta\mapsto
[t]y_i(\delta)$ is additive under group
multiplication, it also implies
\[
   \alpha_i\left(([\rho(\delta)]-1)
                     ([\rho(\delta')]-1)\right)=0 .
\]
These products span $J^2$ since $J$ is
spanned by the differences $[\rho(\delta)]-1$.
We may therefore view each $\alpha_i$ as
a functional on $J/J^2$. They are linearly
independent. In fact for each such index
prescribe a trace-zero matrix detected by
$\omega_i$ and prescribe zero at every other
index. Apply joint independence and evaluate
at the resulting $[\rho(\delta)]-1$ in
\eqref{badalpha9}. Only the chosen functional
is nonzero. This proves the bound $d_\rho$.

For each remaining $i$ write $y=y_i$,
$x=x_i$, take $\mathfrak b=(e)$, and set
$\mathfrak c_a=(\pi,e)$ on classes with
$y(\tau)=1$, $\mathfrak c_a=\mathfrak m_B$
on the others, with the following modification
on exempt classes. On these take
$\mathfrak c_a=(e)$ when $y(\tau)=1$,
and $\mathfrak c_a=(e,\beta)$ otherwise.
Use the zero polynomial for $\rho$ on all
exempt classes. These ideals are proper
and contain $\mathfrak b$. The constant representation
$r=\rho$ satisfies the exact conditions. We
verify the approximate ones for $x$.
Before substituting $u=\beta$, consider
\[
              \rho(h)+\widetilde y(h)(u)-1
                             \quad\text{over }\mathcal O[[u]].
\]
At $u=0$ it is $\rho$ and modulo $\pi$ it
is $y$ with variable $u$. Thus the additive
errors in multiplication and polarization
lie in $\pi u M_N(\mathcal O[[u]])$, and
triviality on $\mathcal J$ holds exactly.
For \eqref{chartorder9} add the polynomial
for $\rho$ to the coefficientwise lift of
the polynomial for $y$, using zero for the
latter whenever $y(\tau)=1$. The polynomial
for $y$ has coefficients divisible by $t$,
so the same two reductions give the same
error bound. Its lifted coefficients after
substitution, together with those for $\rho$,
belong to the prescribed $\mathfrak c_a$.

Each right side reduces to one, hence is
invertible. After substitution, multiply
the differences on the right by the inverse
of the respective right side within the
matrix ideal $\pi\beta M_N(B)$. Now
\eqref{anninc9} gives exactly the left
multiplicative congruences. In this order
one does not need $e\mathcal A$ to be an
ideal of the full matrix ring.

By \eqref{orderreq9} and the lifting hypothesis
obtain $x'$ with \eqref{ordfrw9}. It agrees
with $\rho$ under $b$ and with $y$ under $f$. Here $B$ of \eqref{xyann9}
is a domain of the kind in Lemma~\ref{mark9}, with constant ring
$\mathcal O$, and the descended $y$ is a residual arc in the sense of
\S\ref{branchsec9}.
Restrict $x'$ to $K$ and pass to $\Gamma$.
For each chosen marking reexpress the
polynomial of \eqref{chartorder9} in the
variable $x'(\phi)-1$ and take its remainder
modulo the monic characteristic polynomial
of that matrix. Its coefficients remain in
$\mathfrak c_a$. Under $b$ the polynomial
of degree less than $N$ is the one of $Q_0$
by the minimal polynomial hypothesis on
the nonexempt classes. On an exempt class
the coefficients vanish under $b$ since
$b(e)=b(\beta)=0$. Under $f$ the polynomial
is zero whenever $y(\tau)=1$ in either
case.
This gives the desired tame parameters.

For $v\mid p$ use the local tuple $c^0_v$
of $Q_0$ as constants and take the intertwining matrices
\[
          j_v=x'(a_v)^{-1}(1+D'_v)
                      \rho(a_v) j^0_v .
\]
They reduce to one and give the intertwining matrices of
$Q_0$ under $b$. For $d\in D_v$, apply
\eqref{ordfrw9} to $a_v d a_v^{-1}$ to get
\[
       x'(d)j_v=x'(a_v)^{-1}(1+D'_v)
                         \rho(a_v)\rho(d) j^0_v .
\]
If $d$ lies above $\iota_v(g)$ the right
side is $j_v c_v^0(g)$ by the intertwining equation
for $Q_0$. This proves the required incidence
over $B$, extending the residue map through
$k\subset\ol{\mathbf F}_p$.
\end{proof}

Thus, if more than $d_\rho$ of the arcs
already satisfy incidence at $Q_1$ and
the derivative hypothesis for the same
level, one can use an arc from that set for
both points. This conclusion uses exact
arcs before the annular interpolation and
a lifting property at the level used for
the interpolation.

\section{Finite quotients at a varying set of primes}\label{moving9}

We construct the groups in \S\ref{branchsec9}
and give a way to use ordinary arithmetic
duality for them. All cohomological lifting
problems used below are treated at finite
precision. An auxiliary prime can have residue
cardinality congruent to one to every prescribed
precision in the limit, although no fixed
finite prime has this property.

Let $E$ be a number field containing $\mu_p$,
$p$ odd. In particular $E$ is totally imaginary.
Fix a nonprincipal ultrafilter $\mathcal U$
on the positive integers. The word \emph{eventually}
means on a member of this filter. A moving
place $a$ of $E$ is given by finite places
$a_i$ up to eventual equality, escaping
every fixed finite set. We use places with
\begin{equation}\label{deepq9}
                     q_{a_i}\longrightarrow 1
                             \quad\text{in }\Z_p
\end{equation}
along $\mathcal U$, and a finite set $Q$ of
pairwise distinct such places. Put
\[
 S_i=\{v\mid p\infty\}\cup\{a_i:a\in Q\},
 \qquad G_i=G_{E,S_i}.
\]
Here $G_{E,S_i}$ denotes the Galois group of
the maximal extension of $E$ unramified
outside $S_i$. Restrict throughout to a
member of the filter on which the indicated
places are distinct. For the complexes put
\[
  n_i=\min\bigl(i,\ \min_{a\in Q}
     \lfloor v_p(q_{a_i}-1)/2\rfloor\bigr),
\]
so that $n_i\to\infty$ and
$2n_i\le v_p(q_{a_i}-1)$ for all $a\in Q$.

\subsection{Comparison of finite data}

Form the pro-$p$ group $\Gamma_Q$ as the
closure of the image of $\prod_i G_i$ in the
product of all coordinates
\begin{equation}\label{ultraeq9}
           (g_i)\longmapsto
             \lim_{\mathcal U}\lambda_i(g_i)\in P ,
\end{equation}
where $P$ runs through finite $p$-groups and
$\lambda_i:G_i\to P$ are continuous
homomorphisms. The limit in a finite set
means its unique eventual value. One may
use representatives of the isomorphism
classes of the groups $P$.

\begin{lem}\label{fintest9}
The continuous maps of groups $\Gamma_Q\to P$
are precisely the equivalence classes under
eventual equality of the systems of maps
in \eqref{ultraeq9}. Their finite simultaneous
images agree with the corresponding eventual
simultaneous images. The group $\Gamma_Q$
satisfies \eqref{genGamma9}. Adding indices
gives surjections onto the groups for the
smaller sets of indices, with kernel normally
topologically generated by the new inertia.
For $Q=\varnothing$ this construction gives
the maximal pro-$p$ quotient of
$G_{E,\{v\mid p\infty\}}$.
\end{lem}
\begin{proof}
For a finite list of coordinates take its
product with value group $P'$. The eventual
image is a subgroup of $P'$ since the set
of subgroups is finite. Each element of it
is realized by a sequence of elements,
and passing to the closure changes no finite
image. Every map to a finite discrete group
factors through such an image by compactness
and the product topology. Conversely two
systems giving the same map agree eventually
by applying the simultaneous image assertion
to the two coordinates. This argument also
works for any finite number of maps and
composites with homomorphisms of finite groups.

For a fixed set of primes the number of
extensions of given degree unramified outside
it is finite by Hermite's theorem in the form
\cite[Theorem~8.42]{MilANT}. This gives
finiteness of the set of homomorphisms to each
fixed $P$ at empty moving level, since the
degrees of the corresponding normal extensions
are bounded and each admits only finitely many
group maps. All systems there are eventually
constant, giving the last assertion by the
definition of the pro-$p$ quotient.

At a place $a_i$ of residue characteristic
different from $p$, the inertia image in a
finite $p$-group is cyclic. Indeed in the
local Galois extension the kernel of the map
\[
          s\longmapsto
             \overline{s(\pi)/\pi}
\]
on inertia for a uniformizer $\pi$ has order
a power of the residue characteristic, and
the image belongs to the multiplicative
residue group \cite[Theorem~7.58 and
Corollary~7.59]{MilANT}. Fix compatible
generators of the image of inertia in
the maximal local pro-$p$ quotient. They exist since one may first take
the images of inertia in the finite local
$p$-group quotients, which are cyclic with
surjective transition maps, and then take
an inverse limit of the nonempty sets of
generators. Thus the dimension of
additive $\mathbf F_p$-characters of $G_i$
is bounded by the fixed dimension for the
empty moving level plus $|Q|$, by evaluating
on the new inertia. This bound passes to
$\Gamma_Q$ by the simultaneous image
assertion, proving \eqref{genGamma9}.

The quotient maps of $G_i$ on removing
places induce surjections of the groups
$\Gamma_Q$, by the coordinate construction
and compactness. In each finite quotient,
triviality on the images of sequences of
new inertia elements is exactly eventual
triviality there. A sequence of such elements
would detect failure. Triviality then gives
factorization at the smaller level by the
definition of unramifiedness, and the
assertion on kernels follows by separation
by finite quotients.
\end{proof}

At each $v\mid p$ fix the local map into
$G_E$ and use it in each factor. The diagonal
map $G_{E_v}\to\Gamma_Q$ is continuous.
In fact there are only finitely many maps
from this local group to each finite group
by \cite[Proposition~7.64 and Remark~7.65]{MilANT},
applied to the characteristic zero local field
with finite residue field. Thus at every
finite coordinate the local map is eventually
constant as a map on the entire local group.
At any place index $\nu$ outside $S_i$
eventually, geometric Frobenius elements in
the factors give an element $\Phi_\nu$.
All choices give the same conjugacy class
by taking sequences of conjugating elements.

At $a\in Q$ choose geometric Frobenius lifts
and inertia generators as above. Fix the
decomposition maps, lifts and generators once
at each index and keep them under all level
enlargements. For cohomology choose $n_i$
only at the final level, since new primes
can reduce the available precision. Their
sequences give $\phi_a,\tau_a$. They determine
a continuous homomorphism
\begin{equation}\label{localflat9}
                \Z_p^2\longrightarrow\Gamma_Q ,
                \qquad (1,0)\mapsto\phi_a,\quad
                    (0,1)\mapsto\tau_a .
\end{equation}
Indeed the displayed inertia character is
independent of the uniformizer, so conjugation
by a geometric Frobenius lift acts by the
$q_{a_i}^{-1}$ power on the cyclic image.
Thus the images commute eventually at every
bounded precision by \eqref{deepq9}. We
will use local cochains on the source of
\eqref{localflat9} without requiring the
homomorphism to be injective.

Here is the precise local comparison. For a
fixed integer $d>0$ all maps from the local
Galois group to a group of order dividing
$p^d$ eventually factor through
$(\Z/p^d)^2$ with the designated generators.
The abelian quotient of exponent dividing
$p^d$ is generated by these elements, since
the unramified quotient is procyclic and
the inertia image cyclic. It has both an
unramified quotient of degree $p^d$ and
an independent ramified quotient of degree
$p^d$. Indeed by \eqref{deepq9} all $p^d$-th
roots of unity are present by simple root
lifting from the residue field. Adjoining a
$p^d$-th root of a uniformizer then gives a
cyclic totally ramified extension by Eisenstein's
criterion. It is disjoint from the unramified
extension, which exists by
\cite[Remark~7.65]{MilANT}. This proves the
assertion, including that arbitrary assignments
to the two generators in a commuting pair
of the given exponent are possible.

\subsection{Several fields and fresh primes}

It is useful to place these groups in a
common ambient group. Define $G^*$ by the
same closure construction on sequences in
$G_\Q$. Use all systems of finite quotients (quotient systems)
of uniformly bounded degree with uniformly
bounded number of ramified rational primes
and with $p$-group image of some fixed open
normal subgroup. The bounds and the subgroup
may depend on the system. One may use a
fixed finite target for each system, since
only finitely many multiplication tables
occur and one table occurs eventually.
Finite products of such quotient systems are allowed, by
intersecting the fixed open normal subgroups.
Constant quotient systems give a continuous surjection
$\pi:G^*\to G_\Q$. Surjectivity follows
from constant sequences. The kernel is pro-$p$,
since adding the constant quotient system cutting out
the fixed open normal subgroup forces the
kernel image in each quotient system to lie in a $p$-group.
No continuity of the section given by constant
sequences is needed.

Write $G_E^*=\pi^{-1}G_E$. It is the closure
of sequences in $G_E$, by including the
constant quotient system for the normal closure of $E$.
Define inertia inside it at any place index
as the closure of the images of sequences of
inertia elements at chosen extensions of the
places. Different choices give conjugate
subgroups, by the same argument as for
Frobenius. The fixed local subgroups at
$p$ are copies of the usual local Galois
groups. The argument following
Lemma~\ref{fintest9} gives continuity and
density of the diagonal image in the closure
of local sequences. For injectivity use
the constant quotient systems, since the decomposition
group in the absolute Galois group is the
absolute local group \cite[Corollary~7.62
and Propositions~8.10 and 8.13]{MilANT}. More explicitly,
any finite extension of $E_v$ is generated
over $\Q_p$ by a number field in it by the
cited corollary. Take the compositum with
$E$ and then the normal closure. Thus the inverse
limit of finite decomposition groups detects
every local element.

The maximal pro-$p$ quotient of $G_E^*$
after killing all inertia outside the stated
level is $\Gamma_Q$. Indeed the normal
closures over $\Q$ of the extensions in
\eqref{ultraeq9} give admissible systems.
Their degrees are bounded by the fixed
normal closure degree times $|P|^{[E:\Q]}$,
and the number of ramified primes by that
of the fixed normal closure plus $1+|Q|$.
After composition with the fixed normal
closure these extensions have groups in a
product of $p$-groups, by restriction to the
conjugate fields. Conversely every continuous
map of $G_E^*$ to a finite $p$-group factors
through a finite list of quotient systems restricted to
$G_E^*$. It therefore comes from maps at the
individual indices, by equality of the
simultaneous images. If they failed to be
eventually unramified outside $S_i$, choose
a sequence of offending places outside $S_i$
and one offending inertia element at each.
This would contradict triviality on the
specified inertia. The two descriptions
agree on the dense image of the sequences,
which proves the assertion.

Write $\epsilon$ for the cyclotomic character.
It factors on $G_E^*$ through $\Gamma_Q$
because $E$ contains $\mu_p$ and the constant
cyclotomic quotient systems are unramified away from $p$.
For $\Gamma_Q$ put
\[
                   H_Q=\ker\epsilon .
\]
We use the following consequence of finite
Chebotarev.

\begin{lem}\label{fresh9}
For any $h\in H_Q$ we can add a moving place
satisfying \eqref{deepq9}, with $\phi$ mapping
to $h$ on forgetting the place. We may take it
over rational primes splitting completely
in any prescribed normal number field $D$
containing $E$ for which $[D:E]$ is prime
to $p$. More generally it suffices that $h$
have a lift in $G_D^*$. We may avoid any
prescribed finite lists of rational primes
at each index. We may add finitely many
such places over different rational primes.
\end{lem}
\begin{proof}
For the assertion on lifts when $[D:E]$ is
prime to $p$, the image of $G_D^*$ in
$\Gamma_Q$ is closed normal of index dividing
$[D:E]$ and hence equals $\Gamma_Q$.
Choose the indicated lift. By
\eqref{genGamma9} and its application in
\S\ref{branchsec9}, the group $\Gamma_Q$ is
topologically finitely generated. Its maps
to finite $p$-groups therefore form a countable
list using the chosen representatives. Take
their quotient systems as above, including the constant
quotient system of $D$ and the cyclotomic quotient systems of all
finite precisions. For every initial segment,
the tuple of values on the lift is realized
at the individual indices eventually, by the
finite simultaneous image calculation. At $i$
use the longest such realizable segment of
length at most $i$. The lengths tend to
infinity along $\mathcal U$.

Apply \cite[Theorem~8.31]{MilANT} to the finite
normal extension of $\Q$ at this index cut
out by the selected quotient systems, taking the class of
the inverse of a realizing element for the
arithmetic Frobenius convention. Choose a
rational prime larger than $i$, unramified
and outside the prescribed lists including
all previous indices at this index. Above it
choose the prime giving the exact prescribed
geometric Frobenius by conjugation, and take the decomposition
embedding at the new place to extend this prime, so that the
Frobenius is controlled exactly and not only up to conjugacy. Since
there are only finitely many maps from the fixed target of the quotient systems to
$P$, the projection used is independent of $i$ along $\mathcal U$. Eventually
the prime splits in $D$, so has degree one
in $E$ and the same Frobenius is available
there. The cyclotomic quotient systems give
\eqref{deepq9}. Every fixed finite quotient
now has the asserted value, proving the
claim. Repeat with enlarged avoidance lists
to choose several places.
\end{proof}

If a larger level includes several places
above the same rational prime, one may adjoin
the entire set over it when the rational prime
splits in $D$. All of them satisfy
\eqref{deepq9}, and the distinguished one
still gives the prescribed value in the old
quotient. At a fixed old level and a fixed
precision, one can equally take the prescribed
Frobenius only up to conjugacy when the
quantity being tested is conjugacy invariant.

\section{A simultaneous lifting lemma}\label{pt9}

For both incidence and the relative equations
we will need to absorb an error in multiplication
and errors at the local groups. We first give
the finite duality argument, then a criterion
on matrices for a single enlargement of level
to suffice at all precisions.

\subsection{An obstruction with local primitives}

Keep the hypotheses of \S\ref{moving9}. Put
$\Gamma=\Gamma_Q$. Use the usual local groups
at $p$ and the groups in \eqref{localflat9}
at the moving places. Write $d$ for the
inhomogeneous cochain differential and
$M^*=\operatorname{Hom}(M,\Q_p/\Z_p(1))$
for the Tate dual of a finite abelian
$p$-group $M$ with continuous $\Gamma$-action.
Thus
\[
      (gY)(X)=\epsilon(g)Y(g^{-1}X)
\]
after choosing compatible generators of the
roots of unity. The action on both modules
factors through a finite $p$-group.

At some indices $a$ called new suppose inertia
acts trivially on $M$. Fix an additive subgroup
$D_a\subset M^{\phi_a=1}$. Define $\mathcal L_v$
at all other finite places in the level to
be the one-coboundaries on the local group.
At a new index take
\begin{equation}\label{locnew9}
       \mathcal L_a=
       \{z\in Z^1(\Z_p^2,M): z(\tau_a)\in D_a\}.
\end{equation}
Here $\tau_a,\phi_a$ in a local formula
refer to the indicated generators on the
source. These conditions include local
coboundaries and allow arbitrary unramified
cocycles at new indices.

\begin{lem}\label{obstr9}
Let $u$ be a $\Gamma$-equivariant endomorphism
of $M$. Assume that every $Y\in Z^1(\Gamma,M^*)$
satisfying at each new place
\begin{equation}\label{dualtest9}
             Y(\tau_a)=0,\qquad
                         Y(\phi_a)(D_a)=0
\end{equation}
has $u^*Y$ a coboundary. Let $c$ be a global
two-cocycle in $M$ and let $b_v$ be local
one-cochains with $d b_v=c|_v$ at all
finite places of the level. There exists
a continuous global one-cochain $z$ such
that
\begin{equation}\label{obsol9}
            d z=u c,\qquad
            u b_v-z|_v\in\mathcal L_v .
\end{equation}
\end{lem}
\begin{proof}
Use normalized cochains, as we may by
subtracting the coboundary of a constant
global one-cochain and adjusting $b_v$
accordingly. Indeed $c(1,g)=c(1,1)$ and
$c(g,1)=g c(1,1)$, and then $b_v(1)=0$
after the adjustment.

First consider an ordinary finite set of
places $S_i$ as above and the group $G_i$.
Use the same letters for cochains at this
stage and take local conditions of the given
form on the actual local Galois groups. At
new primes take $q_{a_i}\equiv1$ modulo a
large enough power of $p$ for all the bounded
orders in the local calculation below. The
conditions on local cocycles are then the
same, by \eqref{localflat9} and the comparison
following it. In particular $z(\phi)$ arbitrary
and $z(\tau)=0$ give a cocycle, and so do
$z(\phi)=0$ and $z(\tau)\in D_a$. To see
this use the map into the semidirect product
of $M$ by the action group. The two specified
images commute in each case and generate a
group of order at most $|M|$ times the order
of the action group.

We use Poitou--Tate duality in the following
form. With compact support defined as the
cone on restriction shifted by $-1$, a pair
$(c,(-b_v)_v)$ is a two-cocycle with compact
support. The corresponding second cohomology
group is dual to $H^1(G_i,M^*)$. The map from
the sum of the local $H^1(M)$ to that compact
support group is dual, up to the sign of
the shift, to restriction under local Tate
duality. These identifications are natural
in $M$. This is \cite[Definition~4.2.1,
Theorems~4.1.2 and 4.2.6 and the morphism of
triangles preceding the latter]{LimPT9} with
coefficient ring $\Z_p$ and the bounded
complex consisting of the single finite
module $M$. The number field has characteristic
zero, $S_i$ contains all primes above $p$
and all infinite places, and there are no
real places. Hence only the finite local
cochain groups occur in the cone. Its
differential on a pair $(a,A)$ is
$(d a,-\operatorname{res}(a)-d A)$.

We check explicitly the part of local
orthogonality needed here. At a new prime
let $Y$ be a local dual cocycle perpendicular
to $\mathcal L_a$. For every one of the two
types of cocycles $z$ just constructed, the
cup product
\[
                (g,h)\longmapsto
                      \langle z(g),gY(h)\rangle
\]
has a primitive with values in $\mu_{p^d}$,
where $p^d$ kills $M$. Indeed its invariant
vanishes by orthogonality. The invariant is
injective on $H^2(\mu_{p^d})$ by local duality
applied to $\mu_{p^d}$, since its dual
$H^0(\Z/p^d)$ is generated by $1$. Reversing
the order of the cup factors changes the
class only by sign, as is seen by taking the
differential of the cochain
$\langle z(g),Y(g)\rangle$.

At this precision the local action on
$\mu_{p^d}$ is trivial. To check the primitive
on generators, combine the action and the
two cocycles into a finite quotient $P$ of
the local group. Its order is bounded in
terms of the two modules and the action.
The cup product is pulled back from a
two-cocycle $C$ on $P$. If $d b=C$ after
pullback, then $g\mapsto(-b(g),\bar g)$ is
a homomorphism to the extension with law
\[
       (a,s)(a',s')=(a+a'+C(s,s'),ss').
\]
Its order is at most $p^d |P|$. For
$q_{a_i}$ sufficiently close to one,
the two generators therefore commute in
this extension by the local calculation
in \S\ref{moving9}. Comparing products gives
\[
       \langle z(\phi),\phi Y(\tau)\rangle
                  =\langle z(\tau),\tau Y(\phi)\rangle .
\]
First vary $z(\phi)$ with $z(\tau)=0$ to
deduce $Y(\tau)=0$. Then vary $z(\tau)$
in $D_a$ with $z(\phi)=0$. Since inertia
is trivial on the dual too, this proves
\eqref{dualtest9}.

Consequently the dual of the compact support
group modulo the image of the local conditions
consists of classes represented by cocycles
satisfying at least the stated conditions.
If the hypothesis about $u^*$ holds at
this stage, the image of
$(u c,(-u b_v)_v)$ in that quotient is zero
by naturality of the pairing. By the cone
differential this says exactly that there
is a $z$ with \eqref{obsol9}. The local zero-cochains
in a primitive contribute coboundaries,
which already belong to $\mathcal L_v$.

We explain the passage to this calculation
from $\Gamma$. A continuous cochain to a
finite module on a profinite group factors
through a finite quotient in all variables,
by compactness. For the global cochains
and action take one common quotient $P_0$
of $\Gamma$, including the action on the
roots of unity of the required order.
Take its coordinate representatives on
$G_i$ by Lemma~\ref{fintest9}, with the same
surjective image eventually. The cyclotomic
coordinate is the actual cyclotomic action
eventually by uniqueness there. Pull back
the cochains on $P_0$ to these groups.
At the fixed local groups the restriction
maps to $P_0$ agree eventually on the entire
local group. At moving places, use a common
$(\Z/p^j)^2$ for the local cochains and the
local map to $P_0$. The local comparison gives
the same data on the finite tables at the
ordinary places eventually. Thus $c,b_v$
satisfy the required equations there.

The hypothesis about $u^*$ must also hold
eventually. Otherwise take offending dual
cocycles on a member of the filter.
Their graphs are homomorphisms to the fixed
semidirect product of $M^*$ by $P_0$.
Lemma~\ref{fintest9} gives a dual cocycle on
$\Gamma$ satisfying \eqref{dualtest9}.
Being a coboundary after applying $u^*$
would give the same at the individual indices
eventually by equality of simultaneous images,
a contradiction. We therefore have solutions
$z_i$ eventually. These too pass back to
$\Gamma$. Use the extension of $P_0$ by $M$
with law
\[
     (a,s)(a',s')=(a+s a'+u c(s,s'),ss')
\]
and the homomorphisms $g\mapsto(-z_i(g),\bar g)$.
The resulting cochain satisfies the global
equation. At every old or fixed place pass
also the finite choices of local primitives
of $u b_v-z_i|_v$ to their eventual values.
At every new place test the inertia value.
This proves \eqref{obsol9} without identifying
second cohomology of a limit with a limit of
second cohomology groups.
\end{proof}

We will also use the following passage to
compact coefficients. Suppose $M$ is a
finitely generated module over a complete
Noetherian local ring $B$ with finite residue
field of characteristic $p$, with continuous
$B$-linear action.
Use the quotients by powers of the maximal
ideal and suppose the finite conclusion holds
at every such precision, with the images of
the specified compact $D_a$. Then
\eqref{obsol9} holds in $M$. Indeed $M$ is
compact and complete, being a quotient of
a finite power of $B$ by a finitely generated
and hence closed submodule. The solution
sets at each precision are finite, since
two solutions differ by a crossed homomorphism
and each such homomorphism is determined by
its values on finitely many topological
generators. Include the local primitives
in the finite sets. Any finite collection
of compatibility requirements is soluble by
reduction from a common higher precision.
Compactness of the product gives a compatible
solution, and the limiting local inertia
values lie in $D_a$ by closedness.

\subsection{A denominator from the span of matrices}

Let $A$ be a complete Noetherian local ring
with finite residue field of characteristic
$p$, and let
\[
       \rho:\Gamma_Q\longrightarrow\GL_N(A)
\]
be a continuous lift of the identity. Assume
$p\nmid N$. For any $A$-module $C$ let
$\mathfrak{sl}_N(C)$ denote trace-zero
matrices with entries in $C$, and put
$\operatorname{pr}(X)=X-\operatorname{tr}(X)1/N$.
Use the action by conjugation via $\rho$,
also at larger levels by inflation. Suppose
$u\in A$ satisfies
\begin{equation}\label{spanlift9}
           u M_N(A)\ \subset\
                  \sum_{h\in H_Q} A\,\rho(h) .
\end{equation}

\begin{thm}\label{uniform9}
There is a finite enlargement of $Q$ by
places as in Lemma~\ref{fresh9} such that at
that level, and at every further finite
enlargement by places satisfying \eqref{deepq9},
the conclusion \eqref{obsol9} holds with
multiplier $u^3$ for
\[
            M=\mathfrak{sl}_N(C),\qquad
            D_a=\{\operatorname{pr}(r\rho(\phi_a)):
                                         r\in C\}.
\]
Here $C$ may be any finitely generated
$A$-module with its maximal ideal topology,
and all indices added to $Q$ are new. It
suffices that the allowed new Frobenius elements give a
dense set of elements of $H_Q$, possibly
after conjugation. Additional places may
be adjoined at the same time as each such element.
\end{thm}
\begin{proof}
Take first a finite $A$-module $C$ annihilated
by a power of the maximal ideal. Inertia is
trivial on the inflated representation at
a new place and $D_a$ is fixed by $\phi_a$.
A cocycle $Y$ as in \eqref{dualtest9} descends
to $\Gamma_Q$. Indeed $\epsilon$ too is
trivial on the new inertia, so the vanishing
there persists on its normal closure by
the cocycle rule, and we use
Lemma~\ref{fintest9}. Extend $Y_g=Y(g)$ to
all matrices via $\operatorname{pr}$, so it
kills scalar matrices. The remaining conditions
on $H_Q$ have the form
\begin{equation}\label{matrule9}
                   Y_h(r\rho(h))=0\qquad(r\in C).
\end{equation}
They are invariant under conjugation in
$\Gamma_Q$. In fact writing $\rho_g=\rho(g)$,
the cocycle rule is
\[
       Y_{gh}(X)=Y_g(X)+
               \epsilon(g)Y_h(\rho_g^{-1}X\rho_g).
\]
In $Y_{ghg^{-1}}(r\rho_{ghg^{-1}})$ the two
terms involving $Y_g$ cancel since
$\epsilon(h)=1$ and $r\rho_h$ commutes with
$\rho_h$. The result is $\epsilon(g)Y_h(r\rho_h)$.

We show that finitely many conditions suffice for
all $C$ and $Y$. Choose topological generators
$\gamma_1,\ldots,\gamma_d$ of $\Gamma_Q$.
For each $h$ there are matrices
$V_{h,j}\in M_N(A)$ independent of $C,Y,r$
such that
\begin{equation}\label{genfox9}
             Y_h(r\rho_h)=
                    \sum_{j=1}^d Y_{\gamma_j}(rV_{h,j}).
\end{equation}
For words this follows from the displayed
cocycle rule and
$Y_{g^{-1}}(X)=-\epsilon(g)^{-1}Y_g(\rho_g X\rho_g^{-1})$.
The factors in $\Z_p$ may be placed in the
argument because the characters are additive
on finite $p$-groups. For general $h$ take
words tending to $h$ and a convergent subnet
of the tuples of matrices in the compact
space $M_N(A)^d$. Continuity gives
\eqref{genfox9} for every fixed choice of
$C,Y,r$ with the same limiting tuple.

Take the $A$-submodule generated by the
tuples for the allowed conditions. By Noetherianity
it is generated by finitely many of them.
Choose such conditions and add the associated
places. Since $r$ can be multiplied by
arbitrary scalars in $A$, linear combinations
in \eqref{genfox9} show that the chosen conditions
force \eqref{matrule9} on all allowed ones.
Conjugation and continuity give it on all
of $H_Q$. This proves the uniformity of
the choice. It remains to calculate the
multiplier.

Write $C^\vee=\operatorname{Hom}(C,\Q_p/\Z_p)$,
with $A$ acting on the argument. Represent
$Y_g$ by a matrix $Z_g\in M_N(C^\vee)$ using
the trace pairing, so
$Y_g(X)=\sum_{i,j}(Z_g)_{ij}(X_{ji})$.
Then $\operatorname{tr}Z_g=0$ and
\begin{equation}\label{zmats9}
          Z_{gh}=Z_g+\epsilon(g)\rho_g Z_h\rho_g^{-1}.
\end{equation}
On the abstract group algebra $A[H_Q]$
extend $\rho$ linearly and put
$\partial(h)=Z_h\rho_h$, also extended
$A$-linearly. For elements $a,b$ of that
algebra we have
\[
 \partial(ab)=\partial(a)\rho(b)+\rho(a)\partial(b),
 \qquad \operatorname{tr}\partial(a)=0 .
\]
The first identity follows from
\eqref{zmats9} and the second from
\eqref{matrule9} tested on every $r\in C$.
If $\rho(a)=0$, then
$\operatorname{tr}(\partial(a)\rho(b))=0$
for every $b$. Testing on $u$ times the
matrix units in \eqref{spanlift9} gives
\begin{equation}\label{udiff9}
                     u\partial(a)=0 .
\end{equation}

Lift $uE_{i1}$ to elements $a_i$ of the
group algebra. Apply $u\partial$ to
$h a_i-\sum_j(\rho_h)_{ji} a_j$, which is
in the kernel of $\rho$. Write $B$ for
the matrix with $i$-th column the first
column of $u\partial(a_i)$. Taking first
columns in \eqref{udiff9} gives
\[
         u^2\partial(h)=B\rho_h-\rho_h B,\qquad
         u^2 Z_h=B-\rho_h B\rho_h^{-1}.
\]
We may subtract the scalar part of $B$.
Hence after subtracting the global twisted
coboundary $d(-B)$ from $u^2 Z$ we obtain a
trace-zero cocycle $Z'$ vanishing on $H_Q$.
For $g\in\Gamma_Q$ and $h\in H_Q$ compare
\eqref{zmats9} for $hg=g(g^{-1}hg)$.
It gives $\rho_h Z'_g=Z'_g\rho_h$.
Thus $u Z'_g$ commutes with every matrix
unit, so is scalar by testing first diagonal
and then off-diagonal units. Its trace is
zero and $N$ is a unit, so $u Z'_g=0$.
This proves the hypothesis of
Lemma~\ref{obstr9} with $u^3$ and the
assertion follows at finite precision.
For general $C$ use the compact coefficient
argument following that lemma. Projection
onto trace-zero matrices commutes with all
the reductions, as do the specified images
$D_a$.
\end{proof}

The argument does not cancel $u$, which
matters for modules killed by powers of
$u$. The power three comes from
the kernel estimate \eqref{udiff9}, the first
column calculation and the passage from the
cyclotomic kernel to the whole group.

\subsection{Prescribing the scalar part}\label{detlift9}

Here we prove an integral local prescription
needed to lift determinants. This also
explains why scalar conditions only at
the primes over $p$ can be imposed throughout
an infinitesimal thickening.

Write $p^a=|\mu_{p^\infty}(E)|$ and set
\begin{equation}\label{sigmaeps9}
                    \sigma=(\epsilon-1)/p^a\bmod p.
\end{equation}
It is a nonzero additive character,
since fixing $\mu_{p^{a+1}}$ would give a
larger group of roots in $E$. Use the
additional condition
\begin{equation}\label{witness9}
        \sigma|_{G_{E_v}}\ne0
                          \quad\text{for some }v\mid p .
\end{equation}
Equivalently the local field at this place
has exactly the same $p$-power roots of
unity as $E$. In Proposition~\ref{realtower9}
the global and local cyclotomic images give
$a=1$ and this condition.

Let $Q_0'\subset Q$ be two sets of moving
places, with $W=Q\setminus Q_0'$. The prime
on $Q_0'$ distinguishes this set from a
point of the deformation problem. Choose
$W$ large enough that
\begin{equation}\label{detect9}
   \chi:\Gamma_{Q_0'}\to\mathbf F_p,\quad
   \chi(\phi_b)=0\ (b\in W)
            \quad\Longrightarrow\quad
                      \chi\in\mathbf F_p\sigma
\end{equation}
for continuous additive characters, where
the new Frobenius elements are read in the
old quotient. This is possible by
Lemma~\ref{fresh9} and \eqref{genGamma9}.
Indeed a character trivial on $H_{Q_0'}$
factors through $\epsilon(\Gamma_{Q_0'})$,
a nonzero closed subgroup of $1+p\Z_p$
under the multiplicative group law. It is
procyclic by the logarithm for odd $p$, so
the space of such characters has dimension
one. Detect each of the finitely many others
by evaluation at an element of $H_{Q_0'}$. Arbitrary additional
indices in $W$ are allowed.

Let $C_Q=\Gamma_Q^{\rm ab}$ and let
$V_R$ for a set $R$ of moving indices be the
product of the maximal abelian pro-$p$
quotients at $v\mid p$ and the copies of
$\Z_p^2$ for $b\in R$. Write
\[
  \alpha: V_Q=V_{Q_0'}\oplus T\longrightarrow C_Q,
     \qquad T=\prod_{b\in W}\Z_p^2
\]
for the sum of the local maps in additive
notation. These are finitely generated
$\Z_p$-modules by \eqref{genGamma9}, local
reciprocity and the unit structure of a
$p$-adic field. For the latter, the valuation
gives $\Z_p$ after pro-$p$ completion and
the logarithm identifies a sufficiently
deep open unit subgroup with a full
$\Z_p$-lattice in the field. Indeed the
logarithm and exponential series are inverse
on the domains with $p$-valuation greater
than $1/(p-1)$ by the factorial bound and
the formal power series identities. Reduction
of units has order prime to $p$ and the
principal units form a pro-$p$ group. Thus
the torsion in the local quotient is precisely
the $p$-power roots of unity.

Use geometric reciprocity throughout. Let
$Z\subset V_Q$ be the diagonal image of
$\mu_{p^\infty}(E)$ at the places above $p$,
with zero coordinates at every moving place.

\begin{prop}\label{splitdet9}
Assume \eqref{witness9} and \eqref{detect9}.
Then $\alpha$ is surjective,
$\ker(\alpha|_{V_{Q_0'}})=Z$ and
$C_Q/\alpha(V_{Q_0'})$ is free over $\Z_p$.
Furthermore $\ker\alpha$ is a direct summand
of $V_Q$ with torsion subgroup $Z$.
\end{prop}
\begin{proof}
A character of $C_Q$ to $\mathbf F_p$ killing
the image of $\alpha$ kills all new inertia,
hence factors through $\Gamma_{Q_0'}$.
By \eqref{detect9} it is a multiple of
$\sigma$ and by \eqref{witness9} is zero.
This proves surjectivity by reduction modulo
$p$ for finitely generated $\Z_p$-modules.

At every fixed exponent $p^j$, $j\ge1$,
we may calculate $\alpha\bmod p^j$ at the
individual indices. To make this precise,
the groups $G_i^{\rm ab}/p^j$ here mean the
maximal abelian quotients of exponent dividing
$p^j$. They have uniformly bounded order.
Indeed their additive character dimensions
modulo $p$ are bounded as in
Lemma~\ref{fintest9}, hence they are generated
by a bounded number of elements. Take the
eventual isomorphism type and choose an
identification at each such index.
The quotient maps now give a surjection from
$C_Q/p^j$ to this group by
Lemma~\ref{fintest9}. It is injective because
every coordinate with abelian target of this
exponent factors through these maps and the
induced maps between finite groups are
eventually constant. The same comparison
holds locally by \eqref{localflat9} and
the discussion of the fixed primes. It
respects the local-to-global maps, which
are defined by the same restrictions on
finite quotients.

By global and local reciprocity the quotient
at index $i$ is
\begin{equation}\label{idele9}
 \mathbb A_{E,f}^{\times}\big/
 \left(E^\times
     \prod_{v\notin S_i}\mathcal O_v^\times
           (\mathbb A_{E,f}^{\times})^{p^j}\right).
\end{equation}
The local maps are insertion of a component,
modulo local $p^j$-th powers. We use
\cite[Chapter I, Theorems~1.1, 1.4 and (9),
pp.~20--24, Chapter V, Proposition~5.2
and Theorems~5.3, 5.5, pp.~178--179]{Mil},
inverting both Artin maps since there a
uniformizer induces arithmetic Frobenius.
Local units map to inertia by (9) there.
The omitted infinite components are divisible
as $E$ is totally imaginary. The subgroup
in \eqref{idele9} is open and of finite
index. Indeed the valuation quotient modulo
principal ideals is finite by the class
number theorem \cite[Theorem~4.4]{MilANT}.
The remaining unit quotient is a quotient
of the product of the unit groups in $S_i$
modulo powers, finite and discrete by the
logarithm at $p$ and simple root lifting
elsewhere. Thus the existence theorem applies,
and every abelian quotient of this exponent
unramified outside $S_i$ factors through it.

An element of $V_Q$ with coordinates
$h=(h_{\rm old},h_W)$ has image in $p^j C_Q$
exactly when at the individual indices
eventually there are $x_i\in E^\times$
representing those local coordinates modulo
$p^j$-th powers at the finite places of $S_i$,
with all valuations outside $S_i$ divisible
by $p^j$. This follows immediately from
\eqref{idele9} by choosing uniformizer
powers at the other places. In particular
$Z$ lies in $\ker\alpha$. Indeed fix a
generator $\zeta$ of $\mu_{p^\infty}(E)$.
Its image is a $p^j$-th power at all moving
places eventually by \eqref{deepq9}, since
then the residue cardinality is $1$ modulo
$p^{a+j}$. Apply the criterion with $x_i=\zeta$
and let $j$ increase.

We claim for $j\ge1$ that
\begin{equation}\label{divide9}
 \{h:\alpha(h)\in p^j C_Q,\ h_W\in pT\}
        = Z+p\{h':\alpha(h')\in p^{j-1}C_Q\}.
\end{equation}
The inclusion from right to left follows
from the preceding observation. For the
other inclusion take representatives $x_i$
as above. They are local $p$-th powers at
the places of $W$ eventually. Since $E$
contains $\mu_p$, the action on a $p$-th
root of $x_i$ defines a character to
$\mu_p$, identified with $\mathbf F_p$
via $\zeta^{p^{a-1}}$. It is unramified
outside the old level. Indeed away from all
the indicated places the valuation condition
reduces the question to extracting a $p$-th
root of a unit at residue characteristic
different from $p$, possible over an
unramified extension by simple root lifting.
At $W$ the local character vanishes.

By \eqref{detect9} and Lemma~\ref{fintest9}
this character equals a fixed multiple
$e\sigma$ eventually, as an entire character
at that index. But $\sigma$ is the character
of $\zeta$. To see this choose a $p$-th
root $\xi$ of $\zeta$. Then
\[
         g\xi/\xi=\xi^{\epsilon(g)-1}
          =(\zeta^{p^{a-1}})^{\sigma(g)} .
\]
It follows by taking the quotient of the
roots that $x_i=\zeta^e y_i^p$ for some
$y_i\in E^\times$. The valuations of $y_i$
off $S_i$ are divisible by $p^{j-1}$. Take
the eventual local coordinates of $y_i$
modulo $p^{j-1}$-th powers and lift them to
$h'\in V_Q$. Then $\alpha(h')\in p^{j-1}C_Q$
and $h-\zeta^e-p h'\in p^j V_Q$, writing
$\zeta^e$ for its element of $Z$. Absorb
the last discrepancy by altering $h'$ by
an element of $p^{j-1} V_Q$. This also works
for $j=1$, when the lower quotient is zero.
It proves \eqref{divide9}.

Write $J=\ker\alpha$. Passing in
\eqref{divide9} to all $j$ by compactness
gives
\[
          J\cap(V_{Q_0'}\oplus pT)=Z+pJ .
\]
For instance the possible pairs on the
right for a fixed left side form nested
nonempty compact sets. Thus $J/Z\to T$
is injective modulo $p$. A finitely
generated $\Z_p$-module mapping to a free
one injectively
modulo $p$ is free and maps as a direct
summand. Indeed lift a basis modulo $p$,
which gives generators. Their images in
the target are independent modulo $p$ and
extend to a basis there by lifting an
invertible residual matrix. This proves
the assertion. Consequently $J\cap V_{Q_0'}=Z$
and $C_Q/\alpha(V_{Q_0'})=T/\operatorname{pr}_T J$
is free. Finally $Z$ is a direct summand
of $V_{Q_0'}$ by projection to the torsion
at a place in \eqref{witness9} using the
elementary divisor decomposition there.
Choose lifts in $J$ of a basis of its
projection in $T$. They, together with $Z$,
generate $J$ as a direct sum. They can
replace the corresponding basis elements of
$T$ in the direct sum decomposition of $V_Q$.
This proves both remaining claims.
\end{proof}

\begin{cor}\label{detinf9}
Enlarge the level by \eqref{detect9} with
$Q_0'=\varnothing$ and assume \eqref{witness9}.
At this and all larger levels consider
surjections $B\to U$ of complete Noetherian
local $L$-algebras with finite residue fields
of characteristic $p$. Suppose
$\theta:\Gamma_Q\to1+\mathfrak m_U$ is a
continuous character with restrictions at
$v\mid p$ induced by characters
$\theta_v:G_{E_v}\to1+\mathfrak m_L$ trivial
on the torsion of the maximal abelian pro-$p$
quotients. Then $\theta$ lifts to a continuous
character into $1+\mathfrak m_B$ with the
same prescribed restrictions induced from $L$.
\end{cor}
\begin{proof}
On $\alpha(V_\varnothing)$ use the product
of the prescribed characters mapped into
$B$. This is well defined by
Proposition~\ref{splitdet9} and triviality
on torsion. Split off a free complement
in $C_Q$ and lift the values on a basis
arbitrarily to principal units of $B$.
They admit continuous $\Z_p$-powers by
the congruence filtration. The resulting
character has the required properties.
\end{proof}

There is a related consequence at ordinary
indices. Under the hypotheses of Proposition~\ref{splitdet9}
(with \eqref{detect9} and \eqref{witness9} at that level), for each
\emph{fixed} $j$ the map
from the group of $S_i$-units modulo $p^j$-th
powers to the product of $E_v^\times$ modulo
$p^j$-th powers for the finite $v\in S_i$
is injective eventually. Indeed suppose
$x_i$ were a sequence of counterexamples.
The same Kummer calculation at $W$ writes
$x_i=\zeta^e y_i^p$, with $y_i$ an $S_i$-unit.
At $W$ the elements $y_i$ are local
$p^{j-1}$-th powers eventually, since both
$x_i$ and $\zeta$ are local $p^j$-th powers
and $\mu_p$ consists there of $p^{j-1}$-th
powers. Iterating at the finitely many
successive exponents gives
$x_i=\zeta^{e'} z_i^{p^j}$ with $z_i$ an
$S_i$-unit. At the wild place in
\eqref{witness9}, any $p^j$-th root of
$\zeta^{e'}$ is a $p$-power root of unity
and so lies in $E$. This contradicts the
assumed failure of injectivity.

\section{The derivative criterion at arithmetic levels}\label{jacsect9}

We now discharge \eqref{testder9} under a
condition on the first derivatives of the
residual arc. In particular no smoothness
of the domain of local representations
has to be assumed.

\begin{thm}\label{arjac9}
Suppose \eqref{witness9} holds and $p\nmid N$,
$N\ge2$. On $\Gamma_{Q'}$ let $y$ be a
residual arc as in \S\ref{branchsec9}. Suppose
\begin{equation}\label{derys9}
       \{[t]y(h): h\in H_{Q'}\}
                        \supseteq\mathfrak{sl}_N(\mathbf F_p).
\end{equation}
There is a finite enlargement of $Q'$ such
that at that and all further levels in
\S\ref{moving9}, with $y$ inflated,
\eqref{testder9} holds for every complete Noetherian local
$\mathcal O$-algebra $L$ with finite residue field (no domain
hypothesis is needed), every tuple $c$ of continuous lifts of the
identity $c_v\colon G_{E_v}\to\GL_N(L)$, $v\mid p$, with each $\det c_v$
trivial on the torsion of the maximal abelian pro-$p$ quotient of
$G_{E_v}$ (this range contains condition (3) before
Theorem~\ref{propagate9}), and every
arc map $g$. One can use the multiplier
$t^3$, where $t\in D_g$ as in the proof. The enlargement may be made
simultaneously for any finite list of such
arcs.
\end{thm}
\begin{proof}
Take $A=\mathbf F_p[[t]]$. In
\eqref{spanlift9} with $\rho=y$ one may
use $u=t$. In fact $1$ and suitable
$(y(h)-1)/t$ span $M_N(A)$ modulo $t$ by
\eqref{derys9} since $N$ is invertible,
and hence span over $A$ by lifting a basis.
Use Theorem~\ref{uniform9} and enlarge
also for Corollary~\ref{detinf9}. A union
of such choices suffices for a finite list.
Throughout the proof all indices outside
$Q'$ in the enlarged level $Q$ are new
for this particular arc.

Fix a choice of $L,c$ and use the notation of
\eqref{presg9} and \eqref{arcmap9}. Write
$D=D_g$. It is a complete local domain with
finite residue field, identified with a
subring of $\ol{\mathbf F}_p[[t]]$. It
contains $A$. Indeed some off-diagonal
entry of $y(h)$ is $t+O(t^2)$ by
\eqref{derys9}. It belongs to the maximal
ideal of $D$. Invert its power series
compositionally, solving one coefficient at
a time over $\mathbf F_p$. Evaluation of
the inverse converges in $D$, and continuity
of the embedding gives $t\in D$. The same
argument by taking series in $t$ gives a
continuous map $A\to D$ agreeing with the
indicated inclusion. The finite quotients
of $D$ by powers of its maximal ideal are
thus finite $A$-modules killed by powers of
$t$, even without knowing that $D$ is finite
over $A$.

Take the functional $h:I\to D$ of
\eqref{testder9}. For $\lambda\in D$ put
\begin{equation}\label{push9}
 B_\lambda=
   (P\ltimes D)/\{(a,-\lambda h(a)):a\in I\},
 \qquad
 (b,v)(b',v')=(bb',bv'+b'v).
\end{equation}
Here $P$ acts on $D$ via $U$.
The displayed graph is an ideal by
$P$-linearity and $I D=0$. The projection
to $U$ has square-zero kernel identified
with $D$ by $\iota_\lambda(v)=[(0,v)]$.
The ring is local since $U$ is local and
the kernel is nilpotent. It is complete
Noetherian local with finite residue field
by finiteness over $P$ \cite[Lemma~10.160.2]{StFin9}.
The identification with the kernel is
topological by compactness. Denote the
structural map by $\psi_\lambda:P\to B_\lambda$,
so that
$\psi_\lambda(a)=\iota_\lambda(\lambda h(a))$
on $I$. There is a map
$B_1\to B_\lambda$ multiplying the second
entry by $\lambda$. We denote passage along
it by a bar.

Let $x,j_v,\eta_b$ be the universal global
solution over $U$. Apply Corollary~\ref{detinf9}
to $\det x$ with the given $\det c_v$.
Obtain a character $\chi$ over $B_1$
restricting exactly to the prescribed
determinants. Choose continuous matrix
lifts $X_\gamma$ of $x(\gamma)$ to $B_1$
with $X_1=1$. Such choices exist by
successively lifting in the finite reductions.
At each step the next power filtration
quotient maps onto its counterpart since
the powers of the maximal ideals map onto
one another under a surjective local map.
This gives compatible set sections, taking
zero to zero, and we can lift the entries
of $x-1$. If
$\chi(\gamma)/\det X_\gamma=1+\iota_1(a)$,
multiply $X_\gamma$ by $1+\iota_1(a/N)$.
Then $\det X_\gamma=\chi(\gamma)$.
Define
\[
 X_\gamma X_{\gamma'}=
   (1+\iota_1 f(\gamma,\gamma')) X_{\gamma\gamma'}.
\]
The square-zero kernel is acted on by
conjugation through $y$. Associativity
therefore says $d f=0$, and determinants
say $\operatorname{tr}f=0$.

Construct actual representations $Y_v$ over
$B_1$ of the local groups lifting the
restrictions of $x$ and with determinant
$\chi$ there. At $v\mid p$ take
$Y_v=J_v c_v J_v^{-1}$ with $J_v$ lifting
$j_v$ and reducing to the identity over
the residue field. At a moving index $b$,
choose any lift $\widetilde\eta_b$ of its
polynomial with coefficients in the maximal
ideal and of degree less than $N$. Put
\begin{align*}
        Y_b(\phi_b)&=X_{\phi_b},\\
        Y_b(\tau_b)&=
        s_b\big(1+\widetilde\eta_b(X_{\phi_b}-1)\big),\\
        s_b^N&=\frac{\chi(\tau_b)}
             {\det(1+\widetilde\eta_b(X_{\phi_b}-1))},
        \qquad s_b\equiv 1\bmod\iota_1(D).
\end{align*}
The last requirement has a unique solution
by division by $N$ in the square-zero ideal.
The matrices commute and are principal
congruence matrices, so give the required
representation of $\Z_p^2$ by continuous
$p$-adic powers. The lifted polynomial is
\[
                    P_b(Z)=s_b(1+\widetilde\eta_b(Z))-1.
\]
Write $X|_v=(1+\iota_1 b_v)Y_v$. Then
$d b_v=f|_v$ and $\operatorname{tr} b_v=0$.

Set $\lambda=t^3$. By Theorem~\ref{uniform9}
applied to the finite reductions of $D$
and the compactness argument following
Lemma~\ref{obstr9}, we have a global
trace-zero one-cochain $z$ with
\[
 d z=\lambda f,\qquad
        l_v=\lambda b_v-z|_v\in\mathcal L_v .
\]
Here for the compactness argument one uses
the powers of the maximal ideal of $D$ and
$M=\mathfrak{sl}_N(D)$, with the compact
images of $D$ giving the inertia conditions.
The matrices
\[
         X'_\gamma=(1-\iota_\lambda z(\gamma))
                              \overline X_\gamma
\]
are multiplicative since their defect is
$\lambda f-d z$. They restrict to
$(1+\iota_\lambda l_v)\overline Y_v$.
Where $l_v=d B_v$ this means precisely
conjugation of $\overline Y_v$ by
$1-\iota_\lambda B_v$. At $v\mid p$ take
intertwining matrix $(1-\iota_\lambda B_v)\overline J_v$,
and at old moving places retain
$\overline P_b$ by invariance of polynomial
evaluation under conjugation.

At new places the polynomial $P_b$ maps to
zero in $D[Z]$, since $y(\tau_b)=1$ and
$g$ is an arc map. Hence changing the
Frobenius matrix by any entrywise multiple
of $\iota_\lambda(D)$ does not change the
value of $\overline P_b$ even though its
image over $U$ need not vanish. This follows
by expanding each power, since multiplication
on the square-zero ideal factors through $D$.
Also $\overline Y_b(\tau_b)$ acts as the
identity on this ideal. Write
$l_b(\tau_b)=\operatorname{pr}(r y(\phi_b))$
with $r\in D$. Add to $\overline P_b(Z)$
the polynomial
\begin{equation}\label{tamefix9}
           \iota_\lambda\left(
            r-\frac{\operatorname{tr}(r y(\phi_b))}{N}
                                      +r Z\right).
\end{equation}
Its value at $X'_{\phi_b}-1$ is exactly
$\iota_\lambda(l_b(\tau_b))$. Hence the
equation at inertia is satisfied. This
correction is allowed since $N\ge2$ and
all its coefficients lie in the maximal
ideal.

The resulting solution over $B_\lambda$
lifts the entire universal solution and
has the prescribed $c$. Its map by
universality is a section $s:U\to B_\lambda$
over $L$. With $\pi_P:P\to U$ the presentation,
write
\[
       \psi_\lambda-s\pi_P=\iota_\lambda\Delta .
\]
This difference kills $L$ and is an
$L$-derivation into $D$ by square-zero
multiplication. By \eqref{push9} its
restriction to $I$ gives
$\Delta|_I=\lambda h$. As $t^3\ne0$ in $D$,
this proves \eqref{testder9}.
\end{proof}

Thus the third condition in
Theorem~\ref{propagate9} follows at sufficiently
enlarged levels from \eqref{derys9} and
\eqref{witness9}. Enlargement must be made
before imposing the starting support
condition at that level. This proof alone
does not give a support comparison between
different levels.

\section{Incidence at the second endpoint by successive approximation}\label{newtsec9}

We next prove incidence at the second endpoint.
The starting point will be a finite congruence between
an exact characteristic-zero representation
and a characteristic-$p$ arc. The congruence
is required on a thickening, including the
local intertwining equations. Neither equality at
the closed point nor a congruence of traces
alone is used in its place.

\subsection{Correcting with a loss of precision}

Take $N\ge2$, $p\nmid N$ and the arithmetic
setting of \S\ref{moving9}. Here the extra
condition \eqref{witness9} is unnecessary.
Let $B$ be complete Noetherian local with
finite residue field of characteristic $p$.
Take proper ideals $J\subseteq\mathfrak b$
and $u\in\mathfrak m_B$ acting injectively
on $\mathfrak b/J$. Write
\[
                 I_m=J+u^m\mathfrak b\qquad(m\ge0).
\]
Prescribe the $c_v$ at $p$ over $B/J$ and
a global determinant character $\delta$
over $B/J$ agreeing with their determinants.
In enlarging levels inflate $\delta$.

\begin{lem}\label{newtstep9}
Suppose there is a solution over $B/I_7$
at level $Q$ with these prescribed local
representations and determinant reduced
there. Write $\rho$ for its global part
modulo $I_4$. If \eqref{spanlift9} holds
over $B/I_4$ with the image of $u$, then
at some finite enlargement of $Q$ there
is a solution over $B/J$ with the same
prescriptions, agreeing with the original
solution modulo $I_4$. The original solution
is inflated with zero polynomials at new
indices for this comparison.
\end{lem}
\begin{proof}
For each $m$ the map
\begin{equation}\label{iprec9}
 \iota_m:C=\mathfrak b/I_4\longrightarrow I_m/I_{m+4},
                     \qquad x\mapsto u^m x
\end{equation}
is an isomorphism by injectivity on
$\mathfrak b/J$. In particular $C$ is a
finite type module over $B/I_4$. Choose
the enlarged level once by
Theorem~\ref{uniform9} for $\rho,u$ and
this coefficient module. The theorem
applies at every further enlargement with
the same $\rho$ inflated. Work at a fixed
such level from now on.

Suppose $m\ge7$ and that the solution is
given modulo $I_m$, with prescribed data
and fixed reduction modulo $I_4$. Lift its
global matrices continuously to $X$ over
$B/I_{m+4}$ with determinant $\delta$,
taking the identity at the identity.
The ideal $I_m/I_{m+4}$ has square zero
since $2m\ge m+4$, so the construction in
Theorem~\ref{arjac9} applies, using
\eqref{iprec9} in place of the injection there.
Choose local representations $Y_v$ lifting
the given ones at this precision with the
same determinant. Explicitly, lift the intertwining matrices
and conjugate the prescribed $c_v$ at $p$.
At every moving place set $Y(\phi)=X_\phi$
and lift the polynomial in $Y(\phi)-1$ for
inertia arbitrarily. Multiply one plus its
value by the unique scalar congruent to one
modulo $I_m/I_{m+4}$ giving determinant
$\delta(\tau)$, as in the proof of
Theorem~\ref{arjac9}. This produces the
polynomial $P$ for $Y(\tau)-1$ of degree
less than $N$. At new places its coefficients
are still zero modulo $I_4$.

Define $f,b_v$ by
\[
 \begin{aligned}
   X_\gamma X_{\gamma'}&=
      (1+\iota_m f(\gamma,\gamma')) X_{\gamma\gamma'},\\
                  X|_v&=(1+\iota_m b_v)Y_v .
 \end{aligned}
\]
Multiplication on $I_m/I_{m+4}$ factors
through $B/I_4$. Thus these have coefficients
in $\mathfrak{sl}_N(C)$ with the action
through $\rho$, and satisfy $d f=0$,
$d b_v=f|_v$ by associativity and the
determinant constraints. Obtain $z$ by
Theorem~\ref{uniform9} with
\[
        d z=u^3 f,\qquad
        l_v=u^3 b_v-z|_v\in\mathcal L_v .
\]
Now work over $B/I_{m+1}$. Here
$I_{m-3}/I_{m+1}$ also has square zero
since $2(m-3)\ge m+1$. It is identified
with $C$ by $\iota_{m-3}$, and reduction
of $\iota_m(x)$ is $\iota_{m-3}(u^3 x)$.
Hence
\[
                  (1-\iota_{m-3} z(\gamma))X_\gamma
\]
after reduction is multiplicative with
determinant $\delta$, and restricts to
$(1+\iota_{m-3} l_v)Y_v$ locally. The same
correction as in \eqref{tamefix9}, now with
$\iota_{m-3}$ and $\rho(\phi)$, gives the
needed polynomial at each new place. Indeed
$I_4$ annihilates the square-zero ideal and
$\rho(\tau)=1$ there. At the old places
the correction is conjugation as before,
so adjust the intertwining matrices at $p$ and leave the
polynomials at old indices unchanged.

This gives the solution modulo $I_{m+1}$
agreeing with the preceding one modulo
$I_{m-3}$, including the chosen intertwining matrices and
polynomials. In particular the reduction
modulo $I_4$ has been preserved. For every
$r\ge4$ the reductions modulo $I_r$ are
constant from step $r+3$ on. These compatible
reductions give continuous data over $B/J$,
since $B/J=\varprojlim B/I_r$ topologically.
Indeed the map is onto by compactness and
injective since $I_r/J$ lies in the $r$-th
power of the maximal ideal of $B/J$.
All equations now hold in the limit.
\end{proof}

\subsection{The congruence between the two specializations}

Let $\mathcal O$ be the ring of integers
of a finite extension of $\Q_p$,
with uniformizer $\pi$ and residue field $k$.
Put
\[
            B=\mathcal O[[t]],\qquad
            \mathfrak b=\pi t B.
\]
Let $r:\Gamma_\varnothing\to\GL_N(\mathcal O)$
be a continuous lift of the identity. It
defines a point $Q_1$ by inflation to any
level, with local tuple $r|_v$ at $p$,
identity intertwining matrices and all $\eta=0$.
Fix a residual arc
$y:\Gamma_Q\to\mathrm{SL}_N(\mathbf F_p[[t]])$
as in \S\ref{branchsec9}. Assume
\begin{equation}\label{apart9}
 \begin{aligned}
   p^h M_N(\mathcal O)&\subset
                  \sum_{\gamma\in H_Q}\mathcal O r(\gamma)
                                      &&\text{for some }h\ge1,\\
   \{[t]y(\gamma):\gamma\in H_Q,\ r(\gamma)=1\}
        &\supseteq\mathfrak{sl}_N(\mathbf F_p).
 \end{aligned}
\end{equation}
Here and below $r$ in equations on larger
groups denotes its inflation. The first line
follows from full span over the fraction
field by clearing the denominators of the
matrix units. The second is a strengthened
first-derivative hypothesis.

For $j\ge7h+1$ suppose that the following
finite data exist.
\begin{enumerate}
\item There is a continuous representation
\[
       x_j:\Gamma_\varnothing\longrightarrow
                       \GL_N(B/(p^j,t^j))
\]
with value at $t=0$ equal to $r$ modulo
$p^j$ and reduction modulo $\pi$ equal
to $y$ modulo $t^j$ on $\Gamma_Q$.
\item For every $v\mid p$ there is a
matrix $J_{v,j}\equiv1\bmod t$ in this
ring such that
\[
                  x_j|_v\,J_{v,j}=J_{v,j}\,r|_v .
\]
\item The polynomials for $y$ in
\eqref{inceta9} can be taken with coefficients
in $t^j\mathbf F_p[[t]]$, zero if
$y(\tau_b)=1$.
\end{enumerate}
In the last condition it is enough to have
such a polynomial without the degree bound,
since one may take a monic characteristic
polynomial remainder.

\begin{thm}\label{targetinc9}
Under \eqref{apart9} and these finite data
the point $Q_1$ is incident to $y$ at some
finite enlargement of $Q$ and at every
larger level as in \S\ref{moving9}.
\end{thm}
\begin{proof}
Set $D_j=(p^j,t^j)\subset B$. Glue a
continuous matrix function $x$ over $B$
on $\Gamma_Q$ satisfying
\[
       x\bmod t=r,\qquad x\bmod\pi=y,
                 \qquad x\bmod D_j=x_j .
\]
Indeed use $r$ as the constant coefficient.
For $1\le l<j$ choose lifts of the coefficients
of $x_j$ from $\mathcal O/p^j$. Their residues
are prescribed by $y$. For higher $l$ lift
the coefficients of $y$ arbitrarily from
the residue field, using fixed set sections.
Each coefficient is continuous, giving the
claimed continuity in the maximal ideal
topology. Lift the intertwining matrices from $J_{v,j}$
keeping constant coefficient $1$. Take
$c_v=r|_v$ as constant local representations.
The intertwining equations hold modulo each of
$t,\pi,D_j$ since at $\pi$ both local
representations reduce to the identity.
For the moving places lift the polynomials
of $y$ with coefficients in $t^jB$, lifting
zero by zero. The inertia equations then
hold modulo each of the three ideals since
$r,x_j$ are unramified at these places.
Multiplicativity holds modulo each by
construction.

All the errors thus belong to
\begin{equation}\label{inter9}
   (t)\cap(\pi)\cap D_j
     =\mathfrak b\,(p^j/\pi,t^{j-1})
      \ \subseteq\ \mathfrak b\,(p^{7h},t^7).
\end{equation}
For the equality read the coefficients of
a multiple of $\pi t$ in degrees less than
$j$. The inclusion uses $j\ge7h+1$ and
$\pi\mid p$ and allows arbitrary ramification
of $\mathcal O$ over $\Z_p$.

Normalize $x$ by multiplying it by
$(\det r/\det x)^{1/N}$ using the root
congruent to one in the residue field.
For any of our complete local rings this
root exists uniquely on principal units.
One lifts successively through the maximal
ideal filtration, where the $N$-th power
on each successive quotient is multiplication
by the unit $N$. This construction is
continuous and compatible with quotients.
The multiplier is one modulo $t$ and modulo
$\pi$. Modulo the error ideal on the right
of \eqref{inter9} the determinant ratio is a
character, so the normalized $x$ is still
multiplicative there. On each local group
at $p$ the multiplier is one modulo that
ideal by the intertwining equation.

For an inertia polynomial $\eta$ and
multipliers $\lambda_\tau,\lambda_\phi$,
replace $\eta(Z)$ by
\[
            \lambda_\tau
           \big(1+\eta(\lambda_\phi^{-1}(1+Z)-1)\big)-1 .
\]
This is the required polynomial for the
normalized matrices and has the same degree
bound, the same reduction modulo $\pi$, and
value zero as a polynomial modulo $t$.
Consequently we have a solution modulo
$\mathfrak b(p^{7h},t^7)$ with prescribed
determinant $\det r$ and the desired endpoint
values.

We check the two spans needed for successive
application of Lemma~\ref{newtstep9}.
For \emph{any} matrix function $X$ over $B$
with reductions $r$ at $t=0$ and $y$ at
$\pi$, put $V=\sum_{\gamma\in H_Q}BX(\gamma)$.
The submodule
\[
              (V:t)=\{M\in M_N(B):t M\in V\}
\]
contains $X(1)$ and all
$(X(\gamma)-X(1))/t$ for $\gamma\in H_Q$
with $r(\gamma)=1$. Their images modulo the
maximal ideal span all matrices over $k$
by the second line of \eqref{apart9} and
$p\nmid N$. Thus $t M_N(B)\subset V$.
Subtracting multiples of $t$ we obtain the
constant matrices $r(\gamma)$ in $V$.
The first line of \eqref{apart9} now gives
$p^h M_N(B)\subset V$ as well. The same
span inclusions after reduction apply to
matrix functions valued in a quotient by
any ideal contained in $\mathfrak b$, by
lifting the values arbitrarily. They persist
after level enlargement because the map on
cyclotomic kernels is onto, as the characters
factor through the smaller level.

First use Lemma~\ref{newtstep9} with $u=t$
and $J=p^{7h}\mathfrak b$. Multiplication by
$t$ is injective on $\mathfrak b/J$ by the
power series expansion. This gives a solution
modulo $p^{7h}\mathfrak b$ retaining both
reductions. Next use $u=p^h$ and $J=0$,
permitted since $B$ is a domain. We obtain
a solution over $B$ at a finite enlarged
level. The intertwining matrices and polynomials in both
steps agree with the original ones modulo
$\mathfrak b$. In particular at $t=0$ the
solution is $Q_1$, and modulo $\pi$ followed
by $k\hookrightarrow\ol{\mathbf F}_p$ it
gives $y$ and zero polynomials wherever
$y(\tau_b)=1$. The local representations
at $p$ are constants throughout. These are
precisely the conditions for incidence in
\S\ref{branchsec9}. For any further level
inflate the solution and set all additional
polynomials to zero.
\end{proof}

\section{Polarized lifting in matrix orders}\label{fullord9}

We now establish the lifting hypothesis of
\S\ref{aninc9} at sufficiently enlarged
arithmetic levels. The enlargement has to
work even for orders chosen after the level.
It will also apply to orders in characteristic
$p$, which will be used to construct the arcs.

\subsection{The fields and the levels}

Use a totally real field $\mathsf F$,
a CM quadratic extension $\mathsf k/\mathsf F$
split over $p$, and a finite Galois extension
$\mathsf L_0/\mathsf F$ of degree prime to $p$
containing $\mathsf k$. Require
$\epsilon(G_{\mathsf L_0})=\Z_p^\times$.
Put $\mathsf L=\mathsf L_0(\mu_p)$ and take
$\mathsf k(\mu_p)\subseteq\mathsf E\subseteq
\mathsf L$. We use the ambient group of
\S\ref{moving9} and write
\[
 \begin{gathered}
      H=G_{\mathsf k}^*,\qquad K=G_{\mathsf E}^*,
      \qquad L=G_{\mathsf L}^*,\\
      \Delta=G_{\mathsf L_0}^*\cap\ker\epsilon
                    =L\cap\ker\epsilon .
 \end{gathered}
\]
Use conjugation by a fixed complex conjugation
in $G_{\mathsf F}^*$ for $\sigma$, using the
constant sequence. Then $\Delta$ is normal
in $G_{\mathsf F}^*$, $L\subseteq K\subseteq H$,
and $\epsilon(L)=1+p\Z_p$. In
Proposition~\ref{realtower9} take
\[
 (\mathsf F,\mathsf k,\mathsf L_0,\mathsf E)
             =(F_*, k F_*, M_0 k F_*, J F_*) .
\]
The required assertions are exactly the
field inclusions and cyclotomic and degree
properties there. They continue to hold
at the subsequent real steps of that
proposition.

A level here consists of finitely many moving
places of $\mathsf F$, of degree one over
their rational primes, splitting completely
in $\mathsf L$ and satisfying \eqref{deepq9}.
Use all places above them in each field, and
include the fixed places over $p$. Each
condition on places at individual indices
is meant eventually. We may work within any
collection of allowed places having the
following property. For every $\gamma\in\Delta$
and every finite list of quotient systems of $G^*$ there
is an allowed place with a geometric
Frobenius above it agreeing with $\gamma$
in these quotient systems, with inertia trivial in
them. A finite list of previously used
sequences of rational primes may be avoided.
For the unrestricted collection this follows
by the argument of Lemma~\ref{fresh9},
using the quotient systems in question, the
quotient system of the normal closure of $\mathsf L$ and all cyclotomic
precisions. The realizing element fixes
$\mathsf L$ pointwise, so the chosen prime
has degree one in $\mathsf F$ and splits
completely over that place in $\mathsf L$
by normality over $\mathsf F$. This argument
requires no splitting in the full normal
closure over $\Q$.

The same allowed places give the places of
Lemma~\ref{fresh9} over $\mathsf E$, in the
density sense needed for Theorem~\ref{uniform9}.
Indeed $[\mathsf L:\mathsf E]$ is prime to
$p$, so $L$ maps onto the pro-$p$ group
$\Gamma_Q$ for $\mathsf E$, as its image has
index dividing this degree. Consequently
$\Delta$ maps onto $H_Q$. Lift each desired
element of $H_Q$ to $\Delta$ and apply the stated
property to the finite coordinates determining
the required open neighborhood. The remaining
places of $\mathsf E$ over the chosen
$\mathsf F$-place are adjoined simultaneously,
as Theorem~\ref{uniform9} permits, and the
Frobenius is read in the quotient at the
previous level. This works also for
\eqref{detect9}, which requires only finitely
many evaluations of additive characters.

Use $\mathcal J$ consisting of the inertia
elements of $H$ outside the level, as
defined in \S\ref{moving9}. It contains the
inertia at all places above places outside
the level. Thus a lift of
the identity trivial on $\mathcal J$
restricts on $K$ through $\Gamma_Q$ for
$\mathsf E$, since inertia at a place of
$\mathsf E$ maps into inertia below it.
Use all fixed decomposition groups above
$p$ inside $H$ as wild subgroups, including
their conjugates. At every moving prime take
the geometric Frobenius and inertia markings
of \S\ref{moving9} on $H$. Both elements
are in $\Delta$ by complete splitting in
$\mathsf L$ and \eqref{deepq9}. Indeed they
map trivially in every finite cyclotomic
quotient system by the formula for geometric Frobenius.
Every conjugate over $\mathsf F$ has the
same property. The places split in
$\mathsf E$ over $\mathsf k$, so these markings
include lifts of those for $K$. Include
changes of inertia generator and Frobenius
lift. Group markings above the same moving
$\mathsf F$-place together. In particular
all their coefficient ideals $\mathfrak c_b$
are to agree. Fixed wild places and moving
places of $\mathsf k$ both come in pairs
exchanged by $\sigma$, since they are split
over $\mathsf F$.

\begin{thm}\label{full9}
For fixed fields and $N$, a finite enlargement
by allowed places suffices for the lifting
hypothesis of \eqref{orderreq9}--\eqref{ordfrw9}
at every larger such level. This holds for
all the rings, orders, ideals and approximate
solutions there. In fact the wild intertwining
equation can be imposed up to conjugacy at
every wild place of $\mathsf k$.
\end{thm}

We prove the theorem in several steps.

\subsection{Duality before adjoining the roots of unity}

For the field $\mathsf k$ use the same
pro-$p$ construction as in \eqref{ultraeq9},
now denoting its group by $\Gamma^0$ at
the level under consideration; as in \S\ref{moving9}, $\Gamma^0$ is the
maximal pro-$p$ quotient of $H$ after killing the inertia outside the
level. That argument, the proof
of Lemma~\ref{fintest9} and the local
comparison there do not require $\mu_p$ in
the field. The Tate dual of a finite
$\mathbf F_p$-module $W$ with $\Gamma^0$-action,
however, has a cyclotomic twist that need
not factor through $\Gamma^0$.

We will apply Lemma~\ref{obstr9} to global
cochains with values in $W$ on $\Gamma^0$,
using $u=1$. The dual module is
$\operatorname{Hom}(W,\mu_p)$, with $H$ acting
through $\Gamma^0\times\Gal(\mathsf k(\mu_p)/\mathsf k)$.
This group is not pro-$p$, which is why the
hypothesis is placed on $H$ and not on
$\Gamma^0$. The sufficient hypothesis is
that every continuous $Y\in Z^1(H,W^*)$
unramified outside the level and satisfying
\eqref{dualtest9} at the designated indices
is a coboundary. Here the action is by the
quotient $\Gamma^0$ on $W$ and by
$\epsilon\bmod p$ on the twist. At a moving
place this twist is trivial. To verify the
variant, the finite stage calculation in
Lemma~\ref{obstr9} is unchanged because the
base field is totally imaginary, and on
the moving local groups all relevant finite
images are $p$-groups. A sequence of offending
dual cocycles has its graphs in the fixed
finite semidirect product with the extra
cyclotomic coordinate. Their images on
$G_{\mathsf k(\mu_p)}$ are $p$-groups,
so taking cores over $\Q$ again gives
admissible quotient systems for $G^*$.

Indeed after restriction to the fixed normal
closure of $\mathsf k(\mu_p)$ the simultaneous
image embeds into a product of $p$-groups.
Such systems give a cocycle on $H$, and
a primitive there would work at the indices
eventually by equality of simultaneous images.
For passing the solutions back, the quotient
$P_0$ in the last extension construction of
Lemma~\ref{obstr9} only needs the original
cochain and action on $W$, so is still a
$p$-group. This proves the variant.

\subsection{A fixed finite set of moving places}

Set $d=2N^2$, the bound on the number of module
generators of the orders in \S\ref{aninc9}.
Choose open normal subgroups
$M_2\subseteq M_1\subseteq L$ of $G^*$, both
pulled back from $G_\Q$, as follows.
\begin{enumerate}
\item Every continuous representation of
$L$ of finite $p$-group image, unramified
outside $p$, in dimension at most $d$ over
a finite field of characteristic $p$, is
trivial on $M_1$.
\item Every continuous additive character of
$M_1$ to $\mathbf F_p$ unramified outside
$p$ is trivial on $M_2$.
\end{enumerate}
Here \emph{unramified outside $p$} means
trivial on the inertia at every place not
above $p$ or $\infty$.
For the first assertion all the representations
factor through the maximal pro-$p$ quotient
at empty moving level for $\mathsf L$ by
\S\ref{moving9}. It is the ordinary such
quotient and has a fixed number $s$ of
topological generators by Lemma~\ref{fintest9}.
Any finite $p$-group in the specified dimension
preserves a complete flag with trivial action
on its successive quotients. Indeed the number
of fixed vectors in a positive-dimensional
space over a finite field of characteristic
$p$ is divisible by $p$ by counting orbits,
so a nonzero fixed vector exists. Repeat
on the quotient. In this basis write the
generator images $1+X_i$ with strictly upper
triangular $X_i$. Every word belongs to
\[
       1+\operatorname{span}_{\mathbf F_p}
           \{X_{i_1}\cdots X_{i_l}:1\le l<d\}
\]
by expanding products and using the finite
geometric series for inverses. Thus the order
of the image is at most $p^{\sum_{l=1}^{d-1}s^l}$
regardless of the coefficient field. Only
finitely many kernels occur by Hermite
finiteness, or by the generator bound applied
to finitely many possible group tables.
Intersect them and take the normal core in
$G_\Q$ before pulling back to obtain $M_1$.
Apply the same finiteness to the fixed field
defining $M_1$, which contains $\mu_p$, with no moving places as in
\S\ref{moving9}, to obtain $M_2$: an additive character of $M_1$
unramified outside $p$ factors through the maximal pro-$p$ abelian
quotient of the Galois group of that field unramified outside $p$ and
$\infty$, which is finitely generated.

Choose an allowed moving place for every
coset of $\Delta/(\Delta\cap M_2)$ with a
Frobenius representative of that coset. The
finite enlargement in the theorem consists
of these places. In the remainder of the
proof take any level containing them.

\subsection{Two actions on the reduction of the order}

Use $B,\mathcal A,\mathfrak b,\mathfrak c_b,r,x$
as in \S\ref{aninc9} and write $\mathfrak m$
for the maximal ideal of $B$. Let $U$ be
the normalizer of $\mathcal A$ inside
$1+\mathfrak m M_N(B)$. For ideals
$I\subseteq\mathfrak m$ put
\[
                      U_I=1+I\mathcal A .
\]
These are closed normal subgroups of $U$.
Indeed each indicated submodule is compact
by finite generation. Products stay in the
stated subgroup and inverses do too by the
convergent geometric series. Conjugation
by $U$ preserves the defining submodule.
The group $U$ is a closed pro-$p$ group
by continuity of conjugation and the
congruence filtration. Inverse transpose
preserves it and $U_I$, by stability of
$\mathcal A$ under transpose.

The original $x$ is $U$-valued since
$r(g)\in U$, as $r$ is a lift of the identity
normalizing $\mathcal A$, and
$x(g)r(g)^{-1}$ lies in $\mathcal A$ and
its inverse does too, by Cayley--Hamilton
and invertibility of its determinant. Write
$\bar x$ for its map into $U/U_{\mathfrak m}$.
This is a continuous homomorphism by the
approximate multiplicative equation and
is unramified outside $p$. At a moving
marking this last assertion follows from
the chart, since $\phi\in\Delta$, so
$x(\phi)\in\mathcal A$ by \eqref{orderreq9}, and
$\mathfrak c_b\subseteq\mathfrak m$.
The inertia generator suffices by the
pro-$p$ local calculation of
\S\ref{moving9} applied to every finite
quotient.

The reduction $\overline{\mathcal A}=
\mathcal A/\mathfrak m\mathcal A$ has
dimension at most $d$. Conjugation by $x$
on it factors through $\bar x$ and is a
representation. To obtain a second action,
take $g_0\in L$ with $\epsilon(g_0)=1+p$
and use $\ell:L\to\Z_p$ given by
\[
                 \epsilon(g)=(1+p)^{\ell(g)}.
\]
Indeed the binomial expansion gives
$v_p((1+p)^{p^n}-1)=n+1$ inductively
for odd $p$, so the powers generate every
finite principal unit quotient and define
the claimed isomorphism with $\Z_p$.
Use continuous powers in the pro-$p$ group
$U$ and put
\[
      T_g(A)=x(g)A x(g_0)^{-\ell(g)}
                         \pmod{\mathfrak m\mathcal A}
                   \qquad(g\in L,\ A\in\mathcal A).
\]
For each $g$ choose a cluster point $z$ of integral
powers $g_0^n$ with $n\to\ell(g)$ in $\Z_p$.
Then $g z^{-1}\in\Delta$ and
$\bar x(z)=\bar x(g_0)^{\ell(g)}$.

Consequently $x(g)x(g_0)^{-\ell(g)}$ lies
in $\mathcal A^\times$, using
\eqref{orderreq9} on $\Delta$. Thus $T_g$
preserves the order and its maximal ideal
multiple, being conjugation followed by
right multiplication by this unit.
The operators multiply according to the
group law since the right powers commute
and replacing the left factor by a left
$U_{\mathfrak m}$-multiple has no effect
on the reduction. The image is a $p$-group,
since the action factors continuously through
the image of $(\bar x,\ell)$ in the product
of two pro-$p$ groups. Both representations
are unramified away from $p$ (for $\ell$,
because $\epsilon$ is unramified there and the
tame markings lie in $\Delta$), so are
trivial on $M_1$. Applying $T_g$ to $1$
for $g\in\Delta\cap M_1$ gives
\begin{equation}\label{barxtriv9}
                 \bar x(g)=1
                           \qquad(g\in\Delta\cap M_1).
\end{equation}

\subsection{One layer and its dual classes}

Starting at $i=0$, put $J=\mathfrak m^i
\mathfrak b$. We have a homomorphism $x_i$
to $U/U_J$ lifting the original map modulo
$U_{\mathfrak b}$. It is polarized, trivial
on the required inertia, and satisfies the
charts in this quotient. At one chosen wild
group in each $\sigma$-pair of places it
equals the conjugate of $r$ by an intertwining matrix in
$U_{\mathfrak b}$, modulo $U_J$. Use the
$\sigma$-conjugate group on the other side
with inverse transposed intertwining matrix. These assertions
hold initially with identity intertwining matrices. We will
show how to lift to $U/U_{\mathfrak m J}$,
retaining them, and lifting the chosen intertwining matrices
modulo $U_J$. All the homomorphisms here
are on $H$, factoring through $\Gamma^0$
by their ramification and pro-$p$ image.

The kernel of the lifting step is
\[
    W=J\mathcal A/\mathfrak m J\mathcal A,
                \qquad w\longleftrightarrow 1+w ,
\]
a finite additive group since
$J^2\subseteq\mathfrak mJ$. The action of
$H$ on it factors through $\bar x$ by
conjugation. In particular $M_1$ acts
trivially because $W$ is an equivariant
quotient of the tensor product of
$J/\mathfrak mJ$, with trivial action, and
$\overline{\mathcal A}$ over the residue
field. Inertia acts trivially away from
$p$. At every moving index $b$ take
\begin{equation}\label{orderD9}
       D_b=\bigl(J B[X_\phi]+\mathfrak mJ\mathcal A\bigr)
              /\mathfrak mJ\mathcal A\ \subseteq\ W ,
\end{equation}
where $X_\phi$ is a representative in $U$
of $x_i(\phi)$. It belongs to
$\mathcal A^\times$ by \eqref{orderreq9}
and agreement modulo $U_{\mathfrak b}$.
The image is independent of the lift since
changes of $X_\phi$ lie in $J\mathcal A$.
It is fixed under conjugation by $X_\phi$.
For the duality lemma designate \emph{all}
moving indices as new.

Let $Y$ be a dual cocycle satisfying the
conditions. The first condition on inertia makes $Y$
unramified away from $p$. Indeed inertia
acts trivially on $W^*$ there, and at moving
places the image of inertia in the graph of
the cocycle is generated by the chosen
generator, by the local comparison of
\S\ref{moving9}. At places over $p$ no
vanishing is being required. On $M_1$,
both the conjugation action and the
mod-$p$ twist are trivial. Thus $Y|_{M_1}$
is additive with coordinates unramified
away from $p$. It vanishes on $M_2$ by the
second defining property of that subgroup.

We claim that
\begin{equation}\label{ordertest9}
       Y(g)([b x(g)])=0\qquad(g\in\Delta,\ b\in J),
\end{equation}
where brackets mean the class in $W$.
For each chosen Frobenius this is the
second condition of \eqref{dualtest9}, since
$x_i(\phi)$ and $x(\phi)$ agree modulo
$U_{\mathfrak m}$. The condition holds with
any conjugate choice of the local group.
Indeed the term added to the restricted
cocycle by conjugation is a coboundary,
zero on evaluation on a Frobenius-fixed
vector, and the pairing is transported by
a cyclotomic unit. The conjugate marking
$h\phi h^{-1}$ again lies in $\Delta$, so its
cyclotomic value is $1$ modulo $p$. The change from one
Frobenius lift to another over the same
place also has no effect because $Y$
vanishes on inertia and $\bar x$ kills it.
Now $Y(g)$ depends only on the coset
modulo $M_2$. For $g\in\Delta$ the same
holds for $[b x(g)]$ by \eqref{barxtriv9}
and the homomorphism property of $\bar x$.
The finite list of conditions proves the claim.

For $\gamma\in\Delta\cap\ker\bar x$ compare
\eqref{ordertest9} for $\gamma g$ and $g$.
The element $\gamma$ acts trivially on the
dual and
$[b x(\gamma g)]=[b x(g)]$. Therefore
$Y(\gamma)$ annihilates all $[b x(g)]$,
which generate the additive group $W$ by
\eqref{orderreq9}, since $b$ ranges over
the whole ideal. Thus $Y(\gamma)=0$.

Choose $z_0\in G_{\mathsf L_0}^*$ with
$\epsilon(z_0)=-1$ and take a cluster point
$z$ of $z_0^{p^n}$. The image of $\bar x$
is pro-$p$, so $\bar x(z)=1$, whereas
$\epsilon(z)=-1$ since $p$ is odd. Thus
$z$ acts by $-1$ on $W^*$. For every $g\in H$
the commutator $[z,g]$ belongs to
$\Delta\cap\ker\bar x$ by normality and the
character property of $\epsilon$. Hence
$Y(zg)=Y(gz)$ and the cocycle law gives
\[
       2Y(g)=Y(z)-gY(z).
\]
It follows that $Y=d(-Y(z)/2)$, proving
the necessary vanishing for the variant of
Lemma~\ref{obstr9}. This use of an element
with cyclotomic value $-1$ explains why the
polarized lifting is done over $\mathsf k$.

\subsection{Lifting and retaining the symmetry}

Choose a continuous set lift of $x_i$ on
$\Gamma^0$ to $U/U_{\mathfrak m J}$ with
identity at the identity. For existence,
choose an open normal subgroup of the latter
profinite group meeting the finite kernel
$W$ trivially. It maps homeomorphically onto
an open subgroup in the quotient, by compactness
and openness of a quotient map. Choose lifts
of coset representatives and use translates
of this section. Denote the lifted function
by $X$. At the fixed wild groups take the
prescribed conjugates of $r$ with the
current intertwining matrices lifted in $U_{\mathfrak b}$.
At a representative of each moving place of
$\mathsf k$ use a lift $X_\phi$ as above and
$1+P(X_\phi)$ for inertia, where $P$ gives
the current chart and has coefficients in
$\mathfrak c_b$. They commute and are in
$U$, since the second is in $1+\mathfrak m
\mathcal A$, and give a homomorphism from
$\Z_p^2$ by continuous powers. These give
local homomorphisms $Y_v$ lifting the given
restrictions. In specifying the two sides
of a $\sigma$-pair use conjugate choices of
the local groups and markings.

Use additive notation for the finite
kernel $W$, writing its inclusion as
$w\mapsto 1+w$. The defects
\[
 \begin{aligned}
    X(g)X(g')&=(1+f(g,g'))X(gg'),\\
        X|_v&=(1+b_v)Y_v
 \end{aligned}
\]
give $d f=0$ and $d b_v=f|_v$ for the action
on $W$. The variant of Lemma~\ref{obstr9}
gives $z$ with $d z=f$ and
$l_v=b_v-z|_v$ in the required local spaces.
Thus $u(g)=(1-z(g))X(g)$ is a homomorphism.
It has the required wild intertwining matrices modulo
$U_{\mathfrak m J}$ since a coboundary
$d A$ on a wild group amounts to conjugating
$Y_v$ by $1-A$. Each such change can be
lifted in $U_J$.

Two representatives
in $\mathcal A^\times\cap U$ define the
same class modulo $U_{\mathfrak m J}$ exactly
when their difference belongs to
$\mathfrak m J\mathcal A$, by multiplication
by the inverse in the order. At a moving
place the change of $X_\phi$ by left
multiplication by $1+l_v(\phi)$ therefore
does not change $P(X_\phi)$ modulo this
submodule. Indeed the additive change of
the argument belongs to $J\mathcal A$,
and the coefficients are in $\mathfrak m$.
Moreover the change at inertia from
$1+P(X_\phi)$ to $(1+l_v(\tau))(1+P(X_\phi))$
is additive by $l_v(\tau)$ in this same
quotient. It is represented by a polynomial
in $X_\phi$ with coefficients in $J$ by
\eqref{orderD9}. Add this polynomial $Q$ to
$P$. It takes the same value at $u(\phi)$ and
at $X_\phi$ modulo
$J\cdot J\mathcal A\subseteq\mathfrak mJ\mathcal A$. Its coefficients are still allowed
since $J\subseteq\mathfrak c_b$. This
proves the chart for $u$ at these markings.

The lift need not yet be polarized. Define
$u^*(g)=u(\sigma g)^{-t}$. This is another
lift of $x_i$ with the required charts on
the chosen pairs. Indeed the order and
the congruence subgroups are stable under
inverse transpose on units. In the order
modulo $\mathfrak m J\mathcal A$, writing
$A=u(\sigma\phi)^{-t}$ gives
\[
             u^*(\tau)=(1+P(A^{-1}))^{-1}
                         \in 1+\mathfrak c_b B[A].
\]
Here $A^{-1}$ is a polynomial in $A$ by
Cayley--Hamilton on a representative, and
the inverse on the right belongs to the
indicated group by the convergent geometric
series. The wild intertwining matrices for $u^*$ are
the inverse transposes of the opposite
intertwining matrices. They agree with the original
prescribed intertwining matrices modulo $U_J$ because
the latter were paired by construction.

Write $u^*=(1+D)u$. Then $D$ is a
$W$-valued cocycle, so
\[
                         u'=(1+D/2)u
\]
is a homomorphism. It is polarized. Indeed
the involution on lifts is affine on their
differences, acting by
$D(g)\mapsto-D(\sigma g)^t$ on cocycles,
so it fixes this midpoint. For a wild group
the two intertwining matrices differ by left multiplication
by $1+A$ with $A\in W$. Use the corresponding
intertwining matrix with $1+A/2$ in place of $1+A$.
Conjugation by the changed intertwining matrix gives
$u'$ there since the change of representation
is linear in $A$ in the square-zero kernel.
On the opposite group use the inverse
transposed intertwining matrix, by polarization of $u'$
and $r$. For each moving marking, and at its
$\sigma$-partner by polarization and the
computation for $u^*$, take the average of the
two chart polynomials.
Indeed the two Frobenius representatives
agree modulo $J\mathcal A$ and evaluation
of either polynomial is independent of
this change modulo $\mathfrak m J\mathcal A$.
The midpoint at inertia is the additive
average in the order quotient because the
two inertia representatives agree modulo
$J\mathcal A$ and multiplication by a
kernel element adds its class to a matrix
congruent to one modulo $\mathfrak m\mathcal A$.
Thus all required coefficient ideals are
preserved.

All choices of markings above these places
are now allowed. For conjugation this follows
since $U$ normalizes the order. For a change
of generator or lift, work in the image
$D_0=B[u'(\phi)]$ inside the order modulo
$\mathfrak m J\mathcal A$. This is a finite
$B$-module by Cayley--Hamilton. The image
of the entire inertia belongs to
$1+\mathfrak c_b D_0$, a closed subgroup
as in \S\ref{aninc9}, by generation and
continuity. Thus a new lift of Frobenius
has image congruent to $u'(\phi)$ modulo
$\mathfrak m D_0$. Its powers generate
$D_0/\mathfrak mD_0$, hence $D_0$. This
gives the chart at that lift and at any
choice of inertia generator. All local
statements about sequences used here hold
in every finite quotient by the local
calculation in \S\ref{moving9}, and hence
in these profinite quotients by closedness.

This completes one step. The compatible
homomorphisms have a continuous limit into
$U$, since the compact group $U$ is the
inverse limit of its quotients by
$U_{\mathfrak m^i\mathfrak b}$, whose
kernels have trivial intersection. The
intertwining matrices have compatible limits in
$U_{\mathfrak b}$. The chart equations
pass to the limit as well. For each marking,
polynomials of degree less than $N$ suffice
at every step by dividing by the monic
characteristic polynomial of a representative
of the value at the chosen lift. The remainders
keep coefficients in $\mathfrak c_b$, and each
stagewise condition is closed in $\mathfrak c_b^N$.
The allowed coefficient tuples are compact,
so the closed conditions at all finite steps
have a common solution. Finally each wild
group in the statement can be conjugated
by some $a_v\in H$ into the chosen group
over its place. The intertwining matrix on the latter
gives exactly \eqref{ordfrw9}. This proves
Theorem~\ref{full9}.\hfill$\square$

\section{Producing the arcs and the finite congruences}\label{farc9}

The two requirements on derivatives have
different uses. Independence on $\Delta$
is needed to select the ordinary point,
whereas derivatives on $\ker r$ are used
in Theorem~\ref{targetinc9}. We produce the
stronger joint condition before constructing
power series. Only finite extensions of
ordinary number fields enter up to the last
lifting step.

\subsection{A finite central lifting argument}

Let $K_0$ be a totally imaginary number field
and $S$ a finite set of its places containing
those over $p$ and the infinite places.

\begin{lem}\label{central9}
Let $P'\to P$ be a surjection of finite groups
with central elementary abelian $p$-kernel
$A$. Let $\rho:G_{K_0,S}\to P$ be continuous,
with a local lift to $P'$ on the absolute
local Galois group at every finite place in
$S$. Then $\rho$ has a continuous lift on
$G_{K_0}$ taking exactly the given local
values, with possible additional ramification
at a finite set of primes outside $S$.
Local maps to $G_{K_0}$ are chosen once per
place. In particular arbitrary additive
$\mathbf F_p$-characters prescribed at
these finitely many places occur as the
restrictions of a global character.
\end{lem}
\begin{proof}
The action on $A$ is trivial and its dual
is a sum of copies of $\mu_p$. There are
only finitely many dual cocycles at level
$S$, since their graphs with the cyclotomic
action have bounded order and are unramified
outside $S$, by \cite[Theorem~8.42]{MilANT}.
Each nonzero dual cohomology class is detected
by restriction to the kernel of the mod-$p$
cyclotomic character. Indeed if the restriction
is zero, the cocycle factors through a group
of order dividing $p-1$. Averaging the orbit
of zero under the affine action of this group
on $A^*$ gives a fixed point since the order
is invertible, so the cocycle is a coboundary.

For each such class choose an element of
that kernel on which a representative has
nonzero value. By \cite[Theorem~8.31]{MilANT},
applied to the finite quotient given by the
graph, choose a new prime with this geometric
Frobenius after conjugation. Use distinct
primes outside $S$. The action on $A^*$
at them is trivial. A dual class at the
enlarged level vanishing locally at the new
primes is therefore represented by a cocycle
zero on their entire local groups. It descends
to the old level since it kills the normal
closure of the new inertia. Our choices
force this class to be zero.

Lift $\rho$ as a set map by a section on
$P$ preserving the identity. Use its
multiplicative defect $f$ in $A$ and the
differences $b_v$ from the prescribed local
lifts as in the proof of Theorem~\ref{full9}.
At each new prime use any unramified lift
of the local map. It exists since the
unramified group is procyclic and a
Frobenius image can be lifted freely.
Now use the Poitou--Tate compact support
calculation from the proof of
Lemma~\ref{obstr9}, applied directly to this
Galois group, at the
enlarged finite set, with zero local
cohomology condition at $S$ and all local
cocycles at the new primes. Here the
orthogonal condition at each new prime
is exactly local vanishing by local duality.
Thus the compact support group modulo the
allowed local changes is zero. We obtain
$d z=f$ with $z|_v=b_v$ at the specified
places, since local coboundaries for the
trivial module $A$ are zero. Correcting the
lift by $-z$ gives the assertion. Take
$P=1$ and $P'=\mathbf F_p$ for the final
claim.
\end{proof}

\subsection{Removing auxiliary ramification by real towers}

Use the fields of \S\ref{fullord9} after
Proposition~\ref{realtower9}. Keep $T,T'$
as in that proposition. In this section the
real towers are split also at $p$. At each
step replace all indicated fields by the
composita with the new real base. On
ordinary Galois groups $\Delta$ means
$G_{\mathsf L_0}\cap\ker\epsilon$, the image
under the projection $\pi$ of the subgroup
$\Delta$ of \S\ref{fullord9}.

We record a simultaneous construction.
Take finitely many finite representations
of $G_{\mathsf k}$ and $G_{\mathsf E}$,
unramified over $T$. There is a further
tower of the stated kind after which all
these representations are unramified off
$p$. We can require that at every step
the joint image on $\Delta$ of all of them
and of any given $r$ on $G_{\mathsf E}$
unramified off $p$ is preserved.

To prove this, choose a finite normal extension
$U/\mathsf F$ containing $\mathsf L$ and
the fixed fields of all the finite kernels.
At the finitely many places of $\mathsf F$
over neither $T$ nor $p$ where ramification
has to be removed, namely those below the places of $\mathsf k$ and
$\mathsf E$ at which one of the given representations ramifies (with their
$\sigma$-conjugates), arrange for the new local
fields to contain the completions of $U$.
Each local extension is finite Galois and
solvable by \cite[Corollary~7.59]{MilANT}.
Refine to cyclic prime steps. For each
step prescribe the next local extension at
all descendants of the chosen place and
splitting at all the other places under
consideration, including those over $p,T$
and all real places. One may work through
one initial place at a time. At the current
real field choose an additional place over
a rational prime outside $T'$ and the
ramification of $U/\Q$ (using its normal
closure), outside all the specified places
and ramification of the current real field,
and congruent to one modulo the prime step
degree. Prescribe there the ramified cyclic
extension obtained by adjoining that root of
a uniformizer.

This uses exactly the
cyclotomic choice and the Grunwald--Wang
application in Proposition~\ref{realtower9},
with prime degrees excluding the exceptional
case \cite[Proposition~2.1 and Theorem~2.3,
pp.~6--7]{Wang}. Thus the global step exists.
Local identifications at descendants can be
chosen inductively, and all embeddings of
the final normal local extension give the
same subfield of a fixed algebraic closure.
The resulting restrictions are trivial on
the relevant decomposition groups. Elsewhere
a restriction of an unramified representation
is still unramified.

Inertia at each additional place lies in
the current $\Delta$ since the prime is away
from $p$ and $\mathsf L_0$ is unramified
there over the real field. It kills $r$ and
all the finite representations, and maps
onto the cyclic group of that step. Thus
any given element of $\Delta$ can be multiplied
by an element of this inertia to belong
to the new $\Delta$, without changing a
single matrix in the joint tuple. This proves
the simultaneous assertion and preserves
the degree and disjointness conditions on
the fixed fields as in
Proposition~\ref{realtower9}. After the
representations become unramified off $p$,
the same joint image argument works at
every subsequent allowed step, since the
original $T'$ already contains the primes
ramified in $M_0 k'$.

\subsection{Independent polarized finite representations}

Let $r:G_{\mathsf E}\to\GL_N(\mathcal O)$
be a continuous lift of the identity
unramified away from $p$, with full span
over the coefficient field on $\Delta$.
Take $h\ge1$ with
$p^h M_N(\mathcal O)\subseteq
\sum_{g\in\Delta}\mathcal O\,r(g)$. Fix
any $j\ge7h+1$ and a positive integer $s$.
We use that $p$ is odd and $p\nmid N$, as
holds in the setting of Theorem~\ref{bothends9}.
We will first produce, after further real
steps, representations
\begin{equation}\label{jetpolar9}
    \bar y_i:G_{\mathsf k}\longrightarrow
      \mathrm{SL}_N(\mathbf F_p[t]/t^{j+1})
                         \qquad(1\le i\le s)
\end{equation}
congruent to one modulo $t$, polarized as
in \eqref{polarann9}, trivial on the
decomposition groups at all places of
$\mathsf k$ over $p$ (hence on their normal
closure) and unramified off $p$. The required
joint condition is
\begin{equation}\label{jointder9}
 \{([t]\bar y_i(g))_{i=1}^s:
          g\in\Delta,\ r(g)=1\}
          =\mathfrak{sl}_N(\mathbf F_p)^s .
\end{equation}

Choose a basis of $\mathfrak{sl}_N(\mathbf F_p)$.
For every pair $(i,X)$ of an index and a
basis element, take a distinct rational
prime outside $p,T$ splitting completely
in the normal closure of $\mathsf L$,
by \cite[Theorem~8.31]{MilANT}. Select
one $\mathsf k$-place above it. Its residue
cardinality is one modulo $p$ and the
completion contains $\mu_p$. It therefore
has an additive $\mathbf F_p$-character
nonzero on inertia, from adjoining a
$p$-th root of a uniformizer. Normalize the
value at one inertia element to be one.
Apply Lemma~\ref{central9} to obtain a
global character $\chi_{iX}$ with this
restriction, trivial at every other place
of $\mathsf k$ over all the selected primes
and at every place over $p,T$. Put
\[
        A_i(g)=\sum_X
                \big(\chi_{iX}(g)X-
                           \chi_{iX}(\sigma g) X^t\big).
\]
Then $A_i$ is additive, trace zero and
$A_i(\sigma g)=-A_i(g)^t$. All the
conjugate places of the selected places
under complex conjugation are different
from the selected ones, by splitting.
At the chosen inertia element for $(i,X)$
the tuple has value $X$ in position $i$
and zero elsewhere. This element belongs
to $\Delta\cap\ker r$ by splitting in
$\mathsf L$ and unramifiedness of $r$ and
$\epsilon$ there. Products of powers give
all tuples simultaneously. The maps
$1+t A_i$ modulo $t^2$ thus have
\eqref{jointder9} and are trivial over $p,T$.
Apply the preceding real tower construction
to remove their ramification off $p$
and preserve the joint image.

At a stage modulo $t^m$, $2\le m\le j$,
lift to precision $t^{m+1}$ in the
residual-identity subgroup of $\GL_N$.
Its kernel $1+t^m M_N(\mathbf F_p)$ is
central and elementary abelian. Use
Lemma~\ref{central9}, prescribing the
identity at all places over $p$ and any
unramified lifts at all places over $T$.
An unramified lift exists by lifting the
Frobenius matrix. If $z$ is a resulting
lift, then $\check z(g)=z(\sigma g)^{-t}$
is another lift with the same triviality
at $p$ and unramifiedness over $T$. Replace
$z$ by the midpoint of these two lifts,
multiplying $z$ by half of their difference
in the central kernel, as in
Theorem~\ref{full9}. This gives polarization.
Now multiply by the inverse $N$-th root
of the determinant in $1+t^m\mathbf F_p$.
The root exists by division by $N$ in
the additive kernel, is multiplicative
and respects inversion under $\sigma$.
Thus the result is special linear and
still polarized. Use one further tower
for all the lifts to remove any extra
ramification, preserving the joint image
with $r$. The previous derivatives and
the full span of $r$ with the same $h$
are retained. This proves \eqref{jetpolar9}
and \eqref{jointder9} by finite induction.
All these representations now pull back
to the corresponding ambient groups of
\S\ref{fullord9} by the projection to
ordinary Galois groups.

\subsection{Lifting the finite congruence}

We construct simultaneously for each $i$
the representation and intertwining matrices required in
Theorem~\ref{targetinc9}. Work again on the
ordinary groups, restricting $\bar y_i$
to $G_{\mathsf E}$. In the finite ring
$B_j=\mathcal O[t]/(p^j,t^j)$ set
$\mathfrak m=(\pi,t)$ and $I=(\pi t)$.
There is an isomorphism
\begin{equation}\label{pairfinite9}
             B_j/I\simeq
          (\mathcal O/p^j)\times_k k[t]/t^j
\end{equation}
by the constant coefficient and reduction
modulo $\pi$. Indeed after choosing the
constant coefficient, the remaining
coefficients are taken modulo $\pi$.
Use the pair $(r\bmod p^j,\bar y_i\bmod t^j)$,
with residue inclusion into $k$. Their
common residual value is the identity,
and this gives a representation unramified
off $p$ with the specified intertwining relations
at $p$ using identity intertwining matrices, since
$\bar y_i$ is locally trivial there.

Lift through the successive quotients by
$\mathfrak m^a I$, starting at $a=0$.
At each step the residual-identity matrix
groups surject, since one may lift the
entries of the difference from the identity.
The kernel is the additive group of
$M_N(\mathfrak m^a I/\mathfrak m^{a+1}I)$,
central since multiplication by $\mathfrak m$
kills it. For each place over $p$ lift the
current intertwining matrix to a matrix $J_v\equiv1\bmod t$.
This is possible by lifting its difference
from one in the ideal $(t)$. Prescribe the
local lift $J_v r|_v J_v^{-1}$, and over
$T$ prescribe unramified lifts. Apply
Lemma~\ref{central9} and pass to further
real steps removing all new ramification.

The local intertwining equations persist at every
descendant. Indeed for the conjugate of
a decomposition group by $g\in G_{\mathsf E}$
replace $J_v$ by
\[
                         x(g)J_v r(g)^{-1},
\]
where $x$ is the current lift. The intertwining matrix
identity follows by multiplication, and
the new intertwining matrix is still one modulo $t$ by
\eqref{pairfinite9}. Now restrict to the
new decomposition group. This applies to
all choices of embeddings. The ring $B_j$
is Artinian, so the construction ends after
finitely many steps. It gives $x_{i,j}$ and
the prescribed intertwining matrices for every $i$, with
$x_{i,j}$ unramified off $p$ on the final field.
The joint image property and all the
constructed equations persist at any
subsequent real steps of the stated kind.
By Lemma~\ref{fintest9} the representations
$x_{i,j}$ and $r$ on the final field give maps
on the group at empty moving level.
For $r$ use its finite congruence quotients
and pass to the inverse limit.

\subsection{Exact arcs and a common level}

After the field changes above (the towers for
\eqref{jetpolar9} and \eqref{pairfinite9}, and
any additional real steps permitted in
Theorem~\ref{bothends9}) choose a level
at which Theorem~\ref{full9} applies. No real
step follows this choice. Lift
each $\bar y_i$ on $H$ coefficient by
coefficient to a matrix function $x$ over
$B=\mathbf F_p[[t]]$ by taking representatives
of degree at most $j$. Use in
Theorem~\ref{full9} the constant representation
$1$, the order and ideals
\begin{equation}\label{jetord9}
       \mathcal A=B1+tM_N(B),\qquad
          \mathfrak b=\mathfrak c_a=t^j B
          \quad(\text{every marking }a) .
\end{equation}
This order is a transpose-stable algebra
with at most $N^2+1\le2N^2$ module generators.
The function is one on all wild groups and
on all inertia away from $p$. Thus at the
moving places we may use the zero polynomial.
All multiplicative and polarization errors
are in $t^{j+1}M_N(B)\subseteq t^j\mathcal A$.
They give the required left congruences since
$t^{j+1}M_N(B)$ is preserved by multiplication
by the inverse matrices. The order reduction
admits the vector space description
\[
 \mathcal A/t\mathcal A
   \simeq\mathbf F_p\,1\ \oplus\
                 (M_N(\mathbf F_p)/\mathbf F_p\,1)
\]
by constant and linear coefficients. It is
spanned by the $x(g)$ for $g\in\Delta$ by
\eqref{jointder9}, using $x(1)=1$ and
$p\nmid N$. Hence they span $\mathcal A$,
as required by \eqref{orderreq9}.

Theorem~\ref{full9} gives a polarized
representation $z_i$ agreeing with
$\bar y_i$ modulo $t^j$ by \eqref{jetord9}.
It is trivial on the wild groups by the
intertwining equation with the identity,
and satisfies all chart conditions with
coefficients in $(t^j)$. Thus $z_i$ is trivial
on $\mathcal J$ and on all $H$-conjugates of
the decomposition groups at the places of
$\mathsf k$ over $p$, as Theorem~\ref{arcsel9}
requires. Put
\[
             y_i=(\det z_i)^{-1/N}z_i .
\]
The unique principal root exists as in the
proof of Theorem~\ref{targetinc9}. The
multiplier is one modulo $t^j$, respects
polarization, and preserves the chart
coefficient ideals by the affine substitution
used in that proof.

Thus $y_i$ is special
linear and still agrees modulo $t^j$ with
$\bar y_i$. For a trivial inertia matrix
one may always take the zero polynomial.
The condition of triviality is constant
on each class of markings, by generation
of the inertia image, conjugation and
polarization. Restriction to $K$ gives an
arc on $\Gamma_Q$ for $\mathsf E$. Its
finite congruence with $x_{i,j}$ follows from
\eqref{pairfinite9}. The equalities on the
ordinary derivatives give \eqref{jointder9}
on $\Delta$ for the exact $y_i$ as $j\ge2$.
Indeed the projection of $\Delta$ in the
ambient group onto the ordinary cyclotomic
kernel in $G_{\mathsf L_0}$ is surjective.
The image of $\Delta$ in $\Gamma_Q$ lies
in $H_Q$, so both \eqref{apart9} and
\eqref{derys9} hold.

We summarize the quantifiers in a form
useful for the automorphic application.

\begin{lem}\label{allowedenl9}
The finite enlargements in Theorems~\ref{targetinc9} and
\ref{arjac9} may be taken inside any collection of allowed
places as in \S\ref{fullord9}, and they persist at every larger
allowed level.
\end{lem}
\begin{proof}
Every new place in their proofs is introduced by one of two means: by
Theorem~\ref{uniform9}, in Lemma~\ref{newtstep9} (once for
each of the two applications in the proof of
Theorem~\ref{targetinc9}) and at the start of the proof of
Theorem~\ref{arjac9}; or by the choice of $W$ in
\eqref{detect9} with $Q_0'=\varnothing$, through
Corollary~\ref{detinf9} in the proof of Theorem~\ref{arjac9}.
The later uses of Theorem~\ref{uniform9}, in the iteration of
Lemma~\ref{newtstep9} and for the finite reductions of $D_g$
in Theorem~\ref{arjac9}, are at the level already fixed.
Lemma~\ref{obstr9} and Proposition~\ref{splitdet9} add no
places and use only \eqref{deepq9}, which allowed places satisfy.
Theorem~\ref{uniform9} requires only that the actual Frobenius
images of the new places form a dense subset of $H_Q$ up to
conjugation, and \eqref{detect9} requires only one new place
meeting each of finitely many nonzero additive characters on
$H_\varnothing$. In both cases the new Frobenius elements need
not be prescribed exactly. Both requirements follow from the
stated property of the collection, since $\Delta$ maps onto
$H_Q$, Frobenius elements at allowed places lie in $\Delta$,
and previously used primes may be avoided; this is the density
calculation at the beginning of \S\ref{fullord9}. The places
over the same place of $\mathsf F$ that are adjoined together
are permitted by the last sentence of Theorem~\ref{uniform9}
and by the freedom of extra indices in $W$. Persistence at
every larger allowed level holds because
Theorem~\ref{uniform9} and \eqref{detect9} persist under
further enlargement, and in Theorem~\ref{targetinc9} the
solution is inflated with zero polynomials.
\end{proof}

\begin{thm}\label{bothends9}
Here $p\nmid N$ automatically, since $N$ is a prime larger than $p$,
as Theorems~\ref{arcsel9} and \ref{arjac9} require.
Use the fields of Proposition~\ref{realtower9}
as in \S\ref{fullord9}, and put
$r=R|_{G_{JF_*}}$. After a further finite
real tower split over $p,T$ with the same
ramification requirements (cyclic prime steps,
each ramified at a place above a prime outside
$T'$), the following
conclusion holds. One may first make any
additional real steps of this kind and
then choose any collection of allowed
places as in \S\ref{fullord9}. There is
a finite level such that at this and
every larger allowed level one has the
following properties.
\begin{enumerate}
\item There are $N^2$ independent polarized
arcs on $H$ whose restrictions to $K$
induce residual arcs on $\Gamma_Q$, with
the properties in Theorem~\ref{arcsel9}.
The second endpoint $Q_1$ is incident to
every one of the induced arcs.
\item At each of the induced arcs the
derivative hypothesis of
Theorem~\ref{propagate9} holds for every
$L,c$ occurring there.
\item For any point $Q_0$ from a polarized
lift of the identity on $H=G_{\mathsf k}^*$,
with equality on $K$ in the chosen lattice as
in Theorem~\ref{arcsel9}, with the span,
chart and minimal polynomial conditions of
that theorem, at least one of the induced
arcs gives incidence at both points.
\end{enumerate}
\end{thm}
\begin{proof}
The restriction of $R$ to $\mathsf E=JF_*$
admits the required lattice because
$k'\subseteq J$ and Theorem~\ref{eligible9}
gives the identity reduction there. It is
unramified off $p$ and the full span and
cyclotomic conditions follow from
Proposition~\ref{realtower9}. They give
also \eqref{witness9} since $\mathsf E$
contains $\mu_p$ and the local inertia
already has image $1+p\Z_p$. Indeed $MF_*/F_*$
splits completely above $p$ by
Proposition~\ref{realtower9}(1) and $J\subseteq M$,
so $\mathsf E_v=F_{*,v}$, whose inertia has
cyclotomic image $1+p\Z_p$. Use the
construction of this section with $s=N^2$.
Choose the first level for
Theorem~\ref{full9} after the field changes
listed before \eqref{jetord9}, and construct the exact
arcs there. Fix those arcs and enlarge
the level finitely for
Theorems~\ref{targetinc9} and \ref{arjac9}
for all of them, inside the allowed collection
by Lemma~\ref{allowedenl9}. This proves the first
two assertions, including their persistence.
Indeed at larger levels $\mathcal J$ shrinks.
Inertia at new places lay in the old
$\mathcal J$, so the $y_i$ are trivial there,
with zero polynomials. The set $\Delta$ does not
depend on the level, and Theorems~\ref{full9},
\ref{targetinc9} and \ref{arjac9} hold at every
larger level.
Theorem~\ref{full9} still applies at the
enlarged level. Apply Theorem~\ref{arcsel9}
there for each $Q_0$ satisfying the
hypotheses at this level. The index selected
may depend on both the level and $Q_0$.
\end{proof}

In this argument $r$ only has to reduce
to the identity after passage to $\mathsf E$.
The polarized points used in the order
argument reduce to the identity already
over $\mathsf k$. This distinction is
important for applying the result to $R$.
The arc construction does not require a
prior choice of an ordinary point at
the final level. It places no condition of automorphic
occurrence on the intermediate finite
representations.

\subsection{What is still needed at the final level}\label{critgap9}

Here is the resulting reduction in terms of
two assertions, one about support at a
specified ordinary point, and one about
local continuation. In particular it is
unnecessary to assume automorphy of the
target in the construction of the arithmetic
levels.

\begin{cor}\label{lastred9}
In Theorem~\ref{potential9} take $w$ as in \eqref{angularshift} with in addition $p\mid w$. Since $p$ is odd, $2p(p^2-1)\mid w$; use this $w$ as the fixed weight of \S\ref{propx9}.
For each counted cusp under consideration,
each $J$ in \eqref{matchlist9} and each
choice of finite sets required in
Corollary~\ref{matchweak9}, use the real
towers of Theorem~\ref{bothends9}, allowing
the additional real steps indicated there.
It suffices for the match in that corollary
that there be a collection of allowed places
and a level at least as large as the one
in Theorem~\ref{bothends9} satisfying the
following assertions.
\begin{enumerate}
\item There is a point $Q_0$ as in part~3
of Theorem~\ref{bothends9} with the triangular
local tuple required in condition~1 of
Theorem~\ref{propagate9}. For some collection
of starting families through its distinguished
tuple, the support condition \eqref{seedprop9}
holds. One may instead verify the hypotheses
on Artin points of Corollary~\ref{seedjets9},
with the same selected indices, including the
constant indices, and the same stage data as
in the support condition \eqref{seedprop9} above (the complexes and choices
of indices of \S\ref{propx9} at this level).
\item The distinguished tuple required for
$R$ is reached by the rules in
\S\ref{propx9} from that same collection of
starting families, with the same copying
map and field identifications.
\end{enumerate}
Use the complexes and choices of indices
of \S\ref{propx9} at this level. Cofinal
availability of levels with these properties
among the allowed levels suffices.
\end{cor}
\begin{proof}
Take $Q_1$ from $R$. Proposition~\ref{realtower9}
gives the triangular flags at ordinary places
and identifies the distinguished representations
and their duals with restrictions of the same
local representation. In choosing triangular
coordinates over a finite coefficient field,
intersect the flag with a lattice with identity
reduction. These intersections are saturated,
so an adapted integral basis exists by elementary
divisors. The triangular matrices still have
identity reduction. The inertia exponents
are those of Theorem~\ref{eligible9}. At
a constant place outside $p$ the characteristic
polynomials are exactly \eqref{chainpoly9}
by the definition of $Q_1$ and geometric
Frobenius. Thus condition~2 of
Theorem~\ref{propagate9} holds. Theorem~\ref{bothends9}
supplies common incidence and condition~3.
The two assertions now give the rest of
the hypotheses of Theorem~\ref{propagate9}.
This gives a match on the final field.
There are only finitely many fields and
arcs in each such application and the level
requirements proved here persist under
enlargement, so cofinal availability suffices.
\end{proof}

This reduction still requires the same
positive fraction of the original cusps
simultaneously for all the fields in
\eqref{matchlist9}. It does not infer
the starting support assertion from the
existence of the arcs, or local continuation
from the slope inequality alone.

\paperpart{The support question}\label{part:support}
\section{Counting the independent relative equations}\label{gwsect9}

We give a numerical refinement of
Theorem~\ref{arjac9}. Even if a Frobenius
matrix has repeated eigenvalues on the
residual arc, one has to count all coefficients
of its inertia polynomial. The framed local
conditions at $p$ also affect the dimension.
Keeping these variables gives a rank formula
without any hypothesis about the ordinary
Hecke spectrum.

\subsection{A finite cohomology calculation}

For a number field $E$, let $S$ contain all
places over $p$ and the infinite places,
with $S$ finite. For a finite abelian
$p$-group $M$ with continuous action of
$G_{E,S}$ write
\[
  h^i(M)=|H^i(G_{E,S},M)|,\qquad
  h^i_v(M)=|H^i(G_{E_v},M)|.
\]
Take an additive subgroup
$L_v\subseteq H^1(G_{E_v},M)$ for each
finite $v\in S$, let $L=\prod_v L_v$ and
\[
  \operatorname{Sel}_L(M)=\{c\in H^1(G_{E,S},M):
        c|_v\in L_v\text{ for all finite }v\in S\}.
\]
Use the local Tate pairings to define
$L^\perp$ for $M^*$. For odd $p$ one has
\begin{equation}\label{gwfin9}
 \frac{|\operatorname{Sel}_L(M)|}
      {|\operatorname{Sel}_{L^\perp}(M^*)|}
   = \frac{h^0(M)}{h^0(M^*)}
      \prod_{\substack{v\in S\\ v\text{ finite}}}
                       \frac{|L_v|}{h^0_v(M)}
      \prod_{v\mid\infty}\frac{1}{h^0_v(M)} .
\end{equation}
Here $h^0_v$ also at infinity denotes the
ordinary order of the invariants.

We recall the calculation to fix the
archimedean factor. For an ordinary finite
set $S$, the images in the direct sums of
local $H^1$ of the two global $H^1$ groups
are exact annihilators by
\cite[Chapter I, Theorem~4.10(a),(b),
pp.~56--57]{MilADT9}. Its hypotheses hold
since the order of $M$ is a unit in the ring
of $S$-integers. Archimedean groups have
zero $H^1$ and zero modified local groups
since $p$ is odd. Let $A$ be the first image
and
\[
   B=\prod_{v\in S,\ v\text{ finite}}H^1(G_{E_v},M).
\]
Write $k_1,k_1^*$ for the
orders of the kernels of the two global
restriction maps in degree one. The left
side of \eqref{gwfin9} is
\[
  \frac{k_1 |A\cap L|}{k_1^* |B|/|A+L|}
             =\frac{h^1(M)|L|}{k_1^* |B|}.
\]
By the same theorem the kernel of localization
in degree two has order $k_1^*$ and the
cokernel has order $h^0(M^*)$. Thus
\[
      h^2(M)= k_1^*\,
          \frac{\prod_{v\in S,\ v\text{ finite}}
                          h^2_v(M)}{h^0(M^*)}.
\]

Use \cite[Chapter I, Theorem~2.8, p.~31,
and Theorem~5.1, pp.~66--67]{MilADT9} for the
local and global Euler characteristics.
All the local fields have characteristic
zero. At finite $v$ the quotient
$h^0_v(M)h^2_v(M)/h^1_v(M)$ equals
$|M|^{-[E_v:\Q_p]}$ over $p$, and one
elsewhere. Globally
\[
       h^0(M)h^2(M)/h^1(M)
          =|M|^{-[E:\Q]}\prod_{v\mid\infty}h^0_v(M)
\]
since the complex absolute values in the
product formula are squared. The powers
of $|M|$ cancel, giving \eqref{gwfin9}.
For totally imaginary $E$ with
$d=[E:\Q]/2$ the factor at infinity
is $|M|^{-d}$.

\subsection{Rank at the residual arc}

Use \eqref{presg9} and take generators
$f_1,\ldots,f_l$ of $I$. Define the relative
linearized dimension at an arc map $g$ by
\begin{equation}\label{tand9}
     m-\operatorname{rank}_{\operatorname{Frac}(D_g)}
              \left(g(\partial f_i/\partial X_j)\right)_{i,j}.
\end{equation}
The notation $g$ here includes the projection
from $P$. This dimension counts the infinitesimal
changes of the global matrices, intertwining matrices and
polynomials with the local $c_v$ fixed. It
is a rank of the linearized system, and
does not by definition give the dimension
of the ring localized at $\ker g$.

\begin{thm}\label{relrank9}
Under the hypotheses and with the finite
enlargement of Theorem~\ref{arjac9}, for
every such $g$ the relative linearized
dimension is
\begin{equation}\label{ranknum9}
                  (1-d)N^2+Nq,\qquad
            d=[E:\Q]/2,\qquad q=|Q| .
\end{equation}
Here $q$ counts all moving places of $E$ at
the final level. The assertion is compatible
with any further enlargement with the arc
inflated and the additional arc polynomials
zero.
\end{thm}
\begin{proof}
Compute the rank over
$\ol{\mathbf F}_p((t))$ by the inclusion
of $D_g$ in the power series ring. For each
$j\ge1$ reduce $g$ modulo $t^j$. Its image
lies in $B_j=k_j[t]/t^j$ for a finite field
$k_j$ since it uses only the residue field
of $L$ and the finitely many images of the
variables. Write $M=M_N(B_j)$ with action
by conjugation through $y$ reduced at that
precision. The set $\mathcal F_j$ of
solutions lifting the reduction of $g$
to $B_j[\varepsilon]/(\varepsilon^2)$
with the same constant map on $L$ identifies
with the kernel over $B_j$ of the displayed
Jacobian matrix. Indeed a change of the
variables is specified by its $\varepsilon$
coefficients, and the equations on these
coefficients are given by the indicated
partial derivatives, by expansion. The
representing property of \eqref{presg9}
identifies these with first-order changes
of the solutions themselves.

The change of global matrices has the form
$(1+\varepsilon z(g'))y(g')$ for a cocycle
$z$ with coefficients $M$. At a wild place
the change of basis is arbitrary left
multiplication by $1+\varepsilon A$.
The local equation then requires $z|_v$
to be a coboundary, with $h^0_v(M)$ choices
of change of basis when it is. At each moving
place $a$ there is a linear map
\[
       \lambda_a:M\oplus B_j^N\longrightarrow
                                  Z^1(\Z_p^2,M).
\]
Use the first variable to vary the Frobenius
matrix by left multiplication as above and
the others to vary the polynomial coefficients.
Set the inertia matrix by the polynomial
equation. It commutes with the varied
Frobenius, and both matrices are congruent
to one modulo the maximal ideal of the
dual number ring, so they give a continuous
homomorphism from $\Z_p^2$. The change is
a cocycle and is linear in the variations
by square-zero multiplication. Its image
contains all coboundaries, by simultaneous
conjugation of the matrices. Denote its
image in cohomology by $L_a$. Thus
\begin{equation}\label{lamrank9}
         |L_a|\cdot|\ker\lambda_a|=
                            |B_j|^N h^0_a(M).
\end{equation}
Indeed the cocycle image has size
$|L_a||M|/h^0_a(M)$.
For a fixed global cocycle whose local
class belongs to $L_a$ there are
$|\ker\lambda_a|$ possible sets of these
parameters. The Frobenius change among
them is already determined by the cocycle.

Apply \eqref{gwfin9} at ordinary indices
with zero condition at $p$ and the conditions
$L_a$ at the moving places. Every comparison of finite groups below
is made for one $j$ at a time. The sets of
indices may depend on $j$. We use local
duality at the individual indices, without
needing an identification of pairings
between indices.
For fixed $j$, the action on $M$ and all
the original matrices at this precision
are given at the ordinary indices by
Lemma~\ref{fintest9}. At $p$ the original
restrictions agree eventually and for
moving places use \eqref{localflat9} at
a precision sufficient for the finite
groups of matrices over the dual numbers
and cocycles in $M$. Thus the same local
linear systems work eventually. Global
cocycles correspond at this precision by
taking homomorphisms to the semidirect
product of $M$ by the finite action group.
This holds with the given action projection,
by equality of simultaneous images. Hence
the number of changes satisfying the local
conditions is eventually $|\mathcal F_j|$.
Explicitly the finitely many distinct global
cocycles on $\Gamma_Q$ have eventually
distinct representatives. Any additional
ones on a member of the filter would give
a new cocycle by the same finite comparison.
The local parameters range over fixed finite
sets and their equations are detected in
the finite tables.

Multiply the count of global classes by
$|M|/h^0(M)$ to count cocycles, by the
wild intertwining matrix factors and by the numbers of
polynomial choices in \eqref{lamrank9}.
Thus at these ordinary indices
\begin{equation}\label{tjcount9}
       |\mathcal F_j|=
        |B_j|^{(1-d)N^2+Nq}
        \frac{|\operatorname{Sel}_{L^\perp}(M^*)|}
                             {h^0(M^*)}.
\end{equation}
We estimate the last ratio on a member of
the filter at each $j$. All constants in
the estimates will be independent of $j$
and $k_j$.

Use the scalar and trace-zero splitting
since $p\nmid N$. The dual of the scalar
part is a trivial module of order $|B_j|$
because $E$ contains $\mu_p$ and $M$ is
killed by $p$. At moving places all scalar
cocycles belong to the image of $\lambda_a$.
Indeed if $F$ is the Frobenius matrix and
$1+P(F-1)$ the inertia matrix, multiplying
these by $1+\varepsilon u$ and $1+\varepsilon v$
respectively is realized by replacing $P$ by
\[
 (1+\varepsilon v)
    \big(1+P((1-\varepsilon u)(1+Z)-1)\big)-1 .
\]
The degree bound is unchanged. This realizes
every scalar cocycle since the scalar action
is trivial. Thus the scalar projection of
every dual class counted in \eqref{tjcount9}
vanishes at the moving places by local
duality. It descends to the level with
no moving places, and is a multiple of
$\sigma$ in each additive coordinate by
\eqref{detect9} for $Q'_0=\varnothing$.
This detection holds at ordinary indices
eventually since the set of scalar
$\mathbf F_p$-characters at empty moving
level is fixed and finite. Conversely
$\sigma$ itself vanishes there eventually
by \eqref{deepq9} and is nonzero globally.
These scalar classes therefore account for
exactly $|B_j|$ choices and belong separately
to the dual Selmer group. The same factor
occurs in $h^0(M^*)$.

For the trace-zero part use the conditions at
the new places in Theorem~\ref{arjac9}.
At such a place the polynomial reduces to
zero on the entire arc by \eqref{arcmap9}.
Thus the local tangent space contains
all unramified changes with arbitrary
trace-zero Frobenius variation and all
inertia variations $\operatorname{pr}(r y(\phi_a))$
for $r\in B_j$, with no change at Frobenius.
The latter use exactly the polynomial in
\eqref{tamefix9}. A perpendicular cocycle
therefore satisfies \eqref{dualtest9} by
the cup calculation in Lemma~\ref{obstr9}.
All global dual classes satisfying those
conditions are killed by $t^3$ on the trace-zero
part by the proof of Theorem~\ref{uniform9}.
The same holds eventually on the ordinary
groups at each $j$, since a sequence of
counterexamples transfers by finite graphs
as in Lemma~\ref{obstr9}.

To bound the number of classes this allows,
take $D$ topological generators of $\Gamma_Q$.
Evaluation on them embeds the trace-zero
dual cocycles into at most $D N^2$ copies
of the additive dual of $B_j$, as a
$B_j$-module. That dual is free of rank
one over $B_j$. Pair by multiplication
followed by a nonzero $\mathbf F_p$-linear
functional on the coefficient of $t^{j-1}$.
For a nonzero argument use its lowest
nonzero term to see nondegeneracy. Any
submodule of $B_j^l$ is generated by at
most $l$ elements, by projecting on one
coordinate at a time and using principality
of the ideals. The same bound thus holds
for any subquotient. A subquotient killed
by $t^3$ has order at most $|k_j|^{3l}$.
These bounds apply eventually at ordinary
indices by the same finite comparison,
including coboundaries. Finally, a
trace-zero dual invariant commutes, in the
trace pairing, with $y(H_{Q'})$ inflated
to the enlarged level. It is killed by $t$
by \eqref{spanlift9} and the matrix unit
argument of Theorem~\ref{uniform9}.
Consequently the numerator and denominator
in \eqref{tjcount9} have logarithms to base
$|k_j|$ equal to $j+O(1)$.

Taking logarithms in \eqref{tjcount9} now
gives
\[
        \dim_{k_j}\mathcal F_j=
                 j\big((1-d)N^2+Nq\big)+O(1).
\]
On the other hand extend scalars in the
linear equations to $\ol{\mathbf F}_p$,
which preserves this dimension. Diagonalize
the original Jacobian over
$\ol{\mathbf F}_p[[t]]$ by choosing an
entry of smallest valuation, clearing its
row and column using divisibility, and
repeating. Each nonzero diagonal entry of
valuation $v$ contributes $\min(v,j)$
to the kernel dimension modulo $t^j$,
and each free column contributes $j$.
Division by $j$ and passage to the limit
prove \eqref{ranknum9}.
\end{proof}

The calculation also counts the independent
equations at the arc prime. In the notation
of Lemma~\ref{jacreg9}, a basis of
$I_{\mathfrak a}/\mathfrak a I_{\mathfrak a}$
can be chosen from the $f_i$. Its gradients
are independent over $\operatorname{Frac}(D_g)$
by \eqref{testder9}. Indeed an $L$-derivation
$P\to D_g$ carries the $n$-th power of
the maximal ideal into the $(n-1)$-st
power of that of $D_g$ by Leibniz, so is
continuous. Its value on any series is
the sum of the formal partial derivatives
times its values on the variables. Apply
the dual basis construction in the proof
of Lemma~\ref{jacreg9}. The remaining rows
are linear combinations by differentiation
of the relations in $P_{\mathfrak a}$.
Thus the number of these independent equations
is $m-(1-d)N^2-Nq$. No assertion about a
Hecke component follows from this count.

\section{Crystalline components with a prescribed Frobenius polynomial}\label{localcomp9}

We turn to the local question in
Corollary~\ref{lastred9}. There are two
different uses of families. One changes
the weight and the position of a flag.
The other works at a single weight and
has to reach the strict inequality
\eqref{pathineq9}. We treat part of the
latter problem here.

\smallskip
\noindent\textbf{Hypothesis $(\mathrm{DF})$.} The following results of
Dieulefait and Freitas \cite{DFpc9} hold as stated there: Theorems~1.2
and~3.1, Propositions~2.3, 3.3, 4.3, 4.6, 5.4 and~6.1, and
Lemmas~3.2, 3.6, 4.1, 4.2, 4.4, 5.1--5.3, 5.6, 5.7, 5.10, 5.11, 6.2
and~6.3. The constructions of their \S2.1, the rings of their (4.1)
and the constructions of their \S\S5.3--6.2 have the properties
stated there. Where we use a proof rather than a statement, namely
for Theorem~3.1, Propositions~2.3, 3.3 and~4.6, Lemma~4.2 and the
argument before Lemma~3.6, the hypothesis includes the assertions
established in that proof.
\smallskip

Dieulefait and Freitas \cite{DFpc9} state these in a preprint. We do not regard them as established. Every result of
this paper that uses them, directly or through other results, assumes
Hypothesis~$(\mathrm{DF})$. In particular Theorem~\ref{localgo9} and
Corollary~\ref{lastlocal9} assume it. The references below to
\cite[\S2.4]{DFpc9} and \cite[Lemma~3.5]{DFpc9} are comparisons only.
The proof of Proposition~\ref{companion9} is complete without them,
and Lemma~3.5 of \cite{DFpc9} is not used.

At the distinguished place put
\[
   K_0=\Q_{p^2},\qquad
   l=N-1,\qquad H_i=\kappa(b-i)
                      \quad (0\le i\le l,\ N=2b+1).
\]
In this section $K_0$ is the fixed unramified
quadratic field, even when the local base
field has a larger unramified part. Assume
$\kappa>0$ and $w\ge0$ are integers. The
two ordered lists of Hodge--Tate numbers
are
\begin{equation}\label{loclists9}
    (-H_0-w,-H_1,\ldots,-H_l),\qquad
    (-H_0,-H_1,\ldots,-H_l).
\end{equation}
Use the first at the identity on $K_0$,
and pull them back by restriction of embeddings
over any larger field. These are the weights
in the orientation before
Proposition~\ref{realtower9}. We use the
covariant crystalline module as in
\S\ref{centerrec9}. For $1\le d\le N$ put
\[
        P_d=w+2\sum_{i<d}H_i=w+\kappa d(N-d),
                   \qquad P_0=0 .
\]
The averaged Hodge ordinate at $d$ is
$-P_d/2$. For a local field $K$ containing
$K_0$, write $f_K$ for its absolute residue
degree and let $\alpha_1,\ldots,\alpha_N$ be
the eigenvalues of $\varphi^{f_K}$ on one
component, ordered by nondecreasing
valuation. A contact at an interior rank
$d$ means
\[
   f_K^{-1}\textstyle\sum_{i\le d}v_p(\alpha_i)=-P_d/2 .
\]
In particular \eqref{nocontact9}
excludes all contacts.

\subsection{A cyclic filtered module}

The following version of the realization
of Newton polygons allows a specified
polynomial, including its multiple roots.
Compare the transverse flag for a diagonal
matrix in \cite[\S2.4, pp.~7--8]{DFpc9}.
Here polynomial divisors give all the
subobjects simultaneously.

\begin{prop}\label{companion9}
Let $E$ be any finite coefficient extension
of $K_0$. Take $a_d\in E$ with
$|a_d|_p<1$ for $1\le d<N$, $|a_N|_p=1$.
There is an $E$-linear crystalline
representation of $G_{K_0}$ with the two
lists \eqref{loclists9} and with matrix
for $\varphi^2$ conjugate to multiplication
by $X$ on $E[X]/F_a$, where
\begin{equation}\label{compol9}
              F_a(X)=X^N-\sum_{d=1}^N
                                  a_d p^{-P_d}X^{N-d}.
\end{equation}
If $\beta_1,\ldots,\beta_N$ are its roots
with multiplicities, the restriction to
any finite $K/K_0$ has crystalline roots
$\beta_i^{\,f_K/2}$ and no contacts.
\end{prop}
\begin{proof}
Sort the roots by nondecreasing valuation
and write $s_d=\sum_{i\le d}v_p(\beta_i)$.
One has $s_0=0$, $s_N=-w$, and
\[
                         s_d>-P_d\qquad(0<d<N).
\]
Indeed if $v_p(\beta_d)<v_p(\beta_{d+1})$
the summand of smallest valuation in the
elementary symmetric function of degree
$d$ is unique. Its valuation is then that
of the coefficient in \eqref{compol9},
which is strictly greater than $-P_d$.
Between successive breakpoints the sequence
$s_d$ is linear. The sequence $-P_d$ is
strictly convex, since its successive
differences increase by $2\kappa$ with
an additional $w$ in the first increase.
This proves the remaining inequalities
by interpolation.

Let $V=E[X]/F_a$. In the two components of
$K_0\otimes_{\Q_p} E=E\times E$ use $V,V$
and interchange them by semilinear Frobenius
with transitions the identity and multiplication
by $X$. Both are invertible. Use zero
monodromy. At each embedding let
$\mathrm{Fil}^m=U_r$, where $r$ is the number
of weights $\ge m$ at that embedding and
\[
   U_r=\{g\bmod F_a:\ g\in E[X],\ \deg g<r\}.
\]

A Frobenius-stable subobject with coefficients
has the same subspace in the two components,
stable by $X$. It is an ideal generated by
a monic divisor $D$ of $F_a$, of degree
$N-d$ if the subspace has dimension $d$.
Indeed take its inverse image in $E[X]$.
In degrees below $N$ its representatives
are exactly the multiples $Dg$ with
$\deg g<d$, including zero. Hence
\[
                   \dim_E(U_r\cap(D))=
                                  \max(0,r+d-N).
\]
This says that its induced filtration has
the $d$ lowest weights at each embedding. Thus
$t_H=-P_d/2$ while $t_N\ge s_d/2$, with
equality of $t_H,t_N$ for the whole module.
No splitting or separability of $F_a$ over
$E$ is required.

To check weak admissibility after forgetting
coefficients use the ordinary unscaled
numbers, as in \cite[\S2.4, p.~8]{DFpc9}.
Among all Frobenius subobjects choose one
maximizing $t_H-t_N$ and of largest dimension
among maximizers. These numbers range over
finite sets by the filtration jumps and
eigenvalue multiplicities. Writing
$\delta=t_H-t_N$ for the defect, any two
subobjects $V_1,V_2$ satisfy
\[
  \delta(V_1+V_2)+\delta(V_1\cap V_2)
        \ge\delta(V_1)+\delta(V_2).
\]
Indeed $t_N$ is
additive for this pair by determinants,
and the intersections with each filtration
step have the corresponding dimension
inequality. To pass to $t_H$ write it as
the lowest weight times the dimension plus
the sum of dimensions of filtration steps
strictly above that weight through the
largest one. Consequently the sum of two
maximizers is a maximizer. The chosen
largest one is unique and so stable under
$E^\times$. It is therefore among the
subobjects with coefficients just considered,
for which the unscaled defect is the one
considered there multiplied by $[E:\Q_p]$ as in
\S\ref{centerrec9}. This proves weak
admissibility.

Apply Colmez--Fontaine
\cite[Theorem A, p.~2, Theorem~4.3 and
corollary, pp.~23--24]{CFadm}. The field
$K_0$ is a finite extension of $\Q_p$ and
the filtration is exhaustive and separated
with finitely many jumps. Zero monodromy
gives a crystalline representation, and
full faithfulness supplies the $E$-action
and hence the stated rank over $E$.
Crystalline base change extends scalars
on the module and pulls back the filtration
as in \S\ref{centerrec9}. Hence the matrix
on restriction is the $(f_K/2)$-th power
of the original matrix. The normalized
valuations are unchanged, proving the last
assertion.
\end{proof}

\subsection{Components over finite coefficient fields}

Write $D$ for a finite extension of
$\Q_p$ containing the images of the
embeddings of $K$, with integers
$\mathcal O_D$. Use the framed lifting
ring of the trivial residual representation
of $G_K$ over the residue field of $D$,
and its crystalline quotient $R_{K,D}$
of the specified weights. No determinant
is fixed. We use two ingredients.
\begin{enumerate}
\item The quotient is complete Noetherian
local when nonzero, reduced and $p$-torsion
free. Its finite-extension points are
exactly the indicated crystalline lifts.
Its generic fibre after inversion of $p$
is formally smooth. These are the crystalline
case of Kisin's results as stated in
\cite[\S1.4, pp.~25--26]{BLGchange}.
Here the prime is $p$, the local base
field is $K$, and the residual matrices
are the identity in the chosen intertwining matrix.
The weights \eqref{loclists9} are distinct
at each embedding.
\item Assume Hypothesis $(\mathrm{DF})$ of \S\ref{localcomp9}.
Over the reduced closure $A$ of an
irreducible component of this generic
fibre, there is a monic polynomial
\begin{equation}\label{unipol9}
     G_A(X)\in A[1/p][X]
\end{equation}
of degree $N$ specializing to the
characteristic polynomial of
$\varphi^{f_K}$ on a single factor. Indeed
one has the finite projective crystalline
module with semilinear Frobenius over
$K^{\rm ur}_0\otimes_{\Q_p}A[1/p]$, where
$K^{\rm ur}_0$ is the maximal unramified
subfield of $K$. We use Kisin's interpolation
result in the form given in the proof of
\cite[Proposition~2.3, p.~7]{DFpc9}.
That proof applies the result to the dual
to obtain the covariant periods. First
twist by $\epsilon^{-m}$ with $m$ sufficiently
large, increasing each weight by $m$. In
the application $K$ contains $\mu_p$, so
the twist preserves the residual identity.
Twisting back multiplies the interpolated
Frobenius power by $p^{-m f_K}$. We allow
the finite coefficient enlargement there.
Projection to one unramified factor is
defined over the chosen coefficient field,
and the power of Frobenius preserves it.
The projected module has rank $N$ by
specialization, and changing the factor
does not change the polynomial by Frobenius
conjugacy.
\end{enumerate}

Here a component refers to the ordinary
spectrum after inversion of $p$. Thus
$A$ is the quotient of $R_{K,D}$ by the
contraction of the associated minimal
prime. It is a complete local domain to
which Lemma~\ref{mark9} applies.

\begin{lem}\label{compstable9}
The generic fibre is a finite disjoint
union of spectra of normal domains. After
one finite extension of $D$ these components
remain irreducible over every finite
extension of coefficients. The assertion
that two framed points lie on the same
such component is preserved on restriction
to a finite extension of $K$ with the
pulled back weights.
\end{lem}
\begin{proof}
Exclude the zero ring. A finite extension
$D'/D$ replaces $R_{K,D}$ by its tensor
product with $\mathcal O_{D'}$.
Indeed the full framed ring commutes
with this change by universality (one
can use variables for the entries of
the matrices minus the identity and the
same group equations). The extended
quotient is complete local since it is
finite over the original ring, with
reduction modulo the original maximal
ideal a local Artin ring. It is $p$-torsion
free by freeness of the scalar extension,
and remains reduced after inversion of
$p$ by separability. For the latter claim
embed the original reduced ring in the
product of the fraction fields of its
finitely many minimal quotients and extend
scalars. The point criterion now identifies
the quotient uniquely, by density on each
component from Lemma~\ref{mark9}.

At a maximal ideal of $R_{K,D}[1/p]$ the
residue field $D_1$ is finite over $D$
by the proof of Lemma~\ref{mark9}. The
completed local ring is a formal power
series ring over $D_1$. Indeed lift a
primitive element of this separable extension
uniquely at its specified residue by
successive simple root lifting. Lifts
of a basis of the cotangent space now
give a surjection from
$D_1[[Z_1,\ldots,Z_r]]$ by successive
approximation. The map is an isomorphism
modulo squares of maximal ideals. The
inverse there lifts successively through
all powers of $(Z)$ by formal smoothness,
using the maps on the original ring to
the Artin quotients. These local maps
extend to the completion and agree on the
lifted copy of $D_1$ by uniqueness. The
resulting endomorphism of the power series
ring is invertible since it is the identity
on the graded ring, as one sees by solving
successively by degree.

In particular this completion is a normal
domain by \cite[Remark 10.160.9]{StReg9}
and \cite[Lemma 15.125.2]{StUfd9}, since
a fraction in lowest terms integral over
a factorial ring has unit denominator.
The local ring is itself a normal domain.
Indeed it injects into the completion, and
if $x/y$ belongs to the completion then
$x$ belongs to $(y)$ modulo each power of
the maximal ideal, hence to $(y)$.
Both steps use Krull's intersection
theorem \cite[Lemma 10.51.4]{Krull9}.
Thus different components are disjoint,
since a point of intersection would
specialize to a maximal ideal on both.
Each component ring is normal, since
membership of a fraction can be tested
at all maximal ideals by considering the
ideal of its denominators.

Choose one closed point in each component.
After any finite extension of coefficients
every component above an original one
meets the fibre over its chosen point.
In fact its ring is a nonzero direct
summand of a finite free module over the
original component ring. Its fibre rank is
positive everywhere. This also follows by
taking the trace of the projecting idempotent,
whose value at the generic point is a
positive integer and is therefore that
integer in the original domain. The number
of components is bounded by the sum of
the residue degrees of the chosen points
over $D$. Choose a finite extension
maximizing the number. No further finite
extension can split any component.

Finally restrict the universal family on
one such component to the larger local
field, enlarging coefficients as needed.
All points have the pulled back crystalline
type by base change. Lemma~\ref{mark9}
gives the factorization through the
appropriate quotient, and the generic
fibre of a domain maps into one component
of a disjoint union. This proves the
assertion.
\end{proof}

We refer to these stabilized components
as geometric components. Exactly the same
argument with a fixed local base shows
that any domain family as in
Lemma~\ref{mark9} with all its points
crystalline of the indicated type lies in
one component, over a coefficient field
already defining the geometric components.
For the map from the full framed ring here
one uses the residual identity. Even with
a larger residue field one may take as
target the inverse image of the coefficient
residue field, a complete local subring
containing all the matrix entries. Indeed
the corresponding Artin quotients have the
same residue field as the lifting ring,
and their inverse limit gives the desired
map.

Membership in a fixed geometric component
is preserved by every conjugation between
lifts of the identity. To apply
Lemma~\ref{framecl9}, the density condition
follows by pulling back the defining ideal
of its reduced closure to the given domain.
For a small conjugation $1+C$ take a nonzero
$\theta$ with $\max|C_{ij}|<|\theta|<1$
and interpolate by $1+TC/\theta$ over a
formal disc. Every point is a conjugate
of the initial representation and has
the same crystalline type. Therefore all
points are on one component, including
$T=0,\theta$. This proves the other
hypothesis of that lemma.

\subsection{One component for all the polynomials}

We first specify an elementary uniform
ramification bound. A coefficient extension
$E/K_0$ in this subsection is totally
ramified. This restriction keeps the
residue field fixed.

\begin{lem}\label{resall9}
There exists a finite tamely ramified
Galois extension $K_t/K_0$ such that every
continuous $E$-linear representation of
$G_{K_0}$ of dimension $N$, restricted to
$G_{K_t}$, admits an intertwining matrix with residual
identity over an extension of $E$ of
degree a power of two.
\end{lem}
\begin{proof}
There is a stable lattice, obtained by
summing the translates of any lattice
(the orbit is finite by compactness).
The finite extension cut out by the
reduction has Galois group of order
dividing $m=|\GL_N(\mathbf F_{p^2})|$.
Put $e$ equal to the prime-to-$p$ part
of $m$. Take the unramified extension of
degree divisible by $m$ and by the order
of $p^2$ modulo $e$ when $e>1$. Adjoin
$p^{1/e}$ to this unramified field. This
gives a Galois extension $K_t$ since it
contains $\mu_e$, by lifting the residue
roots.

In the residual extension the subgroup
of wild inertia is a $p$-group and its
fixed field has ramification index $e_0$
dividing $e$, by the ramification filtration
\cite[Theorem~7.58 and Corollary~7.59,
PDF pp.~132--133]{MilANT}. This fixed
field is contained in $K_t$. Indeed its
unramified part is already contained in
the chosen unramified field. For a
uniformizer $\pi$ in the fixed field,
the unit $\pi^{e_0}/p$ has the same
residue as a unit $u$ in that unramified
part. The ratio has an $e_0$-th root by
simple root lifting. Thus the fixed field
is generated over its unramified part by
an $e_0$-th root of $up$, by valuation
and degree. An $e_0$-th root of $u$ exists
after an unramified enlargement of relative
degree dividing $e_0$ once $\mu_{e_0}$ is
present. We take the original unramified
degree divisible by the product of $m$,
the indicated order and $e$, which allows
this enlargement. This proves the containment.

The remaining residual image is therefore
a $p$-group. It has a fixed nonzero vector
by counting orbits, and induction on the
quotient gives an upper unitriangular
basis. Lift this basis and let $u'$ be
a $2^s$-th root of a uniformizer of $E$
with $2^s>N$. The extension degree is
$2^s$ by valuation. With
$D'=\operatorname{diag}(1,u',\ldots,(u')^{N-1})$
replace every matrix $B$ by $(D')^{-1}BD'$.
Strict upper entries acquire a positive
valuation, while the loss on lower entries
is less than the valuation of a uniformizer.
The diagonal entries already reduce to one.
\end{proof}

\begin{prop}\label{joinall9}
The first assertion assumes Hypothesis $(\mathrm{DF})$ of \S\ref{localcomp9}.
Let $K_b$ be a finite extension of $K_0$
containing $\mu_p$. Prescribe finitely many
framed crystalline lifts of the identity on
$G_{K_b}$ of type \eqref{loclists9} with
no contacts. There is a finite extension
$K_2/K_b$ such that over every finite
$K/K_2$ there is a geometric component as
above containing all those restrictions
and, for every totally ramified finite
$E/K_0$ and every $a$ as in
Proposition~\ref{companion9}, a point
with Frobenius polynomial
\begin{equation}\label{joinpol9}
               \prod_{i=1}^N(X-\beta_i^{f_K/2}).
\end{equation}
For every sufficiently large finite field
of coefficients $D$ defining the component,
the point may be taken with values in an
extension of $DE$ of degree a power of two.

If $\epsilon(I_{K_b})=1+p\Z_p$, the same
conclusion with $K_2$ obtained by a tower
of Galois extensions and
$\epsilon(I_{K_2})=1+p\Z_p$ follows under
the following more restrictive connection
hypothesis. Over every intermediate base
with this inertia image, any two of the
indicated type with residual identity and
no contacts connect on one geometric
component after a tower of finite Galois
extensions preserving the inertia image.
\end{prop}
\begin{proof}
Work first over $K_bK_t$ using
Lemma~\ref{resall9}. Choose a framed lift
for every representation provided by
Proposition~\ref{companion9}. Every chosen
point has the prescribed weights and no
contacts. By Lemma~\ref{compstable9} there
are only finitely many geometric components
on this base. From each meeting the chosen
set take one representative. Form a finite
list of these representatives and the
prescribed lifts.

By Hypothesis $(\mathrm{DF})$ we may apply Dieulefait--Freitas
\cite[Theorem~1.2, pp.~2--3]{DFpc9}
successively to join each member to the
first, always restricting the list to the
current field. The common labelled weights
pull back under the embeddings, and each
contact set stays empty because the residue
degree and the valuations of the roots
increase by the same factor. Their convention
is covariant with cyclotomic weight $-1$.
The component relation there uses trivial
reduction over the enlarged field. Our
original intertwining matrices remain permissible by the
conjugation argument above. One may take
a Galois closure at the end by
Lemma~\ref{compstable9}. Every other chosen
point is on the component of its representative
before restriction and remains so afterwards.
All choices of intertwining matrices for the polynomial
points were already made over the fields
of Lemma~\ref{resall9}. Evaluation of the
universal ring at such a point over $D$
takes values in the compositum of $D$ with
that field, by universality. Its degree
over $DE$ divides a power of two, since
the intertwining matrix can be taken over a tower of
quadratic extensions.

For the last assertion $K_b K_t/K_b$ is
Galois and tame. In particular its inertian
index is prime to $p$, so the pro-$p$
cyclotomic image of inertia is unchanged.
Use the more restrictive hypothesis at
each subsequent step, omitting the final
Galois closure. This avoids any inference
about the inertia image on a compositum
of separately chosen connecting fields.
\end{proof}

The unrestricted theorem cited here does
not by itself give the field condition
in Proposition~\ref{realtower9}. The size
of the decomposition image can already
matter for a mod-$p$ calculation. Suppose
the global cyclotomic image on a field
containing $\mu_p$ is $1+p\Z_p$, and set
$\sigma=(\epsilon-1)/p\bmod p$. At a
completion $K$ containing $\mu_{p^2}$ the
restriction of $\sigma$ vanishes, so every
local mod-$p$ character $c$ satisfies
$\sigma\cup c=0$. There are such characters
nontrivial on the torsion of the maximal
abelian pro-$p$ quotient. Indeed under
local reciprocity this quotient is the
pro-$p$ completion of $K^\times$. It is
finitely generated over $\Z_p$, since on
sufficiently deep units the logarithm gives
an open lattice in $K$, and its torsion
consists of the $p$-power roots of unity
as in the discussion after
Theorem~\ref{trfam9}. The cyclic torsion
summand admits a nonzero map to $\mathbf F_p$
which extends by zero on a free complement.
A calculation detecting torsion from this
cup product would therefore require further
control even if another completion still
had the original image.

\subsection{Irreducibility and large roots}

There is a distinction between the
degree-one mark of a root and the ordering
of all the remaining roots. We first
establish a result about one root.

\begin{prop}\label{irredpol9}
Assume Hypothesis $(\mathrm{DF})$ of \S\ref{localcomp9}.
Assume $N>p$ is prime. For the component
of Proposition~\ref{joinall9} and any
sufficiently large finite field of
coefficients $D$, the polynomial
$G_A$ is irreducible over $\operatorname{Frac} A$.
This holds after any further finite extension
of coefficients. Moreover for every real
$0<c<1$ the set of points where some root
$\alpha$ satisfies
\begin{equation}\label{largeroot9}
            |\alpha|_p\,p^{-f_K(H_0+w/2)}>c
\end{equation}
is dense. At every point the left side is
strictly less than one for every root.
\end{prop}
\begin{proof}
Fix $D$ as in Proposition~\ref{joinall9}.
Write $e_D$ for its absolute ramification
index and $N^a$ for the exact power of $N$
dividing $e_D$. Choose $m>a$ and
$\pi=p^{1/N^m}$, and put $E=K_0(\pi)$.
The absolute ramification index of $DE$
has exact $N$-part $N^m$. To see this,
write $p=\delta^{e_D}u$ with $\delta$ a
uniformizer of $D$. After an unramified
extension all $N^m$-th roots of the unit
$u$ and of unity are present by simple
root lifting, since $p\ne N$. Then $\pi$
belongs to the extension obtained by
adjoining an $N^{m-a}$-th root of $\delta$.
This gives the upper bound by the tower
law. The lower bound follows from $E$.
Thus $v_p(\pi)$ is indivisible by $N$ in
the value group of $DE$, and stays so
in every extension of degree a power of
two, since $N$ is odd.

Take $u_0=p^{-w/N}\in E$, using the chosen
compatible radical, and consider
\[
                 (X-u_0)^N-u_0^N\pi^{1+CN}
\]
for a positive integer $C$. This is of
the form \eqref{compol9}. Indeed
$P_d-wd/N>0$ for $0<d<N$, the binomial
coefficients are integral, and the constant
term has valuation $-w$.
Write $\gamma^N=\pi^{1+CN}$, with $C$
chosen so large that $v_p(\gamma)>1/(p-1)$.
Fix any extension $D_2/DE$ of degree a
power of two. Then $[D_2(\gamma):D_2]=N$
since the value group must
increase by a factor divisible by $N$.
The roots $u_0(1+\zeta\gamma)$ for
$\zeta^N=1$ are conjugate over $D_2$.
They remain distinct on taking the
$(f_K/2)$-th power. Indeed the ratio of
two factors $1+\zeta\gamma$ lies in the
disc $v_p(x-1)>1/(p-1)$, where no element
other than one has finite order. This
follows by expanding the $p$-th power,
which increases $v_p(x-1)$ by exactly one
for $x\ne1$, while a power prime to $p$
does not change it.

Consequently \eqref{joinpol9} at the
point given by Proposition~\ref{joinall9}
is irreducible even over the indicated
field of values. Any nontrivial monic
factorization over $\operatorname{Frac} A$
would have coefficients in $A[1/p]$ by
normality, since these coefficients are
symmetric expressions in integral roots.
It would specialize to a monic factorization
of the same degrees, a contradiction.
No restriction on $f_K/2$ modulo $N$ was
used.

For the strict upper bound, apply
\cite[Proposition~2.3, p.~7]{DFpc9} on
the given component with the indicated
fixed weights. The contact set is constant
and is empty by Proposition~\ref{companion9}.
Use the first ordinate of the Newton polygon.

To obtain a point satisfying \eqref{largeroot9},
take $a_1=\pi$ as above with $m$ arbitrarily
large, $a_N=1$ and all other $a_d=0$.
The sum of the roots has absolute value
$p^{P_1-1/N^m}$. At least one root has
absolute value this large or larger.
After taking the indicated powers the
left side in \eqref{largeroot9} is thus
at least $p^{-f_K/(2N^m)}$ for some root,
since $P_1=2H_0+w$.

A monic polynomial
$X^N+\sum_{i=1}^N b_iX^{N-i}$ has all
roots of absolute value at most $r>0$
if and only if $|b_i|\le r^i$ for all $i$.
One direction follows by taking symmetric
functions. For the other, at a larger
argument the leading term strictly dominates.
Thus the strict condition at our point
persists under sufficiently small changes
of the polynomial coefficients.

Enlarge $D$ so the point takes values
there. This suffices since scalar extension
is injective and the component stays
irreducible. Present $A$ as
$\mathcal O_D[[X_1,\ldots,X_u]]/I$ and
write $x_i$ for the values of the variables
at the given point. They have absolute
value less than one. For a positive integer
$s$ substitute
\[
         X_i=x_i+p^s T_i
\]
in the presentation to obtain the quotient
$A_s$ of $\mathcal O_D[[T_1,\ldots,T_u]]$
by the substituted ideal. All its points
give sufficiently close values for $s$
large, since the coefficients of $G_A$
are fixed elements of $A$ divided by fixed
powers of $p$. The local completions after
inversion of $p$ at $X=x$ and $T=0$ are
isomorphic. Indeed translate the first
variables by $x$ integrally. Modulo every
power of the translated variables, inversion
of $p$ gives truncated polynomial rings
over $D$, and the dilation is an isomorphism
carrying the defining relations to one
another.

Since $A[1/p]$ is a domain it injects
into the first completion by localization
and Krull intersection \cite[Lemma~10.51.4]{Krull9}.
This completion is a domain by the proof
of Lemma~\ref{compstable9}. The quotient
of $A_s$ by the kernel of its map to that
completion is therefore a complete local
domain of characteristic zero into which
$A$ injects. Lemma~\ref{mark9} applied to
this quotient now gives density in $A$,
as claimed.
\end{proof}

\subsection{Ordering roots in several factors}\label{orderroot9}

Write $D$ for a coefficient field as
above, $\mathcal O$ for its integers,
$\pi_D$ for a uniformizer and $\mathbf k$
for its residue field. We give a product
argument because in \S\ref{propx9} the
strict inequality must hold simultaneously
at all indices.

\begin{lem}\label{prodgeo9}
Let $A_1,\ldots,A_r$ be complete Noetherian
local $\mathcal O$-algebras with residue
field $\mathbf k$, torsion free over
$\mathcal O$, such that
$A_i\otimes_{\mathcal O}\mathcal O'$ is a
domain for the integers $\mathcal O'$ of
every finite extension of $D$. Then the
completed tensor product
\[
              B=A_1\widehat\otimes_{\mathcal O}
               \cdots\widehat\otimes_{\mathcal O}A_r
\]
has all these properties. Its points are
the tuples of points of the factors. A
product of dense subsets of the factors
is dense in $B$. For $r=0$ take $B=\mathcal O$.
\end{lem}
\begin{proof}
Use the topology of powers of the maximal
ideal on each ring, and the inverse limit
of the tensor products of their Artin
quotients. For two factors presented by
generators and relations over $\mathcal O$,
this is the power series ring in both sets
of variables modulo the two sets of
relations. Indeed truncate both maximal
ideals to verify the assertion at every
finite level. Taking the limit recovers
this quotient, since the two separate
truncations are cofinal with truncation
by total degree in the maximal ideals.
Such presentations exist by lifting
generators of the maximal ideal modulo
its square and successively approximating
every element. Thus the product is complete
local Noetherian with residue field
$\mathbf k$. Points are tuples since their
finitely many coordinates belong to a common
finite extension and any such tuple gives
a convergent substitution.

For any one of the
factors $A$ there is a topological module
isomorphism
\[
                         A\simeq\prod_{j\in J}\mathcal O
\]
for a finite or countable set $J$.
Indeed $A/\pi_D A$ is an inverse limit of
finite vector spaces with surjective maps.
Splitting those maps over $\mathbf k$ gives
a product of copies of $\mathbf k$. Lift the
coordinate vectors to elements $e_j\in A$
tending to zero in the maximal ideal topology
in the infinite case. Such lifts exist since
the quotient map is open. The map taking
$(c_j)$ to $\sum c_j e_j$ is continuous and
is an isomorphism modulo $\pi_D$. Lift
successive digits to get surjectivity,
using $\pi_D^s A\subseteq\mathfrak m_A^s$.
Injectivity follows by dividing successively
by $\pi_D$ using torsion freeness. A continuous
bijection here is a homeomorphism by
compactness. Thus for a second factor $C$
one has
\[
                 A\widehat\otimes_{\mathcal O} C
                       \simeq\prod_{j\in J} C
\]
as compact $C$-modules, by truncating to
finitely many coordinates modulo powers of
$\pi_D$ in the first factor. These truncations
are cofinal among open submodules, as are
the maximal ideal powers.

In particular the product is torsion free.
Suppose two elements are nonzero. Select
one nonzero coordinate in $C$ for each,
then a point of $C$ not killing their
product by Lemma~\ref{mark9}. Under evaluation
at that point both elements survive in
$A\otimes_{\mathcal O}\mathcal O'$ for
suitable $\mathcal O'$, by the coordinate
description. Their product survives since
this ring is a domain. This argument works
also after a fixed finite extension of
coefficients, which commutes with the
completed product by the presentations.

For density, choose the point of $C$ in
the indicated dense subset for one nonzero
coordinate. The resulting nonzero element
$y\in A\otimes_{\mathcal O}\mathcal O'$
has nonzero norm over $A$. Indeed the
algebra is finite free and becomes a field
over $\operatorname{Frac} A$. The determinant
of multiplication by $y$ is a multiple of
$y$ in that algebra by the adjugate identity.
A point of the indicated subset of $A$
not killing the determinant therefore gives
a joint evaluation not killing $y$. Induct
on the number of factors.
\end{proof}

Suppose $w$ is a positive multiple of
$2(p^2-1)$ and $p\mid w$. At an index
$i\in I$ and a point of the component
of Proposition~\ref{joinall9}, call marks
$z_{i,j}$ compatible with the polynomial
if its roots can be ordered as
\begin{equation}\label{orderpsi9}
 \alpha_{i,0}=p^{-f_K(H_l+w/2)}z_{i,l},
 \qquad
 \alpha_{i,j+1}=p^{-f_K H_j}z_{i,j}
                           \quad (0\le j<l).
\end{equation}
This convention puts the exceptional mark
first. In particular
\begin{equation}\label{rootnorm9}
     |z_{i,l}|_p p^{-2f_K b\kappa}
              =|\alpha_{i,0}|_p\,p^{-f_K(H_0+w/2)}.
\end{equation}

\begin{thm}\label{densemark9}
Take $F=K$ in \S\ref{propx9}, and $D$
containing the required coefficient field.
Take $A$ as in Proposition~\ref{irredpol9}
and $B$ the completed product of copies of
$A$ indexed by the finite set $I$. Write
$U(x)$ for the tuple of framed representations
at a point $x$ of $B$. For a pair
$\mathcal P,\mathcal A$ satisfying the three
rules of \S\ref{propx9}, suppose the set
\begin{equation}\label{weakmark9}
  \{x:\ \text{for some compatible }z,\ 
                        (w,U(x),z)\in\mathcal P\}
\end{equation}
is dense in $B$. Then $U(x)\in\mathcal A$
for every $x$. In particular the choice
of the ordering in the hypothesis need
satisfy no size condition.
\end{thm}
\begin{proof}
By Lemma~\ref{compstable9} and $p$-torsion
freeness, $A$ satisfies the hypotheses
of Lemma~\ref{prodgeo9}. Choose $h$ large
enough that
\[
                P(Y)=p^{hN}G_A(p^{-h}Y)
                   \ \in A[Y]
\]
has every nonleading coefficient in $pA$.
The ring $A[Y]/P$ is finite free over $A$
and is complete local with the same residue
field, since its reduction modulo
$\mathfrak m_A$ is $\mathbf k[Y]/Y^N$.
Indeed in this ring the $N$-th power
of the maximal ideal belongs to the
extension of $\mathfrak m_A$. It remains
a domain over every finite extension
of coefficients by freeness and
Proposition~\ref{irredpol9}. Consequently
the simultaneous algebra $B_1$ obtained
over $B$ by adjoining one root of $P$ in
each factor is a domain by
Lemma~\ref{prodgeo9}. It is the completed
product of the one-root algebras, as is
also seen from their finite monic bases.

Over $B_1$ adjoin the remaining ordered
roots in each factor. At each step adjoin
a root of the monic quotient after removing
the linear factors already chosen. This
gives a finite free algebra $S$ over $B_1$,
again complete local with the same residue
field by the same argument at each step.
Write $Y_{i,j}$ for the roots in this
algebra, the roots in $B_1$ having index
$j=0$. They are units after inverting $p$.
In fact the constant term of $G_A$ is a
unit there by Lemma~\ref{mark9} and
invertibility of crystalline Frobenius
at every point. The elements $p^{-h}Y_{i,j}$
therefore give marks by \eqref{orderpsi9}
on every characteristic-zero domain
quotient of $S$.

Lift the points in \eqref{weakmark9} to
$S$ using one successful ordering for
each tuple. These are points in the same
sense as in Lemma~\ref{mark9}, since the
roots of $P$ reduce to zero. Let $J$ be
the intersection of their kernels. It is
radical with $J\cap B=0$. Among the finitely
many minimal primes over $J$ at least one,
say $\mathfrak q$, contracts to zero in
$B$, by multiplying elements in the other
case. The chosen lifts on this component
are dense in $S/\mathfrak q$. Indeed an
element vanishing there may be multiplied
by an element of each other minimal prime
outside $\mathfrak q$. The product then
belongs to $J$, which proves the assertion
by primality. Apply the second rule of
\S\ref{propx9} on $S/\mathfrak q$ with
constant $W=w$, in its maximal ideal by
$p\mid w$, and the marks above. Thus
membership in $\mathcal P$ holds on the
entire component.

Now $B_1$ injects into $S/\mathfrak q$.
A nonzero kernel would meet $B$ by the
norm argument of Lemma~\ref{prodgeo9}
for the finite free domain $B_1$.
Every point of $B_1$ extends to
$S/\mathfrak q$. To check this, localize
the finite extension at the prime of the
point downstairs. The resulting finite
module is nonzero by injectivity, so its
fibre is nonzero by Nakayama's lemma.
Taking a residue field and embedding it
over the point in $\ol\Q_p$ gives the desired
map. Integrality gives absolute values
at most one, with strict inequality on
the maximal ideal since a power of that
ideal belongs to the extended maximal
ideal downstairs. We may therefore specify
the first root independently at every
index, even in a fibre with multiple roots.

Use Proposition~\ref{irredpol9} with
$c=|\varpi_K|^{\kappa+w}$. On the product
of the resulting dense subsets, choose all
first roots satisfying \eqref{largeroot9}.
The lift just proved and \eqref{rootnorm9}
allow the third rule to be applied. Thus
$U(x)\in\mathcal A$ on a dense subset of
$B$ by Lemma~\ref{prodgeo9}. The second
rule on $B$ concludes the proof.
\end{proof}

The theorem reduces the last portion of
the local argument to density on the base
of an ordered root family. For instance
it suffices that the family contain a
neighbourhood of one framed tuple with
some compatible marks, varying the framed
tuple freely on the product of its
components. A product of sufficiently
small neighbourhoods is dense by the
dilation argument in the proof of
Proposition~\ref{irredpol9} and
Lemma~\ref{prodgeo9}. Membership at a
single point alone would not give this
hypothesis.

\section{Approximation while retaining cyclotomic inertia}\label{fix9}

For the field condition left open in
Proposition~\ref{joinall9} it is useful
to keep one element of inertia throughout
the construction. We first show that this
is compatible with a supply of algebraic
coefficients dense in the required spaces
of periods. The unrestricted approximation
in \cite[Lemma~3.5, p.~11]{DFpc9} uses the
whole algebraic closure. We will need the
analogous assertion for invariants.

\subsection{Choice of the element}

Let $K$ be any finite extension of $\Q_p$
containing $\mu_p$ with $p$ odd and
$\epsilon(I_K)=1+p\Z_p$. Use the valuation
$v(p)=1$ and choose a uniformizer $\pi$
of $K$. Write $e$ for the ramification index.

\begin{lem}\label{onewild9}
There is an element $s$ of wild inertia
with $v(\epsilon(s)-1)=1$ fixing a
compatible system of all positive integral
roots of $\pi$. Put
\[
        H=\overline{\langle s\rangle},
            \qquad M=\ol\Q_p^{\,H}.
\]
Then $M$ contains the maximal unramified
extension of $K$. Any finite set of elements
of $M$ is contained in a finite extension
of $K$ inside $M$ obtained by a tower of
finite Galois steps, with the same
cyclotomic inertia image at every step.
\end{lem}
\begin{proof}
Fix compatible roots in $\ol\Q_p$ and
write $F$ for the maximal unramified
extension of $K$ there. Let
$F'=F(\mu_{p^\infty})$. Its Galois group
over $F$ is $1+p\Z_p$, isomorphic to
$\Z_p$ by the logarithm. Its only subfield
of degree $p$ over $F$ is
$F(\mu_{p^2})$. On the other hand
$F(\pi^{1/p})$ has degree $p$ by valuation
and differs from this field. To see this
directly, if it contained a primitive
$p^2$-th root $\zeta$, a generator of its
Galois group would send $\zeta$ to a
nontrivial $p$-th root of unity times
$\zeta$. In the eigenbasis of powers
of $\pi^{1/p}$, this would put $\zeta$
in $F^\times\pi^{i/p}$ for some $0<i<p$,
contrary to valuation zero.

Therefore the action of $G_{F'}$ on the
compatible $p$-power roots of $\pi$,
written as multiplication by compatible
roots of unity, has full image in
$\varprojlim\mu_{p^n}\simeq\Z_p$.
Indeed the image is closed and surjects
at the first level. Choose $s_0\in I_K$
with $v(\epsilon(s_0)-1)=1$ and multiply
on the left by an element of $G_{F'}$
cancelling its action on all these roots.
Take the pro-$p$ part of the resulting
element, using the $p$-primary projections
in the finite cyclic quotients of the
closed subgroup it generates. This keeps
the cyclotomic value and the fixed roots.
The resulting $s$ lies in wild inertia by
the prime-to-$p$ tame quotient
\cite[Theorem~7.58 and Corollary~7.59,
PDF pp.~132--133]{MilANT}.
It fixes every $d$-th root of $\pi$
for $p\nmid d$ by the same argument, since $F$
contains all roots of unity of such orders.
The simultaneous assertions for $p$-power
and prime-to-$p$ orders imply the claim
for all roots in the chosen system by
B\'ezout's identity.

Given the finite set, put it in a finite
Galois extension $L/K$. The image $S$
of $H$ in $\Gal(L/K)$ lies in the normal
wild inertia $p$-group $P$. It is subnormal
there. Indeed if $S$ is proper then $S$
acting on $P/S$ has a positive number of
fixed points divisible by $p$, so its
normalizer is strictly larger. Iterate
this procedure. Thus $L^S/K$ is obtained
by a tower of finite Galois steps. Its
intermediate fields contain $\mu_p$ and
have $s$ in their inertia, since $s$
fixes their elements and acts trivially
on the residue field. Its cyclotomic
value generates a dense subgroup of
$1+p\Z_p$. This proves the last assertion.
\end{proof}

\subsection{Fixed roots of scaled trinomials}

Let $\mathbf C_p$ be the completion of
$\ol\Q_p$, with valuation ring
$\mathcal O_{\mathbf C_p}$. For
$u\in\ol{\mathbf F}_p$ let $[u]$ be its
unramified Teichm\"uller representative,
which belongs to $M$.

\begin{lem}\label{scaletrin9}
Suppose $a\in M$ and $0<v(a)<1$. For
$q=p^n$ with $n\ge2$ and
$d=1/(q-1)<v(a)$, there are
$0\ne u\in\ol{\mathbf F}_p$ and $y\in M$
satisfying
\[
                      y^q-py=[u]a.
\]
\end{lem}
\begin{proof}
Choose $\delta^{q-1}=p$. The element
$s$ fixes $\delta$ because the roots of
unity of order $q-1$ are unramified and
the corresponding radical extension over
the unramified field has degree prime to
$p$. For each $u$, take any root $y_u$
of $P_u(Y)=Y^q-pY-[u]a$. The roots have
valuation at least $v(a)/q$, since otherwise
the leading term strictly dominates.
For any two distinct roots of the same
polynomial, their difference has valuation
exactly $d$. Indeed after translating by
one root and dividing by the new variable,
the constant term is $q y_u^{q-1}-p$
of valuation one, the intermediate
coefficients have valuation at least one,
and the leading coefficient is one.
The difference must have positive valuation
by reduction, and comparison with the
constant term gives the assertion. Also
the constant term is nonzero, so all roots
are simple. Substituting $\delta Z$ for
the difference in the translated equation
before division, and dividing by $\delta^q$,
gives $Z^q-Z=0$ on reduction.

It follows that
\[
        T(u)=\overline{(s y_u-y_u)/\delta}
                         \quad\in\mathbf F_q
\]
is independent of the chosen root, since
$s$ acts trivially on residues. It is
additive. Indeed
\[
           v(P_{u+u'}(y_u+y_{u'}))\ge
                             1+v(a)>qd .
\]
The mixed terms have the required valuation
by divisibility of the intermediate binomial
coefficients by $p$, and
$[u]+[u']-[u+u']$ is divisible by $p$ in
the unramified integers. Factoring the
polynomial, some root differs from
$y_u+y_{u'}$ by an element of valuation
strictly greater than $d$. Computing the
residue with this root gives additivity.
On any $\mathbf F_p$-subspace of dimension
$n+1$ the map $T$ therefore has a nonzero
kernel. For a nonzero $u$ in this kernel,
$s y_u=y_u$ by the exact distance between
distinct roots. This is the desired $y$.
\end{proof}

\subsection{Invariant de Rham jets}

Use the tilt
$\mathcal R=\mathcal O_{\mathbf C_p}^{\flat}$
and $A_{\mathrm{inf}}=W(\mathcal R)$.
Here elements of $\mathcal R$ can be
written as compatible systems of $p$-power
roots in $\mathcal O_{\mathbf C_p}$ under
multiplication, and the valuation is that
of the initial coordinate. A bracket
on $\mathcal R$ denotes the multiplicative
Witt lift. Let $\theta:A_{\mathrm{inf}}\to
\mathcal O_{\mathbf C_p}$ be Fontaine's
map sending a bracket to its initial
coordinate. For any compatible system
$p^\flat$ for $p$ put $\xi=[p^\flat]-p$.
The map $\theta$ is surjective with kernel
$(\xi)$. For each $r\ge1$ set
\[
         A_r=A_{\mathrm{inf}}/\xi^r,\qquad
         J_r=A_r[1/p]=B_{\rm dR}^+/t^r ,
\]
with $t$ the cyclotomic period.

We use
the topology with neighbourhoods $p^m A_r$
of zero, and view $\ol\Q_p$ inside
$B_{\rm dR}^+$ by the unique lift of its
residue embedding. These constructions
and the uniformizers $t,\xi$ of
$B_{\rm dR}^+$ are as in
\cite[Propositions~4.4.2--4.4.3, 4.4.6,
4.4.8 and Lemma~4.4.10, pp.~58--63]{BCperiods}.
The unramified Teichm\"uller representatives
above agree with their Witt lifts here by
uniqueness. The ring $A_r$ is $p$-torsion
free, separated and complete. Indeed its
successive $\xi$-graded pieces are copies
of $\mathcal O_{\mathbf C_p}$ by cancellation
in $A_{\mathrm{inf}}$. Induct using the
short exact sequences with one such piece
as kernel, which remain exact modulo each
$p^m$ by torsion freeness of the quotient.
Thus $J_r$ is a Banach algebra with unit
ball $A_r$. Its action by each Galois
element is isometric since $\ker\theta$
is stable.

\begin{thm}\label{jetfix9}
Assume Hypothesis $(\mathrm{DF})$ of \S\ref{localcomp9}.
For the group chosen in Lemma~\ref{onewild9}
one has
\[
              J_r^H=\operatorname{cl}_{J_r}(M)
                         \qquad(r\ge1).
\]
For any Banach space $U$ over $\Q_p$
with trivial $H$-action, the image of
$M\otimes_{\Q_p}U$ is dense in
$(J_r\widehat\otimes_{\Q_p}U)^H$.
\end{thm}
\begin{proof}
For $r=1$ the assertion is the
Ax--Sen--Tate approximation. To see the
exact field involved, let $x\in\mathbf C_p^H$
and $b>0$. The subgroup defined by
$v(gx-x)\ge b$ is open by continuity,
contains $H$, and corresponds to a finite
extension $K'/K$ contained in $M$. Apply
\cite[Theorem~1.7, pp.~1, 6]{LeB9} to $K'$,
a finite totally ramified extension of its
unramified part, with $v(p)=1$. It gives
$y\in K'$ with $v(x-y)\ge b-1/(p-1)$.
Let $b$ tend to infinity. The reverse
containment follows from continuity.

Fix $r\ge2$. We first prove an integral
approximation statement. For any $a\in M$
with $v(a)\ge0$ there is $\beta\in M\cap A_r$
with
\[
                       v(\theta\beta-a)\ge1 .
\]
Here membership in $A_r$ refers to the
image in $J_r$, and the inequality is
in $\mathbf C_p$. Subtract a Teichm\"uller
representative to reduce to $v(a)>0$,
and use zero if $v(a)\ge1$. In the remaining
case fix $c\ge0$ integral with $p^c a\in A_r$.
Choose $q=p^n$ as large as needed in
Lemma~\ref{scaletrin9}, with
$n\ge r(c+2)+1$ and $q>r$. Obtain $u,y$
there, and take $X\in A_r$ with $\theta X=y$.
In $J_r$ write $Y=p^{c+1}(y-X)$. Since
$Y$ vanishes under $\theta$, we have
$Y^r=0$. Its equation is
\begin{align*}
 0={}&p^c(X^q-pX-[u]a)
             +(p^{n-1}X^{q-1}-1)Y\\
     &+\sum_{i=2}^{r-1}
               p^{c-(c+1)i}\binom qi X^{q-i}Y^i .
\end{align*}
The constant term is in $\xi A_r$, the
linear coefficient a unit, and all higher
coefficients integral by
$v_p\binom qi\ge n-v_p(i)$. Thus this
equation has a unique solution reducing
to zero modulo $\xi$ both in $A_r$ and
in $J_r$. Indeed one determines the lift
from order $j$ to $j+1$ by the invertible
linear coefficient, since all corrections
start at order one. Consequently $Y\in A_r$.
Expanding $y^q=(X+p^{-c-1}Y)^q$ now gives
$y^q\in A_r$, since
$n-v_p(i)-(c+1)i\ge0$ for $1\le i<r$.
Take $\beta=[u]^{-1}y^q$ and restore the
subtracted representative. The approximation
follows from the trinomial equation.

Write $C_r=\operatorname{cl}_{J_r}(M)$.
Every integral $x\in\mathbf C_p^H$ is the
residue of an element of $C_r\cap A_r$.
Indeed approximate $x$ modulo $p$ by an
integral $a\in M$ using $r=1$, lift the
first digit by the preceding argument and
repeat with $(x-\theta\beta)/p$. The series
of the successive lifts multiplied by
$1,p,p^2,\ldots$ converges in $A_r$.
Scaling by powers of $p$ gives the same
surjectivity onto all of $\mathbf C_p^H$.

Let $x_\pi=\pi^\flat$ be the chosen system
of $p$-power roots of $\pi$. We claim
$[x_\pi]\in C_r$. For arbitrarily large
$m$, apply the integral approximation to
$\pi^{1/p^m}\in M$. Then
$\beta_m-[x_\pi^{1/p^m}]\in(p,\xi)A_r$,
since their residues agree modulo $p$.
Raising to the $p$-th power improves a
congruence modulo $(p,\xi)^j$ to one
modulo $(p,\xi)^{j+1}$ for $j\ge1$ by
the binomial expansion. Thus
$\beta_m^{p^m}$ converges to $[x_\pi]$,
since $(p,\xi)^{m+1}\subseteq p^{m+2-r} A_r$
for $m\ge r$.

Let $E_\pi$ be the Eisenstein polynomial
of $\pi$ over the maximal unramified
subfield of $K$. Then
$\lambda=E_\pi([x_\pi])$ lies in $C_r$
and is fixed by $H$. It generates $\ker
\theta$ in $A_{\mathrm{inf}}$. Indeed it
is divisible by $\xi$ there, and its
reduction modulo $p$ has valuation
$e v(\pi)=1$, the valuation of the
reduction of $\xi$. The quotient is thus
a unit by $p$-adic completeness. For
$z\in J_r^H$ choose $z_0\in C_r$ with the
same residue. Write
$z-z_0=\lambda z'$ for a unique
$z'\in J_{r-1}$. This element is fixed
by $H$. Induction on $r$ approximates it
by elements of $M$, and multiplication
by $\lambda:J_{r-1}\to J_r$ is continuous.
The closure $C_r$ is a ring, so $z\in C_r$.
The opposite inclusion is immediate.

Finally, replace the norm on $U$ by an
equivalent discretely valued one and lift
a basis of the unit ball modulo $p$. This
identifies $U$ with the space of scalar
families tending to zero, by lifting digits
successively. Completed tensor with $J_r$
gives the same description with entries
in $J_r$, as in
\cite[Lemma~3.2, pp.~9--10]{DFpc9}.
Invariance holds coordinate by coordinate.
Truncate to a finite set and apply the
first assertion.
\end{proof}

\section{Connecting crystalline lifts without losing the inertia element}\label{rest9}

We give a restricted version of the
empty-contact part of the connection theorem
of Dieulefait and Freitas. We use their
period construction and their finite
combinatorial moves. We explain which
equations can be imposed over an invariant
ring, how to choose the field in the
approximation step and how to control
reduction on the subgroup that must be
retained. These points are important since
an arbitrary finite extension could destroy
the prescribed cyclotomic image.

\begin{thm}\label{plainconnect9}
Assume Hypothesis $(\mathrm{DF})$ of \S\ref{localcomp9}.
Let $K$ be as in \S\ref{fix9}. Suppose two
framed crystalline representations of $G_K$
of dimension $N$, over finite extensions
of $\Q_p$, reduce to the identity. Suppose
they have the same labelled Hodge--Tate
weights and neither has an interior contact
between its averaged Hodge polygon and its
Newton polygon. Then they lie on one
geometric component of the crystalline
lifting ring of the pulled back weights
after a finite tower of Galois extensions
inside the field $M$ of Lemma~\ref{onewild9}.
In particular the last assertion of
Proposition~\ref{joinall9} holds without
the additional connection hypothesis.
\end{thm}

The proof occupies this section. We only
need the distinct lists \eqref{loclists9}.
The argument below allows repetitions as
well, since the formal smoothness and
point description used in
Lemma~\ref{compstable9} do not require
distinct weights. The dimension formula
for distinct weights is separate.

\subsection{Integral matrices and the subgroup}

Use a common twist $\epsilon^{-m_0}$ to
make the weights positive, writing them
in increasing order with multiplicity
as $h_{\sigma,1},\ldots,h_{\sigma,N}$
for each $\sigma:K\to E$. Here $E$ is a
sufficiently large finite coefficient
field containing both coefficient fields
and all conjugates of $K$. The twist
preserves trivial reduction since
$\mu_p\subset K$ and shifts both polygon
slopes by $m_0$. It gives an isomorphism
of the corresponding lifting problems
with inverse the opposite twist, by the
point criterion and reducedness. Enlarge
$K$ unramifiedly inside $M$ so that its
maximal unramified subfield equals $E_0$,
the maximal unramified subfield of $E$.
This preserves $\pi$ and $H$, and the
weights are pulled back. Use $e,f$ for
the absolute ramification index and
residue degree of the resulting base
field, again denoted by $K$. Put
\[
  h=\max h_{\sigma,i},\quad m=Nh,\quad
  x=\pi^\flat,\quad X=[x],\quad
  S=\mathcal R^H,\quad v(x)=1/e .
\]
The ring $S$ is a perfect valuation ring.
Indeed any integral ratio of invariants
is invariant, and $p$-th roots are unique
in $\mathcal R$. Its residue field is
$\ol{\mathbf F}_p$ from the fixed
unramified tower and its value group is
$\Q$ by Lemma~\ref{onewild9}. In particular
we may use compatible elements $x^a$ of
valuation $a/e$ for every rational $a$,
using the chosen compatible radicals.

We spell out the ingredients from
\cite[\S4, pp.~13--18]{DFpc9}. Let
$\varpi$ be a uniformizer of $E$, and
write
\[
 A_E=A_{\mathrm{inf}}\otimes_{\Z_p}\mathcal O_E,
 \qquad W_E=W(\operatorname{Frac}\mathcal R)
                             \otimes_{\Z_p}\mathcal O_E.
\]
Frobenius acts on the Witt coordinates
only. Factor the two rings according to
the embeddings $j$ of $E_0$ into the
unramified Witt field, indexed cyclically
so Frobenius takes factor $j-1$ to factor
$j$. Reduction of $A_E$ modulo $\varpi$
gives $\prod_j\mathcal R$. For a disc
parameter $z$ put $\varphi(z)=z$ and use
restricted series, whose coefficients
tend to zero $\varpi$-adically. In
$A_E\langle z\rangle$ use the subring
$\mathcal G_E(z)$ of sums
\[
            a_0+[d]a_+,\qquad
 a_0\in(W(k)\otimes_{\Z_p}\mathcal O_E)
                  \langle z\rangle,\qquad
 a_+\in A_E\langle z\rangle ,
\]
for finite $k\subset\ol{\mathbf F}_p$
and $d\in\mathcal R$ of strictly positive
finite valuation. Write $\mathrm{sp}$ for
reduction of the tilt coordinates to the
residue field, so $\mathrm{sp}(a)=a_0$.
For constant elements omit the parameter.
These are the rings of (4.1) of
\cite[p.~14]{DFpc9}. In particular
inverses existing in the larger integral
rings are in the subrings by their
Lemma~4.1. All the unramified specialization
fields may be included in $M$.

The given data over a disc are matrices
$C\in M_N(\mathcal G_E(z))$ and
$\bar L\in M_N(\prod_j\mathcal R[z])$
such that
\begin{equation}\label{periodinput9}
    (\det C)c=(-\xi)^m,\qquad
    \varphi(\bar L)=\bar L\bar C,\qquad
    \det\bar L_j\in\mathcal R\setminus\{0\}
\end{equation}
for some $c\in\mathcal G_E(z)$, where a
bar denotes reduction modulo $\varpi$.
The last determinants must be independent
of $z$. We require in addition
\begin{equation}\label{fixedinput9}
                      gC=C,\quad
                   g\bar L=\bar L
                   \qquad(g\in H).
\end{equation}
There is no such requirement on $c$.
We allow $p^\flat$ in the definition of
$\xi$ to move under $H$.

For a Banach $E$-algebra $R$ put
\[
 \mathcal B_R=B_{\rm cris}^+
                  \widehat\otimes_{\Q_p} R,\qquad
 \mathcal D_R=\varprojlim_a
                (J_a\widehat\otimes_{\Q_p}R).
\]
We give $B_{\rm cris}^+$ the Banach topology
from $A_{\rm cris}$, the $p$-adically
completed divided power envelope for
$\ker\theta$. We use the injections and
bounded maps of \cite[Lemma~3.2, pp.~9--10]{DFpc9},
in particular
\begin{equation}\label{extract9}
   (\mathcal B_R[1/t])^{\varphi=1}
                  \cap\mathcal D_R=R
\end{equation}
with bounded extraction of the scalar
from $t^{-a}\mathcal B_R$ for each fixed
$a\ge0$. The norm here is transported by
multiplication by $t^a$. The intersection
is taken in $\mathcal D_R[1/t]$.

Put $R_0=E\langle z\rangle$, $D=\mathrm{sp}(C)$
and $C_{[a]}=C\varphi(C)\cdots\varphi^{a-1}(C)$,
and similarly for $D$. By
\cite[Lemma~4.2 and Proposition~4.3,
pp.~15--16]{DFpc9}, under
\eqref{periodinput9} one can lift $\bar L$
to a matrix $L$ over $A_E\langle z\rangle$
invertible over $W_E\langle z\rangle$ with
$\varphi(L)=LC$. Then
\begin{equation}\label{fixedgauge9}
       Q=\lim_{a\to\infty} C_{[a]} D_{[a]}^{-1},
       \qquad P=LQ=LC\varphi(Q)D^{-1}
\end{equation}
over $\mathcal B_{R_0}$, with $\varphi(P)=PD$,
$t^m P^{-1}$ over $\mathcal B_{R_0}$, and
both $L$ and $\varphi(Q)D^{-1}$ invertible
over $\mathcal D_{R_0}$. For the last
assertion use (4.5) and the determinant
calculation at the end of the proof of
Proposition~4.3. In particular $P$ and $C$
have the same determinantal ideals over
$\mathcal D_{R_0}$. For the convergence
one uses that $\varphi^a(C-D)$ is divisible
in the crystalline integral ring by powers
of $p$ with exponents growing at least as
$\delta p^a-O(1)$ for some $\delta>0$,
while $(\det D)\mathrm{sp}(c)=p^m$ bounds
the loss from inverses by $m(a+1)$.
Indeed $\varphi^a([d])$ is divisible by
$[p^\flat]^{\lfloor p^a v(d)\rfloor}$ and
expanding $(p+\xi)^b$ gives divisibility
by $p^{\lfloor b/p\rfloor}$ since
$\xi^i\in i!A_{\rm cris}$. Nothing in this
estimate uses that $H$ fixes $p^\flat$.

The lift in \eqref{fixedgauge9} uses the
full algebraically closed fraction field
of the tilt, including for the additive
equations in the proof of Lemma~4.2 of
\cite{DFpc9}. We need no solution of those
equations over $S$. Indeed for $g\in H$
the matrix
\[
                     r_g=L(gL)^{-1}
\]
over $W_E\langle z\rangle$ is Frobenius
fixed by \eqref{fixedinput9}. The same
holds for its inverse. The fixed subring
there is $\mathcal O_E\langle z\rangle$,
as one sees coefficientwise in a $\Z_p$-basis
of $\mathcal O_E$ by taking Witt coordinates
fixed by $p$-th power. Thus
\begin{equation}\label{fixedred9}
      r_g\in 1+\varpi M_N(\mathcal O_E\langle z\rangle),
      \qquad r_g gP=P\qquad(g\in H).
\end{equation}
Here the congruence follows by reducing
in the fraction field of the tilt, where
$\bar L$ is invertible. The equality
$r_g gL=L$ holds already in $A_E\langle z\rangle$
by injectivity into the larger Witt ring.
Map this equality into the crystalline
ring and use that $Q$ is fixed by $H$
by its limit formula. This order of
operations avoids applying a crystalline
specialization to the larger Witt ring.

For a crystalline endpoint take the given
stable lattice after the twist. We use
\cite[Proposition~4.6 and its proof,
pp.~17--18]{DFpc9}, with the chosen
uniformizer $\pi$ and tower of $p$-power
roots. Its Breuil--Kisin ingredient applies
to the underlying $\Z_p$-lattice with
weights in $[0,h]$, and is functorial
for the action of $\mathcal O_E$.
In the covariant convention the
linearized Frobenius has matrix $C$
over
\[
      \mathcal O_{E_0}[[X]]\otimes_{\Z_p}\mathcal O_E
                          \simeq\prod_j\mathcal O_E[[X]]
\]
evaluated at $X=[x]$. Its cokernel is
killed by $E_\pi(X)^h$. The comparison
matrix $L$ of that proof and this $C$
satisfy \eqref{periodinput9} without
parameters, and $\rho(g)gP=P$ on $G_K$
for the twisted representation $\rho$.
The de Rham elementary divisors are the
prescribed weights. The columns of $P$
identify $D$ with the Frobenius matrix of
the crystalline module.

We justify \eqref{fixedinput9} at these
endpoints. The matrix $C$ is fixed because
$H$ fixes $X$ and all unramified coefficients.
Moreover the comparison on the Breuil--Kisin
module over the Witt ring is equivariant
for the subgroup fixing the chosen $p$-power
roots, with the module basis fixed. This is
the fixed-module assertion in
\cite[\S2.1.2, (2.1.3), Definition~2.1.4,
Proposition~2.1.10 and (2.1.11),
pp.~4--6]{Bart9}. Thus
$\rho(g)gL=L$ already over the Witt ring
for $g\in H$. Reducing modulo $\varpi$
and using the trivial reduction of $\rho$
gives $g\bar L=\bar L$. In particular no
approximation of the full Galois action
by the action on the Kummer tower is
needed here.

\subsection{From invariant matrix paths to components}\label{periodchain9}

At an embedding $\tau:E\to\ol\Q_p$ on
the coefficient side use the embedding
$\sigma:K\to E$ with $\tau\sigma=\mathrm{id}_K$.
It exists since $E$ contains the normal
closure of $K$. If the coefficient field
is enlarged we pull back the indexing by embeddings
on these factors. Let $\Gamma$ be diagonal
with entries $t^{h_{\sigma,i}}$ in this
factor of the de Rham ring. The exponents
are unchanged when $H$ permutes the
embeddings $\tau$, because $H$ fixes $K$.
The lattice $\Gamma^{-1}\mathcal D_R^N$
is therefore $H$-stable. We use
\[
        \Lambda(P)=P^{-1}\mathcal D_R^N
                  \subseteq\mathcal D_R[1/t]^N .
\]
For the crystalline endpoints this lattice
is $U^{-1}\Gamma^{-1}\mathcal D_E^N$ with
$U$ invertible over $K\otimes_{\Q_p}E$,
by choosing a basis adapted to the
filtration as in
\cite[proof of Proposition~4.6, p.~18]{DFpc9}.

\begin{lem}\label{preserveH9}
Consider a finite chain of disc data
\eqref{periodinput9}--\eqref{fixedinput9}.
For each $d$ and each $\tau$, suppose
all $d$-rowed minors of $C$ in its
de Rham factor are divisible by
$t^{\sum_{i=1}^d h_{\sigma,i}}$ and
that the elementary divisors at $z=0,1$
have exactly the given exponents.
Suppose consecutive endpoints satisfy
\[
              P_{\rm next}(0)=aP_{\rm prev}(1)b
\]
with $a\in\GL_N(E)$ and $b$ invertible
over the tensor product of a finite
unramified field with $E$. Suppose also
that the outside endpoints are the
crystalline endpoints above, allowing
such changes on the left and right.
Then the two crystalline representations
are on one geometric component after
restriction to a finite tower as in
Lemma~\ref{onewild9}.
\end{lem}
\begin{proof}
We modify the choice of fields in the
proof of \cite[Theorem~3.1, pp.~9--13]{DFpc9}.
All finite enlargements of the coefficient
field in that argument are allowed here,
independently of the local base field.

First arrange a factorization
$P=L_1\Gamma U$ over $\mathcal D_R$, with
$L_1,U$ invertible and $U$ fixed by $H$.
Here $R$ is the affinoid algebra of a closed
disc with finitely many open discs removed,
retaining $0,1$, as in
\cite[Lemma~3.6, pp.~11--12]{DFpc9}.
The point of using \eqref{fixedgauge9} is
that one can apply the elimination in that
lemma to $Q$ itself. It is fixed by $H$
and has the same bounds on minors and the
same endpoint elementary divisors as $P$,
since $L$ is invertible over the de Rham
ring.

More explicitly, make constant left and
right changes over $\Q_p$ such that all
leading minors have the required minimum
orders at both ends, simultaneously for
all embeddings. After dividing out the
required power of $t$ each nonvanishing
condition modulo $t$ is a nonzero polynomial
condition on the two changes. Some row
and column permutations give the minimum
for each individual condition, and the
base field is infinite. Shrink the disc
as in that lemma. Around the finitely many
zeros of the resulting analytic functions
remove small open discs with algebraic
centres chosen sufficiently close to the
zeros. Remove their finitely many coefficient
conjugates as well. The discs can avoid
both endpoints, since their distances
from $0$ and $1$ are preserved by
conjugation. Only the centres need be
algebraic. Thus the normalized
pivots are units. Work with unit diagonal
in the upper triangular factor, absorbing
the diagonal pivots on the left. This
right factor is fixed by $H$. Indeed,
after $t$ is inverted it is the unique
unit upper triangular factor in Gaussian
elimination. Its entries belong to
$\mathcal D_R$ by the minor bounds.
The rational changes of basis can be
undone without affecting invariance.
Multiplying on the left by $L$ gives the
desired factorization of $P$.

At an outside endpoint prescribe the
arithmetic right factor already described,
allowing the given right change $b$. At
each other junction take the right factor
on the preceding interval and prescribe
that factor times $b$ on the next interval.
These choices are all fixed by $H$ since
the unramified fields are fixed. They
give the correct lattices since $a$ is
invertible over the de Rham ring. To
incorporate prescribed endpoint values
$U_e$, interpolate the two matrices
$U_e U(e)^{-1}$ linearly in $z$. They and
their conjugates by $\Gamma$ have entries
in the de Rham ring because the lattices
agree. This still holds for the linear
interpolation, and one may again exclude
zeros of its determinant modulo $t$
away from the endpoints. Multiplying $U$
on the left by this interpolation and
adjusting $L_1$ preserves the factorization
and the invariance of $U$.

Apply Theorem~\ref{jetfix9} with $r=m$
and Banach space $R$ to approximate $U$
modulo $t^m$ by a matrix $V$ over
$M\otimes_{\Q_p}R$. Approximate the two
endpoint values separately, retaining
the outside values exactly and using one
approximation at an internal node multiplied
by $b$ on the next interval. Correct the
approximating matrix linearly in $z$ to
attain these values. Evaluation and linear
interpolation are bounded, so the result
is still arbitrarily close at order $m$.
It is invertible modulo $t$ for sufficiently
good approximation, hence over $\mathcal D_R$.
All the approximations involve only finitely
many elements of $M$ in the first tensor
factor.

By \cite[Proposition~3.3 and its proof,
pp.~10--11]{DFpc9} there is a matrix
$F\in\GL_N(\mathcal B_R[1/t])^{\varphi=1}$
satisfying
\[
       \widetilde P=FP,\qquad
       \Lambda(\widetilde P)=
                V^{-1}\Gamma^{-1}\mathcal D_R^N,
        \qquad F=1+Y,
\]
where $Y$ can be made arbitrarily small
in $t^{-m}\mathcal B_R$. Its hypotheses
are the factorization just obtained,
the bounds on $P,t^mP^{-1}$ from
\eqref{fixedgauge9}, and proximity of the
right factor in the quotient Banach norm.
The norm assertion is the estimate following
the Neumann series in that proof.

Choose inside $M$ a field $K_1$ as in
Lemma~\ref{onewild9} containing the first
tensor coefficients of $V$ and all the
finite unramified fields used so far.
For $g\in G_{K_1}$ both $V$ and $D$ are
fixed. Moreover $g$ permutes the factors
of the de Rham ring preserving their
weight lists, and $g(t)/t$ is a unit.
Hence $\Lambda(\widetilde P)$ is stable.
It follows that
\[
             \widetilde r_g
                  =\widetilde P(g\widetilde P)^{-1}
                           \ \in\GL_N(R).
\]
Indeed the matrix and its inverse have
entries in $\mathcal D_R$ by stability,
and in $\mathcal B_R[1/t]$ fixed by
Frobenius because
$\varphi(\widetilde P)=\widetilde P D$.
Apply \eqref{extract9}. The cocycle rule
is the ordinary group law since the
coefficient algebra $R$ has trivial action.

The matrices are continuous in $g$. The
fixed pole bounds on $\widetilde P$ and
its inverse give continuity before scalar
extraction as in the proof of
\cite[Theorem~3.1, p.~13]{DFpc9}. Recall
that the action on $A_{\mathrm{inf}}$ is
continuous in the weak topology of \cite[Definition~13.5.4, p.~222]{BCperiods}.
For $u=[p^\flat]$, the ideals $(p^a,u^b)$
are weak neighbourhoods of zero. Indeed,
if the first $a$ Witt coordinates, starting
with index zero, have valuations at least
$bp^i$ in coordinate $i$, multiplication
by the Teichm\"uller element $u^b$ accounts
for them and the remainder belongs to
$p^a A_{\mathrm{inf}}$ by perfectness.
For $b\ge pa$ the divided power estimate
above gives $u^b\in p^a A_{\rm cris}$. Thus the orbit map into
$A_{\rm cris}$ is continuous on these
elements. The same holds on the divided
powers by taking products and dividing
by a fixed factorial, and then on the
completion by uniform boundedness of the
action. Extend to the completed tensor
and fixed powers of $t^{-1}$, and use
bounded extraction.

Every finite-extension point gives a
crystalline representation of the required
type. In fact the columns of the specialized
$\widetilde P$ are invariant and form a
basis over $B_{\rm cris}$ with coefficients.
Taking invariants gives the crystalline
module, by the crystalline invariant
calculation in \S\ref{centerrec9}.
In the de Rham comparison the lattice
formula above gives a filtration split
by $V^{-1}$ with the prescribed jumps.
Indeed $V$ specializes to a matrix over
$K_1$ tensored with the point field and
is invertible there by reduction modulo
$t$ in all factors. Comparing a scalar
coordinate with a power of $t$ detects
zero or order zero. For an embedding on $K_1$
extend its inverse to $\ol\Q_p$ and use
the resulting coefficient embedding. The
list thus read is precisely the pullback
from $K$. This verifies the argument even
when $K_1$ does not contain all conjugates
of $E$.

It remains to pass to trivial reduction
while retaining $H$. Equip $R$ with a
submultiplicative affinoid norm for which
$\mathcal O_E\langle z\rangle$ maps into
the unit ball, for instance the quotient
norm with the disc and the normalized
inverse coordinates of the retained
rational domain. Use maximum entry norms.
For $g\in H$ one has
\[
          \widetilde r_g-r_g
                       =Y r_g-\widetilde r_g\, gY .
\]
This follows by multiplying
$\widetilde r_g(gF)=F r_g$ out. Both
sides are computed in $t^{-m}\mathcal B_R$.

The left side belongs to $R$, and
\eqref{extract9} and \eqref{fixedred9}
give
\[
 \|\widetilde r_g-r_g\|_R
     \le C\|t^mY\|_{\mathcal B_R}
                   \max(1,\|\widetilde r_g\|_R)
\]
with $C$ independent of $g$ and the
approximation. Here the norm on the
crystalline factor is from a Galois
stable lattice and $g(t)/t$ is a scalar
unit. Make the first two factors on the
right have product strictly less than
$|\varpi|$. The inequality first gives
$\|\widetilde r_g\|_R\le1$ by the
ultrametric inequality, and then
$\|\widetilde r_g-1\|_R\le|\varpi|$.
The chosen bound defines an open subgroup
of the invertible matrices by the geometric
series. Its inverse image in $G_{K_1}$
contains $H$. Intersect these inverse
images over the finitely many intervals.
Their common fixed field is finite over
$K_1$ and contained in $M$, so
Lemma~\ref{onewild9} gives a field in
the required tower on whose absolute
Galois group every family has this bound.

At a node the corrected period matrices
have lattices related by $b^{-1}$, and
their Frobenius multipliers satisfy
$D_{\rm next}=b^{-1}D_{\rm prev}\varphi(b)$.
Consequently
$\widetilde P_{\rm next}(0)
(\widetilde P_{\rm prev}(1)b)^{-1}$
is an invertible constant coefficient
matrix by \eqref{extract9}.
The representations at the node are
conjugate since the base fixes $b$.
The identical argument applies at the
outer ends to compare with the original
representations.

Each disc with the exclusions above is
geometrically integral by the argument
before \cite[Lemma~3.6, p.~11]{DFpc9}.
The affinoid family therefore maps into
one geometric component by
\cite[\S2.1, pp.~5--6]{DFpc9}. To recall
the application, the common matrix bound
gives a compact pro-$p$ image by reduction
through the successive congruence quotients.
The maximal pro-$p$ quotient of the local
Galois group is finitely generated since
its space of maps to $\mathbf F_p$ is
finite by local reciprocity. Indeed lifts
of generators of the elementary abelian
quotient generate every finite $p$-group
quotient by the maximal subgroup criterion.
The closed subring generated by the entries
of these generator matrices over the
coefficient integers is the image of a
power series ring in the entries of the
differences from one. Substitution
converges by the strict norm bound. The
image is compact with its quotient
maximal ideal topology since the target
is Hausdorff. The generating matrices
reduce to one in that local ring, hence
also have inverses there. Closure now
gives a continuous framed lift over the
complete local ring. Pullback of the crystalline
ideal vanishes at all finite-extension
points of the affinoid, hence vanishes
in the affinoid by the reduced affinoid
point criterion used in \emph{loc.\ cit.}
The argument persists over any finite
extension of coefficients. Now use
Lemma~\ref{compstable9} and the conjugation
invariance proved after it at the nodes
and ends. This proves the lemma.
\end{proof}

\subsection{The integral factors and reduction}\label{chainred9}

Here we keep track of the embeddings before
passing to the invariant valuation ring.
For the residue embedding $j$ write
\[
  J(j)=\{\sigma:K\to E:
                 j\circ(\sigma|_{E_0})=\mathrm{id}\},
 \qquad a_{\sigma,d}=\sum_{i=1}^d h_{\sigma,i},
 \qquad a_{j,d}=\frac1e\sum_{\sigma\in J(j)}
                                  a_{\sigma,d}.
\]
Thus $|J(j)|=e$. In the $j$-th factor put
$\lambda_\sigma=X-\sigma(\pi)$ for
$\sigma\in J(j)$. These are elements of
$\mathcal G_E$ on that factor, fixed by $H$.
Their product there is $E_\pi(X)$ with the
coefficients transported to the factor,
a unit times $\xi$ by
\cite[proof of Proposition~4.6, p.~17]{DFpc9}.
At any coefficient embedding $\tau$ over
$j$, exactly one of the $\lambda_\sigma$
has order one in $B_{\rm dR}^+$ and the
others are units. Indeed modulo $t$ the
condition is $\tau\sigma(\pi)=\pi$, which
is equivalent to $\tau\sigma=\mathrm{id}$
by the residue restriction and generation
by $\pi$. The sum of the orders is one.

Write
$\Delta_r(y)=\operatorname{diag}(\underbrace{y,\ldots,y}_{r},1,\ldots,1)$
in $M_N$. Use one position in
a product for each $(\sigma,k)$ with
$\sigma\in J(j)$ and $1\le k\le h_{\sigma,N}$,
of size
\[
                     r_{\sigma,k}
                   =\#\{i:h_{\sigma,i}\ge k\}.
\]
Fix the order so that for each $\sigma$
the positions are encountered in increasing
$k$ from the right. We will use products
\begin{equation}\label{lay9}
              U_0\Delta_{r_1}(\lambda_{\sigma_1})U_1
                 \cdots
              \Delta_{r_b}(\lambda_{\sigma_b})U_b
\end{equation}
where $b=\sum_{\sigma\in J(j)}h_{\sigma,N}$ is
the number of positions for this $j$. The $U_i$ are invertible
over the appropriate factor of
$\mathcal G_E(z)$ and fixed by $H$.

For the two original endpoints we obtain
this form already over
$\mathcal O_E[[X]]$, by the following
variant of \cite[Lemma~5.1, p.~19]{DFpc9}.
Use a formal variable for $X$ at first.
The determinant of the Frobenius matrix
divides $E_\pi(X)^m$ there by the height
bound, taking determinants on a rank $N$
factor. Each $X-\sigma(\pi)$ generates
a prime ideal, by substitution in the
complete discrete valuation ring. Hence
the determinant is a product of these
prime elements and a unit. The unit stays
a unit under substitution into $A_E$ and
then in the de Rham ring. The exponent
of each prime is therefore the order
at the corresponding de Rham factor.

To remove a position on the right, reduce
the current matrix at $X=\sigma(\pi)$.
Its kernel over $\mathcal O_E$ is a direct
summand, since the image is torsion free
over a discrete valuation ring. The rank
of the kernel is the number of positive
elementary divisors in exponent notation
at this embedding, by extending to the
residue field $\mathbf C_p$ of the de Rham
ring. Choose constant basis columns starting
with this kernel. Divide those columns of
the resulting matrix by $X-\sigma(\pi)$.
The quotients are integral series by
substitution. On the de Rham source lattice
this operation adjoins the lifts of the
kernel divided by a uniformizer. Its effect
is independent of the chosen lifts and in
Smith form decreases every positive exponent
by one, keeping zeros fixed. At the other
embeddings the divisor is a unit. Repetition
removes the specified positions and
exhausts the determinant. This gives
\eqref{lay9} with invertible interleaved
matrices. The evaluated coefficients are
in $\mathcal G_E$ since subtracting their
constant terms leaves multiples of $[x]$.
They are fixed by $H$.

In a product of the form \eqref{lay9} the
minimum number of scaled coordinates of
a $d$-rowed minor at the position of size
$r$ is $\max(0,d+r-N)$. Summing this
number at embedding $\sigma$ gives
$a_{\sigma,d}$. Thus Cauchy--Binet gives
the required bounds on all minors for
Lemma~\ref{preserveH9}. Also the determinant
is a unit times the product of
$\lambda_\sigma^{a_{\sigma,N}}$ and hence
divides $(-\xi)^m$ in the required ring.
For the original formal matrices it gives
in particular the integral quotients
\begin{equation}\label{layerdiv9}
 B_{j,d}(X)=
  \frac{\bigwedge^d C_j(X)}
  {\displaystyle\prod_{\sigma\in J(j)}
                      (X-\sigma(\pi))^{a_{\sigma,d}}}
             \quad\text{over }\mathcal O_E[[X]] .
\end{equation}

Reduction of \eqref{lay9} replaces every
$\lambda_\sigma$ in its factor by $x\in S$.
A reduced path consists of such products
over $S[z]$, with invertible interleaved
matrices over $S[z]$, and matrices
$\bar L_j(z)$ over $S[z]$ as in
\eqref{periodinput9}. Denote by $F_{j,i}$
the product up through the interleaved
matrix $U_i$ in reduction. At each endpoint
the columns give a chain of lattices in
$(\operatorname{Frac}S)^N$,
\[
 \mathcal L_j=\bar L_j S^N
 \supseteq \bar L_j F_{j,1} S^N
 \supseteq\cdots\supseteq
 \bar L_j F_{j,b} S^N=\varphi(\mathcal L_{j-1}).
\]
Here $\varphi$ applies $p$-th power to
the entries of a basis. Each step multiplies
$r_i$ elements of a suitable basis by $x$.
Two paths match if at the common endpoint
the lists of positions and all lattices
in these chains agree.

\begin{lem}\label{liftreduced9}
A finite sequence of matching reduced
paths between the reductions of the two
crystalline endpoints suffices for
Theorem~\ref{plainconnect9}. At either
end, matching of the lattices at the
prescribed positions suffices.
\end{lem}
\begin{proof}
We check the invariant version of the
lifting argument in
\cite[Lemmas~5.2--5.3 and Proposition~5.4,
pp.~20--21]{DFpc9}. Elements of $S$ lift
to $H$-fixed elements of $\mathcal G_E$
in each factor. Indeed for $a\in S$ with
residue $a_0$, identify $a_0$ with an
element of the constant residue subfield
of $\mathcal R$ and use
$[a_0]+[a-a_0]$. Invertible matrices lift
entrywise with invertibility preserved by
reduction and completeness, using Lemma~4.1
of \cite{DFpc9} for the inverse.

At a junction choose one set of reduced
bases. Lift the interleaved matrices and
vary each lift by $\varpi$ times an
independent matrix over $\Z_p$. All choices
are fixed by $H$. One can achieve exact
elementary divisors. For every embedding
and $d$ take the minor on the last $d$
rows and columns, divide by $t^{a_{\sigma,d}}$
and reduce modulo $t$. By Cauchy--Binet
this is a polynomial in the perturbation
variables, with only minimum-order terms
contributing. It is nonzero as a polynomial.
Indeed over $\mathbf C_p$ we can specialize
all the evaluated interleavings to the
identity, in which case the last $d$
coordinates meet each scaled initial segment
in the minimum number. The finite set of
conditions can be met over the infinite
subset $\Z_p$. The attained minor bounds
give exact type. Use this one integral
product at the node for both intervals.

To compare with the other bases, first
lift the change between the initial
lattice bases to an invertible $H$-fixed
matrix $T$ over $\mathcal G_E$. Change
$C$ to $T^{-1}C\varphi(T)$ and $\bar L$
to $\bar L\bar T$. This changes only the
outer interleaved factors, and the period
matrix changes by right multiplication
by $\mathrm{sp}(T)$ up to a constant left
factor, by \cite[Lemma~4.4, p.~16]{DFpc9}.
Now the reduced products agree, by the
Frobenius equation. In one factor let
$\bar U_i$ be the current interleavings
and $V_i$ the desired ones. Equality of
the intermediate lattices gives matrices
$T_i\in\GL_N(S)$ with desired prefix equal
to current prefix times $T_i$ and $T_b=1$.
Thus
\[
 T_{i-1}\Delta_{r_i}(x)
       =\Delta_{r_i}(x)J_i,\qquad
                    J_i=\bar U_i T_i V_i^{-1}.
\]
The two matrices of each pair are of
the respective forms
\[
         \begin{pmatrix} A&xB\\ C'&D'\end{pmatrix},
         \qquad
         \begin{pmatrix} A&B\\ xC'&D'\end{pmatrix}.
\]
Lift the four blocks and replace $x$ by
$\lambda_{\sigma_i}$. The resulting pair
$\widehat T_{i-1},\widehat J_i$ is invertible
and satisfies the same relation with the
integral diagonal matrix. Every $T_i$
with $i<b$ occurs once in these pairs.
Set $\widehat T_b=1$ and use the integral
interleavings $U_0\widehat T_0$ and
$\widehat J_i^{-1} U_i\widehat T_i$
for $i>0$. They give the required reductions
and preserve the product. This also
works at the two outer endpoints starting
with their given integral matrices.

Lift the polynomial interleavings along
each path coefficientwise, correcting
the two endpoint values by linear
interpolation of the differences. This
keeps all reductions, and invertibility
holds since it does modulo $\varpi$.
Thus \eqref{periodinput9}--\eqref{fixedinput9}
hold everywhere. The left factors from
changing lifts of a reduced trivialization
are constant invertible matrices by
\cite[Lemma~4.2, p.~15]{DFpc9}. The right
factors at the nodes are over finite
unramified fields tensored with $E$.
All requirements of Lemma~\ref{preserveH9}
are now verified.
\end{proof}

\subsection{The numerical condition and its strictness}\label{strictlayers9}

Let $\mathcal P_j$ be the convex hull
of the permutations of
$e^{-1}\sum_{\sigma\in J(j)}h_\sigma$.
Thus for a row vector $u$,
\begin{equation}\label{polface9}
 u\in\mathcal P_j
 \quad\Longleftrightarrow\quad
 \sum_i u_i=a_{j,N},\qquad
             u(I):=\sum_{i\in I}u_i\ge a_{j,|I|}
                                  \quad\text{for all }I .
\end{equation}
Indeed the inequalities hold on each
permutation. Conversely order the
coefficients of a linear functional.
It is a multiple of the total sum plus
a nonnegative combination of sums over
successive upper segments for this order.
By complements all these sums are bounded
above by those for the permutation in
that order. This proves membership by
separation. A subset $I$ with
$\varnothing\ne I\subsetneq\{1,\ldots,N\}$ is
called tight at $u$ if $u(I)=a_{j,|I|}$.

Take a tuple of finitely generated
lattices $\mathcal L_j$ in $S^N$ of full rank with
$\varphi(\mathcal L_{j-1})\subseteq
\mathcal L_j$. Call it admissible here
if the transition from a basis of
$\mathcal L_j$ to a basis of
$\varphi(\mathcal L_{j-1})$ has all
$d$-rowed minors of valuation at least
$a_{j,d}$ and determinant of valuation
$a_{j,N}$. This is independent of bases
by Cauchy--Binet. Such conditions are
equivalent to membership of the vector
of Smith valuations in $\mathcal P_j$.
Smith elimination works over $S$ since
a nonzero entry of smallest valuation
divides all others. Repeated elimination
gives divisibility along the diagonal
and the minimum minor valuations are
the successive partial sums.
The two crystalline tuples are admissible
by \eqref{layerdiv9} on reduction, with
the determinant equality also following
from \eqref{lay9}.

Fix an order of the coordinates. Choose
a basis matrix $B_j$ for $\mathcal L_j$
upper triangular in this order by column
elimination on successive last rows.
Its diagonal valuations $\ell_{ji}$,
indexed by the original coordinate names,
do not depend on the choices, by the
upper triangular change of basis.
The transition $B_j^{-1}\varphi(B_{j-1})$
is upper triangular and has diagonal
valuations
\begin{equation}\label{pdarray9}
          s_{ji}=p\ell_{j-1,i}-\ell_{ji}.
\end{equation}
Principal minors give $s_j\in\mathcal P_j$.
Conversely the cyclic system determines
the $\ell$ from the $s$, since
\[
        (p^f-1)\ell_j=\sum_{b=1}^f p^{f-b}s_{j+b}
\]
with indices taken cyclically. In particular
rational arrays have rational nonnegative
$\ell$.

\begin{lem}\label{strictarray9}
For each original crystalline tuple and
any coordinate order, its array has no
proper nonempty subset tight at every $j$.
\end{lem}
\begin{proof}
We can check this directly before any
deformation. Set $A_{j,d}=e a_{j,d}$.
For each $j$ the reduction of the integral
series \eqref{layerdiv9} at $X=x$ is
$x^{-A_{j,d}}\bigwedge^d\bar C_j$.
Its residue in $\ol{\mathbf F}_p$ is
the residue of $B_{j,d}(0)$ in the
embedding $j$ of the coefficient residue
field, since $v(x)>0$.

The product
\[
             B_{j,d}(0)B_{j-1,d}(0)
                       \cdots B_{j-f+1,d}(0)
\]
over $\mathcal O_E$ has eigenvalues of
strictly positive valuation when $0<d<N$.
In fact the corresponding product of
the $C_j(0)$ is the matrix of
$\varphi^f$ on one factor, by the
specialization in \eqref{fixedgauge9}.
Frobenius cycles the factors and does
not twist the $E$-entries. Taking the
exterior power gives products of $d$
eigenvalues, and the denominator in the
displayed product has valuation
$\sum_j a_{j,d}$. This is $f$ times
the averaged Hodge ordinate. Weak admissibility bounds each
such sum of valuations below by the
averaged Hodge bound after division by
$f$. Indeed after extending coefficients
take a stable subspace for the least
$d$ eigenvalue valuations in triangular
form, carry it around the cycle by
Frobenius, and use that any induced
filtration has weight sum at least that
of the lowest $d$ weights at its embedding.
The empty contact set makes the inequality
strict. Thus the displayed product reduces
to a nilpotent matrix of index at most
$\binom Nd$ by its characteristic polynomial.

Write $B_j=\bar L_j U_j$ with $U_j\in\GL_N(S)$,
and let $\partial$ denote residue on $S$.
For $V_j=\partial(\bigwedge^d U_j)$ one
has
\[
 T_j:=\partial\big(
  x^{-A_{j,d}}\bigwedge^d(B_j^{-1}\varphi(B_{j-1}))
                  \big)
       =V_j^{-1}\,\overline{B_{j,d}(0)}^{\,j}
                                          \,\varphi(V_{j-1}),
\]
where the superscript $j$ indicates the
residue embedding. Take the twisted product
$T_j\varphi(T_{j-1})\cdots$ of length
$f\binom Nd$. The $V$ factors telescope
and Frobenius carries each successive
residue embedding to the first one.
The middle product is therefore zero
by the nilpotence just proved. If a set
$I$ of size $d$ were tight at every $j$,
all the triangular $T_j$ would have nonzero
$(I,I)$ entry in exterior coordinates
by \eqref{pdarray9}. Their twisted product
would have a nonzero diagonal entry,
a contradiction.
\end{proof}

\subsection{Refinement and triangular limits}

We give the reduced paths in detail,
following \cite[\S\S5.3--6.2, pp.~21--28]{DFpc9}.
The valuation ring throughout is $S$.
Since $x$ need not generate its maximal
ideal, divisibility by $x$ is verified
by a valuation bound.

We can refine all positions by a common
integer $q\ge1$. Take $\pi'=\pi^{1/q}$
in the compatible system in $M$. Enlarge
the coefficient field to $E'\supseteq E$
containing the normal closure of $K(\pi')$, and use
$K'=K E'_0(\pi')$ inside $M$ with $E'_0$
the maximal unramified part of $E'$.
Its ramification index is $e'=qe$ by
the Eisenstein polynomial over the
unramified enlargement of $K$. Its
maximal unramified part is $E'_0$.
Write $x'=(\pi')^\flat$ and $X'=[x']$.
In each factor over $j$ the old position
for $\sigma$ splits by the identity
\begin{equation}\label{labelspl9}
            (X')^q-\sigma(\pi)
              =\prod_{\sigma'}(X'-\sigma'(\pi')),
\end{equation}
where the product is over the $q$ extensions
of the embedding with the specified restriction
on $E'_0$. Indeed for $j'$ above $j$
the restrictions $\sigma$ and $(j')^{-1}$
agree on $E_0$ and determine one embedding
of $K E'_0$ by total ramification of
$K/E_0$ and unramifiedness of $E'_0/E_0$.
Its $q$ extensions are given by the roots
in $E'$ of the transformed Eisenstein
polynomial of $\pi'$. Fix the same ordering
of these extensions for all the chains.
Thus in each product replace
one old position by $q$ consecutive ones
of the same size, using these embeddings.
All old matrices extend with $X=(X')^q$,
so the original endpoint matrices still
serve after refinement. Every new list is
a pullback. The residue cycle repeats and
$\mathcal P_j$ is unchanged on every copy.
Any finite unramified enlargement for
repeating a cycle is likewise allowed.
In applying Lemma~\ref{preserveH9} choose
$K_1$ to contain the final refined field
$K'$. This is possible by the cofinality
assertion of Lemma~\ref{onewild9} with
the original $H$ and $M$, since both
$E'_0$ and $\pi'$ are in $M$.

At a fixed $j$ a diagonal chain is specified
by a table with entries zero or one. Columns
are the positions, of column sums $r_i$,
and rows are the coordinates. A one means
multiplication by $x$ on that coordinate
at that step. Every rational vector
$u\in\mathcal P_j$ is realized by row
sums $e'u_i$ after sufficient refinement.
Indeed take a rational convex expression
in the permutations defining $\mathcal P_j$.
Rational coefficients suffice by deleting
affinely dependent vertices until the
remaining rational system has a unique
solution. Take $q$ clearing denominators.
For each old embedding assign the same
proportions of its $q$ extensions to
the corresponding permutations. In the
column for $(\sigma',k)$ place a one where
the permuted weight is at least $k$.
The resulting row sums are as claimed.
Only finitely many vectors arise at one
time, so one refinement works for all of
them.

Given an admissible tuple, one can
consequently insert lattice chains of
the required sizes after refinement.
For each transition take bases giving
Smith form and apply this construction
to the Smith valuations. Splitting each
diagonal valuation into increments of
$1/e'$ by the table gives the lattices.
For the two original crystalline tuples
we retain the chains from their prescribed
products, using \eqref{labelspl9} for
refinements. At an intermediate tuple
which will be triangularized in two
different coordinate orders choose just
one set of chains to serve for both.

\begin{lem}\label{trianglepath9}
For any such tuple with these chains and
any coordinate order there is, after
further refinement, a sequence of reduced
paths from it to a diagonal chain with
initial lattice valuations $\ell_j$ and
table row sums $e's_{ji}$. Any two diagonal
chains with the same valuation array are
connected by reduced paths.
\end{lem}
\begin{proof}
In this proof the current index before
any further refinement is written $e$.
We verify the construction of
\cite[Lemmas~5.10--5.11, pp.~24--25]{DFpc9}
over $S$. Consider an individual step
with adapted basis $B$, going from
$B S^N$ to $B\Delta_r(x)S^N$.
Insert $B\Delta_r(y_u)S^N$ for rational
$0\le u\le1/e$ with $v(y_u)=u$.
For an inclusion $L_0\supseteq L_1$
at the given position the intermediate
lattice is intrinsically $L_1+y_uL_0$,
as is seen in this adapted basis. Thus
refinement is independent of the bases
at a junction. Refining again between
$u$ and $u'$ gives the same lattice at
$u+v$ for $0\le v\le u'-u$ by adding
$y_v(L_1+y_uL_0)$ to $L_1+y_{u'}L_0$.
The
sum of the last $d$ triangular valuations
in our order is the least valuation of
the nonzero minors on the last $d$ rows.
Indeed this is invariant under changes
of basis and is immediate in a triangular
basis. It is therefore a minimum of finitely
many functions $b+ku$ with rational $b$
and integral $k$, counting the modified
columns. Each triangular valuation is
piecewise affine with integral slopes
and rational breakpoints.

For $u<u'$,
\[
  (y_{u'}/y_u)(L_1+y_uL_0)\subseteq
  L_1+y_{u'}L_0\subseteq L_1+y_uL_0 .
\]
In triangular coordinates
these inclusions bound the increment of
each diagonal valuation between zero
and $u'-u$. Hence the slopes are zero
or one. Clear the denominators of all
initial valuations and breakpoints by
a common refinement to index $e'$. The
new chains sample these functions at
multiples of $1/e'$, so at each new
position every increment is either zero
or $1/e'$, with the number of positive
increments equal to the required size
by determinants. These refinements work
for both choices of order on the same
tuple by including both finite lists.
They also agree with the crystalline
refinement because splitting each diagonal
factor in place inserts exactly these
intermediate lattices.

Choose triangular bases at all positions,
normalizing the diagonal entries to powers
of $x'$ by unit changes of columns.
Use $B_j$ at the start and
$\varphi(B_{j-1})$ at the end of a chain.
Use the chosen coordinate order for both
rows and columns, returning to the original
coordinate names at the end. Replace every
basis $B$ by
\[
     D_z B D_z^{-1},\qquad
     D_z=\operatorname{diag}(z^{N-1},z^{N-2},\ldots,1).
\]
Each resulting matrix is polynomial,
including at $z=0$. The determinant is
constant and nonzero, and the final
basis is still the Frobenius of the
preceding initial basis, since $\varphi$
fixes $z$. For an individual transition
matrix $T$ between consecutive bases, both
$T$ and $x'T^{-1}$ have entries in $S$
by the lattice inclusions. Hence their
conjugates have entries in $S[z]$ by
triangularity. The transformed transition
has diagonal entries one or $x'$.
It can be written with the prescribed
single diagonal step and invertible
interleavings over $S[z]$. Indeed,
simultaneously permute the rows and
columns to bring the unit diagonal
positions first, keeping their relative
order. Their block is upper unitriangular.
Eliminate it by invertible operations.
For the remaining square block $J$ of
size $r$, the matrix $x'J^{-1}$ has
entries in $S[z]$, and its
determinant is one. Thus $J$ is $x'$
times an invertible polynomial matrix.
This proves the required factorization.

The initial basis matrices give the
polynomial $\bar L_j$ and the product of
transitions gives exactly the Frobenius
equation. At $z=1$ the prescribed lattices
are recovered. At $z=0$ they are diagonal,
with the row sums specified by the two
endpoint valuations in \eqref{pdarray9}.

Lastly two zero-one tables of the same
row and column sums are related by
switches of two rows in two columns
where their entries are opposite, with
the rows agreeing in every intervening
column. This is
\cite[Lemma~5.6, pp.~22--23]{DFpc9},
applied separately to the two tables at
each residue index. Here equality of the
array gives equality of initial diagonal
valuations by the cyclic formula, so
the initial lattices are the same.
To see that every required switch can be
made over $S$, choose the two coordinates
in the current basis just before its
first position and put
\[
      W(z)=(1+zE_{12})(1-zE_{21})(1+zE_{12})
\]
on them, using the identity on the
remaining coordinates. Write each step
in the common coordinate basis as
$P_i\Delta_{r_i}(x')P_i^{-1}$ for a
permutation matrix $P_i$. Insert $W(z)$
before the first selected diagonal step
and $W(z)^{-1}$ after the second. Every
intervening step and the product from
the first through the second step are
scalar on these two coordinates. The total
transition is unchanged. The parameter
$z=1$ gives the signed interchange of
these coordinates on the intermediate
lattices, and $z=0$ restores the original
chain. The factors are polynomial with
determinant one, as in
\cite[Lemma~5.7, p.~23]{DFpc9}. This proves
the assertions.
\end{proof}

\subsection{Connecting the arrays}

We finish the proof using the finite
polytope argument of Dieulefait and
Freitas. We give the exact ingredient and
verify its realization with the field
restriction. An elementary
change is specified by two coordinates
$i,k$, the vector $v_0=\mathbf e_i-\mathbf e_k$,
a rational number $\delta$, and a segment
$r,\ldots,r+d$ of the residue cycle,
$1\le d<f$. It is permitted when the
two entries of $s_j$ are equal at every
strictly intermediate index and both
changed vectors
\[
                s'_r=s_r-\delta v_0,\qquad
                s'_{r+d}=s_{r+d}+p^d\delta v_0
\]
belong to their respective $\mathcal P_j$.
Other entries of the array stay unchanged.
Equivalently add $p^b\delta v_0$ to
$\ell_{r+b}$ for $0\le b<d$ in
\eqref{pdarray9}.

By \cite[Lemmas~6.2--6.3, pp.~27--28]{DFpc9},
every rational array in the product of
the polytopes \eqref{polface9} with no
common tight set can be taken by finitely
many elementary changes to the array
with every entry of $s_j$ equal to
$a_{j,N}/N$, allowing the cycle to be
repeated. The polytopes there are exactly
the convex hulls of permutations of the
nondecreasing averages used here. The
change above is their (6.1)--(6.2), with
the same factor $p$ because $\varphi$
is the absolute Witt Frobenius on the
first tensor factor. Our two arrays meet
the hypotheses by Lemma~\ref{strictarray9}.
If the residue cycle has to be repeated,
use an unramified enlargement. Every
listed change can be repeated in parallel
on the copies of its segment, which are
disjoint since $d<f$.

We show how to realize a change by the
previous lemma, adapting
\cite[Proposition~6.1, pp.~26--27]{DFpc9}.
Interchange $i,k$ if needed to take
$\delta>0$, omitting a zero change.
Use elements $y_a=x^{ea}$ of valuation
$a$ for rational $a$, allowing fractions
in $\operatorname{Frac}S$. Begin with
$B_j=\operatorname{diag}(y_{\ell_{ji}})_i$
and change these bases on the segment to
\[
                B^*_{r+b}=B_{r+b}
                    (1+y_{-p^b\delta} E_{ki})
                                   \qquad(0\le b<d).
\]
The additional entry has valuation
$\ell'_{r+b,k}\ge0$ by the cyclic formula.

Compute $(B_j^*)^{-1}\varphi(B_{j-1}^*)$,
with the unchanged bases elsewhere. At
intermediate indices the two elementary
factors cancel by equality of the two
entries of $s_j$ and $\varphi(y_a)=y_{pa}$.
The only new transition entries are in
position $(k,i)$ and are
\[
                  -y_{s_{ri}-\delta}
                 \quad\text{at }r,\qquad
                  y_{s_{r+d,k}-p^d\delta}
                 \quad\text{at }r+d .
\]
A minor term using such an entry can use
only diagonal entries outside $\{i,k\}$.
Its valuation is therefore a subset sum
of the changed vector at the appropriate
index, including $i$ at the first end
or $k$ at the second. All minor bounds
hold by \eqref{polface9}, including
integrality for size one, and the
determinants are unchanged. The resulting
tuple is admissible.

Use two orders with $i,k$ adjacent.
Putting $k$ first gives the old triangular
valuations. Putting $i$ first gives, on
the segment, the new valuation in row
$k$ since the projected two-dimensional
lattice has that minimum there. Its
determinant gives the other new valuation.
Thus the same tuple gives both arrays.
Choose one set of chains in this tuple
and apply Lemma~\ref{trianglepath9} in
the two orders. The resulting paths
meet at the chosen chains and have the
desired diagonal ends.

All refinements can be taken in common.
First determine the finite list of rational
changes and the associated admissible
tuples over $S$, before choosing the
intermediate chains. Clear denominators
for all Smith tables at once and choose
the chains. Then clear all the triangular
breakpoints, using both orders at the
intermediate tuples. Enlargements of
residue degree in these operations just
repeat the data as explained above. The
two original crystalline chains give
diagonal ends by Lemma~\ref{trianglepath9}.
The elementary changes connect these
ends to the same constant array, with
switches at each common diagonal array.
All junctions now match at every position.
Reversing a path uses $z\mapsto1-z$.
If necessary one can insert a constant
path. Lemma~\ref{liftreduced9} completes
the proof of Theorem~\ref{plainconnect9},
after undoing the common twist.
\hfill$\square$

\begin{cor}\label{applyplain9}
For a cusp of Theorem~\ref{eligible9} fix
any finite list of further crystalline
lifts of the identity over $B_1$ with the
same weights and no contacts. One can
choose $B_2$ in Proposition~\ref{realtower9}
so that over every further finite extension
a single geometric component contains
the restrictions of the distinguished
lift, the prescribed list, and the
representatives chosen over $B_1K_t$ in
the proof of Proposition~\ref{joinall9},
one for each polynomial there. In
particular this applies over $B_*$.
\end{cor}
\begin{proof}
Use \eqref{nocontact9} and the inertian
element of Theorem~\ref{eligible9} to
apply Proposition~\ref{joinall9} with
$K_b=B_1$, using Theorem~\ref{plainconnect9}
for its restricted version. The unramified
enlargement to $B_*$ does not decrease
the inertia image.
\end{proof}

\section{A family leaving the ordinary component}\label{depart9}

It remains to vary the weight. We begin
with a single analytic parameter. We will
interpolate the cocycles and a fixed
finite set of de Rham coordinates. The
associated periods at integral weights
may have arbitrarily large poles.

Take $p>2$, $K_0=\Q_{p^2}$, $G=G_{K_0}$,
$E=K_0$
and $\sigma$ the nonidentity automorphism
of this quadratic field. Take $N=2b+1$
with $b\ge1$, $l=2b$, $H_j=\kappa(b-j)$
for $\kappa$ a positive even integer,
and set $k=H_0-H_l=2b\kappa$.
Define
\[
    z_j^*=(1+p)^{2^{j+1}},\qquad
    u_j=\operatorname{unr}(z_j^*),\qquad
    d_j=\epsilon^{H_j}u_j .
\]
The unramified character is specified by
its value on geometric Frobenius. Let
$\chi$ denote the Lubin--Tate character
of $K_0$ for $p$. For any finite extension
$K/K_0$ of absolute residue degree $f$,
\begin{equation}\label{normlt9}
         \chi(\operatorname{rec}_K y)=
            p^{-(f/2)v_K(y)}\Nm_{K/K_0}(y)
                                      \quad(y\in K^\times)
\end{equation}
where $v_K$ takes value one on uniformizers.
Indeed the arithmetic reciprocity map
acts on Lubin--Tate torsion by the inverse
of the unit part. Invert it for our
convention, use norm compatibility and
the valuation of a norm
\cite[Theorems~2.1(2)--(3), 10.15,
pp.~6, 60--61]{Oh9}.
In particular the logarithm on the unit
part of $\chi$, zero on the Teichm\"uller
factor, is in $p\mathcal O_E$.

For $|s|_p\le1$ write $\chi_s$ for
$\exp(s\log\chi)$, so $\chi_s=\chi^s$
at integral $s$ divisible by $p^2-1$.
We call $w$ classical here if
\[
       w=0\quad\text{or}\quad
       w>2k,\qquad w\in 2(p^2-1)\Z_{\ge0}.
\]
In statements on a disc we include only
classical integers in that disc.

\begin{thm}\label{polearc9}
Assume Hypothesis $(\mathrm{DF})$ of \S\ref{localcomp9}.
For some $m\ge2$ there is an analytic
family of continuous representations $V_s$
of $G$ for $s=p^m T$, $|T|\le1$, with
entries in $E\langle T\rangle$ uniformly
continuous in the group variable in
Gauss norm. It has the following properties.
\begin{enumerate}
\item $V_0$ is upper triangular with
diagonal entries $d_0,\ldots,d_l$ in that
order. Throughout the family the middle
characters $d_j$, $0<j<l$, are direct
summands, and $\det V_s=\chi_s\prod_j d_j$.
On $G_{K_0(\mu_p)}$ one has $V_0-1$
divisible by $p$ and $V_s-V_0$ divisible
by $p^2$ over the integral Tate algebra.
\item At every classical $w$, $V_w$ is
crystalline with lists \eqref{loclists9}.
Over every finite $K/K_0$ the roots are
given by \eqref{orderpsi9} with
$z_j=(z_j^*)^{f/2}$. For $w>0$ there are
no contacts.
\item At every classical $w$, the extreme
two-dimensional summand twisted by
$(d_l\chi^w)^{-1}$ has a nonzero invariant
period over $E\otimes_{\Q_p}B_{\rm cris}$
fixed by $\varphi$, with order exactly
$-k$ at the identity embedding of $E$.
The order of a vector means the minimum
order among its entries.
\end{enumerate}
\end{thm}

\subsection{Two components of the period ring}

Put $O=B_{\rm dR}^+$ and
$B_e=B_{\rm cris}^{\varphi=1}$, writing
$\mathbb B_e=E\otimes_{\Q_p}B_e$.
For $B_{\rm dR}$ and $B_{\rm cris}$ use
\[
          E\otimes B\longrightarrow B\times B,
             \qquad a\otimes u\longmapsto (au,\sigma(a)u).
\]
The unspecified tensor product is over
$\Q_p$. On the crystalline ring the
operator $1\otimes\varphi$ interchanges
the components and applies $\varphi$ to
the entries. We refer to the two components
as identity and $\sigma$. In particular,
on the second factor multiplication by
an $E$-scalar uses its image under $\sigma$.
The Galois group $G$ acts on the period
coordinates.

For any integer $d\ge1$ we have the
strict exact sequence of Banach spaces
\begin{equation}\label{xper9}
 0\longrightarrow\Q_p\longrightarrow
   X_d:=B_e\cap t^{-d}O
          \longrightarrow t^{-d}O/O\longrightarrow0,
 \qquad X_d=t^{-d}(B_{\rm cris}^+)^{\varphi=p^d}.
\end{equation}
Indeed the last equality follows from
\cite[Theorem~6.25(1), p.~181]{FO}, since
the numerator $t^d x$ for $x\in X_d$ and
all its Frobenius iterates lie in
$\mathrm{Fil}^0$, and $\varphi(t^d x)=p^d t^d x$.
The reverse inclusion is immediate.
For exactness see \cite[Theorem~6.26(1),(4),
p.~182]{FO}, including $B_e\cap O=\Q_p$.
Use the norm from $t^{-d}B_{\rm cris}^+$
and the quotient identified with $J_d$
by multiplication by $t^d$. Strictness
and bounded splittings follow from
\cite[Lemma~3.2, (3.5), pp.~9--10]{DFpc9}.
In particular reduction to any fixed
finite de Rham order is continuous on
these spaces, and they carry a continuous
Galois action as in the proof of
Lemma~\ref{preserveH9}. We tensor
\eqref{xper9} with $E$ and use the two
embeddings to split the quotient. For
$b=(b_1,b_\sigma)\in\mathbb B_e$,
\[
  b\in E\otimes X_d\iff
  \ord_t b_1\ge-d\ \text{and}\ \ord_t b_\sigma\ge-d .
\]
Indeed the embedding matrix of a
$\Q_p$-basis of $E$ and its inverse
have de Rham integral entries. Thus the
two principal parts can be specified
independently.

Use a nonzero Lubin--Tate period $P$ with
\[
        P\in B_{\rm cris}^+\cap tO,\qquad
        gP=\chi(g)P,\qquad
        \varphi^2 P=pP .
\]
This is the period in the proof of
\cite[Proposition~2.3, p.~5]{BerLT9},
for the unramified quadratic field,
uniformizer $p$ and $q=p^2$. Then
$P\varphi(P)/t$ is integral in $O$ and
Frobenius fixed, hence a nonzero rational
$p$-adic scalar. Thus $P,\varphi(P)$
are invertible in $B_{\rm cris}$ and
have orders exactly $1,0$. It follows
also that $\chi\chi^\sigma=\epsilon$.
For $\mu=\chi/\chi^\sigma$ put
\begin{equation}\label{taulf9}
         \tau=\left(\frac P{\varphi(P)},
               \frac{\varphi(P)}{pP}\right)\in\mathbb B_e^\times .
\end{equation}
The factor $p$ in the second denominator
makes the pair Frobenius fixed. It
transforms by $\mu$ and has orders $1,-1$.

Consider the family of characters
\[
                 \eta_s=\mu^{2k}\chi_s\,d_l/d_0 .
\]
For $u=u_l/u_0$, choose $U$ a unit
in the completed unramified integers
$W(\ol{\mathbf F}_p)$ with
$\varphi^2 U=u(\Phi_{K_0})U$.
Such a unit exists by starting with one
modulo $p$, and correcting modulo successive
powers of $p$ by solving $y^{p^2}-y=c$
over $\ol{\mathbf F}_p$. Hence
$gU=u(g)^{-1}U$ by continuity, since
arithmetic Frobenius acts by $\varphi^2$
there. This is the covariant period of
\cite[Lemma~8.3.3, p.~118]{BCperiods}.
For a classical $w$ the pair
\[
   \lambda=(\lambda_1,\varphi\lambda_1),
   \qquad
   \lambda_1=(P/\varphi(P))^{-2k}t^k P^{-w} U
\]
is an invariant crystalline period for
$E(\eta_w)$. In fact $\eta_w(g)g\lambda=\lambda$,
and
\begin{equation}\label{poleslope9}
  \ord_t(\lambda_1)=-k-w,\qquad
  \ord_t(\varphi\lambda_1)=3k,\qquad
  \varphi^2\lambda=r_w\lambda,\quad
             r_w=p^{2k-w}z_l^*/z_0^* .
\end{equation}
In particular $r_w\ne1$. By
\eqref{xper9} choose $b_w\in\mathbb B_e$
with principal parts $(\lambda_1\bmod O,0)$.
Then
\[
                c_w(g)=\eta_w(g)g b_w-b_w
\]
takes values in $E$ since both principal
parts vanish and the difference is
Frobenius fixed. This is a continuous
cocycle, and its cohomology class is
nonzero. Otherwise subtracting a constant
from $b_w$ would give a nonzero invariant
period fixed by Frobenius, impossible
by \eqref{poleslope9}. Indeed $\lambda$
is a basis over the unramified base
tensored with $E$, and $\varphi^2$ acts
linearly there.

\subsection{Interpolating the cocycle from a bounded jet}

Let $X=O/t^{4k}O$ with $E$-action
$e\cdot x=\sigma(e)x$. Embed $E$ there
by $\sigma$, and set $Y=X/\sigma(E)$.
The operators
\[
  L_s:Y\longrightarrow C(G,Y),\qquad
     (L_s y)(g)=\sigma(\eta_s(g))\,g y-y
\]
form an analytic family of bounded
$E$-linear maps for $|s|_p\le1$.
The norm in the target is the uniform
norm. Indeed the logarithm in $\eta_s$
has norm at most $p^{-1}$ uniformly,
and $p$ is odd. The scalar rule on $X$
makes the power series analytic over
$E$ with this action.

\begin{lem}\label{lzero9}
Assume Hypothesis $(\mathrm{DF})$ of \S\ref{localcomp9}.
The operator $L_0$ has closed image and
its kernel has dimension two over $E$.
\end{lem}
\begin{proof}
Give $X$ the twisted action in this
operator. The periods \eqref{poleslope9}
identify the piece at order $j$ with
$\mathbf C_p(j-3k)$ for $0\le j<4k$.
By Tate--Sen
\cite[Theorem~2.2.7, p.~15]{BCperiods}
its continuous $H^0$ and $H^1$ vanish
except at $j=3k$, where both are
one-dimensional over $K_0=E$.
Here and below we apply the theorem to
the finite local field under consideration.
The $\sigma$-component of $\lambda$
gives a nonzero invariant in the jet.
It follows that the invariants of $X$
have dimension one and $H^1(G,X)$ is
finite dimensional. Indeed the successive
quotient maps admit bounded linear
sections by the Banach splitting in
\eqref{xper9} and the same basis argument
for arbitrary Banach spaces over $E$.
They give exact sequences of continuous
cochains.

Any element of $\ker L_0$ lifts to a
vector in $X$ whose twisted coboundary
is $\sigma(c)$ for an $E(\eta_0)$-valued
cocycle $c$. Modulo coboundaries its
class is independent of the lift. We
show that the image of this map to
$H^1(G,E(\eta_0))$ has dimension one.
Its kernel is the invariant line in $X$,
since $\eta_0$ is nontrivial.

For such a $c$ consider the extension
\[
             W(g)=
                \begin{pmatrix}\eta_0(g)&c(g)\\0&1\end{pmatrix}.
\]
It is de Rham. In fact we can solve
$\eta_0(g)g b-b=c(g)$ in $E\otimes O$.
At the identity component start with
the zero jet of length zero. At the
other start with the given lift of
length $4k$. A correction at order $j$
is possible by vanishing of $H^1$ for
$\mathbf C_p(j+k)$ at the first component
and $\mathbf C_p(j-3k)$ at the second,
respectively for $j\ge0$ and $j\ge4k$.
These are the correct twists by
\eqref{poleslope9}. Indeed the error
of the current solution modulo the
next filtration step is a cocycle on
that graded piece. Taking the inverse
limit gives an invariant column $(-b,1)$,
independent of the column $(\lambda,0)$.

Use the semistable comparison and descent
of \S\ref{centerrec9}. The Weil inertia
of $W$ acts unipotently by exactness and
is finite, hence trivial in characteristic
zero. Monodromy vanishes on the subobject
and quotient, so if nonzero it would
induce a nonzero map from the quotient
to the subobject. Over a field of
semistability of absolute residue degree
$f$, the identity
$N_{\rm mon}\varphi^f=p^f\varphi^f N_{\rm mon}$
would give $1=p^f r_0^{f/2}$, impossible
by valuation. Thus $W$ is crystalline.
Lift the identity period of the quotient
to a crystalline period and correct it
by a period of the subobject to make it
Frobenius fixed. This is possible since
$1-\varphi$ is invertible on the subobject
by $r_0\ne1$. We obtain $(-b',1)$ with
$b'\in\mathbb B_e$ and the same coboundary.

The principal parts of $b'$ are invariant
under the twisted action. Their space has
dimension at most one. Indeed among all
negative orders only order $-k$ at
identity can have an invariant on its
graded piece by \eqref{poleslope9} and
Tate--Sen. Apply the assertion first at
any bounded pole order and then take the
union. A zero principal part gives a
constant $b'$ by \eqref{xper9}, hence
a coboundary class. This proves the
upper bound, and $b_0$ constructed above
realizes a nonzero class in the image
by taking its second jet. The dimension
assertion follows.

For closedness first work on $X$.
Its coboundary operator has closed image.
Indeed choose continuous representatives
of a basis of its finite dimensional
$H^1$ and add their span to the image.
This gives a bounded surjection onto the
space of cocycles, which is closed in
the Banach space of cochains. The
surjection is open, by the Banach open
mapping theorem as used in
\cite[Lemma~3.2, pp.~9--10]{DFpc9}.
The inverse image of the coboundaries
under this surjection is the original
domain times zero, so they are closed.
The inverse on any closed complement
of the invariants is bounded.

If $\operatorname{im} L_0$ were not
closed, there would be vectors in a
closed complement of $\ker L_0$ of norms
bounded above and bounded away from zero,
with images tending to zero. Indeed
otherwise the restriction would be
bounded below and its image complete.
Lift the vectors to bounded $x_n\in X$
by a bounded section. Write their
coboundaries in the form
$\sigma(c_n)+o(1)$ with bounded continuous
$E$-valued cochains $c_n$ and the error
uniform in $g$, using the same section.
The differentials of $c_n$ tend uniformly
to zero. After a common scaling their
values are integral, and for each $a$
their reductions modulo $p^a$ are
eventually cocycles. There are only
finitely many such cocycles by
\cite[Chapter I, Corollary~2.3, pp.~27--28]{MilADT9}
for the finite module
$(\mathcal O_E/p^a)(\eta_0)$ and the
finiteness of its coboundaries. Thus
a diagonal subsequence converges
uniformly. Along this subsequence the
$x_n$ converge modulo the invariants
by the bounded inverse above. Their
images in $Y$ therefore converge modulo
$\ker L_0$ and the limit must have zero
image under $L_0$. This contradicts the
lower bound on norms in the chosen
complement.
\end{proof}

Let $U'$ be a closed complement to
$\ker L_0$ and $Q$ a bounded projection
onto $\operatorname{im}L_0$. Such
complements over $E$ follow by lifting
bases of the unit balls modulo the
uniformizer, after rounding norms upwards
to the value group. For $x\in\ker L_0$
define
\[
       A_s x=x-(Q L_s|_{U'})^{-1} QL_s x .
\]
Here the inverse is from the closed
image of $L_0$ to $U'$, and exists on
a small closed disc about zero by the
Neumann series. Thus $A_s$ is analytic
and parametrizes the kernel of $Q L_s$.
For every classical $w$ in the disc the
two vectors from the second component
of $\lambda$ and of $b_w$, taken modulo
$t^{4k}$ and constants, are independent
in $\ker L_w$. Indeed the invariant
vector has order $3k$ and is nonzero
modulo constants, and the second vector
gives the nontrivial cocycle class above.
Thus $\ker L_w=\ker QL_w$ by equality
of dimensions. These classical weights
accumulate at zero, for example by taking
$2(p^2-1)p^n$ with $n$ large. The analytic
operator $L_s A_s$ is therefore identically
zero. This identity principle holds also
with Banach coefficients, since a nonzero
first coefficient would dominate sufficiently
near zero after dividing by the initial
power of the variable.

Transport the class of $b_0$ in $Y$ by
$A_s$ and lift analytically to a vector
$Y_s\in X$ by a bounded section. Its twisted
coboundary is $\sigma(c_s)$ for an analytic
family of continuous cocycles $c_s$ with
values in $E(\eta_s)$, since the copy of
$E$ is a closed subspace with bounded
inverse to its embedding. Fix $g_0$ with
$\eta_0(g_0)\ne1$. Subtract the constant
corresponding to
$c_s(g_0)/(\eta_s(g_0)-1)$ from $Y_s$,
shrinking the disc when necessary.
Then $c_s(g_0)=0$ for the adjusted cocycle.
It is nonzero at $s=0$ as a cochain,
and stays nonzero near zero. Thus it
cannot be a coboundary there.

At each classical $w$ the two independent
vectors described above span $\ker L_w$.
Consequently, by rescaling $b_w$ by a
nonzero $E$-scalar and translating it by
a constant in $E$, we can and do require
\begin{equation}\label{jetagree9}
     \eta_w(g)g b_w-b_w=c_w(g),\qquad
     b_{w,\sigma}-Y_w\in t^{3k}O
                                  \pmod{t^{4k}O}.
\end{equation}
Here $c_w$ is the interpolated cocycle.
Indeed before adjustment the expression
for $Y_w$ is
$\sigma(a)b_{w,\sigma}+\sigma(d)
+\sigma(e)\varphi(\lambda_1)$ modulo
$t^{4k}$, for $a,d,e\in E$. The nontrivial
class forces $a\ne0$. Replacing the lift
by $a b_w+d$ leaves just the last term,
of order at least $3k$. The order of
the first component of $b_w$ is still
$-k-w$. No analytic dependence on $w$
is asserted for $b_w$.

\subsection{Changing the de Rham lattice}

Put
\[
       W_s(g)=
           \begin{pmatrix}\eta_s(g)&c_s(g)\\0&1\end{pmatrix},
  \qquad
       \Lambda_{s,1}=O^2,\qquad
       \Lambda_{s,\sigma}=Ot^k e_1+
                               Ot^{-k}(-Y_s,1)^t .
\]
Here any lift of $Y_s$ to $O$ gives the
same lattice, since only its reduction
modulo $t^{2k}$ matters. Write $\Lambda_s$
for the pair. It is preserved by the
semilinear action $W_s(g)g$ by the
cocycle equation modulo $t^{4k}$.
We first exhibit a basis of $\Lambda_0$
over $E\otimes O$ in the columns of a
matrix over $\mathbb B_e$. Choose
$u'\in\mathbb B_e$ lifting the principal
part of $-\tau_1^{-2k}/b_{0,1}$ at the
identity component and integral at
$\sigma$, by \eqref{xper9}. Put $v=\tau^k u'$
and
\[
        B_0=\begin{pmatrix}
          -\tau^k b_0&-\tau^{-k}-b_0 v\\
          \tau^k&v
                  \end{pmatrix}.
\]
It has determinant one. In the first
component $\tau_1^k b_{0,1}$ is a unit,
$v_1$ is integral and the chosen principal
part cancels the pole in the second column.
In the second component $v_\sigma$ and
$\tau_\sigma^k$ have order at least $-k$.
For each column $(x,y)^t$ one has
$x+Y_0 y\in t^k O$ by \eqref{jetagree9}
and the order $k$ of $\tau_\sigma^{-k}$.
This proves membership, hence equality
of lattices by determinants.

For $M_k=E\otimes X_k$ consider the maps
\begin{align*}
 \mathcal T_s:M_k^2
      &\longrightarrow (t^{-k}O/O)^2\oplus t^{-k}O/t^kO,\\
 (x,y)^t&\longmapsto (x_1,y_1,x_\sigma+Y_s y_\sigma)
\end{align*}
where each entry in the target is reduced
as indicated, and the last summand uses
the $\sigma$-action of $E$. They are
analytic in operator norm by
\eqref{xper9} and continuity of multiplication
on finite jets. The kernel at zero is
$B_0 E^2$, since application of $B_0^{-1}$
to a vector in it gives an integral
Frobenius-fixed pair. The map at zero is
surjective. Indeed represent any element of the target
by a vector in $t^{-k}(E\otimes O)^2$,
choosing the last $y$ coordinate zero.
Apply $B_0^{-1}$, lift the resulting
principal parts to $\mathbb B_e^2$ by
\eqref{xper9} with bound $2k$ since
$B_0^{-1}$ has entries of order at least
$-k$, and multiply back by $B_0$.
The result differs from the representative
by a vector in $\Lambda_0$. Thus it lies
in $M_k^2$ and maps to the required element.

Choose a closed complement of $B_0 E^2$
in $M_k^2$. On this complement $\mathcal T_s$
stays invertible onto the target on a
smaller disc, with analytic inverse by
the Neumann series. Subtract from each
column $v_0$ of $B_0$ the inverse applied
to $\mathcal T_s v_0$. This gives analytic
columns $B_s$ in the kernel. Their
determinant is integral at both components
since the determinant lattice of $\Lambda_s$
is the unit lattice. It belongs to $E$
by \eqref{xper9} and is analytic, as
is also seen by evaluating at identity
modulo $t$. At zero it is one, so on a
smaller disc the matrix is invertible over
$\mathbb B_e$ and its columns generate
$\Lambda_s$.

It follows that
\begin{equation}\label{bpair9}
              R_s(g)=B_s^{-1}W_s(g)g(B_s)
\end{equation}
has entries in $E$, being Frobenius fixed
and integral over the de Rham valuation
ring. It gives a representation by the
cocycle identity. It is analytic in $s$
with coefficients continuous in $g$ in
the uniform norm. Indeed the entries are
recovered from the first component modulo
$t$. The entries of the adjugate of $B_s$
and of $B_s$ have poles of order at most
$k$, so computing the numerator requires
only finitely many de Rham coefficients.
The action on such jets is continuous
and uniformly bounded, and the determinant
is an analytic unit. These arguments
for $s\in E$ give the asserted identities
of convergent series by the identity
principle. In particular the scalar-valued
series have coefficients in $E$ by taking
successive difference quotients at zero,
using closedness of $E$ in $\mathbf C_p$.

\subsection{The embeddings and the twist}

At a classical $w$ take the two columns
\[
                  B_w^{-1}
                    \begin{pmatrix}\lambda&-b_w\\
                                    0&1\end{pmatrix},
\]
where the first entry denotes the whole
two-component period \eqref{poleslope9}.
They are invariant for $R_w$ by
\eqref{jetagree9} and form a basis over
the crystalline period ring with coefficients.
Thus $R_w$ is crystalline, with roots
$r_w,1$ for $\varphi^2$. At identity
the two matrix columns before applying
$B_w^{-1}$ have minimum entry order
$-k-w$ and determinant order $-k-w$.
This gives weights $-k-w,0$ there. At
$\sigma$, taking coordinates in
$\Lambda_{w,\sigma}$ gives the matrix
\[
        \begin{pmatrix}
        t^{-k}\varphi(\lambda_1)&
                        t^{-k}(Y_w-b_{w,\sigma})\\
                      0&t^k
        \end{pmatrix}.
\]
Its minimum entry order is $k$ and its
determinant order is $3k$, so the weights
are $k,2k$. These readings use the filtered
comparison \cite[Proposition~6.3.7,
pp.~79--80]{BCperiods}, since $B_w$
is an adapted change from the standard
lattice to $\Lambda_w$.

Twist $R_s$ by $d_0\mu^{-k}$. This adds
$-H_0+k$ at identity and $-H_0-k$ at
$\sigma$ by \eqref{taulf9}, and multiplies
both roots by $p^{-2H_0}z_0^*$. The new
weights are therefore $-H_0-w,-H_l$
and $-H_0,-H_l$, and the roots are
\[
              p^{-2H_l-w}z_l^*,\qquad
              p^{-2H_0}z_0^* .
\]
The vector $B_w^{-1}\tau^{-k}e_1$
transforms under the twisted action by
$d_0\mu^{-2k}\eta_w=d_l\chi^w$, is
Frobenius fixed, and has exact order
$-k$ at identity by the lattice there.
At zero the first column of $B_0$
transforms by $\mu^k$ for $W_0$. Hence
the twisted representation is upper
triangular at zero with first entry
$d_0$. Its determinant is
$d_0^2\mu^{-2k}\eta_s=d_0 d_l\chi_s$
since $\det B_s\in E^\times$.

Insert the remaining characters $d_j$
in the middle. All asserted roots over
$K$ follow by taking the power $f/2$.
At $w>2k$, the least valuation divided
by $f$ is $-H_l-w/2$, below $-H_0$.
For $1\le d<N$ the sum of the first
$d$ normalized valuations exceeds the
averaged Hodge ordinate by
$H_{d-1}-H_l>0$. This proves the absence
of contacts.

Finally conjugate by
$\operatorname{diag}(p^{A(l-i)})_{i=0}^l$
on the left and its inverse on the right.
For $A$ large the strict upper entries
at zero are divisible by $p$, by compactness.
On $G_{K_0(\mu_p)}$ the diagonal entries
there are one modulo $p$. Shrinking the
disc to $s=p^mT$ makes the difference
of the matrices from their values at zero
divisible by $p^2$ in Gauss norm uniformly
on the group, since the analytic series
above have coefficients in the Banach
space of continuous functions. Constant
conjugation does not change the minimum
$t$-adic order of a vector. This proves
Theorem~\ref{polearc9}.
\hfill$\square$

\section{Period equations in a family of representations}\label{finiteper9}

The one-parameter family of
Theorem~\ref{polearc9} alone does not give
the density required in Theorem~\ref{densemark9}.
We need to control equations on a larger
space through the same points. We first
give a finite system of linear equations
for the periods used below, valid over a
complete local ring with $p$ inverted and
at finite Artin specializations. This
lets us pass from
a dense set of crystalline points to
infinitesimal data at a particular point.

Let $K/\Q_p$ be finite, $D/\Q_p$ a finite
coefficient field, $\varpi$ a uniformizer
of $D$. Let $A$ be a $p$-torsion free
complete Noetherian local algebra over
$\mathcal O_D$ with finite residue field.
We always mean a local structure map.
Write $S=A[1/p]$, endowed in this section
with the Banach norm over $\Q_p$ having
balls $p^n A$ of radii $p^{-n}$. This is
complete because $A$ is compact in its
maximal ideal topology and each ideal
$p^nA$ is closed there. The intersection
over $n\ge0$ is zero by
\cite[Lemma~10.51.4]{Krull9}. The norm
is submultiplicative.

\begin{lem}\label{congruence9}
Let $\rho:G_K\to\GL_m(A)$ be continuous
in the maximal ideal topology with
$\rho(g)-1\in\varpi M_m(A)$ for every
$g$. Then it is continuous in the Banach
topology as well.
\end{lem}
\begin{proof}
Its compact image in the original topology
is pro-$p$ by the congruence filtration
at the maximal ideal. As in the proof of
Lemma~\ref{preserveH9} it is topologically
generated by finitely many matrices.
For fixed $a$, modulo $\varpi^a$ the
subgroup generated by them is finite.
Indeed use all products of fewer than
$a$ of the differences of the generators
from one, including the empty product.
Their span over $\mathcal O_D/\varpi^a$
is a finite set containing all words
including inverses by geometric expansion.
The inverse image of this finite set is
closed in the original topology, because
$\varpi^a A$ is compact there. Thus the
same finiteness holds on the closed image,
and the finitely many congruence classes
are both open and closed.
\end{proof}

\begin{prop}\label{banper9}
Assume Hypothesis $(\mathrm{DF})$ of \S\ref{localcomp9}.
Suppose $\rho$ is as in Lemma~\ref{congruence9}
and $Z$ is a Banach $\Q_p$-space with a
continuous linear action of $G_K$. Suppose
$Z$ has a finite filtration by closed
stable subspaces with successive quotients
either finite dimensional or topologically
isomorphic as representations to
$\mathbf C_p(j)$ with $j\in\Z$. We use
the tensor action on $Z^m\widehat\otimes S$,
given on columns by $\rho(g)g$.

There is a bounded split $S$-linear
injection from some $S^r$ into this
tensor product and a matrix with $r$
columns and finitely many rows over $S$
whose kernel in these coordinates gives
exactly the invariant vectors. This
description persists under bounded maps
to finite dimensional commutative
$\Q_p$-algebras, meaning that the specialized
matrix gives all the specialized invariants.
One can impose additional bounded linear
equations given by fixed Banach operators
and scalar multiplication by elements
of $S$, in particular projection to a
specified embedding factor on a de Rham
jet.
\end{prop}
\begin{proof}
Use nonarchimedean Banach norms. For a
norm rounded up to powers of $p$ every
closed subspace has a projection of norm
at most one. Indeed reduce the unit ball
of the subspace modulo $p$, extend a basis
of its image to a basis of the full unit
ball modulo $p$, and lift, using vectors
of the subspace for the initial basis.
Successive digit expansion identifies the
space isometrically with families tending
to zero in these coordinates. The subspace
is given by the initial coordinates by
closedness. The same argument gives
bounded splittings in any equivalent norm,
as in \cite[Lemma~3.2, pp.~9--10]{DFpc9}.
Use such linear splittings to write $Z$
as a direct sum of its grades, beginning
with the top quotient and ending with the
last subspace. We need no equivariance of
these splittings.

For the finitely many exponents $j$ on
the infinite dimensional pieces take a
common finite extension $L/K$ such that
\[
               \epsilon(g)^j\rho(g)-1\in p^4M_m(A)
                                    \quad(g\in G_L).
\]
This is possible by Lemma~\ref{congruence9}.
On $\mathbf C_p$ consider
\[
       D_L:\mathbf C_p\longrightarrow C(G_L,\mathbf C_p),
                  \quad x\longmapsto(gx-x)_g .
\]
Its kernel is $L$. Moreover
$\operatorname{dist}(x,L)\le
p^{1/(p-1)}\|D_L x\|_\infty$ by
\cite[Theorem~1.7, p.~6, case $m=0$]{LeB9},
with the same normalization $v(p)=1$.

Round these norms upwards as above and
take the coordinate complement $U$ of
$L$. The inequality implies that $D_L$
is bounded below on $U$, with inverse
on its image of norm at most $p^2$.
In particular its image is closed.
Project onto the image and invert there
to obtain $J:C(G_L,\mathbf C_p)\to U$
with $J D_L=1$ on $U$, of norm at most
$p^2$.

These splittings and estimates persist
under taking $m$ copies and completed
tensor with $S$ over $\Q_p$, using the
basis description just given. We also
use that for a compact group $\Gamma$
and the Banach spaces $Y$ here,
\[
  C(\Gamma,Y\widehat\otimes S)=C(\Gamma,Y)\widehat\otimes S .
\]
Indeed use the coordinates of the second
factor. A continuous function on a compact
set takes values in a compact set, on
which the tails in the coordinate expansion
are uniformly small by a finite cover.
The converse follows by uniform convergence.

Now project the equations of invariance
for $g\in G_L$ grade by grade. On any
finite dimensional piece simply retain
all its coordinates as free parameters
at this step. On a piece $\mathbf C_p(j)$
the equation has the form
\[
             (D_L+T)x=b,\qquad
            (Tx)(g)=(\epsilon(g)^j\rho(g)-1)g x .
\]
Here $b$ is a bounded linear expression
in coordinates already handled. This
uses the triangular form coming from
the filtration and the uniform bounds
on the action over the compact group.
Choose the standard rounded norm on
this grade. Then $\|T\|\le p^{-4}$
since $g$ acts isometrically on
$\mathbf C_p$ and the entries multiplying
it belong to $p^4A$.
Write $x=x_L+x_U$ and retain $x_L$
as free coordinates. Applying $J$ leaves
\[
            (1+JT|_U)x_U=J(b-Tx_L),
\]
with the copies and completed tensor
understood. The operator is invertible
by a convergent Neumann series. Thus we
determine this part uniquely as a bounded
linear function of the retained coordinates.

The result is a split injection from
a finite free $S$-module since the retained
coordinates can be read off by projections
and $L$ is finite over $\Q_p$. Every
invariant vector occurs among its
candidates. Reimpose all original equations
for $G_K$ and any extra equations on
these candidates. Taking Banach coordinates
in their targets gives scalar rows in
$S^r$. The submodule they generate is
finitely generated by Noetherianity.
Choose a finite set of the rows generating
it. Their common kernel is the desired
space.

Finally, the construction of the candidates
and the equations commutes with bounded
specialization. For instance the inverse
series still converges after a bounded
map. In coordinates this follows by
applying the bounded map to the coefficients
of each operator, with operator norm
bounded by a fixed multiple of its original
norm, since columns on the lifted basis
determine the operator. The specialized
inverse identities remain true. Any solution
after specialization still satisfies the
projected equations and so occurs among
the specialized candidates. The full
equations there are equivalent to the same
finite rows since every other row was a
finite linear combination over $S$.
\end{proof}

We apply this to
\[
          Z=t^a O/t^{b'+1}O\quad(a\le b'),\qquad
          Z=X_k ,
\]
where $O=B_{\rm dR}^+$ as above. The first
has grades $\mathbf C_p(j)$,
$a\le j\le b'$, with continuous action,
and for the second use \eqref{xper9}.
The topology on each grade follows from
the quotient construction of $J_r$ in
\S\ref{fix9}, since multiplication by
a power of $\xi$ identifies its integral
successive quotients with
$\mathcal O_{\mathbf C_p}$, and $t$ differs
by a unit from $\xi$ in $B_{\rm dR}^+$.
Continuity also follows from the quotient
of \eqref{xper9} with sufficiently large
index and a Tate twist. For a fixed
embedding $\sigma:K\to D$ we may project
to the factor of $K\otimes_{\Q_p}D$
given by $\sigma$ on a de Rham jet. Its
idempotent acts by a finite sum of
multiplications by elements of $K$ on the
period side and elements of $D$ on the
coefficient side. These maps are bounded
and the projection commutes with $G_K$.

\begin{cor}\label{artper9}
In Proposition~\ref{banper9}, suppose a
set of points detecting every element
of $A$ has at least $h$ linearly independent
solutions over their respective finite
fields of values. Then all finite-extension
points have at least $h$ solutions.
At any point with exactly $h$, every
basis of solutions lifts to a basis over
each finite local Artin algebra over a
finite extension of $D$ with an algebra
map from $S$ reducing to that point.
One may extend scalars to a larger residue
field when specifying the basis.
\end{cor}
\begin{proof}
All minors of size $r-h+1$ vanish by
density after clearing powers of $p$.
At the given point some minor of size
$r-h$ is invertible. The same holds in
the Artin algebra. Elimination using that
minor makes the kernel free of rank $h$
with arbitrary lifts of its free coordinates.
This works also with a zero-size minor.
Independence in the target space follows
from the split injection.

For completeness, the required boundedness
of an algebra map follows already from
its residue condition. More generally let
$A$ map by a $\Z_p$-algebra homomorphism
to a commutative local ring with
nilpotent maximal ideal, containing
$\ol\Q_p$ or a finite coefficient extension,
such that its residue on $A$ is a point
with values in the integers of a finite
extension. Write $B$ for the image of
$A$. Then $B$ is Noetherian and the
kernel of the residue map on $B$ is
nilpotent. Modulo that ideal $B$ is finite
over $\Z_p$ as a submodule of the given
finite ring of integers. The successive
ideal quotients are finite over the reduced
image by Noetherianity, so $B$ is finite
and torsion free over $\Z_p$. The map into
$B[1/p]$ is therefore bounded and this
last algebra is finite dimensional over
$\Q_p$. One can first specialize to it
and then extend the solutions by scalars.
In particular this proves the assertion
for infinitesimal maps to dual numbers.
\end{proof}

\subsection{Crystalline points with specified marks}

In the rest of this argument $K$ contains
$K_0(\mu_p)$, with $K_0=\Q_{p^2}$. Let
$f$ be its absolute residue degree and
let $D$ contain all images of $K$. Use
the lists and characters in
\S\ref{depart9}. Consider data over $A$
of a common parameter $W$, and for each
index in a finite set $I$ a continuous
representation $U$ of $G_K$ of dimension
$N$ and $N$ marks $z_j$ for $0\le j\le l$.
In formulas involving one copy we omit
the index in $I$. Suppose
\begin{equation}\label{dilsmall9}
     W,\quad z_j-1,\quad (U(g)-1)_{ij}
                              \ \in\varpi\mathfrak m_A
\end{equation}
and suppose that there is a set of
points detecting every element of $A$
at which $W=w$ is classical and all the
representations are crystalline with lists
\eqref{loclists9} and compatible marks
\eqref{orderpsi9} at that $w$.
The marks are units, and the characters
\[
                  D_j=\epsilon^{H_j}
                                 \operatorname{unr}(z_j)
\]
are defined over $A$. Indeed unramified
powers of $z_j$ are defined on $\Z_p$
by continuity from integral powers, since
$z_j-1\in\varpi A$. They satisfy
\eqref{startmark9}. Define
$\chi_W=\exp(W\log\chi)$ over $A$ by
the uniformly convergent series. All
these characters are one modulo $\varpi$
by the field and congruence hypotheses.

We use the following character calculation.
For a point over a finite coefficient
field $D'$ containing $D$, an unramified
character with geometric value
$z\in1+\mathfrak m_{D'}$ is crystalline
of weight zero with $\varphi^f$-root $z$.
To check the coefficient convention,
construct a unit $V$ in
$W(\ol{\mathbf F}_p)\otimes_{\Z_p}\mathcal O_{D'}$
with $\varphi^f V=zV$. Start with $1$
modulo the coefficient uniformizer and
lift successively. Modulo that uniformizer
the ring is a product of copies of
$\ol{\mathbf F}_p$, on which $\varphi^f$
acts by $p^f$-power and a permutation.
On each cycle the additive correction
equation reduces to $y^{p^a}-y=c$ with
$a>0$, which has a solution. The limit
is a unit transforming by the inverse
character by continuity on the unramified
group. This proves the assertion. Together
with the Lubin--Tate period above this
also verifies that
\[
 D_j\ \text{has root }p^{-f H_j}z_j,\qquad
 D_l\chi_w\ \text{has root }
                      p^{-f(H_l+w/2)}z_l
\]
at a classical point. The period for
$\chi$ in the covariant module uses
the inverse of $(P,\varphi P)$.

\begin{prop}\label{primitives9}
The following identities and lifting
properties hold for these data.
\begin{enumerate}
\item One has $\det U=\chi_W\prod_j D_j$.
\item At any point with $W=0$ and
$U$ upper triangular with the indicated
specializations of $D_j$ on the diagonal,
the space of $G_K$-invariant periods of
$D_j\otimes U^\vee$ with entries in $X_k$
with coefficients is one-dimensional for
each $j<l$. The $j$-th entry of a nonzero
such period is a nonzero scalar. The
period lifts over every Artin point as in
Corollary~\ref{artper9}, with this entry
remaining nonzero on reduction.
\item Define $\eta_i$ for $1\le i\le N$
by taking the product of the first $i$
characters in the order
\begin{equation}\label{wedgeord9}
                  D_l\chi_W,\quad
                  D_1,\ldots,D_{l-1},\quad D_0.
\end{equation}
At any point with $W=w$ classical and
$U=V_w|_{G_K}$ of Theorem~\ref{polearc9},
$z_j=(z_j^*)^{f/2}$, each representation
\[
                 \bigwedge^i U\otimes\eta_i^{-1}
\]
has a one-dimensional invariant period
space in $X_k$ with coefficients, and
every such period lifts over Artin points.
For $i<N$ any nonzero such period has
order exactly $-k$ at every embedding
restricting to identity on $K_0$. For
$i=N$ its order is zero.
\item At that same point, for every
embedding restricting to $\sigma$ on $K_0$,
the invariant periods of $U$ on the
corresponding factor of
$t^{-H_0}O/t^{-H_l+1}O$ with coefficients
form a space of dimension $N$, and lift
over Artin points.
\end{enumerate}
In parts 2--4 the period spaces refer
to the specialized representations.
\end{prop}
\begin{proof}
All representations used satisfy the
congruence in Lemma~\ref{congruence9}.
Work first at any of the dense classical
points, extending coefficients as needed.
The determinant identity holds there
because the two characters have identical
lists and crystalline Frobenius. Indeed
\eqref{orderpsi9} gives equality of their
$\varphi^f$-roots, and the common weights
are the sums of the lists at each embedding.
Two such filtered rank-one modules are
isomorphic, by carrying an identification
on one factor around the Frobenius cycle.
Use full faithfulness
\cite[Proposition~9.1.11, p.~135]{BCperiods}
and density.

For a crystalline representation, its
invariant periods in $B_e$ with coefficients
are the Frobenius-fixed vectors of the
crystalline module. These identify with
the vectors fixed by $\varphi^f$ on one
unramified factor, by summing the $f$
successive translates of such a vector.
If all labelled weights are at least $-k$,
these periods belong to $X_k$ with
coefficients by the definition of the
filtration. By \eqref{orderpsi9}, the
representations in parts 2 and 3 have
a root one at every dense classical point.
For part 2 use $\alpha_{j+1}$, and for
part 3 take the indicated products of
roots. Multiplicities are allowed
in forming the exterior characteristic
polynomial, by triangularizing the
Frobenius matrix. The lowest weight for
part 2 at an embedding is at least $H_l-H_j$.
For part 3 the weight of $\eta_i$ exceeds
the sum of the lowest $i$ weights by
exactly $k$ for $i<N$, and by zero for
$i=N$. This calculation uses the same
shift $-w$ in both sums at the embeddings
where $w$ occurs. Hence each of these
period spaces has dimension at least
one, and the bound extends by
Corollary~\ref{artper9}.

At the triangular point in part 2 the
dual matrix is lower triangular, and
the successive diagonal characters
$D_j/D_a$ have $\varphi^f$-roots
$p^{-f(H_j-H_a)}z_j/z_a$. Since $|z_a|=1$,
only $a=j$ permits an invariant period
in $B_e$. There it must be a scalar.
In particular the first nonzero entry
of a period must occur at $j$, giving
dimension at most one. This proves the
assertion by Corollary~\ref{artper9}.

At the point of part 3 the individual
roots are powers of $p$ times
$(1+p)^{2^{j+1} f/2}$ in the notation
of the theorem. Distinct subsets have
distinct products. Indeed equality
requires equality first of the powers
of $p$ and then of the distinct binary
sums since $1+p$ has infinite order.
Thus the indicated eigenvalue in the
exterior power is simple. The dimension
is one and the period lifts by the same
corollary.

For $i<N$ wedge the vector of
Theorem~\ref{polearc9}(3) with the
coordinate vectors of the first $i-1$
middle summands, cancelling their character
factors by the twist. The entries of the
original vector are thereby included as
coordinates up to signs, so the exact
order at identity is preserved. The
period was constructed over $K_0$ with
coefficients in $K_0$. It has the same
order on every indicated factor after
base and coefficient extension. For $i=N$
use the determinant identity.

Finally, on an embedding in part 4 every dense
classical point has all its weights in
$[a,b']=[-H_0,-H_l]$. Choose a basis of
de Rham periods adapted to the filtration
there, with individual weights $a_j=-H_j$.
Its matrix on this factor has the form
$M\operatorname{diag}(t^{a_j})$ with $M$
invertible over $O$ with coefficients
by \cite[Proposition~6.3.7, pp.~79--80]{BCperiods}.
In that invariant basis the truncated
space is the direct sum of the corresponding
embedding factors of
$t^{a-a_j}O/t^{b'+1-a_j}O$ with coefficients.
Each summand has exactly one invariant
dimension. Indeed by Tate--Sen
\cite[Theorem~2.2.7, p.~15]{BCperiods}
only the grade zero can contribute, and
the constants give this dimension. Here
$\mathbf C_p\otimes_{\Q_p}D'$ has invariants
$K\otimes_{\Q_p}D'$, giving one copy of
$D'$ per embedding. The calculation applies
also at the point in part 4. Now apply
Corollary~\ref{artper9} with $h=N$.
\end{proof}

\section{The dimension at the distinguished points}\label{tdim9}

Keep the data and density assumption of
\S\ref{finiteper9}. Suppose in addition
that $A$ is topologically generated over
$\mathcal O_D$ by the elements in
\eqref{dilsmall9} divided by $\varpi$.
Set
\[
              d_K=N^2+[K:\Q_p]\binom N2,\qquad
                          d_I=|I|d_K .
\]
At a $D$-valued point of $S=A[1/p]$
a tangent vector means a $D$-algebra
map to $D[\delta]/\delta^2$ above the
point. Write a dot for its derivation.

\begin{thm}\label{polebound9}
At any $D$-valued point at which the
weight $w$ is classical and each copy
is the point of Proposition~\ref{primitives9}(3),
the tangent dimension of $S$ is at most
$d_I+1$.
\end{thm}

The term $1$ corresponds to the single
shared weight. We bound the tangent
space with $\dot W=0$. The resulting
Weil character of each marked diagonal
factor can vary only by an unramified
infinitesimal character. Indeed the
variation of $\chi_W$ vanishes since
the series converges for the Banach
norm and the tangent map is bounded
by the proof of Corollary~\ref{artper9}.
Write
\[
   \eta_i(g)_{\rm lifted}
                   =\eta_i(g)(1+\delta\,\nu_i(g)).
\]
Thus each $\nu_i$ is an additive
unramified character. The lifted
representations are continuous by
Lemma~\ref{congruence9} and bounded
specialization.

\subsection{Vanishing in de Rham cohomology}
\sectionopening{In this subsection, we show that the indicated infinitesimal self-extension is de Rham (Lemma~\ref{wedgetan9}).}

\begin{lem}\label{wedgetan9}
For such a tangent vector with $\dot W=0$,
the representation $U+\delta\dot U$ of
each copy, viewed as an extension of $U$
by $U$ over $D$, is de Rham.
\end{lem}
\begin{proof}
It suffices to lift a basis of invariant
de Rham periods of the quotient to the
extension at every embedding factor.
We work with $O\otimes_{\Q_p}D$ or its
localization at $t$, using the idempotents
of $K\otimes_{\Q_p}D$. In a fixed embedding
the invariants of the localized scalar
ring are $D$, by the de Rham invariant
calculation in
\cite[\S6.3, p.~77]{BCperiods}. This
also follows by computing the leading
grade by Tate--Sen and subtracting an
invariant constant.

First take an embedding over $\sigma$ of
$K_0$. A basis of invariant periods
adapted to the filtration maps to a
basis on the jet in
Proposition~\ref{primitives9}(4).
Use that proposition to lift its image
to the dual numbers. We can arrange
that the resulting jets lift to invariant
periods with the original columns as
their exact reductions modulo $\delta$.
Indeed choose the original columns as
the constant terms and lift the
$\delta$-coefficients one step at a
time from order $-H_l+1$ onwards. At
order $r>-H_l$, the required correction
has obstruction in $H^1$ of the embedding
factor of $U\otimes_{\Q_p}\mathbf C_p(r)$.
In an adapted basis this is a sum of
the corresponding factors for
$\mathbf C_p(r+H_j)$ with coefficients,
since the matrix of periods has the form
$M\operatorname{diag}(t^{-H_j})$ with $M$
invertible integrally. All these groups
vanish by Tate--Sen since $r+H_j>0$.
This gives lifts by completeness.

Now take an embedding over identity on $K_0$.
Write
\[
       a_0=-H_0-w,\qquad a_j=-H_j\ (j>0),
       \qquad D_0'=M\operatorname{diag}(t^{a_j})
\]
for its strictly increasing weights and
a matrix of adapted periods with columns
$d'_j$. Here $M$ is invertible over the
integral de Rham ring in this factor
by filtered comparison.
In this invariant basis the obstruction
to lifting all columns is represented by
the matrix of cocycles
\[
            c(g)=(D_0')^{-1}\dot U(g)\,g(D_0').
\]
Indeed $U(g)g(D_0')=D_0'$, so to lift
by $D_0'(1+\delta X)$ one needs
$c(g)+gX-X=0$. Every strictly upper
entry of $c(g)$ has order at least one,
since in row $a$ and column $j$ its
order is at least $a_j-a_a$. Such an
entry is a coboundary. Solve successively
in the grades of $tO$ with coefficients
at this embedding using the vanishing of
$H^1(G_K,\mathbf C_p(r))$ for $r\ge1$.
Thus $[c]$ is lower triangular in
continuous cohomology.

The unramified character $\nu_i$ is
itself a coboundary in the crystalline
period ring with coefficients. Choose
$u\in W(\ol{\mathbf F}_p)[1/p]$ with
$\varphi u-u=1$, by successive additive
lifting with $y^p-y$ on residues. Then
\begin{equation}\label{unrcob9}
   v_i=-\nu_i(\Phi_K)u/f,\qquad
       gv_i-v_i=\nu_i(g),\qquad
       (\varphi^f-1)v_i=-\nu_i(\Phi_K).
\end{equation}
Here $\Phi_K$ denotes geometric Frobenius.
The equalities follow first on integral
powers and inertia and then by continuity.

Choose an invariant period $q_i$ of the
character $\eta_i$ on the given embedding.
Write the wedge period of
Proposition~\ref{primitives9}(3) there as
\[
              q_i^{-1}\sum_{|J|=i}
                      \alpha_{i,J}\bigwedge_{j\in J}d'_j,
                         \qquad \alpha_{i,J}\in D .
\]
The coefficient of $J_i=\{0,\ldots,i-1\}$
is nonzero. Indeed the order of $q_i$
is the sum of the first $i$ weights plus
$k$ for $i<N$, with no extra term for
$i=N$. In the basis given by $\bigwedge^i M$,
which is invertible integrally, only
$J_i$ can give the exact order of the
period because the weights are distinct.
The argument is valid on every coefficient
embedding over this embedding, with the same
minimum.

For a matrix $C$ let $C^{[i]}$ denote
the infinitesimal exterior action,
\[
  C^{[i]}(v_1\wedge\cdots\wedge v_i)
  =\sum_{m=1}^{i}v_1\wedge\cdots\wedge Cv_m\wedge\cdots\wedge v_i .
\]
By the lifted wedge period
and \eqref{unrcob9} we have
\begin{equation}\label{rowkill9}
                       [c]^{[i]}\alpha_i=0 .
\end{equation}
Indeed in the displayed invariant basis
the first-order change of the action is
$c(g)^{[i]}-\nu_i(g)1$. Its value on
$\alpha_i$ is a coboundary by the defining
invariance of the lifted period. The
second term is separately a coboundary.

Process rows $a=0,\ldots,l$ in increasing
order and, in row $a$, columns
$j=a,a-1,\ldots,0$ in decreasing order.
Use \eqref{rowkill9} for $i=j+1$ and take
the coordinate $\{0,\ldots,j-1\}\cup\{a\}$.
Terms applying the matrix in a
row of index less than $a$ are zero by the
induction on earlier rows. In
row $a$ the column index must be at least
$j$ because the lower indices already
occur in the wedge. All larger columns
are zero by the preceding steps or the
upper triangular vanishing. The remaining
term is
\[
                        [c_{aj}]\alpha_{i,J_i}.
\]
It follows that $[c_{aj}]=0$. This proves
vanishing of the entire obstruction.
Only the individual wedge periods were
lifted; no compatibility among their
lifts was used.
\end{proof}

\begin{lem}\label{markrigid9}
For a tangent vector as in
Lemma~\ref{wedgetan9}, if $\dot U=0$ for
a given copy then all $\dot z_j=0$ for
that copy.
\end{lem}
\begin{proof}
For the wedge twist in
Proposition~\ref{primitives9}(3) write
the lifted period as $X+\delta Y$ with
$X\ne0$. Both $X,Y$ are Frobenius fixed.
When $\dot U=0$ the only change is the
inverse character twist. Thus acting by
the original representation and Galois
action on entries changes $Y$ to
$Y+\nu_i(g)X$. In particular $Y-v_i X$
is invariant over $B_{\rm cris}$ by
\eqref{unrcob9}, and
\[
               (\varphi^f-1)(Y-v_i X)
                                      =\nu_i(\Phi_K)X .
\]
On a single unramified component the
eigenvalue one of the original twisted
exterior power is simple by the subset
product argument of
Proposition~\ref{primitives9}. A nonzero
eigenvector cannot be in the image of
$\varphi^f-1$ since this would give a
generalized eigenvector and contradict
simplicity. Hence every $\nu_i(\Phi_K)$
vanishes. By taking successive quotients
of the partial products in \eqref{wedgeord9}
we obtain the assertion.
\end{proof}

\subsection{Counting the fixed weight directions}

We give the count directly on filtered
Frobenius modules to make explicit the
monodromy exclusion needed here.

\begin{lem}\label{decount9}
Let $U$ be a crystalline representation
of dimension $N$ over $D$, with distinct
weights at each embedding of $K$. Suppose
no ratio of two crystalline Frobenius
roots for $\varphi^f$ is $p^f$. Then
the space of framed infinitesimal lifts
of $U$ that are de Rham as extensions
of $U$ by itself has dimension at most
$d_K$.
\end{lem}
\begin{proof}
Every such extension is crystalline.
Indeed over a finite Galois field of
semistability as in \S\ref{centerrec9}
its monodromy vanishes on subobject
and quotient, and Weil inertia is finite
unipotent, hence trivial. The potential
monodromy map from the quotient to the
subobject is a morphism of Weil spaces
up to the norm twist. For geometric
Frobenius of $K$ the equation is
\[
            N_{\rm mon} T=p^f T N_{\rm mon}.
\]
To verify the factor even over the
larger field, use $T=g\varphi^f$ on one
unramified factor, where $g$ lifts
geometric Frobenius and the descent
action commutes with monodromy. This
is the convention of \S\ref{centerrec9}.
On both outer terms its roots are the
original ones. Since the spectra of $T$
and $p^f T$ there are disjoint, the
induced map is zero, by applying the
characteristic polynomial. Thus
$N_{\rm mon}=0$, and crystalline descent
applies.

Put $F$ equal to the maximal unramified
subfield of $K$ and $M=D_{\rm cris}(U)$.
The functor to filtered Frobenius modules
is exact and fully faithful here
\cite[Propositions~6.3.7 and 9.1.11,
pp.~79--80, 135]{BCperiods}. In particular
the filtration sequences are strict. One
can also see strictness by tensoring the
de Rham comparison with the exact sequence
of representations, since the filtration
on the period ring side is the scalar
filtration and the comparison and its
inverse respect it.

An extension of $M$ by $M$ with these
properties splits as a sequence of
$F\otimes_{\Q_p}D$-modules. Fix a
splitting. There are two sets of
coordinates.
\begin{itemize}
\item The off-diagonal Frobenius entry,
composed on the right with the inverse
of the original Frobenius, is an element
of $\operatorname{End}_{F\otimes D}(M)$,
of dimension $fN^2$ over $D$. All
tensor products in this count are
over $\Q_p$.
\item After extension to $K$, a filtered
splitting exists, by lifting a basis
adapted to the filtration in each
embedding. Its difference from the
chosen splitting is a map in
$\operatorname{End}_{K\otimes D}(M_K)$,
well defined modulo the maps preserving
the filtration. Conversely the filtration
of the middle space is recovered from
this class by transporting the direct
sum filtration. The dimension of this
quotient is $[K:\Q_p]\binom N2$, since
each embedding has a full flag.
\end{itemize}
Changing the original splitting by $B$
in $\operatorname{End}_{F\otimes D}(M)$
translates these coordinates by
$(\varphi B\varphi^{-1}-B,-B_K\bmod
\operatorname{Fil}^0)$, in the convention
that the off-diagonal block is in the
upper right. Its kernel has dimension
\[
                h=\dim_D\operatorname{End}_{G_K}(U)
\]
by full faithfulness. The quotient of
the coordinate space by these changes
therefore has dimension
$[K:\Q_p]\binom N2+h$. The de Rham
extension classes inject into it by
full faithfulness, since an equivalence
inducing the identity on both ends
lifts to such an equivalence of
representations. The injection is
linear. Direct sum followed by pullback
along the diagonal on the quotients
and pushout by addition on the subobjects
adds the two off-diagonal blocks and
the two filtration coordinates. These
operations are preserved by the exact
comparison functor, as is scalar
multiplication by pushout.

Finally a framed lift is specified by
the upper right entry of the extension
in the fixed vector space splitting.
For a fixed extension class the changes
of splitting are parametrized by
$\operatorname{End}_D(U)$ modulo the
$G_K$-endomorphisms, giving $N^2-h$
dimensions. Adding this to the preceding
bound proves the lemma.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{polebound9}]
In \eqref{orderpsi9} at these points
all root valuations divided by $f$ are
even integers. Indeed $\kappa$ and $w/2$
are even and the $z_j$ are units. Thus
the ratio exclusion of Lemma~\ref{decount9}
holds. By Lemma~\ref{wedgetan9} the image
of the fixed weight tangent space in the
product of framed lifts has dimension at
most $d_I$. Its kernel is zero. In fact
Lemma~\ref{markrigid9} kills all mark
derivatives there. The derivatives thus
vanish on the specified generators, and
division by $\varpi$ does not change
vanishing. They vanish on the whole ring
by continuity. Explicitly, the image of
$A$ in the dual numbers is contained in
a finite $\mathcal O_D$-module by
Corollary~\ref{artper9} and its proof.
A product of $j$ elements of $\mathfrak m_A$
then has derivative in $\varpi^{j-1}$ times
a fixed lattice, since all their residues
lie in $\varpi\mathcal O_D$. This proves
the required continuity for the maximal
ideal topology. Finally the map given
by $\dot W$ has rank at most one.
\end{proof}

\section{Local continuation from the ordinary tuple}\label{lcont9}

In this section $p>2$, the notation is
that of \S\ref{depart9} and $K$ is any
finite extension of $K_0(\mu_p)$. Write
$m$ for the integer of Theorem~\ref{polearc9}.
Fix a nonempty finite index set $I$.
For a classical $w$ divisible by $p^m$
write $P_w$ for the tuple whose entries
are all $V_w|_{G_K}$, with the marks of
that theorem and weight $w$.
Fix also an upper triangular tuple $U^0$
as in \S\ref{propx9}, at $F=K$, and
a positive classical integer $w_*$ with
$p^m\mid w_*$. The order of choices is as
follows. The integer $m$ depends only on
$p,N,\kappa$, and is chosen before $w_*$,
$K$, $I$ and $U^0$. We may then take the coefficient
field $D$ as large as necessary, containing
all the images of $K$ and the fields of
definition of the tuples. We take its
absolute ramification index at least two
and ensure
\[
                    U_i^0(g)-1\in
                     \varpi^2 M_N(\mathcal O_D).
\]
Indeed before enlargement these matrices
reduce to the identity, so a sufficiently
ramified finite extension suffices.
The unramified parts of their diagonal
characters are one modulo $\varpi^2$,
since $\epsilon(G_K)\subset 1+p\Z_p$.
The same congruences hold for $P_0$.
All the statements below allow any
additional prescribed finite enlargement
before the construction.

\subsection{A closure with a shared weight}

Select generators of the maximal pro-$p$
quotient of $G_K$ as in the proof of
Lemma~\ref{preserveH9}. Use the following
power series ring $R$ over $\mathcal O_D$
in finitely many variables, all in its
maximal ideal. One variable is $W/\varpi$,
and for each copy there are variables
\[
            (z_j-1)/\varpi,\qquad
            (U(g)-1)_{ab}/\varpi
\]
for all marks, generators $g$ and matrix
indices $a,b$. These are names for the
variables, with the undivided coordinates
defined by multiplication by $\varpi$
and translation. The matrices on generators
give representations of the free pro-$p$
group by the argument of \eqref{presg9}.
Every matrix minus identity has entries
in $\varpi\mathfrak m_R$ by closedness
of this ideal.

Take all evaluations into rings of integers
of finite extensions of $D$ at which
the matrices factor through $G_K$,
$W=w$ is classical and divisible by $p^m$,
and all the lifts are crystalline of
the indicated weights with compatible
marks \eqref{orderpsi9}. Evaluations are
local over $\mathcal O_D$. Let
\begin{equation}\label{dilclosure9}
                 A=R\big/\bigcap_x\ker x
\end{equation}
for this set. The ring is nonzero by
Theorem~\ref{polearc9}, reduced and
$p$-torsion free. The group relations
hold there by construction, so we obtain
the continuous representations of
\S\ref{finiteper9}. All the hypotheses
of that section and \S\ref{tdim9} hold.
In particular we can use Theorem~\ref{polebound9}
at every $P_w$ occurring here.

There is an analytic substitution
\begin{equation}\label{diskdense9}
                     A\longrightarrow
                       \mathcal O_D\langle T\rangle
\end{equation}
using $s=p^mT$ for the weight, the tuple of
copies of $V_s|_{G_K}$ and the constant
marks of Theorem~\ref{polearc9}. In fact
all divided variables specialize in
$\varpi\mathcal O_D\langle T\rangle$,
so substitution in $R$ converges in
Gauss norm. The images of the relations
of \eqref{dilclosure9} vanish at
\[
          T_n=w_n/p^m,\qquad
          w_n=2(p^2-1)p^{m+n}
\]
for all sufficiently large $n$.
If a convergent series is nonzero,
its first nonzero term dominates at
all sufficiently small nonzero arguments.
Since $T_n\to0$, this proves factorization.
The same argument applies to any infinite
subsequence.

We record the dimension calculation
used below. Given a complete Noetherian
local domain $C$ over $\mathcal O_D$
and an $\mathcal O_D$-valued point $x$,
write $\widehat C_x$ for the completion
of the local ring of $C[1/p]$ at $x$.
Then
\begin{equation}\label{catdim9}
                 \dim\widehat C_x=\dim C-1.
\end{equation}
Indeed the quotient at the kernel is
$\mathcal O_D$, of dimension one.
Saturated chains from zero to this
kernel have length $\dim C-1$ by
catenarity \cite[Remark~10.160.9]{StReg9},
and inverting $p$ keeps the whole chain.
Completion preserves local dimension by
\cite[Lemma~15.45.1]{StDim9}. In particular
for a ring with several components this
gives a lower bound on the dimension of
the completion at $x$ from any component
there. The map on completions to the
component is surjective, as follows by
lifting successively modulo powers of
the maximal ideal.

\subsection{The neighbourhoods at fixed weight}

For each positive classical $w$ divisible
by $p^m$, let $C_w$ be the component
ring for \eqref{loclists9} over
$K$, taken through $V_w|_{G_K}$ as in
Lemma~\ref{compstable9}. More precisely,
take the crystalline framed ring $R_{K,D}$
for these weights and quotient by the
contraction of the unique minimal prime
of the generic fibre through that point.
Write $B_w$ for the completed tensor
product of the copies of $C_w$ indexed
by $I$, over $\mathcal O_D$. Its presentation
uses disjoint sets of ordinary undivided
framed variables and the sum of the ideals
for $C_w$. We use the same symbol $P_w$
for the corresponding unmarked point.
No simultaneous choice of $D$ stabilizing
the components at infinitely many weights
is necessary.

\begin{lem}\label{dilnb9}
There is a domain quotient $Y_w$ of $A$
through $P_w$ with $W=w$, of dimension
$d_I+1$. There is a local map
$B_w\to Y_w$ forgetting the marks on
points, and this map gives an isomorphism
of completed local rings at $P_w$ after
inversion of $p$. The points of $Y_w$ all
have compatible marks and the prescribed
crystalline type. If $B_w$ is a domain,
$B_w\to Y_w$ is injective and the image
of the points is dense.
\end{lem}

\begin{proof}
In a single copy the ring $C_w$ has
dimension $d_K+1$ by the dimension
statement of \cite[\S1.4, pp.~25--26]{BLGchange}.
All $N$ weights are distinct at each embedding,
and the point shows the ring is nonzero.
Thus by \eqref{catdim9} and the formal
smoothness argument of
Lemma~\ref{compstable9} its completed
local ring at this point in characteristic
zero is a formal power series ring over
$D$ in $d_K$ variables.

We detail the effect of the completed
product. For a presentation by $\mathcal
O_D[[X]]$ in a finite list of variables,
translate them by their values $x$ in
$\varpi\mathcal O_D$, using the inverse
translation for the inverse map of rings.
The completed local ring after inversion
of $p$ is given by $D[[X-x]]$ modulo
the translated equations. Indeed modulo
each power of $(X-x)$ this is ordinary
polynomial truncation followed by inversion
of $p$, and elements outside the point are
then units. The equations generate a closed
ideal after completion, by Krull intersection
on the quotient \cite[Lemma~10.51.4]{Krull9}.
Taking the sum of these ideals in disjoint
variables shows that the completed local
ring of $B_w[1/p]$ at $P_w$ is the formal
power series ring over $D$ in $d_I$
variables. Equivalently, for every local
Artin $D$-algebra with residue $D$, a
map over this point is a tuple of the
single-copy maps. The change from undivided
framed variables to $\varpi$ times divided
variables acts on the translated variables
by the same dilation and so is invertible
on these completions.

For this $w$ the polynomial \eqref{unipol9}
is available over $C_w[1/p]$ itself.
Indeed if a finite enlargement is used to
construct the polynomial, take a finite
Galois enlargement containing it and
stabilizing the components. On the disjoint
generic components use \eqref{unipol9}
separately, thus obtaining a polynomial
after scalar extension. The collection is
Galois equivariant by its evaluations on
points, which determine every coefficient
by Lemma~\ref{mark9}. In this argument
conjugating the unramified embedding does
not change the polynomial since Frobenius
conjugates the factors. Galois invariance
gives descent, by taking a vector space
basis over $D$ before extending scalars.

Now impose on $R$ the following equations.
Fix $W/\varpi=w/\varpi$, impose the
equations of $B_w$ by the substitution of
the dilated coordinates in each factor,
and identify the monic polynomial with
the indicated ordered roots of
\eqref{orderpsi9} with \eqref{unipol9}
in that factor. In these last equations
clear powers of $p$ after taking lifts
of the coefficients from the presentation.
Write $R'$ for the resulting quotient.
Its characteristic zero completed local
ring at $P_w$ is again the formal power
series ring in $d_I$ variables and the
map from the corresponding completion
of $B_w$ is an isomorphism.
Indeed at $P_w$ the roots in each
copy are distinct by the valuation
gaps ($w>2k$). Thus the ordered roots
are uniquely determined as lifts of
these values, by successively solving
the monic equation with invertible
derivative modulo each new power of
the maximal ideal. They give the full
factorization since the differences
are units, by polynomial division.
Each root determines the corresponding
divided mark by an invertible affine
change in characteristic zero.

Define $Y_w$ to be $R'$ modulo the kernel
of its map to this completed local ring.
It is a domain through $P_w$. Passing
to this quotient leaves the local ring
at the characteristic zero point unchanged,
by injectivity into its completion
\cite[Lemma~10.51.4]{Krull9}. Thus
\eqref{catdim9} gives $\dim Y_w=d_I+1$.
Every point has the prescribed type and
marks by the equations and the point
criterion for the crystalline quotient.
By density of the points in the domain
$Y_w$, the map from $R$ therefore factors
through $A$. Finally if $B_w$ is a
domain then it injects into its local
ring and hence into the completion
there. By the isomorphism on completions
the map to $Y_w$ is injective, so density
of points of $Y_w$ gives the asserted
density in $B_w$.
\end{proof}

\begin{prop}\label{onecomp9}
There is a single irreducible component
of $\operatorname{Spec} A$ through $P_0$.
It contains every $\operatorname{Spec} Y_w$
of Lemma~\ref{dilnb9}, and it is the unique
component through each $P_w$ in that lemma.
\end{prop}
\begin{proof}
Choose a minimal prime $\mathfrak a$
of $A$ lying under the primes of $Y_{w_n}$
for infinitely many $n$. This is possible
by Noetherianity. Put $Z=A/\mathfrak a$.
The parameter $W$ is nonconstant on
this domain since the $w_n$ are
distinct. Each of the indicated quotients
is therefore proper, and
\[
                       \dim Z\ge d_I+2 .
\]
By \eqref{diskdense9} every element of
$\mathfrak a$ vanishes along the whole
disc, since it vanishes along this
subsequence. In particular the component
contains $P_0$ and all the $P_w$.

At any of these points, the local ring
of $A[1/p]$ has dimension at least
$d_I+1$ by \eqref{catdim9}. Its tangent
dimension is at most $d_I+1$ by
Theorem~\ref{polebound9}. Indeed the tangent
maps used there give exactly the dual of
the cotangent space since the residue
field is $D$. Its completion is a quotient
of a formal power series ring over $D$
in the tangent dimension, by lifting
generators of the maximal ideal and
approximating successively as in
Lemma~\ref{compstable9}. Dimension is
unchanged on completion. A power series
ring of this kind has dimension the
number of variables by
\cite[Remark~10.160.9]{StReg9} and any
proper quotient by a nonzero ideal has
smaller dimension since the ring is a
domain. Thus the completion itself is a
power series ring over $D$ in $d_I+1$
variables. The local ring is a domain
by Krull intersection. Only one minimal
prime can pass through this point since
localization preserves the distinct primes
under it. This proves uniqueness. Every
prime defining a $Y_w$ is under the prime
of $P_w$ and contains a minimal prime,
so must contain $\mathfrak a$.
\end{proof}

\subsection{Attaching the ordinary tuple}
\sectionopening{In this subsection, we locate the ordinary tuple on the weight zero locus (Lemma~\ref{attach9}).}

\begin{lem}\label{attach9}
With weight zero and marks given by the
unramified parts of its diagonal, the
tuple $U^0$ gives a point of $Z$.
\end{lem}
\begin{proof}
We first show that every upper triangular
point with diagonal $D_j=\epsilon^{H_j}
\operatorname{unr}(z_j)$ as in
\S\ref{finiteper9}, at weight zero, is
crystalline with the prescribed weights
and roots. Use the diagonal period matrix with
entries $q_j$ of order $-H_j$, obtained
from the scalar periods there. In this
basis the semilinear action has the form
of an upper unitriangular matrix times
the scalar action. Its $(i,j)$ entry
above the diagonal has order at least
$H_i-H_j>0$ since it is the product
of $q_i^{-1}$, a scalar coefficient of
the original representation and $gq_j$.
We can trivialize this matrix cocycle
over $O$ with coefficients by an upper
unitriangular change. In order of increasing
distance from the diagonal, after smaller
distances have vanished the entries at
that distance are additive cocycles in
$tO$ with coefficients. These are
coboundaries by the successive Tate--Sen
argument of Lemma~\ref{wedgetan9}. A
change at this distance kills them and
retains the order bound of at least one
on all higher entries. Thus there is a
basis of invariant de Rham periods.

Over a field of semistability the induced
flag has the given crystalline characters
on its graded pieces by exact comparison.
Inertia is finite unipotent, and the
valuations of the roots of geometric
Frobenius are $-fH_j$. No ratio of roots
equals $p^f$, since $\kappa\ge2$.
The argument of Lemma~\ref{decount9}
therefore gives zero monodromy, now by
applying the characteristic polynomial
to the whole space. Crystalline descent
and strictness of the filtration in exact
sequences give precisely the claimed type.
The characters supply the indicated roots,
in the order \eqref{orderpsi9} after
permutation.

We now connect $U^0$ and the repeated
$V_0|_{G_K}$ inside a domain of triangular
lifts. We spell out the changes needed in
the proof of Theorem~\ref{trfam9} to
preserve \eqref{dilsmall9} and fix inertia.
Take $L=\mathcal O_D$, with parameter
$T$ and endpoints $0,\varpi$. For each
index and each diagonal use
\[
      z_j(T)=z_{0,j}+T(z_{1,j}-z_{0,j})/\varpi,
              \qquad d_j(T)=
                      \epsilon^{H_j}\operatorname{unr}(z_j(T)),
\]
where the $z_{a,j}$ give the unramified
parts at the two ends. Then $z_j(T)-1$
and $d_j(T)(g)-1$ belong to
$\varpi(\varpi,T)$. For $i<j$ an inertian
element $s$ with $\epsilon(s)$ of infinite
order gives the nonzero constant
\[
               d_i(T)(s)/d_j(T)(s)-\epsilon(s)
               =\epsilon(s)^{H_i-H_j}-\epsilon(s).
\]

The cochain induction of Theorem~\ref{trfam9}
therefore gives the required matrices $H$
over $\mathcal O_D[[T]][1/p]$, with
continuous numerators and a common
denominator. In fact the only additional
denominators used for coboundaries are
the displayed constants, by
Lemma~\ref{h2tr9}. Division by $T(T-\varpi)$
was integral after clearing denominators.

Take a nonzero scalar $c\in\mathcal O_D$
clearing these denominators with one
extra factor $\varpi$. At each distance
$j-i>0$ generate the ideal of the entries
\[
                  b_{ij}(g)=c^{j-i}H_{ij}(g)/\varpi
\]
in $\mathcal O_D[[T]]$ by a finite subset
of them, across the copies. Use the
domain of \eqref{weightedmap9} with
these generators, sending its variables
to $b_\nu Y^{d_\nu}$. Use as actual
strictly upper entries
$\varpi b_{ij}(g)Y^{j-i}$. Multiplication
holds, since the change on $H_{ij}$ is
multiplication by $(cY)^{j-i}$. The divided
entries are continuous and in the maximal
ideal by the same compact image argument
as in Theorem~\ref{trfam9}. For the
retractions use $T=a\varpi$ and
$Z_\nu=b_\nu(a\varpi)c^{-d_\nu}$.
These values are the original upper
entries divided by $\varpi$, hence in
$\varpi\mathcal O_D$. Each homogeneous
relation is killed by cancellation of
the common power of $c$ exactly as in
that theorem. This gives both endpoints.

By the first part of the proof all the
points of this domain have the required
crystalline type at weight zero with
compatible marks. Consequently the
resulting map from $R$ factors through
$A$ by Lemma~\ref{mark9}. Its kernel
in $A$ is prime and lies under the prime
of $P_0$. Proposition~\ref{onecomp9}
puts $\mathfrak a$ in the kernel. This
gives the desired point of $Z$.
\end{proof}

\begin{thm}\label{localgo9}
Assume Hypothesis $(\mathrm{DF})$ of \S\ref{localcomp9}.
Fix $w_*,U^0,K$ as above. Suppose $N>p$
is prime and the component of the
repeated point at $w_*$ in each factor
is the one of Proposition~\ref{joinall9},
with $D$ sufficiently large there and
in Proposition~\ref{irredpol9}.
Then there is a single starting family
through $U^0$ such that every tuple
on the product of these components
is reached in the sense of
\S\ref{propx9} at $w=w_*$. Its
coefficient ring is $Z$, its characters
are the $D_j$ of \S\ref{finiteper9},
and it has all the determinant and
period properties of
Proposition~\ref{primitives9}.
\end{thm}
\begin{proof}
Use $Z$ and Lemma~\ref{attach9}. The
characters of the starting family
satisfy \eqref{startmark9}, and the
identities and liftings persist by
composition of the maps out of $Z$
with the quotient from $A$. More
explicitly, all Artin points at the
ordinary point pull back to Artin
points of $A$ over the same point and
hence admit the specified period lifts.

Given any pair $\mathcal P,\mathcal A$
as in those rules, all points of $Y_{w_*}$
are therefore in $\mathcal P$ by the
first rule and Proposition~\ref{onecomp9}.
The ring $B_{w_*}$ is a domain by
Lemmas~\ref{compstable9} and \ref{prodgeo9},
using geometric stability for this one
weight. Lemma~\ref{dilnb9} gives density
in \eqref{weakmark9}. Theorem~\ref{densemark9}
now gives the assertion for $\mathcal A$.
\end{proof}

\subsection{Reduction to one support condition}\label{oneseed9}
\sectionopening{In this subsection, we reduce the local comparison under $(\mathrm{DF})$ to the support condition (Corollary~\ref{lastlocal9}).}

\begin{cor}\label{lastlocal9}
Assume Hypothesis $(\mathrm{DF})$ of \S\ref{localcomp9}.
In Theorem~\ref{potential9}, after $N$
and $\kappa$ are fixed one may choose
\[
                  w=2(p^2-1)p^{m+j}(4b\kappa+1)
                        \qquad(j\ge0)
\]
with $m$ as above. For each counted cusp
and each choice of the field and finite
sets in Corollary~\ref{lastred9}, the real
towers there may be chosen so that the
second assertion of that corollary holds
for every candidate $Q_0$ with the
prescribed triangular local tuple, using
the single family of Theorem~\ref{localgo9}.
Consequently it suffices to produce such
a $Q_0$ with the first assertion for
that family. In this last assertion one
may use the Artin points of
Corollary~\ref{seedjets9}.
\end{cor}

\begin{proof}
The choice of $w$ satisfies
\eqref{angularshift}, is classical,
and has $p^m\mid w$. The result of
Theorem~\ref{ordmass} applies with this
fixed choice, made before the growing
level. Identify the quadratic field so
that the shifted embedding at $w_1$ is the
identity on $K_0$. Recall that
$B=K_0(\mu_p)\subset B_1$ at that place.
Over $B_1$ from
Theorem~\ref{eligible9} the extra
representation $V_w|_{G_{B_1}}$ is a
crystalline lift of the identity with
the prescribed weights and no contacts
by Theorem~\ref{polearc9}. Thus
Corollary~\ref{applyplain9} gives the
field $B_2$ with the requisite inertia
image such that this representation
and the distinguished restriction of
$R$ lie on the indicated common geometric
component over $B_*$.

Choose the towers by
Proposition~\ref{realtower9} and
Theorem~\ref{bothends9}. Further steps
split at $p$ preserve these local
identifications. The distinguished tuple
at the final endpoint is obtained by the
specified copying and duality from
restrictions over $K=B_*$. Use the
original restriction on one side of each
pair to choose the intertwining matrices of $U^1$.
Only isomorphism of the resulting tuples
is required in Theorem~\ref{propagate9}.
For any allowed $Q_0$ we can now take
$D$ containing all constants required
there and sufficiently large for
Theorem~\ref{localgo9}. That theorem
gives precisely the second assertion of
Corollary~\ref{lastred9}. Apply that
corollary and Corollary~\ref{seedjets9}.
\end{proof}

In particular the starting family only
needs a condition on the global solution
family through $Q_0$ of
Lemma~\ref{onefamily9}. The
local ingredient of this condition includes
the determinant identity and the lifted
dual periods of
Proposition~\ref{primitives9}(1)--(2).
To use them one still has to relate these
periods to the global Hecke equations
to all infinitesimal orders.

\section{An ordinary point with the required Galois properties}\label{q0sect9}

The point in Corollary~\ref{lastlocal9}
must be incident to one of the residual
arcs and must give the required Hecke
support. We now construct points meeting
all the Galois requirements simultaneously:
those on the span, on the local
representations and on the tame Frobenius
polynomials.

Use the fields in \S\ref{fullord9} after
the steps in Theorem~\ref{bothends9}.
In this section $K=G_{\mathsf E}^*$
is again a group. At each chosen place
over $p$ of $\mathsf k$, prescribe a
continuous lift of the identity over a
finite coefficient field. Use one
representative of each conjugate pair of
places, with lifts over the paired places
specified by inverse transpose using
$\sigma$. Choose the local embeddings in
pairs. All places of $\mathsf k$ over $p$
split in $\mathsf E$, by
Proposition~\ref{realtower9}. At the places
above them use copies of the same
representations with the corresponding
local identifications. For a different
choice of extension of an embedding to
an algebraic closure this means the
transported representation. We call
these the prescribed local data.

\begin{thm}\label{arithmeticq9}
After a finite enlargement by allowed
places which is independent of the
prescribed local data, at that and every
higher allowed level there is a point
solution $Q_0$ with those data and the
properties on $\rho$ of Theorem~\ref{arcsel9}.
In particular its global representation
is the restriction in the specified
lattice of a polarized lift on $H$.
At each class of markings either the
inertia is trivial with zero prescribed
polynomials or the marked Frobenius
matrices have distinct eigenvalues.
The coefficient field may be enlarged.
\end{thm}

\subsection{Separable local conditions spanning a matrix order}

Take a first derivative of one of the
arcs constructed in the proof of
Theorem~\ref{bothends9}, on $H$ before
restriction. It gives
\[
    A:H\longrightarrow\mathfrak{sl}_N(\mathbf F_p),
        \qquad A(\sigma g)=-A(g)^t,\qquad
             A(\Delta)=\mathfrak{sl}_N(\mathbf F_p).
\]
This is an additive homomorphism, zero
on the groups over $p$ and unramified
away from $p$, since it is the original
first coefficient in \eqref{jetpolar9}.
Only this finite homomorphism will be
used below.

Let
\[
  \mathcal T=\{X\in\mathfrak{sl}_N(\mathbf F_p):
  X\text{ has }N\text{ distinct eigenvalues in }\ol{\mathbf F}_p\}.
\]
For every finite extension $k$
of $\mathbf F_p$ the elements
\begin{equation}\label{spancyc9}
                (1,[X])\quad(X\in\mathcal T)
\end{equation}
span $k\oplus(M_N(k)/k1)$ over $k$.
Indeed the permutation matrix of an
$N$-cycle lies in $\mathcal T$ since
$p\nmid N$. It has characteristic
polynomial $T^N-1$ by cyclicity of
a coordinate vector. The span of
$\mathcal T$ is stable under conjugation
by $\GL_N(\mathbf F_p)$. We can arrange
that the cycle matrix has a one at $(2,1)$
and zero at $(1,2)$ since $N\ge3$.
Average its conjugates by all diagonal
sign matrices with the weight given by
the product of signs one and two. The
average is defined since $p$ is odd.
Only the entries $(1,2),(2,1)$ can
survive, so $E_{21}$ belongs to the span.

Permutation conjugacy gives all off-diagonal
units. Conjugation of $E_{ij}$ by $1+E_{ji}$
gives
\[
           E_{ij}+E_{jj}-E_{ii}-E_{ji},
\]
so the span is all trace zero matrices.
Since $-X\in\mathcal T$ whenever
$X\in\mathcal T$, we can isolate $(1,0)$
and $(0,[X])$ in the span of
\eqref{spancyc9}. Finally $p\nmid N$
identifies the trace zero space with
the quotient by scalars, proving the claim.

Take $M_1,M_2$ from the proof of
Theorem~\ref{full9}. The restriction of
$A$ to $M_1$ vanishes, by applying the
definition to each entry represented
as an upper unipotent matrix of size two.
Choose an allowed place with Frobenius
in each coset of $\Delta/(\Delta\cap M_2)$
on which $A$ belongs to $\mathcal T$.
Use these places alone as moving places
in the construction of the point.
At each such class every choice of
marking gives a value of $A(\phi)$ in
$\mathcal T$. Indeed inertia is killed,
conjugation in $H$ preserves $A$ and
the other conjugacy action over the
real field gives negative transpose,
which preserves the set. The level for
the assertion will include these places
and those of Theorem~\ref{bothends9}.
The resulting representation will be
unramified on all additional moving
places.

\subsection{The lifting problem with prescribed local representations}
\sectionopening{In this subsection, we construct lifts with the prescribed local representations (Theorem~\ref{arithmeticq9}).}

\begin{proof}[Proof of Theorem~\ref{arithmeticq9}]
Enlarge the coefficients so that all
the prescribed representations take
values congruent to one modulo $\pi^2$,
where $\pi$ is a uniformizer of their
common coefficient integers $\mathcal O$
with residue field $k$. Use the order
and groups
\[
 \mathcal A=\mathcal O1+\pi M_N(\mathcal O),
 \qquad U=1+\pi M_N(\mathcal O),\qquad
 U_i=1+\pi^i\mathcal A\quad (i\ge1).
\]
They are stable under inverse transpose
on units. The ring $\mathcal A/\pi\mathcal A$
has the additive description
\[
          k\oplus(M_N(k)/k1),\qquad
        a1+\pi B\longmapsto(\bar a,[\bar B]).
\]
This is well defined since changing $a$
by a multiple of $\pi$ only changes $B$
by a scalar. Its kernel on $\mathcal A$
is exactly $\pi\mathcal A$. The second
summand is a square-zero ideal, so the
ring is commutative. Thus $U/U_1$
identifies with the additive second
summand. The homomorphism
\[
             x_1:H\longrightarrow U/U_1,
                     \qquad g\longmapsto[A(g)]
\]
is polarized. It agrees with the prescribed
representations modulo $U_1$ by the
congruence and the vanishing of $A$ on
the groups over $p$. Use zero inertia
polynomials initially.

Suppose we have a polarized lift $x_i$
to $U/U_i$ with the prescribed restrictions
at one chosen embedded local group for each
place of $\mathsf k$ over $p$, paired under
$\sigma$, unramified outside
$p$ and the selected moving places, with
charts \eqref{chartorder9} there with
coefficients in $\pi\mathcal O$. The
kernel for lifting to $U/U_{i+1}$ is
\[
             W_i=\pi^i\mathcal A/\pi^{i+1}\mathcal A
                    \simeq\mathcal A/\pi\mathcal A
\]
via division by $\pi^i$. Its action by
conjugation is trivial by commutativity
of the reduction. At all selected moving
places impose \eqref{locnew9} with
$D_a$ the image of
$\pi^i\mathcal O[X_\phi]$, where $X_\phi$
is any representative of $x_i(\phi)$ in
$U$. Under this identification $D_a$
contains all $k$-multiples of
$(1,[A(\phi)])$.

We check the dual obstruction directly
since the set of conditions has been reduced.
A dual cocycle $Y$ on $H$ as in the
variant of Lemma~\ref{obstr9} in
\S\ref{fullord9} is unramified away
from $p$ by the first condition in
\eqref{dualtest9}, as in the proof
of Theorem~\ref{full9}. Its restriction
to $M_1$ is additive since the cyclotomic
twist is trivial modulo $p$ there.
Thus $Y$ vanishes on $M_2$, by applying
its definition to the coordinates of
this restriction. The second condition gives
\begin{equation}\label{septest9}
         Y(g)\big(\lambda(1,[A(g)])\big)=0
         \quad(g\in\Delta,\ A(g)\in\mathcal T,\ \lambda\in k).
\end{equation}

Indeed we have chosen representatives
for all these cosets and both $Y$
and $A$ are constant on each one.
Conjugating a marking in $H$ only
multiplies the value of $Y$ at this
Frobenius by a cyclotomic unit, since
the action of the Frobenius on the dual
is trivial. Thus the calculation applies
with the particular lifts realizing
the conditions.

For $\gamma\in\Delta\cap\ker A$ the
equations for $\gamma g$ and $g$ differ
by evaluation of $Y(\gamma)$ on the
same vector. By \eqref{spancyc9} and
surjectivity of $A$ on $\Delta$ this
gives $Y(\gamma)=0$. The arbitrary
scalar $\lambda$ here is important
since the dual pairing need only be
$\mathbf F_p$-linear. Now take
$z\in G_{\mathsf L_0}^*$ with $\epsilon(z)=-1$.
For $g\in H$ the commutator $[z,g]$
belongs to $\Delta\cap\ker A$, by
normality and the additivity of $A$.
Hence $Y(zg)=Y(gz)$, and the action on
the dual gives $2Y(g)=Y(z)-gY(z)$.
This makes $Y$ a coboundary.

We now apply the lifting step of
Theorem~\ref{full9}, explaining the
local conditions in this case. Choose a
set lift of $x_i$ preserving the identity
on the pro-$p$ group
$\Gamma^0$, continuous since the quotient
is finite. At the groups over $p$ use
as local lifts the prescribed actual
representations modulo $U_{i+1}$. At
each moving group take $X_\phi$ for
Frobenius and $1+P_a(X_\phi)$ for
inertia, using the current polynomial.
These give local homomorphisms since
the two elements commute in a pro-$p$
group and \eqref{localflat9} applies.
The defects of the set lift and its
differences from these local lifts give
the two-cocycle and local primitives of
\eqref{obsol9}. Apply the variant just
verified with $u=1$ and subtract the
resulting cochain. At each group over
$p$ the difference from the local lift
is a coboundary, necessarily zero for
the trivial action on $W_i$. At each
moving group the change at inertia
is in $D_a$, hence is absorbed by adding
a polynomial with coefficients in
$\pi^i\mathcal O$. Here a change of
$X_\phi$ modulo $\pi^i\mathcal A$
does not affect the old polynomial
modulo $\pi^{i+1}\mathcal A$, because
its coefficients are in $\pi\mathcal O$.

The inverse transpose of the resulting
lift precomposed with $\sigma$ has the
same prescribed restrictions over $p$,
by their pairing, and still has the
charts by the inverse polynomial
calculation of Theorem~\ref{full9}.
Use the midpoint in the square-zero
kernel to obtain $x_{i+1}$. It retains
the restrictions and the averaged
charts by that same proof. Its change
of Frobenius lift argument applies to
$\mathcal O[X_\phi]$ here, so all markings
are allowed. Passing to the inverse
limit as in Theorem~\ref{full9} gives
a polarized $\rho$ into $U$ with the
prescribed local restrictions, chart
coefficients in $\pi\mathcal O$ and
trivial inertia away from the chosen
places and $p$.

By \eqref{spancyc9} the $\mathcal O$-span
of $\rho(\Delta)$ is all of $\mathcal A$,
by reduction modulo $\pi\mathcal A$ and
Nakayama's lemma, or by lifting a basis
and taking its determinant in a basis
of the free module $\mathcal A$.
This proves \eqref{ordspan9}. At each
selected marking the reduction of
\[
                            (\rho(\phi)-1)/\pi
\]
is $A(\phi)$ plus a scalar matrix.
It has distinct eigenvalues, so the
characteristic polynomial of the displayed
matrix has unit discriminant. The
eigenvalues remain distinct on undoing
the affine change. At all additional
places take the zero polynomial.

Restrict $\rho$ to $K$ and factor it
through $\Gamma_Q$. At a place over $p$
the local embedding in $H$ is a conjugate
of the corresponding chosen one over
$\mathsf k$, with the prescribed
identification of local groups since
the place splits. For conjugation by
$h\in H$ use the intertwining matrix $\rho(h)$ in
\eqref{frcond9}. It reduces to one.
Translate the tame polynomials into the
variable in \eqref{inceta9}, reducing
by the characteristic polynomial to
degree less than $N$. The coefficients
remain in $\pi\mathcal O$. This gives
the point solution and all the assertions.
\end{proof}

For example take upper triangular
ordinary lifts at the positive places
with diagonal characters $\epsilon^{H_j}$,
and the inverse transposes on the other
side. These diagonal characters are
trivial on torsion by \S\ref{trjoin9},
and \eqref{noeps9} holds since $\kappa>1$.
The local fields contain $\mu_p$, so the
representations may simply be taken
diagonal with identity reduction.
At the distinguished positive places
one can instead prescribe copies of
$V_0$ from Theorem~\ref{polearc9}, with
the same assertions on inertia and
torsion. Thus Theorem~\ref{bothends9}
gives a common incident arc for these points
and the second endpoint $Q_1$. This construction
does not control the Hecke equations
on the families through them.

\section{Uniqueness of the lower entries in a local deformation}\label{unique9}

We return to a finite local field
$K\supset K_0(\mu_p)$ as in
\S\ref{lcont9} and a coefficient field
$D$ containing its images. Keep the
strictly decreasing $H_i$ and the gap
$\kappa\ge2$, $k=H_0-H_l$.
Use a single upper triangular ordinary
representation $V$ with diagonal
\[
                 d_i=\epsilon^{H_i}
                       \operatorname{unr}(z_i)
\]
over $D$, reducing to the identity.
At a place of negative sign first take
the inverse transpose as in
\S\ref{propx9}. We will prove a local
uniqueness assertion for the periods
in Proposition~\ref{primitives9}(2) at
an ordinary representation satisfying
one additional condition. This condition
can be arranged independently of tame
places or global equations.

\subsection{The extremal column}

The representation $V$ is crystalline
by the argument of Lemma~\ref{attach9}.
We write a vector in $D\otimes_{\Q_p}X_r$
in each component of
$D\otimes_{\Q_p}B_{\rm dR}$ using the
embeddings of $D$ into $\mathbf C_p$.
The order at an embedding of $K$ is computed
on its corresponding factors, as in
\S\ref{tdim9}. In all assertions about
an exact order we require the equality
on every such factor. There is a unique
column $x$ with entries in $D\otimes X_k$
satisfying
\begin{equation}\label{extcol9}
            V(g)g x=d_l(g)x,\qquad x_l=1 .
\end{equation}
There are also unique rows $y_i$
with entries in $D\otimes X_k$, $i<l$,
such that
\begin{equation}\label{extrows9}
        d_i(g)g y_i=y_i V(g),\qquad
                           (y_i)_i=1 .
\end{equation}

Here and below the unmarked tensor products
with $X_r$ or period rings are over $\Q_p$.
For the column the twist $V\otimes d_l^{-1}$
has a simple Frobenius root one belonging
to the last quotient. The last coordinate
of a nonzero fixed period is nonzero,
since otherwise the upper left subobject
would supply such a period. All weights
of the twist are at least $-k$. Thus
the argument of
Proposition~\ref{primitives9} gives the
column, and the proof for the rows was
given there. In particular $(y_i)_j=0$
for $j<i$, and the invariant lines do
not enlarge even if we allow all of $B_e$
as the period ring. Furthermore $y_i x=0$.
Indeed this product, in $D\otimes B_e$,
satisfies $d_i(g)g(y_i x)=d_l(g)y_i x$,
and $d_i/d_l$ has no Frobenius root one.

We impose the following condition when
comparing deformations of $V$.
\begin{equation}\label{allpole9}
        \operatorname{ord}_{\tau}x=-k
                \qquad\text{at every embedding }\tau\text{ of }K.
\end{equation}

\begin{lem}\label{extpert9}
The condition can be obtained by changing
just the entry $(0,l)$ of $V$, with
arbitrarily small change uniformly on
$G_K$. More precisely there is an affine
one-parameter variation of that entry
over $D$ such that the condition holds
outside a finite set of parameter values.
\end{lem}
\begin{proof}
Put $u=\operatorname{unr}(z_0/z_l)$.
Take its unit period $v$ with $g v=u(g)^{-1}v$
as constructed in \S\ref{finiteper9}.
By \eqref{xper9} take $z\in D\otimes X_k$
with the principal part of $t^{-k}v$.
The difference
\[
                  a(g)=d_l(g)z-d_0(g)g z
\]
belongs to $D$ since its principal part
vanishes and $B_e\cap O=\Q_p$.
It is continuous by \eqref{xper9}, and
satisfies $a(gh)=d_0(g)a(h)+a(g)d_l(h)$
by substitution. For $s\in D$ put
\[
             V_s(g)=V(g)+s a(g)E_{0l},
                 \qquad x_s=x+s z e_0 .
\]
Here $s$ is a new parameter independent
of the one in Theorem~\ref{polearc9}.
Since $V(g)e_0=d_0(g)e_0$ and the last
row of $V(g)$ is $d_l(g)e_l^t$, the
cocycle identity is exactly the required
matrix multiplication law. Similarly
\eqref{extcol9} holds for $V_s,x_s$.
At each component the order $-k$
coefficient of the first coordinate
is affine in the image of $s$ with
nonzero linear coefficient. Thus at
most one $s$ is excluded there.
The compact image of $a$ is bounded,
so $s$ can be taken arbitrarily small
while avoiding all these finitely many
values. In particular the given reduction
is preserved.
\end{proof}

For an ordinary $V$ satisfying
\eqref{allpole9}, fix an embedding and work
over its part of $D\otimes B_{\rm dR}$.
Choose an invariant scalar period $q_i$
for $d_i$, of order $a_i=-H_i$. Choose
an invariant period matrix $P$ for $V$
with upper triangular columns, with
diagonal $q_i$, adapted to the filtration.
Indeed the successive spans of the first
$j+1$ vectors define crystalline subobjects.
By strictness in the de Rham realization
one may lift $q_j$ in filtration degree
$a_j$ inside the corresponding subobject.
These lifts are a basis by triangularity.
Each column divided by $t^{a_j}$ is
integral in the de Rham ring, with a
unit on the diagonal. In particular
\begin{equation}\label{triadapt9}
             P=M\operatorname{diag}(t^{a_j}),
         \qquad M\text{ upper triangular and
                         invertible integrally}.
\end{equation}

The matrix $R$ with rows $R_i=y_iP/q_i$
for $i<l$ and the column $\alpha=P^{-1}xq_l$
have entries in $D$ by invariance on
this embedding. Then
\begin{equation}\label{periodrank9}
      \operatorname{rank}R=N-1,\qquad
      \ker R=D\alpha,\qquad \alpha_0\ne0.
\end{equation}
Indeed the leading square part of $R$
is upper triangular with diagonal one
and $R\alpha=0$, with $\alpha_l=1$.
Since $x=P\alpha/q_l$, its order is
the minimum of $a_i-a_l$ over the
nonzero $\alpha_i$, by \eqref{triadapt9}.
Only $a_0-a_l=-k$ attains the required
value.

\subsection{An infinitesimal uniqueness statement}

Consider a continuous function $c:G_K\to M_N(D)$
satisfying
\begin{equation}\label{rowtan9}
 \begin{aligned}
        c(gh)&=V(g)c(h)+c(g)V(h),\\
        \operatorname{tr}(c(g)V(g)^{-1})&=0.
 \end{aligned}
\end{equation}
Suppose there are rows $b_i$ in
$D\otimes B_e$, one for each $i<l$, with
\begin{equation}\label{rowdiff9}
         d_i(g)g b_i=b_i V(g)+y_i c(g).
\end{equation}
These are the differentiated period
equations at fixed characters.

\begin{prop}\label{rowuni9}
Under \eqref{allpole9}, \eqref{rowtan9}
and \eqref{rowdiff9} there is a strictly
lower triangular $Z\in M_N(D)$ such that
\[
      c(g)_{ij}=(V(g)Z-ZV(g))_{ij}
                    \qquad(i\ge j,\ g\in G_K).
\]
If for some $s\in G_K$ with pairwise
distinct $d_i(s)$ the matrix $c(s)$
is upper triangular, these entries
vanish for every $g$.
\end{prop}

\begin{proof}
View $c$ as the upper right block in
an extension of $V$ by $V$. We first
show that the extension is de Rham.
For an embedding choose $P$ as above and put
\[
                 C(g)=P^{-1}c(g)gP .
\]
This is the cocycle in the invariant
basis. Its entries strictly above the
diagonal are coboundaries, by
\eqref{triadapt9} and the same successive
Tate--Sen argument as in
Lemma~\ref{wedgetan9}.
 Moreover
\[
            R_i C(g)=g(b_iP/q_i)-b_iP/q_i
\]
by \eqref{rowdiff9}. Consequently the
matrix $[C]$ of cohomology classes is
lower triangular, and each column of
$[C]$ is $\alpha$ times a single class
by \eqref{periodrank9}. This last
statement is just linear algebra over
$D$, with entries in a $D$-vector space.
The zero-th row therefore forces every
column except the first to be zero,
since $\alpha_0\ne0$. Finally
\[
          \operatorname{tr} C(g)
                   =\operatorname{tr}(c(g)V(g)^{-1})=0
\]
forces the first entry of the first
column to vanish, hence that whole
column. We have proved the vanishing
of the obstruction on each embedding.
This gives all the required lifts of
invariant columns, proving the de Rham
assertion. In the language of
Lemma~\ref{decount9}, $V$ has no ratio
of roots $p^{f}$ since the normalized
valuations differ by multiples of
$\kappa$. Its self-extension is therefore
crystalline as well.

For a constant matrix $Z'$ one may
replace $c$ by $c-(VZ'-Z'V)$, since
this only changes the splitting. This
preserves the trace condition and one
replaces $b_i$ by $b_i-y_i Z'$ in
\eqref{rowdiff9}. We use these changes
to kill the strictly lower entries in
order of decreasing distance from the
diagonal.

Suppose $i>j$ and every entry of larger
distance below the diagonal vanishes.
Let $F_a$ be the span of the first $a$
coordinate vectors, with $F_0=0$.
In the extension written on the direct
sum of the two vector spaces,
\[
           (F_{i+1}\oplus F_{j+1})/
                         (F_i\oplus F_j)
\]
is a subquotient. Indeed $c(g)$ sends
$F_{j+1}$ into $F_{i+1}$ and $F_j$ into
$F_i$ by the assumed zeros. This
subquotient has matrix
$\left(\begin{smallmatrix}d_i&c_{ij}\\0&d_j
\end{smallmatrix}\right)$ and is crystalline.
To see the latter assertion directly,
in any short exact sequence the crystalline
invariant functor is left exact and the
dimensions are at most those of the
representations. Equality for the middle
term forces both outer equalities and
exactness. Apply this twice, first to
the subspace and then to its quotient.

The displayed extension of $d_j$ by
$d_i$ splits. On a single component of
the crystalline module, the two eigenvalues
of $\varphi^f$ have distinct valuations.
The eigenspace for the quotient root
projects isomorphically to the quotient,
giving a Frobenius splitting by carrying
it around the $f$ components. It preserves
the filtration at every index since
$a_j<a_i$. Indeed the whole middle space
is in filtration degree $a_j$ and the
quotient has no filtration above that
degree, by exactness with the induced
filtrations \cite[Proposition~6.3.3,
p.~77]{BCperiods}. By full faithfulness
\cite[Proposition~9.1.11, p.~135]{BCperiods}
there is a scalar $u$ with
$c_{ij}(g)=(d_i(g)-d_j(g))u$.
Subtract the commutator with $u E_{ij}$.
Since $V$ is upper triangular, the
commutator changes no entries of larger
distance below the diagonal and no other
entry at this distance. This proves the
induction.

Now $c$ is upper triangular. For $i<l$
the entries of $b_i$ before $i$ vanish.
In fact $y_i c(g)$ has zeros there, so
a first nonzero entry before $i$ would
contradict the scalar period calculation
for $d_i/d_j$ with $j<i$. Taking coordinate
$i$ in \eqref{rowdiff9} gives
\[
         g(b_i)_i-(b_i)_i=c_{ii}(g)/d_i(g).
\]
The principal part of $(b_i)_i$ in the
de Rham ring is thus invariant. Such a
principal part is zero by Tate--Sen on
the negative grades
\cite[Theorem~2.2.7, p.~15]{BCperiods}.
As $B_e\cap O=\Q_p$, this entry belongs
to $D$, and the right hand side vanishes.
The trace condition kills the last
diagonal entry. Adding the preceding
strictly lower matrices gives $Z$.

Finally if $c(s)$ is upper triangular,
the equality on the lower entries of its
commutator forces $Z=0$. A nonzero entry
$Z_{ij}$ of maximal distance $i-j>0$
would give
$(d_i(s)-d_j(s))Z_{ij}\ne0$ at that
position.
\end{proof}

\subsection{Differences in a one-dimensional ideal}

Let $C$ be a field extension of $D$ and
let $S$ be a finite-dimensional local
$C$-algebra with residue $C$. Write
$\mathfrak n$ for its maximal ideal.
Galois acts trivially on coefficients.
In this subsection use algebraic tensor
products, including for $S\otimes B_e$.
For matrices over $S$ we require that their
entries as functions on $G_K$ take values
in a finite-dimensional $D$-subspace in
which they are continuous. This holds
for ordinary continuous representations
over finite coefficient algebras and for
their scalar extensions. It also holds
for representations obtained by applying
an Artin point as in Corollary~\ref{artper9}
to a representation satisfying
Lemma~\ref{congruence9}, by the finite
image module in that corollary.

For a lift $U$ of $V$ and a tuple of
characters $\delta_i$ lifting $d_i$,
call a row $Y_i$ primitive if its entries
are in $S\otimes B_e$, it is nonzero on
reduction to $C$, and
\[
                       \delta_i(g)gY_i=Y_i U(g).
\]
There is no uniform bound required on
the pole orders of the lifts. In
particular the lifts from
Proposition~\ref{primitives9}(2) suffice.

\begin{cor}\label{socle9}
Suppose \eqref{allpole9} holds. Let
$U,U'$ over $S$ lift $V$ and have
the same determinant. Suppose both
have primitive rows for every $i<l$
with the same lifted characters.
Assume
\[
         U'(g)=U(g)+\theta c(g),\quad
                c(g)\in M_N(C),\qquad
         0\ne\theta\in\mathfrak n,\quad
                              \mathfrak n\theta=0 .
\]

Then $c(g)$ agrees on and below the
diagonal with $V(g)Z-ZV(g)$ for one
strictly lower triangular $Z$ over $C$.
After conjugating $U'$ by $1+\theta Z$
the two representations agree on and
below the diagonal. If both are already
upper triangular at the same $s$ with
pairwise distinct $d_i(s)$, they agree
on and below the diagonal for
every $g$, without conjugation.
\end{cor}
\begin{proof}
Multiplication and equality of determinants
give \eqref{rowtan9} over $C$ since
$\theta^2=0$ and
$\det(1+\theta M)=1+\theta\operatorname{tr}M$.
For each $i$ scale both primitive rows
to reduce to $y_i$. Indeed the residual
solution space over $C$ is $C y_i$ by
the calculation of \eqref{extrows9},
taking coordinates in a $D$-basis of
$C$.

Modulo $\theta$ these two rows can be
made equal by a further unit multiple
of one. Let $\mathfrak n'$ be the maximal
ideal of $S/(\theta)$. If the rows already agree modulo
$(\mathfrak n')^a$ with $a\ge1$, their
difference at the next grade satisfies
the residual homogeneous equation,
since the two representations in the
quotient coincide and the characters
are the same. This difference is thus
$\lambda y_i$ with $\lambda$ in
$(\mathfrak n')^a/(\mathfrak n')^{a+1}$.
Multiply the second row by one minus
a lift of $\lambda$ for the difference
second minus first. Induction applies
since the maximal ideal is nilpotent.
Lift the unit back to $S$.

Write the difference of the adjusted
rows in $S$ as $\theta b_i$. This is
possible with $b_i$ over $C\otimes B_e$
since $(\theta)=C\theta$. Subtraction
gives \eqref{rowdiff9}. The entries of
$c(g)$ take values continuously in a
finite-dimensional $D$-subspace of $C$
by the hypotheses and the $D$-linear
identification $C\theta=C$. Enlarge
this subspace to contain the finitely
many scalar coefficients of the entries
of the $b_i$. Take coordinates in a
$D$-basis of the resulting subspace.
All the equations of
Proposition~\ref{rowuni9} are linear
in these unknowns with the fixed data
defined over $D$. Apply that proposition
to each coordinate and add the resulting
matrices with the same coefficients.
This proves the formula over $C$ and
its assertion under the additional
hypothesis on $s$. Finally conjugation
by $1+\theta Z$ changes $c$ to
$c+ZV-VZ$.
\end{proof}

\section{Formal coordinates at an ordinary point}\label{formco9}

We give a converse to the period constraints
at the ordinary points satisfying
\eqref{allpole9}. We continue with the
fields $K,D$, the index set $I$ and the
closure $A$ of \eqref{dilclosure9}. Take a
tuple $V$ as in \S\ref{unique9}, one for
each index, with \eqref{allpole9} at every
index. Enlarge $D$ at the outset as in
\S\ref{lcont9}. The tuple with its
unramified marks and weight zero gives
a $D$-valued point $v$ of $Z[1/p]$ by
Lemma~\ref{attach9}. Write
$\widehat A_v,\widehat Z_v$ for the
completions in characteristic zero.
Choose $s$ in inertia with $\epsilon(s)$
of infinite order, so the diagonal entries
of each $V(s)$ are pairwise distinct.
We can make the same choice across
all copies.

\subsection{The strictly upper entries}

For one copy let $\mathcal U(V)$ be
the $D$-space of continuous strictly
upper triangular functions $c(g)$
satisfying the first line of
\eqref{rowtan9}. Put
\[
             n_K=(1+[K:\Q_p])\binom N2 .
\]
\begin{lem}\label{upbd9}
We have $\dim_D\mathcal U(V)\le n_K$.
A basis of its dual can be chosen from
evaluations $c\mapsto c_{ij}(g)$, $i<j$,
on finitely many elements of $G_K$.
\end{lem}
\begin{proof}
Filter by requiring vanishing at each
successive distance $j-i=1,2,\ldots$
above the diagonal. At the first
possibly nonzero distance, the formula
for multiplication of the extension
gives
\[
              c_{ij}(gh)=d_i(g)c_{ij}(h)
                            +c_{ij}(g)d_j(h).
\]
Such entries give extensions of $d_j$
by $d_i$. Every one is crystalline by
the triangular argument of
Lemma~\ref{attach9} applied in dimension
two with the positive gap $H_i-H_j\ge2$.
The argument needs no size condition on
a single extension entry, or one can
scale that entry to give identity
reduction by compactness.

In the filtered Frobenius module there
is a unique Frobenius splitting, since
the two roots have distinct valuations.
Thus as in Lemma~\ref{decount9} the only
extension coordinates are the differences
between filtered splittings and this
Frobenius splitting, taken modulo
filtration-preserving maps. There is at
most one dimension for each index since
both outside spaces are lines. Full
faithfulness and addition of extensions
as in that lemma bound the dimension of
the extension classes by $[K:\Q_p]$.
For the entries themselves add one
dimension for a change of splitting.
Summing over the entries proves the
bound. The evaluations separate the
functions so span the dual by finite
dimensionality.
\end{proof}

\subsection{The equations at all orders}

Use $C,S,\mathfrak n$ as in the paragraph
before Corollary~\ref{socle9}. Consider
tuples of the following kind, with
reductions specified by $v$.
\begin{enumerate}
\item There is a common $W\in\mathfrak n$
and for each copy there are marks $z_j$
lifting the original marks (now viewed
in $S$). Write
$\delta_j=\epsilon^{H_j}\operatorname{unr}(z_j)$.
Here
$\operatorname{unr}(z_j)=\operatorname{unr}(z_j(v))\operatorname{unr}(z_j/z_j(v))$,
with $z_j(v)$ the original mark. For $u\in\mathfrak n$ the
powers of $1+u$ on $\Z_p$ are finite
binomial sums.

\item For each copy there is a representation
$U$ lifting $V$, with the continuity
convention before Corollary~\ref{socle9},
satisfying
\begin{equation}\label{localjetdet9}
           \det U=\exp(W\log\chi)\prod_j\delta_j
\end{equation}
and admitting primitive rows for every
$i<l$ with the characters $\delta_i$.
The exponential is a finite sum here.
The rows are required to exist and
are not part of the data.
\end{enumerate}

\begin{thm}\label{chart9}
The natural maps
$\widehat A_v\to\widehat Z_v$ and
\[
             D[[X_1,\ldots,X_{1+d_I}]]
                          \longrightarrow \widehat Z_v
\]
are isomorphisms, where in the second
map we use as coordinates the following
quantities minus their values at $v$.
\begin{enumerate}
\item The shared $W$.
\item For each copy, the $N$ marks $z_j$,
the $\binom N2$ entries of $U(s)$ below
the diagonal, and $n_K$ upper entries
$U_{ij}(g)$ chosen using Lemma~\ref{upbd9}.
\end{enumerate}
For each $S$ as above the local $D$-algebra
maps $\widehat Z_v\to S$ correspond
bijectively to the tuples just defined.
Equivalently, arbitrary values of the
displayed coordinates in $\mathfrak n$
give exactly one such tuple.
\end{thm}

\begin{proof}
First any local $D$-algebra map from
$\widehat A_v$ into $S$ gives such
a tuple. Apply Corollary~\ref{artper9}
and Proposition~\ref{primitives9}.
Explicitly, compositions on $A$ land
in a finite $\mathcal O_D$-module, hence
are bounded there and the representations
are continuous in the specified sense.
The $D$-subalgebra generated by the
images in $S$ is finite dimensional
with residue $D$ and nilpotent maximal
ideal, so the primitive periods over this
subalgebra give primitive rows over $S$
by scalar extension. The same boundedness
identifies the unramified powers with
the finite binomial formula after
division by the residual character, by
continuity from integral powers. The
exponential specializes to that of
\eqref{localjetdet9}.

For each copy take a basis of evaluations
as in Lemma~\ref{upbd9}, initially of
size at most $n_K$. We claim the indicated
coordinates distinguish any two tuples
over $S$. Use induction on $\dim_C S$,
the field case being given. Otherwise
choose a nonzero $\theta$ in the last
nonzero power of $\mathfrak n$ and
reduce modulo $(\theta)$. The rows remain
primitive. Thus equality of coordinates
implies equality of tuples modulo this
ideal. For the difference in each copy
use Corollary~\ref{socle9}. Indeed the
marks and $W$ agree exactly, giving the
same characters and determinant. Equality
of the lower entries at $s$ gives upper
triangularity of $c(s)$ for the difference
$U'-U=\theta c$, which is all that the
last assertion of Proposition~\ref{rowuni9}
requires. Thus $c$ is strictly upper
triangular.

As in Corollary~\ref{socle9}, in a
$D$-basis of the finite coefficient
space for $c$ each coordinate function
is an element of $\mathcal U(V)$.
All chosen evaluations of these functions
vanish since $\theta$ times a scalar in
$C$ is zero only for the zero scalar.
This proves the claim.

Apply it for the dual numbers over $D$.
The map from the tangent space of $A[1/p]$
at $v$ to the list of coordinate derivatives
is injective. In fact equality of tuples
implies equality on the divided generators
of $A$, hence on the ring by the continuity
argument of Theorem~\ref{polebound9}.
Consequently the tangent dimension is at
most
\[
      1+|I|\left(N+\binom N2+n_K\right)
                     =1+d_I .
\]
On the other hand $Z$ contains this point
and has dimension at least $d_I+2$ by
Proposition~\ref{onecomp9}. Formula
\eqref{catdim9} gives dimension at least
$d_I+1$ after taking the completion
$\widehat Z_v$. The chosen coordinates
span the cotangent space of $\widehat A_v$
by the tangent injection. They therefore
give surjections from a power series
ring to $\widehat A_v$ and then to
$\widehat Z_v$. The dimension bound
forces both maps to be isomorphisms as
in Proposition~\ref{onecomp9}. In particular
each list of upper entries has the full
size $n_K$.

For arbitrary $S$ every choice of
coordinates in $\mathfrak n$ therefore
gives a map from this power series ring
and thus one of the specified tuples.
The uniqueness already proved gives
the converse.
\end{proof}

\subsection{The weight zero fibre}
\sectionopening{In this subsection, we describe the fibre obtained by setting the weights equal to zero (Proposition~\ref{slice9}).}

\begin{prop}\label{slice9}
In the coordinates of Theorem~\ref{chart9},
impose $W=0$ and vanishing of all the
strictly lower entries at $s$. Then
the tuples are exactly the upper triangular
representations with diagonal characters
$\delta_j$ as above. This holds over every
$S$ under the same continuity convention.
\end{prop}

\begin{proof}
We first check the period condition for
every such triangular tuple. We can work
over a finite-dimensional local $D$-algebra
$S_0$ with residue $D$ contained in $S$.
Indeed subtract the residual entries of
the representations and the residual
marks. The resulting nilpotents lie in
a finite-dimensional $D$-subspace of
$\mathfrak n$. The $D$-algebra generated
by a basis is finite dimensional by
nilpotence. This gives $S_0$ and the
$\delta_i$ take values in it by the
binomial formula.

An unramified character over $S_0$ as
above is crystalline of weight zero
when viewed on the $D$-space $S_0$.
To see this write it as $u(g)\lambda^{a(g)}$
with $u$ the residual character,
$\lambda$ congruent to one modulo the
nilpotent ideal, and $a(g)$ the
$\Z_p$-coordinate of the unramified
quotient taking geometric Frobenius
to one. Use the scalar unit period
for $u$ and multiply it by
\[
                      \exp\big((u_0/f)\log\lambda\big),
      \quad u_0\in W(\ol{\mathbf F}_p)[1/p],
                       \quad\varphi u_0-u_0=1 .
\]
The two series are finite, and
$g u_0-u_0=-f a(g)$ by \eqref{unrcob9}.
Thus multiplication by the displayed
period times the scalar one trivializes
the character over the crystalline ring.
It is integrally invertible for the
de Rham filtration. Tensoring with
$\epsilon^h$ gives the pure labelled
weight $-h$. The eigenvalues of
$\varphi^f$ are those of the residual
character including this twist, repeated
$\dim_D S_0$ times, as is also seen from
the filtration by powers of the nilpotent
ideal.

Fix $i<l$ and consider the representation
on $S_0$-linear rows,
\[
                    y\longmapsto
                       \delta_i(g)y U(g)^{-1}.
\]
It has a triangular filtration with
quotients $S_0(\delta_i/\delta_j)$,
one per coordinate. Its entries give
crystalline representations on the
successive quotients, with weights
$H_j-H_i$ and Frobenius valuations
$f(H_j-H_i)$. The whole representation
on the $D$-space of rows is crystalline.
Indeed in the natural reversed order
of the coordinate blocks it is block
upper triangular with strictly increasing
weights. The proof of Lemma~\ref{attach9}
applies without change in each block
of matrices. More explicitly, after using
the diagonal block periods just constructed,
each off-diagonal block above the diagonal
has order at least the difference of
the two weights, positive. The same
additive argument on successively larger
distances gives all the de Rham periods.
Then inertia is finite with unipotent
action from the block filtration, and the
root valuations on the graded pieces
exclude a ratio $p^f$ in the whole
representation. Thus monodromy vanishes
and crystalline descent applies.

Inside these rows take the subspace with
coordinates before $i$ zero, mapping
onto the $i$-th coordinate with its
trivial action. On the kernel there
is no Frobenius root one. The fixed
period $1$ on the quotient therefore
lifts to a fixed period. In fact on
a single unramified component of the
exact crystalline sequence lift it
arbitrarily and subtract from the lift
the inverse image of its error under
$\varphi^f-1$ on the kernel. Now carry
this lift around the components.
Thus there is a row with $i$-th entry
one, necessarily primitive. Its orders
are bounded below by $-k$. This proves
all the required row conditions and
the determinant condition is immediate.
Consequently every triangular tuple
as stated gives a map in
Theorem~\ref{chart9}.

It remains to show that such triangular
tuples attain all values of the coordinates
with $W=0$ and the strictly lower entries
at $s$ zero. Fix the marks and the desired
upper coordinates. We may again use a
finite-dimensional local $D$-algebra
with residue $D$, by adjoining the
finitely many chosen nilpotent increments.
Construct the triangular representations
over this algebra by lifting through
one-dimensional ideals annihilated by
the maximal ideal, starting with $V$.
Such a sequence is obtained by taking
a line in the last nonzero power of
the maximal ideal and then repeating
in the quotient.

In a step lift the given diagonal by
the specified characters and proceed
through the upper entries by increasing
distance. In the notation of
Theorem~\ref{trfam9} lift the normalized
entry $h_{ij}$ first by any continuous
linear section of the reduction on
coefficient spaces. Its error
$\partial h_{ij}+C_{ij}$ is a two-cocycle
by the calculation in that theorem.
The error takes values in the kernel
line, with character $d_i/d_j$, and
is a coboundary by Lemma~\ref{h2tr9}.
Indeed clear one scalar denominator by
compactness of $G_K^2$, use the lemma
with constant character, evaluate at
$T=0$ and divide by
$(d_i/d_j)(s)-\epsilon(s)\ne0$ and
the clearing scalar. Correct the entry
by subtracting a primitive. This gives
a triangular lift of the representation
at this step.

One may add to that lift an arbitrary
element of $\mathcal U(V)$ multiplied
by a generator of the kernel line.
The multiplication law persists by
the first line of \eqref{rowtan9} since
the maximal ideal kills the line.
By the choice of the upper evaluations,
this changes the specified upper entries
arbitrarily in the kernel. Impose the
desired values and continue. This
constructs the asserted triangular
tuples. Uniqueness in Theorem~\ref{chart9}
now proves the proposition.
\end{proof}

\begin{cor}\label{normal9}
For each copy in Theorem~\ref{chart9}
there is a unique lower unitriangular
matrix $L\equiv1\bmod\mathfrak n$
such that $L^{-1}U(s)L$ is upper
triangular. In these intertwining matrices, imposing
that two copies with identical residual
data are equal amounts simply to equating
their marks and chosen upper coordinates
after conjugation by the respective $L$,
using the same evaluations. In particular
the locus of tuples obtained by copying
from any chosen representatives has
independent parameters $W$, the marks
and the upper coordinates of the
representatives. Its reduction at $W=0$
consists of the corresponding triangular
tuples.
\end{cor}
\begin{proof}
Solve successively modulo the powers of
$\mathfrak n$. At each step the linear
map to correct the strictly lower entries
is projection to them of $V(s)Z-ZV(s)$
for $Z$ strictly lower triangular. This
map is invertible by the last paragraph
of the proof of Proposition~\ref{rowuni9}.
Thus existence and uniqueness hold at
every step. Conjugation preserves the
determinant, and sends $Y_i$ to $Y_iL$
in the equation for the primitive row.
The normalized tuples therefore satisfy
Theorem~\ref{chart9}. In the normalized
intertwining matrices the lower coordinates at $s$ are
zero. Copying imposes the indicated
equalities by uniqueness of the tuples.
For existence of any such tuple apply
the same theorem to just the representatives
and copy their matrices and characters.
The last assertion follows from
Proposition~\ref{slice9}.
\end{proof}

\section{Comparing equations in one weight direction at ordinary points}\label{single09}

We give a criterion for comparing equations
on the local representations. The criterion
involves only one jet of a given length
through each point of a dense set. It
gives comparison on arbitrary Artin
rings, including variation of the marks
and the extension entries, under the
condition \eqref{sourceflat09} below on
the equations under consideration.

\subsection{Rational points and open conditions}

We will use the following elementary
form of density. Recall the convention
of \eqref{catdim9} for completions at
a characteristic zero point.

\begin{lem}\label{smoothball09}
Let $B$ be a domain quotient of
$\mathcal O_D[[X_1,\ldots,X_n]]$ with
an $\mathcal O_D$-valued point $v$.
If $\widehat B_v$ is a formal power
series ring over $D$, then in any
$p$-adic neighbourhood of $v$ there
are $\mathcal O_D$-valued points avoiding
the zeros of any prescribed countable
subset of $B\setminus\{0\}$. These
points are dense in the sense of
Lemma~\ref{mark9}.
\end{lem}

\begin{proof}
Translate by the coordinates of $v$,
all in $\varpi\mathcal O_D$. Write $b$
for the number of variables of
$\widehat B_v$. Select $b$ of the
translated coordinates whose classes
form a basis of the cotangent space,
and call them $x$. Call the remaining
ones $y$. By the translation and truncation
argument in Lemma~\ref{dilnb9}, the
equations in the given presentation
cut out $\widehat B_v$ in $D[[x,y]]$.
Thus one may choose $n-b$ equations
$F$ from the presentation for which
$J=(\partial F/\partial y)(0,0)$ is
invertible. Indeed the linear parts
of the relations project onto the $y$
coordinates.

Formal substitution $y\mapsto F$, $x\mapsto x$
is invertible by successive approximation
in total degree. Thus $F=0$ alone cuts
out $D[[x]]$ in the completion, since
any further nonzero ideal would lower
dimension. The solution $y=y(x)$ converges
on a small closed polydisc over $D$.
In detail, for a large integer $a$ set
$x=\varpi^{2a}X$ and $y=\varpi^aY$.
Solve
\[
       Y=Y-\varpi^{-a}J^{-1}
                               F(\varpi^{2a}X,\varpi^a Y).
\]
After cancellation of the linear $Y$
terms all coefficients on the right
have absolute value at most
$\|J^{-1}\||\varpi|^a$ in the maximum
entry norm, since $F$ has bounded
integral coefficients and zero constant.
They tend to zero with the degree.
For $a$ large this defines a strict
contraction on the closed unit ball
of the ring of convergent series on
$|X|\le1$, with the Gauss norm. This
follows by factoring differences of
monomials one variable at a time.
Iterating from zero gives a convergent
solution with zero constant term, which
is the formal one by uniqueness.
The other equations hold by their formal
identities. Thus this whole polydisc
parametrizes points, in the given
neighbourhood for $a$ large.

Each nonzero element of $B$ gives a
nonzero series by injectivity into the
completion of the localized domain.
Its zero set on $\mathcal O_D^b$ has
empty interior. Translation by any
point of this polydisc preserves the
ring of convergent series and is
invertible. At zero the assertion follows
in one variable by the first nonzero
coefficient argument of \eqref{diskdense9}
and in several variables by applying
the one-variable assertion successively
to the coefficients. Avoid the countably
many closed zero sets by taking nested
closed balls of radii tending to zero,
each contained in the preceding ball
and avoiding the next zero set. The
limit exists by completeness. If $b=0$
there is just the original point, at
which no nonzero element vanishes.
Adding any one further element to the
countable list proves the asserted
density.
\end{proof}

The ordinary hypotheses persist in such
neighbourhoods, as follows. Let $B$ be as in
Lemma~\ref{smoothball09} with a family
of triangular representations of the
specified ordinary type reducing to
the identity, with unramified marks
and matrices satisfying \eqref{dilsmall9}.
Assume $V$ at $v$ satisfies
\eqref{allpole9} and fix the upper
evaluations of Theorem~\ref{chart9}
at $v$.

\begin{lem}\label{open09}
In a sufficiently small neighbourhood
of $v$ every $\mathcal O_D$-valued point
of $B$ satisfies \eqref{allpole9} and
admits the same list of upper evaluations
in Theorem~\ref{chart9}.
\end{lem}
\begin{proof}
Apply Proposition~\ref{banper9} to
$U\otimes\delta_l^{-1}$ and $X_k$ over
$B$. Its solutions at $v$ have dimension
one and so do those at every point by
the argument for \eqref{extcol9}. Use a
maximal nonvanishing minor at $v$ to
choose a vector spanning the kernel
near $v$, by fixing one free coordinate
to one. This vector and its image
under the split injection vary continuously.
Indeed the finitely many scalar entries
of the matrix are in $B[1/p]$ and specialize
continuously in these neighbourhoods by
power series convergence. Images of the
finite basis under the injection are
elements of the completed tensor product.
They can be uniformly approximated by
finite sums of simple tensors under
these evaluations since the maps of
$B$ to $\mathcal O_D$ are bounded by one
for its lattice norm. The reduction of
$t^k$ times the resulting period to
the zeroth graded piece in each component
is continuous by \eqref{xper9}. Nonvanishing
at every component thus persists.

For the upper evaluations suppose
injectivity fails at points tending to
$v$. At each point take a nonzero $c$
in the corresponding space
$\mathcal U$ killed by those evaluations.
Scale it by a $D$-scalar to have supremum
norm one, possible by compactness. The
block extension matrices with diagonal
blocks the specialized representations
and upper right block $c$ are now
integral. Their reductions are block
upper unitriangular, so the images are
pro-$p$. Modulo each power of $\varpi$
there are only finitely many such maps
by finite generation of the maximal
pro-$p$ quotient of $G_K$. A diagonal
subsequence converges uniformly to a
continuous block extension with diagonal
blocks $V$ and upper right block of
norm one. This contradicts injectivity
at $v$. Thus injectivity persists, and
the dimension assertion of
Theorem~\ref{chart9} at the new points
gives a basis there.
\end{proof}

\subsection{Two systems of equations}

Let $\pi:I'\to I$ be a surjection of
nonempty finite sets. Use the same local
field for every copy and apply inverse
transpose on the negative side throughout.
At a fixed point $v$ as in
\S\ref{formco9}, copy the tuple along
$\pi$, using the same inertia element $s$
and the same upper evaluations in all
copies of a given representative. Write
$v$ also for the copied point.

Let $\mathcal R$ be the power series
ring of \S\ref{lcont9} with divided
variables for $I'$, modulo the group
equations, \eqref{localjetdet9}, and
vanishing of strictly lower entries of
each $U(s)$. Use no copying equations
at first. In this presentation the
determinant and unramified powers make
sense by \eqref{dilsmall9}. Equations
for group elements can be written
using any lifts to the free pro-$p$
group of the chosen generators, since
the representation relations are
imposed. Denote by $T$ the quotient
further imposing $W=0$ and upper
triangularity everywhere with the given
diagonal characters determined by
the marks. Denote by $P_0$ the ideal
of $\mathcal R$ equating marks and
chosen upper evaluations in copies
of each representative. In particular
it does not include all the equations
on the matrices in those copies.

The first system of equations on
$\mathcal R$ has quotient
\[
                 F= Z/\big((U_i(s))_{ab}:
                                 i\in I,\ a>b\big),
\]
where $Z$ is the domain of
Proposition~\ref{onecomp9} for the
representatives $I$. Use the copying
map from $\mathcal R$ to this quotient.
It is surjective by the divided
presentation of $A$ and the surjectivity
of $\pi$. Let $B$ be the image of
$\mathcal R$ in the completion at $v$
of $F/(W)$ after inversion of $p$.

This gives a domain $B$, by
Theorem~\ref{chart9}. It is a quotient
of $T/P_0$ by Proposition~\ref{slice9}.
At $v$ in characteristic zero the maps
\begin{equation}\label{base09}
             T/P_0\longrightarrow B
             \longleftarrow F/(W)
\end{equation}
are isomorphisms of local rings.
For the right arrow this follows
from the definition and Krull intersection.
For the left arrow, in the completion
of $T$ each finite Artin quotient at
$v$ gives a tuple as in
Proposition~\ref{slice9}. Indeed in applying Lemma~\ref{congruence9}
to $T$ or to a quotient such as $E_m$
below, first quotient by all $p$-power
torsion. This is a complete Noetherian
local quotient and every map into a
coefficient algebra with $p$ invertible
factors through it. The representations
remain continuous in the maximal ideal
topology with the same congruences.
Now the lemma and the finite image
module argument of Corollary~\ref{artper9}
give continuity at the Artin specializations. The converse
also holds for tuples of this type
obtained from Theorem~\ref{chart9} on
$I'$, since they satisfy the equations
of $T$. Hence the completion of $T$
is a power series ring with variables
the increments of the marks and selected
upper entries in all the copies. One
can check the two maps on each Artin
quotient using the tuples on generators
and then pass to the inverse limit.
The equations of $P_0$ identify the
corresponding variables, and the map
to the completion for $B$ now identifies
the two lists of free variables. This
proves the left assertion by injectivity
of a Noetherian local ring into its
completion.

For the second system consider quotient
rings $E_m=\mathcal R/J_m$, $m\ge1$,
through $v$, with $W^m=0$. For an
$\mathcal R$-algebra $L$ let $L_{(v)}$
denote localization over the kernel of
$v$ in $\mathcal R$, so $p$ is inverted.
Assume
\begin{equation}\label{sourceflat09}
 \begin{gathered}
     (E_1)_{(v)}=T_{(v)},\qquad
     (E_m/(W^{m-1}))_{(v)}=(E_{m-1})_{(v)}
                      \quad(m\ge2),\\
     (E_1)_{(v)}\longrightarrow (E_m)_{(v)},\qquad
                  a\longmapsto W^{m-1}\tilde a
                         \quad\text{is injective}.
 \end{gathered}
\end{equation}
The equalities mean equality of the
defining ideals after localization.
In the second line $\tilde a$ is any
lift, and the map is one of modules.
For example, after localization it
suffices that $J_1$ give $T$, that
$J_m+(W^{m-1})=J_{m-1}$ and that
$(J_m:W)=J_{m-1}$ for $m\ge2$.
Iterating the last identity gives the
injection. No assumption about Hecke
operators is included in
\eqref{sourceflat09}.

Take a small neighbourhood of $v$ on
the $\mathcal O_D$-valued points of
$B$ where Lemma~\ref{open09} holds.
They are ordinary since $B$ is a quotient
of $T$, and in fact are copied since it
is also a quotient of $F$. These points
are dense by Lemma~\ref{smoothball09}.

At such a point $x$, the length $m$
jet is a $D$-algebra map
\begin{equation}\label{onearc09}
          E_m[1/p]\longrightarrow D[t]/t^m
\end{equation}
reducing to $x$, with $W=t$ and with
all marks and chosen upper evaluations
constant at their values at $x$.

\begin{thm}\label{compare09}
Suppose \eqref{sourceflat09} holds.
For each $m\ge2$, assume that on a
dense subset of the indicated points
of $B$ the following implication holds.
If a jet \eqref{onearc09} exists and
its matrices in copies of the same
representative agree modulo $t^{m-1}$,
then each copy admits the primitive
rows of \S\ref{unique9}, with its
specified characters, over $D[t]/t^m$.
The dense subset can depend on $m$.
Then for every $m$
\begin{equation}\label{localeq09}
              (E_m/P_0)_{(v)}=(F/(W^m))_{(v)}
\end{equation}
as quotients of $\mathcal R_{(v)}$.
In particular the equations $J_m$
hold on every copied Artin tuple at
$v$ with the determinant and primitive
rows of Theorem~\ref{chart9}, normalized
at $s$ as in Corollary~\ref{normal9},
and with $W^m=0$.
\end{thm}

\begin{proof}
Write $\bar E_m=E_m/P_0$. First we
make precise why the jets exist and
are unique away from exceptional
equations. We use exactness of completion
on finite modules over a Noetherian
local ring \cite[Lemma~10.97.1]{StCmp09}.

At $v$ the successive quotients of
the filtration by $W^a$ of $(E_m)_{(v)}$,
$0\le a<m$, are copies of $T_{(v)}$
by multiplication by $W^a$. In fact
if $W^a r\in W^{a+1}(E_m)_{(v)}$ then
$W^{m-1}r=0$ so $r$ is zero modulo $W$
by \eqref{sourceflat09}. The assertions
on the filtration remain true after
completion. Let $X$ denote the full list
of increments of marks and chosen upper
evaluations of all copies. Thus
\begin{equation}\label{completed09}
                    \widehat{(E_m)}_v
                         \simeq D[[X]][W]/W^m .
\end{equation}
Indeed the map from the displayed power
series algebra induced by these coordinates
is an isomorphism modulo $W$ by the
calculation for $T$ above, and hence
on all graded pieces by multiplication.
There are only $m$ pieces. Passing to
the quotient by $P_0$ gives the same
formula with variables $X$ only for
representatives. In particular the
corresponding filtration calculation
holds for $(\bar E_m)_{(v)}$ itself,
by injectivity on finite modules into
their completions, or Krull intersection.
The common quotient modulo $W$ in
this last calculation is $B_{(v)}$
by \eqref{base09}.

For any fixed $m$, all the equalities
of localized ideals in \eqref{base09}
and \eqref{sourceflat09} through that
order hold already after inverting a
single element of $\mathcal R$ nonzero
at $v$. So do the injectivities. Indeed
one can clear denominators on generators
of each of the finitely many ideals,
and likewise on generators of the
kernels of the multiplication maps.
This uses only Noetherianity. Thus at
any $x$ as above avoiding this element
the same completion calculation applies,
now using increments from $x$ in
\eqref{completed09}. In fact the calculation
for $T$ applies there by
Lemma~\ref{open09}. This proves the
existence and uniqueness of
\eqref{onearc09}, by setting $X=0$ and
$W=t$. Any such map factors through
the completion since the point ideal
maps into $(t)$. It kills $P_0$ by the
constant coordinate requirements.

We prove \eqref{localeq09} by induction.
The case $m=1$ is \eqref{base09}.
Suppose the assertion holds at $m-1$.
In $(\bar E_m)_{(v)}$ each element $r$
of the kernel of $\mathcal R\to F$ has
image in $(W^{m-1})$. Indeed the quotient
by this power is $(\bar E_{m-1})_{(v)}$
by \eqref{sourceflat09}. Choose a finite
generating set for this kernel and write
\[
              d r=W^{m-1}a_r
                    \quad\text{in }\bar E_m
\]
for these generators, with $a_r\in\mathcal R$
and a common $d$ nonzero at $v$, by
clearing denominators.

Take the jet at each $x$ in the dense
subset in the hypothesis where $d$ and
the preceding denominator do not vanish.
This smaller subset remains dense since
$B$ is a domain and both elements are
nonzero there. Modulo $t^{m-1}$ the
jet factors through $F$ by the displayed
relations. Its copies therefore agree
to that order. By hypothesis they all
have the primitive rows. Theorem~\ref{chart9}
at $x$ now gives equality of the copies
over the entire ring $D[t]/t^m$, since the
specified coordinates agree.
Alternatively Corollary~\ref{socle9}
with $\theta=t^{m-1}$ first gives equality
of the lower and diagonal entries, and
then the upper evaluations give equality
of the other entries. The resulting
tuple of representatives comes from $Z$
by Theorem~\ref{chart9} at $x$, and is
normalized at $s$. Here the same $Z$
works at all the points by
Proposition~\ref{onecomp9} and the
proof of Lemma~\ref{attach9}. It follows
that the jet kills the kernel of
$\mathcal R\to F$. Indeed its values on
the divided variables agree with those
of the map through $F$, and, as these
are maps into an Artin quotient over
the given point, the translated variables
determine the maps by truncation.

We conclude that $t^{m-1}x(a_r)=0$ in
$D[t]/t^m$, so $x(a_r)=0$. By density
$a_r=0$ in $B$. Thus $a_r$ is in $(W)$
in $(\bar E_m)_{(v)}$, proving that
$r$ is zero there. We have obtained
a surjection
\[
              (F/(W^m))_{(v)}
                      \longrightarrow(\bar E_m)_{(v)} .
\]
It is injective since after completion
it identifies the same representative
variables and $W$ in the two truncated
power series rings, by
Theorem~\ref{chart9} and \eqref{completed09}.
This proves \eqref{localeq09}.
A copied tuple as in the last assertion
defines a map through the completed
source of this surjection by
Theorem~\ref{chart9}. Hence it kills
$J_m$, as claimed.
\end{proof}

The criterion can also be phrased using pairs
of tuples. Given the jet, at any one
index make an auxiliary tuple by copying
that index to all the places above its
representative and doing the same with
one choice for each other representative.
If the agreement modulo $t^{m-1}$ holds,
the new tuple and the original one
agree to that order, and agree exactly
on the chosen index. It is enough to
obtain the primitive rows at that index
of the auxiliary tuple. Vary the choice
of index to obtain all the required rows.
This observation does not assert that
the auxiliary tuple itself satisfies
$J_m$ before the comparison.

\section{A global family smooth at the arithmetic point}\label{globs09}

We now pass from the local coordinates
to the global equations. We keep two
distinct localizations of the global
solution ring. The one at a residual
arc supplies a domain interpolating
the incidence conditions. The one at
a characteristic zero point will give
weight and other local parameters on
this domain.

\subsection{The Jacobian in characteristic zero}

Use the pro-$p$ group $\Gamma_Q$ and
the hypotheses and levels in
\S\ref{jacsect9}. Let $\mathcal O$ be
the integers of a finite extension $D$
of $\Q_p$. Consider an $\mathcal O$-valued
point solution at some level $Q'$ with
global representation $r$ satisfying
\eqref{spanlift9} for some nonzero
$u\in\mathcal O$. At larger levels use
inflation with zero new inertia polynomials.
The following result uses the full
global solution ring. In particular,
when $r$ is obtained by restriction
of a polarized lift, the deformations
on $\Gamma_Q$ here are still unrestricted
by polarization.

\begin{prop}\label{charjac09}
After a finite enlargement of $Q'$,
at this and every further allowed level
$Q$ the following holds. Take a complete
Noetherian local $\mathcal O$-algebra
$L$ with finite residue field, a tuple
$c$ at $p$ of lifts of the identity
over $L$ with determinants trivial on
torsion, and an $\mathcal O$-valued point
$a$ of $L$ giving the local tuple of
the specified solution. Let $U=P/I$
be \eqref{presg9} for $L,c$ and $q$
the $\mathcal O$-valued point of $U$
given by that solution over $a$.
Then for some $d\ge0$
\begin{equation}\label{relpow09}
        \widehat U_q\simeq
                     \widehat L_a[[X_1,\ldots,X_d]]
\end{equation}
over the indicated completed base, with
variables that can be taken among the
increments of the presentation variables.
The enlargement may also be used after
finite extension of $D$.
\end{prop}
\begin{proof}
Enlarge for Theorem~\ref{uniform9} with
coefficient ring $\mathcal O$ and
representation $r$, and for
Corollary~\ref{detinf9}. We explain
why the proof of Theorem~\ref{arjac9}
gives the necessary derivative statement.
In place of its arc map use $q$, and
in place of its image ring use
$\mathcal O$, the image of $q$.
For a $P$-linear map $h:I\to\mathcal O$
via $q$, form \eqref{push9} with this
module and use $\lambda=u^3$. The ring
is again finite over $P$ because the
module is a quotient. The kernel of
the projection to $U$ is square-zero
with matrix conjugation action via $r$.
Use Corollary~\ref{detinf9} to lift the
determinant over $B_1$, and the normalized
matrix lifts, lifted intertwining matrices and adjusted
inertia polynomials of the proof of
Theorem~\ref{arjac9} to form the global
defect and local primitives. Their traces
are zero because the determinants were
fixed. Theorem~\ref{uniform9} applies
to the finitely generated module
$C=\mathcal O$, giving
the correction after multiplication by
$\lambda$. For an enlarged coefficient
ring take it as the module $C$ over
the original $\mathcal O$, still finite.

At the new indices both inertia and
the chart polynomial have the required
values under $q$, namely one and zero.
This is exactly what is needed in the
correction \eqref{tamefix9} with $r$
as the representation. The corrections
over $p$ and at the old indices use
only coboundaries. The resulting section
therefore gives an $L$-derivation
$\Delta:P\to\mathcal O$ with
$\Delta|_I=u^3 h$ as in that proof.

Let $\mathfrak p$ be the kernel of
$P\to\mathcal O$ and take $f_1,\ldots,f_b$
in $I$ giving a basis of
$I_{\mathfrak p}/\mathfrak p I_{\mathfrak p}$
over $D$. They generate $I_{\mathfrak p}$.
Each dual basis functional restricts
to a $P$-linear map from $I$ to $D$.
As in Lemma~\ref{jacreg9}, clear its
denominators on finite generators, apply
the preceding paragraph and divide back
by the clearing scalar and $u^3$. This
gives $L$-derivations to $D$ with identity
value matrix on the $f_i$. They extend
to the localization by the quotient
rule and vanish on $\mathfrak p^2$
there and on the extended point ideal
of $L$.

Before imposing $I$, the completion at
$\mathfrak p$ is a power series ring
over $\widehat L_a$ in the increments
of the presentation variables. Indeed
translate the variables by their values
as in Lemma~\ref{dilnb9}. Truncating
modulo powers of the variables and of
the point ideal of $L$, then inverting
$p$, gives the corresponding truncated
rings over the localized base. The two
sets of powers used together are cofinal
with the powers of the sum, proving
the description on passage to the limit.

The images of the $f_i$ in its relative
cotangent space are independent, by the
derivations and preservation of the
quotient modulo squares under completion
\cite[Lemma~10.97.4]{StCmp09}. Therefore
the matrix of partial derivatives in
the presentation variables has an invertible
minor of size the number of equations.
Replace the corresponding variables by
the $f_i$. This gives a formal automorphism
over $\widehat L_a$. In fact the new
variables have constants in the base
maximal ideal and the linear system in
the replaced variables is invertible
over the residue field. Given the values
of the new variables, one solves for the
old ones successively modulo powers of
the total maximal ideal using this linear
system, with a unique solution at each
step. Exactness of completion on finite
modules \cite[Lemma~10.97.1]{StCmp09}
now identifies $\widehat U_q$ with the
quotient by the new variables corresponding
to the equations. This proves
\eqref{relpow09}.
\end{proof}

\subsection{A choice of the base for the global solution}

Return to the setting of
Corollary~\ref{lastlocal9}. In
Theorem~\ref{arithmeticq9} use the
following data. At the distinguished
positive places choose triangular
representations with diagonal
$\epsilon^{H_j}\operatorname{unr}(z_j)$
satisfying \eqref{allpole9}, using
Lemma~\ref{extpert9}. For instance start
at the diagonal representation with
$z_j=1$ and make the perturbation of
that lemma. Choose copies and duals
according to the prescribed local
identifications in that theorem. Take
the other ordinary places as in the
example after that theorem.

Call the resulting point $Q_0$ and write
$[U^0,o^0]$ for its tuple. At further
levels inflate with zero new polynomials.
The properties of Theorem~\ref{arcsel9}
persist, using the exemption for the
new markings. Enlarge once more by
Proposition~\ref{charjac09} for the
restriction to $\Gamma_Q$. Its span
on the cyclotomic kernel contains
$\pi M_N(\mathcal O)$ by the proof of
Theorem~\ref{arithmeticq9}, since the
image of $\Delta$ lies in that kernel.
Here $\pi$ in the matrix ideal denotes
the original coefficient uniformizer.
Keep this same element as $u$ in
Proposition~\ref{charjac09} under every
later enlargement of coefficients. All required
enlargements are finite and work for all
higher allowed levels. Apply
Theorem~\ref{bothends9} there and choose
a common incident arc for $Q_0,Q_1$.
As before, the coefficient field $D$
can be taken sufficiently large for
these points, the local identifications
and Theorem~\ref{localgo9}. Use the
family $Z$ of that theorem, with
ordinary point $v$ giving $U^0$.

We need a base allowing the ordinary
tuple at the other places to vary.
Write $T^o$ for the complete local
$\mathcal O_D$-algebra parametrizing
triangular lifts of the identity at
$V^o$ in the prescribed orientations,
with characters trivial on torsion.
It is given by the same generator
presentation as \eqref{presg9} for
the local groups, imposing triangularity
and the torsion equations. No division
of the variables by the uniformizer is
needed here.

\begin{lem}\label{ordfactor09}
The completed local ring of $T^o[1/p]$
at $o^0$ is a formal power series ring
over $D$. The component ring $L^o$
obtained as the image in this completion
contains $o^1$ as a point.
\end{lem}
\begin{proof}
Consider finite-dimensional local Artin
$D$-algebras with residue $D$. The
completion represents continuous
triangular tuples over these rings
reducing to $o^0$, with the stated
torsion condition. Here continuity
is with respect to their finite-dimensional
topology. We justify the presentation
at this point. A map on the presentation
variables with the prescribed residues
is given on series by translation and
truncation. It is continuous from the
maximal ideal topology to the
finite-dimensional topology. Indeed
in monomials of degree $a$ only terms
with fewer than the nilpotence index
of the varying increments survive
expansion, and the remaining factors
are in the maximal ideal of the
coefficient integers. The same reasoning
applies to the coefficient uniformizer.
Thus the group equations specialize
by continuity. Conversely a triangular
tuple as specified has pro-$p$ image.
Its residual image is pro-$p$. In
the kernel the filtration by powers
of the Artin maximal ideal has graded
pieces embedding into additive groups
of finite-dimensional $D$-spaces. Compact
subgroups there are pro-$p$ since they
lie in lattices. Hence the tuple factors
through the chosen pro-$p$ quotients
and the generator assignments give
the required maps.

Every such tuple lifts through a
one-dimensional kernel annihilated
by the maximal ideal. The free part of
the maximal abelian pro-$p$ quotient
has a finite basis as in the proof
of Theorem~\ref{trfam9}. Lift each
basis value of each character, using
$p$-adic powers on the original principal
unit and finite binomial sums on its
nilpotent correction. On torsion keep
the trivial value. Lift the triangular
representations by the normalized cochain
induction of Proposition~\ref{slice9},
reversing the coordinates if necessary.
The only requirement for division at
each step is \eqref{noeps9} at $o^0$,
which holds by construction.
This proves formal smoothness with respect to
these Artin algebras, and the argument with
successive lifts of an inverse in the
proof of Lemma~\ref{compstable9} gives
the power series assertion.

The localized ring injects into this
completion, hence is a domain. The
kernel defining $L^o$ is the unique
minimal prime through $o^0$. Indeed it
is contracted from zero in that local
domain. Apply Theorem~\ref{trfam9} with
base $\mathcal O_D$ to $o^0,o^1$, using
the torsion and nonexceptionality checks
of Theorem~\ref{propagate9}. The resulting
domain gives a prime of $T^o$ under
both points and this prime contains the
unique minimal prime at $o^0$. Thus
$o^1$ is a point of $L^o$.
\end{proof}

Put
\[
             L=Z\widehat\otimes_{\mathcal O_D} L^o,
                         \qquad a=(v,o^0).
\]
This is a domain. In fact both factors
remain domains under finite extensions
of coefficient integers. Each injects
into its power series completion at
the rational point, so after extending
coefficients it injects into the ring
of power series over the enlarged field.
This follows by freeness over the
coefficient integers and expansion in
a field basis after inversion of $p$.
Now use Lemma~\ref{prodgeo9}. The
completed local ring at $a$ after
inverting $p$ is the power series ring
in the combined parameters, by the
calculation in Lemma~\ref{dilnb9}.
In particular $W$ is one of its free
parameters, by Theorem~\ref{chart9}.

Use the local tuple $[U,o]$ over $L$
from the two factors. Its determinants
are trivial on torsion. For example,
at any torsion element of order $d$
the determinant $r$ satisfies $r^d=1$
and specializes to one at $a$. Thus
$1+r+\cdots+r^{d-1}$ specializes to $d$,
so is nonzero in the domain and $r=1$.
At the point the assertion follows from
the diagonal characters and the discussion
after Theorem~\ref{trfam9}.

\begin{thm}\label{globalbranch09}
For the chosen arc and this $L$ there
is a domain $B$ over $L$ with a global
solution through $Q_0$ having the three
properties of Theorem~\ref{vers9}. Its
completion in characteristic zero at
the indicated point $b_0$ over $a$ has
the form
\[
              \widehat B_{b_0}
                      = D[[W,X_1,\ldots,X_c]],
\]
where the remaining parameters of $L$
can be included among the $X_i$ and
all the variables can be chosen in $B$,
subtracting their values at $b_0$.

Assume in addition Hypothesis $(\mathrm{DF})$ of \S\ref{localcomp9}.
For the match in Corollary~\ref{lastlocal9} it suffices
that \eqref{seedprop9} hold on this
one domain $B$. Occurrence on a dense
subset of its points suffices.
\end{thm}
\begin{proof}
Apply Theorem~\ref{vers9} using
Theorem~\ref{bothends9}. In the
presentation of Proposition~\ref{charjac09}
the domain constructed in that proof
of Theorem~\ref{vers9} is the quotient
by the kernel of localization at the
chosen residual arc. The localization
is a domain by the proof of
Theorem~\ref{vers9}, so this kernel is
a minimal prime. The point $Q_0$ occurs
on the quotient by incidence, defining
$b_0$. The completion of the presentation
quotient at this characteristic zero point
is a power series ring by
Proposition~\ref{charjac09} and our choice
of $L$. Consequently the local ring is a
domain and its only minimal prime is
zero. Passing to $B$ leaves that local
ring and its completion unchanged. For
the parameters coming from $L^o$ use
the increments of a subset of its finite
presentation variables forming a basis
of the cotangent space. The other
parameters have the asserted form by
Theorem~\ref{chart9} and
Proposition~\ref{charjac09}.

Use Theorem~\ref{closed9} for the density
assertion. For any point $v'$ of $Z$
the pair $(v',o^1)$ defines a point of
$L$ by Lemma~\ref{ordfactor09}, using
a common finite extension of coefficients.
Every solution incident to the chosen
arc with that local tuple occurs on $B$
above the pair. At such a point the
ordinary characters outside the
distinguished places are exactly those
of $o^1$. Hence \eqref{seedprop9} on $B$
verifies the first rule in the proof
of Theorem~\ref{propagate9} for the
family $Z$. The rest of that proof uses
only the other rules and the given
incidences. It applies by
Theorem~\ref{localgo9}. In particular
one does not have to put the actual
framed local tuple of $Q_1$ on $B$.
The passage to isomorphic representations
at the endpoint is the separate application
of Lemma~\ref{framecl9} in that proof.
\end{proof}

\section{A weight criterion for global support}\label{support09}

We give a sufficient condition on the
critical Hecke operators involving only
jets in one variable, on the domain $B$
of Theorem~\ref{globalbranch09}. We require
no choice of a point in the intersection
of infinitely many irreducible components
of the Hecke spectrum.

\subsection{Separation by weight jets}

Let $B$ be a domain quotient of a finite
variable power series ring over
$\mathcal O_D$ with an $\mathcal O_D$-valued
point $b_0$. Suppose its completion
in characteristic zero is
$D[[W,X_1,\ldots,X_c]]$, using elements
of $B$ all zero at $b_0$. Put
\[
        B^0=\operatorname{im}\big(
              B\longrightarrow\widehat B_{b_0}/(W)\big).
\]
This is a domain quotient, with the
same completed local ring at $b_0$ as
$B/(W)$ by Krull intersection and
exactness of completion.

\begin{lem}\label{wgsep09}
In a sufficiently small neighbourhood
of $b_0$ on $B^0$ there is a dense set
of $\mathcal O_D$-valued points $x$ such
that for every $m\ge1$ there is a
unique $\mathcal O_D$-algebra map
\begin{equation}\label{gspec09}
      f_{x,m}:B\longrightarrow D[t]/t^m,\qquad
         W\longmapsto t,\qquad
         X_i\longmapsto x(X_i)
\end{equation}
reducing to $x$.
For each $m$ in any unbounded set of
positive integers one can take any dense
subset of these $x$ and even replace the
indicated maps by arbitrary maps reducing
to the same $x$ and sending $W$ to $t$.
The intersection of all their kernels
in $B$ is zero. This still holds if
the target fields are enlarged.
\end{lem}
\begin{proof}
We can include $W,X_i$ as variables
in the presentation, with defining
relations to the original variables,
since they belong to the maximal ideal.
Use the Jacobian minor from the proof
of Lemma~\ref{smoothball09}, keeping
$W,X_i$ as the free variables. The
minor stays nonzero near $b_0$, since
the derivatives are integral power
series evaluated in the open unit
polydisc. Thus at such an $x$ the
cotangent space of $B[1/p]$ is spanned
by the increments of $W,X_i$. The local
dimension is still $1+c$ by
\eqref{catdim9} applied to the domain
$B$ at the two rational points. Hence
these increments freely generate the
completed local ring as a power series
ring. This proves existence and uniqueness
since any map reducing to $x$ into the
target ring factors through that completion.
The density assertion follows by applying
Lemma~\ref{smoothball09} to $B^0$.

Suppose $0\ne r\in B$. Its image in the
completion at $b_0$ is nonzero, so has
some finite order $a$ in $W$. It belongs
to $W^aB_{\ker b_0}$ by Krull intersection
on the quotient by $W^a$. Thus
\[
            d r=W^a h,\qquad d,h\in B,\quad
                 b_0(d)\ne0,\qquad h\ne0\text{ in } B^0 ,
\]
where the last assertion follows from
the exact order in the completion.

Take any allowed $m>a$ and a point of
its dense subset not killing $h$. At
every indicated map over that point
the right hand side has order $a<m$,
so the image of $r$ is nonzero.
\end{proof}

For the application, points near $b_0$
in this weight zero slice have ordinary
local representations, allowing a
change of basis. We justify passing from
formal coordinates to actual points. Use
the polydisc of
Lemma~\ref{smoothball09} in $B^0$,
taking as parameters the $X_i$ above,
which are free on the completed fibre.
The entries of $U_i(s)$ are convergent
series on a small closed polydisc.
In the equations that strictly lower
entries of $L^{-1}U_i(s)L$ vanish, the
Jacobian in the strictly lower entries
of the lower unitriangular $L$ is the
invertible commutator matrix of
Corollary~\ref{normal9} at the centre.
The contraction argument of
Lemma~\ref{smoothball09} therefore gives
such $L$ analytically near the identity,
shrinking the polydisc once. Its formal
expansion is the unique one of that
corollary, by applying uniqueness modulo
successive powers of the point ideal.

For every $g$, the lower entries of
$L^{-1}U_i(g)L$ and differences of its
diagonal from the specified characters
have zero formal expansions by
Proposition~\ref{slice9}. The series
converge on this same polydisc for all
$g$ since the original entries belong
to $B^0$. Thus all these equalities hold
on it. Along this polydisc we can also
keep \eqref{allpole9} after normalization,
by Lemma~\ref{open09}. Indeed after
an additional dilation of the parameters,
the convergent $L$ and the substituted
presentation variables define the
normalized family over
$\mathcal O_D[[X'_1,\ldots,X'_c]]$,
where $X_i=\varpi^a X'_i$ for large
$a$. All substitutions are local,
$L$ is one modulo the maximal ideal,
and \eqref{dilsmall9} persists. We may
evaluate at $X'_i\in\varpi\mathcal O_D$
arbitrarily close to zero, preserving
density by the proof of
Lemma~\ref{smoothball09}.

\subsection{The equations to be imposed}

Use the universal coefficient ring $U$
of Lemma~\ref{unichar9} and its universal
critical complex of \S\ref{univ9}, now
denoted by $Y$. Use the prescribed
indices of \S\ref{closedsec9}, with
all the required constant indices.
For a finite set $P$ of such indices put
\[
              \mathcal H_P=U[T_i:i\in P].
\]
The indeterminates refer to the signed
operators. At the chosen global level
there is a map
\begin{equation}\label{gdata09}
             d_P:\mathcal H_P\longrightarrow B .
\end{equation}
On $U$ use the weight, the ordinary
characters and the tame data of
Corollary~\ref{seedjets9}. In particular
the distinguished characters are built
from the unramified marks as in
\eqref{startmark9}. The signed variables
map to the corresponding $t_{\nu,i}$
of \eqref{extvalues9}.

For $m\ge1$ put
\[
  \mathfrak h_{m,P}=\bigcap\ker\big(\mathcal H_P\longrightarrow R\big)
  \subset\mathcal H_P,
\]
over maps to local Artin algebras $R$ in
characteristic zero, with $p$ invertible, $W^m=0$, and
a normalized matrix coefficient
\eqref{coeff9} for the specified operators
on $Y\otimes_U R$, with the given values
of $T_i$. Allow the degree to vary in
the finite interval of
Theorem~\ref{critbetti9}. For each $m,P$
one may use any subcollection, for
instance imposing the same degree and
additional conditions on the residual
coefficient. This can only enlarge the
ideal. An empty intersection gives the
unit ideal.

\begin{thm}\label{onlyweight09}
At an endpoint as in Theorem~\ref{globalbranch09}, the following
condition implies \eqref{seedprop9} on $B$ and hence, under
Hypothesis $(\mathrm{DF})$ of \S\ref{localcomp9}, the required
automorphic match. For each finite $P$
and each $m$ in an unbounded set of
positive integers, take a dense subset
of the points of $B^0$ in
Lemma~\ref{wgsep09}. At each such point
require a map $f$ as in that lemma with
\begin{equation}\label{heq09}
                     f d_P(\mathfrak h_{m,P})=0 .
\end{equation}
One may just use the maps
\eqref{gspec09}. The unbounded set
can depend on $P$, and the dense set
on $P,m$. All conditions are at the same
global level, with the same $B$ and
choice of prescribed operators.
\end{thm}

\begin{proof}
Suppose the support assertion of
Theorem~\ref{globalbranch09} fails
at a point $b$ of $B$. By
Proposition~\ref{utest9} applied to
the reductions of $B$, occurrence on
the specialization of $Y$ by $b d_P|_U$
would give occurrence on the critical
complex for this point, using the
operator compatibility of
\S\ref{closedsec9}. Here the coefficient
map is independent of $P$, and the
comparison is for the entire prescribed
index set. By Lemma~\ref{algfree9}
and the mark formula in the proof of
Corollary~\ref{seedjets9}, the specified
full list therefore does not occur on
this specialization of $Y$, in any degree.

Apply Proposition~\ref{spreadprop9}
in each degree $j$ of the fixed interval,
using Theorem~\ref{critbetti9}. The
result is a polynomial $Q_j$ in finitely
many operators, with coefficients in
$U$, killing the corresponding cohomology
after every scalar extension, whose
value on the given character at $b$
is nonzero. Take $P$ to contain the
union of these finite sets of indices.
Use the polynomials with operators
replaced by indeterminates in $\mathcal H_P$,
and put $Q=\prod_j Q_j$. The matrix
coefficient calculation of \S\ref{artcoeff9}
implies that $Q$ belongs to every
$\mathfrak h_{m,P}$. In fact for each
map used in its definition the factor
for the degree of that matrix coefficient
has zero image. The calculation also
works with an ordered word presentation
of $Q_j$ by applying the functional
before commuting the scalar values.

By \eqref{heq09} and
Lemma~\ref{wgsep09} we obtain $d_P(Q)=0$
in $B$, contradicting $b d_P(Q)\ne0$.
This proves the support assertion. Under $(\mathrm{DF})$, Theorem~\ref{globalbranch09}
gives the match.
\end{proof}

In particular one sufficient condition for
\eqref{heq09} would be the construction
of the matrix coefficient on the
particular one-variable jet itself.
The formulation with the ideal allows
other Artin points and membership in the
closed set of equations they define.

\paragraph{A finite criterion with a multiplier.}
In Theorem~\ref{onlyweight09} one can fix a single
finite set $P_*$ before choosing any orders or Artin
points. Indeed apply Theorem~\ref{closed9} to the
critical complex over $B$ for the prescribed full
list. Take $P_*$ to detect occurrence in every
degree. If the full list fails at $b$, the restricted
list fails there in every degree. The comparison
\eqref{ucomp9} intertwines these finitely many
operators, so Proposition~\ref{spreadprop9} gives
the polynomials in the preceding proof using just
$P_*$. In particular their product $Q$ belongs to
$\mathfrak h_{m,P_*}$ for every $m$, independently
of the chosen subcollections. No bound on the
indices in $P_*$ is asserted.

Here is a sufficient condition allowing a loss of
precision. For an unbounded sequence of positive
integers $m$, fix integers $0\le a_m<m$ and $e_m\ge1$
with
\[
                   (m-a_m)/e_m\longrightarrow\infty.
\]
For each $m$ take a dense set as in Lemma~\ref{wgsep09}.
At each of its points let $f:B\to K[t]/(t^m)$ be
an allowed map, with $K$ the target coefficient field.
Suppose there are a commutative ring $C$, an ideal
$J\subset C$ and maps
\[
 \mathcal H_{P_*}\xrightarrow{\ \iota\ } C
         \xrightarrow{\ \xi\ } K[t]/(t^m),
 \qquad \xi\iota=f d_{P_*},\qquad \xi(J)=0 .
\]
They may depend on the point and the order. Require
for each $r\in\mathfrak h_{m,P_*}$ a multiplier $u\in C$
with
\[
       u\,\iota(r)^{e_m}\in J,\qquad
       \operatorname{ord}_t\xi(u)\le a_m ,
\]
where the order of zero in the truncated ring is $m$.
Then the same support conclusion follows.

Indeed if $v=\operatorname{ord}_t f d_{P_*}(r)$,
the product relation gives $a_m+e_m v\ge m$:
below degree $m$ the product of leading coefficients
cannot vanish. Hence reduction to order
$n_m=\lceil(m-a_m)/e_m\rceil$ kills $f d_{P_*}(r)$.
Apply this to the single polynomial $Q$ above.
The reduced maps still have the required centres
and send $W$ to $t$. Pass to a subsequence of
strictly increasing $n_m$ and apply Lemma~\ref{wgsep09}
to $d_{P_*}(Q)$, obtaining the same contradiction.
This step uses membership of $Q$ at the original
orders and requires no compatibility between the
ideals at different orders.

For example, when $e_m=1$ it suffices that
$\iota(\mathfrak h_{m,P_*})$ lie in $J$ after
localization at $\xi^{-1}((t))$. Clearing a denominator
for each element gives $a_m=0$ since its image has
nonzero constant term. Localization at a different
prime alone gives no such conclusion. Even for
$C=K[t]$, $J=(t^m)$ and $\xi$ the reduction map,
the ideal $J$ becomes the unit ideal on inverting
$t$, although $\xi(1)\ne0$. Thus the construction
of compatible maps and control of the denominators
at the specified centres remain essential ingredients.

\paragraph{Contracting equations from an auxiliary ring.}
The preceding criterion can be applied even when the
containment of ideals is known only after adjoining
auxiliary parameters. We give the precise local
hypotheses. Work at one order $m$, with the rings
$C,J$ and map $\iota$ fixed before choosing a point.
Let $\theta:C\to D$ be a ring map, $\mathfrak q$
a prime of $D$, and $\mathfrak p=\theta^{-1}\mathfrak q$.
Assume $C$ is Noetherian. Suppose that
$C_{\mathfrak p}\to D_{\mathfrak q}$ is flat and
that an ideal $H$ of $D$ satisfies
\[
 \theta\iota(\mathfrak h_{m,P_*})\subseteq H D_{\mathfrak q},
       \qquad H D_{\mathfrak q}\subseteq J D_{\mathfrak q},
\]
where the first inclusion uses the map to the
localization. Then a single $u\in C\setminus\mathfrak p$
satisfies
\[
                u\,\iota(\mathfrak h_{m,P_*})\subseteq J.
\]

Indeed put $A=C_{\mathfrak p}$ and $D'=D_{\mathfrak q}$.
If a class in $A/JA$ is nonzero, the cyclic submodule
it generates has the form $A/I$ with $I$ proper.
Flatness embeds $D'/ID'$ in $D'/JD'$, and locality
makes $ID'$ proper. The generator therefore stays
nonzero. This proves the contraction equality
$A\cap JD'=JA$, with intersection understood as
inverse image. Now the ideal generated by
$\iota(\mathfrak h_{m,P_*})$ in $C$ has finitely many
generators. Each belongs to $JA$ after localization.
Multiply their clearing denominators to obtain $u$.
Only the contraction equality for this $J$ is needed.
For example, it also follows if for each $n\ge1$ the
map $A\to A/(JA+\mathfrak p^n A)$ factors through
$D'$. Indeed a class killed in $D'/JD'$ then vanishes
in all these quotients, hence in $A/JA$ by
\cite[Lemma 10.51.4]{Krull9}.

To use the same $u$ on a dense set, suppose there is
a map $\beta:C\to B^0$ with $\ker\beta\subseteq\mathfrak p$.
Suppose also that on a dense set of allowed centres
$x$ there are maps $\xi$ as above killing $J$, with
$\xi\iota=f d_{P_*}$ and reduction $x\beta$.
Then $\beta(u)\ne0$. Discard centres where
$x(\beta(u))=0$. The remainder is dense, since any
element vanishing there has product with $\beta(u)$
vanishing on the original dense set and $B^0$ is a
domain. At every remaining centre $\xi(u)$ is a unit.
This gives the criterion with $a_m=0$ and $e_m=1$.
The argument may be repeated independently at each
order. It does not require a common centre avoiding
infinitely many denominators.

The containment $HD_{\mathfrak q}\subseteq JD_{\mathfrak q}$
cannot be omitted. Nor would injectivity of a local
map suffice for contraction. For example over a field
$k$ map $k[X,Y]_{(X,Y)}$ to $k[Y,Z]_{(Y,Z)}$ by
$X\mapsto YZ$ and $Y\mapsto Y$. Distinct monomials
remain distinct, so this is injective, yet $X$ lies
in the contraction of the extended ideal $(Y)$ and
does not belong to $(Y)$ in the source.

\paragraph{Contraction from relative square-zero lifts.}
The factorization through $D'$ above would impose a
residue field restriction already at order one when
$JA$ is proper. Indeed a factor map $D'\to A/\mathfrak p A$
would be surjective, hence have kernel the maximal ideal
of $D'$. The induced residue field map would invert
the inclusion of residue fields. Here
is an alternative that allows arbitrary residue field
extensions. In the notation of the preceding argument,
suppose $C$ is complete Noetherian local and
\[
 P=C[[X_1,\ldots,X_d]],\qquad D=P/I,\qquad
 \mathfrak a=\operatorname{preimage}_P(\mathfrak q),
 \quad B_1=P/\mathfrak a,\quad K=\operatorname{Frac}(B_1).
\]
Thus $K$ is the residue field of $D'$. For every
$P$-linear $h:I\to B_1$ assume that the projection
\[
 E_h=(P\ltimes K)/\{(a,-h(a)):a\in I\}\longrightarrow D
\]
has a $C$-algebra section whose image lies in some
finitely generated $P$-submodule of $E_h$. The multiplication
is as in \eqref{push9}, using $P\to B_1\to K$.
The graph is an ideal since $I$ acts by zero on $K$.
The kernel of the projection is the square-zero
copy of $K$, with action through $D\to B_1$.

We prove the contraction equality for every $J$.
Subtract the section composed with $P\to D$ from the
structural map $P\to E_h$. The difference is a
$C$-derivation into $K$ by the square-zero identity,
and equals $h$ on $I$. Its values lie in the
intersection of $K$ with the sum of the specified
finite module and $P\cdot1$. This intersection is
finite over $P$ by Noetherianity, hence finite over
$B_1$. Clearing the denominators of its generators
gives a nonzero multiple of the derivation with
values in $B_1$. For this multiple the chain rule
for formal series follows by polynomial truncation:
the image of $(X_1,\ldots,X_d)^n$ lies in
$\mathfrak m_{B_1}^{n-1}$ and $B_1$ is separated.

Choose $F_1,\ldots,F_r\in I$ giving a basis of
$I_{\mathfrak a}/\mathfrak a I_{\mathfrak a}$ over
$K$. They generate $I_{\mathfrak a}$ by the local
generator argument. Restrict the dual basis maps to
$I$ and clear denominators on its finite generating
list. Applying the preceding construction and
dividing back in $K$ gives a right inverse over $K$
to the matrix of partial derivatives of the $F_i$.
Thus some square minor of size $r$ is a unit in
$P_{\mathfrak a}$.

For $n\ge1$ set $T=P_{\mathfrak a}/I_{\mathfrak a}^n$
and $N=I_{\mathfrak a}T$. We construct a $C$-map
$D'\to T$ splitting reduction to $D'$. Start with
the natural map $\rho:P_{\mathfrak a}\to T$.
When $\rho(I_{\mathfrak a})\subseteq N^j$ for $j\ge1$,
choose a vector $v$ in $(N^j)^d$ supported on the
selected columns so that
\[
 \rho\big((\partial F_i/\partial X_k)_{i,k}\big)v
                  =-(\rho(F_i))_i .
\]
The minor stays invertible. Correct $\rho$ on $P$
by first expanding each $F(X+Z)$ as a series in $Z$
over $P$, then applying $\rho$ to its coefficients
and setting $Z=v$. This is a ring map because formal
translation takes place in $C[[X,Z]]$ and only
finitely many $Z$-degrees survive evaluation.
It agrees with $\rho$ modulo $N^j$, so all denominators
outside $\mathfrak a$ remain units. The linear terms
cancel the errors on the $F_i$ and higher terms lie
in $N^{2j}$. Since the $F_i$ generate after localization,
iteration kills $I_{\mathfrak a}$ and gives the
claimed section, also when $r=0$.

Any element of $A=C_{\mathfrak p}$ mapping into
$JD'$ therefore belongs in $P_{\mathfrak a}$ to
$JP_{\mathfrak a}+I_{\mathfrak a}^n$ for every $n$.
By \cite[Lemma 10.51.4]{Krull9} applied modulo
$JP_{\mathfrak a}$ it belongs to $JP_{\mathfrak a}$.
Finally $A\to P_{\mathfrak a}$ is flat by the
coefficientwise argument of Lemma~\ref{jacreg9}
and localization, and local by contraction of primes.
The cyclic module argument above gives membership
in $JA$. Thus the relative sections suffice without
a section of the residue field extension. They still
have to be constructed for the auxiliary presentation.

\paragraph{From a central error to a bounded section.}
We give a sufficient criterion for this last construction.
It matters which coordinates are fixed over $C$.
Suppose $D$ represents a problem over $C$ on complete
Noetherian local $C$-algebras, with local maps and
universal solution over $D$. Fix $h$ as above and write
$E=E_h$. Call a family in $E$ bounded if it lies in
a finite $P$-submodule. For $0\ne b\in B_1$ put
\[
 E(b)=\operatorname{im}(P\to E)+b^{-1}B_1
 \quad\text{inside }E,
\]
where the second summand is in the square-zero kernel.
This is a subring since $P$ acts on the kernel through
$B_1$. It is finite over $P$, maps onto $D$ and has
kernel $b^{-1}B_1$ since $h(I)\subset B_1$.

It is local since invertibility lifts across square-zero
ideals (the inverse of $1+w$ is $1-w$ there).
Its maximal ideal is $\mathfrak m_P E(b)+b^{-1}B_1$,
whose square lies in $\mathfrak m_P E(b)$.
Thus the two adic topologies agree. It is Noetherian
by module finiteness, separated by
\cite[Lemma~10.51.4]{Krull9} and complete since a
Cauchy sequence has a subsequence with successive
differences in $\mathfrak m_P^j E(b)$, which lift to
differences in $\mathfrak m_P^j P^l$ under any fixed
surjection $P^l\to E(b)$. Summing there gives the limit.
Every bounded family lies in one such ring by clearing
the denominators of representatives of finitely many
module generators. Several such rings lie in the one
for the product of their denominators. These inclusions
are continuous by $P$-linearity.

Here are explicit hypotheses on the lifting problem.
Work on a topological group $G$ already divided by the
closed normal subgroup generated by the inertia groups
where ramification is forbidden. Suppose the prescribed
part over $C$ and the universal solution modulo the kernel
admit simultaneous lifts $r(g)$ to a group of units over
$E$, continuous in coordinates in some $E(b)$.
Suppose the kernel of the two projections together
is central and identified by $X$ with the additive
group $K^m$. Only the following elementary form of
this assumption is needed. If the freely changing
coordinates are $e_j$ and multiplication on either
side by $(1,w)$ adds $a_j(r)w_j$ to $e_j(r)$,
where $w\in K^m$ and each $a_j$ is a multiplicative
unit character equal to one on these changes, then
$X(w)=(1,w)$ is central and additive. Indeed the two
products agree and the product of two changes adds
their coordinates. Two lifts differing only in the
$e_j$ by kernel elements differ by the unique change
obtained by dividing these differences by $a_j(r)$,
acting on $K$ via $E\to D\to B_1$. This explains why
the coefficient action in the following calculation
is trivial even when the matrix coordinates vary.

Write $r(g)r(k)=X(c(g,k))r(gk)$. Require each component
of $c$ to be continuous into some fractional module
$b^{-1}B_1$ with its module topology. Associating
the product of three lifts in the two ways gives
\[
 c(g,k)+c(gk,l)=c(k,l)+c(g,kl).
\]
Assume the following scalar assertion for the specified
local subgroups and marked pairs. Every such scalar
cocycle which is a continuous coboundary on the specified
subgroups and symmetric on the specified commuting
pairs is $u(g)+u(k)-u(gk)$ for a continuous $u$ into
some $b^{-1}B_1$. Here local primitives are also required
to be continuous into a fractional module.
To apply this assertion one needs the local primitives
and commutation of the lifted marked pairs. Indeed for
$gk=kg$ comparison of the two products gives precisely
the required symmetry when the lifts commute. Applying
the assertion separately to the $m$ components gives
a vector $u$. Centrality now gives
\[
 x(g)x(k)=X(c(g,k)-u(g)-u(k))r(gk)=x(gk),
 \qquad x(g)=X(-u(g))r(g).
\]
The two projections are unchanged. In the coordinate
law above the corrections are continuous in a common
$E(b)$ by multiplication and the finite denominator
argument, since $b^{-1}B_1\to E(b)$ is $P$-linear.

Suppose at finitely many places the remaining local
condition is an intertwining equation $x(g)J_v=J_v z_v(g)$
with prescribed projections of $J_v,z_v$. Choose a
simultaneous unit lift $J_v$ of the prescribed intertwining matrices,
assuming these lifts exist. Define
$z_v(g)=J_v^{-1}x(g)J_v$ on the local subgroup.
It is a homomorphism, and cancellation in each
projection proves the prescribed identities there.
There is no further choice of a local correction.
For polynomial group operations in coordinates
including inverse coordinates, adjoining the finitely
many intertwining matrix and inverse entries to the bounded families
therefore suffices. Inverse entries for $x$ are
obtained by replacing $g$ by $g^{-1}$.

\paragraph{The marked pairs and the initial lifts.}
We verify the commutation condition for the moving places
of \eqref{deepq9} in $G=\Gamma_Q$. In each finite
$p$-group coordinate of \eqref{ultraeq9} the inertia
image has order dividing $p^d$ for some $d$ independent
of the index $i$. Geometric Frobenius conjugates the
inertia generator to its $q_{a_i}^{-1}$ power, as in
\eqref{localflat9}. Since $q_{a_i}\equiv1\bmod p^d$
eventually, this action becomes trivial in that
coordinate. The coordinates separate points. Thus
$\phi_a$ and $\tau_a$ commute in $\Gamma_Q$, without
any assertion that the original local elements
commute at a fixed finite prime.

Use the divided matrix multiplication $*$ of
\S\ref{shear09}, with any matrix size and a parameter
$t_j$ at each cut. Write $Y$ for the prescribed array
over $C$, assumed multiplicative for $*$, and $e_j$
for the additional coordinates. Assume that the
prescribed inertia array is
\[
 Y(\tau_a)=1+\sum_i\eta_i\big(Y(\phi_a)-1\big)^{*i}
\]
with a finite sum, where the zeroth power is the
identity. This identity must hold in the divided
coordinates before applying $M_t$. We show that
the two elements commute for \emph{all} extra
coordinates. Indeed, for arrays $y,z$ the extra
coordinate of the product of $(y,e)$ and $(z,f)$ is
\[
 \frac{m_j(y*z)-m_j(y)m_j(z)}{t_j}
 +m_j(y)f_j+e_jm_j(z)-t_je_jf_j ,
\]
where $m_j$ is the trailing minor of $M_t$ below
cut $j$. The quotient is formed universally as a
polynomial, since setting $t_j=0$ makes the matrices
block upper triangular across this cut. Take $y,z$
to be polynomials in one array with indeterminate
entries, parameters and polynomial coefficients
over $\Z$. Then $y*z=z*y$ by associativity and
the numerators agree in the two orders. Cancelling
$t_j$ in this polynomial ring proves equality of
the quotients. The remaining terms are symmetric
under interchange of the two elements. Specialization
now proves commutation even if $t_j$ is a zero divisor.
This argument uses only the polynomial multiplication
formulas of \S\ref{shear09}, independently of the
change of flags there.

Suppose the prescribed arrays over $C$
reduce to the arrays of the universal solution over
$D$, all prescribed data are continuous in their
adic topologies and the extra entries are unrestricted
for the initial choice of lifts. The map $P\to D$
has a continuous set section. Choose representatives
of $D/\mathfrak m_D$ in $P$ and, successively, of
$\mathfrak m_D^i/\mathfrak m_D^{i+1}$ in
$\mathfrak m_P^i$, taking zero to zero. Subtract
the chosen representative at each stage and sum the
resulting series in $P$. This lifts the given element and
depends modulo $\mathfrak m_P^i$ only on the given element
modulo $\mathfrak m_D^i$. Use it on the extra entries
of the universal solution, including those of the
intertwining matrices. Together with $Y$ these give lifts in $E(1)$.
For solutions reducing to $(1,0)$ and cut parameters
in the maximal ideal they are units. The array inverse
exists by the geometric series for $*$, and the
equation for a right inverse in each extra entry has
unit coefficient $a_j=m_j(y)-t_je_j$. The left
inverse exists by the same calculation and agrees
with the right inverse. The series converges uniformly
modulo each maximal ideal power, so inversion is
continuous.

The error $r(g)r(k)r(gk)^{-1}$ has identity array
and reduces to the identity in $D$. Its extra
coordinates thus belong to $B_1\subset E(1)$.
The displayed law at the identity array shows
directly that changes by these coordinates are
central, additive by square-zero multiplication,
and act by the factors $a_j$ above. To check
continuity into $B_1$ itself, put $\mathfrak m=\mathfrak m_P$.
The graded ring $\bigoplus_{i\ge0}\mathfrak m^i T^i$
is Noetherian, being generated over $P$ by finitely
many degree-one elements by finite generation of
$\mathfrak m$ and the Hilbert basis theorem.
The graded module with terms $\mathfrak m^i E(1)T^i$
is finite over it, generated in degree zero. Hence
its graded submodule with terms
$(B_1\cap\mathfrak m^i E(1))T^i$ is generated in
degrees at most some $d$. Reading degree $i\ge d$
gives $B_1\cap\mathfrak m^i E(1)\subseteq
\mathfrak m^{i-d}B_1$. This proves the required
continuity. Consequently the initial choice, the
boundedness of the error and the symmetry condition all
follow for these divided coordinates. The scalar
assertion is still needed to correct the product.

\paragraph{Local primitives above $p$.}
For the local condition in the scalar assertion we can
give a uniform denominator. Let $F/\Q_p$ be finite,
$H=G_F$ its absolute Galois group, and pull the
scalar cocycle back along a continuous map $H\to G$.
Assume $p\in\mathfrak m_P$ and $K$ has characteristic
zero. Write $M=b^{-1}B_1$, with the topology transported
from $B_1$, for a fractional module in which the
pullback $c_F$ is continuous. Let $q$ be the order
of the group of $p$-power roots of unity in $F$.
This order is finite. Indeed the polynomial
$\sum_{i=0}^{p-1}(1+X)^{ip^{s-1}}$ for $s\ge1$
has constant term $p$ and reduces modulo $p$ to
$X^{(p-1)p^{s-1}}$. Thus it is Eisenstein and a
primitive $p^s$-th root generates an extension of
$\Q_p$ of degree $(p-1)p^{s-1}$, bounded by
$[F:\Q_p]$ if the root belongs to $F$.

We claim there is a continuous $u_F:H\to(qb)^{-1}B_1$
with $\partial u_F=c_F$, where
$\partial u_F(g,k)=u_F(g)+u_F(k)-u_F(gk)$
is the coboundary for the trivial action. Unlike the finite
quotients used in Lemma~\ref{h2tr9}, the modules
$M_j=M/\mathfrak m_{B_1}^jM$ for $j\ge1$ need
not be finite sets. They have finite length over
$B_1$, by filtering by powers of its finitely
generated maximal ideal, and are killed by $p^j$.

The reduction $c_j$ has finite image by compactness
of $H^2$ (here the Cartesian square) and discreteness.
Its values therefore generate a finite abelian
$p$-group $A_j\subset M_j$. By local duality
\cite[Chapter I, Theorem~2.1 and Corollary~2.3,
pp.~26--28]{MilADT9}, the dual of the second
cohomology of $H$ with these coefficients is
$\operatorname{Hom}(A_j,F^\times)$. Indeed the
action on $A_j$ is trivial, the field has characteristic
zero and the invariant multiplicative dual is finite,
so completion leaves it unchanged. Every such map
takes values in the group of order $q$. Thus $q c_j$
is a coboundary already with values in $A_j$.

Let $S_j$ be the nonempty set of continuous primitives
of $q c_j$ in $M_j$. Differences of primitives form
the $B_1$-module $L_j=\operatorname{Hom}_{\rm cont}(H,M_j)$
of additive homomorphisms. It has finite length.
Indeed $\operatorname{Hom}_{\rm cont}(H,\mathbf F_p)$
is finite by the degree-one assertion of the same
duality theorem. Choose finitely many elements of $H$
whose evaluations detect every nonzero such map.
They also detect every nonzero member of $L_j$.
Its image is a nonzero finite abelian $p$-group by
compactness, so composition with a surjection of
that image onto $\mathbf F_p$ proves the assertion.
Hence evaluation embeds $L_j$ in a finite product
of copies of $M_j$.

At fixed $j$ the images of $S_k$ for $k\ge j$
are nested nonempty translates of submodules of
$L_j$ inside $S_j$. They stabilize since the
submodules do, and nested translates of the same
submodule agree. Reduction maps the stable image
at $j+1$ onto that at $j$, by taking $k$ large
enough for both. Choose compatible primitives
successively in these images. Since $M$ is complete
and separated (it is isomorphic to the quotient
$P/\mathfrak a$, with completeness by lifting
successive differences as above and separatedness
by \cite[Lemma~10.51.4]{Krull9}), their pointwise
limit is continuous and has coboundary $q c_F$.
Division by $q$ in $K$ gives the claimed primitive
with the indicated topology. Thus only one additional
denominator is needed at each of finitely many such
places. This proves the local condition on the full
decomposition group. It does not imply that the
primitive factors through an arbitrary quotient
or that the global scalar assertion holds.

\paragraph{The scalar assertion after a finite enlargement.}
In the setting of \S\ref{moving9} the global step
can now be proved directly on the pro-$p$ groups.
Keep $p$ odd, $\mu_p\subset E$, $p\in\mathfrak m_P$
and $\operatorname{char} K=0$. There is a finite
set $Q_*$ of moving places as in \eqref{deepq9}
such that for every finite $Q\supseteq Q_*$ of
such places the following holds on $\Gamma_Q$.
Take a continuous scalar two-cocycle $c$ with
trivial action and values in a fractional module
as above. Suppose
\[
              c(\tau_a,\phi_a)=c(\phi_a,\tau_a)
                       \qquad(a\in Q).
\]
At each $v\mid p$ prescribe any bounded continuous
primitive $b_v$ of its pullback to $G_{E_v}$,
available by the preceding argument. There exists
a bounded continuous $z$ with $\partial z=c$
and with pullback \emph{equal} to $b_v$ at
every $v\mid p$. No primitive is prescribed at
a moving place. All local restrictions here are
pullbacks, so no injectivity of local maps is used.

Write $\Gamma_0=\Gamma_{\varnothing}$ and
$H_0=\ker(\epsilon:\Gamma_0\to\Z_p^\times)$.
For each continuous additive character of
$\Gamma_0$ into $\mathbf F_p$ nonzero on $H_0$,
choose one element of $H_0$ it detects.
There are only finitely many characters by
Lemma~\ref{fintest9} and \eqref{genGamma9}.
Realize the chosen elements by Frobenii of
$Q_*$ using Lemma~\ref{fresh9}. The same argument
works for restricted choices of places whenever
these finitely many detections are possible.

Choose $\sigma\in\Gamma_0$ such that
$\lambda=\epsilon(\sigma)-1$ has least finite
$p$-adic valuation $e$. Such values exist since the
cyclotomic image is infinite by the unbounded
degrees of the cyclotomic extensions and finiteness
of $[E:\Q]$. It lies in $1+p\Z_p$. The powers
of $\epsilon(\sigma)$ are dense in $1+p^e\Z_p$.
Indeed the binomial expansion gives
$v_p((1+x)^p-1)=v_p(x)+1$ for $v_p(x)\ge1$
since $p$ is odd. Thus modulo $p^{e+j}$ the
powers have order $p^j$, the size of the indicated
quotient. In particular $H_0$ and $\sigma$
topologically generate $\Gamma_0$.

Let $A$ be any finite abelian $p$-group with
trivial action. Apply Lemma~\ref{obstr9} with
all moving indices new, $D_a=A$ and multiplier
$\lambda$ acting by its residue modulo the exponent.
For the dual condition let $Y$ be a cocycle in $A^*$.
The action is scalar by $\epsilon$, and the conditions
say $Y(\tau_a)=Y(\phi_a)=0$ for all $a$.
Since inertia acts trivially, $Y$ vanishes on
the closed normal subgroup generated by the
moving inertia. Indeed its value on a conjugate
of such a generator is the conjugating scalar
times its value there. Thus $Y$ descends to
$\Gamma_0$ by Lemma~\ref{fintest9}. Put
\[
       W(g)=\lambda Y(g)-(\epsilon(g)-1)Y(\sigma).
\]
This cocycle vanishes at $\sigma$ and at the
chosen Frobenii. If the additive subgroup generated
by its values were nonzero, it would admit a
surjection onto $\mathbf F_p$. Composition gives
a nonzero continuous additive character since
$\epsilon\equiv1\bmod p$. It kills the chosen
Frobenii and therefore $H_0$, and also kills
$\sigma$, a contradiction. Thus $\lambda Y$
is a coboundary. This verifies the dual hypothesis
with one multiplier independent of $Q$ and $A$.

To use the lemma at a moving index, a symmetric
value on the marked pair suffices for a finite
coefficient primitive on $\Z_p^2$. Normalize $c$
by subtracting the coboundary of its constant
value at $(1,1)$ and adjust all prescribed
primitives by the same constant. The extension
of $\Z_p^2$ by $A$ with law
$(a,g)(b,h)=(a+b+c(g,h),gh)$ for the pulled
back cocycle is pro-$p$. Indeed the cocycle
factors through a finite $p$-quotient by compactness,
and the extension is the inverse limit of the
finite $p$-group extensions at finer quotients.
The two generators lift with first coordinate zero
to commuting elements by symmetry. Taking their
$p$-adic powers gives a continuous homomorphic
section, since powers are compatible in all finite
quotients. The negative of its first coordinate
is a primitive. Undo the normalization.
Lemma~\ref{obstr9} now gives a primitive of
$\lambda c$ restricting to $\lambda b_v$ at
$p$, since local one-coboundaries there are zero
and \eqref{locnew9} allows every local cocycle at
the moving places.

Finally take one $M=b^{-1}B_1$ containing the
global and prescribed local data continuously.
In $M_j$ as above their reduced images together
generate a finite $p$-group by compactness and
bounded exponent. Apply the finite argument to
this group. The sets of solutions in $M_j$ with
the prescribed restrictions are nonempty affine
sets whose difference modules embed by evaluation
in a fixed finite product of copies of $M_j$,
using topological generators of $\Gamma_Q$.
They are $B_1$-modules because the action is
trivial. Thus the stable image argument above
gives a continuous solution in $M$ for $\lambda c$
with the scaled prescriptions. The natural map
$\Z_p\to B_1$ exists by completeness and is
injective since $B_1$ has characteristic zero
and every nonzero $p$-adic integer is a power
of $p$ times a unit. Division by $\lambda$ gives
the result in $(\lambda b)^{-1}B_1$. This proof
uses the finite duality calculation on $\Gamma_Q$
itself. It makes no claim that an arbitrary
primitive on a larger group descends.

\paragraph{Local torsion equations.}
There is one further class of local equations that
follows automatically. Suppose $p$ is prime,
$p\in\mathfrak m_P$ and $K$ has characteristic zero.
Let $H$ be a profinite local decomposition group,
acting here through its map to $G$. Write $T_p(H)$
for the preimage of the torsion subgroup of its
maximal abelian pro-$p$ quotient. Concretely, $g$
lies in $T_p(H)$ if and only if there is a single
$m>0$ such that every continuous homomorphism from
$H$ to a finite abelian $p$-group kills $g^m$.
Indeed the quotient is obtained by dividing by the
intersection of the kernels of all these maps.
Equivalently one intersects the open subgroups
containing all commutators and all $p^k$-th powers
for some $k$ depending on the subgroup. Such
subgroups are normal with finite abelian quotient
by compactness, and the power condition makes the
quotient a $p$-group.

Let $\chi:H\to E(b)^\times$ be continuous for the
maximal ideal topology. For $g\in T_p(H)$ we claim
\[
             \chi(g)=1\text{ in }D
             \quad\Longrightarrow\quad
             \chi(g)=1\text{ in }E(b).
\]
Put $\mathfrak n=\mathfrak m_{E(b)}$. The residual
image of $\chi$ has finite order $N$ by compactness
and discreteness, even for an infinite residue field.
Thus $\chi^N$ takes values in $1+\mathfrak n$.
For $j\ge1$, raising to the $p$-th power sends
$1+\mathfrak n^j$ into $1+\mathfrak n^{j+1}$,
since the linear term is divisible by $p$ and all
higher terms belong to $\mathfrak n^{2j}$.
Consequently the image of $\chi^N$ modulo
$\mathfrak n^k$ is finite by compactness and has
exponent dividing $p^{k-1}$ for every $k\ge1$.
The same $m$ therefore gives
$\chi(g)^{Nm}=1$ modulo every $\mathfrak n^k$,
hence in $E(b)$ by separatedness. Write
$\chi(g)=1+w$ with $w\in b^{-1}B_1\subset K$
using reduction to $D$. Squaring the kernel gives
zero, so $Nm\,w=0$. Characteristic zero of $K$
now gives $w=0$. This last step requires no
invertibility of $p$ in $E(b)$.

Apply this argument to the determinant of any
continuous matrix representation obtained from
$z_v$ and to each continuous character $a_j\circ z_v$,
pulling back to the original decomposition group.
If the universal solution in $D$ has value one
on $T_p(H)$ for these characters, so do the lifts.
The argument concerns characters only. For example,
in characteristic $p$ the generator of a cyclic group
of order $p$ may map to $1+\epsilon$ in
$\mathbf F_p[\epsilon]/(\epsilon^2)$ despite reducing
to one, so the final cancellation cannot be omitted.

If the preceding data and torsion conditions exhaust
the equations, with any remaining conditions checked
on the fixed projections, they give
a solution over one $E(b)$. Indeed the polynomial
equalities descend by injectivity, continuity holds
there as above and maximal ideal conditions follow
by reduction to $D$. Representability gives a local
$C$-map $D\to E(b)$ whose reduction is the identity
by uniqueness for the universal solution. Composition
with the inclusion in $E$ is the required bounded
section.

For this application the scalar argument requires
$Q\supseteq Q_*$ and the stated moving place conditions.
\paragraph{The relative presentation for forgetting the extra coordinates.}
We make explicit one map to which the contraction
argument now applies. Work over the unpolarized
group $\Gamma_Q$ in the scalar assertion, with
$Q\supseteq Q_*$. Let $C$ be a complete Noetherian
local ring with finite residue field of characteristic
$p$. Fix over $C$ the cut parameters in the maximal
ideal, a continuous array representation $Y$ of
$\Gamma_Q$ reducing to the identity and the indicated
tame polynomial charts on its arrays, with their
coefficients. At each $v\mid p$ fix an invertible
intertwining matrix array $J_v^0$ reducing to the identity and a
local array representation $Y_v$ satisfying
\[
          Y(g)*J_v^0=J_v^0*Y_v(g)
                    \qquad(g\in G_{E_v}),
\]
using the local map on the left. Local continuous
characters trivial on $T_p(G_{E_v})$ and an additional
scalar parameter may also be specified over $C$.
They are kept unchanged. There is no equation
identifying these characters with the additional
coordinates below.

Consider the following problem over complete
Noetherian local $C$-algebras with finite residue
field and local structure map. Lift $Y$ and the
intertwining matrices to the extended group, retaining all arrays
and requiring reduction to the identity. Require a
continuous global homomorphism $x$ and continuous
local homomorphisms $z_v$ with
$x(g)J_v=J_v z_v(g)$. Impose on $z_v$ the torsion
equations for the determinant and all $a_j$ above.
No polynomial equation is placed on the extra
coordinates at a moving place. In particular we
do not prescribe the extra coordinates of $z_v$.
The map to the fixed data forgets the extra
coordinates, rather than requiring the arrays
with zero extra coordinates to multiply in the
extended group.

This problem has a relative presentation $D=P/I$
as above. If $\mathfrak q$ is any prime of $D$
not containing $p$ and $\mathfrak p$ its inverse
image in $C$, then for every ideal $J$ of $C$
\[
       (JD_{\mathfrak q})\cap C_{\mathfrak p}
                 = JC_{\mathfrak p},
\]
where intersection denotes inverse image.

\begin{proof}
Choose finitely many topological generators of
$\Gamma_Q$ by Lemma~\ref{fintest9} and
\eqref{genGamma9}. Adjoin to $C$ formal variables
for each extra entry on those generators and
on the finitely many intertwining matrices, obtaining $P$.
Use the prescribed arrays with these variables.
The group over $P$ reducing to the identity is
pro-$p$. Indeed modulo each maximal ideal power
the coordinates range over finite sets, and the
kernel in passing from precision $i+1$ to $i$,
$i\ge1$, has additive law on the increments.
This follows by expanding the polynomial law at
the identity, since the two linear terms are the
identity maps and all mixed terms vanish. Thus
these kernels are elementary abelian $p$-groups.
Completeness gives the inverse limit description.

Consequently the generator assignments give a
continuous homomorphism on the free pro-$p$ group
on these generators. Its array projection agrees
everywhere with the pullback of $Y$ by continuity.
Take the ideal generated by the extra entries
on the kernel of the free presentation. Modulo
this ideal the map factors continuously through
$\Gamma_Q$, since a surjection of profinite
groups is a quotient map. The ideal is closed
by \cite[Lemma~10.51.4]{Krull9} applied to the
quotient. Define $z_v$ there by conjugating the
restriction by $J_v^{-1}$ on the left and $J_v$
on the right. Its array is $Y_v$ by the displayed
intertwining equation. Add the equations setting the
determinant and $a_j$ equal to one on each indicated
torsion preimage, taking the inverse image of the
resulting ideal in $P$ for $I$. All equations vanish
in the residue field. The ring is Noetherian, so
even these families generate a finitely generated
ideal. Assignments to the variables in the maximal
ideal of any target extend uniquely by completeness.
The relations just imposed are necessary and
sufficient, since a continuous homomorphism is
determined by the generators and the local intertwining matrix
equations determine $z_v$ uniquely. This proves
representability. Unramifiedness is built into
$\Gamma_Q$ and the tame equations hold already
on the fixed arrays.

Now take any $h:I\to B_1$ as in the square-zero
construction. The field $K$ has characteristic
zero since $p\notin\mathfrak q$ and all integers
prime to $p$ are units. Each $E(b)$ has the same
finite residue field as $D$. Use the structural
map $C\to P\to E(1)$ on all fixed data. It reduces
to the given map to $D$. The continuous initial
lifts constructed above therefore apply to the
universal solution over $D$. The scalar assertion
corrects their central error without changing
either the arrays or the reduction to $D$.
After increasing the common denominator, conjugation
by the lifted intertwining matrices gives the required local maps
over $E(b)$. Their reductions are the universal
local maps by uniqueness, so the torsion argument
applies to each determinant and $a_j$. Thus the
solution gives a $C$-algebra map $D\to E(b)$
reducing to the identity. Its image in $E_h$
is bounded since $E(b)$ is finite over $P$.
The relative square-zero argument proves the
claimed contraction.
\end{proof}

This calculation also applies when $C$ itself
carries universal array data. It does not check
an additional equation on the lifted entries,
such as a prescribed local lift or a polarization
relation. We now verify the second localized
containment for a particular family of block conditions.

\paragraph{Contraction of block equations.}
Retain the preceding presentation $\theta:C\to D$,
including the local characters $\delta_{v,i}$
trivial on $T_p(G_{E_v})$. Number the rows from
$1$ to $N$. At each distinguished place above $p$
select a consecutive block $B_v=\{b+1,\ldots,b+r\}$
with $0\le b$, $1\le r$ and $b+r\le N$.
At the other places above $p$ set $B_v=\varnothing$.
Choose upper or lower orientation at each place.
For every $g\in G_{E_v}$ put $y=Y_v(g)$.
In $C$ impose the equations
\[
 \begin{aligned}
 y_{ik}&=0 &&\text{if $i$ or $k$ is outside $B_v$ and
 the entry is on the forbidden side},\\
 y_{ii}&=\delta_{v,i}(g) &&\text{if }i\notin B_v .
 \end{aligned}
\]
The forbidden side is strictly below the diagonal
in upper orientation and strictly above it in lower
orientation. Include also an arbitrary ideal of
equations at order $m$ evaluated on the distinguished
blocks. Here the block data consist of the scalar
parameter, the corresponding characters and the
matrices
\[
 M_{t'}(y_{B_v,B_v})\quad\text{or}\quad
 M_{t'}((y_{B_v,B_v})^{\mathsf t})^{\mathsf t},
 \qquad t'=(t_{b+1},\ldots,t_{b+r-1}),
\]
in upper and lower orientation respectively. Write
$J$ for the ideal generated by all these equations.
The block data are evaluated identically over $D$
by applying $\theta$, since selection of entries,
weighting and transposition commute with base change
and the local arrays are unchanged. This also holds
for convergent formal substitutions by continuity.

Let $H$ in $D$ impose those same equations and,
writing $z_v(g)=(y,e)$ after base change, also impose
\[
 e_j=0\qquad
 (g\in T_p(G_{E_v}),\quad \{j,j+1\}\not\subseteq B_v).
\]
Let $T$ be the product, without repetitions, of
the $t_j$ for which this last condition on the cut
occurs at some $v$, with empty product one. Then
\[
             JD\subseteq H,\qquad \theta(T)H\subseteq JD .
\]
Indeed work in $D/JD$, allowing nilpotents. Fix
one of the indicated elements $g$ and cuts $j$.
The matrix $M_t(y)$ has the same forced zeros as
$y$ and diagonal entries one outside the block.
The determinant of $M_t(y)$ and the character
$a_j$ are both one by the torsion equations in $D$.
Since the block is consecutive, either the entire
suffix after $j$ or the entire prefix through $j$
is outside the block. In the first case the trailing
minor $m_j(y)$ is one by triangularity. In the
second case the leading principal block is triangular
with determinant one. Across the cut one whole
off-diagonal rectangle vanishes, so expanding the
determinant gives $1=1\cdot m_j(y)$ in either
orientation. Thus
\[
                    t_j e_j=m_j(y)-a_j=0 .
\]
This proves the two inclusions generator by generator.
In particular no division is made in $D/JD$.

For $\mathfrak q$ avoiding $p$ and $\theta(T)$
we obtain $HD_{\mathfrak q}=JD_{\mathfrak q}$
and hence
\[
 \{c\in C:\theta(c)\in HD_{\mathfrak q}\}
      =\{c\in C:c\in JC_{\mathfrak p}\}.
\]
The equality uses the preceding contraction result.
A single element of $C\setminus\mathfrak p$ takes
the entire left ideal into $J$ by clearing denominators
on a finite generating set. Thus in this case it
remains to find the comparison prime and prove
$\theta\iota(\mathfrak h_{m,P_*})\subseteq HD_{\mathfrak q}$.
The argument does not give that inclusion from the
block equations alone.

\paragraph{Which Hecke ideal contracts.}
There are two steps in the first inclusion. One
changes the prime at which the block equations are
localized. The other compares equations obtained
from automorphic coefficients with equations on
the Galois data. We give the algebra of the first
step and specify the comparison required in the second.

Write $H_m$ for $H$ at order $m$ and let $H_0=D$.
For a prime $\mathfrak r$ of $D$ put
\[
     S_{\mathfrak r}(H_m)
       =\{x\in D:\text{some }s\notin\mathfrak r
                                      \text{ has }sx\in H_m\}.
\]
Suppose $\mathfrak l\subseteq\mathfrak q$ are primes,
$S_{\mathfrak q}(H_1)=\mathfrak l$ and
$R=D_{\mathfrak q}$. Write $L_m=H_mR$. Suppose
the ideals decrease and, for a weight parameter $W$,
\[
        (L_{m+1}:W)=L_m,\qquad L_1=WR+L_m
                                      \quad(m\ge1),
        \qquad W\in L_1 .
\]
Then for every $m\ge1$
\[
           S_{\mathfrak l}(H_m)=S_{\mathfrak q}(H_m).
\]
Indeed $L_1=\mathfrak lR$ is prime. Multiplication
by every $s\in D\setminus\mathfrak l$ is injective
on $R/L_1$. Suppose it is injective on $R/L_m$
and $sx\in L_{m+1}$. Then $x\in L_1$, so
$x=Wy$ modulo $L_{m+1}$. Consequently $sy\in L_m$
and then $y\in L_m$, proving $x\in L_{m+1}$.
This gives the inclusion from left to right by
cancelling the denominator in $R$. The reverse
inclusion follows from the order of the primes.

One sufficient way to check the displayed conditions
is as follows. Quotient $R$ by the fixed block
triangular equations and the defining equations
of the block space, obtaining $R'$. Suppose
$R'$ is flat over the localized block ring $A$,
the weight maps to $W$, and $L_m$ is the inverse
image of $V_m R'$ for a decreasing system of ideals
in $A$ with $V_0=A$, $W\in V_1$,
$V_1=WA+V_m$ and $(V_{m+1}:W)=V_m$ for $m\ge1$.
The sum identity passes to $R'$ and back since
all $L_m$ contain the kernel. The colon identity
follows by tensoring the injections
$A/V_m\xrightarrow{W} A/V_{m+1}$ with $R'$.
This flatness is for the map from the block ring.
Contraction for the map forgetting extra coordinates
does not establish it.

Now define the ideal of equations on the Galois
data for the finitely many prescribed operators by
\[
     \mathfrak g_{m,P_*}
       =(\theta\iota)^{-1}S_{\mathfrak l}(H_m)
                    \subseteq\mathcal H_{P_*}.
\]
The data map here must use the same normalization
as $\iota$. The weight, local characters and tame
coefficients are unchanged on forgetting the extra
coordinates. So are the coefficients of the
characteristic polynomial of $M_t(Y(\phi))-1$
at a fixed marking, since this matrix uses only
the array. Passing to the polynomial for
$M_t(Y(\phi))$ amounts to replacing the variable
$X$ by $X-1$. Any signs and scalar factors in the
chosen operators must still be included on both
sides.

Under the prime comparison just proved, the first
localized inclusion is equivalent to
\[
                    \mathfrak h_{m,P_*}
                              \subseteq\mathfrak g_{m,P_*}.
\]
Indeed the latter ideal is the kernel of the map to
$D_{\mathfrak l}/H_mD_{\mathfrak l}$, and this kernel
is unchanged on replacing $\mathfrak l$ by
$\mathfrak q$. In particular the first inclusion
is automatic for the ideal defined by contraction
from the Galois data themselves. For the intersection
of automorphic kernels used in Theorem~\ref{onlyweight09}
one needs the displayed comparison.

To see precisely what a single sufficient coefficient map
would be, suppose $p\notin\mathfrak q$. In the
local ring $D_{\mathfrak l}/H_mD_{\mathfrak l}$
the maximal ideal is generated by $W$ and
$W^m=0$, by the sum and colon identities after
further localization. Thus this ring is Artinian
by its filtration with cyclic residue space quotients,
and has characteristic zero since $p$ and the integers
prime to $p$ are units. A normalized coefficient
\eqref{coeff9} over this ring for the indicated data
in an allowed degree gives the desired comparison
for the full intersection, or for a subcollection
containing this map. Indeed each element of the
intersection must vanish under this particular map.
A coefficient only over its residue field does not
suffice for this deduction at higher orders.
For example, the map $k[X]\to k[W]/(W^2)$ sending
$X$ to $W$ kills $X$ after reduction but not before.
The construction of the coefficient map or an independent
proof of the ideal comparison remains necessary.

\paragraph{Using a family of coefficients instead of one coefficient map.}
We show how the all-orders inclusion
\eqref{aall09} of Theorem~\ref{aladder09} below
gives this comparison under its family hypotheses.
The support conclusion is not used to produce
the family.

Fix the interval $X$ and one level $S$ at which
\eqref{aall09} holds for every order. Let
$\alpha:\mathcal H_{P_*}\to\mathcal T_{S,r}$
be the parameter substitution on the finitely many prescribed operators.
Use the given map on $U$. For a prescribed unramified place
with matrix $M$ of size $r$, suppose the parameter
polynomial is $Q(Z)=\det(Z1_r-(M-1_r))$.
Then
\[
        X_0^r Q(X_0^{-1}-1)
                 =\det(1_r-X_0 M).
\]
Indeed $Q(Z-1)=\det(Z1_r-M)$, and multiplying
each row by $X_0$ gives the formula as a polynomial
identity. Thus $\alpha$ uses the coefficient of
$X_0^i$ on the left for the signed operator,
with no further sign. For an unsigned elementary
symmetric parameter the factor $(-1)^i$ is needed,
as in \eqref{extvalues9}.

Suppose $I_{X,m}(S)$ is an intersection of kernels
of parameter maps $\gamma$ to local Artin rings
with $p$ invertible and $W^m=0$. Suppose each
specialization, restricted along $\alpha$, uses
the same critical complex and prescribed operators up
to an intertwining identification. It suffices
that in an allowed degree there be a cycle $v$
and a functional $\ell$ killing boundaries with
$\ell(v)=1$, for which the coefficient
$L(A)=\ell(Av)$ on the operator algebra satisfies
\[
      L(A T_i)=(\gamma\alpha)(T_i)L(A)
\]
for every product $A$, including the identity.
If an opposite multiplication convention is used,
the corresponding left identity suffices instead.
Indeed evaluation from the last letter, or from
the first in the opposite convention, gives the
product of the proposed eigenvalues on every word.
This proves \eqref{coeff9}. Any simultaneous
ordinary coefficient after residue reduction,
fixed residual kernel or Noetherian image condition
only restricts the class of maps. Consequently, for
the full intersection defining $\mathfrak h_{m,P_*}$,
\[
      \mathfrak h_{m,P_*}\subseteq
      \bigcap_\gamma\ker(\gamma\alpha)
         =\alpha^{-1} I_{X,m}(S).
\]
For a chosen subcollection the same argument needs
it to include all these restricted maps.

Finally suppose the parameter evaluation $f_X$
of \eqref{aall09} agrees with $\theta\iota$ on
the finitely many prescribed operators in the following precise sense.
There is a map
\[
 R_X^+(S)/G_{X,m}(S;V)\longrightarrow
                 D_{\mathfrak l}/H_mD_{\mathfrak l}
\]
taking the class of $f_X\alpha(r')$ to the class
of $\theta\iota(r')$ for every $r'\in\mathcal H_{P_*}$.
For instance, by \eqref{gcompr09} it suffices to
have a map before quotienting from $R_X^+(S)$
into $D_{\mathfrak l}$ with inverse image of the
maximal ideal equal to the ordinary prime, carrying
$V_m$ into $H_mD_{\mathfrak l}$ and respecting the
prescribed operators. It extends to the localization at that prime
because the other elements map to units, and hence
kills $G_{X,m}(S;V)$ after reduction.
Applying \eqref{aall09} to the preceding inclusion
now gives $\mathfrak h_{m,P_*}\subseteq\mathfrak g_{m,P_*}$.

The order of quantifiers is important. In the proof
of Theorem~\ref{aladder09}, for a fixed eligible $S$
one may choose a different higher level at each order.
The contraction formula \eqref{alev09} and cancellation
outside the ordinary prime bring the inclusion back
to $S$. Taking an intersection of infinitely many
sets of eligible levels would not justify this step.
The argument above leaves the verification of
conditions \ref{afam09}--\ref{areach09} for the
automorphic maps and the compatibility of the
presentations as separate requirements.

\paragraph{The weight filtration of a coefficient family.}
Here is a criterion for the ideal identities
\eqref{ijets09} in condition \ref{afam09}. Suppress
the interval and level and write $\mathcal T$ for
the parameter ring. Fix a prime $J$ avoiding $p$,
with $W\in J$. At order $m\ge1$ take an intersection
$I_m$ of kernels of admissible coefficient maps
$\gamma:\mathcal T\to R$ with inverse image of the
maximal ideal equal to $J$ and $\gamma(W)^m=0$.
The targets are local Artin rings. Each map extends
to $\mathcal T_J$ because denominators go to units.
Thus $I_m$ is contracted from $\mathcal T_J$,
even for an infinite intersection. Put
\[
       K_0=\bigcap_{m\ge1} I_m,\qquad
       A=(\mathcal T/K_0)_{J/K_0},\qquad
       \mathfrak n=JA .
\]
Assume at least one map exists, so $K_0\subseteq J$.
Suppose $\mathcal T/K_0$ is Noetherian and
\[
       \mathfrak n=W A+\mathfrak n^2 .
\]
Suppose also that at every order $m$ some admissible
map has $\gamma(W)^{m-1}\ne0$. Then
\[
             I_m=\ker(\mathcal T\to A/W^m A),
\]
and all the identities \eqref{ijets09} hold.

Indeed $\mathfrak n=WA$ by the local generator
argument applied to $\mathfrak n/WA$.
Every map at order $m$ factors through $A/W^mA$.
Every nonzero element of this quotient is a unit
times $W^j$ for some $0\le j<m$, by successive
division by $W$ until the coefficient is a unit.
The specified map at order $m$ kills no such
element, since vanishing of any earlier power
would kill $W^{m-1}$. This proves the kernel
formula. In particular $I_1=J$ and
$J\mathcal T_J=(W)+I_m\mathcal T_J$. The ideals
decrease and contain $W^m$ at order $m$.
If $x\notin I_m$, its class modulo $W^{m+1}$
is a unit times $W^j$ with $j<m$. Multiplying
by $W$ leaves it nonzero by the order $m+1$
criterion. This proves $(I_{m+1}:W)=I_m$ including
the reverse implication by the kernel formula.
The finite order quotients are Noetherian as
quotients of $\mathcal T/K_0$.

We give a second proof under a different set of
hypotheses which explains the role of an ordinary
eigenline. Suppose there is a map
$\rho:\mathcal T\to B'$ to a Noetherian domain,
$w=\rho(W)$ a nonzero prime element, with
$\rho^{-1}(wB')=J$. Assume $\rho(\mathcal T)$
is Noetherian and the residue field of $B'_{(w)}$
is generated as a field by the image of $\mathcal T/J$.
Require the following two facts.
\begin{enumerate}
\item There is a critical coefficient over $B'$
with the prescribed parameter values and an ordinary
coefficient over $B'/wB'$ with the reduced operator
values. The parameter relations hold over $B'$,
and the coefficient data specialize to admissible
data over $B'_{(w)}/w^m B'_{(w)}$ for each $m$.
\item Every admissible parameter map at the specified
centre factors through $\rho$. It suffices to prove
this for maps with a specified residual ordinary
coefficient if that coefficient is unique after
each residue field extension and is the specialization
of the displayed ordinary one.
\end{enumerate}
In the second condition uniqueness concerns the
operator values, not the choice of a cycle and a
functional. Indeed the residue map of any such point
extends from $\mathcal T/J$ to its fraction field,
which is the residue field of $B'_{(w)}$ by hypothesis.
Thus both residual coefficients can be compared over
the same field. Uniqueness alone does not give the
asserted factorization.

Under these assumptions
\[
                  I_m=\rho^{-1}(w^m B').
\]
For the inclusion from left to right use the first
condition. The localized truncation is Artinian by
its filtration by powers of $w$, and the image of
$\mathcal T$ in it is Noetherian since it is a
quotient of $\rho(\mathcal T)$. Its centre is $J$.
Divisibility by $w^m$ after localization implies
divisibility before localization by primality of
$w$ and successive cancellation in the domain.
The reverse inclusion uses the second condition
and $\gamma(W)^m=0$. In fact factorization only
through $B'_{(w)}$ would equally suffice.

The formula gives the colon identity immediately
by cancellation of $w$. It gives contraction at
$J$ by the same primality argument. To see the
remaining division identity, the map
$\mathcal T_J\to B'_{(w)}/w^m B'_{(w)}$ is surjective.
Lift the residue of a target element, subtract,
divide the difference by $w$ and repeat $m-1$
times, using $W$ to reassemble the answers.
Its kernel is $I_m\mathcal T_J$ and the target
maximal ideal is generated by $w$, proving
$J\mathcal T_J=(W)+I_m\mathcal T_J$.
These criteria leave the arithmetic construction
of the coefficients and the control of competing
deformations open. Stability under the character
derivations in condition \ref{afam09} is a further
requirement.

\paragraph{Factorization by a projected cyclic module.}
We isolate the argument for the second condition
on $\rho$. Let $A_0$ be the ring of the parameters
other than the prescribed eigenvalues, with a map
$\iota_0:A_0\to\mathcal T$. Suppose a ring $L$
over $A_0$ and an ideal $I\subset L$ give
$B'=L/I$, with the structure map on $B'$ equal
to $\rho\iota_0$. For the prescribed elements
$T_i\in\mathcal T$ take lifts $a_i\in L$ of
$\rho(T_i)$. Use the following hypotheses.
\begin{enumerate}
\item The coefficient complex over $L$ is $Y_L$.
There are cochain maps
\[
       P^\bullet\xrightarrow{s}Y_L^\bullet
               \xrightarrow{r}P^\bullet,\qquad
       rs\simeq 1,\qquad sr\simeq E,
\]
where $E$ is a finite linear combination of operator
words. The complex $P$ is zero above the coefficient
degree $j$, and $H^j(P)\simeq L/I$.
For each prescribed operator $Z_i$ the composite
$r Z_i s$ acts by $a_i$ on this cyclic module.
\item For each admissible $\gamma:\mathcal T\to R$
there exists $F:L\to R$ over $\gamma\iota_0$
identifying the specialized complex with
$Y_L\otimes_L R$ up to homotopy equivalence
intertwining the operators up to homotopy.
On degree $j$ cohomology the specialized $E$
commutes with each $Z_i$.
\item For the normalized coefficient of $\gamma$
the value on $E$ is nonzero modulo the maximal
ideal of $R$ and the value on $E Z_i$ equals
$\gamma(T_i)$ times the value on $E$.
The latter follows by linearity from the right
operator identity. For the first condition it suffices
that the residual values on the finitely many
words in $E$ agree with prescribed values whose
linear combination with the reduced coefficients
of $E$ is nonzero.
\end{enumerate}
Then $F(I)=0$, and the induced $\bar F:B'\to R$
satisfies $\bar F\rho(T_i)=\gamma(T_i)$ for every
prescribed element. Thus $\gamma$ factors through $\rho$ if these
elements and $A_0$ determine the parameter maps.

Indeed tensor the homotopies themselves with $R$.
Since $P^{j+1}=0$, right exactness gives
\[
 H^j(P\otimes_L R)=
 \operatorname{coker}(P^{j-1}\otimes_L R\to P^j\otimes_L R)
                       \simeq R/F(I)R .
\]
The compressed operator still acts by $F(a_i)$,
since its difference from scalar multiplication
takes every element of $P^j$ to a boundary, and
the same holds on pure tensors and their sums.
We have used no comparison of the cohomology
of $Y_L$ with its base change. On the cohomology
of the specialized complex put $e=s_*r_*$, using
the maps after tensoring. Then
\[
       e^2=e,\qquad F(I)e=0,\qquad
       eZ_i=eZ_i e=F(a_i)e .
\]
Here $r_*s_*=1$ and the first equality in the
last identity uses commutation. The specialized
cycle gives a class $x$ and the functional gives
a linear form $\ell$ on cohomology because it
kills boundaries. Both transport under the given
equivalence. The scalar $\ell(ex)$ is a unit since
its residue is nonzero. Pairing the annihilation
identity with $x,\ell$ gives $F(I)=0$. Pairing
the last identity gives
\[
               (F(a_i)-\gamma(T_i))\ell(ex)=0,
\]
as required. In particular the projected summand
becomes free of rank one over $R$ as a consequence
of the unit condition.

For the determination of parameter maps, let
$N$ be the common ideal of parameter relations
killed by both maps. Suppose both carry $J$
into the maximal ideal of $R$. It suffices that
the subalgebra generated by $\iota_0(A_0)$ and the
$T_i$ surject onto $\mathcal T/(N+J^d)$ for every
$d\ge1$. Indeed take $d$ with $\mathfrak m_R^d=0$
and compare the maps on representatives from this
subalgebra. In a polynomial parameter ring this
is automatic for the full list of variables.
For a completed presentation it requires a proof
of generation at the specified centre. Agreement
on formal variables alone does not supply the
truncation argument at an arbitrary centre.

This reduces factorization to the construction
of the cyclic summand, compatible lifts $F$,
the residual nonvanishing condition and the stated
control of the parameter ring. In particular
one cannot infer the existence of those lifts
from the factorization this argument is used to
establish.

\paragraph{Generation at a finite centre.}
We prove the required approximation for the following
presentation. Let $O$ be a Noetherian local ring and take
\[
 \mathcal T=\bigcup_{U\subset\Sigma,\ U\ {\rm finite}}
 B_U,\qquad B_U=O[[X_c:c\in U]] .
\]
The inclusions preserve variables. Equivalently one takes
the algebra generated by series each of which uses a finite
set of variables, since every algebra expression involves
only finitely many such sets. This convention matters even
if each total degree of a given series has finite support.
For example $\sum_{i\ge1}X_i^i$ on distinct variables lies
outside this union.

Assume $A_0$ Noetherian, with $\iota_0(A_0)$ containing
$O$ and contained in a single $B_{U_0}$. This holds for
a finite formal parameter ring mapped by substitution
of a fixed finite list of coordinate variables over $O$.
Let $E$ be the subring generated by $\iota_0(A_0)$ and
the prescribed elements. Suppose
\[
             X_c\in E+N\quad(c\in\Sigma),\qquad
             \mathcal T/J\text{ finite as an }A_0
             \text{-module}.
\]
Then $\mathcal T=E+(N+J^d)$ for every $d\ge1$.

Here is the coordinate check for the shifted characteristic
polynomial convention. Write the polynomial at $v$ as
$Q_v(X)=X^h+\sum_{k<h}a_{v,k}X^k$, $h=n+1$, and set
\[
 \sum_{i=0}^h c_{v,i} Z^i=Z^h Q_v(Z^{-1}-1).
 \qquad\text{Then}\qquad
 Q_v(X)=\sum_{i=0}^h c_{v,i}(X+1)^{h-i}.
\]
Indeed reverse the coefficients in degree $h$ and undo
the translation. Thus $c_{v,0}=1$ and the remaining
coefficients recover every $a_{v,k}$ integrally, without
division by residue characteristics. Outside the level
set $S$ take $c_{v,1},\ldots,c_{v,h}$ as prescribed elements at each
tame place. Inside $S$ require the parameter map to supply
$(-1)^i c_{v,i}$ for $1\le i\le h$. For the other variables
require the weight and the tame auxiliary parameters at
$S$ to be supplied by the same map, the tame auxiliary
parameters away from $S$ to vanish modulo $N$, and the
wild character values $1+X_c$ to be supplied modulo $N$.
These conditions give exactly the needed inclusion for
each of the listed variables, by removing signs or
subtracting $1$ where necessary. No simultaneous finite
bound on the number of prescribed places is needed.

To prove the assertion, fix $r\in B_U$ and enlarge $U$
to contain $U_0$. Write $B=B_U$, $K=J\cap B$ and
$D=(E+N)\cap B$. The ring $B$ is local since a series
is invertible exactly when its constant term is a unit,
by the geometric series formula after removing that unit.
It is Noetherian by the following argument applied one
variable at a time. For an ideal of $C[[X]]$ with $C$
Noetherian, take the ideals in $C$ of coefficients in
degree $k$ of its elements vanishing below $k$. These
increase by multiplication by $X$ and stabilize at some
$k_0$. Lift finite generators in each degree through
$k_0$ to such elements. Successively cancel coefficients
of any member of the ideal, using the lifts at $k_0$
multiplied by $X^{k-k_0}$ above that degree. For each
lift the multipliers sum coefficientwise to a series,
so the original member is a finite linear combination
over $C[[X]]$ of the chosen lifts.

Now $B/K$ embeds in $\mathcal T/J$ and hence is finite
over $A_0$. Each $K^i/K^{i+1}$ is finite over $B/K$
by finite generation of $K^i$. Lifting generators through
this filtration shows that $B/K^d$ is finite over $A_0$,
hence over $D$. Form the finite $D$-module
\[
 M=(B/K^d)/\operatorname{im}(D),\qquad
 \mathfrak a=(X_c:c\in U)D .
\]
Every series is a constant plus a sum of variables times
series, by grouping the nonconstant monomials by their
first dividing variable in a fixed ordering. Thus
$M=\mathfrak a M$. Choose a finite column $m$ of generators
with $m=\Phi m$ for a matrix $\Phi$ over
$\mathfrak a$. Multiplying $(1-\Phi)m=0$ by $\operatorname{adj}(1-\Phi)$
shows that $u=\det(1-\Phi)\in 1+\mathfrak a$
annihilates $M$. Although we have not
assumed $D$ local, $u$ is a unit in $B$. Hence every
class in $M$ is $u$ times the class represented by
$u^{-1}$ times a representative in $B$. This proves
$M=0$. Consequently $r\in D+K^d\subset E+N+J^d$,
as claimed. In particular we never needed an identification
of $K^d$ with $J^d\cap B$.

The same argument determines maps into any local target
separated for its maximal ideal powers. The difference
of the two values at $r$ belongs to every such power
and hence vanishes. Finiteness at the centre must still
be obtained independently of this uniqueness argument.

\paragraph{Finiteness from one matrix coefficient.}
Retain the coordinate conditions above and suppose
$N\subset J$, with $Q=\mathcal T/J$ a domain. Let
$A=A_0$ be complete Noetherian local with maximal ideal
$\mathfrak m$. Assume $Q$ embeds in a local ring $C$
separated for the powers of its maximal ideal $\mathfrak n$,
with both $A\to C$ and $\mathcal T\to C$ local. For
example, given a local map $\mathcal T\to C_0$ and a
prime $Y$ of $C_0$ contracting to $J$, one can take
$C=C_0/Y$ provided the separation and locality conditions
hold. Write $K=\operatorname{Frac}(Q)$, and denote the
images of the prescribed elements by $b_i\in Q$.

Suppose a complex $Y^\bullet$ over $A$ carries cochain
endomorphisms $U_i$ and that in degree $j$ there are
$A$-linear maps
\[
 Y^j\xrightarrow{s} A^r\xrightarrow{t}Y^j
\]
such that after extension to $K$, $tsz-z$ is a boundary
for every cycle $z$. This follows, for instance, from
$ts-1=d^{j-1}h+h'd^j$ over $A$.
Suppose there are a cycle $v$ and a linear functional
$\ell$ killing boundaries in that degree over $K$, with
$\ell(v)=1$. For every word $U$ in the operators, including
the empty word, require
\[
                    \ell(UU_i v)=b_i\ell(Uv).
\]
Here and below the operators in this pairing are extended
to $K$. The identity holds if the class of $v$ is a
simultaneous eigenvector with the indicated eigenvalues,
since $U$ preserves boundaries. It also suffices to have
the displayed identity directly.

Under these hypotheses $Q$ is finite over $A$. Indeed,
for each word,
\[
 \ell(Uv)=\ell(tsUtsv)=L(sUt),\qquad
 L(M)=\ell(t M s v),\quad M\in M_r(A).
\]
For the first equality, $tsv$ differs from $v$ by a
boundary, and $Utsv$ is again a cycle. Thus all products
of the $b_i$ belong to the image of a single $A$-linear
map from a finite free module. This includes $1$.
Consequently $B=A[b_i:i]\subset Q$, with $A$ understood
through its image, is an $A$-submodule of this image and
is finite by Noetherianity. The coordinate calculation
puts the images of $O$ and every $X_c$ in $B$.

We justify passing from the variables to series. Every
sum $\sum_{k\ge0}y_k$ with $y_k\in\mathfrak m^k B$
can be formed in $B$ with tails from $k$ onward in
$\mathfrak m^k B$. Express each summand in fixed finite
module generators with coefficients in $\mathfrak m^k$
and sum the coefficients in $A$. The sum is unique since
$\mathfrak m^k B\subset\mathfrak n^k$ in $C$. In particular
$B$ is complete and separated for this filtration.

Every $b\in B\cap\mathfrak n$ is nilpotent modulo
$\mathfrak m B$. To see this, the descending sequence of
principal ideals generated by powers of $\bar b$ in the
finite-dimensional algebra $B/\mathfrak m B$ stabilizes.
For some $k\ge1$ we have $\bar b^k=\bar b^{2k}c$,
so $\epsilon=\bar b^k c$ is idempotent and
$\epsilon\bar b^k=\bar b^k$. It lifts to an idempotent
in $B$. Indeed start with any lift $x$ and iterate
$x\mapsto 3x^2-2x^3$. Each change is divisible by
$x^2-x$ and the new error is divisible by $(x^2-x)^2$,
as follows by factoring the new value and its difference
from $1$. Completeness gives the lift. Its image in
$C/\mathfrak n$ vanishes since $\bar b$ maps to zero.
An idempotent in $\mathfrak n$ is zero because its
complement is a unit. Injectivity therefore gives
$\epsilon=0$, proving the assertion.

For any finite variable set $U$, the ideal $D$ of $B$
generated by its variable images thus satisfies
$D^a\subset\mathfrak m B$ for some $a\ge1$. If $X_c^{e_c}\in\mathfrak m B$
for $c\in U$,
one may take $a=1+\sum_{c\in U}(e_c-1)$, by counting
factors in a monomial. The images of the homogeneous parts of a series
in $B_U$ now sum in $B$, by grouping degrees in blocks
of length $a$. In $C$ this sum agrees with the given
image of the series, since the remainder after degrees
below $d$ belongs to the $d$th power of the variable
ideal in $B_U$ and hence maps into $\mathfrak n^d$.
Indeed group its monomials by a dividing monomial of
degree $d$, of which there are only finitely many.
Separation and the embedding $Q\hookrightarrow C$ give
$Q=B$. This proves finiteness before applying the
approximation argument.

\paragraph{The ordinary rank bound before choosing a line.}
For the ordinary list complexes we can supply the maps
$s,t$ in this proof integrally. Use the horizontal
complexes of \S\ref{horiz9} with fixed field, rank,
list convention and no distinguished block at any
place above $p$. At each stage $\lambda$ take a
commutative local Artinian ring $A_\lambda$ with residue
field $k_\lambda$ of characteristic $p$. Assume the
ordinary characters in \eqref{partialpar9} are smooth
and their reductions have a fixed common open kernel
neighbourhood. In particular if the varying factors
reduce to one, the fixed norm factors described after
\eqref{partialpar9} must still be retained. Assume the
tame factors satisfy Theorem~\ref{tamefree9} with
$\mathfrak a$ contained in the maximal ideal, and
allow at most $m$ successive cones of their commuting
symmetric operators minus scalars. Write $Y_\lambda$
for the resulting complex.

In this case the group $G_*$ and its compact subgroup
are trivial, so that $Q=P$ in the notation of
\eqref{partialpar9}, independently of the quotient ring
denoted by $Q$ above. Take $W=A_\lambda$. By
\eqref{blocktensor9}, Theorem~\ref{tamefree9} and the
free list orbits of \S\ref{horiz9}, the terms before
forming cones are free, and reduction gives ordinary
induction of the reduced character with spherical
coefficients off $p$. The reductions thus have
cohomology dimensions bounded in degree $j$ by a
common $g(j)$ by Proposition~\ref{partres9}, with
one-dimensional inducing space. This uses the fixed
kernel neighbourhood only for the reductions.

For a cochain endomorphism $f$ use
$\operatorname{Cone}(f)^j=C^j\oplus C^{j+1}$
with differential $(x,y)\mapsto(dx+fy,-dy)$.
Reduction preserves this formula and freeness is
preserved over the stage ring. On reduced cohomology
the projection to $[y]$ has kernel represented by
$(x,0)$ with $dx=0$, since a boundary in the second
component can be removed by a cone boundary.
The dimension in degree $j$ is therefore bounded
by the sum of the preceding dimensions in degrees
$j,j+1$. Allowing also the shifted convention for
a two-term Koszul operator, a common bound after all Koszul operators is
\[
 r_j=2^m\max_{|a|\le m} g(j+a),\qquad a\in\mathbb Z
 \ \text{in the maximum}.
\]
Indeed every step adds at most two bounds with
indices shifted by at most one.

Apply Lemma~\ref{groupmin9} with trivial group to
$Y_\lambda$ itself. Projection onto the remaining
summand followed by inclusion differs from the identity
by a homotopy. In degree $j$ pad its free module by
zeros in the two maps to use the same rank $r_j$ at
every stage. This gives \eqref{rankform9} with scalar
one. Put $D=\prod_\lambda A_\lambda$ and let
$D\to A$ send the indicator of a set of good stages
to one, where all the preceding conditions hold on
that set. On those stages take products of the two
maps and the homotopies, extending them by zero
elsewhere. The middle module can be taken to be
$D^{r_j}$ because the rank is fixed. The identity
on the left is multiplied by that indicator, so after
tensoring with $A$ we get
\[
       1=d^{j-1}a_j+b_jd^j+t_js_j
 \quad\text{on}\quad
       Y^j=\left(\prod_\lambda Y_\lambda^j\right)
                   \otimes_D A .
\]
Tensor this equality once more with $K$ and evaluate
on a cycle to obtain exactly the required assertion
about $t_js_j$. No uniform nilpotence exponent for
the stage rings or equivariance of the splittings is
required. This proves the rank hypothesis for this ordinary
model. The normalized coefficient and its word
identities still require an independent construction.

\paragraph{From multiplicities to a polynomial projector.}
We give the precise field calculation. Let $H^d$ be the
cohomology of the ordinary complex over $K$, finite
dimensional in each degree by the preceding rank bound,
and zero for $d$ sufficiently large. The latter holds
for the list model since list degrees enter with negative
sign and the cone lengths are bounded. Suppose the
operators $U_i$ commute on cohomology. For a subset
$V$ of the indices put
\[
 H^d_V=\bigcap_{i\in V}\bigcup_{a\ge1}
             \ker((U_i-b_i)^a\mid H^d).
\]
Use $I$ for the set of all indices and $I_0\subset I$ for a
designated smaller set of indices. Let $j$ be the
designated degree and $c\ge0$ an integer. Assume
\[
 \dim_K H^{j-a}_I\ge \binom{c}{a}\quad(0\le a\le c),
 \qquad
 \sum_{d\in F}\dim_K H^d_{I_0}\le 2^c
       \quad(F\subset\mathbb Z\text{ finite}).
\]
Both estimates concern the same field realization.
An upper bound on the minimum of dimensions over
different realizations would require a comparison
theorem before it could be used here.

The inclusion $H_I^d\subseteq H_{I_0}^d$ and the sum
of the binomial coefficients force equality of the
spaces in the indicated degrees and equality in all
the lower bounds. Adding any one further degree to
the finite sum gives zero there for both spaces.
In particular $H_{I_0}^j=H_I^j$ is a line, on which
each $U_i$ acts by $b_i$ since a nilpotent scalar
vanishes. The lower bound at $a=0$ alone already
suffices for the preceding finiteness proof. Indeed on
the nonzero $H_I^j$ the commuting differences are
nilpotent. Choose a finite subset with common kernel
of smallest dimension. Successively taking kernels of
these nilpotent maps preserves nonvanishing, by
commutation. Minimality makes this the common kernel
for all indices. Take a nonzero class therein, a cycle
$v$ representing it and a functional on cohomology
taking value one there. Pull back to cycles and extend
linearly to cochains. This gives the right word
identities, with no projection hypothesis.

For the stronger conclusion work on the finite space
$H=\bigoplus_{d\ge j}H^d$. The simultaneous generalized
space for $I_0$ there equals the line just found.
A finite subcollection gives this intersection, by
minimizing dimension again. For each selected $i$ put
$D_i=U_i-b_i$ and $q=\dim H$. Stabilization of the
kernels gives
$H=\ker D_i^q\oplus\operatorname{im}D_i^q$,
since the intersection is zero by
$\ker D_i^{2q}=\ker D_i^q$. On the image $D_i$ is
invertible. If the image is nonzero, a shortest
nonzero polynomial relation on that restriction has
nonzero constant term, by invertibility. Such a
relation exists by finite dimensionality. Use the
polynomial $1$ when the image is zero. This polynomial
is coprime to $X^q$, so the Euclidean algorithm gives
a multiple of it congruent to $1$ modulo $X^q$.
Evaluated at $D_i$ this projects onto the kernel
along the image. The product $e$ of these commuting
projections is a polynomial in finitely many operators
indexed by $I_0$, fixes the line, and kills all higher
cohomology. The empty product is allowed.

On $H^j$ write $e(x)=\ell(x)v$ with $v$ now denoting
a basis of the line and $\ell(v)=1$. Commutation gives
$U_i e=e U_i=b_i e$ for every $i\in I$. Thus
$\theta(T)=\ell(Tv)$ satisfies both left and right
word identities even for auxiliary operators $T$
which do not commute with the operators $U_i$. Moreover this
coefficient is unique among normalized linear
functionals on the operator algebra satisfying both
identities. In fact $eTe=\theta(T)e$, and evaluating
the polynomial for $e$ at the $b_i$ gives one.
Hence any such functional $\psi$ satisfies
$\psi(T)=\psi(eTe)=\theta(T)\psi(e)=\theta(T)$.
This argument gives a projector on cohomology. It
does not construct a splitting over an integral
neighbourhood of the point.

\paragraph{Comparing field realizations of multiplicity.}
Let $\Lambda$ be a Noetherian local ring, $\mathfrak q$
a prime ideal, $k=\operatorname{Frac}(\Lambda/\mathfrak q)$
and $\beta_i\in\Lambda$ the prescribed coefficients.
Consider a nonempty class of field realizations with
maps $g:\Lambda\to L$ of kernel $\mathfrak q$. There
may be additional choices even for a given $g$.
Suppose there is one complex $Z$ over $\Lambda$
with endomorphisms $T_i$ such that in each realization
the cohomology in degree $d$ is identified with
$H^d(Z\otimes_{\Lambda,g}L)$, intertwining every prescribed operator
with $T_i$. The identifications may depend on the
realization. Suppose $H^d(Z\otimes_\Lambda k)$ is
finite dimensional. Then the infimum of the dimensions
of the simultaneous generalized spaces for any subset
$V$ and values $g(\beta_i)$ equals their dimension in
every realization. The same equality applies to an
additional field point with this kernel and comparison,
even if that point was omitted from the infimum.

Indeed $g$ factors uniquely through the embedding
$k\hookrightarrow L$ given by the quotient of the
images on fractions. Over $k$ every short exact
sequence of vector spaces splits, so tensoring with
$L$ preserves kernels, images and cohomology. Apply
this only after passing to $k$. If the dimension over
$k$ is $h$, each generalized kernel can be computed
with exponent $h+1$, by stabilization. Choose finitely
many of these kernels whose intersection has least
dimension. It is contained in all the others, and
remains so after extension. The finite intersection
itself is the kernel of the map with the corresponding
powers as components, so commutes with extension.
This proves the assertion without a flatness assumption
on $\Lambda\to k$ or a finiteness assumption on $V$.

For the usual extra choice of a field map from two
successive completed ultrapowers, nonemptiness can be
proved directly. For a local ring $(R,\mathfrak m_R)$
and a fixed ultrafilter on $\mathbb N$ write
\[
 R^\natural=R^{\mathbb N}/
 \{(x_i):\{i:x_i\in\mathfrak m_R^a\}
          \text{ belongs to the ultrafilter for every }a\ge1\}.
\]
The denominator is an ideal by finite intersection.
This ring is local. A sequence of units on a member
has an inverse there, extended by zero elsewhere.
The remaining classes are represented by nonunits on
a member and form a proper ideal, by reduction modulo
$\mathfrak m_R$. In particular membership in the
$a$th power of this ideal forces membership of the
entries in $\mathfrak m_R^a$ on a member, by writing
out a finite sum of products.

Put $D=(\Lambda^\natural)^\natural$ and let
$\Delta:\Lambda\to D$ be the double diagonal. Then
$\Delta^{-1}(\mathfrak qD)=\mathfrak q$. In fact write
$\Delta(x)=\sum_l\Delta(q_l)y_l$ with finitely many
$q_l\in\mathfrak q$. For fixed $a$, choose outer
representatives of the $y_l$. At some outer index
the error lies in the $a$th power of the maximal
ideal of $\Lambda^\natural$. Choosing representatives
at this index and then an inner index gives
$x\in\mathfrak q+\mathfrak m_\Lambda^a$ by the preceding
observation. Krull intersection applied to the finite
$\Lambda$-module $\Lambda/\mathfrak q$ and the proper
ideal $\mathfrak m_\Lambda$ gives $x\in\mathfrak q$
\cite[Lemma~10.51.4]{Krull9}. The converse is immediate.
Localize $D/\mathfrak qD$ at the images of
$\Lambda\setminus\mathfrak q$. The localization is
nonzero by contraction, so quotienting by a maximal
ideal gives the desired field map from $D$.

For the ordinary complexes covered by
Proposition~\ref{utest9}, take $\Lambda=U$ and
$p\notin\mathfrak q$. For each allowed stage change
and field $L$ over its target $A$ require that
$U\to A\to L$ have kernel $\mathfrak q$ and that
the prescribed values be images of the same $\beta_i$.
Then $p$ is invertible in $L$ and the proposition
supplies precisely the comparison just used, since
intertwining up to homotopy gives equality on
cohomology. Finiteness over $k$ follows from
\eqref{rankform9}. The identity stage change and
$U\to k$ give one realization. For the iterated
ultrapower of this $U$, the diagonal is an isomorphism
at each iteration. Indeed at each fixed precision a
sequence has a unique residue on a member because
the quotient is finite. These residues are compatible
and determine an element by completeness and separation.
Thus every class is constant and distinct constants
remain distinct. For more general coefficient rings
the contraction argument alone gives no comparison of
complexes. In particular agreement of kernels alone
cannot transfer a multiplicity upper bound.

\paragraph{A common ordinary model from limiting characters.}
Here is a way to verify the coefficient comparison in
Proposition~\ref{utest9} without assuming continuity of
the map out of a product. Work in \S\ref{univ9} with
only ordinary places above $p$. Form $U_0$ as in
Lemma~\ref{unichar9}, omitting the weight and the
variables $s_j-\binom Nj$. These play no role in the
ordinary complex before the symmetric Koszul operators. Thus
$U_0$ retains the full characters, including torsion,
and the coefficients of the tame polynomials. Its
maximal ideal $\mathfrak b$ is generated by a
uniformizer of $\mathcal O$, the deviations from one
of the chosen character values and the tame coefficients,
by the power series and group ring description there.

Take two systems of local Artinian $\mathcal O$-algebras
$R_\lambda,R'_\lambda$ on the same index set with the
same ultrafilter, list convention, indexed moving
places and local choices as in Corollary~\ref{arbc9}.
Use small stage characters and tame coefficients as in
Lemma~\ref{unichar9}. Suppose a common precision
$n_\lambda$ tending to infinity along the ultrafilter
kills both maximal ideals in the sense that their
$n_\lambda$th powers vanish. Assume at the moving
places the chart of \S\ref{nonzerotame9} with
$d=d_{\lambda,v}\ge n_\lambda$ and $p^{2d}\mid q_v-1$
on a member, with each fixed prescribed place outside the
moving set on a member. These assumptions concern
the same depth in both systems. For indices $(j,m)$
with rings depending only on $j$, one can take the
maximum of $j+1$ and both nilpotence bounds at $j$
if for each $j$ the required depth holds for almost
all $m$ in the inner ultrafilter.

Let $A$ be a separated local $\mathcal O$-algebra
for the powers of its maximal ideal $\mathfrak n$,
with local structure map. Suppose
\[
 x:\prod R_\lambda\to A,\qquad
 x':\prod R'_\lambda\to A
\]
are $\mathcal O$-algebra maps killing tuples zero on
a member. Suppose the chosen character values and
tame coefficients have the same images in $A$ for
the two systems, with deviations from one and tame
coefficients in $\mathfrak n$. Define
$D_\lambda=U_0/\mathfrak b^{n_\lambda}$ and
$D=\prod D_\lambda$. By the character presentation
the two sets of data come from local maps out of
$U_0$ at each stage, which factor through $D_\lambda$
by the nilpotence bounds. Let $\Phi,\Phi'$ be the
product maps. Then for a single local $\gamma:U_0\to A$
we have
\[
                  x\Phi=\gamma\ell_{U_0}=x'\Phi'.
\]

Indeed let $\Delta$ be diagonal reduction. Both
composites with $\Delta$ send $\mathfrak b$ into
$\mathfrak n$ and agree on its indicated generators.
They agree on $U_0$ since each residue modulo
$\mathfrak b^a$ is represented by a polynomial in
the chosen coordinates over $\mathcal O$, and $A$
is separated. Call this map $\gamma$. For
$z\in\ker\ell_{U_0}$ and each fixed $a$ its entries
belong to $\mathfrak b^a D_\lambda$ on a member.
Replace the other entries by zero. The resulting
tuple belongs to $\Delta(\mathfrak b^a)D$, since
a single finite list of generators of $\mathfrak b^a$
works at every stage and their multipliers can be
assembled into tuples. This replacement changes
neither image. Thus both images belong to
$\mathfrak n^a$ for every $a$ and vanish. Apply this
to $z=w-\Delta\ell_{U_0}(w)$ to obtain the identities.

Take a field point $A\to L$ with $p$ invertible.
Apply Corollary~\ref{arbc9} to the ordinary complexes
before the symmetric Koszul operators over $D_\lambda$ and
their two extensions. The chart hypotheses hold
already over $D_\lambda$ by \eqref{depth9} with
$c=n_\lambda\le d$, since $d+c\le2d$ and
$\mathfrak m_{D_\lambda}^{d+1}=0$. In particular
$d=\lfloor v_p(q_v-1)/2\rfloor$ works whenever
$v_p(q_v-1)\ge2n_\lambda$.
The two comparisons start from
the same product tensored by the common map to $L$.
They commute with the symmetric operators themselves
by naturality of the product comparison and
Theorem~\ref{tamefree9}. Now impose the same scalars
in $L$ on both sides, with no smallness requirement
on these scalars. This includes scalars supplied at
the stages whose images agree in $L$, since finite
direct sums commute with products and tensoring, so
the cone differential specializes entry by entry.
At each step the comparison induces an isomorphism
on cone cohomology. Indeed the cone exact sequence
expresses it as an extension of the kernel in the
next degree by the cokernel in the current degree,
and the comparison is an isomorphism on both.
Iterating gives the required identification with
all signed actions, treating each fixed place on its
own member. Thus the imposed scalars may be compared
after passage to the field. The argument for the
characters used smallness and separation before that
passage.

\paragraph{One complex for all the ordinary field points.}
Keep the preceding ordinary hypotheses and use the
indices $(j,m)$ of \S\ref{famspec9}, taking the inner
ultrafilter in $m$. Fix the moving places and charts
independently of the coefficient rings. Assume that
for each $j$ and every prescribed integer $a$ the
depths at all moving indices are at least $a$ for
almost every $m$, with the divisibility and fixed
place conditions above. Let $\Lambda$ be a complete
Noetherian local $\mathcal O$-algebra with local
structure map and maximal ideal $\mathfrak m$. Fix
small character and tame data over $\Lambda$, given
by $g:U_0\to\Lambda$, scalars $s_l\in\Lambda$
and signed Hecke values $\beta_i\in\Lambda$.
No finiteness of the residue field of $\Lambda$
is needed.

Write $C_{jm}$ for the ordinary complex without the
symmetric Koszul operators over $B_j=U_0/\mathfrak b^{j+1}$
with the universal data. As usual we can use zero
complexes outside the member where the chart conditions
hold, since its indicator acts as one. Use the fixed
complex
\[
 Z_\Lambda^0=
 \left(\prod_{j,m}C_{jm}\right)
   \otimes_{\prod_{j,m}B_j,\,g\ell_{U_0}}\Lambda,
 \qquad
 Z_\Lambda=\text{successive cones of } S_l-s_l
                         \text{ on }Z_\Lambda^0 .
\]
The $S_l$ are the symmetric operators of the indexed
tame factors. In taking cones use the induced diagonal
actions of the remaining commuting operators. These
formulas commute with extension to any field over
$\Lambda$. The symbols $i$ refer throughout to the
same fixed signed operators, represented at the stages
where they are defined.

Here is the comparison with an arbitrary system of
the preceding kind whose stage rings $R_j$ depend
only on $j$. Suppose its product map $x$ goes to a
separated local ring $A$ as above, and a local
$\mathcal O$-map $b:\Lambda\to A$ identifies its
limiting characters and tame coefficients with those
of $bg$. Use the first system $B_j$ with product
map $bg\ell_{U_0}$, the second $R_j$ with map $x$,
and the common precision
\[
               n_j=\max\{j+1,h_j\},\qquad
                    \mathfrak m_{R_j}^{h_j}=0 .
\]
The depth assumption applies for each fixed $j$ to
this particular $n_j$. Reduction to $B_j$ is one
of the two stage maps. Thus after any field map
$f:A\to L$, with scalars matching $fb(s_l)$,
the comparison identifies the cohomology with that
of $Z_\Lambda\otimes_{\Lambda,fb} L$, with the signed
operators.

In fact the restriction that $p$ be
invertible in the preceding comparison can be dropped
here. On the common stages before taking cones the
ordinary splitting above gives a single chain map
homotopic to the identity, factoring in each degree
through a uniformly bounded free module. Apply
Proposition~\ref{nftensor9} with $z_\lambda=1$
on the good member, then extend to $L$. The natural
maps still intertwine the symmetric operators, so
the same cone proof applies. In particular any other
sequence of universal precisions tending to infinity
in $j$ can be compared to this fixed one by taking
the maximum of the two precisions. This proves
independence on cohomology with operators, without
identifying the original products term by term.

Take $R_j=\Lambda/\mathfrak m^{j+1}$
with the reductions of the specified data. Put
$A=(\Lambda^\natural)^\natural$, using the inner
ultrafilter first, and let $b$ be the double diagonal.
There is a canonical map
\[
             x:\prod_{j,m}R_j\longrightarrow A .
\]
Lift the entries arbitrarily to $\Lambda$, take their
inner classes for each $j$, then the outer class.
Two lifts differ for each $j$ by entries in
$\mathfrak m^{j+1}$. Their inner difference belongs
to the $(j+1)$st power of the inner maximal ideal,
by expressing the entries in a fixed finite generating
set of $\mathfrak m^{j+1}$ for that $j$. Thus the
outer difference is zero. The same choice of lifts
for sums and products proves the ring identities.
A tuple vanishing on a member gives zero inner class
for almost every $j$, hence maps to zero. Constant
lifts show that diagonal reductions map by $b$.
Moreover $b$ is local by the unit criterion above,
and $A$ is separated since membership in every power
of its maximal ideal forces a representing sequence
to be zero in the defining quotient. These verifications
give exactly the hypotheses for the comparison.

Consequently, for any prime $\mathfrak q$ of $\Lambda$,
the infimum over field maps $f$ from this $A$ with
$\ker(fb)=\mathfrak q$ equals the generalized
multiplicity on $Z_\Lambda$ over
$\operatorname{Frac}(\Lambda/\mathfrak q)$ for the
values of the $\beta_i$. Indeed such maps exist by
the contraction argument, and the dimensions agree
by the field comparison. Finiteness required there
follows from the ordinary rank bound before the
cones and the finite sequence of cone exact sequences.
Thus in this model a bound on the infimum is enough
for the projector argument. The numerical multiplicity
bounds themselves are separate arithmetic assertions.

\paragraph{Excluding proper products of characters.}
We isolate the interiority argument used before the
multiplicity lower bound. Let $f:\Lambda\to R$ be flat
with $R$ Noetherian local, maximal ideal $\mathfrak n$
and $\mathfrak s=f^{-1}\mathfrak n$. Let $\mathfrak q
\subseteq\mathfrak s$ be prime. For $N$ ordered characters
use parameters $t_1,\ldots,t_{N-1}$ in $\Lambda$.
Assume for each $j$ there is a prime $\mathfrak r_j$
between $\mathfrak q$ and $\mathfrak s$ containing all
$t_l$ except $t_j$, with $t_j\notin\mathfrak r_j$.

Let $U$ be a group of units with maps to local groups
$G_v$ at a finite set of places, of which a nonempty
subset is called wild. Write $u_v$ for the image of $u$.
For characters $\chi_{v,i}:G_v\to R^\times$,
$1\le i\le N$, and subsets $I_v$ of the indices put
\[
 P_I(u)=\prod_v\prod_{i\in I_v}\chi_{v,i}(u_v),
 \qquad C_j(u)=\prod_v\prod_{i>j}\chi_{v,i}(u_v).
\]
A family $I=(I_v)_v$ is proper if $|I_v|=c$ for all $v$,
for some $0<c<N$.
Assume the following conditions.
\begin{enumerate}
\item At wild places each value comes from $\Lambda$,
with the indices fixed. At each remaining place the
characters are indexed by roots $\alpha_{v,i}\in R$
of a split monic polynomial
$\prod_i(X-\alpha_{v,i})$ with coefficients from
$\Lambda$, and these roots are distinct modulo
$\mathfrak n$. For each argument in the image of
$U$, the character values are obtained by evaluating
one polynomial over $\Lambda$ at the respective roots.
\item If $P_I(u)=1$ modulo $\mathfrak n$ for every $u$
and $I$ is proper, then all $I_v$ are equal.
\item In every quotient $R/\mathfrak n^a$, $a\ge1$,
the full product is one on $U$ and for each $j$
there are elements $\theta_j(u)$ such that
\[
             C_j(u)(1-f(t_j)\theta_j(u))=1 .
\]
For each $j$ some $u$ has $\theta_j(u)$ a unit.
The choices need not be compatible in $a$.
\end{enumerate}
Then at every field map $g:R\to L$ with
$\ker(gf)=\mathfrak q$ no proper family has
$g(P_I(u))=1$ for all $u$.

First note the following consequence of the last
condition. For a constant proper selection $I_v=B$,
let $\epsilon_i$ be its indicator. Choose $j$ with
$\epsilon_{j+1}\ne\epsilon_j$, which exists by
properness. In $R$ one has
\[
 f(t_j)\in (f(t_l):l\ne j)+(P_I(u)-1:u\in U).
\]
Indeed call the ideal on the right $D$. Work modulo
$D+\mathfrak n^a$, supposing this quotient nonzero.
All $C_l$ except possibly $C_j$ are one there. With
$C_0$ denoting the full product, telescoping gives
\[
 P_I(u)=C_0(u)^{\epsilon_1}
       \prod_{l=1}^{N-1}C_l(u)^{\epsilon_{l+1}-\epsilon_l}.
\]
The exponent at $j$ is $1$ or $-1$, so $C_j(u)=1$
as well. Choose the element giving a unit at this precision
to get $f(t_j)=0$ in the quotient. Krull intersection
on $R/D$ gives the inclusion
\cite[Lemma~10.51.4]{Krull9}.

We recall why flatness lifts a decreasing chain of
primes in the required direction. If $Q$ lies over
$\mathfrak r$ and $\mathfrak p\subseteq\mathfrak r$
is prime, then $R_Q$ is flat over $\Lambda_{\mathfrak r}$
by exactness of localization and tensoring. Thus
$R_Q/\mathfrak pR_Q$ is flat over the domain
$\Lambda_{\mathfrak r}/\mathfrak p\Lambda_{\mathfrak r}$
and nonzero since $\mathfrak pR_Q\subset QR_Q$.
Multiplication by each nonzero element of the domain
is injective by flatness. Localization at all such
elements therefore remains nonzero. Contracting a
maximal ideal from this localization to $R$ gives a
prime contained in $Q$ over $\mathfrak p$.

Now suppose $I$ contributes at $g$, that is,
$g(P_I(u))=1$ for all $u\in U$. Fix a wild place $w$ and
choose the jump $j$ for $B=I_w$. Lift
$\mathfrak s\supseteq\mathfrak r_j\supseteq\mathfrak q$
starting at $\mathfrak n$ to obtain
$\mathfrak n\supseteq Q\supseteq T$. The field
$L'=\operatorname{Frac}(R/T)$ and $L$ embed in a
common field over $\operatorname{Frac}(\Lambda/\mathfrak q)$.
Indeed their tensor product over this field is nonzero
by choosing vector space bases, and a maximal ideal
quotient embeds both fields. The two images of each
tame root list in the common field are permutations
of one another, since the polynomials agree and the
root differences are units in $R$. Transport each
selection by this permutation. Polynomial evaluation
matches the selected character values, and at wild
places leave the selection unchanged. Thus the new
family $J$ has $P_J(u)-1\in T$ for every $u$.
Reduction modulo $\mathfrak n$ forces $J$ to be
constant, necessarily with value $B$. The ideal
inclusion just proved gives $f(t_j)\in Q$, contrary
to $t_j\notin\mathfrak r_j$.

In particular the argument does not require the
chosen field map to specialize through every
$\mathfrak r_j$. It uses flatness to change the lift
and residual regularity to recover the same selection.
The existence of the flat chart, the separating primes,
residual regularity and the unit identities are
arithmetic ingredients here. Interiority alone does not
give the binomial lower bound.

\paragraph{The corrected minor on units.}
We derive the product identities in the last condition
and distinguish them from the element giving a unit. Fix
$B=R/\mathfrak n^a$ of residue characteristic $p$,
write $\mathfrak m$ for its maximal ideal and use
$t_j$ also for the image of $f(t_j)$, assumed in
$\mathfrak m$. We specify the reciprocity hypothesis
in group terms. Let $\Gamma$ be a profinite group,
with designated inertia subgroups outside the finite
set of places. Let
\[
 \pi:\Gamma\to H=\Gamma\Big/\bigcap_\phi\ker\phi,
\]
with $\phi$ over the continuous homomorphisms from
$\Gamma$ to finite abelian $p$-groups killing these
subgroups; this is the maximal abelian pro-$p$
quotient killing them. Suppose each $u\in U$
gives elements $g_v(u)$ of the local decomposition
groups in $\Gamma$ whose images satisfy
\[
                     \prod_v\pi(g_v(u))=1 .
\]
This is the kernel condition on the local reciprocity
images used here. Simultaneous inversion of the local
reciprocity convention preserves it.

Suppose the global data at this precision form a
homomorphism $g\mapsto(y(g),e(g))$ for the divided
multiplication of \S\ref{shear09}, trivial on the
designated inertia groups. Put
\[
 M(g)=M_t(y(g)),\qquad
 D(g)=\det M(g),\qquad
 A_j(g)=m_j(y(g))-t_j e_j(g),
\]
where $m_j$ uses rows and columns $j+1,\ldots,N$,
numbering from one. Then $D$ and $A_j$ are characters.
Indeed $M$ is multiplicative. For $A_j$ write
$m,m'$ for the two minors, $m''$ for the product
minor and $b,b'$ for the extra coordinates.
The product coordinate $b''$ satisfies
\[
 t_j b''=m''-mm'+t_j(mb'+bm')-t_j^2bb',
 \qquad m''-t_j b''=(m-t_j b)(m'-t_j b').
\]
This is the polynomial identity of \S\ref{shear09}
and does not cancel $t_j$ in $B$. Both characters
take the identity to one, so their values are units.

Assume that for each index $i$ a character
$\omega_i:H\to B^\times$ lifts the residual diagonal
in the sense that
$y(g)_{ii}\equiv\omega_i(\pi g)\pmod{\mathfrak m}$.
Assume the ratios
\[
 D\Big/\prod_{i}(\omega_i\circ\pi),\qquad
 A_j\Big/\prod_{i>j}(\omega_i\circ\pi)
\]
have closed kernels. These ratios take values in
$1+\mathfrak m$ because $M$ is upper triangular modulo
$\mathfrak m$ and $t_j$ vanishes there. Each ratio
factors through $\pi$. Indeed
$(1+\mathfrak m^b)^p\subseteq1+\mathfrak m^{b+1}$
for $b\ge1$ by the binomial formula, so the image
has exponent dividing $p^a$. The quotient by the
closed kernel is detected by finite quotients. To see
this, for any element outside the kernel take a coset
of an open normal subgroup containing that element
and disjoint from the kernel. Quotient by the product
of this subgroup and the kernel. The resulting finite
group is abelian of $p$-power exponent, hence a
$p$-group, and kills the designated inertia groups.
This proves the factorization, even without assuming
a finite residue field. Multiplying back the lifted
characters shows that $D,A_j$ themselves factor
through $\pi$.

At $g_v(u)$ suppose a change of basis by conjugation
in the divided group makes the array triangular with
diagonal $\chi_{v,i}(u_v)$ and extra coordinate
\[
       e_{v,j}(u_v)=
          \left(\prod_{i>j}\chi_{v,i}(u_v)\right)
                       \theta_j(\iota_v(u_v)).
\]
Here $\iota_v$ includes the local factor in the product
of local groups, and $\theta_j$ on that product satisfies
\[
 \theta_j(1)=0,\qquad
 \theta_j(xy)=\theta_j(x)+\theta_j(y)
                         -t_j\theta_j(x)\theta_j(y).
\]
Thus $1-t_j\theta_j$ is multiplicative. Conjugation
preserves $D,A_j$, and either triangular orientation
gives the same diagonal product for the trailing minor.
Multiplying the local values and using the kernel
condition now gives
\[
 1=\prod_v D(g_v(u))=\prod_v\prod_i\chi_{v,i}(u_v),
 \qquad
 1=\prod_v A_j(g_v(u))=C_j(u)(1-t_j\theta_j(u)),
\]
where the last argument denotes the tuple $(u_v)_v$.

Reduction of $\theta_j$ is additive on the multiplicative
group $U$. In particular, for any function $L_j$ on
$U$ with values in the residue field, the two conditions
\[
 \ker(\overline{\theta}_j|_U)\subseteq
                  \{u:L_j(u)=0\},
 \qquad L_j(u_j)\ne0\quad\text{for some }u_j\in U
\]
suffice for the required element giving a unit, since
$\theta_j(u_j)$ then has nonzero residue. These are
additional conditions. For example with $t_j=0$
the product formula by itself cannot distinguish
$\theta_j=0$ from a nonzero additive character.
In particular the formula does not prove nonvanishing
of a differential on a unit class.

\paragraph{Adjacent residual cocycles and the two local corrections.}
Pass to the residue field $k$ of characteristic $p$,
so all $t_i=0$. At the cut between $j$ and $j+1$
write $\alpha,\delta$ for the two diagonal characters,
$\omega$ for the product of the diagonals strictly
after $j+1$, and $b,c$ for the divided entries
$(j,j+1),(j+1,j)$ respectively. Thus $c$ is read
before applying $M_t$. Set
\[
 \chi=\alpha/\delta,\quad
 B(g)=b(g)/\delta(g),\quad
 C(g)=c(g^{-1})\delta(g),\quad
 E(g)=e_j(g)/(\delta(g)\omega(g)).
\]
The adjacent entries of a product are
\[
 b(gh)=\alpha(g)b(h)+b(g)\delta(h),\qquad
 c(gh)=c(g)\alpha(h)+\delta(g)c(h).
\]
Indeed in the divided multiplication all paths through
an intermediate index outside the closed interval
between the endpoints carry at least one cut parameter,
and there is no strictly intermediate index. In
particular $C(g)=-c(g)/\alpha(g)$ by taking $h=g^{-1}$.
Thus $B,C$ are one-cocycles for $\chi,\chi^{-1}$,
respectively, in the convention
$B(gh)=B(g)+\chi(g)B(h)$.

The polynomial quotient in the extra coordinate has
value $c(g)b(h)\omega(g)\omega(h)$ at zero parameters.
To see this keep $t_j$ indeterminate and set the other
parameters to zero before taking its linear coefficient
in the numerator. The lower left rectangle across the
cut in $M_t(y(g))$ then has just one possibly nonzero
entry $t_jc(g)$ at $(j+1,j)$. Hence the trailing block
of the matrix product differs from the product of the
two trailing blocks only in its first row, by $t_jc(g)$
times row $j$ of the second matrix restricted to the
trailing columns. The two trailing blocks are upper
triangular, independent of $t_j$. Expansion in the
first column gives the stated coefficient. This
computes the specialization of the universal quotient
even though division in the residue field by the
specialized parameter is impossible. Consequently
\[
 E(gh)=E(g)+E(h)+\frac{c(g)}{\delta(g)}B(h),
 \qquad
 E(g)+E(h)-E(gh)=C(g)\chi(g)B(h).
\]
The right side is the cup product in the order
$C\smile B$ for the evaluation pairing. In particular
the sign in $C$ matters. If the two adjacent entries
are nonzero somewhere on $\ker\pi$ (possibly at
different elements), neither cocycle is a coboundary,
since $\chi$ is trivial there and every coboundary
then vanishes there.

For the local computation assume the change of basis
is conjugation by a triangular unipotent divided array
$K$ with zero extra coordinates, of orientation opposite
to the resulting triangular array $Y'$. Write
$YK=KY'$ for the identity in the divided group.
Let $r=K_{j,j+1}$ and $s=K_{j+1,j}$.
The diagonal entries are unchanged. Writing $b',c'$
for the new entries, comparison gives
\[
 b'=b+r(\alpha-\delta),\qquad
 c'=c-s(\alpha-\delta),\qquad
 E+\frac{cr}{\delta}=\overline{\theta}_j+
                                     \frac{s b'}{\delta}.
\]
For the last equality the two extra coordinates of
the products before normalization are
$e_j+c r\omega$ and
$\delta\omega\overline{\theta}_j+s b'\omega$,
by the same first-row calculation. All functions
here are evaluated on a local element, with
$\overline{\theta}_j$ evaluated on its local image.
Thus for an upper triangular $Y'$ one has $r=c'=0$
and for a lower triangular $Y'$ one has $s=b'=0$.
Putting $z=s-r$ yields respectively
\[
 \begin{array}{lll}
 \text{upper:}& c=z(\alpha-\delta),&
      \overline{\theta}_j=E-z b/\delta,\\
 \text{lower:}& b=z(\alpha-\delta),&
      \overline{\theta}_j=E-z c/\delta .
 \end{array}
\]
If the local images commute and some $g_0$ has
$\alpha(g_0)\ne\delta(g_0)$, both $b$ and $c$
are constant multiples of $\alpha-\delta$ on this
group. Indeed compare each adjacent entry of
$gg_0$ and $g_0g$ and divide by
$\alpha(g_0)-\delta(g_0)$. The two corrections
then agree, since each subtracts from $E$ the
product of these two constants times
$(\alpha-\delta)/\delta$.

Summing the corrected expressions at the local
representatives of $u$ gives $\overline{\theta}_j(u)$
by additivity. With $B,C$ and the local splitting
constants fixed, changing $E$ by an additive character
factoring through $\pi$ changes this sum by zero,
by the kernel condition on $u$. This leaves a precise
arithmetic comparison to prove. For the adjacent ratio
$\chi$, one needs to identify the resulting sum, up
to a fixed nonzero scalar, with the value of the
zeta differential in the direction of the Kummer
class of $u$, or at least to prove the kernel inclusion
above for that value. The cochain calculation alone
does not identify this arithmetic functional.

\paragraph{The determinant calculation for the unit functional.}
We separate the construction of the tangent directions
from the comparison with a lifting obstruction.
Let $H$ be the abelian pro-$p$ group above and
$A=\Z_p[[H]]$, the inverse limit of
$(\Z/p^m)[H/V]$ over $m\ge1$ and open subgroups $V$.
Let $\lambda:A\to R$ be a ring map to a local ring
of characteristic $p$ with residue field $k$.
For a continuous additive character
$\eta:H\to\mathbf F_p$ there is a derivation
$d_\eta:A\to R$ relative to $\lambda$ with
\[
           d_\eta([h])=\eta(h)\lambda([h]).
\]
Indeed on each finite group ring with $V\subseteq\ker\eta$
multiply the coefficient of $[h]$ by the integer
representative $\widetilde\eta(h)\in\{0,\ldots,p-1\}$
of $\eta(h)$.

The maps
are compatible with reduction and with summation
over fibres because this representative is constant
on each fibre. These subgroups are cofinal by
intersection with $\ker\eta$. Write $\partial_\eta$
for the resulting additive operator on $A$. The
failure of the Leibniz rule on $[h],[h']$ is $p$
times the coefficient
\[
 \frac{\widetilde\eta(hh')-\widetilde\eta(h)-
                      \widetilde\eta(h')}{p}
\]
on $[hh']$, where tildes denote the representatives.
Extending this integer coefficient bilinearly gives
compatible error terms at every level, since it too
depends only on the two character values. Thus the
error belongs to $pA$ before applying $\lambda$.
This proves the assertion for $d_\eta=\lambda\partial_\eta$,
without continuity of $\lambda$. For $\zeta\in A$
the directional value is $\lambda(\partial_\eta\zeta)$.
Identifying the directions $\eta_u$ attached to units
$u$ by the arithmetic Kummer map is a separate ingredient.

Suppose a square matrix $M$ of size $n\ge1$ over $A$
has $(\det M)=(\zeta)$, and write $M_0=\lambda(M)$.
Let $x\in R^n$ have a unit coordinate and satisfy
$M_0x=0$. For each unit $u$ under consideration put
$d_u=d_{\eta_u}$ and $l_u=d_u\zeta$. Assume some
$l_{u_0}$ is a unit. Let $T_u\in R$ denote the values
to be compared with $l_u$, in particular the corrected
local sums above when $R=k$. Use the following two
lifting hypotheses.
\begin{enumerate}
\item For every finite linear combination $d=\sum r_u d_u$
with $r_u\in R$, if $(dM)x\in M_0R^n$, then
$\sum r_uT_u=0$. Here $dM$ means entrywise application.
\item Over $k$ there is a vector space $W$ of dual
classes of dimension at most $\dim_k\ker\overline M_0$,
a nonzero $y\in W$ and a linear form $P_0:W\to k$
with $P_0(y)=\overline T_{u_0}$. If $P_0=0$, then
$\overline{(d_{u_0}M)x}\in\overline M_0 k^n$.
\end{enumerate}
The image condition is precisely the condition for
lifting $x$ to the kernel over the dual numbers under
$a\mapsto\lambda(a)+\varepsilon d(a)$,
$\varepsilon^2=0$. Indeed the equation for
$x+\varepsilon x'$ is $M_0x'=-(dM)x$.

Under these hypotheses $\lambda(\zeta)=0$ and there
is one $w\in R^\times$ such that $T_u=w l_u$ for all
$u$. To prove this, the adjugate identity applied to
$x$ gives $\lambda(\det M)=0$ by the unit coordinate.
Write $\zeta=v\det M$ and $\det M=v'\zeta$ in $A$.
Thus $\lambda(\zeta)=0$ and
$l_u=\lambda(v)d_u(\det M)$. In particular $\lambda(v)$
and $d_{u_0}(\det M)$ are units. The coefficient of
$\varepsilon$ in $\det(M_0+\varepsilon d_{u_0}M)$
is a sum of entries of $d_{u_0}M$ times their cofactors
in $M_0$, by multilinearity. Hence some minor of size
$n-1$ is a unit. Permute this block to the upper left,
multiply by its inverse there and clear the last row
and column using it. The remaining scalar is zero
because the determinant vanishes.

Thus for fixed
invertible matrices $P,Q$ over $R$ we have
\[
 PM_0Q=\operatorname{diag}(1,\ldots,1,0),\qquad
 Q^{-1}x=\xi e_n,\quad \xi\in R^\times .
\]
The last claim follows since the coordinates still
generate the unit ideal. For $n=1$ use the empty
minor and no elimination. Comparing linear terms in
the determinant after the same fixed operations gives
\[
 (P(dM)x)_n=\xi(P(dM)Q)_{nn}
          =\xi\det(P)\det(Q)d(\det M).
\]
Thus the image condition is equivalent to $d\zeta=0$,
and the identity remains valid modulo the maximal
ideal. The residual kernel has dimension one, so $y$
spans $W$. If $\overline T_{u_0}=0$, the second
hypothesis would force $\overline l_{u_0}=0$,
a contradiction. Hence $T_{u_0}$ is a unit. Apply
the first hypothesis to $l_{u_0}d_u-l_ud_{u_0}$.
Its value on $\zeta$ vanishes, giving
$l_{u_0}T_u=l_uT_{u_0}$ and the result with
$w=T_{u_0}/l_{u_0}$.

In this calculation the unit derivative is a hypothesis
about $\zeta$, independent of the desired unit value
of the local sum. To apply the calculation one still
needs the Selmer presentation with the specified
determinant ideal, the representation of the two
adjacent classes by primitive coordinates and the
two lifting assertions for the actual local pairing.
The determinant identity alone supplies none of
these comparisons.

\paragraph{Reciprocity in the forward direction.}
Here is a sufficient arithmetic setting for the first
lifting assertion. Let $F$ contain $\mu_p$, with $p$
odd, fix $\mathbf F_p\simeq\mu_p$, and let $S$ be
a finite set of finite places containing those above
$p$. Use continuous cochains on the Galois group
of the maximal extension of $F$ unramified outside
$S$. Let $R$ be a topological ring as above whose
continuous $\mathbf F_p$-linear forms to the discrete
field $\mathbf F_p$ separate points. This holds for
discrete $R$, and also if open additive subgroups
have intersection zero, by taking a linear form on
a discrete quotient. Suppose the directions $\eta_u$
pull back to global additive characters with local
restrictions at $v\in S$ equal to the Kummer
characters of $u_v\in F_v^\times$, given by
$g\mapsto g(\sqrt[p]{u_v})/\sqrt[p]{u_v}$.
Write $g_v(u)$ for geometric reciprocity at $u_v$
in the local abelianization. Only the class modulo
$p$th powers matters for additive evaluation.

Suppose $B,C,E$ over $R$ satisfy the preceding
cochain identities, with a choice at each $v\in S$
of one of the two splittings. In terms of the
inhomogeneous differential $\mathrm d$ and the
actions $\chi,\chi^{-1}$ on the respective modules
of $B,C$, these read
\[
 \begin{array}{lll}
 \text{upper:}& C=\mathrm dz,&\theta_v=E-zB,\\
 \text{lower:}& B=\mathrm dz,&\theta_v=E+C\smile z .
 \end{array}
\]
Here $(C\smile z)(g)=C(g)\chi(g)z$. Both corrections
give additive characters since $\mathrm dE=C\smile B$.
Put $T_u=\sum_{v\in S}\theta_v(g_v(u))$ and
$\eta=\sum_u r_u\eta_u$ for a finite sum.

Assume a kernel lift gives a continuous cocycle
$B+\varepsilon B'$ for $\chi(1+\varepsilon\eta)$
with lifted lower splittings $z+\varepsilon z'$.
For instance this follows if fixed evaluation rows
over $A$ give the cocycle and lower splitting
coordinates on kernel vectors after both specializations,
with the stated continuity and character. Indeed
a row $U$ gives
$\lambda(U)x+\varepsilon((dU)x+\lambda(U)x')$,
and a character given by group elements $[h]$ has
the required variation by the formula for $d_\eta$
extended linearly in the directions.

Define $\beta(g)=\eta(g)B(g)-B'(g)$. Taking the
linear term in the lifted cocycle equation gives
\[
 B'(gh)=B'(g)+\chi(g)B'(h)+\eta(g)\chi(g)B(h).
\]
Consequently $\beta(gh)=\beta(g)+\chi(g)\beta(h)
+B(g)\eta(h)$, so $\mathrm d\beta=-B\smile\eta$.
The scalar two-cochain
\[
 Z=E\smile\eta-C\smile\beta
\]
is closed, since its differential is
$C\smile B\smile\eta+C\smile\mathrm d\beta=0$.
Here the cup differential rule follows by expanding
the inhomogeneous differential, with the two terms
at the join cancelling. At an upper place
$\mathrm d(z\beta)=C\smile\beta-z(B\smile\eta)$,
so $Z=\theta_v\smile\eta-\mathrm d(z\beta)$.
At a lower place $B'(g)=(\chi(g)-1)z'+\chi(g)\eta(g)z$,
whence $\beta=-z\eta-\mathrm dz'$ and
$Z=\theta_v\smile\eta-\mathrm d(C\smile z')$.

Apply any continuous linear form $q:R\to\mathbf F_p$
to $Z$ and use the fixed identification with $\mu_p$.
After inflation to the absolute group and inclusion
in $\bar F^\times$, the sum of local invariants is
zero by \cite[VII, Theorem 8.1(b)]{Mil}. Indeed the
finite-valued continuous cocycle factors through a
finite Galois quotient by compactness and local
constancy. The archimedean places are complex.
Outside $S$ the local cocycle factors through the
unramified procyclic quotient and is cohomologically
zero there. To see this, factor it through a cyclic
group of order $m$. In the associated central extension
by $\mathbf F_p$ a lift of a generator has order
dividing $mp$, giving a splitting after pullback to
the cyclic group of order $mp$. Explicitly, for a
normalized cocycle $f$ the extension has product
$(a,g)(b,h)=(a+b+f(g,h),gh)$, and a section
$(t(g),g)$ gives $f=-\mathrm dt$. Normalization
just subtracts the coboundary of the constant
$f(1,1)$.

At $v\in S$ the projected class is the sum over $u$
of $q(r_u\theta_v)\smile\eta_u$. By
\cite[III, \S4, Step 3 and proof of Proposition 4.3,
pp.~112--113]{Mil}, its invariant is
\[
 -\frac1p\sum_u q\bigl(r_u\theta_v(g_v(u))\bigr)
 \quad\text{in }\Q/\Z ,
\]
where the minus sign converts arithmetic reciprocity
to our convention and division by $p$ uses integer
representatives. Thus $q(\sum_u r_uT_u)=0$ for every
$q$, proving the first assertion under the indicated
hypotheses. This direction requires neither detection
of nonzero obstructions by dual classes nor any
assertion that arbitrary local tuples admit global
Kummer directions.

\paragraph{The converse over a finite field.}
Keep the arithmetic hypotheses, take $R=k$ finite,
and denote the global group just used by $G$.
Suppose restriction is injective on
$H^1(G,k)$ for the trivial action. For instance,
it suffices that the local images at $S$ generate
the maximal elementary abelian $p$-quotient
topologically, since every such character factors
through that quotient.

Fix $B$ and its lower splittings. Suppose
$\sum_u r_u T_u=0$ for \emph{every} global $C,E$
as above and every choice of upper splittings,
including those for $C=0$. Then the lifted
cocycle and lower splittings exist. To obtain a
kernel vector from this conclusion one also needs
the presentation to represent these lifts with
the prescribed reduction.

Write $V=k(\chi)$ and form the extension $D=V\oplus k$
with action
\[
 g(a,t)=(\chi(g)a+B(g)t,t).
\]
The cocycle identity for $B$ makes this an action.
For the linear dual $D^*$ the action is
\[
 g(c,f)=(\chi(g)^{-1}c,f-\chi(g)^{-1}B(g)c).
\]
Its global cocycles are precisely
$Y=(C,-E-BC)$, where $BC$ denotes pointwise
multiplication. Indeed the second coordinate has
differential $B\smile C$, and expanding gives
$\mathrm d(BC)=-B\smile C-C\smile B$.

Use $k$-valued local invariants, extending
the invariant on $H^2(\mu_p)$ by scalars, with
$a/p$ read as $a\in\mathbf F_p$. This is legitimate
by expanding in an $\mathbf F_p$-basis. The local
pairings of $H^i(M)$ and $H^{2-i}(M^*)$ are perfect,
and in $\bigoplus_{v\in S} H^1(F_v,D)$ the image of
global restriction is the annihilator of the global
dual image. Here $M$ is any of the finite modules
in use. Indeed compose evaluation with any fixed
nonzero $\mathbf F_p$-linear functional on $k$.
This identifies the linear dual with the Tate dual
since multiplication by a nonzero scalar is bijective
and $\mu_p$ is trivial as a module. Apply
\cite[Theorems 4.1.2 and 4.2.6 and the triangle
preceding the latter]{LimPT9} over $\Z_p$ in degree
zero, including the complex places with zero modified
terms. All primes above $p$ are in $S$. Exactness
at local degree one gives the stated annihilator
since the next map into compact support degree two
is dual to restriction up to sign. Testing all scalar
multiples removes the auxiliary functional.

At a lower place choose $X_v=(-z\eta,\eta)$.
This is a $D$-cocycle since $B=\mathrm dz$.
At an upper place a cocycle $(\beta_v,\eta)$
exists exactly when $B\smile\eta$ is exact.
For each invariant $z\in H^0(F_v,V^*)$ take
$C=E=0$ and upper splitting $z$ there, zero
at all other upper places. Then the only correction
is $-zB$ there. The local invariant formula above
gives $\operatorname{inv}_v(zB\smile\eta)=0$.
Local duality in degree two proves exactness.
Choose any such $X_v=(\beta_v,\eta)$.

Let $X$ be the tuple of these classes and let $L$
be the sum at upper places only of the images of
$H^1(F_v,V)$ in $H^1(F_v,D)$. A global dual class
annihilates $L$ locally precisely when its projection
$C$ is split at each upper place, by local duality
for $V$. For such a class the pairing of $X_v$
with $Y$ is represented by $\eta\smile(-\theta_v)$.
Indeed at a lower place restriction of $Y$ to the
invariant line generated by $(-z,1)$ gives
$-E-BC-zC=-E-\chi zC$. At an upper place subtract
$\mathrm d(z,0)$ from $Y$ to get
$(0,-E-BC+\chi^{-1}Bz)=(0,-E+zB)$.
The class of $\eta\smile(-\theta_v)$ equals that
of $\theta_v\smile\eta$ by taking the differential
of their pointwise character product. Hence the sum
of pairings vanishes by the hypothesis and the
local invariant formula.

Thus $X$ lies in the global image plus $L$. Indeed
the annihilator of this sum is the intersection
of the global dual image with $L^\perp$, and taking
annihilators twice recovers a subspace by finite
dimensionality. Choose a global cocycle $(\beta,\eta')$
giving $X$ modulo $L$. Projection shows $\eta'=\eta$
locally, hence globally by injectivity. At a lower
place the difference from $X_v$ is a coboundary,
so
\[
 \beta+z\eta=\mathrm da+tB=\mathrm d(a+tz)
\]
for some $a,t$. Setting $B'=\eta B-\beta$ gives
the lifted cocycle equation by the action on $D$,
and locally $B'=\chi\eta z+\mathrm d(-a-tz)$.
This supplies the required lower splittings.
The argument explains why testing a single dual
class requires a separate spanning argument and why
the scalar restriction hypothesis cannot simply
be omitted from this deduction.

\paragraph{Reduction to one dual class and recovery of the kernel vector.}
Continue over the finite field $k$ with scalar restriction
injective. Write $S_-$ and $S_+$ for the lower and upper
places, respectively. Assume both are nonempty. Define
$\mathcal B$ to consist of pairs $(B,(s_v)_{S_-})$
with $B$ a global $V$-cocycle and $B_v=\mathrm ds_v$,
modulo the simultaneous changes
$(B,s_v)\mapsto(B+\mathrm da,s_v+a)$ for a single
$a\in V$. Define $\mathcal C$ similarly using $V^*$
and $S_+$, writing $t_v$ for its splittings.

Every pair of such data admits an $E$. Indeed the
global class of $C\smile B$ vanishes locally at $S$
since one factor splits. The kernel of degree-two
restriction for $k$ is dual to the kernel of degree-one
restriction for its Tate dual by
\cite[I, Theorem 4.10(a), pp.~56--57]{MilADT9}.
Here $p$ is invertible in the $S$-integers, complex
places contribute zero, and the dual identifies with
$k$ as above. Thus this degree-two kernel vanishes.

Each $T_u$ gives a bilinear form on
$\mathcal B\times\mathcal C$. Changing $E$ adds a
global additive character whose evaluations sum to
zero by reciprocity against $\eta_u$, exactly as for
$Z$ above with the cup of that character and $\eta_u$.
On changing $B$ by $\mathrm da$ take
$E-C\smile a$ as the new primitive. This leaves the
lower correction unchanged. At an upper place the
change is $-C(g)\chi(g)a-t_v(\chi(g)-1)a=0$.
On changing $C$ by $\mathrm db$ take $E+bB$.
The upper correction is unchanged and the lower
change is $bB(g)+(\chi(g)^{-1}-1)b\chi(g)s_v=0$.
These primitive formulas follow from the cup
differential rule. Linearity in either variable now
follows by taking the corresponding linear combination
of primitives with the other variable fixed.

Put $d_F=[F:\Q]/2$ and
$e_+=\sum_{v\in S_+,\,v\mid p}[F_v:\Q_p]$. Then
\[
       \dim_k\mathcal B-\dim_k\mathcal C=e_+-d_F .
\]
Indeed take $L_v=0$ at lower places and full at upper
places in \eqref{gwfin9} for $V$. Forgetting the
splittings maps $\mathcal B$ onto the corresponding
Selmer group with kernel
$(\bigoplus_{S_-}V^{G_v})/V^G$, where $G_v$ denotes
the local group. This follows by making a coboundary
representative zero, leaving exactly the simultaneous
translations by invariants. The diagonal map is
injective since $S_-$ is nonempty. The dual formula
uses $S_+$ and $V^*$. Thus the global invariant
orders cancel in the ratio, as do the lower local
factors. Each upper factor becomes
\[
 \frac{h_v^1(V)}{h_v^0(V)h_v^0(V^*)},
\]
equal by local duality and the Euler characteristic
used in \eqref{gwfin9} to $|k|^{[F_v:\Q_p]}$ above
$p$ and one elsewhere. The complex factor is
$|k|^{-d_F}$, proving the formula.

Finally suppose the evaluation rows of the presentation
give a bijection from the matrix kernel to these
lower split classes both over $k$ and over
$k[\varepsilon]/(\varepsilon^2)$ for the indicated
deformation. Over the latter ring use the same
definition with the deformed character. Reduction
commutes with evaluation and simultaneous translation.
Consequently a lift of the cocycle with splittings
gives a kernel vector $X=x_0+\varepsilon x_1$ whose
reduction represents the original class. Injectivity
over $k$ gives $x_0=x$, hence
$M_0x_1=-(dM)x$. Conversely a kernel lift supplies
the evaluated lift, and any residual translation can
be lifted by translating by a lift of its constant.

In particular if $e_+=d_F$ and the residual kernel
is one-dimensional, any nonzero class in $\mathcal C$
suffices for the pairing. For instance a cocycle nonzero
on $\ker\chi$ represents a nonzero class. If its
pairing with the given lower class vanishes for a
direction, bilinearity gives all the pairings required by the
converse and hence the matrix lift. This verifies
the residual detection step under the stated
presentation and arithmetic assumptions without
requiring a universal matrix of pairings.

\paragraph{Constructing the square presentation at continuous specializations.}
We now discharge the presentation hypothesis in
the following setting. Let $A$ be a commutative
profinite local ring with finite residue field $k$
of characteristic $p$, maximal ideal $\mathfrak m$
open, and continuous character $\chi_A:G\to A^\times$
reducing to $\chi$. Keep the nonempty sides and
$e_+=d_F$. For a profinite $A$-module $N$ (an
inverse limit of finite discrete modules), let
$\mathcal B(N)$ be the lower split classes defined
above with action through $\chi_A$ on $N$. Put
$n=\dim_k\mathcal B(k)$. We construct a single
$n$ by $n$ matrix $M$ over $A$ and evaluation rows
giving natural bijections
\[
          \ker(M:N^n\to N^n)\simeq\mathcal B(N).
\]
In particular this includes the residue field and
dual numbers for continuous ring maps to those rings.
No flatness of these maps is needed.

Fix $o\in S_-$. There is a unique representative
with $s_o=0$, obtained by translating by $-s_o$.
Take the free profinite $A$-module on the profinite
space $G\sqcup S_-$, with generators $b_g,s_v$.
Explicitly take the inverse limit of the free modules
over finite quotient rings on finite clopen partitions,
sending each basis vector to that of its containing
part. A continuous assignment to a finite module
factors through such a partition and the action
through a finite quotient ring. The resulting linear
map is independent of the choices by common refinement
and unique by density of the span of the generators.
Passing to the limit proves the same universal
property for profinite targets. Quotient by the closed
span of the relations
\[
 b_{gh}-b_g-\chi_A(g)b_h=0,\qquad
 b_g-(\chi_A(g)-1)s_v=0\quad(g\in G_v,\ v\in S_-),
 \qquad s_o=0 .
\]
Here local indices use the map to $G$. Denote this
quotient by $P$. It is profinite since the closed
submodule is the intersection of its sums with
open submodules. By construction continuous
$A$-linear maps $P\to N$ give precisely the normalized
representatives.

The integer $n$ is finite by local finiteness and
\cite[I, Lemma 4.9, p.~56]{MilADT9} applied to the
finite product of local groups, together with the
finite splitting choices. For any profinite module
$Q$, continuous maps to $k$ separate points of
$Q/\overline{\mathfrak m Q}$ by finite quotients.
If their space has dimension $r<\infty$, a basis
identifies this quotient with $k^r$ by independence
and separation. Lifts of its basis generate $Q$:
their span is compact as an image of $A^r$, and
any nonzero remaining quotient has a nonzero finite
quotient, hence a simple quotient $k$ by maximality
of a proper submodule and locality. This would
contradict the choice of generators. We therefore have
\[
        0\longrightarrow K\longrightarrow A^n
           \longrightarrow P\longrightarrow0,
        \qquad K\subseteq\mathfrak m A^n .
\]

We bound the number of generators of $K$. Use
the relative cochain complex with degree $i$ terms
\[
 C^i(G,V)\oplus\bigoplus_{v\in S_-}C^{i-1}(G_v,V),
 \qquad (a,s)\longmapsto
       (\mathrm da,\operatorname{res}a-\mathrm ds),
\]
with negative degrees zero. Its first cohomology is
$\mathcal B(k)$ and its degree zero vanishes since
$S_-$ is nonempty. Restriction in degree two onto
the lower places is surjective. Indeed by
\cite[I, Theorem 4.10(b), pp.~56--57]{MilADT9}
the full local image is the annihilator of global
dual invariants. At one upper place restriction of
those invariants is injective, so by local duality
one can cancel any functional contributed by the
lower components there. Higher global and local
groups vanish by \cite[I, Theorem 4.10(c) and
Corollary 2.3]{MilADT9} in this totally imaginary,
odd prime case. The long exact sequence of the
relative complex thus gives zero above degree two.
By the Euler characteristics used in \eqref{gwfin9},
the relative Euler characteristic in dimensions is
\[
 -d_F+\sum_{v\in S_-,\,v\mid p}[F_v:\Q_p]
       =d_F-e_+=0.
\]
Hence the second relative cohomology has dimension $n$.

Each continuous $A$-linear $f:K\to k$ gives an
obstruction in this second group. Form
\[
 P_f=(A^n\oplus k)/\{(w,-f(w)):w\in K\},
 \qquad 0\to k\to P_f\to P\to0 .
\]
Lift the universal normalized pair in $P$ to
continuous cochains in $P_f$ and take their relative
differential. Such lifts exist since a surjection
of profinite modules with finite kernel admits a
continuous set section. An open submodule missing
all nonzero kernel elements maps homeomorphically
onto an open subgroup, and finitely many translated
sections suffice. The differential takes values in
$k$ with action $\chi$, is closed, and changing lifts
adds a relative coboundary. This assignment is linear:
for two maps use the same construction with target
$k^2$ and their paired map, then apply either projection
or any linear combination to the second summand.
If the obstruction vanishes, subtract a relative
cochain over $k$ to make the lift closed. Normalize
its splitting at $o$ by translation, which preserves
its reduction. The universal property gives a section
$P\to P_f$ since its composite with projection fixes
every generator. Subtracting this section composed
with $A^n\to P$ from the natural map $A^n\to P_f$
extends $f$ to $A^n\to k$. Such an extension kills
$\mathfrak m A^n$, hence $f=0$.

Thus $K$ needs at most $n$ generators by the same
compact argument. Use their coordinate rows, padded
with zeros, as $M$. Maps $A^n\to N$ factor through
$P$ exactly when their column of values satisfies
$Mx=0$. Lifting each $b_g,s_v$ to $A^n$ gives the
evaluation rows, independently of these lifts on
the kernel. Continuity of the evaluated cocycle
follows from the continuous map out of $P$.
This constructs the claimed presentation.

\paragraph{The intrinsic ideal and the algebraic zeta element.}
Suppose in addition that $A$ is Noetherian with its
$\mathfrak m$-adic topology. Every finitely generated
$A$-module is profinite with its $\mathfrak m$-adic
topology. Indeed in a finite free presentation the
relation submodule is compact as a finite linear
image, hence closed, and the images of the powers
of $\mathfrak m$ give the quotient topology.

Put $Z=\coprod_{v\in S_-}G/D_v$ with $D_v$ the
image of the local group, and denote the distinguished
coset in each orbit by $z_v$. A symbol with values
in a module $N$ is a function $q:Z^2\to N$ satisfying
\[
 q(x,y)+q(y,z)=q(x,z),\qquad
 q(gx,gy)=\chi_A(g)q(x,y).
\]
Require each $g\mapsto q(x,gx)$ to be continuous
into some finitely generated submodule with its
adic topology. Ramification outside $S$ has already
been excluded in the definition of $G$.
With $z_o$ as origin the corresponding normalized
pair is
\[
 B(g)=q(z_o,gz_o),\qquad s_v=q(z_v,z_o).
\]
Indeed splitting a path at $gz_o$ gives the cocycle
identity, and for $g\in D_v$ splitting at $z_v$
gives $B(g)=(\chi_A(g)-1)s_v$. Conversely set
\[
 L(gz_v)=B(g)-\chi_A(g)s_v,\qquad
 q(x,y)=L(y)-L(x).
\]
The splitting identity makes $L$ well defined and
$L(gx)=B(g)+\chi_A(g)L(x)$ gives equivariance.
These constructions are inverse since $L(z_o)=0$
and $q(z_o,gz_v)=B(g)-\chi_A(g)s_v$.
All values belong to the sum of a finitely generated
submodule for $B$ and the span of the finitely many
$s_v$. The maps into this sum are continuous by
the formulas, since linear maps of finite modules
are adically continuous. In particular if the values
generate $N$, then $N$ is finitely generated.

For a finitely generated module $N$ with generating
list $n_1,\ldots,n_m$ let $\operatorname{Fitt}_0(N)$
be the ideal generated by all $\det(a_{kl})_{k,l\le m}$
with $\sum_l a_{kl}n_l=0$ for each $k$, the empty
determinant being one.
Appending a generator expressed by coefficients $a$
in the list appends the relation $(-a,1)$ to the
old relations extended by zero. These generate all
relations by elimination of the last coordinate.
Multilinearity shows that the new determinants
generate exactly the old ideal, since a nonzero
term must use the appended relation exactly once.
Comparing two lists through their concatenation
proves independence. A surjection increases this
ideal by taking the images of a generating list,
which retain every old relation.

Define the Selmer determinant ideal as the intersection
of $\operatorname{Fitt}_0(N)$ over modules generated
by the values of a symbol. Each is a quotient of
$P$ by the normalized pair construction. Conversely
the universal symbol generates $P$: its span contains
all $b_g,s_v$, so is dense, and is closed since
$P$ is Noetherian and every finitely generated
submodule is compact. Hence the intersection equals
\[
             \operatorname{Fitt}_0(P)=(\det M),
\]
the last equality by expansion in the generating
relation rows of $M$. This also proves independence
of the origin and of all presentation choices.
For any ring map $A\to R$, tensoring the presentation
gives the same generators modulo the mapped rows,
so the zeroth Fitting ideal of $R\otimes_A P$ is
generated by the image of $\det M$. This statement
about the quotient requires no assertion that
tensor product preserves a kernel.

In the universal character setting
$\chi_A(g)=[\pi(g)]$ the \emph{algebraic zeta element}
$\zeta$ here means a chosen generator of this ideal.
Thus the ideal equality needed in the determinant
calculation holds by construction. Any two generators
differ by a unit: if $b=ua$, $a=vb$ and $u$ is a
nonunit, then $(1-vu)a=0$ with $1-vu$ invertible,
so $a=b=0$ and $b=1\cdot a$. At a zero of $a$,
the derivative of $ua$ is $\lambda(u)$ times the
derivative of $a$. Hence changing the generator
only rescales all the directional values by a common
unit. This settles the normalization for the lifting
argument. It supplies neither a unit derivative nor
an interpolation formula for an independently
defined analytic function.

\paragraph{Kummer directions at the prime of specialization.}
Keep $F,\mu_p,S,G$ as in the reciprocity argument,
and let $H$ be the maximal abelian pro-$p$ quotient
of $G$. Write $H_v$ for the corresponding quotient
of the absolute local group. Use the full kernel
\[
 U=\ker\left(\prod_{v\in S}H_v\xrightarrow{\ \alpha\ } H\right)
\]
of the product of the local maps. Assume restriction
on $H^1(G,\mathbf F_p)$ is injective. Then $\alpha$
is onto: its image is compact, and a nontrivial
quotient would have a nontrivial finite abelian
$p$-quotient and hence a quotient of order $p$,
contradicting injectivity.

There is a canonical surjection, for the chosen
identification of roots of unity,
\[
 U\longrightarrow H^1(G,\mathbf F_p),\qquad
                      u\longmapsto\eta_u ,
\]
with kernel $U^p$ when $\alpha$ splits. Local
reciprocity and Kummer theory identify $H_v/H_v^p$
with $H^1(F_v,\mathbf F_p)$ by sending the geometric
reciprocity image of $a$ to its Kummer character.
Indeed $H_v^p$ is compact and the quotient is finite
since its continuous linear dual is the finite local
$H^1$ and separates points. Local reciprocity has
dense image, and the map from
$F_v^\times/F_v^{\times p}$ onto this quotient
is an isomorphism by equality of dimensions from
Kummer theory. See \cite[III, \S4, Step 3 and
Proposition 4.3, pp.~112--113]{Mil} and
\cite[I, Corollary 2.3]{MilADT9}.

For $u\in U$ the local Kummer classes thus obtained
are orthogonal to every global additive character
by the local invariant formula, since the sum of
evaluations is evaluation at $\alpha(u)=1$.
By \cite[I, Theorem 4.10(b)]{MilADT9}, with the
same $S$ and trivial Tate twist as above, these
classes are restrictions of a global character,
unique by injectivity. This defines the homomorphism.
Conversely choose a tuple $a$ representing the
restrictions of a global character. The same
orthogonality shows that $\alpha(a)$ is killed by
every continuous character to $\mathbf F_p$, hence
belongs to $H^p$ by separation on the profinite
elementary abelian quotient. Write $\alpha(a)=h^p$,
lift $h$ to a tuple $b$, and use $ab^{-p}\in U$.
This proves surjectivity. For the kernel one needs
the additional condition that $\alpha$ maps the
$p$-torsion of its domain onto $H[p]$, for example
when $\alpha$ has a group section. Under this
condition, if $u=b^p$ with $\alpha(b)\in H[p]$,
divide $b$ by a $p$-torsion lift of $\alpha(b)$
to obtain a root in $U$. Without it the kernel
is $U\cap\prod_v H_v^p$, which suffices below.

Let $A=\Z_p[[H]]$ and for a continuous function
$f:H\to\Z_p$ write $D_f$ for multiplication of
measure coefficients by $f$. Modulo $p^m$ use
finite quotients on which $f\bmod p^m$ factors,
which exist by compactness. Summation over fibres
commutes with these multiplications, giving the
operator in the limit. If $f\equiv f'\pmod p$,
then $D_f-D_{f'}=pD_{(f-f')/p}$. In particular
for additive $\eta:H\to\Z_p$ and any map $\lambda$
to a ring of characteristic $p$,
\[
             \lambda(D_\eta\zeta)=d_{\bar\eta}\zeta .
\]

Let $\lambda:A\to R$ take values in a local ring
of characteristic $p$ and put
$\mathfrak q=\lambda^{-1}(\mathfrak m_R)$.
Here is the precise smoothness hypothesis used for the
unit derivative. For a fixed continuous function
$\delta:H\to\Z_p$ suppose that for $a,b\in A$
\[
 \left(\forall\eta\in\operatorname{Hom}_{\rm cont}(H,\Z_p),
 \quad aD_\eta\zeta+bD_{\delta\eta}\zeta\in\mathfrak q\right)
 \ \Longrightarrow\ a,b\in\mathfrak q .
\]
It suffices even to take the implication for $b=0$.
Indeed taking $a=1$ supplies an $\eta$ with
$D_\eta\zeta\notin\mathfrak q$. By surjectivity
choose $u$ with $\eta_u=\bar\eta$. Then
$d_{\eta_u}\zeta$ is a unit of $R$. This deduction
requires no nonvanishing of the corrected sum.

There is an important restriction on the converse
proved over finite fields. Suppose at every $v\in S$
some $h$ in the image of $H_v$ satisfies
$[h]-1\notin\mathfrak q$. Then the character
$H\to\operatorname{Frac}(A/\mathfrak q)^\times$
has infinite image. Indeed in any field of
characteristic $p$ every element of finite order
has order $m$ prime to $p$. If the whole image
were finite of order $m$, every $h$ would map to
one since taking $m$th powers is bijective on $H$
by passage to finite $p$-group quotients. In fact
any nontrivial image element has infinite order
when the image lies in the units of $A/\mathfrak q$
congruent to one modulo its maximal ideal: the
geometric sum of $m$ terms is then a unit for
$p\nmid m$. In the local completed group ring
above the congruence holds by reduction to its
finite residue field. Thus $\mathfrak q$ is not
the closed point, and the finite field converse
alone cannot give the lifting assertion at this
prime. Specializing first at the closed point
loses the stipulated local nontriviality.

\paragraph{Duality over the fraction field of the prime.}
We now remove the finite field restriction for the
following coefficient spaces. Let $D_0$ be a complete
Noetherian local domain of characteristic $p$ with
finite residue field $k_0$, maximal ideal $\mathfrak a$
and fraction field $K$. In particular one can take
$D_0=A/\mathfrak q$ under the preceding adic
hypotheses. Let $T$ be a finite free $D_0$-module
with continuous $G$-action. For $T_K=K\otimes_{D_0}T$
use the complex
\[
 C_b^\bullet(G,T_K)=K\otimes_{D_0} C^\bullet(G,T)
\]
of cochains which become continuous $T$-valued
cochains after multiplication by a common nonzero
denominator in each degree. Use the analogous local
complexes and the compact support complex with
differential $(a,s)\mapsto(\mathrm da,
\operatorname{res}a-\mathrm ds)$. These definitions
are independent of the stable free lattice chosen,
since each change of basis and its inverse has
finitely many denominators. We prove perfect local
duality in complementary degrees adding to two,
and perfect duality of compact support with global
cohomology in degrees adding to three, using the
linear dual $T^\vee$ and the fixed identification
$\mathbf F_p\simeq\mu_p$. In particular the global
images in local degree one are exact annihilators.

\emph{Reduction to finite free complexes.}
For any profinite space $X$ the module of continuous
maps $X\to D_0$ is the adic completion of a free
module. Indeed choose a basis of the locally constant
$\mathbf F_p$-valued functions and regard these same
functions as $D_0$-valued. Modulo $\mathfrak a^j$
they form a basis over $D_0/\mathfrak a^j$ by
expanding in an $\mathbf F_p$-basis of this finite
ring. Compatible functions at all levels are precisely
continuous maps to $D_0$. Thus in coordinates we
have families tending to zero, meaning only finitely
many entries survive at each level. The kernel of
reduction at level $j$ equals $\mathfrak a^j$ times
this module: express each entry of order $r\ge j$
using fixed generators of $\mathfrak a^j$ with
coefficients in $\mathfrak a^{r-j}$, using zero
coefficients for zero entries. This proves the
assertion also for finite direct sums.

Each of the three integral complexes therefore
reduces termwise to its ordinary residual complex.
Residual cohomology is finite dimensional and
bounded by the local and global finiteness and
vanishing results used above and the cone sequence.
In each residual degree choose a basis adapted to
boundaries, representatives of cohomology, and a
complement to cycles. Lift these bases arbitrarily.
They give completed direct summands $B^i,H^i,L^i$
of the original term, with $H^i$ finite free.
Indeed a map between completed free modules given
by images of basis vectors extends by convergent
summation. If it is invertible modulo $\mathfrak a$,
lift the inverse in the same way. Both composites
are invertible by geometric series since their
differences from the identity raise filtration.

This proves the basis assertion and shows that
\[
 U_i=\operatorname{pr}_{B^{i+1}}\mathrm d|_{L^i}
                  : L^i\longrightarrow B^{i+1}
\]
is an isomorphism. Replace $B^i$ by $\mathrm dL^{i-1}$
and $H^i$ by the graph
\[
 H'^i=\{h-U_i^{-1}\operatorname{pr}_{B^{i+1}}
                          \mathrm dh:h\in H^i\}.
\]
The new decomposition is direct and exhaustive by
projection first to $B^i$ and then to $H^i$.
The differential of a graph element has zero old
boundary component and is closed, so belongs to the
next graph by its defining formula. The remaining
summands are contractible pairs $L^i\to\mathrm dL^i$.
This gives a finite free subcomplex inducing an
isomorphism on cohomology, also after reduction and
localization. Its differential vanishes modulo
$\mathfrak a$. No interchange of cohomology with
nonflat reduction has been assumed.

\emph{Pairings.}
For scalar coefficients $\mathbf F_p$ take the local
invariant in degree two, read in $\mathbf F_p$, and
the compact support trace in degree three. Normalize
the latter by summing the local invariants on the
image of the local degree-two groups. This determines
it since global degree three vanishes and the image
of global degree two is exactly the kernel of that
sum by \cite[I, Theorem 4.10(b),(c)]{MilADT9}.
Extend each functional from cycles to the whole term
by linear algebra, keeping it zero on boundaries.
Extend to $D_0$ by scalar extension at each finite
level and passage to the limit. For trivial coefficients
the differentials and restriction are obtained by the
same scalar extension, so these traces still kill
boundaries. Compatibility of the compact trace with
the sum on local cycles also persists, since over
$\mathbf F_p$ tensoring with each quotient ring is exact.

Pair local cochains by evaluation cup product and
pair a compactly supported cochain with a global one by
\[
          (a,s),b\longmapsto
          (a\smile b,\ s\smile\operatorname{res} b).
\]
The differential rule follows from that for cup
products, with the minus sign on the local differential
accounting for the degree shift. Composing with the
traces yields pairings of complexes. Modulo
$\mathfrak a$ they induce perfect cohomology pairings
by \cite[Theorems 4.1.2 and 4.2.6, compact support
cup formulas on p.~30 and diagram on pp.~31--32]{LimPT9}.
Indeed the residual modules are finite of exponent
$p$, $S$ contains all primes over $p$, and the
complex places have zero modified terms. Composing
with any nonzero linear functional $k_0\to\mathbf F_p$
identifies the linear dual with the Tate dual as
before. Changing the sign of the local component
identifies the two cone conventions and can only
change the overall trace sign.

Restrict the pairings to the finite free subcomplexes
just constructed for the two arguments. In each
complementary pair of degrees the matrix reduces
to a perfect pairing because the residual
differentials there are zero. It is therefore square
with unit determinant. After passage to $K$ this
identifies each complex with the shifted dual of
the other, giving perfect cohomology pairings:
over a field the functionals killing boundaries
restrict onto the dual of cycles modulo boundaries,
with kernel the functionals killing cycles, precisely
the dual boundaries. By the displayed cup formula
the map from local degree one to compact support
degree two is adjoint to restriction. Exactness of
the cone sequence proves the annihilator assertion.

\emph{Application to lifting.}
For the character induced by $A\to D_0=A/\mathfrak q$
and bounded cocycles over $K$, all modules used in
the converse admit the required lattices. In the
extension with upper right entry $B$, conjugating
by $\operatorname{diag}(r,1)$ clears a common
denominator $r$ of $B$. The inverse matrices are
integral as well by evaluating at inverses. Scalar
cohomology is ordinary $\mathbf F_p$-cohomology
extended to $K$: for trivial coefficients the
residual splitting of the complex over $\mathbf F_p$
extends at each finite level and then to the limit.
Thus scalar restriction injectivity persists and
the local invariant computation with Kummer
characters extends by linearity.

The finite field
converse now applies word for word to bounded
cochains: local degree two detects the upper
obstructions, the annihilator calculation produces
the global lift, and scalar injectivity fixes its
projection. For the primitive $E$, the scalar
degree-two restriction kernel likewise stays zero.
The dimension calculation for split classes also
persists, since the Euler characteristics of the
finite free complexes equal those of their reductions
by alternating sums of ranks, and the degree-two
localization calculation follows from the same
cone sequence and duality. In particular the
conclusion for a single dual class holds under balance and
corank one for these classes. This proves the
duality step at the fraction field without treating
that field as a discrete finite coefficient module.

\paragraph{Specialization to a local algebra.}
We combine the preceding arguments. Let
$A=\Z_p[[H]]$ be Noetherian local with its profinite
topology equal to the maximal ideal topology and
finite residue field. Write $\mathfrak m$ for its
maximal ideal. Let $\lambda:A\to R$ be any unital
map to a commutative local ring of characteristic
$p$, with residue field $k$ and
$\mathfrak q=\ker(A\to k)$. We do not assume that
$\lambda$ is local. Call a cochain bounded over $A$
if it is continuous into some finitely generated
$A$-submodule of its target with the $\mathfrak m$-adic
topology. Use this convention also for the untwisted
scalar cochain $E$. Finite sums and products preserve
this condition: take the sum or the span of pairwise
products of generators of the respective modules.
The induced addition and multiplication are continuous
since a factor in the $j$th filtration step contributes
to the $j$th step of the product module.

Keep the ordinary number field assumptions of the
reciprocity argument, scalar restriction injectivity,
both sides nonempty, $e_+=d_F$, and the full kernel
$U$ with the Kummer directions just constructed.
Use the algebraic zeta generator for the universal
character $g\mapsto[\pi(g)]$. Suppose $B,C,E$ are
bounded over $A$ and satisfy the cocycle, primitive
and local splitting identities over $R$ for
$\chi(g)=\lambda([\pi(g)])$. Assume that each of
$B,C$ takes a unit value somewhere on $\ker\pi$
and that $d_{u_0}\zeta$ is a unit for one $u_0\in U$.
Then
\[
 \lambda(\zeta)=0,\qquad
 T_u=w\,d_u\zeta\quad(u\in U)
              \quad\text{for one }w\in R^\times .
\]
In particular the preceding smoothness condition
suffices for the derivative hypothesis.

\emph{Evaluation after specialization.}
For any $A$-module $N$ the matrix presentation
continues to represent bounded lower split classes.
Indeed a normalized pair takes values in a finitely
generated submodule after adjoining its finitely
many splitting constants. Conversely a kernel vector
lies in such a submodule coordinatewise. Apply the
profinite presentation there. Any two choices embed
in their sum, and the evaluation bijections commute
with the inclusions, proving both existence and
uniqueness. Translating a pair to normalize it uses
only a constant and the continuous universal character.
In particular the pair for $B$ determines a vector
$x\in\ker M_0$ with a unit coordinate: on $\ker\pi$
translations have no effect and a linear combination
of entries in the maximal ideal cannot be a unit.
Thus $\lambda(\zeta)=0$ by the adjugate argument.
Translation of $B$ changes the primitive as described
above and leaves the corrected characters unchanged.

For a finite combination $d=\sum r_u d_u$ give
$R[\varepsilon]/(\varepsilon^2)$ the $A$-action by
$\lambda+\varepsilon d$. Boundedness is equivalent
to boundedness of both coordinates for the original
action. To check this, let $J$ be the $A$-span of
the finitely many $r_u$. Then $d(A)\subset J$ by
the coefficient formula and
$d(\mathfrak m^j)\subset\mathfrak m^{j-1}J$
for $j\ge1$ by the Leibniz rule. On a finitely
generated twisted module inside the dual numbers,
the two coordinates of
\[
 a\cdot(x,y)=(\lambda(a)x,\lambda(a)y+d(a)x)
\]
therefore lie in fixed finite modules and are
continuous, by applying the estimate to the generators.
Conversely for generators $x_i,y_l$ of ordinary
modules containing the coordinates, take the twisted
span of $(x_i,0),(0,y_l)$ and $(0,c x_i)$ for
generators $c$ of $J$. It contains the ordinary
coordinate pairs since
$(\lambda(a)x_i,0)=a\cdot(x_i,0)-(0,d(a)x_i)$.
The same formula sends ordinary filtration step $j$
into twisted step $j-1$, proving continuity in
this direction too.

Consequently a matrix lift yields the required
bounded cocycle lift. Conversely a bounded lift
gives a matrix lift by reduction and uniqueness,
as before. The forward reciprocity calculation now
works even though $R$ has no prescribed topology.
All scalar cochains in its identities, including
the local primitives and the finitely many
$r_u\theta_v$, take values continuously in a common
finitely generated $A$-submodule of $R$. Its finite
adic quotients separate points and are vector spaces
over $\mathbf F_p$. Apply the linear projections
used in that calculation on this submodule alone.
This proves the first lifting assertion over $R$.

\emph{Detection after reduction.}
Put $D_0=A/\mathfrak q$ and $K=\operatorname{Frac}(D_0)
\subset k$. The unit derivative and the determinant
calculation give corank one over $k$, hence also
over $K$ by the minors. For scalar cochains and
the two characters over $k$, the bounded complexes
are exactly the extensions from $K$ by tensoring
with $k$. Indeed a finitely generated $D_0$-submodule
of $k$ lies in a finite dimensional $K$-space.
In a basis of that space each coordinate has a
common denominator on the generators, and clearing
it gives a continuous map to $D_0$ by linearity.
Conversely a finite sum of bounded $K$-cochains
times constants in $k$ is bounded. Independence of
basis vectors gives injectivity of the tensor map.
This applies also to local cochains and splitting
constants, and all differentials commute with the
extension since the characters take values in $D_0$.
Taking kernels and quotients commutes with field
extension by choosing vector space complements.

Thus both split class spaces over $k$ are lines:
over $K$ this follows from the presentation and the
balanced dimension calculation. The reduced $B,C$
are nonzero classes by their values on $\ker\pi$.
Choose generators of both lines over $K$. They
admit a bounded primitive by scalar injectivity
and the degree-two argument above. Their pairing
extends bilinearly to $k$ and computes the actual
reduced $T_u$: the translation identities hold
over $k$, and a change of primitive contributes
zero by the scalar reciprocity calculation on a
finite submodule. In particular no choice of a
primitive commuting with reduction is required.

If $T_{u_0}$ reduced to zero, the two generators
over $K$ would pair to zero in this direction,
since the factors relating them to the reduced
classes are nonzero. By the fraction field converse
the lower generator would lift. The derivative
$a\mapsto\partial_{\eta_{u_0}}a\bmod\mathfrak q$
takes values in $D_0$, so the dual-number argument
over $K$ gives a kernel lift for the corresponding
nonzero vector. Extending to $k$ and multiplying
by the scalar relating that vector to $\bar x$
would lift $\bar x$. This contradicts the nonzero
reduced determinant derivative. Hence $T_{u_0}$
is a unit. Applying the forward assertion to
$(d_{u_0}\zeta)d_u-(d_u\zeta)d_{u_0}$ proves the
claimed formula with $w=T_{u_0}/d_{u_0}\zeta$.
This proof uses duality over a field only for
residual detection. The equality over $R$ itself
comes from reciprocity before reduction, so it
retains nilpotent terms.

\paragraph{Changing the ring used for continuity.}
Here is a sufficient condition for the boundedness
just used. Keep the arithmetic and ring assumptions
above, but suppose initially that $B,C,E$ are bounded
over a Noetherian local ring $D$ acting on $R$ by
a unital map. Denote its maximal ideal by $\mathfrak b$.
Assume $\lambda:A\to R$ agrees modulo a nilpotent
ideal $I$ with a composite
\[
       \lambda_0:A\xrightarrow{\,j\,}D\longrightarrow R
\]
where $j$ is local. In particular one may use the
maximal ideal of an Artinian local target when a
local factorization of the residual map is given
in this sense. Then $B,C,E$ are bounded over $A$.
We prove this without assuming $D$ finite over $A$
or the map $D\to R$ local.

First $\lambda$ is continuous into a finitely
generated $D$-submodule of $R$. Choose $q=p^r$
with $I^q=0$. Then
$\lambda(a)^q=\lambda_0(a)^q$ for all $a$.
The ring $A/pA$ is generated as a module over
its $q$th powers by finitely many elements $\bar t_i$.
Indeed choose generators of the maximal ideal of
$A/pA$ and lifts of the finite residue field.
By successive approximation each element is a
convergent sum of monomials in those generators
with coefficients from the chosen lifts: in degree
$l$ use the monomials spanning the $l$th graded
piece. Group terms by coefficient and by the
exponents modulo $q$. Factoring off the coefficient
and the monomial of reduced exponents leaves a
$q$th power by additivity and continuity of
Frobenius. The quotient is complete since $pA$
is compact and closed. Thus for lifts $t_i$ the
continuous surjection
\[
     A^m\longrightarrow A/pA,\qquad
     (a_i)\longmapsto\sum_i\bar t_i\bar a_i^q
\]
is a quotient map by compactness. Its composite
with the map induced by $\lambda$ is
$\sum_i\lambda(t_i)\lambda_0(a_i)^q$, continuous
into $\sum_i D\lambda(t_i)$ because $j$ is local.
This proves the claim.

Consequently any finite list of finitely generated
$D$-submodules is contained in a finitely generated
$D$-submodule $N$ stable under $\lambda(A)$: take
the $D$-span of all products of $\lambda(A)$ with
the original modules. The $A$-action on $N$ is
continuous for its $\mathfrak b$-adic topology.
Indeed multiplication by each $\lambda(a)$ preserves
every filtration step, and for fixed $x\in N$ the
map $a\mapsto\lambda(a)x$ is continuous into $N$
by the formula above. The module $N$ is Hausdorff
by \cite[Lemma 10.51.4]{Krull9}. Every finitely
generated $A$-submodule of $N$ is compact in its
own adic topology, hence closed in $N$ with the
same induced topology, by continuity of the action
and the compact-to-Hausdorff bijection onto its image.

Normalize $B$ at one lower place. Choose $N$ as
above containing its values and splittings, including
the finite modules giving continuity. Translation
preserves continuity into such an enlarged $N$ by
the first step. For each $l\ge1$ the pair modulo
$\mathfrak b^lN$ takes only finitely many values
by compactness of $G$ and discreteness of the quotient.
These values generate a finite $A$-module there:
each cyclic image of $A$ is compact and discrete.
Apply the universal property of $P$ to the reduced
pair with this finite target.

Choose finitely many of the universal $b_g,s_v$
which generate $P$. They exist since these elements
span $P$ and it is finitely generated. Let $N_0$
be the $A$-span in $N$ of the corresponding actual
values. Every value of the pair therefore lies in
$N_0+\mathfrak b^lN$ for all $l$, using the same
universal generators in each quotient. Since $N_0$
is closed, all values lie in $N_0$, and the induced
topology gives the required continuity. Undoing
normalization adds only a bounded coboundary and
constants. The argument for $C$ uses the inverse
character and the upper places; the two sides
interchanged still satisfy balance.

Finally take a finitely generated $A$-module $M$
inside $R$ containing all values of $C\smile B$,
using products of generators as above. Enlarge
the ambient $D$-module for $E$ to a stable $N$
containing $M$. The image of $E$ in $N/M$ is a
continuous additive character because
$\mathrm dE=C\smile B$. It has finite image.
Indeed the open subgroups
$(M+\mathfrak b^lN)/M$ separate points by closedness,
and modulo each subgroup the image is compact
discrete of exponent dividing $p$. Each such map
factors through $H/H^p$, which is finite since its
continuous dual is $H^1(G,\mathbf F_p)$ and separates
points. Hence the original image also factors through
this finite group. Adjoining finitely many lifts of
its elements to $M$ gives a finitely generated
$A$-submodule containing the image of $E$. Its
induced topology again gives continuity. Thus the
original primitive itself suffices, with no change
in any corrected sum.

\paragraph{The adjacent characters and an element giving a unit.}
We spell out the application over an ordinary number
field. Retain the assumptions on $F,S,H,A,U$ of the
local algebra calculation, including scalar restriction
injectivity. Take $S_+$ entirely above $p$, of total
local degree $[F:\Q]/2$, and $S_-=S\setminus S_+$.
Let $R$ be local of characteristic $p$ with nilpotent
maximal ideal $\mathfrak n$ and residue field $k$.
This includes Artinian local rings. Indeed if the
powers stabilize at $J\ne0$, then $J^2=J$. Choose
a minimal ideal $L$ with $JL\ne0$. Then $JL=L$
by minimality, and $L=(x)$ for some $x\in L$ with
$Jx\ne0$. Hence $x=ax$ for some $a\in J$, impossible
since $1-a$ is a unit.

Let $\alpha,\delta$ be two adjacent characters on
$G$ with values in $R^\times$, and let
$\lambda:A\to R$ specialize $[\pi(g)]$ to
$\alpha(g)/\delta(g)$. Assume the factorization
modulo $\mathfrak n$ of the preceding paragraph.
More explicitly, if the two characters come from
a map $x$ on a completed group ring and the ratio
is induced by a local ring map $\iota$ from $A$
to that ring, then $\lambda=x\iota$. A local map
$y$ from that ring to $D$ giving $x$ modulo
$\mathfrak n$ after composition with $D\to R$
provides $j=y\iota$. For completed group rings
with maximal ideal generated topologically by the
coefficient maximal ideal and augmentation differences,
the map induced by a continuous group homomorphism
and a local coefficient map is local: it carries
each indicated generator into the closed target
maximal ideal and preserves units.

Suppose $\alpha,\delta,b,c,E$ are bounded over $D$,
with the two adjacent multiplication laws above and
\[
 E(gh)=E(g)+E(h)+c(g)\delta(g)^{-1}b(h)\delta(h)^{-1}.
\]
Assume that $\mathfrak q=\lambda^{-1}(\mathfrak n)$
satisfies the smoothness implication above and at
each $v\in S$ some local $g_0$ has
$\alpha(g_0)-\delta(g_0)$ a unit. The latter condition
is precisely local nontriviality of the residual
ratio. For an ordered list where for each $l>1$
there is a unique earlier index $i$ whose ratio
prime contains $\zeta$, if that prime satisfies
both conditions and every consecutive ratio prime
contains $\zeta$, then $i=l-1$ by uniqueness.
This explains the use of adjacency without asserting
the existence of such a list.

Let $\theta:\prod_{v\in S}H_v\to(R,+)$ be a
homomorphism. On the local group write $\theta_v$
for its pullback through the $v$th factor. Suppose
at each place one of the following pairs of equations holds for
a constant $s$ depending on the place:
\[
 \begin{array}{lll}
 \text{upper:}& c=s(\alpha-\delta),&
                    \theta_v=E-sb/\delta,\\
 \text{lower:}& b=s(\alpha-\delta),&
                    \theta_v=E-sc/\delta .
 \end{array}
\]
Require the indicated side at primes above $p$,
and allow either side elsewhere. Finally assume
the reductions of $B=b/\delta$ and $C=-c/\alpha$
are nonzero in their respective split class spaces
for the specified local choices. Then
\[
 \lambda(\zeta)=0,\qquad
 \theta(u)=w\,d_{\eta_u}\zeta\quad(u\in U)
               \quad\text{for a single }w\in R^\times .
\]
In particular some $u_0\in U$ has $\theta(u_0)$
a unit.

To prove this, inversion in $G$ shows
$\delta(g)^{-1}=\delta(g^{-1})$ and similarly for
$\alpha$, so both normalized cocycles are bounded
over $D$. The multiplication laws give
$\mathrm dE=C\smile B$ and the displayed identities give
exactly the upper and lower splittings. The proof
of change of rings applies first with the supplied
partition, since moving places away from $p$ leaves
the balance unchanged.

We show that away from $p$ we may replace the upper condition by the lower one. When $b(gg_0)=b(g_0g)$ holds on
the local group, the multiplication law immediately
gives $b=t(\alpha-\delta)$ for
$t=b(g_0)/(\alpha(g_0)-\delta(g_0))$. Here is an
argument without that commutation hypothesis.
Write $\chi=\alpha/\delta$ and put
$B_1=B-t(\chi-1)$, so $B_1(g_0)=0$.
Suppose inductively that its values lie in
$\mathfrak n^j$, beginning with $j=0$.
Its reduction in $\mathfrak n^j/\mathfrak n^{j+1}$
is a bounded cocycle for the residual character.
Indeed its values generate a submodule of a finite
$A$-module, hence a finitely generated closed
submodule with the induced topology by compactness.
The quotient layer is a vector space over $k$.
The same finite coordinate argument used for
residue extensions expresses this cocycle in
finitely many coordinates over
$K=\operatorname{Frac}(A/\mathfrak q)$.

Local degree one for the residual character over
$K$ vanishes here. Degree zero is zero by $g_0$,
degree two is zero by duality and nontriviality of
the inverse character, and the local Euler
characteristic in dimensions is zero away from $p$.
Thus each coordinate is a coboundary. Its value
at $g_0$ forces its constant to vanish. This proves
the induction step, so $B_1=0$ by nilpotence.
Now $s b=t c$ gives precisely the lower correction
with constant $t$.

For either normalized cocycle, vanishing modulo
$\mathfrak n$ on $\ker\pi$ would make its reduction
factor through the abelian group $H$. Comparing
the two orders of multiplication with a fixed
element where the residual character differs from
one shows it is a coboundary. At every prescribed
splitting place the splitting constant is unique
by local nontriviality, so the original reduced
split class would be zero. This proves both unit
conditions on $\ker\pi$. The smoothness argument
gives a unit derivative, and specialization to a
local algebra now proves the formula since
$\theta(u)$ is the sum of the corrected local
values. In particular, applied to a residual
$\overline{\theta}_j$ satisfying these hypotheses,
the formula gives a unit value of $\theta_j$ in
the original local ring by reduction. A prescribed
$u$ works exactly when its own derivative has
nonzero residue.

\paragraph{Dimension of the Selmer spaces in both orders.}
Keep the preceding ordinary number field setting
and suppose that $S$ also contains a place away
from $p$. Take characters $\alpha_1,\ldots,\alpha_N$
over a field $k$ of characteristic $p$. For $i<l$
let $\lambda_{il}:A\to k$ give the ratio
$\chi_{il}=\alpha_i/\alpha_l$ on $[\pi(g)]$,
and put $\mathfrak q_{il}=\ker\lambda_{il}$.
Suppose that for each $l>1$ exactly one $i<l$
has $\zeta\in\mathfrak q_{il}$, that this holds
for $i=l-1$, and that at these consecutive pairs
the smoothness and local nontriviality conditions
above hold. We use the latter condition only for
consecutive pairs.

For $i\ne l$ consider functions $b$ satisfying
\[
 b(gh)=\alpha_i(g)b(h)+b(g)\alpha_l(h)
\]
such that $b/\alpha_l$ is bounded over $A$ and
splits at the lower places over $p$ if $i<l$,
at the upper places over $p$ if $i>l$. Use
$\lambda_{li}$ and the inverse universal character
for the latter boundedness convention. Then the
space modulo the line $k(\alpha_i-\alpha_l)$ has
dimension $1$ if $|i-l|=1$ and $0$ otherwise. In particular there
is a fixed $b_0$ for each ordered pair such that
every such $b$ has the form
\[
 b=a b_0+c(\alpha_i-\alpha_l),\qquad a,c\in k,
 \qquad a=0\quad\text{if } |i-l|>1.
\]
The same upper bounds apply to entries bounded over
the auxiliary ring, provided the characters are
bounded there and the ratio map factors as in the
change of rings argument. Indeed apply the normalized
pair part of that argument with all tame places
assigned to the side where no splitting is required.
Both choices preserve balance.

To prove the assertion, fix $i<l$ and write
$\chi=\chi_{il}$. First retain the splitting constants
and impose all lower conditions on $\chi$ and all
upper conditions on $\chi^{-1}$. These two spaces
have the same dimension by the balanced calculation
over $\operatorname{Frac}(A/\mathfrak q_{il})$
and scalar extension. This equality holds even
when the characters have local invariants. The
first space is the kernel of $\lambda_{il}(M)$,
so their common dimension is positive exactly when
$\lambda_{il}(\zeta)=0$.

Suppose $\chi$ is trivial at some place in $S$.
If it is globally nontrivial, take the zero cocycle
with splitting constant one at that place and zero
elsewhere, in the first space for a lower place
and the second for an upper place. This is a
nonzero class since a global translation preserving
the zero cocycle must be invariant and therefore
zero. If $\chi$ is globally trivial, there are at
least two lower places, one above $p$ and one away
from $p$. Give them distinct splitting constants
for the zero cocycle. A simultaneous translation
cannot remove their difference. Thus again the
determinant vanishes. By the hypothesis on its
zeros this would require $i=l-1$, contradicting
local nontriviality there. This proves local
nontriviality for every ordered pair.

The common dimension is therefore zero for
nonconsecutive pairs. At consecutive pairs it is
exactly one. Indeed a direction with nonzero
derivative of $\zeta$ exists by smoothness and
the Kummer argument. As $\zeta$ is a unit times
$\det M$, the determinant has nonzero derivative
there too. If the corank were at least two every
cofactor would vanish, contradicting the derivative
formula. This uses the forward ratio matrix only;
the reverse dimension comes from the complementary
local conditions for the Tate dual, which is the
inverse character because $\mu_p\subset F$.

Finally, all required splittings are unique by
local nontriviality, and at places away from $p$
they exist automatically by the local degree-one
vanishing just proved, applied also to the inverse
character. Thus forgetting the constants and
requiring splitting only above $p$ gives exactly
the same spaces modulo coboundaries. Division by
$\alpha_l$ converts the displayed multiplication
law into the cocycle law and takes
$c(\alpha_i-\alpha_l)$ to the coboundary of $c$.
This proves the formula by lifting a basis in the
one-dimensional case and taking $b_0=0$ otherwise.
The result permits a nonzero adjacent class in
either order. It does not force a specified matrix
entry to represent that class.

\paragraph{Uniqueness of normalized flags.}
We give the deformation argument, including the
initial comparison over the residue field. Keep
the hypotheses of the preceding dimension calculation
on the residual characters $\alpha_i$. Assume they
factor through $\pi:G\to H$ and use the auxiliary
ring $D$ with the stated factorization and boundedness
for all residual characters and forward ratio maps.
Write $J=\prod_{v\in S}H_v$, denote the product
map to $H$ by $\alpha_J$, and fix a set section
$\sigma:H\to J$ of this surjection.

Let $R$ be local with residue field $k$ and nilpotent
maximal ideal $\mathfrak n$, with a given $D$-algebra
structure inducing that on $k$. Fix the local diagonal
characters on $H_v$ lifting the restrictions of the
$\alpha_i$. At $v\in S_+$ use upper triangular local
arrays and at the other places over $p$ use lower
triangular ones. Fix either orientation at each
remaining place. Consider the following data:
\begin{itemize}
\item Cut parameters $t_j\in\mathfrak n$ and a homomorphism
$X=(Y,e)$ from $G$ for the divided law at $t$,
with entries bounded over $D$ and residual diagonal
$\alpha_i$.
\item Oppositely triangular unipotent intertwining matrices $K_v$
with zero extra coordinates, such that
$X(g)K_v=K_v X_v(g)$ locally in the divided law.
Here $X_v=(Y_v,e_v)$ has the prescribed triangular
orientation and diagonal. Its $j$th extra coordinate
is the product of the diagonal entries after $j$
times $\theta_j(\iota_v g)$, where $\iota_v g$
denotes the local abelian pro-$p$ image in $J$.
\item Functions $\theta_j$ on $J$ satisfying the
multiplication law above and the cut identities
$C_j(u)(1-t_j\theta_j(u))=1$ on $U$, with $C_j$
fixed by the local diagonal characters.
\end{itemize}
Assume each $\theta_j$ has a unit value on $U$,
as supplied under the adjacent hypotheses above.
For each ordered adjacent pair fix $\gamma_{il}\in
\ker\pi$ and impose $Y_{il}(\gamma_{il})=1$.
Fix one place of each orientation and impose
$K_v=1$ at these two places. Finally impose
$\theta_j(\sigma(h))=0$ for every $h\in H$.
There is at most one such system.

Compare two systems, denoting the second by primes.
Suppose they agree modulo $\mathfrak n^a$, starting
with $a=0$ where this imposes nothing. Work modulo
$\mathfrak n^{a+1}$. The differences lie in the
$k$-space $W=\mathfrak n^a/\mathfrak n^{a+1}$.
In this quotient $t_j=t'_j$: for $a=0$ both vanish,
and otherwise subtraction of the cut identities gives
\[
 (t_j-t'_j)\theta'_j(u)=-t_j(\theta_j(u)-\theta'_j(u))=0 .
\]
Choose a unit value for the second system. In
particular the two divided laws now coincide.

It suffices to test differences by every $k$-linear
functional $W\to k$. Such a projection of a global
entry difference is bounded over $D$. Indeed after
reduction modulo $\mathfrak n^{a+1}$ the two entries
lie continuously in a common finitely generated
$D$-module. Its submodule generated by their
differences is finitely generated by Noetherianity
and carries the induced topology by the Artin--Rees
lemma applied to $\mathfrak b$ in $D$
(\href{https://stacks.math.columbia.edu/tag/00IN}{The Stacks
Project, Lemma 10.51.2}). The projection is $D$-linear there.
Write $y,k_v,b_v$ for the projected differences of
$Y,K_v,Y_v$, respectively, taking first minus second.
Write $*$ for the residual divided product at zero
parameters. The exact difference of two products,
expanded with the first left and second right factors,
gives
\[
\begin{split}
 y(gh)&=\bar Y(g)*y(h)+y(g)*\bar Y'(h),\\
 \bar Y(g)*k_v+y(g)*\bar K'_v
   &=\bar K_v*b_v(g)+k_v*\bar Y'_v(g).
\end{split}
\]
This uses $\mathfrak n W=0$, and works even for
$a=0$ without dropping any product of differences.
The diagonal of $*$ multiplies entrywise. Thus
$y_{ii}/\alpha_i$ is additive and is zero locally
by the second equation since both intertwining matrix diagonals
are one and the local diagonals agree. This additive
character factors through $H$. Indeed it is continuous
into a Hausdorff finitely generated $D$-module, and reduction through its discrete
adic quotients gives finite images of exponent $p$.
These quotients separate points. Surjectivity of
$\alpha_J$ gives $y_{ii}=0$.

Induct on $|i-l|$ simultaneously for $y$ and all
$k_v$, whose diagonals already vanish. In the
$(i,l)$ entry of $*$ only indices in the closed
interval with those endpoints contribute. The first
equation therefore gives the extension law for
$y_{il}$, since interior terms involve a shorter
difference. Whenever the local orientation forbids
$(i,l)$, the second gives
\[
 y_{il}(g)=-(k_v)_{il}(\alpha_i(g)-\alpha_l(g)).
\]
Indeed interior terms involving $y$ or $k_v$ vanish
by induction, and in $\bar K_v*b_v$ the local
entries $(b_v)_{ml}$ vanish for interior $m$ by
triangularity. The endpoint terms use the zero
diagonals of $k_v,b_v$ and the unit intertwining matrix diagonals.
This supplies all required splittings above $p$.

For a nonadjacent pair the dimension calculation
now gives $y_{il}=c(\alpha_i-\alpha_l)$. For an
adjacent pair the residual entry $\bar Y_{il}$
itself represents a generator: the same endpoint
calculation without differences gives the extension
law and the forbidden-side splittings, and its
value at $\gamma_{il}$ is one whereas every
coboundary vanishes there. Since $y_{il}(\gamma_{il})=0$,
its coefficient along that generator is zero.
Thus the same formula holds in both cases. At the
fixed place forbidding $(i,l)$ the intertwining matrix difference
vanishes, so local nontriviality gives $c=0$.
At every other forbidding place the displayed
identity then forces $(k_v)_{il}=0$; elsewhere this
entry is zero by the opposite orientation of the
intertwining matrix. This completes the induction. Separation by
linear functionals gives equality of $Y,K_v$ and
hence of all local arrays in the quotient.

For a fixed cut project the remaining differences
of $e_j,\theta_j$ to $d,\tau$ respectively, and put
$\chi_j=\prod_{i>j}\alpha_i$. In the product law
the polynomial defect cancels since the arrays now
agree, and the terms multiplied by $t_j$ have zero
difference. Reduction of the trailing minor gives
$\chi_j$, so
\[
 d(gh)=\chi_j(g)d(h)+d(g)\chi_j(h),\qquad
 \tau(ab)=\tau(a)+\tau(b).
\]
In the intertwining equation the two defects again cancel
upon subtraction and the intertwining matrix trailing minor is
one. Thus $d(g)/\chi_j(g)=\tau(\iota_v g)$ locally.
As in the diagonal case $d/\chi_j$ descends to a
character $\phi$ on $H$. Consequently
$\tau=\phi\circ\alpha_J$ since the local maps onto
the factors of $J$ are surjective. Evaluation on
$\sigma$ gives $\phi=0$, so both differences vanish.
This proves equality at the next precision for all
coordinates. Nilpotence finishes the proof.

\paragraph{Normalizing an existing system.}
Now require $\sigma$ to be a continuous group
homomorphism. Start with the preceding data before
the three normalizations, requiring only that each
ordered adjacent entry take a unit value somewhere
on $\ker\pi$. We show that the normalizations can
be imposed without changing the characteristic
polynomials of $M_t(Y(g))$. Consequently any two
such systems for the same prescribed data give
identical characteristic polynomials, provided
the hypotheses of uniqueness hold.

Indeed the elements $\gamma_{il}$ can be chosen
simultaneously for two systems. For a fixed ordered
adjacent pair the two residual entries on $\ker\pi$
are additive by the adjacent multiplication law
and triviality of the residual diagonals there.
Take an element for each. If neither works for both,
their product works for both by additivity.

For a cut parameter $t$ write
$x\circ_t y=x+y-txy$. This is an abelian group
law on $R$, since $1-tx$ is a unit and the inverse
is $-x/(1-tx)$; associativity follows by expansion.
The homomorphisms $\theta_j$ to these groups are
locally constant even without a continuity assumption.
Indeed $p\in\mathfrak n$ and the $p$-fold sum of
$x\in\mathfrak n^b$ lies in $\mathfrak n^{b+1}$
for $b\ge0$: its linear term is $px$ and all
higher terms contain $t$. Thus a fixed $p$-power
kills the group. Each $H_v/H_v^p$ is finite as
proved above, and raising to $p^i$ maps this quotient
onto $H_v^{p^i}/H_v^{p^{i+1}}$. Hence every fixed
$p$-power subgroup of $J$ is closed of finite index
and therefore open.

The elements with identity array and extras $c_j$
are central by the product formula, with component
laws $\circ_{t_j}$. Multiply $X(g)$ by the central
element with coordinates
$\theta_j(\sigma(\pi(g))^{-1})$. These coordinates
are locally constant and give a homomorphism, so
boundedness and multiplicativity persist. Replace
$\theta_j(a)$ by
\[
              \theta_j\bigl(a\,\sigma(\alpha_J(a))^{-1}\bigr).
\]
This vanishes on the section and agrees with the
old function on $U$. The local rule holds because
central multiplication adds
$(m_j-t_je_j)c_j$ to $e_j$, and the local minor
$m_j$ is the prescribed diagonal product. The
arrays are unchanged.

We record the factorization needed to change intertwining matrices.
Write $*$ for the divided array product at $t$.
For either chosen triangular orientation each unit
array is uniquely $L*B$ with $L$ opposite unipotent
and $B$ triangular invertible in the chosen orientation.
Indeed the residual diagonal entries are nonzero
since diagonal evaluation modulo $\mathfrak n$ is
multiplicative. At zero parameters a product of
oppositely triangular arrays has no strictly interior
contributions: a monotone path cannot use two
strict steps of opposite directions. Thus the
entries of $B$ on its side including the diagonal
are prescribed directly, and on the other side
$L_{il}$ is the prescribed entry divided by $B_{ll}$.
For the lift from precision $a$ to $a+1$, $a\ge1$,
lift the two factors arbitrarily within their shapes.
Multiply the error on the left by $L^{-1}$ and
on the right by $B^{-1}$. Split this error uniquely
as $P+Q$ with $P$ strictly opposite and $Q$
triangular in the chosen orientation. Replacing
the factors by $L*(1+P)$ and $(1+Q)*B$ corrects
the error since $P*Q=0$ at this precision.
Conversely every correction has this form by
multiplication by the two inverses. This proves
existence and uniqueness by nilpotence. Products
and inverses within one triangular orientation are
ordinary triangular operations by the path formula.

Write $K_+,K_-$ for the intertwining matrices at the distinguished
upper and lower places. Factor
$K_+^{-1}*K_-=L*B$ with $L$ upper unipotent and
$B$ lower triangular. Then
\[
              V=K_+*L=K_-*B^{-1}
\]
belongs to both required cosets. Lift $V$ to an
element $\widetilde V$ of the divided group with
zero extras. Such a lift is invertible: lifting
the inverse array gives products in both orders
with identity array, hence invertible central
elements. Conjugate $X$ to
$\widetilde V^{-1}X\widetilde V$. At each place
factor $V^{-1}*K_v=K'_v*B_v$ in its local
orientation. Give $K'_v$ zero extras and put
$\widetilde B_v=(K'_v)^{-1}\widetilde V^{-1}K_v$
in the full group. The new local element is
$\widetilde B_v X_v\widetilde B_v^{-1}$. On a
triangular subgroup the polynomial defect vanishes
identically by the triangular minor identity before
specialization. Thus the extras divided by their
unit trailing minors multiply by $\circ_{t_j}$,
so conjugation preserves these normalized extras
and the diagonals. At both distinguished places
$K'_v=1$ by factorization uniqueness. Conjugation
preserves the residual diagonal, and on $\ker\pi$
it multiplies a residual adjacent entry by
$\bar V_{ll}/\bar V_{ii}$, by comparing the two
endpoint terms in $V*Y'=Y*V$. All selected values
therefore remain units.

Conjugate once more by a diagonal with entries
$d_i$, starting with $d_1=1$ and setting
$d_{j+1}=d_j/Y_{j,j+1}(\gamma_{j,j+1})$ for the
current array. This preserves both identity intertwining matrices
and sets the upper adjacent values to one. Write
$s_j=Y_{j+1,j}(\gamma_{j+1,j})$ after this step.
Replace $t_j$ by $s_jt_j$, divide every lower array
entry $(i,l)$ by $\prod_{l\le j<i}s_j$, including
in all intertwining matrices, and divide $e_j,\theta_j$ by $s_j$.
This sets the lower adjacent values to one. The
represented ordinary matrices are unchanged, and
the path formula intertwines the two divided
products since each downward crossing contributes
its corresponding factor. The trailing minors are
unchanged, so the polynomial defect scales by
$s_j^{-1}$: verify this first with indeterminate
parameters and invertible indeterminates $s_j$ by
cancelling $t_j$ there, then specialize. The other
terms of the extra product law scale by the same
factor. All cut identities and unit conditions
persist, and the section values remain zero.
The fixed changes of basis and rescalings preserve
boundedness by the polynomial formulas.

Under $M_t$ both conjugations were ordinary
similarities and the other operations left the
ordinary matrices fixed. The normalized systems
coincide by uniqueness, proving the assertion.
This comparison starts with existing systems and
does not construct one from diagonal characters
alone.

\paragraph{From spanning arrays to the normalized comparison.}
We now start one step earlier. Retain the residual
and continuity hypotheses of the preceding comparison,
including the continuous group section. Suppose the
global homomorphism $X=(Y,e)$, parameters and intertwining matrices
are given, with the prescribed local triangular
arrays and diagonals, but with no functions $\theta_j$
specified. Assume that the arrays $Y(g)$ span the
whole free module of divided arrays over $R$. This
condition concerns the entries before application
of $M_t$. We show that it supplies the elements and
that the local extras supply the missing functions.

In fact, for pairwise distinct residual diagonal
characters, full span is equivalent to the existence
for each ordered adjacent pair $(i,l)$ of a $g$ in
$\ker\pi$ with $Y_{il}(g)$ a unit. For necessity
let $b=\bar Y_{il}$ and suppose $b$ vanishes on
$\ker\pi$. For $g,h\in G$ the element
$gh(hg)^{-1}$ lies in that kernel. Thus $b(gh)=b(hg)$
by the adjacent product law, giving
\[
 b(h)(\alpha_i(g)-\alpha_l(g))
       =(\alpha_i(h)-\alpha_l(h))b(g).
\]
Choose $h$ separating the two characters. This
relation in the entries of $\bar Y(g)$ is linear,
and fails on the matrix unit $E_{il}$, contrary
to residual full span.

Conversely let $L$ be the span of the residual
arrays. It is a unital algebra for the product at
zero parameters. Let $F^r$ consist of arrays supported
on $|i-l|\ge r$. Then $F^r*F^s\subseteq F^{r+s}$
by the monotone path formula. The diagonal image of
$L$ contains the coordinate idempotents. For index
$i$ choose for every $l\ne i$ an element $g_l$
separating the two characters and take the product
in $L$ of
\[
 \frac{\bar Y(g_l)-\alpha_l(g_l)1}
      {\alpha_i(g_l)-\alpha_l(g_l)}.
\]
Call the resulting lift $P_i$. For an element $g$
at $(i,l)$ the element
$P_i*(\bar Y(g)-1)*P_l$ equals
$\bar Y_{il}(g)E_{il}$ modulo $F^2$ since the middle
factor has zero diagonal. After division by this
nonzero scalar we have every adjacent matrix unit
modulo $F^2$. Products along the monotone path from
$i$ to $l$ now give $E_{il}$ modulo $F^{r+1}$ for
$r=|i-l|>0$. Successively subtracting these lifts
gives $L$ equal to the whole algebra since $F^N=0$.
Select $N^2$ residual arrays forming a basis.
Their coordinate determinant lifts to a unit,
proving full span over $R$.

For each local conjugate $X_v=(Y_v,e_v)$ form
$e_{v,j}/\prod_{i>j}(Y_v)_{ii}$. This is a homomorphism into
$(R,\circ_{t_j})$ by vanishing of the triangular
defect. Its kernel is closed: it is the zero set
of the local extra coordinate, which is bounded
over $D$ by the fixed conjugation formulas. Hence
it factors through $H_v$. Indeed the quotient by
its kernel is profinite abelian of bounded $p$-power
exponent by the calculation above. All its finite
quotients are $p$-groups. Combine these homomorphisms
over the finitely many factors of $J$ using
$\circ_{t_j}$ to obtain $\theta_j$. This construction
does not require vanishing on local torsion.

To verify the cut identities, the global characters
$\det M_t(Y)$ and $m_j(Y)-t_je_j$ have closed kernels
by boundedness. Each reduces to a product of the
$\alpha_i$ and therefore factors through $H$ already
before reduction. Indeed let $Q$ be the quotient of
$G$ by the kernel of the character in question.
It is profinite abelian. The image of $\ker\pi$
in $Q$ is closed and has bounded $p$-power exponent,
since its character values lie in $1+\mathfrak n$
and $(1+\mathfrak n^b)^p\subseteq1+\mathfrak n^{b+1}$
for $b\ge1$. The remaining quotient is a quotient
of $H$. Thus every finite quotient of $Q$ has
$p$-power order, proving the claim. Multiplying
the triangular local values on $U$ gives the full
product identity and the cut identities as above.

Finally reduce the local formulas modulo
$\mathfrak n$. The adjacent entries on $\ker\pi$
just found show that the two residual classes at
each cut are nonzero, since a coboundary vanishes
there. The adjacent-character formula supplies a
unit value of each $\theta_j$ on $U$. Hence the
normalization and uniqueness arguments apply.

It follows that if one such system realizes given
Hecke polynomials away from $S$ as
$\det(1-TM_t(Y(\Phi_v)))$, every such system with
the same prescribed data realizes them. Here $\Phi_v$
uses the fixed Frobenius convention. This implication
requires a matching system to begin with. Residual
full span and uniqueness alone neither produce a
Galois representation from Hecke polynomials nor
show that a given character point belongs to the
support of an automorphic family.

\paragraph{A conditional criterion for membership in the family.}
We isolate the geometric hypotheses from the comparison
of flags. Let $R$ be Artinian local as above. A
point $x$ is a ring map from a fixed parameter
algebra to $R$ specifying the local characters
$\chi_i^x:J\to R^\times$ and the ratio maps by
evaluation. Work at one fixed residual point as
in the preceding comparison. The character on $H$
at index $i$ is $\chi_i^x\circ\sigma$; the ratio
map on $A$ is induced by the quotient of these
characters in the indicated order. Assume the
boundedness and local factorization hypotheses
above for the points in use. Write
$\lambda_j^x$ for the forward ratio map at cut $j$.
Suppose a family is specified by proper ideals
$I(x)\subset R$, with membership meaning $I(x)=0$.
Require that under the quotient and projection maps
used below the ideal at the image point is generated
by the image of the original ideal.

Choose $a_j\in U$ with nonzero residual derivative
at cut $j$, and write
\[
              q_j(x)=\chi_{j+1}^x(a_j)-1 .
\]
These lie in $\mathfrak n$ since the residual
characters factor through $H$. For any system as
above with full span, $\theta_j(a_j)$ is a unit by
the residual adjacent formula. We impose two
additional conditions on the systems in this
paragraph: the $\chi_i^x$ kill torsion in $J$,
and the $\theta_j$ vanish there. These conditions
are preserved by normalization. In particular the
section twist evaluates $\theta_j$ at the image
of its argument under a group homomorphism, which
preserves finite order.

Here are sufficient independent hypotheses.
\begin{enumerate}
\item A point in the family over an Artinian quotient
of $R$ lifts to one in the family over $R$ with
any prescribed lifts in $\mathfrak n$ of its
coordinates $q_j$.
\item For such a lifted point there exists a system
with the preceding data and normalizations available,
including the torsion conditions, whose characteristic
polynomials match the prescribed Hecke polynomials.
\item Fix a continuous additive $\delta:H\to\Z_p$
such that $\bar\delta=\eta_s$ for a torsion element
$s\in U$. In characteristic $p$ assume the following
inclusion for the points $z$ under consideration:
\[
 I(z)\ \subseteq\
 \bigl(\chi_i^z(u)-1,\ \chi_i^z(b)-1,\
           \lambda_j^z(\zeta),\ \lambda_j^z(D_\delta\zeta)
       : u\in U,\ b\in J_{\rm tors},\ i,j\bigr).
\]
Here the generators range separately over all
indices and cuts. It suffices to have the inclusion
over local rings with square-zero maximal ideal.
\end{enumerate}
Under these hypotheses a point $x$ admitting a
spanning system with the indicated torsion conditions
belongs to the family, and that system matches its
Hecke polynomials.

First consider such a system in characteristic $p$
with all $q_j(z)=0$. Write $C_j=\prod_{i>j}\chi_i^z$
and $C_N=1$. Descending on $j$ gives $t_j=0$.
Indeed if the later parameters are zero the cut
identity gives $C_{j+1}=1$ on $U$, so
$C_j(a_j)=1$ by $q_j(z)=0$. Thus
$t_j\theta_j(a_j)=0$, proving the step. With all
parameters zero the global diagonal entries are
characters, and conjugation preserves them. They
factor through $H$ by the closed-kernel argument
for the trailing characters, since they have the
same residual factorization. Their local values
therefore give $\chi_i^z=1$ on $U$, and their
global values equal $\chi_i^z\circ\sigma$ pulled
back along $\pi$.

The adjacent product and correction formulas now
hold over the whole target ring: their derivation
at zero parameters used only polynomial identities
and division by diagonal units. The elements giving units
on $\ker\pi$ persist, and local separation holds
by the common residual point. The local algebra
calculation gives $\lambda_j^z(\zeta)=0$ and
$d_{\eta_s}\zeta=0$ since $\theta_j(s)=0$.
The latter derivative equals
$\lambda_j^z(D_\delta\zeta)$ by the coefficient
calculation. The torsion conditions and the third
hypothesis thus imply $I(z)=0$ in the square-zero
case needed below.

Now put $L=I(x)\subseteq\mathfrak n$. By compatibility
the reduction modulo $L$ belongs to the family.
By the first hypothesis lift it to $x'$ in the
family with $q_j(x')=q_j(x)$ for every $j$. Use
the second hypothesis at $x'$ and normalize the
two systems with common choices. Their reductions
modulo $L$ coincide by uniqueness, since the
parameter maps there agree. Form the fibre product
\[
 B=R\times_{R/L}R,\qquad
 z(\mu)=(x(\mu),x'(\mu)).
\]
This ring is local since a pair is invertible
exactly when its common residue is nonzero. It is
Artinian as a submodule of $R^2$ over the diagonal
copy of $R$. The two systems pair coordinate by
coordinate to a system over $B$: all identities
hold by projection, and boundedness follows by
taking the paired finite modules and restricting
to their intersection with $B$ using Artin--Rees.
The common residual arrays span, hence so do the
paired arrays by the determinant argument. The
residual factorization through $D$ works diagonally
since the two residue maps agree.

Use the surjective ring map
\[
 B\longrightarrow k\oplus L/\mathfrak n L,\qquad
        (r,r')\longmapsto(\bar r,[r-r']),
\]
where the second summand has square zero. Indeed
$r s-r's'=r(s-s')+s'(r-r')$, and one may choose
$r$ lifting the desired residue and $r'$ differing
by any prescribed representative. The target has
characteristic $p$ and all the coordinates $q_j$
map to zero since they are equal in both components
and have zero residue. The preceding argument gives
membership there. Consequently every $(r,r')\in I(z)$
has $r-r'\in\mathfrak n L$. The second projection
gives $r'=0$ since $I(x')=0$. The first generates
$L$, so $L\subseteq\mathfrak n L$. Iteration and
nilpotence give $L=0$. Now one can apply the second
hypothesis at $x$ itself, or take $x'=x$ since
$x'\equiv x\bmod L$. Characteristic polynomial
invariance proves the matching assertion.

The use of a matching system before the contraction
was confined to a point already in the family.
The argument does not prove the lifting property,
the existence of matching systems there, or the
ideal inclusion from the flag equations alone.

\paragraph{Prescribing the character values in mixed characteristic.}
Here is a sufficient criterion for the first hypothesis.
It allows a chart centred away from the origin of
a formal torus. Evaluating an infinite
series term by term in an Artinian target would
require justification.

Let $O$ be a ring on which multiplication by $p$ is
injective, with $O/pO$ a perfect field. Put
$B=O[[X_1,\ldots,X_d]]$. For a surjection $R\to S$
of Artinian local rings of residue characteristic $p$
and a ring map $B\to S$, there is a unique lift
to $R$ with arbitrarily prescribed lifts of all the
$X_i$. No locality of the map from $B$ is needed.

Indeed, for kernel $J$, pass successively from
$R/J$ to $R/\mathfrak n J$ and then through
$R/\mathfrak n^iJ$ until reaching $R$, where
$\mathfrak n$ is the maximal ideal of $R$. Each step
has square-zero kernel killed by $p$. Thus assume
$J^2=pJ=0$. Form $E=B\times_S R$ and denote the
chosen pairs lifting the variables by $x_i$. The
kernel of $E\to B$ is $J$, and $J\cap pE=0$:
if $pe$ maps to zero, injectivity on $B$ forces
$e\in J$. Consequently
\[
 E \longrightarrow B\times_{B/pB}(E/pE)
\]
is an isomorphism. For surjectivity lift the second
component to $E$ and correct its first component
by $p$ times a lift of the discrepancy divided by $p$.
It suffices to split $E/pE\to B/pB$ carrying each
variable to the class of $x_i$.

Write $C=B/pB$. The rule $c\mapsto\widetilde c^p$,
using any lift to $E/pE$, is a ring map by
characteristic $p$ and $J^2=0$. On $C^p$ this
gives a section $c^p\mapsto\widetilde c^p$, since
$C$ is reduced. Grouping series by their exponent
vectors modulo $p$ and taking coefficient roots
gives the unique expansion
$\sum_{0\leq\alpha_i<p} c_\alpha^p X^\alpha$.
Hence over $C^p$ the variables generate with only
the relations $T_i^p=X_i^p$: reduction by these
monic relations leaves just the displayed basis.
The classes of $x_i$ satisfy the relations, proving
existence and uniqueness. This also proves
compatibility with a fixed lift on $O$ when one
is specified, by the same uniqueness with $d=0$.

Now let $A$ be a local chart after killing torsion,
with residue map $z:A\to k$. Suppose $B\to A$
has the following property for the small extensions
above: a map $A\to S$ lifts uniquely once its
restriction to $B$ has been lifted. For example,
localization has this property because units lift
modulo nilpotent ideals. Let the family in this
chart be $A/(f_1,\ldots,f_h)$ and choose representatives
of the $q_j$ in $A$. Assume the list
$w=(f_1,\ldots,f_h,q_1,\ldots,q_n)$ lies in
$\ker z$. Suppose its ideal contains $h+n$ elements
$e_i$ for which the functionals $D\mapsto D(e_i)$
are independent on the $k$-space of derivations
$A\to k$ at $z$. Then every local family point
over $S$ lifts with the prescribed $q_j$.

To see this, write $e_i=\sum_l a_{il}w_l$.
Differentiation gives $D(e_i)=\sum_l z(a_{il})D(w_l)$.
Thus evaluation on $w$ is surjective onto $k^{h+n}$,
since the same holds for $e$ by independence and
the matrix is square. Choose derivations $D_l$
dual to $w$. In a step with $\mathfrak n J=0$,
first lift the map on $A$ arbitrarily by the two
lifting properties. Call this lift $u$ and let
$\delta_l\in J$ be the desired value of $w_l$
minus $u(w_l)$, prescribing zero on the equations.
Then
\[
                 a\longmapsto u(a)+\sum_l D_l(a)\delta_l
\]
is the required lift. Indeed $J$ is a $k$-space
through the induced residue field embedding,
so the Leibniz rule and $J^2=0$ give multiplicativity.
The derivations vanish on $O$ since they kill $p$
and every element modulo $p$ there is a $p$th power.
Iteration proves the assertion. If each point under
consideration factors through such a chart and
composition back to the parameter algebra preserves
family membership and the $q_j$, this proves the
first hypothesis. The chart description, the count
of equations and the independent differentials
must still be verified for the particular family.

\paragraph{Counting equations by cutting the last character.}
We give a criterion for the count in the preceding
criterion. Work before quotienting by the torsion equations.
At level $n$ (with $n+1$ characters) let $R$ be a
Noetherian local chart ring with maximal ideal
$\mathfrak m$ containing $p$, and let $T\subseteq X
\subseteq\mathfrak m$ be the torsion and family ideals.
Suppose that at level zero $X$ is generated modulo
$T$ by $s$ elements. For $n>0$ write $X^-$ for
the ideal extended from the truncated family,
with the truncated torsion ideal mapping into $T$.
Let $G\subseteq\mathfrak m$ be generated by the
last character differences $u_b=\chi_{n+1}(b)-1$
on the unit subgroup (numbering characters from one).
Assume at each positive level the following conditions.
\begin{enumerate}
\item For an ideal $H$ and a boundary ideal
$\mathfrak b\subseteq G$ one has
\[
 X=H:\mathfrak b^\infty
   =\{r:\mathfrak b^k r\subseteq H
                     \text{ for some }k\geq0\}.
\]
The containment holds in particular for a boundary
product having $G$ as one factor.
\item In $R/X$, writing bars for images, there are
coefficients $d_b$ with $d_a$ a unit for some $a$,
such that
\[
 d_a\bar u_b-d_b\bar u_a
       \in ((p)+\bar G)\bar G \qquad\text{for every } b .
\]
\item Modulo $T$, $G$ is generated by $s$ elements.
For two further elements $v,w$ one has the cut identity
\[
             X+G=X^-+T+G+(v,w).
\]
In an application with a measure these last two
equations are its augmentation and its integral
against the prescribed differential. The identity
is required as an equality of ideals, including
nilpotent information.
\end{enumerate}

Under these assumptions $X$ admits a list of
$h_n=(n+1)s+n$ generators modulo $T$. To prove this,
put $t=u_a$. The second condition gives
$\bar G=(\bar t)+\bar{\mathfrak m}\bar G$.
Thus $\bar G=(\bar t)$: the finite module modulo
$(\bar t)$ equals its maximal ideal multiple, and
in any such module a shortest nonempty generating
list is impossible. Indeed, expressing its last
member in terms of the list with coefficients in
the maximal ideal allows one to solve for it since
one minus its own coefficient is a unit.

Next $tr\in X$ implies $\mathfrak b r\subseteq
Gr\subseteq X$. For each generator of $\mathfrak b$
choose the saturation exponent for its product
with $r$. Taking a common upper bound $k$ gives
$\mathfrak b^{k+1}r\subseteq H$, whence $r\in X$.
This proves regularity of $t$ on $R/X$ without
using any lifting theorem. The saturation formula
itself persists under flat extension: for generators
$b_i$ of $\mathfrak b^k$, the colon at exponent $k$
is the kernel of $R\to\bigoplus_i R/H$ given by
$r\mapsto(b_i r)_i$. Flatness preserves this kernel,
and taking the increasing union commutes with
extension since ideal combinations are finite.
No such assertion is needed for arbitrary quotients.

By induction and the cut identity, $X+(t)$ is
generated modulo $T$ by $m=h_{n-1}+s+2$ elements
$g_i=c_it+x_i$ with $x_i\in X$. Expressing $t$
in this list modulo $T$ and cancelling $t$ modulo
$X$ shows that the $c_i$ generate the unit ideal
modulo $X$. Some $c_i$ is therefore a unit, say
$c_m$. Replace $g_m$ by $g=c_m^{-1}g_m$ and set
$Y=T+(g_i-c_i g:i<m)\subseteq X$. Then
$X+(t)=Y+(g)$. For $x\in X$ write $x=y+rg$
with $y\in Y$. Since $g\equiv t\bmod X$,
regularity gives $r\in X$. Thus $X=Y+gX$ and
$g\in\mathfrak m$. The finite module argument
above applied to $X/Y$ gives $X=Y$. The remaining
$m-1=h_{n-1}+s+1$ equations give the claimed count.

This is a generating bound. If the independent
differentials in the preceding criterion exist for
$h=h_n$, the bound is sharp on that chart:
fewer equations together with the $n$ character
values would span fewer than $h_n+n$ differentials
at the residual point. The proof separates the
boundary saturation, the unit derivative relation
and the cut identity from the subsequent lifting
argument. It does not construct the measure or
establish these three ingredients for the arithmetic family.

\paragraph{Independent differentials from ordered character ratios.}
We now supply the linear independence argument and
its ideal containment under explicit arithmetic hypotheses.
Use indices $1,\ldots,n+1$. Let $J$ be the local
abelian pro-$p$ group with a split quotient
$\pi:J\to H$, continuous homomorphic section $\sigma$
and kernel $U$. Take $s$ elements $b_l\in U$ and
continuous additive characters $\rho_l:J\to\Z_p$
with $\rho_l(b_m)=\delta_{lm}$. Work over the
completed group algebra $P=O[[J^{n+1}]]$, with $O$
a $p$-adically complete separated $\Z_p$-algebra.
Write $\chi_i$ for the universal character in position
$i$. Suppose $P\to R$ admits extensions of derivations
at the residue map to the chart $R$. This holds, for
instance, under the unique lifting property over $P$
for dual numbers $k[\epsilon]/(\epsilon^2)\to k$:
add $\epsilon$ times the given derivation to the residue
map on $P$ and lift the residue map on $R$.
Take $T$ generated by differences $[g]-1$ for torsion
elements $g$ of $J^{n+1}$ and put $A=R/T$.
All character expressions below are mapped to the
chart as necessary.

For each $j>1$ choose $i(j)<j$. Let
$\lambda_j:\Z_p[[H]]\to P$ be induced by
$h\mapsto\chi_{i(j)}(\sigma h)/\chi_j(\sigma h)$.
Let $\ell_j$ denote its specialization in $k$ and
$\mathfrak q_j=\ker\ell_j$. Using the coefficient
operators $D_f$ above, form the following list:
\[
 \chi_i(b_l)-1\quad(1\le i\le n+1,\ 1\le l\le s),
 \qquad
 Z_j=\lambda_j(\zeta),\quad
 W_j=\lambda_j(D_\delta\zeta)\quad(2\le j\le n+1).
\]
Assume for each $j$ the two-coefficient smoothness
implication above at $\mathfrak q_j$. Explicitly set
$P_\xi=D_\xi\zeta$, $Q_\xi=D_{\delta\xi}\zeta$
for continuous additive $\xi:H\to\Z_p$.
If $aP_\xi+bQ_\xi\in\mathfrak q_j$ for all $\xi$,
require $a,b\in\mathfrak q_j$. The one-coefficient
version sufficient for a unit derivative does not
suffice here. Indeed, there must be $\xi,\xi'$ with
\[
       P_\xi Q_{\xi'}-P_{\xi'}Q_\xi\notin\mathfrak q_j .
\]
Otherwise fixing $\xi$ and applying the implication
to $(-Q_\xi,P_\xi)$ puts every $P_\xi,Q_\xi$ in
$\mathfrak q_j$, contradicting the implication for
$(1,0)$. This proof also works if smoothness is
known at a larger proper ideal, since a determinant
outside that ideal is outside $\mathfrak q_j$.

For any additive continuous $\eta:J^{n+1}\to\Z_p$,
$D_\eta$ is a derivation of $P$. On finite quotients
modulo $p^m$ this follows from $\eta(gh)=\eta(g)+\eta(h)$
in the convolution sum, and passage to the limit
gives the claim. Its composition with the residue
map extends to $R$ and descends to $A$, since
$\eta$ kills torsion and the residue map kills $T$.
For a group map $\phi$ the identity
$D_\eta\phi_*=\phi_*D_{\eta\circ\phi}$ follows by
summing coefficients over fibres at each precision.
In particular no continuity of specialization to
the field $k$ is required.

Suppose a $k$-linear combination of the differentials
of the list vanishes on all derivations of $A$ at
its residue map. Eliminate the pairs in decreasing
order of $j$. Use $\eta(g)=-\xi(\pi(g_j))$.
All unit differences have derivative zero, and
each earlier pair uses only indices less than $j$.
Later coefficients have already vanished. On the
$j$th ratio the two inversions cancel, so the values
on its pair are $\ell_j(P_\xi),\ell_j(Q_\xi)$,
using $D_\xi D_\delta=D_{\delta\xi}$. The nonzero
determinant kills both coefficients. Finally use
$\eta(g)=\rho_l(g_i)$ to isolate the coefficient
of $\chi_i(b_l)-1$, multiplied by the nonzero residue
of $\chi_i(b_l)$. Thus all $(n+1)s+2n=h_n+n$
differentials are independent.

For containment put $K=X+(q_1,\ldots,q_n)$, where
$q_{j-1}$ cuts character $j$. Assume the preceding
cut hypotheses for every truncation with compatible
characters and cuts, and assume the level-zero
family ideal contains its unit differences.
At each truncation ending in character $j>1$,
compatibility of the cuts means that the same
$a=a_{j-1}$ defining $q_{j-1}=u_a$ satisfies
the unit condition on $d_a$. Thus in that
truncation the principal ideal calculation gives
$G\subseteq X+(q_{j-1})$.
At the last index this gives $G\subseteq K$,
and the cut identity gives
$X^-\subseteq K$ and $v,w\in K$. Repeating on the truncations shows
that every unit difference and every cut pair maps
to zero modulo $K$.

Here is a sufficient comparison for the ratio pairs.
For the cut at $j$ suppose modulo $K$ its two
entries are the mass and $\delta$-moment of a
convolution $c*\nu$, where $c$ is an invertible
measure and $\nu$ has mass $Z_j$ and $\delta$-moment
$W_j$. Assume $\delta(xy)=\delta(x)+\delta(y)
+q\delta(x)\delta(y)$ with $q\in p\Z_p$, and that
these operations are obtained from compatible
finite sums before reduction. Writing $c_0,c_1$
for the mass and moment of $c$, the entries are
\[
                 c_0Z_j,\qquad c_1 Z_j+(c_0+qc_1)W_j .
\]
Indeed insert the formula for $\delta(xy)$ in the
double sum and pass to the limit. Mass is multiplicative,
so $c_0$ is a unit, as is $c_0+qc_1$ since $p$ is
in the maximal ideal. Hence $Z_j,W_j\in K$.
This proves the needed containment modulo $T$ and
completes the tangent condition under the stated conditions.
The convolution comparison and two-coefficient
smoothness are independent ingredients of this deduction.

\paragraph{Isolating one factor in the reduction formula.}
Here is a more precise sufficient condition for the
convolution comparison. Keep the Noetherian local
chart $R$ and $K\subseteq\mathfrak m$ above.
For each $a\geq1$ let $B=R/(K+\mathfrak m^a)$.
It is Artinian by its finite filtration with finite
dimensional residue field layers, and $p^a B=0$.
It suffices to work separately over these rings.

For an abelian pro-$p$ group $H$ write
$B[[H]]=\varprojlim_V B[H/V]$ over open subgroups.
A measure is a unit exactly when its mass is a unit.
Indeed in a finite quotient $Q$ the augmentation
ideal modulo $p$ is generated by finitely many
$[g]-1$, each nilpotent since
$([g]-1)^{p^r}=[g^{p^r}]-1=0$ for $p^r=|Q|$.
The ideal is nilpotent by expanding products of
length greater than the sum of the individual
nilpotence exponents. Thus a power of the augmentation
ideal over $B$ lies in $pB[Q]$, and a further power
vanishes. Divide by the mass and invert by a finite
geometric sum. The inverses are compatible by
uniqueness. Necessity follows by taking mass.
The same unit criterion holds for a separated $p$-adically
complete coefficient ring by taking the inverse
limit over its reductions modulo $p^a$ as well.

For any ring map $\lambda:\Z_p[[H]]\to B$ define
the measure $\mathcal T_\lambda(\mu)$ by giving
coset $C$ of $V$ the coefficient
$\lambda(D_{\mathbf1_C}\mu)$. Additivity under
subdivision ensures compatibility. This construction
is multiplicative: restriction of a convolution
to $C$ is the sum of convolutions of the restrictions
to pairs of cosets with product $C$, as follows at
every finite quotient refining $H/V$. Its mass is
$\lambda(\mu)$ and its $\delta$-moment is
$\lambda(D_\delta\mu)$, by choosing $V$ on which
$\delta$ is constant modulo $p^a$ on each coset.
These identities hold even for discontinuous
specialization because the final sum is finite and
$\lambda$ kills $p^a$.

For $i<j$ write $\lambda_{ij}$ for the specialization
in $B$ of the ratio with numerator $i$ and denominator
$j$. Assume exactly one $i=i(j)$ has
$\lambda_{ij}(\zeta)$ zero in the residue field.
Assume the cut entries in $B$ are the mass and
$\delta$-moment of a measure $L_j$ satisfying
\[
 L_j=c_j*\prod_{i<j}\mathcal T_{\lambda_{ij}}(\zeta)
                 \quad\text{in } B[[H]],
 \qquad c_j\in B[[H]]^\times ,
\]
where the product is convolution. The denominator
in this formula can be checked before specialization.
In $J^{j-1}\times H$ the $i$th twist sends $h$ to
$(\operatorname{emb}_i(\sigma h),h)$, where
$\operatorname{emb}_i$ inserts the indicated element
in factor $i$ and ones elsewhere. The next map
sends $(t,h)$ to $((t,\sigma(h)^{-1}),h)$.
Their composite retains $h$ and places opposite
powers of $\sigma h$ in positions $i,j$. Pushing
forward a measure and then extracting its coefficient
on a coset of the retained variable therefore
restricts the original measure to that coset before
applying the ratio. This follows by summing over
fibres at finite levels and gives precisely the
operator just defined.

All factors except that for $i(j)$ have unit mass,
so they combine with $c_j$ to give the unit in the
preceding comparison. Since both entries vanish
in $B$, its triangular calculation gives
$Z_j,W_j\in K+\mathfrak m^a$ for every $a$.
Krull intersection applied to the finite $R$-module
$R/K$ and proper ideal $\mathfrak m$
\cite[Lemma~10.51.4]{Krull9} gives $Z_j,W_j\in K$.
This argument needs no compatible choice of $c_j$
as $a$ varies. Even the product formula at a fixed
$a$ need only hold after projecting to a finite
quotient through which $\delta\bmod p^a$ factors,
since both moments are then preserved. The explicit
arithmetic requirement is that reduction apply on
these evaluations, where the truncated family equations
and earlier unit differences vanish. Knowing the
formula only at field-valued points would lose the
nilpotent information used here.

\paragraph{Testing the truncated locus over finite group rings.}
We verify the passage from an Artinian reduction law
to the preceding evaluations. The point of the verification
is that the locus used in the law can be defined
before boundary saturation.

Fix a truncation and a Noetherian local chart $R_0$
with maximal ideal $\mathfrak m_0$. Denote by $E$
the image ideal of the residual equations, assumed
contained in $\mathfrak m_0$, and assume $R_0$
is separated and complete for the $E$-adic topology.
The residual centre is the kernel of the composite
from the truncated parameter ring to the residue
field. Fix this centre among the allowed ones.
For local specializations $R_0\to C$ to Noetherian
local rings with $EC$ nilpotent, suppose a locus
ideal $I_C$ is given. Require
$I_D=I_CD$ for each further local specialization
$C\to D$ with $D$ Artinian. Here $I_CD$ denotes
extension of the ideal. Define
\[
 \widehat I=\bigcap_{\substack{L\subsetneq R_0,\ R_0/L
                   \text{ Artinian}\\ I_{R_0/L}=0}} L .
\]
We claim that $I_D=\widehat I D$ for every local
map from $R_0$ to an Artinian local ring $D$,
even if the map is not onto.

Let $J_r$ be the inverse image of $I_{R_0/E^r}$
for $r\ge1$. For $t\ge r$ one has
$J_t+E^r=J_r$. Indeed in $C=R_0/E^r$ the images
of $J_t,J_r$ agree after extension to every
Artinian local quotient of $C$, by the assumed
compatibility applied twice. Two ideals with this
property coincide: reduce modulo each power of
the maximal ideal and apply Krull intersection
to the quotient of $C$ by either ideal
\cite[Lemma~10.51.4]{Krull9}. These are finite
modules over a Noetherian local ring.
Consequently $J=\bigcap_r J_r$ satisfies
$J+E^r=J_r$. In fact each element of $J_r$ lifts
modulo $E^r$ to one of $J_{r+1}$ and so on.
Completeness gives a limit congruent to the chosen
terms at every precision, hence in each $J_t$
since $E^t\subseteq J_t$ and the ideals decrease.
As the maximal ideal of $D$ is nilpotent, the map
to $D$ factors through some $R_0/E^r$. Thus
$I_D=J_rD=JD$. In particular $J\subseteq\widehat I$.
If $J$ is proper, all $J+\mathfrak m_0^a$ for
$a\ge1$ occur in the intersection, so Krull
intersection on $R_0/J$ gives the reverse inclusion.
For $J=R_0$ equality is immediate.

Suppose the truncated family ideal contains
$\widehat I$, as happens for a saturation of
$\widehat I$ plus torsion equations. Suppose its
image in $R$ lies in $K$ under a local chart map
$R_0\to R$, as in the cut recursion. Take
$D=B[H/V]$ with $B=R/(K+\mathfrak m^a)$ as above.
This ring has finite length over $B$ since it is
finite free. It is local by the mass criterion, with
residue map given by augmentation followed by
reduction to $k$. In particular $R_0\to D$ is local,
its residual centre is unchanged, $ED$ is nilpotent
and $I_D=0$. The earlier unit differences vanish
by the same recursion. This uses containment of
the completed ideal before specialization and
does not commute saturation with reduction.

The required arithmetic law has the following form. At an admissible truncated
point over an Artinian local ring, with nilpotent
residual ideal, zero locus ideal and trivial earlier
unit characters, assume that evaluation of the
bounded measure with an auxiliary group variable
equals a unit times the product of the evaluations
of $\zeta$ under the individual twists. Require
evaluation to commute with the coefficient and
finite quotient maps in use. In the evaluation over $D$,
take the auxiliary character
$h\mapsto\chi_j(\sigma h)^{-1}[hV]$, with the
scalar character reduced to $B$. More precisely
the map on the completed algebra is obtained by
retaining the coset variable and specializing the
other variables after the denominator substitution
above.

This specifies it even when character values
alone would not determine a discontinuous map.
On the truncated algebra it is just the point
$R_0\to D$ composed with the parameter map, since
the auxiliary coordinate there is the identity.
Thus the conditions just checked apply. By the
coset calculation the twisted factors are the
projections of $\mathcal T_{\lambda_{ij}}(\zeta)$,
and naturality gives the projection of $L_j$ on
the left. This yields the finite product identity
needed above without extending the arithmetic law
to all complete coefficient rings. The compatibility
of the locus ideals, their inclusion after completion,
and the arithmetic law itself remain hypotheses.

\paragraph{Coefficient change for the operator defining the locus.}
We can discharge the compatibility condition in
the preceding argument whenever the chosen operator
satisfies the following three degree conditions.
Let $C$ be a local ring, $Y$ a cochain complex of
$C$-modules with differential $d$, and $z$ a chain
endomorphism. Write $j$ for the designated degree.
For any $C$-algebra $D$ take the ordinary termwise
tensor product $Y_D$ and let $Z_D$ be the induced
endomorphism on $H^j(Y_D)$. Consider the ideal
\[
 I_D=\{r\in D:r Z_D^{2n}=0\text{ for some }n\ge0\}.
\]
Thus $I_D=\bigcup_{n\ge0}\operatorname{Ann}_D(Z_D^{2n})$,
an increasing union. Equivalently $r z^{2n}$ takes every degree $j$
cycle to a boundary for some common $n$.

Suppose that in degrees $j-1,j,j+1$, respectively,
some powers of $z$ factor through a finite free
module, through $C$, and through zero, up to
terms $d a+b d$ in the indicated degree. The powers
may differ. Assume also that $z^m Q(z)$ has the
zero factorization up to such terms in degree $j$,
where $Q\in C[T]$ has unit constant term.
These conditions may be checked before specialization
if the identities there have invertible scalar
multipliers after specialization and errors in the
kernel ideal times the module of maps. Tensoring
then kills the errors and one divides by the units.

Under these hypotheses $I_D=I_C D$ for every $D$.
To prove this, extend the two correcting maps in
each factorization to a degree $-1$ map $h$ by
zero in the other degrees. Subtract $dh+hd$ from
that power of $z$. This produces chain maps
$u_-,u_0,u_+$ homotopic to the respective powers
with exact factorizations in their designated degrees.
In the composite $u=u_+u_0u_-$, applied from right
to left, we have
\[
 u^{j+1}=0,\qquad u^j(y)=\phi(y)t,\qquad
 u^{j-1}(v)=\sum_{\ell=1}^b \psi_\ell(v)t_\ell ,
\]
where superscripts here denote components. Indeed
the rightmost factor supplies the finite list,
the middle one the single vector, and the last
one kills degree $j+1$. In particular $t$ is a
cycle since it is the image under $u_+^j$ of the
middle factor's chosen vector. We may arrange
that the sum $N$ of the exponents is positive
by composing on the right with $z$ if necessary.
All homotopies persist under tensoring. Thus on
cohomology $u$ induces $Z_D^N$ and
\[
 Z_D^{2N}=c Z_D^N,\qquad Z_D^m Q(Z_D)=0,
 \qquad c=\phi(t),
\]
writing coefficients also for their images in $D$.

If $c$ is a nonunit of $C$, multiplication by $Q$
on the free module $C[T]/(T^N-c)$ is invertible.
Modulo the maximal ideal it is multiplication by
a polynomial with nonzero constant term modulo
$T^N$, so its determinant is a unit in $C$.
Express $1$ as a combination of $Q$ and $T^N-c$,
evaluate at $Z_D$ and multiply by $Z_D^{m+N}$.
Both terms vanish. Hence $I_D=D$ for every $D$.

If $c$ is a unit, $Z_D^{kN}=c^{k-1}Z_D^N$ for
$k\ge1$, so $r\in I_D$ if and only if $rZ_D^N=0$.
The image of $Z_D^N$ is generated by the class
of $t$ since $u^j(t)=ct$. We claim
\[
                I_D=(\phi(d t_\ell):1\le\ell\le b)D .
\]
Indeed $\phi(d t_\ell)t=d u^{j-1}(t_\ell)$
is a boundary. Conversely if $rt=dv$ over $D$,
apply $u$ and then $\phi$ to obtain
\[
              rc^2=\sum_\ell\psi_\ell(v)\phi(d t_\ell).
\]
This proves the claim, including for $D=C$.
No flatness or comparison of cohomology with its
tensor product has been used.

In the character application the complex and the
operator (a product of operators selected by the
residual centre) must be specialized from the same
data on both sides. For a local coefficient map
the inverse image of the new maximal ideal is the
old maximal ideal, so the centre and any fixed choice
depending only on it are unchanged. Associativity
of tensor products then gives precisely the
compatibility required above, provided the stated
factorizations and polynomial relation hold for
each chosen operator. Proving those conditions for
the arithmetic complexes is a separate requirement.

\paragraph{Lifting the two residual rank bounds.}
We give a sufficient criterion for those factorizations.
Continue with the local ring $C$, maximal ideal
$\mathfrak m_C$ and complex $Y$. In degree $i$
write $f\sim_i g$ for chain maps whose components
differ by $d a+b d$. This relation respects addition
and composition on either side by chain maps,
by the chain map identity. Say that a power has
rank at most $r$ in degree $i$ modulo an ideal $L$
if its component is
\[
                 d a+b d+TS+\epsilon ,
 \qquad S:Y^i\to C^r,\quad T:C^r\to Y^i,\quad
 \epsilon\in L\operatorname{End}_C(Y^i).
\]
All maps in this formula are over $C$. In particular
the hypothesis includes lifts of the maps in the
residual factorization. A dimension bound on
residual cohomology alone would not give this
description for arbitrary modules.

Suppose for each $i=j-1,j,j+1$ some power has
finite rank in this sense modulo a nilpotent ideal
$L$, and some $z^m Q(z)$ has rank zero there
modulo $L$, with $Q(0)$ a unit. Allow different
data in the three degrees. Suppose also that
modulo $\mathfrak m_C$ some powers have rank at
most zero in degree $j+1$ and at most one in
degree $j$. Then the preceding coefficient change
argument applies.

First remove the nilpotent errors. Subtract a
homotopy as before to realize $TS+\epsilon$ as the
component of a chain map homotopic to the power.
If $L^b=0$ with $b>0$, every word in its $b$th
power either vanishes or factors through $C^r$,
since the latter words contain $TS$. Their finite
sum factors through a finite free module.
For the polynomial relation this gives rank zero
for $z^{mb}Q(z)^b$, with unit constant term in
the polynomial factor. These arguments also work
for errors involving finitely many nilpotent
coefficients: their ideal is nilpotent by the
same counting argument as for augmentation ideals.

In either degree $i=j+1,j$ take $n>0$ large
enough for the finite rank and residual bounds
and $z^n Q(z)\sim_i0$, now using the lifted
polynomial. Increasing the exponents preserves the
bounds by composition. In degree $j$ take $n$
also large enough for rank zero in degree $j+1$
once that has been proved. Put
\[
                 e=(1-Q(z)/Q(0))^n .
\]
This polynomial is divisible by $z^n$ in the sense
of polynomial evaluation, and $e-1$ is divisible
by $Q(z)$. Hence $e^2\sim_i e$ and
$z^n e\sim_i z^n$. It suffices to prove the desired
rank bound for $e$. Choose two chain maps $F,H$
homotopic to $e$ whose degree $i$ components are
respectively $TS$ with finite intermediate rank
and $P+\epsilon$ with $\epsilon\in\mathfrak m_C
\operatorname{End}_C(Y^i)$. Here $P=0$ in the
upper degree and $P=t\phi$ factors through one
copy of $C$ in degree $j$.

For $i=j+1$ let $G=FH$ and $M=G^{i}=TS\epsilon$,
where the superscript denotes the component.
Then $G\sim_i e$ and $G^k\sim_i G$ for $k\ge1$,
using powers in the latter expression. Put
$A=S\epsilon T$. The polynomial $P_A(X)=
\det(XI-A)$ kills $A$: expanding
$(XI-A)\operatorname{adj}(XI-A)=P_A(X)I$ and
evaluating with powers of $A$ on the left makes
the left side telescope. Thus $M P_A(M)=0$ by
$M^{k+1}=TA^k S\epsilon$. Consequently
$P_A(1)G\sim_i0$. The entries of $A$ are in
$\mathfrak m_C$, so $P_A(1)$ is a unit, proving
the upper bound. The case of an empty factorization
is immediate.

For $i=j$ choose $U$ homotopic to $e$ with
$U^{j+1}=0$, possible by the upper bound.
Take $G=FHU$ and write its degree $j$ component as
\[
       M=v\psi+B,\quad v=TS t,\quad
       \psi=\phi U^j,\quad B=TS\epsilon U^j .
\]
We have $dM=0$ and $G^2\sim_j G$, so
$M^2-M=d a+b d$ for some $a,b$. Multiply on
the right by $M$ to obtain
\[
             M^2(1-B)=(M^2v)\psi-d a M .
\]
Writing $W=S\epsilon U^j$, the inverse of $1-B$
is $1+T(1-WT)^{-1}W$, as multiplication verifies.
The finite matrix $1-WT$ reduces to the identity.
Right multiplication by this inverse exhibits
$M^2$ as a map through $C$ plus a boundary term.
Since $G^2\sim_j e$, this is the asserted rank
bound. Killing the upper component first is what
removes $b d M$ before the inversion.

Thus nilpotent errors in finite rank and polynomial
identities and maximal ideal errors in the two
small rank bounds play different roles. The proof
requires the finite rank and polynomial identities
already modulo the nilpotent ideal. It leaves their
arithmetic construction and the two residual
bounds to be established independently.

\paragraph{Passing the two polynomial conditions through a product.}
Here is the algebra of the induction that supplies
the finite rank and polynomial conditions. It does
not use the residual rank-one assertion. Work over
a commutative local ring and fix an ideal $L$ of
errors. All the component calculations below are
modulo $L$ times the appropriate module of maps,
so that maps used in the proof are defined before
reduction. For maps between complexes we use the
same convention for terms $d a+b d$, with the
differentials of target and source respectively.

For an operator $w$ on a complex $E$, in each
degree require both of the following conditions, allowing
the exponents and polynomials to depend on the degree.
\begin{enumerate}
\item A power of $w$ factors through a finite free
module up to $d a+b d$.
\item A polynomial $P(w)$ is zero up to $d a+b d$,
where $P(T)=T^m Q(T)$ with $Q(0)$ a unit.
\end{enumerate}
Argue for one condition at a time, taking $P=T^m$
in the first case and requiring the finite free
module to have rank zero in the second. Call the
resulting component condition negligible for this
condition. Sums are negligible by direct sum, and
composition on either side by chain maps preserves
the condition. This also works for maps to and
from shifted complexes, using the signed differential
of the shift. Thus a product of finitely many such
polynomials works simultaneously in any prescribed
finite set of degrees. The conditions for $w$ and $w^2$
are equivalent. In the reverse direction substitute
$T^2$ for $T$. In the forward direction use a larger
even power for the first condition and multiply $P(T)$
by $P(-T)$ for the second. The latter product has
only even powers by pairing opposite terms, and
after extracting $(-1)^m T^{2m}$ the constant is
$Q(0)^2$. Unit multiples of $w$ also preserve the
conditions by rescaling the variable.

First let $z$ act on $Z$ and suppose in each degree
$i$ it agrees up to $d a+b d$ with a finite sum
$\sum_\alpha\beta_\alpha\gamma_\alpha$ through
shifts of $E$. Here $\gamma_\alpha$ goes from
$Z$ to a shift of $E$, $\beta_\alpha$ goes back,
and both commute with the corresponding differentials
modulo the errors. Suppose $\gamma_\alpha z$
agrees with $w\gamma_\alpha$ up to the same kind
of homotopy, interpreting $w$ on the shift. Then
$z$ satisfies both conditions. Indeed choose $P$ working
for $w$ at all the shifted degrees in this sum.
Moving $P(z)$ across each $\gamma_\alpha$ gives
\[
       zP(z)\ \sim_i\ \sum_\alpha
                  \beta_\alpha P(w)\gamma_\alpha .
\]
For a monomial the difference telescopes into
terms containing $\gamma_\alpha z-w\gamma_\alpha$
between chain maps. The right side is negligible,
and $TP(T)$ has the required form.

For the second passage suppose
\[
       0\longrightarrow Z\xrightarrow{\iota}X
         \xrightarrow{\pi}Y\longrightarrow0
\]
is exact and split in each degree. Let $z,x,y$
be compatible chain endomorphisms, so
$x\iota=\iota z$ and $\pi x=y\pi$. Suppose $z$
satisfies both conditions, and $y\pi$ has a factorization
as above through shifts of $E$, this time with
$y\beta_\alpha\sim\beta_\alpha w$ on the outgoing
maps into $Y$. Moving the polynomial on the left
now shows $k\pi$ negligible in degree $i$ for
$k=P(y)y$. Choose a suitable polynomial $Q$ for $z$
in degree $i+1$ and write
\[
 Q(z)_{i+1}=d_Z a+b d_Z+F,\qquad
 (k\pi)_i=d_Y A+B d_X+G ,
\]
where $F,G$ factor through finite free modules,
or are zero in the second condition.

For a graded section $s$ of $\pi$ write
$d_Xs-sd_Y=\iota\Delta$. Then
$d_Z\Delta=-\Delta d_Y$ by squaring the
differentials and using injectivity of $\iota$.
Set $U=Q(x)s_i-\iota a\Delta_i$. Direct substitution
gives
\[
 \pi U=Q(y)_i,\qquad
 d_X U=(Q(x)s_{i+1}-\iota b\Delta_{i+1})d_Y
                         +\iota F\Delta_i .
\]
Consequently $kQ(y)$ in degree $i$ is the sum of
$d_Y A U$, a map times $d_Y$, and
$B\iota F\Delta_i+GU$. The latter two terms have
the required finite factorizations, or vanish.
Thus $P(T)TQ(T)$ works for $y$. This calculation
explains the shift by one in the condition on the kernel.

To apply these passages, use products in the order
written, with the rightmost map applied first.
At the initial level suppose a chain map $\rho$
to a termwise finite free complex satisfies
$\rho Z_l\sim c_l\rho$ for each operator in the
product, with $c_l$ a unit, and one factor is
$t\rho$ up to homotopy. Then the whole product
$W$ is $t'\rho$ up to homotopy by moving $\rho$
past all factors to its right. Hence $W$ has finite
rank in each degree up to homotopy and
$W^2\sim(\prod_l c_l)W$.

At a higher level suppose $W=S Z_l T$ and the
corresponding product $W'$ on the smaller complex
satisfies the conditions. The required geometric ingredient
is that the distinguished occurrence supplies the
two factorizations above for the square, with
$y=W^2$ and with the smaller operators unit
multiples of $(W')^2$. In checking this ingredient
one can use
\[
            W^2=S\bigl(Z_l T S Z_l\bigr)T .
\]
Thus a factorization condition on the parenthesized
product suffices when preserved under the indicated
outer factors. The first passage gives the kernel
conditions and the second gives those for $W^2$, hence
for $W$. This is an induction on the number of
character positions, conditional on the indicated
maps and intertwining identities at each truncation.
It does not assert those identities for arbitrary
products of operators.

\paragraph{The shifted maps and multiplication on both sides.}
We verify the preservation assertion for the following
explicit data. Use the preceding split sequence and
the smaller complex $E$. A degree $h$ map $D$ takes
degree $i$ to $i+h$ and satisfies
$dD=(-1)^h Dd$ modulo the error ideal $L$. Write
$\sim$ for equality up to $d a+b d$ and errors
degree by degree, allowing the correcting maps to
depend on the degree. A composite of maps of degrees
$h,k$ has degree $h+k$ by moving the differential
past both maps. The relation $\sim$ is preserved
by composition with such maps. For example
\[
 D(d a+b d)\equiv (-1)^h dD a+Db d,\qquad
 (d a+b d)D\equiv d aD+(-1)^h bD d
                         \pmod{L\operatorname{Hom}},
\]
where the modulus means multiples of $L$ in the
relevant module of maps. This accounts for the
signs even when the shifts are odd.

Fix integers $r\ge0,g$ and maps $A:Z\to E$,
$J:E\to Y$ of degrees $g,-g-r$. On each of
$Z,Y$ take $r+1$ operators of degree one and one
operator of degree two, indexed by the same alphabet.
Write $D_Z(\eta),D_Y(\eta)$ for the ordered composites
for a word $\eta$, using the identity for the empty
word. Denote the sum of the letter degrees by $d_\eta$.
Define
\[
        C_\eta=A D_Z(\eta),\qquad
        H_\eta=D_Y(\eta)J .
\]
The first goes from $Z^i$ to $E^{i+g+d_\eta}$,
and the second from $E^{i+g+r-d_\eta}$ to $Y^i$.

Consider tuples $f=(f_Z,f_X,f_Y,f_E)$ of degree
zero chain maps commuting with $\iota,\pi$ on the
split sequence. Suppose $f_Z,f_Y$ commute up to
$\sim$ with the respective letter operators, and
there are units $a_f,b_f$ such that
\[
          A f_Z\sim a_f f_E A,\qquad
          f_Y J\sim J b_f f_E .
\]
If some of these relations are known modulo a
smaller ideal, they remain valid modulo $L$.
Moving $f_Z,f_Y$ through one letter at a time gives
\[
       C_\eta f_Z\sim a_f f_E C_\eta,\qquad
       f_Y H_\eta\sim H_\eta b_f f_E .
\]
No permutation of two letters is involved.
These conditions hold for products of such tuples:
for example $A f_Z h_Z\sim a_f f_E A h_Z
\sim a_f a_h f_E h_E A$, and
$f_Y h_Y J\sim f_Y J b_h h_E
\sim J b_f b_h f_E h_E$. The same two substitutions
give commutation with each letter. Hence the units
for a product may be taken to be the products of
the individual units, independent of $\eta$.

Suppose a tuple $z$ has the two decompositions
\[
 z_Z\sim_i\sum_{\eta} B_\eta C_\eta,\qquad
 z_Y\pi\sim_i\sum_{\eta} H_\eta G_\eta ,
\]
where the sums in degree $i$ use words of length
at most a given $b(i)$, and $B_\eta:E\to Z$,
$G_\eta:X\to E$ have degrees $-g-d_\eta$ and
$g+r-d_\eta$ respectively. The same decompositions
hold for products with $f$ with the following
replacements and the same length bound:
\[
\begin{array}{c|cc}
 & B_\eta & G_\eta\\ \hline
 fz & f_Z B_\eta & b_f f_E G_\eta\\
 zf & B_\eta a_f f_E & G_\eta f_X .
\end{array}
\]
Indeed left multiplication acts directly on
$B_\eta$ and moves past $H_\eta$ by the second
intertwining formula. Right multiplication moves
past $C_\eta$ by the first formula, while
$z_Y f_Y\pi=z_Y\pi f_X$. The new maps have the
same degrees because all the tuple components
have degree zero. In particular no uniform bound
on $b(i)$ over all degrees is required.

Apply the table first on the left by $S$, then on
the right by $T$, to the tuple $Z_l T S Z_l$
in the preceding product. If the individual factors
satisfy the stated relations and this middle tuple
has the decompositions, the square has them too.
Its two fixed families $C_\eta,H_\eta$ intertwine
with the smaller square multiplied by the respective
units just computed. This verifies exactly the
outer multiplication and shift requirements of the
two polynomial conditions. The decompositions for the
middle tuple and the individual letter relations
remain geometric ingredients.

\paragraph{Passing the decompositions to patched complexes.}
Let $C=\prod_{\alpha\in I}C_\alpha$ be a product
of commutative rings and $x:C\to\Lambda$ a unital
ring map. For a family of complexes $M_\alpha$
define the patched complex in degree $i$ by
\[
       M^i=\Lambda\otimes_{C,x}\prod_\alpha M_\alpha^i ,
       \qquad d_M=1\otimes\prod_\alpha d_{M_\alpha}.
\]
Use the same construction for graded maps. Fix
$r,g$ and the alphabet above at all indices, and
write $u_l=(u_{l,\alpha})_\alpha\in C$ for
$0\le l\le r$. Use the ideals
\[
 L_\alpha=(p,u_{0,\alpha},\ldots,u_{r,\alpha}),
 \qquad L=(p,u_0,\ldots,u_r),\qquad L'=x(L)\Lambda .
\]
The argument also applies without $p$ in all three
lists. Assume the split sequences and individual
operator identities above at every index, and the
two decompositions for the specified middle product
at every index with the same bound $b(i)$ in each
degree $i$. Here the product is a fixed finite list
of operators, though their realizations vary with
$\alpha$. We claim all these conclusions hold for
the patched maps with errors in $L'$.

The point concerning errors is the following.
For modules $M_\alpha,N_\alpha$ suppose
$F_\alpha\in L_\alpha
\operatorname{Hom}_{C_\alpha}(M_\alpha,N_\alpha)$.
Choose, at each index, expressions
\[
            F_\alpha=pG_\alpha+
                         \sum_{l=0}^r u_{l,\alpha}G_{l,\alpha}.
\]
They exist by collecting coefficients on the given
generators. The map acting coordinate by coordinate
is $p\prod_\alpha G_\alpha+
\sum_l u_l\prod_\alpha G_{l,\alpha}$, where each
product of maps denotes the map of products.
After tensoring it is an error in $L'$ times the
module of maps. In contrast, for an infinite product
of fields the ideal of finitely supported tuples
projects onto every field but does not contain the
constant tuple one. Membership in every projected
ideal alone would therefore be insufficient.

Coordinatewise maps preserve identities, finite
sums and compositions. Hence the homotopy terms
pass to the product by choosing the two correcting
maps at each index and taking their products.
The signed differential identities pass by the
same error calculation. The intertwining units
give units in $C$ by taking coordinatewise inverses
and hence units in $\Lambda$. The splitting is
preserved because in each degree the middle module
is identified with a direct sum of two modules by
mutually inverse maps, and these inverse identities
persist under products and tensoring.

For each index choose the full families
$B_{\eta,\alpha},G_{\eta,\alpha}$ in the two
decompositions. For fixed $\eta$ take their patched
maps, with degrees independent of $\alpha$.
In degree $i$ the words of length at most $b(i)$
form one finite set common to every index.
Consequently the product of the sums defining that
component is the sum of the coordinatewise maps
over precisely this set. The fixed maps $C_\eta$
and $H_\eta$ are themselves preserved because each
is a finite composite. Finally tensor all these
identities with $\Lambda$. The result for the
middle product follows since taking its ordered
product commutes with patching. There is no need
to interchange tensor product with an infinite
product, or to assume flatness of $x$. Separate
bounds depending on $\alpha$ with no common bound
would not justify the finite sum argument.

One can also ignore exceptional indices in a
specified identity. Suppose $\mathcal U$ is an
ultrafilter on $I$ and $x$ kills every tuple
vanishing on a member of $\mathcal U$. For
$S\in\mathcal U$ its characteristic idempotent
$e_S$ has $x(e_S)=1$. Two families agreeing on
$S$ thus give identical patched maps, since
multiplying their difference by $e_S$ gives zero.
For a relation with auxiliary maps on $S$, extend
the maps by zero off $S$ and the scalar units by
one, then multiply the relation by $e_S$ before
tensoring. For a family of relations sharing the
same elements this argument requires coherent
choices of those elements, for instance on one
common member of $\mathcal U$. It does not take
a countable intersection of members of the
ultrafilter.

\paragraph{A common word bound from exactness.}
We isolate the two different truncations needed here.
Use homological degree $j=-i$ for the stage complexes.
Let $n$ be the smaller rank, $d$ the number of
archimedean places of the stage field, and assume
$d\le D$, $|S|\le s$, $r=d+|S|-1$. Let the low
complex in the residual calculation be exact in
degrees strictly above $B$, independently of the
stage. Consider the following hypotheses on the
two expansions before passage to the patched maps.
\begin{enumerate}
\item For the first expansion one family of word
coefficients works for every cutoff $N$, in the
sense that a representative up to homotopy agrees
with the sum over words of length at most $N$
on elements of homological degree $j\le N$.
The representative may depend on $N$.
\item For the second expansion suppose a degree $a$
map into the auxiliary complex can be expanded,
when the low complex is exact in all degrees
$\ge a-r+M$, into finitely many terms indexed by
$0\le k<M$ and lists $\ell$ of length at most $r$,
possibly with repetitions. Suppose the subsequent
operator calculation turns each such term into a
word $\eta$ of weighted degree $k+|\ell|$, with
coefficient map of degree $a-r+|\ell|+k$ in
homological grading. Here $a=-dn$.
\end{enumerate}
Then a common length bound is
\[
           b(i)=|i|+B+Dn+2(D+s)+1.
\]
Indeed $-i\le b(i)$ handles the first expansion
since the relation required after patching is
degreewise. For the second take $M=B+dn+r+1$,
so $a-r+M=B+1$. As each letter has weight at
least one,
\[
       |\eta|\le d_\eta=k+|\ell|
                 \le B+dn+2r<b(i).
\]
The coefficient degree is $d_\eta-dn-r$,
which becomes $dn+r-d_\eta$ on reversing grading,
as required for $G_\eta$ with $g=dn$.
Collect the maps for equal words by addition
and use zero for missing words. This does not
require a bound on the number of summands before
collection. Conversely, the numerical inequality
alone does not produce either expansion.

\paragraph{Reducing the exactness bound to finite subgroups.}
Here is the dimension shift underlying a sufficient
criterion for $B$. Let $M_*$ be a chain complex with
a group $G$ acting by chain maps, and suppose that
for each subgroup $F\le G$ the corresponding complex
is the termwise coinvariant complex $(M_*)_F$.
Assume each $M_j$ is a $G$-equivariant direct summand
of $\mathbf Z[G]\otimes_{\mathbf Z}A_j$, with $G$
acting on the first factor and $A_j$ an abelian group.
Suppose that for finite $F$ the complex $(M_*)_F$
is exact above $e$. Finally suppose that for any
$G$-module $Z$ with $H_t(F,Z)=0$ for all finite
$F$ and all $t>0$, we have $H_t(G,Z)=0$ for
$t>b$. Then $(M_*)_G$ is exact above $e+b+2$.

To prove this, use the homogeneous bar chains on
tuples of group elements with alternating deletion
differential, tensored with the coefficient group
and taken modulo the diagonal action. The resulting
chain functor is exact termwise, since translating
the first entry to one identifies each term with
a direct sum of copies of the coefficients. Its
degree zero homology is the coinvariant group.
For induced coefficients $\mathbf Z[F]\otimes A$
one may instead translate the basis element in the
coefficient factor to one. The remaining augmented
complex of all tuples with coefficients in $A$ is
contractible by prepending one, as the first face
is the identity and the remaining faces cancel the
opposite composite. Thus higher homology vanishes
also for summands and, by separating the $F$-orbits
on $G$, for the restrictions of each $M_j$.

Put $Z_j=\ker(M_j\to M_{j-1})$. Exactness for the
trivial subgroup gives short exact sequences
\[
      0\longrightarrow Z_{j+1}\longrightarrow M_{j+1}
             \longrightarrow Z_j\longrightarrow0
                          \qquad(j\ge e+1).
\]
The homology sequence gives $H_t(F,Z_j)\simeq
H_{t-1}(F,Z_{j+1})$ for $t\ge2$, and identifies
$H_1(F,Z_j)$ with the kernel of
$(Z_{j+1})_F\to(M_{j+1})_F$. Indeed the connecting
map lifts a cycle to the middle bar complex and
takes its boundary in the first one. Changing lifts
adds a boundary, and a zero boundary class permits
correction to a cycle in the middle complex, which
is a boundary in positive degree. Conversely any
cycle that becomes a boundary in the middle complex
arises by projecting a bounding chain to the last
one. Right exactness of coinvariants identifies
$(Z_{j+1})_F$ with the cokernel of
$(M_{j+3})_F\to(M_{j+2})_F$, so this kernel is
$H_{j+2}((M_*)_F)$. Iteration gives
\[
          H_t(F,Z_{e+1})\simeq H_{e+t+2}((M_*)_F)
                                      \qquad(t\ge1).
\]
Apply this first to all finite subgroups and then
to $G$ using the hypothesis on $b$.

For a complex killed by a power of $p$ it suffices
to check the finite subgroup exactness on $p$-subgroups.
For a Sylow $p$-subgroup $P$ of a finite $F$, the map
from $F$-coinvariants to $P$-coinvariants sends the
class of $x$ to $\sum_{g\in P\backslash F}[gx]$.
The sum is independent of representatives and
right multiplication permutes the cosets. Projection
back multiplies by $[F:P]$, invertible on the complex
by coprimality. This gives the required direct summand.

In particular if the low complex is a direct sum
of such coinvariant complexes with $e=n+1$ and
a common $b$, one can take $B=n+1+b+2$. The
arithmetic degree bound needed for the groups is
$[k:\mathbf Q]\le2D$, since each archimedean place
accounts for at most two embeddings. We prove the
group bound next. The coinvariant descriptions,
finite subgroup exactness and the two operator
expansions still require arithmetic verification.

\paragraph{A uniform relative dimension for arithmetic subgroups.}
Suppose $G\subseteq\GL_n(k)$ with $[k:\mathbf Q]\le2D$,
and outside at most $s$ finite places the entries of
every element of $G$ become integral after multiplication
by a common $c\in k^\times$. We prove the dimension
hypothesis above with a bound depending only on $n,D,s$.
In particular the common denominator need not be
uniform across stages.

Let $T$ consist of the rational primes below the
exceptional places and $R=\mathbf Z[1/\ell:\ell\in T]$.
In the rational space $k^n$ take the $R$-span of the
translates by $G$ of $\mathcal O_k^n$. It contains
$\mathcal O_k^n$ and lies in $c^{-1}\mathcal O_k^n R$:
an element integral away from $T$ becomes integral
after multiplication by high enough powers of the
primes in $T$. Thus it is a full free $R$-lattice
since $R$ is a localization of a principal ideal
domain. In a basis $G$ acts faithfully through
$\GL_m(R)$, $m=n[k:\mathbf Q]$.

We use the following elementary resolution argument.
Suppose a group acts on an acyclic simplicial complex
of dimension at most $a$ with simplex stabilizers
fixing the vertices of their simplex. Here acyclic
means that the augmented integral chains are exact.
If the stabilizers satisfy the relative bound $b_0$,
the group satisfies the bound $a+b_0$. In fact tensor
the augmented chains with the coefficient module $Z$
of the dimension hypothesis, using the diagonal action.
Exactness persists since the integral augmented complex
splits degreewise (its boundary groups are free).
Each term before the augmentation is a sum over simplex
orbits of $\mathbf Z[G/F]\otimes Z$ for stabilizers $F$.
Its group homology in degree $j$ is the corresponding
sum of $H_j(F,Z)$.

To see this in the tuple model above,
translate the coset to $F$, leaving tuples of elements
of $G$ modulo the diagonal $F$-action. Retract $G$ to
$F$ equivariantly by choosing representatives of
$F\backslash G$, with one for $F$, and dropping the
representative. Applying the retraction to tuples
is inverse up to homotopy to inclusion. For two
equivariant vertex maps $u,v$ the prism on a tuple
$(x_0,\ldots,x_j)$ is
\[
 \sum_{i=0}^j(-1)^i
 (ux_0,\ldots,ux_i,vx_i,\ldots,vx_j).
\]
Alternating deletion cancels the inner faces in pairs,
giving $\partial P+P\partial=v_*-u_*$. The same identity
holds after tensoring and taking coinvariants.
Thus the terms have zero homology above $b_0$.
Successively applying the homology sequence to the
short exact sequences of kernels shifts degree $j>a+b_0$
down by $a$ to a vanishing group in the last term,
as required.

We first handle all subgroups of $\GL_m(\mathbf Z)$.
On the cone $X$ of real positive definite symmetric
matrices use the metric
\[
 d(A,B)=\min\{t\ge0:e^{-t}A\le B\le e^t A\}
\]
in the order of quadratic forms. Transitivity of these
inequalities gives the triangle inequality. Congruence
preserves the metric, and open balls are convex in
the real vector space of dimension $h=m(m+1)/2$.
Use the action $A\mapsto gAg^{\mathsf t}$. For fixed
$A$ only finitely many integral $g$ move $A$ a bounded
distance: the upper inequality bounds each row in
the positive definite form $A$.

Let $P$ be the kernel of reduction modulo three.
It is torsion free. Otherwise take an element of
prime order $q$ of the form $1+3^a B$, $a\ge1$,
with $B$ nonzero modulo three. For $q\ne3$ its
$q$th power differs from one modulo $3^{a+1}$ by
$q3^a B$, and for $q=3$ it differs modulo $3^{a+2}$
by $3^{a+1}B$. Both are impossible. Thus $P$ acts
freely, and the positive function
\[
 r(A)=\tfrac1{100}\min(1,\inf_{1\ne g\in P} d(A,gA))
\]
is invariant under the whole integral group by
normality, with Lipschitz constant at most $1/50$.
Choose a maximal $P$-invariant family of pairwise
disjoint open balls of radii $r(A)$ centered at $A$,
by taking unions along chains. Every ball of this
kind meets one in the family, since its own distinct
$P$-translates are disjoint. If two balls meet, their
radii differ by at most a fiftieth of their sum.
Thus tripling the selected radii covers $X$.

Take all translates of this enlarged cover by the
integral group, retaining the centers as indices.
There are at most $3^{m^2}$ translates of the family.
At a point $Y$ each contributing center has radius
between $r(Y)/2$ and $2r(Y)$ by the Lipschitz bound.
Within one family the original disjoint balls lie
in the ball about $Y$ of radius $8r(Y)$. For a
volume comparison send $Y$ to the identity by real
congruence. The latter ball lies in the operator norm
ball of radius $16r(Y)$ about the identity since
$r(Y)\le1/100$. Each original ball contains an
operator norm ball of radius $r(Y)/8$ about its
center: the smallest eigenvalue of that center is
at least $e^{-6r(Y)}>1/2$, and
$1-e^{-r(A)}\ge r(A)/2$. Comparing volumes bounds
the overlap by $c_m=3^{m^2}128^h$.

The nerve, whose simplices are finite subfamilies
with nonempty intersection, has dimension at most
$c_m-1$ and finite simplex stabilizers, since fixing
a center has finite stabilizer and a simplex has
only finitely many vertices. We detail the acyclicity
argument. Use the double complex of affine simplex
chains in intersections of $i+1$ cover members, with
alternating index deletion horizontally and simplex
boundary vertically. Order the indices for this
calculation. Vertical augmentation to the nerve is
exact in each column by coning to an intersection
point. Horizontal augmentation to affine chains
subordinate to the cover is exact in each row:
for each affine simplex the indices containing it
form a full simplex, contracted by adjoining one
chosen index. Each augmentation induces a homology
isomorphism on total chains. Indeed in the augmented
array eliminate a cycle starting with its largest
transverse degree by filling in the exact direction
and subtracting a total boundary. The new terms
have smaller transverse degree, so this ends after
finitely many steps.

The subordinate affine chains are acyclic after
augmentation. Cone any finite reduced cycle in $X$
to a point, then barycentrically subdivide the
bounding chain until all pieces lie in cover members.
This is possible by compactness on each parameter
simplex, since for a $j$-simplex $\sigma$ with $j>0$
\[
 \operatorname{mesh}(\operatorname{sd}\sigma)\le
 \tfrac{j}{j+1}\operatorname{mesh}(\sigma),
\]
the vertices being barycenters of nested faces. Subdivision commutes with boundary
by cancellation of interior faces and is homotopic
to the identity within each simplex. Explicitly,
having defined the homotopy on faces, cone the cycle
$\operatorname{sd}(\sigma)-\sigma-P(\partial\sigma)$
to the barycenter to define $P(\sigma)$, starting
with zero on vertices. Thus the original and
subdivided cycles differ by a subordinate boundary.
Finally pass to the barycentric subdivision of the
nerve to prevent permutations of vertices of a
stabilized simplex, since face dimensions in a flag
are distinct. This preserves homology: the subdivision
map and the map choosing a vertex of each face are
inverse up to homotopy by the same inductive coning
argument in each simplex and its subdivision, the
latter a cone on the vertex of the full face.
The resolution argument now gives bound $c_m-1$
for every integral subgroup.

To invert one more prime $\ell$, write $R_0$ for
the old ring and use the complex of full $R_0$-lattices
in $R_0[1/\ell]^m$ between two powers of $\ell$
times $R_0^m$, with simplices
\[
       L_0\subsetneq\cdots\subsetneq L_j,\qquad
                      \ell L_j\subseteq L_0 .
\]
Its dimension is at most $m$, by reduction in
$L_j/\ell L_j$. The enlarged group acts since a
matrix and its inverse have bounded denominators
individually. Stabilizers fix each lattice of a flag
and are conjugate into $\GL_m(R_0)$ by choosing
a basis of one lattice.

For acyclicity take a finite cycle in the augmented
complex, with all its vertices between $\ell^a A$
and $A$ for a common lattice $A$ and $a\ge0$.
For $k=a,a-1,\ldots,0$ use the vertex maps
$L\mapsto L+\ell^k A$. The first is the identity
on this range and the last is constant. The prism
above between successive maps gives chains of
admissible flags, discarding repeated vertices:
at the transition the lattice grows and the last lattice
multiplied by $\ell$ lies in the first since
$\ell(L_j+\ell^{k-1} A)\subseteq L_0+\ell^k A$.
The boundary identity survives repeated vertices
because their two deletion terms cancel. This
contracts every reduced cycle. Applying the resolution
argument successively gives the uniform choice
\[
                b=\max_{1\le m\le 2Dn}(c_m-1+sm)
\]
for positive $D,n$. Its size plays no role in the
finite word argument.

\paragraph{Cutting the arithmetic chains into stabilizer complexes.}
We give the chain model explicitly. Write $G=\GL_n(k)$,
$Y=\GL_n(\mathbf A_{k,f})$ and fix a set $P$ of places
above $p$, contained in the finite level set $S$ which
contains all places above $p$. Embed $G$ by $\iota$,
using inverse transpose on $P$ and the ordinary matrix
elsewhere. For a set $T$ of places put $(x_T)_v=x_v$
for $v\in T$ and $(x_T)_v=1$ otherwise. Put
\[
    L_S=\{x\in Y:x_v\in\GL_n(\mathcal O_v)
                              \text{ for every }v\notin S\}.
\]
It is open by the restricted product topology. The
condition of congruence to one modulo $p$ outside $S$
adds no restriction there since $p$ is a unit.

Over a commutative ring take functions $f:Y\to W$ with
values in a module, subject to the following conditions.
For every $x$ the function $a\mapsto f(xa_S)$ belongs
to a prescribed submodule of functions. The functions
are right invariant under $u_{S^c}$ for $u$ in the
level subgroup, with $u_{S^c}\in L_S$. Each $f$ is
left invariant under a neighbourhood of one, and
$x_{S^c}$ for $f(x)\ne0$ lies in a compact set depending
on $f$. Denote this coefficient module by $M$. It is
stable under $\gamma f(x)=f(\iota(\gamma)^{-1}x)$:
the right conditions are unchanged, the neighbourhood
is conjugated and the compact set translated.

Use vertices $(g,\mathcal F)$ with $g\in G$ and
$\mathcal F$ a flag of rational subspaces of $k^n$,
with diagonal left action. For a nonempty ordered
tuple $t$ let $A(t)\subseteq Y$ consist of the points
at which every nonzero proper subspace $F$ shared by
all flags satisfies the allowed position condition. Specifically,
at $v$ form $x_v^{-1}F_v$, using for $F_v$ the scalar
extension of $F$ away from $P$ and its annihilator on
$P$. Record the indices that occur as the last nonzero
coordinate of a vector of this space, taking the
complement of the index set on $P$. The tuple of
these sets over the finite places must belong to a
fixed collection of allowed positions. The proof works
for any such collection. Indeed
$(\gamma F)_v=\iota(\gamma)_v F_v$ by the dual action,
so $A(\gamma t)=\iota(\gamma)A(t)$. Deleting a vertex
can only increase the list of shared subspaces and
therefore shrink the allowed set.

In degree $j\ge0$ take the direct sum over tuples $t$
of length $j+1$ of
\[
               M/\{f\in M:f|_{A(t)}=0\}.
\]
Write $C_*$ for this complex with alternating deletion
and unchanged coefficients, taking zero boundary in
degree zero. The inclusions just proved make the face
maps well defined, and double deletions cancel. The
arithmetic chains impose the additional relations
$(\gamma t,\gamma f)=(t,f)$, hence are $(C_*)_G$.
For any subgroup the corresponding restricted chains
are its coinvariants by the same presentation. Before
taking coinvariants each term is induced from the
trivial subgroup: choose a tuple in each orbit, and
translate its coefficient quotient along that orbit.
The translating element is unique because the first
vertex has a free $G$-coordinate. This also works for
subgroups and for any invariant restriction of the
coefficient module.

For $y\in Y/L_S$ cut a function by multiplication by
the indicator of $y$. This preserves the right
conditions since $a_S$ and $u_{S^c}$ lie in $L_S$.
For $y=xL_S$ intersect the left neighbourhood with
$xL_Sx^{-1}$ to preserve left invariance, and retain
the old compact set. Vanishing on $A(t)$ is preserved.
The cuts therefore give orthogonal chain projections.
Every coefficient has only finitely many nonzero cuts,
since $xL_S=x_{S^c}L_S$ and a compact set has finite
image in the discrete coset space. Thus
$C_*=\bigoplus_y C_*(y)$ for the images of the cuts.
Translation carries the summand at $y$ to that at
$\iota(\gamma)y$.

For one representative $y$ of each orbit let
$G_y=\{\gamma:\iota(\gamma)y=y\}$. Inclusion induces
an isomorphism
\[
             \bigoplus_{[y]} C_*(y)_{G_y}
                       \ \longrightarrow\ (C_*)_G .
\]
Indeed cut a chain into its finitely many components
and translate each to the chosen representative.
Changing a translating element changes the result by
an element of the target stabilizer, and translating
the original chain merely permutes the cuts with
the corresponding change of transporters. This gives
a well-defined inverse commuting with the differential.
The argument uses finite support for each chain even
when the set of orbits is infinite.

Finally for $y=xL_S$ and $\gamma\in G_y$ we have
$x_v^{-1}\gamma x_v\in\GL_n(\mathcal O_v)$ outside
$S$. Choose a nonzero rational integer $a$ clearing
all entries of $x_v$ and $x_v^{-1}$ there, possible
since only finitely many places require denominators.
Then $a^2\gamma$ has integral entries outside $S$ by
matrix multiplication. Thus every stabilizer satisfies
the preceding relative dimension bound with the same
$b$. For each finite $p$-subgroup $F\subseteq G_y$
the inclusion and cut are $F$-equivariant and exhibit
$C_*(y)_F$ as a retract of $(C_*)_F$. In particular
a bounding chain in the latter can simply be cut back.
When the coefficient ring is killed by a power of $p$,
the preceding Sylow and dimension arguments now show
that exactness of $(C_*)_F$ above $n+1$ for all finite
$p$-subgroups of $G$ implies exactness of the arithmetic
chains above $n+1+b+2$. It remains to prove that finite
subgroup hypothesis for the particular local coefficient
modules used in the expansions.

\paragraph{Finite subgroups and forbidden subspaces.}
Assume $p$ odd. In the preceding model let $B\subset Y$
be upper triangular at $S$ and integral invertible
elsewhere. Use the principal series coefficients
\[
                 f(xb)=\chi(b) f(x)\qquad (b\in B)
\]
with the smoothness and support requirements above.
Here $\chi$ is a locally constant character into the
units of the coefficient ring, trivial on the factors
off $S$. For $b\in B$ write $t_i(b)$ for its $i$th
diagonal entry at $S$, inverted on $P$, extended by
one elsewhere. Suppose on elements of $p$-power order
\[
                   \chi(b)^{-1}=\prod_i\delta_i(t_i(b)).
\]
This includes the normalization with additional factors
in $\chi^{-1}$ given by the $i$th and $(n-1-i)$th powers
of the $p$-adic cyclotomic character on the $P$ and
$S\setminus P$ parts respectively, indexing from zero.
Indeed $\mathbf Z_p^\times$ has no $p$-torsion for odd
$p$: reduction modulo $p$ first gives one, and for
$a\ge1$ and $z$ a unit, $(1+p^a z)^p-1$ has valuation
$a+1$ by the binomial formula.

Make the following explicit assumption on $W$.
For one fixed $v\in S$, and every finite $p$-subgroup
$T$ of the diagonal idèles supported at $S$ projecting
injectively to the $v$ component, require
$H_j(T,W)=0$ for $j>0$ with the scalar action
$t\mapsto\prod_i\delta_i(t_i)$. We prove the finite
subgroup exactness required above under this assumption.

Require the allowed positions to depend only on $S$
and to be closed under increases of the following
counts at fixed cardinalities: count indices below
each threshold off $P$, and indices at or above it on
$P$. Then $A(t)$ is closed and right $B$-stable.
Indeed for a fixed subspace the number of last nonzero
indices below a threshold before taking complements
equals the dimension of the intersection with the
corresponding initial coordinate space, by elimination.
On $P$ the count after taking complements is the same
dimension plus the size of the terminal coordinate
set minus the dimension of the subspace under consideration.
These dimensions are invariant under upper triangular
changes and can only increase under specialization,
since lower bounds on intersection dimension are
closed minor conditions. There are finitely many
position patterns on $S$, so an upward closed condition
is a finite union of these closed systems of inequalities.
Intersect over the shared subspaces.

Let $\Delta\subset G$ be a finite $p$-subgroup. At
$xB\in Y/B$ the stabilizer $D\subseteq\Delta$ acts
on values at $x$ by $\chi(\beta(\gamma))^{-1}$, where
$\beta(\gamma)=x^{-1}\iota(\gamma)x$, by left translation.
The map $\gamma\mapsto(t_i(\beta(\gamma)))_i$ is a
homomorphism injective already at $v$. Indeed trivial
diagonal there makes $\beta(\gamma)_v$ unipotent of
finite order, hence the identity since its minimal
polynomial divides a separable polynomial $X^m-1$
in characteristic zero. The rational embedding at
$v$ is faithful. Consequently $W$ has zero positive
homology for every subgroup of $D$ with this action.

At $xB$ call a nonzero proper rational subspace
forbidden if it fails the position condition there.
The forbidden set is $D$-stable. Consider all nonempty
ordered tuples of marked vertices with coefficients
$W$, modulo tuples sharing a forbidden subspace,
and take $D$-coinvariants. We show exactness above
$n+1$. In fact the unrestricted tuple complex after
coinvariants has homology $H_*(D,W)$: choose one
vertex orbit, identify it with $D$, and retract all
other free vertex orbits equivariantly onto it.
The tuple prism already proved gives the homotopy.
The same argument works on any nonempty invariant
subset with the corresponding stabilizer.

Resolve the subcomplex of discarded tuples by adjoining
to a tuple a nonempty list of distinct forbidden
subspaces it shares, in strictly increasing dimension.
They form a flag since they belong to each vertex
flag. Use alternating deletion in both directions,
with the usual sign $(-1)^j$ on the second differential
in first degree $j$. Augment in the list direction
by forgetting a singleton. For each discarded tuple
this is the augmented simplex on its shared forbidden
subspaces. Its contraction by a chosen vertex descends
to coinvariants by choosing that vertex equivariantly
on each free tuple orbit. Thus the double complex
computes the discarded homology by the elimination
argument above. In the tuple direction, group lists
by $D$-orbit. For each representative one obtains
the full tuple complex on vertices containing the list,
modulo its list stabilizer, by transport to the
representative. Empty vertex sets contribute zero.
Every such column has zero positive homology by the
subgroup condition on $W$. There are at most $n-1$
entries in a list. Thus the total homology vanishes
above $n-2$: eliminate a cycle starting at its largest
list degree, where the tuple degree is positive,
and continue downwards. For $n=1$ nothing is discarded.
The discarded tuples split off degreewise as a
$D$-module by their invariant complement. The resulting
short exact sequence after coinvariants proves the
assertion for the quotient.

\paragraph{From pointwise fillings to a global filling.}
Here are details of the localization needed for this
argument. The space $Y/B$ is Hausdorff since $B$ is
closed and has a basis of compact open sets, the
images of compact open neighbourhoods upstairs under
the open quotient map. Such neighbourhoods in $Y$
are translates of products of local congruence groups
and the integral groups at the remaining places.
The support of each coefficient projects into a
compact set in $Y/B$. Indeed off $S$ this is the
support condition, and at $S$ each flag has an
integral invertible matrix representative. To see
this, intersect its successive subspaces with the
standard local lattice. These are saturated submodules,
so one can extend bases successively over the
discrete valuation ring. Multiplication by the
indicator of a compact open subset of $Y/B$ preserves
the coefficients. The subset is stabilized by a
neighbourhood of one by compactness and continuity
of the action, shrinking to a symmetric neighbourhood
to obtain equality.

Evaluation at $x$ realizes every value $w\in W$.
Choose a compact open subgroup $U$ of $Y$ so small
that $x^{-1}Ux\cap B\subseteq\ker\chi$. Put
$f(uxb)=\chi(b)w$ on $UxB$ and zero elsewhere.
This is well defined by the kernel condition, left
$U$-invariant and compactly supported off $S$ since
$B$ is integral there. Thus restricting coefficients
to the finite orbit $\Delta xB$ gives all allowed
values independently by disjoint compact open cuts.
For each tuple the orbit points outside $A(t)$
contribute zero to the restriction of its coefficient
quotient, while at the others the value lies in the
corresponding copy of $W$ with the stated change of
representative. Taking coinvariants over the orbit
identifies this restricted complex with the point
complex just analyzed: transport every point to $xB$,
leaving precisely the stabilizer relations.

In each degree of the global coinvariants choose
one tuple per $\Delta$-orbit. Freeness identifies
that degree with the direct sum of the coefficient
quotients at these representatives. Thus a chain
whose restriction at $\Delta xB$ vanishes is zero
after cutting to some invariant compact open
neighbourhood of the orbit. Indeed only finitely
many coefficients occur. At each orbit point either
the representing function vanishes and is locally
zero by smoothness, or the point is outside the
closed set $A(t)$ and stays outside on a neighbourhood.
Take a common neighbourhood and intersect its finitely
many translates. These invariant cuts commute with
the boundary and descend to coinvariants.

Given a cycle above $n+1$, fill it on each orbit
and lift that filling to a global chain by the
evaluation construction. The difference between
the cycle and its lifted boundary is zero on an
invariant compact open neighbourhood as just proved.
The cycle is supported in a compact invariant set,
by taking the finite union of translates of the
compact supports of its representatives. Cover this
set by finitely many such neighbourhoods, disjointify
them by subtracting earlier ones, and sum the lifted
fillings cut to the resulting pieces. This gives a
global filling. Hence the exactness bound used for
the word calculation follows for these principal
series coefficients under the stated torus homology
condition.

\paragraph{Diagonal homology after imposing the parameters.}
We verify this condition for the following stage rings.
Use the local symbol model developed below, including
its hypotheses for detection of local powers. Write
$J=\prod_{v\in V}J_v$ for the joint local group.
At precision $a=j+1$ put $N=p^a$, $J_a=J/J^N$.
For each fixed $a$ and almost all $m$ in the stage
ultrafilter we have an isomorphism
\[
 \prod_{w\in S} k_{m,w}^\times/(k_{m,w}^\times)^N
                     \longrightarrow J_a ,
\]
where $S$ is the designated set at $m$. Indeed the
joint symbol on sequences is onto and detects powers
as proved below by the auxiliary prime argument.
Lift the finitely many elements of $J_a$ to sequences.
Their classes at $m$ are distinct and satisfy the
multiplication table on a common large set by power
detection applied to all differences and products.
If some classes were omitted on a large set, a
sequence of omitted classes there, lifted arbitrarily
and extended by one elsewhere, would have the same
symbol modulo powers as one chosen lift, a contradiction.
Send each class to its index and denote the resulting
map on idèles by $s_m$, ignoring places outside $S$.
This construction also identifies the symbol of each
fixed sequence modulo powers on a large set depending
on that sequence.

Let $\Gamma$ be a finitely generated abelian pro-$p$
group and $d:J^{n+1}\to\Gamma$ a continuous homomorphism
with continuous homomorphic left inverse $r$. Put
$Q=\Gamma/\Gamma^N$ and use bars for induced maps
modulo powers. Write $e_i$ for coordinate inclusion,
$i=0,\ldots,n$. In $A=(R/p^aR)[Q]$, for a commutative
coefficient ring $R$, take characters
\[
 c_i(x)=[\bar d e_i s_m(x)],\qquad
 c_*(x)=[\bar d e_n b_m(x)]
\]
where $b_m$ is any homomorphism into $J_a$. This
includes the global class symbol followed by a
homomorphic section into the local group, reduced
modulo powers. For any list of idèles $z_l$ (in
particular the chosen principal idèles) put
\[
 W=A/(p,c_n(z_l)-1:\text{all }l),\qquad
 L=\langle\bar d e_n s_m(z_l):\text{all }l\rangle.
\]
Then $W=(R/pR)[Q/L]$ canonically. In fact the
quotient map on group elements induces this map,
and sending a coset to the class of any representative
gives its inverse since all generators of $L$ act
as one.

Assume $\varnothing\ne P\subseteq S$ lies over $p$
and $[k_{m,w}:\mathbf Q_p]\le D$ on $P$ uniformly.
Take $a$ large enough that $p^a(p-1)>D$. For any
finite $p$-subgroup $T$ of idèle tuples injecting
on restriction to $P$, let $t$ act by
$\prod_{i<n}(c_i/c_*)(\operatorname{part}_S t_i)$.
This translates the basis $Q/L$ by a group element
whose image under the first $n$ coordinates of
$\bar r$ is $(s_m(t_i))_{i<n}$, since these coordinates
kill $L$ and the entire last factor. If this image
is trivial, every $t_{i,w}$ on $P$ is an $N$th power
$y^N$. As $t_{i,w}$ has $p$-power order, so does $y$.
If $y^N\ne1$, some power of $y$ has order $p^{a+1}$.
Such a root has degree $p^a(p-1)$ over $\mathbf Q_p$:
the polynomial $\sum_{h=0}^{p-1}(1+X)^{hp^a}$ for
the root minus one reduces to $X^{p^a(p-1)}$ modulo
$p$ and has constant term $p$. A monic factorization
over $\mathbf Q_p$ would be integral (the minimum
coefficient valuation adds under products by reduction
after scaling), and both positive-degree factors
would have constant term divisible by $p$. This is
impossible. Thus $t$ is trivial on $P$, hence trivial.

Consequently the basis is a union of free $T$-orbits.
For each orbit the homogeneous bar complex with these
coefficients after coinvariants is the ordinary tuple
complex over $R/pR$ on $T$: translate the basis index
to a chosen origin, uniquely, translating the tuple
at the same time. Prepending the identity contracts
the augmented complex by alternating deletion.
This proves the required vanishing, including for
every subgroup, without any flatness assumption on
$R/pR$. Taking any $v\in P$ now suffices above.
The order of quantifiers is all sufficiently large
$j$, then almost all $m$, then every such $T$.
The argument uses no global comparison of the two
last characters modulo the parameters.

\paragraph{The global congruence and the cyclic coactions.}
Retain the preceding notation. Suppose the product
of the local maps $\alpha:J\to H$ has a continuous
homomorphic section $\lambda:H\to J$, and let
$U=\ker\alpha$. Take finitely many sequences of
principal idèles $z_l=(z_{l,m})_m$ whose joint local
symbols $u_l$ topologically generate $U$. For example,
under a topological identification
$U\simeq\mathbf Z/q\mathbf Z\times\mathbf Z_p^b$,
the images of the coordinate generators suffice,
since integral vectors realize every residue class
in the free coordinates modulo every power of $p$.
Existence of such principal representatives and of
the section are hypotheses here.

At fixed precision let $\pi_m$ be the stage class map
to $H/H^N$ with the sequence comparison proved below
under the global power criterion. Use
$b_m=\bar\lambda\pi_m$ in $c_*$. Let $C$ be cyclic
of order $q$ a power of $p$, written multiplicatively,
and take a finite family of continuous characters
$\tau_l:J\to C$. Increase $a$ so that $q\mid N$.
We may use $\tau_{l,m}=\bar\tau_l s_m$ as stage
characters at this precision. Any prescribed family
with the same comparison on every sequence agrees
with these on a common large set of stages. Indeed,
if disagreement for one character occurs on a large
set, choose one offending idèle there at each stage
and the identity elsewhere. The comparison for that
sequence gives a contradiction. Intersect over $l$.

Write $x_S=\operatorname{part}_S x$. On a common
large set of $m$ we have simultaneously
\[
 \pi_m(x_S)=\bar\alpha s_m(x)\quad\text{for every }x,
 \qquad s_m(z_{l,m})=u_l\bmod J^N\quad\text{for every }l .
\]
For the first assertion apply the same choice of
offending arguments to the two maps. On a supported
sequence global reciprocity is the product of the
local images, so both comparisons give the same
answer. The second assertion uses only finitely many
fixed sequences. No intersection over all idèles or
over all precisions is needed.

In $A$, before reduction modulo $p$, put
$I=(c_n(z_{l,m})-1:l)$. Then
\[
                    c_n(x_S)-c_*(x_S)\in I .
\]
Indeed lift $s_m(x)$ to $g\in J$. The ratio of the
two group elements defining the characters is the
image under $\bar d e_n$ of the class of
$g\lambda(\alpha(g))^{-1}\in U$. Since the image of
$U$ in $J_a$ is finite, it is generated by the images
of the $u_l$. Each corresponding basis element becomes
one modulo $I$, proving the congruence. Conversely,
if $R/p^aR$ is nonzero, the congruence for all $x$
forces generation of that finite image by the given
$u_l\in U$. Indeed $A/I=(R/p^aR)[Q/L]$ by the same
coset argument as above. For $g\in U$ choose $x$
with $s_m(x)=g\bmod J^N$ by surjectivity. The global
factor is one, so equality of basis elements puts
$\bar d e_n(g\bmod J^N)$ in $L$. Applying the last
coordinate of $\bar r$ proves the assertion.

Finally define $\sigma_l(h)=\bar\tau_l((\bar r h)_n)$
on $Q$. With $[c]_C$ denoting the outer group basis
in $A[C]$, extend
\[
 \Delta_l:A\longrightarrow A[C],\qquad
 [h]\longmapsto [h][\sigma_l(h)]_C
\]
linearly over $R/p^aR$. This is multiplicative by
the character law, and augmentation gives the identity.
Applying it again to the coefficients attaches a second
identical group index, which proves coassociativity
for the diagonal map on $C$. Since $\bar r\bar d=1$
as an endomorphism, we obtain
\[
 \Delta_l(c_i(x_S))=
 \begin{cases}
 c_i(x_S),&i<n,\\
 c_n(x_S)[\tau_{l,m}(x_S)]_C,&i=n .
 \end{cases}
\]
These identities hold in the original stage algebra.
They require neither descent of the coactions to
$A/I$ nor duality of the characters with the generators.

\paragraph{Principal generators of the local kernel.}
We now discharge the principal representative hypothesis
in this model. Retain the section, the global and local
power comparisons below and the bounded degree hypothesis
at a place over $p$. Assume $S$ contains all places above
$p$, and the stage fields contain $\mu_p$ on a large set.
For the basis with one torsion coordinate assume in addition
that $U[p]$ has dimension at most one over $\mathbf F_p$.
This last condition is not needed for the representation
of elements of $U$ by sequences of $S$-units.

First the $S$-ideal class group at almost every stage has
order prime to $p$. Indeed the finite table comparisons at
precision $p$ identify the map
\[
 \prod_{w\in S} k_{m,w}^{\times}/(k_{m,w}^{\times})^p
       \longrightarrow D_m/(P_m D_m^p)
\]
with $J/J^p\to H/H^p$, which is onto by the section.
Here $D_m$ is the finite idèle group and $P_m$ consists
of products of principal idèles and units off $S$ extended
by one on $S$. Quotienting further by the supported
idèles gives the $S$-ideal class group modulo $p$th
powers by taking valuations away from $S$. This group
of classes before reduction is finite as a quotient of
the ordinary class group \cite[Theorem~4.4]{MilANT}.
Surjectivity of the $p$th power map on a finite abelian
group implies the assertion, since an element of order
$p$ would contradict injectivity.

Let $u\in U$ and choose a supported sequence $x$ with
joint symbol $u$. Its global symbol is one. For each
fixed $a\ge1$ and almost every $m$, global power
detection gives
\[
 x_m=\operatorname{princ}(c)\,v\,y^{p^a},
 \qquad c\in k_m^\times,\quad y\in D_m,
\]
where $v$ is a unit away from $S$ and one on $S$.
Outside $S$ the ideal of $y$ therefore has trivial
$p^a$th power in the class group just considered.
It is principal there, say with generator $b$.
Thus $c b^{p^a}$ is an $S$-unit and represents $x_m$
modulo local $p^a$th powers on $S$. At each $m$ take
an $S$-unit realizing the largest such precision
$a\le m$, allowing $a=0$ with unit one. For every
fixed precision this choice succeeds on a large set
as the ultrafilter is nonprincipal. Its joint symbol
equals $u$ by separation by all power quotients.
Conversely every sequence of $S$-units gives a symbol
in $U$, by principal reciprocity and triviality on
units off $S$.

We need one more consequence at precision $p$. At each
of the good stages an $S$-unit $c$ which is a $p$th
power at every place in $S$ is a global $p$th power.
Indeed $k_m(\sqrt[p]{c})/k_m$ is Galois with group
embedding in $\mu_p$ by the ratio of conjugate roots
to the chosen root. It splits on $S$. At a finite place
off $S$ every root is a unit and the roots have distinct
reductions, since $X^p-c$ is separable modulo that
place. Inertia fixes their reductions and therefore
the roots. The extension is consequently unramified
there. It has no infinite obstruction since $p$ is odd.
By the finite character reciprocity argument below
\cite[V, Proposition~5.2 and Theorem~5.3, p.~178]{Mil},
a nontrivial extension would yield a nontrivial
character of order $p$ on the $S$-ideal class group,
which is impossible. In particular a sequence of
$S$-units with trivial joint symbol consists almost
everywhere of global $p$th powers, by local power
detection.

The largest order of a global $p$-power root of unity
is constant, say $q=p^h$ with $h\ge1$, on a large set:
the local degree bound and the cyclotomic calculation
above bound the possibilities. Choose primitive roots
$\zeta_m$ of order $q$ there and one elsewhere.
Their symbol $t\in U$ has exact order $q$. Otherwise
$t^{q/p}=1$, so at any fixed sufficiently large
precision $a$ the roots $\zeta_m^{q/p}$ would be
local $p^a$th powers at the bounded degree place on a
large set, contrary to the same cyclotomic bound.
In particular $U[p]$ is generated by $t^{q/p}$.
There cannot be $w\in U$ with $w^p=t$. Represent $w$
by $S$-units $b_m$ as above. The trivial symbol of
$b_m^p/\zeta_m$ would make this quotient a global
$p$th power almost everywhere, giving a root of order
$pq$ in $k_m$. Moreover $U[p^i]$ has at most $p^i$
elements by induction using the $p$th power map.
Thus $U[q]=\langle t\rangle$, and an element of order
$pq$ would have $p$th power a generator of this group,
giving a $p$th root of $t$ after taking a suitable power.
All torsion in a pro-$p$ group has $p$-power order,
so this determines the entire torsion subgroup.

The group $U$ is finitely generated since
$g\mapsto g/\lambda(\alpha(g))$ projects $J$ onto it.
In the torsion-free quotient $U/\langle t\rangle$
lift a basis modulo $p$th powers. These lifts freely
generate over $\mathbf Z_p$. Indeed $p$-adic powers
are defined by reducing the exponent in each finite
$p$-group quotient. Successive approximation modulo
$p^a$th powers gives generation since these subgroups
shrink to one. A nonzero relation could be divided
by the largest common power of $p$ by torsion-freeness,
contradicting independence modulo $p$. Lifting these
generators to $U$ and adjoining $t$ therefore gives
a continuous bijection
$\mathbf Z/q\mathbf Z\times\mathbf Z_p^b\to U$,
a homeomorphism by compactness. Represent each lift
by the principal sequences constructed above. Compose
the projection from $J$ with the inverse coordinates,
reducing each free coordinate modulo $q$. These are
continuous dual characters into $\mathbf Z/q\mathbf Z$.
The finite comparisons give the identity matrix of
their evaluations on the chosen principal sequences
at almost every stage, since there are only finitely
many entries. This establishes the duality used for
the parameters without asserting a Kummer pairing
with global class characters.

\paragraph{Rank and power residue characters of the stage basis.}
Write $E_m$ for the $S$-units of $k_m$, and let
$d_m$ count its infinite places, counting a conjugate
pair once. We claim that on a large set of stages
\[
 E_m/E_m^p \ \xrightarrow{\ \sim\ }\ U/U^p
       \ \subseteq\ J/J^p,\qquad
 b=d_m+|S|-1 .
\]
The map into $J/J^p$ is the local table at precision
$p$ on principal idèles. Its kernel on $E_m$ is
$E_m^p$ by the preceding splitting argument, since a
global $p$th root of an $S$-unit is again an $S$-unit
by valuations. The image lies in the kernel of the
map to $H/H^p$ by the supported comparison and the
global table, which kills principal idèles and units
off $S$. The decomposition $J=U\times\lambda(H)$
identifies this kernel with $U/U^p$. The finitely many
representative sequences already constructed map to
its generators simultaneously on a large set. Thus
the map is an isomorphism and the chosen stage units
give a basis modulo $p$th powers.

Indeed the valuations on $S$ map $E_m$ to
$\mathbf Z^{S}$ with kernel the ordinary units and
image containing the class number times $\mathbf Z^{S}$,
since that power of each prime ideal is principal.
This image is free of rank $|S|$: project onto the
first coordinate, lift a positive generator and
proceed on the kernel, which contains the corresponding
multiples of all remaining coordinate vectors. Lifts
of a basis split the valuation map onto its image.
The ordinary units have rank $d_m-1$ by
\cite[Theorem~5.1, p.~85]{MilANT}. Their torsion
is the roots of unity, whose $p$-primary part is
cyclic of order $q$ by the choice of $\zeta_m$
(all $q$th roots are its powers). Thus reduction
modulo $p$th powers contributes one torsion dimension
in addition to $d_m-1+|S|$ free dimensions. Equating
this dimension with $1+b$ proves the formula.
Also, taking the order of the $S$-ideal class group
as $M_m$, we have $p\nmid M_m$ and for every finite
idèle $x$ there is a principal factor making $x^{M_m}$
a unit off $S$, by cancelling its ideal there.

Here is the residue condition at all primes of a
good stage, with its sign specified. Put
$\xi_m=\zeta_m^{q/p}$. For $u\in E_m$ choose
$\beta^p=u$ and write
\[
        g(\beta)/\beta=\xi_m^{\kappa_u(g)}
        \qquad(g\in\operatorname{Gal}(\overline{k_m}/k_m)).
\]
This defines a continuous additive character into
$\mathbf F_p$ independent of the root, since $\mu_p$
is fixed. Multiplying roots proves additivity in the
unit argument written multiplicatively. Define
$\psi_{u,m}$ on finite idèles by composing
$-\kappa_u$ with geometric reciprocity, taking the
infinite components to be one. This is locally constant,
trivial on principal idèles and on units off $S$ by
the finite reciprocity comparison below: inertia off
$S$ fixes $\beta$ by distinct reduction of the roots,
and the infinite decomposition groups have trivial
image for odd $p$. At $v\notin S$ the reductions of
$\mu_p$ have order $p$ as a group, so $p\mid Nv-1$,
where $Nv$ is the residue cardinality. A uniformizer
idèle $\varpi_v$ maps to inverse arithmetic Frobenius
on the unramified extension. Hence
\[
    \xi_m^{\psi_{u,m}(\varpi_v)}
       \equiv \beta^{Nv}/\beta
       =u^{(Nv-1)/p}\pmod v .
\]
Here one may reduce first at any prime above $v$,
then restrict to the base residue field. The minus
sign gives this formula for the same $\xi_m$ for
every basis unit.

These stage characters also determine a canonical
pairing once the roots $\xi_m$ are fixed. At precision
$p$ each $\psi_{u,m}$ factors through
$D_m/(P_mD_m^p)$ and is zero there exactly when
$u\in E_m^p$, by surjectivity of reciprocity for
the finite extension generated by $\beta$. Transport
the resulting bilinear forms through the two tables
to $U/U^p$ and $H/H^p$. There are only finitely many
forms on these finite groups, so one form occurs on
a large set. It is injective in the first variable
as a map to the dual of the second. For every chosen
basis sequence the associated character of $H/H^p$
therefore pulls back to the specified stage character
on a common large set. Identifying this pairing with
a separately normalized limiting Galois pairing still
requires a comparison of the root conventions.

\paragraph{Comparison by adjoining one prime.}
Write $X=U/U^p$, $Y=H/H^p$ and denote the residue
pairing just constructed by $A:X\times Y\to\mathbf F_p$.
We give a criterion for matching a prescribed bilinear
pairing $B$ on the same spaces. It only uses a vanishing
condition on inertia. In particular no choice of a common
normalization at different primes is needed for this criterion.

First work at a good stage, with $v\notin S$. Write
$P_m(T)$ for the principal idèles times the local units
off $T$, extended by one on $T$. In the enlarged quotient
\[
 C_m(v)=D_m/\bigl(P_m(S\cup\{v\})D_m^p\bigr)
\]
the image of the units at $v$ is a line over $\mathbf F_p$.
Indeed the local units modulo $p$th powers have order
$p$: reduction maps onto the cyclic multiplicative group
of the residue field, whose order is divisible by $p$,
and the principal units are $p$th powers by the Newton
estimate below. For cyclicity, the exponent of a finite
subgroup of a field's multiplicative group is attained
by multiplying elements of maximal prime-power orders
and bounds the group order by the root count.

To see injectivity, suppose a supported unit $z$ becomes
trivial in $C_m(v)$. Write
$z=\operatorname{princ}(c)\,e\,y^p$ with $e$ a unit
off $S\cup\{v\}$ and one there on the designated
components $S\cup\{v\}$. The ideal of $y$ away from
$S$ has principal $p$th power, including at $v$ since
$z$ is a unit. As the $S$-class number is prime to $p$,
choose $b$ generating this ideal away from $S$.
Then $c b^p$ is an $S$-unit locally a $p$th power
on $S$. It is a global $p$th power by the splitting
argument above. Therefore $z_v$ is a $p$th power
as well, necessarily of a unit. This proves injectivity.

For $u\in E_m$ let $j_v(u)$ be the class in $C_m(v)$
of its principal idèle restricted to $S$. It equals
the inverse class of the component at $v$, by principal
reciprocity. Hence
\[
 j_v(u)=0
 \quad\Longleftrightarrow\quad
 u\in(k_{m,v}^\times)^p
 \quad\Longleftrightarrow\quad
 \psi_{u,m}(\varpi_v)=0 ,
\]
writing the line additively. The second equivalence
uses the residue formula, cyclicity and the same lifting
of principal units.

For each $y\in Y$ choose a sequence $v_m$ outside $S$
with uniformizer class $y$ in the global table. Such
sequences exist by the simultaneous Frobenius argument
below applied to a lift of $y$ in $H$. Already at
precision $p$ one can take the finite abelian extension
corresponding to $P_m(S)D_m^p$ (with the infinite
components adjoined), using the openness and finite
index proved below. By reciprocity and the prime
distribution theorem
\cite[V, Theorems~5.3, 5.5 and~3.23]{Mil}, choose a
prime with the prescribed geometric class, excluding
also the rational indices at most $m$. Equivalently
use the inverse class for arithmetic Frobenius.

Suppose that for each $y$ one such sequence satisfies
the following implication for all $x\in X$, represented
by $S$-units $u_m$ through the table:
\[
 B(x,y)=0\quad\Longrightarrow\quad
                 j_{v_m}(u_m)=0\quad\text{on a large set}.
\]
This is independent of representatives since $j_v$
kills $E_m^p$. It suffices, for instance, that the
prescribed Frobenius value is obtained by applying
a nonzero linear functional on the added inertia line
to $j_{v_m}(u_m)$ on a large set. This sufficient
condition concerns only the enlarged class quotient,
not a formula for the residue symbol. The preceding
equivalences now imply $B(x,y)=0\Rightarrow A(x,y)=0$.

We show that $A=cB$ for a single $c\in\mathbf F_p^\times$.
For each nonzero $x$ the form $A(x,-)$ is nonzero,
so $B(x,-)$ is nonzero too. Its kernel is contained
in that of $A(x,-)$, and evaluating at a vector where
$B(x,-)$ is one gives $A(x,-)=c_x B(x,-)$ with
$c_x\ne0$. For proportional nonzero vectors the
scalars agree by linearity. For independent $x,x'$
the two forms $B(x,-),B(x',-)$ are independent by
injectivity. Comparing the two expansions at $x+x'$
gives $c_x=c_{x+x'}=c_{x'}$. This also covers dimension
one by the proportional case, and in dimension zero
take $c=1$. Replacing $\xi_m$ by $\xi_m^c$ divides
the residue exponents by $c$, giving precisely $B$.
The equality on the finite tables holds on a common
large set, hence for all primes off $S$ at each such
stage. This changes only the root used to express the
residue symbol. The original torsion generator and
its dual coordinates remain fixed. Applying this
criterion to an independently specified Galois
pairing requires verifying the displayed vanishing
implication for that pairing.

\paragraph{From a tame inertian element to the vanishing condition.}
We verify the implication in the bounded quotient model
constructed below. For each $y$ choose the preceding
primes $v_m$ also avoiding rational primes ramified in
the normal closure of $k_m/\mathbf Q$. Only finitely
many more primes are excluded at each stage. Choose
absolute prolongations and denote their limit place
by $w$, with inertia $I_w$. The rational residue
characteristics $\ell_m$ tend to infinity along the
ultrafilter. Since absolute inertia fixes $k_m$ at
these primes, $I_w\subseteq K$ for the field
subgroup $K$. This follows
from the sequence membership criterion and closedness.
The geometric Frobenius lift given by the sequence of
relative Frobenius lifts has class $y$ modulo powers
by the uniformizer comparison below.

Here are details on the tame coordinate. Every finite
continuous image of $I_w$ is cyclic. Indeed the kernel
contains the intersection with an open normal subgroup
of the ambient group, hence with the kernel of a
single admissible coordinate, by closure of the family
under finite intersections. At this coordinate stage
inertia has bounded order, say at most $D$, and for
$\ell_m>D$ its image is cyclic. To see this, pass to
the corresponding finite Galois local extension and
let $\pi$ be a uniformizer of the upper field.
The inertia action on the first graded piece of
the maximal ideal is by the residue multiplier
$\sigma(\pi)/\pi\bmod\pi$. Its kernel acts trivially
on every graded piece, since inertia fixes the residue
field. If $\sigma$ in that kernel moves an integral
element $a$, put $z=\sigma(a)-a\ne0$. For $d$ the
order of $\sigma$ the sum of $\sigma^i(z)$ for
$0\le i<d$ is zero but has leading term $d$ times
that of $z$, impossible when $\ell_m>d$. This proves
injectivity into the cyclic residue multiplicative
group. In the finite coordinate, the image of $I_w$
is the image of sequences of stage inertia elements
by density. Sending a sequence of generators there
gives a generator: the exponents expressing any other
sequence are bounded and therefore constant on a
large set. This proves the claim.

The mod $p$ tame coordinate $t_w:I_w\to\mathbf F_p$
can be taken from the action on $\sqrt[p]{\ell_m}$
with exponents in a chosen primitive $p$th root of
unity. Indeed the splitting fields
$\mathbf Q(\mu_p,\sqrt[p]{\ell_m})$ give an admissible
coordinate. Their degrees are bounded by $p(p-1)$,
the subgroup fixing $\mu_p$ has $p$-group image, and
outside $p,\ell_m$ distinct reduction of the roots
gives trivial inertia. At $\ell_m\ne p$ inertia fixes
$\mu_p$ by distinct reduction. The chosen radical
has valuation $1/p$ when $\ell_m$ has valuation one,
so the local ramification index is divisible by $p$.
Equivalently, if inertia fixed the radical it would
lie in the maximal unramified subextension, whose
value group is integral. Thus the exponent on inertia
is nonzero and taking its finite ultralimit yields
a continuous surjective character. This argument uses
the inertia and completion identifications recalled
below. Any other nonzero continuous mod $p$ coordinate
has the same kernel: the joint image of two such
characters is cyclic by the preceding paragraph,
hence a line.

Let $H^+$ be the global abelian pro-$p$ group with
$w$ added to the designated primes and write
$q^+:K\to H^+$ for its quotient map. The global
finite table below for this enlarged set identifies
$H^+/(H^+)^p$ with $C_m(v_m)$ on a large set.
The image of $I_w$ modulo powers corresponds precisely
to the added unit line. Indeed the local image theorem
below identifies the local image of inertia with the
symbols of unit sequences, and global compatibility
takes these to the classes of the supported units.
All such classes lie on the line, and choosing a
nontrivial class at each good stage shows that the
image is nonzero. More explicitly the transported
lines are constant on a large set since the target
is finite. The joint map from $I_w$ to this line
and to $\mathbf F_p$ by $t_w$ has cyclic image, so
\[
       t_w(\tau)=0\quad\Longrightarrow\quad
                      q^+(\tau)\in(H^+)^p .
\]

Suppose now the prescribed pairing has the following
required property. For a lift $a\in U$ of $x$ there
is $\tau\in I_w$ whose enlarged global class is the
image of the old local tuple $a$ extended by one at
$w$, with $t_w(\tau)=B(x,y)$. It suffices to have the
class equality modulo powers. Represent $a$ by the
principal sequence $u_m$ constructed above. Under the
enlarged comparison the extended tuple has global
class represented by $j_{v_m}(u_m)$: retain the old
components and put one at the new place before taking
the local symbols. Thus $B(x,y)=0$ implies precisely
the vanishing required above. This uses the enlarged
reciprocity comparison alone, without requiring a
section at the enlarged level. Existence of a prescribed
bilinear pairing with these elements is a separate
assertion. The local calculation does not impose a
common normalization of tame coordinates at distinct
places.

\paragraph{Construction and sign of the element.}
We now construct the pairing for the radical coordinate
in this model. Fix a single primitive root $\xi$ of
order $p$ in $\overline{\mathbf Q}$, using the exponent
of $g(\sqrt[p]{\ell_m})/\sqrt[p]{\ell_m}$ relative to
$\xi$ for the tame coordinate. On a large set $\xi$
belongs to $k_m$ and $\xi_m=\xi^d$ for one fixed
$d\in\mathbf F_p^\times$, since there are only finitely
many choices. For this convention the answer is
\[
                       B(x,y)=-d A(x,y).
\]
Here the sign concerns the restricted principal idèle
on the old places, and $y$ uses geometric Frobenius.

We first check which primes this must cover. Let $w$
be any absolute limit place outside the old level
with nonconstant rational prime and $I_w\subseteq K$.
Initially take a sequence representative with stage
primes $v_m$ of $k_m$. The absolute inertia groups
at these prolongations lie in $K_m$ on a large set:
otherwise a sequence of offending elements contradicts
the membership criterion. Thus $k_{m,v_m}$ is unramified
over $\mathbf Q_{\ell_m}$ there, by the inertia fixed
field description \cite[Theorem~7.58(a) and
Proposition~8.10]{MilANT} applied in a finite Galois
closure. In particular $\ell_m$ is a uniformizer.
The primes are outside the designated set and away
from $p$ on a large set by the orbit comparison below.

Write $D_w$ for the absolute decomposition group.
The index $[D_w:D_w\cap K]$ equals the common residue
degree $f$ on a large set. Indeed the stage indices
are bounded by $[k_m:\mathbf Q]$ and equal the local
degrees by the action of the decomposition group on
embeddings (its orbit has size the degree of the
minimal polynomial of a primitive element over
$\mathbf Q_{\ell_m}$ at the chosen embedding).
These degrees equal the residue degrees by
unramifiedness. On the large set of constant index
choose lists of stage coset representatives. Their
sequences give distinct cosets by membership and
exhaust them by density, since each coset is open
and the list index of a sequence is constant on a
large set. Consequently a sequence of geometric
absolute Frobenius lifts raised to $f$ gives a relative
Frobenius lift. All choices agree modulo $I_w$:
at the stages this follows from the residue action,
and $D_w/I_w$ is abelian since commutators of the
dense sequences lie in inertia. In particular changing
the transporter defining absolute Frobenius has no
effect modulo inertia. Denote the resulting class in
$Y$ by $y$. By reciprocity it is represented by the
uniformizer sequence at precision $p$.

At a good stage put $F=k_{m,v_m}$.
For $a,b\in F^\times$ define $[a,b]\in\mathbf F_p$ by
\[
 \xi^{[a,b]}=
 \frac{\operatorname{rec}^{\rm geom}_F(a)(\sqrt[p]{b})}
      {\sqrt[p]{b}} .
\]
The radical extension is abelian since $\mu_p\subset F$.
The symbol is bilinear by multiplicativity and the
root ratio formula. It is alternating: if $a$ is not a
$p$th power then $F(\sqrt[p]{a})/F$ has degree $p$
and the norm of the radical is $a$ since $p$ is odd.
Local reciprocity kills norms on that extension
\cite[I, Theorem~1.1(b)]{Mil}. For a $p$th power the
assertion is immediate. Expanding $[ab,ab]$ now gives
skew symmetry. For an $S$-unit $u_m$, the extension
by its radical is unramified here, so
\[
 [u_m^{-1},\ell_m]=[\ell_m,u_m]
                 =-d\,\psi_{u_m,m}(\varpi_{v_m})
\]
by geometric reciprocity \cite[I, Theorem~1.1(a)]{Mil}
and the residue formula above.

Represent $a\in U$ by the sequence $u_m$. Choose
$\tau_m$ in local inertia lifting geometric reciprocity
of $u_m^{-1}$: a lift to the decomposition group is
in inertia because units act trivially on every
unramified extension. Use the identity off the good
set. The sequence gives $\tau\in I_w$, and the last
calculation gives $t_w(\tau)=-d A(x,y)$ for
$x=a\bmod U^p$. Its image in the full enlarged group
$H^+$ is the global symbol of the old tuple extended
by one. Indeed the product of the old supported
principal components and the component $u_m$ at
$v_m$ differs from the full principal idèle only by
units off the enlarged set. Their global images
therefore multiply to one. Local compatibility
identifies the inverse of the new component's image
with $q^+(\tau)$, proving the asserted equality at
every precision.

Finally each absolute place is a $K$-translate of a
sequence place as shown below. Conjugate the element
by the transporter. The global abelian images are
unchanged and so is the tame exponent: $K$ fixes
$\mu_p$ by stage membership and density, and changing
a radical by a $p$th root of unity does not affect
the inertia ratio. More explicitly the radical
coordinate is computed in the bounded splitting-field
quotient above, where conjugation by an element
fixing $\mu_p$ preserves the multiplier of inertia.
Thus the formula holds at every such place. It also
determines the character on $Y$ uniquely for each
$x$: every $y$ occurs at an auxiliary prime, and two
elements with the same enlarged class have equal
tame exponent by the joint line calculation. With
this normalization the primitive root for expressing
the residue formula using $B$ is $\xi^{-1}$, since
$\xi_m=\xi^d$. No change to the torsion basis is
required.

\paragraph{Perfectness and restriction to decomposition groups.}
In the same model the map
\[
 X=U/U^p\longrightarrow
       \operatorname{Hom}(Y,\mathbf F_p),\qquad
 x\longmapsto B(x,-),\qquad Y=H/H^p ,
\]
is an isomorphism. In particular it accounts for all
continuous mod $p$ characters of the field subgroup
unramified off the designated places, since $H$ is
its maximal abelian pro-$p$ quotient with this
ramification condition. For $a\in U$ with class $x$
the character is zero precisely when $a\in U^p$.
At each designated prime $v$ its restriction to the
decomposition group is zero precisely when
$\operatorname{pr}_v(a)\in J_v^p$.

To prove surjectivity, transport a nonzero functional
on $Y$ to the finite idèles of a good stage by the
global table. Its kernel contains $P_mD_m^p$ and
is open by the power neighbourhood calculation below.
By the finite character comparison below
\cite[V, Proposition~5.2 and Theorems~5.3, 5.5,
pp.~178--179]{Mil}, it comes from a character
$\theta$ cutting out a cyclic extension $M/k_m$ of
degree $p$, unramified outside $S$. The infinite
condition holds since $p$ is odd. Choose a generator
$\sigma$ of its Galois group. On the $k_m$-space
$M$ this operator is diagonalizable since $X^p-1$
splits with distinct roots. Some eigenvalue is
nontrivial because $\sigma$ is nontrivial. Taking a
suitable power of a nonzero eigenvector gives
$\beta$ with $\sigma\beta=\xi^{\theta(\sigma)}\beta$.
Thus $\beta^p=c\in k_m^\times$ and the ratio character
for $\beta$ relative to $\xi$ is exactly $\theta$.

At a finite prime outside $S$ the normalized valuation
of $c$ is divisible by $p$, since extending the
valuation to $M$ introduces no ramification factor.
Thus the ideal of $c$ away from $S$ is $\mathfrak b^p$.
As the $S$-class number is prime to $p$, the ideal
$\mathfrak b$ is principal away from $S$, say generated
by $b$. Replace $\beta$ by $\beta/b$. The character
does not change and the new radicand $u=c/b^p$ lies
in $E_m$. With geometric reciprocity the stage
character of $B$ for this unit is exactly $\theta$
composed with reciprocity: the exponent relative to
$\xi$ is $d$ times that relative to $\xi_m$, and
$\psi_{u,m}$ used the negative exponent. The table
for $B=-dA$ holds for all unit classes simultaneously
at a good stage. Consequently the image of $u$ in $X$
maps to the required functional. The zero functional
comes from one, and injectivity was proved above.
This proof uses the prime-to-$p$ class number obtained
from the section, independently of any dimension
identity for the pairing.

For the local assertion write $Z_v=J_v/J_v^p$ and
$Z=\prod_{v\in V}Z_v$. At a good stage use the local
table to transport the symbol $[z,u]$ defined above
to $Z_v\times Z_v$, using the completion at $v_m$.
The table respects the individual factors: classes
supported at one prime map into that factor by
projection of the joint symbol, first on sequences
and then uniformly by choosing offending arguments.
Surjectivity of the product table gives surjectivity
on each factor. The symbol is nondegenerate. If $u$
is not a local $p$th power, its radical generates a
cyclic extension of degree $p$, and local reciprocity
maps onto this group \cite[I, Theorem~1.1(b)]{Mil}.
Thus some $z$ gives nonzero exponent. The argument
uses characteristic zero and $\mu_p$ in the local
field and applies also above $p$. Alternation gives
nondegeneracy in the other variable. There are only
finitely many possibilities for these forms on the
fixed finite spaces, so denote their simultaneous
values on a large set by $[\, ,\,]_v$.

Let $\bar\alpha:Z\to Y$ be induced by the local maps.
For $x\in X\subset Z$ and $z\in Z$ we have
\[
                 B(x,\bar\alpha z)
                   =\sum_{v\in V}[z_v,x_v]_v .
\]
Indeed at a common good stage evaluate the character
of the representing unit on the product of supported
local arguments. Global and local reciprocity agree on
each argument by \cite[V, Proposition~5.2]{Mil}, with
both maps inverted. The ratio exponent relative to
$\xi$ is the one just identified with $B$. Taking
one component at a time proves the formula. Since
the decomposition group maps onto $J_v$ and its
global image is $\alpha_v(J_v)$, nondegeneracy gives
the claimed local criterion. More generally the
orthogonal complement of $X$ in $Z$ for this sum of
local symbols is $\ker\bar\alpha=X$: the first equality
uses surjectivity onto the dual of $Y$, the second
uses the section. This identifies the orthogonal
complement without a comparison with any separately
normalized cohomological cup product.

\paragraph{The sign of the local cup product.}
Identify $\mathbf F_p$ with $\mu_p$ by $i\mapsto\xi^i$
in the second factor and in the target. For a completion
$F$ of a good stage write $\operatorname{Inv}_F$ for
the Brauer invariant on $H^2(F,\mu_p)$, reading
$i/p\bmod\mathbf Z$ as $i\bmod p$. If $\chi$ is a
continuous mod $p$ character and $\delta u$ is the
Kummer class given by $g(\sqrt[p]{u})/\sqrt[p]{u}$,
then
\[
 \operatorname{Inv}_F(\chi\smile\delta u)
           =-\chi(\operatorname{rec}^{\rm geom}_F(u)).
\]
Indeed \cite[III, \S4, Steps 2--3 and proof of
Proposition~4.3, pp.~112--113]{Mil} identifies this
ordered cup with evaluation on arithmetic reciprocity.
Inverting the Artin map accounts for the sign.
The coefficient order is invertible in $F$, even at
places of residue characteristic $p$. At a place over
$\ell\ne p$ unramified over $\mathbf Q_\ell$, the
opposite order $\delta\ell\smile\chi$ therefore gives
$+1$ for the unramified character taking geometric
Frobenius to one. Indeed the sum of the two cups is
the negative coboundary of the pointwise product of
their exponent characters, as follows by expanding
at $(g,h)$.

This convention is forced even if one starts with
additive local invariants on these cohomology groups
specified only by global summation and the preceding
tame normalization at completely split rational primes.
Here global summation means that the values on a
global continuous two-cocycle sum to zero over any
finite set containing the primes above $p$ and the
ramification of a finite Galois quotient carrying
the cocycle. Fix a finite place $v$ of the stage
field $k$. Choose a distinct place $w$ over a rational
prime $\ell\ne p$ splitting completely in the normal
closure of $k$, by \cite[V, Theorem~3.23]{Mil}.
At $w$ the normalized class just computed generates
the group of order $p$, so both invariants agree.

For any class at $v$ of standard value $i$, prescribe
the class of value $-i$ at $w$ and zero elsewhere.
By \cite[VIII, Theorem~4.2, p.~241]{Mil} these are
the localizations of a global Brauer class, killed by
$p$ by injectivity in the same exact sequence.
The Kummer identification with $H^2(k,\mu_p)$ and
its local versions follow from
\cite[III, \S4, Step 2, p.~112]{Mil}. The field is
totally imaginary since it contains $\mu_p$ for odd
$p$. Represent the global class by a continuous
cocycle factoring through a finite quotient, possible
by compactness and finiteness of the coefficients.
Include $v,w$ and all ramified primes of that quotient
in the summation set. The second invariant must then
also give $i$ at $v$. This argument fixes the scalar
without dividing by a local degree.

For the passage to the limit let $\Delta$ denote
the decomposition group in the field subgroup at $v$.
Use the finite coordinate identifications of its
images with the stage decomposition images proved
below. For continuous mod $p$ two-cocycles on $\Delta$,
factor through one finite coordinate, transport to
the stage image, inflate to the local absolute Galois
group and take the finite ultralimit of the invariants.
Here a finite quotient of the stage decomposition
group is read on a completed finite Galois extension
as explained below. If the full decomposition group
is used, the same description applies: these completed
extensions are cofinal since any finite local Galois
extension is generated by a root of a separable
irreducible polynomial. Approximate its coefficients
by stage field elements and use
\cite[Proposition~7.61, p.~132]{MilANT}. The splitting
field of the approximating polynomial over the stage
field has a completion containing the original local
extension, since the original extension is normal.

The limiting invariant is well defined. Compactness
gives a finite coordinate for any finite list of
continuous cochains by covering their domains by
finitely many products of cosets and refining. At
a common refinement the quotient maps between images
agree at almost every stage: test on sequences
representing the finitely many elements of the finer
image. Thus refinement gives the same inflated
cochain, and the differential and cup product commute
with transport by their finite formulas. In particular
a coboundary remains a coboundary by transporting its
primitive too. The same value results if one first
takes the stage limit at each sufficiently fine
coordinate and then takes a limit over refinements,
since the first values are constant there. Changing
a representative place by a transporter in the kernel
of the coordinate leaves its quotient image unchanged
and identifies the local fields by conjugation.
The coefficient root is fixed by the field subgroup.
Invariants of cups are preserved under this
identification by the displayed reciprocity formula
and naturality of local reciprocity.

Write $\eta_a$ for the character $B(x,-)$ pulled
back to the field subgroup, where $x=a\bmod U^p$.
For any continuous character $\chi:J_v\to\mathbf F_p$
also viewed on $\Delta$, we obtain
\[
 \operatorname{Inv}_v(\chi\smile\eta_a|_\Delta)
                   =-\chi(\operatorname{pr}_v a).
\]
Indeed the transported restriction of $\eta_a$ is
the local Kummer character of $u_m$ relative to $\xi$.
To check this, evaluate on local reciprocity images.
The preceding symbol formula gives exactly the
radical exponent there, and the finite table comparison
holds simultaneously on every local power class.
Characters agreeing on these images agree everywhere
by surjectivity of reciprocity on their joint finite
abelian quotient. Likewise the transported $\chi$
evaluated at geometric reciprocity of $u_m$ is
$\chi(\operatorname{pr}_v a)$ on a large set. Applying
the finite cup formula gives the assertion. Taking
$\chi$ to be the restriction of a character of $J$
therefore recovers its value on the single supported
component of $a$ as the negative cup invariant.

\paragraph{Enlarging the level and lifting a cyclic norm.}
For a field subgroup $K$ and a finite set $S$ of its
primes write $J_S,H_S,\alpha_S,U_S$ for the local
product, global quotient, reciprocity map and kernel
used above. Thus $H_S$ is obtained from the maximal
abelian pro-$p$ quotient of $K$ by killing the images
of inertia outside $S$. We use multiplicative notation.
There are two different operations on the kernels.

First keep $K$ fixed and take $S\subseteq T$. The
projection $J_T\to J_S$ sends any $b\in U_T$ whose
new components belong to the respective inertia
images into $U_S$. Indeed those images die under
$H_T\to H_S$. Conversely every $a\in U_S$ has such a
lift. Extend $a$ by ones. Its image in $H_T$ belongs
to the kernel of $H_T\to H_S$, which is exactly the
product of the images of inertia at $T\setminus S$.
This follows from the quotient definition: conjugate
inertias have the same image in the abelian quotient,
and the product of finitely many compact subgroups is
closed. Choose supported inertia components mapping
to the inverse of that image and multiply by them.

Under the preceding Kummer hypotheses at both levels,
every such lift has the same character on $K$ as $a$.
To see this, consider a new prime $v$. Its component
is represented by a sequence of local units by the
local image description below. The principal sequence
representing $b$ therefore has local class modulo
$p$th powers represented by units there, by local
power detection. Since $S$ contains all places over
$p$, the corresponding local radical extension is
unramified, by distinct reduction as above. The
transported Kummer character thus kills inertia there.
Indeed it kills the images of all sequences of local
units by the symbol formula, and these fill the inertia
image in $J_v$. Consequently the character descends
to $H_S$. At each old prime it agrees with the
character of $a$ by the same local symbol formula,
using the same root $\xi$ and the same prime
representatives at both levels. The local images
generate $H_S$ by surjectivity of $\alpha_S$, proving
equality. This also explains why the inertia condition
on the added components matters.

Next let $K'\triangleleft K$ be open with cyclic
quotient of $p$-power order, unramified outside $S$,
meaning that the inertia subgroups of $K$ there
lie in $K'$. Use the full set $S'$ above $S$ and
write $J',H',\alpha',U'$ for the corresponding
objects. Inclusions induce maps $N:J'\to J_S$ and
$f:H'\to H_S$. For $N$ multiply the images of the
local factors over each prime after transporting the
chosen prolongations to the same absolute place.
Two transporters differ by a decomposition element,
whose conjugation is trivial on the abelian target.
The map $f$ exists because inertia outside $S'$ dies
in $H_S$. We claim
\[
             N(U')=N(J')\cap U_S
             \qquad\text{if }\alpha'\text{ is onto}.
\]
No splitting of $\alpha'$ is needed here.

Choose $g\in K$ lifting a generator of $K/K'$.
Conjugation by $g$ induces an automorphism $\gamma$
of $H'$ and one of $J'$ permuting the local factors
and transporting their decomposition groups.
Independence of choices upstairs follows as before
using conjugation in the upstairs decomposition groups.
By evaluation on each local group we have
\[
 \alpha_S N=f\alpha',\qquad
 \alpha'\gamma=\gamma\alpha',\qquad N\gamma=N .
\]
For the last identity one can follow the conjugation
by $g$ with the original transporter composed with
$g^{-1}$.

In fact $\ker f=\{\gamma(y)y^{-1}:y\in H'\}$.
The right side is a closed subgroup $C$ by compactness
and commutativity, and lies in the kernel. Let $R$
be its inverse image in $K'$ under $K'\to H'$.
It is closed and normal in $K$, since it is invariant
under $K'$ and $g$. In $K/R$ the subgroup
$K'/R=H'/C$ is central, as conjugation by $g$ acts
trivially on it. Every element is a power of the
image of $g$ times a central element. Thus $K/R$
is abelian. It is pro-$p$ since every finite quotient
is an extension of an image of $H'/C$ by a quotient
of $K/K'$. All inertia outside $S$ lies in $K'$ and
dies already in $H'$, so $K\to K/R$ factors through
$H_S$. Restricting to $K'$ shows that the projection
$H'\to H'/C$ factors through $f$, proving the reverse
inclusion.

Now if $x\in J'$ and $Nx\in U_S$, write
$\alpha'(x)=\gamma(y)y^{-1}$ and choose $z\in J'$
with $\alpha'(z)=y$. Then
\[
              a=xz\,\gamma(z)^{-1}\in U',
                 \qquad Na=Nx .
\]
The opposite inclusion follows from the commuting
square. This proves the assertion for the local
pro-$p$ groups. In the arithmetic model where the
principal representation argument applies upstairs,
$a$ is represented by a sequence of $S'$-units.
Equality here is equality of symbols at every fixed
precision on a large set of stages. It does not
assert an exact norm equation for a specified element
of any individual number field.

Cyclicity enters at the central extension step. For
example take the group of upper unitriangular
three-by-three matrices over $\mathbf F_p$ and its
central subgroup with only the upper right entry
free. The quotient is $\mathbf F_p^2$, but the central
subgroup maps trivially to the abelianization:
the commutator of $1+sE_{12}$ and $1+E_{23}$ is
$1+sE_{13}$. All conjugation differences on the
central subgroup are trivial. Thus even collecting
all such differences would not prove the kernel
identity for general abelian quotients.

\paragraph{Nontrivial products of characters in a tower.}
Let $R$ be a commutative ring and number the characters
as $\chi_i:J_S\to R^\times$, $0\le i\le n$. For
$I\subseteq\{0,\ldots,n\}$ write
\[
 \chi_I=\prod_{i\in I}\chi_i,\qquad
 D_I(S)=(\chi_I(a)-1:a\in U_S)\subseteq R .
\]
This is the image ideal for the same subset at every
place. Indeed if $e_i$ inserts an element into the
$i$th coordinate of $J_S^{n+1}$, the corresponding
augmentation generators are
$[\prod_{i\in I}e_i(a)]-1$. Evaluation sends each to
the displayed difference by multiplicativity. The
nonvanishing condition needed here is
\[
 D_{\{j+1,\ldots,n\}}(S)\ne(0)
                     \qquad(0\le j<n).
\]
Equivalently, for each terminal segment
$I=\{j+1,\ldots,n\}$ some $a_I\in U_S$ has
$\chi_I(a_I)\ne1$. The condition is vacuous for $n=0$. Nonzero differences
need not be units.

For $S\subseteq T$ take characters on $J_T$ restricting
to the given ones on the old factors and trivial on
inertia in each new factor. In fact for a given $I$
it suffices that the product be trivial there.
For each $a\in U_S$ use the lift in $U_T$ just
constructed. The new components make no contribution
to the product, so every old generator occurs upstairs:
\[
                         D_I(S)\subseteq D_I(T).
\]
This step needs no coefficient restriction.

For the cyclic extension above let $e=[K:K']$ and
use the characters $\chi_i\circ N$ upstairs. Assume
$\alpha'$ onto. We have
\[
 U_S^e\subseteq N(U')\subseteq U_S,\qquad
 (\chi_I(a)^e-1:a\in U_S)
               \subseteq D_I(S')\subseteq D_I(S).
\]
Indeed each local component of $a$ lifts to an element
of its decomposition group in $K$. The $e$th power
of this element belongs to $K'$ and still fixes the
chosen absolute place. Use its local class at one
prime above the old prime and the identity at the
others. Multiplying over old primes puts $a^e$ in
$N(J')$. It also belongs to $U_S$, so the cyclic
norm identity puts it in $N(U')$. The ideal inclusions
follow by evaluation.

Consequently the terminal segment condition persists
if $R^\times$ has no nonidentity element of order $p$.
Indeed a nonidentity element killed by a power of $p$
would have a power of order $p$. More precisely it
suffices for each product under consideration to have some value
on $U_S$ of order not dividing $e$. The root
condition can be checked after an injective ring map,
and holds in any reduced ring of characteristic $p$
since $z^p-1=(z-1)^p$. Even in characteristic $p$
with nilpotents the two ideals in the cyclic step
have the same radical, since each old generator has
its $e$th power in the new ideal.

For any finite tower of these operations in the same
coefficient ring, with cyclic degrees $d_1,\ldots,d_r$,
and every $a$ in the initial kernel, the element
$\chi_I(a)^{d_1\cdots d_r}$ is a value of the final
product $\chi_I$ on the final kernel. This is
induction using the two lifts, with exponent one at
level enlargement. It gives propagation through the
tower even when the composite extension is not cyclic.
In characteristic $p$ the same propagation holds
at each prime ideal where the initial differences
do not all vanish for any segment under consideration, by passing
to the residue field.

The coefficient qualification cannot simply be
dropped from this group argument. Take abstract
decomposition data with $K=C_p$, two designated
decomposition groups both equal to $K$, no other
inertia, and $K'=1$. Then $J_S=C_p^2$ maps by
multiplication to $H_S=C_p$ and $U_S$ is the
antidiagonal. The upstairs groups are trivial.
With $n=1$ take $\chi_1$ to send a generator in
the first factor to $1+\epsilon$ in
$\mathbf F_p[\epsilon]/(\epsilon^2)$ and to kill
the second factor. Its difference ideal on $U_S$
is $(\epsilon)$ and becomes zero upstairs.

\paragraph{Comparing Frobenius polynomials at two auxiliary levels.}
For a finite level $T$ of the field subgroup $K$ let
$P_T$ be the kernel of the maximal pro-$p$ quotient
of $K$ unramified outside $T$, with no commutativity
requirement. Thus one intersects the kernels of all
continuous finite $p$-group quotients killing the
specified inertia groups. Include all primes above
$p$ in the levels. For an absolute place $w$ over
a prime outside $T$ write $g\sim_T w$ if $g\in K$
has the image of geometric Frobenius there modulo
$P_T$. Two choices of lift differ by inertia, so
this specifies a coset once the prolongation is fixed.
Use the same notation for a level and its inverse
image among absolute places.

We need the following strengthening of the abelian
prime selection argument. In the bounded quotient
model below, for every $g\in K$ there is a moving
absolute place $v$ outside $T$ with $g\sim_T v$.
Indeed $K/P_T$ is topologically finitely generated.
Its elementary abelian quotient has finite dimension
by the finite generation argument below for the
abelian quotient at $T$. Lift a basis. In every finite
$p$-group quotient the lifts generate, since otherwise
a maximal subgroup containing their images gives a
nonzero character vanishing on the basis, by the
maximal subgroup argument below. This proves density.
There are then only finitely many open normal subgroups
of each index, by the permutation actions on cosets
and determination of a continuous homomorphism on a
dense subgroup. Choose a decreasing sequence of open
normal subgroups $N_j$ of $K$ containing $P_T$ with
intersection $P_T$, by taking successive finite
intersections.

For each $j\ge1$ choose an admissible coordinate
kernel $W_j\subseteq N_j$ of the ambient group,
refining the previous ones. The finite tables below
identify $K/W_j$ with a finite quotient of the stage
absolute Galois group of $k_m$ on a large set of $m$.
These identifications respect projection to every
earlier coordinate on a common large set for this
$j$: check the finitely many quotient elements using
representing sequences. Choose decreasing large sets
$E_j$ on which all these statements through $j$ hold.
At stage $m$ take the largest $j\le m$ with $m\in E_j$.
If none exists use arbitrary data, as these indices
are negligible. In the finite Galois extension of
$k_m$ corresponding to the indicated quotient choose
a prime whose arithmetic Frobenius is conjugate to
the inverse of the image of $g$, by
\cite[V, Theorem~3.23, p.~164]{Mil}. Avoid the level,
the primes above rational primes at most $m$ and
ramification in the normal closure over $\mathbf Q$.
These are finite exclusions at each stage. Choose
the prolongation to achieve equality with the desired
element for geometric Frobenius, since translating
a prolongation conjugates Frobenius. Lift further
to an absolute place and take a relative geometric
Frobenius lift there.

The resulting sequence gives a moving place outside
$T$ by the orbit comparison. It gives a relative
Frobenius lift by the residue degree calculation
above, since ramification was excluded. For every
fixed $i$ the chosen $j$ is at least $i$ on a large
set. The image of the sequence of lifts thus agrees
with $g$ modulo $W_i$, hence modulo $N_i$. Intersecting
the latter subgroups in $K$ proves the assertion.
No intersection of countably many large sets was
taken. This uses finite generation only for the
abelian quotient and does not assume the existence
of a representation realizing any Hecke data.

Let $T_1,T_2$ contain $S$ with $T_1\cap T_2=S$.
Then
\[
                       P_S=P_{T_1}P_{T_2}.
\]
The product is closed by compactness and normal.
Its quotient is pro-$p$ as a quotient of $K/P_{T_1}$,
and kills inertia at every prime outside $S$ since
that prime lies outside at least one of the two
levels. This gives one inclusion, and monotonicity
gives the other. Moreover for an open normal subgroup
$K_i$ of $p$-power index unramified outside $T_i$,
the kernel computed in $K_i$ at the primes over $T_i$
equals $P_{T_i}$. Indeed $P_{T_i}\subseteq K_i$ and
restriction gives one inclusion. Conversely take the
core in $K$ of any open normal subgroup of $K_i$
defining an allowed finite $p$-quotient. Modulo the
core, $K_i$ embeds into a finite product of the
conjugate $p$-quotients, and $K/K_i$ is a $p$-group.
Every inertia outside $T_i$ lies in $K_i$ and in
each conjugate kernel. This proves the other inclusion.

Suppose now given representations $\rho_i$ of $K_i$
over a field and one assignment of polynomials $L_w$
to primes outside $S$, independent of prolongation.
Assume for each $i$ that
\[
   \det(1-X\rho_i(g))=L_v(X)
             \qquad(g\in K_i,\ g\sim_{T_i}v).
\]
These are hypotheses on the auxiliary representations.
For instance, in a cyclic degree $p$ step the selected
primes split in the step: their Frobenius belongs to
$K_i$ and inertia is killed there, so the decomposition
image is trivial. Agreement at split primes then
suffices provided $\rho_i$ kills the upstairs kernel
just computed.

Take $g\in K_1$ with $g\sim_S w$. Suppose $w\notin T_2$
and the decomposition subgroup at $w$ lies in $K_2$.
Choose a Frobenius lift $\phi$ there. Write
$g^{-1}\phi=ab$ with $a\in P_{T_1}$, $b\in P_{T_2}$.
Choose $v$ with $ga\sim_{T_1\cup T_2}v$ as proved
above. Then $g\sim_{T_1}v$ and $\phi=gab\sim_{T_2}v$.
Since $\phi\in K_2$ and $\phi\sim_{T_2}w$, we obtain
\[
 \det(1-X\rho_1(g))=L_v(X)
       =\det(1-X\rho_2(\phi))=L_w(X).
\]
In particular $w$ may be in $T_1\setminus S$.
The second auxiliary representation may depend on
$w$. Producing it with the stated splitting and
polynomial conditions is a separate requirement.

\paragraph{Descent of the representation and its ordered local flags.}
Keep the preceding hypotheses for $K_1$ and suppose
the second comparison is available for each required
$w$. Write $\rho=\rho_1:K_1\to\mathrm{GL}_r(\Omega)$,
where $\Omega$ is a field. Assume that the matrices
$\rho(g)$ span $M_r(\Omega)$ over $\Omega$ and that
$K/K_1$ has order $p$ with nontrivial inertia image
at some prime outside $S$. Then there is a unique
representation $\sigma$ of $K$ extending $\rho$ and
killing $P_S$. Its matrices span the same algebra,
and its geometric Frobenius polynomials outside $S$
are the $L_w$.

Indeed let $k\in K_1\cap P_S$. For every $g\in K_1$
choose a moving $w$ with $g\sim_S w$. Since also
$gk\sim_S w$, the comparison gives equality of the
two polynomials. Their linear coefficients yield
\[
       \operatorname{tr}\bigl(\rho(g)(\rho(k)-1)\bigr)=0 .
\]
By spanning this holds with every matrix in place
of $\rho(g)$. Testing on matrix units gives $\rho(k)=1$.
The stated inertia image lies in the image of $P_S$
and generates $K/K_1$ by its prime order. Thus
$K=K_1P_S$, and the canonical isomorphism
\[
              K_1/(K_1\cap P_S)\simeq K/P_S
\]
gives the unique extension with the specified kernel
condition. It is continuous if $\rho$ is continuous,
since the displayed map is a continuous bijection
of compact Hausdorff groups. Every Frobenius lift
modulo $P_S$ has a representative in $K_1$, proving
the polynomial assertion. The image is unchanged.
The argument assumes the auxiliary realizations of the polynomial
data and gives no automorphic realization by itself.

Fix a place over $S$ and put $D=K\cap D_w$,
$D'=D\cap K_1$. Suppose there are characters
$\delta_i:D\to\Omega^\times$, $1\le i\le r$, such that
\[
 \det(1-X\rho(h))=\prod_{i=1}^r(1-X\delta_i(h))
                         \qquad(h\in D').
\]
Assume that for some $s\in D$ the $\delta_i(s)$
are pairwise distinct and that $\Omega^\times$ has
no element of order $p$. Then the same polynomial
identity holds for $\sigma$ on all of $D$. Moreover
if the characters are given in an order satisfying
\[
       \prod_{i=1}^r\bigl(\rho(h_i)-\delta_i(h_i)1\bigr)=0
                    \qquad(h_1,\ldots,h_r\in D'),
\]
the ordered identity holds for arbitrary arguments in
$D$ with $\sigma$. The factors are multiplied from
left to right in increasing index. Thus one may
prescribe the original order at one set of places
above $p$ and the reverse order at the others, when
those identities are supplied upstairs.

Here is a direct proof. The element $t=s^p$ lies in
$D'$ and $\lambda_i=\delta_i(t)$ are still distinct,
since equality would make a ratio a $p$th root of one.
Choose an eigenbasis of $\rho(t)$ in this order.
In the group algebra $\Omega[D']$ form
\[
 e_i=\prod_{j\ne i}\frac{t-\lambda_j1}{\lambda_i-\lambda_j}.
\]
Extending the representation and characters linearly
gives $\rho(e_i)=E_{ii}$ and $\delta_j(e_i)$ equal to
the Kronecker delta. The trace identity on $D'$ extends
by linearity to the group algebra. Applying it to
$e_i z$ gives $\rho(z)_{ii}=\delta_i(z)$ for every
$z\in\Omega[D']$. In particular each diagonal entry
is multiplicative on this algebra.

Draw an arrow $i\to j$ for $i\ne j$ when some
$\rho(z)_{ij}$ is nonzero. Multiplying $z$ by $e_i$
on the left and $e_j$ on the right and scaling gives
a preimage of $E_{ij}$ on which all characters vanish.
A directed cycle would give by multiplication a
preimage of $E_{ii}$ on which all characters vanish,
contrary to the diagonal formula. Thus the indices
can be ordered so all arrows point forward: remove
a vertex with no incoming edge at each step, which
exists since following predecessors indefinitely
would yield a cycle. This gives simultaneous upper
triangularity in some order.

When the ordered identity is given, no reordering is
needed. By multilinearity it holds with arbitrary
group algebra arguments. If $i>j$ and $E_{ij}$ occurs,
put its preimage just constructed in position $i$,
put $e_i$ in all earlier positions and $e_j$ in all
later ones. All subtracted scalars vanish. The product
is $E_{ij}$, a contradiction. Hence the matrices
are upper triangular in the prescribed order.

In either order let $V_k$ be the span of the first
$k$ eigenlines. For $g\in D$, normality makes
$\sigma(g)V_k$ stable under $D'$. On this subspace
$t$ acts with the eigenvalues of $g^{-1}tg$ on $V_k$,
namely the first $k$ values $\delta_i(t)$ in the
chosen order since the characters extend to $D$.
By simple spectrum this subspace is $V_k$ itself:
the projectors $E_{ii}$ are polynomials in $\rho(t)$
and split every invariant subspace into eigenlines.
Thus the flag is $D$-stable. On each successive
line the action of $g$ has scalar whose $p$th power
is $\delta_i(g^p)$ because $g^p\in D'$. The root
hypothesis makes the scalar $\delta_i(g)$. This
proves the polynomial formula. In the prescribed
order the $i$th factor sends $V_i$ into $V_{i-1}$,
so applying the factors from right to left gives
zero. Conjugating the decomposition group transports
the flag by the same representation matrix and
transports its characters by conjugation. Hence
these statements do not depend on the choice of
prolongation.

\paragraph{One new ramified prime with prescribed local characters.}
We supply the character part of the auxiliary construction.
Keep the bounded model and the arithmetic hypotheses used
for the $S$-unit calculation. Let $B$ be any finite set
of primes disjoint from $S$, and put $W=S\cup B$.
At the primes of $S$ specify continuous additive
characters $\eta_v:J_v\to\mathbf F_p$. Extend the list
by zero on $B$, and let $\lambda$ be their sum on
$Z_W=\prod_{v\in W}J_v/J_v^p$. We construct a continuous
character $\psi:K\to\mathbf F_p$ with these restrictions,
unramified outside $S$ and one new moving prime $u$,
and nonzero on inertia at $u$. Thus its kernel cuts
out a cyclic step of degree $p$ split at every prime
of $B$. We will also specify the choice available for
$u$. No splitting of the reciprocity map at $W$ is
assumed.

Write $Y_W=H_W/H_W^p$ and $X_W=\ker(Z_W\to Y_W)$.
At a good stage the $W$-class number is prime to $p$
since this class group is a quotient of the $S$-class
group. Consequently the stage tables give
\[
 0\longrightarrow E_{W,m}/E_{W,m}^p
   \longrightarrow Z_W\longrightarrow Y_W
   \longrightarrow 0 ,
\]
where $E_{W,m}$ denotes the $W$-units. Indeed the
last cokernel is the $W$-class group modulo powers.
Injectivity on the left follows by the same splitting
argument as for $S$: a locally trivial radical on $W$
defines an unramified cyclic extension split on $W$.
For exactness in the middle write a supported idèle
in the kernel as a principal idèle times a unit off
$W$ times a $p$th power. The ideal of the root away
from $W$ has principal $p$th power, hence is principal.
Absorbing a generator into the principal factor as
before gives a $W$-unit modulo local $p$th powers.
All the table identifications hold simultaneously
on a large set since $W$ is fixed.

The proof by cyclic eigenvectors above now gives a
perfect pairing $A_W:X_W\times Y_W\to\mathbf F_p$
using the same residue convention with $\xi_m$.
Indeed that proof needs only the exact sequence just
proved, the prime-to-$p$ class number and the finite
reciprocity comparisons. Choose the unique $y\in Y_W$
with
\[
                A_W(x,y)=-\lambda(x)\qquad(x\in X_W).
\]
Choose $u$ outside $W$ with geometric Frobenius class
$y$, by the moving prime construction. Alternatively
any prescribed set of moving primes supplying this
Frobenius class outside $W$ suffices. Even if $y=0$
the new ramification below will be nontrivial.

At its stage prime $u_m$ let $L_m$ be the local unit
group modulo $p$th powers. Define $r_m:L_m\to\mathbf F_p$
by
\[
        \xi_m^{r_m(z)}\equiv z^{(Nu_m-1)/p}\pmod{u_m}.
\]
This is an isomorphism by cyclicity of the residue
group and lifting of principal units. Map
$Z_W\oplus L_m$ to the global stage quotient modulo
$p$th powers for $W\cup\{u\}$ by multiplying the
supported elements. Its kernel consists precisely of
the pairs of local classes of a single $W$-unit.
Indeed in the preceding principal factor argument
the component at $u_m$ is a unit, so the ideal of
the root has principal $p$th power even when taken
away from $W$ alone. Conversely every indicated pair
is killed by principal reciprocity. The map is onto:
for an arbitrary idèle raise to the $W$-class number
and cancel its ideal away from $W$ by a principal
factor. What remains is represented by the displayed
elements, and the exponent is invertible modulo $p$.

On such a kernel pair $(x,z)$ the residue formula
gives $r_m(z)=A_W(x,y)$, simultaneously for every
pair on a large set by the finite tables. Hence
$\lambda(x)+r_m(z)$ descends to the enlarged quotient.
Transport this functional to $Y_{W\cup\{u\}}$.
A single functional occurs on a large set by finiteness.
Pull it back to $K$ to obtain $\psi$. The supported
comparisons give the prescribed restrictions on $W$,
and the local unit image theorem gives nontriviality
on inertia at $u$ since $r_m$ is onto. The zero
restrictions on $B$ allow those primes to be omitted
from the ramification set. Adding any character
unramified outside $W$ and zero locally on $S$
preserves the old restrictions and the new ramification,
though splitting on $B$ requires that the added
character also vanish there.

Suppose further that each $\eta_v$ kills the torsion
of $J_v$. Then the Frobenius class just prescribed
has a lift to $K$ acting trivially on all $p$-power
roots of unity. Indeed the tuple of the stage roots
$\zeta_m$ of maximal order $q$ represents $x_0\in X_W$
with $x_0^q=1$ already on lifting to the local product
by the joint symbol. Hence $\lambda(x_0)=0$.
The character $A_W(x_0,-)$ cuts out the first
cyclotomic layer: at the stages it is the negative
ratio exponent for a $p$th root of $\zeta_m$, which
is primitive of order $pq$. The roots may be taken
constant on a large set by finiteness, and the fixed
cyclotomic quotient is admissible (use its own open
kernel). Thus this identification passes to $K$
by the sequence comparison and density. In particular
a lift $g$ of $y$ acts trivially modulo $pq$.

The cyclotomic image of $K$ is contained in
$1+q\mathbf Z_p$ and contains an element $h$ nontrivial
modulo $pq$ by maximality of $q$ at the stages and
the same finite comparison. For odd $p$ the binomial
valuation calculation above shows that $h$ generates
a dense subgroup of $1+q\mathbf Z_p$: modulo $qp^j$
its order is $p^j$. Its $p$th powers therefore
generate densely in $1+pq\mathbf Z_p$. By compactness
the cyclotomic image of the subgroup of $K$ generated
topologically by $p$th powers contains this latter
group. Multiplying $g$ by an element of that subgroup
cancels its cyclotomic image without changing $y$.
Thus one may also choose $u$ from a family meeting
every such finite Frobenius condition with a
cyclotomically trivial lift. The character construction
alone does not establish transversality or the
existence of the representations required above.

\paragraph{The new decomposition group and the cyclotomic elements.}
Write $\epsilon$ for the action on $p$-power roots
of unity. Under the torsion hypothesis just used we
can require, for an absolute prolongation $w$ of $u$,
\[
                D_w\subseteq K,\qquad
                \epsilon(D_w)=1 .
\]
Here $D_w$ is the full absolute decomposition group
in the bounded quotient model. More generally let
$\mathcal O\subseteq K$ be open, invariant under
$K$-conjugation and right multiplication by inertia
in $K$ outside $W$, and containing $g$ with
$\epsilon(g)=1$. We can take a moving prime outside
$W$ satisfying both displayed conditions and with
geometric Frobenius in $\mathcal O$. The inverse
image of the prescribed class in $Y_W$ is such a set.

Choose an ambient coordinate kernel $M\subseteq K$
with $gM\subseteq\mathcal O$. Refine the coordinate
at each fixed precision $j$ by the constant quotient
for $\mathbf Q(\mu_{p^j})$. This is admissible since
its kernel is fixed and open. The coordinate tables
identify the image of $g$ with an element of a finite
Galois group over $\mathbf Q$ at almost every stage.
Its projection to the original coordinate represents
$gM$ and its cyclotomic projection is one. For the
latter assertion one can test on a representing
sequence in the refined quotient, since the constant
finite quotient takes its ultralimit value on a
large set. Choose decreasing large sets on which
the comparisons through $j$ hold, including the
identification of the field subgroup in the original
coordinate. As before use the largest available
$j\le m$ at stage $m$, disregarding the negligible
set with none. This precision tends to infinity.

Apply \cite[V, Theorem~3.23, p.~164]{Mil} over
$\mathbf Q$ at this stage, choosing an unramified
rational prime $\ell_m>m$ away from $p$ and all
places of $W$ and a prolongation with geometric
Frobenius the specified element. In particular
$\ell_m\equiv1\bmod p^j$ since arithmetic Frobenius
acts by the $\ell_m$th power on roots of order
$p^j$. The stage decomposition group projects in the
original coordinate into the cyclic group generated
by the image of $g$, hence lies in $K_m$ on a large
set. Thus the local field there is $\mathbf Q_{\ell_m}$.
Taking sequence images and closure gives
$D_w\subseteq K$. For every fixed $i$ the stage
decomposition groups fix $\mu_{p^i}$ on a large set,
since inertia fixes these roots and eventually $j\ge i$.
By continuity $\epsilon(D_w)=1$. The chosen Frobenius
has image in $gM$ and is already relative Frobenius
since the residue degree is one. Changing the lift
or the prolongation over the same field prime preserves
membership in $\mathcal O$ by its two invariances.
This proves the assertion. If one restricts the
permitted primes further, it suffices that this
restricted family meet the indicated open sets with both
decomposition conditions.

One can also fix the inertia value of the character.
For $c\in\mathbf F_p^\times$ replace $r_m$ by $c r_m$
and $y$ by $c^{-1}y$ in the preceding construction.
The cancellation on $W$-units is unchanged and
$c^{-1}y$ still has a cyclotomically trivial lift
by taking a power. For a local unit $z$, the tame
coordinate of its geometric Artin image is
$[z,\ell_m]=d r_m(z)$ by the alternating symbol
calculation. Therefore $c=-d$ gives $\psi=-t_w$
on inertia. Indeed the radical extension by
$\sqrt[p]{\ell_m}$ is abelian locally since $\mu_p$
is present, so the exponent is independent of the
Artin lift. Local units fill the inertia image in
the abelian pro-$p$ quotient. In particular the
character takes value $-1$ on a tame element of
coordinate one. This normalization adjusts the
chosen prime without changing any prescribed old
restriction.

Finally let $K'=\ker\psi$ and assume every old
non-$p$ prime where $\psi$ ramifies is moving with
cyclotomically trivial relative decomposition group.
Then all ramification away from $p$ occurs at such
places. The subgroup $K'$ is open normal of index
$p$ and inherits containment in the original base
field subgroup and trivial action on $\mu_p$.
At each $v\mid p$ put
\[
             s(g)=(\epsilon(g)-1)/q\bmod p
                         \qquad(g\in K).
\]
This is additive since $p\mid q$. Require a local
element $g_v\in K\cap D_v$ with $s(g_v)\ne0$ and
$\eta_v(g_v)=0$, evaluating $\eta_v$ through $J_v$.
It then belongs to $K'$. Its cyclotomic image alone
topologically generates $1+q\mathbf Z_p$ by the
binomial calculation.

Hence every upstairs place over
$v$ retains this full cyclotomic image by conjugation,
and $q$ remains the maximal global root order.
The restriction of $\psi$ kills local abelian
pro-$p$ torsion at every such place downstairs
because $\eta_v$ does. Both properties are invariant
under changing prolongation. The hypothesis on the chosen element
is exact for preservation of the full image: without
such an element the local kernel has image contained
in $1+pq\mathbf Z_p$. In particular if $s$ is locally
nonzero, the excluded local characters are precisely
the nonzero multiples of its restriction, since
containment of their kernels in $\ker s$ forces
proportionality. These checks concern a single
cyclic step and do not supply the later conditions
on the zeta differentials.

\paragraph{Simultaneous nonvanishing from two pairs of primes.}
Here is a conditional reduction of the differential
requirement to a comparison at auxiliary pairs. Enlarge
the old level to $V=S\cup\{u\}$, allowing also other
old primes disjoint from $B$. Write $H_T$ for the space
of continuous additive characters of $K$ into $\mathbf F_p$
unramified off a finite level $T$. Fix a finite subset
$C\subset H_V$, for instance the characters $\psi+c$
where $c$ ranges over a finite list unramified at $u$
and zero on the decomposition groups at $S$ and $B$.

For precision, let $A_T$ be the maximal abelian pro-$p$
quotient unramified off $T$, and let
$\Lambda_T=\mathbf Z_p[[A_T]]$. For each index $i$ in
a finite set $I$ fix a map $x_i:\Lambda_V\to k_i$ to a
field of characteristic $p$. Write $\pi_{TV}$ for the
natural projection of completed group rings. Given zeta
elements $Z_T\in\Lambda_T$, put
\[
 D_{i,T}(a)=x_i\pi_{TV}(\partial_a Z_T),\qquad
 \partial_a[g]=a(g)[g]\pmod p,\qquad a\in H_T ,
\]
where the composite factors through reduction modulo $p$.
Indeed $a$ factors through $A_T$ and the formula defines
a derivation on each finite group algebra over $\mathbf F_p$
whose group quotient retains $a$. These quotients are
cofinal and the formulas commute with projection. Thus
$D_{i,T}$ is additive and its nonvanishing means precisely
that the differential avoids the inverse image of
$\ker x_i$. Weighting coefficients by any integral lift
of $a$ gives the same reduction, as is seen on these
finite quotients by summing the coefficients over each
coset, where the reduced weight is constant.

Suppose a group $L$ parametrizes characters
$b_h\in H_{V\cup P_h}$ for $h\in L$, each zero on the
decomposition groups at $V$, where $P_h$ consists of at
most two permitted new primes outside $V\cup B$. Assume
there are homomorphisms $\omega_i:L\to(k_i,+)$ with
infinite images. Require the following comparison for
$T=V\cup P_h\cup P_k$ for every $h,k\in L$. There must
be a common factor $m_{i,T}\in k_i^\times$ for the
three evaluations
\[
 \begin{aligned}
 D_{i,T}(a)&=m_{i,T}D_{i,V}(a) &&(a\in C),\\
 D_{i,T}(b_j)&=m_{i,T}\omega_i(j) &&(j=h,k).
 \end{aligned}
\]
Only the indicated directions are needed. In particular,
if the comparison is known for integral characters, take
$C$ among their reductions and take the $b_h$ to be
reductions as well. A sufficient condition for infinite
image is a nonzero value and stability of the image
under multiplication by some $\beta_i$ satisfying
$\beta_i^{p^r}\ne\beta_i$ for every $r>0$. Indeed
the multiples of that value by $\beta_i^{p^r}$ are
distinct by injectivity of Frobenius. For
$\beta_i=t+t^{-1}$ with $t$ of infinite multiplicative
order the condition follows since otherwise $t^{p^r}$
would be a root of $(X-t)(X-t^{-1})$.

Under these hypotheses there is one $\xi\in H_T$,
zero on the decomposition groups at $V\cup B$, with
\[
           D_{i,T}(a+\xi)\ne0
                     \qquad(i\in I,\ a\in C).
\]
To prove this, fix a Frobenius $\phi_v$ at each
$v\in B$ and put $e(h)=(b_h(\phi_v))_{v\in B}$.
For each attained vector $e$ fix a representative $k_e$
and set
\[
 R_i=\{\omega_i(k_e)-D_{i,V}(a):
                         e\text{ attained},\ a\in C\}.
\]
Choose $N>\sum_i |R_i|$. For each $i$ choose $N$
elements of $L$ with distinct $\omega_i$-values.
Form ordered products by choosing one element from
each list in a fixed order. With all choices but the
$i$th fixed, at most $|R_i|$ choices put the image
in $R_i$, since the other factors contribute a fixed
summand. Hence the fraction of choice tuples violating
any condition is at most $\sum_i|R_i|/N<1$.
This counts tuples even if products repeat. Choose a
successful product $h$ (the identity for an empty
family), put $k=k_{e(h)}$ and take $\xi=b_h-b_k$.
At $B$ this difference kills inertia and Frobenius,
hence the whole decomposition group by continuity
and the generation of its unramified quotient.
It vanishes at $V$ by construction. The comparison gives
\[
 D_{i,T}(a+\xi)=m_{i,T}
          \bigl(D_{i,V}(a)+\omega_i(h)-\omega_i(k)\bigr)
          \ne0
\]
by the choice of $h$. This proves the assertion.

For the list $\psi+c$ above the correction leaves the
nonzero inertia value at $u$ and all wild elements
unchanged. If the permitted new primes are moving with
trivial cyclotomic action on their relative decomposition
groups, the corrected characters therefore still define
cyclic steps. There are at most four further primes.
The existence of suitable pairs, the infinite image
and the common comparison factor remain arithmetic
ingredients. In particular the scaling of old differentials
alone gives no value for either new direction.

\paragraph{Integral characters with opposite values on two inertia groups.}
We now supply the character part of the pair hypothesis
in the bounded model when the stage $V$-class numbers
are prime to $p$, as holds for $V\supseteq S$ above.
Use two distinct moving primes $v,v'$ outside $V\cup B$
with absolute decomposition groups contained in $K$
and acting trivially on all $p$-power roots of unity.
Fix the prolongations and geometric Frobenius lifts
$\phi,\phi'$ and suppose
\[
       (\phi h)^{-1}\phi'\in P_V,\qquad
       h\in[\ker\epsilon,\ker\epsilon]
\]
inside $K$, allowing closure of the commutator subgroup.
In particular one may take $h$ in the commutator
subgroup of $\ker(K\to A_V)$ since $\epsilon$ factors
through $A_V$: its image lies in $1+p\mathbf Z_p$ and
it is unramified away from $p$.

For every indicated $h$ and any $g\in\ker\epsilon$
we can prescribe the two Frobenius classes to be
$g,gh$ modulo $P_V$. Use the decreasing coordinate
kernels for $P_V$ from the Frobenius comparison above,
refining the $j$th also by the constant cyclotomic
quotient of precision $j$. In the ambient Galois
extension over $\mathbf Q$ at the diagonal stage
choose two different unramified rational primes with
geometric Frobenius the images of $g,gh$ respectively,
excluding the old places and primes at most $m$ as
in the preceding decomposition group argument
\cite[V, Theorem~3.23, p.~164]{Mil}. Both images
belong to the stage field subgroup and are trivial on
the prescribed roots. Thus both primes have the required
decomposition properties and their Frobenius lifts
agree with $g,gh$ modulo $P_V$, respectively. This
implies the required relation by normality of $P_V$.
We may also require the two actual lifts to lie in
given open neighbourhoods of $g,gh$ in $K$, by
refining the first coordinate so that its two cosets
lie in these neighbourhoods.

\paragraph{Avoiding collisions at both primes.}
For the finite list of maps $x_i$ above write
$\chi_i(a)=x_i([a])$ on $A_V$, using the same
notation for the pullback to $K$. Call a prime a
collision for $i$ if $\chi_i$ is trivial on its
relative decomposition group. Pairs as above avoiding
all collisions exist for every indicated $h$ if and
only if
\[
              \chi_i|_{\ker\epsilon}\ne1
                             \qquad(i\in I).
\]
Necessity follows from the required cyclotomic action.
In particular the criterion holds whenever each
$\chi_i$ avoids collision at the old prime $u$:
its decomposition group lies in $\ker\epsilon$.
This uses only one old prime, independently of how
many different elements there are at that prime.

To prove sufficiency, first note that no nontrivial
value of $\chi_i$ has finite order. Indeed write a
putative order as $p^a d$ with $p\nmid d$. In a
field of characteristic $p$ the $d$th power is then
already one. But $1+[b]+\cdots+[b]^{d-1}$ is a
unit in $\Lambda_V$ for every $b\in A_V$. Modulo
$p$ at each finite group quotient, $[b]-1$ is
nilpotent since the group element has $p$-power
order, and the sum is $d$ modulo this nilpotent.
Invertibility lifts modulo all powers of $p$ by
a finite geometric series, and the inverses are
compatible by uniqueness. The factorization of
$[b]^d-1$ proves the claim.

The kernel of $\chi_i$ is closed even without giving
the target field a topology. In $A_V$ it is a
$\mathbf Z_p$-submodule: for $z\in\mathbf Z_p$,
$[b^z]-1$ lies in the principal ideal generated by
$[b]-1$ by approximation by nonnegative integer
powers, since the ideal is a compact image of
$\Lambda_V$. Every submodule of $A_V$ is closed.
Indeed this group is a quotient of a finite power of
$\mathbf Z_p$ by finite topological generation and
compactness. The inverse image of the submodule is
finitely generated by induction on the number of
coordinates, lifting a generator of the first
coordinate ideal if nonzero and treating its kernel.
Thus the submodule itself is a compact image of a
finite power of $\mathbf Z_p$.

Put $D=\ker\epsilon$. Each kernel restricted to $D$
has infinite index by the nontriviality condition and
the order calculation. It has empty interior, since
an open subgroup of a compact group has finite index.
The complements are therefore open dense in $D$.
Intersecting them successively with any nonempty
relatively open set leaves a nonempty open set.
Choose $g$ there. Since $h$ belongs to the closed
commutator subgroup of $D$, we have
$\chi_i(gh)=\chi_i(g)\ne1$ for every $i$.
The characters factor through $K/P_V$, so both
Frobenius lifts just constructed prove noncollision.
This also works with additional open dense restrictions
in $D$ on each of $g,gh$: translate the second set
back by $h^{-1}$ before intersecting, and impose
the resulting neighbourhoods on the actual lifts,
which belong to $D$. Conjugation does not change
the character values. Thus the selection does not
require knowing any differential at the enlarged level.

\paragraph{Construction of the integral character.}

Fix compatible primitive roots $\xi_n$ of order $p^n$,
$n\ge1$. At either prime use the tame coordinate
obtained from the action on a $p^n$th root of the stage
rational uniformizer, measured in $\xi_n$. This extends
the earlier construction: for fixed $n$ the splitting
fields have bounded degree, are unramified outside $p$
and the one rational prime, and over the fixed
cyclotomic field have $p$-power degree. Inertia fixes
the roots of unity and maps onto $\mathbf Z/p^n$ by
the valuation $1/p^n$ of the radical over the maximal
unramified extension. These coordinates are compatible
under reduction since changing the radical multiplies
it by a root of unity fixed by inertia. Their limit
$t_v$ maps onto $\mathbf Z_p$ by compactness, and
likewise for $t_{v'}$.

We claim that there is a continuous additive character
$K\to\mathbf Z_p$ unramified outside $V\cup\{v,v'\}$,
zero on all decomposition groups at $V$, restricting
to $t_v,-t_{v'}$ on the indicated inertia groups.
Fix $N=p^n$. On a large set both stage local fields
are rational local fields containing $\mu_N$, by the
decomposition conditions imposed in the field and
cyclotomic coordinates. For either field use the
symbol $[a,b]_N$ defined by geometric reciprocity
on $\sqrt[N]{b}$ with exponents in $\xi_n$.
It is alternating even if the radical degree $e$
is smaller than $N$. Indeed the Galois group acts
on the radical $\alpha=\sqrt[N]{a}$ through all
$e$th roots of unity, so its norm is $\alpha^e$
as $e$ is odd. Thus $a$ is the norm of
$\alpha^{N/e}$ and the local norm theorem applies
\cite[I, Theorem~1.1(b)]{Mil}. Bilinearity gives
skew symmetry.

For every sequence of stage $V$-units $z_m$, the
exponent of the action on $\sqrt[N]{z_m}$ gives a
continuous crossed homomorphism $f:K\to\mathbf Z/N$
with
\[
               f(ab)=f(a)+\epsilon(a)f(b).
\]
Indeed the stage action on the roots is affine,
with linear part cyclotomic and translation given by
the exponent. Its image is a $p$-group of bounded
order since $\mu_p\subset k_m$ on a large set.
It kills inertia outside $V$ by distinct reduction
of the roots there. The kernels give an admissible
ambient coordinate after taking cores: intersect also
with a fixed admissible family defining the field
subgroups at the stages, then take all conjugates.
There are boundedly many conjugates by the index
bound. Inside the latter ambient coordinate kernel
the extra quotient embeds in a product of the
conjugate $p$-groups, so the fixed open subgroup
with $p$-group image still has $p$-group image.
Only places below $V$ and the old exceptional places
are needed. As usual use trivial stage actions off
the good set. The resulting finite affine action on
$K$ therefore factors through $K/P_V$. On
$\ker\epsilon$ the function $f$ is additive and so
kills $h$. Consequently $f(\phi')=f(\phi)$.

Write $\ell_m,\ell'_m$ for the two uniformizers.
The last equality says that on a large set
\[
 [z_m,\ell_m]_{N,v_m}
       =[z_m,\ell'_m]_{N,v'_m}.
\]
Indeed each side is the negative of the corresponding
Frobenius exponent, since the unit radical is unramified.
This identity holds for all stage $V$-units simultaneously
on a large set: otherwise choose a violating unit at
each bad stage and apply the sequence argument to them.

Now use the supported idèle presentation at exponent
$N$ with full old factors at $V$ and unit factors at
$v_m,v'_m$. It surjects onto the abelian quotient of
exponent $N$ unramified outside these places, with
kernel the images of the $V$-units. Indeed raising an
idèle to the $V$-class number permits principal
cancellation away from $V$, and this power is invertible
modulo $N$. In a kernel relation the ideal of the
$N$th root away from $V$ has principal $N$th power,
so is principal by the same class number assumption.
Absorbing its generator leaves a principal factor
which is a $V$-unit, exactly as for one prime.
The difference of the two displayed symbol functions
on the two unit factors, extended by zero on the old
factors, thus descends. By the supported reciprocity
comparison it gives a character of $K$ modulo $N$
killing the old decomposition groups. Its inertia
restrictions are the required signed coordinates:
local units fill the abelian inertia image and the
action on the uniformizer radical is abelian locally
since $\mu_N$ is present.

Finally the sets of such characters at each precision
are finite by finite generation of the enlarged abelian
pro-$p$ quotient. Reduction preserves all constraints.
In their product every finite list of compatibility
conditions is met by reducing a solution at the largest
precision involved. Compactness gives compatible
solutions at every precision, defining the asserted
continuous character. Its reduction supplies $b_h$
for the pair calculation whenever the chosen primes
are permitted. This construction does not determine
the zeta differential of $b_h$.

\paragraph{Commutators and the sign of the pair contribution.}
Fix one of the preceding field points, with character
$\chi:K\to k^\times$ nontrivial on $\ker\epsilon$.
Put $N=\ker(K\to A_V)$ and let $L=[N,N]$ denote
the subgroup generated by commutators. It is enough
here to use finite products of commutators. Since
$N\subseteq\ker\epsilon$, every $h\in L$ is available
in the pair construction. Assume given three functions
$b,c,e:K\to k$ with closed zero sets, vanishing on
inertia outside $V$, such that
\[
 \begin{aligned}
 b(st)&=b(s)+\chi(s)b(t),\\
 c(st)&=c(s)+\chi(s)^{-1}c(t),\\
 e(st)&=e(s)+e(t)-b(s)\chi(s)^{-1}c(t).
 \end{aligned}
\]
Here the cup product is in the order $b,c$.
Assume neither $b$ nor $c$ is a coboundary for its
respective character. We prove that $-e|_L$ is
an additive homomorphism with infinite image and
compute the associated local sum. Existence of
these functions is a separate hypothesis.

First all three functions factor through $K/P_V$.
Indeed the laws are precisely multiplication for
\[
 s\longmapsto
 \begin{pmatrix}
 1&-b(s)\chi(s)^{-1}&e(s)\\
 0&\chi(s)^{-1}&c(s)\\
 0&0&1
 \end{pmatrix}.
\]
The kernel $J$ is closed by the zero set assumptions
and closedness of $\ker\chi$. In the profinite
quotient $K/J$ the closed subgroup $\ker\chi/J$
embeds abstractly in the upper unitriangular group,
so has exponent dividing $p$ since $p\ge3$ and a
strictly upper triangular matrix has cube zero.
Every finite image of this subgroup is a $p$-group
by Cauchy's theorem. The quotient by it is pro-$p$
as a continuous quotient of $A_V$. Thus every finite
continuous quotient of $K/J$ is a $p$-group. Since
$J$ contains all inertia outside $V$, this proves
$P_V\subseteq J$. In particular no topology on the
matrix entries is needed for this step.

On $N$ both $b,c$ are additive and hence zero on $L$.
Neither vanishes on all of $N$: otherwise the
corresponding cocycle $f$ would descend to the
abelian group $A_V$, where commuting $s,t$ gives
$(\lambda(s)-1)f(t)=(\lambda(t)-1)f(s)$ for its
character $\lambda$. Taking $\lambda(s)\ne1$ would
give a coboundary. On $L$ the last multiplication
law gives additivity of $e$. Comparing $uv$ with
$[u,v]vu$, where $[u,v]=uvu^{-1}v^{-1}$, gives
\[
 e([u,v])=b(v)c(u)-b(u)c(v) \qquad(u,v\in N).
\]
Choose $u,v$ with $b(u)c(v)\ne0$ and $y\in K$ with
$t=\chi(y)\ne1$. By the cocycle laws
$b(yuy^{-1})=t\,b(u)$ and $c(yuy^{-1})=t^{-1}c(u)$.
If $e([u,v])=e([yuy^{-1},v])=0$, we would have
$(t-t^{-1})b(u)c(v)=0$, impossible since $t$ has
infinite order. Moreover
\[
 e([yuy^{-1},v])+e([y^{-1}uy,v])=(t+t^{-1})e([u,v])
                  \qquad(u,v\in N).
\]
Additivity extends this stability of
the image to all of $L$. The trace calculation in
the simultaneous nonvanishing argument now proves
infinite image.

Take a pair for $h\in L$ avoiding collisions, and
write $a$ for the reduction of its integral character.
At each new prime let $\varphi$ be the chosen
geometric Frobenius lift and set
\[
 z_\varphi=\frac{b(\varphi)}{\chi(\varphi)-1},
 \qquad \theta_\varphi=e-z_\varphi c
       \quad\text{on the decomposition group}.
\]
The denominator is nonzero by our selection.
The local matrices factor through the abelian
unramified quotient, so commuting with $\varphi$
gives $b(s)=(\chi(s)-1)z_\varphi$ locally. Substitution
shows that $\theta_\varphi$ is additive and kills
inertia. For $\phi'=\phi h$ modulo $P_V$ we have
\[
 \chi(\phi')=\chi(\phi),\quad b(\phi')=b(\phi),
 \quad c(\phi')=c(\phi),\quad e(\phi')=e(\phi)+e(h).
\]
Thus the two splitting constants are equal.

To evaluate on a unit class, take the enlarged level
$T$ containing both primes, possibly also the other
pair used for avoidance. Require noncollision at
all new primes and use the same local formula there.
Represent $a$ by its $T$-unit class via the perfect
pairing above, using the positive radical ratio
relative to $\xi_1$. At old primes the local class
is a $p$th power by local nondegeneracy since $a$
vanishes there. Hence every additive local functional
into $k$ gives zero there. At a new prime the
valuation modulo $p$ of the representing unit is
$a(\tau)$ for an inertia element with tame coordinate
one: a local unit has unramified radical by distinct
reduction, while the uniformizer radical defines
that coordinate. The equality passes through the
finite local tables. Geometric reciprocity sends the
uniformizer to $\varphi$ modulo inertia, so the
corrected local value is $a(\tau)\theta_\varphi(\varphi)$.
In particular additional primes unramified for $a$
contribute zero. At the two marked primes the weights
are $1,-1$, giving exactly
\[
       \theta_\phi(\phi)-\theta_{\phi'}(\phi')=-e(h).
\]
This identifies the local sum and explains the sign.
To use it for the zeta differential one must still
compare the differential with this sum by a nonzero
scalar compatible with the old directions at the
same enlarged level. Infinite image of the sum alone
does not prove that comparison.

\paragraph{A common factor from one nonzero pair.}
We give a sufficient criterion for the comparison in
the simultaneous nonvanishing argument. Continue at
one field point $x:\Lambda_V\to k$, assuming $x(Z_V)=0$.
Write $x_R=x\pi_{RV}$ and $D_R(a)=x_R(\partial_a Z_R)$
at a level $R$ over $V$. For each $h\in L$ use the
chosen pair, write $a_h=b_h$ for the reduced pair
character and put $r_h=-e(h)$. Its local sum stays
$r_h$ when other permitted primes are included, by the
calculation above. Fix $h_0$ with $r_{h_0}\ne0$ and
abbreviate $a_*=a_{h_0}$, $r_*=r_{h_0}$ and
$U=V\cup P_{h_0}$. One may choose a different $h_0$
for each field point, using the same family of pairs
avoiding all the collisions.

Assume the following relation for adjoining a permitted
prime $w$ to a level $R$, with $R'=R\cup\{w\}$:
\[
       \pi_{R'R} Z_{R'}
           =u_{R,w}(1-[\phi_w]) Z_R,\qquad
                       u_{R,w}\in\Lambda_R^\times ,
\]
where the bracket uses the image of geometric Frobenius
in $A_R$. An inverse Frobenius convention changes the
unit since $1-X^{-1}=-X^{-1}(1-X)$. The relation
implies $x_R(Z_R)=0$ at each successive level. For
$a\in H_R$, differentiation commutes with projection
since the weight is constant on projection fibres,
as one sees on the finite group rings. Consequently
\[
 D_{R'}(a)=x_R(u_{R,w})(1-\chi(\phi_w))D_R(a).
\]
All terms differentiating the multiplier vanish by
$x_R(Z_R)=0$. The displayed factor is nonzero by the
choice of the new prime. Along any chosen chain from
$R$ to $W$ denote the product by $E_{W,R}\in k^\times$,
using $1$ for an empty chain. We need no independence
of this product from the chain.

Here is the second arithmetic hypothesis, stated as a
lifting condition. For each level $T=V\cup P_h\cup P_j$
put $W=T\cup U$. Suppose there is a square matrix
$M$ of size $n\ge1$ over $\Lambda_W$ with
$\det M=v Z_W$ for a unit $v$ and with
$M_0=x_W(M)$ of rank $n-1$. For $l=h,j$ require
the following implication for $\alpha,\beta\in k$.
Put $d=\alpha x_W\partial_{a_*}+\beta x_W\partial_{a_l}$.
If every $s\in\ker M_0$ lifts to a kernel vector
$s+\delta s'$ of $M_0+\delta dM$ over $k[\delta]/(\delta^2)$,
then
\[
                     \alpha r_*+\beta r_l=0.
\]
Only these two directions at a time are required.
The coefficients must range over $k$, even though
the characters take values in $\mathbf F_p$.

Indeed if $d Z_W=0$, the determinant of the deformed
matrix is zero since its linear term is $x_W(v)d Z_W$.
Constant invertible row and column operations reduce
$M_0$ to $\operatorname{diag}(1,\ldots,1,0)$.
In these coordinates the bottom right entry of the
transformed $dM$ is the linear determinant coefficient
and hence zero. The last column then belongs to the
image of the reduced constant matrix, so one can solve
$M_0s'=-(dM)s$ for every kernel vector, also when
$n=1$. The lifting condition applies. Taking $(\alpha,\beta)
=(1,0)$ shows $D_W(a_*)\ne0$ because $r_*\ne0$.
Taking $(\alpha,\beta)=(-D_W(a_l),D_W(a_*))$ gives
\[
             D_W(a_l)=D_W(a_*)r_l/r_* .
\]
In particular $D_U(a_*)\ne0$ by the Euler calculation.

Fix a chain from $V$ to $U$ once and for all. Set
\[
 \gamma=\frac{D_U(a_*)}{E_{U,V}r_*},\qquad
 m_T=\frac{E_{W,U}E_{U,V}}{E_{W,T}} .
\]
Both scalars are nonzero. Transport an old direction
from $V$ through $U$ to $W$, and also through $T$
to $W$. Transport the two pair directions from $T$
to $W$ and the distinguished one from $U$ to $W$.
The preceding equalities yield
\[
 \begin{aligned}
 D_T(a)&=m_T D_V(a) &&(a\in H_V),\\
 D_T(a_l)&=m_T\gamma r_l &&(l=h,j).
 \end{aligned}
\]
Thus $\omega(h)=-\gamma e(h)$ supplies the required
additive map with infinite image. The distinguished
pair is used only in the proof and need not be added
to the level under construction. No old differential has been
divided out. This argument reduces the comparison to
the one-prime Euler relation, the corank-one
presentation and the stated implication from lifting
to vanishing of the weighted local sum. It does not
establish those arithmetic hypotheses.

\paragraph{Reciprocity for a lift in the two pair directions.}
We prove the vanishing required by the lifting condition
once a cochain lift with the following local conditions
is supplied. Work at $W$ and write
$\xi=\alpha a_*+\beta a_l$, now using $\xi$ for a
$k$-valued additive character. On a decomposition
group at $V$ this character is zero. At each prime
of $W$ choose one of the following splittings on
its relative decomposition group:
\[
 \text{(i)}\quad b(g)=(\chi(g)-1)s,\qquad
 \text{(ii)}\quad c(g)=(\chi(g)^{-1}-1)s.
\]
Use (i) at every new prime, with $s=z_\varphi$.
Assume the matrix lift gives a function $b':K\to k$
vanishing on inertia off $W$ and satisfying
\[
 \begin{aligned}
 b'(gh)&=b'(g)+\chi(g)(b'(h)+\xi(g)b(h)),\\
 b'(g)&=(\chi(g)-1)s'+\chi(g)\xi(g)s
                    &&\text{locally in case (i)} .
 \end{aligned}
\]
Here $s'$ may depend on the prime. These are the
linear terms of the cocycle and splitting laws for
$b+\delta b'$ with character $\chi(1+\delta\xi)$.
We do not assume a local splitting for $b'$ in (ii).

For the continuity needed below, suppose that the
cochains $b,c,e,b',\chi,\chi^{-1}$ are bounded in
the following sense. Fix a Noetherian local domain
$D\subseteq k$ with maximal ideal $\mathfrak m$,
separated for its $\mathfrak m$-adic topology.
Each cochain has values in a finitely generated
$D$-submodule of $k$ and is locally constant modulo
every $\mathfrak m^n$ times that module. This allows
coefficients in an extension of the fraction field,
without any discrete continuity assumption on $\chi$.
Finite sums and products preserve the condition:
use the sums and products of the bounding modules
and expand differences. Constants are allowed, and
the two mod $p$ characters are continuous with
finite image. Any finite list of such cochains can
therefore be treated in one module $M$ by summing
the modules. It is separated: in a basis of its
span over the fraction field, clear the finitely
many denominators of its generators to embed $M$
linearly into a finite power of $D$. Consequently
the linear forms $M\to\mathbf F_p$ factoring through
some $M/\mathfrak m^nM$ separate points, by extending
a nonzero vector to a basis of the quotient over
$\mathbf F_p$. Only their finite target is needed.

Consider the following two-cochain with trivial action:
\[
       C(g,h)=\xi(g)e(h)-b'(g)\chi(g)^{-1}c(h).
\]
It is a cocycle. In
$C(h,j)-C(gh,j)+C(g,hj)-C(g,h)$ the first summand
of the formula for $C$ contributes
$-\xi(g)b(h)\chi(h)^{-1}c(j)$ by the law for $e$.
The second contributes its negative by the laws for
$b'$ and $c$. On a group of type (i) one has
\[
 C=\xi\smile(e-sc)+\mathrm d(-s'c),
 \qquad \mathrm dz(g,h)=z(h)-z(gh)+z(g).
\]
Indeed $b'(g)/\chi(g)=(1-\chi(g)^{-1})s'+\xi(g)s$.
In (ii) we are at an old prime, so $\xi=0$ locally.
There $C=\mathrm d(s\chi^{-1}b')$ since
\[
 \mathrm d(\chi^{-1}b')(g,h)
     =\chi(g)^{-1}b'(g)(1-\chi(h)^{-1}).
\]
Thus every old restriction is exact. Only the new
primes can contribute.

We detail global summation in the bounded quotient.
Take $M$ large enough for these formulas, their
local primitives, the individual local functions
$\alpha\theta_\varphi,\beta\theta_\varphi$ and
their values, and let $\lambda:M\to\mathbf F_p$
be one of the separating forms. Then $\lambda C$
is continuous and annihilates pairs with either
argument in inertia outside $W$. In fact this holds
for $C$ itself by all the unramified conditions.
The cocycle identity gives
$C(gi,h)=C(g,ih)$ and $C(g,hi)=C(g,h)$ for such
an inertia element $i$. Since $ih=h(h^{-1}ih)$
and all conjugate inertia groups are included,
the first expression also equals $C(g,h)$.
Hence $\lambda C$ descends in each variable modulo
the closed normal subgroup generated by those inertias.

By compactness the descended finite-valued cochain
factors through a finite group quotient. Use a single
ambient coordinate refining its kernel on $K$ and
transport the cochain to the stage field groups
as in the local invariant comparison above. The
stage quotient carrying it is unramified outside
$W$ on a large set. Otherwise choose offending stage
inertia elements and prolongations at primes outside
$W$ on a large set. Their sequences give an inertian
element outside $W$ by the orbit comparison, with
nonidentity image by the finite quotient tables.
This contradicts the choice of quotient. The stage
fields contain $\mu_p$ on a large set. Thus the
global sum of the limiting local invariants of
$\lambda C$ at $W$ is zero by
\cite[VIII, Theorem~4.2, p.~241]{Mil} and the
finite transport above. Indeed the other finite
places have zero invariant: on a finite cyclic
unramified quotient of order $m$ a central extension
by $\mathbf F_p$ splits after inflation to the
cyclic quotient of order $pm$, since a lift of a
generator has order dividing $pm$. The infinite
places are complex.

At a new prime the local class after applying
$\lambda$ is the sum of
$a_*\smile\lambda(\alpha\theta_\varphi)$ and
$a_l\smile\lambda(\beta\theta_\varphi)$.
Here only $\mathbf F_p$-linearity is used. The sign
of the local cup product proved above gives the
positive evaluation on geometric reciprocity, since
the Kummer character is first. Equivalently, each
evaluation is the inertia weight times the value of
the corresponding unramified character at geometric
Frobenius. Summing the signed pair calculations gives
\[
                     \lambda(\alpha r_*+\beta r_l)=0.
\]
Separation proves the desired equality in $k$,
the reciprocity part of the lifting condition.
The passage from a kernel lift of the matrix to the
bounded $b'$ with these local conditions still requires
a presentation realizing the cocycle problem.

\paragraph{From a matrix lift to a bounded cochain.}
We spell out a finite coefficient hypothesis sufficient
for this last passage. Put $\Lambda=\Lambda_W$.
Take the coefficient domain $D$ above complete with
finite residue field, with $x_W$ factoring through
a continuous map $\Lambda\to D$ (use the same
notation for this map). Let $Z$ be the nonempty
$K$-set of prolongations of the primes assigned to
case (i), with stabilizers their decomposition groups.
It has finitely many orbits. For a finite discrete
$\Lambda$-module $P$ with continuous action write
$gq=[g]q$ for the action on $q\in P$.
A symbol is a map $F:Z\times Z\to P$ satisfying
\[
 F(z,z')+F(z',z'')=F(z,z''),\qquad
 F(gz,gz')=gF(z,z'),
\]
with $g\mapsto F(z,gz)$ continuous and zero on
inertia off $W$ for every $z$.
Assume there are fixed rows $U(z,z')\in\Lambda^{1\times n}$
such that
\[
 \ker(M:P^n\to P^n)\longrightarrow
       \{\text{symbols in }P\},\qquad
 v\longmapsto\bigl((z,z')\mapsto U(z,z')v\bigr)
\]
is bijective for every such $P$ killed by $p$.
This is an assumption on the presentation, stronger
than knowing its determinant.

The same statement holds for a finitely generated
$D$-module $P$ with a continuous $\Lambda$-action
commuting with $D$, using the $\mathfrak m$-adic
topology. Indeed $D$ is compact as the inverse limit
of its finite quotients (successive layers are finite
vector spaces over its residue field). A presentation
of $P$ as a quotient of a finite power of $D$ has
closed relation module since that module is finitely
generated by Noetherianity and thus compact. The
quotient topology is the adic topology by the images
of the basic open submodules. Hence $P$ is compact
Hausdorff and equals the inverse limit of
$P/\mathfrak m^jP$ by nested compact cosets and
separation. Reduce the rows and the symbol conditions
at all these precisions. The unique solution vectors
for a given symbol are compatible by uniqueness, and
continuity of the recovered orbit functions follows
from continuity at every precision. This proves the
assertion, including the forward implication for
vectors.

Choose one representative $z_i$ of each orbit and
a corresponding splitting $s_i$ for $b$. Define
\[
       q(gz_i)=\chi(g)s_i-b(g).
\]
This is independent of the representative $g$ by
the splitting equation on the stabilizer. It satisfies
$q(gz)=\chi(g)q(z)-b(g)$, so
$F(z,z')=q(z)-q(z')$ is a symbol for the action
via $x_W$. Indeed
$F(z,gz)=b(g)-(\chi(g)-1)q(z)$, which vanishes
on the required inertia. The values lie in a single
finitely generated $D$-module in $k$ by boundedness
and the finite list of $s_i$. Enlarging it to include
the bounding module for $b$ gives continuity of each
orbit function since $\chi$ is continuous into $D$.
We therefore obtain $v\in k^n$ with $x_W(M)v=0$
and $F(z,z')=x_W(U(z,z'))v$.

Now let $d$ be the indicated two-direction derivation
and $y=x_W+\delta d$ the resulting ring map into
$k[\delta]/(\delta^2)$. It has
$y([g])=\chi(g)(1+\delta\xi(g))$. There is a small
coefficient ring for this action. Put $J=D\alpha+D\beta$.
The two weight derivations modulo $p$ are continuous:
at each finite group quotient one need only refine
by the two character kernels to compute the weighted
projection. Thus $d$ is continuous into $J$ since
each weighted projection to $D$ after applying $x_W$
is continuous and $D^2\to J$ is continuous.
Consequently $y$ factors continuously through
$D+\delta J$, finite as a $D$-module. Here the
symbol $\delta$ denotes the square-zero variable,
and no continuity of a map into the discrete field
$k$ is asserted.

For a lift $v+\delta v'$ in the kernel of $y(M)$,
take the $(D+\delta J)$-span of its coordinates
inside the dual numbers. This module is finite over
$D$ with continuous $\Lambda$-action via $y$:
multiplication is continuous since it is $D$-bilinear
and respects the adic filtrations. The presentation
therefore gives a symbol $\widetilde F$ by the same
rows. Its two coordinates are bounded since projection
is $D$-linear into the respective finite image modules.
Its constant coordinate is $F$ by evaluation of
the rows.

Fix $z_0\in Z$ and put $s_0=q(z_0)$. Define
\[
 \widetilde b(g)=\widetilde F(z_0,gz_0)
                         +(y([g])-1)s_0.
\]
By additivity and equivariance this is a cocycle
for $y([g])$ and is zero on inertia off $W$. Its
constant coordinate is exactly $b$. For $g$ fixing
$z_i$, insert $z_i=gz_i$ between $z_0$ and $gz_0$
to get
\[
 \widetilde b(g)=(y([g])-1)
                         \bigl(\widetilde F(z_i,z_0)+s_0\bigr).
\]
The parenthesis reduces to $s_i$. Thus the linear
coordinate $b'$ satisfies both required laws, with
$s'$ the linear coordinate of $\widetilde F(z_i,z_0)$.
In particular the change of representative contributes
$\chi(g)\xi(g)s_0$ to $b'$ and cannot be omitted.
The preceding reciprocity argument now proves the
lifting implication under the finite symbol hypothesis.
Constructing such rows with the required square matrix,
rank and zeta determinant remains a separate issue.

\paragraph{Transporting square presentations from the number fields.}
We now construct the finite symbol presentation under
a balance condition at the stages. Take the bounded
model with the stage and place comparisons above and
below. Partition $W$ into the nonempty lower set
(case (i)) and nonempty upper set (case (ii)). Use
their corresponding stage primes and assume on a
large set that
\[
   \sum_{v\text{ upper},\,v\mid p}
           [k_{m,v}:\mathbf Q_p]=[k_m:\mathbf Q]/2 .
\]
For instance this holds if $k_m$ contains a fixed
imaginary quadratic field in which $p$ splits and
the upper primes above $p$ are exactly those over one
of the two primes there. Indeed the sum is the dimension
of the tensor product of $k_m$ with that completion
over the quadratic field. Adjoining the moving primes
on the lower side does not affect this equality.

Write $A=A_W$ and $R_j=(\mathbf Z/p^j)[A/A^{p^j}]$
for $j\ge1$. These rings have inverse limit $\Lambda$
since every finite quotient of $A$ has bounded
$p$-power exponent. They are finite local rings:
the augmentation ideal modulo $p$ is generated by
finitely many commuting nilpotents, so its inverse
image is nilpotent and the residue field is $\mathbf F_p$.
For each fixed $j$, the quotient map $K\to A/A^{p^j}$
is represented at the stages by continuous maps
\[
          \pi_{m,j}:K_m\longrightarrow A/A^{p^j}
\]
unramified outside $W_m$. Indeed use a finite ambient
coordinate refining the kernel and transport its
field subgroup table. Failure of the inertia condition
on a large set would give an offending sequence at a
place outside $W$, as in global summation. For fixed
$j$ all projection identities down to smaller indices
hold on a large set, by testing on sequences. Choose
a precision $j(m)\le m$ tending to infinity along
the ultrafilter by the decreasing large set construction
and use compatible maps through this precision.

At stage $m$ apply the ordinary square construction
above to $R_{j(m)}$ and the group ring character
$[\pi_{m,j(m)}]$. Indeed the stage field is totally
imaginary, $W_m$ contains the primes above $p$, and
the two sides are balanced. If scalar restriction
injectivity is imposed, it holds here since an
unramified mod $p$ character split on $W_m$ factors
through the $W_m$-class group of order prime to $p$.
The ordinary construction gives a square matrix $M_m$
whose size is the dimension of the normalized residual
pairs. The residual action is trivial. Thus this size
is bounded by the number of lower places plus the
dimension of the space of mod $p$ characters unramified
off $W_m$. The latter is bounded by the finite
exponent-$p$ reciprocity tables. Pass to a large set
of constant size $n$. At every fixed precision take
the finite ultralimit of the entries projected to
$R_j$. These limits are compatible and give a single
$n$ by $n$ matrix $M$ over $\Lambda$.

Here are the details that justify transporting the
solutions as well as the matrix. Fix a finite
continuous $\Lambda$-module $P$. Its action factors
through some $R_j$ by continuity on a finite set.
Use one prolongation of each lower prime, represented
by a sequence, and normalize one splitting constant
to zero. For a pair $(B,(s_i))$ the conditions are
\[
 B(gh)=B(g)+[g]B(h),\qquad
 B(g)=([g]-1)s_i\quad(g\text{ in the }i\text{th stabilizer}),
\]
with $B$ continuous and zero on inertia off $W$.
The corresponding stage conditions use $\pi_{m,j}$.
Normalized pairs in $P$ are in bijection with stage
sequences of normalized pairs modulo equality on a
large set.

To see this, package the stage cocycle and quotient
map into the homomorphism
$g\mapsto(B_m(g),\pi_{m,j}(g))$ to
$P\rtimes(A/A^{p^j})$, with the indicated module
action. This is a fixed finite $p$-group. Taking
ambient cores gives an admissible coordinate by the
same bounded index and conjugate product argument
as for the radical action. The finite ultralimit
therefore defines a continuous homomorphism on $K$.
Its second component is the given quotient map by
density. The first kills the required inertias and
satisfies the splitting conditions by the decomposition
and inertia image comparisons, taking the finite
limits of the constants. Conversely a limit pair
gives a homomorphism to the same finite group.
Transport a finite coordinate carrying it to the
stages. The second component agrees with $\pi_{m,j}$
on a large set. Otherwise one could choose a
sequence on which the two components differ.
The same argument
applies to ramification off $W_m$ and the finitely
many splitting equations, using the orbit comparison
for any offending primes and the fixed prolongations
for the splitting equations. Take the constants
unchanged. The constructions are inverse since two
different cocycles on a large set can be distinguished
by a sequence of arguments. In particular no choice
of representatives for infinitely many group elements
is needed to assert continuity.

On the matrix side $\ker(M:P^n\to P^n)$ identifies
with the corresponding stage solutions by taking
constant vectors on a large set: the projected
matrix over $R_j$ is constant there and $P^n$ is
finite. The ordinary presentation bijections thus
give a bijection with the limit pairs. It remains
to check that fixed rows over $\Lambda$ work for
all $P$. The bijection is natural in $P$: given a
module map between two finite targets, use a common
precision through which both actions factor. The
stage rows commute with the map. The transported
cocycles then commute with it on sequence elements,
hence everywhere by continuity. The constants also
commute with the map. Passing from normalized pairs
to symbols is natural by the potential formula
$q(gz_i)=[g]s_i-B(g)$, with $s_o=0$. Conversely
one recovers $B(g)=F(z_o,gz_o)$ and
$s_i=F(z_i,z_o)$ by additivity and equivariance.

Let $Q_j=R_j^n/M_j^{\rm t}R_j^n$, where $M_j$ is
the reduction of $M$. The column of the classes of
the standard basis vectors is a solution in $Q_j$,
since each row of $M_j$ gives a relation. Denote
its symbol by $F_j$. For each $z,z'\in Z$ the
values $F_j(z,z')$ are compatible under projection
by naturality. Choose a row $U(z,z')$ in $\Lambda^n$
whose transpose represents these values at every
precision. Indeed the closed sets of lifts are nested
and nonempty by surjectivity onto $R_j^n$, so use
compactness. For any solution in $P^n$ with $P$ a
module over $R_j$, sending the basis classes to its
coordinates defines a map $Q_j\to P$. Naturality
shows that the chosen row evaluates to the correct
symbol value. This proves the finite symbol hypothesis
even without requiring $pP=0$, using sequence places
only for the finitely many orbit representatives.

\paragraph{The intrinsic determinant and a lower prime.}
For the algebraic zeta element defined by the Selmer
determinant we can now verify the one-prime relation.
At a balanced level $W$ put
\[
        Q=\Lambda_W^n/M^{\rm t}\Lambda_W^n.
\]
The relation image is compact, hence closed. For any
finite continuous module $P$ the symbol functor just
constructed is naturally $\operatorname{Hom}_{\Lambda_W}
(Q,P)$: a map corresponds to the column of images of
the basis classes. Such maps are continuous since
their composites with the finite free cover are.

These evaluations on finite modules suffice to compare two such
finitely presented modules. Write
$I_j=\ker(\Lambda_W\to R_j)$. For either module $Q$
the map $Q\to\varprojlim Q/I_jQ$ is an isomorphism:
the images of $I_j\Lambda_W^n$ form a neighbourhood
basis of zero, and compatible cosets intersect by
compactness. Given a natural bijection from maps out
of $Q$ to maps out of $Q'$ on finite targets, apply
it to $Q\to Q/I_jQ$. The resulting compatible maps
give $Q'\to Q$. Every map from $Q$ to a finite
continuous target factors through some $Q/I_jQ$, so
the bijection is precomposition by this map. Its
inverse gives the inverse homomorphism, as is checked
on the finite projections. This proves uniqueness
even before any field specialization.

The zeroth Fitting ideal of $Q$ is $(\det M)$ by
the maximal minor definition above. It can also be
read off solely from finite symbol values. For fixed
$j$ take the intersection, in $R_j$, of the zeroth
Fitting ideals of the finite $R_j$-modules generated
by the values of a single symbol. Every such module
is a quotient of $Q_j=Q/I_jQ$, since the symbol
values are combinations of the solution coordinates.
Conversely the universal symbol in $Q_j$ generates
it. Otherwise the nonzero quotient map killing its
values and the zero map would correspond to the same
symbol, contrary to injectivity. Thus the intersection
is precisely $(\det M_j)$ by monotonicity under
surjection. Pulling back these ideals and intersecting
over $j$ gives $(\det M)$ since the latter is compact
and closed. We take $Z_W$ to be any generator of this
intrinsic algebraic ideal. The ring $\Lambda_W$ is
local: a nonzero residue under augmentation modulo
$p$ gives a unit at every finite stage, with compatible
inverses. Hence any two generators are associates
by the local argument above, including the zero ideal.

Adjoin a prime $w$ outside $W$ on the lower side,
put $W'=W\cup\{w\}$ and let
$\pi:\Lambda_{W'}\to\Lambda_W$ be projection.
Both levels satisfy the same balance condition.
On finite continuous $\Lambda_W$-modules the enlarged
presentation, evaluated through $\pi$, gives the
enlarged symbols with the old action. We claim that
the same functor is presented by the block matrix
\[
        M^+=\begin{pmatrix}
              M&0\\
              B_\phi&1-[\phi]
             \end{pmatrix},
\]
where $\phi$ is geometric Frobenius at a chosen
prolongation of $w$ and $B_\phi$ is the old row
evaluating the normalized cocycle at $\phi$, namely
$U(z_o,\phi z_o)$.

Indeed retain the old origin. An enlarged normalized
pair has a new splitting constant $s_w$, so its
cocycle on the new decomposition group is
$g\mapsto([g]-1)s_w$. In particular it kills the
new inertia because the old action does. It kills
every conjugate of that inertia by the cocycle law,
so forgetting $s_w$ gives an old pair. Conversely,
for an old pair the new splitting equation needs
only to be verified at $\phi$. The difference of the
cocycle and the proposed coboundary vanishes already
on inertia. Its zero set is a closed subgroup, and
inertia and $\phi$ topologically generate the
decomposition group. For the last assertion, in each
finite coordinate the stage decomposition quotient
by the inertia image is cyclic generated by residue
Frobenius, and the comparison of both images carries
this generation statement to the coordinate. This
proves the assertion by the neighbourhood basis.
Thus the extra equation is precisely
$B_\phi v+(1-[\phi])s_w=0$. The correspondence is
natural in the coefficient module and imposes no
division by $1-[\phi]$.

Apply the argument with finite modules to the cokernels of
$\pi(M_{W'})^{\rm t}$ and $(M^+)^{\rm t}$, where
$M_{W'}$ denotes the enlarged square presentation.
Their isomorphism gives
\[
        (\pi Z_{W'})=((1-[\phi])Z_W)
                         \quad\text{in }\Lambda_W .
\]
This is the required Euler relation up to a unit.
Moreover, for any field point $x_W$ the dimensions
of the two specialized cokernels coincide by tensoring
the isomorphism. If $x_W([\phi])\ne1$, the last
diagonal block is invertible and elimination gives
\[
 \dim\ker (x_W\pi)(M_{W'})
                  =\dim\ker x_W(M)
\]
since these are square matrices and transpose does
not change rank. Thus corank one need only be checked
at the original point for a succession of such
enlargements. These arguments concern the algebraic
generator and give no identification with an
independently normalized analytic zeta function.

\paragraph{Corank and the lower class at the original point.}
Return to $V$ before adjoining the pairs and let
$x:\Lambda_V\to k$ be a field point of characteristic
$p$ with $x(Z_V)=0$. Assume noncollision at every
old prime and the existence of one $a\in H_V$ with
$D_V(a)\ne0$. This last condition concerns only the
old level. For example, put $\mathfrak p=\ker x$
and denote by $Z_V[f]$ the result of weighting the
coefficients of $Z_V$ by a continuous integral
function $f$ on $A_V$ (integrate over each coset by
approximating $f$ modulo each $p^j$ by a locally
constant function). A sufficient smoothness condition
is that for $A,B,C\in\Lambda_V$ and $g\in K$,
\[
 A Z_V[\eta]+B Z_V[d_\epsilon\eta]+C\eta(g)
       \in\mathfrak p\quad\text{for every integral }\eta
 \quad\Longrightarrow\quad A,B\in\mathfrak p ,
\]
where $\eta:A_V\to\mathbf Z_p$ ranges over continuous
additive characters and $d_\epsilon=(\epsilon-1)/q$
uses the cyclotomic character on $A_V$. Indeed, if
every such $\eta$ gave zero differential modulo
$\mathfrak p$, coefficient reduction would give
the premise with $(A,B,C)=(1,0,0)$, an impossibility.
Thus one may take $a=\bar\eta$ for some $\eta$.
This use of smoothness presupposes no nonvanishing
for the subsequently corrected characters.

Let $M$ be the square presentation at $V$ and write
$\det M=u Z_V$ with $u$ a unit. Then $x(M)$ is
singular and has positive size $n$. For
$d=x\partial_a$ the product rule gives
\[
 0\ne x(u)D_V(a)=d(\det M)
     =\sum_{i,j}\operatorname{adj}(x(M))_{ji}\,dM_{ij}.
\]
The last equality follows by differentiating one
column at a time. A nonzero cofactor gives rank
$n-1$ and a nonzero column $v$ of the adjugate
spans the kernel by the adjugate identity. This
includes $n=1$, with empty minor one.

We justify the coefficient domain used for this
column. Put $D=x(\Lambda_V)\subset k$ with its
quotient topology. It is a quotient of
$\mathbf F_p[[X_1,\ldots,X_r]]$: choose topological
generators $g_i$ of $A_V$ and send $X_i$ to
$[g_i]-1$ in $\Lambda_V/p$. This gives a continuous
map into that completed group algebra by nilpotence
at the finite quotients. Its image is compact and
surjects at every finite quotient since the $g_i$
generate there, hence it is onto.

Every ideal of this series ring is
finitely generated. Order monomials by degree and
then lexicographically. The initial exponents of
nonzero elements of an ideal are upward closed for
coordinatewise comparison and have finitely many
minimal elements. Indeed an infinite sequence of
distinct minimal elements would admit an infinite
nondecreasing subsequence in each coordinate in
turn, by keeping a repeated value or successively
choosing larger values. This contradicts minimality.
Choose series in the ideal for these finitely many
exponents. For any nonzero remainder in the ideal,
its initial exponent dominates a minimal one.
Subtract a monomial multiple of the corresponding
series with scalar chosen to cancel the initial
term. If this continues indefinitely the degrees
tend to infinity since there are finitely many
terms of bounded degree. The multipliers for each
chosen series therefore sum to a series and give
the required finite generating expression. Each
ideal is consequently compact as a finite linear
image, so the quotient $D$ is a compact Hausdorff
Noetherian local domain. Its topology is the maximal
ideal topology by the images of the degree filtrations,
and it is complete by compactness and separation.
The residue field is $\mathbf F_p$. The same domain
works after projection from any enlarged level.

The column $v$ lies in $D^n$. Evaluate the symbol
rows on it and denote the nonzero symbol by $F$.
It is nonzero by the finite module argument applied
over $D$. With a fixed lower origin $z_o$ put
$b(g)=F(z_o,gz_o)$ and $s_i=F(z_i,z_o)$.
These are bounded and give the normalized lower
cocycle with its splittings. If $b(g)=(\chi(g)-1)t$
for all $g$, noncollision at the origin forces $t=0$
because $s_o=0$. At every other lower prime
noncollision then forces $s_i=0$. The potential
formula gives $F=0$, a contradiction. Moreover
$b$ generates all bounded lower split cocycles over
$k$ modulo coboundaries. Indeed normalize any such
cocycle and use the symbol construction in the
finite $D$-module spanned by a bounding module and
the splitting constants. Its kernel vector in $k^n$
is a scalar multiple of $v$, so the evaluated
normalized cocycle is the same multiple of $b$.

Finally $b$ is nonzero on some commutator. Otherwise
on the commutator subgroup it vanishes by additivity
there. The cocycle then descends to the abstract
abelianization, where comparison of commuting products
makes it a coboundary since $\chi$ is nontrivial.
The construction supplies the lower class without
identifying a transpose presentation for the opposite
local conditions or producing a primitive for the
cup product of the two classes.

\paragraph{The opposite class by finite duality.}
Continue at $V$, with the same stage balance. We
prove that modulo $p$ the transpose of the lower
matrix presents the upper symbols for the inverse
character. Write $R=\Lambda_V/p$ and use $M$ also
for its reduction. For any finite continuous
$R$-module $P$ write $\mathcal B(P)$ for the lower
symbols with action $[g]$, and $\mathcal C(P)$
for the upper symbols with action $[g]^{-1}$.
Let $P^\vee=\operatorname{Hom}_{\mathbf F_p}
(P,\mathbf F_p)$ with the $R$-module structure
\[
               (r\lambda)(v)=\lambda(rv).
\]
This is an action by commutativity. In particular
the group action in $\mathcal C(P^\vee)$ is the
contragredient of that in $\mathcal B(P)$. There
is just one inversion in this convention.

We have
\[
              |\mathcal B(P)|=|\mathcal C(P^\vee)|.
\]
Indeed transport the finite actions to the stages as
in the square construction. The stage fields contain
$\mu_p$, so the contragredient is the Tate dual upon
fixing the coefficient root. For a stage field $F$
apply \eqref{gwfin9} with zero lower and full upper
conditions. Passing from the lower Selmer group to
normalized pairs multiplies its order by
$\prod_{v\ {\rm lower}}h_v^0(P)/h^0(P)$:
over a fixed cocycle the splitting constants form
a torsor under the local invariants, and the
translations preserving that cocycle are precisely
global invariants acting freely since the lower side
is nonempty. The upper dual group has the analogous
factor with the two sides interchanged. Thus the
ratio of the symbol counts is
\[
 |P|^{-[F:\mathbf Q]/2}
 \prod_{v\ {\rm upper}}
       \frac{h_v^1(P)}{h_v^0(P)h_v^0(P^\vee)}
   =|P|^{-[F:\mathbf Q]/2+
              \sum_{v\ {\rm upper},\,v\mid p}[F_v:\mathbf Q_p]}
   =1
\]
by local duality and the Euler characteristic in
the proof of \eqref{gwfin9}. This calculation applies
to the entire finite module even for a nonsemisimple
action. The two bijections with stage sequences
preserve equality of counts: choose a bijection at
each good stage and pass to sequences, with the
inverse given by the inverse bijections.

Replacing $P$ by $P^\vee$ and using the natural
double dual isomorphism gives
\[
 |\mathcal C(P)|
  =|\ker(M:(P^\vee)^n\to(P^\vee)^n)|
  =|\ker(M^{\rm t}:P^n\to P^n)|.
\]
The middle kernel is dual to the cokernel of the
last map, whose order equals its kernel order since
the matrix is square. To obtain a presentation from
these counts, first apply the square construction
independently with the two sides exchanged, still
balanced since the total degree over $p$ is
$[F:\mathbf Q]$. Pull its coefficients through the
continuous involution $[g]\mapsto[g]^{-1}$ and
reduce modulo $p$. This represents $\mathcal C$
on finite targets by maps out of a finitely presented
compact $R$-module $Q'$. The last kernel is represented
by maps out of $Q=R^n/MR^n$. We have equality of
the numbers of maps out of $Q,Q'$ to every finite
continuous target.

This numerical equality yields
an isomorphism of the representing modules.
Partition maps by their image submodule. Subtracting
the counts of surjections to each proper submodule
and inducting on the target order shows equality of
surjection counts as well. For the open ideals
$I_j=\ker(R\to\mathbf F_p[A_V/A_V^{p^j}])$ there
are therefore surjections both ways between
$Q/I_jQ$ and $Q'/I_jQ'$, by testing on each quotient
and factoring through reduction. They are isomorphic
by finiteness. The finite nonempty sets of these
isomorphisms admit a compatible choice: reducing
an isomorphism preserves its inverse, and any
finite set of compatibility requirements is met by
reducing from its largest index. Compactness and
passage to the inverse limit give $Q\simeq Q'$.
Fix such an isomorphism. The resulting natural
bijections from the transpose kernels to upper
symbols have fixed evaluation rows by the universal
finite quotient argument above. No naturality of
the arbitrary stage bijections was used.

At $x$ the transposed matrix has corank one.
Apply the preceding adjugate and symbol construction
to it over $D$, now using $\chi^{-1}$ and the upper
origin. The evaluations on finite modules killed by $p$ suffice since
$D$ has characteristic $p$. The upper noncollision
conditions are unchanged by inversion. We obtain
a bounded cocycle $c$ with
\[
 c(gh)=c(g)+\chi(g)^{-1}c(h),\qquad
 c(g)=(\chi(g)^{-1}-1)s_v
           \quad(g\text{ at an upper prime }v),
\]
unramified off $V$, nonzero on a commutator and
generating the upper split classes modulo coboundaries.
The remaining cochain needed for the signed pair
calculation is a bounded primitive $e$ of
$b\smile c$, unramified off $V$.

\paragraph{A primitive with the original ramification bound.}
Take the generators obtained from the adjugates, so
$b,c$ and the splitting constants have values in $D$.
For $j\ge1$ put $D_j=D/\mathfrak m^j$. We first solve
\[
 \mathrm de(g,h)=b(g)\chi(g)^{-1}c(h)
\]
modulo $\mathfrak m^j$, with trivial action on $e$.
The right side is a two-cocycle: in the differential
at $(g,h,t)$ the terms involving $c(h)$ cancel, and
the coefficient of $c(t)$ is
\[
 b(h)\chi(h)^{-1}-b(gh)\chi(gh)^{-1}
                      +b(g)\chi(g)^{-1}\chi(h)^{-1}=0 .
\]
At a lower place a primitive is $s_v c$, since
$b(g)=(\chi(g)-1)s_v$. At an upper place it is
$-s_v\chi^{-1}b$, since
$\mathrm d(\chi^{-1}b)(g,h)=
 \chi(g)^{-1}b(g)(1-\chi(h)^{-1})$ and
$c(h)=(\chi(h)^{-1}-1)s_v$.

Transport the reductions of $\chi,b,c$ together to
each good stage. More explicitly they form a
homomorphism into
\[
       (D_j\oplus D_j)\rtimes\operatorname{im}(\chi\bmod
              \mathfrak m^j)
\]
with actions by the character value and its inverse.
This is a finite $p$-group since the character comes
from $A_V$. As for the affine actions above, one
coordinate suffices, and the vanishing on inertia
off $V_m$ and the splitting equations at $V_m$ hold
on a large set. In particular the stage two-cocycle
belongs to the cochain complex of the maximal extension
of $k_m$ unramified outside $V_m$ and infinity, with
coefficients in the trivial additive group $D_j$.
It restricts to zero in local cohomology at every
designated place by the displayed primitives and
total imaginarity.

Here localization in degree two is injective.
Indeed $D_j$ is a finite $\mathbf F_p$-space and
its Tate dual is a sum of trivial copies of $\mu_p$,
since $\mu_p\subset k_m$. A class in the degree-one
localization kernel for this dual would give in
each coordinate a character unramified off $V_m$
and zero on every decomposition group at $V_m$.
By reciprocity it factors through the $V_m$-class
group, which has order prime to $p$. Thus the dual
kernel is zero. Apply
\cite[Chapter I, Theorem~4.10(a), pp.~56--57]{MilADT9}
with the primes over $p$ and all infinite places
included, so the coefficient order is invertible
in the ring of integers away from this set.
The stage two-cocycle therefore admits a continuous
primitive $e_m$ on that same restricted Galois group.
This last ramification restriction is essential.

To transport the choice of primitive back, insert
$e_m$ as the top right entry in the triangular matrix
used in the commutator calculation, with the other
entries given by the transported triple $\chi,b,c$.
The primitive equation gives a homomorphism. Its
target can be taken to be a fixed finite $p$-group:
the diagonal image is a $p$-group and the strictly
upper entries range in the finite additive $p$-group
$D_j$, giving a unitriangular kernel of order
$|D_j|^3$ in the group of all such matrices.
It kills inertia outside $V_m$. Hence the ambient
core construction and finite ultralimit produce a
continuous matrix homomorphism on $K$. The previously
specified entries agree with their original reductions
by the round trip on sequence elements and continuity.
Its top right entry is the desired solution at
precision $j$.

At that precision any two such solutions differ by
a continuous additive homomorphism $A_V\to D_j$.
There are finitely many, by finite topological
generation of $A_V$. The nonempty finite solution
sets with the ramification condition therefore have
a compatible point: reduction from the largest index
meets any finite list of compatibility conditions.
Taking the limit yields a continuous $D$-valued
primitive $e$ vanishing on inertia off $V$. This
also supplies the closed zero sets used in the
matrix argument. No local choice of primitive was
prescribed for the global solution.

\paragraph{Conclusion for the two pairs.}
Under the bounded field and reciprocity comparisons
of this section, suppose $p$ is odd, the stage fields
contain $\mu_p$, the $V$-class numbers are prime to
$p$ on a large set, and the two sides of $V$ are
nonempty and balanced as above. Include the primes
over $p$ in $V$ and assume $V$ contains the moving
prime $u$ with cyclotomically trivial decomposition
group. Use the algebraic Selmer generators, adjoining
new primes on the lower side. Fix a finite list of
characteristic-$p$ field points $x_i$ of $\Lambda_V$
such that at each point $Z_V$ vanishes, there is no
collision at any prime of $V$, and some old direction
has nonzero differential. The direction may depend
on $i$. Then for any finite set $B$ of primes outside
$V$ there is an enlargement $T$ by at most four
moving primes outside $V\cup B$ and a character
$\xi\in H_T$ vanishing on the decomposition groups at
$V\cup B$ such that
\[
             D_{i,T}(a+\xi)\ne0
                   \qquad(i\in I,\ a\in H_V).
\]
The new primes have cyclotomically trivial decomposition
groups and avoid collisions for all the points.

Indeed choose pairs simultaneously for the finite list
using $L=[N,N]$ as above. At each point the two classes
and primitive just constructed give the signed local
sum with infinite image. The Euler relation preserves
the initial zero and corank one at the unions of
levels. The square presentation there gives the
cochain lift, and reciprocity gives the lifting condition.
Thus the common factor argument supplies the comparison
for the same pairs at every point. Now take $C=H_V$
in the finite avoidance proof, possible because
$H_V$ is the dual of the finite group $A_V/A_V^p$.
This proves the assertion without assuming integral
lifts of arbitrary old directions. For an empty list
one can take $T=V$ and $\xi=0$. The statement requires
the original field points and their old differential
condition. It does not construct a chain of such
points or give automorphic descent.

\paragraph{The zero pattern of a list of ratios.}
Let $x_{ij}:\Lambda_V\to k_{ij}$ for $0\le i<j\le n$
be characteristic-$p$ field points, for example the
points evaluating the universal character at ratios
of an ordered list of characters. Suppose that for
each $j>0$ exactly one $i=i(j)<j$ satisfies
$x_{ij}(Z_V)=0$. Require noncollision at all primes
of $V$ for every entry, and at the zero entries
require the old nonzero differential condition.
In the two-pair construction one may impose
noncollision at the new primes for \emph{all}
entries, while applying differential avoidance only
to the $n$ zero entries. Indeed the selection uses
only nontriviality on $\ker\epsilon$, supplied by
the old prime $u$ for all entries. The enlarged
points are $x_{ij}\pi_{TV}$. By the Euler relation
the value of each generator changes by a nonzero
factor. Thus each column retains exactly its old
zero, and the simultaneous differential conclusion
holds at every zero of the enlarged list. This is
the reason uniqueness is used before imposing
transversality. The predecessor need not be $j-1$
unless vanishing for consecutive ratios is supplied.

For later use the stronger smoothness implication
also persists under these level enlargements if at
the old point $x$ one has $x(Z_V[d_\epsilon])=0$.
Indeed reduction of $d_\epsilon$ modulo $p$ is
additive, so its weight acts as a derivation, denoted
$\partial_s$. Write $\pi_{TV}Z_T=E Z_V$ with
$x(E)\ne0$. At the old point both the value and
the $s$ derivative of $Z_V$ vanish. The same is
true upstairs at this enlarged level. For an old
integral direction $\eta$ put $\partial=\partial_{\bar\eta}$.
Applying the two derivations successively weights
by the product of their functions. Hence
\[
 \begin{aligned}
 x\partial(E Z_V)&=x(E)x\partial Z_V,\\
 x\partial_s\partial(E Z_V)
    &=x(E)x\partial_s\partial Z_V+
                          x(\partial_s E)x\partial Z_V .
 \end{aligned}
\]
Restrict an enlarged smoothness relation to old
directions. For its coefficients $A,B,C$ write
$A_0,B_0,C_0$ for their projections. The old
relation has coefficients $A_0E+B_0\partial_s E$,
$B_0E$, $C_0$, taking any lift of the reduced
derivative. The term $\eta(g)$ is unchanged under
inflation. Old smoothness first forces $x(B_0)=0$
and then $x(A_0)=0$. This calculation concerns
projection of levels on the same field.

\paragraph{Cyclic restriction preserves the zero entries.}
There is a different argument for change of field.
Let $K'\triangleleft K$ be open of index $p$,
unramified outside $T$, and take $T'$ to be the
full inverse image of $T$, retaining the lower and
upper assignments. Suppose the finite symbol
presentations with algebraic generators are available
on both sides. The map
$\nu:\Lambda_{T'}\to\Lambda_T$ induced by inclusion
of field subgroups is defined since upstairs inertia
outside $T'$ maps to inertia killed at $T$.
For every characteristic-$p$ field point
$x:\Lambda_T\to k$ we claim
\[
           x\nu(Z_{T'})=0\quad\Longleftrightarrow\quad
           x(Z_T)=0 .
\]
No equality of the multiplicities of these zeros
is asserted.

Use the same compact coefficient domain
$D=x(\Lambda_T)$ for the two characters, the
upstairs action being restriction. Both maps to $D$
are continuous. At either level a determinant vanishes
at the point precisely when there is a nonzero
$D$-valued symbol with continuous orbit functions.
Indeed singularity gives a nonzero kernel vector
over the fraction field of $D$, hence over $D$ by
clearing denominators. The converse follows by
embedding $D$ in its fraction field. The presentation
over $D$ on each side follows by the finite module
argument even if $x\nu$ has image smaller than $D$.

The underlying set of lower prolongations $Z$ is
unchanged: only its orbits subdivide. On the upstairs
symbol space define
\[
       (gF)(z,z')=\chi(g)F(g^{-1}z,g^{-1}z'),
               \qquad \chi(g)=x([g]).
\]
This is a $D$-linear action of $K/K'$. Indeed normality
and conjugation invariance of the restricted character
give upstairs equivariance, the inertia conditions
are permuted by conjugation, and continuity follows
by composing the orbit functions with conjugation.
Elements of $K'$ act trivially by equivariance.
Its fixed symbols are precisely the downstairs
symbols. To check this last assertion, invariance
gives full $K$-equivariance. Outside $T$ every
relative inertia group is already contained in $K'$
and hence is also an upstairs inertia group.
For continuity on a coset $gK'$ use
\[
         F(z,ghz)=F(z,gz)+\chi(g)F(z,hz)
                         \qquad(h\in K').
\]
Conversely restriction of any downstairs symbol
satisfies all the upstairs conditions and is fixed.

If $\sigma$ generates $K/K'$, then
$(\sigma-1)^p=\sigma^p-1=0$ in characteristic $p$.
On any nonzero symbol take the last nonzero iterate
of $\sigma-1$ to obtain a nonzero fixed symbol.
This proves the equivalence. Also noncollision
persists under restriction: the $p$th power of an
element in a decomposition group belongs to $K'$
and its character value is still different from one.
Conjugation handles all primes over the original one.

Apply the equivalence to every enlarged ratio point.
The cyclic restriction therefore preserves exactly
the predecessor $i(j)$ in every column. In particular
one need only study the stronger differential and
smoothness requirements upstairs at these selected
entries. The fixed-vector argument does not show
that their upstairs symbol spaces still have rank
one or that the required smoothness holds after
the change of field.

\paragraph{First derivatives in a cyclic step.}
Here is a stronger comparison using the same symbol
presentations. Let $\psi:K\to\mathbf F_p$ have kernel
$K'$, and choose $\sigma$ with $\psi(\sigma)=1$.
We prove the ideal identity modulo $p$
\[
               (\nu Z_{T'})=(Z_T^p)
                          \quad\text{in }\Lambda_T/p .
\]
In addition, suppose $x(Z_T)=0$ and
$D_T(\psi)\ne0$ at $x$. Then the point $x\nu$ has
corank one upstairs. Every direction restricted
from $H_T$ has zero differential there. If $\psi$
has a continuous integral lift $\eta:K\to\mathbf Z_p$
unramified off $T$, the direction
$\overline{\eta|_{K'}/p}$ has nonzero differential
upstairs.

For the determinant calculation take $R$ to be either
$\Lambda_T/p$ or $D[\delta]/(\delta^2)$ with $D$ as
above. Both are compact local rings of characteristic
$p$ with a neighbourhood basis of open ideals with
finite quotients. Put
\[
        B=R[X]/(X^p-1-t),\qquad t=0\ \text{or}\ \delta,
\]
using $\delta$ only in the second ring. Give $B$ its
finite free module topology. Let $\lambda:K\to B^\times$
be a continuous character trivial on inertia off $T$,
with $\lambda(K')\subset R^\times$ and
$\lambda(\sigma)\in R^\times X$. Assume its image
is pro-$p$. Thus it defines a map on $\Lambda_T$
by passage to finite quotients, and its restriction
$\lambda'$ defines a map on $\Lambda_{T'}$ into $R$.
We use the same letters for these maps.

For every finite continuous $R$-module $P$ the
downstairs symbols in $B\otimes_R P$ for $\lambda$
are naturally the upstairs symbols in $P$ for
$\lambda'$. In one direction take the constant
coefficient in the basis $1,X,\ldots,X^{p-1}$.
For the inverse, from an upstairs symbol $F$ form
\[
 \widetilde F(z,z')=\sum_{i=0}^{p-1}
   \lambda(\sigma)^i\otimes
                F(\sigma^{-i}z,\sigma^{-i}z').
\]
Equivariance for $K'$ follows by normality and
conjugation invariance of $\lambda'$. Translating
both places by $\sigma$ shifts the sum by one,
with the wraparound accounted for by
$\lambda'(\sigma^p)=\lambda(\sigma)^p$.
Additivity is termwise. Inertias off $T$ lie in $K'$
and their conjugates are again such inertias.
Continuity on $K'$ follows from the formula and
on its cosets by splitting the path as above.
The constant coefficient recovers $F$, and conversely
the constant coefficient after multiplying by
$\lambda(\sigma)^{-i}$ extracts the coefficient of
$\lambda(\sigma)^i$ in that basis of powers. This
proves both inverse identities.

Consequently the upstairs matrix evaluated at
$\lambda'$ and the downstairs matrix evaluated at
$\lambda$ and viewed as an $R$-linear matrix on
$B^n$ have naturally isomorphic kernel functors on
finite $R$-modules. The argument with finite modules above
applies over $R$ by its open ideals, so the cokernels
of their transposes are isomorphic. For any square
matrix $H$ over $B$ its determinant as an $R$-linear
map equals $(\det_B H)^p$. Indeed extend scalars
from $R$ to $B$, an injective map, and write the
second copy of $X$ as $X+Y$. The resulting algebra
is $B[Y]/(Y^p)$ in characteristic $p$. On the
successive powers of $Y$ the diagonal blocks of
the map are all $H$. Taking Fitting ideals therefore
gives
\[
                (\lambda' Z_{T'})=((\lambda Z_T)^p)
                                \quad\text{in }R .
\]
Here the $p$th power lies in $R$, and a unit in $B$
has $p$th power a unit in $R$ by applying the same
observation to its inverse.

First take $R=\Lambda_T/p$, $t=0$ and
$\lambda(g)=[g]X^{\psi(g)}$. This has pro-$p$ image
since both factors do, and its restriction gives
$\nu$ modulo $p$. Reduction at $X=1$ recovers the
ordinary group ring map, and the ideal $(X-1)$
has zero $p$th power. This proves the announced
ideal identity. Applying a first derivative at a
zero gives zero on every restricted direction:
weighting by a restricted character commutes with
$\nu$ by grouping coefficients in finite quotients,
and the derivative of any multiple of $Z_T^p$ at
$x$ vanishes.

To see corank one even without an integral lift,
evaluate the same matrix comparison further at $x$,
tensoring the isomorphism of cokernels with $k$.
The downstairs matrix now acts over $k[Y]/(Y^p)$
with $X=1+Y$. Modulo $Y$ it has corank one by
$D_T(\psi)\ne0$, and the coefficient of $Y$ in
its determinant is a nonzero unit multiple of
$D_T(\psi)$ since $X^{\psi(g)}=1+\psi(g)Y\bmod Y^2$.
An invertible minor of size $n-1$ allows row and
column elimination to a unit block and a scalar
associate to $Y$. Its kernel has dimension one over
$k$, since the annihilator of $Y$ is $(Y^{p-1})$.
The underlying square matrix over $k$ has the same
kernel dimension as the dimension of the cokernel
of its transpose. The comparison thus gives corank
one upstairs as claimed.

Finally take $R=D[\delta]/(\delta^2)$, $t=\delta$
and $\lambda(g)=\chi(g)X^{\eta(g)}$.
This is continuous with pro-$p$ image since
$X^{p^2}=1$. Its restriction is
$\chi(g)(1+\delta\,\overline{\eta(g)/p})$ on $K'$.
Writing $Y=X-1$, we have $Y^p=\delta$ and $Y^{2p}=0$.
Modulo $Y^2$ the value of $\lambda Z_T$ is
$Y D_T(\psi)$ by coefficient weighting. Hence
\[
                 (\lambda Z_T)^p=\delta D_T(\psi)^p\ne0 .
\]
The comparison forces $\lambda' Z_{T'}\ne0$, whose
constant term vanishes. Its linear coefficient is
exactly the asserted divided-direction differential.
In particular when the cyclotomic image is preserved
in the step, the upstairs first cyclotomic character
is the restriction of the old one and has zero
differential. The divided direction supplies a
different, nonzero differential. The full smoothness
implication upstairs requires more than these
first derivatives.

\paragraph{Smoothness from four pairs at a corank-one point.}
Work now on the field where smoothness is wanted,
writing $K,V,x,\chi,D$ for its group, level, point,
character and coefficient domain. Assume the balanced
bounded stage hypotheses of the two-pair conclusion,
with noncollision at all primes of $V$, and assume
\[
 x(Z_V)=x(\partial_s Z_V)=0,\qquad
 \operatorname{corank}x(M)=1,\qquad
 s=\overline{d_\epsilon}\ne0 .
\]
Here $M$ is the lower presentation at $V$ and $s$
is the first cyclotomic character. We prove that
at most four pairs of permitted lower primes suffice
to obtain the smoothness implication stated above.
The permitted primes may avoid any fixed finite set
outside $V$ and must be available by the pair selection
argument. In particular we use nontriviality of
$\chi$ on $\ker\epsilon$ from the old moving prime.
We do not require a pre-existing nonzero ordinary
derivative at this point.

Use a variable $\rho$ with $\rho^2=0$, put
$D_1=D[\rho]/(\rho^2)$, $k_1=k[\rho]/(\rho^2)$
and take the point
\[
      y=x+\rho x\partial_s,\qquad
      \lambda(g)=\chi(g)(1+\rho s(g)).
\]
It takes values in $D_1$ and is continuous there
by the finite quotient weight calculation. We have
$y(Z_V)=0$. At every noncolliding enlargement $W$
the projected point $y_W=y\pi_{WV}$ still kills
$Z_W$ by the Euler relation. The residual matrix has
corank one there by the lower-prime calculation.
For an integral character $\eta$ at $W$ define
\[
 J_W(\eta)=y_W(\partial_{\bar\eta}Z_W)
   =x_W(\partial_{\bar\eta}Z_W)
       +\rho x_W(\partial_s\partial_{\bar\eta}Z_W).
\]
In particular the two coefficients are exactly the
two weighted values occurring in smoothness.

We verify the comparison over this ring. At $V$
choose adjugate columns for the lower and transposed
matrices evaluated at $y$ whose reductions modulo
$\rho$ are nonzero. These are kernel vectors because
the determinants vanish. The symbol presentations
apply to $D_1$, a finite $D$-module, with the
transposed presentation used only in characteristic
$p$. Thus they give continuous $D_1$-valued cocycles
$b,c$ with the two splittings for $\lambda,\lambda^{-1}$.
Their reductions generate the two old classes over
$k$ by the corank calculation. The primitive proof
applies to $D_1/\mathfrak m^j D_1$ at every precision:
these are finite rings of characteristic $p$, the
diagonal image is a $p$-group as it factors through
$A_V$, and the two local primitives use no division.
The same finite solution argument gives $e$ in $D_1$.

On $L=[\ker(K\to A_V),\ker(K\to A_V)]$ put
$r(h)=-e(h)$. The commutator formula applied modulo
$\rho$ gives $h_0$ with $r(h_0)$ a unit in $k_1$.
The formula over $D_1$ shows that the additive image
$r(L)$ is stable under multiplication by
$\lambda(g)+\lambda(g)^{-1}$ for every $g\in K$:
the same two conjugated commutators give this sum,
using only the cocycle identities. Choose $g$ with
$s(g)\ne0$ and $\chi(g)\ne1$. Indeed start with
$s(g)\ne0$ and if necessary multiply by an element
in $\ker\epsilon$. Write $t=\chi(g)$ and
\[
 \beta=\lambda(g)+\lambda(g)^{-1}
     =t+t^{-1}+\rho s(g)(t-t^{-1}),\qquad
 \gamma=\beta^p=(t+t^{-1})^p .
\]
The linear coefficient of $\beta$ is nonzero because
$t$ has infinite order. Also $\gamma\notin\mathbf F_p$,
since otherwise $t+t^{-1}$ would be algebraic over
$\mathbf F_p$ and hence so would $t$, forcing finite
order. Thus $r_0=r(h_0)$ and $r_1=\beta r_0$ form
a $k$-basis of $k_1$, and all four values
$r_0,r_1,\gamma r_0,\gamma r_1$ occur in $r(L)$ by
repeated multiplication by $\beta$.

Choose one pair for each of these values and let $W$
contain the four pairs and $V$, with no collisions.
For each pair write $\eta_i$ for its integral character
and $r_i$ for its value, indexing the last two by
$2,3$. The local sums are still $r_i$ in $k_1$.
Indeed at a new prime $\lambda(\phi)-1$ is invertible
in $k_1$ by its nonzero constant term. The three
cochains factor through $K/P_V$ by reducing the
triangular matrices modulo $\mathfrak m^j D_1$,
where the images are finite $p$-groups, and passing
to the limit. Thus the two local constants agree
within each pair, and the calculation with weights
$1,-1$ applies unchanged.

Write $J_i=J_W(\eta_i)$. We claim that for
$\alpha,\beta'\in D_1$ one has
\[
        \alpha J_0+\beta' J_i=0
              \quad\Longrightarrow\quad
        \alpha r_0+\beta' r_i=0 .
\]
In fact the matrix at $y_W$ has an invertible minor
of size one less than its size over $k_1$, and zero
determinant. Elimination reduces it over $k_1$ to an
identity block and a zero scalar. As in the lifting
condition, the premise makes the linear determinant term
zero for the deformation by an independent variable
$\delta$ of square zero in the specified combination
of directions. Hence every kernel vector lifts over
$k_1[\delta]/(\delta^2)$. To apply this to $b$, use
the symbol on $W$ with the additional local splitting
constants computed in $k_1$. They and the cochain
values lie in a finite $D$-module by adjoining the
finitely many constants to $D_1$. Enlarge this module
to its $D_1$-span, still finite over $D$. The
deformed point lands in $D_1[\delta]/(\delta^2)$,
which is also finite over $D$. The span of the
lifted coordinates over this ring is finite over
$D$, so the matrix-to-cochain calculation gives a
bounded lift with exactly the required splittings.
The reciprocity proof uses only the additive
$\mathbf F_p$-linear projections on a common finite
$D$-module. Such modules inside $k_1$ are separated
by the same denominator argument in the span over
$\operatorname{Frac}D$. This proves the claim.

If $J_0$ were not a unit in $k_1$, then $\rho J_0=0$,
contradicting the claim with $(\rho,0)$ because
$\rho r_0\ne0$. Taking $(-J_i,J_0)$ now gives
$J_i=(J_0/r_0)r_i$. Multiplication by this common
unit is a $k$-linear isomorphism, so $J_0,J_1$ form
a basis and $J_{i+2}=\gamma J_i$ for $i=0,1$.

Finally a smoothness relation at any fixed group
element gives a $k$-linear functional on $k_1$
with coefficients the two evaluated coefficients
of the relation. Its values on all four $J_i$
belong to the same line $x_W(C)\mathbf F_p$ by
the integral character evaluation term. If it is
nonzero on either basis vector, the quotient of
the value on its multiple by the value on that
vector gives $\gamma\in\mathbf F_p$, impossible.
Thus both coefficients vanish. This proves the
claimed smoothness on the field in question.
To use this argument above a cyclic step one must
still ensure the bounded stage and prime selection
hypotheses there and, when required, realize the
enlargement by primes of the lower field.

\paragraph{Removing the class group obstruction and projecting the pairs.}
Take the balanced bounded model of the two-pair conclusion
downstairs at $T$, including its class number hypothesis.
Let the cyclic step defined by $\psi$ be unramified off
$T$, with the local cyclotomic elements at $p$ specified
above. Use the bounded field and place comparisons for
the corresponding stage extension $k'_m/k_m$ and the
finite reciprocity comparisons at both fields. Write
$T'$ for the full inverse image of $T$. We do not assume
that the $T'_m$-class numbers upstairs are prime to $p$.
Fix finitely many ratio points downstairs, noncolliding
throughout $T$, with $D_T(\psi)\ne0$ at each of their
zeros of $Z_T$. We claim that a single enlargement
downstairs, taken in full upstairs, gives prime-to-$p$
level class numbers on both sides on a large set and
the preceding smoothness conclusion at every restricted
zero. All new primes can avoid the given finite
exceptional set and all ratio collisions.

First bound the dimension of the space $E_m$ of continuous
$\mathbf F_p$-characters of the absolute group of $k'_m$
unramified off $T'_m$. We use the full space to obtain
a stronger conclusion. After enlargement every upstairs
mod $p$ character unramified off the enlarged level
and trivial on the decomposition groups of its moving
primes with cyclotomically trivial absolute decomposition
group contained in $K'$ is a multiple of $s|_{K'}$.

By the
downstairs finite character tables there is a uniform
bound $d$ on the dimension of the mod $p$ characters
unramified off $T_m$. Work on the large set where this
bound holds and the step has degree $p$, cyclic and
unramified off $T_m$. These last conditions follow by
realizing $\psi$ in its finite coordinate, using a
preimage of a generator and the inertia comparison.

For a finite list in $E_m$ intersect its kernels and
take the core in the downstairs absolute group. There
are at most $p$ conjugates of the intersection, since
it is normal upstairs. Modulo the core the upstairs
group embeds in a product of elementary abelian groups,
and the whole quotient is a finite $p$-group. Each
inertia group off $T_m$ lies upstairs and is killed
by every conjugate list. The whole quotient thus has
at most $d$ generators by the elementary generation
argument for finite $p$-groups given below. Its index
$p$ subgroup has at most $2pd$ generators by rewriting
words with a transversal and the generators and their
inverses. As all listed characters factor through this
subgroup, $\dim E_m\le 2pd$.

Pass to a large set with constant dimension $e$ and
choose bases there. The basis characters give continuous
characters of $K'$ by the bounded quotient comparison:
the cores just used for whole bases have downstairs
index at most $p^{1+pe}$, so taking the further ambient
core gives an index of at most the factorial of a bounded index.
Over the fixed normal subgroup giving admissibility
of the stage fields, the new kernel cuts out a subgroup
of a product of conjugate $p$-groups after restriction
to the old core. Thus the quotient there is still a
$p$-group, and no new ramification places are needed.
Independence survives, since for each nonzero coefficient
vector a sequence of elements giving nonvanishing
gives an element in $K'$. Their span $E$ exhausts the
limit characters unramified off $T'$: realize any one
in a finite coordinate and use the inertia comparison
to obtain members of $E_m$ on a large set. Their basis
coefficients are constant on a large set, and equality
passes back by density. In particular $s|_{K'}$ belongs
to $E$. The kernel of restriction to
$N'=\ker(\epsilon|_{K'})$ is exactly its line, since
a character killing $N'$ factors continuously through
$1+q\mathbf Z_p$, topologically generated by the image
of the local element.

Start with $E$ and, while the remaining space is larger
than this line, choose a member outside the line and an
element of $N'$ where it does not vanish. This is an
open condition in $N'$. Within
it we can avoid the kernels of all the restricted
ratio characters. Each takes a nonidentity value on
$N'$ by taking the $p$th power of an old element at
$u$, and that value has infinite order since it belongs
to a pro-$p$ image in a field of characteristic $p$.
Thus each kernel has empty interior. The diagonal
Frobenius construction above, now for $K'$ with the
basis coordinate included, realizes these open
conditions at a new moving prime with absolute
decomposition group in $K'$ and trivial cyclotomic
action. Exclude all previously used rational primes
at each stage. Intersect the remaining subspace with
the kernel of evaluation at that Frobenius. Every evaluation
kills the cyclotomic line, so after $e-1$ choices the
intersection is exactly that line. If $e=1$
we may choose one such prime with only the avoidance
conditions to furnish an upstairs moving prime.

Adjoin the projections downstairs on the lower side
and all primes above them upstairs. Each projection
splits in the step since its relative decomposition
group is contained in $K'$. Every conjugate retains
noncollision because the characters come from $K$.
Any character as in
the stronger conclusion kills inertia at all new primes,
so belongs to the old $E$ and satisfies the selected conditions.
This proves the conclusion, which persists on adding
further primes of the same kind by the same inertia
argument. To check class numbers, append evaluation
at the old local element above $p$. This last row is
nonzero on the cyclotomic line, hence the augmented
matrix has rank $e$ on a large set by finite coordinate
comparison. At those stages a character unramified
everywhere and split at the enlarged level belongs to
$E_m$ and is killed by the entire matrix, hence is zero.
By finite class field reciprocity
this space is dual modulo $p$ to the enlarged level
class group, proving the asserted class number condition.
Downstairs enlargement only takes a quotient of the
old class group. Balance holds upstairs since the sum
of the local degrees over each old prime multiplies
by $p$, as does the global degree.

At these enlarged levels the symbol presentations are
therefore available. The Euler factors are nonzero at
every prescribed point, so the downstairs zeros and
their transversality to $\psi$ persist. The cyclic
comparison gives exactly the restricted zeros, each
of corank one with vanishing first cyclotomic derivative
and nonzero cyclotomic direction. Apply the four-pair
argument separately to each such point, avoiding all
the restricted collisions at both members of every
pair by the simultaneous avoidance argument. Choose
distinct rational primes across the constructions.
Take the union of the projections and again the full
inverse image. For each point this adds only noncolliding
primes to its own smoothness level, including the
other conjugates of its pairs. The change of level
formula for the two derivatives preserves smoothness
there, and the Euler comparison preserves the zero
pattern on both sides. In particular any unique
predecessor in each supplied column remains unique.
This argument does not construct the initial ratio
points or require a divided integral direction.

\paragraph{One order estimate for both fields.}
The preceding character condition is distinct from an
augmentation condition on the generator. For a level
$T$ write $R_T$ for the quotient of $\Lambda_T$ by
$p$ and the closed ideal generated by $[a]-1$ for
torsion elements $a$ of $A_T$. Write $I_T$ for the
augmentation ideal there and $z_T$ for the image of
$Z_T$. The condition in question is
\[
                    z_T\notin I_T^{|T|-1},
\]
where $|T|$ counts prime orbits. Here is a conditional
reduction for a single cyclic step, assuming the
presentations for the cyclic ideal comparison at $T,T'$.
It uses just one one-variable order bound.

Suppose the step character $\psi$ has an integral lift
$\alpha:K\to\mathbf Z_p$, and let $\beta$ be another
integral character, both continuous and unramified off
$T$. Partition $T$ into $a$ primes where $\psi$ is
nonzero on the decomposition group and $b$ where it
is zero. At each of the latter require $\alpha$ to
vanish identically on that group and $\bar\beta$ to be
nonzero there. Define
\[
 Y:R_T\longrightarrow\mathbf F_p[[X,U]],\qquad
 [g]\longmapsto (1+X)^{\alpha(g)}(1+XU)^{\beta(g)} .
\]
The powers are limits of integer powers since raising
either base to $p^j$ gives one modulo $X^{p^j}$.
Reduction modulo successive powers of $(X,U)$ thus
gives compatible finite continuous evaluations, which
kill torsion since integral characters do. Denote by
$Y_0$ the specialization $U=0$. Let $J_v$ be the closed
ideal generated by $[g]-1$ on the relative decomposition
group at $v$. Assume
\[
 \begin{gathered}
  c z_T\in\prod_{v\in T}J_v\quad\text{for some }c\in R_T
                      \text{ with }Y_0(c)\ne0,\\
  \operatorname{ord}_X Y(z_T)(X,X^{p-1})<a+pb-1 .
 \end{gathered}
\]
Here $\operatorname{ord}_X 0=\infty$. In the first
assumption just the product over the $b$ split primes
suffices. Under these assumptions the augmentation
condition holds at both $T$ and $T'$.

Indeed each split factor maps into $(XU)$, so
$U^b$ divides $Y(c)Y(z_T)$. Since reduction modulo
$U$ has domain as target and $Y_0(c)\ne0$, cancellation
one power at a time gives $U^b\mid Y(z_T)$. If
$z_T\in I_T^{a+b-1}$, then $X^{a+b-1}\mid Y(z_T)$
as well, since the group differences map into $(X)$.
Both divisibilities hold term by term, hence substitution
$U=X^{p-1}$ gives order at least
$a+b-1+(p-1)b=a+pb-1$, a contradiction. When $b=0$
the localized ideal hypothesis can be omitted.

For the upstairs comparison let $\gamma=\alpha+p\beta$.
The same substitution evaluates $[g]$ at
$(1+X)^{\gamma(g)}$ by Frobenius. Write $x$ for this
evaluation and $x'$ for the evaluation on $R_{T'}$
using $\gamma'=\gamma|_{K'}/p$. This is integral since
$\bar\gamma=\psi$, and unramified outside $T'$ by
restriction. Inclusion induces $\nu:R_{T'}\to R_T$
since it sends torsion to torsion. On group elements,
hence by continuity on the entire ring,
\[
                 x\nu(f)=x'(f)^p .
\]
The cyclic determinant identity gives
$(x'(z_{T'})^p)=(x(z_T)^p)$. In particular both
orders are finite and equal before taking $p$th
powers. A decomposition group has image of order
$p$ or one in the cyclic quotient according as its
prime is in the first or second part. Its index
counts the primes above it, giving $|T'|=a+pb$.
Thus $x'(z_{T'})$ has order less than $|T'|-1$,
which excludes membership in $I_{T'}^{|T'|-1}$.

The character $\bar\gamma'$ is nonzero locally at
every prime of $T'$. For a nonsplit prime take a
local $g$ with $\psi(g)\ne0$ and evaluate on $g^p$,
obtaining $\psi(g)$ modulo $p$. At a split prime
use $\gamma'=\beta$ locally. Conjugation gives the
same conditions at every prolongation. These local conditions
alone give no upper bound for the order of the
generator. We next remove the localized ideal
hypothesis from this argument in the bounded model.

\paragraph{Separating the split primes by integral characters.}
Assume the balanced bounded stage hypotheses with
prime-to-$p$ level class numbers at $T$ and the unit
and reciprocity comparisons used above. Assume also
that $\alpha$ is nonzero on $\ker\epsilon$. This
follows, for instance, if the nonzero $\psi$ kills
a local element generating the cyclotomic image:
if $\alpha$ factors through that image, so does
$\psi$, contradicting the element. We prove directly
that $U^b\mid Y(z_T)$, without assuming the localized
ideal containment or either augmentation condition.

First we can extend arbitrary continuous integral
local characters at $T$ to a global integral character
after adjoining a fixed finite set $B$ of lower moving
primes, with $\alpha$ nonzero on their Frobenius
elements. Here local characters are on the pro-$p$
multiplicative groups, identified by reciprocity.
Use the perfect mod $p$ pairing $A_T:X_T\times Y_T
\to\mathbf F_p$ from the one-prime construction,
where $X_T$ represents the stage $T$-units modulo
$p$th powers and $Y_T$ the elementary abelian class
quotient. Choose a basis of the dual of
$X_T/\langle x_0\rangle$, where $x_0$ is represented
by a generator of the stage $p$-power roots of unity.
For each basis functional its representing element of
$Y_T$ lifts to $\ker\epsilon$ by the cyclotomic
calculation above. We may take the lift to have
nonzero $\alpha$ value: multiply by a $p$th power
in $\ker\epsilon$ with nonzero $\alpha$ value if
necessary. This does not change its elementary class.
Realize each lift in the elementary coordinate and
at enough finite precision to retain nonvanishing
of $\alpha$, using the diagonal prime construction
with trivial absolute cyclotomic action and absolute
decomposition group in $K$. Use distinct new rational
places. These are the primes of $B$.

Fix $N=p^n$. On a large set the residue group at each
new prime has order divisible by $qN$, where $q$ is
the order of the stage $p$-power roots of unity.
Take on its local units a character to $\mathbf Z/N$
lifting the earlier residue character $r_m$ by choosing
a generator of the cyclic residue group and lifting
its value. This character kills the global $p$-power
roots since the subgroup of order $q$ consists of
$N$th powers there. It also kills prime-to-$p$ torsion.
On stage $T$-units the reductions of these characters
are the chosen basis by the residue pairing. Thus
their restrictions span all characters to $\mathbf Z/N$
of the stage $T$-units killing torsion. Indeed match
the reduction modulo $p$ first, subtract and divide
the difference by $p$ as a map to $\mathbf Z/p^{n-1}$.
It still kills torsion, so induction supplies the
remaining coefficients. This argument includes the
empty basis case.

The sum of the prescribed old local maps at precision
$N$ kills the stage torsion on a large set. For the
$p$-part this follows by taking the generator of order
$q$ in the compatible local tables: its limit is
torsion, killed by every integral character. Choose
coefficients on the new unit factors to cancel the
sum on all stage $T$-units. By the supported idèle
argument for two primes, unchanged for a finite list
since the ideal is still cancelled away from $T$,
the resulting functional descends to the enlarged
class quotient modulo $N$th powers. The finite tables
give a global character modulo $N$ with the prescribed
old restrictions. The sets of such solutions are
finite and nonempty for every $n$, and reduction
preserves the restrictions. Compactness as in the
two-prime argument gives the integral extension.

For every split prime $v$ take such an extension
$\beta_v$ of $\beta$ at $v$ and zero at the other
old primes, and put $\beta_*=\beta-\sum_v\beta_v$
on the enlarged group. It vanishes locally throughout
$T$. In the power series ring over $\mathbf F_p$
with variables $X,U_*$ and $U_v$ for the split primes
evaluate the enlarged group elements by
\[
 [g]\longmapsto (1+X)^{\alpha(g)}
        (1+XU_*)^{\beta_*(g)}
        \prod_{v\ {\rm split}}(1+XU_v)^{\beta_v(g)} .
\]
This factors through $R_{T\cup B}$ as before. Setting
$U_v=0$ makes the character trivial at $v$ but leaves
it globally nontrivial, as seen by setting all $U$'s
to zero and using $\bar\alpha\ne0$.

In this specialization the determinant vanishes.
Write $\chi$ for the specialized character.
Use the lower symbols with $\lambda=\chi$ if $v$
is lower, and the upper symbols with $\lambda=\chi^{-1}$
by the transpose comparison if $v$ is upper. On the
corresponding prolongations define a function by
$gz_v\mapsto\lambda(g)$ on the orbit of a representative
$z_v$ and zero elsewhere. It is well defined by local
triviality, equivariant and nonconstant even on that
orbit by global nontriviality. Its differences form
a symbol with continuous orbit functions: the based
cocycle is a coboundary and kills inertia off the
enlarged level. The symbol gives a
nonzero kernel vector over the specialized domain
by passing through its finite power series quotients.
Thus the determinant is zero there.

It follows term by term that the enlarged generator
is divisible after evaluation by $\prod_v U_v$.
Setting every $U_v$ and $U_*$ equal to $U$ recovers
the old evaluation through projection, since the
exponents sum to $\beta$. By the Euler relation the
result is $Y(z_T)$ times a unit and the new Euler
factors. At $U=0$ each such factor is nonzero because
$(1+X)^t\ne1$ for $0\ne t\in\mathbf Z_p$: its first
nonconstant term has degree $p^{v_p(t)}$ by Frobenius.
Their product times the unit therefore has $U$-order
zero in $\mathbf F_p[[X]][[U]]$. Since the coefficient
ring is a domain, the lowest nonzero coefficients
multiply without cancellation. Consequently
$U^b\mid Y(z_T)$, also trivially if the product
vanishes identically. The order argument still
requires the original lift with exact split zeros
and a complementary character. We now deduce
the strict order estimate from a condition on ordinary
mod $p$ characters.

\paragraph{The strict order bound from local rigidity.}
Keep the hypotheses of the preceding reduction and
the balanced lower and upper presentation. Write
$L,H$ for the lower and upper primes of $T$ respectively,
both nonempty. Put $\chi(g)=(1+X)^{\gamma(g)}$ over
$R=\mathbf F_p[[X]]$ with $\gamma=\alpha+p\beta$.
On the relative decomposition group $D_v$ set
\[
 (e_v,l_v)=
 \begin{cases}
 (1,\psi|_{D_v}) & \text{at a nonsplit prime},\\
 (p,\bar\beta|_{D_v}) & \text{at a split prime}.
 \end{cases}
 \qquad m=\sum_{v\in T}e_v=a+pb .
\]
Thus $\chi-1$ on $D_v$ is divisible by $X^{e_v}$
with coefficient $l_v$ in that degree, by Frobenius
and exact vanishing of $\alpha$ at the split primes.
Each $l_v$ is nonzero. Globally the coefficient of
$X$ is $\psi\ne0$.

Assume the following rigidity. Every continuous
additive $f:K\to\mathbf F_p$ unramified outside $T$
with
\[
 f|_{D_v}\in\mathbf F_p l_v\quad(v\in L),\qquad
 \operatorname{inv}_v(f|_{D_v}\smile l_v)=0\quad(v\in H)
\]
belongs to $\mathbf F_p\psi$. The invariants use the
coefficient roots and finite place comparisons above.
Then
\[
                 \operatorname{ord}_X x(z_T)\le m-2 .
\]

To prove this take $Q=R/(X^{m+1})$ with action by
$\chi$ and let $C$ consist of continuous cohomology
classes in degree one with these coefficients,
unramified off $T$ and locally zero at $L$.
For the inverse action form the cocycles
\[
       d=(\chi^{-1}-1)/X,\qquad
       d_v=(\chi^{-1}-1)/X^{e_v}\quad\text{on }D_v .
\]
Divide in $R$ before reducing to $Q$. The cocycle
law follows by cancellation in $R$, and continuity
follows since a fixed finite precision after division
requires only finitely many extra coefficients.
The global $d$ is unramified off $T$, and
$d|_{D_v}=X^{e_v-1}d_v$. For a representative $h$
of a class of $C$ put
\[
         b_v(h)=\operatorname{inv}_v(h|_{D_v}\smile d_v)
                         \in Q .
\]
Multiplication pairs the two actions into the trivial
module $Q$. Take invariants coefficientwise, so these
maps are $Q$-linear and depend only on the classes
since pairing with a coboundary gives a coboundary.
They vanish at $L$ and are killed by $X^{e_v}$ since
$X^{e_v}d_v$ is a coboundary. Global summation for
$h\smile d$, applied to each coefficient as above
\cite[VIII, Theorem~4.2, p.~241]{Mil}, gives
\[
                   \sum_{v\in H}X^{e_v-1}b_v(h)=0 .
\]
Indeed the actions and both cocycles jointly factor
through a finite quotient unramified off $T$, by
taking the kernel of the combined affine actions.
Thus the same finite transport and vanishing outside
$T$ apply.

The map $C\to\bigoplus_{v\in H}Q[X^{e_v}]$ given
by these invariants is injective, where brackets
denote annihilators. Otherwise its kernel contains
a nonzero class killed by $X$, by taking the last
nonzero multiple by a power of $X$. Represent it
by $h$, so $Xh=(\chi-1)y$ for some $y\in Q$.
At one lower prime $o$ write $h=(\chi-1)u$ locally.
Since some value of $\chi-1$ there is $X^{e_o}$
times a unit, $y-Xu$ lies in $X^{m+1-e_o}Q$,
hence $y=Xz$ for some $z$. Subtracting the
coboundary $(\chi-1)z$ gives a representative
annihilated pointwise by $X$, necessarily $X^m f$
for a continuous additive mod $p$ character $f$
unramified off $T$.

At a lower prime write $X^m f=(\chi-1)u_v$ locally.
Evaluation where $l_v$ is nonzero forces
$X^{e_v}u_v\in X^m Q$. Taking degree $m$ gives
$f|_{D_v}$ proportional to $l_v$. At an upper
prime the degree $m$ coefficient of $b_v$ is
$-\operatorname{inv}_v(f|_{D_v}\smile l_v)$
since $d_v$ reduces to $-l_v$ and the action
reduces to the identity. Rigidity gives $f=c\psi$.
But $X^m c\psi=(\chi-1)cX^{m-1}$ in $Q$, a
contradiction to the nonzero class.

Each annihilator has dimension $e_v$ over $\mathbf F_p$.
The weighted sum on their direct sum maps onto
$X^m Q$, since in any one upper component we may
take $X^{m+1-e_v}$. Consequently
$\dim C\le\sum_{v\in H}e_v-1$. Over each class the
lower splitting constants contribute dimension
$\sum_{v\in L}e_v-1$: local invariants are exactly
$Q[X^{e_v}]$, and the diagonal global invariants
$Q[X]$ act freely on the tuple. Hence the space of
normalized lower symbols has dimension at most $m-2$.

Finally diagonalize the evaluated square presentation
over $R$ by choosing an entry of least order, clearing
its row and column since it divides every entry, and
iterating on the remaining block. Count zero diagonal
entries as having infinite order. A diagonal entry
of order $j$ contributes $\min(j,m+1)$ to the kernel
dimension over $\mathbf F_p$ modulo $X^{m+1}$.
This kernel is the symbol space just counted. Thus no
entry is truncated and their orders sum to at most
$m-2$. The determinant represents $x(z_T)$ up to
a unit, proving the bound. This proves both
augmentation conclusions under the stated local
character hypotheses.

\paragraph{Forcing rigidity while preserving the cyclic step.}
Here are sufficient conditions for the character
construction. Begin at a balanced level $T$ as above
with the bounded stage, unit and reciprocity comparisons,
prime-to-$p$ level class numbers and nonzero step
character $\psi$ unramified off $T$. Assume these
comparisons for finite moving enlargements as well.
Suppose the restrictions of $\psi$ to the old local
pro-$p$ multiplicative groups lift individually to
integral characters. This holds for finitely generated
$\mathbf Z_p$-modules if the restrictions kill torsion,
by lifting on a basis of the free quotient. At one
prime over $p$ on each side assume a local element
killed by $\psi$ but not by $s$, the first cyclotomic
character. At these two places assume the local free
rank is at least two. At every other split prime
assume positive local free rank. We construct a finite
lower enlargement and characters $\alpha,\beta$ there
satisfying all the character conditions above. Here
split continues to mean that $\psi$ is locally zero.

At every nonsplit prime put $l_v=\psi|_{D_v}$.
At each split prime choose $l_v$ to be the nonzero
reduction of an integral local character. At a chosen split
place take it to kill the indicated element:
its image in the free quotient is primitive since
$s$ lifts to the integral cyclotomic logarithm
(the coordinate in $1+q\mathbf Z_p$ with generator
$1+q$). Complete this vector to a basis by eliminating
with a unit coordinate and use another coordinate.
Thus on each side some $l_v$ kills an element on
which $s$ is nonzero.

Let $P$ be the space of mod $p$ characters unramified
off the current level satisfying the lower line and
upper orthogonality conditions of the rigidity condition.
Let $P^*$ impose the orthogonal conditions, exchanging
the roles of the sides. Both contain $\psi$ by
alternation. They have equal dimension. Indeed at a
good stage identify the Tate dual with $\mathbf F_p$
using the chosen root. The local spaces have dimension
$2+d_v$, where $d_v$ is the local degree at $p$ and
zero elsewhere, by the local Euler characteristic
and duality used for \eqref{gwfin9}. The lower
condition has dimension one and the upper condition
$1+d_v$ by nondegeneracy. In \eqref{gwfin9} the ratio
is therefore $p^{\sum_{v\in H}d_v-[k_m:\mathbf Q]/2}=1$
by balance. The finite character and cup tables
transport both conditions and dimensions, including
after adding lower moving primes.

If $P$ is larger than $\mathbf F_p\psi$, take
$b\in P$ and $c\in P^*$ each outside this line.
Both are nonzero on $N=\ker\epsilon\cap\ker\psi$.
Indeed $\psi$ cannot kill $\ker\epsilon$, since it
would then be proportional to $s$, excluded by
the element. If $b$ killed $N$, its restriction
to $\ker\epsilon$ would be proportional to $\psi$
there, so that $b$ would be a combination of $\psi$
and $s$. Evaluation at the lower element eliminates
the $s$ coefficient. For $c$ use the upper element.
Choose $g\in N$ with both evaluations nonzero:
if separate elements do not already work, their
product does. Choose a new lower moving prime with
these Frobenius evaluations and $\psi$ value zero
by the diagonal construction in the finite character
coordinate. Its absolute decomposition group lies
in $K$ and acts trivially on the cyclotomic tower.

At this split prime prescribe the reduction of an
integral local character nonzero on inertia. Such a
character is supplied by the tame coordinates of the
pair construction: at precision $p^n$ take a primitive
character on residue units and zero on the rational
uniformizer. The residue orders are divisible by
$p^n$ on a large set for each $n$, and compactness
of the finite local tables gives compatible choices
with nonzero reduction. Every member of the new $P$
pairs trivially with $c$ at all old primes. Global
summation gives zero pairing at the new prime too.
There $c$ is nonzero unramified, and its orthogonal
line is its own span by alternation and local dimension
two. The prescribed ramified line intersects that
span trivially. Hence every new member vanishes
locally there, belongs to the old $P$, and cannot
equal $b$. This strictly lowers dimension while
retaining $\psi$. Iterating gives rigidity at a
level $W$ after at most $\dim P_{\rm initial}-1$
additions.

It remains to realize the local choices integrally
without introducing further split primes. Apply the
integral extension construction at $W$, now choosing
all auxiliary Frobenius classes to have nonzero
$\psi$ value. Indeed the annihilator of $x_0$ under
the unit pairing is precisely the image of
$\ker\epsilon$ in the elementary class quotient:
one inclusion follows from the cyclotomic pairing,
the other from the lifting calculation. The functional
$\psi$ is nonzero on this image. A basis with all
values nonzero is obtained by adding one basis vector
with nonzero value to each vector with zero value.
Thus the same residue construction works, using this
basis and no pre-existing global integral lift.

Prescribe for $\alpha$ the old integral lifts at
nonsplit primes and zero at every split prime of $W$.
Their reductions agree everywhere on $W$ with $\psi$.
At each precision the sum on stage $W$-units therefore
vanishes modulo $p$ by principal reciprocity for
$\psi$. The cancelling coefficients on the auxiliary
unit factors must all reduce to zero by independence
of the chosen basis. Consequently $\bar\alpha$ is
unramified at the auxiliary primes. Its difference
from $\psi$ is unramified everywhere and split on
$W$, hence zero by the level class number condition.
For $\beta$ extend the chosen integral characters
at the split primes and zero elsewhere on $W$ using
the same auxiliary set. At each auxiliary prime the
required line is now the unramified line spanned by
the nonzero local $\psi$. Every character satisfying the
new rigidity condition is therefore unramified there and
satisfies the condition at $W$. This proves rigidity and the
exact integral conditions simultaneously.

All selections may also avoid any fixed finite
exceptional set and the collisions of a finite list
of old field characters nontrivial on $\ker\epsilon$.
Their kernels have empty interior there as above,
and likewise on $N$ since it has finite index.
The prescribed finite evaluations are open conditions
on the respective groups. Thus whenever the cyclic
presentation hypotheses hold at the final levels,
the two augmentation conclusions follow there
without a separate rigidity assumption.

\paragraph{A common level for a transverse list.}
We spell out the local hypotheses and order of
construction for the cyclic step above. Retain the
bounded stage, place, unit and finite reciprocity
comparisons on both fields and their finite moving
enlargements, with the balanced partition and
prime-to-$p$ level class numbers initially downstairs.
Use odd $p$ and the algebraic Selmer generators.
Suppose $\psi$ is the nonzero step character,
unramified off the initial level, killing local
pro-$p$ torsion at $p$ and having at every prime
over $p$ a local element in its kernel with $s\ne0$.
Assume all its ramification away from $p$ is at
moving primes with cyclotomically trivial relative
decomposition group. Include a lower moving prime
$u$ with absolute decomposition group contained in
$K$ and cyclotomically trivial, where $\psi$ is
nonzero. These conditions apply to the one-prime
step with the stated old local restrictions even
after adding the two-pair correction: the correction
vanishes on the entire old level, including $u$,
and adds ramification only at the chosen moving
primes. Use the corrected character to define $K'$
in that case.

For the local calculation write $J_v$ for the local
pro-$p$ multiplicative group, no longer an ideal.
At a prime over $p$ the stage local degree $d$ and
the order $p^r$ of the local $p$-power roots are
constant on a large set by bounded degree. For a
stage completion $F$ the pro-$p$ completion of
$F^\times$ is a valuation copy of $\mathbf Z_p$
times the principal units, since the residue units
have order prime to $p$. On
$\mathfrak p_F^j$ with $j>v_F(p)/(p-1)$ the
exponential and logarithm identify this additive
lattice with $1+\mathfrak p_F^j$. Indeed for $n>1$
both $v_p(n!)=\sum_{i\ge1}\lfloor n/p^i\rfloor$
and $v_p(n)$ are at most $(n-1)/(p-1)$, the former
by writing $n$ in base $p$. Hence the nonlinear
terms have strictly greater valuation than the
argument and tend to zero.

The formal inverse and
addition identities hold by convergent substitution
on this lattice. It has rank $d$ over $\mathbf Z_p$
and finite index in the principal units under this
identification. The latter are pro-$p$ by the unit
filtration, so are finitely generated of rank $d$,
with torsion precisely the indicated roots. Thus
\[
                J_v\simeq\mathbf Z_p^{d+1}
                              \oplus\mathbf Z/p^r .
\]
Indeed choose stage decompositions once and reduce
them at every precision. At each precision the finite
tables transfer the isomorphisms and their reduction
maps, so passage to the limit gives the displayed
description. In particular both chosen places have
free rank at least two and the torsion condition
gives the needed integral lifts.

Away from $p$ the principal units contribute nothing
by the unit filtration. Besides valuation there is
the cyclic residue factor of order the $p$-part of
the residue cardinality minus one, meaning
$p^{v_p(|\kappa_v|-1)}$ at each stage. Its limiting
pro-$p$ group is finite cyclic if the exponents are
bounded on a large set and $\mathbf Z_p$ otherwise,
by choosing stage generators and comparing all fixed
precisions. The latter case holds whenever the
relative decomposition group acts trivially on the
cyclotomic tower: at every fixed precision the stage
residue Frobenius fixes those roots on a large set.
Thus a ramified restriction in the step lifts on a
free module, and an unramified restriction always
lifts on valuation alone. Every split prime has at
least the valuation direction. This verifies the
local hypotheses also after further enlargements,
where $\psi$ is unramified at the added primes.

Now supply a finite triangular list of characteristic-$p$
field points, noncolliding at the initial level.
Assume each column after the first has precisely
one earlier zero, and at every zero the cyclotomic
derivative vanishes, the smoothness implication holds
and the derivative along $\psi$ is nonzero. There is
a single enlarged level downstairs, taken in full
upstairs, with the following properties.
\begin{enumerate}
\item The zero entries and their unique predecessors
are unchanged on both fields. At those entries both
fields have vanishing cyclotomic derivative and
smoothness. Transversality to $\psi$ persists downstairs.
\item On both fields the mod $p$ characters unramified
off the level and vanishing on the decomposition
groups of all the moving primes in the level with
cyclotomically trivial relative decomposition group are multiples of the
first cyclotomic character.
\item On both fields the generator modulo $p$ and
torsion differences lies outside the augmentation
power with exponent the number of level primes
minus one.
\end{enumerate}

Indeed first apply the projected smoothness construction,
including the auxiliary primes for the upstairs class
group. The character condition upstairs also gives the
one downstairs. Restrict a downstairs character satisfying
the condition to $K'$. For this first step
use only the upstairs auxiliary primes with absolute decomposition
group contained in $K'$ and cyclotomically trivial,
as proved in the projected construction. Each of
these projects to a selected downstairs prime. Subtract the resulting
multiple of $s$ downstairs, using preservation of the
cyclotomic image at the elements. The difference
vanishes on $K'$ and hence is a multiple of $\psi$.
It vanishes at $u$ where $\psi$ does not, proving
the assertion. The upstairs conclusion for the relative condition
follows already from the absolute condition since the
relative condition imposes at least those vanishings.

Next apply the rigidity construction downstairs,
avoiding collisions for the entire list. At every
new prime the absolute decomposition group lies
in $K$ and is cyclotomically trivial. At each
prime above it the relative decomposition group
is therefore cyclotomically trivial even if the
prime is nonsplit. Thus on both fields a character
satisfying the relative condition kills all newly allowed
inertias and satisfies the old condition. This explains
the relative formulation: containment of the full
absolute decomposition group in $K'$ would fail
at the nonsplit auxiliary primes. Class numbers
remain prime to $p$ by quotient and balance is
unchanged. The simultaneous augmentation argument
now applies at the final levels.

Finally all new upper-field primes avoid collisions
by taking $p$th powers of downstairs elements and
conjugating. Projection of levels commutes with
restriction of characters since both maps agree
on group elements. The Euler and mixed derivative
formulas thus preserve the asserted properties at
every zero and the Euler factors preserve every
nonzero entry. This proves the three claims. It
does not supply the initial list, nor does it
require that its predecessors be consecutive.

\paragraph{Collision, common local separation and minimal primes.}
In the common-level result it suffices to assume
noncollision at the zero entries. Indeed at any
characteristic-$p$ field point with nontrivial
character, triviality on one decomposition group
gives a nonzero symbol by the orbit function used
in the split divisibility proof. Use its values in
the compact image of the point, with the inverse
character on the upper side. The orbit function is
nonconstant since the character is nontrivial, and
the determinant must vanish. For the globally trivial
character the lower side has at least two orbits:
it contains $u$ and an element over $p$. The indicator
of one of these orbits is invariant and has nonzero
differences. Its based cocycle is zero, and again
the determinant vanishes. Thus a nonzero entry
automatically avoids all collisions. This argument
also applies if the list consists of prime ideals,
by evaluating in the fraction field of each quotient.

When the entries come from ratios of a single tuple
of characters, at each level prime one local element
separates \emph{all} members of the tuple. Indeed each
pairwise equality cuts out the kernel of a continuous
ratio in the compact quotient domain. The image is
infinite if nontrivial: it is pro-$p$, and the only
element of $p$-power order in a field of characteristic
$p$ is one. Each kernel is therefore closed with
empty interior in the decomposition group. The
intersection of the finitely many open dense
complements is dense and nonempty. The same proof
applies to the restricted tuple upstairs.

We record precisely what can be obtained by moving
to a smaller prime. Let $B$ be a commutative ring
with maps $r_{ij}:\Lambda_T\to B$ for $i<j$, and
let $E$ be a fixed ideal containing $p$. For example
one may take the completed group ring of a product
of local multiplicative groups, with $E$ generated
by $p$ and the differences imposing triviality on
the global units in each coordinate. Given a
continuous section of the reciprocity quotient, the
ratio maps use this section in coordinate $i$ and
its inverse in coordinate $j$. Modulo $E$ these maps
are independent of the section when $E$ is closed:
two sections differ on each element by a unit-kernel
element, and the group elements span a dense
submodule. Here the unit kernel means the closed
subgroup generated by the images of the level units.

Suppose a prime $\mathfrak q\supset E$ supplies the
list by $r_{ij}^{-1}\mathfrak q$, with unique earlier
zero $i(j)$ in each column, noncollision, vanishing
first cyclotomic derivative and smoothness at these
zeros. Form the ideal
\[
 J=E+\sum_{j>0}
 \big(r_{i(j),j}(Z_T),\,r_{i(j),j}(\partial_s Z_T)\big),
\]
using any lifts modulo $p$. Then every prime
$J\subseteq\mathfrak r\subseteq\mathfrak q$ supplies
the same pattern with all these properties. The
chosen vanishings follow from $J$. Every nonvanishing
element at $\mathfrak q$ survives at $\mathfrak r$,
including transversality to a specified direction
if it was present.

For smoothness fix a chosen pair and $g\in K$.
Over the fraction field of the corresponding
ratio quotient consider three columns indexed by
integral directions $\eta$,
\[
  \partial_{\bar\eta} Z_T,\qquad
  \partial_s\partial_{\bar\eta}Z_T,\qquad
  \bar\eta(g).
\]
The implication on coefficients is unchanged on
passing to this field by clearing three denominators.
It says precisely that the first two columns are
independent modulo the span of the last. The last
column is either zero at both primes or nonzero at
both, since its entries are in $\mathbf F_p$. Hence
the required rank is two or three respectively.
At $\mathfrak q$ it is detected by a nonzero minor
on finitely many rows: the row span in a space of
dimension at most three has a basis selected from
the rows. Its determinant remains nonzero at
$\mathfrak r$ by taking the preimages under the
same ratio map. This works separately for every
$g$, with no uniform choice of minor required.

There exists a prime minimal over $J$ inside
$\mathfrak q$. Indeed a descending chain of such
containing primes has prime intersection, since if
two factors each fail membership somewhere, both
fail in the smaller of the two chosen primes.
The minimal element principle applied in reverse
inclusion gives the assertion. This prime is also
minimal among primes containing $E$ with the stated
list properties: any smaller such prime must have
the same predecessors by uniqueness at $\mathfrak q$,
so contains $J$. Consecutive vanishing, if supplied,
therefore persists. Nonvanishing of reverse ratios,
if supplied via additional maps, also persists by
inclusion. Neither is needed for this minimization.
It constructs no starting prime and gives no
simultaneous choice of auxiliary data for infinitely
many layers.

\paragraph{Transversality at minimal primes for a fixed direction.}
There is a way to obtain transversality without
altering the step character. Work under the bounded
balanced hypotheses of the four-pair argument.
Let $s$ and the given $\psi$ be linearly independent
mod $p$ characters unramified off the level. This
holds in the common-level setup by the local element
and $\psi\ne0$. Start with a tuple of characters
giving the preceding unique predecessors and smooth
zeros with vanishing $s$ derivative, without requiring
transversality. Use the completed group ring over
$\mathbf F_p$ of $A_V^{n+1}$ for the tuple, indexed
from $0$ to $n$, and the ratio maps induced by
$a\mapsto a_i a_j^{-1}$, writing $a_i$ for insertion
in coordinate $i$. Thus the tuple is given by a prime
of this ring. We prove that after a finite noncolliding
lower enlargement every minimal prime of the indicated
equations below the projected tuple is transverse to
$\psi$. We treat tuples on the global abelian quotient,
so no choice of a reciprocity section is needed.

At a zero point $x$ the specialized matrix has corank
one. Indeed smoothness with the last two coefficients
zero forces some integral direction to have nonzero
first derivative, and a matrix of corank at least
two has zero adjugate. Consider a zero where also
$x\partial_\psi Z_V=0$. For this point we claim that
after three pairs the three rows
\[
  x_W\partial_{\bar\eta} Z_W,\qquad
  x_W\partial_s\partial_{\bar\eta} Z_W,\qquad
  x_W\partial_\psi\partial_{\bar\eta} Z_W
\]
indexed by integral directions $\eta$ have rank three.
Here $x_W$ denotes projection to the old point.
As before one may exclude all the other ratio
collisions, since every ratio is nontrivial on
$\ker\epsilon$ by the old moving prime.

For the claim replace the dual numbers of the
four-pair proof by
\[
 D_2=D[\rho,\tau]/(\rho,\tau)^2,\qquad
 k_2=k[\rho,\tau]/(\rho,\tau)^2,
 \qquad y=x+\rho x\partial_s+\tau x\partial_\psi .
\]
This is a ring map by the two derivation laws and
kills $Z_V$. Its character is
$\lambda(g)=\chi(g)(1+\rho s(g)+\tau\psi(g))$.
The adjugate columns and the primitive used there
exist over $D_2$: the two adjugate identities still
have zero determinant and nonzero residual columns,
and each quotient by $\mathfrak m^jD_2$ is finite
of characteristic $p$ with pro-$p$ diagonal image.
Thus the same finite primitive construction and
compactness apply. The commutator identity again
gives an additive image containing a unit $r_0$ of
$k_2$ and stable under
$\lambda(g)+\lambda(g)^{-1}$. Choose $g_1,g_2$
whose $(s,\psi)$ values are the two coordinate
vectors and with $t_i=\chi(g_i)\ne1$. The first
requirement follows by independence. For the second
multiply if needed by a $p$th power of an element
with nonidentity character value. The latter has
infinite order. With $\rho_1=\rho,\rho_2=\tau$
put
\[
 r_i=\big(t_i+t_i^{-1}+\rho_i(t_i-t_i^{-1})\big)r_0
                    \quad (i=1,2).
\]
These three values form a basis over $k$ since
$t_i^2\ne1$.

Choose one pair per value, with integral directions
$\eta_i$, and write $J_i=y_W\partial_{\bar\eta_i}Z_W$.
The lifting condition gives
\[
       aJ_0+bJ_i=0\ \Longrightarrow\ ar_0+br_i=0
                   \qquad(a,b\in D_2).
\]
To check the coefficient change, the local denominators
are units in $k_2$ by their constant terms and the
finite triangular representations still factor through
the same pro-$p$ quotient. The paired local sums are
therefore $r_i$. A unit residual minor eliminates
the specialized presentation to an identity block
and a zero scalar over $k_2$. Vanishing of the
linear determinant term again lifts the kernel over
$k_2[\delta]/(\delta^2)$ by solving the identity
block, since the last scalar has both coefficients
zero.

The boundedness and reciprocity argument applies
to the $D_2$-span of the finitely many lifted coordinates
and local constants: it is finite over $D$, and
denominators can be cleared in each of the three
coordinates. No freeness of an ideal of $k_2$ is
used. If $J_0$ is a nonunit, $\rho J_0=0$ whereas
$\rho r_0\ne0$. Hence $J_0$ is a unit, and the
implication with $(-J_i,J_0)$ makes the $J_i$ a common
unit multiple of the $r_i$. This proves the rank claim.
Taking the union over the finitely many zeros preserves
rank: differentiating the Euler relation adds multiples
of the first row to the other two and scales all three
by the same nonzero factor, because both old derivatives
vanish. Zeros already transverse remain so.

Here is the algebraic argument passing from this
rank to all minimal primes. At the common level $W$
put $B=\mathbf F_p[[A_W^{n+1}]]$, let $\mathfrak q$
be the projected tuple prime and let $J$ be generated
by the two equations at each predecessor as above,
now with $E=0$. The predecessor edges form a tree:
successive predecessors strictly decrease to zero.
In place of the original coordinates take the root
and the signed differences of coordinates along the
edges. More precisely the root insertion and the
maps $a\mapsto a_i a_j^{-1}$ for the predecessor
edges together give a continuous isomorphism from
the product to itself, since one recovers the factor
at each leaf from its component by inversion and then
removes that leaf. Thus each pair of equations belongs
to a separate group factor.

Fix a formerly nontransverse edge. Write $F,G,H$
for the images on this factor of $Z_W,\partial_s Z_W,
\partial_\psi Z_W$, respectively. Take the three
directions giving the nonzero minor. Introduce formal
variables $t_0,t_1,t_2$ and on this factor substitute
\[
              [a]\longmapsto [a]\prod_{i=0}^2
                            (1+t_i)^{\eta_i(a)} ,
\]
leaving all other factors unchanged. This defines a
map to $B[[t_0,t_1,t_2]]$ by reduction at every
finite group quotient and every finite total degree:
the exponents then need only bounded $p$-adic precision.
Its constant map is the identity and its linear maps
are the three character derivations. The Jacobian
of the images of $(F,G,H)$ at zero is invertible
over $B_{\mathfrak q}$ by the rank claim, since
the coefficient derivations commute.

Choose $t_i\in zB_{\mathfrak q}[[z]]$ so that the
three substituted series are exactly $F,G,H+z$.
Indeed after solving through degree $j-1$, the
degree $j$ corrections enter by the same invertible
Jacobian, giving a solution successively for $j\ge1$.
Elements outside $\mathfrak q$ have invertible
constant term after localization, so this substitution
extends to $B_{\mathfrak q}$. It fixes all generators
of $J$ and gives a map $C\to C[[z]]$ with identity
constant term for $C=B_{\mathfrak q}/JB_{\mathfrak q}$.
For a minimal prime $P$ of $C$, compose with reduction
to $(C/P)[[z]]$. The kernel is prime and contained
in $P$ by the constant term, hence equals $P$.
It cannot contain $H$ because the image has linear
coefficient one. This proves transversality for
this edge at every such prime and hence, repeating
the argument separately, for all edges. Localization
accounts for precisely the minimal primes over $J$
contained in $\mathfrak q$. The preceding minor
argument retains smoothness and the zero pattern.
This proof requires an initial tuple of smooth zeros,
but imposes no prior transversality on it.

\paragraph{An adjacent representation and the cyclotomic derivative.}
We give a sufficient condition for the initial
cyclotomic vanishing using one auxiliary pair.
Work in the bounded balanced setting of the pair
construction at $V$, with the old moving prime,
the maximal global root order $q$, and every
non-$p$ prime in $V$ moving with cyclotomically
trivial relative decomposition group. Take a
noncolliding characteristic-$p$ field point $x$
with character $\chi$ and specialized matrix of
corank one. Assume that we have a representation
unramified off $V$ of the form
\[
 R(g)=\begin{pmatrix}
  1&-\chi(g)c(g)&E(g)\\
  0&\chi(g)&b(g)\\
  0&0&1
 \end{pmatrix}
\]
over the fraction field of $D=x(\Lambda_V)$, with
bounded continuous entries in the sense of the
cochain lifting condition. Assume $b,c$ are not
coboundaries for $\chi,\chi^{-1}$ respectively.
At a lower place require $b=(\chi-1)t$ locally,
at an upper place $c=(\chi^{-1}-1)t$, with a
possibly different scalar $t$ at each place.
At every place over $p$ impose the following
additional flag condition. In a local upper
unitriangular conjugate killing the $(2,3)$ entry
on the lower side or the $(1,2)$ entry on the
upper side, the $(1,3)$ entry vanishes on elements
with torsion image in the local abelian pro-$p$
quotient. Then
\[
                  x(Z_V)=x(\partial_s Z_V)=0 .
\]
The first equality follows from corank. The second
uses the flag condition, which is extra information
beyond the two local splitting laws.

For the normalization, if the consecutive diagonal
characters are $\alpha,\delta$, write $\chi=\alpha/\delta$
and let $B,C$ denote the two opposite adjacent entries
with multiplication laws
\[
 B(gh)=\alpha(g)B(h)+B(g)\delta(h),\qquad
 C(gh)=\delta(g)C(h)+C(g)\alpha(h).
\]
If the corner coordinate $A$ normalized by the
diagonal minor $M=\delta P$ satisfies
\[
 A(gh)=M(g)A(h)+A(g)M(h)+C(g)B(h)P(g)P(h)
\]
with $P$ the product of the subsequent diagonal
characters, then $b=B/\delta$, $c=-C/\alpha$,
$E=A/M$ give exactly the displayed representation.
Indeed division of the last identity by $M(gh)$
gives the cross term $-\chi(g)c(g)b(h)$, and the
two others give the cocycle laws. We only need
these three identities on the adjacent entries.

Set $e=-E-bc$ with pointwise multiplication. Expanding
the three identities gives
$e(gh)=e(g)+e(h)-b(g)\chi(g)^{-1}c(h)$, the order
of the primitive used in the commutator calculation.
Define the following local functions:
\[
 \theta_v=
 \begin{cases}
 e-tc=-E-t\chi c &\text{on the lower side},\\
 e+t\chi^{-1}b=-E+tb &\text{on the upper side}.
 \end{cases}
\]
They are additive. More explicitly, conjugation
$R\mapsto U R U^{-1}$ with upper unitriangular
$U$ having entries $a,d$ in positions $(1,2),(2,3)$
changes the corner to
$E+ab+d\chi c-ad(\chi-1)$.
Killing the lower indicated entry requires $d=t$,
and killing the upper one requires $a=-t$.
In either case the corner is $-\theta_v$ independently
of the unused parameter. Its additivity follows also
from the missing cross term. These functions factor
through the local abelian pro-$p$ quotient by reducing
their bounded values to finite additive groups.

Choose compatible roots so that a $p$th root of the
global primitive $q$th root is a primitive $pq$th
root whose $q$th power is the chosen coefficient
root. Its radical character is exactly $s$, since
the ratio exponent is $(\epsilon(g)-1)/q$ modulo
$p$. Thus the local pairing of $s$ with $\theta_v$
vanishes everywhere on $V$. At $p$ it evaluates,
up to the fixed reciprocity sign, on the local image
of the primitive $q$th root, which is torsion. At
the other places $s$ itself is locally zero. This
calculation applies coefficientwise by finite
transport of the Kummer pairing.

By the commutator calculation choose $h$ with
$-e(h)\ne0$ and adjoin one noncolliding pair for
$h$, obtaining $W$ with integral pair character
reducing to $a_0$. At each new prime use the lower
splitting. The local sum for $a_0$ is $-e(h)$ and
that for $s$ remains zero since the new decomposition
groups act trivially on the cyclotomic tower.
Write $D_W(f)=x_W\partial_f Z_W$ for the projected
point. We claim
\[
 A_1 D_W(s)+A_2 D_W(a_0)=0
                  \quad\Longrightarrow\quad A_2 e(h)=0
                          \qquad(A_1,A_2\in D).
\]
Indeed for $\xi=A_1s+A_2a_0$ the zero linear
determinant term at corank one lifts the lower
symbol over the dual numbers, giving the bounded
$b'$ of the lifting condition. The only change in that
condition is that $\xi$ may now be nonzero at old
places.

On the lower side its cocycle
$\xi(g)e(h')-b'(g)\chi(g)^{-1}c(h')$ represents
$\xi\smile\theta_v$ as before. On the upper side
use the exact identity
\[
 \mathrm d(\chi^{-1}b')(g,h')
 =\chi(g)^{-1}b'(g)(1-\chi(h')^{-1})
       -\xi(g)\chi(h')^{-1}b(h').
\]
Thus the same cocycle is
$\xi\smile\theta_v+\mathrm d(t\chi^{-1}b')$
there. The old terms vanish by the torsion calculation
and local vanishing of $a_0$. Applying global summation
to the separating finite projections as in the lifting
condition gives the claim. Taking
$(A_1,A_2)=(D_W(a_0),-D_W(s))$ gives $D_W(s)=0$.
The old zero and nonzero Euler factors imply
$x\partial_s Z_V=0$. This argument uses only the
forward lifting condition and requires no nonzero
derivative at the original point.

Consequently a tuple with local noncollision, these
adjacent representations and corank one on each
consecutive ratio, and nonsingular presentations
on all other forward ratios, yields a smooth list
after the four-pair construction at each consecutive
ratio. Take the union avoiding every collision as
before. The determinant conditions give precisely the
consecutive zeros and the mixed derivative formula
preserves the smoothness already obtained. This
reduces the starting-list problem to producing
such a tuple with the stated representation and
rank conditions.

\paragraph{Local flags and the sum of the forward coranks.}
We make the representation criterion more explicit.
Work over a complete Noetherian local domain $D_0$
of characteristic $p$ with finite residue field.
Take continuous diagonal characters $\alpha_0,\dots,
\alpha_n$ into $1+\mathfrak m_{D_0}$ unramified off
$V$, and require local noncollision of the forward
ratios. For each adjacent pair assume continuous
$D_0$-valued entries $B,C,A$ with the multiplication
laws just displayed, zero on inertia off $V$.
These are the adjacent entries of the triangular
multiplication in which the $(i,j)$ entry of a
product sums only over indices between $i$ and $j$,
including both endpoints. Indeed for adjacent indices
only the endpoints occur, and for equal indices only
the diagonal term occurs. The additional corner law
for $A$ is part of the data. All subsequent diagonal
products $P$ and the minors $\delta P$ are units.

At each prime over $p$ take a change of basis with
diagonal one and zero corner, applied by inverse
conjugation $g\mapsto k_v^{-1}gk_v$ in these laws.
For a fixed adjacent pair require the following:
\begin{itemize}
\item At a lower prime the two entries of $k_v$ are
$(B,C)=(k,0)$ and the conjugated $B$ vanishes locally.
At an upper prime they are $(0,k)$ and the conjugated
$C$ vanishes locally.
\item The conjugated corner vanishes on the preimage
of local abelian pro-$p$ torsion.
\item On each side the parameters $k$ at two primes
over $p$ reduce respectively to zero and one.
\end{itemize}
The last requirement follows, for example, if on each
side a distinguished subset has total local degree
$h$ out of $d>0$ with $12d\le25h$ and $2h\le d$,
and the intertwining matrix prescribes residue zero inside this
subset and one outside. Indeed $0<h<d$ and every
local degree is positive. The torsion requirement
is an equation on the local flag, not a consequence
of the residue conditions.

The normalization into three by three matrices
respects multiplication, as computed above. The
normalized matrix of $k_v$ is $1+k e_{23}$ on the
lower side and $1+k e_{12}$ on the upper side,
where $e_{ij}$ are matrix units. Thus inverse
conjugation uses $d=-k$ or $a=-k$, respectively,
in the corner calculation. It gives
\[
 b=(\chi-1)(-k)\quad\text{at lower primes},\qquad
 c=(\chi^{-1}-1)k\quad\text{at upper primes}
\]
over $p$, and the normalized conjugated corner
vanishes on torsion since its denominator is a
unit. Each splitting constant is unique over the
fraction field by noncollision. On each side two
constants differ by a unit, so neither cocycle can
be a global coboundary.

At any remaining prime both cocycles split locally.
Here is a verification using the moving prime
hypothesis. Every finite $p$-group quotient of
the relative decomposition group obtained from
a finite coordinate is abelian. Indeed the same
finite group occurs as a quotient of stage local
Galois groups on a large set, by the decomposition
image comparison. For a finite Galois extension
realizing such a quotient, with residue characteristic
different from $p$, inertia injects into the
multiplicative residue group upstairs by
$\sigma\mapsto\overline{\sigma(\pi)/\pi}$ for a
uniformizer $\pi$. This map is independent of the
uniformizer because inertia fixes residues. To see
injectivity, the kernel fixes the residue field
and acts trivially on every successive quotient
of powers of the maximal ideal.

On the finite
additive group of integers modulo $\pi^r$ it thus
acts by automorphisms $1+N$ with $N$ raising the
filtration. These have residue-characteristic power
order by the binomial expansion, since $N^r=0$
and the additive group is killed by a power of the
residue characteristic. A $p$-element in the kernel
therefore acts trivially for every $r$ and is the
identity. Conjugation by arithmetic Frobenius acts
on the displayed residues by the residue cardinality
power. This exponent is one modulo the order of
the finite $p$-group on a large set by triviality
of the relative cyclotomic action. Inertia is
therefore central, and the quotient by it is cyclic,
proving the assertion.

The normalized representation modulo every power of
$\mathfrak m_{D_0}$ has finite $p$-group image: its
reduction is upper unitriangular and the successive
congruence kernels embed in additive matrix groups.
Continuity puts each reduction in a finite coordinate.
It follows by separation that the local matrices
commute. Comparing the two orders of multiplication
with one local element where $\chi\ne1$ gives the
two splitting laws over $\operatorname{Frac}D_0$.

We justify the use of this coefficient field even
when $D=x(\Lambda_V)$ is smaller than $D_0$.
Evaluate the finite symbol rows over $D_0$ by
the continuous ratio map. The earlier passage to
finite modules applies using $D_0/\mathfrak m_{D_0}^j$
throughout. Any finite set of splitting constants
in $\operatorname{Frac}D_0$ lies in a common
denominator multiple of $D_0$, and clearing this
denominator identifies the resulting lattice with
$D_0$. Thus the normalized symbols are represented
over the larger fraction field. Conversely every
kernel vector there can be cleared into $D_0$,
represented by the finite rows and divided back.
In particular the lifting condition above works over
$D_0$ itself: the entries, their products and the
finitely many additional splitting and lift constants
are bounded after a common denominator, and the
finite additive projections separate them. For the
auxiliary pair the matrices still factor through
the required pro-$p$ quotient by the reduction
argument just given. The determinant and derivative
values are unchanged under the injection from $D$.
This avoids assuming that $D_0$ is finite over $D$.

Finally let $r_{ij}$ be the corank of the evaluated
lower presentation for $\alpha_i/\alpha_j$ over
$\operatorname{Frac}D_0$. Equivalently this is the
dimension of the space of bounded lower cocycles
with their splitting constants modulo simultaneous
coboundaries, by the symbol description just checked.
In counting unnormalized pairs the coboundaries
contribute exactly one dimension by noncollision.
Ranks are unchanged under field extension, since rank is
detected by nonvanishing minors. Each adjacent $b$ gives a nonzero class,
so $r_{i,i+1}\ge1$. Consequently the single bound
\[
                    \sum_{0\le i<j\le n}r_{ij}\le n
\]
forces equality for every adjacent pair and zero
corank for every other forward pair. With this
bound the preceding criterion supplies the initial
smooth list after enlargement. The argument proves
the lower bound $n$ from the flags. Existence of
a point satisfying the matching upper bound and
local separation remains an additional requirement.

\paragraph{Detecting one excess class by a minor.}
For existence at a generic point it suffices to
decrease the sum whenever it exceeds $n$. We give
a conditional reduction to a first-order deformation
of the \emph{whole} tuple. In particular we distinguish
the deformation of an individual ratio, which the
pair argument supplies, from this additional condition.

Take the preceding noncolliding flagged data. If
the sum exceeds $n$, some pair $i<j$ has corank
$r>\mathbf 1_{j=i+1}$. Write $\chi=\alpha_i/\alpha_j$.
Choose a lower class $b$ outside the span of the
adjacent class if the pair is consecutive, or any
nonzero lower class otherwise. Choose an upper class
$c$ for $\chi^{-1}$ with the same exclusion for the
opposite entry. This is possible because the transpose
presentation has the same corank. Local noncollision
makes splitting constants unique, so independence
modulo coboundaries is also independence of the
underlying cocycles modulo the span of coboundaries
and any excluded entry.

Clear denominators in each class over $D_0$. The
primitive construction preceding the four-pair
argument applies without a corank restriction: the
two cocycles split on complementary sides, so their
cup is locally exact. At each finite precision the
scalar obstruction vanishes by the same local to
global injectivity, and the finite solution sets
give a compatible primitive by compactness. Thus we
may use the commutator calculation with $b,c$ and
this primitive $e$. Choose $h$ with $e(h)\ne0$.
Adjoin one pair for $h$, avoiding all ratio collisions,
and call the new level $W$. The integral pair
direction reduced modulo $p$ will be denoted by $a$.
At the projected tuple every old corank persists by
the lower block presentation with invertible new
diagonal factors over the fraction field.

Consider the deformation of this one ratio to
$\chi(1+\delta a)$ with $\delta^2=0$. Let $M$ be
its evaluated square matrix at $\delta=0$ and
$M+\delta N$ the deformed matrix. Then
\[
             \ker M\xrightarrow{\ N\ }\operatorname{coker}M
\]
is nonzero over $\operatorname{Frac}D_0$. Indeed if
the vector of $b$ were sent to zero, solving
$M b_1=-N b_0$ for its coordinate vector $b_0$
would lift the lower symbol. Here one uses the
additional splitting constants at the pair, obtained
by dividing the Frobenius values by $\chi(\phi)-1$.
All coordinates are bounded after clearing finitely
many denominators. The forward reciprocity implication
would give $-e(h)=0$, a contradiction. That implication
only needs a lift of this particular vector, not
a formula for a derivative of the full determinant
at higher corank.

Write $d=\operatorname{rank} M$. Some minor of
size $d+1$ has nonzero linear term. To see this,
use constant invertible row and column operations
putting $M$ into a block identity of size $d$ and
zeros elsewhere. The lower right block of the
transformed $N$ represents the displayed map.
Border the identity by a row and column at a
nonzero entry of this block. The resulting minor
has that entry as its linear term. Expanding minors
of the transformed matrix by multilinearity gives
linear combinations of the original minors, proving
the assertion. It also holds for $d=0$.

Here is the exact consequence for a family. Suppose
that at $W$ a compact complete Noetherian local
domain $B$ of characteristic $p$ with finite residue
field carries flagged data satisfying the same
equations, with a continuous specialization to
$D_0$ giving the projected tuple. Write $f$ for
this specialization followed by inclusion in
$k=\operatorname{Frac}D_0$. The missing deformation
condition is a map $f+\delta D:B\to k[\delta]/(\delta^2)$
whose restriction along the selected ratio map
induces the indicated deformation on the presentation
entries. A sufficient condition is that the ratio
character deform as prescribed on group elements
and that the composite on the completed group ring
be continuous into a bounded coefficient lattice
with its adic topology, by density. No prescription
of the other ratios is needed. More generally any
induced deformation with nonzero kernel-to-cokernel
map suffices.

Under this condition the selected minor is a
nonzero element of $B$, since its image has nonzero
linear term. Hence at the fraction field of $B$
this pair has corank at most $r-1$. Every other
corank is at most its projected value by retaining
a minor already nonzero after specialization.
Noncollision likewise persists by retaining one
element at each prime and pair. The intertwining matrix residues
and torsion equations must hold in the family, so
the lower bound $n$ applies there too. If such
families can be found successively, starting from
one flagged point of total corank $R$, at most
$R-n$ enlargements suffice. This conclusion needs
no uniform bound on the sizes of the matrices as
the level grows.

The domain condition is essential to this version
of the argument. For example, the element $t$ of
$k[t]/(t^2)$ maps to $\delta$ under a first-order
deformation but belongs to every prime. A deformation
of the unrestricted character ring alone also need
not preserve the flag equations. In particular at
an adjacent pair the given lower entry must itself
lift in any such family. The auxiliary pair above
detects the extra vector and does not by itself
arrange a lift of the given entry.

\paragraph{Prescribing the obstruction matrices of separated ratios.}
There is a stronger result for the character and
symbol equations alone. Assume the preceding flagged
data and write $k=\operatorname{Frac}D_0$. Suppose
that among forward pairs with positive corank the
characters $\chi_{ij}=\alpha_i/\alpha_j$ are distinct
even up to inversion. For example, it suffices that
at one place the products $\alpha_i\alpha_j$,
$0\le i\le j\le n$, are pairwise distinct. Indeed
cross multiplication detects either equality of ratios
this way.

Write $q$ for a forward pair of positive corank $r_q$,
and $B_q,C_q$ for its lower and opposite upper symbol
spaces over $k$. Each has dimension $r_q$ by the
transpose calculation. After a finite enlargement
we can prescribe independently every linear map
from the kernel of the evaluated presentation to
its cokernel for these pairs by a single first-order
deformation of the tuple of characters. The deformation
is trivial locally at every old prime. We first prove
this for the obstruction maps and then integrate it
for the symbol equations.

Choose bases of $B_q,C_q$ and write $b_{qi},c_{qj}$
for their cocycles. On $N=\ker(K\to A_V)$ each
is additive and independent of the chosen coboundary
representative. Within each basis the restrictions
are linearly independent: a combination killing $N$
descends to the abelian quotient and is a coboundary
by commuting with an element of nonidentity character
value. The splitting constants are then forced by
noncollision. Moreover all these functions on $N$
are jointly independent. Under $u\mapsto gug^{-1}$
they have respective eigenvalues $\chi_q(g)$ and
$\chi_q(g)^{-1}$. These characters are all distinct
across the different spaces, since a nontrivial
character here has infinite image. In a shortest
relation among nonzero vectors from distinct spaces,
conjugating and subtracting the multiple given by
one eigenvalue eliminates that vector while retaining
another for a suitable $g$. This is impossible.

Put $L=[N,N]$. For every basis pair choose a primitive
as above and write $R_{qij}(h)=-e_{qij}(h)$ on $L$.
On a commutator the calculation gives
\[
 R_{qij}([u,v])=
 b_{qi}(u)c_{qj}(v)-b_{qi}(v)c_{qj}(u).
\]
The vectors with these coordinates as $u,v$ vary
span $k^m$, $m=\sum_q r_q^2$. Indeed the simultaneous
evaluation vectors of all the $b$'s and $c$'s span
the full coordinate space, since a proper span would
give a relation. The displayed alternating bilinear
map on two such vectors takes a lower basis vector
and an upper basis vector of the same pair to the
corresponding coordinate vector of $k^m$. Expanding
both vectors in evaluations proves the spanning claim.

Choose $m$ commutators giving a basis, and one
auxiliary pair for each, with common enlarged level
$W$ and no ratio collisions. Denote their integral
characters by $\eta_l$ for $1\le l\le m$. For
$w\in k^m$ put $\xi_w=\sum_l w_l\bar\eta_l$.
Choose weights $d_i\in k$ pairwise
distinct, possible since $k$ contains a character
value of infinite order. Deform $\alpha_i$ by
the factor $1+\delta d_i\xi_w$. The logarithmic
direction on $q=(i,j)$ is $(d_i-d_j)\xi_w$.

Let $\Phi$ send $w$ to the resulting collection of
kernel-to-cokernel maps. This is linear by the
first-order substitution. If $\Phi(w)=0$, every
basis vector $b_{qi}$ lifts, so the forward reciprocity
implication applied to each $c_{qj}$ gives
\[
        (d_{q_1}-d_{q_2})\sum_l w_l R_{qij}(h_l)=0
                            \qquad\text{for all }q,i,j ,
\]
where $h_l$ are the chosen commutators and
$q=(q_1,q_2)$. Indeed the resulting identity is linear in the
direction, the old local terms vanish and each new
pair has opposite inertia weights. The other pair
characters are unramified there. Denominators in
the finitely many weights can be cleared together.
Thus $w=0$. Since the target has dimension $m$,
$\Phi$ is an isomorphism. This dimension argument
uses only the necessary obstruction condition.

We give the integration step without
requiring integral lifts of the weights $d_i$.
Introduce a separate variable $t_{il}$ for each
index and auxiliary pair, multiplying $\alpha_i(g)$
by $\prod_l(1+t_{il})^{\eta_l(g)}$. The matrix
entries are defined over $D_0[[t_{il}]]$ by continuity
in the maximal ideal topology, since all characters
reduce to one and finite truncations factor through
finite quotients. Extend scalars to $k[[t_{il}]]$.
By constant basis changes put each matrix at zero
into an identity block and a zero block of size
$r_q$. Choose the first right and left null vectors
at adjacent pairs to represent the two given classes,
using the transpose identification. In the resulting
matrix write the blocks as $P,Q,R,S$ with $P(0)=1$
and the other three zero at the origin. Elimination
leaves the block
\[
                         H_q=S-RP^{-1}Q .
\]
Its differential is the obstruction map in these
bases, since the product term starts in degree two.
The Jacobian of the collection of all its entries
has full row rank by $\Phi$, using the directions
$t_{il}=\delta d_i w_l$. Keep an invertible set of
$m$ columns and set all other variables to zero.

There are now series $t_{il}\in z k[[z]]$ giving
\[
 H_q=
 \begin{cases}
  \operatorname{diag}(0,z,\ldots,z)&q\text{ adjacent},\\
  z\,1_{r_q}&q\text{ nonadjacent},
 \end{cases}
\]
where $1_{r_q}$ is the identity matrix. Solve
successively by degree using the same invertible
Jacobian, beginning with degree one. The first
right null vector in the adjacent zero block
lifts by adjoining the component $-P^{-1}Qe_1$,
and the first left null vector by adjoining
$-e_1^{\rm t}RP^{-1}$ on the left. These specialize
to the prescribed vectors. The generic coranks
over $k((z))$ are exactly one at adjacent pairs
and zero elsewhere, since matrices initially
invertible stay invertible. The old local characters
are unchanged, and noncollision at the new primes
persists by reduction at $z=0$.

This produces a domain for the character equations
and the two distinguished kernel vectors. It does
not yet prove the cyclotomic derivative vanishes
along this family. In particular the corner and
its local torsion equations have not been deformed,
and the coefficient field $k$ need not be finite.

\paragraph{Imposing the cyclotomic equations on the character family.}
We now vary the choice of surviving lines. Keep the
separation hypothesis on the positive-corank ratios.
In fact for this construction it suffices to start
with a locally noncolliding tuple over $D_0$ as above,
with positive adjacent coranks and vanishing
cyclotomic derivative of the generator at every
adjacent pair of corank one. The preceding flag
criterion supplies the latter condition when its
hypotheses hold. We obtain the same generic coranks
and, in addition, vanishing cyclotomic derivative at
every adjacent ratio. The surviving vectors need no
longer specialize to the two originally selected ones.

For each positive-corank pair $q$ twist its character
by $1+\rho s$ with $\rho^2=0$. This is a separate
deformation of each ratio, not a simultaneous twist of the
tuple. Perform the block elimination above including
this variable, and denote the resulting block by
\[
                    H_q(t)+\rho L_q(t).
\]
Here $t$ denotes the auxiliary character variables,
and $H_q(0)=0$. Initially compute $L_q(0)$ at the
old level. It is the map from kernel to cokernel in
the cyclotomic direction. Its rank persists at the
projected point after adding noncolliding primes:
the lower block presentation acquires only invertible
diagonal factors also over $k[\rho]/(\rho^2)$, so
the dimension of the space of liftable kernel vectors
is unchanged. Equivalently a symbol lifts there if
and only if it lifts at the old level, by solving
uniquely for the new splitting constants. In corank
one $L_q(0)$ vanishes for adjacent pairs by the
derivative assumption, since the eliminated block
is then scalar and the remaining determinant is a unit.

Let $\mathcal Z$ consist of adjacent pairs with
$L_q(0)=0$. We claim that after choosing enough
auxiliary pairs, the entries of all $H_q$ and also
of $L_q$ for $q\in\mathcal Z$ have jointly surjective
differential at the origin. Put
$A_q=k[\rho]/(\rho^2)$ for $q\in\mathcal Z$ and
$A_q=k$ otherwise, with $\rho=0$ in the latter
case. The required number of scalar coordinates is
$m'=\sum_q r_q^2\dim_k A_q$.

For $q\in\mathcal Z$ both the kernel and the
transpose kernel have bases lifting the residual
ones over $A_q$: the invertible block can be
eliminated and the remaining block is zero.
Represent these bases by symbols and write $b_{qi}$
and $c_{qj}$ for their cocycles with characters
$\lambda_q=\chi_q(1+\rho s)$ and $\lambda_q^{-1}$.
Use the ordinary bases for the other pairs. These
cocycles and their local constants can again be
cleared into $D_0[\rho]/(\rho^2)$ or $D_0$ by
nonzero scalars in $D_0$. Indeed the row evaluations
over that finite module apply after clearing the
kernel coordinates. The primitive construction applies
there as well, since it uses finite additive groups
of characteristic $p$, complementary splittings and
the finite $p$-group images of the diagonal characters.
Write $R_{qij}$ for the resulting negative primitive
on commutators as before.

The joint evaluation vectors of the $b$'s and $c$'s
on $N$ span the entire direct sum of their coefficient
spaces \emph{over $k$}. To see this, reduce first
modulo $\rho$ in each summand. The previous independence
proof gives surjectivity onto this reduction. The
span is stable under conjugating the argument by
$g^p$ for every $g\in K$. This acts by scalar
$\chi_q(g)^{\pm p}$ on each of the lower and upper
blocks, including their nilpotent coordinates. These
scalar characters are pairwise distinct by injectivity
of Frobenius. Thus projection to any one block preserves
the span: for each other block choose $g$ separating
the two scalars, subtract the other scalar from the
operator, divide by the difference and multiply the
resulting operators. On the selected block conjugation
by an element with $s(g)\ne0$ acts by
$\chi_q(g)^{\pm1}(1\pm\rho s(g))$. Hence the projected
span is stable under multiplication by $\rho$.
Surjectivity on the reduction now gives the entire
block, by multiplying lifts by $\rho$ and then
correcting their nilpotent coordinates.

The same alternating commutator formula therefore
spans all $\bigoplus_q A_q^{r_q^2}$ over $k$: one
can use a vector with value $\rho$ in a single lower
coordinate and value one in the chosen upper coordinate
of the second vector to obtain each nilpotent entry.
Choose $m'$ commutators forming a basis and realize
them by pairs simultaneously avoiding collisions.
The proof of injectivity of $\Phi$ works over these
coefficient rings with weights still in $k$.
Indeed if the stated joint differential kills the
weighted direction, the Schur block at each
point under consideration is zero over $A_q[\delta]/(\delta^2)$, where
$\delta$ is the direction variable. Thus every lifted
lower basis symbol extends once more. The paired
local sums are $R_{qij}$ in $A_q$ by the same
Frobenius comparison, since the local denominators
are units modulo $\rho$. Applying the forward implication
to each upper basis symbol with finite projections
on both coefficient components gives exactly the
previous linear system over the $A_q$. Its columns
are a $k$-basis after multiplication by the nonzero
weight differences. This proves the claim by dimension.

Keep an invertible set of $m'$ scalar columns. At
a nonadjacent positive-corank pair prescribe
$H_q=z\,1_{r_q}$. At a pair in $\mathcal Z$ prescribe
$H_q=z\operatorname{diag}(0,1,\dots,1)$ and $L_q=0$.
For each remaining adjacent pair $r_q\ge2$ and
$L_q(0)\ne0$. By constant basis changes within
the two null spaces arrange
\[
                 L_q(0)e_1=e_2 .
\]
This is possible by choosing a vector with nonzero
image and completing bases independently. Introduce
one variable $u_q$ for this pair and require
\[
 \begin{split}
 H_q&=z(1-u_q e_{12})\operatorname{diag}(0,1,\ldots,1),\\
 0&=(e_1^{\rm t}+u_q e_2^{\rm t})L_q(t)e_1 .
 \end{split}
\]
The first equation gives right null vector $e_1$
and left null vector $e_1^{\rm t}+u_q e_2^{\rm t}$.
At $z=t=u=0$ all equations hold. Their Jacobian
in the retained variables and the $u_q$ is block
lower triangular: the matrix equations have the
invertible differential just proved and no linear
$u$ term at $z=0$, and the last scalar equations
have identity derivative in $u$. Thus the same
degree recursion gives solutions in $zk[[z]]$.

Over $k((z))$ every adjacent block has corank one,
and the induced map of its kernel to its cokernel
under $L_q$ is zero by construction. Bordering an
invertible minor as before shows that the coefficient
of $\rho$ in the determinant is zero. The invertible
elimination factors cannot change this vanishing
because the constant determinant is zero. Hence the
cyclotomic derivative of each adjacent generator
vanishes. The maps to $k[[z]]$ are ring maps obtained
by substitution after the coefficient extension;
no compactness of $k$ is being assumed. For the
next application take the kernel in the completed
tuple ring and pass to the fraction field of its
quotient. This quotient is a compact complete local
domain with finite residue field, since the tuple
ring is a quotient of a power series ring over
$\mathbf F_p$ on finitely many topological generators
and its ideals are closed by finite generation and
compactness. The fraction field embeds in $k((z))$,
so the minors and vanishings descend. Local
noncollision persists by specialization. The four-pair
argument now gives a smooth list at a further level.
This conclusion concerns the ratio points and does
not assert existence of a flagged family over the
new domain.

\paragraph{From one zero to arbitrarily long lists.}
In the same balanced bounded setting suppose there
is just one noncolliding field point $x$ at which
\[
                  x(Z_V)=x(\partial_s Z_V)=0 .
\]
The second equality is automatic at corank at least
two, since the determinant has zero adjugate there.
Write $\chi(g)=x([g])$ and use the compact quotient
domain $D=x(\Lambda_V)$. For any $n\ge1$ take
\[
      \alpha_i=\chi^{\,\sum_{h=i}^{n-1}p^h}
                              \quad(0\le i\le n).
\]
The empty sum gives the trivial character. For $i<j$
the exponent of the ratio is $\sum_{h=i}^{j-1}p^h$.
These positive integers are distinct by their base
$p$ digits.

As $\chi$ has infinite image, the ratios
are distinct even up to inversion, and no positive
power creates a collision since the local images are
also infinite. At a consecutive ratio the evaluation
is the composite of $x$ with the $i$th iterate of
Frobenius on $D$. This holds on the whole completed
group ring by continuity and agreement on group
elements and coefficients. It applies to $Z_V$ and
to $\partial_s Z_V$ separately. In particular one
does not differentiate a $p$th power to infer the
second vanishing. All evaluated minors transform by
the same injective map, preserving adjacent coranks.
The preceding construction thus produces a smooth
list with exactly the consecutive forward zeros at
a further level. No initial condition on nonconsecutive
determinants is needed.

\paragraph{Finding the first zero, with at most one change of field.}
We give a sufficient arithmetic setting in which the
single point need not be supplied. Start with the
bounded balanced hypotheses of the pair construction,
including the prime-to-$p$ level class numbers, full
local cyclotomic image at the primes over $p$, and
the unit, place and reciprocity comparisons at finite
moving enlargements. Assume every non-$p$ prime in
the level is moving with cyclotomically trivial
relative decomposition group. For the possible
cyclic step below require also the bounded field
and finite reciprocity comparisons of the projected
smoothness construction over its kernel. We obtain
lists on the initial field or on that index-$p$
subgroup. We make no assertion that the change of
field can always be avoided.

First we arrange that at every designated prime
the restrictions of integral global characters span
at least two dimensions over $\mathbf Q_p$. Adjoin
one lower pair using $h=1$ with no collision conditions.
Its integral character $\eta$ is nonzero on
$\ker\epsilon$ by its prescribed inertia values.
Call this enlarged level $V$. Each local integral
character module now has rank at least two: at $p$
this follows from the local lattice calculation,
and away from $p$ from valuation and the unbounded
$p$-part of the residue unit orders. Use the basis
construction for integral extension at $V$, choosing
\emph{two} auxiliary primes for each basis functional.
Require $\eta$ nonzero on all their Frobenius
elements by the $p$th power adjustment there. Choose
the two lifts equal in the quotient by $P_V$, so
the signed pair construction applies to each such
pair. More explicitly choose the same element of
$\ker\epsilon$ for both and use the diagonal
construction with $h=1$ and the prescribed finite
evaluations. Take all rational primes distinct and
write $W$ for the resulting level.

One prime per functional already extends every
integral local prescription at $V$. At either new
prime the old $\eta$ is unramified and nonzero,
whereas the integral character of its pair is
nonzero on inertia. Thus the claimed rank holds
at every prime of $W$, including the auxiliary
ones. There are at least two lower primes and a
lower moving prime with absolute decomposition
group in $K$ and trivial cyclotomic action.

Choose two integral characters $a,b$ at $W$ whose
restrictions are independent at every level prime.
Indeed take a finite list of characters giving
the ranks just proved. At each place some two
local elements give a nonzero evaluation determinant
for two members of the list. For two variable linear
combinations the product of the corresponding
determinants is a nonzero polynomial over $\mathbf Q_p$.
It cannot vanish on all integral tuples, by induction
on the number of variables and the univariate root
bound. Evaluate by
\[
           [g]\longmapsto (1+X)^{a(g)}(1+Y)^{b(g)}
                         \quad\text{in }R=\mathbf F_p[[X,Y]] .
\]
For each prime the local image in $\mathbf Z_p^2$
contains $p^j\mathbf Z_p^2$ for some $j$: it is a
closed additive subgroup and the adjugate of a
nonsingular evaluation matrix gives the inclusion.
Consequently the ideal of local differences in $R$
contains both $X^{p^j}$ and $Y^{p^j}$.

The image $f$ of $Z_W$ has zero constant term by
the lower orbit indicator at the trivial character.
There is a prime containing $f$ strictly below
$(X,Y)$. Otherwise the radical of $(f)$ would be
$(X,Y)$, so $(f)$ would contain powers of both
variables. Here the radical assertion follows by
taking a maximal ideal among ideals containing
$(f)$ disjoint from the powers of any element
outside the radical; maximality makes it prime
by multiplying elements from two larger ideals.
If $f$ divides a power of $X$, primality of $X$
and successive cancellation make $f$ a unit times
a power of $X$, impossible for a nonunit dividing
a power of $Y$. This includes the zero case, in
which one can simply use the zero prime. Evaluation
in the fraction field of the resulting prime
quotient therefore gives a zero with no collision
at any level prime.

If the cyclotomic derivative vanishes there we are
done. Otherwise the point has a nonzero old
differential. Apply the two-pair conclusion with
this single point and the zero old direction among
the directions to be avoided. It gives an enlarged
level and a character $\psi$ with nonzero differential
at the projected point, vanishing locally on $W$.
In particular $\psi\ne0$ and every place over $p$
retains a cyclotomic element in its kernel. The
projected smoothness construction applies to this
step and this one zero. It supplies upstairs level
class number control and a noncolliding restricted
zero with vanishing cyclotomic derivative. The
construction includes a moving prime with full
absolute decomposition group in the upstairs field
group and trivial cyclotomic action, even when the
character condition requires no new prime. We can now
apply the Frobenius construction upstairs. This
argument only uses the cyclic comparison for a
transverse zero; it does not assume that a smooth
list already exists on either field.

\paragraph{A sufficient rank condition over the original field.}
There is a case in which we can impose both equations
before adjoining any moving primes. Retain the
downstairs comparisons just stated, including those for
moving enlargements, and begin at a level $V$ supported
only over $p$. Suppose that there are at least three
lower prime orbits and that the integral characters
of $A_V$ restrict with $\mathbf Q_p$-rank at least
three on each relative decomposition group and on
$\ker\epsilon$. Then the smooth lists of every finite
length above can be obtained over $K$ itself.

Indeed the matrix at augmentation has corank at least
two. Take the indicators of two different lower orbits
and base their differences at a point in a third.
Their based cocycles are zero by invariance. Evaluation
of the differences on representatives of the first
two orbits gives the identity matrix, so the two
symbols are independent in the specialized kernel
under the symbol comparison. Thus both $Z_V$ and
$\partial_s Z_V$ vanish at augmentation by the
adjugate formula, also for a unit multiple of the
determinant.

Use the simultaneous determinant argument above with
three characters and include $\ker\epsilon$ among the
groups considered. In
$R=\mathbf F_p[[X,Y,Z]]$ send $[g]$ to the product of
$1+X,1+Y,1+Z$ raised respectively to the three
character values at $g$. Each such group now gives
an ideal of differences containing a power of each
variable, by the same adjugate calculation. Denote
the images of $Z_V,\partial_s Z_V$ by $f,h$ and put
$I=(f,h)\subseteq\mathfrak m=(X,Y,Z)$. Here $h$ is
obtained by differentiating \emph{before} projection.

There is a prime over $I$ distinct from $\mathfrak m$.
Otherwise the radical argument above forces powers of
all three variables into $I$, so
$L=\dim_{\mathbf F_p}R/I$ is finite. For $j\ge0$ the
$j+1$ monomials of degree $j$ in $f,h$ generate
$I^j/I^{j+1}$ over $R/I$. Filtering the quotient
by these powers gives, for every $m\ge1$,
\[
 \binom{m+2}{3}=\dim_{\mathbf F_p}R/\mathfrak m^m
 \le \dim_{\mathbf F_p}R/I^m
 \le L\binom{m+1}{2}.
\]
The first equality counts monomials of degree less
than $m$. The inequality fails for $m+2>3L$.

In the fraction field of the prime quotient we
therefore have both zeros, with nontrivial restriction
to every such group. Choose $g\in\ker\epsilon$
with $\chi(g)\ne1$ and adjoin a lower moving pair
with both Frobenius classes equal to $g$ modulo
$P_V$. At the inflated point neither new prime
collides. The projected Euler identity preserves both
zeros: the derivative of the multiplier is multiplied
by the old zero, and the projection commutes with
$\partial_s$ since the cyclotomic character factors
through $A_V$. We now have the moving element needed
for the preceding list construction. This proof
requires no cyclic comparison. It leaves open the
case of a prescribed moving prime with only two
independent local directions, since a prime over two
equations could then contain its entire difference
ideal.

\paragraph{Bounding the ranks by local degrees.}
Keep the same $p$-only level, including every prime
over $p$. Write $t=|V|$, let $d_v$ be the local
degrees and put $2d=\sum_v d_v$. Use the bounded
unit and reciprocity comparisons above, with the
stage fields containing $\mu_p$ for odd $p$. Write
$r_v$ for the integral restriction rank at $v$ and
$r_0$ for that on $\ker\epsilon$. Then
\[
 r_0\ge d,\qquad r_v\ge d_v/2+2-t.
\]
In particular, with at least three lower orbits,
$d_v\ge 2(t+1)$ for every $v$ suffices for the
preceding construction. No rank assertion about
the image of ordinary units in a single completion
is needed.

Indeed write $J=\prod_{v\in V}J_v$ and let $U$ be
the closed image of the level units. By the
prime-to-$p$ level class number comparison,
$A_V=J/U$. The local lattice calculation gives
$\operatorname{rank}J=2d+t$. The valuation and
ordinary unit calculation above gives
$\operatorname{rank}U\le d-1+t$: one can choose
$d-1+t$ generators modulo torsion at each stage,
take their images at all finite precisions and
pass to the limit. At each precision they and a
torsion generator span the image by transfer of
the finite tables, hence topologically they generate
by compactness. The torsion orders are bounded by
the local orders. Thus the free rank $a$ of $A_V$
is at least $d+1$. Characters vanishing on
$\ker\epsilon$ factor through a closed subgroup
of $1+p\mathbf Z_p$, of rank at most one by the
logarithm. This proves the first inequality.

For the second use the preceding radical pairing
on $J/pJ$ in additive notation. The image $X$ of
the level units has dimension $d+t$ by the
unit calculation and the local splitting criterion.
It is isotropic by principal reciprocity. In the
single summand $J_v/pJ_v$ of dimension $d_v+2$,
the intersection with $X$ is therefore isotropic
for a nondegenerate alternating form. Its dimension
is at most $(d_v+2)/2$, since it is contained in
its orthogonal complement. Hence the image of this
summand in $A_V/pA_V$ has dimension at least
$d_v/2+1$. The latter global space has dimension
$2d+2t-(d+t)=d+t$. Passing to the free quotient
$A_V/(A_V)_{\rm tors}$ modulo $p$ loses at most
$d+t-a\le t-1$ dimensions. A nonzero minor modulo
$p$ remains nonzero over $\mathbf Q_p$. Dualizing
this free quotient map from $J_v$ gives the stated
bound on $r_v$.

For a sharper statement let $U_{\mathbf Q}$ be the span
of $U$ in $J\otimes\mathbf Q_p$ and let $\pi_{\ne v}$
omit the $v$th summand. Then exactly
\[
 r_v=d_v+1-\dim U_{\mathbf Q}
                  +\dim\pi_{\ne v}(U_{\mathbf Q}).
\]
Indeed the kernel on that summand is precisely the
kernel of $\pi_{\ne v}$ on $U_{\mathbf Q}$. Thus
when the degree bound fails, the missing information
can be expressed as a rank of projected units.
The dimension estimate alone does not settle these
smaller degrees.

\paragraph{Orbit counts and a fixed CM subfield.}
Suppose each side has degree $d$ and
$100N^4\le d_v\le d/4$ for $N\ge1$. Each side
then has at least four orbits. But these numerical
conditions alone do not give $d_v\ge2(t+1)$.
Indeed take an even $m\ge100N^4$ and $m$ orbits
of degree $m$ on each side. Then $d=m^2$, $t=2m$
and even the distinguished halves can have exactly
equal degree by taking $m/2$ orbits on each side.
This example concerns the inequalities only.

Here is a sufficient field condition independent of
$t$. Retain the bounded comparisons at the $p$-only
level. Suppose the stage fields on a large set
contain a fixed CM field $C$ in which conjugation
$c$ pairs all places over $p$ without fixed points.
For each $v$ let $w$ be its restriction to $C$,
constant on a large set. Then
\[
                    r_v\ge [C_w:\mathbf Q_p].
\]
Thus local degrees at least three in $C$ suffice
under the preceding orbit bounds. One possible
$C$ is the compositum of a fixed totally real field
and an imaginary quadratic field split at $p$.
Indeed the quadratic generator gives a totally
imaginary quadratic extension of the real field,
and conjugation exchanges the two places downstairs.
In this example the degrees at $p$ in $C$ are
those of the real field, by splitting.

To prove the bound put $J_C=\prod_{w\mid p}J_{C,w}$
for the product of pro-$p$ completed multiplicative
groups and let $U_C$ be the closed image of the
$p$-units. In $J_C\otimes\mathbf Q_p$ the span of
$U_C$ meets the local unit space supported at $w$
only in zero. Indeed the kernel of all valuations
on this span is spanned by ordinary units: choose
lifts of a basis of the valuation image as in the
unit calculation above. Their valuation vectors
remain independent over $\mathbf Q_p$, and closure
does not enlarge a finite dimensional span. For
every ordinary unit $e$, the algebraic integer
$e/c(e)$ has all conjugates of modulus one.
The monic polynomials obtained by taking all
embeddings of $C$ on its positive powers have
integral coefficients bounded by the corresponding
binomial coefficients. Thus only finitely many
powers occur and the ratio is torsion. Consequently
$c$ fixes the ordinary unit span. A fixed vector
supported at $w$ is zero since $cw\ne w$.

Take the product of local norms to $C$ at every
stage, multiplying the components above each $w$.
At each precision modulo $p^j$th powers these maps
have finite tables, so their limits are compatible
and define a continuous map $J\to J_C$. It sends
$U$ into $U_C$ since the norm of a stage $p$-unit
is a $p$-unit of $C$ and the latter closed image
is detected at all precisions. On the local units
at $v$ the map has full rational image in the
local units at $w$. Indeed the local inclusions
also pass through the finite tables, and norm
after inclusion is multiplication in additive
notation by the local extension degree, constant
on a large set by boundedness and nonzero in
$\mathbf Q_p$. By the preceding intersection
calculation this image survives in the rational
quotient by $U_C$. The map factors there through
the rational quotient by $U$, proving the bound
by the local lattice calculation. Fixing $C$
here ensures that the target unit span does not
vary with the stage.

\paragraph{Recovering the fixed subfield from the ground field data.}
Here are group conditions that supply this $C$.
In the bounded model let $\Gamma$ be the ambient
profinite group, $\pi:\Gamma\to G_{\mathbf Q}$
the projection to constant finite Galois quotients
and $\iota$ the constant sequence section. Thus on
each finite Galois extension the value of $\pi$ on
a sequence is the value on a large set. Use the
stage subgroup membership and place comparisons
above. Write $c_\infty$ for constant complex
conjugation. Suppose open subgroups $H,L,E,K$
satisfy
\[
 \ker\pi\subset L\subseteq H,\qquad
 K\subseteq H\cap E,\qquad
 L\cap\ker(\epsilon\bmod p^a)\subseteq K
 \quad(a\ge1),
\]
where $\epsilon$ here is the absolute cyclotomic
character. Suppose $H$ contains every conjugate
of $c_\infty$, whereas $E$ has index two, contains
$\ker\pi$ and one absolute decomposition group
over $p$, and excludes $c_\infty$. Assume finally
that for every absolute decomposition group
$\Delta$ over $p$,
\[
            [\Delta:\Delta\cap H]\ge3 .
\]
Then on a large set the stage fields for $K$
contain one fixed CM field with the local properties
used above.

In fact $\ker\pi$ acts trivially on $\mu_{p^a}$
by the constant cyclotomic quotient. Hence each of
$H,E,K$ contains $\ker\pi$. For any such subgroup
$B$ one has $B=\pi^{-1}(\iota^{-1}B)$, since
$g$ and $\iota\pi(g)$ differ by a kernel element.
The image $\pi(B)$ is open: the continuous surjection
from a compact group to a Hausdorff group is closed,
and the complement of $B$ is saturated. It follows
that $\pi(B)$ fixes a number field $M_B$ with
absolute group exactly $\pi(B)$, by taking an open
normal subgroup inside $\pi(B)$ and applying finite
Galois correspondence.

Moreover the stage subgroups representing $K$ equal
$G_{M_K}$ on a large set. Otherwise choose elements
in their symmetric differences there and restrict
to a large set on which the direction of the
difference is constant. The resulting sequence
has opposite membership properties by the stage comparison
and by $\pi$, since membership in $G_{M_K}$ is
detected in the fixed normal closure of $M_K$.
This contradicts the inverse image identity.

Every embedding of $M_H$ is real by the conjugation
condition, and $M_E$ is imaginary quadratic.
For a constant prolongation of $p$ with ordinary
decomposition group $D$, the corresponding $\Delta$
maps onto $D$ under $\pi$. Indeed constant elements
of $D$ give one inclusion, and the reverse follows
on each finite Galois quotient since the stage
stabilizers preserve the restricted place and their
sequences are dense in $\Delta$. All prolongations
over $p$ in the model are conjugate: transport a
fixed one to each stage prolongation and use the
sequence of transporters. Thus the index two normal
subgroup $E$ contains every such $\Delta$, so $p$
splits in $M_E$. At each place of $M_H$ over $p$
the local degree equals
\[
 [D:D\cap\pi(H)]=[\Delta:\Delta\cap H]\ge3
\]
by the decomposition orbit calculation. Consequently
$C=M_HM_E\subseteq M_K$ works. This deduction uses
the extra ground field subgroups. It gives neither
the prime-to-$p$ class number condition at the
$p$-only level nor removal of already prescribed
moving primes.

\paragraph{Removing the initial class number condition.}
In the fixed ground field setting just obtained, write
$V$ for all places over $p$ and suppose there are
at least three lower orbits. Retain the full local
cyclotomic elements, the bounded finite reciprocity
and moving prime comparisons, and the balanced symbol
presentations and enlargement comparisons at levels
with prime-to-$p$ level class number. Suppose the
fixed CM subfield has the local degrees just proved.
Then the same-field list construction starting from
$V$ does not require a prime-to-$p$ class number
there. We impose no previously chosen moving primes.
The point is to divide out the auxiliary factors
\emph{before} choosing a zero.

Let $A$ be the maximal abelian pro-$p$ quotient
unramified outside $V$, let $B=A/A_{\rm tors}$ and
put $R=\mathbf F_p[[B]]$. Write $Q$ for the
$V$-ideal class group modulo $p$ of the fixed stage
field. This group is finite by
\cite[Theorem~4.4]{MilANT}, since the level class
group is a quotient of the ordinary one.
By the finite reciprocity comparisons the image of
$J$ in $A$ has finite index and kernel $U$.
The quotient by local elements is the
$p$-part of the level class group by taking ideals
away from $V$. On local elements the kernel before
completion is given by level units.

To check that
no extra kernel occurs, each finite $p$-power
character of the local quotient killing level units
extends to the full id\`ele quotient with values in
$\mathbf Q_p/\mathbf Z_p$: adjoin representatives
generating the finite class group one at a time,
choosing a root of the prescribed multiple for
the order modulo the previous subgroup. Each
extension still has finite image and is continuous
since the initial subgroup is open. Such characters
separate the compact pro-$p$ quotient by taking
finite quotients. These fixed finite quotients pass to
the model by the same finite tables. Thus $A$ is
finitely generated, and the rational local ranks
are unchanged by the finite index. The CM argument
gives rank at least three at every $v\in V$.
The rank on $D=\ker\epsilon$ is also at least
three, since the earlier global rank calculation
uses only the rational quotient and $d\ge3$.

Use an auxiliary set $P$ of lower moving primes
with absolute decomposition groups in $K$ acting
trivially on the cyclotomic tower. Require their
Frobenius images to span $Q$ and their images
$b_w$ in $B$ to be primitive, meaning outside $pB$.
Such sets exist, even avoiding any finite collection
of rational lines in $B\otimes\mathbf Q_p$.
Indeed $D$ surjects onto $Q$: the full cyclotomic
image is attained at a place over $p$, whose
decomposition group maps trivially to $Q$, so
one can correct any lift there. The image of $D$
in $B$ is the kernel of the induced cyclotomic
map since the cyclotomic image is torsion free.
It is a direct summand, by lifting a topological
generator of the image.

Thus the preimage of
$pB$ is proper in $D$. While the selected span
is proper, avoid both this subgroup and the
preimage of that span. Two proper subgroups do
not cover a group: in the incomparable case
multiply elements in the opposite differences.
The allowed set is open, and preimages of rational
lines have empty interior by the rank on $D$.
We may also avoid the kernel of any specified
continuous character with infinite image on $D$.
Realize these choices by the diagonal Frobenius
construction, excluding old places. Only finite
precision is needed for the open conditions, with
successive cyclotomic precisions as before. The
classes of the new prime ideals generate modulo
$p$ regardless of the Frobenius sign. Hence the
enlarged level class group has order prime to $p$,
since a nonzero finite abelian $p$-group has a
nonzero quotient modulo $p$.

In $R$ write $F_P$ for the projection of $Z_{V\cup P}$
and $E_P=\prod_{w\in P}(1-[b_w])$. For disjoint
choices $P,P'$ the two paths to the union yield
\[
                 F_P E_{P'}\ \doteq\ F_{P'} E_P ,
\]
where $\doteq$ means equality up to a unit. Every
step starts at a level with the required class
number. Each factor of $E_P$ is prime of order
one at augmentation: extend its primitive vector
to a basis of $B$ and it becomes a signed variable
in a power series ring. It divides no factor from
a vector outside its rational line, since that
vector survives in $B/\mathbf Z_p b_w$ and a
nonzero vector there gives a nonidentity group
element already in some finite quotient. Choose
$P'$ avoiding all these lines. Successive prime
cancellation shows $E_P\mid F_P$, including
multiplicities. Thus
\[
                        f=F_P/E_P\in R
\]
is independent up to a unit, comparing any two
choices through a third disjoint one. If $Q=0$
we may simply start with the empty set.

At augmentation the lower orbit indicators give
corank at least $|P|+2$ by basing at one old orbit.
Clearing a maximal invertible minor leaves a square
block of at least that size with all entries in the
augmentation ideal. Thus $F_P$ has order at least
$|P|+2$. Orders add for nonzero power series by
multiplication of the lowest homogeneous parts,
so $f$ belongs to the square of the augmentation
ideal even if $F_P=0$. The cyclotomic direction
$s$ factors through $B$ by the integral cyclotomic
logarithm, so the derivation descends to $R$ and
$\partial_s f$ has zero constant term.

Apply the three-variable argument to $f,\partial_s f$
using the ranks on $V$ and $D$. It gives a common
zero noncolliding on $V$ and nontrivial on $D$.
This character has infinite image on $D$ by the
earlier torsion argument. Choose a fresh set $P$
avoiding its kernel as above. At the inflated
point all new primes are noncolliding, and both
$Z_{V\cup P}$ and its cyclotomic derivative vanish
by $F_P\doteq E_P f$ and the product rule.
Projection commutes with that derivative on group
elements and hence by continuity. If necessary
append a noncolliding lower pair as before.
The list construction now starts at a level with
the required class number. We have used no square
presentation at a deficient level and have made
no choice of the final auxiliary primes in defining
the common zero.

\paragraph{Prescribing finitely many moving primes.}
Under the same hypotheses we may require the final
level to contain any given finite set $B$ of moving
prime orbits with cyclotomically trivial relative
decomposition groups, on either side. Retain the
unit and reciprocity comparisons for these primes
as well. We first produce just one smooth zero,
using the preceding list construction with $n=1$.
Choose all its new primes outside $B$ by excluding
their rational primes. Denote the resulting level
by $T$ and the character by $\chi$. Thus both
$Z_T$ and $\partial_s Z_T$ vanish there. We shall
keep $B$ outside the level of the determinant until
the character is noncolliding there.

Temporarily use $T\cup B$ for the integral extension
argument. Its level class group is a quotient of
the one at $T$. Prescribe zero on the old local
groups and the unramified valuation character on
each group at $w\in B$, normalized to take value
one on a relative geometric Frobenius $\phi_w$.
This is possible by the valuation factor of the
local multiplicative group, reversing sign if
needed. The extension argument gives one integral
character after adjoining auxiliary lower primes
$P$ at which we can require $\chi$ nontrivial.
Indeed in choosing the lifts of the basis functionals
multiply by a $p$th power in $\ker\epsilon$ if
necessary, using the infinite image of $\chi$ there.
This keeps every elementary class unchanged.
Nontriviality is detected at finite precision,
so the diagonal construction still applies. The
rest of the extension proof uses only the basis
functionals, independently of this avoidance condition.

The resulting integral character kills inertia
at every $w\in B$. It therefore already factors
through $A_W$ for $W=T\cup P$, and its value on
each $\phi_w$ is one. Meanwhile the inflated point
$x$ at $W$ is still smooth with both zeros by
the noncolliding Euler comparison. This procedure
allows even a Frobenius whose image in the original
free quotient was zero.

Write $k$ for the fraction field of the compact
image of $x$. Using an integral basis $\eta_i$ of
the dual of the free quotient of $A_W$, substitute
\[
       [g]\longmapsto x([g])\prod_i(1+t_i)^{\eta_i(g)}
\]
as in the preceding formal deformation argument.
The linear forms $L_1,L_2$ of the resulting series
for $Z_W,\partial_s Z_W$ are independent. For
each $w\in B$ the form
$M_w=\sum_i\bar\eta_i(\phi_w)t_i$ is nonzero by
the valuation prescription. Smoothness says that
$L_1,L_2$ remain independent modulo $kM_w$.
Indeed a relation over $k$ can be cleared of
denominators and lifted to the group ring, and
testing on the basis covers every integral direction
by linearity. Thus $M_w$ is nonzero on the common
kernel of $L_1,L_2$.

For nonempty $B$ choose a vector $v$ in that kernel
where every $M_w$ is nonzero. The field $k$ is
infinite by the infinite character image, so the
product of the restricted forms cannot vanish
everywhere. Start with $t_i=zv_i$ and successively
correct two coordinates in degrees $j\ge2$ to make
both series vanish identically. At degree $j$ the
change is given by the same invertible two-column
minor of the linear forms, since all variables have
zero constant term. The resulting map into $k[[z]]$
retains every old noncollision by its constant
term. At $w$ with $\chi(\phi_w)=1$ the linear
coefficient of the new value is $M_w(v)\ne0$.
Hence all new collisions have been avoided. For
empty $B$ simply retain $x$. As before take the
fraction field of the quotient by the kernel of
the map to obtain a field point.

Now adjoin $B$. On the lower side each factor
$1-[\phi_w]$ evaluates nontrivially. On the upper
side exchange the two sides in the block calculation
and apply the transpose comparison modulo $p$ at
both levels. Transposition preserves determinant
ideals and inversion commutes with projection,
giving the factor $1-[\phi_w]^{-1}$ up to a unit
modulo $p$. This suffices since the derivation
preserves $(p)$. Thus the product rule preserves
both zeros on adjoining all these primes. Applying
the one-zero list argument at this level proves
the assertion. The construction concerns character
ratios and does not furnish the generic flagged
representation.

\paragraph{Separation on the local cyclotomic kernels.}
The lists can moreover be chosen so that at every
prime $v$ of the final level, for subsets $I,J$
of $\{0,\ldots,n\}$ of equal size,
\[
 \left.\prod_{i\in I}\alpha_i\right|_{D_v\cap\ker\epsilon}
 =
 \left.\prod_{j\in J}\alpha_j\right|_{D_v\cap\ker\epsilon}
 \quad\Longrightarrow\quad I=J .
\]
Here $D_v$ denotes the relative decomposition group.
The restriction in this assertion matters even for
singletons at the primes over $p$.

Modify the local prescriptions in the preceding
proof at every prime over $p$. On the free quotient
of $J_v$ the cyclotomic map has rank one, since
it has full image and kills torsion. Its kernel
is a direct summand of positive rank by the local
lattice calculation. Choose a basis vector of that
summand and lift it to $g_v\in D_v$ by reciprocity.
Then $\epsilon(g_v)=1$. Prescribe the dual integral
coordinate there, so its value on $g_v$ is one.
Keep the previous prescriptions at the moving
primes. Integral extension still applies, since
the maps at the primes over $p$ kill torsion.
The extended character is used only to establish
nonzero evaluation forms. In particular we have
not changed the point by prescribing its local
values. Add these $g_v$ to the Frobenius conditions in
the common tangent argument. The same recursion
now gives a single zero with both vanishings and
nontrivial restriction to every local cyclotomic
kernel: at the moving primes already present the
whole relative decomposition group lies in that
kernel and noncollision persists by specialization.

For this character $\chi$ the exponents of the
Frobenius list are $e_i=(p^n-p^i)/(p-1)$, including
$e_n=0$. At each prime choose one local element
in the cyclotomic kernel with nonidentity character
value. Its value has infinite order. Equality of
the products there forces equality of the sums of
the $e_i$, hence, by equal cardinalities, equality
of the sums of the $p^i$. Uniqueness of base-$p$
digits gives $I=J$.

In the subsequent obstruction and smoothness
constructions include every nontrivial quotient
of these equal-size products among the characters
to be kept noncolliding at new pairs. This is
permitted at each step: there are finitely many,
all are nontrivial on $\ker\epsilon$ by the old
local conditions, and the prescribed commutators are
killed by every character. Thus the open avoidance
conditions for pairs hold simultaneously. Each
new prime has trivial cyclotomic action, and any
formal deformation used afterwards retains all
these inequalities by its constant term. This
proves the assertion at the final level.

This separation implies the following uniqueness.
If a family of local subsets $I_v$ of
the same size has products agreeing on the respective
local cyclotomic kernels with those of one global
subset $J$ of that size, then every $I_v=J$.
Showing that such a $J$ exists when the product
of the local prescriptions kills all level units
is a further condition. Local separation alone
has supplied no global subset.

\paragraph{Regularity by one further prime.}
Write $T$ for the level just reached and put
$\alpha_J=\prod_{i\in J}\alpha_i$. Denote by
$J_{T}=\prod_{v\in T}J_v$ the product of the
local pro-$p$ groups and by $U_T$ the kernel of
its reciprocity map to $A_T$. For a family
$I=(I_v)_{v\in T}$ of subsets of $\{0,\ldots,n\}$
of common size $r$, $0<r<n+1$, form the character
\[
              (a_v)_v\longmapsto
                   \prod_{v\in T}\alpha_{I_v}
                              (\operatorname{rec}_v a_v)
\]
using the same reciprocity convention in every
coordinate. Call the family contributing if this
character kills $U_T$. We claim that after inflation
to a level obtained by adjoining just one lower
moving prime, the contributing families are exactly
the constant ones, with all the preceding separation
and smooth list properties intact.

Indeed the local product maps onto $A_T$ by the
prime-to-$p$ level class number comparison. Hence
each contributing family determines a unique
character $\omega_I$ of $A_T$ with those local
restrictions. It is continuous since a continuous
surjection of compact Hausdorff groups is a quotient
map. Use throughout the common compact coefficient
domain of the tuple, in which the values reduce
to one. The same applies to $\omega_I$ by
surjectivity. For every nonconstant contributing
family and every $J$ of size $r$,
\[
              (\omega_I/\alpha_J)|_{\ker\epsilon}
                             \ne 1 .
\]
Otherwise restriction at every old prime gives
$I_v=J$ by local separation.

There are only finitely many conditions of this kind.
Include also $\alpha_J/\alpha_{J'}$ for distinct
subsets of equal size. These are nontrivial on
$\ker\epsilon$ by the same separation. All the
restricted images are infinite by torsion freeness
of the principal units of the characteristic-$p$
domain, so the complement of each kernel is open
dense. Choose a single element in their intersection
of complements and realize these conditions by a new lower
moving prime $w$ with absolute decomposition group
in $K$ and trivial cyclotomic action. Indeed each
inequality is detected at finite precision, and
the diagonal Frobenius argument applies to their
joint finite quotient. Thus at $\phi_w$ all the
inequalities hold, including the local separation
conditions for the new prime.

Put $W=T\cup\{w\}$. A contributing family at $W$
gives a global character of $A_W$ by the same
surjectivity. It kills inertia at $w$ because its
local prescription is a product of characters
inflated from $T$. It therefore factors through
$A_T$. Its old restrictions show that the old
family contributes, and uniqueness identifies
the descended character with $\omega_I$ for that
family. At $\phi_w$ its value must be
$\alpha_{I_w}(\phi_w)$. The first set of conditions
excludes every nonconstant old family. If the old
family is constant with value $J$, its character
is $\alpha_J$, and the second set forces $I_w=J$.
Conversely a constant family contributes by global
reciprocity. Noncollision at $w$ for every forward
ratio follows from the singleton conditions, so the
Euler and mixed derivative formulas preserve the
smooth list. The same descent shows persistence
under any further inflation at which local
separation holds at all added primes.

In the completed group ring of $J_W^{n+1}$ the
evaluation given by the local tuple has prime
kernel, since its target is a domain. It kills
$p$ and each coordinate's unit differences.
For a family $I$ insert $a_v$ in precisely the
coordinates indexed by $I_v$ at $v$, and the
identity elsewhere. The differences from one of
these group elements for $a\in U_W$ all belong
to the kernel exactly when $I$ contributes.
Thus regularity persists also at every smaller
prime containing the coordinate unit differences
and $p$: a nonconstant family already has a
difference outside the larger prime. This applies
in particular to the earlier minimization with
the adjacent equations imposed. It is a statement
on the character torus and makes no assertion
about a lift to the space of flags.

\paragraph{What the torus point gives for the matrix equations.}
Take the preceding tuple over its common compact
domain and let $k$ be the fraction field. Assume
$n\ge1$. Even at the minimal prime obtained by
the preceding minimization, every constant proper
nonempty subset contributes, since its unit
differences follow by multiplying the coordinate
unit relations. Thus regularity at this centre
does not give a point with no contributing families.
Nor can one obtain full matrix span by taking the
diagonal representation. We give the precise span
calculation at zero deformation parameters.

Let $\mathcal B$ consist of arrays indexed by
$0,\ldots,n$ over $k$, with product
\[
 (XY)_{ij}=\sum_{\min(i,j)\le l\le\max(i,j)}
                                      X_{il}Y_{lj}.
\]
Both associations of a triple product sum over
the same monotone paths. The zero-diagonal ideal is
\[
 \mathcal N=\{X\in\mathcal B:X_{ii}=0\ \forall i\},
\]
and for $h\ge1$ its $h$th power is the space supported at distances $|i-j|\ge h$,
\[
 \mathcal N^h=\{X\in\mathcal B:X_{ij}=0\text{ for }|i-j|<h\}:
\]
each nonzero product of off-diagonal matrix units
follows a strictly monotone path, and every such
distance can be traversed in $h$ steps. In particular
$\mathcal N^{n+1}=0$.

At each consecutive pair write $\alpha,\delta$
for the diagonal characters and $\chi=\alpha/\delta$.
The two adjugate constructions at the smooth zero
give opposite cocycles $b,c$ for $\chi,\chi^{-1}$,
respectively, each nonzero on a commutator. Use the
forward entry $B=\delta b$ and the reverse entry
$C=-\alpha c$. These data already define a group
homomorphism into $(\mathcal B/\mathcal N^2)^\times$
by the adjacent multiplication laws. They also
give the global adjacent corner law: take the bounded
primitive $e$ constructed above and put
$E=-e-bc$, $A=\delta P E$, where $P$ is the
subsequent diagonal product. Indeed expanding the
cocycle laws in $E(gh)$ cancels the term
$b(g)\chi(g)^{-1}c(h)$ from the primitive and gives
\[
                E(gh)=E(g)+E(h)-\chi(g)c(g)b(h).
\]
This proves the corner law before imposing any
local torsion condition. All these choices may
be made separately for the finitely many edges.

Every multiplicative lift $Y$ of these array data
to $\mathcal B$ spans $\mathcal B$ already on
$D=\ker\epsilon$. To see this let $L$ be the
$k$-span of $Y(D)$, a unital subalgebra. Its
diagonal image is all of $k^{n+1}$ by the singleton
separations. Explicitly, for each $i$ and each
$j\ne i$ choose an element separating $i,j$,
subtract its $j$th diagonal value times the identity
and divide by the difference at $i$. Multiplying
over $j$ gives $P_i\in L$ with diagonal supported
at $i$ and equal to one there. For each ordered
adjacent pair $(i,j)$ choose a commutator $u$
where its entry is nonzero. Since $u\in D$ and
$Y(u)$ has diagonal one,
\[
                P_i(Y(u)-1)P_j
\]
belongs to $L\cap\mathcal N$ and reduces modulo
$\mathcal N^2$ to a nonzero multiple of the
$(i,j)$ matrix unit. Normalize these multiples.
Products along consecutive monotone paths now give
every distance-$h$ matrix unit modulo
$\mathcal N^{h+1}$ in $L\cap\mathcal N^h$.
Successive subtraction, starting on the diagonal,
proves $L=\mathcal B$. The argument through distance
one proves full span in the quotient even before
a lift. For a lift over a local ring with this
residue representation, full module span follows
by lifting a basis of arrays from the image: its
coordinate determinant is a unit.

There remain compatibility equations. For example,
at distance two with middle index $l$ one needs
\[
 Y_{ij}(gh)-\alpha_i(g)Y_{ij}(h)-Y_{ij}(g)\alpha_j(h)
                         =Y_{il}(g)Y_{lj}(h).
\]
This involves two consecutive entries in the same
direction, whereas the primitive above uses opposite
entries on one edge. Even for a single edge the
additive local corners $\theta_v$ must vanish on
local torsion over $p$ after a simultaneous choice
of primitive. Two primitives differ by a global
additive character, so this last requirement asks
whether the tuple of negative torsion restrictions
of $\theta_v$ lies in the image of restriction of
global additive characters unramified off the level.
The span calculation assumes neither this image
condition nor solvability at distance two. It
does not establish a flat family of flagged lifts.

\paragraph{Correcting all the adjacent corners.}
Under the preceding arithmetic hypotheses the
torsion image condition just isolated can be
satisfied after a common finite enlargement.
Keep the full cyclotomic elements at all primes
over $p$. Let $q$ be the order of the global
$p$-power roots of unity and choose a generator
$\zeta$ of this group. At each $v\mid p$ the image
of $\zeta$ generates the torsion of $J_v$. Indeed
the local field already contains $\mu_q$ and the
element acts nontrivially on $\mu_{pq}$, excluding
any larger $p$-power order. The local lattice
calculation then gives the claim. These are finite
conditions in the stage comparisons.

Fix one edge at the current level $T$. Write
$\theta_v(\zeta)$ for evaluation at the geometric
reciprocity image of $\zeta$. We first prove
\[
                       \sum_{v\mid p}\theta_v(\zeta)=0 .
\]
Use the cyclotomic direction $s$ at the given point.
The matrix has corank one and the determinant has
zero derivative in this direction. On eliminating
an invertible complementary block over the dual
numbers the remaining scalar is therefore zero.
Thus the lower kernel vector lifts, giving the
bounded $b'$ of the lifting condition with $\xi=s$.
Here and below one can clear a common denominator
in that condition and divide it out in the fraction
field. With $t_v$ the splitting constant and
$t'_v$ its lower first variation, the cocycle
\[
       C_s(g,h)=s(g)e(h)-b'(g)\chi(g)^{-1}c(h)
\]
has the following restrictions:
\[
 C_s=s\smile\theta_v+
 \begin{cases}
  \mathrm d(-t'_v c)&\text{on the lower side},\\
  \mathrm d(t_v\chi^{-1}b')&\text{on the upper side}.
 \end{cases}
\]
These are the two lifting identities above, with
no local torsion vanishing assumed. The global
sum of local invariants after every separating
finite projection is zero. The moving places
give zero since $s$ vanishes there. Choose
$\beta^p=\zeta$ and use $\beta^q$ to identify
$\mu_p$ with $\mathbf F_p$. Then the Kummer
character of $\zeta$ is $s$, since
$g\beta/\beta=(\beta^q)^{(\epsilon(g)-1)/q}$.
In this order the local cup has invariant
$+\theta_v(\zeta)$ after projection: interchanging
the two degree-one factors reverses the minus sign
for geometric reciprocity. The separating forms
therefore give the displayed relation.

Choose on each $J_v$ over $p$ an additive map to
the coefficient domain sending $\zeta$ to
$-\theta_v(\zeta)$ and vanishing on a free
complement. This is possible in characteristic
$p$ because $p\mid q$. At the other old places
prescribe zero. The image lies in the finite
$\mathbf F_p$-span of the prescribed values.
The sum of these local maps kills the diagonal
torsion of the level units by the relation just
proved. We explain why this suffices although
the maps at the individual places need not lift
to integral characters.

As in the integral extension argument, choose
auxiliary lower moving primes whose residue
functionals form a basis of the dual of
$X_T/\langle x_0\rangle$, where $x_0$ is the class
of $\zeta$ among level units modulo $p$th powers.
Require every unequal pair of same-size subset
products to differ at each new Frobenius. Indeed
each basis lift in $\ker\epsilon$ can be varied
within its open elementary coset there, and the
finitely many forbidden kernels have empty interior.
At precision $p$ the negative of the sum of the
old prescriptions on $X_T$ factors through this
quotient. Expand it in the basis with coefficients
in the finite span just described. Use those
coefficients times the residue characters on the
new unit groups. The combined functional now
kills all old level units. The supported idèle
presentation with full old factors and new unit
factors therefore gives a global additive character
$\lambda$ unramified outside the enlarged level,
with exactly the prescribed old restrictions.
This is the exponent-$p$ presentation applied
coordinatewise. The basis of residue functionals
works simultaneously for all edges.

Replace $e$ by $e+\lambda$ and $E$ by $E-\lambda$.
The global corner law persists by additivity and
each $\theta_v$ changes to $\theta_v+\lambda$,
which kills the full local torsion at $p$.
The diagonal characters already kill this torsion
by absence of nontrivial $p$-power roots in a field
of characteristic $p$. At each new prime the old
adjacent cocycles are unramified and locally split:
one obtains the splitting constant by dividing
the Frobenius value by the corresponding nonzero
character difference and using topological
generation modulo inertia. The moving primes
impose no additional wild corner equation.
Separation, regularity and the smooth list persist
by the preceding inflation arguments. This solves
the adjacent torsion equations. Higher entries and
the prescribed reductions of the local changes of
basis require separate arguments.

\paragraph{Solving the higher entries with local splitting.}
We now solve the monotone array multiplication laws
in every distance over the fraction field, with
bounded continuous entries. On the lower side we
require the forward triangular array to be locally
conjugate to its diagonal by an upper unitriangular
matrix, and on the upper side we require the same
for the reverse array in reversed order. Here the
two triangular arrays share the diagonal. Projection
to either triangle preserves multiplication by the
monotone formula. We do not prescribe reductions
of the conjugating matrices.

First consider an ordinary good stage and a finite
local coefficient algebra $R$ over $\mathbf F_p$
with a continuous character as in the square
construction. Use the relative complex there with
the chosen splitting side and denote its cohomology
on a finite $R$-module $P$ by $H^i_*(P)$. For the
square presentation $M$ of the normalized pairs,
\[
                 (\det M)H^2_*(P)=0 .
\]
Here is a justification that includes nonfree
targets. The relative complex has zero degree-zero
cohomology and vanishes in cohomology above degree
two, with Euler characteristic zero, by the earlier
relative calculation. Its proof for residue
coefficients extends by a composition series, since
continuous cochains on finite modules lift through
surjections by a set section.

Thus $H^2_*$ is
right exact and additive, and
\[
 |H^2_*(P)|=|H^1_*(P)|=|\ker M_P|
                      =|\operatorname{coker} M_P|.
\]
For $L=H^2_*(R)$ the natural map
$L\otimes_R P\to H^2_*(P)$ induced by the maps
$R\to P$ is an isomorphism on finite free modules,
hence on all finite modules by right exactness
and finite presentations. Put $Q=\operatorname{coker}M$.
Taking $P$ to be the $\mathbf F_p$-dual of any
finite $R$-module $U$ and dualizing the tensor
products gives equal numbers of maps from $L$
and $Q$ to $U$. Subtracting the numbers with
proper image by induction on $|U|$ gives equal
numbers of surjections. Taking $U=L,Q$ gives
surjections both ways, hence $L\simeq Q$. The
adjugate kills $Q$ by the determinant, proving
the assertion.

Fix an ordered interval from $i$ to $j$ of distance
$h\ge2$, in either direction, with shorter entries
already constructed. Let $D$ be the compact
coefficient domain of the tuple. For this step
multiply every distance-$l$ entry already constructed,
including the local unipotent entries, by $a^l$
with one nonzero $a\in D$ clearing their bounded
denominators. This respects all path products and
can be undone over the fraction field. Work on the
interval in its chosen order, modulo the extreme
corner. Its triangular representation is denoted
by $Y$, and the local equations on the splitting
side are $Y(g)K_v=K_v\operatorname{diag}Y(g)$
modulo that corner. The adjacent splittings supply
the start of this induction.

Lift $Y(g)$ and $K_v$ by putting zero in the
corner, writing hats for these lifts. With $E_{ij}$
the corner matrix unit, define $F,L_v$ by
\[
 \begin{aligned}
 \widehat Y(g)\widehat Y(g')&=(1+F(g,g')E_{ij})
                                          \widehat Y(gg'),\\
 \widehat Y(g)\widehat K_v&=(1+L_v(g)E_{ij})
                       \widehat K_v\operatorname{diag}Y(g).
 \end{aligned}
\]
Conjugation on the corner multiplies by
$\alpha_i/\alpha_j$. Associativity of three lifted
matrices gives $\mathrm dF=0$ for this action.
Applying the two identities to
$\widehat Y(g)\widehat Y(g')\widehat K_v$ gives
$F(g,g')+L_v(gg')=L_v(g)+
(\alpha_i/\alpha_j)(g)L_v(g')$ locally.
Hence $(F,(L_v))$ is a relative two-cocycle.
Multiplying the lifts on the left by corner
elements with coefficients $u(g),s_v$ adds
$(\mathrm du,(\operatorname{res}_v u+\mathrm ds_v))$
to the defects. The sign agrees with the relative
differential on $(u,(-s_v))$.

Let $d\in D$ be the evaluated determinant for this
splitting problem. It is nonzero by the forward
nonadjacent nonvanishing, using the transpose
comparison with inversion in the reverse direction.
For every $m$ reduce the data modulo
$\mathfrak m_D^m$, a finite ring $R$. The partial
representation takes values in a finite $p$-group:
the diagonal reduces to one, and the strictly
triangular kernel has a filtration by additive
groups. Transport it to the stages by the finite
coordinate comparison. The local equations and
ramification conditions hold there on a large set
by the stabilizer and inertia comparisons. The
stage square matrices specialize to the chosen
matrix modulo this precision on a large set by
their construction, taking the square construction
for the opposite side separately when necessary.
The finite annihilation just proved therefore gives
solutions there of
\[
      \mathrm du=-dF,\qquad
      \operatorname{res}_v u+\mathrm ds_v=-dL_v .
\]

These solutions transport back even
though $u$ is not generally a cocycle. On the
finite group of partial arrays with diagonal
reducing to one, the zero-corner section defines
the same factor set $F$ by the first identity.
Use pairs $(X,z)$ with product
\[
 (X,z)(X',z')=(XX',z+(\alpha_i/\alpha_j)(X)z'
                                      +dF(X,X')),
\]
where the character here means the ratio of the
two diagonal entries. This is a finite $p$-group
by the cocycle identity and normalization, and
the pair of the partial representation and $u$
is a homomorphism. It is unramified outside the
level since the relative problem used the group
unramified there. The bounded core comparison
used for the symbol solutions applies verbatim
to this finite group. Its first component recovers
the given partial representation by density, and
the finitely many local constants and equations
pass by the local image comparison.

At each precision the set of solutions is finite:
differences of the global terms are cocycles
with fixed finite action, hence determined by
finitely many generators of the maximal pro-$p$
quotient unramified outside the level via the
semidirect product. The constants have finite
targets. The nonempty finite solution sets admit
a compatible choice by compactness, since any
finite set of reduction conditions can be met
from its largest precision. This gives continuous
$D$-valued solutions. Divide $u,s_v$ by $d$ and
correct the two lifts. This kills both defects
and requires only a fixed denominator, even when
$d$ was not a unit. Undo the initial scaling.
Intervals of equal distance share only shorter
data, so the construction proceeds simultaneously
and terminates. The adjacent corners are unchanged
since their laws use only adjacent entries and
the diagonal. We have obtained the asserted array
and hence full span. This argument does not
control the integral intertwining matrix or the deformation
away from zero parameters.

\paragraph{The field-valued flag above the torus point.}
Fix the desired orientation: upper triangular at
every moving prime and at one of the two sets of
primes over $p$, lower triangular at the remaining
primes over $p$. Here triangularity refers to the
array after local conjugation. We verify that the
preceding construction gives this flag over the
fraction field at zero parameters, with the
algebraic determinant for the indicated splitting
conditions. We use the good-level comparisons on
both sides as before.

Use the algebraic determinant for forward symbols
split at the primes outside the distinguished
$p$-adic half, thus including every moving prime
on the lower side. Keep the original order of the
characters. Although this splitting kills the
forward triangle off the diagonal at moving primes,
we also need a conjugator killing the reverse one
there. Both exist for the following local reason.

At a moving prime with trivial relative cyclotomic
action every finite $p$-group image of the relative
decomposition group arising in the finite array
comparisons is abelian. Indeed at a fixed precision
the group and its local images are represented at
the stages. For any fixed $a$ the relative residue
cardinality is one modulo $p^a$ on a large set,
by testing a sequence of relative Frobenius lifts
on the constant cyclotomic quotient. The residue
characteristic is different from $p$. In a finite
local $p$-group quotient wild inertia therefore
dies, tame inertia is cyclic and arithmetic
Frobenius acts on it by the residue cardinality,
as proved above by the uniformizer filtration.
Choose $p^a$ at least the order of the finite
group. Frobenius then centralizes inertia and the
quotient by inertia is cyclic, proving commutativity.
Apply this to the finite reductions of each triangle
after the distance scaling used above. Commutativity
passes to the limit and survives undoing the scaling.

At each such prime one local element separates
all diagonal characters simultaneously by the
finite kernel avoidance argument. Its reverse
triangle is lower triangular with distinct diagonal
entries. It is diagonalized by a lower unitriangular
matrix: in the column for index $i$ put zeros
above $i$ and one at $i$, then solve each successive
eigenvector equation by dividing by the difference
of the corresponding diagonal entries. Every other
reverse triangle commutes with this one, hence is
diagonal in the same basis. The forward projection
of this conjugator is the identity. This gives
the required upper triangular form while retaining
the determinant and all the original ratio conditions.

To check the full zero-parameter multiplication,
for a cut after $j$ write $X_+$ for the upper
triangular projection of an array $X$ restricted
to indices greater than $j$. Its determinant is
the product of those diagonal entries. In the
ordinary matrix specialization a below-diagonal
entry $(i,l)$ has weight $\prod_{l\le a<i}t_a$.
In the trailing block of a product the terms
passing through $l\le j$ have a factor $t_j$.
After removing it and setting all parameters to
zero only $i=j+1,l=j$ survive, so the cross
matrix $B$ has just the possible row
$B_{j+1,k}=X_{j+1,j}Y_{j,k}$. The coefficient
of $u$ in $\det(X_+Y_++uB)$ is
\[
 X_{j+1,j}Y_{j,j+1}
             \prod_{a>j+1}X_{aa}Y_{aa}.
\]
Indeed only the first column of that row has a
possibly nonzero cofactor by triangularity. This
is exactly the extra term of the corner law,
the other terms being the two corners multiplied
by the opposite trailing minors. Thus there are
no missing contributions from longer intervals.

At a prime over $p$ take the unitriangular change
of basis $K_v$ from the splitting of the triangle
to be killed. Give this change zero corners.
Its ordinary triangular inverse with zero corners
is also its inverse for the extended law, since
the cross term for two matrices in the same
triangle vanishes. Conjugating by $K_v^{-1}$
on the left and $K_v$ on the right kills that
triangle off the diagonal and leaves the opposite
projection unchanged. On each edge this is exactly
the three by three calculation above: the adjacent
entries of $K_v$ are $-t_v$ in the forward position
on a lower place and $t_v$ in the reverse position
on an upper place, by the splitting equation.
Thus the normalized local corner is $-\theta_v$.
In particular on local torsion the diagonal is
one and every corner vanishes. At moving primes
keep the chosen basis equal to the identity and
use the separate lower unitriangular conjugator
from the reverse splitting to exhibit upper
triangularity. All these changes preserve the
diagonal.

Finally take the compact tuple domain $D$ as
base and $k=\operatorname{Frac}D$ as target.
The latter is an Artinian local ring. Continuity
here means that each entry has values in a finite
$D$-module in $k$ and is locally constant modulo
every maximal-ideal power times that module.
The bounded constructions give precisely this
property, including after multiplication by a
fixed denominator inverse. The torus evaluation
itself comes from a local map to $D$, since the
characters reduce to one. Its local coordinates
are the displayed diagonal characters by reciprocity.
Evaluating on any global lift through the local
product gives the global diagonal, independently
of the lift by the unit equations. The arrays
span over $k$ by the preceding span argument,
all parameters vanish, and the array with corners
is the identity on inertia off the level. Hence
we have a field-valued flag above the regular
torus point. Its ordinary upper triangular matrix
has reverse characteristic polynomial
$\prod_i(1-\alpha_i(g)X)$. Identifying these
polynomials with Hecke polynomials requires a
separate automorphic comparison. This verification
does not give a prescribed integral intertwining matrix, a flat
deformation or an interior point.

\paragraph{The conditional Hecke comparison over a field.}
At this particular point the polynomial comparison
can be reduced to three hypotheses on the automorphic
side. To state the reduction, a sheet is specified
by an ideal in the coefficient ring of a torus
point, with membership meaning that the ideal
vanishes. Denote the proposed Hecke polynomial
at a prime $w$ outside the level by $H_w(x;X)$.
Let $x_m$ be the first $m$ coordinates of the
tuple above, $1\le m\le n+1$. Assume the following
properties at this level.
\begin{enumerate}
\item The sheet ideal is proper at the field point
$x_{n+1}$ with the constructed smooth consecutive
zeros and global character relations.
\item At a point $x_m$ on the sheet with $m>1$
whose last coordinate is trivial on the level
units, truncation lies on the sheet and
\[
 H_w(x_m;X)=H_w(x_{m-1};X)
                (1-\alpha_{m-1}(\phi_w)X).
\]
\item At rank one on the sheet the polynomial is
$1-\alpha_0(\phi_w)X$.
\end{enumerate}
Here $\phi_w$ is geometric Frobenius. The first
ideal is zero since the target is a field. Each
coordinate kills the level units by construction.
Successive truncations therefore lie on their
sheets, and substitution up from rank one gives
\[
 H_w(x_{n+1};X)=\prod_{i=0}^n(1-\alpha_i(\phi_w)X).
\]
This equals the reverse characteristic polynomial
just computed. In particular comparison over a field
requires no uniqueness of flags over nonreduced
rings once these hypotheses are available. Properness
over a local Artinian ring alone would not suffice:
the ideal $(u)$ in $k[u]/(u^2)$ is proper and
nonzero. Neither the automorphic hypotheses nor a
bound on the augmentation order of the level
determinant follows from this argument.

\paragraph{A two-moment criterion for the first hypothesis.}
For these field points one can deduce the first
hypothesis directly from a rank-one identity and the
following same-level measure hypotheses. Write
$A$ for the abelian pro-$p$ level quotient,
$Z$ for the algebraic determinant modulo $p$,
and $\ell_{ij}$ for evaluation at
$\alpha_i/\alpha_j$ in $k$. Use
$s=(\epsilon-1)/q\bmod p$, an additive character
of $A$. For $\mu\in k[[A]]$ put
\[
 a(\mu)=\operatorname{aug}(\mu),\qquad
 b(\mu)=\int_A s\,\mathrm d\mu .
\]
The integral is a finite sum at the quotient
by $\ker s$. Write $\mathcal S_m$ for the sheet
ideal at $x_m$. Assume the following.
\begin{enumerate}
\item At rank one $\mathcal S_1$ is generated
by the evaluated level-unit and torsion differences.
\item For each $1\le j\le n$ a measure $L_j$
is available with the reduction formula
\[
         L_j=U_j\prod_{i<j}\mathcal T_{\ell_{ij}}(Z)
                      \quad\text{in }k[[A]],
             \qquad U_j\in k[[A]]^\times .
\]
Here $\mathcal T_\ell$ is the diagonal substitution,
sending $[g]$ to $\ell([g])[g]$. The normalization
uses the inverse of the last character in the
variable of the measure, so multiplying by the
$i$th character gives the displayed ratio. A
reduction formula modulo the earlier coordinate
unit differences suffices because they evaluate
to zero.
\item If $\mathcal S_j=0$ and the last coordinate
of $x_{j+1}$ kills level units and the tuple kills
torsion, then
$\mathcal S_{j+1}=(a(L_j),b(L_j))$.
\end{enumerate}
These assumptions concern the selected points and
their truncations. Each truncation retains exactly
the consecutive forward zeros and their smoothness
because the columns retained have the same sets of
earlier indices. The equal-size separation likewise
restricts. Every torsion element maps to one because
its order is a power of $p$ and $k$ is a field of
characteristic $p$. Thus the rank-one ideal is zero.

To compute the two generators, the map
$\mu\mapsto a(\mu)+u b(\mu)$ into $k[u]/(u^2)$
is multiplicative: on the finite quotient the
weight is the character $1+us$. For any $\ell$,
\[
 a(\mathcal T_\ell(Z))+u b(\mathcal T_\ell(Z))
            =\ell(Z)+u\ell(\partial_s Z).
\]
Indeed at any finite quotient $A/H$ the coefficient
at $gH$ after diagonal substitution is $\ell$
applied to the part of $Z$ supported on $gH$.
These parts are defined by grouping coefficients
on every finer finite quotient. Their convolution
respects the coset grading, and summing over fibres
gives compatibility on passing to coarser quotients.
Taking $H=\ker s$ proves the identity without any
assumption of continuity into a discrete field.

The factor $i=j-1$ has both coefficients zero.
All other factors have nonzero constant coefficient,
so their images and the image of $U_j$ are units
in the dual numbers. In particular the two moments
vanish, independently of the unit normalization.
The third hypothesis now gives $\mathcal S_{j+1}=0$
inductively. This proves sheet membership at every
truncation under the stated hypotheses and gives the
preceding Hecke comparison with its two polynomial
hypotheses. The measure identities remain separate
hypotheses. We next arrange the arithmetic level
conditions at which they are needed.

\paragraph{A common level with the augmentation bound.}
Under the same bounded arithmetic comparisons
we can enlarge the level of the field-valued flag
so that, writing $W$ for the final level,
\[
 \begin{split}
 &\{\eta:K\to\mathbf F_p\text{ continuous additive,
 unramified off }W,\ 
 \eta|_{D_v}=0\text{ at every moving }v\in W\}
       =\mathbf F_p s,\\
 & z_W\notin I_W^{|W|-1}.
 \end{split}
\]
Here the second assertion uses the free quotient
modulo $p$ of the earlier order calculation. The
local cyclotomic elements on both sides are
unchanged. All new primes can be taken lower for
the determinant, with upper triangular local form
for the flag. We claim this for a chosen enlargement,
without asserting that the order bound persists
under arbitrary further enlargement.

Throughout, require every quotient of distinct
equal-size subset products to be nontrivial on
the new Frobenius elements. These finitely many
characters have infinite image on $\ker\epsilon$
by the local separation already proved. Therefore
their avoidance conditions meet every nonempty
open set there, including open sets in a finite
index open subgroup.

First consider the finite dimensional space in
the first line at the current level. It contains
$s$. Any element outside that line is nonzero on
$\ker\epsilon$, since the cyclotomic image is
procyclic with first character $s$. Choose a new
moving prime detecting this element by the diagonal
Frobenius construction with the avoidance just
specified. Every character in the new space kills
the entire new decomposition group, so is already
unramified off the old level. Thus the dimension
strictly drops. Iteration gives the first assertion,
which persists through every further deep addition
by the same inertia argument.

Now adjoin a lower pair with equal old Frobenius
classes, taking the commutator parameter to be one
and imposing the same avoidance. Its signed integral
character reduces to a nonzero $\psi$ by its inertia
values and is zero at all old places. In particular
it kills both cyclotomic elements. Its restrictions
lift integrally, the chosen groups have free rank
at least two and every split group has at least
the valuation direction. Apply the earlier rigidity
construction to this $\psi$. In the dimension
decrease at split primes the selection sets are open in
$\ker\epsilon\cap\ker\psi$, of finite index in
$\ker\epsilon$. In the last integral extension
the required elementary cosets with nonzero
$\psi$ value are open in $\ker\epsilon$. Hence
both selections retain the avoidance conditions.

At the resulting $W$ write $a,b$ for the numbers
of nonsplit and split primes for $\psi$. The
rigidity argument and the split-variable argument
give, respectively,
\[
 \operatorname{ord}_X Y(z_W)(X,X^{p-1})\le a+pb-2,
 \qquad U^b\mid Y(z_W).
\]
The auxiliary primes used merely to prove the
second divisibility need not be included in $W$.
Membership in $I_W^{|W|-1}$ would force divisibility
also by $X^{a+b-1}$, hence order at least $a+pb-1$
after substitution. This proves the second assertion.
Only the calculation on the original field is needed,
so no comparison with a cyclic extension enters here.

Finally inflate the torus point. The Euler formulas
preserve the consecutive zeros, smoothness and
nonzeros by the singleton conditions; the full subset
conditions preserve regularity by the descent above.
Keep the same array and corners. At the new places
they are unramified, and a separating Frobenius
gives the required lower unitriangular conjugator
by the earlier eigenvector calculation. Thus the
two arithmetic conditions hold for the very level
carrying the separated flag. No sheet identity has
been used to select it.

\paragraph{A shorter criterion for the Hecke polynomial alone.}
One can avoid the second moment if the polynomial is
wanted on the support of a cyclic module before
saturating by the boundary. Here are the exact
operator hypotheses needed for this variant. Work over
the same field $k$. At each $x_j$ suppose the
chosen top degree module is cyclic with annihilator
$D_j\subset k$. Thus it is isomorphic to $k/D_j$
by sending $1$ to a generator. Assume $D_1=0$
and the rank-one formula above. For $1\le j\le n$
assume the following whenever $D_j=0$.
\begin{enumerate}
\item The scalar $m_j$ of the zeta operator twisted
by the inverse last character on this module is
\[
 m_j=c_j\prod_{i<j}\ell_{ij}(K),
\]
where $K$ is the rank-one analytic element in the
same coefficient algebra as $Z$, and $c_j\in k$.
Assume $K\in(Z)$ there. In fact it suffices that
$\ell_{j-1,j}(K)=0$.
\item For a local ring $B$ mapping to $k$ by $g$,
let $P,Q$ be ideals extending under $g$ to
$D_j,D_{j+1}$ respectively. Let $J$ be generated
by the lifted last-coordinate unit differences,
so $g(J)=0$. Assume the rank comparison
\[
 Q+J=P+J+(M+qM'),\qquad g(M)-m_j\in D_j
\]
for $M,M'\in B$, with $q$ a positive power of $p$.
\item When both modules survive, the boundary
comparison intertwines the upper Hecke coefficient
of degree $r$ with the lower operator of degree $r$
minus $\alpha_j(\phi_w)$ times the lower operator
of degree $r-1$, through a nonzero linear map
between the two modules. Take missing coefficients
to be zero.
\end{enumerate}
Indeed the adjacent zero gives $m_j=0$ because
evaluation is multiplicative. Extending the ideal
equality to $k$ gives
$D_{j+1}=D_j+(m_j)$, since $g(q)=0$ and changing
a generator by an element of $D_j$ preserves this
sum. This argument uses only extension of sums
of ideals and requires no flatness. Hence all the
modules survive by induction. Each is now a line.
In bases of the two lines the intertwining map is
multiplication by a nonzero scalar. Cancelling it
gives the asserted coefficient recursion, hence the
same product polynomial as before.

This proof requires only a scalar factorization at
the selected twist, even without a choice of a
measure at all twists. The factorization and the
rank comparison are independent requirements here.
In particular one cannot recover the second moment
by comparing $M$ and $M+qM'$ in $k$. For example,
if $s(g_0)\ne0$, the element $[g_0]-[1]$ has zero
augmentation and nonzero moment $s(g_0)$. Thus the
single equation on this support does not by itself
give the two equations for the sheet.

\paragraph{A finite criterion for the rank-one divisibility.}
We give an equivalent criterion for $K\in(Z)$ after
reduction to characteristic $p$. It does not require
an integral equality of principal ideals. Let $A$
be the finitely generated abelian pro-$p$ group
above, let $A_r=A/A^{p^r}$ and put $R_r=k[A_r]$.
Use a common coefficient field for $K,Z$, extending
the evaluations to this algebra when needed. Write
$K_r,Z_r$ for their images in $R_r$. Then
\[
 K\in Zk[[A]]
 \quad\Longleftrightarrow\quad
 \forall r,\ \forall h\in R_r,\quad
 Z_r h=0\ \Longrightarrow\ [1](K_r h)=0 ,
\]
where $[1]$ here extracts the coefficient of the
identity. It suffices to consider an unbounded set of
$r$. In particular a different nonzero scalar
normalization of the analytic masses at each
quotient under consideration makes no difference.

Indeed the pairing $(b,h)\mapsto[1](bh)$ is perfect,
since the group basis pairs with its inverse basis.
Multiplication by $Z_r$ is self-adjoint for this
pairing. Its image annihilates its kernel and has
the dimension of the orthogonal complement of the
kernel by rank-nullity. The criterion therefore says
precisely that $K_r=Z_r b_r$ for some $b_r\in R_r$.
Pushing down supplies solutions at every smaller
index. For fixed $r$ the images in $R_r$ of the
solution sets at indices $t\ge r$ form a decreasing
sequence of nonempty affine subspaces. They stabilize
by finite dimension. Write $C_r$ for the stable image.
The projection $C_{r+1}\to C_r$ is onto, since both
images can be computed at one sufficiently large $t$.
Lifting successively gives a compatible multiplier.
The subgroups $A^{p^r}$ are open by finite generation
and cofinal because every finite quotient has finite
$p$-power exponent. Thus the multiplier belongs to
$k[[A]]$ and proves divisibility. The reverse
implication follows by multiplication. This also
explains why no continuity of a field evaluation
on $k[[A]]$ is needed.

Explicitly, writing $z_r(a),k_r(a)$ for the masses,
the outstanding finite assertion is that every
function $f:A_r\to k$ satisfying
\[
 \sum_{a\in A_r}z_r(a) f(ab)=0
                  \quad(b\in A_r)
 \quad\text{also satisfies}\quad
 \sum_{a\in A_r}k_r(a) f(a)=0 .
\]
Take $h=\sum_a f(a)[a^{-1}]$ and extract the
identity coefficient of $[b]Z_rh$ to obtain the
first family. This is stronger than evaluating just
ordinary character values. For $A_r=C_p$ with
generator $t$, take $Z_r=([t]-1)^2$ and
$K_r=[t]-1$. Every field character in characteristic
$p$ is trivial, yet $h=([t]-1)^{p-2}$ kills $Z_r$
and $[1](K_rh)=(-1)^{p-1}\ne0$, since the group
algebra is $k[u]/(u^p)$ with $u=[t]-1$.
The criterion isolates the needed comparison of masses.
It does not establish that comparison for the
analytic element.

\paragraph{Why the exponent in the comparison matters.}
Write $P_a[g]=[g^a]$ for $a\in\mathbf Z_p^\times$
on an abelian pro-$p$ group. This gives an algebra
automorphism on each finite group ring and hence
on the inverse limit. If $K$ is associated to
$P_a Z$, evaluating $K$ at a character evaluates $Z$ at
the character precomposed with the power map.
Although the power map permutes the characters,
it need not preserve the existence of the adjacent
extensions used above.

Here is an example for every odd $p$. Put
$D=\mathbf F_p[[t]]$, $L=\mathbf F_p((t))$ and
$H=\mathbf Z_p^2$ with generators $x,y$. Define
$\chi(x)=1+t$ and $\chi(y)=1+t^2$ by continuous
exponentiation. Indeed both units have $p^m$-th
powers tending to $1$. Form
$G=(D,+)\rtimes H$ with action by $\chi$.
This is pro-$p$, since modulo $t^r$ the action
factors through $H/p^mH$ for $p^m\ge r$, and these
finite semidirect products recover $G$ in the limit.
Inflate $\chi$ to $G$. The map $(v,h)\mapsto v$
is a continuous cocycle for $\chi$, nonzero on the
commutator of $x$ with $1\in D$, which gives $t$.

For a cocycle with coefficients in $L$ acted on by
$\chi^a$, restriction to $D$ is an additive map $f$,
and the cocycle law applied to conjugation gives
$f(\chi(h)v)=\chi(h)^a f(v)$. Thus
\[
 f(tv)=((1+t)^a-1)f(v),\qquad
 f(t^2v)=((1+t^2)^a-1)f(v).
\]
If $f\ne0$, iteration forces
$((1+t)^a-1)^2=(1+t^2)^a-1$.
The coefficient of $t^2$ gives $\bar a^2=\bar a$,
hence $\bar a=1$. If $a\ne1$, write
$a=1+p^m b$ with $m\ge1$ and $b$ a unit.
Put $d=p^m$. By Frobenius and continuity
$(1+t)^a=(1+t)(1+t^d)^b$, so the left side has
coefficient $2\bar b$ at $t^{d+1}$, whereas the
right side agrees with $t^2$ through degree $2d-1$.
This is impossible. Therefore for $a\ne1$ every
such cocycle factors through $H$. Commuting $x$
with $h$ there gives
\[
 (\chi(x)^a-1)c(h)=(\chi(h)^a-1)c(x).
\]
The first factor is nonzero, so the cocycle is a
coboundary. In particular even an exponent
arbitrarily close to $1$ can destroy nonsplitting.
This example concerns abstract pro-$p$ groups and
does not assert failure for the arithmetic group.

\paragraph{Removing the power under a rigidity hypothesis.}
The normalization can instead be addressed before
reduction modulo $p$. Suppose over a characteristic
zero coefficient domain that at each level of a
family we have analytic and algebraic elements
$K,Z$ and their opposite-side counterparts $K',Z'$.
Assume fixed unit exponents $a,b$ with
$K\sim P_a Z$ and $K'\sim P_b Z'$, where $\sim$
means association. Assume also
$K\sim\iota K'$ and $Z'\sim\iota Z$, with
$\iota[g]=\epsilon(g)[g^{-1}]$ a coefficient-linear
involution and $\epsilon$ a continuous character
into $1+p\mathbf Z_p$ of infinite image. Then
\[
 P_a Z\sim(\iota P_b\iota)Z,\qquad
 (\iota P_b\iota)[g]=\epsilon(g)^{1-b}[g^b].
\]
Indeed apply the three operators successively,
using $\epsilon(g^b)=\epsilon(g)^b$, and use
preservation of units. Assume the following
rigidity for this family: if the images of $Z$
under $[g]\mapsto c_i(g)[g^{a_i}]$ are associated
at every level for two fixed unit exponents and
compatible twists trivial on $\ker\epsilon$, then
either the twists and exponents agree or the
product of the twists is $\epsilon$. Apply this
with twists $1,\epsilon^{1-b}$. The product
alternative would give $\epsilon^b=1$, impossible
because raising to $b$ is invertible. Equality
gives $\epsilon^{1-b}=1$, hence $b=1$ since a
nonzero $p$-adic exponent is a unit times a power
of $p$ and a polynomial has only finitely many
roots in a field. Thus $a=b=1$. This deduction
leaves the rigidity statement and the two
comparisons up to powers as substantive hypotheses.

\paragraph{A criterion for rigidity using auxiliary primes.}
We give the algebraic argument and specify the
arithmetic data it requires. Suppose both alternatives
in the rigidity statement fail. Use indices $i=1,2$
for the two substitutions $\tau_i$ with parameters
$(c_i,a_i)$. Let $W$ be a characteristic zero
coefficient domain containing $\mathbf Z_p$, and
$L$ the fraction field of $W[[X]]$. Take a nonzero
additive character $m:G\to\mathbf Z_p$ of the
underlying group. The four characters over $L$
\[
 \chi_i(g)=c_i(g)(1+X)^{a_i m(g)},\qquad
 \epsilon/\chi_i\qquad(i=1,2)
\]
are pairwise distinct. Indeed
$(1+X)^{a+b}=(1+X)^a(1+X)^b$ for $a,b\in\mathbf Z_p$,
by the polynomial binomial identity in each degree.
Since
$\chi_i(g)=c_i(g)\bigl(1+a_im(g)X+O(X^2)\bigr)$,
the constant coefficients determine $c_i$, and the
ratio of linear to constant coefficient at any $g$
with $m(g)\ne0$ determines $a_i$. Equality within a dual pair would
give $a_i=-a_i$. Equality between the two original
characters or between their duals gives identical
parameters. A cross equality gives $c_1c_2=\epsilon$.

Here are sufficient data at one common enlarged
level with abelian quotient $A$ through which
$m,\epsilon,c_i$ factor. Write $R=W[[A]]$ and
assume the substitutions and specializations below
are defined on the completed rings. In particular
let $f([g])=(1+X)^{m(g)}$. Suppose the algebraic
element has expansions for $i=1,2$ of the form
\[
 Z=\sum_{I\subseteq Q}D_{i,I}
   \prod_{q\in I}([\sigma_q]-1)
   \prod_{q\notin I}(1-[\phi_q]),\qquad
 f(\tau_i D_{i,I})=u_i V_i(I),
\]
where $Q$ is a finite index set of size $n$,
$D_{i,I}\in R$, $u_i\in L^\times$ is independent
of $I$, and $V_i$ is the vector of determinants
from the local conditions for $\chi_i$. The marked
inertia and Frobenius elements $\sigma_q,\phi_q$
are in $\ker m\cap\ker\epsilon$. Suppose that for
every $J\subseteq Q$ there is an additive direction
$d_J:A\to\mathbf Z_p$ with
\[
 d_J(\sigma_q)=\mathbf1_J(q),\qquad
 d_J(\phi_q)=-\mathbf1_{Q\setminus J}(q)
 \qquad(q\in Q).
\]
A free quotient in
which they map to the standard basis suffices by
linear combination of coordinates. Use the
specialization
\[
 f_J([g])=(1+X)^{m(g)}(1+Y)^{d_J(g)}
                \quad\text{into }W[[X]][[Y]] .
\]
Assume its reduction at $Y=0$ is $f$.

In $f_J\tau_i$ the two factors for $q$ have zero
constant term in $Y$, since the twists are trivial
on $\ker\epsilon$. Their linear coefficients are
$a_i\mathbf1_J(q)$ and $a_i\mathbf1_{Q\setminus J}(q)$,
respectively, the second sign coming from
$1-[\phi_q]$. Every summand has order at least $n$.
At degree $n$ only $I=J$ can contribute, giving
$a_i^n u_i V_i(J)$ even when this number is zero.
If $\tau_1 Z=v\tau_2 Z$ for a unit $v$ at this
level, comparison yields
\[
 V_1(J)=\frac{f(v)a_2^n u_2}{a_1^n u_1} V_2(J)
                  \qquad(J\subseteq Q).
\]
The crucial point is that the level and the unit
were fixed before varying $J$.

\paragraph{How two more coordinates detect a contradiction.}
Suppose for some $J$ with $V_1(J)\ne0$ and
distinct $w,z\notin J$ the two vectors have
charts given by matrices $B_i$:
\[
 V_i(J\cup I)=V_i(J)\det B_i[I,I]
                   \qquad(I\subseteq\{w,z\}).
\]
Here the matrix is expressed in coordinates where
the selected rows are the identity and the
alternative rows are those of $B_i$. The formula
then follows by expanding along the unchanged
identity rows, with identical deleted row and
column indices. Proportionality forces $V_2(J)\ne0$
and equality of both diagonal entries and the
two principal determinants. Subtracting gives
\[
 B_1(z,w)B_1(w,z)=B_2(z,w)B_2(w,z).
\]

We describe the arithmetic datum that violates
this equality. Suppose before adjoining
$z$ there are four cocycles $h_j$ with the four
distinct characters above in the indicated paired
order. Suppose their restrictions to a common
normal subgroup $N$ in the kernels of the four
characters are all nonzero. Then one can find
$\gamma\in N$ with
$h_1(\gamma)h_2(\gamma)\ne h_3(\gamma)h_4(\gamma)$.
Indeed the image of $N$ under the tuple is an
additive subgroup of $L^4$. Its linear span is
stable under the diagonal action by the four
characters, by the cocycle law for conjugation.
Write $\psi_j$ for the character of $h_j$ and
$\Delta(g)=\operatorname{diag}(\psi_1(g),\dots,\psi_4(g))$.
For $l\ne j$ choose $g_{jl}$ with
$\psi_j(g_{jl})\ne\psi_l(g_{jl})$. Then
\[
 \prod_{l\ne j}
 \frac{\Delta(g_{jl})-\psi_l(g_{jl})}{\psi_j(g_{jl})-\psi_l(g_{jl})}
\]
is the projection onto coordinate $j$.
Hence the span is all of $L^4$. The image
contains the integer span of four basis vectors.
A polynomial vanishing there vanishes identically
by successive univariate interpolation in
characteristic zero. Apply this to
$X_1X_2-X_3X_4$.

It remains an arithmetic requirement that the
initial chart and normalized classes exist and
that an added prime $z$ realizes these four values
as the two pairs of off-diagonal entries, while
preserving the chart and permitting the common
level and expansions above. Under these hypotheses
the displayed products differ, proving rigidity.
The interpolation argument alone gives a group
element, with no assertion that a prime realizes it.

\paragraph{Exact realization for bounded classes at a moving prime.}
We now supply the prime in the bounded quotient
model. Take $G=K$ there and let $T$ be the old
finite level, including all places over $p$ and
all previously marked places. We retain the
coordinate comparisons and finite generation of
$K/P_T$ from the Frobenius comparison above.
Take $\gamma\in N$ as just constructed, with
$m(\gamma)=0$ and $\epsilon(\gamma)=1$.
For the twists needed in the exponent argument
one may take $N=\ker m\cap\ker\epsilon$ provided
the restrictions of the classes are nonzero there.
Indeed both twists are powers of $\epsilon$.
In this case a nonzero cohomology class automatically
has nonzero restriction: otherwise its cocycle
descends to the abelian quotient $K/N$, on which
the character is nontrivial by the linear coefficient
condition. Commuting an element of nontrivial character
value with every other element shows that the
descended cocycle is a coboundary, as above.

Assume $m,\epsilon$ are continuous, unramified
outside $T$, with $\epsilon$ valued in
$1+p\mathbf Z_p$. Let $B=W[[X]]$ be separated
for powers of a proper ideal $\mathfrak b$ containing
$p,X$. Suppose each $h_j$ becomes a continuous
$B$-valued cocycle after multiplication by a nonzero
denominator, and vanishes on all inertia outside
$T$. Use the $\mathfrak b$-adic topology. This
boundedness holds, for example, for any class
represented by a finite linear combination over
$L$ of continuous integral cocycles, by clearing
the finitely many denominators.

Every such cocycle factors through $K/P_T$.
Indeed the four actions have pro-$p$ image since
they factor continuously through the image of
$(m,\epsilon)$ in $\mathbf Z_p\times(1+p\mathbf Z_p)$.
For the binomial factor, coefficients in every
fixed degree vary continuously with the exponent,
and terms of degree at least $r$ vanish modulo
$\mathfrak b^r$. Reduce the integral cocycle and
its character modulo $\mathfrak b^r$. Together
they give a homomorphism to the affine group
by $g\mapsto(v\mapsto\chi(g)v+h(g))$, with
$\chi,h$ denoting the reduced pair. The image
is finite by compactness and discreteness.
Its linear image is a $p$-group and the kernel
consists of translations killed by $p^r$, hence
it too is a $p$-group. Inertia outside $T$ acts
trivially, so $P_T$ is killed at each precision.
Separation and cancellation of the denominator
give the assertion. No finiteness of the residue
field is required.

To combine the two earlier prime constructions,
take decreasing open normal subgroups $N_r$ of
$K$ intersecting in $P_T$ as before. Choose nested
ambient coordinate kernels $M_r\subseteq N_r$
also killing the action on $\mu_{p^r}$. At each
fixed $r$ the finite tables realize the image of
$\gamma$ in a finite Galois group over $\mathbf Q$,
inside the subgroup for the stage field and
trivial on $\mu_{p^r}$, on a large set of stages.
Intersect the comparison sets through $r$ and
at stage $l$ use the largest available $r\le l$,
with arbitrary choices on the negligible exceptional
set. This precision tends to infinity along the
ultrafilter. By \cite[V, Theorem~3.23, p.~164]{Mil}
choose an unramified rational prime greater than
$l$, avoiding $p$ and the rational primes of $T$,
with arithmetic Frobenius conjugate to the inverse
of this image. Choose the prolongation so geometric
Frobenius equals the image. The cyclic decomposition
group in the finite quotient lies in the stage
field subgroup, so the relative residue degree is
one there. Its action on $\mu_{p^r}$ is trivial.

The resulting moving place $z$ thus has absolute
decomposition group contained in $K$ and killed
by $\epsilon$, by passage to each fixed coordinate
and closure. It avoids every old rational prime.
Its chosen relative geometric Frobenius $\phi_z$
satisfies $\gamma^{-1}\phi_z\in N_r$ for every
fixed $r$, hence belongs to $\gamma P_T$.
Consequently
\[
 m(\phi_z)=0,\qquad h_j(\phi_z)=h_j(\gamma)
                       \quad(1\le j\le4).
\]
Here $m$ also factors through $K/P_T$ by its
finite reductions. Changing the lift at this
prolongation does not affect these values.
In particular the two products remain unequal.
This is an exact statement for the moving place,
not a claim of simultaneous equality at an ordinary
prime of one fixed number field. Identifying these
values with entries in the enlarged charts still
requires the local conditions and their duality.

\paragraph{Preservation of the selected rows and the dual transpose.}
Here is the precise reduction to a dimension formula
and reciprocity. Work over $L$ with one character
$\chi$ and its Tate dual $\epsilon/\chi$ at a time.
Write $Q$ for the marked primes before adjoining $z$.
Use relaxed spaces $H_Q,H_Q^\vee$ of bounded
cohomology classes unramified outside the fixed
base level and $Q$, with complementary splitting
conditions at the base level and no conditions at
$Q$. The superscript denotes the space for the
Tate dual. At each marked prime suppose both
characters are trivial on the decomposition group.
Use coordinates
\[
 s_q(h)=h(\sigma_q),\qquad t_q(h)=h(\phi_q)
\]
for tame inertia of coordinate one and the chosen
geometric Frobenius. These are well defined on
classes because coboundaries vanish locally.
Use the same lifts on both sides. Write $H_Q^0$
and $(H_Q^\vee)^0$ for the kernels of all these
coordinates in the respective spaces.

Assume finite dimension and the two identities
\[
 \dim H_Q=|Q|+\dim (H_Q^\vee)^0,\qquad
 \dim H_Q^\vee=|Q|+\dim H_Q^0 ,
\]
also for $Q^+=Q\cup\{z\}$. Assume reciprocity in
the normalization
\[
 \sum_{q\in Q}
 \bigl(s_q(h)t_q(h')-t_q(h)s_q(h')\bigr)=0
 \qquad(h\in H_Q,\ h'\in H_Q^\vee)
\]
at both sets. A common reversal of Frobenius
negates the entire pairing. Adding a multiple of
the inertia coordinate to both Frobenius evaluations
at one prime leaves it unchanged. These checks
do not justify independent rescalings of inertia.

For $J\subseteq Q$ select $x_q=t_q$ on $J$ and
$x_q=s_q$ elsewhere, with $y_q$ the other coordinate.
Suppose the selected map $x:H_Q\to L^Q$ is
injective. It is an isomorphism by the first
dimension formula, which also gives
$(H_Q^\vee)^0=0$. The second gives
$\dim H_Q^\vee=|Q|$ since $H_Q^0=0$.
Put $D_J=\operatorname{diag}((-1)^{\mathbf1_J(q)})$.
Reciprocity reads
\[
 x(h)^tD_J y(h')=x(h')^t D_J y(h).
\]
If $x(h')=0$, surjectivity on the first side gives
$y(h')=0$ and then $h'=0$. Thus the dual selected
map is an isomorphism too.

Keep $J$ unchanged on adjoining $z$, so the
additional selected coordinate is inertia.
A class in the enlarged selected kernel vanishes
on this inertia generator. Its restriction to
inertia is additive because the action is trivial.
The normalized generator generates the maximal
pro-$p$ inertia quotient topologically: this
quotient is procyclic by the finite cyclic image
argument above, and the generator is nonzero
modulo $p$. The restriction factors through this
quotient by the finite affine image argument.
Thus the class is unramified at $z$, including all
conjugates by the cocycle law. It belongs to the
old selected kernel and is zero. The dimension
argument therefore applies unchanged to $Q^+$.
In particular the old class with selected vector
$e_w$ still has selected vector $e_w$ extended by
zero and is the unique such class on the enlarged
set, on either side.

Write $y=Bx$ and $y'=B^\vee x'$ in these enlarged
coordinates. Varying the two selected vectors
independently gives $D_J B^\vee=B^t D_J$. Hence
for $w,z\notin J$ the two Frobenius values at $z$
of the normalized classes are $B(z,w)$ and
$B^\vee(z,w)=B(w,z)$, with no minus sign.
The classes are nonzero even on cohomology since
their inertia values at $w$ are one.

Finally, if the determinant coordinates are computed
by appending the selected rows to a fixed surjective
constraint matrix $C:L^{d+|Q^+|}\to L^d$ whose
kernel is the relaxed space, they have precisely
the chart used above. Choose lifts of the standard
basis of $L^d$ and then the basis of the kernel
dual to the selected coordinate forms. In this
basis the top block is $(1_d,0)$ and the selected
bottom right block is the identity. Changing the
selection at $I$ replaces exactly those identity
rows by rows of $B$, so the ratio of determinants
is $\det B[I,I]$. The basis factor cancels.
This proves the chart calculation under the stated
presentation hypothesis. If only one of the two
original characters has an invertible selection,
assumed proportionality at the old set already
forces the other determinant there to be nonzero.
The dimension, reciprocity and presentation hypotheses,
and existence of a first invertible selection,
remain to be justified for the arithmetic spaces.

\paragraph{The reciprocity identity for the bounded classes.}
We prove the sum used above in the bounded quotient
model with the finite coordinate and orbit comparisons
of the moving prime construction. We use its marked
primes of relative degree one with stage completion
$\mathbf Q_\ell$ and trivial cyclotomic action in
the limit. Retain the assumption that both characters
are trivial on the marked decomposition groups.
At all other primes in the level at least one of
the two classes is locally a coboundary. We require
the classes and local splitting constants to admit
common denominators over $B$ as above. There are
only finitely many chosen local constants, so this
last requirement for constants is automatic in $L$.
Scale each cocycle and its constants to be integral.
The desired sum is bilinear and we can cancel the
two nonzero scaling factors at the end.

Write $h,h'$ for the integral cocycles with actions
$\chi,\chi'=\epsilon/\chi$. The cochain
\[
 F(g,k)=h(g)\chi'(g)h'(k)
\]
has coefficients in $B$ with action $\epsilon$.
Indeed expanding the cocycle laws cancels all terms
in $F(g,k)+F(gk,l)-F(g,kl)-\epsilon(g)F(k,l)$.
Use the differential
$\delta u(g,k)=\epsilon(g)u(k)-u(gk)+u(g)$.
Where $h(g)=(\chi(g)-1)b$, a primitive is
$u(g)=b h'(g)$. Where $h'(g)=(\chi'(g)-1)b'$,
a primitive is $u(g)=-h(g)\chi'(g)b'$:
substitution leaves $h(g)\chi'(g)(\chi'(k)-1)b'$.

Fix $r\ge1$ and put $n=p^r$. Work modulo
$\mathfrak b^r$. The images of the two affine
representations are finite by compactness. So
are the ranges of $F$, the finitely many local
primitives and the products of a value of $h$
with a value of $h'$. Together these ranges generate
a finite additive group $P$ killed by $n$, stable
under the cyclotomic action because it acts by
integer scalars modulo $n$. Test by any additive
map $\lambda:P\to\mathbf Z/n$. It is equivariant
when the target carries the cyclotomic action.
Use compatible primitive roots $\xi_n$ to identify
this target with $\mu_n$. The resulting global
two-cocycle is carried by the finite quotient
given by the two affine representations and
$\epsilon\bmod n$. All three kill inertia outside
the level. The finite coordinate comparison transports
this quotient and its cochain to the stage fields,
including the constant cyclotomic coordinate.
The quotient is unramified outside the stage level
on a large set, since a sequence of offending inertia
elements would contradict the limit inertia condition.
Transport also the local primitives, refining
coordinates as necessary. Their differential
identities survive because these are finite tables.
There is no global assumption $\mu_n\subset k_l$
on the stage fields $k_l$.

The sum of the local Brauer invariants of this
class is zero by \cite[VIII, Theorem~4.2, p.~241]{Mil}.
At unmarked level primes the transported primitive
makes the invariant zero. Outside the level the
class inflates from the unramified quotient and
vanishes. Indeed for a cyclic quotient of order $d$
a lift of the generator in the extension by $\mu_n$
has $d$th power in $\mu_n$, hence order dividing
$dn$. Pullback to the unramified cyclic quotient of
order $dn$ therefore splits the extension, even for
nontrivial action. The infinite places are complex.

At a marked prime the stage contains $\mu_n$
locally on a large set. Normalize tame inertia
by its exponent on $\sqrt[n]{\ell}$ relative to
$\xi_n$. These coordinates are compatible as $r$
varies. At fixed $r$ the splitting fields of
$X^n-\ell$ have degrees bounded by $n\varphi(n)$,
have $p$-group image over the cyclotomic field,
and ramify only at $p,\ell$. Thus the same
admissible radical coordinates as for $p$ apply.
The local radical extension has degree $n$ and is
totally ramified by the valuation of its root.
Surjectivity at every precision and compactness
give a single inertia element of coordinate one.
This fixes the normalization simultaneously with
the choice of roots at the other marked primes.

In the transported local quotient the two cocycles
are additive, since the characters there are trivial
at this precision. Write $d$ for the exponent
character of the radical and $u$ for the unramified
character taking geometric Frobenius to one.
Each cocycle is its inertia value times $d$ plus
its remaining Frobenius value times $u$: the
difference after removing the first term vanishes
on inertia by procyclicity of its pro-$p$ quotient.
The remaining value for $h$ is
$t_q(h)-s_q(h)d(\phi_q)$, and likewise for $h'$.
For the ordered cup $u\smile d$ the invariant
in units of $1/n$ is $-1$ by
\cite[III, \S4, pp.~112--113, proof of Proposition~4.3]{Mil},
since arithmetic reciprocity sends a uniformizer
to arithmetic Frobenius modulo inertia. The reverse
order gives $+1$ by the coboundary of the pointwise
product, and each square gives zero since $p$ is
odd. Expanding before applying $\lambda$ therefore
gives local invariant
\[
 \lambda\bigl(s_q(h)t_q(h')-t_q(h)s_q(h')\bigr)
                     \quad\text{in }\mathbf Z/n .
\]
The terms containing $d(\phi_q)$ cancel. Only
additivity of $\lambda$ is needed, since the two
scalar characters take values in $\mathbf Z/n$.

Summing shows that every such $\lambda$ kills the
desired sum modulo $\mathfrak b^r$. These maps
separate $P$: decompose the finite abelian group
into cyclic factors and embed each factor in
$\mathbf Z/n$. Separation of $B$ and cancellation
of the denominators now give the asserted equality
over $L$. This supplies reciprocity for the indicated
moving primes independently of the dimension formula.

\paragraph{The dimension difference from integral transpose duality.}
Keep the balanced stage and finite symbol comparisons
of the square presentation argument. Apply them to
the base level enlarged by $Q$, putting all of $Q$
on the side opposite the splitting conditions for
$\chi$. This preserves balance because no marked
prime lies over $p$. Assume both original sides
are nonempty, with no local invariant vectors for
$\chi$ at its original splitting places or for
$\epsilon/\chi$ at the complementary original places.
For the binomial characters it suffices that $m$
be nonzero on each of these decomposition groups,
by comparison of the linear coefficient.
We prove
\[
              \dim_L H_Q=|Q|+\dim_L(H_Q^\vee)^0 .
\]

Let $\Lambda$ be the integral completed group ring
over $\mathbf Z_p$ of the abelian pro-$p$ quotient
at the enlarged level. The cyclotomic character
factors through this quotient by the hypotheses
on $\epsilon$. Use the continuous involution
\[
                 [g]\longmapsto\epsilon(g)[g]^{-1}.
\]
Indeed modulo any open coefficient and group
quotient the formula factors through a finite
refinement also recording the cyclotomic value
at that precision. It respects products and its
square fixes every group element and coefficient.

Let $M$ be the square matrix of size $d$ presenting
normalized symbols for the first splitting side
with universal action. On a finite continuous
$\Lambda$-module $P$ give
$P^*=\operatorname{Hom}(P,\mathbf Q_p/\mathbf Z_p)$
the action $(r\lambda)(v)=\lambda(rv)$ of
$\Lambda$. With the involution applied to the
second symbol problem the action on $P^*$ is
therefore
\[
 (g\lambda)(v)=\epsilon(g)\lambda([g]^{-1}v).
\]
This is the actual Tate dual at every good stage:
if $p^r P=0$, include the constant cyclotomic
quotient modulo $p^r$ in the finite comparisons,
and identify the subgroup killed by $p^r$ in
$\mathbf Q_p/\mathbf Z_p$ with $\mu_{p^r}$ by
the chosen root. No higher roots need lie in the
stage field.

Write $\mathcal B,\mathcal C$ for these two
normalized symbol functors, the second including
the involution. At a stage field $F$ denote the
second splitting side by $U$, including $Q$.
By \eqref{gwfin9}, with zero conditions on the
first side and unrestricted conditions on $U$,
the ratio of the first symbol count on $P$ to the
second on $P^*$ is
\[
 |P|^{-[F:\mathbf Q]/2}
 \prod_{v\in U}
 \frac{|H^1(F_v,P)|}
 {|H^0(F_v,P)|\,|H^0(F_v,P^*)|}=1.
\]
Here the local dual in the denominator carries the
displayed Tate action. Indeed introducing splitting
constants multiplies each class count by the product
of local invariant orders on its splitting side
divided by the global invariant order, since the
global invariants act freely on the nonempty tuple.
This cancels the global factors in \eqref{gwfin9}.
Local duality and the local Euler formula there
give the exponent $[F_v:\mathbf Q_p]$ at $v\mid p$
and zero elsewhere in each quotient. Balance
cancels the remaining power. Transporting the two
finite symbol sets as above gives equal cardinalities
in the limit. Replacing $P$ by $P^*$ yields
\[
 |\mathcal C(P)|=|\ker(M:(P^*)^d\to(P^*)^d)|
                =|\ker(M^t:P^d\to P^d)|.
\]
In fact
$\ker(M\mid(P^*)^d)\cong\operatorname{coker}(M^t\mid P^d)^*$,
and $|\operatorname{coker}M^t|=|\ker M^t|$ on the
finite group $P^d$; the character group has the
same order by cyclic decomposition.

Both functors in the last equality are represented
by finitely presented compact modules, using the
opposite square presentation pulled back by the
involution for $\mathcal C$. The earlier argument
by counting surjections applies verbatim with the
finite rings $(\mathbf Z/p^r)[A/A^{p^r}]$, where
$A$ is the enlarged abelian pro-$p$ quotient.
Subtract the counts of maps onto proper
submodules to obtain equal surjection counts.
Testing on both representing modules reduced to
each finite ring gives mutual surjections there,
hence isomorphisms. Reducing from the largest
precision solves every finite system of compatibility
conditions, so compactness gives an isomorphism
in the limit. Thus the transpose represents the
opposite symbols naturally on finite targets.

For specialization assume $B$ complete and separated
for $\mathfrak b$ and the character map
$\Lambda\to B$ continuous. Even if $B/\mathfrak b^r$
is infinite, the image of $\Lambda$ in it is finite
by compactness. Every finite tuple is thus contained
in a finite $\Lambda$-submodule. So is the range
of any continuous reduced cocycle together with
its finitely many splitting constants, by compactness
of the group. Taking unions gives the same natural
kernel descriptions at this precision. Taking inverse
limits gives them over $B$: normalize one splitting
constant to zero, so compatibility is equality of
representatives, and continuity is checked on all
reductions. Localizing to $L$ gives exactly the
bounded pairs, by clearing denominators in either
direction. The two symbol dimensions are consequently
equal by equality of ranks of a matrix and its
transpose over $L$.

For the first space the normalized pairs give
$H_Q$ itself. There are no local invariant vectors
at its splitting places and hence no global ones.
For the second they map onto the classes split also
at every marked prime, precisely $(H_Q^\vee)^0$
since inertia and Frobenius detect the local class.
Their kernel has one free splitting constant at
each marked prime and none elsewhere, with no
global invariants to divide out. This proves the
displayed formula. Repartition with $Q$ on the
other side and start with the Tate dual character
to obtain the reverse formula. The argument works
also after adjoining $z$. Thus within these
hypotheses no separate dimension estimate is needed.

\paragraph{A simultaneous initial selection.}
Under the same bounded hypotheses we now construct
the initial selection, treating both characters at
once. Use the twists $1,\epsilon^{1-b}$ occurring
in the exponent comparison. For $i=1,2$ let $d_i$
be the dimension of the original class space for
$\chi_i$ before marking any primes. Its Tate dual
with complementary splitting conditions has the
same dimension by the preceding formula for the
empty set. We use $m$ nonzero on the original
decomposition groups as above. Put $d=\min(d_1,d_2)$.
We shall choose $d$ marked primes so that on each
of the four original spaces the map of Frobenius
evaluations onto $L^d$ is surjective.

Suppose $r<d$ primes have been chosen with all
four maps of rank $r$. Take a nonzero class in
each of the four kernels. On $N=\ker m\cap\ker
\epsilon$ their cocycles restrict to nonzero
additive maps $f_j$ by the abelian quotient
argument. Choose $\gamma_j\in N$ with
$f_j(\gamma_j)\ne0$. The polynomial
\[
       \prod_{j=1}^4\left(\sum_{l=1}^4
                             T_l f_j(\gamma_l)\right)
\]
is nonzero since each factor is nonzero. It cannot
vanish at every integer tuple by interpolation.
For a tuple $(t_l)$ where it is nonzero, the product
$\gamma=\prod_l\gamma_l^{t_l}$ therefore detects
all four classes. No commutativity of $N$ is
needed. Apply the exact moving prime construction
with all the old rational primes excluded. The
characters are trivial on the new decomposition
group: they kill inertia, and the Frobenius has
$m=0$ and $\epsilon=1$. Evaluation is consequently
well defined on classes. Its restriction to each
old kernel is nonzero, so all four ranks increase
by one. This proves the assertion by induction,
including the empty selection if $d=0$.

Write $Q$ for this set and select Frobenius at
every member, so $J=Q$. In fact none of the four
relaxed spaces has acquired new classes. For any
relaxed class $h$, pair it with original classes
$h'$ on the opposite side. Their inertia coordinates
are zero and their Frobenius vectors range over
$L^Q$. Reciprocity gives
$\sum_{q\in Q}s_q(h)t_q(h')=0$ for every such
vector. Thus $s_q(h)=0$ for all $q$, and inertia
descent puts $h$ in the original space. The reverse
inclusion is immediate.

If $d_1\ne d_2$, the smaller space now has an
invertible selection while the larger has a
nonzero selected kernel. For determinant vectors
obtained by appending the selected rows to a
constraint matrix with kernel the relaxed space,
this gives a nonzero
entry and a zero entry at the same subset. Indeed
the appended square matrix is singular exactly
when its constraints and selected rows have a
common nonzero kernel. Surjectivity of the constraint
matrix is not assumed: it follows on the smaller
side by rank-nullity and fails on the larger side.
This already contradicts
association through the common leading factor,
which is a unit in $L$.

If $d_1=d_2$, all four selected maps are
isomorphisms. Adjoin one new marked prime $w$
by the same construction with $\gamma=1$ and
select inertia there. Keep $J=Q$. Preservation
of the selection provides the four classes with
selected vector $e_w$, including when $Q$ is empty.
They are nonzero on $N$ since the inertia generator
at $w$ lies in $N$. Under the assumed failure of
both rigidity alternatives, the four characters
are distinct, so the polynomial separation argument
now supplies $\gamma\in N$ with unequal products.
Realize it at $z$ outside all previous places,
again selecting inertia. Preservation and the
signed transpose identify the two products with
$B_i(z,w)B_i(w,z)$ for $i=1,2$. Consequently the
principal minor argument contradicts proportionality.
In both cases the analytic comparison must be made
at a common level admitting the required directions
and determinant expansions. The construction of
the selection itself uses neither of those hypotheses.

\paragraph{Reserving the local relation rows.}
We construct the required presentation in rank one.
Use the balanced square construction at the full
level, including the $n$ marked primes $Q$. For
the moment put these primes on the unrestricted
side, leaving at least one other unrestricted prime
over $p$. Keep all the bounded stage comparisons
above, with marked completions $\mathbf Q_\ell$
and with $\ell\equiv1\bmod p^a$ on a large set
for each fixed $a$. Write $\Lambda$ for the full
integral group ring completed as above and put
\[
 X_q=[\sigma_q]-1,\qquad Y_q=1-[\phi_q].
\]
We claim that a square presentation of size $d$
can be chosen with $n$ specified last rows
\[
                Y_q S_q+X_q T_q ,
\]
where $S_q,T_q$ evaluate the normalized cocycle
on tame inertia and geometric Frobenius. There
is no independence assumption on these rows
after specialization.

Work first at one fixed finite ring precision
$R_j$ of the square construction. At a good stage
write $P$ for the universal module of normalized
pairs, generated minimally by $d$ elements, and
$D$ for the kernel of $R_j^d\to P$. The residual
action is trivial and $d$ is bounded independently
of the stage by the previous residual count.
Choose row lifts $S_q,T_q$ in the free module
of the universal cocycle values. Choose $a$ so
large that $p^a$ bounds the orders of all affine
groups consisting of translations by modules of
order at most $p|R_j|^d$ with linear part in the
image of the group ring character. Such a bound
exists since the latter has order at most $|R_j|$.
Impose the congruences above for this $a$.
The affine images are $p$-groups. In each such
local image inertia is cyclic and commutes with
Frobenius by the uniformizer filtration argument
above. Applying the cocycle law to their commuting
images for the universal pair shows
$R_q=Y_q S_q+X_q T_q\in D$.

We show that $D$ is generated by these rows and
at most $d-n$ others. Recall the injection in the
square construction from
$\operatorname{Hom}_{R_j}(D,\mathbf F_p)$ to
relative degree two cohomology for the original
splitting side. The latter has dimension $d$.
Its restriction to the sum of the $n$ marked
local degree two groups is onto. Indeed each has
dimension one by local duality since $\mu_p$ is
present. Prescribe these components, put zero at
the splitting places and use an unmarked
unrestricted place to cancel the functional on
global dual invariants. This is possible by
injectivity of restriction on invariants and
local duality. The global class exists by
\cite[I, Theorem~4.10(b), pp.~56--57]{MilADT9}
and lifts to relative cohomology by exactness.
Here the stage field is totally imaginary, the
level contains all places over $p$, and the
coefficient group has order $p$.

If $\lambda:D\to\mathbf F_p$ kills all $R_q$,
its obstruction restricts to zero at each marked
prime. In fact in the pushout
\[
 P_\lambda=(R_j^d\oplus\mathbf F_p)/
                   \{(v,-\lambda(v)):v\in D\}
\]
the two lifted values still satisfy the commuting
relation. Thus their affine transformations commute,
and each has order dividing $p^a$. They define a
local lift of the universal affine representation:
use the exponent of the radical $\sqrt[p^a]{\ell}$
and the unramified character of order $p^a$ as
coordinates, subtracting an unramified multiple
from the first to make it zero on the chosen
Frobenius. These characters exist since
$\mu_{p^a}\subset\mathbf Q_\ell$ by the congruence
and Hensel lifting. They take the two basis values
on normalized inertia and geometric Frobenius.
The resulting homomorphism projects to the original
one and has the prescribed linear part, since
inertia and Frobenius generate every local finite
$p$-group image here. This proves local liftability,
so the local obstruction vanishes.

Consequently the space of functionals killing
the marked rows has dimension at most $d-n$.
It is the dual of
$D/(\mathfrak m_j D+\sum_q R_j R_q)$, where
$\mathfrak m_j$ is the maximal ideal of $R_j$.
Lift a basis of this quotient and use nilpotence
of $\mathfrak m_j$ to obtain the claimed generators.
Padding the additional rows with zeros gives the
square matrix. This argument retains the relations
without dividing by a local parameter.

Pass to the limit as in the square construction.
At each fixed precision all extra congruences above
hold on a large set, so one can include them in the
decreasing comparison sets before choosing the
stage precision. Take the finite limits of the
matrix and the evaluation rows together, keeping
the same order of marked primes. At any fixed
finite target these rows still evaluate the
transported cocycle on the marked elements, by
the finite table comparison. This proves the claim.

\paragraph{Expansion by the marked rows.}
Let $C$ be the remaining $(d-n)\times d$ block.
To impose splitting also at $Q$, introduce constants
$b_q$ and replace each marked relation by the pair
\[
             S_q v-X_q b_q=0,\qquad
             T_q v+Y_q b_q=0 .
\]
These imply the deleted relation. Conversely
they give exactly the local splitting condition
because the affine images are generated by the
two marked elements on every finite target.
The enlarged square matrix therefore presents
the strict symbols. Its determinant generates
the intrinsic strict ideal by the finite symbol
argument above. Expanding in the $b_q$ columns
gives, up to one common sign,
\[
 Z\sim\sum_{I\subseteq Q}
   \det\begin{pmatrix} C\\ (U_{q,I})_{q\in Q}\end{pmatrix}
       \prod_{q\in I}X_q\prod_{q\notin I}Y_q ,
 \qquad
 U_{q,I}=\begin{cases}T_q&q\in I,\\ S_q&q\notin I.\end{cases}
\]
Indeed the two rows of each pair are consecutive.
Choosing $-X_q$ instead of $Y_q$ changes the
cofactor sign once and leaves the other row, so
the two signs cancel. Equivalently this is the
determinant of the original relaxed matrix up to
sign. A unit relating it to $Z$ can be absorbed
into every coefficient at once.

At either specialization both local parameters
vanish. Thus $\ker C$ is precisely the relaxed
symbol space by the bounded specialization argument,
hence the relaxed class space when the old
splitting places have no invariants. The rows on
this kernel evaluate the required coordinates.
If auxiliary unrestricted places of ramification
are instead added to the splitting side, assume
the specialized character unramified there with
Frobenius value different from one at each and
the same moving prime hypotheses. A locally split
class then kills inertia and descends to the old
level. Conversely an old unramified class splits
there by dividing its Frobenius value by the
character value minus one. The constants are unique
and require only finitely many denominators.
Thus inserting such places on the splitting side
does not change the specialized space or its marked
evaluations. This supplies the determinant vectors
for the preceding argument without choosing a
separate normalization for each subset.

\paragraph{One level for all the directions.}
We finish the choice of auxiliary primes in the
bounded setting. Start at a balanced level $V$
containing the places over $p$, with stage
$V$-class numbers prime to $p$. Assume the
finite unit, cyclotomic and reciprocity comparisons
of the integral extension argument, also at the
finite enlargements used below. Take all places
away from $p$ in $V$ to be moving places of the
kind just used, with absolute decomposition group
in $K$ and trivial cyclotomic action. At places
over $p$ assume a nonzero integral local character
is available, for instance the valuation. We call
a level good here if every place away from $p$
has trivial cyclotomic action on its decomposition
group and some integral character of the level
takes a nonzero value on a geometric Frobenius
lift there.

First choose the character $m$ needed before
selecting the marked primes. Adjoin a pair of
moving primes with the same Frobenius modulo $P_V$
as in the opposite inertia construction. Denote
the new level by $V_1$ and the resulting additive
character by $\eta$. It vanishes on the original
decomposition groups and takes values $1,-1$
on the two normalized inertia generators. In
particular $\eta$ is nonzero on $\ker\epsilon$.
The stage class number condition persists since
enlargement takes a quotient of the level class
group. Apply the integral extension argument at
$V_1$ with avoidance character $\eta$. It gives a
finite auxiliary set $B_1$ with $\eta$ nonzero on
each new Frobenius and a character $m_0$ at
$S=V_1\cup B_1$ extending nonzero local characters
at the places of $V$ and zero at the pair. Choose
\[
                     m=m_0+c\eta,\qquad c\in\mathbf Z_p .
\]
Require $c\ne0$ and
$m_0(\phi_v)+c\,\eta(\phi_v)\ne0$ for $v\in B_1$;
since $\eta(\phi_v)\ne0$, each $v$ excludes at most one
value of $c$. Then $m$ is nonzero on every decomposition
group at $S$ and on $\ker\epsilon$. This construction
precedes all conditions involving the four characters.

Apply the simultaneous selection and, when needed,
the two additional prime constructions. Write $Q$
for the resulting full marked set. The character
$m$ kills the decomposition groups at $Q$. Apply
integral extension once more, now at $S\cup Q$
with avoidance character $m$. This gives one
finite set $B_2$ outside $S\cup Q$ such that
$m(\phi_v)\ne0$ at each $v\in B_2$ and every
integral local prescription on $S\cup Q$ extends
at $T=S\cup Q\cup B_2$. Indeed the primes in that
argument represent a basis of functionals on the
old units modulo torsion and $p$th powers. Only
the coefficients used to cancel the prescribed
functional vary with the prescription. The basis
is chosen once. All places of $B_2$ may be put
on the splitting side. For either specialized
character the linear coefficient at $\phi_v$
is $c_i(\phi_v)a_i m(\phi_v)\ne0$, so the
extra splitting conditions have exactly the
effect proved in the preceding paragraph.

At each $q\in Q$ there are two integral local
characters with respective values $(1,0),(0,1)$
on $(\sigma_q,\phi_q)$. The second is the
unramified valuation with geometric sign. For
the first, at each precision take the radical
character of the rational uniformizer as in the
reciprocity calculation and subtract its Frobenius
value times the second character. These normalized
reductions agree on inertia and Frobenius and
therefore agree under projection. Their inverse
limit gives the first character. Extend each
separately, prescribing zero everywhere else on
$S\cup Q$. Denote the resulting directions on
the abelian level quotient by $l_q,r_q$ respectively.
Then
\[
            d_J=\sum_{q\in J}l_q-\sum_{q\notin J}r_q
\]
has precisely the two required values at each
marked prime. At the old moving places of $S$
extend the local valuation in the same way, even
if $m$ itself is nonzero only on inertia. Thus $T$
is good, using $r_q$ on $Q$ and $m$ on $B_2$.
All new primes can be chosen with distinct rational
places outside those already used.

The substitutions on this level
are continuous when $W$ is complete and separated
for an ideal containing $p$ and the power series
rings use that ideal together with their variables.
Indeed modulo the $k$th power of the resulting
ideal only degrees below $k$ survive and the
coefficients from $\mathbf Z_p$ factor modulo
$p^k$. Each binomial coefficient of fixed degree
is continuous on $\mathbf Z_p$, so the specialized
group character factors through a finite quotient
at each precision. The twists are powers of
$\epsilon$ and satisfy the same assertion. Extending
linearly at each precision and passing to the limit
defines the maps used in the leading coefficient
argument. For a twisted power substitution into a
completed group ring one also fixes a finite group
quotient and refines it to record the scalar twist.
This verifies that the same association at $T$
can be tested in every direction $d_J$.

Consequently for the indicated twists, under these
bounded arithmetic hypotheses, association at
every good level of this family forces equality
of the parameters or the product alternative of
the rigidity criterion. Indeed if neither holds,
the level just built gives the contradiction by
the determinant expansion and the simultaneous
selection. In particular the exponent argument
requires the associations on this family, not
merely at the starting level.

\paragraph{The algebraic functional equation at the comparison levels.}
Let $T$ be one of the levels just constructed.
Partition its places over $p$ into the two nonempty
balanced sets $P,\bar P$ and write $D$ for all
remaining places of $T$. Continue to assume the
bounded stage comparisons for this level. Every
member of $D$ is a moving prime with stage completion
$\mathbf Q_\ell$ and trivial limiting cyclotomic
action on its absolute decomposition group.
Write $I(U)$ for the intrinsic determinant ideal
of normalized symbols split at $U\subseteq T$
with universal action over $\Lambda_T$. The level
of allowed ramification stays equal to $T$ throughout.
Take generators $Z,Z'$ for
\[
            I(\bar P\cup D),\qquad I(P\cup D)
\]
respectively. Then $Z'\sim\iota Z$, with
$\iota[g]=\epsilon(g)[g^{-1}]$ as above.

Indeed put $U=\bar P\cup D$ and choose a square
presentation $M$ for this splitting condition.
The integral transpose duality argument identifies
the opposite normalized symbol functor with action
$[g]\mapsto\epsilon(g)[g]^{-1}$ and splitting at
$T\setminus U=P$ with the kernel functor of $M^t$.
Its determinant ideal is therefore $(\det M)$.
On the other hand, if $N$ presents the universal
symbols split at $P$, applying $\iota$ entrywise
presents precisely this twisted functor. To see
this, give any finite target the scalar action
$r\cdot v=\iota(r)v$ and apply the original
presentation. The underlying additive equations
are exactly those of $\iota(N)$, including the
same normalization of the splitting constant.
Thus $\iota I(P)=I(\bar P\cup D)$, and applying
the involution gives $I(P)=\iota I(\bar P\cup D)$.

It remains to compare $I(P)$ with $I(P\cup D)$.
Use the reserved relation construction with all
of $D$ marked and splitting initially only at $P$.
The unrestricted set contains $\bar P$, so the
compensating place for the obstruction calculation
is available. For each $q\in D$ the relaxed row
$Y_qS_q+X_qT_q$ is replaced in the strict matrix
by the two rows with extra column $(-X_q,Y_q)^t$.
Expansion in these columns gives the relaxed
determinant up to sign, even if a parameter is
a zero divisor. For $D=\varnothing$ there is no
change. This proves equality of the two ideals
without changing the coefficient ring or deleting
a prime from the level. In particular no Euler
factor has been cancelled. Equality of principal
ideals gives association in the local ring:
if $x=ry$ and $y=sx$ with $x\ne0$, then
$(1-rs)x=0$ forces $rs$ to be a unit. If $x=0$
both generators vanish. The association persists
under coefficient extension since units map to units.

Consequently in this setting the algebraic
functional equation and the rigidity condition together
reduce the exponent comparison to two further
hypotheses. One needs the analytic functional equation
$K\sim\iota K'$ on the good levels and comparisons
$K\sim P_a Z$, $K'\sim P_b Z'$ with the same
$a,b$ throughout those levels and the given
level. Under these assumptions and infinite
cyclotomic image the preceding argument gives
$a=b=1$, hence association at the given level
even if that level did not itself enter the
rigidity condition. The algebraic duality calculation
does not supply either analytic hypothesis.

\paragraph{A common analytic unit from finite character evaluations.}
We isolate the interpolation step for the other
functional equation. Fix one good level and write
$A$ for its abelian pro-$p$ quotient. Let $W$ be
a complete separated local coefficient ring for
the $p$-adic topology, with $p$ in its maximal
ideal. Suppose it embeds in a complete
nonarchimedean valuation ring $\mathcal O$ of
characteristic zero with $0<|p|<1$ containing all
$p$-power roots of unity. We use a fixed continuous
character $\eta:A\to\mathcal O^\times$ and evaluate at
\[
             \chi=\eta/\psi,\qquad \chi^*=\epsilon/\chi ,
\]
where $\psi$ runs over all continuous finite order
characters. Assume the characters $\chi$ include every character
of each finite quotient in this way.

These evaluations determine an element of $W[[A]]$.
Indeed over $\mathcal O$ twist the coefficients
by $\eta$, sending $[g]$ to $\eta(g)[g]$.
Modulo $p^r$ and on a given finite quotient this
is defined by refining the quotient until $\eta$
is constant modulo $p^r$ on its fibres, possible
by continuity and compactness. The resulting maps
are compatible and twisting by $\eta^{-1}$ is
inverse. Thus vanishing at all $\eta/\psi$ gives
vanishing of every finite Fourier coefficient of
the twisted element. For a finite quotient $C$,
if $b_c$ are its masses, then
\[
 |C|b_d=\sum_{\psi\in\widehat C}\psi(d)
                       \sum_{c\in C}b_c\psi(c)^{-1}.
\]
Indeed decomposition into cyclic factors reduces
orthogonality to a geometric sum of roots of unity.
Cancel $|C|$ in characteristic zero before any
reduction. All projections vanish, and injectivity
on coefficients gives the assertion over $W$.

Here are explicit sufficient interpolation hypotheses.
For the characters $\chi$ at this level let $F_l(\chi)$ and
$G_{l,j}(\chi^*)$, $0\le j\le h$, denote integral
stage values, with $j$ counting the non-$p$ places
already included on the opposite side. The notation
allows the stage characters to vary with $l$.
Assume the limits of $F_l$ and $G_{l,0}$ are
$\chi(K)$ and $\chi^*(K')$ respectively. Use limits
along the fixed ultrafilter in a common coefficient
ring, with the same conclusions if limits are
taken in a separated quotient of integral sequences
by sequences tending to zero. Suppose
\[
 \begin{split}
 G_{l,j}(\chi^*)&=U_{l,j}(\chi^*)G_{l,j-1}(\chi^*)
                         +E_{l,j}(\chi^*),\\
 F_l(\chi)&=R_l(\chi)G_{l,h}(\chi^*),
 \end{split}
\]
on a large set for each such character. Assume
$|E_{l,j}|\le |N_{l,j}-1|_p$ with $N_{l,j}$ the
corresponding stage residue cardinality. This bound
suffices even when the error is present only for
unramified characters. For every fixed $r$ the local
cyclotomic condition gives $N_{l,j}\equiv1\bmod
p^r$ on a large set, so all errors disappear.

Suppose the multipliers $U_{l,j},R_l$
come from integral finite sums of point masses
chosen independently of the characters $\chi$, with unit
total mass. More precisely require the following
finite comparisons for each multiplier. On every
finite quotient $C$ of $A$, group its stage masses
by the corresponding stage quotient, with the
quotient maps commuting on a large set for every
fixed refinement. Assume these grouped coefficients
have limits in $W$ with unit limiting augmentation.
For each fixed character and precision $r$, require a
quotient $C$ on which the limiting character is
constant modulo $p^r$ on fibres, such that on a
large set the stage character on the support agrees
modulo $p^r$ with these fibre values. In a quotient
of sequences use representatives of the finitely
many values for this comparison. The comparison
holds, for example, if evaluation agrees in the
limit on every sequence of support points: otherwise
choose a violating point at each offending stage
and pass to a large set with constant quotient
class. Only the finitely many classes at the chosen
precision enter this argument.

The limiting coefficients define compatible group
ring elements by taking finite sums over fibres.
They therefore give elements $U_j,R$ of $W[[A]]$.
Each is a unit: over the residue field the
augmentation ideal of a finite abelian $p$-group
is nilpotent, since it is generated by finitely
many commuting nilpotents $[g]-1$. Multiplication
by each projected element is thus invertible
modulo the maximal ideal, so its determinant is a
unit over $W$. The resulting inverses are compatible.
The character comparison identifies the limits of
the multipliers with the evaluations of these
elements: replacing point values by fibre values
introduces an error of at most $|p|^r$ by integrality and the
ultrametric inequality, regardless of support size.
Now take the grouped limits and let $r$ increase.

Putting $U=\prod_{j=1}^h U_j$, the finite recursion
gives $\chi(K)=\chi(R)\chi^*(UK')$. Since
$\chi(\iota[g])=\epsilon(g)/\chi(g)$, the same
identity holds by linearity and continuity for
all measures. The separating characters therefore give
\[
                    K=R\,\iota(U)\,\iota(K').
\]
The unit lies in the original coefficient ring
of measures. Its construction neither divides by
a possibly zero special value nor requires one
large set working for all twists. What remains
analytic is to supply the two stage identities,
the initial interpolations and the indicated
integrality and limit comparisons.

\paragraph{The tame correction at a finite stage.}
Here is the local calculation for the first recursion.
Let $L$ be a nonarchimedean local field of residue
cardinality $q$ prime to $p$, with integers $D$,
uniformizer $\pi$ and residue field $k$. Choose an
additive character $\Psi$ trivial on $\pi^{-d}D$
and nontrivial on $\pi^{-d-1}D$. Put
\[
 V=q^{-d/2},\qquad c=V/q,\qquad
 \delta=\pi^{-d},\qquad z=\delta/\pi.
\]
Use additive volume $V$ on $D$, multiplicative
volume one on $D^\times$, and Fourier kernel
$\Psi(-xy)$. For a multiplicative character $\lambda$
trivial on $1+\pi D$, write $\alpha=\lambda(\pi)$,
and let $a=\alpha$ if unramified and $a=0$ otherwise.
Use $a'= \alpha^{-1}$ if unramified and $a'=0$
otherwise. Define
\[
 M(\lambda)=c\sum_{u\in k^\times}
         \Psi(z\widetilde u)\lambda(z\widetilde u),
 \qquad
 B(\lambda)=\frac{1-a'/q}{e(\lambda)} .
\]
Here $\widetilde u$ is any unit lifting $u$. Both
factors in each summand are independent of the
lift by the two conductor conditions. The local
epsilon normalization $e(\lambda)$ is the value
at $s=0$ of the ratio
\[
 \frac{Z(\widehat f,\lambda^{-1},1-s)}
      {Z(f,\lambda,s)}
 \frac{1-a'q^{s-1}}{1-aq^{-s}},
 \qquad
 Z(f,\lambda,s)=\int_{L^\times}
 f(x)\lambda(x)|x|^s\,d^\times x .
\]
We evaluate this expression on the indicated
test functions as a rational function of $q^{-s}$.
Only this normalization is needed, so no
independence theorem for arbitrary $f$ is used.

In the unramified case take $f=1_D$. Its transform
is $V1_{\delta D}$ by translation invariance on
$D$. The two geometric series give
$e(\lambda)=Vq^d\lambda(\delta)^{-1}
=V^{-1}\lambda(\delta)^{-1}$.
The nontrivial additive character $P(u)=\Psi(z\widetilde u)$
on $k$ sums to zero by translation, whence
$M(\lambda)=-c\lambda(\delta)/\alpha$.
Consequently
\[
 B(\lambda)=V\lambda(\delta)(1-1/(q\alpha))
 =M(\lambda)(1-a)+(q-1)c\lambda(\delta).
\]
This also holds when $\alpha=1$.

Otherwise take $f=\lambda^{-1}1_{D^\times}$,
extended by zero, so the denominator integral is one.
Write $\theta$ for the nontrivial residue character
on the units. On each unit class modulo $\pi$ the
Fourier integral vanishes for $y\notin zD$ by
translation by $\pi D$. On $\delta D$ cancellation
follows from $\sum\theta^{-1}=0$. For $y=zv$
with $v$ a unit, substituting $u\mapsto u/\bar v$
in the residue sum gives
\[
 \widehat f(zv)=c\theta(\bar v)
          \sum_{u\in k^\times}\theta^{-1}(u)P(-u).
\]
Thus $e(\lambda)$ is this last sum times
$cq^{d+1}\lambda(z)^{-1}$. Multiplying the sum by
$\sum_{w\ne0}\theta(w)P(w)$ and writing $w=tu$
gives $\sum_{t\ne0}\theta(t)\sum_{u\ne0}P((t-1)u)=q$,
since the inner sum is $q-1$ at one and $-1$
elsewhere. Hence $e(\lambda)M(\lambda)=
c^2q^{d+2}=1$ and $B(\lambda)=M(\lambda)(1-a)$.

For application suppose the three stage values
before adjoining the place, after removing its
Euler factor and after marking it are respectively
$H,(1-a)H,B(\lambda)H$ in this normalization.
Only the last two values are needed in the ramified
case. The preceding calculation gives the first
recursion with multiplier $M$ and error zero in
the ramified case, $(q-1)c\lambda(\delta)H$ otherwise.
Under a $p$-adic realization the coefficients
$cP(u)$ are units since $V^2=q^{-d}$ and $P(u)$
is a root of unity. The augmentation is $-c$.
If local evaluations are obtained by evaluating the
stage character at the images of local elements, these
coefficients at the images of $z\widetilde u$ give
one measure for all characters. For integral $H$ and
unit-valued characters the required error bound follows.
A character on inertia congruent to one modulo
the maximal ideal is automatically tame here if
continuous: the successive quotients of $1+\pi D$
are groups of residue characteristic, whereas the
image modulo each positive $p$-adic precision is a
finite $p$-group. Indeed compactness gives finiteness
and repeated $p$-th powering of $1+b$, $|b|<1$,
tends to one by the binomial expansion. Thus all
these images are trivial. The global identification
of the three values, descent of coefficients to
the specified ring and compatibility across stages
remain separate requirements.

\paragraph{Removing and marking a place before specialization.}
We now establish the three-value comparison for
brackets defined by continued Euler products. Let
$\mu$ be a Hecke character of a number field $F$
with $|\mu(y)|=|y|_{\mathbb A_F}^x$ for real $x$.
At every finite place $v$ write $q_v$ for the
residue cardinality and $a_v,a'_v$ for the
parameters of $\mu_v,\mu_v^{-1}$ as above, both
zero at ramified places. Set
\[
 D_v(s)=1-a_vq_v^{-s},\qquad
 B_v(s)=\frac{1-a'_vq_v^{s-1}}{e_v(s)},\qquad
 e_v(s)=e_v(0)q_v^{-(n_v+d_v)s}.
\]
Here $n_v$ is the conductor exponent, $d_v$ the
additive exponent in the preceding convention,
and $e_v(0)$ a nonzero epsilon constant. At tame
places take precisely the preceding constant.
Indeed for conductor zero the ratio of the two
geometric series after removing the Euler terms
is $V\lambda(\delta)^{-1}q^{d(1-s)}$.
For conductor one the shell $zD^\times$ contributes
the extra factor $q^{-(d+1)s}$ relative to zero.
Both agree with the displayed dependence on $s$.

For finite sets $T\subseteq S$ of finite places
define the bracket on $\Re s>1-x$ by
\[
 \mathcal B_{S,T}(s)=
 \left(\prod_{v\notin S}D_v(s)^{-1}\right)
 \prod_{v\in T}\frac{B_v(s)}{D_v(s)} .
\]
The last quotient is the inverse local gamma
factor in this convention, understood meromorphically.
In this half-plane $|a_vq_v^{-s}|\le
q_v^{-x-\Re s}<1$. The sum of these bounds converges
locally uniformly, since with $\sigma=x+\Re s>1$
\[
 \sum_v q_v^{-\sigma}\le[F:\mathbb Q]\sum_\ell\ell^{-\sigma}:
\]
there are at most $[F:\mathbb Q]$ places over each
rational prime $\ell$, each of norm at least $\ell$.
The product converges since
$|\log(1-z)|\le\sum_{k\ge1}|z|^k/k\le2|z|$
for $|z|\le1/2$.

Assume the full finite Euler product $L(s)=
\mathcal B_{\varnothing,\varnothing}(s)$ continues
meromorphically on a connected domain joining this
half-plane to zero and is regular at zero. Then
every bracket has a continuation regular at zero,
given by
\[
 \mathcal B_{S,T}(s)=L(s)
       \prod_{v\in T} B_v(s)
       \prod_{v\in S\setminus T}D_v(s).
\]
In fact deleting $S$ multiplies the full product
by $\prod_{v\in S}D_v(s)$, and cancellation on $T$
is legitimate in the convergence region. The right
side continues this expression since all its finite
multipliers are entire. Uniqueness follows locally
by clearing poles and using that a nonzero convergent
power series has isolated zeros, then by connectedness.

In particular for $v\notin S$,
\[
 \mathcal B_{S\cup\{v\},T}=D_v\mathcal B_{S,T},
 \qquad
 \mathcal B_{S\cup\{v\},T\cup\{v\}}=B_v\mathcal B_{S,T}.
\]
These identities can now be evaluated at zero
even when $D_v(0)=0$. With any common period
multiplier and a field embedding on the values
and local factors, take $H$ to be the resulting
value of $\mathcal B_{S,T}(0)$. The other two
values are exactly those used above. If $\mu_v$
is ramified, $D_v=1$, so $H$ can be read directly
from the enlarged unmarked bracket even if the
smaller level excludes this character. In the
unramified case the error estimate requires
integrality at the smaller level independently:
integrality after multiplication by $D_v(0)$
alone would not suffice. Regularity of the full
product is essential to this argument since a pole
could cancel a zero of a finite multiplier. The
remaining comparison with interpolation requires
the same period at all three levels for this character.

\paragraph{Regularity for the critical characters.}
For the rank-one characters the preceding analytic
hypothesis follows from Hecke continuation.
Specifically let $\mu$ be a continuous complex
id\`ele class character of a number field $F$.
Suppose at one complex place its restriction to
the unit circle is $u\mapsto u^m$ with $m\ne0$.
This includes the critical algebraic types with
one weight at least one and the conjugate weight
at most zero: for local monomial $z^a\bar z^b$
the exponent is $a-b$, and using the inverse
monomial only changes its sign. In particular no
twist $\mu_s=\mu|\cdot|_{\mathbb A_F}^{s}$ can
be a norm power. Indeed the id\`ele equal to
$\exp(\pi i/m)$ at this place and one elsewhere
has norm one and value $-1$ under every $\mu_s$.

By the character decomposition in
\cite[discussion preceding Theorem~5.16]{PooTate}
write $\mu=\mu_0|\cdot|_{\mathbb A_F}^{x}$ with
$\mu_0$ unitary and $x$ real, absorbing the
imaginary part of the exponent into $\mu_0$.
Thus the variable for the unitary character is
$s+x$. Theorem~5.22(b) of \cite{PooTate} gives
holomorphy of the completed product on this entire
line of twists, since neither the trivial character
nor the norm occurs. By \cite[Corollary~4.15,
\S4.7 and \S5.11]{PooTate}, the finite factor at
an unramified place is
$(1-\mu_v(\pi_v)q_v^{-s})^{-1}$ and at a ramified
place it is one. Each infinite factor is meromorphic
without zeros, so its reciprocal is entire. For
example at a complex place with monomial as above,
writing $r=\max(a,b)$ gives
\[
 z^a\bar z^b |z|_{\mathbb C}^s
 =z^{-(r-a)}\bar z^{-(r-b)}|z|_{\mathbb C}^{s+r},
 \qquad |z|_{\mathbb C}=z\bar z .
\]
The corresponding factor is $\Gamma_{\mathbb C}(s+r)$.
Multiplying the completed product by the finitely
many reciprocal infinite factors therefore continues
the full finite product to an entire function.
The same argument applies to the twisted dual
$\mu^{-1}|\cdot|_{\mathbb A_F}$, whose circle
exponent is $-m$. Thus both brackets are regular
before any comparison of their periods or of
their $p$-adic realizations.

\paragraph{The complex sign and the two periods.}
Suppose now that $F$ is totally imaginary. Choose
one embedding at each complex place so that the
local monomial is $z^a\bar z^b$ with $a\ge1$ and
$b\le0$, allowing the weights to vary by place.
Use the inverse of the standard global additive
character in \cite[\S4.5, pp.~21--22, Case~2,
and Remark~5.21]{PooTate}. Thus the complex kernel
is $\exp(2\pi i\,\mathrm{Tr}_{\mathbb C/\mathbb R}(zw))$
with twice Lebesgue measure, and at finite places
we take $\Psi$ in the tame calculation to be the
standard local character so the kernel is
$\Psi(-xy)$. This simultaneous change leaves the
global product of epsilon factors unchanged.
Indeed replacing the Fourier argument $y$ by $-y$
in the twisted dual integral multiplies the local
factor by $\mu_v(-1)$, whose product is one since
$-1$ is principal.

Put $h=a-b$ and take the local test function
$f(z)=\pi^{-1}\bar z^h\exp(-2\pi z\bar z)$.
Its transform is $\pi^{-1}(iw)^h\exp(-2\pi w\bar w)$.
In fact the Gaussian without the polynomial is
fixed by the two real Gaussian integrals
\cite[\S1.2]{PooTate}, and multiplication by
$\bar z$ acts by $(2\pi i)^{-1}\partial_{\bar w}$,
where $\partial_{\bar w}=(\partial_{\Re w}
+i\partial_{\Im w})/2$. Differentiation is justified
by Gaussian decay and $\partial_{\bar w}w=0$.
With multiplicative measure $2\,dr\,d\theta/r$
in polar coordinates the first zeta integral is
\[
 4\int_0^\infty r^{2(a+s)} e^{-2\pi r^2}\frac{dr}{r}
 =\Gamma_{\mathbb C}(a+s).
\]
For the twisted dual the monomial is
$w^{1-a}\bar w^{1-b}$ at zero. The transformed
test function thus gives $i^h\Gamma_{\mathbb C}(1-b-s)$.
Both integrals converge near $s=0$. Consequently
the complex contribution to the functional
equation for the finite products is
\[
 g(a,b)=i^{a-b}\frac{\Gamma_{\mathbb C}(1-b)}
                         {\Gamma_{\mathbb C}(a)} .
\]
Indeed \cite[Theorems~4.18 and~5.22(c)]{PooTate}
give the completed equation with epsilon factor
on the dual side, and removing the two infinite
factors gives exactly this ratio.

Let $\iota$ be a field embedding of the complex
numbers into a coefficient field and $\Omega\ne0$
a period there. Write
\[
 P_\Omega(a,b)=(a-1)!\,\Omega^{-a}
             \bigl(\iota(2\pi i)/\Omega\bigr)^{-b}.
\]
Choose the conjugate embedding for the dual and
use the same $\Omega$ there. The ordered dual
weights are then $(1-b,1-a)$. Writing $m=a-1$
and $n=-b$ gives
\[
 \frac{P_\Omega(a,b)}{P_\Omega(1-b,1-a)}
 =\frac{m!}{n!}\iota(2\pi i)^{n-m},
 \qquad
 g(a,b)=i^{m+n+1}(2\pi)^{m-n}\frac{n!}{m!}.
\]
Here $\Gamma(j+1)=j!$ follows by integration by
parts. Multiplication leaves exactly
$\iota(i)^{2n+1}$. Taking the product over the
chosen embeddings yields a single fourth root of
unity, a unit in any valuation ring containing it,
independent of the finite twists at fixed weights.
This computation requires the stated matching of
the period choices and does not identify the
periods of independently constructed measures.

\paragraph{The complementary set and a common point mass.}
Keep these critical weights fixed. Let $S$ contain
all places over $p$ and all finite places of
ramification of every character in the family,
and let $T\subseteq S$, both sets finite. Write
$\mu^*=\mu^{-1}|\cdot|_{\mathbb A_F}$ and use a
star on its local factors. At zero put
$e_v=\epsilon(\mu_v)$ with the simultaneous
choice of kernels just made, including at wildly
ramified places. Then
\[
 e_v e_v^*=\mu_v(-1),\qquad
 e_v B_v(0)=D_v^*(0),\qquad
 e_v^* B_v^*(0)=D_v(0).
\]
For the first identity apply the normalized local
functional equation twice, with the self-dual
measure of \cite[Proposition~4.8 and
Theorem~4.18(c)--(e)]{PooTate}. Fourier inversion
replaces $f(x)$ by $f(-x)$ and hence multiplies
the normalized integral by $\mu_v(-1)$. One can
cancel this integral for a test function with nonvanishing
normalized integral by part (d), even at a pole
of a local $L$-factor. The other identities follow
because the dual parameter is $a_v'/q_v$ and the
double dual is the original character. In the
ramified case both Euler polynomials are one.

Let $R$ be $S$ together with the finite places
dividing the different. Outside $R$ the unramified
calculation with $d_v=0$ gives $e_v=1$. Thus
\[
 \mathcal B_{S,T}(\mu,0)=
 \left(\prod_{w\mid\infty}g(a_w,b_w)\right)
 \left(\prod_{v\in R\setminus S}e_v\right)
 \left(\prod_{v\in S\setminus T}\mu_v(-1)\right)
 \mathcal B_{S,S\setminus T}(\mu^*,0).
\]
Indeed insert the full finite functional equation
into the continued product for the left side.
At $v\in T$ its epsilon factor changes $B_v(0)$
into $D_v^*(0)$. At $v\in S\setminus T$ the
product $e_vD_v(0)$ is $\mu_v(-1)B_v^*(0)$.
This accounts for every factor without cancelling
any special value.

To express this identity on the characters of a group $A$,
assume fixed multiplicative maps $r_v:F_v^\times
\to A$ and fixed characters $m_v$ with
\[
 \chi(r_v(u))=\iota(\mu_v(u))m_v(u),
 \qquad m_v=1\quad(v\nmid p).
\]
This is the local compatibility required of the
$p$-adic avatars. At $p$ only the value on $-1$
is needed, and $m_v(-1)^2=1$. For $v\in R\setminus S$
fix $\delta_v=\pi_v^{-d_v}$ and $V_v=q_v^{-d_v/2}$.

The unramified computation gives
$e_v=V_v^{-1}\mu_v(\delta_v)^{-1}$. Consequently
the two bracket values multiplied by their matched
periods after applying $\iota$ satisfy
\[
 F(\chi)=C\,\chi(y)\,G(\chi^*),\qquad
 y=\prod_{v\in R\setminus S}r_v(\delta_v^{-1})
         \prod_{v\in S\setminus T}r_v(-1),
\]
where $G$ uses the complementary marking and the
avatar of $\mu^*$, and
\[
 C=\prod_{w\mid\infty}\iota(i)^{1-2b_w}
   \prod_{v\in R\setminus S}\iota(V_v^{-1})
   \prod_{v\in S\setminus T}m_v(-1).
\]
Each volume term squares to $q_v^{d_v}$ with
$v\nmid p$, so $C$ is a $p$-adic unit. Hence
$C[y]$ is a single invertible point mass over a
valuation ring containing these constants. If
$A$ is pro-$p$ with $p$ odd and abelian, the
images of $-1$ are trivial, but the fixed signs
$m_v(-1)$ must still be retained. Where the characters
instead have the form $\chi_0\chi$ on a larger
abelian group with $\chi_0$ fixed and unit-valued,
first form $y$ there and absorb $\chi_0(y)$ into
$C$ before projecting to the quotient for $\chi$.
This gives a common multiplier at one stage.
Compatibility of its projections as stages vary
is a further condition.

\paragraph{Varying coefficients and varying support.}
There is a natural ring over which the grouped
limits above exist without compactness of the
coefficient ring. Take $p$ odd, and let $D_0$
be the valuation ring inside $\mathbb C_p$ of the
completed maximal unramified extension of $\mathbb Q_p$,
with uniformizer $p$. In fact the construction works
for any complete discrete valuation ring with
uniformizer $p$ and this isometric inclusion.
The coefficients just used belong to $D_0$ when
its residue field is $\overline{\mathbb F}_p$:
roots of unity of order prime to $p$ and square
roots of rational $p$-adic units are already there.
Indeed each residue root of $X^N-1$ for $p\nmid N$
or $X^2-u$ for $u\in\mathbb Z_p^\times$ has unit
derivative. From a root modulo $p^r$ add $p^r t$,
solving the resulting linear equation for $t$
modulo $p$ to lift one digit. Completeness gives
all the roots, since their distinct residues already
account for the degree. This includes the tame
additive values and the fourth roots. Any additional
fixed twist absorbed into the scalar must separately
have values in this ring for this assertion.

For the fixed nonprincipal ultrafilter $\mathcal U$
on the positive integers put
\[
 V=\prod_l D_0\big/
 \{(b_l):\ \forall r,\ \{l:b_l\in p^r D_0\}\in\mathcal U\}.
\]
Thus a limit here means the class of a sequence.
A nonzero class has a unique finite valuation $j$:
choose a precision at which it does not vanish
and partition the large set of nonzero reductions
by valuation. On the selected part divide by $p^j$
and take the inverse of the quotient termwise,
extending by ones elsewhere. This factors the
class as $p^j$ times a unit. Products add valuations,
so $V$ is a domain and every nonzero ideal is
generated by the least power of $p$ occurring in it.
It is complete. For compatible residues modulo
$p^r$ choose representing sequences $b^{(r)}$.
For index $l$ take the largest $n\le l$ for which
all representatives through $n$ agree pairwise
at $l$ modulo the smaller of their two precisions,
and use $b_l^{(n)}$. For every fixed $r$ the
chosen $n$ is at least $r$ on a large set by
finite intersection. This realizes every residue
simultaneously. The same quotient construction
on integral $\mathbb C_p$ sequences contains $V$
injectively by the isometry.

Here is the exact requirement on the varying
support. For finite nonempty sets $X_l$ carrying
the masses $b_{l,x}\in D_0$, suppose there is a
map $\rho$ from sequences of points modulo agreement
on a large set to $A$. Require that for each finite
quotient $C$ of $A$ and $c\in C$ the indicator of
$\rho\bmod C=c$ be represented by functions
$h_{l,c}:X_l\to\{0,1\}$. This means that along
every sequence of points the values agree with
the indicator on a large set. Then put
\[
 b_{C,c}=\left[\left(\sum_{x\in X_l}
                   b_{l,x}h_{l,c}(x)\right)_l\right]\in V .
\]
For fixed $C$ the indicators partition $X_l$ on
a large set, and for each refinement every coarse
indicator is the sum of its finer indicators there.
Indeed a failure on a large set in either assertion
would give a sequence of offending points, contrary
to the finitely many indicator comparisons on that
sequence. This also proves independence of the
representatives. Thus these masses give an element
of $V[[A]]$, a unit if the stage augmentations are
units on a large set by the finite group ring
argument above. For a single moving point the
answer is just $[(b_l)]\,[\rho((x_l))]$. For
general support the same offending-point argument
at each precision proves the required character
comparison whenever stage evaluations along every
point sequence represent the limiting character
at its image. In particular no bound on $|X_l|$
occurs.

Finally suppose a target ring $W$ embeds by $j$
in the same ring of integral sequence classes
and its image contains the classes of all $D_0$
sequences. Then $j^{-1}$ on $V$ gives a unique
unital coefficient map $V\to W$. On each finite
quotient this map preserves products, sums along
fibres and inverses of units. It therefore carries
the multiplier to $W[[A]]$. If the two measures
there have the prescribed same coefficient classes,
injectivity identifies them with the respective
images as well. This last containment is substantive:
even the residue of a sequence of pairwise distinct
elements of $\overline{\mathbb F}_p$ cannot be
represented by a constant residue, since each
equality set is finite. Ordinary convergence in
$D_0$ cannot be presumed.

\paragraph{Realizing the indicators by finite quotient maps.}
For the profinite limit constructed from bounded
finite quotients, one can produce the indicators
and even lift each finite character. We give the
construction to specify the topology needed here.
Let $H_l$ be profinite groups. For each index $i$
in a fixed family choose open normal subgroups
$N_{i,l}$ with $[H_l:N_{i,l}]\le B_i$ independently
of $l$. Let $Q_i$ be the group of sequences in
$H_l/N_{i,l}$ modulo equality on a large set.
It has at most $B_i$ elements: more distinct
classes would have representatives simultaneously
distinct on a large set by finite intersection.
Give $Q_i$ the discrete topology and let $H$ be
the closure of the image of
\[
 \Delta:\prod_l H_l\longrightarrow\prod_i Q_i,
 \qquad (g_l)\longmapsto \bigl([(g_lN_{i,l})_l]\bigr)_i .
\]
Use the subspace topology from the product on
the right. Let $L\le H$ be open, with open
subgroups $L_l\le H_l$ representing membership,
meaning $\Delta(g)\in L$ exactly when $g_l\in L_l$
on a large set. Write $\rho_0:L\to A$ for a
continuous homomorphism. For $X_l\subseteq L_l$
use $\rho((x_l))=\rho_0(\Delta(x))$.

Fix a finite continuous quotient $A\to C$ and
write $f:L\to C$ for the composite. Its kernel
contains the kernel on $L$ of projection to a
finite set $J$ of coordinates, since these kernels
form a neighbourhood basis at one. Hence $f$
factors through the finite group $P=\mathrm{pr}_J L$.
We claim there are continuous homomorphisms
$f_l:L_l\to C$ representing $f$ along every
sequence. For each $t\in P$ choose $g^t\in\prod_l L_l$
with $\mathrm{pr}_J\Delta(g^t)=t$. Indeed the
corresponding cylinder in $L$ is open in $H$
and meets the dense image. Replace components
outside $L_l$ by one on the exceptional small set.
Put $N_l=\bigcap_{i\in J}N_{i,l}$.

On a large set the cosets $g_l^t N_l$ are distinct
and multiply by the table of $P$. This follows by
testing the finitely many inequalities and products
on the coordinates of $J$. They exhaust the image
of $L_l$ in $H_l/N_l$ there after a further large-set
restriction: otherwise select an omitted coset
representative in $L_l$ at each offending index
and one elsewhere. Its sequence has projection
some $t\in P$ and therefore agrees with $g_l^t$
modulo $N_l$ on a large set, a contradiction.
The resulting identification of the image with
$P$ followed by the factor of $f$ gives $f_l$,
continuous since $N_l$ is open. Use the trivial
map at exceptional indices. For any $x_l\in L_l$
the same finite-coordinate comparison gives
$f_l(x_l)=f(\Delta(x))$ on a large set. Restricting
$1_{\{f_l=c\}}$ to $X_l$ proves precisely the
indicator assertion, without assuming the diagonal
map is onto.

If $f$ kills the prescribed limiting inertia
subgroups, the lifts are unramified off the
stage levels on a large set provided every
sequence of inertia elements outside those levels
on a large set maps into a limiting inertia
subgroup outside the limiting level. Otherwise
choose a violating place and inertia element at
each bad index, using the identity elsewhere,
and apply the comparison to that sequence.
In particular a finite continuous character of
$A$ lifts by taking $C$ to be its image, with
orders dividing the original order. Comparison
of two quotient maps under refinement also holds
uniformly on $L_l$ on a large set, by the same
choice of a violating sequence. These assertions
are for each fixed finite diagram. They do not
require an intersection over infinitely many
quotients.

\paragraph{Places, levels and inertia in the profinite limit.}
The inertia condition in the last paragraph follows
from the following construction. At each stage let
$H_l$ act on a nonempty set of places. For a place
$v_l$ let $D_l(v_l)$ be its stabilizer and let
$I_l(v_l)$ be a subgroup of it transported by
conjugation under this action. For ordinary places
these properties hold because inertia is the kernel
of the stabilizer action on the residue field and
transport of places identifies the residue actions.

Group sequences of places by equality of their
$H_l$-orbits on a large set. For each class choose
one sequence $v$ and form
\[
 D(v)=\overline{\Delta(\prod_l D_l(v_l))},
 \qquad I(v)=\overline{\Delta(\prod_l I_l(v_l))}.
\]
These closures are unchanged if membership is
required only on a large set, by changing the
other terms to one. Moreover $I(v)$ is normal in
$D(v)$ by continuity of conjugation and density.
Take as limiting places the disjoint union of
$H/D(v)$ over the classes, with inertia at
$hD(v)$ given by $hI(v)h^{-1}$. Normality makes
this independent of the representative. For any
sequence $u$ of the class choose $s_l$ carrying
$v_l$ to $u_l$ on a large set. Its place
$[u]=\Delta(s)D(v)$ is independent of that choice,
since two choices differ on the right by stabilizers
on a large set. This also shows that changing the
base sequence gives the same construction up to
equivariant identification: if the new base is
$u$, send $hD(u)$ to $h\Delta(s)D(v)$, since both
closed subgroups for $u$ are the conjugates by
$\Delta(s)$ of those for $v$. In particular
$[tu]=\Delta(t)[u]$ for sequences $t$ of group
elements.

Each $L$-orbit contains a point $[u]$, since for
$hD(v)$ the open coset $Lh$ meets the dense
diagonal image. More precisely,
\[
 [u']\in L[u]\quad\Longleftrightarrow\quad
 \{l:u'_l\in L_l u_l\}\in\mathcal U .
\]
The reverse implication follows by choosing
transporters in $L_l$ on this large set. For the
forward implication use $u$ as base in its class
and choose $s$ taking $u$ to $u'$ on a large set.
Then $\Delta(s)D(u)$ meets $L$. By openness and
the definition of $D(u)$ there are $d_l\in D_l(u_l)$
with $\Delta(sd)\in L$. Represented membership
gives $s_l d_l\in L_l$ on a large set, as required.

Thus for a union $S$ of finitely many $L$-orbits,
choose sequence representatives and let $S_l$ be
the union of the corresponding $L_l$-orbits. The
finite union property of the ultrafilter gives
$[u]\in S$ exactly when $u_l\in S_l$ on a large
set, including for the empty union. Any two such
representations agree on a large set, since a
sequence chosen from their symmetric differences
would otherwise contradict this equivalence.
For $u_l$ outside $S_l$ and $t_l\in L_l\cap I_l(u_l)$
on a large set we therefore have $[u]\notin S$
and $\Delta(t)\in L\cap I(u)$. This proves the
required preservation of unramifiedness.

Conversely, if the stage lifts kill all these
outside inertia groups on a large set, the finite
character on $L$ kills $L\cap I(u)$ for $[u]\notin S$.
Indeed the diagonal images of inertia sequences
lying in $L$ are dense in this intersection by
openness of $L$, and on each such sequence the
comparison and represented membership give value
one. Continuity finishes the argument, and
conjugation by $L$ covers the entire orbit.
No equality of the abstract diagonal image with
its closure is needed.

\paragraph{Residue degrees and corrected Frobenius lifts.}
At a sequence of places abbreviate the groups by
$D_l,I_l,D,I$. Assume $D_l/I_l$ is procyclic
with chosen geometric Frobenius generator modulo
inertia, lifted to $\phi_l\in D_l$. Put
\[
 J_l=(D_l\cap L_l)I_l,\quad J=(D\cap L)I,\qquad
 f_l=[D_l:J_l],\quad f=[D:J].
\]
These indices are finite since the subgroups
contain relatively open subgroups of compact
groups. They are the indices of the images in
the residue quotients. In the ordinary residue
description the subgroup fixing $\mathbf F_{q^b}$
over $\mathbf F_q$ has index $b$: the map
$x\mapsto x^q$ on $\mathbf F_{q^b}$ has order $b$,
since for $0<j<b$ the polynomial $X^{q^j}-X$ has
fewer than $q^b$ roots. Its inverse gives
the same index.

For $s_l\in D_l$ we have
\[
 \Delta(s)\in J
 \quad\Longleftrightarrow\quad
 \{l:s_l\in J_l\}\in\mathcal U .
\]
Indeed on the right choose $i_l\in I_l$ such that
$s_li_l\in L_l$ on a large set, using one elsewhere.
Conversely if $\Delta(s)I$ meets $L$, openness
of $L$ and density of the inertia sequences in
$I$ give such a sequence by represented membership.
Each coset of $J$ in $D$ is open, so choose a
sequence from $\prod_l D_l$ representing it.
The displayed equivalence applied to pairwise
differences makes the resulting $f$ stage cosets
distinct on a large set. They exhaust the cosets
there after restricting further, since a sequence
chosen in omitted cosets on a large set would
have image in one of the represented cosets.
Thus $f_l=f$ on a large set.

As $D_l/I_l$ is abelian, $J_l$ is normal and
$\phi_l$ generates $D_l/J_l$. Hence for these
indices choose $i_l\in I_l$ with
$\Phi_l=\phi_l^f i_l\in D_l\cap L_l$. At other
indices use the analogous choice with $f_l$.
Then $\Phi=\Delta((\Phi_l)_l)$ belongs to $D\cap L$
and agrees with $\Delta((\phi_l)_l)^f$ modulo $I$.
Two choices, even for different lifts of the same
residue generator, differ in $(D_l\cap L_l)\cap I_l$
at the stages and in $L\cap I$ in the limit.
In particular the preceding unramified finite
characters have the same value on all such choices,
and their stage values agree with the limiting
one on a large set. One cannot simply evaluate a
character of $L_l$ on $\phi_l^f$: for instance
in $D_l=C_2\times C_2$ with inertia the first factor
and $L_l$ the diagonal, $f_l=1$ but the generator
of the second factor needs the nonidentity inertia
correction.

This also explains the norm congruence used for
the tame errors. Take ordinary places over rational
primes $\ell_l\ne p$ on a large set, with residue
cardinalities $N_l=\ell_l^{f_l}$ for the subfields.
Include among the finite coordinates the actions
on $p^r$-th roots of unity for each fixed $r$.
These actions have uniformly bounded image at
fixed $r$ and induce the limiting cyclotomic
character by compatibility under reduction.
Modulo $p^r$ the action of $\Phi_l$ has exponent
$N_l^{-1}$. Indeed reduction on these roots is
injective: a root $\zeta$ reducing to one has
$1+\zeta+\cdots+\zeta^{p^r-1}$ reducing to the
unit $p^r$, so $\zeta=1$. Arithmetic Frobenius
acts by the $N_l$-power on the residue roots and
geometric Frobenius acts inversely. Thus if the
limiting cyclotomic character kills $D\cap L$,
its value on $\Phi$ is one and $N_l\equiv1\bmod p^r$
on a large set for every fixed $r$. This requires
no uniform choice of a set for all precisions.

\paragraph{Passing bounded functionals to the limit.}
The initial measures need not be sums of point
masses at the stages. On $L_l$ suppose we have
$\mathbb C_p$-linear functionals $\Lambda_l$ on
continuous functions factoring through the abelian
quotient unramified outside $S_l$. Assume on a
large set that
\[
 |\Lambda_l(F)|_p\le\sup_{x\in L_l}|F(x)|_p,
 \qquad
 \Lambda_l(1_E)\in\operatorname{Frac}(D_0)
\]
for every admissible $F$ and every admissible
clopen indicator $1_E$. Suppose $\rho_0$ kills
outside inertia. For a finite quotient $C$ of $A$
use the preceding homomorphisms $f_l$ to define
\[
 b_{C,c}=[(\Lambda_l(1_{\{f_l=c\}}))_l]\in V .
\]
Here and below put zero at exceptional indices.
The indicators are admissible on a large set and
the bound places their values in $D_0$, by
intersection of its fraction field with the
valuation ring of $\mathbb C_p$. The uniform
comparison under refinement and linearity give
compatibility. This constructs $\Theta\in V[[A]]$.

Let $X_l$ be admissible integral functions whose
values on each sequence $x_l\in L_l$ represent
$\chi(\rho_0(\Delta(x)))$ for a continuous integral
character $\chi$ with values in the integral
sequence ring. For every $r$ take $C$ through
which $\chi$ factors modulo $p^{r+1}$, by continuity
at one, and choose integral representatives
$t_{l,c}$ of its values at lifts of the elements
of $C$. On a large set
\[
 \sup_{x\in L_l}\left|X_l(x)-
                \sum_{c\in C}t_{l,c}1_{\{f_l=c\}}(x)
                    \right|_p\le |p|^r .
\]
Otherwise choose a violating point at each bad
index. The quotient class of this sequence is
constant on a large set and agrees with the
projection of its limiting image. The predicted
values differ there by at most $|p|^r$ since
their classes agree modulo $p^{r+1}$, a contradiction.
The bound on $\Lambda_l$ transfers this estimate
to the integrals. Taking classes gives agreement
with $\sum_c[(t_{l,c})_l]b_{C,c}$ modulo $p^r$,
hence
\[
                   [(\Lambda_l(X_l))_l]=\chi(\Theta).
\]
Indeed the sums on successively finer quotients
agree modulo the earlier precision by compatibility,
and the displayed class realizes all these residues.
Thus for the initial interpolation it suffices that
the individual stage evaluations be the prescribed
period-normalized bracket values. No rationality
on arbitrary continuous functions was needed.

\paragraph{An exact finite criterion for the stage hypotheses.}
Here is a way to isolate the arithmetic still
required. On a profinite abelian stage quotient
$P$ fix an integral unit-valued continuous character
$\eta$. Prescribe integral candidates $J(\psi)$
for the values on $\eta/\psi$ for every finite
character $\psi$. For each finite quotient $Q$ of
$P$ and $c\in Q$ form
\[
 b_Q(c)=|Q|^{-1}\sum_{\psi\in\widehat Q}
                              \psi(c)J(\psi).
\]
A functional of norm at most one on continuous
$\mathbb C_p$-valued functions with these values
exists exactly when every $b_Q(c)$ is integral.
Necessity follows by applying it to $\eta$ times
the fibre indicator, expanded by character
orthogonality.

Conversely the masses are compatible:
summing a character over a fibre of a refinement
gives zero unless it factors through the coarser
quotient, in which case the fibre size cancels
the change of denominator. They give a functional
$M$ on locally constant functions of norm at most
one by the ultrametric inequality. Every continuous
function is uniformly approximated by such functions
by compactness and the basis of open subgroups,
so $M$ extends uniquely by completeness. Now
$\Lambda(F)=M(F/\eta)$ has the desired bound and
evaluations by Fourier inversion, and uniqueness
follows from the same indicator expansion.
For descent to $D_0$ one must also check the
untwisted masses $M(1_E/\eta)$ belong to
$\operatorname{Frac}(D_0)$. In particular mere
integrality of the individual special values
does not justify the division by $|Q|$ when
$p$ divides it. The required congruences and this
coefficient condition are independent hypotheses of
the construction above.

\paragraph{Where the divisibility enters the adelic construction.}
There is a sufficient condition before taking
any Fourier sums. At a fixed stage let $F$ be
the number field, $S$ a finite set of finite
places containing those over $p$, $T\subseteq S$,
and $U$ an open subgroup of the product of local
unit groups. Write $Y$ for the finite adeles and
let $\mathrm{cl}$ be a continuous homomorphism
from the finite ideles to a profinite abelian
group $P$, trivial on units equal to one on $S$.
For a finite list of ideles $a$ with $a_v=1$
on $S$ and continuous $f:P\to\mathbb C_p$, put
\[
 G_a(x)=w(x)f(\mathrm{cl}((ax)^{-1})),\quad x\in U,
 \qquad w(x)=\prod_{v\in T,\ v\mid p}
                 N_{F_v/\mathbb Q_p}(x_v).
\]
This weight corresponds to taking every embedding
over each selected $p$-adic place once. Indeed
multiplication by $x_v$ after extending scalars
to a splitting field is diagonal in the product
of the embedding coordinates, by factoring a
separable defining polynomial into distinct linear
factors. Its determinant is the product of the
embedding values. Since multiplication by a unit
and its inverse preserve the integer lattice, the
determinant lies in $\mathbb Z_p^\times$. Thus
$w$ is continuous and has absolute value one.
The same argument below works for any continuous
$D_0^\times$-valued weight depending only on $S$.

Define $T_a f(y)$ by reading $z=a^{-1}y$. Require
$z$ integral off $S$ and, for some $x\in U$,
\[
 z_v=x_v^{-1}\quad(v\in T),\qquad
 z_v=x_v\quad(v\in S\setminus T).
\]
Use $G_a(x)$ there and zero otherwise. This is
unambiguous since the coordinates on $S$ determine
both the weight and the class. The projection of
$U$ to the unit groups on $S$ is compact and open:
$U$ is closed in the compact product because its
other cosets are open, and coordinate projection
is open on a product. Inverting the selected
coordinates is a homeomorphism. Combining this
image with the product of the integer rings off
$S$ gives a compact open subset of $Y$. The
projection from $U$ to its image is a quotient
map by openness, so $G_a$ descends continuously.
Extension by zero and multiplication of the
argument by $a^{-1}$ therefore give a continuous
compactly supported test function, linear in $f$, of norm
at most $\|f\|_\infty$ and preserving $D_0$-valuedness.

Suppose now that the lattice distributions
$\nu_{a,\sigma}$ on these test functions have norm at most
one and take $D_0$-valued test functions into $D_0$. For
a finite permutation group of indices define
\[
 \Lambda(f)=\sum_a\sum_\sigma
       \operatorname{sgn}(\sigma)\nu_{a,\sigma}(T_a f).
\]
The ultrametric inequality gives both stage
conditions, with no dependence on the number of
summands. These conditions persist after composing
test functions with a continuous reciprocity map into the
desired Galois quotient. Explicitly, if a continuous
function $h$ on a profinite group satisfies
$h(gab)=h(gba)$ for all triples and is invariant
on the right by outside inertia, its right
stabilizer is closed by continuity and normal
since $h(gxkx^{-1})=h(gk)$ for a stabilizing $k$.
It contains every commutator by interchanging
the last two inverse factors in $gab a^{-1}b^{-1}$.
Thus $h$ descends continuously to the quotient
by the closed normal subgroup generated by
commutators and outside inertia. Pullback from
that quotient preserves the norm bound and the
indicator condition.

In particular if the signed formula evaluates
$\eta/\psi$ to $J(\psi)$, then the numerator
in the finite criterion is exactly
$|Q|\Lambda(\eta\,1_{\{c\}})$, with the indicator
pulled back from $Q$. Hence divisibility comes
from integral lattice distributions before the
reciprocity comparison. To apply this argument
one must still construct those distributions
with the asserted bounds and prove the signed
formula for the specified critical values.

\paragraph{Assembling finite systems of integral distributions.}
We give a linear construction for the passage from
finitely many prescribed boxes to all boxes. This
step is distinct from taking classes of sequences
in a larger coefficient ring: the distributions
here must still take integral test functions into $D_0$
itself. Let $\mathcal I$ be the finite subsets of
an arbitrary set of box conditions, ordered by
inclusion. Call a property eventual if it holds
on a tail. There is a $\mathbb C_p$-linear map
\[
 \mathcal L:\mathbb C_p^{\mathcal I}\longrightarrow
 \mathbb C_p
\]
fixing eventual constants, carrying $D_0$-valued
families into $D_0$, and satisfying
$|\mathcal L(y)|_p\le r$ if $|y_i|_p\le r$
eventually and $y$ is uniformly approximable on
tails by finite $\mathbb C_p$-linear combinations
of $D_0$-valued families. We claim no bound on
arbitrary families.

Indeed put $k_0=D_0/pD_0$. In the $k_0$-space
of $k_0$-valued families modulo eventually zero
families choose a basis containing the constant
one, and lift its members to $D_0$-valued families
$b_j$, lifting one by one. For any finite selection
and any tail the rows $(b_j(i)\bmod p)_j$ there
span the full coordinate space. Otherwise a nonzero
linear functional annihilating these rows would
give a dependence of the selected classes. Choose
a square invertible array of rows modulo $p$.
Its lift has inverse over $D_0$ by the adjugate
formula. Thus for arbitrary $\mathbb C_p$ scalars
\[
 \sup_{i\text{ on the tail}}\left|\sum_j c_j b_j(i)\right|_p
                  =\max_j |c_j|_p .
\]
The upper bound uses integrality and the lower
bound follows by multiplying the selected values
by the inverse array. Projection onto the constant
basis coefficient is therefore contractive for
the seminorm given by the infimum of these tail
suprema on eventually bounded families.

Every $D_0$-valued family can be approximated in
this seminorm by finite $D_0$-linear combinations
of the lifts. Expand its residue class in the
basis, lift the finitely many coefficients and
subtract. On a tail the remainder is divisible
by $p$. Divide there, extend by zero elsewhere
and repeat. After $r$ steps the error is at most
$|p|^r$ on the intersection of the finitely many
tails. Consequently projection extends by limits
to the indicated approximable families: the
projected approximants are Cauchy, their limit is
independent of the approximation, and linearity
and the norm bound pass to the limit. Closedness
of $D_0$ gives the integral assertion. Eventually
zero families have seminorm zero. Extend to all
families by a vector space basis extension, using
zero on a complementary basis. This argument
requires no compactness of the unit ball of
$\mathbb C_p$.

Now let $\nu_{i,s}$ be contractive integral
distributions at each finite stage, indexed also
by a tuple $s$. For a continuous compactly supported
test function $f$, the family $\nu_{i,s}(f)$ is approximable
as above. In fact replacing $f$ by a constant on
each fibre of its reduction modulo a ball about
zero gives finitely many values by compactness of
its range. Choose zero on the zero fibre. All
nonzero fibres are compact open and their indicators
have integral distribution values. Contractivity
bounds the uniform error by the radius of the ball.
Hence $\nu_s(f)=\mathcal L((\nu_{i,s}(f))_i)$
is again a contractive integral distribution.

In particular suppose that on the boxes $q\in i$
the evaluations have the form
\[
 \nu_{i,s}(f_q)=A_s(q)+(\partial\beta_i)_s(q)
\]
with fixed $A$ and a coboundary computed by a
finite alternating sum of face evaluations.
Apply the same $\mathcal L$ to each scalar
coordinate of $\beta_i$. The resulting cochain
$\beta$ gives $\nu_s(f_q)=A_s(q)+(\partial\beta)_s(q)$
for every box, since each box belongs to every
sufficiently large index. Linear equivariance
relations on evaluations and vanishing on specified
boundary tuples pass in the same way. No bound on
the auxiliary cochain coordinates is needed.
This proves simultaneous assembly provided each
finite system admits the stated distributions and
correction cochain. It leaves the local residue
construction and the evaluation of its moments
to be established.

\paragraph{A criterion on shrinking adelic boxes.}
We spell out the local measure step for ordinary
places, where the test functions are monomials times
indicators of full boxes. Put $Y=\mathbb A_{F,f}^n$
and $U=\prod_{v\nmid\infty}\mathcal O_v^n$.
For $j\ge1$ let $B_j(x)=x+j!U$. These compact
open cosets form nested partitions and give a
neighbourhood basis: any basic neighbourhood
of zero imposes extra divisibility at only
finitely many places, and the valuations of $j!$
at each tend to infinity. A compact open $B$
is therefore a finite disjoint union of such
boxes at any sufficiently large common $j$, by
a finite subcover and refinement.

Let $Q_e$ be continuous monomials in the $p$-adic
embedding coordinates of $Y$, including $Q_0=1$.
Suppose $M_e$ are finitely additive
$\mathbb C_p$-valued functions on compact opens.
This additivity holds, for instance, when $M_e(B)$
is obtained by applying a fixed additive transform
to $1_B$, restricting the result to a fixed set,
then applying an additive residue evaluation and
a fixed period factor. There is a unique contractive
distribution $\nu$ on continuous compactly supported
functions taking $D_0$-valued test functions into $D_0$ and
satisfying $\nu(1_B Q_e)=M_e(B)$ for all $B,e$
if and only if
\[
 \begin{split}
 &M_0(B_j(x))\in D_0 \quad\text{for all }j,x,\\
 &\sup_{x\in B}|M_e(B_j(x))-Q_e(x)M_0(B_j(x))|_p
       \longrightarrow0
       \quad\text{for each nonempty }B,e .
 \end{split}
\]
Indeed the first assertion is necessary by
integrality and the second by contractivity
applied to $1_{B_j(x)}(Q_e-Q_e(x))$. The oscillation
on these boxes tends uniformly to zero for $x\in B$:
cover $B$ by finitely many boxes of arbitrarily
small oscillation contained in $B$ and refine.

Conversely the first condition and additivity
place $M_0(B)$ in $D_0$ for every compact open.
Integrate locally constant compactly supported
functions by their finite sums against $M_0$.
Common refinement proves independence, and the
ultrametric inequality bounds the result by the
supremum norm. Approximation on a compact open
containing the support by sampling one point in
each sufficiently fine box gives the unique
continuous extension. Closedness of $D_0$ gives
the integral assertion. For $1_B Q_e$ the difference
of the sampled sum from $M_e(B)$ is bounded by
the displayed supremum by additivity, regardless
of the number of boxes. This proves all moments.

Here is the precise reduction to smaller pieces
in a residue calculation. For a box $B'=B_j(x)$
suppose a finite decomposition gives
\[
 u M_0(B')=\sum_\alpha c_\alpha A_\alpha,\qquad
 u M_e(B')=\sum_\alpha c_\alpha R_e A_{\alpha,e},
\]
where $|u|_p=1$, $c_\alpha,A_\alpha\in D_0$,
and $R_e$ is a fixed normalization. Suppose for
each fixed box one can make $u$ arbitrarily close
to one, allowing the decomposition to change.
Then $M_0(B')\in D_0$ by closedness. This avoids
dividing in $D_0$ by a scalar known only to be
a unit in the larger valuation ring. Suppose also
that for each fixed $B,e$ and $\epsilon>0$, on
all sufficiently fine boxes in $B$ one can choose
the decompositions with points $y_\alpha\in B'$
such that
\[
 |R_e A_{\alpha,e}-Q_e(y_\alpha)A_\alpha|_p
 \le\epsilon .
\]
Subtracting $Q_e(x)$ times the first sum from
the second bounds the box discrepancy by the
maximum of $\epsilon$ and the oscillation of
$Q_e$ on $B'$. Hence these local assertions
suffice. The estimate must include $R_e$, which
need not have norm one.

For an auxiliary place away from $p$, additive
phases from a character trivial on its integer
ring are harmless in the coefficients $c_\alpha$.
Multiplication of the argument by a high power
of its residue prime makes it integral, so the
phase has order prime to $p$ and maps into $D_0$
by the root lifting argument above. This reasoning
does not establish integrality of the residue
terms $A_\alpha$ at the selected $p$-adic places.

\paragraph{Stability of the residue and its normalization.}
Here are two distinct estimates needed in the
cell calculation. Work in an algebra of germs
of $\mathbb C_p$-valued functions along a set $Z$,
with a specified subring of integral germs. Bounds
near $Z$ mean bounds on some allowed neighbourhood,
and finitely many such neighbourhoods admit a
common refinement. Call a tuple $a$ of germs a
parameter tuple if near $Z$ all $|a_j|_p\le1$
and at each point outside $Z$ some $|a_j|_p=1$.
Assume the residues $\mathcal R_a$ are linear,
satisfy $|\mathcal R_a(F)|_p\le r$ for $|F|_p\le r$
near $Z$, take integral data $(F,a)$ into $D_0$,
and obey
\[
 \mathcal R_{Ca}(F\det C)=\mathcal R_a(F)
\]
whenever both tuples are parameters and $C$ is
a matrix of germs. Only diagonal matrices are
needed here.

Suppose $|F|_p\le1$ and $(T,b)$ approximates
$(F,a)$ coordinatewise within $\epsilon<1$ near
$Z$, with $a$ a parameter tuple. Then $b$ and
$(a_jb_j)_j$ are parameter tuples: any unit
coordinate of $a$ remains a unit in $b$ at the
same point. Applying the transformation twice
gives
\[
 \mathcal R_a(F)-\mathcal R_b(T)
 =\mathcal R_{(a_jb_j)_j}
       \left(F\prod_j b_j-T\prod_j a_j\right).
\]
The numerator is bounded by $\epsilon$ by replacing
one factor at a time and using the ultrametric
inequality. Thus integral approximations yield
residue approximations in $D_0$ at the same precision.

Write $j$ for a pair of a coordinate
and a selected embedding $\sigma_j$, put
$\omega_j=\Omega_{\sigma_j}\ne0$, and denote
the cell values by $t_{e,e'}$ for two nonnegative
multi-indices. The normalizing scalar for a
nonzero cell scale $\gamma$ is
\[
 H_\gamma=\prod_j\frac{\iota(\sigma_j\gamma)}{\omega_j}.
\]
If $\mathcal R_{a_r}(F_r)=\Delta_r t_r$ with
$\Delta_r\to H_\gamma$, $t_r\to t_{0,0}$ and
the bounded data above admit integral approximations
within $p^{-r}$ for all large $r$, then
$H_\gamma t_{0,0}\in D_0$ by closedness. This
requires neither $\Delta_r$ nor $t_r$ separately
to be integral.

\paragraph{Uniformity in the cell scale.}
Write $A_j=\omega_j U_j$ and
$B_j=\omega_j V_j/\iota(2\pi i)$ for the two
target coordinates, with $|U_j|_p,|V_j|_p\le R$
on the compact region in question. We record
exactly what first-order estimates suffice.
Choose a nonzero power $d$ of $p$ small enough
in absolute value that all $dA_j,dB_j$ are integral.
For $N=\sum_j(e_j+e'_j)$ and tolerance $\epsilon>0$
choose a power $s$ of $p$ with
$0<|s|_p\le\min(1,\epsilon|d|_p^N)$.
Both choices precede the choice of cell.

Suppose the scaled evaluations
$L_{a,b}=H_\gamma d^{|a|+|b|}t_{a,b}$, where
$|a|=\sum_j a_j$, satisfy
\[
 \begin{aligned}
 |L_{a+\mathbf e_j,0}-dA_jL_{a,0}|_p&\le |s|_p,\\
 |L_{e,b+\mathbf e_j}-dB_jL_{e,b}|_p&\le |s|_p
 \end{aligned}
\]
for steps in the rectangles $0\le a\le e$ and
$0\le b\le e'$ respectively, with $\mathbf e_j$
the corresponding unit vector. Iterating first
along $a$ and then along $b$ introduces an error of at most $|s|_p$
in total, since the multipliers have norm at most
one. Dividing by $d^N$ gives
\[
 \left|H_\gamma\left(t_{e,e'}-
        \prod_j A_j^{e_j}B_j^{e'_j}\,t_{0,0}\right)\right|_p
 \le\epsilon .
\]
For a further fixed nonzero factor $R_e$ in the
box formula use tolerance $\epsilon/|R_e|_p$.

The two steps have different sufficient conditions.
For the first, it suffices that the difference
be a limit of $s$ times residues of functions
bounded by one with admissible parameters. For
the second, suppose multiplication by the scaled
conjugate coordinate on the residue locus agrees
with $c_j+sF_j$, where $|c_j-dB_j|_p\le |s|_p$.
If the evaluations with the preceding factors,
both with and without $F_j$, are bounded by one
and respect this identity, the difference is
$(c_j-dB_j)L_{e,b}$ plus $s$ times a bounded
evaluation. This proves the second inequality.
The required estimates must hold simultaneously
once $|\iota(\sigma_j\gamma)|_p^{-1}$ and
$|\iota(\overline{\sigma_j\gamma})|_p$ are small
enough for all $j$, with thresholds depending
only on the fixed weights, periods, region and
tolerance. The remaining geometric step is to
construct the integral approximations, derivative
presentations and conjugate-coordinate functions
with this uniformity.

\paragraph{Derivative and quasi-period calculations.}
We derive the two inequalities from explicit
hypotheses on presentations. All scalar identities
involving complex coefficients below are read
after applying $\iota$. Write $D_j=d\partial_j$
for the scaled derivatives. Use an algebra of
bounded numerators over the valuation ring,
stable under all $D_j$, and assume the parameter
products $P$ used below belong to it, with
$D_jP/s$ also in the algebra for the initial
presentations. Suppose the evaluation of a
presented fraction $F/P$ is bounded by one for
such numerators and admissible parameters. We
use $F/P$ as notation for a presentation, with
$P$ the product of the tuple entries. Assume that
squaring the tuple represents $F/P$ by $FP/P^2$
and that multiplication of its polar symbol by
$d w_j$ is represented by
\[
                  \frac{(D_j F)P-FD_jP}{P^2}.
\]
Here $w_j$ is the formal variable recording
differentiation. The first replacement preserves residue by the
diagonal transformation above. For the second,
compatibility of the polar symbol convention with
differentiation is required. Both new numerators
are bounded in the indicated algebra, and the
squared parameters are admissible since unit
coordinates remain units. Thus multiplication
by any monomial in $d w_j$ preserves the bound
by induction.

More precisely let $S(F)$ denote the simple
symbol with numerator $F$, and $C$ the basic
cell symbol. Write $\tau$ for the linear evaluation,
so that $\tau(w^a\bar z^b C)=t_{a,b}$, where $z$
ranges over the cell locus. Suppose for each large
$r$ that $\Delta_r S(F)$ has presentation $F/P_r$
for all bounded numerators, with $\Delta_r\to H_\gamma$.
Assume there are bounded $E_k$ such that under
$\tau$ after multiplication by any fixed symbol
needed below,
\[
 S(E_k)\longrightarrow C,\qquad
 S(D_j E_k)\longrightarrow dA_j C .
\]
No uniform convergence in the multiplying symbol
is required. At fixed $r,k$ the symbol
\[
 \frac{\Delta_r}{s}\bigl(d w_j S(E_k)-S(D_j E_k)\bigr)
 \quad\text{has presentation}\quad
 \frac{-E_k(D_jP_r/s)}{P_r^2}.
\]
This follows by writing both terms over the squared
tuple. Its evaluation after multiplication by
$(dw)^a$ has norm at most one. Multiply back by
$s$ and take $k$ to infinity first and then $r$
to infinity. Closedness of the ball gives exactly
the first inequality. The same argument without
subtraction gives
$|H_\gamma\tau((dw)^e G C)|_p\le1$ for each
bounded numerator $G$ acting by pointwise
multiplication on the locus, since $G E_k$ is
bounded and $G S(E_k)=S(G E_k)$.

For the conjugate coordinate put $\delta=\gamma^{-1}$,
$\kappa_j=\omega_j/\iota(2\pi i)$ and write the
locus as a subset of $x$ plus a lattice, so
$V_j=\iota(\overline{x_j})$. Suppose for a fixed
$q_j\ne0$ there is a bounded numerator $Z_j$
with the following properties, writing
$Q_j=\iota(q_j\overline{\sigma_j\delta})$ and
suppressing $\iota$ on coordinate values:
\[
 Z_j(x+l)=Z_j(x)+Q_j\overline{l_j},\qquad
 |Z_j(x)+(\kappa_j-1)Q_j\overline{x_j}|_p\le1 .
\]
Only lattice translates in the locus are needed.
Set
\[
 h_j=\frac{d}{sQ_j},\qquad
 c_j=d\overline{x_j}-s h_j Z_j(x).
\]
Since $|h_j|_p=|d/(s\iota(q_j))|_p
|\iota(\overline{\sigma_j\gamma})|_p$, the
conjugate smallness condition makes $h_j$ integral.
Now $c_j+s h_j Z_j(z)=d\overline{z_j}$ on the
locus, and
\[
 c_j-dB_j=-s h_j
       \bigl(Z_j(x)+(\kappa_j-1)Q_j\overline{x_j}\bigr).
\]
Hence $|c_j-dB_j|_p\le |s|_p$ and $c_j$ is integral.
Products of the preceding scaled conjugate
coordinates are therefore represented by bounded
numerators. Applying the bound with $G$ equal to
each such product and then its product with
$h_j Z_j$ proves the second inequality.

In this reduction the size conditions
$|d\,\omega_j\iota(\sigma_j\delta)|_p\le1$,
$|(d/s)\omega_j\iota(\sigma_j\delta)|_p\le1$
and $|d\,\iota(\sigma_j\delta)|_p\le1$ can all
be enforced together with $|h_j|_p\le1$ by
decreasing a single threshold for the two scale
parameters. There are finitely many $j$ and the
$q_j$ must be independent of the cell. The
existence of these presentations, bounded
derivative algebras, approximants and quasi-period
functions under these size conditions remains
a hypothesis.

\paragraph{Polar differentiation and the simple zero.}
We now prove the local compatibility used above.
At a point $x$ take ordered coordinates $z$ centred
at $x$ and work with convergent complex power series
in $n\ge1$ variables. Write $z^{[N]}=(z_i^N)_i$
and $[k]H$ for the coefficient of $\prod_i z_i^k$
in $H$. For a column $a$ of $n$ analytic germs
suppose $Ca=z^{[N]}$ for an analytic matrix $C$
and $N\ge1$. Define
\[
 R_a(H)=[N-1](H\det C),\qquad
 Q_a(F)(w)=R_a(F\exp(-w\cdot z)).
\]
In particular the coefficient of $w^m$ is
$(-1)^{|m|}/\prod_i m_i!$ times the coefficient
of $\prod_i z_i^{N-1-m_i}$ in $F\det C$,
zero if any exponent is negative. Equivalently,
modulo $(z_i^N:i=1,\ldots,n)$ these coefficients
recover $F\det C$ by reversing the exponents and
multiplying by $(-1)^{|m|}\prod_i m_i!$.
The discarded series lies in this ideal by
grouping terms according to the first exponent
at least $N$ and factoring out the corresponding
power. Each subseries converges on smaller polydiscs.

The formula for $R$ is independent of the matrix,
even with coefficients extended by $\epsilon^2=0$.
Indeed for two choices replace rows one at a time.
Each determinant difference is $\det B$ with
$Ba$ equal to $t=z^{[N]}$ except for a zero in
the replaced position $i$. Applying the adjugate
gives $(\det B)a_j\in(t_k:k\ne i)$ for every $j$.
Since $t_i$ is a row combination of the $a_j$,
\[
          (\det B)\prod_k t_k\in(t_k^2:1\le k\le n).
\]
After multiplication by $H$, taking $[2N-1]$
gives $[N-1](H\det B)=0$. Increasing $N$ to
$M$ multiplies each row by $z_i^{M-N}$ and
leaves the extracted coefficient unchanged,
so comparison at a common exponent suffices.

Put $P=\prod_i a_i$, $b=(a_i^2)_i$ and
$M=(n+1)N$. There is a matrix $B$ with
$Bb=z^{[M]}$, since every term in the expansion
of $((Ca)_i)^{n+1}$ contains some $a_k^2$.
Applying $B\operatorname{diag}(a_i)$ to $a$
shows $R_b(PH)=R_a(H)$. For $D=\partial_j$
put $G^+=G+\epsilon DG$ entrywise, a ring map
on scalar germs. Two matrices taking $a^+$ to
$z^{[M]}$ are
\[
 B\operatorname{diag}(a_i-\epsilon Da_i),
 \qquad
 \operatorname{diag}\bigl(z_i^{M-2N}
             (z_i^N-\epsilon D z_i^N)\bigr) C^+ .
\]
The first follows by cancelling the linear terms
in each pair of factors, the second by applying
the ring map to $Ca=z^{[N]}$ and doing the same.
Compare the coefficients of $\epsilon$ in
$R_{a^+}(H^+)$ computed using these matrices.
The first gives $R_b(PDH-HDP)$. With $K=H\det C$
the second gives
\[
 [N-1](DK)-N
 \left[z_j^N\prod_{i\ne j}z_i^{N-1}\right]K=0,
\]
where the second bracket extracts the indicated
monomial. Indeed differentiation of $z_j^N$
contributes exactly $N$. Taking
$H=F\exp(-w\cdot z)$ therefore gives
\[
 Q_b(PDF-FDP)(w)=w_j R_b(PH)=w_j Q_a(F)(w).
\]
Scaling by $d$ gives the claimed rule. Squaring
preserves the common zero set. Where some $a_i$
is a unit, $R_a$ vanishes since the adjugate
identity puts $\det C$ in $(z_i^N:1\le i\le n)$.
Extending symbols by zero outside the prescribed
locus thus respects the identity.

Finally, if $a(0)=0$ with invertible Jacobian $J$,
write $a=A(z)z$ by grouping each Taylor monomial
according to its first positive exponent. Then
$A(0)=J$, so $C=A^{-1}$ works with $N=1$ and
$Q_a(F)=F(0)/\det J$ in the chosen orders.
For $a_i=z_i^{m_i+1}$ take diagonal entries
$z_i^{N-1-m_i}$ for $N>\max_i m_i$.
This gives $Q_a(1)=\prod_i\bigl((-w_i)^{m_i}/m_i!\bigr)$
with the factorial taken in each factor.
These local identities require no bound on the
evaluation of the resulting symbols.

\paragraph{Constructing the cell parameters from character approximations.}
We isolate the geometric assumptions in the
construction of $\Delta_r$. Let $K$ be the CM
field, $\Phi$ its CM type, $I$ a nonempty finite
index set and $j=(i,\sigma)\in I\times\Phi$.
Use the same ordering for functions and variables.
Put $\delta=\gamma^{-1}$ and
$\lambda_j=\omega_j\iota(\sigma\delta)\ne0$.
Write $x$ for the embedded centre, $L$ for the
period lattice at level $\delta$, and take the
cell locus to be $x+L$. Thus in field coordinates
the differences from the centre belong to
$(\gamma\mathcal O_K)^I$. Let $Y$ be the
marked points, including $x$, and let $D_x$
be the residue disc of $x$ modulo $L$.

Choose an integral basis $\beta_m$ of $\mathcal O_K$,
and assume $p$ does not divide the discriminant.
Suppose the images under $\iota$ of all entries of
$B=(\tau(\beta_m))_{m,\tau}$ lie in $D_0$,
where $\tau$ runs over \emph{all} embeddings and
$D_0$ contains $\mathbb Z_p$. Since
$(BB^{\rm t})_{mm'}=\sum_\tau\tau(\beta_m\beta_{m'})
=\operatorname{Tr}_{K/\mathbb Q}(\beta_m\beta_{m'})$,
$(\det B)^2$ is the discriminant. Thus $\iota(\det B)^{-1}$ belongs
to $D_0$ by multiplying $\iota(\det B)$ by the
inverse discriminant. The adjugate gives
$c_{\sigma m}=(B^{-1})_{\sigma m}$ with images
in $D_0$ and
$\sum_m c_{\sigma m}\tau(\beta_m)=
\mathbf1_{\sigma=\tau}$.

At precision $r$ assume an algebra of $L$-periodic
functions regular near $Y$, integral in value there
after $\iota$, containing the constants $c_{\sigma m}$
and the following functions. We require the character
approximants at levels $\beta_m\delta$ to belong
to this common algebra and to satisfy
\[
 \chi_{mi,r}(x)=1\quad\text{eventually},\qquad
 \iota(\partial_{k,\tau}\chi_{mi,r}(x))
 \longrightarrow
 \mathbf1_{i=k}\,\iota(\tau\beta_m)\lambda_{k,\tau}
 \qquad(\tau\in\Phi).
\]
Also require $h_r(x)=0$ and
$|\iota(1-h_r(y))|_p<1$ on $Y\setminus D_x$.
Define
\[
 b_{j,r}=\sum_m c_{\sigma m}(\chi_{mi,r}-1),
 \qquad a_{j,r}=b_{j,r}+(1-b_{j,r})h_r^2 .
\]
Both belong to the algebra. For all sufficiently
large $r$ they vanish at $x$ and have the same
first derivatives there because $h_r^2$ vanishes
to second order. On $Y\setminus D_x$ the identity
$1-a_{j,r}=(1-b_{j,r})(1-h_r)(1+h_r)$
shows that every $a_{j,r}$ has unit value.
The embedded derivative matrix at $x$ tends
entrywise to $\operatorname{diag}(\lambda_j)$
by the dual basis identity. Its determinant
$\iota(J_r)$ therefore tends to $\prod_j\lambda_j$,
and eventually has exactly the norm of this
product by the ultrametric inequality. In particular
\[
       \Delta_r=J_r^{-1},\qquad
       \iota(\Delta_r)\longrightarrow
       \prod_j\lambda_j^{-1}=H_\gamma .
\]
Here $\Delta_r$ denotes the complex scalar before
embedding. The same threshold works for every
numerator.

\paragraph{Excluding further zeros on a chart.}
We specify what is needed to pass from marked
points to a neighbourhood. A chart has a complex
domain and a tube on which integral functions
have values of norm at most one. Assume a function
with unit value at a marked point admits a chart
around it where the function is nonvanishing on
the domain and a unit throughout the tube. At
$x$ require that such charts can cover the whole
marked disc in their tubes, also after intersecting
finitely many charts around $x$. Assume local
charts covering $Y$ can be combined into a chart
whose domain and tube lie in the respective unions,
with domain containing $x+L$. These are geometric
hypotheses.

Use reference coordinates $t$ vanishing at $x$
with nonsingular derivative there. Assume locally
their common zeros lie in $x+L$, and simultaneous
strict smallness on the tube implies membership
in $D_x$. Require
$|\iota(\partial_j t_i(x))|_p\le|\lambda_j|_p$,
and that every integral function under consideration
vanishing at $x$ is a linear combination of the
$t_i$ with integral regular coefficients on a
chart around $x$. Write $a_r=Gt$ there.
Differentiating at $x$ and expanding the determinant
of $t'(x)$ by permutations gives
\[
 \prod_j|\lambda_j|_p
 =|\iota(J_r)|_p
 =|\iota(\det G(x))|_p\,|\iota(\det t'(x))|_p
 \le |\iota(\det G(x))|_p\prod_j|\lambda_j|_p .
\]
Integrality gives the reverse bound on the first
factor, so $\det G$ is a unit at $x$.

On its
unit chart the identity
$(\det G)t=\operatorname{adj}(G)a_r$ forces
$t=0$ at every common zero, and forces all $t_i$
to be strictly small wherever all $a_{j,r}$ are
strictly small, since the minors are integral.
Elsewhere on $Y$ use the unit charts of $a_{j,r}$
constructed above. Combining these charts preserves
both implications. Periodicity now gives exactly
$x+L$ as the zero locus and the same Jacobian
at each translate. The simple-zero calculation
therefore gives $\Delta_r S(F)$ for every regular
numerator $F$ on this chart. To obtain parameters
along $Z$ one still needs the tube comparison
carrying strict smallness into $Z$, as well as
the stated chart and approximation hypotheses.

\paragraph{Finite representatives and separation at precision $r$.}
We give sufficient conditions for the two functions
used above. Keep the unramified ordinary setting
and write $\mathcal O$ for the valuation ring of
$\mathbb C_p$. At precision $r$ require values
in $D_0+p^r\mathcal O$ after embedding on the
specified \'etale locus near $Z$, whenever
\[
  |\iota(\sigma(\delta x_i))|_p\le1
       \qquad(i\in I,\ \sigma\in\Phi).
\]
Here and below we identify a field vector with
its embedded point where appropriate.
The neighbourhood may shrink with $r$.
This precision condition is closed under sums
and products because $D_0\subset\mathcal O$
and $p^r\mathcal O$ is an ideal of $\mathcal O$.

Assume $Y$ meets finitely many residue discs
modulo $L$, with representatives $S$ including
$x$. Suppose integral periodic functions regular
at $S$ extend integrally across the corresponding
discs with constant reduction on each. Assume
that for each $s\in S\setminus\{x\}$ there is
such a function $g_s$ with distinct reductions at
$s$ and $x$. Allow integral scalar constants.
Then
\[
 B(z)=\prod_{s\in S\setminus\{x\}}
       \frac{g_s(z)-g_s(s)}{g_s(x)-g_s(s)}
\]
is integral since the denominators are units.
It equals one at $x$ and vanishes at every other
representative. Thus $U=1-B$ vanishes at $x$
and reduces to one throughout $Y\setminus D_x$,
including the vacuous case $S=\{x\}$.

For the precision assertion suppose the embedded
values of $U$ on the relevant \'etale neighbourhood
lie in a compact subset of $\mathcal O$.
It suffices more generally that they are uniformly
within some $\eta<1$ of elements of $D_0$.
Indeed in the compact case each value has a lift
of its residue in $D_0$ by residue surjectivity.
Open balls of radius strictly less than one
centred at these lifts cover the compact set
when the radii are chosen larger than the individual
errors. Take the largest radius of a finite subcover.
Increase $\eta$ to at least $p^{-1}$. For
$u,v\in\mathcal O$ with $|u-v|_p\le\eta$,
the binomial expansion at $v$ gives
\[
 |u^p-v^p|_p\le
 \max\{p^{-1}|u-v|_p,|u-v|_p^p\}
 \le\eta|u-v|_p ,
\]
since the intermediate binomial coefficients
are divisible by $p$. Hence
$|u^{p^N}-v^{p^N}|_p\le\eta^{N+1}$.
Choosing one $N$ with $\eta^{N+1}\le p^{-r}$
and taking $v\in D_0$ for each embedded value
$u$, we obtain $h_r=U^{p^N}$ of the required
precision. It still satisfies $h_r(x)=0$ and reduces
to one off its disc. No isolation of its zeros
inside that disc is required.

\paragraph{Pulling back a character in one field variable.}
Write $P(t)=(\sigma t)_{\sigma\in\Phi}$,
$e(t)=\exp(2\pi i\operatorname{Tr}_{K/\mathbb Q}t)$,
and let $D$ be the additive subgroup of field
elements mapping into the standard residue disc
of zero. Put $T_r=D\cap p^{-r}\mathcal O_K$.
For the centre calculation only $0\in T_r$ is
needed. Fix $\alpha=\beta_m\delta$ and $i$.
The linear map
\[
 (Az)_\tau=\tau(\alpha)z_{i,\tau}
\]
takes $L$ into $P(\mathcal O_K)$ because
$\alpha\gamma=\beta_m$ is integral. We use
the following one-variable hypotheses.
\begin{itemize}
\item There is an integral regular periodic
function $G_r$ on a chart with tube containing
$0$ and $P(\alpha(s_i-x_i))$ for $s\in S$.
It satisfies $G_r(P(t))=e(t)$ on $T_r$.
On points $P(t)$ of the tube with
$|\iota(\tau t)|_p\le1$ for every $\tau\in\Phi$
its embedded value belongs to $D_0+p^r\mathcal O$.
\item For an integral regular germ $G$ at zero
satisfying $G(P(t))=G(0)e(t)$ on $T_r$,
assume
\[
 |\iota(\partial_\tau G(0))-
        \iota(G(0))\omega_\tau|_p\le C_\tau p^{-r}
\]
with $C_\tau$ independent of $r$ and $G$.
Here regularity includes the integral model
on which the torsion values are defined.
\end{itemize}
Assume also that tubes contain whole residue discs,
that $A$ respects disc differences, and that
translation and pullback preserve integral
regularity and give neighbourhoods of the marked
points on which the indicated tube conditions
hold. Then $A(y-x)$ lies in the indicated tube
for each $y\in Y$ by comparison with its
representative. Set
$\chi_{mi,r}(z)=G_r(A(z-x))$ on the pullback.
It is periodic and equals one at $x$ for every
$r$. If $|\iota(\tau(\delta y_i))|_p\le1$
at the points of the \'etale locus, the same bound for the
centre gives $|\iota(\tau(\alpha(y_i-x_i)))|_p
\le1$ by integrality of $\beta_m$. Thus the
precision assertion applies at these points.

More generally take $t=\alpha(y_i-x_i)\in T_r$.
Translation by $P(t)$ gives a germ with values
$e(t)e(v)$ at $P(v)$ for $v\in T_r$, since
$T_r$ is a group. Applying the derivative estimate
to this translate and using the chain rule yields
\[
 \left|\iota(\partial_{k,\tau}\chi_{mi,r}(y))-
 \mathbf1_{i=k}\iota(\tau(\alpha)e(t))\omega_\tau
 \right|_p
 \le \mathbf1_{i=k}|\iota(\tau\alpha)|_p C_\tau p^{-r}.
\]
This proves the required limit at the centre
and at each fixed point with $t\in\bigcup_r T_r$,
since the groups increase. The loss depending
on $\alpha$ is harmless for a fixed cell.
Neither the construction of $G_r$ nor the
derivative estimate follows from finite
representatives alone.

\paragraph{Extending the torsion character.}
We reduce the first one-variable hypothesis to
precise hypotheses on theta functions. Write
$R=\mathcal O_K$, $V=\mathbb C^\Phi$,
$L_0=P(R)$ and identify $K/R$ with $P(K)/L_0$.
Let $\Sigma$ consist of the primes selected by
$\iota\tau$ for $\tau\in\Phi$.
For $y\in K$ let $I_y=\{a\in R:ay\in R\}$.
Put
\[
 E=\{y\in K:\ I_y\not\subseteq\mathfrak p
        \text{ for all }\mathfrak p\in\Sigma\},
\]
equivalently the elements integral at each
$\mathfrak p\in\Sigma$, by the definition of localization.
We use the local identification of these valuation
rings with the conditions $|\iota(\tau y)|_p\le1$,
and the connected-disc condition that for $t\in D$,
$I_t$ is contained in no maximal ideal outside
$\Sigma$. Both are arithmetic hypotheses.
Thus $D\cap E\subset R$, since a proper ideal
is contained in a maximal ideal (apply the maximal
principle to proper ideals containing it, taking
unions of chains).

Put $q=p^r$. On $P(T_r+E)$ prescribe
$\chi(P(t+y))=e(t)$ for $t\in T_r$, $y\in E$.
The ambiguity in $t$ belongs to $D\cap E$,
and the trace of an integer is integral by the
matrix of multiplication on an integral basis.
This proves compatibility, including triviality
on $L_0$. Extend $\chi$ to an additive character
of $V$ with values in the complex unit circle.
Indeed a maximal extension exists by taking unions
of chains. If its domain $W$ omits $v$, the
integers $j$ with $jv\in W$ form $d\mathbb Z$.
For $d>0$ choose a $d$th root of $\chi(dv)$
as the value at $v$, and for $d=0$ choose one.
Multiplication then defines an extension on
$W+\mathbb Zv$, a contradiction. No continuity
is used.

We will need division within $E/R$. Given $y\in E$
and $m=p^N$, choose $a\in I_y$ congruent to one
at every prime in $\Sigma$. Indeed for each such
prime $\mathfrak p$, $I_y+\mathfrak p=R$ gives
$a_{\mathfrak p}\in I_y$ congruent to one there.
Take $a=1-\prod_{\mathfrak p}(1-a_{\mathfrak p})$.
In the finite ring $R/mR$ two positive powers
$a^u,a^{u+v}$ coincide, $v>0$. Set
\[
       y'=(1-a^v)y/m .
\]
Then $my'-y\in R$ and
$a^{u+1}y'=((a^u-a^{u+v})/m)ay\in R$.
Thus $y'\in E$, as required. Literal division
of $y$ by $m$ need not have this property.

\paragraph{Power and rescaling of the theta quotient.}
Fix a positive Hermitian form $H$ on $V$ and set
$\psi_H(z,t)=\exp(-\pi i\,\operatorname{Im}H(z,t))$.
A normalized section of form $B$ means
$f(z)=\exp(-\pi B(z,z)/2)\theta(z)$ with
$\theta$ holomorphic and
$\psi_B(z,l)f(z+l)=f(z)$ for $l\in L_0$.
Use a form for which these periods are compatible.
Suppose there is a fixed $p^{-1}\le\eta<1$
such that for each $m=p^N$ and finite set
$S_0\subset P(K)$ we have normalized sections
$f,g$ of form $(qm)^2 H$ with the following
properties.
\begin{itemize}
\item Both are one at zero, integral after
embedding at all points of $P(K)$, and $g$ is
a unit at $z/m$ for $z\in S_0$. For $qm\,t\in L_0$,
\[
 \psi_H(qm\,z,qm\,t) f(z+t)=\chi(t)f(z)
\]
and the same holds for $g$ with character one.
\item For $y'\in E$ with $g(P(y'))$ a unit,
the embedded quotient $(f/g)(P(y'))$ is within
$\eta$ of some element of $D_0$.
\end{itemize}
The second hypothesis must hold with the same
$\eta$ before choosing the power. We also use
the chart rule that a quotient of two sections
of the same form integral on torsion is integral
regular on the unit tube of the denominator,
with that tube interpreted on torsion points.

Choose $N$ with $\eta^{N+1}\le p^{-r}$.
Put $F(z)=f(z/m)^m$, $B(z)=g(z/m)^m$.
These are normalized sections of form $mq^2H$.
Indeed their holomorphic parts are the old ones
evaluated at $z/m$ and raised to $m$, by scaling
the quadratic exponential. For $l\in L_0$ use
$t=l/m$ in the translation formula at $z/m$.
The phase to power $m$ is $\psi_{mq^2H}(z,l)$
and $\chi(l/m)^m=\chi(l)=1$.
The new sections are integral on torsion and
$B$ is a unit on $S_0$. Thus $G_r=F/B$ is
defined there. If $qz\in L_0$, applying the
same translation formula at zero with $t=z/m$
gives $B(z)=1$ and $F(z)=\chi(z)$.
In particular $G_r(P(t))=e(t)$ for $t\in T_r$.

Finally suppose $z=P(y)$ lies in the unit tube
and $y\in E$. Choose $y'$ as above. Since
$mP(y')-z\in L_0$, the quotient at $z$ equals
$(f/g)(P(y'))^m$. The period phase is a root
of unity here: indeed for a torsion point $z$
choose $b>0$ with $bz\in L_0$.
On two lattice vectors the phase is one by
composing the period law at zero in two steps
and using $B(0)=1$. Bilinearity then gives
$\psi_{mq^2H}(z,l)^b=1$. Thus the unit property
of $B$ also transfers and $g(P(y'))$ is a unit.
The power estimate above yields
$\iota(G_r(z))\in D_0+p^r\mathcal O$.
This establishes the reduction without assuming
that the complex embedding preserves absolute
values. The existence and uniform arithmetic
control of the sections remain to be proved.

\paragraph{Integral interpolation bases and fixed coefficients.}
Here is a reduction of the uniform arithmetic
condition. Keep $H$ fixed and put
$T=P(K)$ and $T_2=\bigcup_{a\ge0}2^{-a}L_0$.
For $M=qm$ let $W$ be either of the two spaces
of normalized sections of form $M^2H$ satisfying
the respective translation laws above. Make the
following assumptions.
\begin{itemize}
\item In the ambient finite-dimensional space
of normalized sections of that form, evaluations
at a finite set $X_M\subset T_2$ separate sections
and bound their values on $T$. Explicitly, for
each section $v$ and $z\in T$,
\[
      |\iota(v(z))|_p\le\max_{x\in X_M}|\iota(v(x))|_p .
\]
In $W$ there exists a section $u$ integral on $T$
and a unit at zero and at the required finite
set of points (empty for the numerator and
$S_0/m$ for the denominator).
\item Use one family $\mathcal A$ of field
automorphisms of $\mathbb C$ fixing every root
of unity of order prime to $p$. For each
$\sigma\in\mathcal A$ and $v\in W$ there is
$v^\sigma\in W$ with
$v^\sigma(x)=\sigma(v(x))$ on $T_2$.
For $y\in E$ assume that
\[
 \sigma(v(P(y)))=c_{\sigma,M,y}v^\sigma(P(y))
\]
with the same nonzero multiplier for both
spaces. It suffices to have this identity for
one representative of each class in $E/R$,
since ratios are periodic.
\end{itemize}
These assumptions apply for every $m=p^N$.
The existence of $u$ is required before any
rationality condition is imposed.

For $d=\dim W$ choose $d$ points $x_i$ of
$X_M$ maximizing the embedded absolute value
of the evaluation determinant in any fixed
basis of $W$. The maximum is positive by
separation. The dual interpolation sections
$b_i$ satisfy $b_i(x_j)=\mathbf1_{i=j}$.
Replacing row $i$ by the evaluation at $x$
multiplies the determinant by $b_i(x)$, by
expanding that row in the selected rows.
Thus each $b_i$ is integral on $X_M$, hence
on $T$. For any $v\in W$,
$v=\sum_i v(x_i)b_i$. In particular
$b_i^\sigma=b_i$ by the uniqueness of interpolation,
since zero and one are fixed. This proves
invariance of their values on $T_2$ without
assuming that $\sigma$ preserves complex limits.

For each $i$ choose $d_i$ equal to zero or to
a root of unity of order prime to $p$ with
$|\iota(u(x_i)-d_i)|_p<1$. Such a lift exists
by the residue lifting argument above, since
every nonzero residue belongs to a finite
multiplicative group of order prime to $p$
and $\iota$ maps the full set of roots of each
such order onto itself. Put $v=\sum_i d_i b_i$.
Then uniformly on $T$
\[
 |\iota(u(z)-v(z))|_p
 \le\max_i|\iota(u(x_i)-d_i)|_p<1 .
\]
Consequently $v$ is integral and retains all
prescribed units. Its values on $T_2$ are fixed
by $\mathcal A$, as are those of $v/v(0)$.
The latter section has value one at zero.
Apply this separately in both spaces to obtain
$f,g$. Their ratio at $P(y)$, $y\in E$, where
the denominator is nonzero, lies in the common
fixed field by cancellation of $c_{\sigma,M,y}$.
In particular this conclusion requires an action
on both spaces compatible with the same evaluation
law. The approximation errors for individual
sections need not be bounded away from one as
$M$ varies.

\paragraph{A sufficient uniform bound on the fixed field.}
Normalize $\nu(c)=-\log_p|\iota(c)|_p$ for
$c\ne0$. Suppose the fixed field lies in an
extension of degree at most $b$ of a subfield
with integral valuations, with $b$ independent
of $M$. In fact a degree bound for each element
over that subfield suffices. A nonzero fixed
element $c$ of positive valuation satisfies
$\nu(c)\ge1/b$. Indeed in a polynomial relation
$\sum_i a_i c^i=0$ of degree at most $b$,
the minimum of $\nu(a_i)+i\nu(c)$ over nonzero
terms occurs twice, since a unique largest term
in norm cannot cancel. Subtracting the two
equalities proves the claim. For an integral
fixed quotient subtract its residue lift as above,
which is itself fixed. The difference is zero
or has valuation at least $1/b$, so
$\eta=p^{-1/b}$ works for every power in the
preceding construction. Equivalently for this
application one may assume directly a common
positive lower bound for positive valuations
in the fixed field. Neither a separate discrete
field at each level nor a separate strict error
bound at each level supplies this uniformity.
The ambient evaluation bound, unit sections,
compatible action and uniform field bound are
still hypotheses.

\paragraph{One finite set of constants for all levels.}
We now discharge the field bound under a precise
size condition on the family of automorphisms.
Here we require that $\iota$ factor as a field
isomorphism $j:\mathbb C\to\overline{\mathbb Q}_p$
followed by the inclusion in $\mathbb C_p$.
The isomorphism is abstract. Fix a finite set
$S\subset\mathbb C$ and suppose $\mathcal A$
contains every field automorphism fixing $S$
pointwise, preserving $|\iota(\cdot)|_p$ and
fixing every root of unity of order prime to $p$.
The same $S$ must work for all the section
spaces used with the given polarization.
Then one may take
\[
 b=[\mathbb Q_p(j(S)):\mathbb Q_p],\qquad
 \eta=p^{-1/b}.
\]

To prove this put
$U=\mathbb Q_p(\mu_{p'})$, with $\mu_{p'}$
the roots of unity of order prime to $p$,
and $F=U(j(S))$ inside $\overline{\mathbb Q}_p$.
First every $\mathbb Q_p$-automorphism of the
algebraic closure preserves the absolute value.
Indeed on any finite extension with basis $e_i$
the norm of $\sum a_i e_i$ is bounded above
and below by positive constants times
$\max_i|a_i|_p$. For the lower bound restrict
to coefficient vectors of maximum norm one.
Every sequence there has a convergent subsequence
by successive extraction modulo $p^k$ in all
coordinates and completeness. The limit still
has maximum norm one. Continuity, which follows
from the triangle inequality, and linear
independence therefore preclude norms tending
to zero. Scaling gives the general assertion.
The same bounds with possibly different constants
hold for the image basis. Apply the comparison
to all positive powers of an element in the
finite extension and take roots to obtain equality
of absolute values.

If $c$ is fixed by $\mathcal A$, then $j(c)\in F$.
Otherwise its minimal polynomial over $F$ has
another root, by separability in characteristic
zero. Sending $j(c)$ to that root gives an
$F$-embedding which extends to an automorphism
of $\overline{\mathbb Q}_p$. Indeed take a maximal
partial extension by unions of chains. Any missing
element could be adjoined by choosing a root of
its transported minimal polynomial. The resulting
image is algebraically closed and contains $F$,
so it contains every element algebraic over $F$
in the closure. Conjugating this automorphism
by $j$ now gives a member of $\mathcal A$ moving
$c$, a contradiction. This argument applies
simultaneously to all fixed quotients, regardless
of the levels at which they occur.

The field $U$ has integral valuations
by the following finite calculation. Start with
$\mathbb Q_p$ and adjoin one prime-to-$p$ root
$\zeta$ at a time. Over the preceding field let
the distinct conjugates be $\zeta_1,\ldots,\zeta_d$.
They have pairwise unit differences: if
$\xi\ne1$ is the quotient of two distinct roots
of order dividing $N$, $p\nmid N$, then
$\sum_{k=0}^{N-1}\xi^k=0$, so $\xi$ cannot reduce
to one, as the sum would reduce to $N\ne0$. For a polynomial $P$ over the preceding
field of degree less than $d$, the values
$P(\zeta_i)$ have equal norm by extension of
embeddings and the isometry just proved. The
Vandermonde matrix has integral entries and
unit determinant, hence integral inverse by the
adjugate formula. Thus the common norm equals
the largest coefficient norm. Every element
of the simple extension has this polynomial
form by reduction modulo the minimal polynomial.
Induction proves the assertion because every
element of $U$ uses only finitely many roots.

Finally $b$ is finite by algebraicity of the
finitely many constants. A basis of
$\mathbb Q_p(j(S))$ over $\mathbb Q_p$ spans
$F$ over $U$: its $U$-span is closed under
products by the multiplication table, and
multiplication by any nonzero member is injective
and hence surjective on that finite-dimensional
span. Thus $[F:U]\le b$, giving the claimed
bound by the preceding argument applied after
$j$. Only the degree over $U$ is needed.

In particular finitely many auxiliary conditions
each ensured by fixing finitely many constants
can be imposed together by taking their union.
This reasoning requires a proof that those
conditions imply the action at \emph{every}
level. Applying it anew for each power would
leave $b$ dependent on the power being chosen.

\paragraph{Extending the ambient action from levels one and four.}
Let $N_l$ denote the normalized sections of form
$lH$ on $V$ with periods $L_0$. We prove a
sufficient criterion for the action on these
spaces simultaneously. Assume $L_0$ is a full
real lattice, $N_1,N_4$ are finite dimensional,
$N_1$ has no common zero on $V$, and
\[
 N_{2l}=\operatorname{span}_{\mathbb C}
          \{uv:u,v\in N_l\}\qquad(l=4\cdot2^a,\ a\ge0).
\]
The inclusion from right to left follows by
multiplication of the Gaussian factors and period
laws. Surjectivity is a geometric hypothesis.
Take $d\in N_1$ nonvanishing on $T$. Such a $d$
exists: for a basis $u_0,\ldots,u_{k-1}$ of $N_1$
take $d=\sum_{i<k}t^iu_i$ with $t\in\mathbb C$
suitable. Each point of the
countable set $T$ excludes only finitely many
$t\in\mathbb C$ by the absence of common zeros.

For each automorphism $\sigma$ under consideration
assume there is a map $\tau:T/L_0\to T/L_0$
fixing the classes of $T_2$, with
$\sigma(d(x))=d(x)$ for $x\in T_2$. For $l=1,4$
assume for every member $u$ of a chosen basis
of $N_l$ there exists $u^\sigma\in N_l$ satisfying
\[
 \sigma\left(\frac{u(z)}{d(z)^l}\right)
       =\frac{u^\sigma(z')}{d(z')^l}
 \quad (z\in T,\ [z']=\tau[z]).
 \tag{A}
\]
Ratios are independent of representatives by
the period law. We assume these assertions for
the same $\tau$ in both degrees. If the conditions
on individual basis members hold for a common
map after fixing finitely many constants per
member, their finite union suffices. Fixing the
classes of $T_2$ and the values of $d$ there
still requires simultaneous control on an
infinite set.

The set $T_2$ is dense in $V$, by approximating
real lattice coordinates by dyadic rationals.
Consequently any solution to (A) is unique,
since on $T_2$ it satisfies
$u^\sigma(x)=\sigma(u(x))$ and normalized
sections are continuous. This uses continuity
only for the sections being compared.
Taking linear combinations of the solutions
with coefficients transformed by $\sigma$
proves (A) on both spaces. Products of two
solutions in degree $l$ solve (A) in degree
$2l$ for the corresponding product, since
the two denominator powers multiply. The span
hypothesis therefore proves (A) in every degree
$4\cdot2^a$ without enlarging the set of
constants.

Now fix any $l\ge1$ and choose $j>0$ with
$l+j=4\cdot2^a$. There is a basis $\psi_i$ of
$N_1$ whose values on $T_2$ are fixed by $\sigma$.
Indeed evaluations on $T_2$ span the dual by
density, so choose a basis of evaluations and
take its dual basis of sections. Their values
at the selected points are zeros and ones.
Thus their transforms in degree one have the
same values at these points and coincide with
the original sections. For $u\in N_l$ let
$G_i$ be the transform of $u\psi_i^j$ in degree
$l+j$. On $T_2$ we have
$G_i(x)=\sigma(u(x))\psi_i(x)^j$. Hence
\[
             G_i\psi_k^j=G_k\psi_i^j
\]
everywhere by density. The quotients $G_i/\psi_i^j$
on the open sets $\psi_i\ne0$ agree on overlaps
and these sets cover $V$. They define a section
$v\in N_l$: removing the Gaussian of degree $l$
leaves locally a quotient of holomorphic functions
with nonvanishing denominator, and division of
the period laws gives exactly the degree $l$
phase. Thus $v(x)=\sigma(u(x))$ on $T_2$.

To recover (A) on all torsion, the transform
of $ud^j$ equals $vd^j$ by equality on $T_2$
and continuity. Cancelling $d(z')^j$ in (A)
at degree $l+j$ gives (A) for $u$ with
$u^\sigma=v$. In particular
\[
 \sigma(u(z))=
 \left(\frac{\sigma(d(z))}{d(z')}\right)^l v(z').
\]
If $\tau$ fixes $E/R$, take $z'=z=P(y)$ for
$y\in E$. With $l=M^2$ this is precisely the
common nonzero multiplier needed for the two
sections. The proof constructs the ambient
transform only. Showing that it respects the
two prescribed translation characters requires
a further argument.

\paragraph{Transport of the translation characters.}
We give the extra argument using only finite
torsion at the chosen level $M=qm$, a power
of $p$. Put $Q=T/L_0=K/R$ and
\[
 Q_c=\{v\in Q:\ \operatorname{Ann}_R(v)\not\subseteq\mathfrak p
   \text{ for every maximal }\mathfrak p\notin\Sigma\},
\]
the classes annihilated locally outside $\Sigma$. This is an
$R$-submodule, since annihilators may be
multiplied when adding two classes. Similarly
$E/R$ is defined by the corresponding condition
at the primes in $\Sigma$. Their intersection
is zero by the proper ideal argument above.
Suppose $\tau$ is an injective $R$-linear map
on $Q$ and $\tau v-v\in Q_c$ for every $v$.
Then $\tau$ fixes $E/R$, since it preserves
all annihilator conditions. It permutes $Q[M]$,
the subgroup killed by $M$, by injectivity and
finiteness of $M^{-1}R/R$.

For $0\ne a\in R$ put $C_a=Q_c\cap Q[a]$.
This is finite, since $Q[a]\simeq R/aR$ and
multiplication by $a$ on an integral basis has
nonzero integer determinant, which annihilates
the cokernel by the adjugate identity.
Assume for $a$ a unit at all primes over $p$
outside $\Sigma$ that
\[
    \sigma(\xi(v))=\xi(\tau v)
       \qquad(v\in C_a)
\]
for each complex character $\xi$ of $C_a$.
In fact we need this only for the restriction
of the character in question. The compatibility
is an arithmetic hypothesis, additional to
the ambient action.

To see that these conditions suffice, decompose
$Q[M]$ as follows. Choose $b\in R$ congruent
to one at the primes of $\Sigma$ and zero at
the other primes over $p$. These primes are
finite in number since $R/pR$ is finite.
For each prime in $\Sigma$ multiply elements
of the other primes congruent to one at the
chosen prime, possible by pairwise comaximality,
then sum the products. Take a positive power
$e$ of $b$ idempotent modulo $MR$. Indeed if
$b^u=b^{u+v}$ in that finite ring with $v>0$,
any exponent divisible by $v$ and at least
$u$ works. Choose a nonzero $a$ congruent to
$1-e$ modulo $MR$, using $M$ if $1-e=0$.
For $M>1$ this is a unit at every prime over
$p$ outside $\Sigma$. For $v\in Q[M]$ write
\[
          v=(1-e)v+ev .
\]
The first term belongs to $E/R$ since $e$
kills it. The second is killed by $a$, and
also by $M$, so lies in $C_a$: at primes
away from $p$ use $M$ and at the remaining
primes outside $\Sigma$ use $a$. For $M=1$
the group is zero and no condition is needed.
Since $\chi$ is trivial on $P(E)$ and descends
to $Q$ on torsion, the decomposition gives
\[
      \sigma(\chi(v))=\chi(\tau v)\qquad(v\in Q[M]),
\]
where we use the same symbol for the descended
character. The trivial character satisfies this
automatically.

\paragraph{Cancellation before conjugation.}
For $f$ in the prescribed character space use
$D_M(z)=d(Mz)$ as denominator. This belongs
to $N_{M^2}$ by scaling the Gaussian and applying
the period law to $Ml$ for $l\in L_0$. For
$Mt\in L_0$ it satisfies
\[
    \psi_H(Mz,Mt)D_M(z+t)=D_M(z).
\]
It is nonzero on $T$, and its ambient transform
is itself since $MT_2\subset T_2$ and the values
of $d$ there are fixed. Hence the ratio
$R_f=f/D_M$ is defined on $Q$ and satisfies
\[
 R_f(u+v)=\chi(v)R_f(u),\qquad
 \sigma(R_f(u))=R_{f^\sigma}(\tau u)
 \quad (u\in Q,\ v\in Q[M]).
\]
The first identity cancels the common phase
before applying $\sigma$. The second cancels
the common ambient multiplier. For $z\in T_2$
take $u=[z]$, fixed by $\tau$, and choose
$v\in Q[M]$ with $\tau v=[t]$. Applying
$\sigma$ to the first identity gives
\[
 R_{f^\sigma}([z+t])=\chi(t)R_{f^\sigma}([z]).
\]
Multiplying back by the denominator and using
its period law yields
$\psi_H(Mz,Mt)f^\sigma(z+t)=\chi(t)f^\sigma(z)$.
For each fixed $t$ both sides are continuous
in $z$, so density gives the identity on $V$.
Thus the two eigenspaces are preserved under
the stated torsion hypotheses. Neither continuity
of $\chi$ on $V$ nor a formula for the conjugate
of a varying complex phase is needed.

\paragraph{Character interpolation before taking invariants.}
We prove the finite compatibility above from
a trace bound. First we need interpolation
independent of any action on eigenspaces.
Use the convention that $H$ is complex linear
in the first variable, positive definite, with
$\operatorname{Im}H$ even integral on $L_0$.
Assume that at any given point of $T$ there
exists a section of $N_1$ integral on $T$ and
a unit there, meaning at the specified point.
By division by this unit we can prescribe value
one there.

Fix a character $\xi$ of $C_a$ and let
$n=|C_a|$. Then $nv=0$ for $v\in C_a$, by
summing $w\mapsto w+v$ over $C_a$. Extend $\xi$ to $V/L_0$
by the character extension argument above.
There is $b\in T$ with
\[
           \psi_H(l,b)^2=\xi([l/n])
              \qquad(l\in L_0).
\]
Indeed, on a lattice basis $l_i$ prescribe
rational values of $\operatorname{Im}H(l_i,b)$
whose exponentials under $s\mapsto\exp(-2\pi i s)$
are the indicated $n$th roots of unity.
The real linear system is nonsingular since
$\operatorname{Im}H(ib,b)=H(b,b)>0$ for
$b\ne0$. Its matrix in lattice coordinates
is integral, so the solution has rational
coordinates and belongs to $T$.
Multiplicativity gives the identity on $L_0$.

Choose integral sections $u,v$ of $N_1$
with $u(b)=v(0)=1$. Put
\[
    f(z)=\psi_H(nz,b)u(nz+b),\qquad g(z)=v(nz).
\]
Removing the Gaussian of form $n^2H$ from $f$
leaves the holomorphic part of $u$ at $nz+b$
times $\exp(-\pi H(nz,b)-\pi H(b,b)/2)$.
For $nt=l\in L_0$, the period law gives
\[
 \psi_H(nz,l)f(z+t)
   =\frac{\psi_H(l,b)}{\psi_H(b,l)}f(z)
   =\xi([t])f(z).
\]
The corresponding multiplier for $g$ is one.
Taking $t\in L_0$ shows $f,g\in N_{n^2}$.
Their values on torsion are integral since
the phase there is a root of unity by clearing
lattice denominators. Both are one at zero.
Taking $z=0$ gives $f/g=\xi$ on $C_a$ with
nonzero denominator. This uses no conjugation
of a character space.

\paragraph{Why the normalized trace detects the character.}
Suppose that for integral sections $A,B$ of the
same positive level with $B(0)$ a unit and $B$
nonzero on $C_a$ we have the unnormalized estimate
\[
 \left|\iota\left(\sum_{w\in C_a}
                 \frac{A(w)}{B(w)}\right)\right|_p
       \le \prod_{\rho\in\Phi}|\iota(\rho a)|_p .
\]
Here quotients on classes use any representatives.
Require that embeddings outside $\Phi$ give
units on $a$, as holds for the auxiliary scalars
above when the two types induce disjoint sets
of primes over $p$. The right side then equals
$|N_{K/\mathbb Q}(a)|_p$ by taking the product
over all embeddings. The group $C_a$ is a
subgroup of $R/aR$, up to the identification
$Q[a]\simeq R/aR$. The latter has order
\[
 [R:aR]=|\det(a\mid R)|=\Bigl|\prod_\tau\tau(a)\Bigr|
        =|N_{K/\mathbb Q}(a)|,
\]
where $\tau$ runs over all embeddings: the
second equality follows by diagonalizing
multiplication by $a$ in embedding coordinates,
the first by comparing volumes of fundamental
parallelepipeds. Indeed
translates of a fundamental domain by the coset
representatives form a fundamental domain for
the smaller lattice. Thus $n$ divides the
absolute norm by partition into cosets, and
division of the displayed sum by $n$ gives
a bound of one even when $p\mid n$.

Write $f',g'$ for the ambient transforms of
$f,g$. They are integral on $T$ by the dyadic
evaluation bound and the isometry of $\sigma$,
and both have value one at zero. Since $\tau$
permutes $C_a$ by injectivity and $R$-linearity,
the common multiplier gives
$(f'/g')(\tau w)=\sigma(\xi(w))$ with nonzero
denominator throughout. Set
\[
 A=f'g-fg',\quad B=fg',\qquad
 \eta(w)=\sigma(\xi(w))/\xi(\tau w).
\]
Then $B(0)=1$, $B$ has no zero on $C_a$, and
$(A/B)(\tau w)=\eta(w)-1$.
At each dyadic point, $f'-f$ and $g'-g$ have
embedded norm strictly below one: subtract a
residue lift fixed by $\sigma$ and use isometry.
Consequently $A=(f'-f)g-f(g'-g)$ has norm
strictly below one there. By the finite dyadic
evaluation bound at level $2n^2$ this holds
uniformly on $T$. If the maximum on the finite
set of evaluation points is positive, divide $A$ by a value
attaining it and apply the normalized bound
just proved, then multiply back. If it is zero,
$A$ vanishes on $T$. In either case
\[
 \left|\iota\left(\frac1n\sum_{w\in C_a}
                    (\eta(w)-1)\right)\right|_p<1 .
\]
A nontrivial character sums to zero by translating
by an element on which it differs from one.
Thus a nontrivial $\eta$ would give the average
$-1$, impossible. This proves the required
compatibility. The unnormalized trace bound is
a separate geometric hypothesis. Termwise integrality
alone would lose the factor $|n|_p^{-1}$.

\paragraph{The trace and the Jacobian of the connected quotient.}
We derive the preceding estimate from local
properties of integral functions. Put $L=L_0$,
$A=\operatorname{diag}(\rho(a))_{\rho\in\Phi}$
and $L^*=A^{-1}L$. Let $L_c$ be the preimage
of $C_a$ in $T$, so $L\subset L_c\subset L^*$.
Assume $L_c$ consists precisely of the elements
of $L^*$ in the residue disc of zero for $L$.
We specify the local hypotheses to separate them
from the trace calculation.

For $L\subseteq B\subseteq L_c$ use a ring
$\mathcal R_B$ of $B$-periodic functions analytic
near the points of $L_c$, integral in value there,
containing all integral scalar constants. In this
paragraph write $|u|=|\iota(u)|_p$ on scalars.
Require the following properties.
\begin{enumerate}
\item The ring is stable under translation by
$L_c$. There are parameters $t_i$ vanishing at
zero, separating zero from the other classes
of $L_c/B$, with
$V_B=|\det t'(0)|>0$ maximal among Jacobian
norms of tuples from the ring. Each parameter
has absolute value less than one on $L_c$.
\item For $y$ of prime order modulo $B$, choose
$t=t_b$ maximizing $|t_i(y)|$. Then
$(G(\cdot+y)-G)/t(y)\in\mathcal R_B$
for every $G\in\mathcal R_B$. If a sum of
translates over $\langle y\rangle$ divided by
a nonzero scalar is integral on a neighbourhood
of zero and regular there, assume it belongs to
$\mathcal R_{B+\mathbb Zy}$. For this criterion
assume the same divided difference bounds hold
on a neighbourhood, meaning that any finite list
of iterated divided differences is bounded there
by one.
\item Each parameter for $L_c$ has the same
differential at zero as an integral $L^*$-periodic
function whose pullback by $A^{-1}$ belongs
to $\mathcal R_L$. The chart quotients of the
preceding trace estimate belong to $\mathcal R_L$.
\end{enumerate}
The second condition includes descent of a
bounded regular invariant function. It imposes
no numerical bound on a sum before division.

Consider a prime step $B'=B+\mathbb Zy$ of
index $\ell$. Let $s=t(y)$, $r=|s|\in(0,1)$
and $\Delta G=G(\cdot+y)-G$. Iteration gives
$|\Delta^i G(0)|\le r^i$, also on a common
neighbourhood for finitely many $i$. For
$\mathcal T G=\sum_{j=0}^{\ell-1}G(\cdot+jy)$,
the binomial theorem gives
\[
 \mathcal T G=\sum_{i=0}^{\ell-1}
                \binom{\ell}{i+1}\Delta^i G .
\]
Indeed sum $(1+X)^j$ as a polynomial before
substituting $\Delta$. Thus
$|\mathcal T G(0)-\ell G(0)|
\le\max\{|\ell|r,r^{\ell-1}\}$ by primality.
Take $G=\Delta t/s$. Then $G(0)=1$ and
$\mathcal T G=0$ by telescoping. Hence
$|\ell|\le r^{\ell-1}<1$, forcing $\ell=p$.
It follows for every integral $G$ that
$|\mathcal T G|\le r^{\ell-1}$ near zero.
Moreover $\Delta t(jy)/s$ differs from one
by at most $r$, by telescoping the first
differences of $\Delta t/s$. Summing from
$j$ to $i-1$ gives
$|t(iy)-t(jy)|=r$ for $0\le j<i<\ell$,
since $i-j$ is a unit.

Put $P(X)=\prod_{j=1}^{\ell-1}(X-t(jy))$
and $\delta=P(0)$, of norm $r^{\ell-1}$.
We have proved $\mathcal T G/\delta\in
\mathcal R_{B'}$ by the local descent hypothesis.
If $G$ vanishes at every $jy$ then
$\mathcal T(P(t)G)/\delta$ has differential
$dG(0)$ at zero. Indeed all products at nonzero
classes vanish to order at least two, and at
zero the multiplier is $\delta$.

We construct such functions starting from
each $t_i$ with $i\ne b$. If the current $G$
vanishes at $0,y,\ldots,(k-1)y$, then
$G(ky)=\Delta^kG(0)$ has norm at most $r^k$.
Subtract a constant times
$\prod_{j=0}^{k-1}(t-t(jy))$ to kill $G(ky)$.
The constant is integral since the product
has norm $r^k$ at $ky$. This changes the
differential only by a multiple of $dt(0)$.
After $k=1,\ldots,\ell-1$ apply the preceding
trace construction. For row $b$ apply it to
$tP(t)$, whose differential is $\delta\,dt(0)$.
Taking determinants of these rows yields
$|\delta|V_B\le V_{B'}$.

A finite abelian group has a chain with prime
steps: in any nonzero quotient take an element
of order $d>1$ and multiply it by $d/\ell$
for a prime divisor $\ell$, then repeat in the
smaller quotient. Apply this to $L_c/L$.
Successive sums of translates enumerate each
coset once, since representatives at one step
added to lifts from the next give representatives
for the composite quotient. Iterating the
integral divided traces and evaluating at zero
therefore gives
\[
 \left|\sum_{z\in L_c/L}G(z)\right|
 \le\prod_{\rm steps}|\delta|\le V_{L_c}/V_L .
\]
For the last comparison take the lifts in
condition three. Their pullbacks have Jacobian
norm $V_{L_c}/|\det A|$ by the chain rule.
Maximality at $L$ bounds this by $V_L$.
Thus the sum is bounded by $|\det A|=
\prod_{\rho\in\Phi}|\rho(a)|$, as claimed.
This calculation uses no transport of characters.
The integral rings, divided differences, descent
and lifting of differentials for the geometric
model remain hypotheses.

\paragraph{Descending a bounded invariant quotient.}
We reduce the descent and differential hypotheses
to properties of individual theta charts. Use
the following model at each intermediate lattice
$B$. All finite-index lattice changes preserve
the set $T$ of torsion lifts, since an integer
multiple of the larger lattice lies in the
smaller. An integral germ at $x\in T$ is a
periodic meromorphic function $G$ admitting a
presentation $N/D$ by normalized sections of
the same positive form integral on $T$, with
$|D(x)|=1$. Here the ratio is meromorphic
because the Gaussian factors cancel. Call
$\{z\in T:|D(z)|=1\}$ the tube of $D$.
Products of denominators realize intersections
of tubes. Assume integral germs at zero are the
rings used above, and assume the following
chart criterion: a periodic function regular
on the domain of a denominator and bounded
by one throughout its tube admits an integral
presentation at every point of that tube.
Regularity here means representability with
a power of the denominator, allowing a complex
scalar in the numerator.

In fact for the quotients needed here this
criterion follows from two properties. Suppose
each normalized section attains its maximum
absolute value on $T$, and any two nonempty
tubes for the same lattice meet. Write the
function as $N/D^m$ with $m>0$, where $N$
is a section of the matching form and the
tube of $D$ is nonempty. If $|N|$ had maximum
$|c|>1$ at a torsion point with value $c$,
the integral section $N/c$ would have nonempty
tube. At its intersection with the tube of
$D$ the quotient would have absolute value
$|c|$, contrary to the bound. Thus $N$ itself
is integral. This argument only uses a maximum
at the given degree and requires no uniform
gap between one and smaller absolute values.

Suppose $B\subset B'$ has finite index and
$G=N/D$ is integral at zero for $B$ and periodic
for $B'$. We prove integrality at zero for $B'$.
Write $H_0$ for the common form. Choose $k>0$
with $kB'\subset B$. Replace the denominator
by $D^{k^2}$ and the numerator by $ND^{k^2-1}$.
The resulting form $J=k^2H_0$ has even integral
imaginary part on $B'$ because $H_0$ does on $B$.
Write $D_1$ for the new denominator. For
$t\in B'$ use the shift
\[
             S_t D_1(z)=\psi_J(z,t)D_1(z+t).
\]
As in the character interpolation calculation,
this is a normalized holomorphic section.
The operators compose by addition on $B'$,
since the extra phase $\psi_J(t,u)$ is one
for $t,u\in B'$. Thus the shifts are $B$-sections
indexed by $B'/B$, permuted under further shifts.
They are integral on $T$ by the torsion phase
calculation. So are their products with $G$,
since $G S_tD_1=S_t(GD_1)$ as meromorphic
functions with the Gaussian factor restored.

Let $h=|\{t\in B'/B:|S_tD_1(0)|=1\}|$. We have $h\ge1$. Take $\Theta$
to be the elementary symmetric polynomial of
degree $h$ in all the shifted denominators,
counting indices even when sections coincide.
The product of exactly the unit entries is the
unique unit term at zero, so $|\Theta(0)|=1$.
The permutation law makes $\Theta$ a $B'$-section
of form $hJ$. In every product contributing to
$G\Theta$ absorb $G$ into one factor, possible
since $h>0$. This proves holomorphicity after
removing the Gaussian, and integrality on $T$.
Periodicity of $G$ gives the same $B'$-section
law for $G\Theta$. Thus $(G\Theta)/\Theta$
is the desired presentation, without division
by the index.

Apply this first to a divided sum of translates.
The undivided sum is integral at zero for $B$
by addition of the translated germs, using a
product denominator. Division by the scalar
$\delta$ preserves regularity. If the resulting
bound holds on a tube around zero, intersect it
with the product tube and apply the chart
criterion. The quotient is periodic for $B'$
since translation permutes the cosets, so the
preceding descent applies. Here the neighbourhood
bounds in the divided difference argument must
hold on such tubes. A bound at zero alone
would not justify the division.

\paragraph{Lifting through the complementary quotient.}
For each $B$ let $D_B$ be the subgroup of
torsion lifts in the residue disc of zero.
Assume integral germs at zero extend integrally
with the same reduction throughout $D_B$.
For $s\in T\setminus D_B$ assume there is a
denominator unit at zero and strictly small at
$s$. Also assume that for each denominator form
and finite set of torsion lifts there is an
integral section of some positive multiple of
the form which is a unit on that set.

These hypotheses give an integral periodic
function $F$ on any specified finite set including
zero with $F(0)=1$ and $F(s)=0$ at its points
outside $D_B$. Indeed for each such $s$ take
the separating denominator $D$ and an integral
section $U$ of form $m$ times its form, unit
on the finite set. The ratio $g=D^m/U$ is
integral there with $|g(0)|=1$ and $|g(s)|<1$.
Multiply the factors $(g-g(s))/(g(0)-g(s))$
over the excluded points.

For $B\subset B'$ and representatives $r$
of $B'/B$ including zero, every $y\in D_{B'}$
has $y+r\in D_B$ for some $r$. Otherwise use
the preceding $F$ on the representatives and
their translates by $y$. Then
$\prod_r(1-F(z+r))$ is integral at zero for $B$
and periodic for $B'$, hence integral there for
$B'$ by descent. Its values at zero and $y$
are zero and one, contradicting equal reductions.
In particular, taking $B=L$, $B'=L_c$ gives
$D_{L_c}\subset D_L$ since $L_c\subset D_L$.
Thus $L^*\cap D_{L_c}=L_c$, using also that
the disc contains the period lattice.

Now take representatives $r$ of $L^*/L_c$
including zero. At level $L_c$ choose $F$ as
above, zero at every nonzero representative.
For a germ $G$ integral at zero write
$G-G(0)=N/D$ there and take $g=D^m/U$ as above
with $U$ unit at all representatives.
The product
\[
       W=\frac{g}{g(0)}(G-G(0))
        =\frac{ND^{m-1}}{g(0)U}
\]
is integral at all representatives, even where
$G$ itself has a pole. It vanishes at zero
and has differential $dG(0)$. Consequently
\[
             \sum_r F(z+r)^2 W(z+r)
\]
is integral at zero for $L_c$ and descends to
$L^*$. Its differential is $dG(0)$ since the
square kills both the value and first derivatives
of every other summand. Finally pulling a
presentation back by $A^{-1}$ preserves its
unit denominator at zero, carries torsion to
torsion and replaces the form $J$ by
$J(A^{-1}\cdot,A^{-1}\cdot)$ with periods $L$.
This proves the required lifting under the stated
chart assumptions.

\paragraph{Why two nonempty tubes intersect.}
We reduce the intersection property to two
hypotheses on sections, before any bounded division.
For each lattice $B$ under consideration and
positive form $J$ as above assume the following.
\begin{enumerate}
\item The section spaces are finite dimensional.
Each section is bounded on $T$, its supremum
there equals its supremum on
$T_2(B)=\bigcup_{i\ge0}2^{-i}B$, and its values
on $T_2(B)$ after embedding lie in a field
with a positive lower bound on positive
valuations. This field may depend on the section.
\item There is $n>0$ depending on $B,J$ such
that for each $x\in T$ an integral section of
form $nJ$ is a unit at $x$.
\end{enumerate}
The first hypothesis gives an attained maximum.
Indeed if the supremum is $s>0$ and the valuation
gap is $b>0$, choose a dyadic value of norm
greater than $p^{-b}s$. A larger dyadic value
would make the ratio of the smaller to the larger
have norm strictly between $p^{-b}$ and one.
If $s=0$ every point suffices.

It also gives a finite system of dyadic
evaluations controlling the norm. In a nonzero
section space choose a nonzero section and
divide by its value of maximal norm, obtaining
an integral section $v$ with $v(x)=1$ at a
dyadic point. The maximum is positive by
complex continuity and density. Apply induction
on dimension to the kernel of evaluation at
$x$, using the empty system for dimension zero.
If $v_i$ are the integral interpolation sections
there at points $x_i$, replace $v$ by
$v-\sum_i v(x_i)v_i$. This is integral, one at
$x$ and zero at the $x_i$. Together with the
$v_i$ it forms a basis dual to evaluation at
the enlarged list. Expansion in this basis
proves the asserted norm control.

Let $A$ be the unit set in $T$ of an integral
section $f$ of form $J$. Take such an integral
interpolation basis $v_1,\ldots,v_d$ at form
$2nJ$. For $C\subset T$ put
\[
 r_A(C)=\dim_\kappa\operatorname{span}
       \{(\overline{v_i(y)})_{i=1}^d:y\in C\},
\]
where bars denote reduction after $\iota$ in
the residue field $\kappa$. We claim that
removing from $C$ any translate of $A$ that
meets $C$ strictly decreases this integer.
Indeed let $x\in C$ with $x+a\in A$, and choose
an integral section $g$ of form $nJ$ unit at
$x-a$. The function
\[
             y\longmapsto f(y+a)^n g(y-a)
\]
is an integral section of form $2nJ$. The
cross terms in the two Gaussian factors cancel,
leaving a constant times the required Gaussian,
and the opposite translation phases cancel
in the period law. Integrality uses $a\in T$.
Its expansion has integral coefficients by
evaluation at the interpolation points. After
reduction it therefore gives a linear functional
nonzero on the vector at $x$ and zero on all
vectors for $y\in C$ with $y+a\notin A$.
This proves the strict decrease.

Now let $A,B_1$ be two nonempty unit sets,
possibly for different lattices with common
torsion lifts $T$. Fix $t\in T$. Suppose
there is no $x\in A$ with $x+t\in B_1$.
Call $C\subset T$ admissible here if for every
$a\in T$ either $C+a$ misses $A$ or $C+a+t$
misses $B_1$. Every singleton is admissible.
Every admissible subset of $T$ is contained in
one of finitely many admissible sets. To prove
this, start with $C=T$. Whenever $C$ fails the
admissibility condition at $a$, replace it by the two sets
\[
       C\setminus(A-a),\qquad
       C\setminus(B_1-a-t).
\]
Each admissible subset of $C$ is contained in
at least one of these two sets. In each set the sum
$r_A+r_{B_1}$ decreases strictly by the claim
and monotonicity, so the binary tree is finite.
It follows that the maximal admissible sets are
exactly the inclusion-maximal leaves and cover
$T$. Translation preserves admissibility and
therefore permutes these finitely many sets.
But $T=P(K)$ is divisible. If there are $h$
maximal sets, write any translation as $h!$
times another translation. The induced permutation
is the identity since every cycle has length
dividing $h!$. Each nonempty maximal set is
therefore all of $T$, contradicting admissibility
at $a=0$. This proves the claim of intersection
even with the prescribed shift $t$.

Consequently the torsion maximum norm is
multiplicative on products of sections: divide
each nonzero section by a maximal value and
intersect the two unit sets. We can also replace
the unspecified level $n$ in the second hypothesis
by two, provided there is a nonzero section
of form $J$. Normalize one such $f$ to have
maximum one. Given $z\in T$, choose $y$ with
$f(y)$ and $f(y+2z)$ both units. Then
$w\mapsto f(y+z+w)f(y+z-w)$ is integral of
form $2J$ by the same Gaussian and period
calculation, and is a unit at $z$. To obtain
one section unit on a prescribed finite list,
add these sections successively with integral
scalar coefficients. If a new point is missed,
choose a nonzero residue for the new coefficient
avoiding the at most one cancellation at each
previous point. This is possible since the
residue field is infinite and its residues lift.
Thus the argument for the chart denominators
uses neither the trace estimate nor bounded
division. The two initial hypotheses still require
proof independently of those conclusions.

\paragraph{Dyadic domination by splitting the shifts.}
We now prove finite dimensionality, boundedness
and equality of the two suprema in the first
hypothesis. We do not use the valuation gap or any
integral basis. Fix a full lattice $B$ and
positive Hermitian $J$ with even integral
imaginary part on $B$. Denote the normalized
sections by $N(J)$, and write $T_2=T_2(B)$.

First use the ordinary complex absolute value.
The modulus of a normalized section is periodic,
so its maximum is attained on a compact closed
fundamental parallelepiped $P$. For sections
of maximum at most one the holomorphic factors
are bounded by one constant on the closed
distance-one neighbourhood of $P$, by removing
the Gaussian. Their first derivatives on $P$
are bounded by the same constant in unit
directions: restricting to a complex line, the
linear Taylor coefficient is the average of
the values on the unit circle multiplied by
$e^{-i\theta}$, by termwise integration of
the entire power series. Multiplying back by
the fixed smooth Gaussian gives a common
Lipschitz bound on the convex set $P$. A finite
net in $P$ with mesh times that bound less than
one therefore separates sections. Otherwise
a nonzero section vanishing on the net could
be normalized to maximum one, impossible at
a maximizing point. This proves finite
dimensionality. Henceforth absolute values
again mean $|\iota(\cdot)|_p$.

For $f\in N(4J)$ set $u(z)=f(z/2)$. This
has Gaussian of form $J$ and is fixed by
$S_{2l}$ for $l\in B$, where
$S_a u(z)=\psi_J(z,a)u(z+a)$. Indeed
$\psi_J(z,2l)=\psi_{4J}(z/2,l)$.
The shifts by $B$ act on these functions through
$B/2B$, since $S_aS_b=\psi_J(a,b)S_{a+b}$
and the extra phase is one on $B$. For a basis
$l_1,\ldots,l_d$ of $B$, split $u$ by applying
the commuting projections
\[
             \frac{1+(-1)^{\epsilon_i}S_{l_i}}2,
             \qquad \epsilon_i\in\{0,1\}.
\]
The resulting $2^d$ components $u_\epsilon$
sum to $u$ and have eigenvalues $(-1)^{\epsilon_i}$.
Every dyadic bound for $f$ is inherited by every
component: halving and lattice shifts preserve
$T_2$, phases on torsion have norm one, and
$p$ is odd. All functions still have holomorphic
factors by the shift calculation above.

To remove the signs let
$D_{ij}=\operatorname{Im}J(l_i,l_j)$.
This integral matrix is nonsingular by positivity,
as in the character interpolation argument.
Write $\det D=2^h v$ with $v$ odd and take
$a_\epsilon$ with lattice coordinate column
$2^{-h-1}\operatorname{adj}(D)\epsilon$.
Then $a_\epsilon\in T_2$ and
$2\operatorname{Im}J(l_i,a_\epsilon)=v\epsilon_i$.
Thus the commutator factor
$\psi_J(l_i,a_\epsilon)^2=(-1)^{\epsilon_i}$
cancels the eigenvalue, and
$g_\epsilon=S_{a_\epsilon}u_\epsilon\in N(J)$.
It retains every dyadic bound for $f$. Evaluating
the sum at $2z$ gives
\[
        |f(z)|\le\max_\epsilon
                   |g_\epsilon(2z-a_\epsilon)|
        \qquad(z\in T).
\]
In particular the translations form a finite
list independent of $z$.

Take any basis $b_i$ of $N(J)$, the zero space
being trivial, and put $U(z)=\max_i|b_i(z)|$.
Apply this splitting to each $b_i^4$. Expanding
the resulting finitely many sections in the
original basis and bounding all coefficient
norms by $C\ge1$ gives
\[
       U(z)^4\le C\max_\epsilon U(2z-a_\epsilon).
\]
For a given torsion lift $z$ choose $N>0$
clearing its denominator and all those of the
$a_\epsilon$ modulo $B$. The function $U$
is periodic on torsion by the unit phase law,
so it has a maximum $M_N$ on the finite group
$N^{-1}B/B$. All displayed arguments stay in
that group, giving $M_N^4\le C M_N$. Hence
$U(z)\le C^{1/3}$ independently of $N$.
Expansion proves boundedness of every section.

Finally choose an ordinary complex interpolation
basis in $N(J)$ dual to evaluations at dyadic
points, possible by density and finite dimension.
Bound the torsion norms of its members by
$C_0\ge1$ using what was just proved. A section
bounded by $r$ on $T_2$ is therefore bounded
by $C_0r$ on $T$. The very same constant works
for $N(4^kJ)$ for every $k\ge0$, by iterating
the splitting down to $J$ with no loss in the
dyadic bound. Apply this to $f^{4^k}$ for
$f\in N(J)$ with dyadic bound $r$. Then
$|f(z)|\le C_0^{1/4^k}r$ for all $z\in T$.
Letting $k$ tend to infinity proves dyadic
domination, including $r=0$. The valuation
gap for dyadic values and the existence of
a common multiple with unit sections remain
separate issues.

\paragraph{From dyadic ratios to individual values.}
Continue with the field identification $j$ above.
Call an automorphism inertial here if it preserves
the embedded norm and fixes the roots of unity
of order prime to $p$. We make an explicit hypothesis
on ratios. Given two sections of the same form,
the second nonvanishing on $T$, assume there
is a finite set of constants such that every
inertial automorphism fixing these constants
fixes the ratio at \emph{all} points of $T_2$.
This follows if the ratio transforms by a map
of torsion classes fixing all dyadic classes
after imposing finitely many such conditions.
We require it for the forms used below.
We also require a section $d\in N(J)$ nonzero
throughout $T$, available by the finite-dimensional
argument above under the no-common-zero hypothesis.

Fix $f\in N(J)$. Choose a basis $b_i$ of $N(2J)$
dual to evaluation at dyadic points $t_i$, using
only complex density. In each variable separately
\[
                 D(x,y)=d(x+y)d(x-y)
\]
is a section of form $2J$. Indeed the Gaussian
product separates by the parallelogram identity,
and lattice translation in $y$ uses opposite
shifts in the two factors, leaving the phase
$\psi_{2J}(y,l)$ on the left of the period law.
Translation in $x$ uses equal shifts and gives
$\psi_{2J}(x,l)$. In particular
\[
             D(x,y)=\sum_i b_i(x)D(t_i,y).
\]
Impose the finite conditions for $f/d$,
$b_i/d^2$ and $D(t_i,\cdot)/d^2$, and also fix
$d(0)$. For such an inertial $\sigma$ put
$c(x)=\sigma(d(x))/d(x)$ on $T_2$.
This function never vanishes, is one at zero,
and is periodic modulo $B$. Indeed if $2^k x\in B$
then $\psi_J(x,l)^{2^k}=1$ for $l\in B$, so
$\sigma$ fixes the phase since $p$ is odd.

Applying $\sigma$ to the finite expansion above
multiplies each term by $c(x)^2c(y)^2$. Comparing
with the original product and cancelling gives
\[
         c(x+y)c(x-y)=c(x)^2c(y)^2 .
\]
For any $y\in T_2$, induction gives
$c(ny)=c(y)^{n^2}$ for $n\ge0$: the recursion
at $(ny,y)$ determines the next term since the
preceding one is nonzero. Given $2^k x\in B$,
write $x=2^{k+1}y$ and set $N=2^{2k+1}$.
Then $Ny\in B$. Periodicity at zero and at $y$
gives $c(y)^{N^2}=1$ and
$c(y)^{(N+1)^2}=c(y)$, hence $c(y)^{2N}=1$.
As $(2^{k+1})^2=2N$, this gives $c(x)=1$.
The fixed ratio $f/d$ now gives
$\sigma(f(x))=f(x)$ even at zeros of $f$.
By the finite-constants argument all these
values after applying $j$ lie in one field
$U(j(S_f))$ for a finite $S_f$. This is the
section-dependent valuation gap needed to
attain the dyadic maximum.

\paragraph{One field for interpolation at all dyadic levels.}
Suppose in addition that the same argument
applies to the initial forms $J,2J,4J$ and
that products span the next doubled space
starting at $4J$, as in the ambient action
argument. Take the union $S$ of the finite
sets just found for one basis in each of the
three initial spaces. At every level $2^eJ$
there is then a complex basis whose dyadic
values after $j$ belong to $F=U(j(S))$.
Indeed at each further step select a basis
from the spanning products. This conclusion
concerns a basis, not arbitrary complex linear
combinations.

For any dyadic list giving invertible evaluation,
the dual interpolation basis has the same field
property: its change of basis matrix is the
inverse evaluation matrix, with entries after
$j$ in $F$ by the adjugate formula. In particular
this applies to the integral interpolation basis
constructed using maxima. At a dyadic point
$z$ the largest norm of any integral section
at that point is exactly the largest norm of
these basis values. The upper bound follows
by expansion with integral coefficients and
the reverse bound by choosing one basis member.
With $b=[\mathbb Q_p(j(S)):\mathbb Q_p]$,
this maximum is therefore either one or at
most $p^{-1/b}$, independently of $e$ and $z$.
Consequently a uniform lower bound strictly
above $p^{-1/b}$ at a given level already
gives a unit at each dyadic point there.
This argument still needs the initial ratio
action, including simultaneous fixation of
dyadic classes, and the product spanning
property. It has used no integral quotient
descent or tube intersection.

\paragraph{A fixed level with units throughout torsion.}
Retain the hypotheses giving a common valuation
gap for dyadic interpolation bases and product
spanning. Assume $N(J)$ has no common zero on
$T$. We prove the remaining pointwise unit
condition used in the intersection argument.
For $k\ge0$ let $s_k(z)$ be the maximum of
$|f(z)|$ over sections of form $2^kJ$ integral
on $T$. It is the largest absolute value at $z$
among the members of an integral interpolation
basis, by expansion using integral coefficients.
Thus it is attained even for $z$ outside $T_2$.
It lies in $(0,1]$ on $T$, since a section of
form $J$ nonzero at $z$ can be normalized by
its maximum on $T$ and then raised to $2^k$.
Also $s_k$ is periodic modulo $B$ on $T$.

For $x,y\in T$ we have
\[
 s_k(x+y)s_k(x-y)\le s_{k+1}(x)s_{k+1}(y).
\]
Indeed take integral $f,g$ attaining the two
maxima and put $P(u,v)=f(u+v)g(u-v)$.
For either variable fixed in $T$ this is an
integral section of the next level in the other
variable, by the same cancellation of cross
terms and phases used above. If $b_i$ are the
next-level integral interpolation sections
with nodes $t_i$, expand
$P(x,y)=\sum_i b_i(x)P(t_i,y)$.
Each factor is bounded by the corresponding
maximum on the right. In particular $s_{k+1}(0)=1$:
choose $f=g$ integral at level $k$ taking value
one at some interpolation node $u$, and evaluate
$P(u,\cdot)$ at zero. Consequently
\[
              s_k(2z)\le s_{k+1}(z)^2
                    \qquad(k\ge1).
\]

We need a positive lower bound independent of
the denominator of $z$. Write each member of
an integral basis at level $3$ (form $8J$)
as a linear combination of products of two
basis members at level $2$ (form $4J$), using
integral interpolation bases in both spaces.
Choose $C\ge1$ bounding the embedded norms of
the finitely many coefficients. Then
$s_3(z)\le C s_2(z)^2$. On the finite subgroup
$N^{-1}B/B$ choose $x$ minimizing $s_2$.
Doubling stays in that subgroup, so
\[
      0<s_2(x)\le s_2(2x)\le s_3(x)^2
                     \le C^2 s_2(x)^4 .
\]
It follows that $s_2(z)\ge C^{-2/3}$ throughout
$T$, since $N$ was arbitrary. Iterating the
doubling inequality gives
\[
      C^{-2/3}\le s_2(2^j z)
                 \le s_{j+2}(z)^{2^j}.
\]
Thus $s_k$ tends uniformly to one on $T$.
By the common dyadic gap there is $k_0$ such
that $s_k(t)=1$ for every $t\in T_2$ and
every $k\ge k_0$.

Uniform convergence alone need not give equality
at a finite level on all torsion. To finish,
take $k\ge k_0$ and a section attaining
$s_{k+2}(z)$. Apply the shift splitting with
form $2^kJ$. Every resulting section is bounded
by one on $T_2$, hence on $T$ by dyadic domination.
For some $a\in T_2$ we get
\[
 \begin{aligned}
 s_{k+2}(z)&\le s_k(2z-a)
      =s_k(2z-a)s_k(a)\\
 &\le s_{k+1}(z)s_{k+1}(z-a)
      \le s_{k+1}(z).
 \end{aligned}
\]
Here the two arguments in the parallelogram
inequality are $z$ and $z-a$. At every $z$
the sequence from $k_0+1$ onward is therefore
nonincreasing, bounded above by one and tending
to one. It is identically one. This supplies
the fixed multiple $2^{k_0+1}$ for the
intersection argument. The construction used
neither tube intersection nor an initial
integral section unit at a prescribed point.

\paragraph{Nonvanishing and products of theta sections.}
We supply the complex geometry used above.
Write $N_B(J)$ for the normalized sections with
full lattice $B$, where $J$ is positive Hermitian,
linear in the first variable, with even integral
imaginary part on $B$. We first construct a
nonzero section, using ordinary complex convergence
only. Write $g=\dim_{\mathbb C}V$.
On the rational span of $B$, the alternating
form $\operatorname{Im}J$ is rational and
nondegenerate. Choose a rational isotropic
subspace of dimension $g$ by repeatedly choosing
a nonzero vector and a partner pairing to one,
then passing to their orthogonal complement.
Indeed the plane is nondegenerate, and subtracting
the two paired components splits it off, leaving
a nondegenerate complement of dimension two less.
Take the span of the first vector of each pair.
Its real span $U$ satisfies $V=U\oplus iU$ over
$\mathbb R$, since $\operatorname{Im}J(iu,u)>0$
for $u\ne0$. The restriction $Q$ of $J$ to $U$
is real symmetric positive definite. Extend $Q$
complex bilinearly to $V$. Put
\[
 h(z)=\exp\bigl(\pi(Q(z,z)-J(z,z))/2\bigr).
\]
For $z=x+iy$ with $x,y\in U$ this is
$\exp(-\pi Q(y,y)+\pi iQ(x,y))$. Thus
$S_u h=h$ for $u\in U$, directly from the
phase formula.

Sum $S_b h$ over $b\in B/(B\cap U)$, using
one representative for each class. The shifts
compose by addition on $B$, so the terms are
well defined and translation permutes them.
The projections $b=x_b+iy_b\mapsto y_b$ form
a full lattice in $U$. Indeed extend a rational
basis of the isotropic subspace to a rational
basis of the span of $B$. The last $g$ vectors
project to a real basis, and in this basis the
projected generators of $B$ have a common
denominator. They also span over $\mathbb R$.
Each summand at $x+iy$ has modulus
$\exp(-\pi Q(y+y_b,y+y_b))$. On compact sets
this is bounded by a constant times
$\exp(-\pi Q(y_b,y_b)/2)$ by completing the
square. These bounds sum by comparison in
lattice coordinates with a product of convergent
one-dimensional Gaussian sums. After removal
of the common Gaussian the sum is holomorphic:
on any polydisc the Taylor coefficients of the
summands are bounded by their suprema on a
larger concentric polydisc divided by the
corresponding powers of its radii, by integrating
the power series on the boundary circles.
Thus the series can be summed coefficientwise
on the smaller polydisc.

On $x\in U$ the summands are constants times
$\exp(2\pi i Q(x,y_b))$. Average over
$x=\sum_i t_i u_i$, $0\le t_i\le1$, with $u_i$
a real basis in $B\cap U$. Each $Q(u_i,y_b)$
is integral since it equals
$-\operatorname{Im}J(u_i,b)$. For $y_b\ne0$
at least one is nonzero, so that term averages
to zero. The zero class contributes one.
This proves the sum is a nonzero section.

Now apply this construction to $(2B,J/2)$.
For the form $J/2$ the shifts by a basis of $B$
commute since their commutator is
$\exp(-2\pi i\operatorname{Im}(J/2)(l,l'))=1$.
They preserve the space for $2B$ and square to
the identity there. Splitting successively into
the two signs gives a nonzero simultaneous
eigensection $u$. Every shift by $l\in B$ acts
on $u$ by a sign, since the phase on $B$ for
$J/2$ is itself a sign. For any $a\in V$,
\[
                   z\longmapsto u(z+a)u(z-a)
\]
belongs to $N_B(J)$: the signs square to one,
the phases multiply to the required phase and
the Gaussian cross terms cancel. At any prescribed
$z$ choose $a$ so both factors are nonzero.
Each nonvanishing set is open dense, since a
holomorphic factor vanishing on a ball would
vanish along every complex line through its
centre by Taylor expansion. This proves absence
of common zeros.

Finally we prove the stronger spanning identity
\[
       N_B(4J)=\operatorname{span}_{\mathbb C}
                \{fg:f,g\in N_B(2J)\}.
\]
For form $4J$ the shifts by $\tfrac12B$ compose
by addition since $4J(l/2,l'/2)=J(l,l')$.
They act through $\tfrac12B/B$. By the same
sign projections it suffices to treat a section
$f$ transforming by a sign character $\epsilon$.
Choose $a\in V$ with
$\psi_{4J}(b,a)^2=\epsilon(b)$ for all
$b\in\tfrac12B$, by solving the real linear
system on a lattice basis as above. By absence
of common zeros for $(\tfrac12B,4J)$ take
$u\in N_{B/2}(4J)$ nonzero at $a$.
Then $g=S_a u$ has the same signs as $f$ by
the commutator formula, and $g(0)\ne0$.
Consider
\[
           P(x,y)=f((x+y)/2)\,g((x-y)/2).
\]
Separately in either variable this is in
$N_B(2J)$.

Indeed the sum of the two quadratic
forms in the Gaussian is $2J(x,x)+2J(y,y)$.
Shifting $x$ by $l$ shifts both arguments by
$l/2$, and shifting $y$ shifts them by opposite
halves. In either case the two signs cancel,
and the phases multiply to $\psi_{2J}(x,l)$
or $\psi_{2J}(y,l)$ respectively. Expand in
the first variable in a basis $b_i$ dual to
evaluations at $t_i$. On the diagonal this gives
\[
           f(z)g(0)=\sum_i b_i(z)P(t_i,z).
\]
Division by $g(0)$ proves spanning. The opposite
inclusion follows by multiplication. Replacing
$J$ by $2J$ gives precisely the required passage
from $4J$ to $8J$, and further doubling gives
all subsequent steps. No arithmetic assertion
about the coefficients of this expansion is
needed.

\paragraph{Why inertia fixes every dyadic class.}
Here is a reduction of the ratio hypothesis to
an action on torsion coordinates. Suppose $p$
is odd and $T=\mathbb Q B$ contains $\mathbf1$
and is closed under coordinatewise products.
Write $Q=T/B$. Assume finitely many functions
$g_i:Q\to\mathbb C$ jointly distinguish points.
After fixing finitely many complex constants
suppose each field automorphism $\sigma$ induces
an additive automorphism $S$ of $Q$ satisfying
\[
                  \sigma g_i(q)=g_i(Sq).
\]
Suppose also that for each diagonal multiplier
preserving $B$, imposing finitely many additional
constants makes $S$ commute with that multiplier
on $Q$. All these conditions are uniform in $q$.
We prove that a single finite enlargement of the
constants forces every inertial $\sigma$ to act
trivially on $T_2/B$.

Choose positive integers $D,E$ with $DBB\subset B$
and $E\mathbf1\in B$, clearing denominators on
products of a lattice basis and on $\mathbf1$.
Impose commutation for multiplication by $Da$
for basis vectors $a$, hence by additivity for
all $a\in B$. Write $F$ for the action of another
allowed automorphism $\varphi$. If $mx,my\in B$
with $m$ a positive integer, choose lifts $s,f$
of $S[y],F[x]$ respectively. Then $ms,mf\in B$,
and
\[
 FS[D m x y]=F[D m x s]=[D m f s].
\]
The two multipliers used here are $D(mx)$ and
$D(ms)$. Interchanging $x,y$ and $S,F$ gives
the same answer for $SF$. Every $z\in T$ is
$Dmxy$ by taking $x=z/(DE)$, choosing $m$ with
$mx\in B$ and putting $y=E\mathbf1/m$.
Thus the actions commute on $Q$.

Adjoin to the constants all coordinates of $Q[4]$,
so $S$ fixes that group pointwise. Denote the
resulting finite set by $C$ and put
$L=\mathbb Q_p(j(C))$. Via $j$, every automorphism
$\varphi$ over $L$ is allowed and is isometric
by the argument above. Fix an inertial $\sigma$
fixing $C$. We first bound the possible periods
$N=2^r$, $r\ge1$, of coordinates $a=g_i(q)$
under $\sigma$, independently of $q$.

For each $\zeta^N=1$ put
\[
          u_\zeta=\sum_{k=0}^{N-1}\zeta^{-k}\sigma^k a .
\]
Then $\sigma u_\zeta=\zeta u_\zeta$ since
$\sigma$ fixes these roots. Some primitive $\zeta$
has $u_\zeta\ne0$, since otherwise
$a=N^{-1}\sum_\zeta u_\zeta$ by geometric summation
would be fixed by $\sigma^{N/2}$. For this $\zeta$
and $u=u_\zeta$, commutation on all coordinates
and fixation by $\sigma$ of all $\varphi\zeta$
give
\[
 \sigma\left(\frac{\varphi u}{u}\right)
       =\frac{\varphi\zeta}{\zeta}\frac{\varphi u}{u}.
\]
The quotient $\varphi u/u$ is a unit. Inertia
fixes its residue. Indeed the residue field of
any finite extension of $\mathbb Q_p$ is finite,
since lifts of residue vectors independent over
$\mathbb F_p$ are independent over $\mathbb Q_p$
by scaling a relation to have a unit coefficient.
For a residue field of size $b$, the $b-1$ roots
of unity of order dividing $b-1$ in the closure
have distinct reductions by the geometric sum
argument, hence exhaust the nonzero roots of
$X^{b-1}-1$ in the residue closure. Each is
fixed by inertia before reduction. Consequently
$\varphi\zeta/\zeta$ reduces to one and equals one.
As $\varphi$ was arbitrary, the conjugate extension
argument above gives $j(\zeta)\in L$. Thus $N$
divides the order of the multiplicative group
of the residue field of $L$.

Finally identify $Q[2^k]$ with $B/2^k B$ by
$[x]\mapsto 2^kx\bmod 2^kB$. The action matrices
are compatible under reduction, which corresponds
to doubling between successive groups. If the
first nonidentity action occurs at $k=h+1$, then
$h\ge2$. At level $h+r$ for any $r\ge1$ the
matrix has an integral representative $I+2^h A$
with some odd entry in $A$. Successive squaring
gives
\[
 (I+2^h A)^{2^j}\equiv I+2^{h+j}A
                           \pmod {2^{h+j+1}}
\]
because $2(h+j)\ge h+j+2$. Its order at that
level is exactly $2^r$. A point moved by the
half power has some distinguishing coordinate
moved by the same power, necessarily of period
$2^r$. This contradicts the uniform divisibility
bound as $r$ grows.

It follows that any given ratio $R$ on $Q$
satisfying $\sigma R(q)=R(Sq)$ after fixing
finitely many further constants is fixed
simultaneously on all dyadic classes. We now
supply these coordinates and compatibilities.

\paragraph{Constructing the action by projective graphs.}
Put $X=V/B$. This is a compact complex manifold
by the lattice charts and a compact fundamental
parallelepiped. Its torsion subgroup is precisely
$Q$. For each positive Hermitian form $H$ under
consideration, with even integral imaginary part
on $B$, define the holomorphic line bundle $L_H$
by identifying $(z,t)$ with
\[
 \left(z+b,\exp\bigl(\pi H(z,b)+\pi H(b,b)/2\bigr)t\right),
 \qquad b\in B .
\]
The two successive translations by $b,c$ differ
from translation by $b+c$ by the factor
$\exp(\pi i\operatorname{Im}H(b,c))=1$.
The squared fibre norm $e^{-\pi H(z,z)}|t|^2$
is invariant under these identifications. Its
first Chern form in a lattice chart is
\[
 -\frac{i}{2\pi}\partial\bar\partial
          \log e^{-\pi H(z,z)}
   =\frac i2\sum_{a,b} H_{ab}\,dz_a\wedge d\bar z_b,
 \qquad H(z,z)=\sum_{a,b}H_{ab}z_a\bar z_b .
\]
It is positive. The holomorphic factors of the
normalized sections are precisely the sections
of this bundle by the translation law, and
normalization cancels in ratios.

By Kodaira's embedding theorem
\cite[Theorem~23.3]{SchnellCM}, for every
sufficiently large $k$ the full system of
$L_H^k$ embeds $X$ in projective space.
Choose one such embedding $e$ for $H=J$.
Choose homogeneous coordinates so the first
coordinate is nonzero throughout $e(Q)$.
Indeed $Q$ is countable and, on any representative
of a projective point, the linear forms with
coefficient vectors $(1,t,\ldots,t^n)$ vanish
for only finitely many $t$. Complete a successful
form to a basis of linear forms. The remaining
coordinates divided by the first now give the
required separating $g_i$.

Both $e(X)$ and the graph
\[
       \{(e(x),e(y),e(x+y)):x,y\in X\}
\]
are compact complex submanifolds in their
respective ambient spaces. For the graph this
follows by projection to the first two factors
and holomorphicity of addition in lattice charts.
In a product of projective spaces use the Segre
map, taking all products of one coordinate from
each factor. On a chart with a chosen product
nonzero, ratios varying just one index recover
all affine coordinates of the factors, and the
other ratios are their products. This gives a
holomorphic embedding with closed image by
compactness. Thus Chow's theorem
\cite[Theorem~26.2]{SchnellCM} gives finitely
many homogeneous equations cutting out each
image. Substitution of the Segre products gives
equations on the original product.

Fix their coefficients. Acting on projective
coordinates by any field automorphism $\sigma$
fixing these constants preserves both images
in both directions, since the inverse fixes the
same coefficients. Hence $S=e^{-1}\sigma e$
is a bijection of $X$ preserving addition and
so restricts to an automorphism of $Q$. On
$Q$ its affine coordinates satisfy exactly
$g_i(Sq)=\sigma g_i(q)$. For any complex linear
$A$ with $AB\subset B$, apply the same graph
argument to $(e(x),e(Ax))$. Fixing the additional
coefficients gives $SA=AS$, also when $A$ is
singular.

Finally let $f,d\in N_B(H)$ with $d$ nonzero
on torsion. Choose a sufficiently high power
$k$ for $H$ and denote its embedding by $e_H$.
The graph $(e(x),e_H(x))$ gives
$e_H(Sx)=\sigma e_H(x)$ after another finite
enlargement. In the coordinates of $e_H$ the
holomorphic sections corresponding to $fd^{k-1}$
and $d^k$ are linear forms since the system
is complete. Fix their coefficients too. Their
quotient on $Q$ equals $f/d$, hence
\[
               (f/d)(Sq)=\sigma((f/d)(q)).
\]
The original action is unchanged by these
enlargements. Thus each fixed ratio has the
required uniform covariance, and the preceding
argument proves its simultaneous dyadic
fixation. This construction uses only complex
projectivity before the inertia argument. In
particular it requires no integral model or
prior bound on torsion values.

For $B=L_0$, impose these conditions for the
finitely many basis ratios $u/d^l$ in (A),
$l=1,4$, and impose commutation with an
integral basis of $R$ acting by multiplication.
For inertial $\sigma$ fixing also the constants
for the dyadic values of $d$, we may take
$\tau=S|_Q$ and $u^\sigma=u$ on these bases.
This gives an $R$-linear automorphism. The
condition $\tau v-v\in Q_c$ for every $v$ in
the character argument remains an additional
arithmetic requirement.

\paragraph{Integral parameters from a smooth chart.}
Return to a lattice $B$ in the trace calculation,
with $g=\dim_{\mathbb C} V$. Put
$O=\{a\in\mathbb C:|\iota(a)|_p\le1\}$ and take
an integral section $D$ of form $J$ with
$|D(0)|=1$ in the embedded norm. Write
\[
 A=\{N/D^m:m\ge1,\ N\in N_B(mJ)
                   \text{ integral on }T\}.
\]
This is an $O$-algebra of meromorphic functions
by clearing denominators. We assume it is
finitely generated over $O$ and formally smooth,
meaning that every $O$-algebra map from $A$ to
a quotient by a square-zero ideal lifts through
the quotient. We show precisely what these
two hypotheses give. No discreteness of $O$ is needed.

Let $\epsilon$ denote evaluation at zero,
$I=\ker\epsilon$, and $M=I/I^2$. Subtracting
the constant values from a finite list of algebra
generators gives ideal generators $a_1,\dots,a_l$
of $I$, by subtracting the constant term in
a polynomial. Their classes generate $M$ over
$O$. In fact the surjection $O^l\to M$ splits.
Give $O\oplus M$ multiplication
$(a,u)(b,v)=(ab,av+bu)$ and similarly for $O^l$.
The map $a\mapsto(\epsilon a,[a-\epsilon a])$
is multiplicative and lifts to $O\oplus O^l$
by formal smoothness. Its second component on
$I$ kills $I^2$ and gives the splitting.
Consequently $M$ is free of finite rank $r$.
Indeed for a nonzero finitely generated submodule
of $O^l$, choose a coordinate of largest embedded
absolute value among the entries of all generators.
Subtract multiples of the corresponding generator
to clear this coordinate in all others. The
multipliers lie in $O$, and the chosen summand
splits off by projection onto that coordinate.
Induction on $l$ proves freeness.

Choose $t_i\in I$ lifting a basis. These $r$
functions are algebraically independent over
$\mathbb C$. Identify the second summand of
$O\oplus M$ with linear forms in $r$ variables
$Y_i$ by this basis. The preceding map to
$O[Y]/(Y)^2$ lifts successively to every
$O[Y]/(Y)^{k+1}$, since each successive kernel
has square zero. In these maps $t_i$ goes to
$Y_i$ modulo $(Y)^2$. After clearing scalar
denominators, a polynomial relation with lowest
nonzero homogeneous part of degree $k\ge1$
would retain that part modulo $(Y)^{k+1}$.
A nonzero constant term is excluded by evaluation.

A complex dimension estimate gives
$r\le g$ without any comparison theorem for
cotangent spaces. For $n\ge1$,
\[
                 \dim N_B(nJ)\ll_{B,J} n^g .
\]
Normalize a nonzero section to complex maximum
one at $z$ in a fixed fundamental parallelepiped.
Translate its argument by $z$ with the usual
unit phase correction. Explicitly, if $F$ is
its holomorphic factor, put
\[
 H(w)=F(z+w)\exp(-\pi n J(w,z)-\pi n J(z,z)/2).
\]
Then $|H(0)|=1$ and $|H(w)|\le
\exp(\pi n J(w,w)/2)$ in the complex norm.
On every complex line in a unit direction the
Taylor coefficients of order $j$ are bounded by
$C n^{j/2}$ by the circle formula at radius
$n^{-1/2}$, with $C$ independent of the line
and $n$. Thus $|H(w)-H(0)|<1$ for
$\|w\|\le c/\sqrt n$ with $c>0$ small enough
that $Cc/(1-c)<1$. A grid of mesh at most
$c/\sqrt n$ in covering radius needs only
$O(n^g)$ nodes by subdividing each of the $2g$
real lattice intervals. Evaluation there is
injective since a node near the maximum cannot
be a zero. This proves the estimate.
With common denominator $D^m$ for all $t_i$,
the monomials of degree at most $k$ multiplied
by $D^{mk}$ give $\binom{k+r}{r}$ independent
sections of form $mkJ$. Comparing growth proves
the upper bound.

Conversely the derivatives of elements of $I$
span the complex cotangent space. For large $n$
use the embedding by $L_J^n$ above in the chart
with denominator $D^n$. Its coordinate derivatives
span by immersion. Each numerator can be multiplied
by a nonzero scalar to be integral by the torsion
bound, and subtracting its resulting quotient's
value at zero preserves the derivative. Since
derivatives kill $I^2$ at zero, the $dt_i(0)$
span, giving $r=g$ and linear independence.

There is a single $u\in A$ with $u(0)=1$ and
$uI\subset(t_1,\ldots,t_g)$. Indeed, modulo
this last ideal the column $a$ of generators
satisfies $a=Pa$ for a matrix with entries in
$I$, since $I=(t_i)+I^2$. Multiply by the
adjugate of $1-P$ and take $u=\det(1-P)$.

This generation extends to every integral germ
$G=N'/D'$ at zero, even with denominator form
$J'$ different from $J$. Choose $m$ so large
that $mJ-J'$ is positive, by compactness of
the unit sphere. Take an integral section $W$
of form $2(mJ-J')$ unit at zero by the doubled
level construction above. Then
\[
 b=N'D'W/D^{2m},\qquad v=(D')^2W/D^{2m}
\]
belong to $A$, with $|v(0)|=1$ and $b=vG$.
Write $u(b-b(0))=\sum_i b_i t_i$ and
$u(v-v(0))=\sum_i v_i t_i$ over $A$. Thus
\[
 G-G(0)=\sum_i \frac{b_i-Gv_i}{u v(0)}\,t_i.
\]
The coefficients are integral germs since
$1/u$ is one by reversing its presentation.
They are integral on the common tube where
$D,D'$ and $u$ are units, with no condition on
$v$ away from zero. Differentiation proves
maximality of the Jacobian norm of $t$ by the
determinant bound for a matrix over $O$.

On the residue disc where every integral germ
extends with unchanged reduction, the $t_i$
are strictly small and separate zero from any
other torsion class there. Indeed their simultaneous
vanishing forces every integral germ to take
its value at zero. The denominator $D$ cannot
vanish there, since a scaled numerator of form
$nJ$ nonzero at such a zero would give an integral
germ with a pole. Hence the embedding ratios
distinguish the two classes.

Suppose also that every integral section unit
at zero is a unit on this disc. For $y$ in the
disc nonzero modulo $B$, choose $s=t_i(y)$ of
largest absolute value. Write $G=N'/D'$ as
above. For any $z$ in the tube of $D'$ the
function
\[
 w\longmapsto
 \frac{N'(z+w)D'(z-w)}{D'(z+w)D'(z-w)}
\]
is an integral germ at zero by cancellation of
the opposite shifts, with denominator of form
$2J'$ unit there. Applying the generation formula
at $w=y$ gives $|G(z+y)-G(z)|\le |s|$.
As a function of $z$ the divided difference
$(G(z+y)-G(z))/s$ has denominator
$D'(z+y)D'(z-y)D'(z)$ of form $3J'$, unit at
zero by the disc hypothesis. Its numerator is
a section of the same form, and its bound holds
on the denominator's tube, contained in that
of $D'$ by integrality. The chart criterion
therefore makes it an integral germ. Iterating
and intersecting finitely many denominator tubes
gives the neighbourhood bounds used in the trace
calculation, subject to the chart and disc
hypotheses above.

\paragraph{Simultaneous approximation with vanishing at every stage.}
We address the choice of functions indexing the
two outer operators of the middle product. Continue
with $x:C=\prod_i C_i\to\Lambda$ and $\mathcal U$.
Call a set large if it belongs to $\mathcal U$.
Assume $x$ surjective, $\Lambda$ local and separated
for powers of its maximal ideal $\mathfrak m$, and
there is a finite list $g_l\in C$ whose images
generate $\mathfrak m$. Write $M_i=(g_l(i):l)$.
Suppose
\[
 x(c)=0\quad\Longleftrightarrow\quad
 \text{for every }n,\quad\{i:c_i\in M_i^n\}
                      \text{ is large},
\]
and there is a function $\nu:I\to\mathbf N$ tending
to infinity along $\mathcal U$. Then
$x(c)\in\mathfrak m^n$ if and only if $c_i\in M_i^n$
on a large set. Indeed lift an expression for $x(c)$
in the degree $n$ monomials in the generators and
apply the kernel condition to the difference.
Conversely replace $c_i$ by zero off the good set,
which preserves $x(c)$, and collect coefficients of
the finitely many monomials coordinatewise.

Let $H$ be an abelian pro-$p$ group and let $V$
be a finite set of places with subgroups $H_v\subseteq H$.
For $h_v\in H_v$ define the alternating sum
\[
  \mathcal D f(h;(h_v))=
  \sum_{T\subseteq V}(-1)^{|T|}
               f\left(h\prod_{v\in T}h_v\right).
\]
Let $\chi:H\to\Lambda^\times$ be a character and
$l:H\to\Lambda$ a function such that $f=\chi l$
factors modulo each $\mathfrak m^n$ through some
finite continuous quotient of $H$. Suppose
$\mathcal D f=0$ modulo $L'=x(L)\Lambda$,
where $L=(p,u_0,\ldots,u_r)$ as above. This follows
if integration against $f$ sends the product of
the local augmentation ideals into $L'$: apply it
to $[h]\prod_v(1-[h_v])$ and expand. Twisting the
measure by $\chi$ before integrating against $l$
gives the same calculation on these finite sums.

Here are the precise group comparison hypotheses.
Let $D_i$ be the stage groups, with a limiting class
$h(y)\in H$ assigned to every sequence $y_i\in D_i$.
For each finite quotient $Q$ used above suppose
there are homomorphisms $\pi_i:D_i\to Q$ with
$\pi_i(y_i)=h(y)\bmod Q$ on a large set for each
$y$, where the notation means the image in $Q$.
Suppose that on a large set the stage places are
identified with $V$ and each local multiplier at
$v$ maps into the image of $H_v$. In the idèle
application the local multipliers are the parts
supported at one place. It suffices to know this
last containment along every sequence of such
multipliers on a large set depending on the
sequence: otherwise choose a violating multiplier
at each bad index and the identity elsewhere.
Intersect the resulting good sets for the finitely
many places. Assume $\pi_i$ and unit characters
$\chi_i:D_i\to C_i^\times$ are locally constant
and invariant under the specified principal and
unramified subgroups, with
$x((\chi_i(y_i))_i)=\chi(h(y))$.

We claim there are locally constant functions $l_i$
with the same invariances such that for every $y$,
\[
             x((l_i(y_i))_i)=l(h(y)).
\]
At \emph{every} stage $\chi_i l_i$ modulo $L_i$
has zero alternating sums for the stage places
and is invariant under multiplication by all
$p^{k_i}$th powers for some $k_i$.

Fix $n\ge1$ and take $Q$ for $f$ at precision $n$.
The surjection
$C/L\to\Lambda/(L'+\mathfrak m^n)$ has an additive
section since both sides are $\mathbf F_p$-vector
spaces: lift a basis and extend linearly.
Section the reduction of $f$ on $Q$. The resulting
function to $C/L$ retains the alternating equations
by additivity. Lift its values to $\phi:Q\to C$.
For each class choose a representative $h$ in $H$.
The difference $x(\phi(\bar h))-f(h)$ belongs to
$L'+\mathfrak m^n$. Subtract from $\phi(\bar h)$
an element of $L$ accounting for the $L'$ part,
possible since $x$ is onto. This achieves precision
$n$ for every representative, without changing the
equations modulo $L$.

Set $f_{n,i}(y)=\phi(\pi_i(y))_i$ on the large
set with the place comparisons, and zero elsewhere.
The alternating equations hold modulo $L_i$ because
the multipliers in $Q$ lift individually to the
corresponding $H_v$. The power invariance follows
from the exponent of the finite $p$-group $Q$,
and both properties persist for the zero function.
For every sequence $y$ we have
$x((f_{n,i}(y_i))_i)\equiv f(h(y))\pmod{\mathfrak m^n}$
by the quotient comparison. Put $f_{0,i}=0$.

For fixed $n$ there is a large set on which
\[
 f_{n,i}(t)-f_{a,i}(t)\in M_i^a
        \qquad(0\le a\le n,\ t\in D_i).
\]
Indeed for each $a$ this holds along every sequence
by the power criterion above, so the same choice
of counterexamples argument gives uniformity in $t$.
Only finitely many $a$ occur. Let $n_i$ be the
largest $n\le\nu(i)$ satisfying this display at $i$.
Zero always qualifies. For each fixed $n$, the set
where $n_i\ge n$ is large, by testing that particular
$n$. Hence the diagonal functions $f_{n_i,i}$ agree
with the precision $a$ functions modulo $M_i^a$
on a large set for every fixed $a$. The power
criterion and separatedness now give
$x((f_{n_i,i}(y_i))_i)=f(h(y))$ for every $y$.
Take $l_i=\chi_i^{-1} f_{n_i,i}$ to finish.
One may choose this family once for each qualifying
$l$ and reuse it at all occurrences in the product.
For other functions satisfying the same continuity
condition one omits the alternating equations.
No simultaneous large set for infinitely many
precisions or arguments has been assumed.

\paragraph{The coefficient limit for the group rings.}
We prove the ring hypotheses of the approximation
argument in the following setting. Let $W$ be a
complete discrete valuation ring with uniformizer
$p$, and $\Gamma$ a topologically finitely generated
abelian pro-$p$ group with generators $\gamma_1,\ldots,
\gamma_d$. Write
\[
 Q_n=\Gamma/\Gamma^{p^n},\qquad
 R_n=(W/p^nW)[Q_n]\qquad(n\ge1).
\]
The power subgroup is closed by compactness and
its quotient is generated by the indicated elements:
their abstract span in the quotient is finite
of order at most $p^{nd}$ and dense. These subgroups
are cofinal among open subgroups since each finite
quotient has $p$-power exponent. Use stage rings
$C_i=R_{\nu(i)}$ with $\nu(i)\ge1$ tending to infinity
along $\mathcal U$. In particular one may take
$i=(j,m)\in\mathbf N^2$, $\nu(i)=j+1$, and declare
a set large when its sections in $m$ are large
for a large set of $j$, using a fixed nonprincipal
ultrafilter on $\mathbf N$ in both places.

For a ring $B$ denote by $B^{\mathcal U}$ the ring
of tuples in $B^I$ modulo equality on a large set.
Put $W_*=\varprojlim_n(W/p^nW)^{\mathcal U}$.
We use the following elementary diagonal fact.
For a tower $B_n$ of rings, every compatible family
of classes in $\varprojlim_n B_n^{\mathcal U}$ is
represented at all fixed levels by a single family
$b_i\in B_{\nu(i)}$, where one projects down to
each fixed level on the large set where possible,
provided the transition maps are surjective.
Indeed take representatives $b_{n,i}$ for each
level. At $i$ choose the largest $k\le\nu(i)$
such that the representatives at levels $1$ through
$k$ are compatible there. This $k$ tends to infinity
since any fixed initial segment requires only
finitely many equalities. Lift $b_{k,i}$ arbitrarily
to level $\nu(i)$. For each fixed $n$ the resulting
representative projects to $b_{n,i}$ wherever
$k\ge n$, proving the assertion.

Applied to the coefficient rings and followed by
arbitrary lifts to $W$, this identifies $W_*$ with
$W^I$ modulo tuples divisible by $p^n$ on a large
set for each $n$. The kernel of projection to
level $n$ is exactly $p^n W_*$: on the large set
of divisibility divide a representing tuple by
$p^n$, using zero elsewhere. A nonzero class has
a least level $k+1$ of nonvanishing and hence has
valuation exactly $k$ on a large set of coordinates.
Dividing there by $p^k$ leaves a unit, with inverse
obtained coordinatewise. Constant powers of $p$
are nonzero. Thus $W_*$ is a separated complete
discrete valuation ring with uniformizer $p$.
For the double index this construction agrees with
taking the separated coefficient limit twice:
modulo each $p^n$ the iterated classes are exactly
the double classes by the definition of largeness
and the choice of representatives for each fixed first index.
Taking the inverse limit gives the identification.

The transition maps on $R_n$ are surjective by
lifting coefficients and group elements. Since each
$Q_n$ is finite, taking classes commutes with the
finite coefficient lists and convolution sums.
Consequently the diagonal fact gives a surjection
\[
 x:\prod_i C_i\longrightarrow
       \varprojlim_n R_n^{\mathcal U}
       =\varprojlim_n (W_*/p^nW_*)[Q_n]
       = W_*[[\Gamma]]=:\Lambda .
\]
The last equality uses cofinality in both group
and coefficient precision. The map projects at
each fixed level and takes classes, so is a ring
homomorphism. In particular group elements converging
along $\mathcal U$ map to the limiting group element,
since their images agree eventually in each $Q_n$.

Write $M_t$ here for the ideal of $R_t$ generated
by $p$ and the $[\gamma_l]-1$. It is the maximal
ideal by the mass criterion and the identities
$[ab]-1=[a]([b]-1)+([a]-1)$ and
$[a^{-1}]-1=-[a^{-1}]([a]-1)$. It is nilpotent
by the finite group argument above and $p^t=0$.
For $t\ge n$ we have
\[
              \ker(R_t\to R_n)\subseteq M_t^n.
\]
Indeed the kernel is generated by $p^n$ and
$[h^{p^n}]-1$ for $h\in\Gamma$, since imposing
these relations gives exactly the coefficient and
group quotients. If $b\in M_t^a$, $a\ge1$, the
binomial expansion gives $(1+b)^p-1\in M_t^{a+1}$.
Iterate starting at $[h]-1$. Conversely for fixed
$n$ some power $M_t^{N(n)}$ maps to zero in $R_n$
uniformly in $t\ge n$, by nilpotence of $M_n$.
These two inclusions give exactly
\[
 x(c)=0\quad\Longleftrightarrow\quad
 \forall n\ge1,\quad c_i\in M_{\nu(i)}^n
                  \ \text{on a large set}.
\]

Finally $\Lambda$ is local by the mass criterion.
An element of its maximal ideal lifts by surjectivity
to a tuple whose mass vanishes modulo $p$ on a
large set, by projection to level one. Replace the
tuple by zero elsewhere and collect coefficients
of the fixed $d+1$ generators as before. Thus their
images generate the maximal ideal, the opposite
inclusion following by augmentation. Each finite
precision projection kills a power of this ideal
by the uniform bound $N(n)$, so the intersection
of its powers is zero. This supplies the separatedness
and the common list needed for the diagonal argument,
without a finiteness assumption on the residue field.

\paragraph{Finite class quotients from a reciprocity criterion.}
We give sufficient hypotheses for the group comparisons
in the simultaneous approximation argument. Write
$\mathcal V$ for the nonprincipal ultrafilter on
$\mathbf N$ used in each variable. Let $D_m$ be
abelian topological groups and $P_m$ the subgroup
generated by the principal elements and the units
away from the stage places. For finite idèles this
last group consists of units outside the indicated
places with identity components at those places.
Let $H$ be a topologically finitely generated abelian
pro-$p$ group. Suppose a homomorphism
$\rho:\prod_m D_m\to H$ surjects modulo every
$H^{p^a}$ and satisfies, for every sequence $y$
and every $a\ge1$,
\[
 \rho(y)\in H^{p^a}\quad\Longleftrightarrow\quad
      y_m\in P_m D_m^{p^a}\quad
                     \text{for $\mathcal V$-many }m .
\]
Assume also that $P_m D_m^{p^a}$ is open for
$\mathcal V$-many $m$ at each fixed $a$. For
example this follows if the part supported at the
stage places of every element sufficiently close to
one is a $p^a$th power and its complementary part
is a unit away from those places.

Put $H_a=H/H^{p^a}$. We claim that there are locally
constant homomorphisms $\pi_{a,m}:D_m\to H_a$
killing $P_m$ such that for every $y$,
\[
              \pi_{a,m}(y_m)=\rho(y)\bmod H^{p^a}
                  \quad\text{for $\mathcal V$-many }m .
\]
Choose one sequence $y^h$ representing each $h\in H_a$.
For $\mathcal V$-many $m$, their classes in
$D_m/(P_m D_m^{p^a})$ are pairwise distinct and
respect the multiplication table of $H_a$. Indeed
apply the equivalence to $y^h/y^{h'}$ and
$y^hy^{h'}/y^{hh'}$, using only finitely many
intersections. They exhaust the quotient for
$\mathcal V$-many $m$ as well. Otherwise choose
an omitted class at each index in a large set and
lift it to $y_m$, using the identity elsewhere.
For $h$ the class of $\rho(y)$ the equivalence
applied to $y/y^h$ gives a contradiction. Invert
this finite table on the common good set including
openness, and use the trivial homomorphism off it.
The same comparison with $y^h$ proves the claim.
Composition gives the result for each finite
continuous quotient $Q$ of $H$ by choosing $a$
with $p^a$ divisible by its exponent.

For the local condition assume the places $v\in V$
are identified with distinct stage places $v_m$
exhausting the designated set for $\mathcal V$-many
$m$. Suppose there are local symbols $\rho_v(y)$
in groups $J_v$ and maps $\alpha_v:J_v\to H$ with
image $H_v$. Require that for the sequence obtained
by retaining just the components indexed by
$T\subseteq V$ the symbol at $v$ is $\rho_v(y)$
if $v\in T$ and one otherwise, and that on such
supported sequences global reciprocity is the
product of the local images. These assumptions give
\[
 \rho\bigl((\operatorname{part}_{T_m}y_m)_m\bigr)
              =\prod_{v\in T}\alpha_v(\rho_v(y)).
\]
Changes off a large set do not affect $\rho$, by
the power criterion and separation by finite
quotients. For fixed $Q$ apply the preceding
comparison to the singleton parts. Thus for
$\mathcal V$-many $m$ every multiplier supported
at $v_m$ maps into the image of $H_v$ in $Q$.
Otherwise a sequence of violations on a large set
contradicts the singleton identity. Intersect over
the finite set of places. This also preserves the
signs in the alternating sums, since the bijection
of places preserves subset cardinalities.

Finally put $D_{(j,m)}=D_m$ and
$h_j=\rho((y_{j,m})_m)$. Define $h(y)$ by the
$\mathcal V$-limit of $h_j$ in $H$: each finite
quotient selects one value on a large set, and
these compatible values define a unique element
by profiniteness. For fixed $Q$ first compare
at each fixed $j$ with $h_j$ and then take the outer
limit. This gives the fixed quotient condition
for the double ultrafilter. For a continuous
homomorphism $\theta:H\to\Gamma$ the stage unit
character at $(j,m)$ is the group element in
$R_{j+1}$ obtained by applying the induced map
$H_{j+1}\to Q_{j+1}$ to $\pi_{j+1,m}$.
Its coefficient limit on $y$ is $[\theta(h(y))]$.
Indeed for fixed $j$ it agrees on a large
set of $m$ with the image of $\theta(h_j)$.
At fixed precision $n$, the maps for $j+1\ge n$
project this value to the class of $\theta(h_j)$
in $Q_n$, which agrees with $\theta(h(y))$ there
for a large set of indices $j$. This is exactly the
coefficient limit criterion. The assertion uses
no compatibility of the chosen stage maps at
different precisions on a single common set.
We next verify the power criterion, openness and
the two reciprocity comparisons for the arithmetic
stages of the bounded quotient model below.

\paragraph{Openness and separation by finite characters.}
For finite idèles of number fields and finite sets
of designated places, openness in the preceding
argument holds at each stage. Put $N=p^a$. In
a nonarchimedean completion with normalized additive
valuation $v$, write $e=v(N)$. Every $u$ with
$v(u-1)>2e$ is an $N$th power. Indeed start at
$t=1$ and, unless $t^N=u$, replace $t$ by
\[
                t'=t-\frac{t^N-u}{Nt^{N-1}} .
\]
If $t$ is a unit and $s=v(t^N-u)>2e$, the correction
has valuation $s-e>0$, so $t'$ remains a unit.
The constant and linear terms cancel in the
binomial expansion of $(t')^N-u$ and the other
terms have valuation at least $2(s-e)$. Thus the
excess over $2e$ at least doubles, and completeness
gives a root. Impose these open conditions at the
designated places and take all units elsewhere.
This is a neighbourhood of one in the restricted
product. The component supported at the designated
places is an $N$th power and the rest belongs to
$P_m$. Hence $P_m D_m^N$ is open. No common bound
on the local valuations of $N$ across stages is
needed.

For power detection assume $\rho$ kills sequences
belonging to $P_m$ on a large set. The independent
character assertion needed in the other direction
can be stated using just one target at each precision.
Let $A_N=\frac1N\mathbf Z/\mathbf Z$, written
additively. Require that for every sequence of
continuous homomorphisms $\xi_m:D_m\to A_N$
vanishing on $P_m$ there exist a homomorphism
$\xi:H\to A_N$ such that
\[
      \lim_{\mathcal V}\xi_m(y_m)=\xi(\rho(y))
                       \qquad\text{for every } y .
\]
Here a limit in a finite set means its unique value
on a large set. The character $\xi$ is automatically
continuous since it kills the open subgroup $H^N$.

To see that this suffices, we first show that in
an abelian group of exponent dividing $N$ every
nonzero element is detected by a character to $A_N$. Map
the cyclic subgroup of the element of order $d$
to $\mathbf Q/\mathbf Z$ by sending that element
to $1/d$. Extend maximally using the union of
compatible maps on chains and Zorn's lemma. If
$b$ is outside the current subgroup $U$, take the
least positive $k$ with $kb\in U$ and choose $c$
with $kc$ equal to the assigned value at $kb$,
possible by divisibility of $\mathbf Q/\mathbf Z$.
Sending $u+tb$ to the value at $u$ plus $tc$ is
well defined since all relations on $b$ modulo
$U$ are multiples of $k$. This contradicts
maximality. The extended image is killed by $N$,
so lies in $A_N$.

If $\rho(y)\in H^N$ but $y_m\notin P_mD_m^N$
on a large set, apply separation to
$D_m/(P_m D_m^N)$ there and use the zero character
elsewhere. The quotient is discrete by openness,
so these are continuous characters. Their limit
on $y$ is nonzero because $A_N$ is finite, whereas
$\xi$ kills $H^N$. Conversely, given
$y_m\in P_mD_m^N$ on a large set, choose $t_m$
there with $y_m t_m^{-N}\in P_m$, and set $t_m=1$
elsewhere. Then $\rho(y)=\rho(t)^N$ by the first
assumption. This proves the power criterion.

There is a useful check on independence of the
character assertion. If the power criterion and
surjectivity modulo $H^N$ were already known,
the limit of any such sequence of characters
would vanish whenever $\rho(y)\in H^N$. It would
therefore define a character of $H/H^N$ by taking
representatives; additivity follows by intersecting
two large sets. Thus deriving character descent
from those finite quotient comparisons and feeding
it back into the proof would be circular.

A sufficient independent route uses auxiliary
abelian groups $G_m$ and homomorphisms
$r_m:D_m\to G_m$ killing $P_m$. Suppose the stage
characters factor as $\xi_m=\psi_m r_m$ on a
large set and there is a homomorphism
$\tau:\prod_m G_m\to H$ with
$\rho(y)=\tau((r_m(y_m))_m)$. Suppose further
that sequences trivial on a large set lie in
$\ker\tau$ and that for every such family $\psi_m$
the character $b\mapsto\lim_{\mathcal V}\psi_m(b_m)$
kills $\ker\tau$, taking $\psi_m=0$ at exceptional
indices. Then this character factors through
$\operatorname{im}\tau$. If $\rho$ is onto modulo
$H^N$, one still needs that it vanish on preimages
of $H^N$ to obtain a character on $H/H^N$.
For surjective $\tau$ this is automatic by lifting
an $N$th root and subtracting its $N$th multiple
in additive notation. In that case composition with
the $r_m$ proves the required assertion. We will
instead construct the character comparison directly
from finite Galois coordinates.

\paragraph{Descent through a bounded family of Galois quotients.}
There is another route which needs no surjection
from a product of abelian class groups. We give the
group argument, specifying the arithmetic identifications
it requires. Let $\Gamma$ be a profinite group acting on
places $v$ with invariant value $\ell(v)$ and
subgroups $I_{gv}=gI_vg^{-1}$. Call a sequence $U_m$
of open normal subgroups admissible if
\begin{enumerate}
\item the indices are uniformly bounded,
\item $I_v\subset U_m$ outside a set of values of
uniformly bounded cardinality, allowed to vary with $m$,
\item some fixed open subgroup of $\Gamma$ has
$p$-power order image for each $m$ in $\Gamma/U_m$.
\end{enumerate}
Finite intersections are admissible by taking unions of
exceptional sets and embedding the image of the common
open subgroup in a product of finite $p$-groups.
For each such family take the quotient of $\prod_m\Gamma$
by the sequences in $U_m$ on a large set. It is finite,
since among more sequences than the index bound some
pair agrees modulo $U_m$ on a large set, by the finite
union property of the ultrafilter. Write $L$ for the
closure of the diagonal image of this product of groups
in the product of these finite discrete quotients and
$\lambda$ for the map to $L$. Denote the coordinate
kernel in $L$ by $W_U$. These kernels form a neighbourhood
basis at one by finite intersections and density.
Every coset modulo $W_U$ has a sequence representative.

Let $K\subset L$ be an open subgroup and $K_m\subset
\Gamma$ open subgroups such that for every sequence $s$
\[
 \lambda(s)\in K\quad\Longleftrightarrow\quad
 s_m\in K_m\text{ on a large set}.
\]
Suppose $\theta_m:K_m\to A_N$ are continuous homomorphisms
killing $K_m\cap I_v$ for $v$ outside a set $S_m$ whose
values have uniformly bounded cardinality. Then there
is a unique continuous $\Theta:K\to A_N$ with
\[
 \Theta(\lambda(s))=\lim_{\mathcal V}\theta_m(s_m)
 \qquad(\lambda(s)\in K),
\]
ignoring indices outside the domain.

Indeed choose $W_U\subset K$. Then $U_m\subset K_m$
on a large set, since otherwise choosing counterexamples in
$U_m\setminus K_m$ there and identities elsewhere
contradicts the equivalence. Write $B$ for the index
bound of $U_m$. On this large set $V_m=\ker\theta_m$
is open of index at most $BN$ in $\Gamma$. Its normal
core $C_m$ is open of index at most $(BN)!$ by the
permutation action on cosets, whose point stabilizers
are open. Outside the union of the exceptional values
for $U_m$ and the values of $S_m$, every conjugate of
$I_v$ lies in $U_m$ and is killed by $\theta_m$, hence
$I_v\subset C_m$. Take the normal core $J$ of the fixed
open subgroup in the third condition for $U$. Choose
$p^k\ge B$. Each $g\in J$ satisfies $g^{p^k}\in U_m$
by the order bound, so $g^{p^{k+a}}\in V_m$ and the
same holds for all its conjugates. Thus the image $G_0$
of $J$ modulo $C_m$ is a $p$-group. Indeed if a prime $q$
divides $|G_0|$, then
$|\{(g_1,\ldots,g_q)\in G_0^q:g_1\cdots g_q=1\}|=|G_0|^{q-1}$
is a multiple of $q$. Cyclic rotation then gives
a multiple of $q$ constant tuples, including the identity,
so some element has order $q$, forcing $q=p$.
Setting $C_m=\Gamma$ at the discarded indices gives an
admissible family.

Now $W_C\subset K$ by the equivalence on sequences
and density in the open kernel $W_C$, since $K$ is closed.
For $x\in K$ take $\lambda(s)\in xW_C$ and use the
displayed limit to define $\Theta(x)$. Two choices
differ on a large set by elements of $C_m\subset V_m$.
Multiplying representatives proves additivity because
$W_C$ is normal. Constancy on cosets gives continuity
and density gives uniqueness.

To specify the inertia needed downstairs, for a sequence
$v=(v_m)$ let $I(v)$ be the closure of the images under
$\lambda$ of sequences in $\prod_m I_{v_m}$. Suppose the
limit places are represented by $g v$ with $g\in L$,
with inertia $g I(v)g^{-1}$, and the allowed set $S$
is $K$-stable with $v\in S$ exactly when $v_m\in S_m$
on a large set. Here representation is understood to
respect the action, so $\lambda(t)v$ is represented by
$(t_m v_m)_m$. If $gv\notin S$, take $\lambda(t)\in gW_C$.
Then $\lambda(t)v\notin S$ by normality and $W_C\subset K$.
For $x\in K\cap g I(v)g^{-1}$ choose $s_m\in I_{v_m}$
with $\lambda(s)$ congruent to $g^{-1}xg$ modulo $W_C$,
possible by closure. Thus $tst^{-1}$ represents $x$
modulo $W_C$, with terms in $K_m\cap I_{t_m v_m}$ on a
large set, where $t_m v_m\notin S_m$ on a large set.
This proves $\Theta(x)=0$.

Consequently if $H$ is the maximal abelian pro-$p$
quotient of $K$ killing these outside inertia intersections,
$\Theta$ factors through $H$ since its finite image is
an abelian $p$-group. To apply this to idèles one needs
stage Artin representatives $s_m(y_m)\in K_m$ such that
$\rho(y)$ is the class of $\lambda((s_m(y_m))_m)$ and
each $\xi_m$ under consideration is
$\theta_m(s_m(\,\cdot\,))$ with the specified continuity
and inertia conditions on a large set of stages.
One can use zero characters elsewhere. Substitution
gives the required character assertion even if the
representatives themselves are not multiplicative.
This isolates the reciprocity and place comparisons
from the finite group argument. It uses neither power
detection for idèles nor surjectivity of $\rho$.

\paragraph{Realization at an individual number field.}
The stage character assertion just used follows from
ordinary reciprocity. Let $k$ be a number field,
$D=\mathbf A_{k,f}^{\times}$, and $S_f$ a finite
set of finite places. Write $P$ for the product of
the finite diagonal $k^\times$ and the group of units
away from $S_f$ extended by one on $S_f$. Choose once
and for all $s(x)\in\Gamma_k$ lifting the image of
$(1,x)$ under geometric global reciprocity in
$\Gamma_k^{\rm ab}$, with $1$ in every infinite factor.
Then every continuous $\xi:D\to A_N$ killing $P$
has the form
\[
                      \xi(x)=\theta(s(x))
\]
for a unique continuous character $\theta:\Gamma_k\to A_N$
trivial on finite inertia outside $S_f$ and on every
real decomposition group. Conversely every such
$\theta$ yields such a $\xi$.

Indeed extend $\xi$ by ignoring the infinite components.
It kills the full principal idèles, and on the idèle
class group its kernel is open and of finite index
by discreteness and finiteness of $A_N$. By
\cite[V, Theorems~5.5 and~5.3, pp.~178--179]{Mil}
this kernel is the norm group of a finite abelian
extension $M/k$, and projection of the global Artin
map to $\Gal(M/k)$ gives the corresponding quotient
isomorphism. We invert the arithmetic map throughout,
which leaves its kernel unchanged. Transport the
character through this isomorphism and inflate it to
$\Gamma_k$. This proves the formula independently of
the lifts. Local compatibility
\cite[V, Proposition~5.2, p.~178]{Mil} gives triviality
at real places since local reciprocity there is the
sign map for a complex extension and is trivial for
a split extension.

For a finite $v$ and $w\mid v$ in $M$, the image
of $\mathcal O_v^\times$ is exactly inertia in
$\Gal(M_w/k_v)$. To see this directly, let $f$ be
the residue degree. Units act trivially on the
unramified part since multiplying a uniformizer by a
unit leaves its Frobenius image there unchanged.
Local reciprocity \cite[I, Theorem~1.1]{Mil} is onto
this finite local Galois group with kernel the norms.
With $e_w$ the ramification index, so that
$[M_w:k_v]=e_wf$ and $v_w|_{k_v}=e_wv_v$,
\[
 v_w\Bigl(\prod_{\sigma}\sigma z\Bigr)=[M_w:k_v]\,v_w(z),
 \qquad\text{hence}\qquad
 v_v\bigl(N_{M_w/k_v}M_w^\times\bigr)=f\mathbf Z .
\]
Hence the unit image has index
$f$, proving equality. This proves the required
inertia condition for $\theta$.

Conversely a continuous $\theta$ factors through a
finite abelian extension. Its composite with global
reciprocity kills principal idèles and is trivial at
infinity by the real condition and connectedness at
complex places. It therefore kills finite principal
idèles as well. The local calculation kills units at
each place outside $S_f$, hence their whole product
by density of the finite-support elements and continuity.
Restriction to $(1,x)$ proves the converse. Two such
characters agreeing there agree on all idèles, hence
coincide by reciprocity in the finite compositum of
their defining fields.

In particular for stages containing an imaginary
quadratic field there are no real places, as a real
embedding would restrict to one of that field. For
odd $p$ the real condition is also automatic since
a group of order two has trivial image in $A_N$.
For $p=2$ at real places it must be retained in the
converse. Taking $k$ to be the stage field inside
$\overline{\mathbf Q}$ identifies its absolute Galois
group with the fixing subgroup and its inertia with
the intersection of that subgroup and the ambient
inertia, by the definition as the kernel of the action
on the residue field. Thus the preceding descent applies
with $S_m$ the places above the designated stage places
provided the boundedness and limit identifications
there hold and $\rho$ is formed with these Artin lifts.
The stage assertion alone gives no comparison of the
limit places.

\paragraph{Recovering stage characters from the limit.}
Retain the bounded Galois quotient model and the
subgroup and place identifications above. Take the
stages totally imaginary, or take $p$ odd. Write
$q:K\to H$ for the maximal abelian pro-$p$ quotient
with the stated inertia relations. Define, initially
as a function,
\[
          \rho(y)=q\bigl(\lambda((s_m(y_m))_m)\bigr)
\]
using any lifts of the finite idèle Artin images.
We show that it is a well-defined homomorphism
independent of the lifts, kills sequences in $P_m$
on a large set, and maps onto every finite continuous
quotient of $H$.

Let $\eta:H\to A_N$ be continuous. Choose an admissible
family $U$ with $W_U\subset K\cap\ker(\eta q)$, possible
since $K$ is open and $A_N$ discrete. Set $B=L/W_U$
and $B_0=K/W_U$. For each $b\in B$ choose a sequence
$r(b)$ representing $b$. On a single large set the rule
\[
              b\longmapsto r(b)_m U_m
\]
is an isomorphism $B\to\Gamma/U_m$ identifying $B_0$
with $K_m/U_m$. Indeed $U_m\subset K_m$ on a large
set as proved above. All entries in the finite
multiplication table, all inequalities between
different representatives and all membership conditions
for $K_m$ hold simultaneously there after shrinking
by finitely many large sets. If the lists missed a
coset on a large set, choose a missing representative
at each such index, and the identity elsewhere. Its
sequence represents some $b\in B$, contradicting
agreement with $r(b)$ modulo $U_m$ on a large set.
This proves the assertion.

Transport the character of $B_0$ induced by $\eta q$
through these isomorphisms and inflate to obtain
continuous $\theta_m:K_m\to A_N$, using zero elsewhere.
For every sequence $t_m\in K_m$ we have
\[
        \theta_m(t_m)=\eta q(\lambda(t))
                       \quad\text{on a large set},
\]
by comparing $t$ with the representative of its class
in $B_0$. This large set may depend on $t$. Nevertheless
on a single large set $\theta_m$ kills all
$K_m\cap I_u$ for all $u\notin S_m$. Otherwise choose
counterexamples $u_m,t_m$ on a large set and
arbitrary places and identity elements elsewhere.
The sequence place $u$ lies outside $S$, and
$\lambda(t)\in K\cap I(u)$. Thus the right hand side
vanishes, contradicting the counterexamples.

Change the characters to zero at the exceptional
indices. By the stage correspondence,
$\xi_m=\theta_m\circ s_m$ are continuous homomorphisms
killing $P_m$, independent of every choice of lift.
Consequently
\[
             \eta(\rho(y))=\lim_{\mathcal V}\xi_m(y_m).
\]
These characters separate points since $H$ is pro-$p$
and abelian, and a nonidentity element in a finite
abelian $p$-quotient is detected by a cyclic character
by the extension argument above. The right hand side
is additive in the idèle argument written multiplicatively,
by intersecting the large sets for the two values.
It vanishes on sequences in $P_m$ on a large set.
This proves all assertions about $\rho$ except
surjectivity on finite quotients.

If $\eta$ is nonzero, the transported character is
nonzero on a large set because $q$ is onto and the
tables are isomorphisms. By uniqueness in the stage
correspondence $\xi_m$ is then nonzero there. Choosing
$y_m$ with nonzero value there gives $\eta(\rho(y))\ne0$,
since the target is finite. A proper image in any finite
continuous quotient of $H$ would admit a nonzero cyclic
character trivial on that image, a contradiction.
In particular if $H$ is topologically finitely generated,
$H/H^N$ is such a finite quotient. Indeed $H^N$ is
compact as the image of the power map and the images of
finitely many topological generators generate a dense
finite subgroup of the quotient.

Thus under the specified limit identifications both
directions of power detection and the required finite
quotient surjectivity follow without assuming a prior
comparison of idèle power classes. The finite tables
used here are those of the defining Galois coordinates,
before passage to the abelian quotient.

\paragraph{One sequence of primes at all precisions.}
Under the same assumptions, with $H$ topologically
finitely generated, every $c\in H$ is the image under
$\rho$ of a sequence of idèles each supported at a
single finite prime outside the designated stage set,
with a uniformizer there. At each stage one may also
exclude an arbitrary prescribed finite set of primes.
In particular this proves surjectivity onto $H$ itself.

For each $a\ge1$ use the maps $\pi_{a,m}$ constructed
above from power detection and finite surjectivity.
There is a large set on which $\pi_{a,m}$ is onto
$H_a$. Moreover, for $1\le b\le a$ the composite of
$\pi_{a,m}$ with $H_a\to H_b$ equals $\pi_{b,m}$
as a map on a large set of stages. Otherwise a
sequence of counterexamples contradicts
the two comparison identities for that sequence.
Let $E_a$ be the intersection of these good sets
for all precisions up to $a$, intersected also with
$\{m:m\ge a\}$. The $E_a$ are decreasing large sets
with empty intersection. Write
\[
          d(m)=\max\bigl(\{0\}\cup\{a:m\in E_a\}\bigr).
\]
Thus for each fixed $a$ the inequality $d(m)\ge a$
holds on a large set.

At stage $m$ with $d=d(m)>0$ the surjection
$\pi_{d,m}$ extends to the full idèle class group
by ignoring the infinite factors. Its open kernel
of finite index defines a finite abelian extension
of the stage field with Galois group identified with
$H_d$ via geometric reciprocity, by
\cite[V, Theorems~5.3 and~5.5, pp.~178--179]{Mil}.
By \cite[V, Theorem~3.23, p.~164]{Mil} infinitely
many unramified primes have arithmetic Frobenius
the inverse of the image of $c$ in $H_d$. Choose
one such prime $v_m$ avoiding both finite sets.
By local compatibility and the uniformizer formula
\cite[I, Theorem~1.1 and V, Proposition~5.2]{Mil},
the idèle $y_m$ equal to any uniformizer at $v_m$
and one elsewhere maps to the image of $c$.
At $d(m)=0$ take any prime avoiding the exclusions
and form the same kind of idèle. Existence here
also follows by taking the trivial extension.

For every fixed $a$, on $E_a$ we have
$\pi_{a,m}(y_m)=c\bmod H^{p^a}$ by compatibility.
The comparison identity at this fixed precision
therefore gives $\rho(y)c^{-1}\in H^{p^a}$.
The intersection of these power subgroups is trivial,
since every finite continuous quotient of $H$ is
killed by some $p^a$ and these quotients separate
points. This proves the claim. In particular the
argument needs no estimate uniform in the changing
extensions or in the excluded sets.

Choose places $u_m$ of $\overline{\mathbf Q}$ above
$v_m$ and lifts $\phi_m$ of geometric Frobenius in
the corresponding stage decomposition groups.
The sequence place $u$ is outside $S$ by the assumed
place comparison, and
\[
                       q(\lambda((\phi_m)_m))=c .
\]
Indeed, for any character $\eta$ in the reverse comparison,
the stage characters $\theta_m$ are unramified at
$v_m$. Thus $\theta_m(\phi_m)=\xi_m(y_m)$ by the
same local formula in the finite extension cut out
by $\theta_m$. Taking limits and separating points
gives the equality. Changing uniformizers or Frobenius
lifts has no effect. The next argument identifies
the stage primes of a prescribed representative
of the limit prime of $u$ with $v_m$ on a large set.

\paragraph{Prime representatives and the orbit relation.}
We now construct the place comparison in the bounded
quotient model. Take $\Gamma=\Gamma_{\mathbf Q}$,
let $K_m=\Gamma_{k_m}$ for number fields
$k_m\subset\overline{\mathbf Q}$, and retain the open
$K\subset L$ with the sequence membership equivalence.
Use finite places of $\overline{\mathbf Q}$,
each indexed by its rational residue characteristic.

Recall why the places above each finite prime of
$k_m$ form a nonempty transitive $K_m$-set.
In a finite Galois extension a prime above the given
one exists by lying over. More explicitly, localize the
integral extension of integer rings at the complement of
the given prime and take a maximal ideal upstairs.
Its contraction is maximal since a domain over which
a field is integral is a field (apply an integral
equation to the inverse of each nonzero element).
For transitivity, if two orbits of primes above the
given prime were disjoint, choose an integer upstairs
zero modulo all primes of one orbit and one modulo all
primes of the other by the Chinese remainder theorem.
Its norm would be both zero and one modulo the prime
downstairs. Passing up an increasing exhaustive tower
of finite Galois extensions, successive prolongations
give an absolute place. For two absolute places the
sets of elements of $K_m$ carrying one restriction to
the other at each finite level are nested nonempty
closed sets, so compactness gives transitivity.
The same argument applies over $\mathbf Q$.

Group sequences of rational primes by equality on a
large set. For each resulting class choose a reference
sequence $z=(z_m)$ of absolute places above those primes.
Write $D(z)$ and $I(z)$ for the closures in $L$ of the
images by $\lambda$ of the products of their decomposition
and inertia groups, respectively. The first group normalizes
the second by continuity, since this holds before closure.
Use one copy of $L/D(z)$ for each such class as the
space of absolute limit places of that class. Give $gD(z)$
inertia $gI(z)g^{-1}$, independent of the representative.
A sequence $u$ of absolute places of this class defines
\[
             [u]=\lambda(t)D(z),\qquad
             t_m z_m=u_m\quad\text{on a large set}.
\]
Such $t$ exist by transitivity. Two choices differ on a
large set by elements of the decomposition groups of
$z_m$, hence give the same coset, since changing any
sequence off a large set leaves $\lambda$ unchanged.
Conjugating the products shows that the inertia of $[u]$
is $I(u)$ and its stabilizer is $D(u)$. In particular
$[su]=\lambda(s)[u]$. Changing the reference to $t z$
identifies the new coset space with the old by right
multiplication by $\lambda(t)$, preserving these assignments.

A limit prime means a $K$-orbit in this space. Every
orbit contains a sequence place, since $K$ is open
and $\lambda$ has dense image. For two sequences $u,w$
we claim
\[
 K[u]=K[w]\quad\Longleftrightarrow\quad
 u_m|_{k_m}=w_m|_{k_m}\quad\text{on a large set}.
\]
The reverse implication follows by choosing transporters
in $K_m$ and applying the sequence membership equivalence.
For the forward implication the residue characteristics agree on a large
set. Choose $s_m$ transporting $u_m$ to $w_m$ there.
Then $\lambda(s)[u]=h[u]$ for some $h\in K$, so
$\lambda(s)^{-1}h\in D(u)$. As $\lambda(s)^{-1}K$
is open, it contains $\lambda(d)$ for some sequence
$d_m$ fixing $u_m$. Hence $s_md_m\in K_m$ on a large
set, proving equality of restrictions. This step uses
density inside the stabilizer and does not require every
element of that stabilizer to be a sequence image.

Consequently the limit primes correspond bijectively
to sequences of primes of the $k_m$ modulo agreement
on a large set, by prolonging each term. In particular
the representative issue in the Frobenius construction
is resolved, since replacing a representing sequence
by an equivalent one changes the idèles only by units
away from the designated places on a large set.

Let $V$ be a finite set of limit primes containing all
those with constant residue characteristic $p$, and choose sequences
$v_m$ representing each $v\in V$. Form the designated
stage set from their images together with all primes
above $p$. On a large set the images are distinct by
the orbit criterion and finiteness. They exhaust the
stage set there after a further restriction to a large
set. Indeed a missing prime over $p$ on a large set
would give, by choosing such primes there and primes over
$p$ elsewhere, a limit prime of residue characteristic $p$ missed by
its own representative. Thus the residue characteristics of
the stage set number at most $|V|+1$ even before
discarding exceptional indices. With $S$ the union
of the orbits in $V$ and $S_m$ the absolute places
above the stage set, we obtain
$[u]\in S$ exactly when $u_m\in S_m$ on a large set,
using the finite union property for the reverse
implication. This supplies the place hypotheses of
both character arguments for these levels.

\paragraph{Constructing the stage fields.}
In fact the subgroup comparison used above is automatic
for a suitable sequence of fields once $K$ is open in
the bounded quotient model. Choose $W_U\subset K$,
and set $B=L/W_U$, $B_0=K/W_U$. We only need the
ambient part of the finite table argument, which
does not involve any stage fields. Explicitly, choose
one sequence $r(b)$ representing each $b\in B$.
The multiplication relations and pairwise distinctions
of these finitely many classes hold simultaneously
modulo $U_m$ on a large set. A sequence chosen outside
their list of cosets on a large set would represent
none of the classes in $B$, which is impossible.
Thus on a large set we have isomorphisms
\[
             j_m:B\longrightarrow\Gamma/U_m,
             \qquad b\longmapsto r(b)_m U_m .
\]
There define $K_m$ to be the preimage of $j_m(B_0)$
in $\Gamma$, and provisionally take $\Gamma$ elsewhere.
For every $s$ the class $b$ of $\lambda(s)$ in $B$
satisfies $s_m U_m=j_m(b)$ on a large set by the
definition of the coordinate quotient. Hence
\[
 \lambda(s)\in K\quad\Longleftrightarrow\quad
                  s_m\in K_m\text{ on a large set}.
\]
The open subgroup $K_m$ fixes a number field $k_m$
with $\Gamma_{k_m}=K_m$. Indeed it contains the
pointwise stabilizer of some finite Galois extension
by the Krull topology, so this is finite Galois
correspondence in that extension. On a large set
$[k_m:\mathbf Q]=[B:B_0]=[L:K]$.

For open $K'\subset K$ any two representing families
satisfy $K'_m\subset K_m$ on a large set, since otherwise
one can choose terms in the difference on a large set
and identities elsewhere, contradicting the two equivalences.
Equality of limit groups therefore gives uniqueness
of the subgroups and embedded fields up to agreement
on a large set. In the nested case dividing the two
absolute degree formulas gives $[k'_m:k_m]=[K:K']$
on a large set. Any finite collection of these inclusions
and degrees holds on one common large set.

Every fixed finite Galois extension
$M/\mathbf Q$ supplies a constant coordinate, obtained
by taking $U_m=\Gamma_M$. The index is constant and
$\Gamma_M$ itself has trivial image in this quotient.
For the ramification bound, take an integral primitive
element of $M$. Away from the finitely many primes
dividing the discriminant of its minimal polynomial,
all its conjugates have distinct reductions at any
absolute place, so inertia fixes them individually.
The constant coordinate is canonically $\Gal(M/\mathbf Q)$,
by taking the unique value of a sequence of restrictions
on a large set. These projections are compatible by
density of the sequence image, hence give a map
$L\to\Gamma$ which is onto by constant sequences.

Suppose now that $K$ lies in the inverse image of
$\Gamma_E$ for an imaginary quadratic field $E$.
That inverse image is represented by the constant
family $\Gamma_E$ by the preceding construction.
Thus $E\subset k_m$ on a large set, and there
$[k_m:E]=[L:K]/2$. Repeating one good field at the
exceptional indices ensures both assertions at every
stage without changing the displayed equivalence. In particular
these stages are totally imaginary. If instead one
starts with an open subgroup of index two containing
the kernel of $L\to\Gamma$ and excluding the constant
image of complex conjugation, its image in $\Gamma$
is closed of index two by compactness, hence open.
The corresponding quadratic field is imaginary since
complex conjugation does not fix it pointwise. This
recovers exactly the fixed quadratic condition used
here. No splitting condition at $p$ follows from
imaginarity alone.

\paragraph{Finite generation over a fixed auxiliary field.}
For the levels just constructed we can also discharge
the finite generation hypothesis on $H$. The key is
the third admissibility condition. A bound on the
degrees of the stage fields alone would leave their
$p$-class ranks uncontrolled by this argument.

Keep the family $U$ used to construct $K_m$. Take
the normal core of the fixed open subgroup in the
third condition and intersect it with the stabilizer
of a fixed imaginary quadratic field. The resulting
open normal subgroup is $G=\Gamma_F$ for a fixed
totally imaginary finite Galois extension $F/\mathbf Q$.
For $m$ on a large set,
\[
 R_m=G\cap U_m\ \subset\ J_m=G\cap K_m,\qquad
 G/R_m\text{ is a finite }p\text{-group},\qquad
 [G:J_m]\le [L:K].
\]
Let $T_m$ be the primes of $F$ above the exceptional
rational primes for $U_m$, those below the designated stage primes and $p$.
Their number is bounded by a constant $t$, since each
rational prime has at most $[F:\mathbf Q]$ prolongations to $F$.

First, all finite $p$-group quotients of $G$ continuous
and unramified outside $T_m$ can be generated by at most
a fixed number $r$ of elements, independently of $m$.
Indeed their characters into $\mathbf F_p$ inject by
inflation and reciprocity into the finite idèle characters
of $F$ trivial on principal elements and units off $T_m$.
Restrict the latter to the product of local unit groups
at $T_m$. The kernel factors through the ordinary ideal
class group of $F$, since taking valuations identifies
the quotient by all units with the fractional ideal
group. Its dimension is bounded by the order of this
fixed class group, finite by \cite[Theorem~4.4]{MilANT}.
At a place away from $p$, principal units are $p$th
powers of units by the Newton argument above, and the
multiplicative group of the residue field is cyclic,
so the local contribution is at most one. Indeed a
finite subgroup $\mu$ of a field's multiplicative group
of exponent $e$ contains an element of order $e$, a
product of elements of maximal prime-power orders, and
$X^e-1$ has at most $e$ roots, so $|\mu|=e$. At $v\mid p$
the same Newton argument kills
$1+\mathfrak p_v^{2v(p)+1}$, leaving a finite quotient
depending only on $F$ and $p$. This gives a uniform
bound $r$ for the character dimension.

For a finite $p$-group $P$, the quotient by commutators
and $p$th powers is an elementary abelian group dual to
the character space. Lifts of a basis generate $P$.
Otherwise a maximal proper subgroup containing them
would be normal of index $p$. To see this, any proper
subgroup $A$ acts on $P/A$ by left translation with
number of fixed points divisible by $p$, since nontrivial
orbits have size divisible by $p$. These fixed points
are $N_P(A)/A$, including the identity coset. Thus
a maximal proper subgroup is normal, and its quotient
has no nontrivial proper subgroup, hence has order $p$.
The resulting nonzero character would kill the basis.
This proves the generator bound.

Now take any finite list of continuous characters
$K_m\to\mathbf F_p$ killing inertia outside the designated
places. Intersect their kernels with $R_m$ and take the
normal core in $G$, denoted by $C$. The quotient $R_m/C$
embeds into a finite product of elementary abelian groups:
each conjugate of the intersection is a kernel on $R_m$
of conjugated characters, and there are finitely many
conjugates by openness. Hence $G/C$ is a finite $p$-group.
For an absolute place whose residue characteristic is outside the defining
residue characteristics of $T_m$, its inertia intersected with $G$ lies
in $R_m$ and is killed by all the characters. This also
holds for each conjugate place, so that inertia intersection
lies in $C$. Thus $G/C$ is unramified outside $T_m$.

It follows that $J_m/C$ has at most $2r[L:K]$ generators.
In fact, choose representatives $t$ of the right cosets
of $J_m/C$ in $G/C$, using one for the identity coset.
For each generator or inverse $x$ of $G/C$ take
$t x \overline{t x}^{-1}$ where the bar denotes the
chosen representative. Multiplying these elements along
the successive prefixes of a word in the subgroup
telescopes to that word. The restrictions of our list
therefore span a space of dimension at most $2r[L:K]$.
The kernel of restriction on their span factors through
$K_m/J_m$, of order at most $[F:\mathbf Q]$, because
$G$ is normal. Thus the original span has dimension at
most $2r[L:K]+[F:\mathbf Q]$, uniformly.

Finally any finite independent list of continuous
$\mathbf F_p$-characters of $H$ yields a list of the
same length independent on $K_m$ on a large set.
Indeed apply the reverse comparison to each character
using $A_p\simeq\mathbf F_p$. For each nonzero linear
combination choose a sequence in the stage subgroups
detecting it in the limit, possible by density of the
sequence image in the open $K$ and surjectivity of $q$.
Terms outside the stage subgroups can be changed to
identities off a large set. Intersect the finitely many
resulting large sets of detection and unramifiedness.
This argument uses only the ambient finite tables.
It precedes any use of finite generation in the
power quotient or Frobenius arguments.

The continuous character space of $H$ over $\mathbf F_p$
therefore has finite dimension. Choose elements of $H$
whose evaluations form a basis of its dual, possible
because evaluations separate characters. Their closed
span must equal $H$: a proper closed subgroup would
have proper image in some finite quotient by compactness,
and that finite abelian $p$-group would have a nonzero
character killing the image. This contradicts the
choice of evaluations and proves topological finite
generation.

\paragraph{Local symbols and their global images.}
Fix $v\in V$, prolong its representatives $v_m$ to
absolute places $u_m$, and write
\[
 \Delta_m=K_m\cap D_{u_m},\qquad
 \Delta=K\cap D(u),\qquad
 J_v=\Delta^{\mathrm{ab},p}.
\]
The superscript denotes the maximal continuous abelian
pro-$p$ quotient. Denote its projection by $b_v$.
Restriction of $q:K\to H$ to $\Delta$ induces
$\alpha_v:J_v\to H$, with image $H_v=q(\Delta)$.
No injectivity of $\alpha_v$ is required.

At stage $m$ let $a_m(x)\in\Delta_m$ lift the geometric
local reciprocity image of $x\in k_{m,v_m}^{\times}$
in $\Delta_m^{\mathrm{ab}}$. Here $k_{m,v_m}$ is the
completion of $k_m$ at $v_m$. To describe this map
without a choice of an isomorphism of absolute Galois
groups, restrict to each finite Galois extension of
$k_m$. The image of $\Delta_m$ is the decomposition
group at the chosen prolongation: an automorphism
stabilizing the restricted place can be lifted and
then corrected by transitivity over the extension.
This finite decomposition group identifies with the
Galois group of the completed extension. Indeed
stabilizing automorphisms extend by continuity, and
a local automorphism restricts to the global extension
by normality and is determined there by density.
The finite images give the topology of $\Delta_m$.
Each finite abelian quotient therefore comes from an
abelian subextension of one of these local extensions.
Use inverse arithmetic reciprocity on those subextensions
\cite[I, Theorem~1.1]{Mil}. The maps agree by restriction,
so define the required abelianized image. In particular
they are onto at each finite abelian quotient.

We claim that
\[
        \rho_v(y)=b_v\bigl(\lambda((a_m(y_{m,v_m}))_m)\bigr)
\]
is independent of the lifts and multiplicative.
The argument of $b_v$ lies in $\Delta$ by construction.
To verify the claim, let $f:J_v\to A$ be a continuous
homomorphism to a finite abelian $p$-group. Choose a
coordinate $W_U\subset K$ with
$\Delta\cap W_U\subset\ker(f b_v)$, possible in the
subspace topology. In $B=L/W_U$ let $B_v$ denote the
image of $\Delta$. Under the ambient isomorphisms
$j_m:B\to\Gamma/U_m$ constructed above (for this $U$),
\[
                  j_m(B_v)=\Delta_m U_m/U_m
                         \quad\text{on a large set}.
\]
Indeed the images of sequences from $\prod_m\Delta_m$
are dense in $\Delta$: intersect the dense sequence
images defining $D(u)$ with the open $K$, then change
terms outside $K_m$ to identities off a large set.
Thus each element of $B_v$ has such a representative,
giving one inclusion simultaneously by finiteness.
If the other failed on a large set, a sequence of
counterexamples from $\Delta_m$ would have image in $\Delta$
but its class in $B$ would lie outside $B_v$, impossible.

Transport the map $B_v\to A$ induced by $f b_v$ and
inflate to $\Delta_m$, obtaining continuous $f_m$
on the good stages and taking the trivial map elsewhere.
For every $t\in\prod_m\Delta_m$,
\[
              f b_v(\lambda(t))=\lim_{\mathcal V} f_m(t_m)
\]
by the defining coordinate comparison. Since $f_m$
factors through the abelianization, applying this
formula to the local lifts proves independence and
multiplicativity after every such homomorphism, as claimed.
If $f$ is onto, its transported maps are onto on a
large set. Local reciprocity there supplies local elements
for any prescribed value in $A$, so $\rho_v$ maps
onto each finite continuous quotient of $J_v$.

Changing the prolongations amounts to conjugating by
a sequence in $\prod_m K_m$. Conjugation carries the
local reciprocity images to one another by uniqueness
of local reciprocity under isomorphisms of completions
\cite[I, Theorem~1.1 and V, Lemma~5.1]{Mil}.
Two transporters differ by an element of the source
decomposition group at each stage, giving an inner
automorphism on $\Delta$ and hence the same identification
on $J_v$. Conjugation has no effect on the global image.

Let $y^{(v)}$ retain only the $v_m$ component at each
stage. Then
\[
                       \rho(y^{(v)})=\alpha_v(\rho_v(y)).
\]
Indeed for every cyclic character $\eta$ of $H$ the stage
characters $\theta_m$ of the reverse comparison satisfy
$\xi_m(y^{(v)}_m)=\theta_m(a_m(y_{m,v_m}))$ by local
compatibility in their finite abelian extensions
\cite[V, Proposition~5.2]{Mil}. Taking limits on the two
sides gives equality after $\eta$. For a subset $T$ of
$V$ the stage primes are pairwise distinct on a large
set, so retaining just $T_m$ gives the product of the
singleton parts there. A local component outside $T$
is then one, while the components in $T$ are unchanged.
This proves the local conditions used above. If the
original idèles have unit components off the designated
set on a large set, the discarded factor belongs to
$P_m$ there, so the same product for $T=V$ gives their
full global image.

\paragraph{Full local images and units.}
We prove that $\rho_v$ is onto $J_v$ and that the
image of the sequences of local units is exactly
\[
                  B_v^{\rm in}=b_v(K\cap I(u)).
\]
Here we regard $\rho_v$ as defined on
$\prod_m k_{m,v_m}^{\times}$ by extending each component
by one at all other places. We first bound the number
of generators of $J_v$.

Write $n=[L:K]$. On a large set $[k_m:\mathbf Q]=n$.
For a prime $v_m$ above $p$, write $e$ for the normalized
valuation of $p$ and $f$ for the residue degree. Then
$ef\le n$. Indeed choose integral local elements
$x_1,\dots,x_f$ of $k_m$ lifting a residue basis over
$\mathbf F_p$ and a uniformizer $\pi$ of $k_m$; we claim
the $ef$ elements $x_j\pi^i$, $0\le i<e$, are linearly
independent over $\mathbf Q$. Fix $i$. For rational $c_{ij}$,
not all zero, reduction after scaling gives
\[
  \operatorname{ord}\Bigl(\sum_j c_{ij}x_j\pi^i\Bigr)
  =i+e\min_j v_p(c_{ij}).
\]
The different blocks thus
have distinct valuations modulo $e$ and cannot cancel.

A homomorphism from the local multiplicative group to
$\mathbf F_p$ is determined by its value at a uniformizer
and its restriction to units. Away from $p$ the latter
characters have dimension at most one by the principal
unit and residue field calculation above. Above $p$ they
factor through the units modulo $\mathfrak p^{2e+1}$
by the same Newton estimate. The order of that group is
$(p^f-1)p^{2ef}$, by successive reduction, since each
positive step has additive quotient the residue field.
Thus the dimension contributed by units is at most
$2ef$: independent linear characters give a surjection
onto the corresponding product of copies of $\mathbf F_p$,
as a proper subspace would satisfy a nonzero linear
relation.

A finite independent list of $r$ continuous characters
of $J_v$ into $\mathbf F_p$ likewise gives a surjection
onto $\mathbf F_p^r$. The preceding coordinate transport
for this single finite quotient and local reciprocity
give surjections $k_{m,v_m}^{\times}\to\mathbf F_p^r$
on a large set. Hence $r\le 1+2n$. The evaluation
argument for $H$ now gives topological finite generation
of $J_v$. In particular the quotients
$Q_a=J_v/J_v^{p^a}$ are finite and separate points.

We check the inertia assertion first at finite precision.
The images of sequences from $\prod_m(K_m\cap I_{u_m})$
are dense in $K\cap I(u)$ by openness of $K$,
exactly as for the decomposition groups. Consequently
under the finite coordinate identifications for $Q_a$
the image of stage inertia equals the projection of
$B_v^{\rm in}$ on a large set. Indeed, choose representatives
of all elements in the latter finite image from that
dense set. If there were extra elements on a large
set, choose a violating sequence of inertia elements.
Its limit would contradict the comparison for $Q_a$.

For precision, absolute inertia maps onto inertia in
the finite local quotients used here. In a tower of
finite Galois local extensions, lift an inertia element
of the smaller Galois group to the larger one. Its
residue action fixes the smaller residue field, so one
can correct it by an element over the smaller field
with inverse residue action, by
\cite[Theorem~7.58(a)]{MilANT} applied to the upper
extension. All residue fields are finite and hence
perfect. This applies also to the completed Galois
extensions in the decomposition groups by
\cite[Proposition~8.10]{MilANT}. Passing to absolute
inertia follows by compactness, imposing the specified
finite image and trivial residue action at each finite
level. The local unit calculation at the individual
number field therefore shows that the maps
\[
           \chi_{a,m}: k_{m,v_m}^{\times}\longrightarrow Q_a
\]
obtained by coordinate transport and local reciprocity
are onto and take units onto the projection of
$B_v^{\rm in}$ on a large set for each $a$. Thus every
sequence of units has image in $B_v^{\rm in}$, since
this subgroup is compact and the power subgroups form
a neighbourhood basis (every finite quotient has
$p$-power exponent).

Conversely take $z\in J_v$, requiring unit local elements if
$z\in B_v^{\rm in}$. At each fixed precision $a$ there
is a large set on which one can choose a local element
of the required kind realizing $z$ modulo $J_v^{p^a}$
and simultaneously at all smaller positive precisions.
Indeed the maps to lower precisions agree with the
projections as maps on a large set, since a sequence
of counterexamples would violate their comparison
identities for its local symbol. At index $m$ take the
largest such attainable precision at most $m$, using
one as the local element when none is attainable. For each fixed
$a$ this choice realizes the required value at $a$
on a large set. The comparison identities and separation
give $\rho_v(y)=z$. Finally the finitely many choices
for $v\in V$ can be made simultaneously by placing
the chosen components at the distinct stage primes
on their common large set and using identity idèles
elsewhere. Hence the joint local map is onto
$\prod_{v\in V}J_v$, with unit image
$\prod_{v\in V}B_v^{\rm in}$.

\paragraph{Detecting local powers with one auxiliary prime.}
In the same model, for $N=p^a$, $a\ge1$, we have
\[
 \rho_v(y)\in J_v^N
 \quad\Longleftrightarrow\quad
 y_{m,v_m}\in(k_{m,v_m}^{\times})^N
                   \quad\text{on a large set}.
\]
Choosing roots on the large set proves the implication
from right to left. The issue in the converse is that
a character on a local decomposition group need not
extend to a global character. We only need a global
finite quotient through which its restriction to the
decomposition group factors.

Suppose the local power condition fails on a large set.
Write $k=k_m$, $l=k_{m,v_m}$ there. The group
$l^\times/(l^\times)^N$ is finite by the valuation
and unit filtration, since the Newton estimate puts
an open principal unit subgroup in the powers.
Choose a character to $A_N$ nonzero on $y_{m,v_m}$
by finite character separation. Its kernel is open
of finite index, so the local existence theorem
and reciprocity \cite[I, Theorems~1.4 and~1.1]{Mil}
realize it via a cyclic extension $C/l$ of degree
dividing $N$, using geometric reciprocity.

Choose the original admissible coordinate $U_m$
with $U_m\subset K_m$ on a large set, and work on
the intersection with that set. Let $M$ be the
compositum of the fixed field of $U_m$ and
$\mathbf Q(\mu_N)$. It is Galois over $\mathbf Q$,
contains $k$, and has degree bounded independently
of $m$ at this precision. Its family is admissible
by intersection with a constant coordinate. Let $w$
be the restriction of $u_m$ to $M$ and embed the
local fields in a common algebraic closure of $l$.
The compositum $C M_w/M_w$ is cyclic of degree
$d\mid N$ since restriction embeds its Galois group
in $\Gal(C/l)$. It has the form $M_w(\sqrt[d]{b})$
for some $b\in M_w^\times$. Indeed a generator of
the cyclic group acts diagonally over $M_w$ since
$X^d-1$ splits with distinct roots. The eigenvalues
form a group by multiplying and inverting nonzero
eigenvectors in the field. Its exponent is $d$ by
faithfulness, so an eigenvector for a primitive root
has $d$ conjugates and its $d$th power belongs to
$M_w$. This also covers $d=1$.

By density and the Newton estimate choose $b_0\in
M^\times$ with $b_0/b$ a $d$th power in $M_w$.
Factor its fractional ideal as
$(b_0)=w^h\mathfrak a$ with $\mathfrak a$ prime to
$w$. Choose $r>2\operatorname{ord}_w(d)$.
In the ray class of $\mathfrak a$ modulo $w^r$
choose a prime $\mathfrak q$ away from $w$ by
\cite[V, Theorem~2.5]{Mil}. For a fractional ideal
the statement follows as well by using an integral
representative: clear denominators away from $w$
by a multiplier congruent to one modulo $w^r$,
using the Chinese remainder theorem. Thus
$\mathfrak q\mathfrak a^{-1}=(t)$ with
$t\equiv1\bmod w^r$ locally. Then $b_1=b_0t$
has ideal $w^h\mathfrak q$ and the same local
$d$th power class as $b$.

Adjoin to $M$ the $d$th roots of all
$\sigma b_1$ for $\sigma\in\Gal(M/\mathbf Q)$,
calling the resulting field $M'$. It is Galois
over $\mathbf Q$, and over $M$ its group embeds
in a product of $[M:\mathbf Q]$ copies of $\mu_d$
by the ratios on the chosen roots. Its degree is
therefore uniformly bounded and the relative group
is a $p$-group. Outside $p$ and the rational primes
below $w,\mathfrak q$, each radicand is a unit and
the roots have distinct reductions since $d$ is a
unit. Thus inertia fixing $M$ fixes every root.
Only three further rational residue characteristics can be needed.
Finally the same fixed open subgroup having $p$-group
image on $M$ has $p$-group image on $M'$ by the
relative group bound. The subgroups
$U'_m=\Gamma_{M'}$ therefore give an admissible
coordinate, putting $U'_m=\Gamma$ at discarded indices.
This reasoning permits both fixed and varying residue
characteristics, including primes above $p$.

The completion of $M'$ at the chosen prolongation
contains $C$ since it contains $M_w(\sqrt[d]{b_1})$.
Thus the local character above is induced by a
character $\theta_m:\Delta_m\to A_N$ killing
$\Delta_m\cap U'_m$, by restriction from the
completed extension to $C$. In particular it evaluates
on the local Artin lift as the chosen nonzero value.
Take zero characters off the good set. On the dense
sequence image in $\Delta$ the rule
\[
     \lambda(s)\longmapsto
          \lim_{\mathcal V}\theta_m(s_m),
                   \qquad s_m\in\Delta_m ,
\]
depends only on the coordinate modulo $W_{U'}$,
since agreement there means agreement modulo $U'_m$
on a large set. It is a homomorphism and hence defines
one on $\Delta/(\Delta\cap W_{U'})$ because the dense
image surjects onto that finite quotient. Its pullback
factors through $J_v$ and detects $\rho_v(y)$, since
a limit of nonzero values on a large set in a finite
group is nonzero. This contradicts $\rho_v(y)\in J_v^N$
and proves the converse.

Intersecting the large sets for the finitely many
$v\in V$ proves that the joint local symbol is an
$N$th power exactly when the part of the stage idèle
supported on the designated places is an $N$th power
on a large set: choose the local roots independently
and put one at the other places.

\paragraph{Uniqueness of global reciprocity.}
For each limit prime outside $V$ choose one representing
sequence of stage primes and an idèle uniformizer there
at each stage, meaning the idèle equal to one elsewhere.
Call the resulting sequence $z$. Two homomorphisms
$r,r':\prod_m D_m\to A$ agree everywhere if they agree
on the following three kinds of sequences:
\begin{enumerate}
\item principal idèles at every stage,
\item idèles which on a large set of stages are units
at every prime outside the designated set,
\item the chosen $z$ for each limit prime outside $V$.
\end{enumerate}
Here $A$ may be any group. In the second condition the
components at designated primes are unrestricted.
In particular the second kind includes sequences equal to
one on a large set, so agreement on a uniformizer sequence
is unchanged if the chosen sequence is modified off a
large set or the uniformizers are changed by units.

First consider the argument for abelian pro-$p$ targets.
Given $x$, the simultaneous Frobenius construction and
the orbit comparison give a uniformizer sequence $z$ with
$\rho(z)=\rho(x)$. Indeed changing the representative
only introduces units away from the designated places
on a large set, which $\rho$ kills. For each $N=p^a$
the global power criterion applied to $x/z$ gives
\[
                     x/z=y^N\,b\,u
\]
with $b$ principal at every stage and $u$ a sequence
of the second kind. To obtain literal equality, choose
the roots and principal factors on the large set
given by the criterion, extend them by one elsewhere,
and define $u$ by division. Hence
$r(x)/r'(x)=(r(y)/r'(y))^N$. Since every finite
continuous quotient of $A$ has $p$-power exponent,
this forces equality. No continuity of $r,r'$ is used.

There is also a direct proof giving the stated
generality. At stage $m$ form the fractional ideal
$\mathfrak a_m$ of $x_m$ by taking all its finite
valuations. By \cite[V, Theorem~2.5]{Mil} with trivial
modulus, choose a prime $\mathfrak q_m$ in its ordinary
ideal class outside the designated set. One may also
avoid any given finite list at that stage. Write
$\mathfrak a_m=(b_m)\mathfrak q_m$. The primes
$\mathfrak q_m$ define a limit prime outside $V$.
For its chosen sequence $z$ the supporting prime of $z_m$
is $\mathfrak q_m$ on a large set. Thus
$x=bzu$, where $b$ is the sequence of principal
idèles of $b_m$ and $u$ is a unit at every finite
place on a large set, by equality of the valuations.
Agreement on the three factors proves the assertion.
In fact one may use only uniformizer sequences whose residue characteristic is
not constant modulo the ultrafilter, by excluding the
primes above all rational primes at most $m$ at stage
$m$. The use of a single prime in each ideal class
avoids any inference from agreement on individual
factors of products of unbounded length.

In particular $\rho$ is characterized by triviality
on principal sequences, the product of local images
on the second kind, and the class of the sequence
of geometric Frobenius lifts on the third kind.
For the last assertion the local formula for each
stage character unramified at the chosen prime gives
the required equality after every finite cyclic character
of $H$, just as in the simultaneous realization argument.
Thus no further choice of a global map enters the
finite class comparisons. These conclusions concern
the reciprocity data in the bounded quotient model.
They do not establish the analytic support condition
used in the weight criterion.

\subsection{What the weight criterion would prove}

With the full collections of Artin
points there is a converse concerning
the support on $B$. We prove it to
distinguish the content of this criterion
from the automorphy of the single
representation under consideration.

\begin{prop}\label{vrank09}
Use the notation of
Theorem~\ref{onlyweight09}, now taking
all Artin points in the definition of
$\mathfrak h_{m,P}$. The following
statements are equivalent.
\begin{enumerate}
\item The support assertion
\eqref{seedprop9} holds on $B$.
\item Condition \eqref{heq09} holds
with the quantifiers of
Theorem~\ref{onlyweight09}.
\item For some degree in the indicated
interval and some $h\in B$ nonzero in
$B^0$, a single cycle and functional
satisfy \eqref{coeff9} on
$Y\otimes_U B[1/(p h)]$, with all the
prescribed signed values at once.
\end{enumerate}
\end{prop}
\begin{proof}
The implication from 2 to 1 was proved
in Theorem~\ref{onlyweight09}. For the
implication from 3 to 2 take every $x$
as in Lemma~\ref{wgsep09} with $x(h)\ne0$.
These points are dense in $B^0$: if $a\in B^0$
vanishes there, then $ha$ vanishes on the original
dense set, so $ha=0$ and $a=0$ in this domain.
All the weight jets there extend to the
indicated localization. Thus scalar
extension supplies an actual matrix
coefficient over each target ring, which
gives \eqref{heq09}.

Suppose 1 holds. Put $K'=\operatorname{Frac}B$.
In some degree $j$ in the interval there
is a nonzero common eigenclass over $K'$
with the specified values. Otherwise apply
Proposition~\ref{spreadprop9} to $Y\otimes_U B$
at $B\hookrightarrow K'$ in each degree of
Theorem~\ref{critbetti9}, using commutation as in
\S\ref{closedsec9}. The product of the resulting
operator polynomials has nonzero prescribed
value in $B$. At every point $b$, however,
Proposition~\ref{utest9} applied to the reductions
of $B$, Lemma~\ref{algfree9} and the root calculation
in Corollary~\ref{seedjets9} identify occurrence
in \eqref{seedprop9} with a nonzero common
eigenclass on the specialization at $b$. The
factor for its degree kills that class, so the
product evaluates to zero at $b$, contradicting
Lemma~\ref{mark9}.

Set $\mathfrak q=\ker(B\to B^0)$ and
$R=B_{\mathfrak q}$. This ring is a
discrete valuation ring with uniformizer
$W$. Indeed in the localization at
$\ker b_0$ the ideal defining $B^0$
is exactly $(W)$ by injectivity of
the quotient into its completion.
Localizing further at $\mathfrak q$
makes $W$ a generator of the maximal
ideal. It is nonzero, and each nonzero
element is a power of $W$ times a unit
by Krull intersection. In particular
any two nonzero elements are comparable
for divisibility.

Use the two finite free modules $F,F'$
and the maps $s,t_0,d$ of the proof of
Proposition~\ref{spreadprop9}, chosen over $U$
and extended to $R$. By Theorem~\ref{critbetti9},
$c=c_0c_1$ is a power of $p$, hence a unit in $R$.
For clarity $D_j$ still denotes the
differential. We have
\[
      D_j t_0=t'd,\qquad
      d s y=0,\quad
      t_0 s y\equiv c y\bmod\operatorname{im}D_{j-1}
                                 \quad(D_j y=0).
\]
The first equality holds on all of $F$.
Over $K'$ put
\[
       I=s(\ker D_j)\subset F_{K'},\qquad
       J=s(\operatorname{im}D_{j-1})\subset I.
\]
The induced map from cohomology to
$I/J$ is an isomorphism. Surjectivity
is the definition and injectivity
follows by applying $t_0$ to a difference
of images of cycles. Let $L_1$ be the
inverse image in $I$ of the line of
the chosen class in $I/J$, so $L_1/J$
has dimension one.

Choose $u\in F\cap L_1$ and
$\lambda\in\operatorname{Hom}_R(F,R)$
such that $\lambda(u)=1$ and $\lambda$
annihilates $J$ over $K'$. To see this,
$F\cap J$ is saturated since $J$ is
a $K'$-space, so is a direct summand
by elementary divisors. In a complementary
free summand take the line corresponding
to $L_1/J$ and scale a nonzero vector
on it to have integral coordinates
and a unit coordinate. Projection to
that coordinate followed by division by
the unit gives $\lambda$.

Now $du=0$ already over $R$ since $F'$
is free and the identity holds over $K'$.
Thus
\[
                     v=c^{-1}t_0 u,\qquad
                     \ell=\lambda s
\]
give a cycle and a functional over $R$.
Over $K'$ write $u=sy$ with $D_jy=0$.
Then \eqref{ret9} gives
$v-y\in\operatorname{im}D_{j-1}$,
so $sv-u\in J$. Thus the class of $v$
corresponds to the image of $u$ in $I/J$. In particular it is
a simultaneous eigenclass, $\ell$ kills
boundaries and $\ell(v)=1$. It follows
that \eqref{coeff9} holds over $K'$, so
it holds over $R$ as the equalities
on the functional take values in $R$.

Finally both $u$ and $\lambda$ have
only finitely many coordinates. They
are defined over $B[1/(p h)]$ for one
$h\notin\mathfrak q$, on clearing their
denominators. The equality $du=0$ holds
there by freeness, so $v$ is still a
cycle. Every scalar equality on the
functional persists by injectivity into
$K'$. No further denominators are needed,
even for infinitely many prescribed operators
and words. This proves 3.
\end{proof}

Thus a proof of \eqref{heq09} with
these collections would prove the full
support assertion on the constructed
domain. Its convenience lies in the
one-dimensional Artin rings and the
possibility of changing the dense
ordinary set at every order. The
equivalence gives no implication from
occurrence at $W=0$ alone.

\section{The obstruction to lifting an individual vector}\label{obp09}

We make explicit the period hypothesis in
Theorem~\ref{compare09}. In this section
use $T$ for the jet parameter and $t$
for the crystalline period. We work at
a fixed $\mathcal O_D$-valued ordinary
point with the marks held constant along
the jet. Write $V$ for one ordinary
representation as in \S\ref{unique9}.
Only the individual vector calculation is
needed here.

Let $S_m=D[T]/T^m$ with $m\ge2$, and let
$U_m$ be a continuous representation over
$S_m$ reducing to $V$. Set $U_{m-1}$ equal
to its reduction modulo $T^{m-1}$.
Suppose $U_{m-1}$ has a primitive vector
$Y_i$ with character $d_i$, $i<l$.
Choose any lift $\widetilde Y_i$ of
the entries in $S_m\otimes B_e$ and define
\begin{equation}\label{rerr09}
      b(g)=[T^{m-1}]
             \left(d_i(g)g\widetilde Y_i\, U_m(g)^{-1}
                                 -\widetilde Y_i\right).
\end{equation}
Let $Y$ be the upper unitriangular
matrix with rows $y_0,\ldots,y_{l-1}$
of \eqref{extrows9} followed by $e_l^t$.
Define
\[
              b_j(g)=(b(g)Y^{-1})_j,\qquad
              r_j=d_i/d_j,\qquad a_j=H_i-H_j .
\]
Then $b_j$ is a one-cocycle for the
action $u\mapsto r_j(g)g u$ on
$D\otimes B_e$.
Indeed the expression in parentheses
is a coboundary with values in the
top power of $T$. There the action
is given by $V$ and $d_i$, and
\[
                \operatorname{diag}(d_j(g))gY=Y V(g)
\]
gives the claimed scalar actions.
Changing the lift adds a coboundary
to each $b_j$. Thus the vector lifts if
and only if every $b_j$ is a coboundary.
It is equivalent to ask merely for a
primitive vector on $U_m$, since any two
primitive vectors modulo $T^{m-1}$ are
unit multiples by the alignment
argument in Corollary~\ref{socle9}.

Every $b_j$ lies in $D\otimes X_M$
for some common finite $M\ge k$ and
is continuous there. In fact each
expression is a finite sum of products
of entries of the fixed period matrices,
their Galois translates and continuous
scalar functions. The multiplication
$X_a\times X_b\to X_{a+b}$ is continuous
by the description with $B_{\rm cris}^+$
in \eqref{xper9} and its Banach norm.
Only finitely many factors occur, since
$Y^{-1}$ is a polynomial in $Y-1$.

Use the notation
\[
         Q_M=t^{-M}O/O,\qquad
          \partial_{r}u(g)=r(g)g u-u .
\]
Each of the following conditions uses the
cocycle $b_j$ of \eqref{rerr09} in one
fixed coordinate.

\begin{prop}\label{obkill09}
The necessary and sufficient conditions
for a primitive vector are as follows.
\begin{enumerate}
\item For $j\le i$ the principal part
of $b_j$ is $\partial_{r_j}\bar z$
for a unique $\bar z$ in $D\otimes Q_M$.
Lift $\bar z$ to $z$ in $D\otimes X_M$
and test that the $D$-valued cocycle
$b_j-\partial_{r_j}z$ is a coboundary
over $D$ for $r_j$.
\item For $j>i$ remove the principal
parts of $b_j$ in orders $-M$ through
$-a_j-1$ by subtracting coboundaries.
On grade $-a_j$, after removing the
unramified unit twist, test vanishing of
its class in
\[
                 H^1(G_K,\mathbf C_p)\otimes D .
\]
There is one scalar to test at each
embedding of $K$. There are no further
conditions in this case.
\end{enumerate}
In the first case the scalar cocycle
condition uses just finitely many group
elements. The criterion is independent
of the auxiliary pole bound $M$.
\end{prop}
\begin{proof}
On each graded piece of the principal
parts of order $n<0$ the twisted action
is the one for
$\mathbf C_p(n+a_j)$ with coefficients,
after using the unit period of the
unramified quotient as a basis.
By \cite[Theorem~2.2.7, p.~15]{BCperiods},
both $H^0$ and continuous $H^1$ vanish
for $n+a_j\ne0$. For $n+a_j=0$ the
first cohomology is a line over $K$
before extending coefficients, hence
one scalar per embedding since
$K\otimes_{\Q_p}D$ splits. All cocycles
in these grades are continuous by the
principal part topology of \eqref{xper9}.

At a grade where the first cohomology
vanishes one can choose a primitive in
that grade, lift it first into $D\otimes Q_M$
in the same or higher orders and then into
$D\otimes X_M$ by \eqref{xper9}. Subtract
its coboundary. This kills the specified
grade without changing the lower orders.
The same is true if the first cohomology
class under consideration is zero. In particular
for $j\le i$ there is a primitive for
the entire principal part. It is unique
since an invariant nonzero principal
part would have invariant leading grade.

For $j>i$ this procedure works up to
grade $-a_j$. Its class there is independent
of choices. Indeed two choices for the
preceding corrections differ by an
element invariant modulo order $-a_j$,
whose components in all preceding grades
are therefore zero by the same leading
grade argument. Their effect at order
$-a_j$ differs by a coboundary. If
$b_j$ has a primitive in $D\otimes B_e$,
it cannot have a pole of order larger
than $M$ there, since a more negative
leading grade would have to be invariant
and $M\ge k\ge a_j$. This reasoning
applies to $j\le i$ as well. Thus the
condition at grade $-a_j$ is necessary, and
if it holds all higher negative grades
can be removed as before.

After killing the principal parts the
remaining cocycle $c$ is $D$-valued by
\eqref{xper9}, and continuous by its
strict exactness. When $j\le i$ a
primitive in $D\otimes B_e$ for this
cocycle must itself have invariant
principal part, hence must belong to
$D$. This proves the first criterion
and independence of the lift of $\bar z$.
For $j<i$ a scalar primitive must be
$c(s)/(r_j(s)-1)$ at the inertia element
of \S\ref{formco9}. Test this candidate
on a finite set of generators of the
maximal pro-$p$ quotient of $G_K$.
For $j=i$ simply test that $c$ vanishes
on those generators. This suffices
because the representation with diagonal
$r_j,1$ and upper entry $c$ has pro-$p$
image. After scaling $c$ to be integral
its reduction is upper unipotent, as
$r_j$ reduces to one.

For $j>i$ the same two-dimensional
representation is crystalline by the
argument of Lemma~\ref{upbd9}, since
$a_j\ge2$. The quotient period one
lifts to an invariant period in
$D\otimes B_e$ by the distinct-root
argument of Proposition~\ref{slice9},
as $r_j$ has no Frobenius root one.
Writing the lift as $(z',1)^t$ gives
$c=-\partial_{r_j}z'$. Thus there is
no scalar obstruction left in this
case. Since the conditions have been shown
equivalent to lifting in $B_e$, they
give the same answer for every allowed
$M$.
\end{proof}

\subsection{A different deformation with the same determinant}

Here is an obstruction already at
length two. In the notation of
Theorem~\ref{compare09}, take the ordinary
universal tuple $V'$ over the ring
there denoted by $T$, with all its
ordinary parameters free. Adjoin a
variable $u$, put $W=\varpi u$ and use
the following representation in each
copy, keeping the marks of $V'$.
\[
                   U=\exp\left(\frac{W}{N}
                                \log\chi\right)V' .
\]
Use the quotient by $u^m$ at step $m$.
Here $p\nmid N$ as in the arithmetic
application. The exponential is integral
since $\log\chi$ is in $p\mathcal O_D$,
and its difference from one belongs
to $\varpi u\mathcal O_D[[u]]$.
Thus the divided matrix entries are
defined and these rings are quotients
of $\mathcal R$. For surjectivity,
$u$ is obtained from the weight
variable and multiplication by the
inverse scalar recovers the divided
ordinary entries. Explicitly, if
$\lambda$ is the scalar multiplier,
the divided entry matrix assigned to
$(U-1)/\varpi$ is
$\lambda(V'-1)/\varpi+(\lambda-1)1/\varpi$,
so recovery does not require cancellation
on a ring with torsion. The determinant
is exactly \eqref{localjetdet9}, the
inertia matrix at $s$ is upper triangular
and \eqref{sourceflat09} holds after
localization, since $W$ differs from $u$
by a unit there.

At length two take a jet
\eqref{onearc09} through any of the
ordinary points of the neighbourhood.
For such a jet one can keep all the
chosen upper evaluations of $U$ constant
by prescribing those of $V'$ to be the
original values divided by the scalar
at the corresponding group elements,
by Proposition~\ref{slice9}. Suppose
there were a primitive vector for $d_0$.
Its first coordinate, after scaling,
is $1+T z$ with $z\in D\otimes B_e$.
Since $U$ is upper triangular the
first coordinate of its vector equation
gives
\[
                         g z-z=(\log\chi(g))/N .
\]
This is impossible. The principal
part of $z$ would be invariant, hence
zero by Tate--Sen, so $z$ would be
a scalar by \eqref{xper9}. But $\log\chi$
is nonzero on $G_K$, since otherwise
$\chi\chi^\sigma=\epsilon$ would have
zero logarithm there, contradicting the
infinite cyclotomic inertia image.
This example verifies the need for
the period implication in the local
comparison even with the specified
determinant, weight filtration and
normalization at $s$.

\section{A comparison at the normalized ordinary point}\label{normcomp09}

The local and global criteria above involve
two different kinds of coordinates.
The local equations are checked with
a fixed normalization of the inertia
matrix. The support in
Theorem~\ref{globalbranch09} is needed
on a domain on which no such
normalization is imposed. We compare
the ideals of observable equations
in the two problems. The comparison
will also identify the prime at which
a successive lifting argument for
Hecke equations would suffice.

\subsection{Removal of the local intertwining matrices}

Use the data of
Theorem~\ref{globalbranch09}. Take
$I'=V$ and the copying map onto the
set $I$ of representatives, omitting
unused indices. In the notation of
\S\ref{single09}, let $F$ be the
normalized quotient of $Z$ and $P_0$
the ideal equating marks and selected
upper entries in the indicated copies.
For $m\ge1$ define $S_m$ by the
following construction.
\begin{enumerate}
\item Use \eqref{presg9} over
$(F/(W^m))\widehat\otimes_{\mathcal O_D}L^o$.
Take the local tuple by copying the
representatives exactly and applying
inverse transpose on the negative side.
\item Take the completion in characteristic
zero of the resulting solution ring at
$Q_0$. This is $S_m$.
\end{enumerate}
Similarly, given any candidate quotients
$E_m$ as in \S\ref{single09}, form $S'_m$
using $E_m$ in place of $F/(W^m)$ and
assigning each of its copies individually.
Write $\bar S'_m$ for $S'_m/P_0S'_m$.
Take the same generators for
\eqref{presg9} throughout. All the
completions are taken with residue
field $D$. The lower inertia entries
used below refer to the positive
orientation, thus to $U_i(s)$ even if
there are negatively oriented places.

For each finite $P$ there are maps
$d_{m,P}:\mathcal H_P\to S_m$ and
$d'_{m,P}:\mathcal H_P\to S'_m$ given
by the same prescriptions as
\eqref{gdata09}. For these maps use
the unramified marks of the assigned
copies even before imposing $P_0$.
The formulas first give maps on the
integral rings by Lemma~\ref{unichar9}.
In particular we do not need to make
a choice for evaluating arbitrary
integral series with nonzero constant
values in a formal neighbourhood over
a field.

\begin{prop}\label{norms09}
There are isomorphisms
\begin{align}
 S_m&\simeq
  \widehat B_{b_0}/\big(W^m,(U_i(s))_{ab}:
                       i\in I,\ a>b\big),\label{normquot09}\\
 \widehat B_{b_0}/(W^m)&\simeq
                 S_m[[L_{i,ab}:i\in I,\ a>b]] .\label{normsplit09}
\end{align}
Under the second isomorphism $d_P$
followed by reduction corresponds to
$d_{m,P}$ followed by inclusion of the
constant series. The isomorphisms can
be taken compatible with decreasing $m$.

Under the hypotheses of
Theorem~\ref{compare09}, the identification
of the assigned tuples induces
\begin{equation}\label{normident09}
                     \bar S'_m\simeq S_m
\end{equation}
identifying the two data maps after
passage to this quotient.
\end{prop}

\begin{proof}
Imposing the normalized equations
and $W^m$ on the base of
\eqref{presg9} imposes the same
relations on the solution ring. This
follows either from its universal
property or from the generator
presentation. The quotient description
for the completed tensor products follows
also by writing their two sets of
variables jointly and imposing the
relations of both factors. At $Q_0$
the passage to $B$ did not change the
local ring by the proof of
Theorem~\ref{globalbranch09}. Exactness
of completion now proves
\eqref{normquot09}.

For \eqref{normsplit09} it suffices to
describe the maps to any local Artin
$D$-algebra $R$ with residue $D$ and
maximal ideal $\mathfrak n$, with the
given residue at $Q_0$. Indeed applying
inverse natural transformations to the
quotients by successive powers of the
maximal ideals gives inverse isomorphisms
of the completed rings.

A map on the left gives the local
representations of Theorem~\ref{chart9}
on the representatives, ordinary data
at the other places, a global
representation, intertwining matrices and polynomials.
Conversely such data satisfying the
equations and reducing to $Q_0$ give
a unique map. In this assertion the
local data at the other places are
taken on $L^o$. For the global data,
translate the variables of
\eqref{presg9} by their values at $Q_0$
and substitute nilpotent increments.
The continuity argument of
Lemma~\ref{ordfactor09} applies to all
these variables. A continuous global
representation with the prescribed
reduction has pro-$p$ image by the
same argument, so its values on the
chosen generators suffice. Thus the
relations on the profinite group and
the formal presentation give the same
condition. The maps for $S_m$ have the
additional upper triangularity at $s$.

Normalize each $U_i$ by the unique
lower unitriangular $L_i$ of
Corollary~\ref{normal9}. Keep the
strictly lower entries of $L_i$ as
additional elements of $\mathfrak n$.
At each $v\in V$ put $h_v=L_{\pi(v)}$
on the positive side and
$h_v=L_{\pi(v)}^{-t}$ on the negative
side. The actual local changes are
\[
                 c_v\longmapsto h_v^{-1}c_v h_v,\qquad
                 j_v\longmapsto j_v h_v .
\]
They preserve \eqref{frcond9} exactly.
The operation leaves the other places,
the global matrices, the polynomials,
the marks and $W$ unchanged. The result
therefore gives a map out of $S_m$,
together with arbitrary values for
the variables in \eqref{normsplit09}.
Conversely undo these changes for any
given $L_i$. This is permissible by
the conjugation argument of
Corollary~\ref{normal9}, and the
normalizing matrix of the result
is precisely $L_i$ by uniqueness.
These are inverse natural operations
preserving all the specified data
on $\mathcal H_P$. They commute with
reduction and give the assertions
about \eqref{normsplit09}.

Finally \eqref{localeq09} identifies
the completed local quotients of
$\mathcal R$ at $v$ and hence their
maps to every such $R$. The entire
matrices in copies then coincide,
although $P_0$ itself only required
some of the entries to coincide.
The ordinary factor at the other
places and the global equations with
the assigned local tuple are identical
in the two cases. This proves
\eqref{normident09} and the compatibility
of the maps.
\end{proof}

\subsection{The ideal at the generic ordinary point}

Set
\begin{equation}\label{gker09}
   K_{m,P}=\ker d_{m,P},\qquad
   \mathfrak q_P=K_{1,P}.
\end{equation}
In particular $\mathfrak q_P$ is
the kernel of the map
$\mathcal H_P\to B^0$, by
\eqref{normsplit09}. It can be smaller
than the kernel of evaluation at $Q_0$.
It contains $W$ and avoids $p$.

\begin{lem}\label{primary09}
The ideals $K_{m,P}$ are
$\mathfrak q_P$-primary and satisfy
\[
 \mathfrak q_P^m\subset K_{m,P},\qquad
 K_{m+1,P}\subset K_{m,P},\qquad
             (K_{m+1,P}:W)=K_{m,P}.
\]
Their intersection over any unbounded
set of $m$ equals $\ker d_P$. For any
ideal $J\subset\mathcal H_P$ one has
$J\subset K_{m,P}$ if and only if the
inclusion holds after localization at
$\mathfrak q_P$.
\end{lem}
\begin{proof}
By \eqref{normsplit09} the same kernel
is obtained by mapping to
$D[[X_1,\ldots,X_c]][W]/W^m$ using
the coordinates of
Theorem~\ref{globalbranch09}.
An element nonzero modulo $W$
acts injectively there, by taking
the lowest nonzero coefficient of
the multiplicand and using that
$D[[X_1,\ldots,X_c]]$ is a domain.
All elements zero modulo $W$ are
nilpotent of exponent at most $m$.
This proves primariness and the
localization assertion. Taking products
and shifting coefficients gives the
displayed relations. Finally $B$
injects into its completion at $b_0$,
since it is a domain and the local
ring injects by Krull intersection.
A power series divisible by unbounded
powers of $W$ is zero.
\end{proof}

\begin{thm}\label{enoughnorm09}
With the data of
Theorem~\ref{globalbranch09}, a sufficient
condition for the required match is
\begin{equation}\label{incnorm09}
                     \mathfrak h_{m,P}\subset K_{m,P}
\end{equation}
for each finite $P$ and an unbounded
set of $m$ which may depend on $P$.
It suffices to use a cofinal collection
of finite sets $P$, meaning that every
finite set of indices under consideration is
contained in a member. With the full
collections of Artin points, support
\eqref{seedprop9} on $B$ implies
\eqref{incnorm09} for all $m,P$.

In particular, given the hypotheses
of Theorem~\ref{compare09}, one can
test the sufficient inclusion by
mapping to $\bar S'_m$ instead. It
would be enough to prove vanishing
of $\mathfrak h_{m,P}$ before imposing
$P_0$, on $S'_m$.
\end{thm}
\begin{proof}
If support fails, take the polynomial
of the proof of
Theorem~\ref{onlyweight09} with nonzero
value at the offending point, enlarging
$P$ to an allowed set containing all
its indices. The polynomial belongs
to every $\mathfrak h_{m,P}$, even with
the allowed subcollections, since the
matrix coefficient identity holds for
the words in this smaller list as well.
Lemma~\ref{primary09} forces its value
in $B$ to be zero, a contradiction.

Conversely Proposition~\ref{vrank09}
supplies the matrix coefficient on
$B[1/(p h)]$ for some $h$ nonzero on
$B^0$. Localize $B$ at
$\ker(B\to B^0)$ and reduce modulo
$W^m$. This is a local Artin algebra
in characteristic zero by the discrete
valuation ring calculation in that
proof. It admits the given matrix
coefficient by scalar extension. Thus
for $r\in\mathfrak h_{m,P}$ we have
$h' d_P(r)\in W^m B$ with $h'\in B$
nonzero in $B^0$. In the completed
ring modulo $W^m$ this multiplier
acts injectively by the same argument
as in Lemma~\ref{primary09}. Hence
$r\in K_{m,P}$.

The ring used here has residue
$\operatorname{Frac}(B^0)$. One can
instead prove the converse even using
only finite dimensional Artin points
over $D$. If $d_P(r)$ has order $a<m$
in $W$ at $b_0$, apply the last
paragraphs of Lemma~\ref{wgsep09}
at this very length $m$, choosing $x$
also avoiding $h$. The resulting jet
detects $d_P(r)$ and admits the actual
matrix coefficient by specialization,
which contradicts the definition
of the ideal $\mathfrak h_{m,P}$.

The last assertions follow from
\eqref{normident09}.
\end{proof}

\section{Finite generation for the ordinary data}\label{finiteobs09}

For a comparison at successive orders we will use a larger algebra of
observables, permitting series in any finite number of operators at a
time. We first prove that its image on the ordinary domain is Noetherian.
This matters when passing from an infinitesimal identity for traces to
a continuous infinitesimal deformation. The argument works also for $N>p$.

\subsection{Obtaining all trace variables}

Take the full set of place indices off the level in \S\ref{closedsec9}.
For each $g\in\Gamma_Q$ there is such an index $\nu(g)$ for which
$\Phi_{\nu(g)}$ is conjugate to $g$. Indeed list the maps of $\Gamma_Q$
to finite $p$-groups as in the proof of Lemma~\ref{fresh9}. At each index
use the longest realizable initial segment up to the index, with values
given by $g$. By the finite simultaneous image assertion of
Lemma~\ref{fintest9} the lengths tend to infinity along the ultrafilter.
Apply finite Chebotarev \cite[Theorem~8.31]{MilANT} over $E$ at this index
to the quotient given by this finite list. Choose a prime off the level and
over a rational prime larger than the index, using the inverse class
for the arithmetic convention. Choose the geometric Frobenius to give the
prescribed element within the class. This gives the required sequence.
Here we impose no complete splitting requirement and no condition on
the cyclotomic character of $g$.

For $1\le i\le N$ put $b_i=(-1)^i\binom Ni$. For the coefficient
ring $U$ of Lemma~\ref{unichar9} set
\[
 \mathcal T=\bigcup_P U[[T_{\nu,i}-b_i:(\nu,i)\in P]]
\]
using inclusions for finite $P$. This is local, since a series with unit
constant coefficient over $U$ can be inverted within the same finite
list. In particular it contains each $\mathcal H_P$. By integral
evaluation we have a map
\[
             d:\mathcal T\longrightarrow B
\]
extending \eqref{gdata09}, since the matrices reduce to one. Write $d_0$
for reduction to $B^0$, $J=\ker d_0$, and $A=d_0(\mathcal T)$.
The symbol $T(g)=-T_{\nu(g),1}$ uses any one of the choices just made.
Its image under $d$ is the trace at $g$. There is at this stage no
identification of the different choices as elements of $\mathcal T$.

\subsection{A word bound}

We prove the two matrix facts needed for the image calculation. The first
uses word reduction as in Shirshov's height theorem. In the second we
prove the determinant expansion over primitive cycles of Amitsur's formula.

\begin{lem}\label{lexred09}
For a finite alphabet and an integer $N\ge2$ there is a bound $h$ with
the following property. Given square matrices $M_1,\ldots,M_r$ of size $N$
over any commutative ring, indexed by the alphabet, let $M_u$ denote a
product specified by a word $u$. Every such product is a linear combination
of products of length at most $h$, including the identity, with coefficients
in the subring generated by the coefficients of $\det(1-XM_u)$ for $|u|\le h$.
\end{lem}
\begin{proof}
Order the alphabet and put $a=N^2+1$. Call a word reducible if it
has the form $u_0v^Nu_1$ with $v$ nonempty, or the form
\[
  u_0w_1u_1w_2\cdots u_{a-1}w_au_a,\qquad |w_1|=\cdots=|w_a|=k\ge1,
  \qquad w_1>w_2>\cdots>w_a
\]
in lexicographic order.

There is a bound $h$ on the lengths of irreducible words. Otherwise, starting
with the empty prefix, repeatedly choose a next letter leaving arbitrarily
long irreducible extensions. The resulting infinite word contains neither
forbidden configuration. For any $k$ there are fewer than $a$ different
length $k$ words recurring infinitely often, since otherwise one can choose
occurrences disjointly in decreasing order. The numbers of recurrent words
at successive lengths are nondecreasing since taking a prefix is surjective
on them. Thus for some $k$ the recurrent words of length $k$ each have
exactly one recurrent right extension. Beyond a finite prefix every word
of lengths $k,k+1$ appearing is recurrent. Each successive length-$k$
factor there determines the next one, so eventual periodicity follows by
finiteness. This would give an $N$th power.

Use induction on length and, at a fixed length, on lexicographic order.
For a word longer than $h$, consider its prefix of length $h+1$. If there
is an $N$th power there, its base has length at most $h$ (increase $h$ to
at least one). The Cayley--Hamilton identity replaces this power by
shorter expressions with the permitted coefficients. Otherwise use the
second configuration there. Divide the segment from the beginning of
the first selected subword to the end of the last into $a$ consecutive
pieces, starting each piece at the corresponding selected subword.
The alternating sum of the products of their matrices in all orders is
zero. Indeed it is an alternating multilinear expression in $a$ elements
of a free module of rank $N^2$, as one sees by expanding in matrix units.
The original order is the unique largest lexicographically, because at
the first changed piece the initial $k$ letters strictly decrease. Keeping
the parts outside this segment fixed, the identity expresses the product in
terms of strictly smaller words of the same length. This completes the induction.
\end{proof}

\begin{lem}\label{wordcoef09}
In Lemma~\ref{lexred09}, the coefficients of $\det(1-XM_w)$ for all
words $w$ lie in the ring generated by the corresponding coefficients
for lengths at most $Nh$.
\end{lem}
\begin{proof}
For any finite list of matrices $B_i$ and scalars $z_i$, let $B_u,z_u$
denote the products associated to a word in this new list. Then
\begin{equation}\label{amits09}
       \det\Big(1-X\sum_i z_iB_i\Big)=
       \prod_{[u]}\det(1-X^{|u|}z_uB_u),
\end{equation}
where the product ranges over cyclic classes of nonempty words that
are not proper powers. Rotating a word preserves its determinant
polynomial by $\det(1-AB)=\det(1-BA)$, obtained by eliminating either
off-diagonal block in the matrix with diagonal blocks $1$ and off-diagonal
blocks $A,B$. Each degree uses only finitely many factors.

It suffices to prove the identity for independent indeterminates over
$\Q$ since each coefficient on each side is an integral polynomial.
In that case take the negative formal logarithm. For a matrix $C$ it sends
$\det(1-XC)$ to $\sum_{r\ge1}X^r\tr(C^r)/r$ by triangularizing over
an algebraic closure of the fraction field. Expand the traces on the
left as sums over all words. The rotations of the $j$th power of a
primitive word of length $e$ give $e$ distinct words, all contributing
the same trace by cyclicity. Indeed the stabilizer under rotation
is the subgroup of shifts by multiples of the least period $e$.
Every cyclic word arises uniquely in this way by taking its least
period. Thus their combined factor is $e/(ej)=1/j$, precisely that
of the factor on the right. This proves \eqref{amits09}.
Now express $M_w$ by Lemma~\ref{lexred09} and apply \eqref{amits09}
to that expression. In degrees at most $N$ every contributing matrix
is a product of at most $N$ of the shorter matrices, proving the claim.
\end{proof}

\begin{prop}\label{finobs09}
The image of $d$ is already the image of the series ring for a finite
$P$. The same holds for $d_0$. In particular $A$ is a complete Noetherian
local domain, with the topology induced from $B^0$.
\end{prop}
\begin{proof}
Take the matrices of the finitely many topological generators of
$\Gamma_Q$ and their inverses in the global representation over $B$.
For each word of length at most $Nh$ include all signed variables at
one index representing its conjugacy class, available by the first
paragraph of this section. The image for these finitely many variables
is compact in $B$, as the source is a quotient of a finite variable
power series ring over the coefficient integers. It contains the
coefficients for every word by Lemma~\ref{wordcoef09}. By continuity
it therefore contains the characteristic coefficients of every group
element. Since it contains the image of $U$ and is closed, evaluating
any further series in finitely many variables leaves the image unchanged.
The argument passes to $B^0$. Compactness and the Hausdorff property
identify the quotient topology with the induced one, and the quotient
topology is the maximal ideal topology by surjectivity.
\end{proof}

The proof also applies with the global representation over any integral
presentation ring with finite residue field used before completion in
\S\ref{normcomp09}, including nonreduced quotients, provided one retains
the indicated set of trace and characteristic polynomial variables. It
does not imply the analogous assertion for a family of abstract Hecke
eigenvalues without further identities.

\section{Simultaneous span and separability at the starting point}\label{startgen09}

Here we refine the choice in Theorem~\ref{globalbranch09}. We will need
ordinary local matrix algebras and distinct tame Frobenius roots. Full
global matrix span alone makes no assertion about either of these.

\begin{prop}\label{preselect09}
In Theorem~\ref{globalbranch09} one may choose the point and the level
so that at $Q_0$ the local matrices at each place over $p$ span the
entire triangular algebra of the prescribed orientation over $D$, and
at every moving marking the Frobenius matrix has distinct eigenvalues.
The second condition holds even on choosing arbitrary further levels
from a collection of places still having the density property of
\S\ref{fullord9}. All the local diagonal characters at the positive
representatives may be taken to be $\epsilon^{H_j}$.
\end{prop}

\subsection{The adjacent entries}

Fix one positive local representative and write $d_i=\epsilon^{H_i}$.
At every $p$-adic place in this construction the positive local weights
have gaps $\kappa\ge2$. For each pair $i,i+1$ we construct a nonsplit
adjacent extension. As in Lemma~\ref{extpert9} take $z$ with principal
part $t^{-\kappa}$ in $D\otimes X_\kappa$. Then
\[
                 a_i(g)=d_{i+1}(g)z-d_i(g)gz
\]
is a scalar continuous extension cocycle. If it were split there would
be $c\in D$ with $a_i(g)=(d_{i+1}(g)-d_i(g))c$. Thus
$\epsilon^\kappa(g)g(z-c)=z-c$. This is impossible since the crystalline
character $\epsilon^\kappa$ has no Frobenius root one, as in the proof
of Proposition~\ref{slice9}, and $z-c$ has a pole. The same period
calculation applies over each finite local field here, enlarging $D$
to contain its images.

Put these $a_i$ in the adjacent entries. Complete to an upper triangular
representation by the recurrence of Theorem~\ref{trfam9} over $D$. Indeed
the only obstructions are continuous two-cocycles in the characters
$d_i/d_j$, $i<j$. Each is soluble by the argument of
Proposition~\ref{slice9} using \eqref{noeps9}. To obtain the required
congruences, multiply every entry above the diagonal at distance $a$
by $\lambda^a$ for one sufficiently small $\lambda\in D^\times$.
This is a diagonal conjugation and all entries were bounded by
compactness. Finally impose \eqref{allpole9} at the distinguished
places by Lemma~\ref{extpert9}. That changes no adjacent entry, since
$N\ge3$.

Choose an inertia element with distinct diagonal values. Its existence
follows from the infinite cyclotomic inertia image and the distinct
exponents. Diagonalize its upper triangular matrix by upper
unitriangular conjugation. Each adjacent entry is still nonzero on at
least one group element, since otherwise its two-dimensional subquotient
would be split. The span of all the matrices is an algebra, and by
interpolation at the diagonalized matrix contains the diagonal matrix
units. Multiplying a matrix with nonzero adjacent entry by two such
units isolates that entry. Hence the algebra contains all adjacent
units and by products all upper triangular units. Reversing the
conjugation does not change the full triangular algebra. Taking inverse
transpose carries this conclusion to the opposite orientation since
the matrices of inverses also run over the image. This proves the
assertion separately at every place. We do not need the image to span
a product of matrix algebras at places with the same representation.

\subsection{Choosing the additional places}

We give the order of choices since imposing separability only after
the level has been fixed would be problematic. Complete all the real
field changes and the finite congruence construction in the proof of
Theorem~\ref{bothends9}, stopping just before the exact residual arcs.
The map $A$ at the beginning of \S\ref{q0sect9} is already available,
being the first derivative of any one of the finite arcs. The joint
image calculation there and in \eqref{jointder9} gives
$A(\Delta)=\mathfrak{sl}_N(\mathbf F_p)$. On the group $H$ construct
the polarized representation $\rho$ of Theorem~\ref{arithmeticq9}
using only the special cosets in \S\ref{q0sect9} and the local choices
above. Indeed its lifting proof used the two subgroups $M_1,M_2$ and
the direct condition \eqref{septest9}. That proof of existence of $\rho$
did not need an exact residual arc or any other moving place.
Its Frobenii at all these selected markings have distinct eigenvalues.

Write $\pi$ for the uniformizer at this construction, before subsequent
coefficient extensions. We claim that on every nonempty open subset
of $\Delta$ there is a $g$ with $\rho(g)$ of distinct eigenvalues.
First, for each $n\ge2$ and each $X\in\mathfrak{sl}_N(\mathbf F_p)$,
the image $\rho(\Delta)$ contains a matrix
\[
                         1+\pi^n \widetilde X_n,\qquad
                             \widetilde X_n\bmod\pi=X .
\]
For $n=1$ the assertion holds up to adding a scalar to $X$, by the
choice of $x_1$ in Theorem~\ref{arithmeticq9}. Commuting two elements
of depths $1$ and $n-1$ gives at depth $n$ the bracket of the leading
matrices. This follows by multiplying out the commutator modulo
$\pi^{n+1}$, and scalars disappear. These brackets span the trace-zero
space since $[E_{ij},E_{ji}]=E_{ii}-E_{jj}$ and
$[E_{ik},E_{kj}]=E_{ij}$ with $k$ distinct from $i,j$.
Products and powers give sums and prime field multiples, proving
the assertion by induction.

It suffices to consider a coset of an open subgroup $V\subset\Delta$.
The compact subgroup $\rho(V)$ has finite index in $\rho(\Delta)$,
hence is relatively open. Thus the matrices just constructed belong
to $\rho(V)$ at all sufficiently large depths. For each member of a
basis of $\mathfrak{sl}_N(\mathbf F_p)$ choose a subsequence on which
$\widetilde X_n$ converges to $X^*$, by compactness of the matrix
lattice. The resulting $X^*$ together with $1$ form a basis over
the coefficient field, by reduction and $p\nmid N$.

If a homogeneous polynomial $P$ in matrix entries vanishes on the
image of the coset, its differential at every matrix $M$ of that image
kills $M X^*$ for all these directions. In fact evaluate at
$M(1+\pi^n\widetilde X_n)$, subtract the value at $M$, divide by
$\pi^n$ and pass to the limit. The differential also kills $M$
by homogeneity. As $M$ is invertible, every first partial derivative
therefore vanishes on the same set. Repetition shows that $P$ is
zero, by characteristic zero and nonemptiness. The discriminant of
the characteristic polynomial is homogeneous by scaling the roots,
and is nonzero on a diagonal matrix with distinct entries. This
proves the claim.

Restrict the additional allowed places to those at which $\rho$ has
distinct Frobenius eigenvalues. For any finite list of quotient systems and any
prescribed element of $\Delta$, choose $g$ agreeing in those quotient systems
and having the distinct-root property, by the claim. Include further
finite quotient systems forcing that property by continuity, since nonvanishing
is open and the finite coordinates give the topology on $\Delta$.
Use the density property in \S\ref{fullord9} for the enlarged list
and $g$, excluding all rational primes of the already selected
places at each index. Then $\rho$ is unramified at the new markings,
and all the markings there have the desired property. Indeed the
place splits over the real field, so the relevant Frobenii come from
conjugates over that field, up to changes by inertia. Conjugacy in
$H$ preserves the property and the other coset acts by inverse
transpose up to conjugation. Thus the restricted collection has the
required density.

Take as the final allowed set the union of the special places and
this restricted collection of fresh places.
Now choose the levels for Theorem~\ref{full9}, the exact arcs and
all subsequent enlargements in Theorem~\ref{bothends9} and
Proposition~\ref{charjac09} from this collection, including the first
special places in the level. The indicated incidence and lifting
arguments still apply. The chosen $\rho$ is inflated with zero
polynomials on all the new places. This proves
Proposition~\ref{preselect09}.\hfill$\square$

\section{Trace identities on the Hecke side}\label{trid09}

We give the algebra needed to use an identity of degree $N+1$.
In particular, we will need boundedness across all group elements,
even though each group element may be represented by a different
sequence of places. A finite generation argument deals with this
issue simultaneously for many Artin points.

\subsection{The identities}

Work with $\mathcal T$ and the full set of indices from
\S\ref{finiteobs09}. In addition to $T(g)$ use the following
marks, each with a group element $g_\mu$ and a value $t_\mu$
in $\mathcal T$.
\begin{enumerate}
\item At an off-level index $\nu$ or a moving marking $a$ put
$F=\Phi_\nu$ or $\phi_a$, respectively, and use the polynomial
\[
   Q(Y)=Y^N+\sum_{i=1}^N c_iY^{N-i},\qquad
         c_i=T_{\nu,i}\ \text{or}\ (-1)^i s_{a,i}
\]
in the respective cases. Set $I=1$ at an off-level index and
$I=\tau_a$ at a moving one, and take respectively $\eta=0$ or
$\eta=\eta_a$. For each $u\ge1$ and $e\ge0$ take $g_\mu=F^u I^e$.
Use as $t_\mu$ the trace of multiplication by
$Y^u(1+\eta(Y-1))^e$ on the free module $\mathcal T[Y]/Q(Y)$.
In particular at $u=1,e=0$ this gives $-c_1$.
\item At $v\in V^o$ let $g_\mu=\iota_v(g)$ for $g\in G_{E_v}$ whose
image in the maximal abelian pro-$p$ quotient is nontorsion. Write
$\delta_{v,i}$ for the universal characters of $U$ read on the
local group by the reciprocity convention of
Corollary~\ref{seedjets9}, in the actual orientation at $v$.
These characters factor through the abelian pro-$p$ quotient,
as follows by reduction to all finite quotients. Put
$t_\mu=\sum_i\delta_{v,i}(g)$.
\end{enumerate}

Consider the following relations, which we will require on Artin points of the Hecke
algebra when stated. The first are the equalities
\begin{equation}\label{mrk09}
               t_\mu=t_{\mu'}\quad
  \text{if $g_\mu$ and $g_{\mu'}$ are conjugate in $\Gamma_Q$}.
\end{equation}
In particular $T(hgh^{-1})=T(g)$ for $g,h\in\Gamma_Q$. The second are the degree $N+1$ trace identities
\begin{equation}\label{alttr09}
 \sum_{\sigma\in\mathfrak S_{N+1}}
 \operatorname{sgn}(\sigma)
 \prod_{c=(i_1\cdots i_r)\text{ cycle of }\sigma}
       T(g_{i_1}\cdots g_{i_r})=0
                \qquad (g_i\in\Gamma_Q).
\end{equation}
The products inside $T$ use the displayed cyclic order. Centrality
makes their starting positions immaterial.

Every actual solution of the global equations with the indicated
ordinary tuple at $V^o$ gives these identities. Indeed the trace of
a polynomial in a matrix depends only on its characteristic polynomial,
by triangularization over a field. The companion matrix for $Q$ has
that characteristic polynomial. The equality of the traces for any
matrix over a ring follows by using a matrix of indeterminates first,
since both expressions have integral polynomial coefficients. Apply
\eqref{inceta9} and use triangularity at $V^o$. To verify
\eqref{alttr09}, for matrices $A_i$ expand the cycle products in entries.
For fixed indices $j_1,\ldots,j_{N+1}$ the alternating sum is the
determinant of the matrix with entry $(A_i)_{j_i,j_k}$ at $(i,k)$.
Two indices $j_k$ coincide, so this determinant vanishes.

Over any target ring in which \eqref{mrk09} holds one also has
$T(1)=N$. Use a mark at $\nu(1)$, whose associated group element
is one. All positive powers of the companion matrix have trace $T(1)$
by \eqref{mrk09}. Taking traces of $Q$ on that matrix and then after
multiplication by the matrix gives $c_N(N-T(1))=0$ by subtraction.
Here $c_N$ is a unit since it is one up to sign modulo the maximal
ideal of $\mathcal T$.

\subsection{A matrix algebra from traces}

For clarity we give the Artin case of the Nyssen--Rouquier argument
\cite[Theorem~5.1 and Corollary~5.2, pp.~582--583]{Rouq09}.
Our reduction field here has characteristic zero. Full matrix span
over it ensures the absolute irreducibility used in that result.

\begin{lem}\label{psmat09}
Let $R$ be a commutative local Artin $\Q$-algebra with residue field $k$,
and $G$ a group. A central function $\theta:G\to R$ with $\theta(1)=N$
satisfying \eqref{alttr09} has the following property. Suppose its
reduction is the trace of $r:G\to\GL_N(k)$ with full matrix span.
Then it is the trace of a representation over $R$ lifting $r$.
\end{lem}
\begin{proof}
Extend $\theta$ linearly to $R[G]$. Then
$\theta(xy)=\theta(yx)$, and \eqref{alttr09} holds for linear
combinations by multilinearity. Pass to
\[
    \mathcal M=R[G]/\{x:\theta(xy)=0\text{ for every }y\}.
\]
This is a quotient by a two-sided ideal, with nondegenerate trace
pairing in the sense of zero radical. Reduction followed by $r$
gives a surjection $\mathcal M\to M_N(k)$ since the ordinary trace
pairing on $M_N(k)$ has zero radical and $r$ has full span.

Every $x\in\mathcal M$ satisfies a monic polynomial of degree $N$.
For details define $e_0=1$ and
\[
 j! e_j(x)=\sum_{\sigma\in\mathfrak S_j}\operatorname{sgn}(\sigma)
                           \prod_{c}\theta(x^{|c|}).
\]
Separating the cycle containing the last index gives
$j e_j=\sum_{a=1}^j(-1)^{a-1}e_{j-a}\theta(x^a)$.
Thus the $e_j$ reduce to the elementary symmetric coefficients of
the matrix image, by the Newton identities (or logarithmic
differentiation of the determinant as in \eqref{amits09}).
Apply \eqref{alttr09} to $N$ copies of $x$ and one $y$. A cycle
containing $y$ and $a$ copies of $x$ contributes sign $(-1)^a$,
with $N!/(N-a)!$ ordered choices for those copies. Summing the
remaining cycles and dividing by $(-1)^N N!$ shows
\[
        \theta(P_x(x)y)=0,\qquad
        P_x(Z)=\sum_{j=0}^N(-1)^j e_j(x)Z^{N-j}.
\]
Hence $P_x(x)=0$.

Take $x$ mapping to a diagonal matrix with distinct entries, possible
since $k$ is infinite. The roots lift uniquely to $\lambda_i\in R$:
in lifting through each next power of the maximal ideal, the linear
equation has unit coefficient given by the derivative at the root.
The differences are units, so the roots give a full factorization
by monic division. Interpolation in $x$ yields orthogonal idempotents
$p_i$ summing to one, mapping to the respective diagonal units.
Each has trace one. Indeed for $a=0,\ldots,N-1$ we have
\[
      \sum_i\lambda_i^a\theta(p_i)=\theta(x^a)=\sum_i\lambda_i^a
\]
by the Newton identities and $\theta(1)=N$. The Vandermonde matrix
is invertible.

For $u,v\in p_i\mathcal M p_i$ apply \eqref{alttr09} to $u,v$ and
the other $N-1$ idempotents. The only possibly nonzero terms are
the identity and the transposition of $u,v$. Thus
$\theta(uv)=\theta(u)\theta(v)$. Pairing $u-\theta(u)p_i$ with
arbitrary $y$ now gives zero, since $y$ can be replaced by $p_i y p_i$
in the pairing. Each corner is therefore $R p_i$, freely since
$\theta(p_i)=1$. For each $i$ lift the units $E_{i1},E_{1i}$ to
$u_i\in p_i\mathcal M p_1$, $v_i\in p_1\mathcal M p_i$, using
$p_1$ for $i=1$. The two products are scalar multiples of the
corresponding idempotents, with the same scalar by cyclicity. It
reduces to one. Divide $v_i$ by it, giving
$v_i u_i=p_1$, $u_i v_i=p_i$. Now $u_i v_j$ are matrix units spanning
$\mathcal M$, since $v_i y u_j\in R p_1$ for all $y$.
They are independent by multiplication on either side by these
units, and $\theta$ is the ordinary matrix trace on them. This proves
the lemma by taking the images of the group elements.
\end{proof}

If the reduction is given only after a field extension $k'/k$, we
may first enlarge $R$ to a local Artin ring with this residue extension,
injectively. Indeed $R$ contains a subfield mapping isomorphically
onto $k$. Lift a transcendence basis over $\Q$, observing that
nonzero polynomials in the lifts have invertible values, and extend
a section through algebraic elements by simple-root lifting as above.
A maximal such section, obtained by taking unions along chains, is
defined on all of $k$ by separability. Now take $R\otimes_k k'$,
which is finite-dimensional over $k'$ since $R$ has finite length
with factors $k$. The extended maximal ideal is nilpotent and has
quotient $k'$.

\subsection{Automatic continuity for the pro-\texorpdfstring{$p$}{p} quotient}
\sectionopening{In this subsection, we explain why continuity need not be imposed separately for the pro-$p$ target (Lemma~\ref{contpr09}).}

\begin{lem}\label{contpr09}
Every abstract homomorphism from a topologically finitely generated
pro-$p$ group $G$ to a pro-$p$ group is continuous.
\end{lem}
\begin{proof}
Let $g_1,\ldots,g_d$ be topological generators. The closure of the
commutator subgroup consists of products
$\prod_{i=1}^d[g_i,y_i]$ with $y_i\in G$, where $[x,y]=xyx^{-1}y^{-1}$.
To see this first take a finite $p$-group quotient $P$ and write
$P_1=P$, $P_{a+1}=[P,P_a]$. This series terminates since finite
$p$-groups have nontrivial centre when nontrivial, by the class
equation and induction modulo the centre. Modulo $P_{a+2}$,
the subgroup $P_{a+1}$ is central, and commutation of $P$ with
$P_a$ is multiplicative in each argument there. Thus every element
of $P_{a+1}$ modulo $P_{a+2}$ is a product of the stated form with
$y_i\in P_a$. For a product already chosen to precision $P_{a+1}$,
multiplying each $y_i$ on the right by such an element of $P_a$
therefore allows every correction modulo $P_{a+2}$, by the commutator
identity and centrality. Starting at $a=1$ proves the finite assertion.
The set of products in $G$ is compact, so the assertion follows by
projection into all finite quotients.

In particular the abstract commutator subgroup is closed. The resulting
abelian pro-$p$ quotient is a continuous quotient of $\Z_p^d$ by taking
powers of the generators. Every homomorphism to the group of order $p$
kills $p$ times this quotient, an open subgroup since it is closed of
finite index. Thus every such homomorphism is continuous. An open
subgroup of $G$ is again topologically finitely generated. Indeed the
dense abstract subgroup on the generators meets it densely and in
finite index in that abstract subgroup. Choosing one representative per
coset and inserting the representative and its inverse after each letter
of a word gives finitely many generators for the intersection.
For a map to a finite $p$-group now argue by induction on the order of
the image, passing to the open kernel of a quotient of order $p$ of
the image. Such a quotient exists by the terminating central series.
This proves openness of the kernel. Projecting to each finite quotient
of a pro-$p$ target finishes the proof.
\end{proof}

\begin{prop}\label{allnoeth09}
Take a nonempty collection of homomorphisms $\alpha:\mathcal T\to R$
to local Artin $\Q$-algebras, with possibly different targets. Assume
the following conditions.
\begin{enumerate}
\item The image of each homomorphism is Noetherian and
$\alpha$ satisfies \eqref{mrk09} and \eqref{alttr09}.
\item On reducing each $\alpha$ in its target, the function
$g\mapsto\alpha(T(g))$ is, after a possible residue field extension,
the trace of an $N$-dimensional representation spanning the full
matrix algebra over that residue field extension.
\end{enumerate}
Then the image of $\mathcal T$ in the product of the targets is already
the image of the series ring for a single finite set of indices.
It is a complete Noetherian local ring with finite residue field.
\end{prop}
\begin{proof}
First fix one $\alpha$ and put $C=\alpha(\mathcal T)$ with maximal
ideal $\mathfrak m$. This is a local ring as a quotient, with the same
finite residue field as $\mathcal T$. Its maximal ideal topology is
separated by Krull intersection. Each finite-variable subring maps
continuously to $C$ since all the shifted variables have values in
$\mathfrak m$. Choose such a subring containing preimages of finite
generators of $\mathfrak m$. Its image is dense in $C$, by lifting
residue representatives and then the homogeneous terms successively
in those generators. It is compact and therefore surjects. This proves
completeness and compactness of $C$. The ideal $\mathfrak m$ need
not be the contraction of the maximal ideal of $R$.

Use Lemma~\ref{psmat09}, enlarging $R$ injectively if necessary, to
obtain a representation $r$ with trace $\alpha(T(g))$. Choose group
elements $h_j$ whose $N^2$ matrices form a basis in the reduction.
Their lifts form a basis over the enlarged target since their coordinate
determinant is a unit. The trace pairing matrix
\[
                     (\alpha(T(h_i h_j)))_{ij}
\]
has entries in $C$ and determinant $\Delta$ invertible in the enlarged
target. By taking traces against this basis, all the coordinates of
all $r(g)$ therefore lie in the fractional module $\Delta^{-1}C=\{c/\Delta:c\in C\}$.
The $C$-span $M$ of these
matrices is a finite $C$-module by Noetherianity, being a submodule of
a finite free module. It is a unital algebra.

Every $r(g)$ has characteristic polynomial with coefficients in $C$,
given by its mark at $\nu(g)$. Indeed the marks with all $u\ge1,e=0$
give equality of all power sums with those of the companion matrix
by \eqref{mrk09}. Newton identities apply over the enlarged target
of characteristic zero with all integers invertible. This also identifies
the polynomial at every other index with conjugate group element.
Modulo $\mathfrak m$ the polynomial becomes $(Y-1)^N$ by the shifts
defining $\mathcal T$. Cayley--Hamilton thus gives
$(r(g)-1)^N=0$ in $M/\mathfrak m M$. Every element of the group image
in this finite algebra consequently has $p$-power order. That image
is a $p$-group by Cauchy's theorem. The same is true in
$M/\mathfrak m^a M$ for each $a$, by the filtration above the first
quotient with successive kernels in additive groups of characteristic $p$.
Lemma~\ref{contpr09} for $\Gamma_Q$ proves continuity of $r$ with
values in the maximal ideal topology of the module $M$.

Power traces are continuous into $C$ since trace on $M$ is $C$-linear,
and multiplication is continuous. The characteristic coefficients
are continuous there as well: the Newton identities give continuity
after multiplication by $N!$, and multiplication by $N!$ is injective
on $C$ with continuous inverse on its image by compactness.

Use the finite list of indices for words in generators and inverses
from the proof of Proposition~\ref{finobs09}. This list is independent
of the map. For every word its characteristic coefficients in the product
of the $C$ are integral polynomials in the list by
Lemmas~\ref{lexred09} and \ref{wordcoef09}, with the same polynomials
in every factor by their proofs. The image of the finite series ring
in this product is compact for the product of the maximal ideal
topologies. The word coefficients converge to the coefficients at
each specified group element along words tending to that element,
by the continuity just proved separately in every factor. Thus every
signed variable has image in the compact image of the finite series
ring. Finally all the evaluations of finite-variable series are
continuous to each $C$, so the same containment holds for their
values. This proves the proposition, including completeness since
the kernel on the finite series ring is closed.
\end{proof}

Only the Noetherian property of each individual image was assumed.
Residue field extensions, denominators $\Delta$ and rates of convergence
can all vary with the target. Conversely, dropping the individual
image condition would require a new argument for continuity of a
trace on the profinite group.

\section{The discrepancy between two systems of equations}\label{err09}

We next compare one more order in the weight. We give the commutative
algebra separately since the comparison concerns a difference of
values of equations. Neither value need be zero.

\subsection{The generic comparison}

Let $f:\mathcal T\to\mathcal S$ be a homomorphism with $\mathcal S$
Noetherian. Denote a chosen element $W$ and its image by the same
letter. Let $Y$ be a prime of $\mathcal S$ containing $W$, put
$C=\mathcal S/Y$, $L=\operatorname{Frac}C$, $J=f^{-1}Y$ and write
$g:\mathcal T\to C$ for reduction. The following hypotheses involve
two decreasing sequences $I_a\subset\mathcal T$ and $G_a\subset\mathcal S$
of ideals, indexed by $a\ge1$.
\begin{enumerate}
\item $G_1=Y$. Each $G_a$ is contracted from $\mathcal S_Y$,
$W^a\in G_a$, $(G_{a+1}:W)=G_a$ and
\[
               Y\mathcal S_Y=(W)+G_a\mathcal S_Y .
\]
\item $I_1=J$. The quotient $\mathcal T/I_a$ is Noetherian,
$(I_{a+1}:W)\subset I_a$ and
\[
            J\mathcal T_J=(W)+I_a\mathcal T_J .
\]
\end{enumerate}
It suffices to have these hypotheses through the order under discussion.
For each $a$, multiplication by $W^{a-1}$ identifies $L$ with the ideal
generated by $W^{a-1}$ in $\mathcal S_Y/G_a\mathcal S_Y$, by the
iterated colon identities. More generally the image of
$G_i\mathcal S_Y$ in this quotient for $1\le i\le a$ is exactly
$(W^i)$. Indeed $W^i\in G_i$, and any nonzero element in the quotient
is of the form $W^j$ times a unit for $0\le j<a$, since the maximal
ideal is generated by $W$ and nilpotent. If $j<i$ the element cannot
map to zero at order $i$ by the same colon calculation there.

Suppose now $m\ge1$ and $f(I_m)\subset G_m$. For $r\in J$ choose
$u\notin J$ and $s\in\mathcal T$ with $ur-Ws\in I_{m+1}$. Define
\begin{equation}\label{errdef09}
     \mathcal E_m(r)=\frac1{g(u)}
           \left[\frac{f(ur-Ws)}{W^m}\right]\in L .
\end{equation}
The brackets denote the top coefficient in
$\mathcal S_Y/G_{m+1}\mathcal S_Y$ by the identification above.

\begin{prop}\label{errprop09}
The discrepancy is independent of the choices and additive, with
$\mathcal E_m(ar)=g(a)\mathcal E_m(r)$ for $a\in\mathcal T$. It kills $J^2$, $W$
and every element of $I_{m+1}\cap f^{-1}(G_{m+1})$. There is one
nonzero $c\in C$ with $c\mathcal E_m(J)\subset C$. Moreover
\[
                  f(I_{m+1})\subset G_{m+1}
               \quad\Longleftrightarrow\quad \mathcal E_m=0 .
\]
\end{prop}
\begin{proof}
The top coefficient exists since $ur-Ws\in I_m$. For a second pair
$u',s'$ we have $W(u's-us')\in I_{m+1}$ and hence
$u's-us'\in I_m$. Its image multiplied by $W$ is in $G_{m+1}$.
Thus the two expressions agree after cross-multiplication. Use a
common $u$ by multiplication for two arguments to see additivity,
and take $as$ for the argument $ar$ to obtain the scalar identity.
This kills $J^2$. Use $u=s=1$ for $W$, and $u=1,s=0$ for a common
equation. Taking the latter pair on every $r\in I_{m+1}$ also proves
the equivalence, by contraction of $G_{m+1}$.

For bounded denominators, use finite generators of the image of
$J$ in $\mathcal T/I_{m+1}$ to choose one $u$ working for all $r$.
Similarly choose $v\notin Y$ with
$vG_m\subset (W^m)+G_{m+1}$, using finite generators and the calculation
in the localization. Thus $c=g(u)\bar v$ works, where $\bar v$ is
the image in $C$.
\end{proof}

\subsection{Extension to an integral derivation}

Return to $\mathcal T$ of \S\ref{finiteobs09}. Suppose $g$ is a local
map over the coefficient integers $\mathcal O$ to a complete
Noetherian local domain $C$ of characteristic zero with finite residue
field. Suppose $A=g(\mathcal T)$ is Noetherian. We need the next
lemma also when $J=\ker g$ is not finitely generated.

\begin{lem}\label{normsub09}
There is a subring $P\subset\mathcal T$ isomorphic to a finite
variable power series ring over $\mathcal O$, mapping injectively to
$A$ with $A$ module-finite over it.
\end{lem}
\begin{proof}
The compactness proof for $C$ in Proposition~\ref{allnoeth09},
applied to the Noetherian quotient $A$, gives a surjection onto $A$
from a finite variable power series ring over $\mathcal O$ through
$\mathcal T$. If this map has nonzero kernel, choose a nonzero
series in the kernel and divide out all common uniformizer factors.
It remains in the kernel since the coefficient map is injective
and $A$ is a domain. Write the variables as $x_1,\ldots,x_d$,
where $d\ge1$. Choose positive integers $a_i$ for $i<d$ so that
setting $x_i=x_d^{a_i}$ in this series gives nonzero reduction
modulo the uniformizer. In fact take the lexicographically least
exponent vector $\beta$ in the nonzero reduction and, starting with
$a_d=1$, choose $a_i>\sum_{j>i}\beta_j a_j$ successively from the
right. The chosen monomial then has uniquely least weighted degree.

Over the power series ring in $x_i-x_d^{a_i}$ for $i<d$, the image
$A$ is finite. Modulo the ideal of these variables and the uniformizer,
it is a quotient of a one-variable power series ring over the residue
field modulo a nonzero series and so has finite length. Lift a vector
space basis of this quotient. Express any element using these lifts
first modulo the indicated ideal, then express the coefficients of
the error by the same method. Iterating yields coefficients in the
smaller power series ring by completeness, with errors going to zero
in the maximal ideal topology of $A$. Thus the lifts generate.
Apply the argument to the image of the smaller ring and continue.
This terminates at an injective power series map since the variable
count strictly decreases. All changes of variables were made in the
original series ring mapping to $\mathcal T$, giving the required
subring there.
\end{proof}

\begin{lem}\label{normalder09}
Any additive $\nu:J\to C$ satisfying $\nu(ar)=g(a)\nu(r)$ for
$a\in\mathcal T$ and $r\in J$ extends, after multiplication by
a single nonzero element of $C$, to an $\mathcal O$-derivation
$\partial:\mathcal T\to C$ via $g$. The map
$a\mapsto g(a)+e\partial(a)$ to $C[e]/(e^2)$ is continuous on
each finite-variable series ring.
\end{lem}
\begin{proof}
Take $P$ as in Lemma~\ref{normsub09}, $F=\operatorname{Frac}P$,
and put
\[
       V=(\mathcal T/J^2)\otimes_P F,\qquad
       K=A\otimes_P F=\operatorname{Frac}A .
\]
Indeed a domain finite over a field is a field. The kernel $M$ of
$V\to K$ is square-zero. The map $\nu$ kills $J^2$ and induces by
localization a $K$-linear map $\nu_F:M\to L$. The algebra $V$ admits
an $F$-section $\sigma:K\to V$ of its projection. To prove this, adjoin
successively a finite set of generators of the finite separable
extension $K/F$. If $b$ lifts the next generator and $P_b$ is its
minimal polynomial with the earlier coefficients lifted, replace
$b$ by $b-P_b(b)/P_b'(b)$. The denominator is a unit because its
reduction is nonzero, and Taylor expansion modulo the square-zero
ideal gives a root. This extends the section over that generator.

For $a\in\mathcal T$ let $\tilde a$ be its image in $V$. Then
\[
             a\longmapsto\nu_F(\tilde a-\sigma(g(a)))
\]
is a derivation with values in $L$ extending $\nu$, since products
of the differences are zero. Choose finite $P$-module generators
of $A$ and lifts $a_i$ of them in $\mathcal T$. Every element of
$\mathcal T$ is a $P$-linear combination of the $a_i$ plus an element
of $J$. The derivation kills $P$, and its values on $J$ already lie
in $C$. Clearing the finitely many denominators for its values on
the $a_i$ proves the assertion. Finally the map to the dual numbers
is local on each finite series ring, which implies continuity for the
maximal ideal topologies.
\end{proof}

Combining the preceding statements, the failure of an inclusion at
order $m+1$ would give an integral derivation, nonzero on $J$, killing
the weight and all common equations. The uniform multiplier is
important. Arbitrarily chosen extensions of functionals to derivations
over a fraction field need not preserve a fixed integral lattice.

\section{Reduction of the discrepancy to distinguished local traces}\label{succ09}

We now work at the ordinary point of Proposition~\ref{preselect09}.
We first leave the copies independent. This is necessary for the
argument below: a flag in each of two representations with the same
specialization does not imply equality of their deformations.

\subsection{The independent local variables}

Use the ring $\mathcal R$ on the set $I'=V$ of \S\ref{single09}
and the full triangular ring $T^o$ of \S\ref{globs09}.
Let $\mathcal S$ be the integral global solution ring
\eqref{presg9} over
$\mathcal R\widehat\otimes_{\mathcal O_D} T^o$, with each
distinguished copy assigned individually in the correct orientation.
Let $\mathcal S^{\rm ord}$ be its quotient imposing the ordinary
equations of $T$ of \S\ref{single09} on $\mathcal R$.
Define
\[
   C=\operatorname{im}\big(\mathcal S\longrightarrow
                  \widehat{\mathcal S^{\rm ord}}_{Q_0}\big),
                \qquad Y=\ker(\mathcal S\longrightarrow C),
                \qquad L=\operatorname{Frac}C.
\]
Here and below the completion at $Q_0$ is in characteristic zero.
Let $f:\mathcal T\to\mathcal S$ assign the data as in
\S\ref{normcomp09} including all the signed variables, and
$g_0:\mathcal T\to C$ its reduction. Put $J=\ker g_0$.
In this section the ordinary prime $J$ uses independent copies.

\begin{lem}\label{indg09}
The completed ordinary ring in this definition is a power series
ring over $D$. In particular $C$ is a complete Noetherian local
domain with finite residue field and characteristic zero.
Its prime $Y$ is the saturation of the ordinary equations at $Q_0$:
for $r\in Y$ there is a $u\in\mathcal S$ nonzero at $Q_0$ such that
$ur$ lies in the ideal defining $\mathcal S^{\rm ord}$.

Let $E_a=\mathcal R/J_a$ satisfy \eqref{sourceflat09}. Put
\[
          G_a=\ker\big(\mathcal S\longrightarrow
                                      \widehat{(\mathcal S/J_a\mathcal S)}_{Q_0}\big).
\]
Then $G_a$ satisfies the first group of hypotheses in \S\ref{err09}.
The target completion in this formula identifies with $S'_a$.
\end{lem}
\begin{proof}
The completed local ring of $T$ was computed just after
\eqref{base09}, with independent coordinates in all the copies.
The analogous statement for $T^o$ is Lemma~\ref{ordfactor09}, and
passing to $L^o$ leaves this completion unchanged. For $E_a$
we have \eqref{completed09}. The completed tensor product at the
indicated rational points combines these variables by the presentation
argument in Proposition~\ref{charjac09}. The determinants are trivial
on torsion before completion: at the distinguished places the
unramified characters kill torsion, as do the cyclotomic powers
since the image lies in $1+p\Z_p$, and the logarithm in
\eqref{localjetdet9} kills torsion as well. The opposite orientation
inverts the determinant. The other places use the equations of $T^o$.
Thus Proposition~\ref{charjac09} applies, giving the power series
assertion in the ordinary case, and a power series ring truncated by
$W^a$ in the other cases. The constructions give $S'_a$ since
replacing $T^o$ by $L^o$ is immaterial in these completions.

The saturation statement follows from Krull intersection after
localization at $Q_0$. The quotient $C$ is complete in its own
maximal ideal topology since $\mathcal S$ is complete Noetherian
local. In the localization at $Q_0$ the successive solution quotients
reduce to the previous ones by dividing out $W^{a-1}$, by
\eqref{sourceflat09} and the common presentation. In particular
$G_1=Y$. The completed description gives the colon conditions and
contraction from $Y$ as in Lemma~\ref{primary09}. Moreover modulo
$W$ every quotient there is the ordinary one. This equality already
holds in the localization at $Q_0$ and thus after localizing further
at $Y$. This proves the lemma.
\end{proof}

The representation $x$ over $C$ has full matrix span over $L$ by
specialization at $Q_0$. Indeed finitely many matrices have a
nonvanishing coordinate determinant at that point. The same argument
works for triangular span at each place above $p$ and nonzero
discriminant at each moving marking by Proposition~\ref{preselect09}.
These assertions are made on the ordinary locus, with no hypothesis
about trace identities of abstract Hecke operators.

\subsection{Two linear algebra lemmas}
\sectionopening{In this subsection, we recover the inertia matrix from the Frobenius equations (Lemma~\ref{tamecomm09}).}

\begin{lem}\label{tamecomm09}
Let $R$ be a local Artin algebra over a characteristic zero field.
Let $F,I\in\GL_N(R)$ commute and suppose $F$ has distinct eigenvalues
in an algebraic closure of the residue field. For a polynomial $\eta$
over $R$, suppose
\[
       \tr(F^u I)=\tr\big(F^u(1+\eta(F-1))\big),\qquad
                                          1\le u\le N .
\]
Then $I=1+\eta(F-1)$.
\end{lem}
\begin{proof}
Enlarge the residue field injectively as after Lemma~\ref{psmat09}.
Lift the distinct roots and use the spectral projectors as in that
lemma. Projecting lifts of residual eigenvectors gives an eigenbasis
since the determinant remains a unit. In this basis the off-diagonal
entries of $I$ vanish by commutation since the differences of eigenvalues
are units. The trace conditions on the differences of diagonal entries
have matrix $(\lambda_j^u)_{u,j}$. Its determinant is a Vandermonde
determinant times the product of the eigenvalues, a unit. All the
differences therefore vanish.
\end{proof}

\begin{lem}\label{flage09}
Let $R=L[e]/(e^2)$, let $r$ be a representation over $R$ of a group
$G$, and suppose the reduced matrices span the full upper triangular
algebra over $L$. Suppose $\chi_i:G\to R^\times$ are characters
lifting the diagonal characters in order, with
\[
                        \tr r(h)=\sum_i\chi_i(h)
                                                  \quad(h\in G).
\]
Then there is a matrix $1+eZ$ conjugating $r$ into upper triangular
form with diagonal $\chi_i$. In the lower triangular case the
corresponding assertion holds with the same order of characters.
\end{lem}
\begin{proof}
Choose an element of the group algebra whose reduced matrix is
diagonal with distinct entries, by the span assumption. Conjugate
its matrix by a matrix reducing to one so as to diagonalize it, by
projecting the coordinate vectors to the corresponding simple
eigenspaces. The diagonal values are the values of the $\chi_i$ on
the group algebra element. Indeed the trace identity extends linearly
to the group algebra and applies to powers there, so the Newton
identities give these roots of its characteristic polynomial, and
the reductions distinguish them. The spectral projectors $p_i$ in the
group algebra, given by interpolation polynomials, now have matrix
images $E_{ii}$ and $\chi_j(p_i)=\delta_{ij}$.

Tracing $p_i h$ gives the asserted diagonal entries. For $i<j$ and
$h,g\in G$, taking the trace of $p_i h p_j g$ gives
$r(h)_{ij}r(g)_{ji}=0$ in the new basis. One can choose $h$ with
$r(h)_{ij}$ a unit by the reduced span. This kills the entry below
the diagonal for every $g$. Reversing the ordering of basis vectors
and characters proves the lower triangular case.
\end{proof}

\subsection{Which equations have to be compared}

Use the distinguished local characters in $\mathcal T$ in the
actual orientation, as for the other places. Define
\begin{equation}\label{Fdis09}
         F_{v,h}=T(\iota_v(h))-\sum_i\delta_{v,i}(h)
                                  \qquad(v\in V,\ h\in G_{E_v}).
\end{equation}
They lie in $J$. We use also the weight equations at the distinguished
places, requiring on inertia $\delta_{v,i}=\epsilon^{s_v H_i}$, with
$s_v$ the local sign. The inertia weight equations and \eqref{mrk09},
\eqref{alttr09} hold identically under $f$, including away from
$W=0$, by the assignment of the data in $\mathcal S$.

\begin{prop}\label{tanobs09}
Let $\partial:\mathcal T\to C$ be an $\mathcal O$-derivation via $g_0$.
Suppose it kills the differences in \eqref{mrk09}, the left sides
of \eqref{alttr09}, the differences in the weight equations, $W$,
and all $F_{v,h}$ in \eqref{Fdis09}. Then $\partial$ vanishes on $J$.
\end{prop}
\begin{proof}
Consider the homomorphism $\beta=g_0+e\partial$ with values in
$C[e]/(e^2)$. It is local on each finite-variable subring. On $T(h)$
its values form a central trace satisfying \eqref{alttr09} with value
$N$ at one, by \S\ref{trid09}. After passing to $L[e]/(e^2)$,
Lemma~\ref{psmat09} gives a representation
\[
                         x_e(h)=x(h)+eX(h)
\]
lifting the given $x$ over $L$ with this trace. For any $a\in L^\times$
we may rescale $e\mapsto ae$ in all the data over $L[e]/(e^2)$,
multiplying the derivative by $a$. We shall use only $a\in C$
nonzero.

There is a single such rescaling after which all $X(h)$ have entries
in $C$. To see this, choose group elements $h_i$ giving a matrix basis
over $L$ for $x$. For all $h$,
\[
     \tr(X(h)x(h_i))=
          \partial(T(hh_i))-\tr(x(h)X(h_i)).
\]
Clear denominators of the finitely many $X(h_i)$ and of the inverse
linear map to the trace coordinates. This works for every $h$ since
$\partial$ is integral. After rescaling, $x_e$ is continuous into
$\GL_N(C[e]/(e^2))$ by Lemma~\ref{contpr09}. Indeed the reduction
modulo the maximal ideal is the identity, so the image is in the
pro-$p$ congruence subgroup. All the remaining rescalings preserve
this continuity.

At each off-level index and at each moving marking, the signed
characteristic coefficients of the corresponding Frobenius under
$x_e$ are precisely the $c_i$ of \S\ref{trid09} evaluated by $\beta$
with the same rescaling. This follows over $L[e]/(e^2)$ from the
power marks by the Newton identities. At a moving marking $a$ the
matrices of $\phi_a,\tau_a$ commute by \eqref{localflat9}. The marks
with inertia exponent one give the mixed trace equalities of
Lemma~\ref{tamecomm09}, since the polynomial trace can be read from
the characteristic polynomial. The reduced discriminant is nonzero
over $L$ by our choice of point. Thus the matrix equation
\eqref{inceta9} holds with polynomial $\beta(\eta_a)$.

For $v\mid p$ use the old intertwining matrix $j_v$ over $C$ and conjugate the
restriction of $x_e$ by it, obtaining a lift of the ordinary triangular
matrix representation $c_v$. Its trace is
$\sum_i\beta(\delta_{v,i})$. At a distinguished place this follows by
hypothesis. At an ordinary place outside $V$ it holds first on the
nontorsion elements in the definition of the marks, by \eqref{mrk09}.
For any remaining $h$ take $h a^{p^j}$ with $a$ of infinite order
in the abelian pro-$p$ quotient, which exists by cyclotomic inertia.
These have nontorsion images and tend to $h$ after mapping into the
pro-$p$ quotient. Both sides are continuous there, since $\beta$ on
$U$ is local and the universal characters are continuous. This proves
the trace equality also at $h$.

Apply Lemma~\ref{flage09} at each of these finitely many places,
with the chosen orientation. Incorporate the resulting matrices
into the intertwining matrices by \eqref{frcond9}, so that the new local matrices
are triangular with the specified characters. Only finitely many
entries of changes of basis are involved. Rescale once more to clear
their denominators, obtaining intertwining matrices and local matrices over
$C[e]/(e^2)$, reducing modulo $e$ to all the original ones. The
characters kill the required torsion, since they do so modulo $e$
and an element $1+eb$ of finite order over $L[e]/(e^2)$ has $b=0$.
At distinguished places their restrictions to inertia are prescribed
by the weight equations. After applying the inverse transpose on the
negative side, they therefore come from unramified marks as in
\eqref{startmark9}. The diagonal entries of the local representation
agree with these characters on the whole decomposition group. The determinant equation
\eqref{localjetdet9} holds since $\beta(W)=0$.

Finally rescale by the coefficient uniformizer to respect the divided
variables of $\mathcal R$. Their constant terms in $e$ are the original
ones in $C$, and the coefficients of $e$ after division still belong to
$C$. Since $C$ has characteristic zero, multiplication by the uniformizer
is injective and these assignments respect the divided presentation.
They are local and the group relations hold by continuity. The resulting
data give a map
\[
                    \mathcal S^{\rm ord}\longrightarrow C[e]/(e^2)
\]
using the original coefficient map on $\mathcal O_D$, reducing to the
canonical one modulo $e$. Indeed all the intertwining matrices, polynomials and
matrices satisfy the required global equations, and the normalized
inertia conditions hold by triangularity. Its composite on $\mathcal T$
is the rescaled $\beta$. Equality holds on the weight, character
values, tame data and signed variables by construction, and extends
to series by continuity on each finite list.

By Lemma~\ref{indg09} this map kills the image of $Y$: the multiplier
$u$ there has nonzero image modulo $e$ in $C$, hence acts injectively
on $C[e]/(e^2)$. Thus the rescaled $\beta$ kills $J$, and all the
rescalings were by nonzero elements of the domain $C$. This proves
the proposition.
\end{proof}

\begin{thm}\label{step09}
In the situation of Lemma~\ref{indg09}, take ideals $I_a$ as in
the second group of hypotheses of \S\ref{err09}. Suppose $I_{m+1}$
contains the relations \eqref{mrk09}, \eqref{alttr09} and the
weight equations, and $f(I_m)\subset G_m$. Then
\[
       f(I_{m+1})\subset G_{m+1}\quad\Longleftrightarrow\quad
           \mathcal E_m(F_{v,h})=0
                  \quad\text{for every }v\in V,\ h\in G_{E_v}.
\]
\end{thm}
\begin{proof}
The forward assertion is Proposition~\ref{errprop09}. Conversely that
proposition supplies the bounded functional $c\mathcal E_m$ on $J$.
Lemma~\ref{normalder09} applies since the ordinary image is Noetherian
by the proof of Proposition~\ref{finobs09} for the independent
ordinary tuple over $C$, or by $I_1=J$. The resulting derivation kills
all the common equations by Proposition~\ref{errprop09}, as well as
$W$ and, by assumption, the distinguished trace differences.
Proposition~\ref{tanobs09} makes it zero on $J$. Hence $\mathcal E_m=0$,
and Proposition~\ref{errprop09} proves the inclusion.
\end{proof}

\begin{cor}\label{steptest09}
Suppose the hypotheses of Theorem~\ref{compare09} and the two systems
of \S\ref{err09} are available at the point of
Proposition~\ref{preselect09}. Assume at every step the common
relations and vanishing discrepancies in Theorem~\ref{step09}.
If for an unbounded set of $m$ each $I_m$ is the intersection of
kernels of maps on $\mathcal T$ restricting for every finite $P$ to
allowed Artin points with matrix coefficients for $\mathfrak h_{m,P}$, then the
required match holds.
\end{cor}
\begin{proof}
Start with $I_1=J=f^{-1}Y$ and use Theorem~\ref{step09} at successive
orders. For each indicated $m$, taking the full collections,
$\mathfrak h_{m,P}\subset I_m\cap\mathcal H_P$. Thus the image
of $\mathfrak h_{m,P}$ in $S'_m$ vanishes by Lemma~\ref{indg09}.
Apply Theorem~\ref{enoughnorm09}.
\end{proof}

The inclusion at the independent copies is deliberately stronger than
the one needed after imposing $P_0$. This gives a sufficient route.
It does not follow from the weight criterion on the copied family. The
two arithmetic requirements of constructing the Artin points of the Hecke algebra and
controlling the distinguished discrepancies are still to be addressed.

\section{Finite trace coordinates and correction of the local equations}\label{adj09}

We determine exactly which part of the discrepancy has to descend
to the local ring. We allow the determinant at a distinguished place
to vary at this stage. This avoids assuming a determinant formula
on deformations for which one only knows trace equations.

\subsection{A larger ambient local ring}

Use the ordinary point chosen in Proposition~\ref{preselect09} and
the normalized representation variables and marks in
\S\ref{single09}. Let $\mathcal R^+$ be the variant of $\mathcal R$
in which \eqref{localjetdet9} is replaced by triviality of the determinant
on torsion of the maximal abelian pro-$p$ quotient. In particular
the ordinary quotient $T$ is unchanged. Write
\[
         A=(\mathcal R^+)_{(v)},\qquad A_0=T_{(v)},\qquad
                          J_0=\ker(A\to A_0).
\]
Here $v$ denotes the whole ordinary tuple, and a subscript $(v)$
indicates localization at its point ideal. Thus $p$ is invertible.
For each distinguished place $w$ let $c_w$ be the actual local
matrix, inverse transpose of the assigned positive matrix if the
sign is negative. Write $d_{w,i}$ for the indicated local characters
obtained from the marks with the same orientation. Put
\begin{equation}\label{localF09}
     R_{w,h}=\tr c_w(h)-\sum_i d_{w,i}(h)\quad(h\in G_{E_w}).
\end{equation}
These functions are defined integrally on $\mathcal R^+$. For the
global equations let $\mathcal S^+$ be obtained by using $\mathcal R^+$
in place of $\mathcal R$ in \S\ref{succ09}. The map $f$ has the same
prescription and
\begin{equation}\label{locpull09}
                   f(F_{w,h})=R_{w,h}\quad\text{in }\mathcal S^+
\end{equation}
by the intertwining matrix identity, where we use the same notation for pullback
from the local ring. The ordinary quotient $\mathcal S^{\rm ord}$
and the ring $C$ are unchanged.

\begin{lem}\label{coordF09}
Let $X$ be the list of increments of the marks and selected upper
entries, in independent copies. There is a finite sublist
$R_1,\ldots,R_q$ of \eqref{localF09} such that
\[
     \widehat A=D[[X,W,R_1,\ldots,R_q]],\qquad
     J_0=(W,R_1,\ldots,R_q)\quad\text{in }A.
\]
The associated observables in \eqref{Fdis09} will be denoted by
$F_1,\ldots,F_q$.
\end{lem}
\begin{proof}
First $\widehat A$ is formally smooth over $D$ for local Artin algebras
with residue $D$. In fact the presentation and the continuity argument
of Lemma~\ref{ordfactor09} identify its points in these algebras with
continuous lifts, marks and weight subject to the equations. Division
by the coefficient uniformizer in the local variables has no effect
on the nilpotent increments over $D$. The determinant on the torsion
subgroup remains trivial on any lift, since a character of finite
order reducing to the identity in a characteristic zero local Artin
algebra is trivial by the successive additive quotients.

To lift a representation $U$ through a one-dimensional kernel killed
by the maximal ideal, use the obstruction two-cocycle with coefficient
space $\operatorname{End}(V)$ acted on by conjugation, where $V$ is the
reduced representation. Explicitly apply a continuous linear section
to the matrix entries, choosing the section to preserve one. The
multiplicative defect of the lifted matrices $\widetilde U$ is
\[
          \widetilde U(g)\widetilde U(h)\widetilde U(gh)^{-1}
                       =1+b(g,h)
\]
with the kernel line understood. Associativity gives the cocycle
identity and multiplying $\widetilde U(g)$ on the left by $1-z(g)$
subtracts the coboundary of $z$ from $b$.

In the positive orientation there is a filtration of the coefficient
space with successive characters $d_i/d_j$ at $v$ for all ordered
pairs $i,j$. Indeed conjugation of $E_{ij}$ by upper triangular
matrices only introduces $E_{ab}$ with $a\le i$ and $b\ge j$.
Order by decreasing $j-i$ for the filtration. No ratio is cyclotomic,
since on inertia its exponent is a multiple of $\kappa\ge2$, including
zero. The argument with Lemma~\ref{h2tr9} in
Proposition~\ref{slice9} kills a two-cocycle on each graded piece.
Project to the last quotient, subtract the coboundary of a linear
lift of a primitive, and repeat in the previous subspace. This
kills $b$ and gives a representation lift. Restore the normalization
at $s$ by the invertible linear map in Corollary~\ref{normal9}. That
linear argument uses only the distinct inertia eigenvalues. The
marks and weight can be lifted independently. Thus $\widehat A$
is a power series ring by the inverse lifting argument of
Lemma~\ref{compstable9}.

A tangent vector killing $W$ and every $R_{w,h}$ is tangent to the
ordinary locus. Indeed apply Lemma~\ref{flage09} in the actual
orientation. In the positive orientation we obtain an infinitesimal
conjugating matrix making the representation upper triangular.
With the conjugation written $L^{-1}cL$, it can be taken lower
unitriangular by factoring off on the right
an upper triangular factor. Over the dual numbers write the
infinitesimal matrix as the sum of its strictly lower and upper
triangular parts. The original inertia matrix at $s$ was already
upper triangular. By uniqueness of its normalization this lower
unitriangular factor is one. Thus the representation is itself
triangular with the required diagonal. This argument works also
when the original orientation was negative by taking inverse
transpose of both the representation and the change of basis.

The cotangent space therefore has the classes of $W,R_{w,h}$ spanning
the kernel of its map to the cotangent space of $A_0$, by finite
dimensional duality. The class of $W$ is nonzero since weight is a
free variable. Choose a subset of the $R_{w,h}$ completing $W$ to a
basis of this kernel. Together with $X$ this is a cotangent basis
by the calculation for $T$ after \eqref{base09}. A change of variables
with invertible linear part is formally invertible by the successive
linear lifting argument of Proposition~\ref{charjac09}. Hence these
are power series variables, and the quotient by $W,R_1,\ldots,R_q$
in the completion is exactly the ordinary completion, with coordinates
$X$. Contract the ideal using Krull intersection on the quotient
to obtain the assertion in $A$.
\end{proof}

The list can even be extracted from a prescribed finite set.
At each place use powers $s^a$ for $1\le a\le N$, then
$s^a h$ and $s^a h' s^b h$ for $0\le a,b<N$, $h$ in a finite
generating set of the maximal pro-$p$ quotient and $h'$ in a finite
list whose reduced matrices span the triangular algebra. Indeed the
powers determine the characteristic polynomial of the inertia
matrix by Newton identities. Its spectral projectors are polynomials
of degree less than $N$, reducing to rank-one projectors in the given
flag. After a triangular change of basis at $s$, the other two
types of elements give precisely the diagonal and product conditions of
Lemma~\ref{flage09}. The latter use a nonzero entry of one of the
chosen $h'$ in this basis for each pair. Triangularity with the
required diagonal then holds on all generators, hence everywhere
by continuity. Here $s$ is read in the given local identification,
so on the negative side we diagonalize a lower triangular matrix.

\subsection{Lifting a system by one order}

For now take local ideals in $A$. They can always be contracted to
$\mathcal R^+$ for use in the integral presentations, since extending
back to $A$ recovers them. Suppose a local system through order $m$
is given in the form
\begin{equation}\label{genlift09}
           J_a^+=(W^a,\ R_i-W B_i:1\le i\le q)
                           \quad(1\le a\le m),\qquad B_i\in A .
\end{equation}
For $m=1$ this gives exactly $J_0$ for any $B_i$. Extend it provisionally
through $m+1$ using the same formula. For $H_1,\ldots,H_q\in A$ we
may instead take
\begin{equation}\label{modlift09}
     (J_{m+1}^+)'=(W^{m+1},\ R_i-WB_i+W^m H_i:1\le i\le q).
\end{equation}
By Lemma~\ref{coordF09} the elements $R_i-WB_i+W^mH_i$ can replace
the $R_i$ as formal variables, keeping $X,W$. Indeed their matrix
of linear terms in the $R_i$ is the identity. The completed quotient
is therefore $D[[X]][W]/W^{m+1}$ and reduces modulo $W^m$ to the
previous system. It depends on the $H_i$ only through their residues
in $A_0$, since $W^mJ_0$ is zero in the new quotient. The same is
true in the local ring by contraction. This also proves the conditions
\eqref{sourceflat09} with $\mathcal R^+$ in place of $\mathcal R$.

In fact every extension by one order satisfying those conditions
is of this form. The image of each $R_i-WB_i$ must then be a multiple
of $W^m$. Subtract those multiples to choose the $H_i$, giving a
surjection from the quotient in \eqref{modlift09} to that extension.
It is an isomorphism since each graded piece for the powers of $W$
is identified with $A_0$ by multiplication as in the proof of
Theorem~\ref{compare09}, and the induced maps are the identity
under these identifications. This proves the assertion by the finite
filtration.

For $\mathcal S^+$ and the contracted local ideals the conclusion of
Lemma~\ref{indg09} holds by its proof. In particular it gives the
systems $G_a$ and a map $A_0\hookrightarrow L$. For the injection:
elements of $T$ nonzero at $v$ are nonzero at $Q_0$
and the completed ordinary global solution ring is a power series
ring over $\widehat A_0$ by that proof. Thus localization followed
by completion is injective on $A_0$. The same prescription embeds
$A_0$ into the ordinary global local ring at $Q_0$.

\begin{thm}\label{adjust09}
Use \eqref{genlift09} and assume the Hecke ideals $I_a$ satisfy the
second group of hypotheses of \S\ref{err09} through order $m+1$.
Suppose $I_{m+1}$ contains the relations \eqref{mrk09},
\eqref{alttr09} and the inertia weight equations and that
$f(I_m)\subset G_m$. Compute $\mathcal E_m$ using the provisional
extension. There is an extension of the local equations satisfying
\eqref{sourceflat09} and giving $f(I_{m+1})\subset G_{m+1}$ for the
new global system if and only if
\begin{equation}\label{descerr09}
                         \mathcal E_m(F_i)\in A_0\subset L
                              \qquad(1\le i\le q).
\end{equation}
Such an extension is unique as a local ideal of $A$. It is given by
\eqref{modlift09} with $H_i$ any lift of $\mathcal E_m(F_i)$.
\end{thm}

\begin{proof}
First we prove that it suffices to test vanishing of a discrepancy
on this finite list. Extend to a derivation as in Theorem~\ref{step09}
and write $\beta=g_0+e\partial$. Suppose the discrepancy kills each
$F_i$. Carry out the proof of Proposition~\ref{tanobs09} up to the
construction of the representation $x_e$, including its continuity
after rescaling. This part did not use the distinguished trace
conditions. At a distinguished place keep the old intertwining matrix and take
the matrix of the local restriction in that intertwining matrix. Normalize it
at $s$ in the positive orientation, using a conjugation by
$1+eZ$ over $L$ as in Corollary~\ref{normal9}. The linear system
is invertible over $L$: its determinant is nonzero by specialization
at $v$. Inertia weight equations give the assigned characters by
means of the marks as before. Rescale to clear the finitely many
new denominators and the division by the uniformizer.

These data define a map from $\mathcal R^+$ to $C[e]/(e^2)$.
The determinant kills torsion because it does so in the ordinary
reduction. No other determinant identity is required here. Composing
with $C[e]/(e^2)\to L[e]/(e^2)$ allows extension to $A$ since the
residue at $e=0$ of a denominator nonzero at $v$ is nonzero in $L$.
By invariance of the trace under normalization, the local functions
$R_{w,h}$ go to the corresponding $\beta(F_{w,h})$ with the same
rescaling. This map kills $W$ and each $R_i$ by assumption, so it
kills $J_0$ by Lemma~\ref{coordF09}. Therefore the derivative kills
every $F_{w,h}$, and the rest of Proposition~\ref{tanobs09} applies
unchanged. Indeed its conclusion factors through the same ordinary
quotient in the enlarged setting. This proves the finite criterion.

We next compute the change in the discrepancy under
\eqref{modlift09}. Work in $(\mathcal S^+)_Y$ so that the images
of all elements of $A$ are defined. Write $G'_{m+1}$ for the modified
ideal. For $uF_i-Ws\in I_{m+1}$, $u\notin J$, its image in the
provisional quotient is
\[
                   W\big(f(u)B_i-f(s)\big)
                            \pmod {G_{m+1}}
\]
by \eqref{locpull09}. For the modified quotient the expression is
\[
                W\big(f(u)B_i-f(s)\big)-W^m f(u)H_i
                             \pmod {G'_{m+1}} .
\]
The coefficient of order $m$ of the first term is the same in both
calculations. Indeed it lies in the top layer and is obtained by
taking the coefficient of order $m-1$ of the expression in parentheses
modulo $G_m$, using the colon identities for both systems. Hence
\[
             \mathcal E'_m(F_i)=\mathcal E_m(F_i)-\bar H_i
                                \qquad(\bar H_i\in A_0).
\]
This proves necessity since every allowed extension has this form
and a successful one kills the discrepancy. It proves sufficiency
by the finite criterion and Proposition~\ref{errprop09}. It also proves
uniqueness since only the $\bar H_i$ matter.
\end{proof}

Condition \eqref{descerr09} has two parts: the rational function
$\mathcal E_m(F_i)$ of the global ordinary variables lies in
$\operatorname{Frac}A_0$, the function field of the local ordinary
variables at the distinguished places, and it is regular at $v$. In particular, the existence of lifts with prescribed
ordinary data alone gives no such conclusion.

\section{The determinant from the central Hecke action}\label{centlate09}

We prove the determinant formula needed in Theorem~\ref{compare09}.
Here the use of sequences allows us to choose a prime whose class
is prescribed in the \emph{full} ray class group of each stage. In
particular we can avoid taking a class-number power and then extracting
a root. Throughout we use the full set of off-level indices in
\S\ref{finiteobs09}.

\subsection{The central action at a distinguished place}

Write $b_N^*=\binom N2$ and let $w$ be a distinguished place. Denote
its local field by $F$ and its sign by $s=\pm1$. Use the uniformizer
$\varpi=a_w$ of \eqref{uroots9} also for the translation operators.
For $a\in F^\times$ put
\[
     \theta_W(a)=[\Nm_{F/F_0}a]_W,\qquad
     \Delta_w(a)=\prod_i\delta_{w,i}(\operatorname{rec}_F a).
\]
Use the embedding of $F_0$ specified in \S\ref{critsec9} for the
varied embeddings. The first expression uses the bracket of that section
and is an integral power series in $W$. Indeed the unit part of
the norm lies in the unramified quadratic field, so after removal of
its Teichm\"uller factor the logarithm is in $p\mathcal O$, and
the exponential converges since $p$ is odd. In the identifications
used for the positive local matrices it is
\begin{equation}\label{thetalt09}
         \theta_W(a)=\exp\big(W\log\chi(\operatorname{rec}_F a)\big)
\end{equation}
by \eqref{normlt9}. The choice on the conjugate side is transported
by the conjugate identification, so the varied embedding corresponds
to the same embedding of the model local field. Explicitly, in the notation of the construction of the auxiliary
fields the positive model reads $E_0$ by $jc$, and the negative
one by $j$. Composing $jc$ with conjugation gives $j$, as $E_0$
is imaginary quadratic. This is the convention of
\S\ref{oneseed9}.

Use the universal critical complex denoted by $Y$ in \S\ref{support09}.
Consider a scalar idele equal to $a$ at $w$ and one elsewhere.
Write $Z_w(a)$ for its left action on coefficients after applying
the involution $\alpha$ of \S\ref{flagchains9}. This action descends
to the complex since it commutes with the rational group, all translations
and the Koszul operators. We work after a scalar extension from $U$ with
$p$ invertible and with the inertia weight equations at $w$ imposed.
We claim the following equality of operators up to chain homotopy:
\begin{equation}\label{centrw09}
          Z_w(a)\simeq
            \omega(a)^{b_N^*}\Delta_w(a)\theta_W(a)^s .
\end{equation}

Here are the chain calculations. Let $Z'(a)$ denote the untwisted left
translation, so $Z_w(a)=Z'(a^{-s})$. Put $d_\lambda=\sum_i\lambda_i$.
With the characters of \S\ref{ordchar9} one has
\[
         Nk_s+d_\lambda=\sum_i H_i+s b_N^*=s b_N^* .
\]
A scalar unit $u$ acts by $Z'(u^{-s})$ on functions through right
multiplication of the argument by $u^s$. By \eqref{crgen9} and
Lemma~\ref{cract9}, this is the operator $A(u^s)$, the scalar
$\omega(u)^{b_N^*}\theta_W(u)^s$. Indeed the ratio coordinates are
unchanged, the fixed exterior powers contribute the norm to power
$d_\lambda$, and the determinant character contributes $\omega^{Nk_s}$
before the substitution $u\mapsto u^s$. The inertia weight equations
give $\Delta_w(u)=1$ since $\sum H_i=0$. This proves the unit case.

For the uniformizer the untwisted translation in \eqref{normu9} at
$j=0$ has just one term. By \S\ref{critsec9}, using the version
without division by $b_{\mathbf n}$,
\[
       U_0=q^{d_\lambda}\omega(\varpi)^{s b_N^*}\theta_W(\varpi)
                                                         Z'(\varpi).
\]
Moreover by \eqref{uroots9} and \eqref{critshift9}
\[
       c_0=q^{b_N^*},\qquad
       r_0=q^{d_\lambda+b_N^*}\Delta_w(\varpi)^{-s}.
\]
In the second equality the rotation preserves the product and
$\prod_i\omega(\varpi)^{H_i}=1$. These are integral identities
at every stage. The Koszul endomorphism $c_0U_0-r_0$ is null
homotopic by insertion or deletion of its exterior generator, with
the grading sign in the total complex.

The other differential terms
cancel in this homotopy since the Koszul operators commute. These homotopies pass
to the product and through scalar extension. Dividing by the fixed
power $q^{d_\lambda+b_N^*}$ now gives
\[
            Z'(\varpi)\simeq
                \omega(\varpi)^{-s b_N^*}\theta_W(\varpi)^{-1}
                                      \Delta_w(\varpi)^{-s}.
\]
Both the translation and the scalar are invertible, so the equality
also holds for their inverses by composing with the inverses on
opposite sides. Taking the $-s$ power proves \eqref{centrw09} for
$\varpi$ and hence for every $a$. This argument divides only after
passage to the product. It does not divide a Koszul operator by $p$
in the finite reduction rings.

\subsection{A sequence representing a local scalar}

Let $a\in F^\times$ and lift $\operatorname{rec}_F a$ to an element
$h\in G_F$. There exists a place index $\nu$ as in \S\ref{finiteobs09}
such that $\Phi_\nu$ is conjugate to $\iota_w(h)$ in $\Gamma_Q$ and
on $Y$, before any further scalar extension, one has
\begin{equation}\label{centraloff09}
            (-1)^N\mathcal T_{\nu,N}\simeq
                            \omega(a)^{-b_N^*} Z_w(a).
\end{equation}

We give the construction at every stage of the product. On the finite
idele group let $Z(z)$ be the action of a scalar idele by the same
rule as for $Z_w$. At a fixed stage choose a product $D$ of open
subgroups of the finite local unit groups acting trivially. Outside
$p$ and the moving places take all units. At a moving place take
principal units, whose scalar matrices are in $I_d$ by the unit
calculation of \S\ref{tamechart9}, so they already act trivially
before the tame quotient. At an ordinary place above $p$ the action
of scalar units factors through the character in \eqref{partialpar9}
and has open kernel. At a distinguished place use the scalar unit
formula before imposing weights, or the common congruence subgroup
in Lemma~\ref{cract9}. Thus this choice works on the terms of the
entire coefficient complex at that stage.

The quotient of finite ideles by $E^\times D$ is finite, by finiteness
of the class group \cite[Theorem~4.4]{MilANT} and finite index of
$D$ in the finite units. It is a quotient of the idele class group
by an open subgroup, taking the entire archimedean factor in the
kernel. Global reciprocity and existence
\cite[V, Proposition~5.2 and Theorems~5.3 and 5.5, pp.~178--179]{Mil}
give a finite abelian extension realizing this group. We invert both
Artin maps for the geometric convention. The image of our chosen $h$
in this quotient is the class of the local scalar idele $a$.

As in \S\ref{finiteobs09} take increasing initial segments of the finite quotient systems
for $\Gamma_Q$ with their specified realizations at the given stage.
This time the values to be matched are those of the fixed local
element $h$ itself, using the given local map into the global Galois
group at each stage. In particular they are automatically compatible
with the additional abelian extension just constructed. Apply
\cite[Theorem~8.31]{MilANT} to their finite Galois compositum over
$E$, choosing the inverse class for arithmetic Frobenius. Avoid the
level, all places over $p$, the ramified primes of the compositum and
all primes below the stage bound. This gives a prime whose geometric
Frobenius, with a suitable choice of lift, has the desired images.
Taking the first $i$ quotient systems at stage $i$ suffices since the fixed local
maps are used throughout. Thus $\Phi_\nu$ has the required conjugacy
class in the limit. At the stage itself the idele with uniformizer
at the chosen prime and one elsewhere represents the same class
modulo $E^\times D$ as the given scalar at $w$.

A principal scalar acts homotopically as the identity on both list
complexes of \S\ref{flagchains9}. Indeed in diagonal coinvariants
acting on the coefficient by the twisted action of $z\in E^\times$
is the inverse left action of the scalar $z$ on the lists. The corresponding vertex map
$L_z(g,\mathcal F)=(z^{-1}g,\mathcal F)$ is equivariant since $z$ is central,
and leaves every subspace in every flag unchanged. The homotopy
from the identity on lists to this map is
\[
        (v_0,\ldots,v_j)\longmapsto
           \sum_{i=0}^j(-1)^i
            (v_0,\ldots,v_i,L_z v_i,\ldots,L_z v_j).
\]
The alternating deletion differential gives $L_z-1$ after adding
the homotopy of the boundary, by cancellation of neighboring terms.
A common proper subspace remains common, so this works also on the
relative quotient. The homotopy is on the list factor alone and
passes through the coefficient complex with the total grading sign.
It may depend on the stage.

At the chosen prime, left scalar translation by its uniformizer is
exactly the single summand in \eqref{inversehecke9} with $i=N$.
The preceding paragraphs therefore identify it up to homotopy with
$Z_w(a)$ at each stage. After taking products and applying the
ultralimit on coefficients, the remaining scalar in
$(-1)^N\mathcal T_{\nu,N}$ is the limit of the residue cardinalities
to the power $b_N^*$. By applying the finite cyclotomic quotient systems to
$\Phi_\nu$ this limit is $\epsilon(\iota_w(h))^{-b_N^*}$, since
geometric Frobenius acts by the inverse residue cardinality on
$p$-power roots. This is $\omega(a)^{-b_N^*}$ by \eqref{cycnorm9},
proving \eqref{centraloff09}.

\subsection{Contraction of the identity to the local equations}
\sectionopening{In this subsection, we contract the determinant identity to the local equations before imposing $P_0$ (Proposition~\ref{trueDet09}).}

\begin{prop}\label{trueDet09}
Use a local system on $\mathcal R^+$ as in \S\ref{adj09} through
order $m$, and its global ideal $G_m$ in $\mathcal S^+$. Suppose
$f(I_m)\subset G_m$. Suppose $I_m$ is the intersection of kernels
of maps on $\mathcal T$ into local Artin algebras with $p$ invertible
satisfying the inertia weight equations, $W^m=0$ and admitting the
normalized matrix coefficient \eqref{coeff9} for every finite set
of signed operators on the specialized universal critical complex.
Then \eqref{localjetdet9} holds on $A/J_m^+$ in every distinguished
copy, before imposing $P_0$.
\end{prop}
\begin{proof}
Fix $w,a,h$ as above and take the index $\nu$ constructed for them.
For each of the maps, \eqref{centrw09} and \eqref{centraloff09}
give a scalar operator on cohomology. Applying \eqref{coeff9} just
to this operator gives
\[
             (-1)^N T_{\nu,N}-
                       \Delta_w(a)\theta_W(a)^s\in I_m .
\]
In the completed global solution ring of order $m$ the first term
maps to $\det x(\Phi_\nu)=\det c_w(h)$ by the conjugacy and intertwining matrix
relations. The two terms have equal images by hypothesis. In positive
orientation this gives exactly
\[
                \det U_w(h)=
                  \theta_W(a)\prod_i\delta_i(h)
\]
with $\delta_i$ the positive characters of \eqref{localjetdet9}.
Indeed on the negative side taking inverse transpose inverts the
determinant, compensating for $s=-1$ and inverting the characters.

The map from $A/J_m^+$ to the indicated completed ring is injective.
In fact it factors through its own completion, into which it injects,
and the completed global solution ring is obtained by adding free
variables by Lemma~\ref{indg09} in the enlarged setting. Thus the
identity already holds in the local quotient. To see it for the
whole local group, work modulo any power of the point ideal there.
All the characters, including the determinant, are continuous in
these finite-dimensional $D$-algebras by the presentation argument
of Lemma~\ref{ordfactor09}. Local reciprocity has dense image in
the abelianization by \cite[Theorem~2.1(1), p.~6]{Oh9} applied to
each finite abelian extension. This proves the identity for every
$h$ by \eqref{thetalt09} and continuity. Pass back to the local
quotient by Krull intersection.
\end{proof}

In particular, if the stated Artin points of the Hecke algebra and inclusions are given
at every order, the contractions of the $J_m^+$ to $\mathcal R^+$
contain the determinant relations defining $\mathcal R$. They
therefore give candidate quotients of $\mathcal R$ satisfying
\eqref{sourceflat09}. For one compatible system the same conclusion holds with such Artin points
only at unbounded orders, by reduction. On applying Theorem~\ref{compare09}
to these quotients, the period assertion on the indicated one-variable
jets is still required. The example at the end of \S\ref{obp09}
shows why the determinant calculation cannot supply it.

\section{Rational functions constant along the global variables}\label{vconst09}

We give a criterion for the descent in \eqref{descerr09}. Differentiating
in free coordinates after completion, even at a smooth rational point,
would only prove constancy over the completed base. To retain
rationality over the original local ring we use the special fibre at
the residual arc.

\subsection{A relative statement at the arc}

In this subsection return to the notation of Theorem~\ref{vers9} and
its proof. In particular $L$ is a complete local domain over
coefficient integers, $U=P/I$, $P=L[[Z_1,\ldots,Z_d]]$,
$R=U_{\mathfrak q_0}$ is the localization at the residual arc and
$B$ is the image of $U$ in $R$. A derivation $B\to B$ extends to
the fraction field by the quotient rule. We use all $L$-derivations,
i.e. those killing $L$.

\begin{thm}\label{arcconst09}
Under the assumptions of Theorem~\ref{vers9},
\[
 \{z\in\operatorname{Frac}B:\partial z=0\text{ for all }
                  \partial\in\operatorname{Der}_L(B,B)\}
                   =\operatorname{Frac} L.
\]
\end{thm}

\begin{proof}
The inclusion from right to left follows by the quotient rule.
Write $z=a/b$ with $a,b\in B$, $b\ne0$, and suppose
$b\partial a=a\partial b$ for all these derivations.

\emph{Relative directions on every specialization.}
Take $F_1,\ldots,F_r$ generating $I$ after localization as in
Lemma~\ref{jacreg9}. Their matrix of partial derivatives with
respect to the $Z_i$ has a minor $\Delta$ of size $r$ nonzero on
the arc. Indeed the derivations into its residue field constructed
in that proof kill $\mathfrak m_L P$ and factor through
$k[[Z_1,\ldots,Z_d]]$, with $k$ finite of characteristic $p$.
On this last ring every such derivation obeys the formal partial
derivative formula, without any continuity assumption. Write a
series as a sum of $Z^\beta$ times $p$th powers of series for
$0\le\beta_i<p$, using perfection of $k$. Both the derivation and
the formal partials kill the $p$th powers. The identity value matrix
on the $F_i$ thus proves the minor assertion.

Call the corresponding $r$ variables dependent. For each remaining
variable take a vector of increments equal to $\Delta$ on that
variable and zero on the other free variables. Solve for the
increments of the dependent variables by the adjugate so that the
directional derivatives of all $F_i$ vanish. The entries of these
vectors are in $P$. Applying them by formal partials and projecting
to $R$ kills $I$, since in the localization the $F_i$ generate $I$.
These derivations also kill the kernel of $U\to R$, by differentiating
a relation with a multiplier outside $\mathfrak q_0$. As their
values on $P$ are in the image $B$, they give $L$-derivations of
$B$. An empty minor is interpreted as one.

For any arithmetic point $l$ of $L$ use
$R_l=R\otimes_L\mathcal O_l$ and $B_l$ from the proof of
Theorem~\ref{vers9}. Thus $B_l$ is the image of
$U\otimes_L\mathcal O_l$ in the local domain $R_l$. Put $a_l,b_l$
for the images of $a,b$. Every $\mathcal O_l$-derivation of $B_l$
satisfies the formal partial derivative rule on the image of $P$.
Indeed a derivation of $B_l$ carries the $j$th power of its maximal
ideal to the $(j-1)$st, so is continuous, and the map from $P$
is local. Its vector of values on the $Z_i$ solves the same linear
equations after specialization. Since $\Delta$ is a unit in $R_l$,
this vector is a linear combination over $R_l$ of the specialized
vectors just constructed. Evaluation of the identity for $a,b$
at this point therefore gives
\[
           b_l \partial a_l=a_l\partial b_l
                    \quad(\partial\in
                    \operatorname{Der}_{\mathcal O_l}(B_l,B_l)).
\]
This uses only the specialized vectors on the presentation. An
individual derivation on $B$ need not descend to a derivation on
every quotient.

\emph{Constants in the specialized fraction field.}
Assume $b_l\ne0$, write $D_l=\operatorname{Frac}\mathcal O_l$
and $z_l=a_l/b_l$. The ring $B_l$ is a domain quotient of a
power series ring over $\mathcal O_l$ in finitely many variables:
the natural series map onto $B_l$ has compact image and contains the
images of $U$ and $\mathcal O_l$. For the former assertion on images
use specialization of the coefficients in $L$ and local continuity.
By the elimination argument of Lemma~\ref{normsub09}, $B_l$ is finite
over a power series subring $\mathcal O_l[[\mathbf t]]$,
$\mathbf t=(t_1,\ldots,t_{d'})$, where $d'$ may differ from $d$.
Each partial derivative on the subring extends to its fraction
field and then uniquely to $\operatorname{Frac} B_l$ by separability.
Indeed for an algebraic generator with minimal polynomial $P_x$
the required value is
$-(\partial P_x)(x)/P_x'(x)$ with the numerator differentiating
coefficients. Assigning this value kills the defining polynomial
and so defines a derivation on the extension. Clearing denominators
on finite module generators gives a nonzero multiple carrying
$B_l$ to itself.

It follows that all these extended partials kill $z_l$. Differentiate
its monic minimal polynomial over
$\operatorname{Frac}(\mathcal O_l[[\mathbf t]])$. The resulting
polynomial of smaller degree vanishes at $z_l$, hence is zero.
All coefficients are therefore constants. Embedding the base field
in the field of iterated Laurent series over $D_l$, the partial
derivatives are termwise and their common constants are $D_l$,
by characteristic zero and successive expansion from the outermost
variable. Thus $z_l$ is algebraic over $D_l$.

In fact $z_l\in D_l$. Let $\pi_l$ be the uniformizer. By the proof of
Theorem~\ref{vers9}, $\pi_l R_l$ is prime and the quotient remains
a domain after every finite extension of the residue field $k_l$.
For this last statement use that proof with each further finite
extension in place of $k_l$ in the special fibre. Hence the fraction
field of the quotient contains no elements algebraic over $k_l$
outside $k_l$. Otherwise a nontrivial finite extension of this finite
field inside the fraction field would split after tensoring with
itself, contradicting integrality after extension and localization.
Localize $R_l$ at $\pi_lR_l$. This is a discrete valuation ring:
it is a Noetherian local domain with nonzero principal maximal ideal,
and Krull intersection gives a finite order in $\pi_l$ for each
nonzero element. After multiplication by a power of $\pi_l$, the
element $z_l$ belongs to this valuation ring. Its residue is algebraic
over $k_l$, by scaling an annihilating polynomial to integral
coefficients with one unit coefficient. Hence this residue is in
$k_l$. Subtract a lift in $\mathcal O_l$, divide by $\pi_l$, and
repeat. Each new element is again integral in this valuation ring
and algebraic over $D_l$. The series of residue lifts converges in
$\mathcal O_l$ by completeness. The difference from the element we
started with lies in every power of the maximal ideal of the valuation
ring, so is zero. This proves the assertion.

\emph{Descent of the quotient.}
Set $\mathfrak m=\mathfrak m_L$. Choose elements $u_i$ of $R$
lifting a $k$-basis of $R/\mathfrak m R$, possibly infinite.
Their images are a free basis of $R/\mathfrak m^nR$ over
$L/\mathfrak m^n$ for all $n\ge1$. In fact the map from the free
module with these basis symbols is an isomorphism on every graded
piece for the $\mathfrak m$-filtration, by flatness of $R$ over $L$
and the choice of basis. The asserted isomorphism follows by
induction on the finite filtration. Thus the compatible coordinate
maps give $L$-linear maps $c_i:R\to L$ by completeness of $L$.
They separate elements since $\bigcap_n\mathfrak m^nR=0$.

After tensoring $c_i$ with $\mathcal O_l$ we obtain linear maps
$R_l\to\mathcal O_l$. If $b_l\ne0$, the equality $a_l=z_l b_l$
holds after inverting $p$ with $z_l\in D_l$, and if $b_l=0$ all
its coordinates are zero. Consequently for all $i,j$ the element
\[
                      c_i(a)c_j(b)-c_j(a)c_i(b)
\]
vanishes at every arithmetic point $l$ of $L$. It is zero by
Lemma~\ref{mark9}. Choose $j$ with $c_j(b)\ne0$. Applying every
coordinate to $c_j(b)a-c_j(a)b$ now proves it zero. Hence
$z=c_j(a)/c_j(b)\in\operatorname{Frac}L$, as desired.
\end{proof}

\subsection{Removing the other ordinary variables}

Return to the ring $C$ of \S\ref{succ09}. Denote by $T^\circ$ the
image of $T$ in its completion in characteristic zero at the tuple
$v$ of \S\ref{adj09}. This is a complete local domain, and
$(T^\circ)_{(v)}=A_0$ by injectivity of the localization into its
completion. Let $\mathfrak b$ denote the point ideal of $Q_0$ in $C$.
Use the same $X$ as in Lemma~\ref{coordF09}. The completion of $C$
there has the form
\begin{equation}\label{relcoord09}
                  \widehat C_{Q_0}=D[[X,Y,Z]]
\end{equation}
where in this display $Y$ denotes the parameters for the other
ordinary places, and $Z$ the remaining global parameters.
They can be chosen as increments of elements of $C$.

\begin{prop}\label{glconst09}
For a fraction $r\in\operatorname{Frac} C$, the following are equivalent.
\begin{enumerate}
\item $r\in\operatorname{Frac} A_0$.
\item Every $T^\circ$-derivation $C\to C$ kills $r$.
\item In \eqref{relcoord09}, every partial derivative of $r$ in $Y,Z$
is zero.
\end{enumerate}
\end{prop}

\begin{proof}
First identify the relevant global domain. Put
$M=T^\circ\widehat\otimes_{\mathcal O_D} L^o$. This is a domain
by the argument for the analogous product in \S\ref{globs09},
since each ordinary factor has a power series completion at its
rational point. Use \eqref{presg9} over $M$ on the independent
triangular local data and the same residual arc incident to $Q_0$.
The derivative hypothesis holds by Theorem~\ref{bothends9}, since
the local determinants kill torsion. The incidence is unchanged since
it concerns the specified matrices and polynomials at $Q_0$ and
the arc, and all these local representatives at $Q_0$ have exactly
their previous matrices. Thus Theorem~\ref{vers9} gives a domain
through $Q_0$. The solution ring over $M$ and $\mathcal S^{\rm ord}$
have the same local ring at this point since passing to the two
ordinary components leaves their localized rings unchanged. The
completion there is the power series ring \eqref{relcoord09}, by
Lemma~\ref{indg09}. As in Theorem~\ref{globalbranch09} the contracted
arc prime is a minimal prime and through $Q_0$ there is only one.
Consequently its domain is $C$. This also justifies the inclusion
of $T^\circ$ in $C$.

The implication from 1 to 3 follows from the choice of coordinates.
For 3 to 2 extend any such derivation to the localization $C_{\mathfrak b}$
by the quotient rule and then to the completion by continuity, since
differentiation decreases the ideal order by at most one. It kills
$D$ since it kills $\mathcal O_D$, and kills $X$, so it is a linear
combination of the indicated partials.

Suppose 2 holds. In particular every $M$-derivation kills $r$,
so Theorem~\ref{arcconst09} gives $r\in\operatorname{Frac}M$.
We explain why it is independent of $Y$ as a formal fraction.
Choose a finite variable presentation of $C$ over $T^\circ$ using
the other ordinary and global variables, subtracting their values
at $Q_0$. In the completion at $Q_0$ the presentation is over
$D[[X]]$, by the same translation and truncation as in
Proposition~\ref{charjac09}. Choose $Y,Z$ among the variables,
so that their increments are free parameters as in
\eqref{relcoord09}. As in Lemma~\ref{smoothball09}, choose relations
with a minor in the remaining variables invertible at the point,
generating the relations in the completion. Indeed replacing those
remaining variables by the relations gives a formal automorphism,
and the quotient by those relations alone already gives
$D[[X,Y,Z]]$ by the parameter description.

Use the adjugate construction in Theorem~\ref{arcconst09} for
this minor. The resulting relative derivations with values in $C$
annihilate the relations since they do so in the completion, into
which $C$ injects. In the completion they act by the partials in
$Y,Z$ times the minor. It follows that all these partials annihilate
$r$. This proves 3 from 2.

By expansion in iterated Laurent series in $Y$ over
$\operatorname{Frac}(D[[X]])$, the fraction $r\in\operatorname{Frac} M$
therefore has image in $\operatorname{Frac}(D[[X]])$.
Apply the analytic construction of Lemma~\ref{smoothball09} to
$L^o$ at its $\mathcal O_D$-valued point $o^0$, with parameters $Y$.
It gives a local map
\[
                L^o\longrightarrow\mathcal O_D[[Y']]
                   \qquad(Y=\varpi^aY')
\]
for a sufficiently large integer $a$. In fact the convergent
implicit functions there have coefficients in this ring after
the indicated dilation and constants equal to their original
integral point values. This induces
$M\to T^\circ[[Y']]$ by the completed product presentation.
The map is injective since after taking coefficients in $D[[X]]$
it is the original embedding into $D[[X,Y]]$ followed by the
invertible rescaling. Write $r=u/v'$ with $u,v'\in M$, $v'\ne0$.
In $\operatorname{Frac}(D[[X]])[[Y']]$ the images satisfy
$u=r v'$. Taking any nonzero coefficient of $v'$ as a series in
$Y'$ now expresses $r$ as a quotient of two elements of $T^\circ$.
Thus $r\in\operatorname{Frac} A_0$, proving 1.
\end{proof}

\subsection{A regularity criterion}
\sectionopening{In this subsection, we express the regularity criterion in terms of primes of $C$ (Corollary~\ref{regcrit09}).}

\begin{cor}\label{regcrit09}
For the criterion of Theorem~\ref{adjust09} it suffices, and
is necessary, that each $\mathcal E_m(F_i)$ is killed by the partial
derivatives in $Y,Z$ of \eqref{relcoord09} and belongs to
$C_{\mathfrak p}$ for every height one prime
$\mathfrak p\subseteq\mathfrak b$ of $C$.
\end{cor}
\begin{proof}
Elements of $A_0$ have these properties by Proposition~\ref{glconst09}
and $A_0\subset C_{\mathfrak b}$. Conversely the derivative condition
puts each fraction in $\operatorname{Frac} A_0$.
The ring $C_{\mathfrak b}$ is regular since it has the power series
completion \eqref{relcoord09}, by \cite[Remark~10.160.9]{StReg9}
and \cite[Lemma~15.45.4]{StDim9}. It is factorial by
\cite[Lemma~15.125.2]{StUfd9}. A fraction in lowest terms belonging
to all its height one localizations has unit denominator. Indeed an
irreducible factor would generate a height one prime, as is also clear
by factoring any nonzero element of a smaller nonzero prime.
Thus the fractions belong to $C_{\mathfrak b}$. For a quotient
$a/b$ with $a,b\in A_0$, pass to \eqref{relcoord09} and set
$Y=Z=0$ in the equality expressing divisibility of $a$ by $b$.
This gives divisibility in $\widehat A_0=D[[X]]$ and hence in
$A_0$ by Krull intersection on $A_0/(b)$.
\end{proof}

Here is one sufficient condition using only the Hecke ideals for the
regularity part. For each such $\mathfrak p$ write
$\mathfrak p_T=g_0^{-1}(\mathfrak p)$ with $g_0:\mathcal T\to C$
as in \S\ref{succ09}. It suffices to require
\begin{equation}\label{flatcod09}
        F_i\in (W)+I_{m+1}\mathcal T_{\mathfrak p_T}
                             \qquad(1\le i\le q).
\end{equation}
In fact in \eqref{errdef09} we can then use $u$ with
$g_0(u)\notin\mathfrak p$. On the Galois side the image of $G_m$
modulo $G_{m+1}$ is generated by $W^m$ after localization at the
point ideal of $Q_0$.
This follows from the reduction of \eqref{genlift09} and the
common presentation, by contraction from the completions in
Lemma~\ref{indg09}. The coefficient of that power is well defined
in $C_{\mathfrak b}$ by the colon identities. Dividing it by
$g_0(u)$ gives an element of $C_{\mathfrak p}$ as required.
One can also use the stronger condition that \eqref{flatcod09}
holds with $\mathfrak p=\mathfrak b$.

We have thus replaced rational descent and extension of infinitely
many local equations by differential and regularity conditions for a
finite list at each order. This does not yet show that the derivatives
of the actual Hecke discrepancies vanish.

\section{Scalar characters separating the marks}\label{marks09}

The next two sections study \eqref{mrk09} and \eqref{alttr09}.
The auxiliary primes required to separate prescribed group elements
can be supplied even with the restriction of
Proposition~\ref{preselect09}. The use of these characters on the
Hecke side will require an additional comparison in twice the rank.

Take $E=\mathsf E$ and the levels of \S\ref{fullord9} in the
application there, with \eqref{witness9}. We identify a level with
its set of moving places in $E$, including the whole sets above
the chosen places in $\mathsf F$. Use any collection of additional
places with the density property of that section. An avoidance
condition on finitely many place indices can be imposed by avoiding
the underlying sequences of rational primes. Fixed places can also
be avoided. All maps of Galois groups to $\Z_p$ in this section are
continuous homomorphisms to its additive group.

\begin{prop}\label{psmark09}
Fix a level $S$. Prescribe $\Z_p$-valued homomorphisms on the local
groups over $p$, and values in $\Z_p$ on geometric Frobenius at a
finite list of distinct tame place indices, possibly in $S$.
There is a level $T\supseteq S$ and a homomorphism
$\psi:\Gamma_T\to\Z_p$ inducing all the prescriptions up to one
common nonzero factor in $\Z_p$. At the listed tame indices $\psi$
can be taken zero on inertia. The new places may avoid any given
finite lists as above.
\end{prop}
\begin{proof}
Let $P$ be the set of listed indices outside $S$. In selecting
detecting primes only, allow ramification also at $P$. Thus take
the group $\widetilde\Gamma$ constructed as in \S\ref{moving9}
from the sets
\[
 S_i^*=\{v\mid p\infty\}\cup\{a_i:a\in S\cup P\}.
\]
The members of $P$ need not satisfy \eqref{deepq9}. The comparison
of finite quotients in Lemma~\ref{fintest9} and the bound for the number
of generators still apply, since the only local fact needed in
that bound is cyclicity of the image of tame inertia in a finite
$p$-group. The quotient systems used are also quotient systems of $G_E^*$ by the normal closure
argument of \S\ref{moving9}.

Select a finite enlargement $T$ by places away from $P$ such that
every continuous $\mathbf F_p$-character of $\widetilde\Gamma$
vanishing on the new Frobenii is a multiple of $\sigma$
of \eqref{sigmaeps9}. Indeed a character killing $\Delta$ restricts
on $G_{\mathsf L}^*$ to one factoring through its cyclotomic image.
There it is a multiple of $\sigma$ since that image is
$1+p\Z_p$ and $a=1$ in this application. After subtraction the
character vanishes since $[G_E^*:G_{\mathsf L}^*]$ is prime to $p$.
There are only finitely many characters, and the density hypothesis
detects each remaining one on a new Frobenius. We use the avoidance
condition throughout.

Write $C_T=\Gamma_T^{\rm ab}$ and use $V_S,Z$ as in
\S\ref{detlift9}. Consider
\[
     \alpha':V_S\oplus\Z_p^{P}\longrightarrow C_T
\]
given by the local maps and, on the last summands, by the indicated
geometric Frobenii. We claim that its kernel is exactly $Z$, with
zeros on $P$. Inclusion of $Z$ follows as for \eqref{divide9}.

For the converse take $h$ in the kernel and fix $j\ge1$.
By \eqref{idele9} at level $T$, using uniformizer powers at $P$,
there are eventually $x_i\in E^\times$ with the following properties.
\begin{enumerate}
\item Their local classes modulo $p^j$-th powers over $p$ and at
$S$ are those of $h$. At $P$ their valuations modulo $p^j$ are
the corresponding extra coordinates of $h$.
\item At $T\setminus S$ they are local $p^j$-th powers. Everywhere
outside $S_i^*$ their finite valuations are divisible by $p^j$.
\end{enumerate}
In fact the comparison at fixed exponent in the proof of
Proposition~\ref{splitdet9} applies directly at level $T$.
At the indices $P$ local units are killed. The uniformizer sign is
positive because both Artin maps were inverted in \eqref{idele9}.

The characters on $p$-th roots of the $x_i$ are unramified outside
$S_i^*$ and vanish locally at all detecting primes. As in the proof
of \eqref{divide9}, the resulting character of $\widetilde\Gamma$
is thus a multiple of $\sigma$, so eventually
$x_i=\zeta^e y_i^p$ for a generator $\zeta$ of
$\mu_{p^\infty}(E)$ and $y_i\in E^\times$. At the detecting primes
$y_i$ is a $p^{j-1}$-th power eventually, since $\zeta$ has
$p^j$-th roots there and all $p$-th roots of unity are
$p^{j-1}$-th powers there by \eqref{deepq9}. Off $S_i^*$ the
valuations are divisible by $p^{j-1}$. Repeating for the finitely
many successive exponents gives
$x_i=\zeta^{e'} z_i^{p^j}$ eventually. The root of unity has
valuation zero at $P$ and is a $p^j$-th power at $S$ eventually.
It follows that $h\in Z+p^j(V_S\oplus\Z_p^P)$ for every $j$.
This proves the kernel assertion by compactness.

On $V_S\oplus\Z_p^P$ take the sum of the prescribed maps at $p$,
the specified multiples of the first coordinates in \eqref{localflat9}
and the specified multiples of the coordinates at $P$. This kills
$Z$ and hence defines a linear functional on the image of $\alpha'$.
Extend after tensoring with $\Q_p$ by completing a vector space basis.
Since $C_T$ is finitely generated over $\Z_p$, one common power
of $p$ puts all values in $\Z_p$. This map is continuous, since
$p^j C_T$ is open for every $j$ by compactness and finite generation.
Pull back to $\Gamma_T$.
\end{proof}

\begin{cor}\label{mkval09}
For any finite set of marks of \S\ref{trid09} at pairwise distinct
place indices and any prescribed integers $c_\mu$, we can arrange
\[
      \psi(g_\mu)=u c_\mu,\qquad
      \psi|_{G_{E_v}}=0\quad(v\in V),\qquad 0\ne u\in\Z_p,
\]
after level enlargement with the same avoidance. For marks at tame
places we can arrange triviality on all decomposition groups above $p$
if there are no other marks.
\end{cor}
\begin{proof}
For $F^b I^e$ the unramified map taking $F$ to one gives the
nonzero value $b$. At $v\in V^o$ a nontorsion element has a nonzero
coordinate in the free part of the finitely generated abelian
pro-$p$ quotient. Take the product of the resulting nonzero values
and multiply each local map by the product of all the others times
$c_\mu$. Use zero elsewhere over $p$ and apply
Proposition~\ref{psmark09}. These prescriptions persist by inflation
to larger levels.
\end{proof}

\subsection{An intermediate Frobenius}

Fix all lifts of Frobenius and tame inertia compatibly as in
\S\ref{moving9}. For a mark whose index is outside the level, retain
the exponent of inertia in its description, using the identity for
inertia at this level. Thus the mark can always be read at larger
levels. The homomorphism
\[
           \pi_{TS}:\mathcal T_T\longrightarrow\mathcal T_S
                      \qquad (T\supseteq S)
\]
sets the extra $\eta$ equal to zero and takes the corresponding
$s_{a,i}$ to $(-1)^i T_{a,i}$. All other coordinates are unchanged.
This is well defined on every finite variable series ring by the
shifts and the character presentation in Lemma~\ref{unichar9}.
It is surjective, and takes every marked value to its value at $S$.

\begin{lem}\label{thirdmark09}
Let $T_1,T_2\supseteq S$ be levels with $T_1\cap T_2=S$. If two
marks $\mu_1,\mu_2$ have conjugate elements at $S$, there is one
off-level Frobenius mark $\lambda$ away from the union whose element
at $T_i$ is conjugate to that of $\mu_i$ for $i=1,2$.
\end{lem}
\begin{proof}
In $\Gamma_{T_1\cup T_2}$ let $H_i$ be the kernel to $\Gamma_{T_i}$.
Then $H_1 H_2$ is the kernel to $\Gamma_S$, by
Lemma~\ref{fintest9}. Indeed this product is a closed normal subgroup
by compactness and contains the inertia at every forgotten index and
maps trivially to $\Gamma_S$. Take lifts $x_1,x_2$ of the two marked
elements at the respective levels. Conjugate the second lift so the
images at $S$ agree. Write $x_1^{-1}x_2=h_1 h_2$ with $h_i\in H_i$.
Now $x_1 h_1=x_2 h_2^{-1}$ has the required images. Represent its
class by a single Frobenius as in \S\ref{finiteobs09}.
\end{proof}

The use of this lemma avoids prescribing two independent values
on the same local group. Also, the two marks need only agree up
to conjugacy at the original level.

\section{Two trace identities by rank doubling}\label{ranktr09}

Here we prove a conditional criterion for the trace relations used
in \S\ref{trid09}. It removes all the individual trace identities
from the hypotheses on the higher weight orders. Its hypotheses include
a compatibility of Hecke systems of different ranks, which is
stronger than compatibility of the reduced ordinary characters.

\subsection{The highest coefficient at a given order}

For any $r\ge1$ use $\mathcal T_{S,r}$ defined as in
\S\ref{finiteobs09}, with $r$ replacing $N$ in the number of
characters, the polynomials, indices and shifts. This uses just the
parameter presentation of Lemma~\ref{unichar9}, not a choice of
critical coefficient module in rank $r$. At a fixed level write
$\mathcal T$ temporarily for this ring. Take decreasing ideals
$I_a$ for $1\le a\le M$, $I_1=J$ prime, with
$\mathcal T/J$ of characteristic zero. Require
\begin{equation}\label{ijets09}
 \begin{gathered}
 I_a=\mathcal T\cap I_a\mathcal T_J,\quad
 W^a\in I_a,\quad J\mathcal T_J=(W)+I_a\mathcal T_J,\\
                    (I_{a+1}:W)=I_a\qquad (a<M).
 \end{gathered}
\end{equation}
The intersection means contraction and does not require injectivity.
Put $K=\operatorname{Frac}(\mathcal T/J)$.

For $1\le m<M$, $x\in I_m$, there are $b\notin J$ and $a\in\mathcal T$
with
\begin{equation}\label{lead09}
         bx-W^m a\in I_{m+1},\qquad
         L_m(x)=\bar a/\bar b\in K .
\end{equation}
Indeed, in $\mathcal T_J/I_{m+1}\mathcal T_J$ every nonzero element is
a unit times $W^j$, $0\le j\le m$. The power $W^j$ survives to order
$j+1$ by the colon identities. Thus the image of $I_m$ is $(W^m)$.
Cross-multiplication and the same identities give uniqueness of
$L_m(x)$, and $L_m(x)=0$ if and only if $x\in I_{m+1}$ by contraction.
Also $L_m$ is additive and $L_m(yx)=\bar y L_m(x)$.

Let $\psi:\Gamma_S\to\Z_p$ kill the distinguished local groups.
There is an $\mathcal O$-derivation $D_\psi$ on $\mathcal T$ with
\begin{equation}\label{tw09}
 \begin{aligned}
 D_\psi W&=0,&
 D_\psi\delta_{v,i}(g)&=\psi(\iota_v g)\delta_{v,i}(g),\\
 D_\psi c_i&=i\psi(F)c_i,&
 D_\psi\eta(X)&=\psi(I)(1+\eta(X))-\psi(F)(1+X)\eta'(X),
 \end{aligned}
\end{equation}
with notation as in \S\ref{trid09}. To construct it, work with a
square-zero variable $d$ and multiply each local character by
$1+d\psi$ restricted there. This preserves continuity, the character
relations, and the residue conditions for the local ring with $d$
adjoined. Substituting the stated increments times $d$ in all other
variables is also a local map, defined on each finite list by
completion there. These maps agree under inclusions, giving the
derivation. At off-level primes $I=1$ and the formula preserves
$\eta=0$.

For every mark one has
\begin{equation}\label{twmark09}
               D_\psi t_\mu=\psi(g_\mu)t_\mu .
\end{equation}
Indeed put $z=1+d\psi(F)$ and $w=1+d\psi(I)$. The transformed polynomial
is $z^r Q(Y/z)$, so identify its algebra with the old one by
sending the new variable to $zY$. In this identification the new
$1+\eta$ at $zY-1$ is $w(1+\eta(Y-1))$ by \eqref{tw09}. The trace
for $F^u I^e$ is multiplied by $z^u w^e$. The claim for the other
marks follows from the character formula.

If $D_\psi$ preserves all the $I_a$, it acts on $K$ and satisfies
\begin{equation}\label{twlead09}
                D_\psi L_m(x)=L_m(D_\psi x).
\end{equation}
This follows by differentiating \eqref{lead09}, or taking the
derivative of the expression of $x$ as $W^m(a/b)$ in the localization.
Thus the same eigenvalue is obtained on the highest coefficient of an
eigenvector.

\subsection{Comparisons to be tested in twice the rank}

Use a collection of indices $A$ for such systems, with ranks $r(A)$.
For each $A$ of rank $r$ we need a second index $B$ of rank $r$
and two indices $D_A,D_B$ of rank $2r$. The latter two correspond
to allowing a weight variation in the first or the second half,
respectively. All indices so used are included in the collection.
Only finitely many of them will be used for any one order and
starting index. Use subscripts for the system in question, such as
$I_{A,m}$, suppressing the level when it is fixed. Require that at
order one the marked values and $T(g)$ come from actual ordinary
matrix representations of the stated rank over fields extending
$K_A$. In particular both identities hold at order one. Assume
\eqref{ijets09} and stability under all \eqref{tw09} at each
required order.

We give precise conditions for a comparison. Require a common field
$K_*$ of characteristic zero with embeddings of $K_A$ and $K_B$ over
the coefficient ring. In the geometric application it would be the
function field of a locus with the distinguished local matrices of
the two halves identified, dominating both ordinary components.
Here and below field embeddings are used in taking the indicated
values in $K_*$. Write $H_B$ for an ideal of $\mathcal T_{S,r}$
contained in $J_B$ such that $W$, \eqref{mrk09} and \eqref{alttr09}
in rank $r$ vanish modulo $H_B$. For instance one can take the
ideal of equations on an ordinary family with more variable weights
whose specialization contains the indicated component.
Use $H_A$ in the same way.

Work in the tensor product over $\mathcal O$ of the parameter rings
for the total system and for the two halves. Superscripts $0,1,2$
denote the three images in this order. For $D_A$ form the ideal
$P_{A,a}$ generated by $I_{A,a}^1,H_B^2$ and the following equations.
\begin{enumerate}
\item $W^0=W^1$, and the characters of the total system are the two
ordered lists concatenated, in the order $A,B$.
\item At every tame index, $Q^0=Q^1 Q^2$, and the polynomial
$\eta^0(Y-1)$ reduces modulo $Q^j(Y)$ to $\eta^j(Y-1)$, $j=1,2$.
\end{enumerate}
Use $W^0=W^2$, $H_A^1,I_{B,a}^2$ for $P_{B,a}$ with the same ordering.
These definitions only involve ordinary ring operations in finite
lists at a time. Any identities obtained modulo $P_{A,a}$ or
$P_{B,a}$ persist if one uses a completed parameter ring for the
three lists.

In both products we have
\begin{equation}\label{tradd09}
                   t_\mu^0=t_\mu^1+t_\mu^2
\end{equation}
where notation on each side uses the indicated rank.
For tame indices this follows from the exact sequence for monic
polynomials $Q_1,Q_2$ over a ring $R$,
\[
 0\to R[Y]/Q_2\xrightarrow{\ \cdot Q_1\ }
              R[Y]/(Q_1 Q_2)\to R[Y]/Q_1\to0 .
\]
Monicity gives injectivity on the left. The sequence splits as
modules over $R$ since the quotient is free. Trace of multiplication
by a polynomial is additive by a block triangular matrix, and the
reductions of the inertia polynomials agree as required. No resultant
was inverted. The formula over $p$ follows by summation.

Consider elements $x$ of the total parameter ring that are polynomials
in marked values over $\mathcal O$, including $T(g)$ among the marks.
Use the same off-level choices in the three ranks. In particular
these polynomials are invariant under interchanging the two lists of
distinguished characters, since these characters occur in none of
the marks of \S\ref{trid09}.

\paragraph{Comparison of highest coefficients.}
Suppose $x\in I_{D_A,m}\cap I_{D_B,m}$ and
\begin{equation}\label{prodjet09}
      b_s x^0-(W^0)^m a_s\in P_{s,m+1}\qquad (s=A,B),
\end{equation}
where the $a_s,b_s$ use just factors 1 and 2 and the $b_s$ have
nonzero value in $K_*$. For elements of these two factors take
values by reduction modulo $J_A,J_B$ followed by the embeddings.
The comparison required is
\begin{equation}\label{jcmp09}
                \bar a_A/\bar b_A=\bar a_B/\bar b_B
                                           \quad\text{in }K_* .
\end{equation}
It suffices to require this for the two types of $x$ below.

\paragraph{Motion by characters.}
For the specified $\psi$ and finite set of marked indices $X$
require a derivation $\partial$ of $K_*$ restricting on $K_A$
to $c D_\psi$ for some $0\ne c\in K_*$, and on $K_B$ to
\[
                      \sum_\ell c_\ell D_{\psi_\ell},
                    \qquad c_\ell\in K_* ,
\]
a finite sum with each $\psi_\ell$ trivial at the distinguished
places and killing the marked elements at $X$. These are equalities
of derivations with values in $K_*$. In particular if the
$\psi_\ell$ vanish on the decomposition groups at $X$, this
requirement on their values is automatic.

\paragraph{Quantifiers on levels.}
Use a directed collection of levels ordered by inclusion.
The hypotheses on the systems and \eqref{jcmp09} are required
above some level for each index and order, uniformly in the
polynomials to be used. Require also, for $S$ sufficiently large
for this index and order, that at all higher levels $T$ under
consideration
\begin{equation}\label{decij09}
                  \pi_{TS}(I_{A,a}(T))\subseteq I_{A,a}(S).
\end{equation}
Assume that for any starting level sufficiently large for the index,
and then any finite list of marks at distinct indices and integers
as in Corollary~\ref{mkval09}, there is an enlargement giving both
the indicated prescription and the motion condition for the resulting
character, with $X$ the listed indices. The new places may be
required to avoid any further finite list. One may take such
enlargements above any specified threshold by first increasing
the starting level. In particular, after this increase two such
enlargements can be chosen with disjoint added sets, by avoiding
the first added set when choosing the second. The prescription alone
was proved in Corollary~\ref{mkval09}. Its combination with motion
is an additional hypothesis.

\begin{thm}\label{doubletr09}
Under the preceding hypotheses, for every index $A$ and every order
$a$ in the range considered, both \eqref{mrk09} and \eqref{alttr09}
hold modulo $I_{A,a}(S)$ at all sufficiently high levels $S$.
The level bound may depend on $a$ and $A$, but is independent
of all choices of marks and group elements.
\end{thm}

\begin{proof}
First prove \eqref{mrk09} by induction on the order simultaneously
for all indices. The assertion at order one follows by hypothesis.
Suppose it holds at $m$. Fix $A$ and take $S$ sufficiently large
for $A,B,D_A,D_B$, including the bounds for the induction hypothesis.
Only the indicated order and the next are involved. Write
$x=t_\lambda-t_\mu$ for a difference of conjugate marks at a
higher level $T$ where we have a motion as above with $X$ the
index of $\mu$ and $\psi(g_\mu)\ne0$. All four expressions in their
respective ranks vanish at order $m$. By \eqref{tradd09}, $x^0$
modulo $P_{A,m+1}$ equals the corresponding $x^1$ in the first
half, since the difference vanishes in the ordinary second half.
Likewise in the other product. Thus \eqref{lead09} in each varying
half gives \eqref{prodjet09}, and \eqref{jcmp09} gives
\[
                   L_{A,m}(x)=L_{B,m}(x)\quad\text{in }K_* .
\]
Here $x$ on the two sides uses rank $r$. By conjugacy any additive
character has the same value on $g_\mu,g_\lambda$.
By \eqref{twmark09} and \eqref{twlead09}, applying $\partial$ gives
$c\psi(g_\mu)L_{A,m}(x)=0$. Hence $x\in I_{A,m+1}(T)$.

Now take any two marks with conjugate elements at $S$. Choose
enlargements $T_i$ with disjoint added sets, each detecting the
$i$-th mark as above. Use Lemma~\ref{thirdmark09} to obtain
$\lambda$ after the choices of the characters and levels. At
$T_i$ apply the preceding calculation to $\lambda,\mu_i$.
By \eqref{decij09} both differences descend to $I_{A,m+1}(S)$.
Their subtraction proves the first assertion. This is why the
detection and motion need not be uniform over all the marks at
one fixed larger level.

For the second assertion, for a central function $t$ on a group
and an ordered tuple $(g_i)_{i\in H}$ on a finite ordered set put
\[
        A_H(t)=\sum_{\sigma\in\mathfrak S_H}\operatorname{sgn}(\sigma)
            \prod_{(i_1\cdots i_k)\text{ cycle of }\sigma}
                              t(g_{i_1}\cdots g_{i_k}) ,
        \qquad A_\varnothing(t)=1 .
\]
Two rules will be used. First, for $h=\min H$ we have
\[
 A_H(t)=t(g_h)A_{H-\{h\}}(t)
      -\sum_{j\in H-\{h\}}
           A_{H-\{h\}}(t)\big|_{g_j\mapsto g_h g_j}.
\]
Indeed $h$ is either fixed or inserted immediately before a unique
$j$ in a cycle of the smaller permutation, changing its sign.
Thus vanishing on all tuples of size $r+1$ gives vanishing in every
larger size. Second,
\begin{equation}\label{copr09}
             A_H(t+t')=\sum_{J'\subseteq H}
                         A_{J'}(t) A_{H\setminus J'}(t') .
\end{equation}
In the expansion the cycles assigned to $t$ cover exactly the set
$J'$ and the sign factors. The latter equality can also be used
before centrality is known by beginning each cycle with its least
index on both sides.

Induct again simultaneously on the order, starting at one.
Use the first assertion through $m+1$ for all four indices, by
increasing the threshold on $S$ beforehand. In $\Gamma_S$ take
any $r+1$ elements, and append $r$ identities. Put
$H=\{1,\ldots,2r+1\}$, $H_+=\{1,\ldots,r+1\}$. Represent the classes
of these elements by Frobenius marks at distinct off-level indices
as in \S\ref{finiteobs09}, using the freedom to avoid finitely many
previously chosen places. Enlarge to $T$ with motion for these
indices and
\[
        \psi(g_i)=u e_i,\qquad
        e_i=\begin{cases}1&i\in H_+,\\-1&i\notin H_+,\end{cases}
                      \qquad u\ne0 .
\]
Here choose $g_i\in\Gamma_T$ conjugate to the marked element with
image exactly the original $i$-th element of $\Gamma_S$, using
surjectivity of the quotient map. Any such conjugations leave all
character values unchanged. It is important to prescribe the
individual images, since products of representatives from specified
conjugacy classes need not have specified classes.

Write $\Phi_{J'}=A_{J'}(T(\cdot))$ for this tuple and the indicated
rank. Choose all the Frobenius representatives of products in the
cycle expressions once for the three ranks. By induction in rank
$2r$ at order $m$, $x=\Phi_H$ belongs to both total ideals at this
order. For $|J'|\ge r+1$, $\Phi_{J'}$ in rank $r$ belongs to
both half ideals at order $m$ by the first rule. In the product
with first half varying, \eqref{tradd09} and \eqref{copr09}
give
\[
 x^0\equiv
   \sum_{|J'|\ge r+1}\Phi_{J'}^1\Phi_{H\setminus J'}^2
                                  \pmod {P_{A,m+1}}.
\]
Indeed the omitted terms have at least $r+1$ arguments on the
ordinary side. The other product gives the reversed roles.

Apply \eqref{lead09} in each varying half, using a common denominator
by multiplication for the finitely many terms. These give
\eqref{prodjet09}. Consequently
\begin{equation}\label{weighted09}
 \sum_{|J'|\ge r+1} L_{A,m}(\Phi_{J'})\bar\Phi_{B,H\setminus J'}
 =
 \sum_{|J'|\ge r+1} L_{B,m}(\Phi_{J'})\bar\Phi_{A,H\setminus J'} ,
\end{equation}
where bars denote values on the indicated ordinary side in $K_*$.

Use the derivation $(cu)^{-1}\partial$ of the field. It kills the
rational numbers. By \eqref{twmark09} and \eqref{twlead09}, each
left summand is an eigenvector, allowing the zero vector, of weight
$\sum_{i\in J'}e_i$. Indeed the value of an additive character at
any cycle product is the sum on the cycle. Every character used on
the second half vanishes on all the $g_i$. In the same way the
right summands have weights $\sum_{i\notin J'} e_i$. The value $r+1$
is achieved only on the left with $J'=H_+$. Apply the polynomial
\[
                  \prod_{k=-(2r+1)}^r
                          \frac{X-k}{r+1-k}
\]
in this derivation to \eqref{weighted09}. It gives
$L_{A,m}(\Phi_{H_+})\bar\Phi_{B,H\setminus H_+}=0$.

The second factor is nonzero. Otherwise descend the equation at
order one for $B$ to level $S$ by \eqref{decij09}. All the
arguments of that factor map to the identity. By the marked
relations at $S$, every trace in it has value $r$. The first rule
above gives the value $r(r-1)\cdots 1=r!$, nonzero in characteristic
zero. This contradiction proves that $L_{A,m}(\Phi_{H_+})=0$.
Thus $\Phi_{H_+}\in I_{A,m+1}(T)$. Use \eqref{decij09} once more,
now for $A$ at order $m+1$. After descent all cycle products are
the requested ones by the choice of the lifts and the marked
relations at $S$. This proves \eqref{alttr09} at the next order.
\end{proof}

\subsection{A fixed level for all orders}

There is a further issue with the quantifiers in
Theorem~\ref{doubletr09}. Even when all orders are available, passing
to larger levels as $a$ increases does not itself prove all the
equations on one complex. The following argument for the trace
identities uses the separability in Proposition~\ref{preselect09}.

\begin{prop}\label{fixedtr09}
Fix $S$ and a rank $N$ system satisfying \eqref{ijets09} at $S$
with each $\mathcal T_{S,N}/I_a(S)$ Noetherian. Assume the ordinary
data there are given over an extension of $K$ by an actual
representation of $\Gamma_S$ spanning the full matrix algebra, and
the Frobenii for a collection of possible additional markings
have distinct eigenvalues there. Suppose that for each required
$a$ there is an enlargement $T$ using only these markings such that
\eqref{decij09} and both trace identities at order $a$ hold at the
higher level, with \eqref{decij09} interpreted as the inclusion
from this $T$ to $S$. Then both trace identities hold for all the
required orders at $S$.
\end{prop}
\begin{proof}
Set $R=(\mathcal T_{S,N}/I_a(S))_J$ using $J=I_1(S)$.
This is a local Artin $\Q$-algebra. Its maximal ideal is generated
by the nilpotent $W$, and every nonzero integer has nonzero residue.
The quotient before localization embeds in $R$ by contraction.
Compose $\pi_{TS}$ with the map to $R$. Its image is Noetherian
by surjectivity of $\pi_{TS}$. The two identities on $\Gamma_T$
hold for this map, and the residual trace is that of the inflated
ordinary representation. For the latter assertion, a Frobenius
mark at a place off $T$ remains one off $S$ and its conjugacy class
projects to the right class there.

Apply Lemma~\ref{psmat09} and the proof of
Proposition~\ref{allnoeth09} for this single map. After an injective
extension of $R$ there is a representation with the given trace.
It is continuous for the topology of the finite module spanned by
its matrices over the image ring. Here the Noetherian hypothesis is
used before passing to the fraction field of the ordinary component.
At each additional marking the matrices $F,I$ commute by
\eqref{localflat9}. The marked identities for $F^u I$ and $F^u$
give the same trace, since the added inertia polynomial has been
specialized to zero. The residual $F$ has distinct roots, so
Lemma~\ref{tamecomm09} gives $I=1$. Hence this continuous representation
factors through $\Gamma_S$ by Lemma~\ref{fintest9}.

Every mark at $S$ is the specialization of the corresponding mark at
$T$, including marks at the forgotten indices. Thus its value in the
extended ring is the trace of the indicated element of $\Gamma_S$.
This proves the first identity there, and the second follows from
the determinant calculation of \S\ref{trid09}. Injectivity gives both
in $\mathcal T_{S,N}/I_a(S)$.
\end{proof}

This argument uses no identification at positive weight order of the
Hecke equations with the global solution equations. In particular
it is available before the induction of Theorem~\ref{adjust09}.
It still requires the level inclusions, the comparison
\eqref{jcmp09} and motion for the enlarged systems when
Theorem~\ref{doubletr09} is used.

\section{Comparing coefficients on a divisor}\label{edgecmp09}

We give commutative algebra conditions implying the comparison
\eqref{jcmp09}. The same calculation will compare the discrepancies
\eqref{errdef09}. Passing between the ordinary domains and a divisor
requires care because the denominators in \eqref{lead09} need not
remain nonzero on that divisor.

\subsection{Regularity after localization}

Take rings $R,U$ with a map $f:R\to U$, and ideals $I_a,G_a$
satisfying \eqref{ijets09} through $m+1$ for the same element $W$
and its image, respectively. Write $J=I_1$, $Y=G_1$, $J=f^{-1}(Y)$,
$C=U/Y$, $K=\operatorname{Frac}(R/J)$, $L=\operatorname{Frac} C$.
For a prime $\mathfrak q\supseteq J$ say that division by the weight
is possible there through order $k$ if
\begin{equation}\label{divwt09}
                   J R_{\mathfrak q}
                       =(W)+I_k R_{\mathfrak q}.
\end{equation}
Use the corresponding convention for $U$.

Put $A_k(\mathfrak q)=R_{\mathfrak q}/I_k R_{\mathfrak q}$.
If \eqref{divwt09} holds, then for $1\le j\le k$ the kernel of
$A_k(\mathfrak q)\to A_j(\mathfrak q)$ equals $(W^j)$. Indeed for
$j>1$ write an element of the kernel as $Wz$ by reduction at order
one. The colon identity puts $z$ in the kernel at order $j-1$.
Iterate and use $W^j\in I_j$ for the reverse inclusion. Also the
top layer $(W^{k-1})$ is a free module of rank one over
$A_1(\mathfrak q)$ generated by $W^{k-1}$, again by the colon
identities. The localization $A_k(\mathfrak q)\to A_k(J)$ is
injective by contraction. Consequently $L_m(x)$ for $x\in I_m$ is
regular at $\mathfrak q$ if \eqref{divwt09} holds for $k=m+1$.
More precisely the expression \eqref{lead09} can then be obtained
with $b\notin\mathfrak q$.

For a prime $\mathfrak p$ of $C$ we also use $\mathfrak p$ for its
preimage in $U$. Write $A'_k(\mathfrak p)=U_{\mathfrak p}/
G_k U_{\mathfrak p}$. Assume $f(I_m)\subseteq G_m$ when discussing
the discrepancy. It is then given by \eqref{errdef09} for $x\in J$,
as the proof of independence there uses only the ideal conditions.
It is regular at $\mathfrak p$ if division by the weight is possible
in $U$ there and in $R$ at the inverse image, through $m+1$.
Indeed take $u$ in \eqref{errdef09} away from that inverse image
and use the calculation of the top layer for $A'_{m+1}(\mathfrak p)$.

\subsection{A branch with regular special values}

Fix a prime $\mathfrak p$ of $C$. Assume there is an $R$-algebra
$B$ with the following properties.
\begin{enumerate}
\item $W$ is a non-zero-divisor in $B$ and $I_a$ is the inverse
image of $W^a B$ in $R$ for $1\le a\le m+1$.
\item There is an injective $R$-algebra map
$\pi:B/WB\to C_{\mathfrak p}$ whose image is contained in $K$
inside $L$. We also write $\pi$ for the composite from $B$.
\item For the discrepancy assertion require in addition that $B$
is formally unramified over $R$. This means that two $R$-algebra
maps to a ring agreeing modulo a square-zero ideal must agree.
The same follows for nilpotent ideals by passing successively
through the quotients by their powers.
\end{enumerate}
The branch algebra $B$ need not admit any map to $C_{\mathfrak p}$
lifting these data to positive weight in advance.

\begin{lem}\label{branchlift09}
For $x\in I_m$ write $x=W^m z$ in $B$. Then
$L_m(x)=\pi(z)\in C_{\mathfrak p}$. Assume now $f(I_m)\subseteq G_m$,
formal unramifiedness as above and division by the weight in $U$
at $\mathfrak p$ through order $m+1$. There is a unique $R$-algebra
map
\[
               F:B\longrightarrow A'_m(\mathfrak p)
\]
reducing to $\pi$. For $x\in J$ write $x=Wz$ in $B$. Then
\begin{equation}\label{diverr09}
           f(x)-W\widetilde{F(z)}
                    = W^m\mathcal E_m(x)
                       \quad\text{in } A'_{m+1}(\mathfrak p),
\end{equation}
where the tilde denotes any lift from order $m$. The right side
uses the top layer identification. In particular
$\mathcal E_m(x)\in C_{\mathfrak p}$.
\end{lem}

\begin{proof}
For the first assertion insert $x=W^m z$ into \eqref{lead09} in
$B$ and cancel $W^m$ before reduction. To construct $F$, first
invert $R\setminus J$. For $k\le m+1$ we get an isomorphism
\[
              R_J/I_k R_J
                    \ \simeq\ (B/W^k B)_{R\setminus J}.
\]
Injectivity holds by the first property. At $k=1$ the target
embeds into $K$ and contains it by the second property. Surjectivity
follows for higher $k$ by writing an element as a lift of its image
at order one plus $W$ times another element, then repeating.

Thus $f(I_m)\subseteq G_m$ gives a map $F_0:B\to A'_m(Y)$
reducing to $\pi$ in $L$. Put $A=A'_m(\mathfrak p)$, viewed as a
subring of $A'_m(Y)$. By division by the weight,
\[
                A\cap W A'_m(Y)=WA
\]
since $A/WA=C_{\mathfrak p}$ embeds in $L$. Form
$D=A[F_0(B)]\subseteq A'_m(Y)$. There are two $R$-algebra maps
$B\to D/WD$. One comes from $F_0$, the other from
$\pi:B\to A/WA$. They agree after mapping to $L$. The kernel of
$D/WD\to L$ is nilpotent since its preimage in $D$ lies in
$W A'_m(Y)$ and $W^m=0$ there. Thus formal unramifiedness gives
equality. It follows that $D=A+WD$, hence $D=A$ by iteration.
This gives $F$ and the same unramifiedness gives uniqueness.

For the last claim the left side of \eqref{diverr09} dies modulo
$G_m$, so lies in the top layer, independently of the lift since
$W G_m\subset G_{m+1}$. To compute the coefficient take $u,s$ as
in \eqref{errdef09}. Since $ux-Ws\in I_{m+1}$ we have
$uz-s\in W^mB$. Hence $f(u)F(z)=f(s)$ at order $m$.
Multiplying the left side of \eqref{diverr09} by $f(u)$ therefore
gives $f(ux-Ws)$ at order $m+1$. Comparing at the generic point
proves the formula.
\end{proof}

For leading coefficients alone the containment in $K$ in the second
property can also be dropped. The first calculation in the proof
identifies $\pi(z)$ with the indicated fraction in $L$.

\subsection{Specializing to a product}

Let $P$ be a further $R$-algebra and $P_{m+1}\subset P_m$ ideals
in it. Use the same letters for their extensions to
$D=B\otimes_R P$. Fix a map $\theta:P\to k$, where
$k=\operatorname{Frac}(C/\mathfrak p)$, agreeing on $R$ with
reduction of $\pi$. Let $\mathfrak n$ be the kernel of the induced
map $D\to k$.
We will use two conditions in $D_{\mathfrak n}$,
\begin{equation}\label{edgcol09}
         (P_{m+1}:W^m)\subseteq\mathfrak n,\qquad
         (P_{m+1}:W)\subseteq P_m .
\end{equation}
Here the first is just survival of $W^m$ modulo $P_{m+1}$ in
this local ring.

\begin{prop}\label{edgejet09}
Under the hypotheses of Lemma~\ref{branchlift09} for the respective
assertions the following hold.
\begin{enumerate}
\item Assume the first condition of \eqref{edgcol09}. Let $x\in I_m$
and $a,b\in P$ with $bx-W^m a\in P_{m+1}$. Then
\[
        \theta(b)L_m(x)|_{\mathfrak p}=\theta(a) .
\]
The vertical bar denotes the value in $k$.
\item Assume the second condition of \eqref{edgcol09}. Take a local
ring $H$ with maximal ideal $(W)$, residue field $k$, $W^m\ne0$,
$W^{m+1}=0$. Take compatible maps over $R$
\[
      A'_{m+1}(\mathfrak p)\longrightarrow H,\qquad
      \theta^+:P\longrightarrow H
\]
preserving $W$, inducing the prescribed residue maps and with
$\theta^+(P_m)\subseteq(W^m)$. For $x\in J$, $u,s\in P$ satisfying
$ux-Ws\in P_{m+1}$ one has
\begin{equation}\label{edgerr09}
          \theta^+(ux-Ws)=W^m\theta(u)
                              \mathcal E_m(x)|_{\mathfrak p}.
\end{equation}
Again $W^m$ times a residue denotes the top layer element.
\end{enumerate}
\end{prop}
\begin{proof}
For part 1 write $x=W^m z$ in $B$. Thus $W^m(bz-a)\in P_{m+1}$ in
$D$. The first condition gives the result since $\pi(z)=L_m(x)$.
For part 2 write $x=Wz$. Use $F$ of Lemma~\ref{branchlift09}
and $\theta^+$ to obtain a map
\[
                       D_{\mathfrak n}\to H/(W^m).
\]
Indeed the two maps agree on $R$ and have the indicated reductions,
so all elements outside $\mathfrak n$ go to units. Now
$W(uz-s)\in P_{m+1}$ gives $uz-s\in P_m$ locally. Thus
$\theta^+(u)\widetilde{F(z)}-\theta^+(s)$ dies modulo $W^m$.
Multiply \eqref{diverr09} in $H$ by $\theta^+(u)$ to get
\eqref{edgerr09}.
\end{proof}

We specify how part 2 identifies the constituent discrepancy.
Use $R$ for the doubled ring and $P$ for the triple parameter
ring in \S\ref{ranktr09}, or an extension of it with the same
maps. Use $P_{s,a}$ for the product with constituent $s$ varying.
Take
\[
 F_{v,h}= T(\iota_v h)-\sum_j\delta_{v,j}(h)\qquad(v\in V),
\]
with the same Frobenius representative at the three ranks and
the appropriate range of $j$ each time. Enlarge the assumptions
on the ordinary ideals $H_s$ by requiring these expressions to
belong to them, as they do for actual ordinary representations with
these flags. Then $F_{v,h}^0-F_{v,h}^s$ belongs to the ideal of
product equations and the ordinary ideal on the other side by
\eqref{tradd09}. Here the superscript $s$ denotes the factor of
the varying constituent. This last observation uses only the
off-level Frobenius and the character sums, so is valid also at
the distinguished places omitted from \eqref{mrk09}.

Suppose the maps into $H$ respect those product equations and the
ordinary ideal exactly, and the map on the varying constituent
comes from its own generic Galois quotient at order $m+1$,
preserving $W$ and inducing a field embedding into $k$ at order
one. Here the constituent has its own $f_s,I_{s,a},G_{s,a}$ as
above and $f_s(I_{s,m})\subseteq G_{s,m}$. Then the condition on
$P_m$ in part 2 follows since the image of $I_{s,m}$ is in
$(W^m)$. Apply \eqref{edgerr09} with $u,s'$ from the constituent
expression \eqref{errdef09} for $F_{v,h}^s$. These satisfy the
required relation in $P$ by the observation about $F_{v,h}^0-F_{v,h}^s$.
The left side of \eqref{edgerr09} in $H$ is $W^m\theta(u)$ times
the constituent discrepancy. Since $\theta(u)\ne0$, we obtain
\begin{equation}\label{constedge09}
             \mathcal E_{D_s,m}(F_{v,h})|_{\mathfrak p}
                         =\mathcal E_{s,m}(F_{v,h})
                                      \quad\text{in } k .
\end{equation}
For this use of part 2 we need the inclusion on both sides through
$m$, with compatible Galois maps through $m+1$. We never assumed
the desired Hecke inclusion through $m+1$.

\section{Two flags and an invariant polynomial ideal}\label{shear09}

At the ordinary point where the two distinguished blocks agree,
an upper triangular change of basis preserves the ordinary flag.
It moves the equation for a second flag. We prove a way of
comparing the two kernels using this action. In particular no
convergent change of basis with a large $p$-adic denominator is
needed.

\subsection{Translation in one indeterminate}
\sectionopening{In this subsection, we use translation to test ideal membership after localization in one variable (Lemma~\ref{pencil09}).}

\begin{lem}\label{pencil09}
Let $(R,\mathfrak m)$ be a Noetherian local ring. For a collection
of pairs $X_i,\Delta_i\in R$ put
\[
       I(c)=(X_i-c\Delta_i)_i\subset R,\qquad
       I(Z)=(X_i-Z\Delta_i)_i\subset R[Z].
\]
Suppose there is an automorphism $\rho$ of $R[[z]]$, fixing $z$,
preserving $\mathfrak m R[[z]]$ in both directions, and satisfying
\[
              \rho(X_i)=X_i+z\Delta_i,\qquad
              \rho(\Delta_i)=\Delta_i .
\]
Its action on coefficients is allowed to be nontrivial. For
$f,c\in R$ fixed by $\rho$ one has
\begin{equation}\label{pencileq09}
             f\in I(c)\quad\Longleftrightarrow\quad
          f\in I(Z)R[Z]_{\mathfrak m R[Z]} .
\end{equation}
In particular on any subring fixed by $\rho$ the contractions of
$I(c)$ are independent of the fixed element $c$.
\end{lem}

\begin{proof}
If $f\in I(c)$, apply $\rho^{-1}$ to get $f\in I(c+z) R[[z]]$.
Reducing modulo $z^j$ and translating the indeterminate back gives
\[
                 f\in I(Z)+(Z-c)^j R[Z]\qquad(j\ge1).
\]
Use Krull intersection \cite[Lemma~10.51.4]{Krull9} on the quotient by $I(Z)$ after localizing
at $(\mathfrak m,Z-c)$, a maximal ideal. Thus $f$ belongs to the
localized $I(Z)$ there, and hence also after localization at the
smaller prime $\mathfrak m R[Z]$.

Conversely choose $u\in R[Z]\setminus\mathfrak m R[Z]$ with
$u f\in I(Z)$. Put $Z=c+z$ and apply $\rho$ to obtain
\[
                \rho(u(c+z)) f\in I(c) R[[z]] .
\]
The reduction of $u(c+z)$ in $(R/\mathfrak m)[[z]]$ is nonzero
by polynomial translation. Its image under $\rho$ still has
nonzero reduction, since $\mathfrak m$ is finitely generated and
$\rho$ acts by an automorphism on this quotient. Thus at least
one coefficient of $\rho(u(c+z))$ is a unit in $R$. Compare that
coefficient. The equality $\rho(f)=f$ ensures that it multiplies
$f$ itself, and gives $f\in I(c)$.
\end{proof}

Here is a useful check on the stability condition. Suppose $R$ is
the localization of a Noetherian ring $R_0$ at a minimal prime
$\mathfrak t$ over an ideal $I$, and we have a formal change of
variables on $R_0[[z]]$ fixing $z$, equal to the identity modulo $z$
and preserving $I R_0[[z]]$. It preserves
$\mathfrak t R_0[[z]]$. In fact the minimal primes over
$I R_0[[z]]$ are precisely the extensions of the minimal primes over
$I$. Each extended prime is prime by the power series description
of the quotient, and any prime over the extended ideal contains
one of them by contraction. Reduction modulo $z$ then distinguishes
these minimal primes. The change of variables induces one on
$R[[z]]$ with the required stability. Indeed every denominator
outside $\mathfrak t$ has unit constant term there, and extension
to series is unique by $z$-adic continuity, also for the inverse.

\subsection{Transport of the weight quotients}

We need more than \eqref{pencileq09} for the discrepancy. Suppose
$X_i,\Delta_i\in\mathfrak m$. Let $B_a\subseteq\mathfrak m$
be decreasing ideals of $R$ whose extensions to $R[[z]]$ are
preserved by $\rho$ in both directions. Take $W\in\mathfrak m$
fixed by $\rho$, and set
\[
                J_a(c)=B_a+I(c),\qquad S_c=R/J_1(c).
\]

\begin{prop}\label{flatpencil09}
For each $c\in R$ fixed by $\rho$ the following hold.
\begin{enumerate}
\item For $f\in R$ fixed by $\rho$, membership of $f$ in
$J_a(c)$ is equivalent to membership in $J_a(0)$.
\item If $S_0$ is regular local then $S_c$ is a domain.
\item Each of the following properties at $c=0$ implies the same
property at $c$.
\[
  (J_{a+1}(c):W)=J_a(c),\qquad
  W^a\in J_a(c),\qquad J_1(c)=(W)+J_a(c).
\]
\end{enumerate}
\end{prop}
\begin{proof}
Use the two local rings
\[
        S=R[Z]_{\mathfrak m R[Z]},\qquad
        P=R[[z]]_{\mathfrak m R[[z]]}.
\]
For each $c$ there are flat local maps $R\to P$ and $S\to P$
taking maximal ideals onto generators of the maximal ideal of $P$.
The first is the standard inclusion. For the second substitute
$Z=c+z$, then apply $\rho$. Indeed $R[[z]]$ is the $(Z-c)$-adic
completion of $R[Z]$ under the substitution, hence flat over it
by \cite[Lemma~10.97.2]{StCmp09}. Here $R[Z]$ is Noetherian by
the Hilbert basis theorem. For any ideal take the coefficients of $Z^j$ in
its members of degree at most $j$. These ideals form an
ascending chain in $R$. Lifts of finite generators through the
first stable index generate by cancellation of leading terms.
Localization preserves flatness, and a polynomial outside
$\mathfrak m R[Z]$ maps outside $\mathfrak m R[[z]]$ by the
argument of Lemma~\ref{pencil09}. Flatness of the first map follows
also by composition of the polynomial inclusion, completion and
localization without applying $\rho$.

The maps are faithfully flat. Indeed any nonzero module contains
a nonzero cyclic submodule, which stays nonzero under extension
since the map is local and still injects by flatness. Thus ideal
equalities can be tested after extension. Under the first map
$J_a(c)$ extends to the same ideal of $P$ as
$\mathcal J_a=(B_a+I(Z))S$ under the second, since
\[
           \rho(X_i-(c+z)\Delta_i)=X_i-c\Delta_i .
\]
For elements fixed by $\rho$ the two images are identical. This
proves part 1 by passage through $\mathcal J_a$. Flat extension
commutes with colon by a single element, by tensoring the kernel
of multiplication into the quotient by the ideal. This proves
part 3 by the same passage.

For part 2 use the associated graded rings of the quotients by the
ideals at order one. Under either flat local map the associated
graded ring after extension is obtained by extending the residue
field. In fact the maximal ideals extend to the maximal ideal
and flatness preserves the successive quotient sequences. For
$S_0$ this graded ring is polynomial on its degree one part by
\cite[Lemma~10.106.1]{StReg9}. The same holds for
$S/\mathcal J_1$ by passage to $P$ at $c=0$ and then for $S_c$
by passage to $P$ at $c$. Indeed being an isomorphism for the
natural map from the symmetric algebra can be tested after field
extension in each degree. Now any two nonzero elements of $S_c$
have nonzero initial forms by Krull intersection
\cite[Lemma~10.51.4]{Krull9}. Their product also has nonzero
initial form, proving the claim.
\end{proof}

\subsection{The two changes of local basis}

Here are the matrix computations giving the family in this lemma.
Use framed local representations in rank $2r$, with a separate
intertwining matrix at each distinguished place, before imposing a normalization
of the intertwining matrices. Write $s_v=1$ in the upper and $s_v=-1$ in the
lower orientation. In the latter case transpose the local matrices
for the computations, reversing the order in the multiplication
law. For each $v,g$ use blocks of size $r$ and write
\begin{equation}\label{halfmat09}
            M=\begin{pmatrix}A&X\\0&H\end{pmatrix},
                      \qquad \Delta=s_v(H-A) .
\end{equation}
The symbol $\Delta$ here is a matrix, unrelated to the group in
\S\ref{fullord9}. In the ordinary case $A,H$ are upper triangular.
At positive weight order only the block triangular shape displayed
is needed, with conditions internal to the two blocks.

The intertwining matrix convention is $x(g)j_v=j_v M$ in the upper orientation,
with $M$ replaced by $M^t$ in the lower. Set
\[
       U(a)=\begin{pmatrix}1&a\\0&1\end{pmatrix},
             \qquad D(a)=\begin{pmatrix}1&0\\a&1\end{pmatrix}
\]
in scalar blocks. A multiplier on the right of $j_v$ is used as
written at an upper place and transposed at a lower place. Right
multiplication by $U(-z)$ in this convention replaces $M$ by
$U(s_v z)M U(-s_v z)$. This fixes $A,H$ and takes
$X$ to $X+z\Delta$. It fixes the global matrices, the tame
data, the listed characters and $W$, hence fixes all Hecke
observables. Thus in the framed problem with independent
distinguished intertwining matrices this gives the formal automorphism of
Lemma~\ref{pencil09}. Its inverse uses $-z$. The ideals defined
by additional equations on the two diagonal blocks and marks
are preserved. The tied equations are $X=0$, $H=A$ at all
these places and elements, with equality of the corresponding
ordinary characters.

For the second change take $D(\lambda)$ as intertwining matrix multiplier in the
same convention, and interchange the two lists of distinguished
characters. With $l=s_v\lambda$ the transformed matrix is
\begin{equation}\label{turnlocal09}
 D(-l) M D(l)=
 \begin{pmatrix}
       A+lX&X\\
       l(H-A-lX)&H-lX
 \end{pmatrix}.
\end{equation}
When $\lambda$ is a unit, the lower left block vanishes precisely
for $X=\lambda^{-1}\Delta$. Then the diagonal blocks become $H,A$,
respectively. Thus the full second triangular conditions, with
the two block conditions exchanged, follow. Conversely the lower
left block equation is necessary. This is an identity of ideals
over the local ring, valid to every order, since multiplication by
$l$ is invertible. In the opposite change starting with the second
ordering the multiplier is $D(-\lambda)$. No equations on the
off-diagonal block other than those forced by the intertwining matrix and
representation laws have been imposed.

Suppose in particular that the equations of the framed deformation problem are defined over
$\mathcal O$ in a Noetherian ring, and localize at a minimal prime
over the tied ordinary equations where $p$ is a unit.
For $R$ take the localization with the shape \eqref{halfmat09}
at the distinguished places in this ordering and all the common
Galois, intertwining matrix and other local conditions. Take $B_a$ to impose the
ordinary or deformed conditions internal to the two halves and the
weight order. Thus the tied equations before localization are
$B_1+(X,\Delta)$, taking all entries and all $v,g$. Here ordinary
characters are read from the diagonals, so equality of the blocks
already gives equality of these characters. The stability check after
Lemma~\ref{pencil09} applies. Put $\lambda=p^e$, $e\ge1$.
The split equations are $J_a(0)$ and the equations of the two
flags with the specified change of basis are $J_a(1/\lambda)$.

\subsection{Divided matrix coordinates}

The same computation is valid in a chart which allows a cut
between adjacent rows. Here is the precise convention. Use
indices $1,\ldots,2r$, parameters $t_j$ for $1\le j<2r$ and
a matrix of entries $y$. Put
\[
      w_{ik}=\prod_{k\le j<i}t_j,\quad
      d=\prod_{j=1}^{2r-1}t_j,\quad
      M_t(y)_{ik}=w_{ik}y_{ik}.
\]
For this paragraph products of divided matrices are defined by
\[
 (y*y')_{ik}=\sum_h \frac{w_{ih}w_{hk}}{w_{ik}} y_{ih}y'_{hk}.
\]
The ratio denotes the polynomial obtained by monomial cancellation,
since every cut crossed downwards from $k$ to $i$ is crossed
downwards on at least one of the two steps via $h$. Thus $M_t$
preserves products. The matrix $M_t(y^t)$ of the transpose reverses
products, since $w_{ik}/w_{ki}$ is the quotient of the initial
products through $i-1$ and $k-1$ when the parameters are units.
In particular it is then conjugate by a diagonal matrix to
$M_t(y)^t$. The product identities and associativity hold before
inversion as polynomial identities over the integers with
indeterminate parameters. Use $M_t(y)$ for the positive computation
and $M_t(y^t)$ for the negative one. Thus the
actual local matrix in negative orientation in these coordinates
is $M_t(y^t)^t$, a multiplicative realization. A single list of
the $t_j$ is used at all the places.

One can keep scalar coordinates as well. Let $m_j(y)$ be the
trailing principal minor of $M_t(y)$ on indices $>j$. For extra
coordinates $e_j$ define
\[
                        a_j=m_j(y)-t_j e_j .
\]
Require $a_j$ to multiply under products. Explicitly set
\[
 e_j''=\frac{m_j(y*y')-m_j(y)m_j(y')}{t_j}
             +e_j m_j(y')+m_j(y)e_j'-t_j e_j e_j'.
\]
The first quotient is a polynomial, since modulo $t_j$ the lower
left rectangle across that cut vanishes in $M_t$. Associativity
again follows on first inverting the parameters. The identity
has $y=1$ and all $e_j=0$. A unipotent triangular matrix with
$e_j=0$ has each $a_j=1$ and its inverse in these coordinates is
the triangular inverse with zero $e_j$. This follows by the same
polynomial verification, using the finite geometric series for
the inverse.

At the generic tied prime require $p$ and all $t_j$ to be units.
The first change of basis is given in the divided entries themselves
by $U(-z)$ or its transpose. For the second one use
$\lambda=p^e d$. Below the block diagonal, at $(i+r,i)$ use
$p^e\prod_{j\notin[i,i+r)}t_j$ for $1\le i\le r$, transposing
this prescription in the negative case. Use zero extra scalar
coordinates for the two multipliers. These formulas give exactly
the two desired ordinary matrix multipliers under the appropriate
$M_t$ map. Thus we can make both changes in the original integral
matrix variables, before localization. Conjugation preserves all
$a_j$, as well as the determinant. On ordinary matrices at
elements of the local group with torsion abelian image, the
condition of diagonal characters trivial there makes all the
trailing minors one. Consequently if $a_j=1$ there, the further
conditions $e_j=0$ follow at the localized prime, also after
exchanging the flags. For the upper change, preservation of the
ordinary triangular conditions even before localization follows
by triangular multiplication, since $e_j''=0$ for two triangular
factors of the same orientation with zero extra coordinates.

On the tied locus the second change of basis and character permutation
give the original data modulo $p^e$. Indeed the marked character
lists are equal there, the global variables are fixed, and the
intertwining matrix multiplier reduces to one modulo $p^e$ in the divided
coordinates. The statement about local coordinates follows from
the polynomial law. It holds also for series in the integral
parameters, by the substitutions or by completeness and closedness
of the ideal $(p^e)$ in a complete Noetherian local ring of residue
characteristic $p$.

\subsection{Contractions and the ordinary component}

Here is a precise form in which the calculation applies. Use
a common Noetherian local ring of framed deformation data before prescribing
either of the two flags. Require $p$ to be in its maximal ideal.
In the undivided case put $d=1$. Suppose the two orderings have
the same tied equations after inverting $pd$, and that these
are exactly the conditions at order one for the chosen ordering
with the additional equalities $X=0$, $H=A$ at the distinguished
places. Let $\mathfrak t$ be a minimal prime over these equations
with $pd\notin\mathfrak t$. Suppose the framed deformation conditions apart
from the distinguished flags are preserved by the changes of
intertwining matrix described above. Use block conditions for the second ordering
obtained by interchanging the distinguished blocks of the first,
including at the higher weight orders under consideration. The
Hecke map reads the global parameters and marked characters as in
\S\ref{ranktr09}. Write $\sigma$ for the involution on the doubled
Hecke ring $R_H$ permuting the distinguished lists only.

For all sufficiently large $e$, the second change of basis together
with the permutation preserves $\mathfrak t$. To see this, invert
$pd$ temporarily. The tied conditions are preserved in both
directions since the common block diagonal matrix commutes with
the change of basis, and the scalar conditions are preserved. Hence
the inverse images of $\mathfrak t$ belong to a finite list of
primes, the contractions of the minimal primes of the tied ideal
there. If a prime $\mathfrak t'$ from this list occurs for
arbitrarily large $e$, every element of $\mathfrak t'$ belongs
to $\mathfrak t+(p^e)$ for those $e$, by the integral congruence
proved above. Thus $\mathfrak t'\subseteq\mathfrak t$ by Krull
intersection in the original quotient. Minimality after inverting
$pd$ and contraction give equality. This proves the assertion.

\begin{cor}\label{twokern09}
Localize the two ordinary problems as just specified at
$\mathfrak t$. Suppose the first split quotient $S_0$ of
Proposition~\ref{flatpencil09} is regular local. Then for large
$e$ the quotient at order one imposing both flags via the
change of basis $D(p^e d)$ is a domain. Its Hecke kernel equals
the first split Hecke kernel $\mathfrak q$, and the second
split Hecke kernel equals $\sigma\mathfrak q$. These kernels are
taken by contraction to $R_H$. If the first split system satisfies
the three properties in part 3 of Proposition~\ref{flatpencil09}
through order $m+1$, the two-flag system satisfies them also.
At each order considered, the Hecke kernels of the corresponding
Galois quotients in the two-flag and split problems agree in each
ordering, with $\sigma$ relating the two orderings.
\end{cor}
\begin{proof}
The upper change of basis acts on the localized data of the first
ordering. Take the entries of \eqref{halfmat09} simultaneously
as the pairs for Proposition~\ref{flatpencil09}, with the signs
shown there. The element $c=(p^e d)^{-1}$ is fixed by the upper
change. By \eqref{turnlocal09}, the two-flag equations in this
ordering cut out exactly $J_a(c)$. Apply all three conclusions
of the proposition. In the opposite ordering use $-c$ in its
place. The two versions of the two-flag quotient are identified
by the second change of basis, since the inverse uses
$D(-p^e d)$ and the localization prime is preserved. The map
intertwines the two Hecke maps by $\sigma$. Apply part 1 again
in the opposite ordering. The same proof of equality of the
contracted ideals applies at every order by part 1. Moreover, under
the three weight properties, each $J_a(c)$ is contracted from the
localization at $J_1(c)$. Indeed the filtration by powers of $W$
has successive quotients free of rank one over the domain $S_c$,
as in the calculation after \eqref{divwt09}. Hence multiplication by
any element outside $J_1(c)$ is injective on every layer and on
the quotient itself.
\end{proof}

The localization at the generic tied prime is important. This
argument does not assert flatness of a two-flag quotient along a
closed set where $d=0$. It identifies the Hecke kernels and
transfers the stated properties of the Galois equations at the
indicated localization. In particular it does not construct any
intersection of positive order Hecke systems.

\section{Specialization with equal distinguished blocks}\label{exch09}

We now derive \eqref{jcmp09} and its counterpart for discrepancies
from explicit local hypotheses. The role of two flags is to transfer
an equality from the generic split Hecke parameters to a locus
where two different constituents can be compared. First one must
extend the rational expressions to that locus.

\subsection{Domains and comparison at the split parameters}

Use the doubled systems $D_s$, $s=A,B$, of \S\ref{ranktr09}.
Write $R_H$ for the common doubled Hecke parameter ring,
$I_{s,a}^{+}=I_{D_s,a}$, $J_s^+=I_{s,1}^+$. Take maps
$f_s^+:R_H\to U_s^+$ to rings with Galois equations $G_{s,a}^+$
and ordinary domains $C_s^+=U_s^+/G_{s,1}^+$ as in
\S\ref{edgecmp09}. The superscript here indicates the doubled rank.
We assume the two systems satisfy \eqref{ijets09} through order
$m+1$, and $(f_s^+)^{-1}G_{s,1}^+=J_s^+$. When treating only
highest coefficients we need just the ordinary domains on the
Galois side. In discussing discrepancies we require also
$f_s^+(I_{s,m}^+)\subseteq G_{s,m}^+$.

Assume maps to a common Noetherian local domain of residue
characteristic $p$,
\[
                    \alpha_s:C_s^+\longrightarrow C_*,
                 \qquad \mathfrak z_s=\ker\alpha_s ,
                 \qquad K_*=\operatorname{Frac} C_* ,
\]
with $K_*$ of characteristic zero. Geometrically the target
imposes equality of the distinguished blocks and the vanishing
of the middle cut parameter. The associated ordinary components
are allowed to be different. Assume the following conditions.

\begin{enumerate}
\item The ring $(C_s^+)_{\mathfrak z_s}$ is regular local. Fix a
height one prime $\mathfrak p_s\subseteq\mathfrak z_s$ in each
$C_s^+$. Require the branch hypotheses of
\S\ref{edgecmp09} at $\mathfrak p_s$ for the assertion considered.
At all other height one primes contained in $\mathfrak z_s$ assume
\eqref{divwt09} for the Hecke ideals at their inverse images through
$m+1$. For discrepancies require also \eqref{divwt09} for the
Galois ideals at every such height one prime, including
$\mathfrak p_s$, through $m+1$.
\item Take a prime $\mathfrak q\supseteq J_A^++\sigma J_B^+$
of $R_H$, with $\sigma$ the exchange of the distinguished lists.
Put $\mathfrak q_A=\mathfrak q$,
$\mathfrak q_B=\sigma\mathfrak q$. Require \eqref{divwt09} for
$I_{s,a}^+$ at $\mathfrak q_s$ through $m+1$. In $(R_H)_{\mathfrak q}$
put
\[
                M_a=(I_{A,a}^++\sigma I_{B,a}^+)(R_H)_{\mathfrak q}.
\]
For highest coefficients require $W^m\notin M_{m+1}$. For
discrepancies require $(M_{m+1}:W)\subseteq M_m$.
\item For arbitrarily large positive integers $e$ assume there are
domains $D_e$, maps
\[
 \gamma_{s,e}:C_s^+\longrightarrow D_e,
                     \qquad \beta_e:D_e\longrightarrow K_* ,
\]
such that the two induced Hecke maps to $D_e$ agree after applying
$\sigma$ on the second side, with common kernel $\mathfrak q$.
For each $h\in C_s^+$ require
\begin{equation}\label{agree09}
                \beta_e\gamma_{s,e}(h)-\alpha_s(h)\in p^e C_* .
\end{equation}
\end{enumerate}

For the discrepancy comparison, require in addition local rings
$H_e$ with maximal ideal $(W)$, residue field containing
$\operatorname{Frac}D_e$
and $W^m\ne0$, $W^{m+1}=0$. The maps from $U_s^+$ to the residue
fields via $\gamma_{s,e}$ must lift to maps
\[
                      \Gamma_{s,e}:U_s^+\to H_e
\]
preserving $W$, agreeing on $R_H$ after applying $\sigma$ on the
second side, and killing $G_{s,m+1}^+$.

We explain the construction of these last maps in the setting of
Corollary~\ref{twokern09}. Assume the components used in $C_s^+$
are those obtained by localizing their ordinary equations at
the generic tied prime and contracting, and that the Galois ideals
under consideration die on the corresponding localized weight
quotients. For example, for an ideal contracted after localization
at the generic point of an ordinary component, the latter vanishing
at the tied prime follows if the weight division and colon properties
hold there and the reduction is a domain with this generic point.
Indeed the order filtration then has successive quotients equal
to the ordinary domain by the calculation following
\eqref{divwt09}. A multiplier nonzero on that domain is injective
on every quotient and hence on the filtered module.

Use the two-flag quotient of Corollary~\ref{twokern09} at order one
and take the two maps from the two orderings, the second with
the change $D(p^e d)$. For $D_e$ take just the subring generated by
the images of the two integral ordinary domains. On reducing at
the generic tied prime, this subring has image in the integral
tied domain inside its fraction field. Indeed the generators
come from integral coordinates by integral substitutions. Use
this reduction followed by imposing the extra middle cut to
obtain $\beta_e$, assuming that the integral tied domain maps
to $C_*$ by that specialization and gives the indicated $\alpha_s$
before the change of basis. This gives \eqref{agree09}. Restricting
to the subring is essential here, since the generic tied field
itself need not specialize to the middle cut.

For $H_e$ take the corresponding order $m+1$ quotient localized
at the generic point of its ordinary reduction. The asserted
properties follow from Corollary~\ref{twokern09}, including
survival of $W^m$ by the colon identities. Both changes read the
same global data, so give the required agreement on $R_H$.
This accounts for the two-flag maps, subject to the indicated
component and split hypotheses. The two assumptions on $M_a$
are instead assertions about Hecke equations. They would follow
from the colon identities on the sums localized at $\mathfrak q$
and the properness of $M_1$.

\subsection{Comparison of the rational functions}
\sectionopening{In this subsection, we compare the two rational functions on the common domain (Theorem~\ref{swapspec09}).}

\begin{thm}\label{swapspec09}
Under the corresponding hypotheses above let $x\in R_H$ with
$\sigma x=x$. Consider either
\[
 \begin{array}{lll}
    l_s=L_{D_s,m}(x) &\text{when}& x\in I_{A,m}^+\cap I_{B,m}^+,\\
    l_s=\mathcal E_{D_s,m}(x)&\text{when}&
                                  x\in J_A^+\cap J_B^+ .
 \end{array}
\]
In either case, viewed as a fraction on $C_s^+$, $l_s$ is regular
at $\mathfrak z_s$. The two values in $K_*$ are equal.
\end{thm}
\begin{proof}
At $\mathfrak p_s$ use Lemma~\ref{branchlift09}. At all other
height one primes under $\mathfrak z_s$ use \eqref{divwt09} and
the ensuing calculation. Therefore each fraction is regular at
$\mathfrak z_s$ by the same unique factorization argument as in
Corollary~\ref{regcrit09}. Write
\[
        l_s=a_s/b_s,\qquad a_s,b_s\in C_s^+,\qquad
                                 \alpha_s(b_s)\ne0.
\]
By \eqref{agree09}, $\gamma_{s,e}(b_s)$ is nonzero for all sufficiently
large $e$ under consideration. Otherwise
$\alpha_s(b_s)\in\bigcap_e p^eC_*$, which is zero by Krull intersection.

For highest coefficients take $u_s,v_s\in R_H$ with
\[
      u_s\notin\mathfrak q_s,\qquad
                 u_s x-W^m v_s\in I_{s,m+1}^+
\]
by \eqref{divwt09}. Apply $\sigma$ on the second side and
cross-multiply. Then
$W^m(v_A\sigma u_B-u_A\sigma v_B)\in M_{m+1}$. Since
$W^m\notin M_{m+1}$, the expression in parentheses belongs to
$\mathfrak q$. Hence the two ratios $v_s/u_s$ have the same
image in $\operatorname{Frac}D_e$. Each is the image there of
$a_s/b_s$, since after cross-multiplication the latter comparison
is an equality on $C_s^+$ by \eqref{lead09}.

For discrepancies take $u_s,v_s$ instead with
\[
       u_s\notin\mathfrak q_s,\qquad
                 u_s x-W v_s\in I_{s,m+1}^+ .
\]
We now get
\[
                    v_A\sigma u_B-u_A\sigma v_B\in M_m
\]
by the colon hypothesis. The common map on the localized Hecke
ring to $H_e$ exists since the residue kernel is $\mathfrak q$.
It sends $M_m$ into $(W^m)$. Indeed $f_s^+(I_{s,m}^+)$ belongs
to $G_{s,m}^+$, which is killed after multiplication by $W$ in
$H_e$, and the annihilator of $W$ there is $(W^m)$ by writing
a nonzero element as a power of $W$ times a unit. Thus $Wv_s/u_s$
has the same image on both sides. The two values of $x-Wv_s/u_s$
in $H_e$ are equal.

For lifts $\tilde a_s,\tilde b_s$ in $U_s^+$ the definition
\eqref{errdef09} gives
\[
   \tilde b_s f_s^+(u_s x-Wv_s)- W^m\tilde a_s f_s^+(u_s)
                                          \in G_{s,m+1}^+ .
\]
This holds first at the generic ordinary point, then by contraction.
Applying $\Gamma_{s,e}$ and comparing the top coefficients now
identifies the two images of $a_s/b_s$ as well.

In both cases we have equality of the cross-products in $D_e$.
Apply $\beta_e$ to that equality and use \eqref{agree09}. The
difference of the corresponding cross-products in $C_*$ belongs
to $p^e C_*$ for unbounded $e$. This calculation takes place before
inverting $p$. It gives zero by Krull intersection. Divide by
$\alpha_A(b_A)\alpha_B(b_B)$ in $K_*$.
\end{proof}

\subsection{Passing from the divisor to the constituents}

To use the theorem assume in addition that the product data at
$\mathfrak p_s$ specialize at $\mathfrak z_s$ with the following
compatibilities.
\begin{enumerate}
\item The two constituent parameter rings have maps to
$C_s^+/\mathfrak p_s$ giving the respective parts of $\theta$
in Proposition~\ref{edgejet09}. After passage to $C_*$ these are
the fixed ordinary maps with kernels $J_A,J_B$, independent of $s$.
\item For comparing discrepancies take also maps from the ordinary
domain of the varying constituent to $C_s^+/\mathfrak p_s$ inducing
the embedding in \eqref{constedge09}, and remaining injective on
composition to $C_*$. These maps on observables agree with those
just specified.
\end{enumerate}

\begin{cor}\label{bothcmp09}
Under these hypotheses and those of Theorem~\ref{swapspec09}, the
following conclusions hold with the corresponding data of
Proposition~\ref{edgejet09}.
\begin{enumerate}
\item Part 1 gives \eqref{jcmp09} for the polynomials in
\S\ref{ranktr09}.
\item Part 2, with the compatibility giving \eqref{constedge09}
for each $s$, gives
\begin{equation}\label{errsame09}
        \mathcal E_{A,m}(F_{v,h})=\mathcal E_{B,m}(F_{v,h})
                                      \quad\text{in }K_* .
\end{equation}
\end{enumerate}
\end{cor}
\begin{proof}
Use first the invariant polynomial $x$ of \eqref{prodjet09}.
By Proposition~\ref{edgejet09} its two highest coefficients on the
respective ordinary domains specialize at $\mathfrak p_s$ to the
values of the respective fractions in \eqref{prodjet09}. The
denominators of those fractions have nonzero images in $K_*$, so
are already nonzero on the divisors. The two highest coefficients
admit denominators avoiding $\mathfrak z_s$ by
Theorem~\ref{swapspec09}. Hence the cross-multiplied identity on
each divisor holds in $C_s^+/\mathfrak p_s$, and maps to an
identity in $C_*$. Apply the equality of the two values in the
theorem. This proves part 1.

For part 2 take the total $F_{v,h}$, which is fixed by $\sigma$
because $\sum_j\delta_{v,j}$ is fixed.
It belongs to both ordinary ideals by the ordinary triangular
condition. By \eqref{constedge09} its two discrepancies specialize
to the corresponding constituent discrepancies. Fractions from
the varying constituent have denominators remaining nonzero in
$C_*$ by the second compatibility. The identical cross-multiplication
argument proves \eqref{errsame09}.
\end{proof}

In particular the comparison in Theorem~\ref{doubletr09} uses
the embeddings determined by this same $C_*$. Motion in that
theorem must be established for these embeddings.

\section{A common weight direction from a map of complexes}\label{exth09}

We next reduce the two conditions on $M_a$ in
\S\ref{exch09} to a nonvanishing criterion. This step concerns actual
Hecke actions. The equality of Hecke kernels of the Galois
quotients in Corollary~\ref{twokern09} is not sufficient for it.

\subsection{The elementary length criterion}

Use the notation there and suppose
\begin{equation}\label{splitfirst09}
              M_1=\mathfrak q(R_H)_{\mathfrak q}.
\end{equation}
Assume the separate division conditions at $\mathfrak q_s$
through $m+1$. Then $M_a+(W)$ is the maximal ideal of
$(R_H)_{\mathfrak q}$ for every $a\le m+1$. If $W^m\notin M_{m+1}$
then
\begin{equation}\label{jointcol09}
                 (M_{a+1}:W)=M_a \qquad (1\le a\le m).
\end{equation}
Indeed put $D_a=(R_H)_{\mathfrak q}/M_a$. Each has maximal ideal
generated by $W$ and $W^a=0$. Also $W^{a-1}\ne0$ in $D_a$, for
otherwise $W M_j\subseteq M_{j+1}$ for the sums would contradict
survival at $m+1$. Thus $\dim W^iD_a/W^{i+1}D_a=1$ over the
residue field for $0\le i<a$. Multiplication
by $W$ from $D_a$ onto the maximal ideal of $D_{a+1}$ is a surjection
of modules of the same finite length, hence an isomorphism. This
proves \eqref{jointcol09} without assuming a compatible choice of
detecting maps at successive orders.

For survival it suffices to give a map from $R_H$ to a local ring,
with residue kernel $\mathfrak q$, in which $W^m\ne0$ and both
$I_{A,m+1}^+$ and $\sigma I_{B,m+1}^+$ vanish. This follows by
extension to $(R_H)_{\mathfrak q}$. A map into a discrete valuation
ring with $W$ a uniformizer and the two ideals mapping into
$(W^{m+1})$ also suffices by reduction.

\subsection{Reading a series from polynomial Hecke values}

We record an issue caused by passage to a point of characteristic
zero. A homomorphism to a local ring with $p$ inverted is not in
general continuous for the topology of the initial coefficient ring.

\begin{lem}\label{ptfinite09}
Let $R_H$ be the union of finite-list power series rings over the
coefficient ring $U$ of \S\ref{ranktr09}. Suppose $R_H/J_0$ is a
finite $U$-module for some ideal $J_0$. For any $a\ge1$ every
element of $R_H$ is congruent modulo $J_0^a$ to a polynomial in
the shifted operators with coefficients in $U$. Consequently two
homomorphisms to a Noetherian local ring taking $J_0$ into the
maximal ideal are equal if they agree on $U$ and on the operators.
\end{lem}
\begin{proof}
Fix a finite list containing all variables of the element. In the
corresponding series ring $P$ put $J'=P\cap J_0$. Then $P/J'$
is finite over $U$ as a submodule of $R_H/J_0$. Since $P$ is
Noetherian, $P/(J')^a$ is also finite by the filtration with
successive quotients finite over $P/J'$. The image of the
polynomials is a $U$-submodule. For a nonzero quotient
the structural map is local, and modulo the maximal
ideal of $U$ the quotient is a finite dimensional local
algebra. Its maximal ideal is nilpotent. Indeed its
powers stabilize and the stable power vanishes by
the finite generator determinant argument. Thus a
power of the maximal ideal of the quotient lies in
the extension of that of $U$. Truncation gives density
in the topology of the latter ideal. The image is
closed by Krull intersection for the finite $U$-module
obtained by dividing out the polynomial image.
This proof works also for a complete Noetherian local
coefficient ring with infinite residue field.
This proves the congruence. The maps therefore agree modulo every
power of the target maximal ideal. Use Krull intersection again.
\end{proof}

\subsection{Intersection detected by a map of positive degree}

We give the homological argument with cochain degrees. Take a
Noetherian local ring $(B,\mathfrak n)$ and proper ideals $I,I'$.
Put $M=B/I$, $D=B/I'$. Let $P,Q$ be resolutions of $M,D$,
respectively, by free $B$-modules in nonpositive degrees. A resolution
in this convention has cohomology only in degree zero, identified
by augmentation with the indicated module. We allow a common shift
of the original complexes before choosing this numbering.

\begin{lem}\label{meetext09}
Suppose $D$ is regular local, and $x_1,\ldots,x_c\in I$ are linearly
independent modulo $I'+\mathfrak n^2$ over the residue field.
Suppose there exists a degree $c$ map $\gamma:P\to Q$, satisfying
$d_Q\gamma=(-1)^c\gamma d_P$, which is not null-homotopic.
Then
\begin{equation}\label{extideal09}
        I+I'=I'+(x_1,\ldots,x_c)
                  =\{b\in B:b\gamma\text{ is null-homotopic}\}.
\end{equation}
In particular $B/(I+I')$ is regular local. If chain operators
$T,T'$ on $P,Q$ act on $M,D$ by scalars $v,v'$, and
$\gamma T$ and $T'\gamma$ agree up to homotopy, then $v,v'$ have
the same image in $B/(I+I')$.
\end{lem}
\begin{proof}
Write $\operatorname{Hom}^\bullet$ for the Hom complex using
products over source degrees, with differential on a map $u$ of
degree $j$ given by $d u-(-1)^j u d$. For a bounded above free
complex $P$, the Hom complex into an acyclic complex is acyclic.
Indeed given a cycle, construct a primitive beginning at the
largest source degree and proceeding downwards. After subtracting
the differential of the already chosen components, the value at
the next degree is a cycle in the target, by the cycle equation and
vanishing in preceding steps. Lift it through the target
differential on a free basis. This constructs the desired primitive
at every degree.

Consequently augmentation induces an isomorphism
\[
  H^j\operatorname{Hom}^\bullet_B(P,Q)
           \simeq E^j(D),\qquad
  E^j(V)=H^j\operatorname{Hom}^\bullet_B(P,V)
\]
for a module $V$ placed in degree zero. Indeed the augmentation
has acyclic kernel and gives a termwise surjective map of Hom
complexes. Also $E^0(V)=\operatorname{Hom}_B(M,V)$ and $E^j(V)=0$
for $j<0$. In particular, taking $Q=P$ in the argument shows that
a chain endomorphism of $P$ inducing zero on $M$ is null-homotopic.
Hence each $x\in I$ kills every $E^j(V)$, since multiplication
by $x$ can be taken on the source.

Put $D_i=D/(x_1,\ldots,x_i)$ and $D_0=D$. By extending the indicated
independent vectors to a system of minimal generators and applying
\cite[Lemmas~10.106.2--3]{StReg9}, each $D_i$ is a regular
local domain and multiplication by $x_{i+1}$ on $D_i$ is injective
for $i<c$. Apply $\operatorname{Hom}^\bullet_B(P,-)$ to the
resulting short exact sequence with cokernel $D_{i+1}$. Freeness
gives a short exact sequence of complexes, and the zero action of
$x_{i+1}$ on cohomology gives
\[
      0\to E^j(D_i)\to E^j(D_{i+1})\to E^{j+1}(D_i)\to0 .
\]
Here the connecting map is obtained by lifting a cycle and dividing
its differential by $x_{i+1}$. A different lift changes the
result by a boundary. If the result is a boundary the lift can be
corrected to a cycle, and any cycle killed in cohomology by
$x_{i+1}$ comes from this construction by reducing a primitive
of its multiple. This gives the asserted exactness.

Descending induction starting with the negative degrees of $D_c$
gives $E^j(D_i)=0$ for $j<c-i$. The same sequences then give
\[
       E^c(D)\simeq E^0(D_c)
          =\{y\in D_c:Iy=0\}.
\]
The class of $\gamma$ is nonzero here. Since $D_c$ is a domain,
$I$ must map to zero in $D_c$, and every nonzero class has
annihilator precisely $I'+(x_1,\ldots,x_c)$. Since the $x_i$ are
in $I$, this proves \eqref{extideal09}. For the operator assertion
choose lifts of $v,v'$ in $B$. Subtracting the corresponding
scalar multiplications from $T,T'$ gives null-homotopic maps
by the same augmentation argument. Thus their scalar difference
annihilates the class, proving the equality.
\end{proof}

In particular one may establish the required nonvanishing by a
nonzero map on cohomology after any common scalar extension of
the two complexes. A homotopy over $B$ would remain one after
tensoring. This criterion does not require flatness of that extension.
When the initial detected map is on larger complexes, the map
has to remain nonzero on the summands represented by $P,Q$.

\begin{prop}\label{comdvr09}
Use the assumptions of Lemma~\ref{meetext09}. Assume further
\[
 \mathfrak n=I+I'+(w),\qquad
     w,x_1,\ldots,x_c
              \text{ independent modulo } I'+\mathfrak n^2.
\]
Suppose there are homomorphisms
\[
                   h:R_H\to B/I,\qquad h':R_H\to B/I'
\]
in the two orderings. Require the following.
\begin{enumerate}
\item They take $W$ to the respective images of $w$. After composition
of $h'$ with $\sigma$, their residue kernels are $\mathfrak q$ and
they agree on $U$ after projection to $B/(I+I')$.
\item The values on the corresponding off-level operators are the
scalars of pairs of chain operators as in Lemma~\ref{meetext09}
intertwined up to homotopy by the same $\gamma$.
\item $R_H/\mathfrak q$ is finite over $U$.
\item $h(I_{A,m+1}^+)$ and $h'(I_{B,m+1}^+)$ are contained in
the respective ideals $(w^{m+1})$.
\end{enumerate}
Then $B/(I+I')$ is a discrete valuation ring giving a common
ring detecting survival of $W^m$.
\end{prop}
\begin{proof}
By \eqref{extideal09} the ring is regular local, its maximal ideal
is generated by $w$, and $w$ is nonzero there by independence.
It is a domain by \cite[Lemma~10.106.2]{StReg9}. Each nonzero
element is a power of $w$ times a unit by Krull intersection,
giving the discrete valuation assertion. In particular $w^m$
survives modulo $w^{m+1}$. The induced maps from $h,h'\sigma$
to this common ring agree on each operator by
Lemma~\ref{meetext09}. By Lemma~\ref{ptfinite09} they agree on
all of $R_H$. Apply the last hypothesis and the elementary
criterion above.
\end{proof}

The same proof permits the homomorphisms to be given only on
passage to the common ring if all four conditions are checked
there, using the reductions of the operator scalars. Also
finiteness in part 3 may be dropped when the two maps are known
to agree on all series in the common ring.

For a comparison that moves two lists of length $r$ past one
another at every distinguished place, there are $r^2$ adjacent
interchanges of different lists at each place. Each pair of
entries changes relative order once in the procedure moving
successive members of the second list to the front in their own
order. If an interchange at $v$ gives a map of degree $[E_v:\Q_p]$,
the resulting degree is
\[
                            c=r^2\sum_{v\in V}[E_v:\Q_p].
\]
This count explains the number of independent directions to
test in Lemma~\ref{meetext09}. It does not prove nonvanishing of
the composite. That nonvanishing on the indicated resolutions,
the required independent directions, the realization of the Hecke
ideals by the two scalar systems, and \eqref{splitfirst09} are
substantive additional requirements.

\section{Motion of the two constituents and descent of the discrepancy}\label{vert09}

We now give a differential criterion for the remaining constancy
in Corollary~\ref{regcrit09}. It is enough to lift infinitesimal
changes of the two global representations \emph{up to conjugacy}.
In particular there is no need to prescribe the derivatives of
their global bases or of their local intertwining matrices. We work with the
independent ordinary domains and the normalized system of
\S\ref{adj09}, using the same conventions for each constituent.

\subsection{Derivations preserving the two systems}

Write $\mathcal S=\mathcal S^+$ and use the notation of
\S\ref{err09}. Suppose $D$ on $\mathcal T$ and $\widetilde D$ on
$\mathcal S$ are derivations over the coefficient integers,
both killing $W$, with $\widetilde D f=fD$. Suppose they
preserve respectively $I_{m+1}$ and $G_{m+1}$ and the ordinary
ideals $J$ and $Y$. They act on the localizations and
$\widetilde D$ induces a derivation $\bar D$ on $L$.

\begin{lem}\label{twerr09}
If $f(I_m)\subset G_m$, then
\[
                 \bar D\mathcal E_m(r)=\mathcal E_m(Dr)
                       \qquad(r\in J).
\]
\end{lem}
\begin{proof}
The definition \eqref{errdef09} amounts to choosing
$a\in\mathcal T_J$ with $r-Wa\in I_{m+1}\mathcal T_J$ and reading
the coefficient of $W^m$ in $f(r-Wa)$ modulo the localized
$G_{m+1}$. Here $f$ extends since $J=f^{-1}Y$. Now $Da$ works
for $Dr$. If $f(r-Wa)=W^m b$ in the quotient, its derivative is
$W^m\widetilde D b$, which has the stated coefficient by reduction
modulo $Y$.
\end{proof}

Take $\psi:\Gamma_S\to\Z_p$ continuous and additive, zero on the
distinguished local groups. The operator $D_\psi$ of \eqref{tw09}
has a lift as above on the Galois side. Indeed use $e^2=0$ and
replace $x(g)$ by $(1+e\psi(g))x(g)$ in \eqref{presg9}. Multiply
the $c_v$ by the same restricted factors, leaving $j_v$ fixed.
This is the identity on the whole distinguished base $\mathcal R^+$,
and preserves triangularity and triviality on torsion of the diagonal
characters at $V^o$. Equation~\eqref{frcond9} persists. For
\eqref{inceta9} make the substitution for $\eta$ in \eqref{tw09}.
At $X=x(F)-1$ the increment of the argument is
$e\psi(F)(1+X)$, cancelling the derivative term and leaving the
factor $1+e\psi(I)$ on $1+\eta$. The substitution stays within
the degree bound. The signed coefficients of the characteristic
polynomial transform with the stated powers. This proves the
compatibility with $f$ on all observables and hence on the series
in any finite list. All these substitutions are continuous local
maps with square-zero increments.

There are also changes of basis with $D=0$ on $\mathcal T$.
Conjugate $x$ by $1+eB$ and multiply every $j_v$ by $1+eB$ on
the left. Independently one can multiply $j_v$ by $1+eU_v$ on the
right, conjugating $c_v$ by its inverse. At $v\in V$ use scalar
$U_v$ and at $v\in V^o$ arbitrary triangular $U_v$ of the same
orientation. Thus the distinguished base and all observables are
fixed. It suffices to take elementary directions over the coefficient
integers.

Each of these Galois derivations preserves $G_a$ at all the orders
defined by contraction from the completions at $Q_0$. In fact it
fixes the distinguished local equations, extends by the quotient
rule to the local ring at $Q_0$, and then to the completion because
it lowers the order in the maximal ideal by at most one. This also
proves the assertion for $Y=G_1$. No fixed point condition on
the derivative at $Q_0$ is needed.

Assume $I_{m+1}$ stable under the specified $D_\psi$. At $v\in V$,
$D_\psi F_{v,h}=0$ by \eqref{twmark09}, using the fact that the
element marking the first term in \eqref{Fdis09} is conjugate to
$\iota_v(h)$. Thus Lemma~\ref{twerr09} shows that the rational
function $\mathcal E_m(F_{v,h})$ is killed by both the scalar
twist and all the changes of basis above.

\subsection{A criterion using only global traces}

Let $C\hookrightarrow C_*$ be an injective local map to a complete
Noetherian local domain with fraction field $K_*$, of characteristic
zero. We view functions on $C$ in $K_*$. A derivation $d:C\to K_*$
over the coefficient integers is called bounded if
$c\,d(C)\subseteq C_*$ for some $0\ne c\in C_*$. Then $cd$ is
continuous, since the image of the $j$-th power of the maximal ideal
lies in the $(j-1)$-st power of the target maximal ideal for $j\ge1$.
The quotient rule determines the value on any fraction.

\begin{prop}\label{kertr09}
Assume the full global and local spans and the distinct tame
eigenvalues of Proposition~\ref{preselect09}, hence also their
generic versions. Let $d:C\to K_*$ be a bounded derivation that
kills all the distinguished local matrices. Suppose for each $g$
\[
        d\tr x(g)=\sum_j a_j\psi_j(g)\tr x(g),\qquad a_j\in K_*,
\]
with finitely many characters as above, all zero at the
distinguished places, whose derivations preserve $I_{m+1}$ by \eqref{tw09}.
Then $d$ kills every $\mathcal E_m(F_{v,h})$, assuming the
hypotheses of \S\ref{err09} through order $m+1$ and
$f(I_m)\subset G_m$.
\end{prop}

\begin{proof}
Subtract the same linear combination of the lifted scalar
derivations. This retains boundedness and the vanishing on
distinguished matrices, so by Lemma~\ref{twerr09} it suffices
to treat zero on the right.

We first show that $\dot x(g)=d x(g)$ is $[B,x(g)]$ for one
matrix $B$ over $K_*$. If $\sum b_g x(g)=0$ is a finite relation
over $K_*$, then
\[
  \tr\left(\left(\sum b_g\dot x(g)\right)x(h)\right)
       =\sum b_g\,d\tr x(gh)-\tr\left(\left(\sum b_g x(g)\right)
                                                \dot x(h)\right)=0 .
\]
The trace pairing is perfect on the full matrix algebra. Consequently
$x(g)\mapsto\dot x(g)$ extends to a $K_*$-linear map $\partial$
of that algebra, a derivation by the product identity on group
elements. With matrix units $e_{ij}$ take
$B=\sum_i\partial(e_{i1})e_{1i}$. Indeed
$Be_{jk}=\partial(e_{j1})e_{1k}$ and expanding
$\partial(e_{jk}e_{i1})$ shows
$e_{jk}B=\partial(e_{j1})e_{1k}-\partial(e_{jk})$.
Subtract this infinitesimal change of basis, as a linear combination
over $K_*$ of the elementary ones.

Now $\dot x=0$. At each tame marking differentiation of
\eqref{inceta9} gives $\dot\eta(x(F)-1)=0$, which forces
$\dot\eta=0$ by the degree bound and distinct eigenvalues.
At $v\mid p$ set $U_v=j_v^{-1}\dot j_v$. By \eqref{frcond9}
\[
                         \dot c_v(g)=[c_v(g),U_v].
\]
At a distinguished place $U_v$ therefore commutes with the
whole triangular algebra, hence is scalar by first commuting
with the diagonal units and then with the adjacent units.
At the other places the commutators with all triangular matrices
are triangular in the given orientation. Using the diagonal units
shows that $U_v$ itself is triangular in that orientation.
Subtract the right changes of basis for these $U_v$.

We are left with zero on $x,j_v,c_v$ and the tame data. The marks
also have derivative zero since in the ordinary ring they are read
from the diagonals. This includes the negative orientation by
inverse transpose. The divided variables are determined after
multiplication by a nonzero constant and the weight parameter $W$ is
zero on $C$. These data generate the ordinary ring topologically.
After clearing finitely many further denominators, continuity
therefore proves that the remaining derivation is zero. All the
subtracted changes of basis kill the discrepancies, as required.
\end{proof}

One useful source of the characters in this proposition is a
continuous additive homomorphism $\psi:\Gamma_S\to C_*$ vanishing
on specified subgroups. It is a finite linear combination over
$C_*$ of continuous $\Z_p$-valued homomorphisms vanishing on the
same subgroups. Indeed the additive target is pro-$p$, by its
finite local quotients. The maximal abelian pro-$p$ quotient of
$\Gamma_S$ modulo the closed images of the subgroups is a
finitely generated $\Z_p$-module by \eqref{genGamma9} and the
finite quotient argument following \eqref{presg9}. A continuous
homomorphism out of it is $\Z_p$-linear by density, and kills
torsion. Use a basis of the free quotient. The same conclusion
over $K_*$ holds if one denominator makes $\psi$ a continuous map
to $C_*$.

\subsection{A sufficient lifting condition}

Use $\iota_s:C_s\hookrightarrow C_*$ for the ordinary embeddings
in Corollary~\ref{bothcmp09}, $s=A,B$. Put $L_s=\operatorname{Frac} C_s$.
These contain the fields of ordinary observables $K_s$ from
\S\ref{ranktr09}. To avoid imposing conditions on the choice of
global bases we formulate the lifting condition in traces.
For every $T^\circ$-derivation $d:C_A\to C_A$ require a derivation
$\partial:C_*\to K_*$ over the coefficient integers, bounded on
both $C_s$, killing the entries of the distinguished matrices of
both constituents. With the embeddings understood, require
\begin{equation}\label{movcond09}
 \begin{aligned}
  \partial\tr x_A(g)&=u\,d\tr x_A(g),& 0\ne u&\in K_*,\\
  \partial\tr x_B(g)&=\psi(g)\tr x_B(g)
 \end{aligned}
\end{equation}
for all $g$. Here $\psi$ is a finite linear combination over $K_*$
as in Proposition~\ref{kertr09} for $B$. In the case of tied
distinguished matrices, vanishing on one of the two copies suffices.

\begin{thm}\label{vertical09}
Assume \eqref{errsame09} for the required $F_i$, with the
hypotheses on both systems in Proposition~\ref{kertr09}.
Under \eqref{movcond09}, all $\mathcal E_{A,m}(F_i)$ belong to
$\operatorname{Frac} A_0$ for $A$. If also \eqref{flatcod09}
holds there and the hypotheses of Theorem~\ref{adjust09} hold
for $A$, there is a unique correction of the local ideal giving
the next global inclusion for $A$.
\end{thm}
\begin{proof}
Apply Proposition~\ref{kertr09} to $\partial|_{C_A}-u d$ and
$\partial|_{C_B}$. Differentiate \eqref{errsame09} by the quotient
rule. The result is $u\,d\mathcal E_{A,m}(F_i)=0$ in $K_*$.
Cancel $u$ and use injectivity. Proposition~\ref{glconst09}
proves the first assertion. Now use Corollary~\ref{regcrit09}
and Theorem~\ref{adjust09}.
\end{proof}

In this proof it suffices to test the finitely many derivations
obtained from the Jacobian minor in the proof of
Proposition~\ref{glconst09}. Their extensions to \eqref{relcoord09}
are a common nonzero multiple of the relative partial derivatives.
The condition for the trace identities in \S\ref{ranktr09} also
follows from \eqref{movcond09} for the specified scalar $d$ if
the characters in $\psi$ kill the additional marks required there.
Indeed the proof of Proposition~\ref{kertr09} decomposes the two
differences of derivations into changes of basis on the ordinary
domains. Such changes are zero on all the observables. The
derivation $\partial$ extends to $K_*$, giving precisely the
required motion on the two $K_s$.

\begin{lem}\label{minmotion09}
Let $L_0$ be a common subfield of $L_A,L_B$ with coincident
embeddings in $K_*$ and killed by all the $d$ under consideration,
containing the coefficient field. If the kernel of
\[
             L_A\otimes_{L_0} L_B\longrightarrow K_*
\]
is a minimal prime, then \eqref{movcond09} holds with $u=1$ and
$\psi=0$. Here the $d$ kill the distinguished matrices on $A$.
\end{lem}
\begin{proof}
On this tensor product use $d\otimes 1$, differentiating only
the first argument. Every derivation of a $\Q$-algebra preserves
its minimal primes. Indeed localize at such a prime. Each element
$x$ of the maximal ideal then has $x^n=0$ for some $n$, since
the nilradical is the intersection of primes. Equivalently a
nonnilpotent element could be inverted leaving a nonzero ring,
and contracting a maximal ideal would supply a prime avoiding it.
Differentiate $x^n$ a total of $n$ times. Modulo $(x)$ the only
surviving term is $n!(dx)^n$. Thus $dx$ lies in the maximal ideal
and contraction proves the assertion. Our derivation descends to
the image and extends to its fraction field. Extend further to
$K_*$ by assigning derivative zero on a transcendence basis and
using separability on the algebraic extension. Explicitly for a
root $b$ with minimal polynomial $P$, the value
$-(dP)(b)/P'(b)$ makes the differentiated relation hold and
gives the unique extension, so the extensions agree on overlaps.
The resulting derivation on $C_*$ is bounded on each constituent
because there its restrictions are $d$ and zero.
\end{proof}

This last criterion is optional. Coincidence of the distinguished
data alone does not prove its minimal prime hypothesis. For example,
identifying two copies of a transcendental parameter over $L_0$
kills their difference in the tensor product of two rational
function fields, a domain in which that difference is nonzero.
The next argument instead examines simultaneous lifting of the
tangent vectors needed for \eqref{movcond09}.

\section{The obstruction for two adjacent blocks}\label{hc09}

Here we prove a cocycle calculation for the specialization where
all the parameters separating consecutive indices are zero. The
two rectangles on opposite sides of the cut are both needed in
this calculation. Keeping just the usual upper triangular matrices
would discard one of them.

\subsection{The algebra at zero}

Over a commutative ring use the free module $\mathcal D_n$ of
pairs $(x,u)$, with $x$ an $n\times n$ array and
$u=(u_1,\ldots,u_{n-1})$ scalars.
The product $(w,b)=(x,u)(y,v)$ is given by
\begin{equation}\label{dzero09}
 \begin{split}
 w_{ij}&=\sum_{\min(i,j)\le k\le\max(i,j)}x_{ik}y_{kj},\\
 b_i&=x_{i+1,i+1}v_i+u_i y_{i+1,i+1}+x_{i+1,i}y_{i,i+1}.
 \end{split}
\end{equation}
The upper and lower triangular parts multiply separately with
common diagonals. For the extra coordinate at $i$ use the ordinary
product of the two by two arrays on $i,i+1$, multiplying the
lower left entry by a variable $t$, and replacing the second
diagonal entry by $x_{i+1,i+1}+tu_i$. Modulo $t^2$ its coefficient
of $t$ in the second diagonal entry is the displayed $b_i$.
The same calculation for a triple product uses only the stated
coordinates, proving associativity. The unit is $(1,0)$, transposition
fixing $u$ is an anti-involution, and invertibility is equivalent
to invertibility of all diagonal entries. Indeed one inverts the
two triangular matrices and then solves separately in each extra
coordinate on either side. Restriction to consecutive indices with
the internal extra coordinates is an algebra map.

For invertible arrays one can also read $u_i$ as a normalized
first-order correction for a trailing determinant. Turn on just the parameter at $i$, so the
divided lower entry from $i+1$ to $i$ acquires a factor $t$.
In the product the correction involving the two rectangles in
the trailing determinant on $i+1,\ldots,n$ is
\[
                  x_{i+1,i} y_{i,i+1}
                       \prod_{j>i+1} x_{jj} y_{jj}.
\]
Indeed in the determinant product expansion only the replacement
of $i+1$ by $i$ can contribute a single crossing with all other
parameters zero. Equivalently the correction to row $i+1$ comes
from row $i$ of the second array and the remaining rows are upper
triangular. Dividing the first-order determinant coordinate by
the product of the diagonals strictly after $i+1$ gives
\eqref{dzero09}. Explicitly, if $D_i(x)=\prod_{j>i+1}x_{jj}$,
the unnormalized coordinate $D_i(x)u_i$ on the product becomes
$D_i(x)D_i(y)b_i$. The multiplied formula is polynomial even
on singular arrays. We use the algebra law itself in what follows.

Cut after $r$, with $s=n-r$ and $r,s>0$. For the adjoint
action of $\mathcal D_n^\times$ on its algebra, use the exact
sequence
\begin{equation}\label{hseq09}
 0\longrightarrow N\longrightarrow
 V=\mathcal D_n\oplus k\xrightarrow{q}
 B_0=\mathcal D_r\oplus\mathcal D_s\longrightarrow0,
 \qquad q(Z,\lambda)=(Z_1,Z_2-\lambda 1).
\end{equation}
Here $k$ is the ground ring, the last coordinate of $V$ is
trivial as a module, and $Z_i$ are the block projections.
Projection of the group gives the block actions. These formulas
show equivariance and surjectivity. The last coordinate permits
an additive scalar twist of the second block. Write
\[
         N=kE\oplus P\oplus M\oplus kZ,\quad
             P=\operatorname{Mat}_{r,s}(k),\quad
             M=\operatorname{Mat}_{s,r}(k).
\]
Here $E$ has the identity on the second block and scalar coordinate
one, $P,M$ are respectively the upper and lower rectangles, and
$Z$ has only the extra coordinate at $r$ equal to one.
Put $\langle b,a\rangle=b_{1r}a_{r1}$ for $b\in M$, $a\in P$.

Let $x$ be a representation of a group $G$ into
$\mathcal D_n^\times$. Factor
$x(g)=n(a_g,b_g,h_g)l_g$, with $l_g$ the block diagonal lift of
the two projections and $n(a,b,h)=1+a+b+hZ$ in the algebra
(omitting the external scalar). This lift sets the middle extra
coordinate to zero. The block diagonal lifts are multiplicative,
and
\[
 n(a,b,h)n(a',b',h')
       =n(a+a',b+b',h+h'+\langle b,a'\rangle).
\]
Conjugation by $l_g$ on the two rectangles is
\[
  P_g a=A_g^+ a(H_g^+)^{-1},\qquad
  M_g b=H_g^- b(A_g^-)^{-1},
\]
where $A,H$ are the first and second diagonal blocks and
$+,-$ take their upper and lower triangular parts, respectively.
These actions preserve the pairing by cancellation of the
two diagonal ratios at the cut. They fix $Z$. Thus $a,b$ are
crossed homomorphisms for $P_g,M_g$. In the coordinates
$(\lambda,p',m',z)$ of $N$, conjugation by $x(g)$ acts as
\begin{equation}\label{nact09}
 \begin{gathered}
 \lambda'=\lambda,\qquad p''=P_g p'+\lambda a_g,\qquad
                      m''=M_g m'-\lambda b_g,\\
 z'=z+\langle b_g,P_g p'\rangle
          -\langle M_g m',a_g\rangle+\lambda\langle b_g,a_g\rangle .
 \end{gathered}
\end{equation}
Indeed the last two terms in the rectangle coordinates come
from conjugating the second block idempotent. Multiplication by
$n(a,b,h)$ and its inverse $n(-a,-b,-h+\langle b,a\rangle)$
gives the three corrections to $z$.

\subsection{A fixed vector criterion for dual cocycles}

Over a field call $g$ regular if $x(g)_{11},\ldots,x(g)_{nn}$ are
pairwise distinct. Use the action dual to
\eqref{nact09}, that is, $(g f)(v)=f(g^{-1}v)$.

\begin{thm}\label{cross09}
Suppose the arrays of $x(G)$ span all $n$ by $n$ arrays over a
field $k$, and some $\gamma\in G$ has multiplicatively independent
diagonal entries. A cocycle $Y:G\to N^\vee$ is a coboundary if
\begin{equation}\label{testn09}
         Y_g(v)=0\qquad
             \text{for every regular }g\text{ and }v\in N^g.
\end{equation}
Also $(N^\vee)^G=k\lambda$, with $\lambda$ the scalar coordinate.
\end{thm}

\begin{proof}
We may conjugate $x$ in $\mathcal D_n^\times$. Indeed conjugation
acts on $N$, and on arrays alone it induces a linear automorphism.
Diagonalize both triangular parts of $x(\gamma)$ by upper and lower
unitriangular matrices respectively. This is possible by solving for
the eigenvectors in triangular order using distinct diagonal entries.
The conjugating matrices have common diagonal one. The remaining
extra coordinates do not affect the action in \eqref{nact09}
when the rectangles vanish. We have $a_\gamma=b_\gamma=0$.

We record two consequences of span. The values $a_g$ span $P$,
and $b_g$ span $M$. For $P$, their span is invariant under all
$P_g$ by the crossed homomorphism equation. The eigenvalues of
$P_\gamma$ on the entries are distinct ratios by multiplicative
independence. Polynomial projections therefore isolate any nonzero
entry of an element of the span. Some $a_g$ has nonzero $(r,1)$
entry, since the upper rectangle of $x(g)$ is $a_g H_g^+$.
From $e_{r1}$ we obtain each $e_{i1}$ by applying $P_g$ with
$(A_g^+)_{ir}\ne0$ and projecting. From $e_{i1}$ use
$((H_g^+)^{-1})_{1j}\ne0$ to obtain $e_{ij}$. These choices are
possible by span and by replacing $g$ by $g^{-1}$ in the second
choice. For $M$ start at $(1,r)$, use $(H_g^-)_{j1}$ to reach
$(j,r)$, and $((A_g^-)^{-1})_{ri}$ to reach $(j,i)$.

Next every invariant bilinear form $L:M\times P\to k$ is a
multiple of $\langle\, ,\,\rangle$. Invariance under $\gamma$
allows pairings only between opposite entries $(j,i),(i,j)$,
again by multiplicative independence. For $j>1$ compare
\[
 L(e_{ji},P_g e_{i1})=L(M_g^{-1}e_{ji},e_{i1}).
\]
The right side is zero by lower triangularity, and one can make
the $(i,j)$ entry on the left nonzero. Thus its pairing coefficient
is zero. For $j=1$, $i<r$, compare
$L(e_{1i},P_g e_{r1})=L(M_g^{-1}e_{1i},e_{r1})$.
The same argument applies because column $r$ of $M_g^{-1}e_{1i}$
is zero. This leaves only the asserted corner.
An invariant functional on $N$ kills both rectangles by the
action of $\gamma$, and then kills $Z$ by applying
\eqref{nact09} to the upper rectangle and using span of $b_g$.
This proves the invariants assertion.

Subtract a coboundary to arrange $Y_\gamma=0$. This is possible
because the image of $\gamma-1$ on the dual is the annihilator
of the fixed subspace. Coboundaries satisfy \eqref{testn09}.
Now $Y_{g\gamma^j}=Y_g$ for every $g$ and $j\ge0$. For each fixed
$g$, the elements $g\gamma^j$ are regular for all but finitely
many such $j$, since a pair of diagonal entries can coincide for
at most one $j$. Evaluating on $Z$ gives $Y_g(Z)=0$. Write
\[
                       Y_g=(u_g,F_g,G_g,0).
\]
For a regular $w$, both $1-P_w$ and $1-M_w$ are invertible by
triangularity and the diagonal ratios. There is a fixed vector
in \eqref{nact09} with $\lambda=1$, $z=0$ and
\[
            p'=(1-P_w)^{-1}a_w,\qquad
            m'=-(1-M_w)^{-1}b_w .
\]
Indeed $a_w=p'-P_wp'$ and $b_w=M_wm'-m'$ reduce the correction
in the central coordinate to
$\langle M_wm',P_wp'\rangle-\langle m',p'\rangle=0$.

Take $w=g\gamma^j$. Its two translation terms are $a_g,b_g$.
Multiply the identity obtained by evaluating on this vector by
$\det(1-P_g P_\gamma^j)\det(1-M_g M_\gamma^j)$.
It is now a Laurent polynomial identity in the diagonal entries
of $x(\gamma)^j$. It holds identically in independent diagonal
variables. Indeed the distinct Laurent monomials take distinct
nonzero values on the diagonal of $x(\gamma)$, and a Vandermonde
matrix using consecutive sufficiently large $j$ separates the
coefficients. Specialize the first $r$ variables to $t$ and the
others to one. The two factors are nonzero rational functions
of $t$, and we get
\[
  u_g+F_g((1-tP_g)^{-1}a_g)
            -G_g((1-t^{-1}M_g)^{-1}b_g)=0.
\]
The last inverse is $t(t-M_g)^{-1}$. Evaluation at zero gives
$u_g=-F_g(a_g)$.

For precision the other needed cocycle identities are
\[
 \begin{split}
 F_{gh}&=F_g+F_hP_g^{-1},\\
 u_{gh}&=u_g+u_h-F_h(P_g^{-1}a_g)+G_h(M_g^{-1}b_g).
 \end{split}
\]
Substitute $a_{gh}=a_g+P_g a_h$ and the formula for $u$.
This yields $-F_g(P_g a_h)=G_h(M_g^{-1}b_g)$.
Replacing $g$ by $g^{-1}$ gives
\[
                         F_g(a_h)=-G_h(b_g).
\]
These values define a bilinear form $L(b_g,a_h)$ since the left
expression respects all linear relations in the $a_h$ and the
right one all relations in the $b_g$, and both families span.
The formula for $F_{gh}$ and $b_{gh}=b_g+M_g b_h$ gives
$L(M_g b,p')=L(b,P_g^{-1}p')$. Hence
$L(b,p')=c\langle b,p'\rangle$ for one $c\in k$.
Consequently
\[
 Y_g(\lambda,p',m',z)
    =c\big(-\lambda\langle b_g,a_g\rangle+
                    \langle b_g,p'\rangle-\langle m',a_g\rangle\big).
\]
Writing $z^*$ for the last coordinate functional, this is exactly
$c(z^*-g z^*)$ by \eqref{nact09}. This proves the theorem in
arbitrary characteristic.
\end{proof}

In fact it suffices that the ratios
$x(\gamma)_{ii}/x(\gamma)_{nn}$, $1\le i<n$, be
multiplicatively independent. Every Laurent monomial used in
the proof has total degree zero, and all the eigenvalue comparisons
involve only such monomials.

\begin{cor}\label{extdual09}
Let $G$ be normal in a group $\Gamma$, let $x$ be defined on
$\Gamma$, and allow a twist of the dual action by a character
$\omega$ of $\Gamma$ trivial on $G$. Under the hypotheses of
Theorem~\ref{cross09} on $G$, any dual cocycle of $\Gamma$
satisfying the conditions on $G$ is cohomologous to
$\sigma\lambda$ with $\sigma$ a cocycle of $\Gamma/G$ in
$k(\omega)$. This representative extends to a cocycle with values
in $V^\vee(\omega)$.
\end{cor}
\begin{proof}
Subtract the coboundary given by Theorem~\ref{cross09}. Now the
values are constant on right cosets of $G$, and for $h\in G$
one has $hY_g=Y_{hg}=Y_g$ by normality. Use the invariants assertion
and extend $\lambda$ by the external scalar coordinate of $V$.
\end{proof}

\section{Simultaneous lifting at the residual representation}\label{lnk09}

The scalar term in Corollary~\ref{extdual09} need not vanish.
We exploit the fact that the obstruction to lifting two prescribed
deformations can be written entirely in the kernel of this scalar
coordinate. We first make the calculation uniform at finite precision.

\subsection{A functorial version of the obstruction lemma}

In the setting of Lemma~\ref{obstr9}, let $i:M_0\to M$ be a map of
finite $\Gamma$-modules with $p$-power orders. Assume that every
dual cocycle on $M$ satisfying \eqref{dualtest9} has coboundary
pullback by $i$. For a continuous two-cocycle $c$ and local
continuous one-cochains $b_v$ with values in $M_0$ and
$d b_v=c|_v$, we then have
\begin{equation}\label{obfun09}
                   d z=i c,\qquad i b_v-z|_v\in\mathcal L_v
\end{equation}
for a global one-cochain $z$ with values in $M$. Indeed the
compact support class of $(i c,(-i b_v)_v)$ pairs against a
class perpendicular to the local conditions by pulling back
the latter via $i$, so the pairing is zero. The finite-stage
duality is precisely that used in Lemma~\ref{obstr9},
\cite[Theorems~4.1.2, 4.2.6 and the preceding diagram of
triangles]{LimPT9}. To transfer the hypothesis to the finite
stages use the same graph of a dual cocycle as in that proof,
including the actions on both modules in the common quotient.
A primitive after pullback is still a single element of a fixed
finite module. Thus failure to be a coboundary persists under
the simultaneous image comparison. The passage back to the solutions
uses the extension by $M$ with cocycle $i c$.

We can include finitely many extra off-level places among the
old places for the following purpose. All the given modules and
cochains are unramified there, and we ask for the local difference
in \eqref{obfun09} to be a coboundary. At these places we need
only the procyclic unramified quotient in the given data. No congruence
on the residue cardinality is needed there. In detail, enlarge
the global group to allow ramification at those places, retaining
the old places, and work at ordinary finite stages with the
unramified data inflated. The old-place condition forces the
solution there to be unramified, since inertia acts trivially
and $b_v$ is unramified. Thus the solution factors through the
original level with respect to these extra places. In passing
back use the extension graph $(-z,\bar g)$, which kills inertia
since both entries do. Its unramified restriction is determined
by Frobenius, so the local difference need only be checked there. For offending dual cocycles we do allow ramification
there. Lemma~\ref{fintest9} applies to their finite graphs with
these places included, just as in Proposition~\ref{psmark09}.
In the argument below the starting group for the dual conditions
includes all such extra places.

\subsection{One denominator for the fixed vector conditions}

Use the fields of \S\ref{fullord9} at $\mathsf E$. Write
$\Gamma_0$ for the group at a fixed starting level, allowing
the finitely many extra places above. Let $G$ be the image
in $\Gamma_0$ of $\Delta$ in \S\ref{fullord9}. It is normal.
Use a complete Noetherian local domain $A$ of characteristic $p$
with finite residue field, fraction field $k$, and a continuous
residual-identity representation
\[
                       x:\Gamma_0\to\mathcal D_n(A)^\times .
\]
Use the free $A$-modules of \eqref{hseq09}, with $N^0=\ker(\lambda:N\to A)$.
The representation is assumed unramified at the extra places.
Suppose the span and independence hypotheses of
Theorem~\ref{cross09} hold over $k$ on $G$.

\begin{lem}\label{uniformN09}
One can choose finitely many new places with regular Frobenius
and $0\ne u\in A$ with the following property.
Inflate $x$ to the enlarged level or any further level by allowed
places. For each new place $a$ put $D_a=N^{\phi_a}$ over $A$.
At precision $j$ take
\[
    M=N/\mathfrak m_A^j N,\qquad M_0=N^0/\mathfrak m_A^j N^0 ,
\]
and the images of the $D_a$ in $M$, including at the further
places. Every dual cocycle on $M$ satisfying \eqref{dualtest9}
pulls back to a coboundary under $u$ times the inclusion
$M_0\to M$. The choice works simultaneously for all $j$.
\end{lem}
\begin{proof}
Here all Tate twists on the finite modules are trivial since
$\mu_p\subset\mathsf E$ and $pM=0$. Identify the Tate target
of order $p$ with $\mathbf F_p$. The first condition in \eqref{dualtest9}
makes the cocycle descend to $\Gamma_0$, since inertia at the
new places acts trivially and its normal closure is killed,
by Lemma~\ref{fintest9}.

We describe a universal module for the remaining conditions. Let
$F$ be a free pro-$p$ group on finitely many generators mapping
onto $\Gamma_0$ as in \eqref{genGamma9}, and take $U$ a direct
sum of one copy of $N$ for each generator. There is a continuous
cocycle on $F$ with values in $\operatorname{Hom}_A(N,U)$,
sending each generator to inclusion into its copy, where the
action is by precomposition with the inverse action on $N$.
Indeed this amounts to a homomorphism to the semidirect product
by $\Gamma_0$, a pro-$p$ group, with specified images of the free
generators. Quotient $U$ by the submodule generated by all
evaluations of the cocycle on the kernel of $F\to\Gamma_0$.
It is a closed submodule by Noetherianity and compactness.
Write $U_0$ for the quotient and
\[
                 Z_g\in\operatorname{Hom}_A(N,U_0)
                                  \qquad(g\in\Gamma_0)
\]
for the resulting cocycle.

Every dual cocycle $Y$ at precision $j$ on $\Gamma_0$ has
\[
                     Y_g(\bar a)=\ell(Z_g(a)),\qquad a\in N
\]
for a continuous $\mathbf F_p$-linear functional $\ell$ on $U_0$
killing $\mathfrak m_A^jU_0$. Indeed define it first on $U$ by the
generator values. The asserted formula holds on $F$ by the cocycle
rule and continuity. On the kernel it vanishes for every argument,
including scalar multiples of an argument, so it passes to $U_0$.
No $A$-linearity of $\ell$ is required.

In $U_0$ take the submodule generated by $Z_h(N^h)$ for the
allowed Frobenius elements $h\in G$ outside the starting level which
are regular at every extension over the chosen place of $\mathsf F$.
We justify density of this restricted family below.
By Noetherianity finitely many of the places suffice. We may choose
one conjugate Frobenius as convenient. Indeed on a fixed vector the
cocycle evaluation is unchanged under simultaneous conjugation of
the element and transport of the vector, by the cocycle identity.
Let $U_1$ be the quotient by this submodule. For $Y$ satisfying the
second conditions at these finite places, $\ell$ factors through $U_1$,
since $N^h$ is closed under $A$-multiplication.

The cocycle with values in $\operatorname{Hom}_A(N,U_1)$, now
denoted $Z$ again, satisfies \eqref{testn09} on $G$ after extension
of scalars to $k$. To check this, besides the last coordinate
vector use the vector above $\lambda=1$ in the proof of
Theorem~\ref{cross09}, multiplied by
$\det(1-P_h)\det(1-M_h)$. Both are integral and continuous
functions of $h$, by the adjugate formula. They span the full fixed
space over $k$ at regular $h$, by \eqref{nact09}. On the open set
of such elements their evaluations vanish in $U_1$ by density
of the allowed Frobenius elements from \S\ref{fullord9}. In using
density we test in finite quotients of $\Gamma_0$, also allowing
the extra places, which give finite quotient systems of the ambient group
by the same normal closure argument as in \S\ref{marks09}.

For the density with regularity at all places added over
a chosen place of $\mathsf F$: each equality of two diagonal
characters on $\Delta$ cuts out a closed subgroup of infinite
index by the independence hypothesis, hence has empty interior.
The same holds after the finitely many conjugations giving the
other places, since $\Delta$ is normal in the ambient group over
$\mathsf F$. The complement of this finite union is open dense
and can be tested in the same finite quotients. Here the place
of $\mathsf F$ is the one selected in \S\ref{fullord9}, and the
simultaneous requirement concerns its extensions.

Apply Corollary~\ref{extdual09} coordinate by coordinate in the
finite dimensional $k$-space $U_1\otimes_A k$. On restricting
the arguments to $N^0$ the scalar term disappears. Thus the
restriction of $Z$ there is a coboundary over $k$. Clear one
denominator in its primitive and then annihilate the $A$-torsion
of $U_1$ by a single nonzero element of $A$, possible by finite
generation. There is now $0\ne u\in A$ such that
$u Z|_{N^0}$ is a coboundary with primitive in
$\operatorname{Hom}_A(N^0,U_1)$. Composing the primitive with
$\ell$ gives a primitive on $M_0$ since $\ell$ kills
$\mathfrak m_A^j U_1$. Because $Z_g(u a)=uZ_g(a)$, this is exactly
the desired pullback. Inflation to any of the indicated levels
proves the lemma.
\end{proof}

\subsection{Lifting the pair of cocycles}

For spaces obtained from finite free $A$-modules by extension of
scalars to $k$, use cochains that become continuous with values in
the original lattice on multiplication by a single nonzero element
of $A$. This convention is independent of the finite basis. Write
$V_k,B_{0,k}$ for scalar extension in \eqref{hseq09}.

\begin{thm}\label{twolift09}
In Lemma~\ref{uniformN09} assume regular Frobenius for the old
moving places other than the extra off-level places. Require
regularity also for any further places added after the finite
choice in that lemma. At every such enlarged level, let $b$ be
a cocycle in $B_{0,k}$, locally a coboundary at the places over
$p$ and unramified at the extra off-level places. Then there is
a cocycle $(a,\psi)$ in $V_k$ satisfying
\begin{equation}\label{liftpair09}
               a_1=b_1,\qquad a_2=b_2+\psi\,1.
\end{equation}
It is locally a coboundary at the places over $p$ and unramified
at the extra places. The additive homomorphism $\psi$ is zero on
all the local groups over $p$, at the old moving places and at
the extra places. Both the given data and the result can thus be taken on the
group with the extra places omitted.
\end{thm}
\begin{proof}
We first construct local cocycle lifts $\ell_v$ of $b|_v$ in
$\mathcal D_n(k)\oplus0$. At places over $p$ lift the given
primitives linearly and take their coboundaries. At the extra
places lift the value on Frobenius and extend as an unramified
cocycle. Indeed after clearing denominators the lift together
with Frobenius gives an element of the semidirect product of the
additive lattice by the pro-$p$ image group, hence defines the
required map from $\Z_p$.

At a moving place let $f=x(\phi)$, $i=x(\tau)$. They commute
by \eqref{localflat9}. Conjugate $f$ over $k$ to have diagonal
array as in Theorem~\ref{cross09}. Then $i$ also has diagonal
array, by commutation in each triangular algebra. Elements with
diagonal array act by diagonal ratios on the array entries in
the adjoint representation and trivially on all extra coordinates.
Indeed the extra terms in multiplying a diagonal-array element
by a general element cancel on conjugating by its inverse, by
\eqref{dzero09}. Consequently the block diagonal section of
$q$ with scalar zero in this basis is equivariant for both
$f$ and $i$, hence for the local action. It lifts $b|_v$ as
required. Conjugation back uses the projected conjugations on
$B_{0,k}$. The finitely many denominators cause no difficulty
with the cochain convention.

Use the original block diagonal section with scalar zero to lift
$b$ as a global one-cochain $b'$. Then
\[
         c=d b',\qquad b_v=b'|_v-\ell_v,\qquad d b_v=c|_v
\]
have values in $N^0_k$ since both projections under $q$ and the
external scalar coordinate vanish. Multiply all data by a common
nonzero denominator, so these are continuous lattice-valued
cochains. Apply \eqref{obfun09} at each finite precision with the
map of Lemma~\ref{uniformN09}, using local conditions
\eqref{locnew9} at all the new places and coboundaries elsewhere.
After taking the inverse limit we obtain $z$ with values in $N$
such that
\[
                   dz=u c,\qquad u b_v-z|_v\in\mathcal L_v .
\]
Indeed the finite solution sets with the old local primitives
are finite by the argument following Lemma~\ref{obstr9}, and
reduction respects the equations and the images of $D_a$.
Their inverse limit is nonempty by compactness. Thus $u b'-z$
is a global cocycle lifting the scaled pair. Locally it differs
from $u\ell_v$ by a coboundary at all old and fixed places,
including the extra places. Coboundaries have zero scalar
coordinate, and at the extra places are unramified. Divide by
$u$ and the initial denominator. The cocycle is unramified at
the extra places, so it descends by the normal closure description
of the level quotient, or by applying that description after
clearing denominators and reducing to all finite precisions.
The sign of $\psi$ in \eqref{liftpair09} follows from $q$ in
\eqref{hseq09}.
\end{proof}

In particular only the restriction of the dual obstruction classes
to $N^0$ was needed. The proof does not assume vanishing of all
global dual classes for $N$. The theorem is at a representation
over the characteristic $p$ fraction field. To use it for
Theorem~\ref{vertical09} one must still transport the lifting
statement to the relevant characteristic zero locus.

\section{Constructing a residual representation for a finite range of ranks}\label{finN09}
\label{node09}

We show that the residual hypotheses used above can be realized
simultaneously on all consecutive blocks in a given finite array.
The construction permits the choice of the initial moving places.
We give the details because distinct eigenvalues at newly chosen
places would not by itself give the needed condition at the initial
places.

\begin{thm}\label{finchain09}
Use the fields, allowed real steps and moving places of
\S\S\ref{fullord9}--\ref{farc9}. Fix $n\ge2$. After finitely
many such real steps there are a finite field $k_0$ of characteristic
$p$, $B=k_0[[t]]$, an initial moving level $Q$ and a continuous
representation
\[
                 x:H\longrightarrow\mathcal D_n(B)^\times
\]
congruent to one modulo $t$, unramified off the level, trivial
on all local groups over $p$, and satisfying
$x(\sigma g)=(x(g)^\dagger)^{-1}$,
where $\dagger$ is the anti-involution in \eqref{dzero09}.
It has the following properties.
\begin{enumerate}
\item The span of $x(\Delta)$ over $k_0((t))$ is the entire
algebra over that field.
\item At the places of $Q$, including all places of $\mathsf E$
above them by restriction, the diagonal entries of Frobenius are
multiplicatively independent. On arrays the tame chart is
\[
              x(\tau)_{\rm arr}
           =\big(1+\eta(x(\phi)-1)\big)_{\rm arr},
                 \qquad \deg\eta<n,\qquad \eta\in t^2 B[X].
\]
Here $(y,u)_{\rm arr}=y$ forgets the extra coordinates.
\item Further places with the same independence property may be
chosen with the density of \S\ref{fullord9}. The assertions hold
also for the restrictions to all consecutive diagonal blocks,
with the chart degree bound reduced to the length of the block.
In particular the hypotheses on $x$ in Lemma~\ref{uniformN09}
and Theorem~\ref{twolift09} hold on these blocks after restriction
to $K$.
\end{enumerate}
\end{thm}

\begin{proof}
Write $R=\mathcal D_n(k_0)$ and $d=n^2+n-1$. Choose $k_0$ large
enough that there is a basis $X_1,\ldots,X_d$ of $R$ for which
every nonzero $\mathbf F_p$-combination has diagonal entries
linearly independent over $\mathbf F_p$. Indeed take the determinant
of the $d$ columns in the standard basis and multiply it by all
the linear forms
\[
        \sum_{\ell=1}^d\sum_{i=1}^n c_\ell b_i (X_\ell)_{ii}
              \qquad(0\ne c\in\mathbf F_p^d,\
                       0\ne b\in\mathbf F_p^n).
\]
These are nonzero polynomials in independent entries. Their product
with the determinant is nonzero, and has a nonzero value over the
algebraic closure by induction on the variables using the one-variable
root bound. The finitely many coordinates lie in one finite field.

\emph{Two finite steps.}
As in the proof of \eqref{jointder9}, take one auxiliary split
rational prime for each $\ell$ and prescribe additive characters
$\chi_\ell:G_{\mathsf k}\to\mathbf F_p$ by Lemma~\ref{central9},
nonzero with value one at a chosen inertia element above the
corresponding prime, trivial at all other places above all these
primes and on all groups over $p,T$. Use the same splitting
requirements as there. The chosen inertia elements belong to
$\Delta$ on the ordinary Galois groups. Set
\[
       A(g)=\sum_\ell\big(\chi_\ell(g)X_\ell
                        -\chi_\ell(\sigma g)X_\ell^\dagger\big).
\]
Then $A$ is additive, $A(\sigma g)=-A(g)^\dagger$, and
$A(\Delta)$ contains every $X_\ell$. The map $1+t A$
modulo $t^2$ is a polarized homomorphism trivial over $p,T$.
Use the real tower for finite representations in \S\ref{farc9}
to remove ramification off $p$ while preserving its image on
$\Delta$.

Lift once more, modulo $t^3$. The kernel is the central elementary
abelian group $t^2 R$ written additively. At $p$ prescribe trivial
lifts and over $T$ prescribe unramified lifts by lifting Frobenius.
Lemma~\ref{central9} applies. The lift and its conjugate inverse
under $\dagger$ differ by an additive homomorphism in the central
kernel, so adding half the difference gives a polarized lift, as
$p$ is odd. Here the action on differences is negative $\dagger$
combined with $\sigma$. Remove ramification off $p$ once more,
preserving the finite image. This gives a homomorphism on $H$
modulo $t^3$. No determinant adjustment is made.

\emph{The order and the initial places.}
Put
\[
     \mathcal A=B1+t\mathcal D_n(B),\qquad
     U=1+t\mathcal D_n(B),\qquad U_m=1+t^m\mathcal A\quad(m\ge2).
\]
These are an order and groups of units by the convergent inverse
series. The $U_m$ are normal in $U$. Since
$t^3\mathcal D_n(B)\subset t^2\mathcal A$, the preceding
homomorphism gives one in $U/U_2$. Working to this precision
keeps the entire coefficient $A(g)$ of $t$. For $m\ge2$,
\[
 U_m/U_{m+1}\simeq W=\mathcal A/t\mathcal A
                =k_0\,1\oplus(R/k_0\,1)
\]
via $1+t^m w\mapsto[w]$, with the last description using constant
and linear coefficients of $w$. The second summand has square
zero, so conjugation by $U$ acts trivially. The class in $W$
of any lifted group element is $\bar x(g)=1+[A(g)]$.

Call $g\in\Delta$ admissible for this paragraph if the diagonal
entries of $A(g)$ are $\mathbf F_p$-linearly independent. The
$\bar x(g)$ for admissible $g$ span $W$ over $k_0$: we have
$1+[X_\ell]$ and $1-[X_\ell]$ by taking inverses as well.
At each chosen place use on $W$ the inertia condition
\[
              D_\phi=k_0[\bar x(\phi)]\subset W .
\]
We claim that finitely many admissible Frobenius elements suffice
to make every dual cocycle in the version of Lemma~\ref{obstr9}
over $\mathsf k$ in \S\ref{fullord9} a coboundary. Indeed
$W$ has trivial action and $W^*$ has only the mod $p$ cyclotomic
action. A cocycle $Y$ satisfying the inertia conditions is unramified off
$p$ because inertia at each moving place acts trivially, its
pro-$p$ image being generated by the given inertia element.
There are only finitely many possibilities on $H$. On the subgroup
over $\mathsf k(\mu_p)$ it is an additive map to a fixed finite
$p$-group, factoring through the empty moving level group for this
field. That group is topologically finitely generated by
\eqref{genGamma9}. The remaining values are determined by finitely
many coset representatives.

Thus by the density in \S\ref{fullord9} we can select a finite
level $Q$ so that \eqref{dualtest9} implies
\[
                   Y_g(c\bar x(g))=0
                 \qquad(c\in k_0,\ g\in\Delta\text{ admissible}).
\]
In fact use all joint values of $A$ and the finitely many $Y$
on such elements. Their graphs with the mod $p$ action are finite
quotient systems as explained in the duality argument in \S\ref{fullord9}.
Use one prime for each required value and take all places above
its place of $\mathsf F$. Admissibility persists there by
conjugation over $\mathsf k$ and by $A(\sigma g)=-A(g)^\dagger$.
The finite quotient systems are unramified at the selected places. Changing
a conjugate for the evaluation transports the pairing, so zeros
give the stated equalities.

For $\gamma\in\Delta\cap\ker A$, compare the equalities for $\gamma g$
and $g$. They imply that $Y_\gamma$ kills all $c\bar x(g)$ as
above, hence $Y_\gamma=0$. Take $z\in G_{\mathsf L_0}^*$ with
$\epsilon(z)=-1$ and $A(z)=0$, obtained by taking the $p$-th
power of an element with the indicated cyclotomic value. Then
$[z,h]\in\Delta\cap\ker A$ for $h\in H$, and $z$ acts by $-1$ on
$W^*$. Comparing $Y_{zh}$ and $Y_{hz}$ gives
$2Y_h=Y_z-hY_z$. This proves the claim and works at every step
with the same $Q$.

\emph{The infinite lift.}
We spell out the order argument since $\mathcal D_n$ has more
coordinates than an array. Suppose a polarized homomorphism in
$U/U_m$ has been constructed, trivial on the wild groups, and
at moving places with inertia $1+P(f)$, where $f$ is Frobenius
and $P\in t^2B[X]$. These requirements hold at the start with
$P=0$. Lift it as a continuous function to $U/U_{m+1}$
preserving the identity, possible by a set section between finite
groups. There are local homomorphism lifts, trivial at the wild
groups and given by a chosen lift $\tilde f$ and $1+P(\tilde f)$
at the moving places. The latter commute and define the required
maps on \eqref{localflat9}. Take conjugate choices of generators
in each pair. The multiplicative defect of the set lift and its
differences from these local lifts give a two-cocycle and local
primitives in $W$ as in Theorem~\ref{full9}. By the claim and the
duality variant in that proof, \eqref{obsol9} corrects the lift
to a homomorphism. It remains trivial on wild groups since the
action on $W$ is trivial and local coboundaries there vanish.

The change of Frobenius is in $t^m\mathcal A$ and does not change
$P(\tilde f)$ modulo $t^{m+1}\mathcal A$. The inertia correction
is additive modulo that ideal since $P$ has coefficients in
$t^2B$. By the choice of $D_\phi$ it is represented by
$t^m P_1(\tilde f)$ for a polynomial $P_1$ over $B$. Thus the
corrected lift again satisfies the charts. Its conjugate inverse
under $\dagger$ also satisfies them, since an inertia polynomial
at the other place gives an element $(1+P(f^{-1}))^{-1}$
in $1+t^2 B[f]$ for the new Frobenius $f$.
Here one can use left multiplication on the rank $d$ free
$B$-module $\mathcal D_n(B)$ for Cayley--Hamilton. This is a
faithful representation, and the determinant of a unit in it is
a unit. Thus $f^{-1}$ is a polynomial in $f$, and $B[f]$ is finite
and closed, justifying the inverse series.

Take the midpoint of the two lifts as at the finite step.
In the central kernel the involution acts on differences by
negative $\dagger$ and $\sigma$, so the midpoint is polarized.
Averaging the chart polynomials works because the Frobenius
arguments agree modulo $t^m\mathcal A$ and the average at
inertia is additive modulo $t^{m+1}\mathcal A$.
This proves the induction.

Take the compatible limit, using completeness and the trivial
intersection of the $U_m$. At a given marking $f$ in the limit,
polynomials of degree below $d$ suffice in the finite calculations
by Cayley--Hamilton at $f$. The coefficient tuples in $(t^2 B)^d$
form a compact set, so the chart holds in the limit as well.
For another choice of inertia generator or Frobenius lift, inertia
is still in $1+t^2 B[f]$ by generation and closedness. The new
Frobenius $f'$ is congruent to $f$ modulo $tB[f]$, so its powers
generate that finite module modulo $t$, hence generate it over
$B$ by Nakayama. This proves the chart for the new choices, and
conjugation transports it. On projecting to the array one may
reduce the polynomial further. The same monic polynomial
$\prod_i(Y-f_{ii})$ annihilates both triangular parts. Taking
the remainder and translating $Y$ to $1+X$ gives the asserted
$\eta$. The analogous reduction applies to any consecutive
subblock. This degree reduction is only asserted on arrays.

\emph{Span and additional markings.}
For $g_\ell$ with $A(g_\ell)=X_\ell$, the elements
$(x(g_\ell)-1)/t$ are a basis over $B$ by reduction at $t=0$.
This proves the span assertion. At an initial place a relation with
integer exponents among the diagonal entries could first be divided
by any common power of $p$, since Frobenius on $B$ is injective.
Taking the coefficient of $t$ gives a nontrivial $\mathbf F_p$-linear
relation among the entries on the diagonal of $A(\phi)$, which
is impossible.

For an additional marking, each nonzero integer relation cuts out
a closed subgroup of empty interior in $\Delta$. In fact evaluation
at $g_1$ already violates the relation by the same derivative
argument. The image is infinite since $1+tB$ has no nontrivial
torsion, by the first nonzero coefficient for orders prime to $p$
and by Frobenius for powers of $p$. These assertions persist after
each conjugation giving an extension of the place. In any nonempty
open set specified by finite quotient systems choose a point avoiding all the
countably many relation subgroups. This follows by taking nested
nonempty clopen subsets avoiding successive subgroups and using
compactness.

Use the diagonal choice of Lemma~\ref{fresh9} for that point,
including in the finite lists at successive indices the reductions
of $x$ at every precision and their conjugates. These are
countably many finite quotient systems of the ambient group by the normal
closure calculation in \S\ref{fullord9}. At each index require
the given finite quotient systems, the quotient systems for the splitting of $\mathsf L$ over
$\mathsf F$ and the cyclotomic quotient systems. The realizing element fixes
$\mathsf L$ and the prescribed roots of unity. Chebotarev as
in that lemma therefore gives degree one over the rational prime,
splitting in $\mathsf L$ over the chosen place of $\mathsf F$,
and \eqref{deepq9}. The lengths of satisfied initial segments
tend to infinity along the ultrafilter. Thus the new Frobenius
has exactly the specified values for all the diagonal entries,
including their conjugate quotient systems. The usual finite avoidance lists
can still be imposed.

Finally restriction to $K$ retains $\Delta$ and passage to a
consecutive subblock is a surjective algebra projection. It thus
preserves the required span. The full diagonal independence
persists on each sublist. This proves the theorem.
\end{proof}

In this construction projections to nested consecutive subblocks
are literally compatible. For the chart on each block take the
remainder modulo its diagonal polynomial, so repeated projection
is direct projection by divisibility of the polynomials. Local
data over $p$ may be taken to be the identity in the identity
intertwining matrices with all marks one. The theorem constructs such a system
for each \emph{fixed} finite upper rank, allowing the field and
initial level to depend on it. It does not identify the resulting
components with those through a prescribed arithmetic point.
Nor does it interchange a change of field with a limit over the
orders in the weight variable.

\section{Extension classes over a single auxiliary field}\label{pern09}

For unbounded ranks we will keep the field fixed. We construct
simultaneous extension classes by allowing ramification at a set
of inert primes and then removing it in one cyclic step. All the
characters used in this section can be taken on ordinary absolute
Galois groups. Later we will use the moving primes to deform the
resulting representations.

\subsection{An auxiliary character and a cyclic step}

Write $F_0$ for the current totally real field $\mathsf F$ of
\S\ref{fullord9}, $k_0=\mathsf k$, $L_0=\mathsf L_0$ and
$d=[F_0:\Q]$. Thus $k_0/F_0$ is CM quadratic, split above $p$,
and $\epsilon(G_{L_0})=\Z_p^\times$. Use ordinary Galois groups
in the first instance. The involution on $k_0$ and conjugation
on its absolute Galois group by a chosen complex conjugation are
denoted by $\sigma$. Fix a set $\mathcal V$ of pairs of places above $p$, including
the distinguished pairs, such that
\begin{equation}\label{vspare09}
       \sum_{v\mid p,\ v\notin\mathcal V}[F_{0,v}:\Q_p]
                                             >|\mathcal V|.
\end{equation}
Here $v$ indexes a pair by its place of $F_0$.
In the application one may take the distinguished pairs alone,
since the seven other places and the distinguished place have
the same original local degree, and summing local degrees above
each multiplies it by the same global degree.

\begin{lem}\label{antiN09}
There is a continuous homomorphism $\gamma:G_{k_0}\to\Z_p$,
unramified away from $p$, with $\gamma(\sigma g)=-\gamma(g)$,
zero on both decomposition groups for every pair in $\mathcal V$,
and nonzero on inertia at some other place.
\end{lem}
\begin{proof}
On one side of each pair outside $\mathcal V$ take a continuous
additive $\Q_p$-valued homomorphism on the local unit group by
the $p$-adic logarithm on sufficiently small principal units,
applying a variable $\Q_p$-linear functional on the local field.
Extend to all units by taking a fixed power into this subgroup
and dividing the value by that exponent. Take the negative
conjugate on the opposite side and zero on pairs in $\mathcal V$.
This tuple kills global units since $u/\bar u$ is a root of
unity for a CM unit $u$, as proved in Lemma~\ref{cmglobal}.
Regard the tuple as a homomorphism on the finite idele units,
zero away from $p$. It extends by zero on $k_0^\times$ and then
uniquely to the finite ideles because the remaining quotient is
the finite ideal class group and the target is uniquely divisible.
Continuity follows from openness and the image is bounded.
The extension is anticyclotomic by uniqueness.

There is one more linear equation per pair in $\mathcal V$,
namely vanishing on a uniformizer on one side, and then also
on the other by the symmetry. By \eqref{vspare09} a nonzero
solution remains, since the logarithm of small units contains
an open additive subgroup. Scale it into $\Z_p$. Use reciprocity
as in \eqref{idele9} at all finite precisions to obtain $\gamma$,
with inertia given by the local units. This proves the lemma.
\end{proof}

Choose a finite set $\mathcal J$ of places of $F_0$ outside
$p,T'$, inert in $k_0$, of norm $\equiv1\bmod p$, with
$|\mathcal J|>5d+2$. Indeed take an element of $G_{L_0}$ with cyclotomic
image $-1$ and multiply it by complex conjugation. It is nontrivial
on $k_0$ and fixes $\mu_p$, so Chebotarev in
$k_0(\mu_p)/F_0$ gives the primes
\cite[Theorem~8.31]{MilANT}. The primes may be taken over distinct
rational primes. Write also $\mathcal J$ for the corresponding
places of $k_0$. At these places $\gamma$ is zero on the entire
decomposition group. It is unramified, and the conjugate Frobenius
has the same value since the place is fixed, but the negative value
by the character condition.

Choose a totally real cyclic step $F_1/F_0$ of degree $p$, split
over $p,T$, totally ramified at the places of $\mathcal J$.
The local ramified extensions can be obtained by adjoining a
$p$-th root of a uniformizer since the completions contain
$\mu_p$ by simple root lifting. Use Grunwald--Wang exactly as in
Proposition~\ref{realtower9}, with an additional ramified prime
away from all specified primes if necessary. Write
$k_1=k_0F_1$, $L_1=L_0F_1$ and
\[
                   \Delta_1=G_{L_1}\cap\ker\epsilon .
\]
This step preserves the arithmetic data of that proposition.
The places of $\mathcal J$ are totally ramified also in $k_1/k_0$
because the quadratic local extensions were unramified.

The restriction of $\gamma$ to $\Delta_1$ is nonzero.
Otherwise its restriction to $G_{L_1}$ factors through $\epsilon$.
Complex conjugation acts trivially on this quotient, and $L_1/F_0$
is normal. Anticyclotomicity gives zero on $G_{L_1}$, hence zero
on $G_{k_0}$ by finite index, a contradiction. Fix $g_0\in\Delta_1$
with nonzero value.

\subsection{A class in two variables}

Let $R=\mathbf F_p[[X,Y]]$, with maximal ideal $\mathfrak m$.
Use the characters
\[
      \alpha(g)=(1+X)^{\gamma(g)},\qquad
      \beta(g)=(1+Y)^{\gamma(g)},\qquad
      \chi=\alpha/\beta.
\]
The powers are defined continuously using integers tending to
the exponent in $\Z_p$, since $(1+X)^{p^i}=1+X^{p^i}$.
For a nonzero exponent the first nonconstant degree is exactly
$p^{v_p(\gamma(g))}$. In particular $\chi(g_0)\ne1$.

\begin{prop}\label{commoncoc09}
There exists a continuous $E:G_{k_1}\to R$, zero at $g_0$,
with
\[
               E(gh)=\alpha(g)E(h)+E(g)\beta(h),
\]
unramified away from $p$ and locally of the form
$z_v(\beta-\alpha)$ on each group above $p$, $z_v\in R$.
On $\Delta_1$ it is not of this form even over
$\operatorname{Frac} R$.
\end{prop}

\begin{proof}
Work first over $k_0$, with $S$ the places above $p$ and infinity
and the places $\mathcal J$. Set $M_j=R/\mathfrak m^j$ with
action by $\chi$. Put $m_j=\dim_{\mathbf F_p} M_j=j(j+1)/2$.
At a place in $\mathcal J$ both $M_j$ and its Tate dual are
trivial modules. Thus the full local condition on $H^1$ gives
a factor $|M_j|$ in \eqref{gwfin9}, by the local Euler
characteristic and duality used there. At the places over $p$
take the full local condition also. The corresponding factors
are at least $|M_j|^{[k_{0,v}:\Q_p]}$ by the same Euler
characteristic. The infinite factor is $|M_j|^{-d}$ and the
global ratio of $H^0$ orders is at least $|M_j|^{-1}$. Since
the order of the dual Selmer group is at least one,
\begin{equation}\label{zcount09}
    \dim_{\mathbf F_p}H^1(G_{k_0,S},M_j)
                  \ \ge\ (|\mathcal J|+d-1)m_j .
\end{equation}
At $v\mid p$ let $h^0,h^0_*\le m_j$ be the dimensions of the
invariants of $M_j$ and of its Tate dual. The local cocycle space
$Z^1(k_{0,v},M_j)$ satisfies
\[
  \dim Z^1(k_{0,v},M_j)=\dim H^1(k_{0,v},M_j)+m_j-h^0,\qquad
  \dim H^1(k_{0,v},M_j)=h^0+h^0_*+[k_{0,v}:\Q_p]m_j,
\]
so $\dim Z^1(k_{0,v},M_j)\le([k_{0,v}:\Q_p]+2)m_j$. If $t_0$ is
the number of places of $F_0$ over $p$, we have $t_0\le d$.
Thus imposing
zero on one local group over each place over $p$ and at $g_0$
leaves a space of cocycles of dimension at least
\[
        (|\mathcal J|+d-1-2d-4t_0-1)m_j
                         \ \ge\ (|\mathcal J|-5d-2)m_j .
\]
The last coefficient is positive by our choice of primes.

We justify the passage to a nonzero cocycle in $R$. Every finite
cocycle factors through the maximal pro-$p$ quotient, by its
graph with the action. This quotient has finitely many generators
by the finite extension bound used in Lemma~\ref{fintest9}
for fixed $S$. Write $b$ for their number. On the free pro-$p$
group on these generators there is a universal cocycle with
values in $R^b$ acted on by $\chi$, sending generators to the
standard basis. Use the semidirect product as in
Lemma~\ref{uniformN09}. Take its rows of values on the kernel,
on lifts of all elements of the prescribed local groups, and on
a lift of $g_0$. Pairing the rows with a column in $M_j^b$
and imposing zero gives exactly the finite cocycles counted above,
since assignment on generators determines a continuous cocycle.
If the rows spanned the full fraction space, a nonzero determinant
$D$ of $b$ rows would annihilate every solution by the adjugate.
If $D$ has order $e$, its kernel on $M_j$ for $j>e$ has dimension
$m_j-m_{j-e}$, since orders add by the polynomial initial forms.
The resulting linear bound in $j$ contradicts the quadratic
lower bound. Hence there is a nonzero column over the fraction
field killing all the rows. Clear its denominators. It gives a
continuous nonzero $R$-valued cocycle $c$ with the same zeros.

At a place of $\mathcal J$ the action is trivial, so the
restriction of $c$ to inertia is an additive homomorphism into
an exponent $p$ group. It kills wild inertia, and the maximal
pro-$p$ quotient of tame inertia is procyclic, by the inertia
filtration used in \S\ref{moving9}. The subgroup for $k_1$
has index $p$ there, so the restriction to it vanishes. This
applies to all conjugates as well. Thus the restriction to
$G_{k_1}$ is unramified off $p$. At the places over $p$ the
cocycle on any conjugate of the chosen local group has the
form $z_v(1-\chi)$ by the cocycle identity.

Finally $c$ cannot vanish on $\Delta_1$. This subgroup is
normal in $G_{k_0}$. If $c$ vanished there, comparing the
evaluations at $g_0g=g(g^{-1}g_0g)$ would give
$(\chi(g_0)-1)c(g)=0$ for every $g$, a contradiction.
A coboundary on $\Delta_1$ over the fraction field vanishing
at $g_0$ would vanish identically there. Set $E=c\beta$ on
$G_{k_1}$. These assertions give exactly the claims.
\end{proof}

The argument works with two different additive characters in
$\alpha,\beta$ provided both are trivial at the specified inert
places, the ratio is nontrivial at the chosen $g_0$, and all
ramification away from $p$ is either removed as above or allowed
in the level. For the construction here one character, unramified
outside $p$, suffices on both sides.

\section{A compatible residual system in all ranks}\label{infN09}

We now keep the field of Proposition~\ref{commoncoc09} and
extend one index at a time. At a new moving place we permit an
inertia correction divisible by the characteristic polynomial
of the old block. It is this divisibility that permits a nested
construction. The coefficient rings and the finite levels may
grow with the rank.

Use $F_1,k_1,L_1$ in place of
$\mathsf F,\mathsf k,\mathsf L_0$ in \S\ref{fullord9}, extending
the other fields by the same real step. Reuse $H,K,\Delta$ for
the resulting groups. Pull ordinary characters and cocycles back
to these groups by the ordinary projection. Thus $\Delta$ maps
onto $\Delta_1$ as in \S\ref{farc9}. We use an allowed collection
of moving places of $F_1$ at which
\begin{equation}\label{testgamma09}
                        \gamma(\phi)\ne0
\end{equation}
on the $k_1$ side. This still permits the density of
\S\ref{fullord9}. Indeed the kernel of $\gamma$ on $\Delta$
has empty interior by its infinite image. In any prescribed open
set take a point outside it, including a sufficiently precise
finite quotient of $\gamma$ in the quotient systems. The character is
unramified there and its value on the other side is the negative,
so the condition applies to all extensions with the chosen
splitting.

\subsection{The product with a parameter}

For a parameter $z$ let $\mathcal D_n(z)$ have the coordinates
of \eqref{dzero09}. Keep the diagonal multiplication. For
$i\ne j$ replace the array product by
\[
             w_{ij}=x_{ii}y_{ij}+x_{ij}y_{jj}
                 +z\sum_{\min(i,j)<h<\max(i,j)}x_{ih}y_{hj}.
\]
In the extra coordinate formula multiply the crossing term
$x_{i+1,i}y_{i,i+1}$ by $z^2$. The map
\begin{equation}\label{discmult09}
     \mathcal D_n(z)\longrightarrow\mathcal D_n,\qquad
     x_{ij}\longmapsto z x_{ij}\quad(i\ne j)
\end{equation}
on elements fixes the diagonal and extra coordinates. It respects
products and is injective over a polynomial ring in $z$. Thus the
algebra laws and the anti-involution $\dagger$ hold by polynomial
identity and specialization. Consecutive subblocks still give
algebra maps. Invertibility is again just invertibility on the
diagonal by solving in increasing order of distance and then in
the extra coordinates. The projections forgetting the extra
coordinates will be called the arrays. For the array of $f$
one has
\[
             Q_f(f)_{\rm arr}=0,\qquad
             Q_f(Y)=\prod_{i=1}^n(Y-f_{ii}).
\]
Indeed use \eqref{discmult09} over the polynomial ring, apply
Cayley--Hamilton to both triangular parts, and specialize. If
the diagonal entries are distinct over a domain, the polynomial
of degree less than $n$ giving a specified array by evaluation
at $f$ is unique, by the diagonal entries alone.

\subsection{Initial values at zero}

Use the rings
\[
              A_n=\mathbf F_p[[X_i,Z_{ij}:1\le i,j\le n,\ i\ne j]]
\]
where there is one $X_i$ for each index, also when $n=1$.
Let $\chi_i=(1+X_i)^\gamma$. Write $E_{ij}(g)$ for substitution
of $X_i,X_j$ for $X,Y$ in Proposition~\ref{commoncoc09}.
Define $x_n^0$ in $\mathcal D_n(0)$ over $A_n$ by the diagonal
$\chi_i$, zero extra coordinates and, for $i\ne j$,
\begin{equation}\label{entryN09}
     (x_n^0)_{ij}(g)=Z_{ij}E_{ij}(g)
         - Z_{ji} E_{ji}(\sigma g)\chi_i(g)\chi_j(g).
\end{equation}
Since $\chi_i(\sigma g)=\chi_i(g)^{-1}$, each term in
\eqref{entryN09} satisfies
\[
                  u(gh)=\chi_i(g)u(h)+u(g)\chi_j(h).
\]
This is exactly the multiplication law at zero, and interchanging
$i,j$ shows $x_n^0(\sigma g)=(x_n^0(g)^\dagger)^{-1}$. The
representations are continuous, reduce to one at the closed point
and are unramified outside $p$.

At every $p$-adic place the off-diagonal entries are multiples of
$\chi_j-\chi_i$. This follows by the local primitives for $E$ and
the same formula on the conjugate group. The multipliers are in
the maximal ideal of $A_n$. They furnish entries of an intertwining matrix $j_v^0$
with diagonal one and extra coordinates zero, satisfying
\[
    x_n^0(g)j_v^0=j_v^0 c_v(g),\qquad
    c_v(g)=\operatorname{diag}(\chi_i(g)),
\]
with all extra coordinates of $c_v$ zero. Choose an intertwining matrix on one
side of each pair and its inverse transpose on the other. The
choices can be made compatible under all initial segment projections
since each pair of entries involves just the two indices. On the
specified pairs $\mathcal V$ we have $c_v=1$.

\begin{lem}\label{spanN09}
The arrays of $x_n^0(\Delta)$ span the whole array algebra over
$\operatorname{Frac} A_n$. At every $g$ with $\gamma(g)\ne0$
the diagonal entries are multiplicatively independent.
\end{lem}
\begin{proof}
Independence follows by setting every variable but one equal
to zero in a proposed multiplicative relation and using the
first nonconstant degree calculation preceding
Proposition~\ref{commoncoc09}. On $\Delta$ no entry in
\eqref{entryN09} can be proportional to $\chi_j-\chi_i$ over
the fraction field. Indeed cross-multiply the purported
proportionality at $g$ and $g_0$ and take the coefficient of
$Z_{ij}$. This would force $E_{ij}$ identically zero there
since $E_{ij}(g_0)=0$ and $\chi_i(g_0)\ne\chi_j(g_0)$. Here
and below we use a lift of $g_0$ to $\Delta$.

Over the fraction field conjugate $x_n^0(g_0)$ to diagonal
form by an element with diagonal one and zero extra coordinates.
Indeed conjugation adds a separate multiple of $\chi_j-\chi_i$
to each off-diagonal entry, and all the differences at $g_0$ are
nonzero. Thus each off-diagonal entry is still nonzero at some
element of $\Delta$. The span of the image is an algebra and
contains all diagonal projectors by interpolation at $g_0$.
Multiplying on the two sides by these projectors isolates every
entry. This gives the claimed span.
\end{proof}

\subsection{The relative obstruction}

Fix $n\ge2$, write $A=A_n$, $k=\operatorname{Frac} A$, and put
$x=x_n^0$. Let
\[
       N=\ker\big(\mathcal D_n(0)\to\mathcal D_{n-1}(0)\big)
\]
over $A$, projecting onto the first $n-1$ indices. Give this
module the conjugation action via $x$. Its coordinates are the
last diagonal, the off-diagonal parts of the last row and column,
and the last extra coordinate. Let $Z$ be the last extra basis
vector. For $g\in\Delta$ put
\[
  Q_g(Y)=\prod_{i<n}(Y-\chi_i(g)),\quad
  v_g=Q_g(x(g)),\qquad D_g=A v_g+A Z.
\]
Here $v_g\in N$ by Cayley--Hamilton on the first array and the
vanishing of all the extra coordinates of powers of $x(g)$.
In particular $D_g\subset N^g$.

\begin{lem}\label{lastN09}
The vectors in $D_g$ for $g\in\Delta$ with $\gamma(g)\ne0$
span $N\otimes_A k$ over $k$.
\end{lem}
\begin{proof}
Use the basis of Lemma~\ref{spanN09} in which $x(g_0)$ is
diagonal. Conjugating the algebra in this way preserves $N$
and fixes $Z$. Then $v_{g_0}$ is a nonzero multiple of the
last diagonal projector $e$. The span in question is stable
under $\Delta$, since $Q_g$ is unchanged by conjugation and
$\gamma$ is a character. Hence it contains $x(h)e x(h)^{-1}$
for every $h\in\Delta$. This element has entries
\[
      x_{in}(h)/\chi_n(h),\qquad -x_{ni}(h)/\chi_i(h)
                                  \qquad(i<n)
\]
in its last column and row off the diagonal. Each occurs
nontrivially by the span already proved. Conjugation by
$x(g_0)$ acts on these coordinates with eigenvalues
\[
  \chi_i(g_0)/\chi_n(g_0),\qquad \chi_n(g_0)/\chi_i(g_0)\qquad(i<n),
\]
pairwise distinct and $\ne1$. Interpolation in this
conjugation operator isolates each coordinate, proving the lemma.
\end{proof}

\begin{lem}\label{testN09}
Start with a fixed finite level over $k_1$. There are finitely
many additional moving places satisfying \eqref{testgamma09}
and $0\ne u\in A$ such that at this enlarged level one has
\eqref{obsol9} with module $N$, multiplier $u$ and inertia
submodules $D_{\phi_a}$ at the additional places.
The global cochains have domain the pro-$p$ quotient at this
level over $k_1$, and the local conditions are
\eqref{locnew9} at the additional places and coboundaries
everywhere else in the level.
\end{lem}
\begin{proof}
As in the duality argument in Theorem~\ref{full9}, work with
dual cocycles on $H$ with the cyclotomic twist. At precision
$j$ the primal module is $N/\mathfrak m_A^j N$. The first
condition of \eqref{dualtest9} at all new places forces a dual
cocycle unramified outside the enlargement to be unramified
outside the original level. Indeed the action and the twist
are unramified there, and the restriction to inertia is an
additive homomorphism determined by the tame $p$-generator.

Let $\Lambda$ be the quotient of $H$ keeping
$\bar\epsilon=\epsilon\bmod p$ and the maximal pro-$p$ quotient
of $\ker\bar\epsilon$ unramified outside the original level.
That is, quotient by the kernel of this last map, normal in $H$
since we take all places above the level. It is finitely
generated as a profinite group by Lemma~\ref{fintest9}
over $k_1(\mu_p)$ and the finite cyclotomic quotient.
After imposing the inertia conditions the graph of each dual cocycle with
the action and twist factors through $\Lambda$. Indeed on
$\ker\bar\epsilon$ the dual module is additive of exponent
$p$ and the primal action has $p$-group image. The same is true of all the finite reductions
of $x$. Finite quotients used here give quotient systems of the ambient
group by the normal core argument in Theorem~\ref{full9}.

Construct $U_0$ and its universal cocycle $Y$ as in
Lemma~\ref{uniformN09}, now on $\Lambda$, with values in
$\operatorname{Hom}_A(N,U_0)$ and action
\[
                (hY)(b)=\bar\epsilon(h)Y(h^{-1}\cdot b).
\]
Use a free profinite group on the chosen finite generating
set in place of the free pro-$p$ group, since the semidirect
product may have a factor of order prime to $p$. The same
generator argument applies. In particular every finite dual
cocycle at precision $j$ is obtained by composition with an
$\mathbf F_p$-linear functional on $U_0/\mathfrak m_A^j U_0$.

Quotient $U_0$ further by the submodule generated by
$Y_h(D_h)$ for allowed new Frobenius elements $h$. Finitely
many places suffice by Noetherianity. We may choose a
conjugate of a Frobenius in imposing such a condition, since
transporting a fixed vector by $s$ and conjugating its
Frobenius by $s$ multiplies the cocycle evaluation by
$\bar\epsilon(s)$, by the cocycle rule. Here $s\in H$,
$D_{shs^{-1}}=s\cdot D_h$ and $\bar\epsilon(h)=1$. We include both
places of each pair in the enlargement. The second conditions of
\eqref{dualtest9} imply that the functional factors through
this new quotient $U_1$, since the conditions cover all multiples
of the two vectors. Write $Y$ also for the resulting cocycle
with $U_1$ as target of the functionals on $N$.

The maps $h\mapsto v_h$ and $h\mapsto Y_h$ are continuous
on $\Delta$ before extending scalars. Hence the density
explained at \eqref{testgamma09} gives
\[
                      Y_h(D_h)=0\qquad(h\in\Delta).
\]
For $r\in\Delta\cap\ker x$ and
$h\in\Delta$ one has $D_{rh}=D_h$ and $Y_{rh}=Y_r+Y_h$.
By Lemma~\ref{lastN09} choose $2n$ independent columns
among the $v_h$ and $Z$, and take their determinant $u\ne0$
in the coordinate basis of $N$. The map $Y_r$ kills all these
columns. The adjugate gives $uY_r=0$ integrally, even if
$U_1$ has torsion.

Choose $s_0\in G_{L_1}^*$ with $\epsilon(s_0)=-1$. Take a
cluster point $s$ of $s_0^{p^j}$ as $j\to\infty$. Then
$x(s)=1$ since $x$ has pro-$p$ image, and $\epsilon(s)=-1$
since $p$ is odd. For $h\in H$ the commutator of $s,h$ lies
in $\Delta\cap\ker x$ by normality of $G_{L_1}^*$ in $H$.
Comparing $Y_{sh}$ and $Y_{hs}$ gives
\[
                         2uY_h=uY_s-huY_s .
\]
Thus $uY$ has primitive $-uY_s/2$. By composition with
the functionals above, each finite dual cocycle satisfying
the conditions pulls back to a coboundary under multiplication
by $u$ on the primal module. Lemma~\ref{obstr9} in its
version before adjoining the roots of unity and the compact
coefficient argument following it now give the assertion.
Indeed in that version one tests the existence of a primitive
for the pulled-back cocycle, an equality of the same finite
tables with the fixed multiplier $u$ inserted.
\end{proof}

\subsection{Adding the last index}
\sectionopening{In this subsection, we extend the system of finite levels by one index (Theorem~\ref{allchain09}).}

\begin{thm}\label{allchain09}
There are nested finite levels over the fixed field $k_1$,
indexed by $n\ge1$, using only the moving places
\eqref{testgamma09}. Over $B_n=A_n[[S]]$ there are continuous
homomorphisms
\[
       \rho_n:H\longrightarrow\mathcal D_n(B_n)^\times
\]
at the respective levels with the following properties.
\begin{enumerate}
\item The homomorphisms reduce to one at the closed point,
satisfy $\rho_n(\sigma g)=(\rho_n(g)^\dagger)^{-1}$ and
have diagonal congruent to $(\chi_i)_i$ modulo $S$.
At each group above $p$ they are
intertwined with $c_v$ by intertwining matrices reducing to one. Thus the
representation is trivial at all pairs in $\mathcal V$.
\item The arrays on $\Delta$ span the entire array algebra
over the fraction field of $B_n$. At every moving place in
the allowed collection the Frobenius diagonal is
multiplicatively independent. At a place in the level with
Frobenius $f$ and inertia $i$, the arrays satisfy
\[
              i_{\rm arr}=1+P(f)_{\rm arr},\qquad
               P\in S B_n[Y],\qquad \deg P<n .
\]
No polynomial condition is imposed on the extra coordinates.
\item There are injective continuous local maps
$B_{n-1}\to B_n$ agreeing with the natural inclusions on
$A_{n-1}$, under which projection to the first $n-1$ indices
recovers the earlier homomorphism and intertwining matrices. The inertia
polynomials project by taking the remainder modulo the
characteristic polynomial of the projected array.
Use the zero polynomial for an absent place.
\end{enumerate}
\end{thm}

\begin{proof}
We first construct homomorphisms $x_n$ in
$\mathcal D_n(a_n S)$ with $0\ne a_n\in A_n$, congruent
to $x_n^0$ modulo $S$, with intertwining matrices reducing to $j_v^0$
modulo $S$. We work with a single local marking at each
place, using conjugate choices for a pair. We impose the
same conjugate inverse transpose rule on paired intertwining matrices.
For $n=1$ take $a_1=1$, $x_1=\chi_1$ and identity intertwining matrices
at the empty moving level.

For the step to $n$ use the previous level as the starting
one in Lemma~\ref{testN09}, and its enlarged level for $n$.
With the multiplier $u$ of that lemma make the substitution
\[
               S_{\rm old}\longmapsto u^2 S,\qquad
               a_n=a_{n-1}u^2.
\]
It is injective by comparison of coefficients in the domain.
In particular the old algebra now has exactly the parameter
required for projection. Every positive coefficient in the
prescribed first block, including its intertwining matrices and inertia
polynomials, is divisible by $u^2$.

Work modulo successive powers of $S$ in this new algebra.
Require all positive coefficients of the homomorphism and
intertwining matrices to be divisible by $u$. At a moving place write
$f'$ for the prescribed first block of Frobenius, $Q_{f'}$
for its monic polynomial and $P'$ for the prescribed first
block polynomial. At each precision require
\begin{equation}\label{newpoly09}
                 P(Y)=P'(Y)+b Q_{f'}(Y),\qquad b\in u S B_n
\end{equation}
with the coefficients read at that precision. The induction
starts modulo $S$ by \eqref{entryN09} with $P=0$.
The polynomials of degree less than the rank are unique
even at the truncated precisions. The diagonal entries of
Frobenius have pairwise distinct constant coefficients by
Lemma~\ref{spanN09}, so the diagonal evaluation matrix is
invertible over $k[S]/S^j$, and $A[S]/S^j$ injects there.

Suppose the requirements hold modulo $S^j$, $j\ge1$.
Lift to modulus $S^{j+1}$ as a continuous function $X$
on the pro-$p$ group at the enlarged level, taking the
prescribed coefficient in degree $j$ in the first block
and zero in the other coordinates. The multiplicative kernel
of reduction with first block fixed consists of $1+S^jN$.
Indeed multiplication of differences uses only the product
at $S=0$, and conjugation by $X$ on this kernel is exactly
the action via $x_n^0$.

We need local homomorphisms $Y_v$ lifting the same reductions
and projecting to the prescribed first block.
\begin{itemize}
\item At $p$ lift the intertwining matrix by the same coefficient rule as
for $X$ and conjugate $c_v$ by it.
\item At a moving place lift Frobenius by $f=X(\phi)$.
In \eqref{newpoly09} take coefficient zero for $b$ in
degree $j$, using the actual $Q_{f'}$ at this precision.
Use $1+P(f)$ on the array of inertia. This projects correctly
by Cayley--Hamilton. Use the prescribed old extra coordinates
of inertia and lift the last extra coordinate by putting zero
in degree $j$. The resulting element commutes with $f$, since
$1+P(f)$ in the full algebra commutes with it and all pure
extra vectors are central. The two elements reduce to one at
the closed point and hence determine a continuous homomorphism
on \eqref{localflat9}. Indeed the subgroup reducing to one is
pro-$p$, by reduction at successive powers of the maximal
ideal.
\end{itemize}
All these choices in degree $j$ are preliminary and need
not be paired yet.

Define the cochains $c,d_v$ in $N$ by
\[
 X(g)X(h)X(gh)^{-1}=1+S^j c(g,h),\qquad
 X|_v=(1+S^j d_v)Y_v .
\]
Associativity gives $dc=0$ and multiplication on the local
group gives $d d_v=c|_v$. Both cochains have values in $u^2N$.
To see the divisibility reduce the coefficients modulo $u^2$.
Then $a_n S$ vanishes, all positive coefficients lie in a
square-zero ideal, and degree $j$ vanishes for the preliminary
global lift, the preliminary intertwining matrix lifts, and both generators
of every moving local lift. For inertia this uses
\eqref{newpoly09} and the divisibility of the prescribed block
coefficients. Products and inverses preserve the absence of
degree $j$, since any term with two positive degrees vanishes.
For local elements pass from words to limits by closedness.
This proves the assertion also when $j=1$, and it is automatic
for $u$ a unit.

Division by $u^2$ on its image is continuous by compactness
and injectivity. Apply Lemma~\ref{testN09} to $c/u^2,d_v/u^2$.
It supplies a cochain $w$ with
\[
                  dw=c/u,\qquad d_v/u-w|_v\in\mathcal L_v .
\]
Replacing $X$ by $(1-u S^j w)X$ gives a homomorphism.
Its difference from $Y_v$ is the local cocycle
$u(d_v/u-w|_v)$ in degree $j$. At old and wild places this
is conjugation by an element of $1+u S^j N$. Indeed the
coboundary $g\cdot m-m$ corresponds to conjugation by
$1-u S^j m$ after multiplication by $u$. At $p$ adjust
the intertwining matrix by this left factor. At old moving places retain
the same polynomial under conjugation. At an additional
place the correction at inertia in degree $j$ is
\[
                     u(\lambda v_\phi+\nu Z)
                                 \qquad(\lambda,\nu\in A).
\]
Since the constant coefficient of inertia is one, this
correction is additive. Increase $b$ by $u S^j\lambda$.
This is exactly the required array change in
\eqref{newpoly09}, since $Q_{f'}$ at $S=0$ is $Q_\phi$
and $P$ has zero constant coefficient in $S$. In particular
changing Frobenius in degree $j$ makes no further change
at inertia.

We verify polarization at this step. Transform a homomorphism
by conjugating the argument by $\sigma$ and applying inverse
transpose, and transform the paired intertwining matrices by inverse
transpose. This preserves the prescribed projection and
the reduction modulo $S^j$. It preserves the divisibility
of positive coefficients since modulo $u$ the parameter
vanishes and the entries are constant in $S$. The inertia
polynomial at a transformed Frobenius $f$ is represented
by
\[
                      (1+P(Y^{-1}))^{-1}-1
                          \pmod {Q_f(Y)}
\]
from the opposite place. This expression is defined because
$Q_f$ has unit constant term in $Y$ and $P$ vanishes modulo
$S$. The degree less than $n$ representative has coefficients
divisible by $u S$, and its remainder on the first block
must be the prescribed $P'$ by uniqueness. Its top coefficient
therefore gives $b$ in \eqref{newpoly09}. The transformed
and original representatives agree modulo $S^j$, again
by uniqueness.

Take the coordinatewise midpoint of the two lifts and of
their intertwining matrices. All differences lie in the square-zero
degree $j$ ideal. Multiplication is affine in these simultaneous
differences, and inversion is affine by
$(a+d)^{-1}=a^{-1}-a^{-1}d a^{-1}$ for such $d$.
Thus the midpoint satisfies both the homomorphism and intertwining matrix
equations and is fixed by the involution. Averaging the
polynomials works as well, since a degree $j$ Frobenius
difference contributes nothing after multiplying by the
positive-degree polynomial coefficients. This proves the
induction step with all requirements.

Take the coefficientwise limit, which is continuous by
reduction at each finite precision. Apply \eqref{discmult09}
with $z=a_n S$ to the result and the intertwining matrices to define
$\rho_n$ and its intertwining matrices. The map preserves the prescribed
projections by our substitution and leaves the wild diagonal
elements fixed. Before this scaling, a determinant of array
coordinates at finitely many elements of $\Delta$ is nonzero
modulo $S$ by Lemma~\ref{spanN09}. Scaling multiplies that
determinant by $(a_n S)^{n(n-1)}$, preserving nonvanishing.
Diagonal multiplicative independence at the allowed markings
follows by setting $S=0$.

Finally the charts hold for every choice of marking at
a given place. In the finite closed $B_n$-algebra generated
by the Frobenius array, the inertia array belongs to one
plus $S$ times that algebra, as do all its $\Z_p$-powers.
A changed Frobenius therefore generates modulo $S$ and so
generates by Nakayama, as in Theorem~\ref{finchain09}.
Conjugation carries the chart to the corresponding chart.
Monic reduction gives the degree bound and projection
compatibility by uniqueness. This completes the proof.
\end{proof}

For any consecutive interval of indices, project from the
rank given by its right endpoint. Enlarging the endpoint
and then projecting gives the same data after the indicated
inclusion of coefficient rings. This holds for the intertwining matrices,
for the internal extra coordinates and for the charts, with
the latter translated by $Y=1+X$ if written in the Frobenius
minus identity variable. The span over the fraction field is
preserved by projection. Restriction to $K$ preserves the
span since $\Delta\subset K$. At a conjugate decomposition
group transport its intertwining matrix by the value of the conjugating
element, using the conjugated diagonal character. These
transports commute with projection.

This is a system on the locus with all cuts imposed in
characteristic $p$. A larger rank may require more moving
primes. The construction fixes the wild diagonal characters
and arranges triviality on $\mathcal V$. It does not prescribe
several independent variations with different sets of trivial
wild restrictions. In particular no assertion of occurrence
in automorphic cohomology follows from the construction.

\begin{cor}\label{kernall09}
Use any complete discrete valuation coefficient ring of
characteristic zero with residue field $\kappa$ of
characteristic $p$. On every finite consecutive
interval there is a prime of the formal solution coordinates
at a finite level satisfying the following
conditions.
\begin{itemize}
\item the coefficient uniformizer, the scalar weight parameter
and all cut parameters are zero,
\item the local models at $p$ are diagonal, with the distinguished
characters identically one. On elements with torsion image in
local abelianization their determinant and trailing determinants
are one and their extra coordinates are zero,
\item the global homomorphism, intertwining equations, unramified
conditions and array charts hold, with zero chart off level.
\end{itemize}
At the prime the arrays on the cyclotomic kernel have full
span over the fraction field, and distinct monomials in the
diagonal characters are distinct on each allowed decomposition
group. Contraction along the consecutive subinterval maps
gives exactly the primes assigned to those subintervals.
\end{cor}
\begin{proof}
Evaluate the coordinates at the preceding solutions restricted
to $K$, using reduction to $\kappa$ and then extension from
$\mathbf F_p$ to $\kappa$ in the power series domains.
Only coefficient inclusions of power series rings are
used in this extension, so algebraic closure of $\kappa$
is unnecessary. All
increments from the identity belong to the maximal ideal,
including the entries of the intertwining matrix increments and the
coefficients of the translated charts. Thus evaluation of
the completed coordinate functions is defined, by convergence
in the maximal ideal topology. With the convention of first
taking functions in finitely many coordinates one uses the
same evaluation on each such algebra. The kernel is prime
by the domain property. The local characters kill torsion
since they come from $\Z_p$-valued homomorphisms. All other
equations follow from the theorem and the level convention
in \S\ref{fullord9}. For unnormalized trailing determinant
coordinates use $e_j=u_j\prod_{i>j+1}y_{ii}$ for an element
with array $y$ and extras $u$. Passing to a block ending at
$r$ divides those $e_j$ internal to the block by
$\prod_{i>r}y_{ii}$, a unit, giving exactly the projection
on the normalized coordinates. This applies to the intertwining matrices
as well.

The determinant exhibiting full span is the evaluation of a
coordinate determinant, so it stays nonzero in the quotient
by the kernel and supplies a common denominator there by the
adjugate. Monomials are separated by the chosen Frobenius.
All the power series substitutions stay injective over $\kappa$
by coefficient comparison. Therefore evaluation after any
subinterval map has the same kernel as evaluation at the
assigned interval itself. In particular if $\mathfrak y_{a,n}$
denotes the prime for $[a+1,a+n+1]$, contraction to the indices
$[c+1,c+k+1]$ inside this interval gives $\mathfrak y_{a+c,k}$
whenever $c+k\le n$. This very prime is a common generalization
of the two resulting primes at its own finite level.
\end{proof}

\section{Trivial local restrictions in the initial ranks}\label{quiet09}

There is a difficulty with making every initial character
trivial on all the groups over $p$. A continuous
$\Z_p$-valued character of an ordinary totally imaginary
number field, unramified off $p$ and trivial at $p$, factors
through the finite class group, so it is zero. We will allow
a finite level of moving primes. First we arrange an ordinary
unramified character of large finite order. Lifting it with
the help of the new primes leaves the inertia values much
more divisible than the Frobenius values. We use this
difference in an integral polynomial interpolation.

\subsection{Three additive characters}

Take the tower of Proposition~\ref{realtower9} with the indicated
lower bound on the local degrees. Partition the eight original
places over $p$ into a distinguished place, four other places,
and the remaining three. Use $\mathcal V$ for all pairs above
the first five. The following construction permits any such
choice. Write $q_0$ for the number of initial indices, for
example $3N$. Choose $M\ge2$ with $p^{M-1}\ge q_0\ge1$.

\begin{lem}\label{finiteanti09}
After a further finite real tower split above $p,T$ there
exists a continuous anticyclotomic
$\xi:G_{k_0}\to\Z/p^M\Z$ unramified everywhere, zero on the
local groups over $p$, and surjective on
$G_{L_0}\cap\ker\epsilon$. Here $F_0,k_0,L_0$ include that
further tower.
\end{lem}
\begin{proof}
Before the further steps take a finite place of the real
field outside $T'$ splitting in the compositum of the current
$L_0$ and the $p^M$-th cyclotomic field, by
\cite[Theorem~8.31]{MilANT}. At one place of $k_0$ above it
prescribe the totally ramified cyclic extension of degree $p^M$
given by that root of a uniformizer. The presence of $\mu_{p^M}$
and Eisenstein's criterion give this Galois group. Prescribe
trivial extensions at the conjugate place and at all places
over $p,T$. The same Grunwald--Wang theorem used in
Proposition~\ref{realtower9} applies to this odd prime power
\cite[Proposition~2.1 and Theorem~2.3, pp.~6--7]{Wang}.
Subtract from the resulting character its conjugate. The
difference is still surjective on inertia at the first
place, and this inertia lies in $G_{L_0}\cap\ker\epsilon$.
Use the simultaneous ramification removal in \S\ref{farc9}
on this finite character. It preserves the indicated image,
and the character stays zero at $p$ and anticyclotomic under
restriction. At the additional ramified prime of each step,
inertia fixes the old auxiliary fields, lies in $\ker\epsilon$
and surjects onto the cyclic step. Adjusting by this inertia
preserves the full cyclotomic image as well. This applies
also to the last step below, and the local images over $p$
are unchanged by splitting. This proves the assertion.
\end{proof}

Take $\gamma$ as in Lemma~\ref{antiN09}, with the following
additional restrictions. At one side of each pair over $p$
choose an element of inertia of cyclotomic image $1+p$ as
in Proposition~\ref{realtower9}. Impose zero on it as well.
This is possible. The sum $b$ of the local degrees above
an original place is the same for all eight, and there are
at most $8b/100$ pairs. The three available sets of unit homomorphisms
give $3b$ variables, and the uniformizer and additional
conditions contribute at most $16b/100$. The conjugate elements
give the same cyclotomic image and zero value at the opposite
places. Take also $\gamma_1$ by the same logarithm construction
with a nonzero functional on the units at one side of
\emph{every} pair, taking the negative conjugate on the other
and imposing no uniformizer conditions. Its restriction to
each inertia group over $p$ is nonzero.

Make the last cyclic step $F_1/F_0$ of \S\ref{pern09}, using
the inert set $\mathcal J$ there. The image of $\xi$ on
$\Delta_1$ remains full by the same inertia adjustment as in
\S\ref{farc9}, since $\xi$ is now unramified. Both $\gamma$
and $\gamma_1$ remain nonzero on $\Delta_1$ by the argument
there for $\gamma$. From now on use the groups with superscript
$*$ of \S\ref{moving9}. We continue to write $\Delta$ for
$G_{L_1}^*\cap\ker\epsilon$, and pull back the three characters.

\begin{prop}\label{quietanti09}
There are a finite set $W$ of moving places of $F_0$ and an
anticyclotomic continuous homomorphism
$\gamma':G_{k_0}^*\to\Z_p$ satisfying the following conditions.
The places in $W$ have degree one and split completely in
$L_1(\mu_p)$ over $F_0$. The character is unramified outside
$W$ and trivial at every group over $p$. At every marking
above $W$ we have
\begin{equation}\label{deepanti09}
 \gamma_1(\phi)\gamma(\phi)\ne0,\qquad
 v_p(\gamma'(\phi))=1,\qquad \gamma'(\tau)\in p^M\Z_p .
\end{equation}
On $\Delta$ each of the three additive characters is nonzero.
\end{prop}

\begin{proof}
Use Proposition~\ref{splitdet9} at $E'=k_1(\mu_p)$ with empty
old moving level. Condition \eqref{witness9} holds since the global
and local images on this field are $1+p\Z_p$ by the choice
of the tower. The image of $\Delta$ on the cyclotomic kernel
of the old pro-$p$ quotient is surjective, as in
\S\ref{fullord9}, since $[L_1(\mu_p):E']$ is prime to $p$.
For each additive $\mathbf F_p$-character on the old global
pro-$p$ quotient which is not proportional to
\eqref{sigmaeps9}, require a detecting place. Its restriction
to $\Delta$ is nonzero by the procyclic argument of
\eqref{detect9}. We can require simultaneously
\[
                      \xi(\phi)\not\equiv0\pmod p,\qquad
                      \gamma_1(\phi)\gamma(\phi)\ne0 .
\]
Indeed the union of the kernels of two nonzero characters
to $\mathbf F_p$ cannot cover a group. If neither kernel
contains the other, multiply an element of each outside the
other. This leaves a nonempty open set, and the last two
vanishing conditions to be avoided cut out closed subgroups
with empty interior. Include also one place satisfying the
displayed conditions even if there are no characters to detect.

Use the density proof in \S\ref{fullord9} with the finite
extension $L_1(\mu_p)/F_0$, normal since $L_0/F_0$ and
$F_1/F_0$ are normal. Every chosen element lies in
$\Delta$, hence fixes this extension. We obtain places
of $F_0$ of degree one split in that extension, avoiding
earlier rational primes. Include all the places over them
in $E'$. The additional conditions hold for all choices
above the same place of $F_0$ because $\xi,\gamma,\gamma_1$
are unramified there and conjugation over $F_0$ preserves
their values up to sign. This gives the desired finite
$W$ satisfying \eqref{detect9} upstairs.

By Proposition~\ref{splitdet9} the abelian pro-$p$ group at
this level for $E'$ modulo the images of the groups over $p$
is finite free over $\Z_p$. The restriction of $\xi$ factors
through it. By lifting the values on a basis we obtain a
continuous homomorphism $\psi:G_{E'}^*\to\Z_p$ reducing
to $\xi$ modulo $p^M$, trivial at $p$ and unramified outside
$W$. We explain how to return to $k_0$, keeping the loss of
one power of $p$.

Write $H_0=G_{k_0}^*$ and $H'=G_{E'}^*$. Choose representatives
$r_i$ for the cosets $H_0/H'$. For $h\in H_0$ write
$hr_i=r_{hi}h_i$ with $h_i\in H'$ and put
\[
            \theta(h)=\sum_i\psi(h_i),\qquad
            \gamma'(h)=\tfrac12(\theta(h)-\theta(\sigma h)).
\]
The permutation rule gives continuous homomorphisms, with
the latter anticyclotomic. In each cycle of the permutation
the summands add to $\psi(r_i^{-1}h^l r_i)$ where $l$ is the
cycle length. This is zero if $h$ is in an inertia group
outside $W$ or a decomposition group above $p$, by the
corresponding property upstairs. Modulo $p^M$ the contributions
of the coset representatives cancel, and $\xi$ is anticyclotomic.
Consequently
\[
                  \gamma'\equiv [E':k_0]\xi
                              =p(p-1)\xi\pmod{p^M}.
\]
Here $[k_1:k_0]=p$ by total reality of $F_1$ and the CM
quadratic extension, and $[E':k_1]=p-1$ by the cyclotomic
image. This proves \eqref{deepanti09} and the nonvanishing
on $\Delta$ by the surjectivity there of $\xi$.
\end{proof}

Choose as allowed places over $F_1$ those of \S\ref{fullord9}
at which all three characters are nonzero on Frobenius,
including all places above $W$. This condition is independent
of the lift of Frobenius by \eqref{deepanti09} at $W$ and by
unramifiedness elsewhere. In the density argument one may avoid
$W$ and exclude the three closed kernels with empty interior
in $\Delta$. The allowed collection is stable under the group
over $F_1$, since the three characters change only by sign.

\begin{lem}\label{mixedcoc09}
Choose $g_0\in\Delta$ at which all three characters are
nonzero. For each ordered pair $\lambda,\mu\in\{\gamma',\gamma\}$
there exists a continuous function
$E_{\lambda,\mu}:G_{k_1}^*\to\mathbf F_p[[X,Y]]$ satisfying
the conclusion of Proposition~\ref{commoncoc09} with
\[
                  \alpha=(1+X)^\lambda,\qquad
                  \beta=(1+Y)^\mu ,
\]
using $\Delta$ in place of $\Delta_1$ and permitting ramification
also above $W$.
\end{lem}
\begin{proof}
Use $G_{k_0}^*$ with the level consisting of the groups
over $p$, the fixed inert places of $\mathcal J$ and the
moving places above $W$. All three characters vanish on
the entire decomposition groups at $\mathcal J$. In fact
each is unramified there and negated by conjugation, and
the conjugate of a Frobenius gives the same value because
the place is inert. At fixed places the finite quotient
comparison uses the ordinary local group. This follows
for primes away from $p$ too, since there are only finitely
many maps to any fixed finite $p$-group. Indeed wild inertia is killed and tame inertia has cyclic
image of bounded order. A lift of Frobenius and a tame
inertia generator determine each map on the entire group. Allowing the fixed
set $\mathcal J$ in Lemma~\ref{fintest9} just replaces the
empty moving level there by another fixed ramification set.
Its finite image bounds follow by the same finite extension
theorem.

At precision $j$ the action on $M_j$ in the proof of
Proposition~\ref{commoncoc09} has finite $p$-group image.
Represent it at ordinary indices, and use \eqref{gwfin9}
there with the full local condition at every finite place.
The additional moving factors are at least one by the
local Euler characteristic away from $p$. All other bounds
in \eqref{zcount09} are unchanged, including the triviality
of the local module and its dual at the fixed inert places.
The global cocycle count passes to the pro-$p$ quotient
at this level. Indeed the graphs into the semidirect
product of $M_j$ by the action give exactly the finite
comparison used in Theorem~\ref{relrank9}, and its proof
for the primal cocycles requires no roots of unity in
$k_0$. In particular independent tuples remain independent,
by testing their simultaneous images for linear relations.

Impose zero at the groups above $p$ and at $g_0$, at the
same bound as before. Apply the row argument of
Proposition~\ref{commoncoc09}, with the same quadratic lower
bound and nonzero $\alpha(g_0)-\beta(g_0)$. On passing to
$G_{k_1}^*$ the inertia at $\mathcal J$ is killed by the
index $p$ restriction on the fixed local groups. The normal
subgroup argument there applies to $\Delta$ since $L_1/F_0$
is normal. It gives the required nonsplit restrictions.
\end{proof}

\subsection{Interpolation without inverting differences of late nodes}

In a finite list of consecutive indices $1,2,\ldots$ call
$i$ initial if $i\le q_0$ and late otherwise. More generally we may use any sublist. Use one
variable $X_i$ per index and put
\[
    D=\prod_{\text{late }j} X_j,\qquad
    f_i=\begin{cases} X_i D^b & i\text{ initial},\\ X_i & i\text{ late},\end{cases}
    \qquad
    \lambda_i=\begin{cases} \gamma' & i\text{ initial},\\
                                      \gamma & i\text{ late}.
                    \end{cases}
\]
Use $D=1$ for an empty product. Fix a positive integer $b$
once for all ranks, satisfying
\begin{equation}\label{interpchoice09}
        b>q_0\max_{v\text{ over }W}p^{v_p(\gamma(\phi_v))}.
\end{equation}
The valuations are independent of the choice of marking
since $\gamma$ is unramified and anticyclotomic.
Use the characters
\[
                         \chi_i=(1+f_i)^{\lambda_i}.
\]
Substitution $X_i\mapsto f_i$ on the power series ring is
injective. Indeed, expanding in the initial variables,
the coefficient of each monomial of total initial degree
$h$ is multiplied by $D^{bh}$ in the domain of late
variables. When passing to a larger list the old characters
are therefore recovered by the injective substitution
multiplying just the old initial variables by
$(\prod_{j\ {\rm newly\ late}} X_j)^b$.

\begin{lem}\label{interpq09}
At each marking above $W$ there is a unique polynomial
$P(T)$ of degree less than the list length, with coefficients
in the maximal ideal of $\mathbf F_p[[(X_i)_i]]$, such that
\[
                   P(\chi_i(\phi)-1)=\chi_i(\tau)-1
                                \quad\text{for all }i .
\]
For an absent place use $P=0$. The polynomials restrict
under the preceding substitutions and monic reduction
on sublists.
\end{lem}
\begin{proof}
Let $r$ be the number of initial indices. The nodes
$t_i=\chi_i(\phi)-1$ are distinct by injectivity of the
substitution and \eqref{deepanti09}. Thus uniqueness follows
over the fraction field and gives restriction compatibility.
For $r=0$ the zero polynomial works. For $r>0$ set
\[
   G(T)=(1+T)^{\gamma'(\tau)/\gamma'(\phi)}-1,\qquad
   A(T)=\prod_{i\ {\rm initial}}(T-t_i),\qquad
   B(T)=\prod_{j\ {\rm late}}(T-t_j).
\]
By \eqref{deepanti09} the exponent is in $p^{M-1}\Z_p$,
and $G$ has order at least $p^{M-1}\ge r$, including the
case $G=0$. At initial nodes $G(t_i)=\chi_i(\tau)-1$
by continuity of powers.

Write $C=\mathbf F_p[[(X_i)_i]]$. In $C[T]/A$, a free
module with basis $1,\ldots,T^{r-1}$, the class of $T^r$
belongs to the maximal ideal of $C$ times the module.
Thus $G(T)$ converges there. The coefficients of its
representative of degree less than $r$ belong to
$D^b\mathfrak m_C$, since all the nonleading coefficients
of $A$ do and this ideal is closed. If there are no late
nodes, the representative itself works.

Otherwise put $d_\phi=p^{v_p(\gamma(\phi))}$.
At a late node $t_j$ is $X_j^{d_\phi}$ times a unit.
At an initial node $t_i$ is divisible by $D^b X_i$.
Hence $t_i-t_j$ is $X_j^{d_\phi}$ times a unit, by
\eqref{interpchoice09}. Multiplication by $B$ on $C[T]/A$
has determinant
\[
             \prod_{i\ {\rm initial}} B(t_i)
                      =D^{r d_\phi}\cdot\text{a unit},
\]
by diagonalization over the fraction field. The adjugate
therefore solves $B H=G\bmod A$ with $H$ of degree less
than $r$ and all coefficients in $\mathfrak m_C$, since
$b>r d_\phi$. Then $P=B H$ has the required degree and
values, including zero at all late nodes.
\end{proof}

\subsection{The compatible system and its specialization at scale zero}
\sectionopening{In this subsection, we choose the system so that specialization at scale zero respects the ordering (Theorem~\ref{quietchain09}).}

\begin{thm}\label{quietchain09}
One can choose the system of Theorem~\ref{allchain09} with the
new $\chi_i$ and with the following changes.
\begin{enumerate}
\item Include the places over $W$ at every level. At them
the chart polynomials have coefficients in the maximal ideal,
with constant terms in $S$ given by Lemma~\ref{interpq09}
after translation to the appropriate variable. Elsewhere
they are as in the theorem.
\item The maps on the $X_i$ are the injections just described.
The $Z_{ij}$ are unchanged. The local models above $p$ are
still the fixed diagonals $c_v$. They are trivial on all
initial indices and on all indices at $\mathcal V$.
For every place above $p$ all their characters factor through
the restriction of $\gamma$, whose kernel contains an
element with $\epsilon=1+p$.
\item Before scaling by \eqref{discmult09}, the specializations
at $S=0$ are given by \eqref{entryN09} with $E_{ij}$
obtained from $E_{\lambda_i,\lambda_j}$ by substitution
of $f_i,f_j$. On the initial indices, the kernels of
evaluation at this scale zero specialization are compatible
even under arbitrary injections of the ordered sets of
indices, with the induced reordering of coordinates.
\end{enumerate}
The conclusions of Corollary~\ref{kernall09} hold with the
same changes of conditions.
\end{thm}
\begin{proof}
Use the two-variable classes of Lemma~\ref{mixedcoc09},
one fixed choice for each ordered pair of types. All the
calculations in \eqref{entryN09} and Lemma~\ref{spanN09}
apply by the injectivity of the substitution. Choose the
intertwining matrix entries from the respective local primitives by
the same rule for each pair of types, using zero when
both characters restrict to one. At places above $W$,
the arrays at scale zero for inertia and Frobenius commute
by \eqref{localflat9}. Over the fraction field diagonalize
Frobenius by an element with diagonal one. Then inertia
has diagonal array too, by the pairwise distinct diagonal
eigenvalues. Lemma~\ref{interpq09} gives the array equation
in this basis, hence in the original basis and over the
integral domain. All extra coordinates at scale zero are
zero. Regularity and multiplicative independence now hold
on the entire allowed collection, including the places
above $W$.

The proof of Lemma~\ref{lastN09} uses only the respective
span and independence at $g_0$. In Lemma~\ref{testN09}
start with the level already containing $W$. The new
representation $x$ at scale zero may be ramified at $W$.
It still descends to the old quotient used in the proof.
There is no restriction on its inertia at old places in
the argument with the universal cocycle. The additional
places for that lemma can be chosen away from $W$, and
the allowable elements with nonzero values of the three characters
are dense there. Here and in Lemma~\ref{lastN09} require
all three values to be nonzero in place of
\eqref{testgamma09}.

For rank one take the new $\chi_1$ and the indicated
degree zero charts. In the passage to the next rank first
make the injection on the $X_i$. Then make the substitution
$S_{\rm old}\mapsto u^2 S$ of Theorem~\ref{allchain09}.
At old places over $W$, allow $b$ in \eqref{newpoly09}
to have its prescribed constant term in $S$, still
requiring every positive coefficient to be divisible by
$u$. Such a constant term exists by the monic reduction
in Lemma~\ref{interpq09}. The positive coefficients of
the prescribed block and its polynomial are again divisible
by $u^2$. The preliminary local homomorphism at each such
place is constructed by the very same rule. In particular
no degree $j$ term appears modulo $u^2$, since the degree
$j$ coefficients of the preliminary Frobenius and the
polynomial coefficients vanish there, and all products
of two positive coefficients vanish. An old place is
corrected only by conjugation, so its chart is preserved.
At new places the polynomial still vanishes modulo $S$.

In the polarization step inversion of a chart representative
now uses the maximal ideal topology instead of nilpotence
in $S$ alone. It converges in the finite free algebra
modulo $Q_f$. Modulo $u$ the polynomial and the Frobenius
are constant in $S$, as required. In taking midpoints,
evaluation of the polynomial is affine in the simultaneous
degree $j$ differences of its coefficients and its argument,
since the ideal of differences is square-zero. This gives
the chart of the midpoint also when the constant term in
$S$ is nonzero. For a change of marking use the maximal
ideal in place of $(S)$ in the final Nakayama argument.
Specifically one reduces inside $B_n[f]$ modulo
$\mathfrak m_{B_n}B_n[f]$, where $f$ denotes the Frobenius
array. The chart puts inertia in $1+\mathfrak m_{B_n}B_n[f]$.
These are all the changes in the lifting proof.

At scale zero, products on distinct off-diagonal entries
decouple. For any injection among initial index sets the
characters have the same type and the selected class is always
$E_{\gamma',\gamma'}$. Send the variables for each entry
to those of its image. This embeds the smaller coefficient
ring and carries the smaller array to the selected entries
of the larger one. The base intertwining matrices are the identity there.
Transported intertwining matrices are also compatible because array
multiplication and inverse transpose at scale zero commute
with such selections. The chart compatibility is
Lemma~\ref{interpq09}. Thus evaluation kernels agree.
Finally the element of inertia with $\epsilon=1+p$ and
$\gamma=0$ constructed above belongs to the required local
group after restriction since the last real step splits
over $p$ and the auxiliary fields in \S\ref{fullord9} split
there. This proves the theorem.
\end{proof}

We discard the extra coordinates and record the
specialization and local parameters fixed by the construction.
For $g\in G_{F_1}^*$ write $g=h\sigma^e$ with $h\in H$
and $e=0,1$, using $\sigma$ also for the chosen complex
conjugation. Put $r(g)=x_n(h)_{\rm arr}$ in the algebra
before scaling and write $g\star y=y$ for $e=0$,
$g\star y=(y^\dagger)^{-1}$ for $e=1$ on its units.
Then
\begin{equation}\label{starplain09}
                 r(gg')=r(g)(g\star r(g'))
\end{equation}
by the polarization equation. This holds also at scale zero
and after scaling. For each place of $F_1$ over $p$ fix one
place in the chosen half of its CM pair and a decomposition
group there. For any desired conjugate place fix $g$
transporting the base decomposition group to it, using $1$
for the base place itself. Take
\[
        c_{\rm new}(g h g^{-1})=g\star c_{\rm base}(h),
           \qquad j_{\rm new}=r(g)(g\star j_{\rm base}).
\]
The intertwining equation follows from \eqref{starplain09}.
The first expression gives exactly the restriction of the
diagonal characters by anticyclotomicity. The same choices
on the full algebra give the intertwining matrices before discarding extra
coordinates.

For an interval write $\mathfrak r$ for the evaluation kernel
at $S=0$ before scaling, including the variable $z$ for
the scale, and $\mathfrak d$ for the evaluation kernel
before scaling with $z=a_n S$. Take the arrays, the data
\eqref{starplain09}, the chart coefficients, local diagonal
models and intertwining matrices as coordinates. Include the cut parameters
and scalar weight parameter, still zero. Then
\begin{equation}\label{qrel09}
              \mathfrak d\subseteq\mathfrak r,\qquad
                         z\notin\mathfrak d,\quad z\in\mathfrak r .
\end{equation}
Their contractions to the local models, weights and cut
parameters alone agree because those entries are independent
of $S$. Their span and independence assertions follow from
the proof of Theorem~\ref{allchain09}, using the nonzero
determinant before scaling as well. For the coordinates
without a scale variable use the kernel $\mathfrak b$ after
scaling. It is the inverse image of $\mathfrak d$ under
the coordinate substitution multiplying all off-diagonal
entries, including those of intertwining matrices, by $z$. Its restriction
to the $K$-coordinates is exactly the evaluation kernel
from Corollary~\ref{kernall09} on forgetting the extra
coordinates. Indeed the homomorphisms and intertwining matrices on $K$
were obtained by those very projections. In all of these
statements subintervals can be taken from longer prefixes by
the injective transitions already proved.

There is also a useful local consequence for $\mathfrak b$.
At each place over $p$ the local diagonal characters in this
quotient are trivial on the kernel of a single additive
$\Z_p$-valued character. That kernel contains an element on
which $(\epsilon-1)/p\bmod p$ is nonzero. This follows from
the second assertion of Theorem~\ref{quietchain09} and holds
even when the additive character itself is zero.

\section{Regularity at polarized array solutions}\label{sreg09}

We next prove a comparison at the level of irreducible
components. In this section we work with arrays, discarding
all extra coordinates, and allow the cut parameters to vary.
The regularity calculation takes place over the field before
adjoining the $p$-th roots of unity. This removes a scalar
obstruction even when the rank is divisible by $p$.

\subsection{The equation ring}

Write $m$ for the size of a fixed interval. Use $m-1$
parameters $t_j$ and either one further parameter $z$ or
the constant $z=1$. Define an array algebra $\mathcal A(z,t)$
over a power series ring by using the matrix entry weights
\[
            w_{ik}=z^{[i\ne k]}\prod_{k\le j<i} t_j .
\]
Thus the contribution of $x_{il}y_{lk}$ to entry $ik$ is
multiplied by $w_{il}w_{lk}/w_{ik}$, a monomial with
nonnegative exponents. The formula is applied after this
cancellation, even when some parameters vanish. To check
the rule, each downward crossing of a cut from $i$ to $k$
requires at least one such crossing on the path $i,l,k$.
Associativity, the unit and Cayley--Hamilton for the weighted
matrix follow by injection into matrices over a polynomial
ring and specialization. Transpose is an anti-involution
since $w_{ik}/w_{ki}=(\prod_{j<i}t_j)/(\prod_{j<k}t_j)$
before specialization. At $t=0$ this is the array part
of $\mathcal D_m(z)$. At $z=0$ the product is independent
of $t$, with all products of two off-diagonal basis elements
zero. Scaling the off-diagonal entries by $z$ gives an
algebra map to $\mathcal A(1,t)$ for all $t$.

Fix a level over $F_1$ as in \S\ref{quiet09}. Work over
$\mathbf F_p$ at first. The equations will be the following.
\begin{enumerate}
\item Take a polarized homomorphism on $H$, reducing to the
identity and unramified outside the level. Extend by
\eqref{starplain09}.
\item On one group above $p$ per place of $F_1$ take
a diagonal model of characters reducing to one and trivial
on torsion in local abelianization. Take an intertwining matrix reducing
to one and impose the intertwining equation. Transport these
models and intertwining matrices as in \S\ref{quiet09}.
\item At one marking per moving place of $F_1$ take a
polynomial of degree less than $m$, with coefficients
in the maximal ideal, and impose $i=1+P(f-1)$ on inertia
and Frobenius. At off-level markings take zero.
\end{enumerate}
The scalar weight parameter is fixed to zero. The $t_j$
are unrestricted in the maximal ideal, as is $z$ when
variable.

These equations give a presentation
\begin{equation}\label{regpres09}
  U=P_0/I,\qquad P_0=L[[Y_1,\ldots,Y_h]]
\end{equation}
where $L$ is the power series ring over $\mathbf F_p$
on the variable parameters and the diagonal character
variables. Indeed one may use free generators of the
quotient by torsion of each maximal abelian pro-$p$ local
group at $p$, as in \S\ref{detlift9}. Use independent
principal unit values there. For the global group use
finitely many topological generators at this level and
assign arrays of variables plus the identity. The
congruence subgroup in our algebra is pro-$p$ over
complete Noetherian local coefficient rings with finite
residue field, by the successive additive quotients.
Use the free pro-$p$ group, imposing the relations, the
polarization, the intertwining equations and the charts as in
\eqref{presg9}. Include in the $Y$ the intertwining matrix increments
and chart coefficients. All evaluations of
the global homomorphism factor through that quotient,
while the local character variables are first defined
independently on the local groups. The involution of the
global group preserves the level. All these operations
are continuous and the ideal generated by the equations
is closed by Noetherianity and completeness.

Other markings admit canonical charts in this presentation.
Indeed set
\[
    B=U[Y]/Q_f(Y),\qquad
    Q_f(Y)=\det(Y-\text{weighted matrix of }f).
\]
In $B$ put $J=1+P(Y-1)$. Then $Y$ is a unit and
$J\in 1+\mathfrak m_U B$. Replacing the marking within
one decomposition group changes the generators to
$YJ^a,J^b$ with $a\in\Z_p$ and $b\in\Z_p^\times$. The
powers exist by the congruence filtration. The powers of
$YJ^a-1$ of degrees zero through $m-1$ form a basis of
$B$, by reduction modulo $\mathfrak m_U$ and the determinant
criterion. Express $J^b-1$ in that basis and evaluate at
$f$. For the opposite place replace $Y,J$ first by their
inverses and use transpose upon evaluation. The powers
of $Y^{-1}-1$ give a basis too, since modulo $\mathfrak m_U$
one has $Q_f(Y)=(Y-1)^m$ and the linear coefficient of
inversion at $1$ is $-1$.

This proves the assertions and
gives coefficients in the maximal ideal. All these formulas
also hold under conjugation. Thus the universal solution
gives a solution with charts at all chosen markings, using
the stated transports. Choose throughout the same base places
and transporters as for the full coordinates, selecting
representative markings among those on $K$, possible by
splitting. At $p$ the groups on the chosen side are
also actual local groups of $K$ by the complete splitting
in Proposition~\ref{realtower9}. If unused coordinates are included, put the extra
coordinates of the homomorphism, diagonal models and intertwining matrices
in this array problem equal to zero, and take $r(g)=1$
for arguments outside $G_{F_1}^*$. At a point with distinct Frobenius
diagonal entries and $t=0$, these additional charts are
unique over a domain by the Vandermonde determinant.

We record the relation to the ring of formal coordinates
used in Corollary~\ref{kernall09}. Extend coefficients
to any field $\kappa$ of characteristic $p$ by using
$\kappa$ in place of $\mathbf F_p$ in the power series
rings in \eqref{regpres09}, retaining the same equations.
This gives a universal solution with the stated choices
of transports, by base change of the preceding one.
Each continuous point over a complete local ring in this
discussion factors through the indicated presentation
when using these choices. In fact the image modulo each
power of the maximal ideal is finite by compactness of
the source, and is a $p$-group by the successive congruence
quotients. Thus generator evaluation recovers the
representation just as over a finite residue field.
All computed coordinates are power series in the finitely
many generators of the presentation.

Consequently formal functions, each involving only a finite
list of the full coordinates, can be evaluated on this
universal solution. If the starting coefficients form
a discrete valuation ring with residue field $\kappa$,
use reduction on them. Functions vanishing on all solutions
over complete Noetherian local rings vanish on this one,
and the imposed diagonal equations, zero weight and
characteristic conditions hold identically. For inclusion
of a saturation below we need only this map into the
presented quotient. There is no need for uniqueness of
all duplicate charts at singular points.

\subsection{Criteria for the full array}

Consider a solution at a fixed initial level as above,
with $t=0$, over a complete Noetherian local domain of
characteristic $p$ with finite residue field. Assume
\begin{equation}\label{spanreg09}
 \begin{gathered}
  x(\Delta)\ \text{spans the full array algebra over the
  fraction field},\\
  x(\phi)\ \text{has distinct diagonal entries at all
  allowed markings}.
 \end{gathered}
\end{equation}
Here $x$ denotes its global homomorphism. Take $A$ to be
the image of \eqref{regpres09} in this domain, at the
initial level. It is itself a complete Noetherian local
domain with finite residue field. Its topology is the
subspace topology by compactness, and the span condition
holds over its own fraction field by a nonzero determinant.
On enlarging the level, use the same representation, with
the zero polynomial at added places. The image ring is the
same since in either presentation it is generated as a
closed algebra by the entries of the represented data.
Write $N$ for the full array algebra over $A$, as a module
acted on by conjugation through $x$.

\begin{lem}\label{fulltests09}
There is a finite enlargement by allowed places with the
following properties, valid also upon further enlargement.
\begin{enumerate}
\item The conclusion \eqref{obsol9} holds with a single
$0\ne u\in A$ for $N$, using at all new places the
submodule $D_\phi=A[x(\phi)]$, and local coboundaries
at the initial and wild places.
\item Write $A'$ for a complete Noetherian local domain
of characteristic $p$ with an injective local map from
$A$, and $k'=\operatorname{Frac} A'$. Set $N'=N\otimes_A k'$.
Consider a cocycle on $H$ in
$\operatorname{Hom}_{k'}(N',k')$ with the contragredient
action twisted by $\bar\epsilon$. Assume that after
one nonzero multiplier its coordinates are in $A'$ and
continuous there. If it vanishes on off-level inertia and
is locally a coboundary at every moving place of the level,
then it is a coboundary. No condition at $p$ is needed in
this assertion.
\end{enumerate}
\end{lem}
\begin{proof}
Use the proof of Lemma~\ref{testN09} with the whole free
module $N$. Use the continuous vectors
$1,x(h),\ldots,x(h)^{m-1}$ at the element $h$, which generate
$D_h$ by Cayley--Hamilton. The property used for the
determinant step is now immediate from \eqref{spanreg09}.
Indeed $x(h)$ itself belongs to $D_h$ even for $m=1$,
and $D_{rh}=D_h$ whenever $r\in\Delta\cap\ker x$.
The adjugate with $m^2$ spanning columns and the element
acting by $-1$ give the same integral coboundary of the
universal cocycle after multiplication by $u$. This
proves the first assertion.

For the second, work first after the indicated multiplier,
with coordinates in $A'$. A local coboundary at a new
place vanishes on inertia since the action is trivial
there. Its value at Frobenius kills $D_\phi$ since that
submodule is fixed and the twist is locally trivial.
The cocycle therefore descends to the same $\Lambda$
used for the first assertion. Indeed reduce its graph
together with the action and twist modulo each power of
the maximal ideal of $A'$. The images are finite by
compactness of $H$ even for infinite residue field, and
on $\ker\bar\epsilon$ are $p$-groups. They are unramified
off the initial level. Thus the required kernel is killed
at every precision.

Pair with $N$ and use the same generator construction on
$\Lambda$. This time the functional defined by the
generator values is $A$-linear with values in $A'$.
It is continuous since $A\to A'$ is local, and annihilates
all the same relations and the finitely many Frobenius conditions $Y_h(D_h)=0$ defining $U_1$. The universal
primitive after multiplication by $u$ therefore supplies
an $A'$-valued primitive on $N$. Extend it linearly and
divide in $k'$ by $u$ and the original multiplier.
This proves the second assertion. The continuity condition
also holds for coordinates continuous in a finitely
generated $A'$-submodule of $k'$ with its adic topology,
by clearing the denominators of finitely many generators.
\end{proof}

\subsection{A local domain at the chosen prime}
\sectionopening{In this subsection, we pass to a local domain at the specified prime (Theorem~\ref{psmooth09}).}

\begin{thm}\label{psmooth09}
Use \eqref{spanreg09} and the finite enlargement in
Lemma~\ref{fulltests09}. At every such enlarged level
the local ring of \eqref{regpres09} at the evaluation
prime is regular and is a domain. The same holds after
extending the power series coefficients to $\kappa$, at
any prime of the extended presentation contracting to the
specified prime.
\end{thm}
\begin{proof}
Write $\mathfrak p=\ker(P_0\to A)$ and $k=\operatorname{Frac} A$.
We prove injectivity of
\begin{equation}\label{jacpolar09}
 (I/\mathfrak p I)\otimes_A k
      \longrightarrow k^h,\qquad
       f\longmapsto (\partial f/\partial Y_i)_i
                                   \bmod\mathfrak p .
\end{equation}
As in \eqref{testder9}, it is enough to extend each
$P_0$-linear functional $h_0:I\to A$, after multiplication
by a nonzero element of $A$, to an $L$-derivation on $P_0$.
Indeed any functional on the vector space in
\eqref{jacpolar09} can be put in this form by clearing
finitely many denominators, and a continuous derivation
acts by the indicated partial derivatives. Use
\eqref{push9} with $P_0,h_0,A$ in place of $P,h,D$.
We keep the notation $B_\lambda$, $\iota_\lambda$ and
the bar there. The rings have finite residue field and
the square-zero ideals are copies of $A$ with $U$-action
through the specified solution.

Over $B_1$ use the prescribed lifts of the parameters
and of the diagonal local characters from $L$. Lift
the universal homomorphism to a continuous function
$X$ taking identity to identity as in the proof of
Theorem~\ref{arjac9}, using the entries of arrays.
Take local homomorphism lifts $Y_v$ as follows.
Over $p$ conjugate the prescribed local diagonal by a
lift of the universal intertwining matrix. At moving places lift the
Frobenius value and lift the polynomial coefficients
into the maximal ideal. Prescribe inertia by polynomial
evaluation. These are homomorphisms since the images
commute and reduce to one. At opposite places use the
paired inverse transpose choices, using the canonical
chart transformation above. Each local lift reduces to
the restriction of the universal homomorphism by its
equations, with the chosen intertwining matrices or charts at the base
places.

The multiplicative defect and local differences define
$c,b_v$ by
\[
  X(g)X(h)X(gh)^{-1}=1+\iota_1(c(g,h)),\qquad
       X|_v=(1+\iota_1(b_v))Y_v .
\]
Here $\iota_1$ acts on each entry. As before,
$dc=0$ and $db_v=c|_v$ with the specified action on $N$.
Pass to $B_u$ and use Lemma~\ref{fulltests09} to find $w$
with $dw=uc$ and $u b_v-w|_v\in\mathcal L_v$. Then
\[
                 X'(g)=(1-\iota_u(w(g)))\overline X(g)
\]
is a homomorphism. The corrections over $p$ and at the
old places are conjugations, hence are accounted for by
changes of basis and unchanged charts. At a new place the
polynomial over $U$ maps to zero over $A$ and the
inertia value maps to one. Thus changes of Frobenius
by elements of the square-zero ideal do not change
the polynomial evaluation. The inertia correction is
additive and is the image by $\iota_u$ of an element
of $A[x(\phi)]$. Express that element by a polynomial
in $x(\phi)-1$ of degree less than $m$ and add the images
of its coefficients to the lifted chart. This works at
both places of each pair before imposing polarization.

For the symmetrization, work with markings
paired by the fixed conjugation, choosing one freely and
using its conjugates at the other place. The two lifted
homomorphisms, $X'$ and its conjugate inverse transpose,
reduce to the same homomorphism over $U$. At the base
wild places the intertwining matrix for the latter is obtained from
the companion intertwining matrix by inverse transpose. It lifts the
correct intertwining matrix because the companion at the outset was
chosen by this rule. The same assertion holds for the
chart polynomial using the inverse rule in $B$ above.
In fact applying that rule twice is the identity even
before any localization. For a unit $f$ the weighted
characteristic polynomial for $(f^\dagger)^{-1}$ is
the monic reciprocal of $Q_f$. Transpose preserves the
characteristic polynomial by diagonal similarity to the
ordinary transpose after inverting the indeterminate
weights, hence by polynomial identity. Inversion gives
the reciprocal formula by determinants. Accordingly
$Y\mapsto Y^{-1}$ identifies the two monic quotient
algebras, and inverting $J$ twice returns the original
element. This proves the assertion for the unique
basis coefficients in the quotient algebra, even if
evaluation in the array algebra has a kernel.

Now average the two homomorphisms entrywise, and likewise
the base intertwining matrices and polynomials. Differences are in the
square-zero ideal, so multiplication, inversion and
simultaneous polynomial evaluation are affine in them
as in Theorem~\ref{allchain09}. Since $2$ is a unit, this
gives a polarized lift, retaining all the prescribed
parameters and diagonal characters. The universal property
of \eqref{regpres09} provides a section $U\to B_u$ over
$L$. Its difference from the structural map on $P_0$,
taken in the order structural map minus section composed
with projection, gives the continuous derivation extending
$u h_0$ as at the end of Theorem~\ref{arjac9}. This proves
\eqref{jacpolar09}.

Choose $f_1,\ldots,f_e$ in $I$ representing a basis
of the source of \eqref{jacpolar09}. They generate
$I_{\mathfrak p}$ by Nakayama, and some $e$-rowed
minor of their Jacobian is outside $\mathfrak p$.
They are independent modulo the square of the maximal
ideal in $(P_0)_{\mathfrak p}$, since the derivatives
extend to the localization and send that square into
the maximal ideal. The ambient local ring is regular
as a localization of a power series ring over a field.
A quotient by part of a minimal set of generators of
its maximal ideal is regular local and is a domain
\cite[Tags 032C, 0AFS and \S10.106]{StReg9}. This gives
the conclusion. After coefficient extension the same
minor is nonzero at a prime contracting to $\mathfrak p$.
The finitely many expressions for generators of $I$
in terms of the $f_i$ after localization still hold
there, since their denominators remain outside the prime.
The same regularity argument therefore applies over
$\kappa$.
\end{proof}

\begin{cor}\label{bridgecomp09}
Let $\mathfrak r_1,\mathfrak r_2$ be primes of the
presented solution ring over $\kappa$ to which
Theorem~\ref{psmooth09} applies. If a prime lies under
both, the kernels of localization at $\mathfrak r_1$
and $\mathfrak r_2$ coincide. This common prime lies
under every prime contained in either $\mathfrak r_i$.
\end{cor}
\begin{proof}
For a domain localization its kernel is prime and lies
under every prime contained in the localizing prime.
Indeed a member is killed by some element outside the
latter. Localizing further at the common prime
preserves the domain and does not enlarge this kernel.
This proves equality and the assertion.
\end{proof}

\section{The diagonal sum on the polarized component}\label{sum09}

Fix an interval of size $m$, and use the primes
$\mathfrak b,\mathfrak d,\mathfrak r$ of \S\ref{quiet09}.
For this section number the indices within the interval by
$i=1,\ldots,m$, retaining their original types and parameters.
We prove that a particular sum of characters occurs on the
component through $\mathfrak b$ when we allow the cuts to
vary. The result is about the component of the Galois
equations. Automorphic support on that component is an
additional problem.

\begin{thm}\label{diagsum09}
Let $\kappa$ be an algebraically closed field of
characteristic $p$. Use the unscaled array equations
$z=1$ of \S\ref{sreg09}, with arbitrary cut parameters,
diagonal local models, coefficients acting through the residue map to $\kappa$ and
scalar weight parameter zero. In particular the whole maximal
ideal of the coefficient discrete valuation ring acts by zero. Write $J$ for the solution ideal
with these imposed equations in the formal coordinates.
One may take the ideal of all functions vanishing on
such solutions over complete Noetherian local rings.
By construction $J+(t_1,\ldots,t_{m-1})\subseteq\mathfrak b$.
For every sufficiently enlarged finite level of allowed
places, the dual vanishing in Lemma~\ref{fulltests09}(2)
holds at $\mathfrak b$ and there is a local evaluation $s$
in $\kappa[[Y]]$ with
\begin{gather}
 t_j=Y,\qquad j_{\rm base}=1,\qquad
 r(g)=\operatorname{diag}_{1\le i\le m}
               \big((1+Y)^{p^{i-1}\gamma_1(g)}\big)\quad(g\in H),
                                                        \label{diagval09}\\
                   J_{\mathfrak b}\cap R\ \subseteq\ \ker s .
                                                        \label{satsum09}
\end{gather}
Here $R$ denotes the full formal coordinate ring and the
left hand side means inverse image from localization at
$\mathfrak b$. The character $\gamma_1$ is unramified
outside $p$, nonzero on each inertia group over $p$ and
on every tame Frobenius of the level.
\end{thm}

We will prove this by deforming the scale zero array.
On this locus the upper and lower entries between each
pair can be handled separately. First we have to keep
the tame equations while moving the diagonal.

\subsection{An independent inertia character at each auxiliary place}

Choose one of the two $k_0$-places over each $v\in W$ and
a marking there. One can equally use a marking above that
place in $k_1$, since the place splits. Denote the generators
by $\phi_v,\tau_v$. There are continuous anticyclotomic
homomorphisms $\theta_v:G_{k_0}^*\to\Z_p$ unramified
outside the pair above $v$ such that
\begin{equation}\label{inertsum09}
               \theta_v(\tau_w)=0\quad(w\ne v),\qquad
               \theta_v(\tau_v)\ne0 .
\end{equation}

Indeed, at ordinary indices take on the units of the chosen
place a residue character of $p$-power order tending to
infinity, using \eqref{deepq9}. More precisely if
$e_i=v_p(q_i-1)$, use a surjection to $\Z/p^{e_i}\Z$,
normalizing the value on the chosen tame generator to one
by geometric reciprocity. This is possible by cyclicity
of the multiplicative group of a finite field, since each
principal unit group here is pro-$\ell$ for a residue
characteristic $\ell\ne p$.
On the opposite side take the negative conjugate and use
zero elsewhere. Multiply by $|\mu(k_0)|$ to kill global
units, since $u/\bar u$ is a root of unity. This gives
a function on the image of the finite idele units modulo
$k_0^\times$. For a finite idele class evaluate it on the
$h$-th power, where $h$ is the order of the finite ideal
class group \cite[Theorem~4.4]{MilANT}. This gives a continuous character because the
image of the units is an open subgroup with quotient the
class group. Its value at the chosen inertia generator
is $h|\mu(k_0)|$ modulo $p^{e_i}$. Using \eqref{idele9}
and Lemma~\ref{fintest9}, pass at each fixed precision to
the eventual maps. They are compatible in the precision
because we use the same character at a given index before
reduction. Their limit proves \eqref{inertsum09}. Only
nonvanishing is needed, so the two fixed integer factors
cause no problem.

\subsection{A finite family of diagonal characters}

Use the initial characters $\chi_i$ of \S\ref{quiet09}
in the ring $C=\mathbf F_p[[(X_i)_i]]$ for this interval.
If the interval was obtained from a larger prefix we can
use the smaller variables, since the substitutions there
are injective. Write $P_v$ for the polynomials of
Lemma~\ref{interpq09} at the chosen markings. Over
$C[[Y,(U_{iv})_{i,v}]]$ use characters
\begin{equation}\label{sumchar09}
    A_i(g)=\chi_i(g)(1+Y)^{p^{i-1}\gamma_1(g)}
                    \prod_{v\in W}(1+U_{iv})^{\theta_v(g)}
\end{equation}
of $G_{k_0}^*$. Impose the $m|W|$ equations
\begin{equation}\label{sumeqn09}
             A_i(\tau_v)-1=P_v(A_i(\phi_v)-1)
                              \qquad(i=1,\ldots,m,\ v\in W).
\end{equation}
Set $B=C[[Y]]$. These equations vanish identically at
$Y=U=0$. Modulo all the $X_i$ their differences are
\[
                   (1+U_{iv})^{\theta_v(\tau_v)}-1
                      = U_{iv}^{d_v}\cdot\text{a unit},
           \qquad d_v=p^{v_p(\theta_v(\tau_v))}.
\]
The units are independent of $Y$. Divide each equation
by a lift of its unit, and let $F_{iv}$ denote the new
left side with right side zero.

\begin{lem}\label{sumdvr09}
There is a finite domain $D$ over $B$, containing $B$,
in which the equations \eqref{sumeqn09} hold with
$U_{iv}$ in the maximal ideal, and a prime
$\mathfrak q$ of $D$ over $(Y)$ containing all $U_{iv}$.
We may take $D$ complete local and $D_{\mathfrak q}$
a discrete valuation ring. At every prime over
$(X_1,\ldots,X_m)$ the $U_{iv}$ vanish in the residue
domain.
\end{lem}
\begin{proof}
First the quotient $D_0$ by \eqref{sumeqn09} is finite
free over $B$. Use new variables $T_{iv}$ and the map
\[
  \bigoplus_{0\le a_{iv}<d_v} B[[(T_{iv})_{i,v}]]\,U^a
       \longrightarrow B[[(U_{iv})_{i,v}]],\qquad
                        T_{iv}\longmapsto F_{iv}.
\]
This is a map of modules for the indicated substitution.
For $F_{iv}=U_{iv}^{d_v}$ it is an isomorphism by grouping
monomials. After this identification the actual map
differs from the identity by a $B$-linear operator
increasing the $(X_1,\ldots,X_m)$-adic order by at least
one. The geometric inverse series converges, since both
modules are complete for that ideal by comparison of
coefficients. Reducing modulo the $T_{iv}$ gives the claim.

The kernel of $D_0\to C$ at $Y=U=0$ is a prime. Choose
a prime inside it disjoint from $B\setminus\{0\}$.
Indeed every product of an element outside this kernel
and a nonzero element of $B$ is nonzero by freeness.
Localize at that multiplicative set and take a maximal
ideal. Quotient by the resulting prime and call the
domain $D_1$. It is finite over $B$ and has a prime
above $(Y)$ giving the prescribed reduction.

Put $K_0=\operatorname{Frac}B$ and $K_1=\operatorname{Frac}D_1$,
a finite extension since localizing $D_1$ at the nonzero
elements of $B$ gives a finite-dimensional domain over
$K_0$, hence a field. Write $K_s$ for the elements of
$K_1$ separable over $K_0$. There is a power $q$ of $p$
with $K_1^q\subset K_s$ by taking sufficiently high powers
of finitely many generators, using that an inseparable
irreducible polynomial in characteristic $p$ is a polynomial
in the $p$-th power of the variable.

Choose an integral $K_0$-basis $e_i$ of $K_s$ by clearing
the coefficients of minimal polynomials by rescaling the
basis elements. The trace pairing is nonsingular. Indeed
over an algebraic closure the finite separable algebra
splits into copies of that field by factoring the separable
polynomials at each simple extension, and the trace pairing
becomes the dot product. If $e_i^*$ is the dual basis,
every element of $K_s$ integral over $B$ belongs to
$\sum B e_i^*$. Its trace against each $e_i$ is integral
as a sum of integral conjugates, hence belongs to $B$,
a factorial ring by \cite[Tag 0AG0]{StUfd9}. Here we use
that integral elements form a ring, since adjoining finitely
many of them gives a finite module by their monic equations,
and the determinant of multiplication on generators gives
integrality. It follows that the integral closure $D$ of
$B$ in $K_1$ is a submodule of
$\sum B^{1/q}(e_i^*)^{1/q}$ in an algebraic closure.
This is finite over $B$ by grouping power series exponents
modulo $q$ in every variable and using the perfect coefficient
field. Thus $D$ is finite by Noetherianity. It is complete
local by \cite[Tag 0325]{StFin9}, since a domain has no
nontrivial idempotents.

Choose $\mathfrak q$ above the indicated prime of $D_1$.
We recall two elementary facts about a finite extension
of domains. For lying over, localize the smaller ring
at the specified prime. The larger module remains nonzero
and finite, so its reduction at the maximal ideal is
nonzero by Nakayama. Take a maximal ideal of this reduction.
For incomparability of primes above a given prime, the
same reduction is finite-dimensional over a field, so
all its prime quotients are fields. Consequently the
only possible prime strictly below $\mathfrak q$ is
zero, since $(Y)$ has height one in $B$ by factoriality.

A one-dimensional integrally closed
Noetherian local domain $V$ with maximal ideal $\mathfrak n$
is a discrete valuation ring. For $0\ne a\in\mathfrak n$
take the least $l$ with $\mathfrak n^l\subset(a)$, possible
since the radical of $(a)$ is the finitely generated
$\mathfrak n$. Choose $b\in\mathfrak n^{l-1}\setminus(a)$.
Then $b/a$ maps $\mathfrak n$ into $V$ and cannot preserve
$\mathfrak n$, by the determinant argument on that nonzero
ideal and integral closedness. Hence $(b/a)\mathfrak n=V$,
making $\mathfrak n$ principal. Repeated division of a
fixed nonzero element by its generator must terminate by
the ascending chain condition on ideals. This proves
the claim. It applies to $D_{\mathfrak q}$ since
integral closedness localizes by clearing denominators
in monic equations. Finally at any prime containing all
the $X_i$ the powers $U_{iv}^{d_v}$ vanish by the
display preceding the lemma, proving the last assertion.
\end{proof}

\subsection{Keeping the extension classes nonzero on reduction}
\sectionopening{In this subsection, we choose elements detecting the extension classes after reduction (Lemma~\ref{nonzerosum09}).}

\begin{lem}\label{nonzerosum09}
For each $i\ne j$ there is a continuous
$E^*_{ij}:H\to D$ with
\[
           E^*_{ij}(gh)=A_i(g)E^*_{ij}(h)+E^*_{ij}(g)A_j(h)
\]
unramified outside $p$ and $W$, and locally an integral
multiple of $A_j-A_i$ over $p$. Its reduction modulo
$\mathfrak q$ vanishes at $g_0$ and is not proportional
to $\chi_j-\chi_i$ on $\Delta$ over
$\operatorname{Frac}(D/\mathfrak q)$.
\end{lem}
\begin{proof}
Repeat the construction of Lemma~\ref{mixedcoc09} before
the last real step, using $A_i/A_j$ and the finite modules
$M_l=D/\mathfrak m_B^l D$. The characters used in
\eqref{sumchar09} are all anticyclotomic and unramified
at the fixed inert primes. Thus the action is trivial
there. Each $M_l$ is a finite additive group of exponent
$p$, and the character action has $p$-group image since
the units reduce to one modulo the maximal ideal. Use the
same vanishing conditions at $p$ and at $g_0$. The bounds
give dimension at least
\[
            (|\mathcal J|-5d-2)\dim_{\mathbf F_p}M_l
\]
for the solution columns. Here $d=[F_0:\Q]$ as before.

Write $a=m+1$ for the number of variables of $B$ and
$L_l=\binom{l+a-1}{a}$ for the dimension of
$B/\mathfrak m_B^l$. The dimension of $M_l$ is bounded
below by $L_{l-c}$ for a fixed $c$ and $l>c$. Indeed
choose a $B$-linear functional $D\to B$ nonzero at one,
by taking a linear functional on $K_1$ over $K_0$ and
clearing denominators on finite module generators. Let
$c$ be the order of its value at one. If $b\in B$ maps
to zero in $M_l$, applying the functional shows
$b\in\mathfrak m_B^{l-c}$ since orders add. This gives
the bound. For any $0\ne d_0\in D$ the kernel of
multiplication by $d_0$ on $M_l$ has dimension
$O(l^{a-1})$. Indeed its dimension equals that of the
cokernel, and $d_0D$ contains a nonzero element $b_0$
of $B$ by clearing a denominator for $1/d_0$ in
$K_1=D\otimes_B K_0$. The cokernel is a quotient of a
fixed finite number of copies of
$B/(b_0,\mathfrak m_B^l)$, whose dimension is
$L_l-L_{l-e}$ for $l>e$, $e$ the order of $b_0$.

Use the universal generator rows over $D$ with the
character $A_i/A_j$. They define a continuous cocycle
on the free pro-$p$ group by the same construction as
in Proposition~\ref{commoncoc09}. The topology on $D$
from powers of $\mathfrak m_B$ agrees with its maximal
ideal topology because $D/\mathfrak m_B D$ is a finite
local algebra, whose maximal ideal is nilpotent by
Nakayama. If the rows of relations and vanishing
conditions had full rank, a nonzero determinant would
annihilate every solution column at every precision.
The two different growth rates just proved exclude this.
Take a nonzero solution column over $K_1$. Divide it by
an entry of least $\mathfrak q$-valuation and clear
denominators outside $\mathfrak q$. This gives a column
over $D$ with some generator entry nonzero modulo
$\mathfrak q$. Since the equations are homogeneous, we
obtain a cocycle whose reduction is nonzero on
$G_{k_0}^*$.

Reduce first in the nonvanishing argument. Modulo
$\mathfrak q$ we have $A_i=\chi_i$ and
$\chi_i(g_0)\ne\chi_j(g_0)$ by the injection of $C$.
The argument at the end of Proposition~\ref{commoncoc09}
applied to this reduction proves nonvanishing and
nonsplitting on $\Delta$. For the integral cocycle the
last degree $p$ restriction removes inertia at
$\mathcal J$ as before, and the local zeros over $p$
give integral primitives on every conjugate. Multiply
the restricted cocycle by $A_j$ to obtain $E^*_{ij}$.
\end{proof}

\subsection{Enlarging the coefficient field}

We explain why the construction, including the two
specializations, may be read over $\kappa$. Put
$B_\kappa=\kappa[[(X_i)_i,Y]]$. There is a finite
complete local domain $D'$ over $B_\kappa$, containing
both $B_\kappa$ and $D$ over $B$, with a prime
$\mathfrak q'$ contracting to $\mathfrak q$ in $D$ and
to $(Y)$ in $B_\kappa$.

We avoid any assumption of geometric integrality. If $E$ is finite torsion free over a power
series ring $B_0$ in finitely many variables over
$\mathbf F_p$, then $E\otimes_{B_0}B_{0,\kappa}$ is torsion
free over the corresponding ring with coefficients in
$\kappa$. Embed $E$ in a finite free module by choosing
coordinates over the fraction field and clearing denominators.
Take a finite free module mapping onto $E$, and denote
the matrix of the composite embedding by $M$. Its kernel
over $B_0$ is generated by a finite matrix of columns $N$.
We check that the same is true after extension. Expand a
column over $B_{0,\kappa}$ in a vector space basis of
$\kappa$ over $\mathbf F_p$. The resulting columns over
$B_0$ tend to zero, in the sense that only finitely many
are nonzero at any precision. If killed by $M$, each
is in the image of $N$. We may choose preimages tending
to zero too. Indeed the map given by $N$ is a continuous
surjection from a compact module to its image in a
Hausdorff module, hence is a quotient map. The images
of open subgroups are open since their inverse images
are unions of translates of open subgroups. At successive
precisions we may therefore choose preimages of order
tending to infinity, assigning zero to zero. Recombining
the coefficients proves the kernel assertion, and thus
injectivity of the extended embedding by the presentation
of $E$. This proves torsion freeness.

Apply this argument both to $D$ over $B$ and to
$D/\mathfrak q$ over $C$. In the latter scalar extension
choose a prime over zero by localizing at the nonzero
elements of $\kappa[[(X_i)_i]]$. The extension is nonzero,
for instance by the preceding embedding and the nonzero
coordinate vector of one. Pull this prime back to
$D\otimes_B B_\kappa$. It contracts to $\mathfrak q$ by
incomparability in $D$ over $B$, and to $(Y)$ in $B_\kappa$.
As in Lemma~\ref{sumdvr09}, choose a smaller prime avoiding
all nonzero elements of $B_\kappa$, possible by torsion
freeness. Its contraction to $D$ is zero by incomparability.
Quotient by it to obtain $D'$ and take the image of the
first prime for $\mathfrak q'$. Again $D'$ is complete
local by \cite[Tag 0325]{StFin9}. The inclusions are local,
since maximal ideals in the finite extensions contract
to the maximal ideals of the base rings. For $D\to D'$
use also $\mathfrak m_D^r\subseteq\mathfrak m_B D$
for some $r$, as in Lemma~\ref{nonzerosum09}. In particular
all the indicated specializations of power series converge.
There is also a prime of $D'$ over $(X_1,\ldots,X_m)$ by
lying over. All $U_{iv}$ vanish modulo it, and the residue
domain contains $\kappa[[Y]]$.

\subsection{Comparing the two reductions}
\sectionopening{In this subsection, we compare the reductions before and after scaling (Theorem~\ref{diagsum09}).}

\begin{proof}[Proof of Theorem~\ref{diagsum09}]
Before scaling, set
\[
              z=0,\qquad t_j=Y\quad(1\le j<m)
\]
over $D$ with independent power series variables $Z'_{ij}$
for $i\ne j$. Use global diagonal $A_i$ on $H$ and
off-diagonal entries
\[
       Z'_{ij}E^*_{ij}(g)
           -Z'_{ji}E^*_{ji}(\sigma g) A_i(g) A_j(g).
\]
Since the product at $z=0$ is independent of $t$, the
calculation of \eqref{entryN09} gives the polarized
homomorphism and intertwining matrices at the places over $p$, choosing
the same local groups and transports throughout. The
base intertwining matrices have diagonal one and off-diagonal entries
linear in the $Z'_{ij}$ from the chosen local primitives,
including when the local characters agree on reduction.
The resulting matrices reduce to one at the closed point.
At the chosen tame markings \eqref{sumeqn09} is the
required chart on the diagonal. At each marking above
the same place of $F_0$ the diagonal chart transports by
conjugation, joint inversion or a change of generators,
by the formulas for the monic quotient in \S\ref{sreg09}.
Indeed $A_i$ are defined over $k_0$ and anticyclotomic.
One can use those formulas just with the diagonal
Frobenius to obtain the coefficients. The full chart
follows because inertia commutes with Frobenius and
its diagonal entries after diagonalizing Frobenius
are unchanged. Here Frobenius has distinct diagonal
entries even modulo $\mathfrak q$, so this verification
over the fraction field suffices as in
Theorem~\ref{quietchain09}. Off this level inertia is
trivial and one uses zero charts. Thus we have solutions
at all levels containing $W$ and its extensions.

Reduce modulo $\mathfrak q$. This gives a second point
at $z=t=0$, with the very same diagonal as the original
one at $\mathfrak r$. The new point satisfies
\eqref{spanreg09} by Lemma~\ref{nonzerosum09} and the
proof of Lemma~\ref{spanN09}, using the independent
$Z'_{ij}$ and $g_0$. Denote its evaluation prime by
$\mathfrak r'$. At this point and at $\mathfrak r$
we may use the finite residue fields of the construction
before enlarging to $\kappa$. Enlarge the level once
for Theorem~\ref{psmooth09} at both points. Enlarge
also for Lemma~\ref{fulltests09} at $\mathfrak b$,
which satisfies \eqref{spanreg09} by the span after
scaling in Theorem~\ref{allchain09}. The union of these
finite choices works at every larger allowed level.
The last application gives the claimed dual vanishing
over the fraction field at $\mathfrak b$ also over
$\kappa$. Indeed the finite presentation generators
can be chosen among the actual coordinates, using a
$K$-marking over each split prime. The image of the
full formal coordinate ring is then exactly the image
of the finite presentation by the power series
description in \S\ref{sreg09}. It is a complete
Noetherian local domain and contains the original
finite residue field image ring injectively.

Pass to $\kappa$ using $D'$ and $\mathfrak q'$.
We use the same prime notation in the presented
rings for the evaluation kernels at these points.
Their contractions to the presentations over
$\mathbf F_p$ are the specified primes there by
injectivity on $D/\mathfrak q$ and on the original
coefficient rings. Thus Theorem~\ref{psmooth09} applies
at both primes over $\kappa$.

The primes $\mathfrak r,\mathfrak r'$ admit a common
prime below them. Indeed over
\[
              (D'/\mathfrak q') [[(Z_{ij})_{i\ne j},
                                           (Z'_{ij})_{i\ne j}]]
\]
use $z=t=0$, diagonal $\chi_i$ and the sum of the two
sets of off-diagonal entries. Use the sums of the
off-diagonal parts of the base intertwining matrices as well.
At zero scale these assertions are linear because
products of two off-diagonal elements vanish. In
particular the conjugate inverse formula is linear
in the off-diagonal entries at fixed diagonal.
The charts have the same coefficients by uniqueness
on the diagonal, so the combined entries satisfy them
also, or one can diagonalize Frobenius again. The base
diagonals of the intertwining matrices are one, and we apply the same
transport rule as before. Setting either set of variables
to zero recovers the other point. The injection of
$\kappa[[(X_i)_i]]$ in $D'/\mathfrak q'$ preserves the
original kernel. The kernel on the combined family is
therefore the required prime.

Use the ring $U_\kappa$ of the presentation with the
variable $z$. Let $\mathfrak a$ be the kernel of the
family over $D'[[(Z'_{ij})_{i\ne j}]]$ before reduction
modulo $\mathfrak q'$. We have
\[
                       \mathfrak d\subseteq\mathfrak r,
                     \qquad \mathfrak a\subseteq\mathfrak r'.
\]
The first inclusion follows by setting $S=0$ in
\eqref{qrel09}. By Corollary~\ref{bridgecomp09} there is
one prime $\mathfrak l$ contained in both $\mathfrak d$
and $\mathfrak a$.

Map the full unscaled coordinates into $U_\kappa$ by the
universal solution followed on arrays by multiplication
of the off-diagonal entries by $z$. Call the resulting
ring homomorphism $\theta:R\to U_\kappa$. This scaling
respects both the intertwining matrix and the tame equations because it
is an algebra map preserving transpose, and it preserves
weighted characteristic polynomials by the definition of
the weights. It gives
\[
                J\subseteq\ker\theta,\qquad
                 \theta^{-1}\mathfrak d=\mathfrak b .
\]
Now $\theta^{-1}\mathfrak l$ is prime between $J$ and
$\mathfrak b$. If $hr\in J$ with $h\notin\mathfrak b$,
then $r\in\theta^{-1}\mathfrak l$. In particular the
left side of \eqref{satsum09} is contained in
$\theta^{-1}\mathfrak a$.

On this last family scaling by zero has removed every
off-diagonal entry. Reduce its coefficients modulo a
prime of $D'$ over $(X_1,\ldots,X_m)$ as above. This
sets the $U_{iv}$ to zero. Formula \eqref{sumchar09}
gives exactly \eqref{diagval09}, with all base intertwining matrices
the identity. The chart polynomials are zero, since
they are zero at the selected markings after setting
the $X_i$ to zero, and all their transported versions
are then zero. All coordinates including the other
intertwining matrices now lie in the indicated copy of $\kappa[[Y]]$,
by \eqref{starplain09} and its transport formula.
Equivalently these are the evaluations defined directly
by \eqref{diagval09} and those transports in $\kappa[[Y]]$,
with every increment in $(Y)$. Its injection into the
residue domain proves $\theta^{-1}\mathfrak a\subseteq\ker s$.
This proves \eqref{satsum09} without choosing a power series
parametrization of a branch of the normalization. The
properties of $\gamma_1$ follow from its construction and
the choice of the allowed collection.
\end{proof}

The enlarged level here can depend on the interval.
The same fixed real tower and the same allowable collection
work for the entire sequence of intervals. The conclusion
is a containment of ideals for the diagonal local problem
in characteristic $p$. In particular the moving-prime
conditions are still present in \eqref{satsum09}. The
argument has made no multiplicity or nonvanishing assertion
for a Hecke module.

\section{Relative lifting with the extra determinant coordinates}\label{dreg09}

We now work on $K=G_{\mathsf E}^*$, using the fields after
the extensions in \S\ref{quiet09}. In particular $\mu_p$
belongs to $\mathsf E$ and the sign used in
Lemma~\ref{testN09} is no longer available. When all
cuts are zero one must account for \emph{each} diagonal
direction. We first compute exactly which part of the
obstruction the dual conditions control.

\subsection{The zero-diagonal module}

Use $\Gamma$ for the maximal pro-$p$ group at the level
under consideration over $\mathsf E$ in the sense of
\S\ref{moving9}, and $G$ for the image of $\Delta$.
At a fixed starting level take a continuous representation
\[
            x:\Gamma\to\mathcal D_n(A)^\times ,
\]
reducing to one, where $A$ is a complete Noetherian local
domain of characteristic $p$ with finite residue field.
Write $k=\operatorname{Frac}A$. Use the modules
\[
       V=\mathcal D_n(A),\qquad
       V^0=\{y\in V:y_{ii}=0\text{ for every }i\}
\]
with the adjoint action. Assume full array span on $G$
over $k$ and multiplicative independence of the diagonal
entries at some element of $G$. For an element $h\in G$
let
\begin{equation}\label{testd09}
       D_h=\sum_{l=0}^{n-1}A x(h)^l+
                                  \sum_{j=1}^{n-1}A Z_j ,
\end{equation}
where $Z_j$ denotes the $j$-th extra basis vector.
These vectors are fixed by $h$. At a regular element,
that is, one with distinct diagonal entries, they span
the full fixed space over $k$. Indeed conjugate the two
triangular arrays to diagonal form as in
Theorem~\ref{cross09}. Then fixed vectors have diagonal
array and arbitrary extra coordinates. The powers span
the diagonal projection by the Vandermonde determinant.

\begin{lem}\label{dtest09}
A cocycle $Y:\Gamma\to(V\otimes_A k)^\vee$ satisfying
$Y_h(D_h)=0$ for all $h\in G$ restricts on $V^0\otimes_A k$
to a coboundary.
\end{lem}
\begin{proof}
We first show on $G$ that the entire cocycle is a
coboundary. For $n=1$ the assertion follows by evaluating on
one. For $n>1$ project onto the first $n-1$ indices.
The kernel is the module $N$ of \eqref{hseq09} for
$r=n-1,s=1$ after forgetting its external scalar,
which on this kernel is already the last diagonal
coordinate. The identification respects the adjoint
action. At every regular $h$ the restriction of $Y_h$
to this kernel kills its $h$-fixed vectors by the
observation after \eqref{testd09}. Apply
Theorem~\ref{cross09}. Extend the resulting primitive
linearly to all of $V\otimes_A k$ and subtract its
coboundary. This changes none of the conditions, since the
vectors in them are fixed.

The new cocycle on $G$ annihilates the kernel and so
is a dual cocycle on the first block. The projected
conditions include all the conditions from \eqref{testd09} for that
block, since projection preserves products and the
internal $Z_j$. The span and independence hypotheses
also project, so induction gives the assertion on $G$.

Subtract this coboundary on all of $\Gamma$. By normality
the remaining values are invariant functionals under
$G$ as in Corollary~\ref{extdual09}. Such a functional
$\ell$ satisfies $\ell(x(h)y)=\ell(yx(h))$ for every
$h\in G$ and every $y$. The full array span and
centrality of all extra vectors imply that $\ell$
kills all algebra commutators. These span exactly the
zero-diagonal module. Indeed every off-diagonal unit
is a commutator with a diagonal idempotent, and
\[
                         [E_{j+1,j},E_{j,j+1}]=Z_j
\]
for the array basis elements by \eqref{dzero09}.
Conversely the diagonal projection is commutative.
This proves the lemma.
\end{proof}

\begin{cor}\label{duniform09}
At every sufficiently enlarged allowed level there is
$0\ne u\in A$ such that for global $c$ and local $b_v$
as in \eqref{obfun09} with values in $V^0$ there is a
global cochain $w$ with values in $V$ satisfying
\[
                dw=u c,\qquad u b_v-w|_v\in\mathcal L_v.
\]
Here use the inertia groups \eqref{testd09} at the new
indices, and local coboundaries elsewhere in the level.
\end{cor}
\begin{proof}
Apply the universal module construction of
Lemma~\ref{uniformN09} with $V^0\subset V$ in place of
$N^0\subset N$. The Tate twist is trivial on the duals
of the finite reductions. At each new place use the
vectors of \eqref{testd09}, and impose the conditions on all their multiples.
A finite selection forces all these conditions in the universal
module at the initial level, by Noetherianity. In
particular after quotienting by this finite selection
the evaluations at every $h\in G$ on \eqref{testd09}
vanish by density, since the listed vectors vary
continuously before localization. Apply
Lemma~\ref{dtest09} coordinatewise to the resulting
fraction space. Clearing the denominators of the
primitive and annihilating the torsion in the universal
module gives a single $u$ making the restriction to
$V^0$ a coboundary, precisely as in the proof of
Lemma~\ref{uniformN09}. Since $V^0$ is a direct summand
of $V$ as an $A$-module, the inclusions at finite precision
are literal inclusions. Apply \eqref{obfun09} with these
inclusions multiplied by $u$, then take the compact
limit as in Theorem~\ref{twolift09}. The same choices
work if further allowed places are added.
\end{proof}

\subsection{The extended group and its characters}

For arbitrary cut parameters $t_j$ use the divided
coordinate multiplication of \S\ref{shear09} with $n$
indices, including the $e_j$ coordinates. Write
\[
    a_0(y,e)=\det M_t(y),\qquad
    a_j(y,e)=m_j(y)-t_j e_j\quad(1\le j<n).
\]
These $n$ functions are multiplicative. We use elements
over a complete Noetherian local ring reducing to
$(1,0)$, with parameters in the maximal ideal. They
form a group. Indeed the array has an inverse by the
convergent geometric series, and the product equation
for $e_j''$ in \S\ref{shear09} solves uniquely for the
other extra coordinate, with coefficient $a_j$ a unit.
This yields a right and a left inverse and hence they
agree. Over finite residue fields of characteristic $p$
the group is pro-$p$ by the same filtration as for
arrays. The kernel over a square-zero ideal has addition
of all array and extra increments as its product.

Two facts about these formulas will be used repeatedly.
First, if the inertia array is a polynomial in the
Frobenius array, then the full elements commute for
\emph{arbitrary} extras. This is a polynomial identity
after substitution of the polynomial array. To prove it,
invert the indeterminate $t_j$ so the array and the
multiplicative $a_j$ together determine every coordinate,
and use commutation of the arrays. The identity before
inversion follows over the polynomial ring, hence in
every specialization.

Second, at $t=0$ the conversion
\begin{equation}\label{normalextra09}
                 e_j=u_j\prod_{i>j+1} y_{ii}
\end{equation}
identifies the group with the units reducing to one in
$\mathcal D_n$, by \eqref{dzero09} and the trailing
determinant computation there. This works also for
computing the action on a square-zero kernel annihilated
by every $t_j$. In fact the linear terms in the kernel
increments use the other entries and parameters only
through their action on the kernel. The conversion on
the kernel at the identity is the identity. Thus when
the action factors through the solution $x$ above, the
kernel is $V$ with precisely its given adjoint action.

For a left correction $1+\iota(Z)$ in such a kernel,
where $\iota$ denotes the inclusion of the square-zero
ideal on each coordinate, we have
\begin{equation}\label{tailder09}
          a_j(1+\iota(Z))=1+\iota\Big(\sum_{i>j}Z_{ii}\Big)
                              \qquad(0\le j<n).
\end{equation}
The identity follows by expanding the determinants at
the identity and using $t_j\iota(Z)=0$. By successive
subtraction, $Z\mapsto(\sum_{i>j}Z_{ii})_{0\le j<n}$
determines every $Z_{ii}$, over any coefficient ring.
Its kernel is $V^0$.

\subsection{The relative Jacobian}

Let $L$ be a complete Noetherian local ring with finite
residue field of characteristic $p$, carrying the parameters
$t_j$ in its maximal ideal and local models $c_v$ in this
group at the places over $p$. Each model is a continuous
homomorphism reducing to the identity. Assume all $a_j(c_v)$,
including $a_0(c_v)$, trivial on the torsion of the maximal
abelian pro-$p$ local group. Consider the relative
presentation
\begin{equation}\label{extpres09}
                   U=P/I,\qquad P=L[[Y_1,\ldots,Y_h]].
\end{equation}
Use a continuous global homomorphism to the extended group,
reducing to one and unramified off the level, intertwining matrices with the
same reduction conjugating $c_v$ to the local restrictions,
and at each moving place of $\mathsf E$ a chart $i=1+P(f-1)$ for the
\emph{array} of inertia with degree less than $n$ in the
Frobenius array minus identity and coefficients in the maximal
ideal. Impose no chart on the extras. There is no polarization
equation here. Take one fixed marking at each place. The finite
presentation exists as in \eqref{regpres09}, since all the
global equations are imposed on the finitely generated pro-$p$
quotient and its generator assignments.

Use an evaluation over a complete local domain of characteristic
$p$ and finite residue field giving $t=0$ and a solution $x$
as in \eqref{testd09}, with its given intertwining matrices and charts.
Further assume distinct diagonal entries at all allowed
Frobenius markings. We may take $A$ to be the image ring
of this evaluation as before. In particular the solution
of Theorem~\ref{quietchain09} over $K$ satisfies the
hypotheses when the initial level includes its own.
Recall that $\mathsf E$ satisfies \eqref{witness9}.

\begin{thm}\label{extsmooth09}
After a finite enlargement by allowed places, at every
larger such level, the map
\[
         (I/\mathfrak p I)\otimes_A k\longrightarrow k^h,
         \qquad f\longmapsto
            (\partial f/\partial Y_i\bmod\mathfrak p)_i
\]
is injective at the evaluation prime $\mathfrak p$ of $P$.
In particular near this prime the equations over $L$ have
generators with a full row rank relative Jacobian. This
description persists upon imposing further equations from
$L$ and passing to any prime where the same denominators
and minor are nonzero.
\end{thm}
\begin{proof}
Enlarge for Corollaries~\ref{duniform09} and~\ref{detinf9}.
The allowed density in \S\ref{fullord9} is sufficient for
both choices. New places here are all moving places outside
the initial level. Work with the functional $h_0:I\to A$
and the pushouts $B_\lambda$ over $U$ used in
Theorem~\ref{psmooth09}. At the new places the universal
inertia maps to one over $A$ and the chart to zero. The
inclusion of the square-zero ideal is denoted by
$\iota_\lambda$.

Let $x_U$ be the universal homomorphism. Lift each
$a_j(x_U)$ to a character $\alpha_j$ over $B_1$ with
prescribed local values $a_j(c_v)$ over $p$. This is
Corollary~\ref{detinf9}, whose hypotheses on the restrictions
are exactly the assumed torsion conditions. Lift $x_U$ as
a continuous function $X$, preserving the identity. The
correction required in each $a_j$ is a ratio in
$1+\iota_1(A)$. By \eqref{tailder09} a continuous left
correction using only diagonal entries makes all $a_j(X)$
equal to $\alpha_j$. The right hand sides are characters,
so every multiplicative defect now belongs to $V^0$.

Over $p$ take homomorphism lifts by lifting the intertwining matrices and
conjugating the prescribed models. They have the required
$a_j$ by conjugation invariance. At a moving place take the
lift $X(\phi)$ and a chart with arbitrarily lifted coefficients.
Use it to specify the inertia array and choose arbitrary lifts
of the inertia extras. This gives commuting elements by the
polynomial identity above. Their $a_j$ on Frobenius already
agree with $\alpha_j(\phi)$. We adjust the inertia values,
allowing one more scalar multiplier for the square-zero ideal.

Write $F_i,I_i$ for the diagonal entries at Frobenius and
inertia over $A$. Changing the coefficients of the inertia
chart by $\iota_1(b_l)$ changes $a_j$ by multiplication
by one plus $\iota_1$ of
\begin{equation}\label{tailvand09}
             \sum_{i>j} I_i^{-1}\sum_{l=0}^{n-1}
                                      b_l (F_i-1)^l .
\end{equation}
In fact on the correction ideal the parameters act by
zero, so the change on the $i$-th diagonal of inertia
is the polynomial evaluated at $F_i-1$. In the trailing
determinant divide by its original unit value. The extra
term $t_j e_j$ has no variation there. This gives
\eqref{tailvand09} also for $j=0$. The matrix is invertible
over $k$ by successive subtraction, invertibility of
$I_i$ and distinctness of $F_i$. Choose one nonzero
$\lambda\in A$ clearing the denominators in the solutions
at every moving place. Under $B_1\to B_\lambda$ the
required changes in $a_j$ are multiplied on the additive
ideal by $\lambda$. Thus adding the integral corrected
coefficients in $B_\lambda$ gives exactly the desired
characters at inertia. All chart coefficients remain in
the maximal ideal. The Frobenius and inertia elements
still commute, with the original chosen lifts for the
inertia extras, so define continuous local homomorphisms
on \eqref{localflat9}. All $a_j$ agree with the transported
$\alpha_j$ there by the generator identities.

We now have over $B_\lambda$ global and local function
lifts $X,Y_v$ whose characters agree at all local groups,
where $Y_v$ are homomorphisms. Consequently both the global
defect $c$ and the local differences $b_v$ defined as
in Theorem~\ref{psmooth09} take values in $V^0$ by
\eqref{tailder09}. They satisfy $dc=0$ and $d b_v=c|_v$.
Apply Corollary~\ref{duniform09} to obtain $w$ with values
in $V$. Map $B_\lambda$ to $B_{u\lambda}$, multiplying
the square-zero ideal by $u$. As before, replacing the
global function by
\[
                (1-\iota_{u\lambda}(w(g)))\overline X(g)
\]
makes it a homomorphism. Its local changes are conjugations
at old and wild places. At new indices the correction at
inertia is in \eqref{testd09}. Its array part can be
realized by a degree less than $n$ chart increment, and
the extras are unrestricted. Changing Frobenius does not
affect the previous chart evaluation since the polynomial
maps to zero over $A$. The correction can change the
global auxiliary characters, but all local requirements
at $p$ are preserved. This is why the result of the
obstruction lemma may be taken in $V$.

We have lifted the universal solution, giving a section
over $L$ and hence an $L$-derivation extending
$u\lambda h_0$. This proves injectivity as in
Theorem~\ref{psmooth09}. Choose generators by Nakayama
in the localization and use the corresponding nonzero
Jacobian minor. The expressions of a finite generating
set in terms of these generators have only finitely
many denominators. Upon any change of the base equations
they retain the same form as long as the denominators
are units in the localization under consideration. This
proves the final assertion.
\end{proof}

The derivative calculation does not require the residue
characteristic to be prime to the rank. In particular it
applies simultaneously, after taking a finite union of
auxiliary sets, to any finite list of the residual solutions
from Theorem~\ref{quietchain09}.

\section{Choosing the component with triangular local models}\label{tri09}

We keep the moving level and the equations over $K$ of
\S\ref{dreg09}. We need a component of the local triangular
equations and the corresponding component of the global
equations with specified weights. We will construct them
by first imposing the vanishing of all strictly triangular
local entries. The diagonal locus retains much of the
information about ramification, and in particular the
global homomorphism on it need not be diagonal.

\subsection{Parameters and flags}

Use a complete discrete valuation ring $\mathcal O$ of
characteristic zero with residue field $\kappa$ of
characteristic $p$. We may take $\mathcal O=\Z_p$ to
start with. The finite presentations below are defined
over $\Z_p$ and then given the indicated power series
coefficients. Fix an ordered interval of size $n$ and
its residual solution of Theorem~\ref{quietchain09}.
Choose the following local conditions.
\begin{enumerate}
\item Fix any subset of the cuts by $t_j=0$, leaving the
others as independent variables, common to all places.
Keep the scalar weight parameter zero.
\item At every place over $p$ require either upper or lower
triangular array, according to a fixed orientation. One
may impose a block diagonal separation into consecutive
blocks. When $n=2r$, at a distinguished place one may
require two equal diagonal blocks of size $r$ and zero
off-block rectangles. This equality concerns the arrays,
including their diagonal characters. The extra coordinates
remain independent subject to the group law and torsion
condition.
\item The diagonal characters $\delta_i$ at a place
are trivial on torsion. At distinguished places any of
them may be prescribed to equal $\epsilon^{h_i}$ on
inertia for specified integers $h_i$. Impose compatible
prescriptions on equal copies of a block. Within each
independent triangular block assume no two prescribed
weights differ by one.
\item Impose $e_j=0$ at elements with torsion image in
local abelianization. This is imposed also at a cut with
$t_j=0$.
\end{enumerate}
In particular weights of the form
$\pm\kappa_0(b-i)$ with common sign and $\kappa_0>1$
on a prescribed string meet the gap condition. Here
$\kappa_0$ is a positive integer distinct in meaning
from the residue field. Use only constraints satisfied
by the residual solution. This holds for these prescribed
weights by $\epsilon\equiv1\bmod p$ on $K$ and triviality
at the distinguished places. All the local character
and matrix symbols below include a place index when needed.

Triangular arrays of the same orientation multiply in
the usual triangular way in the divided coordinates.
Indeed for any contributing intermediate index the
path is monotone and the weight ratio is one. Thus
$m_j(c)$ is the product of diagonal characters strictly
after $j$, and $e_j$ on the local model is equivalently
described by
\begin{equation}\label{triext09}
 u_j(g)=e_j(g)/m_j(c(g)),\qquad
 u_j(gh)=u_j(g)+u_j(h)-t_j u_j(g)u_j(h).
\end{equation}
Here the torsion condition on $e_j$ is imposed directly.
Requiring only $a_j=1$ there would merely give $t_j e_j=0$.
No such vanishing is imposed on strict triangular entries.
The first quotient term in the product formula of
\S\ref{shear09} vanishes identically by triangularity.
The $u_j$ in \eqref{triext09} are local parameters
normalized by the entire trailing minor, distinct from
the group coordinates of \eqref{normalextra09}.
The law in \eqref{triext09} on the maximal ideal is
abelian, with inverse $-u/(1-t_j u)$. Successive
congruence quotients are additive of characteristic $p$.
The determinant characters $a_0,\ldots,a_{n-1}$ of the
local model are therefore trivial on torsion as required
in Theorem~\ref{extsmooth09}.

The quotient by torsion of the local abelian pro-$p$
group is free of finite rank over $\Z_p$ as in
\S\ref{detlift9}. It is the direct sum of the inertia
part modulo torsion and one free uniformizer generator.
Consequently each $\delta_i$ is described by independent
principal unit values on a basis, retaining just the
uniformizer value if a weight is prescribed. These
prescriptions are legitimate because $\epsilon$ is
trivial on the local torsion by the norm calculation
following Theorem~\ref{trfam9}. Use the same variables
for equal copies. Each $u_j$ has independent maximal
ideal values on a basis, with no identifications between
different $j$. These assertions follow for finite residue
fields by continuity of $\Z_p$-powers in the congruence
groups. The same applies over arbitrary residue fields.
At each precision the image of the subgroup generated by
a finite set in either abelian group is finite of $p$-power
order since its exponent is bounded by the congruence
filtration. This defines the required continuous powers.
Conversely the reduction of any continuous homomorphism
from a profinite group has finite image at each precision.
Thus these variables represent exactly the local models
with all strictly triangular entries zero, in a power
series ring
\[
                     L_0=\mathcal O[[X_1,\ldots,X_a]]
\]
where the $X_i$ here are new parameters including the
free cuts.

The generic local characters over $L_0$ satisfy
\begin{equation}\label{avoidtri09}
              \delta_i\ne\epsilon\delta_j
                      \quad(i\ne j)
\end{equation}
within every block in which strictly triangular entries
are allowed. In fact the characters at different indices
of that block have independent uniformizer values.
Alternatively distinct prescribed inertia exponents
whose difference is not one give the requisite inequality
on inertia, since $\epsilon$ has infinite image there.
The stronger conclusion from uniformizer values is
useful for equal prescribed weights. Equal copies are
separated by a prohibited rectangle.

\subsection{Restoring the triangular entries}

Write the ring of local models as
\[
             L_\triangle=L_0[[U_1,\ldots,U_f]]/J_0,
          \qquad J_0\subseteq (U_1,\ldots,U_f).
\]
Indeed take for each place generators of its maximal
pro-$p$ group and use variables for all allowed strict
entries on them, one copy for an equal pair of blocks.
The group has finitely many generators by the local
abelian description and the finite $p$-group argument
of \eqref{presg9}. Impose the relations from the
free pro-$p$ presentation. The diagonals and extras
are already prescribed by $L_0$, independently of all
strict entries, by \eqref{triext09}. In particular the
zero strict assignment is a solution. At finite residue
field this construction uses the congruence groups
directly. For arbitrary $\mathcal O$ each prescribed
generator assignment is obtained by substitution from
the finite-variable construction over $\Z_p$. The
series defining evaluation on the free group are
continuous after substitution, and any other continuous
assignment with those generator values agrees by density.
This justifies the same presentation over $\mathcal O$.

\begin{lem}\label{localtri09}
At the prime given by $U=0$ there are generators of
the localized $J_0$ with a full row rank Jacobian in
the $U_i$ over $\operatorname{Frac}L_0$.
\end{lem}
\begin{proof}
First take $\mathcal O=\Z_p$. Use the conormal argument
in Theorem~\ref{psmooth09}, now at the diagonal evaluation
with target $L_0$. For any functional on $J_0$ with
values in $L_0$ take the square-zero pushout
\eqref{push9}. Over $B_1$ lift the universal local
representations as continuous functions, lifting the
strict entries and keeping the prescribed data from
$L_0$. Lift one block per repeated pair and use it at
both positions. Since the action on the correction
ideal factors through the diagonal evaluation, the
defects take values in the direct sum over the allowed
strict entries of
\[
                        L_0(\delta_i/\delta_j).
\]
There is no extra-coordinate defect by
\eqref{triext09}. For each entry choose $s$ in the local
group such that $\delta_i(s)/\delta_j(s)-\epsilon(s)\ne0$
by \eqref{avoidtri09}. Lemma~\ref{h2tr9} makes the defect
a coboundary after multiplication by this nonzero element.
Use the product of the finitely many such multipliers,
or one if there are no entries. The lemma applies on the
ordinary absolute local groups at $p$, since these are
fixed groups and $L_0$ has finite residue field.

After the corresponding change of pushout the negative
primitives give left corrections making the lifts
homomorphisms. They still have the prescribed diagonal
and extra data. The resulting continuous homomorphisms
factor through the maximal pro-$p$ quotients since the
coefficient rings in this calculation have finite
residue field. They yield a section over $L_0$ and
hence a derivation extending the scaled functional.
This proves the asserted Jacobian property as in
\eqref{jacpolar09}. For general $\mathcal O$, the
presentation, expressions for generators, denominators
and nonzero minor all extend, with the denominators
and minor still nonzero on the diagonal by injectivity
of $\Z_p[[X]]\to\mathcal O[[X]]$.
\end{proof}

Use now \eqref{extpres09} over $L_\triangle$, with the
specified local models. Denote the resulting global
ring by $R_\triangle$ and its quotient by all $U_i$ by
$R_0$. The latter is the global presentation for the
diagonal models. All equations are obtained first over
$\Z_p$, using the free group constructions, then over
$\mathcal O$ by the same formulas. All the formal rings
have finitely many variables.

Let $\mathfrak y$ denote the evaluation prime of $R_0$
from Theorem~\ref{quietchain09}, over $\kappa$. Use the
lifts to the residue-field power series domain of
Corollary~\ref{kernall09}. The contraction to the
$\Z_p$ presentation is the original evaluation prime
over $\mathbf F_p$ by injectivity of coefficient extension.
Take a level sufficiently large for
Theorem~\ref{extsmooth09}. Its relative Jacobian generators
and minor work at the resulting prime of $R_\triangle$
as well as at $\mathfrak y$ on $R_0$, because they were
chosen before imposing $U=0$, and neither the denominators
nor the minor vanish on the residual solution.

\subsection{The diagonal component}

\emph{Translation convention.} For a homomorphism
 from a power series ring to a
field $F$ we may translate its variables by increments
in $(T_1,\ldots,T_l)F[[T_1,\ldots,T_l]]$. The assertion
refers to first expanding the power series in the
increments by the binomial rule and only then evaluating
each coefficient by the given homomorphism. Those
coefficients are themselves power series in the original
variables, since the coefficient of any fixed monomial
in the increments uses finitely many terms at each
original degree. The expansion is multiplicative by
coefficient comparison. Its linear term is given by
formal partial derivatives. The same construction
works for relative variables over a fixed base.

\begin{lem}\label{genbase09}
The ring $(R_0)_{\mathfrak y}$ is a domain containing
$L_0$ injectively.
\end{lem}
\begin{proof}
Write $\pi$ for a uniformizer of $\mathcal O$, and
localize the ambient power series ring over $L_0$ at
the prime above $\mathfrak y$. Write $f_1,\ldots,f_e$
for the selected equation generators there. Modulo
$\pi$ the ambient ring is a localization of a power
series ring over $\kappa$. The $f_i$ have independent
linear parts in its cotangent space, by the relative
Jacobian minor. Thus modulo $\pi$ they form a regular
sequence and the quotient is a regular local domain
by the same results of \cite{StReg9} used in
Theorem~\ref{psmooth09}. The uniformizer is a
nonzerodivisor after dividing by the $f_i$. Indeed at
each step if $\pi b=f_i c$ in the preceding quotient,
reduction modulo $\pi$ gives $c=\pi c'$, and cancellation
then gives $b=f_i c'$. Hence $(R_0)_{\mathfrak y}$ is a
domain by separation for the powers of $\pi$
\cite[Tag 00IP]{Krull9}, taking the first nonzero orders
of any two nonzero elements.

To see injectivity, first work modulo $\pi$. Use the
translation convention over the residue field $F$ of
the localization. Translate the $a$ base parameters $X_i$
by independent indeterminates $T_i$. Keep all global
variables fixed except the $e$ variables of a nonzero
Jacobian minor. Their increments may be chosen in
$(T)F[[T]]$ to kill the $f_i$. Indeed at each successive
homogeneous degree the remaining error changes by the
same invertible linear matrix on the increments of that
degree. Solve recursively. All denominators outside
the prime have nonzero constant terms in the target,
so this gives a map from the localization modulo $\pi$.

No nonzero series in $\kappa[[X]]$ can vanish under
this map. Take a monomial of least total degree with
nonzero coefficient. The coefficient of the corresponding
monomial in $T$ after translation is the evaluation of
a series whose constant coefficient is precisely that
nonzero scalar. Such a series is a unit of the original
power series ring. This proves injectivity modulo $\pi$,
and division by the largest uniformizer power in any
given nonzero element of $L_0$ proves the assertion.
\end{proof}

Define
\[
     \mathfrak q_0=\ker(R_0\to (R_0)_{\mathfrak y}),
       \qquad
     \mathfrak q=\text{inverse image of }\mathfrak q_0
                                      \text{ in }R_\triangle .
\]
These are primes. The localization $(R_0)_{\mathfrak q_0}$
is the fraction field $F=\operatorname{Frac}(R_0/\mathfrak q_0)$,
since it is obtained by further localization of the
domain in Lemma~\ref{genbase09}. In particular $\mathfrak q$
contracts to the diagonal prime $(U)$ in $L_\triangle$
and has residue field $F$. In this definition the strict
variables are set to zero only in the \emph{local models}.

\subsection{The component over the triangular equations}
\sectionopening{In this subsection, we identify the component cut out by the triangular equations (Theorem~\ref{tricomp09}).}

\begin{thm}\label{tricomp09}
The localization $(R_\triangle)_{\mathfrak q}$ is a domain.
The prime
\[
              \mathfrak z=
               \ker(R_\triangle\to(R_\triangle)_{\mathfrak q})
\]
contracts on $L_\triangle$ to
$\ker(L_\triangle\to(L_\triangle)_{(U)})$. It is contained
in $\mathfrak q$, hence also in the preimage of
$\mathfrak y$. Its quotient has characteristic zero, with
all nonprescribed cut parameters nonzero. All inequalities
\eqref{avoidtri09} hold on this quotient. In particular
the construction applies with the middle cut zero and the
two distinguished blocks equal whenever the stated weight
conditions are satisfied.
\end{thm}
\begin{proof}
At $\mathfrak q$ the global Jacobian generators retain
their independent derivatives in the global variables.
The local strict equations have generators with independent
derivatives in the $U_i$ by Lemma~\ref{localtri09} and
the contraction to $(U)$. The total Jacobian therefore
has an invertible block triangular minor. Let $U'$ denote
all the strict local variables except those selected
for this minor.

The maximal ideal of $(R_\triangle)_{\mathfrak q}$ is
generated by the $U_i$, since the quotient by them is
the field $F$. In fact $U'$ generates. The local equations
vanish at $U=0$ and their linear terms in $U$ solve for
the selected variables modulo the square of the maximal
ideal by the local minor. Apply Nakayama. Write $T$ for
a list of indeterminates indexed by $U'$.

There is a homomorphism
\begin{equation}\label{triform09}
               (R_\triangle)_{\mathfrak q}
                                    \longrightarrow F[[T]]
\end{equation}
reducing to the residue map and sending $U'$ to $T$.
Keep $L_0$ fixed in $F$ and solve for the other strict
variables using the local minor. Then solve the global
equations by translating the selected global variables
as in Lemma~\ref{genbase09}. The denominators used for
the local equations have nonzero values at the generic
diagonal, and those for the global equations are already
nonzero at the residual solution. Thus all the equations
hold. This constructs \eqref{triform09}.

The map is injective. Indeed if a nonzero element has
order $a$ in the maximal ideal, finite by
\cite[Tag 00IP]{Krull9}, express it modulo order $a+1$
as a homogeneous polynomial of degree $a$ in $U'$ with
coefficients lifted from $F$. After collecting like
terms some coefficient must be nonzero in $F$. The
corresponding polynomial in $T$ is its degree $a$ image
and is nonzero. The same proof for $(L_\triangle)_{(U)}$
alone gives an injection into
$(\operatorname{Frac}L_0)[[T]]$, using the very same
local recursion. Its composite with coefficient extension
to $F$ is the restriction of \eqref{triform09}. This
proves both domain and contraction assertions.
All the remaining claims follow from the injection of
$L_0$ on the diagonal and $\mathfrak z\subseteq\mathfrak q$.
\end{proof}

\section{Localizations away from the cyclotomic ratios}\label{nice09}

The construction of \S\ref{tri09} used the generic diagonal
prime. For projections we will also need regularity at other
primes. We give the required variant, including for coefficient
rings with infinite residue field.

\subsection{Upper triangular extensions over complete local domains}

Let $A$ be a complete Noetherian local domain over $\Z_p$
with residue characteristic $p$. The conclusion of
Lemma~\ref{h2tr9} holds without the restriction to finite
residue fields for a continuous character
$\alpha:G_F\to 1+\mathfrak m_A$, $F/\Q_p$ finite.
To see this, reduce a continuous two-cocycle modulo
$\mathfrak m_A^j$. Its image and the image of the
action are finite by compactness. The additive subgroup
generated by the translates of its values is finite,
since it has bounded $p$-power exponent. It is stable
under $\alpha(s)-\epsilon(s)$ for the element $s$ of
that lemma. Apply the proof there to this finite stable
module. Indeed multiplication by that difference is
the difference between the action of $s$ and the
cyclotomic scalar, so kills the local dual invariants
under precomposition. This supplies a primitive for
the multiplied cocycle in each reduction.

For passage to the limit, at each precision the solution
set is a translate of a module of continuous one-cocycles
in $A/\mathfrak m_A^j$. This module embeds in a finite
power of that Artinian ring by evaluation on generators
of the maximal pro-$p$ local quotient. In fact each
graph with its action has finite $p$-group image by
the congruence filtration and the additive exponent.
Consequently at any fixed precision the images of the
solution sets at successively higher precisions
stabilize. Their difference modules satisfy the descending
chain condition, and nested nonempty translates of
the same module agree. The maps between the stabilized
images at consecutive precisions are surjective, by
taking a common sufficiently high precision. Choosing
successive lifts proves the required continuous
primitive over $A$.

Now let $C$ be a continuous triangular local representation
over $A$, reducing to one, and denote its diagonal by
$\delta_i$. Use the adjoint action on the module of
strictly triangular matrices. One may instead use the
submodule of strict entries in a rectangle from one
diagonal block to another in a two-block triangular
representation. Impose \eqref{avoidtri09} for the entries
being used. There is a single nonzero element of $A$
taking every continuous two-cocycle in this module to
a coboundary. Indeed after reversing indices for lower
triangular matrices, filter by distance $j-i$ from the
diagonal. Multiplication on each side by upper triangular
matrices cannot decrease this distance, and the action
on the successive quotients is by the direct sum of the
characters $\delta_i/\delta_j$. At each distance use
the product of the nonzero multipliers supplied above
for its entries. After multiplication, lift the primitive
on this quotient as an entrywise cochain, subtract its
differential and pass to the next distance. Multiplying
the earlier primitives by the subsequent factors gives
the assertion. With several separated blocks, or repeated
blocks required to agree, use one calculation per
independent block.

\begin{prop}\label{regmid09}
Take the enlarged level and the residual prime of
Theorem~\ref{tricomp09}. If $\mathfrak p$ is any prime
of $R_\triangle$ contained in the preimage of
$\mathfrak y$ at which \eqref{avoidtri09} holds for all
allowed strict entries, then $(R_\triangle)_{\mathfrak p}$
is regular local and is a domain. In particular whenever
$\mathfrak p$ also contains $\mathfrak z$ the localization
kernel is precisely $\mathfrak z$.
\end{prop}
\begin{proof}
Let $\mathfrak p_L$ be the contraction to $L_\triangle$
and $A=L_\triangle/\mathfrak p_L$. For the local relative
Jacobian use the proof of Lemma~\ref{localtri09} with
evaluation in $A$. In lifting the local models through
the square-zero extension, keep the prescribed diagonal
and extras, lifting the strict entries. The defect is
a two-cocycle in the strict module for the actual
triangular models over $A$. By the preceding filtration
argument it is a coboundary after multiplication by some
nonzero element of $A$. We explain the topological
points when the residue field is infinite. The rings in
\eqref{push9} are finite over the original complete
Noetherian local power series ring and their maximal
ideal topologies agree with the module topologies, since
the maximal ideal in the finite-dimensional local residue
algebra is nilpotent. The topology induced on the kernel
is its own adic topology by exactness of completion on
finite modules, or explicitly by the filtration argument
below. A continuous set section preserving zero exists
by successively lifting the maximal ideal powers under
the surjection, with the discrete choices at each
precision. The corrected homomorphisms reduce at finite
precisions to finite $p$-group images by compactness of
the source and the congruence filtration. Thus they again
give sections on the presentations, and the conormal
argument works over $A$.

For the filtration assertion, let $N\subset M$ be finite
modules over a Noetherian local ring $P$ with maximal ideal
$\mathfrak m$. The graded submodule
$\bigoplus_{l\ge0}(N\cap\mathfrak m^l M)T^l$ of
$\bigoplus_{l\ge0}\mathfrak m^l M\,T^l$ is finite over
$P[\mathfrak m T]$. The latter graded module is generated
in degree zero and the ring is a finitely generated algebra
over $P$, hence Noetherian. Indeed for a polynomial in
one variable the leading coefficients of members of an
ideal of degrees at most $d$, read at degree $d$ after
multiplication by powers of the variable, form an ascending
sequence of ideals in $P$. After stabilization, choosing
finitely many representatives through the stabilization
degree generates the polynomial ideal by leading term
subtraction. Iterate and pass to a quotient. Taking the
maximal degree $c$ among homogeneous submodule generators
gives $N\cap\mathfrak m^l M\subseteq\mathfrak m^{l-c}N$
for $l\ge c$, proving the topology assertion.

The global Jacobian generators from
Theorem~\ref{extsmooth09} persist at $\mathfrak p$ since
it lies under the residual prime. Together with the
local generators just established, they give a full
row rank Jacobian in the strict and global variables.
The ambient power series ring over $\mathcal O$ is
regular local. With uniformizer $\pi$ and variables
$Y_1,\ldots,Y_d$ its maximal ideal is $(\pi,Y_1,\ldots,Y_d)$,
and
\[
  0\subsetneq(\pi)\subsetneq(\pi,Y_1)\subsetneq\cdots
   \subsetneq(\pi,Y_1,\ldots,Y_d)
\]
is a prime chain of length $d+1$. The dimension
bound in \cite[Proposition~10.60.9 and the inequality
following it]{StHeight09} gives equality. Localize
this regular ring at the prime in question. Independence
modulo the square of its maximal ideal and regularity
of the quotient follow as in Theorem~\ref{psmooth09}
by \cite{StReg9}. For the last assertion localize further
at $\mathfrak z$. This does not enlarge the kernel by
the domain property, and the localization at
$\mathfrak z$ itself is obtained from the domain in
Theorem~\ref{tricomp09} by inverting its nonzero elements.
\end{proof}

\subsection{Detecting a larger prime by differentials}

Let $P=\mathcal O[[Z_1,\ldots,Z_d]]$. For a prime
$\mathfrak p$ of characteristic zero, i.e.\
$\operatorname{char}(P/\mathfrak p)=0$, define $T_{\mathfrak p}$ over
$K=\operatorname{Frac}(P/\mathfrak p)$ by
\[
   T_{\mathfrak p}
    =\{v\in K^d:\ \textstyle\sum_i v_i\partial_i f=0
                      \text{ in }K\text{ for every }f\in\mathfrak p\}.
\]
All derivatives here are over $\mathcal O$.
For an equation ideal $I\subseteq\mathfrak p$ let
$T(I;\mathfrak p)$ denote the same kernel with just
$f\in I$. Given a field extension these spaces may be
extended by scalars, since finitely many rows suffice.
They are the formal tangent vectors in the presentation.
An increment vector gives the first-order change of
each function by formal differentiation. After clearing
finitely many denominators this is a continuous derivation
to the residue domain. Conversely a derivation into the
fraction field becoming integral after a common denominator
has this form by the Leibniz identity and approximation by
polynomials, as in \S\ref{vert09}.

\begin{lem}\label{drop09}
If $\mathfrak p_1\subsetneq\mathfrak p_2$ are primes of
characteristic zero in $P$, then
$\dim T_{\mathfrak p_1}>\dim T_{\mathfrak p_2}$. In
particular, if $I\subseteq\mathfrak p$ and
$T(I;\mathfrak p)=T_{\mathfrak p}$, then $\mathfrak p$
is minimal over $I$.
\end{lem}
\begin{proof}
For a prime $\mathfrak p$ use the elimination proof of
Lemma~\ref{normsub09} on $C=P/\mathfrak p$. It gives
an injective power series ring $B=\mathcal O[[X_1,\ldots,X_a]]$
with $C$ finite over it. Only the finite-variable
elimination there is needed. It works over arbitrary
$\mathcal O$ since the monomial substitutions, reduction
modulo the uniformizer and lifting a finite module basis
by completeness do not require a finite residue field.
Every $X_i$ is the image of an element of the maximal
ideal of $P$.

The dimension of $T_{\mathfrak p}$ is exactly $a$.
Indeed derivations given by such vectors extend to the
fraction field by the quotient rule and are determined
on $B$ by their values on $X_i$ by continuity after
clearing denominators. They are determined on
$\operatorname{Frac} C$ by these values by separability.
Conversely each partial derivative on $B$ extends to
$\operatorname{Frac} C$ and becomes integral on $C$
after clearing denominators on its finite module
generators, as in Theorem~\ref{arcconst09}. This gives
$a$ independent vectors.

Apply the elimination first at $\mathfrak p_1$. Then
$\mathfrak p_2/\mathfrak p_1$ contracts to a nonzero
prime of $B$ by incomparability. Its quotient has
characteristic zero. Eliminating once more on the
corresponding base quotient gives a finite extension
of an injective power series ring with strictly fewer
variables. By transitivity of finiteness this is also
such a subring for $P/\mathfrak p_2$. This proves the
strict decrease. Finally if $I\subseteq\mathfrak p_1
\subsetneq\mathfrak p_2=\mathfrak p$, the rank of the
Jacobian rows of $I$ at $\mathfrak p_1$ is at least
their rank at $\mathfrak p_2$, by minors. Thus
\[
    \dim T(I;\mathfrak p_2)\ge\dim T(I;\mathfrak p_1)
                   \ge\dim T_{\mathfrak p_1}
                    >\dim T_{\mathfrak p_2}.
\]
This proves the last assertion.
\end{proof}

\section{Lifting a motion of one constituent}\label{move09}

Take two intervals of lengths $r,s$ with consecutive
union of length $n=r+s$. For the union impose the
middle cut $t_r=0$. First we work relative to the
local models, so the latter are fixed when taking
derivatives. The comparison at the residual solution
will use Theorem~\ref{twolift09}, and for passage to
characteristic zero we use integral scalar characters.
We then allow the local models to move.

\subsection{Making the scalar lattice free}

Use the groups of \S\ref{marks09} for $\mathsf E$. Start
with a fixed level $S_0$ containing the residual levels
of all three intervals. Specify any finite list of
tame places at which scalar characters are to vanish.
We may include any allowed ones in $S_0$ with
their required companions. Let $P$ be the remaining
list outside $S_0$, with no repetitions. For the
following argument take larger levels $S$ avoiding
$P$. Any required new levels in the proofs with these
extra places can be chosen subject to this avoidance
by the density property of \S\ref{marks09}.
Thus a place in $P$ is permitted to be an allowed
mark that we choose to leave off the level.
If an assertion for all sufficiently large levels
is desired, put every allowed listed place into
$S_0$ at the outset. At these levels write
\[
      \Lambda_S=C_S/
       \big(\alpha(V_{S_0})+\textstyle\sum_{a\in P}\Z_p\phi_a\big),
             \qquad C_S=\Gamma_S^{\rm ab}.
\]
Here $\alpha(V_{S_0})$ includes all the local images
above $p$, and $\phi_a$ is well defined in the abelian
quotient since the representation is unramified at $P$.

\begin{lem}\label{lattmove09}
For all sufficiently enlarged levels $\Lambda_S$ is
finite free over $\Z_p$. Every additive character over
the residual fraction field, continuous after one
denominator as in Theorem~\ref{twolift09} and vanishing
on these local groups, is a linear combination over
that field of the reductions of the integral dual
basis characters of $\Lambda_S$.
\end{lem}
\begin{proof}
Choose the detecting primes of Proposition~\ref{psmark09}
allowing ramification at $P$ in the auxiliary group.
They satisfy \eqref{detect9} also without this extra
ramification. Thus $C_S/\alpha(V_{S_0})$ is free by
Proposition~\ref{splitdet9}. The additional Frobenius
columns are independent modulo $p$ in this free quotient.
Indeed suppose
\[
                 \alpha(v)+\sum_{a\in P}b_a\phi_a\in p C_S
\]
with $v\in V_{S_0}$. Apply the proof of
Proposition~\ref{psmark09} at $j=1$. Its idele
comparison requires only that this element vanish
modulo $p$. The resulting Kummer character of the
larger auxiliary group is zero on all detecting Frobenii,
so it is a multiple of \eqref{sigmaeps9}. Thus the
idele comparison gives an element equal to a root
of unity times a $p$-th power, at the ordinary indices
eventually. Its valuations at $P$ give $b_a\equiv0\bmod p$.
This proves the independence, and completing the columns
to a basis modulo $p$ and lifting proves freeness.
For the last assertion clear the given denominator.
The character then factors through $\Lambda_S$, and
is $\Z_p$-linear by continuity and density of the
integers. Evaluate it on a basis and divide back.
\end{proof}

\subsection{Constituent maps and twists}

At $t_r=0$ take the two diagonal array blocks.
For $j<r$ the first block extra is
$e_j/\det M_{t_B}(y_B)$, and the second block extras
are $e_{r+j}$ for $1\le j<s$. Here $t_B,y_B$ denote
the second block parameters and array. This is the
unscaled group law of \S\ref{dreg09}. These projections
preserve products. Indeed the matrix $M_t(y)$ is upper
block triangular, and for $j<r$ the trailing minor
factors as the corresponding first block minor times
$\det M_{t_B}(y_B)$. The same therefore holds for
$a_j$ with the indicated normalization. The second
block trailing characters are unchanged. These facts
determine the products upon inverting all $t_i$ except
$t_r$, hence give the identities by specialization,
with only the unit determinants in denominators.
Apply the same maps to intertwining matrices and local models.
On the chart use the monic remainder for the
characteristic polynomial of the weighted constituent
Frobenius minus identity. This is valid by
Cayley--Hamilton in the divided array. In the local
parameters of \eqref{triext09} one just retains all
internal $u_j$ on each block.

For a block of size $s$ and a scalar unit $b$ put
\[
             S_b(y,e)=(b y,(b^{s-j}e_j)_{j=1}^{s-1}).
\]
The identity $S_b(g)S_c(h)=S_{bc}(gh)$ follows by
homogeneity of each trailing minor in the multiplication
law. Thus a scalar character $\zeta$ trivial above $p$
acts on the block homomorphism by $S_{\zeta(g)}$,
keeping all local models and intertwining matrices fixed. At a tame
place the new chart is
\begin{equation}\label{twform09}
      P^\zeta(T)=\zeta(\tau)
           \{1+P(\zeta(\phi)^{-1}(1+T)-1)\}-1 .
\end{equation}
Use it for principal-unit characters and for
$\zeta=1+\varepsilon\psi$, $\varepsilon^2=0$.
In the latter case the tangent vector $T_\psi$ has
\begin{equation}\label{twvec09}
 \begin{split}
       \dot y(g)&=\psi(g)y(g),\qquad
              \dot e_j(g)=(s-j)\psi(g)e_j(g),\\
       \dot P(T)&=\psi(\tau)(1+P(T))
                            -\psi(\phi)(1+T)P'(T).
 \end{split}
\end{equation}
In \eqref{normalextra09} this multiplies the normalized
extras by the same character as the array. Hence the
left logarithmic derivative at all cuts zero is
$\psi(g)$ times the identity of $\mathcal D_s$.
The projection of a twist of the entire representation
is the same twist of each block. For the first block
this uses the division by the second determinant,
and for the charts it follows by changing variables
in the two monic remainders, since replacing a matrix
by $b$ times itself changes its shifted characteristic
polynomial $Q$ to $b^{\deg Q}Q(b^{-1}(1+T)-1)$.
These computations use scalar twists of an existing
representation of a specified rank. They make no
claim that one can twist a single diagonal block
inside an arbitrary extension.

\subsection{The relative tangent spaces}

At a prime of the doubled presentation take derivatives
in its residue field, using the formal derivative
convention of Lemma~\ref{drop09}, also in characteristic
$p$. Impose the linearized global equations of
\eqref{extpres09} and fix the entire local base, including
the cut parameters. Denote the vector space by $V$.
At the projected points take the corresponding spaces
$V_A,V_B$, over the same field. The projections are
defined on formal coordinates as above. At the residual
point the two projected points are exactly the prescribed
ones by Corollary~\ref{kernall09}. Write $p_A,p_B$ for
the two differential maps.

\begin{prop}\label{reldouble09}
Take a sufficiently large allowed finite level $S$ and
the residual solution for the union. Let
$\lambda_1,\ldots,\lambda_l$ be integral dual basis
characters as in Lemma~\ref{lattmove09}. At the residual
prime and every prime contained in it in the doubled
presentation, the linear map over the residue
field $K'$ of the prime given by
\begin{equation}\label{biglin09}
 V\oplus(K')^l\longrightarrow V_A\oplus V_B,\qquad
    (d,c)\longmapsto
          \Big(p_A d,\ p_B d-\sum_i c_i T_{\lambda_i}\Big)
\end{equation}
is surjective. Here use the images of the $\Z_p$-values in $K'$.
\end{prop}
\begin{proof}
Start over finite residue coefficients, with $k$ the
fraction field of the actual residual image ring of
the doubled presentation. Enlarge for
Theorem~\ref{twolift09} using $P$ for its off-level
places, for Lemma~\ref{lattmove09} and for
Theorem~\ref{extsmooth09}. These choices may be made
for a given pair by taking the union. In particular
when applying the first theorem the starting level
of the obstruction calculation is $S_0$ together
with the extra indices, and all subsequently added
indices are new in that calculation.

For a given pair of relative tangents take their
left logarithmic derivatives $\dot x(g)x(g)^{-1}$
in the two algebras \eqref{dzero09}, using
\eqref{normalextra09} on all data. Subscripts $A,B$
index the blocks in the rest of this calculation. These derivatives form a pair of
cocycles. Indeed after one multiplier the generator
increments are integral in the residual image ring,
so evaluation to the dual numbers of that ring gives
continuous homomorphisms by the presentation. Differentiating
the homomorphism equations gives the cocycle rule.
The fixed local models show that the cocycles are
coboundaries over $p$ by differentiating the intertwining matrix
equations. The pair is unramified at $P$. Thus
Theorem~\ref{twolift09} applies, since the full interval
has the required span and multiplicative independence.
It gives a cocycle $a$ for the union and an additive
$\psi$ such that the projections are exactly the
prescribed cocycle for $A$ and the prescribed cocycle
plus $\psi\,1$ for $B$. By Lemma~\ref{lattmove09},
$\psi$ is a $k$-linear combination of the $\lambda_i$.
The assignment $\dot x(g)=a(g)x(g)$ is a tangent to
the global homomorphism. Conversely to the preceding
passage to cocycles, one clears denominators and uses
$g\mapsto (1+\varepsilon a(g))x(g)$ for the scaled
cocycle, then divides the tangent by the multiplier.

We must lift the intertwining matrices and the chart derivatives as
well. At a wild place write
\[
                   \dot x(g)=x(g)b-bx(g)
\]
on its local group, possible by the local conclusion
of Theorem~\ref{twolift09}. For each $D=A,B$ put
\[
             h_D=j_D^{-1}(\dot j_D+b_D j_D),
\]
where $b_D$ is the corresponding projection and
$\dot j_D$ is prescribed. The scalar character is
zero here, so differentiating $x_D j_D=j_D c_D$ gives
$h_D c_D=c_D h_D$. Join $h_A,h_B$ block diagonally,
with zero rectangles and zero middle normalized extra
coordinate. This element $h$ commutes with the full
local model because at the residual solution its
array is diagonal. The extra coordinates of that
model are central. Put $\dot j=j h-b j$. This satisfies
the full differentiated intertwining equation and projects
to the prescribed pair.

For a moving marking put $f=x(\phi)$ and $i=x(\tau)$.
The array difference
\[
          \dot i_{\rm arr}
           -\left.\frac{d}{d\varepsilon}
               P(f_{\rm arr}-1+\varepsilon\dot f_{\rm arr})
                                             \right|_{0}
\]
commutes with the Frobenius array. Indeed the lifted
elements commute by the group relation and the polynomial
in the varied Frobenius also commutes with it. Subtract
and use the constant chart identity. As the diagonal
entries of $f$ are distinct, the centralizer of $f_{\rm arr}$
in the array algebra is
\[
  \{Q(f_{\rm arr}-1):\ \deg Q<n\}.
\]
This follows
 by diagonalizing
both triangular arrays and using interpolation on their
common diagonal. Thus the displayed difference is given
by a unique $\dot P$. Its projections, including the
derivative of monic reduction, give precisely the
required chart derivatives for each block. Indeed they
satisfy the constituent equations with the prescribed
homomorphism derivatives including the scalar change
\eqref{twvec09}. Uniqueness applies also to those
equations. This proves surjectivity at the residual
prime.

To pass to primes below it, write $M$ for the matrix of
the relative equations of the union, with zero columns
for the scalar variables, $N$ for the matrix of the
two sets of constituent equations, and $D$ for the
matrix of \eqref{biglin09} on the ambient increments.
All have entries in the doubled ring. In fact projection
and \eqref{twvec09} give the formal derivatives of
coordinate formulas, the inverse determinants involved
being units. They send $\ker M$ to $\ker N$ at every
prime under consideration. One can check this directly
by using the dual number formulas with a common
denominator, since the operations give solutions over
complete local rings. For infinite residue field the
same verification follows by continuous evaluation of
the finite-variable equations.

Write $a$ for the rank of $M$ and $b$ for the dimension
of $\ker N$ at the residual prime. Surjectivity there
gives an $(a+b)$-rowed minor of the vertical stack of
$M$ and $D$ nonzero at that prime. Every minor used
in this argument persists on passing to a smaller
prime. By Theorem~\ref{extsmooth09} the rank of $M$
is exactly $a$ there. Indeed the selected local generators
of the equation ideal still generate after localization
and give $a$ independent rows. In differentiating the
localized generator expressions the derivatives of
the coefficients multiply equations vanishing at the
prime. This works also for the Jacobian allowing the
base variables to vary when it is used below.
Thus at that prime
\[
     b\le\operatorname{rank}(D|_{\ker M})
                     \le\dim\ker N\le b ,
\]
which proves the assertion. For extension of the original
coefficients, use the same minors over $\mathcal O$
as in \S\ref{tri09}. The evaluation contracts to the
original residual prime, and both the generator
expressions and the matrix identities persist.
\end{proof}

\subsection{Moving the local models}

For the rest of the section let $r=s$. On the union take
just the middle cut zero. At each distinguished place
impose the direct sum of two equal triangular arrays,
with identical prescribed weights on the same chosen
positions in the two copies. At every other place over
$p$ take one full triangular array of the given orientation
and leave all weights free. Take on each constituent
the corresponding single-block conditions and no prescribed
zero cut. In particular this gives a pair of maps from
the constituent presentations to the doubled one. Use
the enlarged levels of Proposition~\ref{reldouble09}
and Theorem~\ref{tricomp09} for all three intervals.
Denote the selected triangular primes by
$\mathfrak z_A,\mathfrak z_B,\mathfrak z_*$ and take
\[
       C_D=R_{\triangle,D}/\mathfrak z_D\quad(D=A,B,*),
               \qquad K_*=\operatorname{Frac} C_* .
\]
We will establish the embeddings into $C_*$, so initially
the constituent equations are evaluated in $K_*$ just
by projection from the doubled presentation.

\begin{lem}\label{localmove09}
At $\mathfrak z_*$ a pair of formal tangent vectors
of the two constituent local models agreeing on the
identified distinguished arrays lifts to a tangent
vector of the full local models. Every such local
tangent lifts further to a tangent to the doubled
global equations.
\end{lem}
\begin{proof}
Form a second local problem in which the rectangles
across the middle at the other places over $p$ are
required to vanish. Retain the entire diagonal
parameter base $L_0$, including the middle $u_r$ from
\eqref{triext09}. There is a projection to this problem
and a section given by block diagonal joining. Indeed
products of triangular arrays preserve their diagonal
blocks, and the local parameters in \eqref{triext09}
are independent of the strict entries. The prescribed
pair of variations defines an increment of this
second problem by using its internal entries and
parameters on each block, keeping the middle $u_r$
fixed. At a distinguished place use just one copy
of the common array. There is no equality imposed on
the internal cut parameters or the extras of the two
copies.

At the generic diagonal prime $\mathfrak q$ of the
doubled ring, the full local arrays are diagonal. They
are therefore on the section, so the tangent projection
onto the second problem is surjective there. The local
Jacobian generators of Lemma~\ref{localtri09} apply
to both local problems, since $\mathfrak q$ contracts
to zero on $L_0$. In particular the source Jacobian,
now allowing all base variables to vary, has constant
rank from $\mathfrak q$ to $\mathfrak z_*\subseteq
\mathfrak q$. The minor argument at the end of
Proposition~\ref{reldouble09}, applied to this projection,
proves surjectivity also at $\mathfrak z_*$. Finally
the relative global Jacobian of Theorem~\ref{extsmooth09}
has full row rank on a local generating set there.
Prescribe the local increments and solve the resulting
inhomogeneous linear equations in the selected global
variables. This gives the last assertion.
\end{proof}

\begin{thm}\label{tiedmotion09}
The two projection maps induce injections
$C_A,C_B\hookrightarrow C_*$. Given a bounded
$\mathcal O$-derivation $d_A:C_A\to K_*$ killing
the entries of the distinguished triangular arrays,
there is a bounded $\mathcal O$-derivation
$\partial:C_*\to K_*$ with
\begin{equation}\label{moveexact09}
                   \partial|_{C_A}=d_A,\qquad
                   \partial|_{C_B}=T_\psi
\end{equation}
for a linear combination over $K_*$ of the characters
of Lemma~\ref{lattmove09}. Here bounded means that one
nonzero element of $C_*$ clears all denominators. Both
the original and the lifted derivatives of distinguished
arrays are zero. The analogous assertion holds with
the two constituents interchanged.
\end{thm}

\begin{proof}
We first use tangent vectors for the defining equations
of the presentations only. All points in the following
calculation are evaluated at $\mathfrak z_*$ and its
contractions with values in $K_*$. Take any pair of
constituent tangents $d_A,d_B$ agreeing on the
distinguished arrays. Lift their local parts to a
single doubled tangent $L$ by Lemma~\ref{localmove09}.
The differences
\[
                  d_A-p_A L,\qquad d_B-p_B L
\]
are now relative tangents, where $p_A,p_B$ also
denote the projections on these general tangents.
By Proposition~\ref{reldouble09} we can lift them
up to a scalar change on the second constituent.
Adding $L$ back gives a tangent of the doubled
presentation with projections
\begin{equation}\label{pairmove09}
                              d_A,\qquad d_B+T_\psi .
\end{equation}
Subtracting the twist $T_\psi$ on the entire union
instead puts the scalar change on the first constituent
with negative sign and leaves the second exactly
prescribed. The scalar twist is permitted since it is
trivial over $p$.

In particular every tangent of either constituent's
defining equations occurs as the exact projection of
a doubled tangent. For example, for a prescribed first
tangent one may use on the second constituent a local
tangent obtained by copying the distinguished array
variations, taking the corresponding diagonal characters,
and keeping all other local parameters fixed. This
works even when the original internal cut parameters
are different, because the triangular array product
is independent of them. Express its extras using
\eqref{triext09}, keeping the independent $u_j$ fixed.
This local increment lifts to a global tangent of the
second constituent by Theorem~\ref{extsmooth09} since
the projected prime is contained in its residual prime.
Apply \eqref{pairmove09}, and use the twist of the
union for the reverse assertion.

We prove the asserted injections. For a constituent
$D=A$ or $B$ let $\mathfrak p_D$ and $\mathfrak q'_D$
be the contractions from the doubled ring of
$\mathfrak z_*$ and of its generic diagonal prime
$\mathfrak q$, respectively. The corresponding
residual prime contracts exactly to the constituent
residual prime by Theorem~\ref{quietchain09}. The
diagonal projection is a map of the diagonal equations.
It follows that
\[
                        \mathfrak q_D\subseteq\mathfrak q'_D
\]
where $\mathfrak q_D$ is the constituent generic
diagonal prime of \S\ref{tri09}. Indeed an element of
the localization kernel after imposing the constituent
diagonal equations is killed there by a multiplier
outside its residual prime. On projecting, that
multiplier stays outside the doubled residual prime.
In particular, using preimages of residual primes,
\[
   \mathfrak z_D\subseteq\mathfrak q_D\subseteq
   \mathfrak q'_D\subseteq\mathfrak y_D .
\]
The ratios \eqref{avoidtri09} hold at $\mathfrak q'_D$
since every allowed strict entry of that constituent
is an entry within a triangular block of the doubled
model.
By Proposition~\ref{regmid09} the localization of the
constituent presentation at $\mathfrak q'_D$ is therefore
a domain with kernel $\mathfrak z_D$. Since
$\mathfrak p_D\subseteq\mathfrak q'_D$, we have
$\mathfrak z_D\subseteq\mathfrak p_D$.

Every doubled tangent used above kills $\mathfrak z_*$.
In fact for any member of this localization kernel
there is an annihilator outside $\mathfrak q$, hence
outside $\mathfrak z_*$. Differentiate that product
at $\mathfrak z_*$. Therefore every constituent
tangent to the defining equations at $\mathfrak p_D$
kills $\mathfrak p_D$, since it lifts exactly and
the image of $\mathfrak p_D$ lies in $\mathfrak z_*$.
This implication over $K_*$ holds also over the
constituent residue field by its injection into $K_*$.
These are kernels of finite matrices, which commute
with arbitrary extension of the residue field.
The primes have characteristic zero. Apply
Lemma~\ref{drop09} in the power series presentation
of the constituent, using the preimages of the primes.
It gives minimality of $\mathfrak p_D$ over the
defining equations. Consequently
$\mathfrak p_D=\mathfrak z_D$, proving both injections.

Finally take $d_A$ as in the theorem and $d_B=0$.
These give compatible tangents since the distinguished
array variations are zero. Indeed after a common
multiplier the derivation on $C_A$ maps its $j$-th
maximal ideal power into the $(j-1)$-st power in
$C_*$ by the Leibniz rule and locality of the projection
map. Thus polynomial approximation computes it on
all formal coordinates. Formula~\eqref{pairmove09}
gives \eqref{moveexact09}, as the doubled tangent
kills $\mathfrak z_*$. It is bounded by clearing
the denominators on the finitely many presentation
variables and using formal differentiation. The
assertion with reversed roles follows by the change
of twist above.
\end{proof}

In particular the traces of the global weighted matrices
satisfy the two trace identities displayed in
\eqref{movcond09} for these component rings,
with $u=1$ over their fraction fields. Indeed
\eqref{twvec09} multiplies the second trace by $\psi(g)$
under differentiation, and the first projection is exact.
In either triangular orientation the distinguished array
is the local matrix in the convention of \S\ref{shear09}.
If integral values are desired, multiply all directions
by a common nonzero denominator. This gives the indicated
motion on the component with the middle cut zero.
Using it in Theorem~\ref{vertical09} still requires
the identification of the ordinary rings and of their
discrepancies there with the relevant quantities on
this component. In particular, the equality of the
two discrepancies and the stability of the Hecke ideals
under scalar twists are separate assertions.

\section{The cut divisor and the two ordinary flags}\label{cut09}

We next construct the ordinary domains in \S\ref{exch09}
inside the presentations of \S\ref{tri09}. In this section
all weight parameters $W$ are zero. The equations prescribing
a character on inertia can still be present. Work throughout
at a common level large enough for the finitely many residual
solutions, projections and relative Jacobians in use.

\subsection{Specialization of components}

Write $R$ for a triangular presentation, $Y$ for its selected
minimal prime $\mathfrak z$ of Theorem~\ref{tricomp09},
$Q$ for its generic diagonal prime, and $y$ for its residual
prime. In referring to different quotients we include their
defining equations in the primes. Use $C=R/Y$.
In the applications here the inequality
\begin{equation}\label{allrat09}
      \delta_{v,i}\ne\epsilon\delta_{v,j}
                      \qquad\text{for all }v\mid p,\ i,j
\end{equation}
holds at $Q$ even for entries outside the allowed
triangular blocks. In fact uniformizer values of two
independent characters are independent variables on
the diagonal. For identical characters the assertion
follows from the infinite cyclotomic image and the
injection of $L_0$. This includes $i=j$.

\begin{lem}\label{compinc09}
Let $R'$ impose further conditions of \S\ref{tri09}
on $R$, satisfied by the same residual point. We allow
setting additional cuts to zero, prescribing more
characters on inertia, separating triangular blocks and
identifying two such blocks as there. Assume
\eqref{allrat09} at $Q'$ for the restricted data.
Then $R\to R'$ induces a surjection $C\to C'$.
Moreover at every prime of $R$ between $Y$ and the
preimage of $Q'$ the localization is regular local with
kernel $Y$. The same assertions hold when also passing
from a larger level to a smaller one containing the
residual level, with the compatible charts.
\end{lem}
\begin{proof}
The map of presentations is surjective. For a level
decrease impose unramifiedness at the omitted places
and set their chart coefficients to zero. This gives
the smaller presentation since the global homomorphism
factors through the smaller quotient. The formal
coordinates of its generator values are obtained by
choosing lifts of the generators. For any of these
maps the residual prime contracts to the given one.
There is an induced map when the local models are
required to be diagonal. It follows that $Q$ is contained
in the preimage $Q''$ of $Q'$. Indeed after imposing
the diagonal equations, an element of the first
localization kernel has an annihilator outside the
residual prime. The same annihilation holds after
passing to the second diagonal quotient, with the
multiplier still outside its residual prime.
Consequently
\[
             Y\subseteq Q\subseteq Q''\subseteq y.
\]
By \eqref{allrat09} and Proposition~\ref{regmid09},
$R_{Q''}$ is regular local with kernel $Y$. Since
the preimage of $Y'$ is a prime contained in $Q''$,
it contains this kernel. This gives the desired
surjection. The regularity and kernel assertions follow
by Proposition~\ref{regmid09} at the intermediate
primes, since nonvanishing persists there.
\end{proof}

\begin{prop}\label{onecut09}
Suppose the only change is to impose $t_j=0$ for one
previously free cut. Set $t=t_j$, let $\mathfrak p$ be
the kernel of $C\to C'$ and put $k=\operatorname{Frac}C'$.
Then $C_{\mathfrak p}$ is a discrete valuation ring
with uniformizer $t$ and residue field $k$.
There is a derivation on this ring with $Dt=1$ killing
all local array entries. In fact there is an isomorphism
\begin{equation}\label{tcpage09}
                 \widehat{C_{\mathfrak p}}\simeq k[[T]]
\end{equation}
inducing the given residue map, sending $t$ to $T$ and
all local arrays to their constant residual values in $k$.
\end{prop}
\begin{proof}
The presentation with the cut is $R/(t)$. For this
equality one retains the middle extra parameter in
\eqref{triext09} at the cut. For instance its group
law there becomes addition. At the inverse image
$P$ of $\mathfrak p$ in $R$ we have $R_P=C_{\mathfrak p}$
by Lemma~\ref{compinc09}, and
\[
            R_P/(t)=R'_{Y'}=k .
\]
The last equality follows from the localization
description of Theorem~\ref{tricomp09}. Also $t\ne0$
in $C$ by that theorem. Hence the maximal ideal of the
local domain is generated by the nonzero element $t$.
Separation for its powers gives the discrete valuation
by writing every nonzero element as a power of $t$ times
a unit. In particular $\mathfrak p$ has height one.
The statement that $t$ generates the ideal is local
at $\mathfrak p$.

For the derivation, vary $t$ alone in $L_0$, keeping
all basis values of the $u_i$ fixed. The values
$u_j(g)$ at other elements can change by
\eqref{triext09}. The triangular array law has no
$t$ in it and the strict equations can be kept fixed
with all array entries unchanged. Lift this derivation
by the relative global Jacobian of
Theorem~\ref{extsmooth09}. More explicitly, set the
derivatives of the global variables outside a chosen
minor to zero and solve the linear equations for the
others in $R_P$. The selected equations generate
there. Thus the derivation from the formal presentation
kills every defining equation in $R_P$, and the quotient
rule extends it to that localization.

For \eqref{tcpage09} do the same with the translation
of \S\ref{tri09}, evaluating at $P$ in $k$ and changing
$t$ by $T$. Fix the independent character and extra
parameters, all strict entries and the unselected global
variables. The selected global equations are solved
successively in $T$ by the same minor. All denominators
outside $P$ survive. This gives the required map on
the local ring and then on its completion. On each
graded piece it is the identity on $k$ times the
identification of $t^a$ with $T^a$. Induction gives
isomorphisms modulo every power, proving the claim.
\end{proof}

In particular block projection of an actual representation
is used at $t=0$. The expansion \eqref{tcpage09} does
not assert that the projected blocks lift independently
as representations when $t$ is nonzero.

\subsection{Projection at a cut without equal blocks}

Let $n=r+s$, with both lengths positive. Impose the
single cut $t_r=0$, keeping full triangular arrays at
all places over $p$. Prescribe inertia weights on a
string in either constituent, or on neither. Take
the induced conditions separately on the two intervals,
with the same orientations. Use $C_{\rm edge}$ for
the selected domain with the cut, $C_1,C_2$ for
the two constituent domains.

\begin{prop}\label{edgedom09}
Both constituent maps induce injections
\[
                       C_i\hookrightarrow C_{\rm edge}.
\]
The analogous conclusion holds for an interval
bounded by prescribed zero cuts, with other prescribed
zero cuts retained inside that interval and with
the inertia prescriptions restricted to it. Here use
the same triangular conditions without identifications,
and require that the projected intervals have the
residual solutions and enlarged levels of
\S\ref{move09}.
\end{prop}
\begin{proof}
For the middle cut use the maps of \S\ref{move09}.
In the local models replace all crossing rectangles
by zero, keeping the extra parameters $u_j$. The
projection to this second problem has the same
section as in Lemma~\ref{localmove09}. At the generic
diagonal prime of the first problem the two local
solutions correspond under the section, so any
pair of local variations lifts, with the middle
$u_r$ basis parameters fixed. Indeed the independent
data in the second problem consist exactly of
the two local models and these middle parameters.
The strict Jacobian of Lemma~\ref{localtri09} and
the minor argument of Lemma~\ref{localmove09}
give surjectivity at the selected prime. No
constraint of equal local arrays occurs in this
argument.

Now lift to all global variables and use
Proposition~\ref{reldouble09} on the relative
differences as in \eqref{pairmove09}. Every constituent
tangent lifts exactly to a tangent on the cut
presentation. For the first, prescribe zero on the
second and allow the resulting scalar twist there.
For the second, prescribe zero on the first and
subtract the scalar twist on the union. The contraction
argument of Theorem~\ref{tiedmotion09} works here too. The projected
generic diagonal prime contains the constituent
generic diagonal prime and satisfies \eqref{allrat09}.
Thus by Proposition~\ref{regmid09} the selected
constituent prime is contained in the contraction.
Every constituent tangent at the contraction kills
the contraction by exact lifting. Lemma~\ref{drop09}
gives equality. These arguments use neither equality
of the lengths nor the presence of a weight prescription.

Other fixed zero cuts are parameters in the local
base. The relative Jacobian and projection arguments
keep them fixed, the strict equations do not involve
them, and the same proof therefore applies to a
single division with other cuts retained on each side.
Remove a prefix and a suffix where needed, in
successive divisions at their boundary cuts, enlarging
the common level for all intervals used. The maps
compose to the stated projection. On trailing extras
the successive determinant denominators multiply to
the determinant of the discarded suffix, by triangularity
across each zero cut. For the charts, monic reduction
is transitive since the smaller characteristic polynomial
divides the intermediate one. This proves the assertion
also when one or both boundaries are endpoints.
\end{proof}

\subsection{The diagram for equal ranks}

Let $r=s$ and index the first half by $A$, the second
by $B$. In each half mark the same nonempty consecutive
string of positions relative to that half, with the
same inertia exponents at each distinguished place.
For $D=A,B$ use the following systems with a prescription
only on the marked string in $D$.
\begin{enumerate}
\item $O_D$ has no zero cut and all arrays triangular.
\item $E_D$ adds the single equation $t_r=0$ to $O_D$.
\item $S_D$ instead adds to $O_D$ the vanishing of
the rectangle across the middle at each distinguished
place. It leaves the cuts free.
\end{enumerate}
Add to $S_D$ equality of the two triangular arrays at
each distinguished place to get $T$, and then $t_r=0$
to get $T_0$. The last two presentations are independent
of $D$. Equality of the arrays includes equality of
their diagonal characters, so the prescriptions on
one half are precisely those on the other. At the other
places no separation or equality is imposed. The
extra coordinates are never identified. Write $C(H)$
for the selected domain of a system $H$. In particular
$C(T_0)=C_*$ of Theorem~\ref{tiedmotion09}.

\begin{thm}\label{orddiag09}
The two chains of surjections
\begin{equation}\label{ordchains09}
\begin{aligned}
  C(O_D)&\longrightarrow C(S_D)\longrightarrow C(T)
                                       \longrightarrow C_* ,\\
  C(O_D)&\longrightarrow C(E_D)\longrightarrow C_*
\end{aligned}
\end{equation}
have the same composite. Set
\[
         C_D^+=C(O_D),\qquad
         \mathfrak z_D^+=\ker(C_D^+\to C_*),\qquad
         \mathfrak p_D^+=\ker(C_D^+\to C(E_D)).
\]
Then $(C_D^+)_{\mathfrak z_D^+}$ is regular local.
Among the height one primes contained in $\mathfrak z_D^+$,
the only one containing any $t_j$ is $\mathfrak p_D^+$.
The local ring of $C(S_D)$ at the kernel of its map
to $C(T)$ is regular local. The cut $C(T)\to C_*$
has the description of Proposition~\ref{onecut09}.

For each constituent write $C_D$ for its domain with
the prescribed string and $C_D^{\rm free}$ for the
one without that prescription. For $D'\ne D$ the
maps
\begin{equation}\label{ordedges09}
       C_D\longrightarrow C(E_D)
              \longleftarrow C_{D'}^{\rm free}
\end{equation}
are injective. After composition into $C_*$ the
first map is the embedding of Theorem~\ref{tiedmotion09}.
The second is the composite of
$C_{D'}^{\rm free}\twoheadrightarrow C_{D'}$ with
the other embedding of that theorem.
\end{thm}

\begin{proof}
The maps in \eqref{ordchains09} are induced by
imposing the indicated conditions in the common
presentation of the framed deformation problem, so agree there. All these
systems satisfy \eqref{allrat09} on their generic
diagonals. Lemma~\ref{compinc09} gives the
surjections and regularity assertions. In $C_*$ only
$t_r$ vanishes among the cuts, by
Theorem~\ref{tricomp09}. In the local domain
$(C_D^+)_{\mathfrak z_D^+}$ the ideal generated by
$t_r$ is prime. Indeed this localization is the
localization of the presentation for $O_D$ by
Lemma~\ref{compinc09}, and quotienting by $t_r$ gives
the localization of the presentation for $E_D$ at
the prime induced by $C_*$. By the same lemma this
is a domain with kernel on the latter presentation
the selected prime. Hence $(t_r)$ in the localization
equals the extension of $\mathfrak p_D^+$, a prime
of height one by Proposition~\ref{onecut09}. This
proves uniqueness. Apply that proposition also to
$T$ and $T_0$.

The injections in \eqref{ordedges09} are
Proposition~\ref{edgedom09}. Imposing equality in
$C_*$ adds the prescribed inertia weights on the
other constituent. Its free domain maps onto its
prescribed domain by Lemma~\ref{compinc09}. In either
ordering all maps use the very same block projections
of \S\ref{move09}, so the asserted composites agree
on every coordinate. This proves the remaining claims.
\end{proof}

The Hecke observables used below are the characters,
$W$, the tame charts and the characteristic polynomials
of the global Frobenius matrices. In the convention
$Q(Y)=\det(Y-M_t(y))$, the shifted polynomial of the
chart is $Q(1+X)$. At $E_D$ the global weighted
matrices are upper block triangular. Thus their
characteristic polynomials multiply, and monic remainders
give the product equations of \S\ref{ranktr09}. At each
wild place the trace equals the sum of the characters
by the intertwining matrix relation and triangularity. In the lower
orientation one may equally compute it on
$M_t(y^t)^t$, since the two realizations have identical
diagonals. In particular the ordinary parameter ideals
obtained by taking kernels on $C_D^{\rm free}$ are
contained in those on $C_D$, and \eqref{ordedges09}
induces the two required specializations in
Corollary~\ref{bothcmp09} whenever the ordinary ideals
are these kernels. This verifies the compatibility of
ordinary maps. It leaves open at this stage both the
higher order Galois maps and the prescribed properties
of the Hecke ideals.

We can also apply the order one part of
Corollary~\ref{twokern09} in this diagram. Work in
the common presentation of the framed deformation problem before specifying
the distinguished flags. Take the prime of $C(T)$,
that is, the inverse image of zero there. It is
minimal over the tied equations by
Theorem~\ref{tricomp09}, and $pd$ of \S\ref{shear09}
is nonzero there because all cuts are free in $T$.
At this prime the ordinary and split presentations
in both orderings give precisely the localizations of
their selected domains, by Lemma~\ref{compinc09}.
Equality of the arrays in the distinguished
blocks is literal equality of the matrices in
\eqref{halfmat09} in the ordinary problem. For upper
triangular entries the weight factors in $M_t$ are
one, and the same holds on transposing the lower
arrays before using $M_t$.

The two integral intertwining matrix
changes of \S\ref{shear09} preserve the global
equations and all unmarked local conditions. They
preserve triviality of determinant and all $a_j$
on torsion by conjugation, and preserve the character
conditions in the common presentation by permutation.
The block conditions and the extra vanishing on
torsion after localization were checked in that
section. Thus the hypotheses there hold, with the
required regular split local ring by
Theorem~\ref{orddiag09}. It follows that the two split
kernels on ordinary observables are exchanged by
$\sigma$, and that the domains and maps of
\eqref{agree09} exist. Indeed the specialization used
to define $\beta_e$ in \S\ref{exch09} is exactly
$C(T)\to C_*$ of \eqref{ordchains09}. The prime
where all the cuts can be inverted has been used
only before this integral specialization.

\section{Allowing a single local block to deform}\label{bl09}

We work first with the full matrices in the marked string
at the distinguished places. Assume this string has length
$N$ and the exponents $h_{v,i}$ on it are pairwise distinct
at each place, with no two differing by one. As before
$\epsilon$ has infinite image on inertia and is one
modulo $p$. Our arguments require no bound on $N$ relative
to $p$. The integral matrices below reduce to the identity.

\subsection{The ordinary block}

Let $B$ be the complete local $\mathcal O$-algebra
representing the following data.
\begin{itemize}
\item A parameter $W$ in the maximal ideal.
\item At each distinguished place $v$, $N$ continuous
characters $\delta_{v,i}$ trivial on torsion in local
abelianization with the specified inertia restrictions
$\epsilon^{h_{v,i}}$.
\item Independently at each such place a continuous
homomorphism $b_v$ from the local group into the
invertible $N$ by $N$ matrices.
\end{itemize}
All characters have values in principal units. There is
no determinant prescription on $b_v$. These data have a
finite power series presentation by the generator
construction of \S\ref{tri09}, now using full matrices.
For the maximal pro-$p$ factorization one uses the
congruence filtration and the finite images of compact
groups modulo powers of the maximal ideal. The matrix
relations, $W$ and the separate character parameters
give the required presentation. In particular $W$ is
a free power series variable.

Let $I_{\rm ord}\subset B$ impose $W=0$, triangularity
in the given orientation and equality of the diagonal
with the characters. Let $Q_b$ impose also zero strict
entries. The quotient by $Q_b$ is the power series ring
in all the uniformizer parameters. Define
\[
       \mathfrak b=
       \ker\big(B\longrightarrow (B/I_{\rm ord})_{Q_b}\big),
                   \qquad B^\circ=B/\mathfrak b .
\]
As usual a prime on a quotient is also denoted by its
preimage. The letters for this block prime and its
quotient will be used only with this local algebra.

\begin{prop}\label{ordblock09}
The ideal $\mathfrak b$ is prime. For every characteristic
zero prime $\mathfrak l\supset I_{\rm ord}$,
both $B_{\mathfrak l}$ and
$(B/I_{\rm ord})_{\mathfrak l}$ are regular local domains,
and
\[
       \ker\big(B\longrightarrow
               (B/I_{\rm ord})_{\mathfrak l}\big)=\mathfrak b .
\]
\end{prop}

\begin{proof}
All diagonal ratios at $\mathfrak l$, including the
ratio of a character with itself, differ from $\epsilon$.
This follows by restriction to inertia and injectivity
on $\mathcal O$ in characteristic zero. For the
triangular equations the proof of
Proposition~\ref{regmid09} on the local ring alone now
gives regularity. This applies also at $Q_b$, so
$\mathfrak b$ is prime. For the full equations take the
same conormal calculation with the whole adjoint
module rather than the strict triangular one. At the
evaluation prime the matrices are still triangular.
With upper triangular orientation conjugation sends
$E_{ij}$ to a sum of entries $E_{ab}$ with $a\le i$
and $b\ge j$. Filter by $j-i$, now including negative
distances. Successive quotients are sums of the
characters $\delta_{v,i}/\delta_{v,j}$. Reverse the
indices for the lower orientation. Thus the argument
of \S\ref{nice09} kills the obstruction after one
nonzero multiplier. The character and $W$ variables
are independent of this calculation. The Jacobian
and regularity conclusion follows as there.

We explain why the component remains the same even if
$\mathfrak l$ is not comparable with $Q_b$. Put
$A=B/\mathfrak l$. Over $A[[Z]]$ multiply each strict
entry of the given triangular representation by
$Z^{|i-j|}$ and leave the diagonal unchanged. This
preserves the representation law since the distances
add along the allowed triangular products. The
specialization at $Z=0$ has kernel $Q'$ containing
$Q_b$ with characteristic zero. The localization
of $B/I_{\rm ord}$ at $Q'$ is a domain as just proved,
and further localization at $Q_b$ does not enlarge
its kernel on $B$. Thus the kernel at $Q'$ is
$\mathfrak b$. Every element of $\mathfrak b$ is
therefore killed modulo $I_{\rm ord}$ by some element
outside $Q'$. Under the scaling this multiplier has
nonzero constant coefficient and $A[[Z]]$ is a domain.
Consequently the scaled image of the element of
$\mathfrak b$ is zero. Reducing modulo
$\mathfrak m_A^a$ makes each such image polynomial in
$Z$, since all generator increments have coefficients
in $\mathfrak m_A$ and are themselves polynomials.
One may thus set $Z=1$ at every precision. Separation
gives $\mathfrak b\subseteq\mathfrak l$. Now
localize the domain at $\mathfrak l$ further at
$\mathfrak b$ to obtain the claimed equality of
kernels, since the latter localization is the fraction
field of $B^\circ$.
\end{proof}

\begin{lem}\label{blockcon09}
In the systems $O_D,E_D,S_D,T,T_0$ of
Theorem~\ref{orddiag09}, the map from $B$ reading
the marked string in $D$ has kernel $\mathfrak b$
on the selected ordinary domain. This holds also
on the separate prescribed constituent, and more
generally in \S\ref{tri09} if the string is contained
in one undivided triangular block at each distinguished
place and its diagonal parameters there are independent
apart from the inertia prescriptions and identifications
with a second copy. The strict entries inside the
string must be unrestricted apart from triangularity,
the representation law and the same identifications.
\end{lem}
\begin{proof}
The map uses the indicated $N$ by $N$ principal block
of the local triangular array. This is a representation
by consecutiveness. Its matrix in the conventions of
\S\ref{shear09} is exactly that array block. By
Theorem~\ref{tricomp09} it suffices to work on the
local triangular component, the localization kernel
at the diagonal prime. The diagonal restriction of
$B$ has kernel $Q_b$ since all its uniformizer
parameters remain independent. Thus the multiplier
outside $Q_b$ for any element of $\mathfrak b$
survives on the local diagonal, proving one inclusion.

Conversely write $X'$ for all local base parameters in
$L_0$ other than these uniformizer parameters. There
is an evaluation of the local triangular ring in
$B^\circ[[X']]$. Use the given marked block in
$B^\circ$ and copy it where required. Use independent
diagonal data elsewhere, retaining prescribed
identifications, and put all remaining strict entries
zero. Retain all the independent parameters of
\eqref{triext09} as well. Since the arrays are block
diagonal, this is a solution. Every element nonzero
on the generic diagonal remains nonzero in this
domain. Indeed reduction of the marked block to
its diagonal recovers the entire power series ring
$L_0$ with all parameters independent. Thus each
member of the local localization kernel evaluates to
zero. On $B$ the evaluation is simply reduction to
$B^\circ$ followed by inclusion, proving the other
inclusion.
\end{proof}

\subsection{Triangular span and equations by traces}

We give a direct check of the span needed for the local
trace calculation. It applies to arbitrary residue field
extensions in the present construction.

\begin{lem}\label{trispan09}
On $\operatorname{Frac}B^\circ$ the matrices of each
marked local group span the full triangular algebra in
its orientation. The same holds on the fraction field
of a selected ordinary domain of \S\ref{tri09} at each
place where the full triangular array is allowed, without
identifications. In this last statement the matrix used
is the local array itself.
\end{lem}
\begin{proof}
Reverse indices if necessary so the matrices are upper
triangular. First work on the local component defined by
the localization at the generic diagonal. Fix adjacent
positions $i,i+1$. Use the diagonal base over $\Z_p$,
denoted here by $A=\Z_p[[X_1,\ldots,X_d]]$, with
maximal ideal $\mathfrak m$. Take all independent
parameters, using only the block parameters in the
case of $B^\circ$. Put $\alpha=\delta_i/\delta_{i+1}$
at this place. Let $F$ be the corresponding local
field and $d_F=[F:\Q_p]$.

There is a continuous cocycle in $A(\alpha)$ on
$G_F$ which is not a coboundary even over
$\operatorname{Frac} A$. We construct it over the power
series ring $A$ itself. With
 $M_l=(A/\mathfrak m^l)(\alpha)$ the
number of cocycles is
\[
      |Z^1(G_F,M_l)|=
          \frac{|M_l|\,|H^1(G_F,M_l)|}{|H^0(G_F,M_l)|}
              =|M_l|^{1+d_F}|H^2(G_F,M_l)| .
\]
This is the local Euler formula
\cite[Chapter I, Theorem~2.8, p.~31]{MilADT9} for
a finite discrete $p$-primary module at a finite
extension of $\Q_p$. The action is continuous and its
image is a $p$-group by the principal unit condition.
The graph of a cocycle therefore factors through
the maximal pro-$p$ group.

Take $a$ generators of this pro-$p$ group. Cocycles
are the kernel of a fixed system of linear rows over
$A$ on the $a$ values, reduced modulo $\mathfrak m^l$.
Indeed on the free pro-$p$ group the value on a word
is linear by the cocycle rule, and this remains true
on limits by continuity. Integral rows are obtained
by using the individual standard basis assignments
at all precisions. Vanishing on the kernel of the
free presentation is necessary and sufficient.
The rows generate a finite submodule of $A^a$, so
finitely many suffice at once. If their rank over
$\operatorname{Frac}A$ is $a-e$, choose a nonzero
minor $c$ of this size, using $c=1$ for size zero.
For fixed values of the $e$ remaining entries,
differences in the selected entries are annihilated
by $c$ by the adjugate.

For $l>\nu=\operatorname{ord}_{\mathfrak m}c$
such differences lie in
$\mathfrak m^{l-\nu}/\mathfrak m^l$, since the
associated graded of $A$ is polynomial over $\mathbf F_p$
in $d+1$ variables, by expansion of coefficients in
powers of $p$. The base $p$ logarithm of the number
of solutions is at most
\[
      e\binom{l+d}{d+1}+
      (a-e)\left(\binom{l+d}{d+1}
                         -\binom{l-\nu+d}{d+1}\right).
\]
Comparison with the lower bound $(1+d_F)\binom{l+d}{d+1}$
gives $e\ge1+d_F$. Coboundaries have dimension at
most one on generator values, so we can choose a
solution outside their span and clear its denominators.
The compatible finite cocycles define the desired
continuous integral one, say $z$.

Extend the coefficients to the full diagonal base
$L_0$ over $\mathcal O$ by the injection on coefficients.
Over $L_0[[Z]]$ put the entry
$Z z(g)\delta_{i+1}(g)$ in position $(i,i+1)$, using
the original diagonal and all other strict entries
zero. In the block problem use the same construction
with its diagonal base. These are representations by
the cocycle rule. They lie on the selected local
component because at $Z=0$ they give its entire
generic diagonal, so the annihilator argument of
Lemma~\ref{blockcon09} applies. At some pair of
group elements the commutator difference
$c(g)c(h)-c(h)c(g)$ has nonzero $(i,i+1)$ entry.
Otherwise
\[
       (\alpha(g)-1)z(h)=(\alpha(h)-1)z(g)
\]
for all $g,h$. Taking $g$ with $\alpha(g)\ne1$,
which exists by independence on the diagonal, makes
$z$ a coboundary over the fraction field, contrary
to the choice over $A$. This argument also shows
that the nonzero entry survives coefficient extension.
Thus for every adjacent pair some commutator difference
has nonzero corresponding entry on the local component
and, by Theorem~\ref{tricomp09}, also on the global
component in the second assertion.

The diagonal characters are pairwise distinct on the
generic component since they are so on its diagonal.
Their value vectors span the full diagonal vector
space. Indeed a shortest nonzero dependence of distinct
characters would give a shorter one by translating by
an element separating two of them and subtracting a
scalar multiple of the original dependence. The span
of the matrices is an algebra. Choose in it a matrix
with distinct diagonal entries and diagonalize by an
upper unitriangular change of basis, solving for each
eigenvector with its last nonzero coordinate one.
Polynomial interpolation gives all diagonal idempotents
in this basis. For any adjacent pair the corresponding
strict entry of some matrix is still nonzero, since
otherwise every commutator difference would be zero
on that adjacent entry. Conjugation by an upper
unitriangular matrix leaves the first strict diagonal
of a matrix with zero diagonal unchanged. Projecting
between the idempotents gives the adjacent matrix
units, and multiplying gives all upper triangular
units. Conjugating back preserves this algebra.
The rank one case only uses the identity matrix.
\end{proof}

\begin{prop}\label{eqblock09}
Suppose $\mathfrak l$ is a characteristic zero prime
containing $I_{\rm ord}$ such that at each distinguished
place the matrices over $\operatorname{Frac}(B/\mathfrak l)$
span the full triangular algebra. This includes
$\mathfrak b$ by Lemma~\ref{trispan09}. Choose
$\gamma_v$ in inertia with $\epsilon(\gamma_v)\ne1$.
In $B_{\mathfrak l}$ the ideal $\mathfrak b B_{\mathfrak l}$
is generated by $W$, the entries outside the prescribed
triangle of $b_v(\gamma_v)$ at each place, and
\begin{equation}\label{rblock09}
       R_{v,g}=\tr b_v(g)-\sum_i\delta_{v,i}(g)
                       \qquad(g\in G_{\mathsf E_v}).
\end{equation}
A finite sublist suffices.
\end{prop}
\begin{proof}
Proposition~\ref{ordblock09} identifies the ideal
with the localized ordinary equations. All the listed
elements belong to it. Work modulo the listed elements
in the local ring, and use the upper orientation after
reindexing. This is a $\Q$-algebra. At each place the
diagonal values $\lambda_i=\delta_i(\gamma)$ have
pairwise unit differences because their reductions
are powers of one cyclotomic value with distinct
exponents, including a possible exponent zero. Indeed $\epsilon(\gamma)$
is a nonidentity element of $1+p\Z_p$ for odd $p$,
so has infinite order.

The traces on the first $N$ powers of $\gamma$ give
the characteristic polynomial $\prod_i(X-\lambda_i)$
by Newton's identities. Each diagonal entry of the
upper triangular $b(\gamma)$ reduces to $\lambda_i$
at its own index. It is a root of this polynomial,
and all other factors are units there, so it equals
$\lambda_i$. Conjugate $b(\gamma)$ to this diagonal
by an upper unitriangular matrix over the local ring,
using the unit differences. Trace identities persist.
The interpolation polynomials $p_i$ in $\gamma$ in
the group algebra map to the matrix projectors
$E_{ii}$ and to $\delta_{ij}$ under character $j$. The trace
identity extends linearly to this algebra. Thus the
calculation with $p_i g$ and $p_i h p_j g$ of
Lemma~\ref{flage09} shows respectively that
$b(g)_{ii}=\delta_i(g)$ and
$b(h)_{ij}b(g)_{ji}=0$ for $i<j$ in the new basis.
For fixed $i<j$ some such $b(h)_{ij}$ is a unit by
the reduced span, which the upper change of basis
preserves. Hence $b(g)$ is upper triangular.
Conjugating back gives the required equations in the
original basis as well. This proof works with
nilpotents in the local quotient. Finiteness follows
from Noetherianity.
\end{proof}

\section{Pulling the weight equations back to global solutions}\label{breg09}

The block algebra $B$ of \S\ref{bl09} has no intertwining matrix
normalization. The global presentations here also
retain every intertwining matrix. We extend the ordinary component
calculation to higher orders of $W$. We first prove
the Jacobian statement needed for this purpose.

\subsection{The partially triangular presentation}

Choose one marked string of length $N$ at each
distinguished place, in the same positions, as in
\S\ref{bl09}. Refer to it as the active block. At
these places form an ordered partition into this
block and all remaining singletons. At other places
above $p$ take only singletons. Allow either a full
triangular array of blocks or separation into
successive groups of blocks, with zero rectangles
between different groups. Require the following
conditions on the extended group homomorphisms
$c_v$ of \S\ref{dreg09}.
\begin{enumerate}
\item The array $y_v$ is triangular in blocks with
the stated separations and orientation, with no
triangularity required inside the active block.
Singleton entries are the separate characters
trivial on torsion. At the active block $I$ impose
\begin{equation}\label{readblk09}
       b_v(g)=
       \begin{cases}
       M_{t_I}(y_{v,I}(g)) &\text{in upper orientation},\\
       M_{t_I}(y_{v,I}(g)^t)^t &\text{in lower orientation},
       \end{cases}
\end{equation}
where $t_I$ lists the cuts internal to $I$. The
characters listed for $I$ are those of $B$.
\item On elements with torsion abelian image impose
triviality of the determinant and all $a_j$, and
vanishing of $e_j$ at every cut external to the
active block. At places with no active block this
means every cut.
\item One may set specified cut parameters to zero,
outside the interior of the active block.
\end{enumerate}
In \eqref{readblk09} the diagonal block of the
array has the divided group law with the internal
parameters, by triangularity in blocks. Both actual
matrix realizations are multiplicative and have the
same determinant, by the polynomial identities of
\S\ref{shear09}. A cut external to the active block
is a boundary between blocks. The trailing minor
there multiplies under the group law, since it is
a product of determinants of whole blocks. In
particular the first polynomial quotient in the
law for $e_j$ vanishes at this boundary. To check
this also at $t_j=0$, first impose the block pattern
on two arrays of indeterminates with all cuts
indeterminate. The numerator is then identically
zero, and $t_j$ is a nonzerodivisor in this
polynomial ring. So the quotient is already zero
before specialization.

Write $L^+$ for the local presentation over $B$ and
$R^+$ for the presentation adjoining the global
equations over $L^+$ as in \eqref{extpres09}. These
are power series quotients in finitely many variables.
For instance one may take variables for the cuts,
singleton characters and the array and extra entries
of images of local generators. Impose the group
relations, \eqref{readblk09} and all other stated
equations. In the positive order problem it is
essential to allow the entries outside the prescribed
triangle \emph{within} the active block to vary.
Forcing them to vanish would impose part of the
desired ordinary conclusion in advance.

Every ordinary system of the corresponding shape
gives an evaluation of $R^+$ in its selected domain,
using the actual marked block and $W=0$. We call the
kernel $Y^+$ when the only further equations are the
ordinary ones, so in particular no two blocks are
required equal in defining $Y^+$. A specialization
such as $T_0$ can still be used to give a prime
containing $Y^+$ by Lemma~\ref{compinc09}.

\begin{prop}\label{blocksmooth09}
Let $P$ be a prime of $R^+$ on the ordinary equations,
lying below the chosen residual prime, at which
\eqref{allrat09} holds and $p$ and the cuts internal
to the active block are nonzero. At the enlarged
level of Theorem~\ref{extsmooth09}, the presentation
of $R^+$ over $B$ has, after localization at $P$,
equation generators with a full row rank relative
Jacobian.
\end{prop}

\begin{proof}
For the local assertion we can work over the
$\Z_p$ presentations and contract the given prime
to those. The present conditions of nonvanishing
involve only the original coordinates and cyclotomic
values, so persist. The original equation generators
and expressions after localization, together with
their minors, then give the assertion for
$\mathcal O$. Indeed the presentations use the same
finite lists of variables and the same power series
equations, interpreted over the larger coefficient
ring. Alternatively one can use the continuous section
and finite reduction argument of \S\ref{nice09}.

Write $L^+=P_0/J$ over $B$, with $P_0$ a power
series ring over $B$, and $A$ for the quotient
of $L^+$ by the local contraction of $P$. In this
proof of the local assertion $A$ has finite residue
field. Use an arbitrary $P_0$-linear map $J\to A$
in the pushout of \eqref{push9}. Denote the resulting
square-zero extensions of $L^+$ by $D_\lambda$,
with kernel $\iota_\lambda(A)$. Starting in $D_1$
we may pass to $D_\lambda$ for a nonzero
$\lambda\in A$, which multiplies the errors in the
kernel by $\lambda$. Subsequent such changes multiply
these factors. The goal is a continuous $B$-algebra
section for one nonzero product of multipliers.
All lifts carry the given $B$-structure, in particular
the prescribed full matrices $b_v$. The cut parameters
have their lifts from $P_0$, keeping any specified
zeros zero.

\emph{Lifting the diagonal blocks.}
Lift the singleton characters freely on the
torsion-free quotient of local abelianization.
For \eqref{readblk09} first lift the divided entries
as continuous functions, preserving the identity.
Put $d_I$ equal to the product in $A$ of the internal
cuts, with empty product one. The weight for each
entry in \eqref{readblk09} is a subproduct $w$ of
$d_I$, including possibly one. The difference
between the prescribed entry and the weighted lift
lies in $\iota_1(A)$. After passing to $D_{d_I}$
add to the divided lift the old difference in kernel
coordinates multiplied by the complementary product
$d_I/w$. This gives equality in \eqref{readblk09}.
The divided block now obeys the group law. Indeed
its multiplication defect is in the kernel and is
killed entrywise by $w$ because the prescribed
matrices multiply. The subproduct $w$ is nonzero in
the domain $A$, so acts injectively on the kernel.
We have used no division by the cuts in $D_{d_I}$.

The determinant of each lifted active block is trivial
on elements with torsion abelian image. Before lifting
this follows by dividing the total determinant by
the singleton characters. After lifting, its value
on such an element lies in $1+\iota_{d_I}(A)$ and
has finite order, so is one since $A$ is a
characteristic zero domain. This explains why the
absence of a determinant equation in $B$ causes
no obstruction here.

\emph{Lifting the rectangles.}
Lift the remaining allowed entries as continuous
functions. The multiplicative defect of these
arrays, written as a left correction, has values
only in the allowed strict rectangles between
different blocks. The diagonal blocks multiply and
the separated rectangles remain zero. The module
of those strict rectangles is invariant under
conjugation by block triangular arrays, and the
action on the kernel is by the ordinary evaluation
over $A$. At that evaluation the entire array is
triangular. On the rectangle module multiplication
on either side by triangular arrays is the usual
triangular multiplication, by monotonicity of
contributing paths. Thus the distance filtration
of \S\ref{nice09} applies, with characters
$\delta_i/\delta_j$. By \eqref{allrat09} it makes
the continuous two-cocycle a coboundary after one
nonzero multiplier. After changing pushout accordingly,
subtract the primitive by left correction to obtain
homomorphisms of the arrays. This does not change
any diagonal block. At places without an active
block the same calculation uses just the singletons.

\emph{Lifting the extras.}
At a boundary of blocks the trailing minor is now
a character trivial on torsion. Hence use the law
\eqref{triext09}, lifting its basis values freely,
and set $e_j=m_j u_j$. This enforces $e_j=0$ on
torsion even when $t_j=0$. At each internal cut of
the active block, lift the old $a_j$ independently
as a character trivial on torsion. Choose any
continuous lift of the old $e_j$ and compare
$m_j-t_je_j$ to this lifted character. As in
\eqref{readblk09} a further change of pushout
by $d_I$ lets us correct $e_j$ with the old error
times the complementary product, using the sign
for subtraction. Thus $a_j$ has the prescribed
value. The multiplication defect of $e_j$ now
vanishes because it is in the kernel and is killed
by $t_j$, which acts there injectively. In
particular no triangular formula for $m_j$ inside
a deformed block was assumed.

All choices reduce to the original solution over
$L^+$ and involve only finitely many multipliers.
At every stage the lifted functions are continuous
and the homomorphisms have the required pro-$p$
factorization by the congruence filtration.
The final section gives a relative derivation
extending a nonzero multiple of the functional on $J$
by subtraction from the structural map. Applying
the conormal argument of \eqref{jacpolar09} proves
the local relative Jacobian assertion. For the global
equations use Theorem~\ref{extsmooth09}, first with
the local presentation over $\Z_p$, then with the
same equations over $\mathcal O$. The local
determinants and $a_j$ are trivial on torsion,
and the given residual solution is still present.
The relative global minor persists at $P$.
Together with the local one this gives a block
triangular minor proving the proposition.
\end{proof}

\subsection{The layers of a weight quotient}

For a sequence $V_a$ of ideals of $B$, use the conditions
\eqref{ijets09} with $I_a$ replaced by $V_a$,
$J=\mathfrak b$, and the weight $W$ of $B$. Thus
$V_1=\mathfrak b$. We work through any finite order
$M$. At a prime $\mathfrak l$ containing $\mathfrak b$
say that the sequence admits division there if
\begin{equation}\label{bdiv09}
             \mathfrak b B_{\mathfrak l}
                =(W)+V_a B_{\mathfrak l}
                        \qquad(1\le a\le M).
\end{equation}
In particular it admits division at $\mathfrak b$.
There is always the sequence given by keeping the
ordinary block unchanged and allowing just the weight
variable. Indeed $B=B_0[[W]]$ with $B_0$ the ring
without $W$, and $B^\circ$ is a quotient of $B_0$.
Take the kernels of
\[
                  B\longrightarrow B^\circ[[W]]/(W^a).
\]
The conditions follow by coefficients since $B^\circ$
is a domain. This example gives no compatibility at
positive orders with any given Hecke equations.

\begin{lem}\label{jaclayer09}
Let $A$ be a localization of a quotient of
$B[[X_1,\ldots,X_d]]$ at a prime over $\mathfrak l$.
Suppose that its defining ideal in the localized
power series ring has generators $f_1,\ldots,f_e$
with an invertible relative Jacobian minor.
Suppose \eqref{bdiv09} and the conditions on $V_a$
above hold. Then
\[
       (V_{a+1}A:W)=V_a A,\qquad
       V_a A/V_{a+1}A\simeq A/\mathfrak b A
                            \quad (1\le a<M),
\]
where the isomorphism from right to left uses $W^a$.
If $A/\mathfrak b A$ is a domain, each $V_a A$
is contracted from localization at $\mathfrak b A$.
\end{lem}
\begin{proof}
Each $f_i$ is a nonzerodivisor
modulo the previous ones and any ideal extended
from $B$ in the localized power series ring $P$.
In fact there is a $B$-homomorphism $P\to P[[Z]]$
reducing to the identity and taking $f_j$ to
$f_j+\delta_{ij}Z$. Use translations in the selected
variables as in \S\ref{tri09}, solving in each
degree with the inverse Jacobian minor. For localized
expressions invert the denominators by their unit
constant terms. Thus the homomorphism descends to
the indicated quotient by the previous equations
and the base ideal. If $f_i g=0$ there and the
translated $g$ is $\sum_{a\ge0}g_a Z^a$, comparison
in positive degrees gives $g_a=-f_i g_{a+1}$.
Consequently $g=g_0$ is zero by Krull intersection.

Before the $f_i$ are imposed the colon identities
hold coefficientwise and then by localization. For
the coefficientwise assertion each ideal of $B$ is
finitely generated, so series with coefficients in
it are the extension of that ideal. Suppose the
identities hold up to the preceding equations and
write in that quotient
\[
                         W x=f_i y \pmod {V_{a+1}}.
\]
Reduction modulo $\mathfrak b$ shows that $y$ belongs
to its extension by the nonzerodivisor assertion.
By \eqref{bdiv09} write $y=W y'$ modulo $V_{a+1}$.
Then $x-f_i y'$ belongs to the extension of $V_a$
by the preceding colon identity. This proves the
next colon identity, the reverse inclusion being
immediate.

Division by $W$ extends to $A$. For each $a$,
modulo $V_{a+1}A$ the image of $V_a A$ is generated
by $W^a$. Indeed write a member as $W$ times
another element modulo $V_{a+1}A$ using division,
and use the colon identity at $a-1$ to put the
other element in $V_{a-1}A$ when $a>1$. Iterate
and use $W^a\in V_a$. Iterated colon gives precisely
$\mathfrak b A$ as the annihilator of $W^a$ in this
quotient. If $A/\mathfrak b A$ is a domain, every
element outside $\mathfrak b A$ acts injectively
on all these layers as well as on $A/\mathfrak b A$.
It therefore acts injectively on $A/V_a A$, proving
contraction.
\end{proof}

\begin{thm}\label{globaljets09}
Let $Y^+$ be the ordinary prime specified above.
Form the ideals
\begin{equation}\label{gcompr09}
        G_a=\ker\big(R^+\longrightarrow
                   R^+_{Y^+}/V_a R^+_{Y^+}\big).
\end{equation}
They satisfy \eqref{ijets09} with $G_1=Y^+$.
At every $P\supseteq Y^+$ as in
Proposition~\ref{blocksmooth09} with
\eqref{bdiv09} at $P\cap B$, one has
\begin{equation}\label{specg09}
   G_a R^+_P=V_a R^+_P,\qquad
   Y^+ R^+_P=(W)+G_a R^+_P .
\end{equation}
In particular the conclusions apply at all primes
between the ordinary prime of $O_D$ and the prime
of $T_0$, in the corresponding presentation $R^+$.
They apply also to $E_D$ up to $T_0$ and to $S_D$
up to $T$.
\end{thm}
\begin{proof}
At $P$ each internal $t_j$ is a unit. The equations
of $I_{\rm ord}$ on \eqref{readblk09} therefore
impose triangularity in the divided entries and
equality of the diagonal with the prescribed characters.
At torsion elements every trailing minor is now one,
so the equations $a_j=1$ give $e_j=0$ also on the
internal cuts. Conversely the ordinary triangular
equations imply these equations. Thus the localized
quotient by $I_{\rm ord}$ is exactly the localization
of the ordinary presentation. To justify identification
of the presentations, one may first add the ordinary
triangular equations in the divided entries, the
diagonal equations and the vanishing of the internal
extras on torsion. With these imposed, the active
block is the ordinary array submatrix, which determines
all $b_v$ and the block characters by integral
coordinate formulas. Conversely this formula defines
the inverse from the ordinary presentation, including
on all group elements by continuity. The added
equations were just shown to hold in the localization.
Thus no substitution involving an inverse cut in an
arbitrary formal power series is involved.

By Proposition~\ref{ordblock09} we can replace
$I_{\rm ord}$ by $\mathfrak b$ in this localization.
By Proposition~\ref{regmid09}, its quotient is a
domain with kernel on $R^+$ equal to $Y^+$.
In particular $\mathfrak b R^+_P=Y^+R^+_P$.
These assertions apply already to $P=Y^+$, since
\eqref{allrat09} holds, the internal cuts are free
and $Y^+\cap B=\mathfrak b$ by Lemma~\ref{blockcon09}.
Apply Lemma~\ref{jaclayer09} there using
Proposition~\ref{blocksmooth09}. Contraction gives
all the identities for \eqref{gcompr09}, since taking
inverse images commutes with colon by $W$ and
extension back to that localization recovers the
localized ideals. At any other $P$ satisfying the
hypotheses, the last assertion of
Lemma~\ref{jaclayer09} gives \eqref{specg09}, by
contracting to $R^+_P$ from its localization at
$Y^+R^+_P$.

In the final cases in the theorem both endpoints
contract to $\mathfrak b$ by Lemma~\ref{blockcon09}.
So does every intermediate prime. At the upper
endpoint $T$ or $T_0$ all internal cuts are nonzero
and \eqref{allrat09} holds, hence these conditions
also hold at the intermediate primes. This proves
the stated applications.
\end{proof}

For later use, the same construction is compatible
with a decrease of level at fixed ordinary conditions.
At the prime of the smaller ordinary system in the
larger presentation, \eqref{specg09} holds by
Lemma~\ref{compinc09} and the contraction to
$\mathfrak b$. Thus the larger-level $G_a$ map
into the smaller-level $G_a$. Indeed a relation
in $G_a$ becomes a member of the extended $V_a$
after multiplication by an element nonzero on the
smaller ordinary system. Map to the smaller
presentation and use \eqref{gcompr09}.

\subsection{The maps at positive weight orders}

Use the same local ideals $V_a$ for the active
block in the two orderings and on the separate
constituents. The block ring has positions numbered
within the string, independently of its position
in the full rank. Take $M=m+1$. Theorem~\ref{globaljets09}
now verifies the Galois conditions used in
\S\S\ref{edgecmp09} and \ref{exch09}, as follows.

\begin{cor}\label{gallmaps09}
On the diagram of Theorem~\ref{orddiag09}, the Galois
ideals \eqref{gcompr09} admit division at all the
height one primes in part 1 of the hypotheses of
\S\ref{exch09}. The Galois quotient maps to $H$ in
Proposition~\ref{edgejet09} and to $H_e$ in
\S\ref{exch09} exist, with the indicated product and
exchange identities. In this assertion the parameter
maps are those read from the Galois data. The
containments concerning the Hecke ideals themselves
are separate hypotheses.
\end{cor}

\begin{proof}
Division is immediate from \eqref{specg09}.
For the divisor let $R^+_E$ be the partially triangular
presentation for $E_D$, and $Y_E^+$ its ordinary prime.
Take
\[
             H=(R_E^+)_{Y_E^+}/V_{m+1}(R_E^+)_{Y_E^+}.
\]
Its residue field is $\operatorname{Frac} C(E_D)$.
The maximal ideal is generated by $W$, and $W^m\ne0$
while $W^{m+1}=0$, by the layer calculation.
The map imposing $t_r=0$ on the presentation for
$O_D$ gives the map to $H$ on the localized quotient
at the divisor. Indeed \eqref{specg09} on $O_D$
identifies the localized ideal with the extended
$V_{m+1}$.

On this cut presentation take the projections of
\S\ref{move09}. They work also at positive orders.
In particular, the normalization of the first
block extras uses the determinant of the second
block. Its determinant is trivial at torsion elements,
since each singleton character is and the active
block determinant is obtained from the determinant
of the total local matrix by dividing by the
singleton characters. This proves the torsion
conditions on the projected determinants and
trailing characters by the product formulas of
\S\ref{move09}. The required zero extras at the
external cuts are preserved by the same division.
The active actual matrix and its characters are
unchanged by consecutive projection, since the
weights in \eqref{readblk09} use only internal cuts.
Retain $W$ on the active side and set it to zero on
the other.

Thus we obtain maps from the partially
triangular active presentation and the free ordinary
presentation on the other side. The active map kills
its $G_{m+1}$ since it kills $V_{m+1}$ and every
denominator away from its ordinary prime maps to a
unit of $H$ by \eqref{ordedges09}. It therefore
extends from the generic active quotient. The free
ordinary presentation factors through its selected
domain by the same argument, using the localization
kernel at its generic point. On observables these
give the product equations exactly, by block
triangularity and monic reduction. The three maps
hence give $\theta^+$ for the tensor product
presentation of \S\ref{ranktr09}. For the presentation
using formal series in finite lists across the three
sets of variables, first use the three integral
projections into $R_E^+$ and then map to $H$.
This also proves agreement with the map from the
total presentation.

For the two flags work at the prime of $T$ as
at the end of \S\ref{cut09}. Take the common presentation of the framed deformation problem
with all distinguished character
coordinates available before either flag is imposed.
Enforce the inertia prescriptions separately for
each ordering. The auxiliary generator variables for
$b_v$ can be eliminated using the integral expressions
\eqref{readblk09}. After imposing the appropriate
partial flag the indicated submatrix is a homomorphism,
so the equations of $V_a$ can be read by taking
representatives in the block generator power series
ring and using those expressions. The localized partial
presentation for either ordering allows
\eqref{halfmat09} with the required conditions
internal to its halves. After inverting the cuts,
at torsion all requirements on extra coordinates
at external boundaries follow from triviality
of $a_j$ and of the appropriate block determinants.
Indeed the trailing blocks there are made up of
singletons and possibly the whole active block.

The latter determinant is trivial by the total
determinant condition. Internal extras of the active
block have no extra vanishing requirement. Thus
the upper change in \S\ref{shear09} preserves the
partial equations and all the $V_a$ conditions,
since the two half matrices are unchanged in that
calculation. Imposing the second flag by
\eqref{turnlocal09} exchanges the two half matrices
and the character lists. In particular it carries
the actual active matrix with its marks to the
other active position, as \eqref{readblk09} uses
the ordinary matrix realization for that orientation
also at positive weight order. The equations of
$V_a$ therefore agree after exchange. All these
identities hold over the indicated localized rings
with nilpotents. The integral changes of basis
were performed before localization as in
\S\ref{shear09}. Equality on the active coordinates
here suffices even for entire series from $B$.
For two lists of integral generator values the
difference of evaluations of a series belongs to
the ideal of their coordinate differences, by
expanding one variable at a time in the power
series ring on two lists. This relation survives
localization. For the formal upper change use the
same argument with the additional variable of
the change.

With the rectangle zero the resulting presentation
is exactly the split one, with the ideal $V_a$
extended. By Theorem~\ref{globaljets09} at the
prime of $T$, it has the three properties of
Proposition~\ref{flatpencil09}, and at order one
its quotient is regular local by
Theorem~\ref{orddiag09}. Apply
Corollary~\ref{twokern09}. This proves the
corresponding two-flag assertions and gives the
rings $H_e$ by the construction in \S\ref{exch09}.
In both orderings $G_{m+1}$ dies there, by
\eqref{specg09} at $T$ and the two-flag equations
just checked. The common parameter maps agree
after the exchange because the global matrices
and tame charts are unchanged. Finally the
subring and integral specialization giving
\eqref{agree09} were verified in \S\ref{cut09}.
\end{proof}

In particular the use of
Proposition~\ref{edgejet09} for discrepancies now
requires, on the Hecke side, the asserted branch,
the second colon inclusion in \eqref{edgcol09}
and the containment through order $m$ for the
total and varying systems. The observable
equations on the other side must vanish on its
free ordinary domain. With these hypotheses the
condition $\theta^+(P_m)\subseteq(W^m)$ follows
from the active containment and the product
equations, as explained after \eqref{edgerr09}.
For \S\ref{exch09}, division of the \emph{Hecke}
ideals away from the indicated divisor and at
the split kernel, and the assertions about their
sum there, still require independent arguments.

\section{Rational descent over the ordinary block}\label{cv09}

We now prove the analogue of
Proposition~\ref{glconst09} for the domains constructed
in \S\ref{tri09}, in the rank where the marked string
is the entire interval. This is a statement about the
original fraction field. We will use a characteristic
$p$ prime over the closed point of $B^\circ$. The
residue field of the coefficient ring will here be
algebraically closed.

\subsection{A descent lemma with a general residue field at the prime}

Let $\mathcal O$ be a complete discrete valuation ring
of characteristic zero with algebraically closed
residue field $\kappa$ of characteristic $p$. Let $L$
be a complete Noetherian local domain of characteristic
zero, a quotient of a finite variable power series ring
over $\mathcal O$ by a proper ideal. Let
\[
     U=P/I,\qquad P=L[[X_1,\ldots,X_h]],\qquad
     R=U_{\mathfrak a},\qquad C=\operatorname{im}(U\to R)
\]
for a prime $\mathfrak a$ contracting to the maximal
ideal $\mathfrak m$ of $L$. All the structure maps to
complete local rings here are local. Assume that $I$
at the preimage of $\mathfrak a$ is generated by
$f_1,\ldots,f_e\in I$ with an invertible minor of
their Jacobian in the $X$ variables.

\begin{thm}\label{genvert09}
Then $R$ is a domain containing $L$ and
\[
       \{z\in\operatorname{Frac} C:
          \partial z=0\text{ for all }\partial
                    \in\operatorname{Der}_L(C,C)\}
                       =\operatorname{Frac} L .
\]
The residue field at $\mathfrak a$ may be
transcendental over $\kappa$.
\end{thm}

\begin{proof}
\emph{Flatness and coordinates.}
The ring $R$ is flat over $L$. Indeed the localized
power series ring is flat by the coefficient proof of
Lemma~\ref{jacreg9} and
\cite[Lemma~10.39.5]{StFlat9}. Modulo each ideal
extended from $L$ each successive $f_i$ is a
nonzerodivisor after the preceding ones, by the
translation proof in Lemma~\ref{jaclayer09}. Thus
at every successive stage $A$, for every ideal
$J\subset L$, we have
\[
                  f_i A\cap JA=f_i JA .
\]
The criterion just cited gives induction on the
quotients as in Lemma~\ref{jacreg9}. Also
$R/\mathfrak m R$ is a regular local domain. The
ambient special fibre is a localization of
$\kappa[[X]]$ and the minor gives independent
classes in its cotangent space, as in
Lemma~\ref{genbase09}.

Choose lifts in $R$ of a $\kappa$-basis of
$R/\mathfrak m R$, including one. As in
Theorem~\ref{arcconst09} these give a free basis
of $R/\mathfrak m^l R$ over $L/\mathfrak m^l$.
Indeed in degree $i$ for the filtration by
$\mathfrak m$ one has by flatness
\[
     \mathfrak m^i R/\mathfrak m^{i+1}R
         \simeq(\mathfrak m^i/\mathfrak m^{i+1})
                      \otimes_\kappa R/\mathfrak m R .
\]
The basis map from the free module is an isomorphism
on each graded piece and hence on the modules with
this finite filtration, including for an infinite
basis. The compatible coefficient maps define
$L$-linear functions $c_i:R\to L$ by completeness
of $L$. They separate elements by Krull intersection
in $R$ for the proper ideal $\mathfrak m R$.
In particular $L\to R$ is injective.

\emph{Specializations detecting a given coefficient.}
For each $0\ne u\in L$ there exists a local
$\mathcal O$-map
\[
                       l:L\longrightarrow\mathcal O_l
\]
to a complete discrete valuation ring finite over
$\mathcal O$, with $l(u)\ne0$. To prove this take
an injective $A=\mathcal O[[Y_1,\ldots,Y_d]]\to L$
with $L$ finite over $A$, by the elimination proof
in Lemmas~\ref{normsub09} and \ref{drop09}.
Some nonzero $v\in A$ belongs to $uL$, by clearing
denominators in an algebraic equation of $u$ over
$\operatorname{Frac}A$ with nonzero constant term.
Evaluate the variables at elements of the maximal
ideal of $\mathcal O$ so $v$ survives. In one variable
taking a sufficiently high power of a uniformizer
makes the first nonzero term have strictly smallest
valuation.

In several variables first keep one
nonzero coefficient in the last variable by induction
and then apply the one-variable assertion. Take a
prime of $L$ over the kernel of this evaluation by
the finite-module argument in Lemma~\ref{sumdvr09}.
Its quotient is a finite domain over $\mathcal O$
containing $\mathcal O$, and $u$ has nonzero image.
The integral closure of $\mathcal O$ in its fraction
field is a finite complete local discrete valuation ring.
Indeed the extension of fraction fields is finite
separable, so the trace lattice proof in that lemma
gives finiteness, \cite[Tag 0325]{StFin9} gives
completeness and locality, and incomparability and
the one-dimensional argument there give the
valuation ring assertion. The map is local by
integrality. The residue extension is finite and
therefore trivial since $\kappa$ is algebraically
closed.

For each such $l$ put $R_l=R\otimes_L\mathcal O_l$.
It is finite over $R$, flat over $\mathcal O_l$,
and for a uniformizer $\pi_l$ we have
$R_l/\pi_l R_l=R/\mathfrak m R$. Every maximal
ideal of $R_l$ contracts to the maximal ideal of
$R$ and hence contains $p$, so contains $\pi_l$.
It follows that $R_l$ is local. It is a domain
because $\pi_l$ acts injectively, the filtration
by its powers is separated, and the reduction is
a domain. Since every $c_i$ tensors to a map
$R_l\to\mathcal O_l$, any two nonzero elements
$a,b\in R$ have simultaneous nonzero images at
some $l$: choose $i,j$ with $c_i(a)c_j(b)\ne0$ and
$l$ with $l(c_i(a)c_j(b))\ne0$. Thus
 $R$ is a domain.

\emph{Relative differentiation.}
Let $z=a/b$ be a fraction of $C$ with $b\ne0$
satisfying the derivative condition. For the
specialization $l$ let $C_l$ be the image of
$U\otimes_L\mathcal O_l$ in $R_l$. It is a domain
quotient of $\mathcal O_l[[X]]$. Indeed
$\mathcal O_l$ is a finite module over $L$, hence
finitely presented, and
\[
     L[[X]]\otimes_L\mathcal O_l
                     \simeq\mathcal O_l[[X]]
\]
by a finite module presentation and coefficientwise
products. The identification is multiplicative on
the tensor product, hence is an isomorphism of rings.
In particular $C_l$ is complete local. Write
$a_l,b_l$ for the specializations.

Let $\Delta$ be the determinant of the relative
minor. For each variable outside that minor the
adjugate construction in Theorem~\ref{arcconst09}
gives an $L$-derivation $C\to C$. Namely prescribe
$\Delta$ at that variable, zero at the other free
variables and solve the linear equations for the
remaining increments by the adjugate. The derivatives
of all $f_i$ vanish. The resulting formal derivation
into $R$ kills $I$ by localized generation and kills
the localization kernel by differentiating an
annihilating product. It takes values in $C$ on the
original presentation.

Every $\mathcal O_l$-derivation of $C_l$ satisfies
the formal partial derivative rule on
$\mathcal O_l[[X]]$, by the decrease of maximal ideal
order by at most one. Its vector of increments solves
the specialized linear equations. Over $R_l$ this
vector is a linear combination of the specialized
adjugate vectors, since $\Delta$ is a unit there.
Thus $b_l\partial a_l=a_l\partial b_l$ for all such
derivations. When $b_l\ne0$, the fraction $a_l/b_l$
is algebraic over $D_l=\operatorname{Frac}\mathcal O_l$.
Indeed take a power series subring over $\mathcal O_l$
over which $C_l$ is finite as above. Its partial
derivatives extend to the fraction field of $C_l$
by separability, and nonzero multiples preserve
$C_l$ by clearing denominators on module generators.
Hence they kill the fraction. Differentiating its
monic minimal polynomial over the fraction field
of the subring shows that all coefficients are
constant, since any resulting polynomial has smaller
degree. Expansion in iterated Laurent series puts
the coefficients in $D_l$ as in
Theorem~\ref{arcconst09}.

The localization of $R_l$ at the prime $\pi_lR_l$
is a discrete valuation ring by the principal maximal
ideal calculation. Multiply $a_l/b_l$ by a power
of $\pi_l$ to make it integral there. Its residue
is algebraic over $\kappa$ by an annihilating
polynomial with integral coefficients at least one
of which is a unit, obtained by scaling. The residue
therefore belongs to $\kappa$. Subtract a lift from
$\mathcal O_l$ and divide by $\pi_l$. The result
is again integral in the valuation ring and algebraic
over $D_l$. Iterating and using completeness of
$\mathcal O_l$ and separation in the valuation
ring shows $a_l/b_l\in D_l$.

\emph{Returning to the original field.}
For all $i,j$ the expression
\[
                      c_i(a)c_j(b)-c_j(a)c_i(b)
\]
vanishes after every such $l$. For $b_l\ne0$ apply
the specialized coordinate maps after inverting
$\pi_l$ and use $a_l/b_l\in D_l$. For $b_l=0$
both coordinates of $b_l$ vanish. The
specialization result for nonzero elements of $L$
implies that these expressions are zero in $L$.
Choose $j$ with $c_j(b)\ne0$. Since the coordinates
separate elements, $c_j(b)a=c_j(a)b$ in $R$. This
gives $z\in\operatorname{Frac}L$. The converse is
the quotient rule.
\end{proof}

\subsection{A prime over the trivial distinguished matrices}

Return to an interval of length exactly $N$ whose
whole length is the marked string. Use the ordinary
presentation $R_\triangle$ of \S\ref{tri09} with
all cuts free and all arrays triangular, and the
corresponding domain $C=R_\triangle/Y$. At every
distinguished place take the prescribed characters
of \S\ref{bl09}, at every other place above $p$
leave the characters free. Assume throughout that
$\kappa$ is algebraically closed. By
Lemma~\ref{blockcon09} we have the inclusion
$B^\circ\hookrightarrow C$. Define the quotient
\[
                      U=R_\triangle/\mathfrak b R_\triangle ,
\]
using the map from $B$ given by the actual
distinguished arrays. They equal the divided
arrays in the triangular orientations. In forming
$U$ we impose the triangular equations directly
on those arrays even when some $t_j$ vanish.
Consequently $U$ is a power series quotient over
$L=B^\circ$. In its local presentation over $L$
the remaining independent data are the following.
\begin{itemize}
\item The cuts and all the local basis values in
\eqref{triext09}, including those at distinguished
places.
\item The unrestricted diagonal characters at the
other places and their strict entries, subject to
the triangular group law there.
\end{itemize}
Indeed the distinguished arrays, characters and
$W=0$ are already specified in $B^\circ$, with
no normalization of their intertwining matrices. The global
presentation \eqref{extpres09} is then applied to
these data.

On $R_\triangle$ impose in addition the vanishing
of the coefficient uniformizer, all cuts and all
strict local entries, and set every distinguished
character identically equal to one. Call this ideal
$J_c$. The resulting diagonal presentation still
has the residual point $y$ of \S\ref{tri09}. It
also kills $\mathfrak b$, since the distinguished
arrays and characters specialize to identity in
the residue field. Write
\begin{equation}\label{corep09}
         P_c=\ker\big(R_\triangle\longrightarrow
                  (R_\triangle/J_c)_y\big).
\end{equation}

\begin{lem}\label{corevert09}
The ideal $P_c$ is prime, contains the generic
diagonal prime $Q$ and is contained in $y$. Its
image $\mathfrak a$ in $U$ contracts to the maximal
ideal of $L$. The relative Jacobian hypothesis of
Theorem~\ref{genvert09} holds at $\mathfrak a$.
The image of $U$ in $U_{\mathfrak a}$ is exactly
$C$.
\end{lem}
\begin{proof}
In the diagonal presentation modulo $J_c$ the
local base is a power series ring over $\kappa$ in
the independent extras and the remaining diagonal
parameters. The relative global generators and
minor from Theorem~\ref{extsmooth09} still apply at
$y$. Thus $(R_\triangle/J_c)_y$ is a regular local
domain containing that base, by the special fibre
argument and formal translation of
Lemma~\ref{genbase09}. In this argument one translates
just the remaining base variables. The first
prime assertions follow since the full diagonal
specializes to these equations and multipliers
outside $y$ remain outside it. On $B^\circ$ only
the residue point is read by these equations,
proving the contraction assertion.

At every nondistinguished place above $p$ the
different diagonal characters have independent
uniformizer values over the local base just
embedded. Their ratios at $P_c$ are therefore
different from $\epsilon$, which is one in the
residue characteristic here. At distinguished
places there is no such inequality at $P_c$.
None is needed for a relative Jacobian over
$B^\circ$, since those arrays have already been
given. Apply the local conormal proof in
Proposition~\ref{regmid09} only to the
nondistinguished strict entries. More explicitly,
the equations in these variables and their
diagonal parameters are independent of $B^\circ$,
of the cuts and of \eqref{triext09}. The Jacobian
generators obtained for these equations at the
contracted prime work also with these other
parameters adjoined. The global relative Jacobian
applies since $P_c\subseteq y$. The two minors
give the required full relative rank.

Now $U_{\mathfrak a}$ is a domain by
Theorem~\ref{genvert09}. Its kernel on $R_\triangle$
is contained in $Y$, since $Y\subseteq Q\subseteq P_c$
and $\mathfrak b$ maps into $Y$. Conversely
localizing this domain further at the image of $Y$
does not enlarge the kernel. That further localization
is $(R_\triangle)_Y$, since the image of
$\mathfrak b$ is already zero there. Its kernel is
$Y$ by Theorem~\ref{tricomp09}. This proves the
asserted identification.
\end{proof}

\begin{thm}\label{cvresult09}
For the ordinary interval of length $N$ just specified,
a fraction in $\operatorname{Frac} C$ belongs to
$\operatorname{Frac} B^\circ$ if and only if every
$\mathcal O$-derivation $C\to C$ killing all entries
of the distinguished arrays kills that fraction.
\end{thm}
\begin{proof}
Such derivations kill the prescribed characters as
diagonal entries, and kill the whole image of
$B^\circ$ by continuity for the maximal ideal
filtrations. The converse follows since the arrays
are the images of the block coordinates. Apply
Lemma~\ref{corevert09} and Theorem~\ref{genvert09}.
\end{proof}

\subsection{Application to the discrepancy}

Continue with the interval of length $N$ as $A$ and
the adjacent interval of length $N$ as $B$ in the
notation of \S\ref{cut09}. In this paragraph the
letter $B$ as an index denotes the second interval,
and $B^\circ$ continues to denote the ordinary local
ring. The same string of length $N$ is marked in
each. Use \eqref{gcompr09} in each rank for the
same local weight ideals $V_a$. Denote the maps
from the parameter rings to the partially triangular
presentations by $f_D$, $D=A,B$, with reduction in
$C_D$ at order one.

\begin{thm}\label{errcv09}
Take levels sufficiently large as in
Theorem~\ref{tiedmotion09}. For each $D=A,B$
assume the conditions on the parameter ideals
$I_{D,a}$ of \S\ref{err09}, with ordinary ideal
the kernel of the parameter evaluation in $C_D$.
Suppose $f_D(I_{D,m})\subset G_{D,m}$ and that
$I_{B,m+1}$ is stable under the $D_\lambda$ of
\eqref{tw09} for the integral characters in
Lemma~\ref{lattmove09}. For $F=F_{v,h}$ of
\eqref{Fdis09}, with compatible off-level choices,
assume the two discrepancies agree in $K_*$ as
in \eqref{errsame09}. Then
\[
          \mathcal E_{A,m}(F)\in\operatorname{Frac}B^\circ
                         \ \subseteq\ \operatorname{Frac} C_A .
\]
\end{thm}
\begin{proof}
An integral character $\lambda$ in the statement
vanishes at every place above $p$. Its infinitesimal
twist \eqref{twvec09} on the second interval defines
a derivation of the entire partially triangular
presentation over the local block ring. Indeed the
homomorphism twist fixes the local models at $p$,
all intertwining matrices, all cut parameters and the weight, and
changes a moving chart by \eqref{twform09}. The
off-level charts stay zero. It induces $D_\lambda$
on observables by the characteristic polynomial
and chart calculations in \S\ref{ranktr09}.
It preserves $G_{B,a}$ since it extends by the
quotient rule to the localization at the ordinary
prime and preserves the extended $V_a$ there.
This also gives stability of the ordinary parameter
ideal by contraction.

Now $D_\lambda F=0$ since its trace mark represents
a conjugate of the local element and the characters
at $p$ are fixed. By Lemma~\ref{twerr09} the induced
twist on $\operatorname{Frac} C_B$ kills
$\mathcal E_{B,m}(F)$. For any $\mathcal O$-derivation of $C_A$
killing the distinguished arrays apply
Theorem~\ref{tiedmotion09}. The resulting derivation
with values in $K_*$ agrees on $C_A$ with the
prescribed one and on $C_B$ with a $K_*$-linear
combination of these twists, on every coordinate.
Extend it to $K_*$ by the quotient rule and
differentiate the assumed equality. The derivative
on the second side is zero. By injectivity on
$C_A$ the prescribed derivation kills the first
discrepancy. Theorem~\ref{cvresult09} proves the
claim.
\end{proof}

Thus in these component rings one may use the exact
motion of all coordinates without a further argument
about the kernel of the trace differential. The
equality of the discrepancies follows under the
hypotheses of Corollary~\ref{bothcmp09}, with its
Galois conditions supplied by
Theorem~\ref{orddiag09} and
Corollary~\ref{gallmaps09}. The remaining Hecke
hypotheses include the existence of the branch on
the divisor, the weight comparisons at the split
parameters and stability under the indicated twists.
The conclusion of Theorem~\ref{errcv09} is rational
descent. Regularity of these fractions at particular
ordinary points is a further assertion.

\section{Recovering a tangent from the trace equations}\label{sucg09}

We adapt the one-order criterion of \S\ref{succ09} to
the present global equations, including the cut
and extra parameters. There are two changes of
coefficient conventions that matter. The residue
field need not be finite, and the formal variables
for a lower triangular local representation are
the unweighted entries in that orientation.

\subsection{The parameter ring and continuity}

For an interval of length $r$ use the parameter ring
$\mathcal T_{S,r}$ and marks of \S\ref{ranktr09}
with the following explicit convention over the
current coefficient ring $\mathcal O$. At each
place above $p$ use the $r$ independent characters
of the torsion-free abelian pro-$p$ quotient, each
given by its values on a basis as in \S\ref{tri09}.
Include the weight variable $W$. At each moving
place use the coefficients of $\eta$ and the
coefficients of $Q(Y)$ with constant values
subtracted, as in \S\ref{trid09}. Include series
in any finite list of further characteristic
coefficients off the level as in \S\ref{finiteobs09}.
This is the union of complete finite variable
power series rings with the indicated shifts.
All ordinary and partially triangular evaluations
are local on these rings. At each level the
assignments on the ambient parameter rings give
the maps $\pi_{TS}$ of \S\ref{marks09} for $T\supseteq S$.
In particular we have built in triviality on torsion
and zero off-level charts. The additional weight
equations prescribe the indicated characters on
inertia. We write $\mathcal T$ for this ring when the
level and rank are fixed.

\begin{lem}\label{inftan09}
Let $C$ be a complete Noetherian local domain of
characteristic zero with residue field $\kappa$,
and let $g:\mathcal T\to C$ be a local $\mathcal O$-map.
Suppose that $A=g(\mathcal T)$ is Noetherian.
Then the conclusions of Lemmas~\ref{normsub09}
and \ref{normalder09} hold without a finite residue
field hypothesis.
\end{lem}
\begin{proof}
The local ring $A$ has residue field $\kappa$,
and its maximal ideal is generated by finitely
many images of elements $s_j$ in the maximal
ideal of $\mathcal T$. Each $s_j$ lies in a
common finite variable subring, so arbitrary
power series over $\mathcal O$ in these elements
are defined in $\mathcal T$. Their images fill
$A$. Indeed for any element of $A$ first lift
its residue, and then correct successively in
degree $i$ in the images of the $s_j$, lifting
coefficients from the residue field. Modulo the
$(i+1)$-st power the resulting series has the
desired value. This congruence holds for the
entire series since the formal tail is a sum of
multiples of the finitely many monomials of
degree $i+1$. The intersection of these ideal
powers is zero by Krull intersection. This proves
the required surjection onto $A$ without a
compactness assumption. The finite elimination
of Lemma~\ref{normsub09} now applies. Its changes
of variables lift inside the same finite variable
subring of $\mathcal T$, and injectivity of the
final parameter map to $A$ gives an injective
lift. The remaining argument of
Lemma~\ref{normalder09} only uses finiteness over
this subring, separability in characteristic zero
and the square-zero kernel. The resulting dual
number map is local on each finite variable
subring and hence continuous there.
\end{proof}

An abstract homomorphism from a topologically
finitely generated pro-$p$ group to the congruence
subgroup of matrices over any such complete local
ring, including its dual numbers, is continuous.
In fact the proof of Lemma~\ref{contpr09} shows
that on any open subgroup an abstract homomorphism
into an elementary abelian $p$-group, even one of
infinite rank, has open kernel. It factors through
the finitely generated abelian pro-$p$ quotient
modulo $p$ since the abstract commutator subgroup
is closed. Successively restrict to the kernels
of the matrix maps modulo powers of the maximal
ideal. Each next kernel is open in the preceding
one by that observation applied to the additive
matrix quotient. This proves continuity.

\subsection{The infinitesimal trace criterion}

Take $R^+$ for one active block of length $N\le r$
and singleton entries elsewhere, without separations
or prescribed zero cuts. Let $C$ be its selected
ordinary domain and $L_C=\operatorname{Frac} C$.
Use $f:\mathcal T\to R^+$ for evaluation and
$g:\mathcal T\to C$ for its reduction, $J=\ker g$.
The local characters, charts and weight are read
directly. The characteristic polynomial is that of
the global matrix $x=M_t(y)$ with the convention of
\S\ref{trid09}. All cuts are nonzero over $L_C$.

The global matrices span the full matrix algebra
over $L_C$. Indeed the residual arrays have full
span by Corollary~\ref{kernall09}. A finite
coordinate determinant giving this span stays
nonzero on $C$ and the map $M_t$ rescales each
coordinate by a nonzero factor there. The same
specialization at the residual solution gives
nonzero discriminant at every moving marking in
use, since the residual weighted matrix is upper
triangular with distinct diagonal entries there.
The ordinary local arrays have full triangular
span by Lemma~\ref{trispan09}. All off-level
Frobenius representatives used in the marks
can be chosen by the finite quotient system argument in
\S\ref{finiteobs09}, independently of coefficients.

For the local orientation at $v$ write $c_v$ for
the actual matrix. In the upper orientation use
$M_t(y_v)$, and in the lower use $M_t(y_v^t)^t$.
For the intertwining matrix $j_v$ write $J_v$ for its realization
by $M_t$ on its array. Put
\[
       D=\operatorname{diag}
                (1,t_1,t_1 t_2,\ldots,\textstyle\prod_{j<r}t_j),
       \qquad
       H_v=\begin{cases}
                    J_v&\text{in upper orientation},\\
                    J_vD&\text{in lower orientation}.
            \end{cases}
\]
Then in $L_C$ the intertwining equation reads
$x(h)H_v=H_v c_v(h)$ on the local group, since
$M_t(y_v)=D M_t(y_v^t)^t D^{-1}$.
The intertwining matrix $H_v$ serves only for this fraction
field calculation. Before inverting cuts the
trace identity is already integral. On the
partial presentation we have
\begin{equation}\label{ftor09}
               f(F_{v,h})=R_{v,h}\qquad (v\in V)
\end{equation}
as an equality of functions, with all $r$ characters
in $F_{v,h}$ and only the active $N$ in $R_{v,h}$.
Indeed take the trace of the framed local matrix
in the $M_t$ realization with invertible $J_v$.
Trace reads just the array diagonal, and all
singletons cancel. The same argument as for
\eqref{mrk09} and \eqref{alttr09} shows that both
sets of relations and all inertia prescriptions
vanish in $R^+$ at every order.

\begin{prop}\label{tangext09}
Let $\partial:\mathcal T\to C$ be an
$\mathcal O$-derivation via $g$ killing $W$,
the two sets of trace relations \eqref{mrk09},
\eqref{alttr09} and the inertia prescriptions.
Then the following statements hold.
\begin{enumerate}
\item If $\partial F_{v,h}=0$ at all distinguished
places and all $h$, then $\partial J=0$.
\item For $r=N$, without assuming this vanishing,
there is a $B$-linear functional
\[
              \nu:\mathfrak b\longrightarrow L_C
\]
using the ordinary evaluation on scalars, killing
$W$ and every forbidden entry of $b_v(\gamma_v)$
as in Proposition~\ref{eqblock09}, and taking
$R_{v,h}$ to $\partial F_{v,h}$ for all $v,h$.
\end{enumerate}
\end{prop}
\begin{proof}
Use the map $\beta=g+e\partial$, $e^2=0$. As in
Proposition~\ref{tanobs09}, the traces $\beta(T(h))$
form a central function of $\Gamma_S$ taking value
$r$ at one and satisfying \eqref{alttr09}. One can
also check the value at one over the characteristic
zero dual numbers. Using $r+1$ identities in
\eqref{alttr09} and the cycle recursion gives
$\prod_{i=0}^r(\beta(T(1))-i)=0$. The ordinary
value is $r$, so every factor except the last is a
unit there, including when $p$ divides $r!$. The
rank $r$ version of Lemma~\ref{psmat09} gives
a representation $x_e$ over $L_C[e]/(e^2)$
lifting $x$. After a common nonzero rescaling of
$e$ in $C$, its entries are integral and continuous.
For integrality use precisely the finite matrix
basis argument there. If $X(g)$ is the increment,
then
\[
    \tr(X(g)x(h_i))=\partial T(gh_i)-\tr(x(g)X(h_i))
\]
for basis elements $x(h_i)$, so the inverse trace
matrix and finitely many $X(h_i)$ suffice for
all $g$. For continuity use the preceding
congruence subgroup argument, since even after
adjoining $e$ the reduction is the identity.
We make every rescaling also in $\beta$.

The Frobenius polynomial and tame chart computation
of Proposition~\ref{tanobs09} applies. The power
marks determine the coefficients by Newton's
identities, and the mixed marks give
Lemma~\ref{tamecomm09} since $\phi,\tau$ commute
and the reduced Frobenius has distinct roots.
At nondistinguished places above $p$ the marked
identities imply the local trace is the sum of
the varied characters, first at elements with
nontorsion abelian image and then everywhere by
the approximation in that proposition. Here local
maps on characters are continuous by the pro-$p$
basis construction. Under the assumption in part 1
the same sum formula holds at distinguished places.

We give the proof of part 2 before the final lift
in part 1. For $r=N$ at a distinguished place use
$H_v^{-1}x_e H_v$ on the local group over
$L_C[e]/(e^2)$. Its reduction is the given
triangular matrix. Normalize its value at
$\gamma_v$ to remain triangular by conjugation
by $1+eZ_v$. This is possible since the diagonal
entries of $c_v(\gamma_v)$ are distinct. Indeed in
upper orientation conjugation by an upper triangular
matrix diagonalizes $c_v(\gamma_v)$ and preserves
the space of upper triangular matrices. On the
quotient of the full matrix space by this subspace
the commutator with the diagonalized matrix has
nonzero eigenvalues, so one can solve for the
increment of conjugation. The lower orientation
uses the reversed order.

After clearing the intertwining matrix and conjugation denominators
on the increments, these maps to matrices are
integral and continuous. To detail the continuity
in this and the next calculation, a finite sum of
continuous integral functions times fixed fractions
becomes continuous after multiplication by a common
denominator. Products and matrix inversion for
integral units preserve continuity. Constant terms
are the original data. Use the varied characters
and $W=0$ to obtain a continuous local homomorphism
$B\to C[e]/(e^2)$. Its reduction is the ordinary
block map into $C$. The coefficient of $e$ on
$\mathfrak b$ is $B$-linear since this ideal goes
to zero modulo $e$. It kills the forbidden entries
at $\gamma_v$ and gives the rescaled
$\partial F_{v,h}$ on $R_{v,h}$ by trace invariance.
Dividing by the product of rescalings proves part 2.

In part 1 we may apply Lemma~\ref{flage09} to
$H_v^{-1}x_e H_v$ at every place over $p$, using
the full triangular span and the local trace
equalities. This gives changes $1+eZ_v$ making
the matrices triangular with the desired characters.
Write $H_v'$ for the adjusted intertwining matrix and $c_v'$
for the resulting triangular matrix. Thus
$x_e H_v'=H_v' c_v'$. Recover $J'_v$ by removing
the factor $D$ on the right in lower orientation.
Keep all $t_j$ fixed. Over $L_C[e]/(e^2)$ recover
the global and intertwining matrix arrays by applying $M_t^{-1}$
to $x_e$ and $J'_v$. For the local array use
$c_v'$ itself, which is triangular in the prescribed
orientation. Its $M_t$ matrix is $c_v'$ or
$D c_v' D^{-1}$ as appropriate. Thus the array
laws, intertwining equations and tame chart equations hold.

For every global element keep all the old trailing
characters $a_j$, for $1\le j<r$, and likewise
keep the old $a_j$ on the intertwining matrices and on the local
groups. Recover
\[
                         e_j=(m_j-a_j)/t_j
\]
in the fraction field with dual numbers. This
ensures all extended multiplication and intertwining matrix
equations, since the array and these multiplicative
coordinates determine the element when the cuts
are units. On local torsion the determinant and
all trailing minors equal one, as the varied
characters are trivial there. Hence the recovered
extras vanish on that torsion.

All increments have a common denominator. Besides
those already considered we only used the finitely
many intertwining matrix entries, their inverses, the weights in
$M_t$ and the $t_j$. Differentiation of determinants
uses finite sums of products with the old integral
entries. The same operations show continuity after
clearing these denominators. The constant terms of
the resulting data are the original integral
coordinates. We obtain a continuous solution in
$C[e]/(e^2)$ by one more rescaling. All equations
verified in $L_C[e]/(e^2)$ hold integrally by
injectivity. This gives a map on the original
ordinary presentation with its given reduction,
and its parameter evaluation is the rescaled
$\beta$ by construction, also on finite lists of
formal variables by continuity. This map kills the
ordinary localization kernel $Y$. Every element
of that kernel has an annihilator outside the
generic diagonal prime, which has nonzero reduction
in $C$ and hence acts injectively on $C[e]/(e^2)$.
Therefore the rescaled $\partial$ kills $J$.
Cancel the nonzero rescalings to prove part 1.
\end{proof}

\begin{cor}\label{succg09}
Take the Galois ideals \eqref{gcompr09} and
parameter ideals satisfying the hypotheses of
\S\ref{err09} through order $m+1$, $m\ge1$. Suppose
$f(I_m)\subset G_m$, and $I_{m+1}$ contains the
inertia prescriptions and the two sets of trace
relations. Then $f(I_{m+1})\subset G_{m+1}$ if
and only if $\mathcal E_m(F_{v,h})=0$ for all
distinguished $v,h$. Also for $r=N$ there is
a $B$-linear functional $\nu:\mathfrak b\to L_C$
killing $W$ and the forbidden entries at the
$\gamma_v$, with
\begin{equation}\label{nufun09}
                \nu(R_{v,h})=\mathcal E_m(F_{v,h}) .
\end{equation}
\end{cor}
\begin{proof}
By Proposition~\ref{errprop09} the discrepancy
on $J$ becomes integral after a common nonzero
multiplier. Since $\mathcal T/J$ is Noetherian,
Lemma~\ref{inftan09} extends a further nonzero
multiple to a derivation. That derivation kills
$W$ and the common equations by the same proposition.
Now apply Proposition~\ref{tangext09}. In part 1
cancel all multipliers and use
Proposition~\ref{errprop09}. In part 2 divide by
the multipliers in $L_C$.
\end{proof}

\section{A regular correction at a prescribed block prime}\label{corb09}

Fix a characteristic zero prime $\mathfrak l$ of
$B$ containing $I_{\rm ord}$ with full triangular
span in each distinguished copy over its residue
field. Use the inertia elements $\gamma_v$ of
Proposition~\ref{eqblock09}. We will require all
the forbidden entries of $b_v(\gamma_v)$ to vanish
at every weight order. Denote the list of these
entries, over all distinguished places, by $L_1,\ldots,L_d$.
Write
\[
       A=B_{\mathfrak l},\quad
       A_0=(B^\circ)_{\mathfrak l},\quad
       J_0=\mathfrak b A,\quad \mathfrak m=\mathfrak l A.
\]
The map $A\to A_0$ has kernel $J_0$. Both local rings
are regular by Proposition~\ref{ordblock09}.

\subsection{Coordinates in the local ring}
\sectionopening{In this subsection, we complete the local equations to a regular system of parameters (Lemma~\ref{lcoordinates09}).}

\begin{lem}\label{lcoordinates09}
There are finitely many $R_1,\ldots,R_q$ from
\eqref{rblock09} such that
\[
           J_0=(W,L_1,\ldots,L_d,R_1,\ldots,R_q)
\]
in $A$ and the displayed entries are part of a
regular system of parameters of $A$.
\end{lem}
\begin{proof}
The classes of $W,L_1,\ldots,L_d$ are independent
in $\mathfrak m/\mathfrak m^2$. The weight is a
free variable. For the $L_j$ conjugate $b_v$ at
the given point by $1+eZ$, $e^2=0$, keeping the
assigned characters and all other data fixed.
The commutator calculation in the proof of
Proposition~\ref{tangext09} gives every possible
increment outside the prescribed triangle at
$\gamma_v$. These are derivations to the residue
field of $A$. Indeed after clearing denominators on $Z$
the conjugations give actual dual number points
over $B/\mathfrak l$ reducing to the original
representation. Divide the corresponding
derivations by the multiplier in the residue
field. They extend over the localization and kill
$\mathfrak m^2$. This proves independence.

Complete the displayed classes to a basis of the
image of $J_0$ in $\mathfrak m/\mathfrak m^2$
by a sublist of the $R_{v,h}$, possible by
Proposition~\ref{eqblock09}. In a regular local
ring independent such classes are part of a regular
system of parameters, and dividing by them gives a
regular local ring of dimension the number of
remaining parameters \cite[Lemma~10.106.3]{StReg9}.
Here that number is $\dim A_0$, by the cotangent
space of the quotient and its regularity. The
surjection to $A_0$ from the quotient by the
chosen entries is thus an isomorphism. Otherwise
a nonzero kernel in this domain would make the
dimension drop, by adjoining the zero prime at the
bottom of a lifted prime chain.
\end{proof}

Given $B_1,\ldots,B_q\in A$ put
\begin{equation}\label{bcoord09}
     J_a=(W^a,L_1,\ldots,L_d,R_i-WB_i\ (1\le i\le q)),
                   \qquad V_a=J_a\cap B .
\end{equation}
Here $J_a$ are ideals in $A$ with $J_1=J_0$.
These $V_a$ have all the properties of
\S\ref{breg09}, including division at $\mathfrak l$.
Indeed $L_j,R_i-WB_i,W$ are again part of a regular
system of parameters by the invertible triangular
change on the listed classes. Before imposing
$W^a$ the quotient by $L_j,R_i-WB_i$ is a domain
in which $W$ is a nonzerodivisor and the reduction
at $W$ is $A_0$. Thus each successive layer is
$A_0$ by multiplication by the corresponding power
of $W$. Elements outside $J_0$ act injectively on
all these layers, so every $J_a$ is contracted from
the localization at $J_0$. This gives all assertions
after contracting to $B$.

One may replace $J_{m+1}$ by
\begin{equation}\label{bdelta09}
        J'_{m+1}=(W^{m+1},L_1,\ldots,L_d,
                        R_i-WB_i+W^m H_i\ (1\le i\le q))
\end{equation}
for arbitrary $H_i\in A$. This simply replaces
$B_i$ throughout by $B_i-W^{m-1}H_i$. Orders
through $m$ are unchanged and the new order
$m+1$ depends only on the images of the $H_i$ in
$A_0$, since $W^m J_0\subseteq J'_{m+1}$.

Conversely every sequence satisfying the conditions
of \S\ref{breg09} through order $m+1$, admitting
division at $\mathfrak l$, containing every $L_j$
at each order and agreeing with \eqref{bcoord09}
through order $m$, is at order $m+1$ the contraction
of such a $J'_{m+1}$. Indeed localize at
$\mathfrak l$. The image of $J_m$ in the last
quotient is the layer generated by $W^m$, by
division and the colon identities. Choose $H_i$
to cancel the images of $R_i-WB_i$, obtaining
a surjection from the quotient by
\eqref{bdelta09} to that last quotient. It is
an isomorphism on each of the layers identified
by powers of $W$ with $A_0$, hence on the whole
finite filtration. Both sequences contract from
the generic point of $\mathfrak b$, so the
agreement persists on $B$.

\subsection{Regularity from a point on a global component}
\sectionopening{In this subsection, we use the point of the global component to test regularity locally (Proposition~\ref{regpull09}).}

\begin{prop}\label{regpull09}
Use the ordinary domain $C$ of \S\ref{sucg09}
and $V_a$ of \eqref{bcoord09}. Assume the
parameter conditions of \S\ref{err09} through
order $m+1$ and $f(I_m)\subset G_m$. Suppose
there is a prime $\mathfrak p$ of $C$ lying
under the residual prime, with \eqref{allrat09},
all cuts internal to the active block nonzero,
and contraction to $B$ equal to $\mathfrak l$.
Assume that for every height one prime of $C$
contained in $\mathfrak p$ the parameter ideals
admit division by $W$ at its inverse image
through $m+1$, in the sense of \eqref{divwt09}.
If a discrepancy $\mathcal E_m(x)$ for $x\in J$
belongs to $\operatorname{Frac} B^\circ$, then
it belongs to $A_0$.
\end{prop}
\begin{proof}
At the prime $P$ above $\mathfrak p$ in the
partial presentation, Proposition~\ref{blocksmooth09}
gives a full relative minor. The proof of flatness
at the start of Theorem~\ref{genvert09} gives
flatness of $R^+_P$ over $B$, hence also over
$A$. In that proof the power series ring is
first localized at the preimage of $P$. The
translation and ideal criterion work for all
base ideals, independently of whether the
contraction of $P$ is maximal in $B$.
By Theorem~\ref{globaljets09} the quotient by
$\mathfrak b$ here is $C_{\mathfrak p}$.
Consequently $A_0\to C_{\mathfrak p}$ is flat
and local, hence faithfully flat by the cyclic
submodule argument in Proposition~\ref{flatpencil09}.

The Galois ideals admit division at $P$, by the
same theorem, hence at the primes of interest
below it. To see regularity at a height one prime
$\mathfrak q$ of $C$ contained in $\mathfrak p$,
use parameter division to write
$ux-Ws\in I_{m+1}$ with $g(u)\notin\mathfrak q$.
Its image lies in $G_m$ by the inclusion at order
$m$. By Galois division and the colon identities
the image of $G_m$ in the localized Galois
quotient of order $m+1$ is the layer
$W^m C_{\mathfrak q}$, as calculated after
\eqref{divwt09}. The coefficient therefore lies
in $C_{\mathfrak q}$, and dividing by the unit
$g(u)$ proves the desired regularity of
$\mathcal E_m(x)$ there.
This ring is regular local by
Proposition~\ref{regmid09}, so is factorial by
\cite[Tag 0AG0]{StUfd9}. Cancelling factors
shows $\mathcal E_m(x)\in C_{\mathfrak p}$.
Write the fraction as $u/v$ over $A_0$, $v\ne0$.
Then $u\in vC_{\mathfrak p}\cap A_0=vA_0$ by
faithful flatness. This proves the claim.
\end{proof}

\subsection{Changing the local equations simultaneously}
\sectionopening{In this subsection, we vary the local equations for the chosen intervals simultaneously (Theorem~\ref{correction09}).}

\begin{thm}\label{correction09}
For a collection of intervals and levels as in
\S\ref{sucg09} use the same ordinary block $B^\circ$
and local ideals $V_a$ of \eqref{bcoord09}. Assume
the hypotheses of Corollary~\ref{succg09} in each
system. Suppose the collection contains a system
of length $N$ and there are fractions $E_{v,h}$
in $\operatorname{Frac}B^\circ$ whose images give
all the discrepancies $\mathcal E_m(F_{v,h})$
in every system. Assume one of the systems
satisfies the prime and division conditions of
Proposition~\ref{regpull09} for $\mathfrak l$.
There is a unique modification of the local ideal
at order $m+1$ preserving the lower orders, the
conditions of \S\ref{breg09} including division
at $\mathfrak l$, and the vanishing of the $L_j$,
for which in every system
\[
                    f(I_{m+1})\subseteq G'_{m+1}.
\]
Here $G'_{m+1}$ uses the modified local ideal.
In \eqref{bdelta09} take $H_i$ lifting $E_{v,h}$
for the pair defining $R_i$.
\end{thm}

\begin{proof}
Every $E_{v,h}$ belongs to $A_0$ by
Proposition~\ref{regpull09}. Use the system of
length $N$ in Corollary~\ref{succg09}. By
\eqref{nufun09} the functional there extends to
$J_0$ over $A$ and is zero on $W,L_j$. The
extension is possible because all elements of
$B\setminus\mathfrak l$ have nonzero image in
$B^\circ$, hence in the fraction field of its
global component. Since $W,L_j,R_i$ generate
$J_0$, the values actually belong to $A_0$.
Thus we have an $A$-linear map
\[
            \nu:J_0\to A_0,\qquad
        \nu(W)=\nu(L_j)=0,\qquad
        \nu(R_{v,h})=E_{v,h}.
\]
One such map serves for the entire collection.
It accounts also for relations between the trace
functions which were not chosen as parameters.

Choose the $H_i$ as in the theorem. For any
$R=R_{v,h}$ write in $A$
\[
          R=cW+\sum_j e_j L_j+\sum_i a_i R_i,\qquad
       B_R=c+\sum_i a_i B_i,\qquad H_R=\sum_i a_i H_i .
\]
Here $e_j$ are just coefficients of this expression.
In the two quotients at order $m+1$ we have respectively
\[
           R=WB_R,\qquad R=WB_R-W^m H_R ,
                    \qquad \overline H_R=E_{v,h}
                                                  \text{ in }A_0.
\]
These formulas can be evaluated in each generic
global weight quotient, since the kernel of the
ordinary map on $B$ is exactly $\mathfrak b$.
Choose $uF_{v,h}-Ws\in I_{m+1}$ with $u\notin J$.

By \eqref{ftor09} the original global image at order
$m+1$ is
\[
                       W(f(u)B_R-f(s)).
\]
It lies in the top layer by the order $m$ inclusion.
Its top coefficient is the order $m-1$ coefficient
of the parentheses in the order $m$ quotient,
by the colon identities. This is unchanged by the
modification since that quotient is unchanged. For
$m=1$ the coefficient in question is simply the
ordinary reduction. The extra term in the new
quotient is $-W^m f(u)H_R$. Dividing the resulting
top coefficient by $g(u)$ gives
\[
             \mathcal E'_m(F_{v,h})
                 =\mathcal E_m(F_{v,h})-\overline H_R=0
\]
in each global fraction field. Apply
Corollary~\ref{succg09} to the modified system.
All common equations and the previous inclusion
still hold, so this proves the desired inclusions.

Conversely write any successful modification in
the form \eqref{bdelta09} by the layer argument.
Using just $R=R_i$ in this calculation shows that
each image of $H_i$ is forced by the vanishing of
the new discrepancy. Injectivity on $A_0$ follows
from Lemma~\ref{blockcon09}, so these images are
unique in $A_0$ and determine the modified ideal.
\end{proof}

Using a regular point in this theorem only amounts
to asking for the explicit conditions of
Proposition~\ref{regpull09}. The upper bound on
poles in that proposition must include the Hecke
equations through the next order. Regularity of the
ordinary Galois component alone gives no such bound.

\section{Compatibility for every interval and weight order}\label{assemb09}

We now prove the induction that makes one system of
local equations work on all the global components.
We give the hypotheses on the Hecke ideals explicitly,
since several of them concern nonreduced quotients.
In particular, an equality between ordinary eigenvalues
does not suffice to apply this argument.

\subsection{Levels and the Hecke hypotheses}

Use the residual system of Theorem~\ref{quietchain09},
the levels of \S\ref{move09}, and the coefficient ring
of \S\ref{cv09} with algebraically closed residue field.
Use the same orientations, positive integer $N$ and
strings of prescribed inertia exponents as in
\S\ref{bl09} throughout. Choose a subset of the
allowed finite levels and call them eligible. Assume
that for each allowed level $S_0$ and each finite
set of rational prime indices there is an eligible
level above $S_0$ adding no places above those
indices. In particular all allowed levels can be
used if no further restriction is needed. Say that
a statement holds eventually if there exists a finite
allowed level such that the statement holds at every
eligible level containing it. The thresholds may
be increased by any finite unions, including levels
needed for the relevant residual solutions. Say that
a property holds cofinally if for every allowed
threshold there exists an eligible level above
it having the property.

Write $X=(a,r,b)$ for the interval of indices
$a+1,\ldots,a+r$ with the active string in relative
positions $b+1,\ldots,b+N$. Here $a,r,b$ are
nonnegative multiples of $N$ and $b+N\le r$.
Write
\[
       C_X(S),\quad R_X^+(S),\quad
       f_X:\mathcal T_{S,r}\longrightarrow R_X^+(S),
              \qquad J_X(S)=\ker g_X
\]
for the ordinary domain, partially triangular
presentation, parameter evaluation and ordinary
kernel of \S\ref{sucg09}, with $g_X$ the reduction
of $f_X$ into $C_X(S)$. No cuts are set to zero and
there are no separations. Use the same exponents in
the $N$ positions relative to the start of the active
string in every interval. Denote the Galois ideals
of \eqref{gcompr09} by $G_{X,i}(S;V)$ for any
given local ideals $V_i$.

Take parameter ideals $I_{X,i}(S)$, $i\ge1$, subject
to the following conditions. Each condition is required
eventually for each fixed interval and, where applicable,
each specified cut. The threshold in these conditions
is independent of the weight orders.
\begin{enumerate}
\item\label{afam09}
They satisfy \eqref{ijets09} for all orders with
$I_{X,1}(S)=J_X(S)$, and every quotient is Noetherian.
They contain the inertia prescriptions and are stable
under every $D_\psi$ of \eqref{tw09} for integral
characters $\psi:\Gamma_S\to\Z_p$ trivial at the
distinguished places.
\item\label{alevel09}
For every higher eligible $T\supseteq S$ and every $i$,
\begin{equation}\label{alev09}
  I_{X,i}(S)=
   \mathcal T_{S,r}\cap
         \big(\pi_{TS}(I_{X,i}(T))\big)
                             (\mathcal T_{S,r})_{J_X(S)} .
\end{equation}
Division by the weight as in \eqref{divwt09} is
possible for $I_{X,i}(T)$ at $\pi_{TS}^{-1}J_X(S)$.
Here $\pi_{TS}$ keeps the characteristic polynomials
and sets the additional inertia charts to zero. It is
surjective. The intersection signifies contraction.
\item\label{aedge09}
Cut an interval once into two nonempty intervals of
lengths divisible by $N$, retaining the active string
on its side. At the corresponding prime of the
ordinary domain in Proposition~\ref{onecut09}
require a branch algebra as in \S\ref{edgecmp09},
including formal unramifiedness. In particular its
reduction modulo $W$ embeds compatibly in the local
ring at the divisor, with image in the fraction field
of the ordinary parameters. Use the product equations
of \S\ref{ranktr09}, with the given varying ideals
on the side retaining the string. On the other side
use the ordinary kernel on the corresponding domain
without inertia prescriptions, with $W=0$. Use the
product ring of parameters there, or series in joint
finite lists of variables. Require both conditions
\eqref{edgcol09} for this branch and product at every
$m\ge1$. Here the residue map on the product is the
one induced by projecting at the cut.
\item\label{aswap09}
For $A=(a,r,b)$ use the adjacent index and the two
doubled indices
\[
      B=(a+r,r,b),\qquad
      D_A=(a,2r,b),\qquad D_B=(a,2r,r+b).
\]
On the doubled diagram of Theorem~\ref{orddiag09}
require division for the respective doubled parameter
ideals at the inverse images of all height one primes
under $\mathfrak z_D^+$ containing no cut parameter.
Require it also at the parameter kernels
$\mathfrak q_D$ on $C(S_D)$ in both orderings.
Write $\sigma$ for the exchange of the two lists of
distinguished characters, so that
$\mathfrak q_B=\sigma\mathfrak q_A$. In the parameter
ring localized at $\mathfrak q_A$ put
\[
     M_i=(I_{D_A,i}(S)+\sigma I_{D_B,i}(S))
                        (\mathcal T_{S,2r})_{\mathfrak q_A}.
\]
Require $W^m\notin M_{m+1}$ and
$(M_{m+1}:W)\subseteq M_m$ for every $m\ge1$.
\end{enumerate}
In this notation $B$ as an interval index is separate
from the block ring $B$ of \S\ref{bl09}. All uses of
the ordinary kernels refer to the actual maps into
the indicated domains. The two indices at doubled rank
differ by the location of the active string, even when
the parameter rings coincide.

Use one characteristic zero prime $\mathfrak l$
as in \S\ref{corb09}, including the triangular span
condition. The last hypothesis for the induction is
as follows.
\begin{enumerate}
\setcounter{enumi}{4}
\item\label{areach09}
For one fixed index of length $N$, cofinally there
is a prime $\mathfrak p$ of its ordinary domain as in
Proposition~\ref{regpull09} contracting to $\mathfrak l$.
Require the parameter division there specified for
every order.
\end{enumerate}

We first derive the trace identities from
conditions \ref{afam09}--\ref{aswap09}. The local
prime in condition \ref{areach09} will enter only
when we must change the local equations.

\subsection{The two trace identities on these components}
\sectionopening{In this subsection, we compare traces uniformly in the marks and group elements (Lemma~\ref{atrace09}).}

\begin{lem}\label{atrace09}
Under conditions \ref{afam09}--\ref{aswap09}, for
each $X$ and $i$, eventually $I_{X,i}(S)$ contains
all the relations \eqref{mrk09} and \eqref{alttr09}
at $S$, in rank $r$. The threshold is uniform over
the marks and the group elements.
\end{lem}
\begin{proof}
We check the hypotheses of Theorem~\ref{doubletr09}.
The ordinary representations and the evaluations
of marks are those of \S\ref{sucg09}. For a doubled
pair use $K_*=\operatorname{Frac} C_*$ with the
embeddings from Theorem~\ref{orddiag09}, restricted
to the fields of the ordinary parameters. The free
ordinary kernels are contained in the corresponding
prescribed ones, and the two trace identities hold
on the free domains as well. Part 1 of
Corollary~\ref{bothcmp09} gives \eqref{jcmp09}.
Indeed Theorem~\ref{orddiag09} gives the regularity,
the list of height one primes requiring division
apart from the branch, and the projections at the
divisor. The order one flag calculation at the end
of \S\ref{cut09} gives \eqref{agree09}. The branch
and the survival of $W^m$ in the two comparisons
are supplied by conditions \ref{aedge09} and
\ref{aswap09}. We have used no containment
$f_X(I_{X,m})\subseteq G_{X,m}$ at positive weight
to make this comparison.

For the motion, first fix a level sufficiently high
for the finitely many systems needed at this step.
Choose marks at distinct indices as in
Corollary~\ref{mkval09}, and an additional finite
set of prime indices to avoid. Keep all listed
tame marks off the enlargement if not already in
the level. Use that corollary to prescribe the
values of $\psi$ with this avoidance. Take the
original level for $S_0$ in \S\ref{move09}, with
the remaining tame marks in $P$. Increase the
level to contain the places needed both for the
character and for Theorem~\ref{tiedmotion09},
using the allowed collection with the excluded
indices removed for all new choices. The density
condition for those choices is unchanged by this
finite exclusion. Take an eligible enlargement with
the same avoidance, using cofinality with avoidance
at the resulting threshold. The character inflates.

At this level the first infinitesimal twist
$1+e\psi$, $e^2=0$, can be nontrivial at a place
of $V^o$. It still defines a derivation of the
ordinary domain $C_A$. In the presentation apply
$S_{1+e\psi(g)}$ of \S\ref{move09} to the global
homomorphism and apply the same transformation
using the restricted character to each local
homomorphism above $p$. Thus the array and the
diagonal characters acquire the factor
$1+e\psi(g)$, and the $j$-th extra coordinate
acquires the factor $1+e(r-j)\psi(g)$. Keep cuts
and intertwining matrices fixed. The group laws are preserved by
homogeneity of the trailing minors, and the intertwining matrix
relations hold because the same scalar is used
on the two sides. The character is zero on local
torsion and trivial at the distinguished places,
so all torsion and prescribed inertia conditions
persist. The charts transform by \eqref{twform09}.
These substitutions define a map into the dual
numbers of $C_A$ reducing to the ordinary one.
It kills the localization kernel defining $C_A$,
since an annihilator outside the localizing prime
acts injectively after this substitution. Its
derivative is integral and kills the distinguished
arrays. On parameters it induces \eqref{tw09}.

Use this derivative for $d_A$ in
Theorem~\ref{tiedmotion09}. On $C_B$ the resulting
derivative is a linear combination of the twists
of Lemma~\ref{lattmove09}. Their integral characters
kill the places above $p$, all local groups in the
original level and the off-level Frobenii in $P$.
Hence they kill each of the listed elements,
including any tame powers with inertia factors.
After extension to $K_*$ and restriction to the
ordinary parameter fields this is precisely the
motion in \S\ref{ranktr09}, with $c=1$.

Finally \eqref{alev09} gives \eqref{decij09}.
For the two enlargements in the proof of
Theorem~\ref{doubletr09}, exclude also the first
enlargement's new rational primes when choosing
the second. The original level itself is retained.
There is no need for eligibility of the union since
the intermediate Frobenius is chosen in the Galois
problem alone. For \eqref{alttr09} choose the
representatives for the individual elements as
in that proof, so that their images are exactly
the proposed elements, including the appended
identities. All hypotheses now hold. The finite
thresholds before the choice of the marks suffice,
since each later enlargement is used only with
descent back to that level. This proves the lemma.
\end{proof}

In particular, after increasing the threshold at
order $i$, the choice of representative for the
trace in $F_{v,h}$ does not affect the discrepancy
of order $i-1$ when defined. Indeed the difference
is a marked relation in $I_{X,i}$ and vanishes
identically under $f_X$.

\subsection{Specializing a fraction in the ordinary block}

For fixed $m\ge1$ use the same local ideals $V_i$
of \eqref{bcoord09} in all intervals and at every
level. Write
\[
      E_{X,S}(v,h)=\mathcal E_m(F_{v,h})
                          \quad\text{in }\operatorname{Frac} C_X(S)
\]
whenever $f_X(I_{X,m}(S))\subseteq G_{X,m}(S;V)$.

\begin{lem}\label{aspecial09}
Fix $X$ and eligible levels $S\subseteq T$ where
the inclusions at order $m$ hold, the trace identities
of Lemma~\ref{atrace09} hold through order $m+1$,
and the conditions on the family and its level change
apply. If $E_{X,T}(v,h)$ comes from a fraction of
$B^\circ$, then $E_{X,S}(v,h)$ comes from the
same fraction.
\end{lem}
\begin{proof}
Suppress $X$ and attach subscripts $S,T$ to the
maps and ideals. The map of Galois presentations
$R_T^+\to R_S^+$ is over $B$. Indeed inflate the
global solution, retaining the same cuts, intertwining matrices
and local models. At the additional places the
inertia is trivial, and the zero chart works. On
the parameters this is exactly $\pi_{TS}$ followed
by $f_S$. It sends $G_{T,i}$ into $G_{S,i}$ by
the level assertion after Theorem~\ref{globaljets09}.

Take $F_T$ for $F_{v,h}$ at $T$. At level $S$
the difference $\pi_{TS}(F_T)-F_S$ belongs to
$I_{S,m+1}$ by \eqref{mrk09}, because the higher
off-level Frobenius represents the desired class
also in $\Gamma_S$. Its image under $f_S$ is zero.
It therefore suffices to compute the discrepancy
of $\pi_{TS}(F_T)$ at $S$. By division at
$\pi_{TS}^{-1}J_X(S)$ take
\[
             u F_T-Ws\in I_{T,m+1},\qquad
                  g_S(\pi_{TS}u)\ne0.
\]
In particular $g_T(u)\ne0$ by the ordinary
specialization. The images of $u,s$ work in
\eqref{errdef09} also at $S$ by \eqref{alev09}.

Write the given fraction as $\bar x/\bar y$ with
$x,y\in B$ and $y\notin\mathfrak b$. Equation
\eqref{errdef09} and contraction from the ordinary
prime give the integral relation
\begin{equation}\label{alevrel09}
        y f_T(u F_T-Ws)-W^m x f_T(u)\in G_{T,m+1}.
\end{equation}
Indeed in the localized quotient both terms are
in the last layer and have identical coefficients.
Map this relation to the smaller presentation.
The image of $y$ in $C_X(S)$ is nonzero by
Lemma~\ref{blockcon09}. Reading the top coefficient
and dividing by that image and $g_S(\pi_{TS}u)$
proves the result. This specializes an integral
relation, without a map of global fraction fields.
\end{proof}

The extra division in condition \ref{alevel09}
cannot in general be inferred from \eqref{alev09}
even with division over all height one primes of
the larger ordinary Galois domain. Here is an
algebraic example for any $m\ge1$. Use rings
\[
 \mathcal T_T=\mathcal O[[x_1,x_2,y_1,y_2,r,d,W]],
       \qquad \mathcal T_S=\mathcal O[[r,W]],
\]
where $\pi$ kills $x_j,y_j,d$ and keeps $r,W$.
Take the Galois presentations
$U_T=\mathcal O[[x_1,x_2,z,W]]$ and
$U_S=\mathcal O[[z,W]]$ with the change $x_j=0$,
and $G_i=(W^i)$ on both. The map
$f_T:\mathcal T_T\to U_T$ sends $y_j$ to $x_jz$,
$r,d$ to zero and keeps $x_j,W$. Use the induced
$f_S$ at the smaller level. Let $h_T$ have the
same values as $f_T$ except for
\[
                  h_T(r)=W^m z,\qquad h_T(d)=-W^m z .
\]
Put $I_{T,i}=h_T^{-1}((W^i))$,
$I_{S,i}=(r,W^i)$. Then $\pi(I_{T,i})=I_{S,i}$
at every order. In fact $r+d$ is in the kernel of
$h_T$, and setting $x_1=x_2=z=0$ in a relation
gives the other inclusion.

The ordinary kernels are correct by reduction
modulo $W$. Contraction and the colon identities
in \eqref{ijets09} follow by taking coefficients
in the power series domains. For division at a
prime where some $x_j$ is a unit use
$x_j r-W^m y_j$ and $r+d$ in the kernel of $h_T$.
Indeed a relation in the ordinary kernel is the
sum of a term in $(W,r,d)$ and a series in the
$x_i,y_i$ which vanishes after $y_i=x_i z$.
The latter belongs to $\ker h_T$. Thus division
holds at the generic point and at the inverse
image of every height one ordinary Galois prime,
since $(0)\subsetneq(x_1)\subsetneq(x_1,x_2)$
is a chain of primes there. The inclusion at
order $m$ holds by $h_T=f_T\bmod W^m$.

But the discrepancy of $r$ at $T$ is $-z$ by
using $x_1r-W^m y_1$, and at $S$ it is zero.
Here $\mathcal O[[z]]$ is a common embedded
ordinary subring. Division fails at the inverse
image of the lower ordinary prime. Indeed, if
$ur-Ws\in I_{T,m+1}$, apply $h_T$ and set both
$x_j=0$. At degree $m$ the term from $ur$ is
the constant coefficient of $u$ times $z$, while
the one from $Ws$ is independent of $z$. The
constant coefficient of $u$ must vanish. Thus
$\pi u$ is in the lower ordinary kernel.

There is also a useful sufficient condition for
the extra division. Localize the upper parameter
ring at the inverse image of the lower ordinary
prime, and write $J$ for the upper ordinary ideal
there and $K$ for the kernel of the level map
there. If
\[
                        J\cap K=JK ,
\]
then \eqref{alev09} implies the required division
at every order. Indeed the level map is now a
surjection onto the lower parameter ring localized
at its ordinary prime. Its image on each $I_{T,i}$
is exactly the localized lower ideal by
\eqref{alev09}. By division downstairs every
element of $J$ is in $(W)+I_{T,i}+K$, so in
$(W)+I_{T,i}+(J\cap K)$ since $W,I_{T,i}$ are
in $J$. The module $J/((W)+I_{T,i})$ is finitely
generated by the Noetherian quotient hypothesis.
It is equal to its product by $K$ under the
displayed condition and hence zero. Indeed a
finite generator column is fixed by a matrix
with entries in $K$, and subtracting this matrix
from the identity gives a unit determinant.
The argument uses the intersection condition at
the specified prime, which is stronger than an
identity on the underlying reduced sets.

\subsection{From a single string to every interval}
\sectionopening{In this subsection, we pass from a single string to the inclusions for all intervals (Proposition~\ref{acommon09}).}

\begin{prop}\label{acommon09}
Assume conditions \ref{afam09}--\ref{aswap09}.
Fix $m\ge1$ and $V_i$ as above. Suppose for
each $X$ one eventually has
\begin{equation}\label{ain09}
              f_X(I_{X,m}(S))\subseteq G_{X,m}(S;V).
\end{equation}
There are fractions $E(v,h)\in\operatorname{Frac} B^\circ$
such that for each $X$ eventually $E_{X,S}(v,h)$
is their image for every $v,h$ simultaneously.
\end{prop}
\begin{proof}
First use any $A=(a,r,b)$ and the indices $B,D_A,D_B$
of condition \ref{aswap09}. Choose a threshold so
that \eqref{ain09} and all the conditions in use
hold for these four indices and the indicated cuts,
including the trace identities through order $m+1$.
Use the same off-level representatives for each $h$.
By part 2 of Corollary~\ref{bothcmp09},
\[
                   E_{A,S}(v,h)=E_{B,S}(v,h)
                                      \quad\text{in }K_* .
\]
In detail, the branch hypotheses, the division
away from the middle cut and at the split kernels,
and the two colon requirements are precisely the
Hecke conditions \ref{aedge09} and \ref{aswap09}.
The ordinary hypotheses and the Galois maps up to
order $m+1$ follow from Theorem~\ref{orddiag09}
and Corollary~\ref{gallmaps09}. The inclusion
\eqref{ain09} on the varying side makes its order
$m$ ideal map into the top layer in the product
calculation. The free side gives exact ordinary
equations. The inclusion on the doubled side
gives the discrepancy there. This accounts for
the hypotheses of \eqref{constedge09} in each
ordering.

For all $r$, the proof of Theorem~\ref{errcv09}
up to the application of Theorem~\ref{cvresult09}
now shows that every $\mathcal O$-derivation
$C_A\to C_A$ killing all distinguished arrays kills
$E_{A,S}(v,h)$. Indeed for these lengths as well
the scalar twists trivial above $p$ on the second
constituent fix the actual active block and all
its characters. They preserve the pullbacks of
the $V_i$, and fix $F_{v,h}$ infinitesimally.
Use condition \ref{afam09} and Lemma~\ref{twerr09},
then Theorem~\ref{tiedmotion09} and the equality
in $K_*$ as in that proof. For $r=N$ the whole
of Theorem~\ref{errcv09} applies. Thus each such
discrepancy comes from a unique fraction of
$B^\circ$, using Lemma~\ref{blockcon09}.

Start with $X=(0,N,0)$. Fix any one eligible level
$S_1$ beyond all thresholds for this assertion and
Lemma~\ref{aspecial09}. Use the fractions obtained
at $S_1$ as $E(v,h)$. For another such $S$, take
a common eligible enlargement $T$ of $S_1,S$.
The fractions at $T$ give those at both levels by
Lemma~\ref{aspecial09}. Injectivity on $B^\circ$
gives the assertion at $S$. For $A=(jN,N,0)$
and $B=((j+1)N,N,0)$ the two maps of $B^\circ$
to $C_*$ are identical by equality of the whole
distinguished arrays, and are injective by
Theorem~\ref{tiedmotion09} and Lemma~\ref{blockcon09}.
The equality in $K_*$ thus proves the assertion
at $B$ from that at $A$. Induction proves it for
each $j$ with a threshold allowed to depend on $j$.

For longer intervals proceed by induction on $r/N$.
Remove the last $N$ indices if they do not meet
the active string. Otherwise remove the first $N$.
The retained index $X'$ is respectively
$(a,r-N,b)$ or $(a+N,r-N,b-N)$. Write $C=C_X(S)$,
$t$ for the cut at this separation,
$\mathfrak p$ for the prime of the cut divisor
and $k=C_{\mathfrak p}/\mathfrak pC_{\mathfrak p}$. Increase the threshold
to include all conditions for the two intervals
and this cut, and the conclusion for $X'$.

Apply \eqref{constedge09} at the cut with $X'$
as the varying constituent. We detail the use at
unequal lengths. The projections of
Proposition~\ref{edgedom09} are injective on the
two domains, using the free one on the removed
side. In the Galois construction of the ring $H$
in Corollary~\ref{gallmaps09} take the cut presentation
for these lengths. The internal cuts of the active
string are nonzero at its ordinary prime. The active
matrix of \eqref{readblk09} there is unchanged by
projection, so the contraction on $B$ is $\mathfrak b$.
The hypotheses of \eqref{specg09} hold at this prime
in both the full and the cut presentation, by
\eqref{allrat09} at the generic diagonal for the cut.
The determinant normalization of the first projection
uses just the trailing block determinant, irrespective
of its size. Monic reduction and the product of
the characteristic polynomials give the same
parameter equations.

The monic exact sequence
proving \eqref{tradd09} works with distinct degrees
as well. Thus the total $F_{v,h}$ minus the one
for $X'$ vanishes modulo the product equations
and the free ordinary kernel, since the latter
contains the trace difference on the removed side.
This verifies the required product relation in
the construction of $H$ and the maps to it.
In particular the varying constituent has its
generic weight quotient mapping to $H$ since its
ordinary denominators survive in $k$. With
\eqref{ain09} for $X,X'$ and condition \ref{aedge09},
Proposition~\ref{edgejet09} and its application to
the trace difference give
\[
          E_{X,S}(v,h)\in C_{\mathfrak p},\qquad
          E_{X,S}(v,h)\bmod\mathfrak p=E_{X',S}(v,h)
                                  \quad\text{in } k.
\]
Regularity here uses the branch in
Lemma~\ref{branchlift09}. The image of $E(v,h)$
also lies in $C_{\mathfrak p}$ by the contraction
on $B$, and has exactly that residue by induction.

Set $z=E_{X,S}(v,h)-E(v,h)$ using the embedding
of the local fraction field. Use the derivation
$D$ of Proposition~\ref{onecut09} on the discrete
valuation ring $C_{\mathfrak p}$, with $Dt=1$.
Some $c\in C\setminus\mathfrak p$ makes its
restriction $cD$ a derivation $C\to C$. Indeed
in the construction there only the derivatives
of finitely many presentation variables require
denominators. The derivative of any series in the
presentation is given by the corresponding sum
of formal partial derivatives times those
increments. This derivative kills the distinguished
arrays, so it kills the first term of $z$ by the
first part of this proof. It kills the second term
as well. On the ordinary component the active
triangular matrix is read directly from the array,
and its characters from the diagonal. Thus $cD$
kills the image of every series from $B$. Indeed
$cD(\mathfrak m_C^j)\subseteq\mathfrak m_C^{j-1}$ for
$j\ge1$ by the product rule, where $\mathfrak m_C$ is
the maximal ideal of $C$, so $cD$ is continuous. Use locality
of $B\to C$ and truncate the series. We conclude $Dz=0$.

If $z\ne0$ write $z=t^j u$ with $u$ a unit and
$j\ge1$. Then
\[
                t^{1-j}Dz=j u+t Du
\]
is a unit since $k$ has characteristic zero. This
contradicts $Dz=0$, proving $z=0$. Each step
increased the threshold only for finitely many
indices and conditions independent of $v,h$. The
induction proves the proposition.
\end{proof}

\subsection{The local ideals at all orders}
\sectionopening{In this subsection, we deduce the ideal comparison at every order (Theorem~\ref{aladder09}).}

\begin{thm}\label{aladder09}
Under conditions \ref{afam09}--\ref{areach09}
there is a unique sequence $V_i$ of ideals of $B$
with the following properties.
\begin{enumerate}
\item It satisfies \eqref{ijets09} with $V_1=\mathfrak b$,
admits division at $\mathfrak l$ as in \eqref{bdiv09},
and contains every forbidden entry $L_j$ of
\S\ref{corb09} at every order.
\item For each $X$ there is a threshold above which
at each eligible level $S$ one has
\begin{equation}\label{aall09}
          f_X(I_{X,i}(S))\subseteq G_{X,i}(S;V)
                              \qquad\text{for all }i\ge1 .
\end{equation}
\end{enumerate}
\end{thm}

\begin{proof}
We first obtain the second condition with a threshold
depending on both $X$ and $i$. Start with any
\eqref{bcoord09}, for instance with all $B_i=0$
in the notation of that equation. At order one
the assertion holds by definition of $J_X(S)$ and
Theorem~\ref{globaljets09}. Suppose a sequence in
this form gives the required inclusion at order
$m$ eventually for each $X$. Use
Proposition~\ref{acommon09}. For each index take
all eligible levels above a threshold for that
proposition, the inclusion at order $m$, and
Lemma~\ref{atrace09} through order $m+1$, together
with the family and global presentation hypotheses.
This collection contains a system satisfying the
prime and division hypotheses of
Proposition~\ref{regpull09} by condition \ref{areach09}.
It contains systems of length $N$.
Corollary~\ref{succg09} applies to all its members.
Theorem~\ref{correction09} therefore gives one
modification \eqref{bdelta09} working throughout
the collection. Use the corresponding modified
$B_i$ in \eqref{bcoord09} at all orders. This
preserves the ideals through $m$ and proves the
inclusions at order $m+1$ for the stated levels.

Define $V_i$ by the value at order $i$ once reached.
Each finite initial segment occurs unchanged at
every subsequent stage. Thus the first condition
of the theorem holds, since every one of its
equations involves finitely many orders. There is
no need for convergence in the localization $A$
of the coefficients used to modify the generators.
The Galois ideal at order $i$ depends only on $V_i$,
so for each $X,i$ the inclusion holds eventually.

Fix $X$. Take an eligible $S$ above the thresholds
for conditions \ref{afam09} and \ref{alevel09} and
for the ordinary and partially triangular components
at all higher levels. These last thresholds involve
only the residual solution and the relative Jacobian,
independent of the order. Given $i$, choose an
eligible $T\supseteq S$ where the inclusion holds
at order $i$. The level assertion after
Theorem~\ref{globaljets09} gives
\[
      f_{X,S}\big(\pi_{TS} I_{X,i}(T)\big)
                              \subseteq G_{X,i}(S;V).
\]
For $x\in I_{X,i}(S)$ some $u\notin J_X(S)$
satisfies $ux\in\pi_{TS} I_{X,i}(T)$ by
\eqref{alev09}. Its image $f_{X,S}(u)$ is outside
the ordinary prime. Cancel it using contraction
in \eqref{gcompr09}. This proves \eqref{aall09}
for the fixed $S$ and arbitrary $i$.

For uniqueness assume agreement through order
$m$, starting with $V_1=\mathfrak b$. Compare a
second successful sequence with the provisional
sequence used at step $m$. At order $m+1$ the
second sequence has form \eqref{bdelta09} by
the converse in \S\ref{corb09}. Restrict the
collection used at that step for each index to
levels where the second sequence also succeeds.
There are still systems of length $N$ and one
satisfying condition \ref{areach09}. The uniqueness
in Theorem~\ref{correction09} forces equality
at order $m+1$. This proves uniqueness at all
orders.
\end{proof}

The theorem constructs the local ideals from the
specified properties of the Hecke systems. It does
not presuppose the two trace
identities at positive orders, the localization of
the discrepancy in the ordinary block, or an
interchange of an infinite family of level bounds.
It still needs the actual parameter ideals with
conditions \ref{afam09}--\ref{aswap09} and a
prime as in condition \ref{areach09}. Identifying
these ideals on an arithmetic complex, and
specializing from the resulting system to a
prescribed arithmetic representation, are additional
steps.

\paperpart{Levels and missing constituents}\label{part:levels}
\section{The ordinary equations under a decrease of level}\label{lw09}

We can remove the equality of saturated ideals in
condition \ref{alevel09} as a separate hypothesis.
Use the ordinary and partial presentations of
\S\ref{assemb09} at two allowed levels $S\subseteq T$,
large enough for their construction, with the same
index $X$. At every additional place of $T$ assume
the ordinary Frobenius at $S$ has distinct roots
over the algebraic closure of the ordinary function
field. This holds with the permitted additional
places by the discriminant condition of \S\ref{sucg09}.
In fact use the common residual evaluation,
unramified at the additional places, and the
distinct diagonal values in the residual system
at those places. Put
\[
       R_U=\mathcal T_{U,r},\quad J_U=J_X(U)
               \quad(U=S,T),\qquad \pi=\pi_{TS}.
\]

\begin{lem}\label{inford09}
For every such ordinary component the image of
the parameter map is already obtained using
finitely many additional indices. In particular
$R_U/J_U$ is Noetherian for $U=S,T$ even with
an infinite residue field.
\end{lem}
\begin{proof}
We give the topological detail for extending
Proposition~\ref{finobs09}. For a local $\mathcal O$-algebra
map $\alpha:P\to C$ from a finite variable power series
ring over $\mathcal O$ into a separated Noetherian
local $\mathcal O$-algebra with the same residue
field, the image is closed. Indeed for an element
of the closure take the nonempty solution sets
modulo increasing powers $\mathfrak m_C^l$ of the
target maximal ideal. Their images in
$P/\mathfrak m_P^j$ for fixed $j$ are nested
nonempty cosets of submodules of a finite length
$\mathcal O$-module. They stabilize. The stabilized
sets map onto each other as $j$ decreases, since
for two consecutive indices we can take a common
stage of stabilization. Choose compatible elements
and lift by completeness of $P$. The result maps
to the given element, using
$\alpha(\mathfrak m_P^j)\subseteq\mathfrak m_C^j$
and separation. With the zero element in place of the given element
the same argument, starting with any member of
a stabilized set, shows that for each fixed $j$ and sufficiently
large $l$,
\[
       \alpha^{-1}(\mathfrak m_C^l)
                    \subseteq \ker\alpha+\mathfrak m_P^j .
\]
This gives the asserted equality of the induced
image topology with the quotient topology.

Now take a finite generating set of the pro-$p$
group and the inverse generators. Use the finite
word bound of Lemma~\ref{wordcoef09} in rank $r$
(at rank one, just use words of length one)
and take off-level Frobenius indices representing
the required finitely many conjugacy classes of
words. The matrices of the global representation
are integral in the ordinary domain, and we have
all characteristic coefficients, so the same
word identities apply. The image from this finite
list contains the coefficients of all words.
Continuity and the closedness just proved give
those of all group elements. Evaluating any series
in additional finite lists stays in this image by
truncation and closedness. This proves the assertion.
\end{proof}

\begin{prop}\label{loword09}
One has
\[
               \pi(J_T)(R_S)_{J_S}=J_S(R_S)_{J_S}.
\]
\end{prop}
\begin{proof}
We have $\pi(J_T)\subseteq J_S$ by the ordinary
specialization. Put $H=\pi(J_T)$. Thus $R_S/H$,
a quotient of $R_T/J_T$, is Noetherian by
Lemma~\ref{inford09}. If the
equality fails, the maximal ideal $\mathfrak n$ of
$(R_S/H)_{J_S}$ is nonzero and finitely generated,
so $\mathfrak n/\mathfrak n^2\ne0$ by Nakayama's lemma. Choose a
nonzero functional on this quotient over
$K=\operatorname{Frac}(R_S/J_S)$. The module
$J_S/(J_S^2+H)$ is finite over $R_S/J_S$, so
clearing the denominators on finitely many
generators gives a nonzero $R_S$-linear map
\[
              J_S\longrightarrow R_S/J_S
                    \ \subseteq C_X(S)
\]
killing $H$. By Lemma~\ref{inftan09} a nonzero
multiple extends to an $\mathcal O$-derivation
$\partial$ via $g_S$ into $C_X(S)$.
Write $\beta=g_S+e\partial$ with $e^2=0$.
Then $\beta\pi$ kills $J_T$.

We claim that $\beta$ satisfies all the equations
in part 1 of Proposition~\ref{tangext09} at $S$.
This is immediate for the weight and the inertia
prescriptions, since the equations at $T$ lie
in $J_T$. We need to descend the trace equations
including the distinguished trace differences.
At $T$ these all hold under $\beta\pi$, since
the ordinary matrices there satisfy them.
The reduction of the trace of $\beta\pi$ is the
trace of the inflation of the ordinary representation
at $S$. It has full matrix span by \S\ref{sucg09}
and the surjection $\Gamma_T\to\Gamma_S$.
Thus the first part of the proof of
Proposition~\ref{tangext09} applies to $\beta\pi$
with this inflated representation. Explicitly,
Lemma~\ref{psmat09} gives matrices realizing the
trace over $\operatorname{Frac}(C_X(S))[e]/(e^2)$.
The finite basis pairing bounds all increments
with one denominator, and the successive congruence
subgroup argument gives continuity after rescaling
$e$. Make that same rescaling in $\beta$.
It suffices to prove the claim with this nonzero
rescaling since $C_X(S)$ is a domain.

At every new place the mixed marks for
$F^u I$ and $F^u$ agree for $u\ge1$, as $\pi$
sets that inertia polynomial to zero. The two
local matrices commute, the reduced Frobenius
has distinct nonzero eigenvalues and the reduced
inertia is trivial. Lemma~\ref{tamecomm09} gives
$I=1$ in the lifted representation. Thus it factors
through $\Gamma_S$ by Lemma~\ref{fintest9}.
Every mark at $S$ is obtained by specializing a
mark at $T$, with group element projecting to
the given element up to conjugacy. This includes
all off-level representatives for products, and
the Frobenii that are off the level only at $S$.
Consequently their values under $\beta$ are the
traces of the factored representation, proving
\eqref{mrk09} and \eqref{alttr09}. For $h$ at a
distinguished place use a representative off $T$
for the image of $h$ there. The trace is the
sum of the specified characters at $h$ by the
distinguished equation at $T$. Since the trace
now factors, this gives the same equation for
any representative at $S$. This proves the claim.

Proposition~\ref{tangext09} now forces
$\partial J_S=0$, contrary to its construction.
The entire argument took place on the ordinary
systems and their tangent spaces.
\end{proof}

\begin{cor}\label{lowsat09}
In Theorem~\ref{aladder09} one can replace
\eqref{alev09} by the inclusions
$\pi I_{X,i}(T)\subseteq I_{X,i}(S)$, retaining
division at $\pi^{-1}J_S$.
\end{cor}
\begin{proof}
In the local ring $(R_S)_{J_S}$ let $L$ be
the extension of $\pi I_{X,i}(T)$. By division at
the indicated prime upstairs and
Proposition~\ref{loword09}, the maximal ideal
modulo $L$ is generated by $W$. Since $W^i\in L$,
the quotient has length at most $i$ by its weight
filtration. It surjects by the inclusion onto
the quotient by the extension of $I_{X,i}(S)$,
of length exactly $i$ by \eqref{ijets09}. The
surjection is therefore an isomorphism. Contract
back using the same condition at $S$ to obtain
\eqref{alev09}. No trace relation at a positive
weight order was used to prove this equality.
\end{proof}

\section{The local determinant on the selected system}\label{detx09}

The determinant comparison of \S\ref{centlate09}
can be applied directly on the selected component.
First we record a contraction that works for every
length. Use the notation of \S\ref{assemb09}.

\begin{lem}\label{localcon09}
For any sequence $V_i$ satisfying the conditions
of \S\ref{breg09}, at any length and level in
Theorem~\ref{globaljets09}, the composite
$B\to R_X^+(S)\to R_X^+(S)/G_{X,i}(S;V)$ has
kernel $V_i$.
\end{lem}
\begin{proof}
Inclusion of $V_i$ is immediate. For the reverse
inclusion pass to the ordinary generic points.
Elements of $B\setminus\mathfrak b$ remain outside
the ordinary prime by Lemma~\ref{blockcon09}, so
we have a homomorphism
\[
             B_{\mathfrak b}/V_i B_{\mathfrak b}
                      \longrightarrow
             R^+_{Y^+}/G_i R^+_{Y^+}.
\]
For both sides $M$ and $0\le j<i$, multiplication
by $W^j$ identifies the residue field of $M$ with
$W^jM/W^{j+1}M$. This follows from \eqref{ijets09} and
Theorem~\ref{globaljets09}. On each layer the
map is the embedding of the ordinary residue
fields. A nonzero element stays nonzero by using
its first nonzero coefficient. Contract to $B$
using \eqref{ijets09}.
\end{proof}

Fix a distinguished place $v$ and a continuous
character $\Theta_v$ of the local group with
values in $1+W\mathcal O[[W]]$ for the maximal
ideal topology. Let $h$ be a local element and
$\nu$ an index off $S$ whose geometric Frobenius
represents its class in $\Gamma_S$. Suppose
\begin{equation}\label{centm09}
         (-1)^r T_{\nu,r}
            -\Theta_v(h)\prod_{i=1}^r\delta_{v,i}(h)
                                      \in I_{X,m}(S).
\end{equation}
If \eqref{ain09} holds, then
\begin{equation}\label{centb09}
       \det b_v(h)-
                   \Theta_v(h)\prod_{i=1}^N\delta_{v,i}(h)
                                      \in V_m ,
\end{equation}
where the indices in \eqref{centb09} are those
of the local block only. Indeed the first term of
\eqref{centm09} maps to $\det x(\iota_v h)$ by
the characteristic polynomial convention and
conjugacy. This is the determinant of the local
array in its weighted realization by the intertwining matrix
relation. On the partially triangular presentation
it is the determinant of the actual active matrix
times the product of singleton characters. In
lower orientation the same equality holds by
the polynomial determinant identity for the two
realizations in \S\ref{breg09}. Cancelling the
singleton units and applying Lemma~\ref{localcon09}
proves \eqref{centb09}.

\begin{prop}\label{detlad09}
Use Theorem~\ref{aladder09} with the exponents
and two local sign conventions of \S\ref{centlate09}.
Assume for an index of length $N$ at a level of
\eqref{aall09} that each $I_{X,m}(S)$ is the
intersection of kernels of maps into local Artin
rings with $p$ invertible, $W^m=0$ and the prescribed
inertia weights, admitting the matrix coefficients
\eqref{coeff9} for the signed operators of the
critical complex there. Here the complex and the
coefficient maps use the local fields, embeddings
and roots of \S\ref{centlate09}, extended to
$\mathcal O$. Then \eqref{centb09} holds at all
orders and all $h$ with
\[
          \Theta_v(h)=\exp(s_v W\log\chi_v(h)),
\]
using the local identification of \eqref{thetalt09}.
In the positive convention this gives
\eqref{localjetdet9}.
\end{prop}
\begin{proof}
For $h$ lifting $\operatorname{rec}_F a$ use the
index $\nu$ constructed for $a,h$ in the proof
of \eqref{centraloff09}. It may be chosen off
the entire level $S$ by that construction. The
homotopies \eqref{centrw09} and \eqref{centraloff09}
hold after the indicated coefficient extensions,
with $p$ inverted where required. Thus the operator
$(-1)^N\mathcal T_{\nu,N}$ acts on cohomology as
$\Delta_v(a)\theta_W(a)^{s_v}$. Applying the
functional to the single operator on a normalized
cycle gives \eqref{centm09} by intersection of
kernels. This proves \eqref{centb09} for these
elements. Alternatively, if a comparison at the
chosen index gives equality only of a fixed
positive integral power of the two units, that
suffices for an Artin point whose residue has
kernel $J_X(S)$. Indeed the two residues are
equal by the ordinary computation and $W=0$.
In the factorization of $x^d-y^d$ by $x-y$ the
other factor reduces to $d\bar y^{d-1}\ne0$
since all nonzero integers are units in these
$\Z_p$-algebras with $p$ inverted.

The determinant, all characters and the exponential
factor with values in the units of the complete Noetherian
local quotient $B/V_m$ are continuous and factor
through local abelianization. For the exponential
this uses $\log\chi_v$ taking values in the
integral ideal $p\mathcal O$ as in
\S\ref{centlate09}, and $W^m=0$. The values
coming from $F^\times$ are dense by local
reciprocity \cite[Theorem~2.1(1), p.~6]{Oh9}.
This proves the identity on the entire local
group by separation of the quotient. At the
negative place inverse transpose inverts the
determinant and the listed characters, so the
sign in the exponential becomes positive as
claimed.
\end{proof}

For the determinant alone it suffices to have
these comparisons at unbounded orders, even if the
level varies with the order, provided the
containment used in \eqref{centm09} and the
corresponding Galois inclusion hold at that
level and order. Indeed the determinant equations
are then in $V_m$ at unbounded $m$ and the ideals
decrease. The argument has imposed no condition
of existence of the primitive vectors in
\S\ref{formco9}.

\section{From the local weight equations to the period family}\label{pcl11}

We return to the support problem in
\S\ref{support09}. The comparison
in Theorem~\ref{compare09} was at an
individual ordinary point, with
division there in every order.
Theorem~\ref{aladder09} supplies
division at just one prime. We now
give the passage between these
statements when the prime is the
generic point for copied ordinary
tuples. We shall need a period
calculation in one variable at each
step. Neither division nor a condition on
periods will be imposed at the final
arithmetic point itself.

\subsection{The prime of copied ordinary tuples}

Take the local fields, orientations,
representatives and copies of
\S\ref{single09}. In particular the
identifications of local groups and
of the weight and character conventions
are fixed. They preserve inertia
and the cyclotomic character. The
inertial exponents in the original
intertwining matrices are $H_i$ on a positive copy
and $-H_i$ on a negative copy, so
all oriented marks have exponents
$H_i$. We carry the same selected
upper evaluations to every oriented
copy of a representative. Write $v$ for the copied
ordinary point there and $D$ for its
finite coefficient field as in
\S\ref{formco9}. Use $B$ for the
block algebra of \S\ref{bl09}, over
a complete discrete valuation ring
$\mathcal O$ containing $\mathcal O_D$
with compatible valuation. Write
$L=\operatorname{Frac}\mathcal O$.
For now $L$ need not be finite over $D$.
All presentations over $\mathcal O$
use the same generator variables and
relations as over $\mathcal O_D$.
These apply to our local groups since
the residual representations are the
identity. For a negative copy use
\[
                  U(g)=b_v(g^{-1})^t,\qquad
                  \delta_i(g)=\delta_{v,i}(g^{-1})
\]
after the local identification, and
use the original data for a positive
copy. Thus the matrices at $v$ are
all upper triangular in these coordinates.

Let $\mathfrak c$ impose equality
of all the oriented characters and
matrices within each set of copies,
and $Q^\parallel$ impose in addition
the ordinary equations and zero strict
entries. Set
\begin{equation}\label{pclprime11}
   \mathfrak l=\ker\!\left(B\longrightarrow
        (B/(I_{\rm ord}+\mathfrak c))_{Q^\parallel}\right).
\end{equation}
Here the ordered set of copies of a
representative is nonempty and includes
one chosen copy. The quotient by the
copying equations is the
block presentation for the chosen
copies, by substituting their matrices
and characters everywhere. Taking
inverse transpose is an involution,
so this substitution works in either
orientation, including on all relations
of the pro-$p$ groups. In particular
$Q^\parallel$ is prime, and
Proposition~\ref{ordblock09} on the
representatives proves that
$\mathfrak l$ is prime. It also
shows that at every copied ordinary
point in characteristic zero the
kernel of the corresponding localized
ordinary presentation with copying
is the same $\mathfrak l$.
It contains $\mathfrak b$ by the
ordinary comparison before copying.
Indeed this follows already on
localizing at $Q^\parallel$ before
imposing $\mathfrak c$. By
Lemma~\ref{trispan09} applied to the
representatives the required span is
full triangular at every copy over
$\operatorname{Frac}(B/\mathfrak l)$.
The negative sign changes the span by
transpose, since inversion permutes
the elements of a group. Thus
\eqref{pclprime11} is a prime of the
kind required in \S\ref{corb09}.

Use the same inertia element $s$ at
the copies of each representative,
in the sense of the local group
identifications. Take its cyclotomic
value of infinite order. On negative
copies the vanishing of the forbidden
entries for $b_v(s)$ is precisely
upper triangularity of $U(s)$. This
is true over any coefficient ring
here since an invertible triangular
matrix has triangular inverse.

\subsection{Analytic coordinates on the copied component}

Use the normalized family $F$ of
\S\ref{single09} on the representatives,
with $U(s)$ upper triangular. Its
coefficients are over $\mathcal O_D$.
Write $X$ for the list of increments
of marks and chosen upper evaluations
on the representatives. By
Theorem~\ref{chart9} and
Corollary~\ref{normal9} its completion
at $v$ in characteristic zero is
$D[[X,W]]$. The representation and
mark entries on this family give by
copying a map
\begin{equation}\label{pclmap11}
                  \alpha:B\longrightarrow L[[X,W]] .
\end{equation}
In forming this map we use the actual
entries of the representation in
the divided chart, hence restore
the factors used to divide the
original variables. The residual
entries satisfy the congruences in
\S\ref{lcont9}.

\begin{lem}\label{pclchart11}
The coefficients of \eqref{pclmap11}
are convergent series on a common
small closed polydisc in $(X,W)$,
and
\[
                    \ker(\alpha\bmod W)=\mathfrak l .
\]
In the ordinary polydisc $W=0$,
the $D$-valued points at which a
prescribed countable collection of
elements of $B\setminus\mathfrak l$
all have nonzero values are dense
in the $p$-adic topology.
\end{lem}
\begin{proof}
Adjoin the coordinates $X,W$ as
variables with their defining
equations, using the differences
from their values at $v$. They are
a system of parameters of the
power series completion just
described. The implicit solution
in the proof of Lemma~\ref{smoothball09}
therefore expresses all original
presentation coordinates of $F$ by
convergent series on a sufficiently
small closed polydisc in $X,W$.
This argument only uses the specified
completion. After shrinking the disc,
the images of the generator variables
of $B$ have Gauss norm strictly less
than one. This follows from their
values at $v$ and finiteness of the
list. Thus every series with coefficients
in $\mathcal O$ in those variables
converges there by the geometric
bound in total degree, proving the
first assertion and the existence
of the map. The relations hold by
the representation identities, or
by first using the map with coefficients
in $\mathcal O_D$ and then extending
the coefficient field.
At an ordinary $D$-valued point $x$
in this disc, the completion of the ordinary
presentation on the representatives,
in characteristic zero over $L$, is
\[
                        L[[X-X(x)]] .
\]
To see this first work over $D$.
Over an Artin local $D$-algebra with
residue $D$, the completion parametrizes
the continuous triangular lifts with
the indicated diagonal characters.
The justification by translation and
the pro-$p$ image argument is exactly
that of Lemma~\ref{ordfactor09}. Using
divided variables gives the same lifts,
since the dividing factors are
invertible in $D$ and the chosen
residues in the divided presentation
are fixed. Shrink the disc once for
Lemma~\ref{open09}. The weight-zero
calculation of Proposition~\ref{slice9}
and Theorem~\ref{chart9} now gives
the asserted coordinates, using the
same evaluations at every $x$.

For extension to $L$, translate
the finitely many presentation
variables by their values at $x$.
Modulo the $j$th power of their
translated ideal the power series
presentation, after inverting $p$,
is the polynomial presentation of
degrees less than $j$ with the
translated relations truncated there.
Indeed translation by elements of
the maximal ideal is an automorphism
of the ambient formal power series
ring, with the opposite translation
as inverse. It carries the ideal of
relations to the translated ideal. The truncated quotient
is local, so localization at the
point makes no further change. The
quotient over $L$ is the scalar
extension of the one over $D$ since
the relations are the same. Taking
limits proves the displayed formula.
The same calculation with independent
copies gives separate coordinates
for every copy.

At $v$ the map modulo $W$ induces the
identity on these coordinates on the
representatives. It is therefore an
isomorphism from the completion of the
localized copied ordinary quotient.
Its kernel on $B$ is $\mathfrak l$ by
the computation after \eqref{pclprime11}
and Krull intersection. A nonzero
convergent series over $L$ on the
ordinary disc cannot vanish on an
open ball of $D$-valued points. Indeed
the first nonzero coefficient argument
after translation in the proof of
Lemma~\ref{smoothball09} uses only a
sequence of nonzero elements of $D$
tending to zero and applies one
variable at a time. Thus the same
nested ball argument in any smaller
open ball proves the density statement.
\end{proof}

For $m\ge1$ and an ordinary
$D$-valued point $x$ in this disc
write
\[
           a_{x,m}:B\longrightarrow L[t]/(t^m)
\]
for the expansion of $\alpha$ with
$X=X(x)$ and $W=t$. Its oriented
matrices have the primitive period
vectors of \S\ref{unique9}. Indeed this
is a jet of the normalized family at
$x$, using the convergent solution
above, hence is obtained from the
period family over $D$ by extension
of coefficients. Namely, the convergent
solution, translated to $(X(x),0)$,
induces a homomorphism of the completed
local rings there. It sends every
presentation variable minus its value
at $x$ to a series without constant
term, and the relations remain zero.
Consequently Theorem~\ref{chart9}
applies at $x$ itself. No continuation
of a chosen vector is required. Taking
each $W$-coefficient commutes with
specializing $X$ by convergence in the
Gauss norm on the smaller closed discs.
All its marks and chosen upper evaluations
are constant in $t$.
\subsection{Lifting a single weight direction}

Assume $V_m$ satisfies \eqref{ijets09}
on $B$ with $V_1=\mathfrak b$, and
\eqref{bdiv09} at $\mathfrak l$ of
\eqref{pclprime11}, for all $m$.
For example these are conclusions
of Theorem~\ref{aladder09} if its
hypotheses hold for this prime.

\begin{lem}\label{pcllift11}
For each $m$ there is $d_m\notin\mathfrak l$
such that at every ordinary $D$-valued
point $x$ of the preceding disc with $d_m(x)\ne0$
the completion in characteristic zero
of $B/V_m$ is
\begin{equation}\label{pclring11}
                      L[[X']][W]/W^m ,
\end{equation}
using the increments $X'$ of the marks
and chosen upper evaluations in all
copies independently, measured from $x$.
Consequently there is exactly one
homomorphism over $\mathcal O$
\[
             y_{x,m}:B\longrightarrow L[t]/(t^m)
\]
killing $V_m$ with residue $x$, $W=t$
and constant marks and selected upper
evaluations. We may require $d_m(x)\ne0$
to imply $d_j(x)\ne0$ for all $j\le m$.
In this case $y_{x,m}$ reduces to
$y_{x,j}$ modulo $t^j$.
\end{lem}
\begin{proof}
Use \eqref{bdiv09} and clear finitely
many denominators on generators of
$\mathfrak b$ for all $j\le m$,
using their product for $d_m$.
At the localization at $x$ we then
have $\mathfrak b=(W)+V_m$, and
$V_j\subseteq\mathfrak b$. For
$0\le i<m$ multiplication by $W^i$
therefore induces a surjection
\[
    B_{(x)}/\mathfrak b B_{(x)}
          \longrightarrow W^i(B/V_m)_{(x)}
                        /W^{i+1}(B/V_m)_{(x)} .
\]
If $W^i r$ is zero on the right, then
$W^{m-1}r\in V_m B_{(x)}$. Iterating
the colon identity gives $r\in
\mathfrak b B_{(x)}$. This proves
injectivity. Here and throughout, the
localizations are taken at the point
ideal, so every nonzero scalar from
$\mathcal O$ is invertible.

The filtration and these isomorphisms
are preserved by completion by
\cite[Lemma~10.97.1]{StCmp09}.
Proposition~\ref{ordblock09} identifies
the ordinary quotient at $x$. Its
completion is $L[[X']]$ by the proof
of Lemma~\ref{pclchart11} for independent
copies. The coordinate map from
\eqref{pclring11} to the completion
is thus an isomorphism on every
successive quotient and hence on
the rings. Setting $X'=0$, $W=t$
proves existence of $y_{x,m}$.
Any map with the indicated residue
factors through the completion since
the point ideal maps into $(t)$.
This proves uniqueness. For compatibility
we check that $y_{x,m}\bmod t^j$ kills $V_j$,
which follows from $V_j\subseteq (W^j)+V_m$ locally.
Modulo $V_m$, the image of $V_j$
is annihilated by $W^{m-j}$ by the
colon identities. By the successive
quotient calculation this annihilator
is $(W^j)$. This proves the required
factorization.
\end{proof}
\subsection{A period condition on pairs of tuples}

Suppose in addition that $V_m$ contains
the determinant equations
\eqref{localjetdet9} in the oriented
coordinates, and the forbidden entries
at $s$ in every copy. In
Theorem~\ref{aladder09} the latter
are the entries $L_j$, and the
determinant follows under the
hypotheses of Proposition~\ref{detlad09}.

We state the remaining period condition
explicitly. Denote by $\mathcal P_j$
the condition
\begin{equation}\label{pclpar11}
       W^{j-1}\notin
             (V_j+\mathfrak c)B_{\mathfrak l}.
\end{equation}
For $m\ge2$ assume the following
implication whenever $\mathcal P_{m-1}$
holds. There is a dense set of
$D$-valued points in the ordinary
polydisc of Lemma~\ref{pclchart11}
such that for every one of these
points $x$ with $d_m(x)\ne0$ the
following condition holds.
\begin{itemize}
\item Let $y=y_{x,m}$ and choose one
copy $u$. Let $y_0$ be a copied tuple
with the same residue, constant marks
and $W=t$. Suppose $y_0=y$ modulo
$t^{m-1}$ and their matrices at $u$
agree over $L[t]/(t^m)$. Then the
oriented matrix of $y_0$ at $u$ has
the primitive period vectors for every
$i<l$ with the stated characters.
\end{itemize}
Here $l=N-1$, and copied tuples are
maps on $B$ annihilating $\mathfrak c$.
In this condition one can restrict to
$y_0$ obtained by choosing one copy
for each representative, including $u$
for its representative, and repeating
its matrix. No membership in $V_m$
is required of $y_0$. The vectors may
be found after extending $L$ to any
characteristic zero field, using
the algebraic tensor convention of
\S\ref{unique9}. The density is in
the $p$-adic topology. In particular
it is enough for the condition to hold off
the vanishing of a countable list of
elements of $B\setminus\mathfrak l$,
with the list allowed to depend on $m$.

\begin{thm}\label{pcltrans11}
Under the stated assumptions, for all
$m\ge1$,
\begin{equation}\label{pclcon11}
              \alpha(V_m)\subseteq (W^m)L[[X,W]],
                    \qquad \mathcal P_m\ \text{holds}.
\end{equation}
Consequently every copied tuple of
the period family at $v$ in the intertwining matrices
of Corollary~\ref{normal9} with $W^m=0$
satisfies the equations of $V_m$ after
extension of scalars to $L$. More
generally this is true of normalized
copied Artin tuples at $v$ with the
determinant and primitive vectors of
Theorem~\ref{chart9} over any field
extension of $L$.
\end{thm}
\begin{proof}
The assertion about $\alpha$ for $m=1$
follows from $\mathfrak b\subseteq
\mathfrak l$ and Lemma~\ref{pclchart11}.
At any order the assertion about
$\alpha$ implies $\mathcal P_m$.
Indeed if $d W^{m-1}\in V_m+\mathfrak c$
with $d\notin\mathfrak l$, application
of $\alpha$ gives
$\alpha(d)W^{m-1}\in(W^m)$ since
$\alpha$ kills the copying equations.
This contradicts
$\ker(\alpha\bmod W)=\mathfrak l$.

Suppose the result holds at $m-1$.
Take the dense set for the period condition at $m$
and intersect it with $d_m(x)\ne0$.
This still gives a dense set, since
the latter condition is open and
dense by Lemma~\ref{pclchart11}.
By induction $a_{x,m-1}$ kills
$V_{m-1}$. Indeed the zero coefficients
in the formal expansion at $v$ are
zero as convergent series on the disc.
Uniqueness in Lemma~\ref{pcllift11}
gives
\[
          y_{x,m}\bmod t^{m-1}
                        =y_{x,m-1}=a_{x,m-1}.
\]
Thus all copies agree to that order
in oriented coordinates. For each
$u$ form the auxiliary tuple by repeating
the chosen copies as above. It gives
a map on $B$ by the copying
substitution. The congruence holds
on every element of $B$, since the
reduction is already a copied map.
The period condition therefore supplies
the primitive vectors at $u$ for
$y_{x,m}$ itself.

We justify the coefficient convention
when applying Theorem~\ref{chart9}.
A lift with values in $L[t]/(t^m)$
obtained from the completion at
$x$ has matrix entries continuous
in a finite-dimensional $D$-subspace.
Indeed use finitely many topological
generators of the local pro-$p$ group.
The lifts of the generators and their
inverses differ from their residual
matrices over $D$ by entries in $(t)$.
An entry of any word belongs to the
$D$-span of the finitely many products
of fewer than $m$ such increments,
including the empty product. The
specialized representations are continuous
in the valuation topology on the finite
$L$-algebra, by translation and truncation
as in Lemma~\ref{ordfactor09}. More
explicitly every monomial of degree
$h$ in presentation variables uses
at most $m-1$ nilpotent increments
and at least $h-m+1$ residual factors
of norm bounded by a fixed constant
less than one. Thus the images of
the powers of the presentation maximal
ideal tend uniformly to zero. The
finite-dimensional $D$-subspace is
closed and carries its usual topology.
Indeed on a basis the norm of the
linear combination has a positive
minimum on the compact unit sphere
over $D$.

This proves the assertion
for every group element by density.
It remains valid under any further
scalar extension, with the topology
on that same finite-dimensional
$D$-space.
At each copy, compare $y_{x,m}$ with
$a_{x,m}$. Their determinants agree,
their marks and chosen upper entries
are the same, and both are upper
triangular at $s$. Both have primitive
vectors over a common coefficient field.
Theorem~\ref{chart9}, applied one
copy at a time at the ordinary
point $x$, gives equality of their
oriented matrices. One may also
apply Corollary~\ref{socle9} with
$\theta=t^{m-1}$ to get equality on
and below the diagonal. The remaining
difference divided by $\theta$ is a
strictly upper triangular cocycle in
the space of Lemma~\ref{upbd9} after
scalar extension, with all chosen
evaluations zero. Indeed expansion
on a basis of the finite-dimensional
space just found gives finitely many
ordinary $D$-valued cocycles. Thus the
remaining difference vanishes too.
Equality descends by injectivity of
the coefficient field extension.
The generator variables now agree,
so $a_{x,m}=y_{x,m}$ on all of $B$
by translation and truncation.

For $r\in V_m$ the coefficient of
each $W^j$ with $j<m$ in $\alpha(r)$
is a convergent function of $X$
vanishing on this dense set. It
vanishes on the entire ordinary
polydisc by continuity and has zero
power series by the identity argument
of Lemma~\ref{pclchart11}. This
proves the inclusion at order $m$
and completes the induction. The
last assertions follow by substituting
nilpotent increments in these formal
identities, using Theorem~\ref{chart9}
and Corollary~\ref{normal9}.
\end{proof}

In particular $\mathcal P_m$ gives
$W^j\notin(V_m+\mathfrak c)B_{\mathfrak l}$ for
\emph{every} $j<m$, by multiplication
by $W^{m-1-j}$. It is the first part of
\eqref{pclcon11} that allows us to
use the family through the chosen
$v$ even when the elements $d_m$
vanish there. The period condition is
a separate arithmetic assertion,
involving a lift annihilating $V_m$ and
a copied lift that may initially be
known to satisfy only $V_{m-1}$.
Knowing the ordinary points of the
family does not give this condition.

\section{From a Weil eigenvector to an algebraic period vector}\label{pwc11}

The period condition in \S\ref{pcl11} asks for
vectors in an algebraic tensor product
with $B_e=B_{\rm cris}^{\varphi=1}$.
We give a sufficient condition in
terms of analytic functions on annuli.
It will suffice to know an eigenvector
after completion in the annulus norms.
The coefficient field may be much larger
than a finite extension of $\Q_p$.

\subsection{The annulus norms and the degree convention}

Let $K$ be a finite extension of
$\Q_p$ in $\overline{\Q}_p$, with
maximal unramified subfield $F$ and
$f=[F:\Q_p]$. Put
\[
 M=W(\overline{\mathbf F}_p)[1/p],
 \qquad R=\mathcal O_{\mathbf C_p^\flat},
 \qquad A_{\inf}=W(R) .
\]
Here $\mathbf C_p^\flat$ is the tilt,
with the absolute value for which
$|p^\flat|=p^{-1}$. Use the natural
copy of $M$ in $A_{\inf}[1/p]$
and also its copy in $\mathbf C_p$.
The residue map $\theta$ identifies
them. See \cite[\S4.2, p.~48,
Lemma~4.3.3, p.~53 and
Proposition~4.4.2, pp.~57--58]{BCperiods}
for the Witt expansion, the tilt
valuation and this compatibility.

An element $w$ of the Weil group of
$K$ has underlying $g\in G_K$ acting
on the residue field by the inverse
of the $d$th power of absolute Frobenius,
where $d=\deg w\in f\Z$. Write
\[
       w z=g\varphi^d z,\qquad
       \nu(w)=\epsilon(g)p^d .
\]
The first formula initially refers to
Witt vectors of the tilt field. It fixes
$M$ pointwise. If $u\in K^\times$
corresponds to $w$ in the abelianization
under geometric reciprocity, then
$\nu(w)=N_{K/\Q_p}u$. In fact
$v_p(Nu)=f v_K(u)=d$. Functoriality
under the norm reduces the unit part
to the cyclotomic character on $\Q_p$.
For the multiplicative formal group,
geometric reciprocity sends $p$ to an
element fixing the cyclotomic tower
and a unit $a$ to the action with
exponent $a$. These assertions use
\cite[Theorem~2.1(2)--(3), p.~6 and
Theorem~10.15, pp.~60--61]{Oh9} with
the Artin maps inverted. In particular
the eigencharacter is the product of
the embeddings of $u$ with exponent
one at each embedding.

In $W(\mathbf C_p^\flat)[1/p]$
let $\mathcal B_0$ consist of the sums
\[
         z=\sum_{j\ge j_0}p^j[z_j],
          \qquad \sup_j |z_j|<\infty .
\]
For $r>0$ put
\[
            |z|_r=\sup_j p^{-j}|z_j|^r .
\]
This is an ultrametric submultiplicative
norm. To check the addition bound,
truncate two sums through an index
$h$. If $b$ is a digit of largest
absolute value occurring in these
truncations and $b\ne0$, divide by
$[b]$ and remove the common lower
power of $p$. Both truncated vectors
are now integral Witt vectors of $R$.
Their sum and difference have the same
property. This bounds the digits
through $h$ before scaling by $|b|$.
If both truncations are zero their
sum is zero through $h$. In the
weighted bound at $h$, every digit
of index $j\le h$ contributes at most
$p^{-j}|z_j|^r$. For multiplication
apply this argument to the finite
sum of products with indices adding
to at most $h$, using multiplicativity
of Teichm\"uller lifts. This also
proves closure of $\mathcal B_0$ under
the ring operations. Multiplication
by $a\in M$ scales the norms by
$|a|$, by applying the two inequalities
for $a$ and $a^{-1}$ if $a\ne0$.

Let $\mathcal B$ be the completion for
all these norms. On $[a,b]\subset
\mathbf R_{>0}$ the maximum of the
two endpoint norms suffices, since
for $0<\lambda<1$
\begin{equation}\label{pwclog11}
  |z|_{(1-\lambda)a+\lambda b}
      \le |z|_a^{1-\lambda}|z|_b^\lambda .
\end{equation}
This follows digit by digit and passes
to the completion. We have
$|wz|_r=|z|_{p^d r}$, so $w$ acts
continuously on $\mathcal B$.

Let $C$ be a complete nonarchimedean
field containing $\overline{\Q}_p$
isometrically, hence containing $M$.
Use trivial Weil action on $C$. Define
$\mathcal B_C$ by completing
$C\otimes_M\mathcal B_0$ for the
seminorms
\[
    \inf_{x=\sum_i c_i\otimes z_i}
          \max_i |c_i|\max(|z_i|_a,|z_i|_b)
                    \qquad(0<a\le b).
\]
Completions here are separated. In a
logarithmic parameter $s$ the radius
is $p^s$, so the interval $[s_0,s_1]$
uses $a=p^{s_0}$ and $b=p^{s_1}$.
We use all intervals simultaneously.
We record two details about
this convention.

First one gets the same completion if
one uses the ring generated by $C$ and
the bounded-digit Witt vectors before
inverting $p$, identifies their common
finite unramified integers, and bounds
$x$ by
\[
   \inf_{x=\sum_i c_i[y_i]u_i}\ \max_i |c_i|\max(|y_i|^a,|y_i|^b)
        \qquad(u_i\in A_{\inf}).
\]
Indeed $p$
is already invertible on the coefficient
side. The common integers in question
are generated over $\Z_p$ by the
Teichm\"uller lifts of elements of
finite residue fields. In each finite
unramified ring, lifts of a residue
basis span the ring over $\Z_p$ by
successive approximation. An element of
$A_{\inf}$ fixed by a positive power
of $\varphi$ belongs to such a ring by
its digit expansion and is determined
there by $\theta$.

The common integers
are dense in $\mathcal O_M$ since any
finite list of digits lies in a finite
field. Thus the identification extends
to $M$ on passage to the separated
completion. The monomial bounds hold
in the displayed seminorms. Conversely
write $z\in\mathcal B_0$ as a finite
initial sum of digits and a tail.
Each initial term satisfies its digit
bound. The tail from $j=h$ is
$p^h[y]u$, where $|y|$ is any fixed
nonzero bound in the value group for
the absolute values of the digits.
Its monomial bound tends to zero.
The resulting bound for $c\otimes z$
is therefore at most the one displayed.
Applying this to all finite expressions
gives inverse continuous maps of the
two completions.

Second, bounded $M$-linear functionals
$C\to M$ applied to the first factor
give maps $\mathcal B_C\to\mathcal B$
which together separate points. Every finite-dimensional
$M$-subspace of $C$ has an orthogonal
basis. In building one, the span of
the basis obtained so far is a finite
product with weighted maximum norm.
Every nested family of its closed balls
has a common point, coordinate by
coordinate, since $M$ is complete
and discretely valued. It follows
that the distance to this span is
attained, by intersecting the balls
of approximate minimizers. Subtracting
a closest point gives an orthogonal
new vector. A bounded functional
on a subspace with bound $c>0$ extends
with the same bound.

To adjoin $x$
to its domain choose its value in
the intersection of the balls of
centers $\lambda(y)$ and radii
$c|x-y|$ for $y$ in the domain.
These are nested by the bound on
$\lambda$ and the ultrametric inequality.
The choice gives the bound on the
enlarged domain by scaling. A maximal
extension is then everywhere defined.
In particular the coordinate forms on
an orthogonal basis extend with bounds
the reciprocals of the basis norms.
They give a projection of norm at most
one onto the span. Applying such
projections for subspaces ordered by
inclusion converges pointwise to the
identity on $\mathcal B_C$, by density
of the finite tensors and the uniform
bound. This proves separation. It
also proves that $C\otimes_M\mathcal B$
embeds in the completion, by applying
coordinate forms to any finite sum with
independent first factors.

\subsection{Growth at one end and a crystalline inclusion}

In Lemma~\ref{pwcplus11} we use growth along a single sequence of radii to obtain the crystalline inclusion.
Let $\mathcal B^+$ be the closure of
$A_{\inf}[1/p]$ in $\mathcal B$.

\begin{lem}\label{pwcplus11}
If $x\in\mathcal B$ satisfies
$|x|_{p^{nf}}\le c(p^{nf})^k$ for
$n\ge0$, $c>0$, $k\ge0$, then
$x\in\mathcal B^+$. There is a natural
injection
\[
             \mathcal B^+\longrightarrow
                       B_{\rm cris}^+
\]
commuting with $G_K$ and positive
powers of $\varphi$.
\end{lem}
\begin{proof}
Fix $N>0$ and $z\in\mathcal B_0$
with $|x-z|_1<p^{-N}$. For
$r=p^{nf}$ approximate $x$ by
$z'\in\mathcal B_0$ to the same
precision at $1$ and with error at
most one at $r$. Then through index
$N$ every digit of $z'$ has absolute
value at most
\[
               \big(p^N\max(1,c r^k)\big)^{1/r}.
\]
The digits of $z-z'$ through $N$
have absolute value less than one.
The addition bound on digits thus
gives the displayed bound for $z$
through $N$. Letting $n$ tend to
infinity makes these digits integral.

For any fixed interval $[a,b]$ we
may choose the first approximation
also at $a,b,2b$ with errors at most
$p^{-N}$. Discard the terms of $z$
of indices $j>N$. Their maximum norm
at the endpoints is bounded by
\[
         \max\big(p^{-N},
              p^{-N/2}|z|_{2b}^{1/2}\big),
\]
using the first bound for digits of
absolute value at most one and the
second for the others. This tends
to zero since $|z|_{2b}$ stays bounded.
The truncation lies in $A_{\inf}[1/p]$.
Intervals contain arbitrary finite
lists of radii, proving the first claim.

Use $\xi=[p^\flat]-p$ and the
$p$-adic completion of the ring
generated over $A_{\inf}$ by
$\xi^i/i!$ for $A_{\rm cris}$
\cite[Proposition~4.4.3, pp.~58--59,
(9.1.1) and Proposition~9.1.1,
pp.~128--129]{BCperiods}.
For $z\in R$ of valuation $v$,
$[z]$ is divisible by
$(p+\xi)^{\lfloor v\rfloor}$ in
$A_{\inf}$ if $z\ne0$. The latter
power lies in $p^{\lfloor v/p\rfloor}
A_{\rm cris}$ since the term of
index $i$ has divisibility at least
$\lfloor v\rfloor-i+\lfloor i/p\rfloor$.
Thus the inclusion of $A_{\inf}[1/p]$
in $B_{\rm cris}^+$ is bounded by $p$
times the norm at $1/p$ for the
$p$-adic lattice $A_{\rm cris}$.
It extends to $\mathcal B^+$ and
commutes with the indicated actions
by continuity, using
\cite[Lemma~9.1.7 and the
calculation following it,
pp.~132--133]{BCperiods} for Frobenius.

Conversely for every $r\ge1/(p-1)$
the map of $A_{\inf}$ to the completion
at $r$ extends across the divided
powers and their $p$-adic completion.
Indeed $|\xi|_r\le p^{-1/(p-1)}$,
so that $|\xi^i/i!|_r\le1$. This
gives a continuous map also after
inverting $p$. The composite on
$\mathcal B^+$ is restriction to
radius $r$ by density. Hence an
element in the kernel has zero
norm at every such $r$. For any
smaller positive radius apply
\eqref{pwclog11} between half that
radius and a sufficiently large
radius. All norms are zero, as
required.
\end{proof}

\subsection{The finite representation calculation}

Take a finite-dimensional continuous
$\Q_p$-representation $(V,\rho)$ of
$G_K$. Denote the cyclotomic period
by $t_{\rm cyc}$ to distinguish it
from a jet variable. It satisfies
$g t_{\rm cyc}=\epsilon(g)t_{\rm cyc}$
and $\varphi t_{\rm cyc}=p t_{\rm cyc}$
by the logarithm formula
\cite[(9.1.3), p.~130 and the
calculation on p.~133]{BCperiods}.
For $k\ge0$ integral, consider
\begin{equation}\label{pwceig11}
 X\in V\otimes_{\Q_p}\mathcal B_C,\qquad
     \rho(g)\, w X=\nu(w)^k X
                     \quad(w\in W_K).
\end{equation}
Here $w$ acts on the period factor.

\begin{prop}\label{pwcfin11}
Every $X$ in \eqref{pwceig11} lies in
$V\otimes_{\Q_p}(C\otimes_M\mathcal B^+)$.
In $V\otimes_{\Q_p}(C\otimes_M B_{\rm cris})$
its image divided by $t_{\rm cyc}^k$
belongs, uniquely, to
\begin{equation}\label{pwcalg11}
              C\otimes_{\Q_p}
                       (V\otimes_{\Q_p}B_e)^{G_K}.
\end{equation}
The assignment is injective.
\end{prop}
\begin{proof}
First solve the equation in
$V\otimes_{\Q_p}\mathcal B$ with
its natural $M$-vector-space structure. Use
the maximum norm in fixed coordinates
of $V$. For a lift of geometric
Frobenius of degree $f$, apply
\eqref{pwceig11} to its $n$th power.
Compactness of $\rho(G_K)$ gives
\[
         |X|_{p^{nf}}\le c p^{-knf}|X|_1
\]
with $c$ independent of $n$. Apply
Lemma~\ref{pwcplus11} componentwise.
In the crystalline ring set
$Y=X/t_{\rm cyc}^k$. Inertia invariance
puts $Y$ in
\[
 (V\otimes_{\Q_p} B_{\rm cris})^{I_K}
       =M\otimes_F D_{{\rm cris},K}(V).
\]
This is \cite[Proposition~9.3.1,
p.~146]{BCperiods}, with
$K'=\widehat{K^{\rm nr}}$ and
$K'_0=M$. The representation here
need only be continuous and finite
dimensional.

The chosen $g$ cancels $\varphi^f$
on the factor $M$. On the second
factor the diagonal Galois action
is trivial. The equation for $Y$
therefore says that it belongs to
\[
       M\otimes_F D_{{\rm cris},K}(V)^{\varphi^f=1}.
\]
Indeed $\varphi^f$ is $F$-linear
and taking its fixed space commutes
with this scalar extension. On the
fixed space $\varphi$ acts semilinearly
with $\varphi^f=1$. Every vector $y$
there is in the $F$-span of vectors
fixed by $\varphi$. For a basis
$a_i$ of $F/\Q_p$ use the vectors
$\sum_{j=0}^{f-1}\varphi^j(a_i y)$
and invert the matrix
$(\varphi^j(a_i))_{i,j}$. Its
determinant is nonzero by separability,
as is seen on a power basis.
The fixed vectors are precisely
$(V\otimes_{\Q_p}B_e)^{G_K}$.

We will use the injectivity of
\begin{equation}\label{pwcinj11}
              C\otimes_{\Q_p} B_e
             \longrightarrow C\otimes_M B_{\rm cris}.
\end{equation}
A shortest nontrivial $M$-relation
among $\Q_p$-independent elements
of $B_e$ could be normalized to have
one coefficient equal to one. Apply
$\varphi$ and subtract the relation.
Minimality forces every coefficient
to be fixed, hence in $\Q_p$ by
the Witt expansion in $M$. This
is impossible. Extending scalars
from $M$ to $C$ proves \eqref{pwcinj11}.

Let $E_k$ be the space of solutions
over $M$ before the crystalline
inclusion. It is finite dimensional
over $M$ by the injection just proved
and the finite dimensionality of
$D_{{\rm cris},K}(V)$
\cite[Proposition~9.1.6 and the
discussion before Lemma~9.1.7,
pp.~131--132]{BCperiods}. Each bounded
$M$-linear functional on $C$ applied to
$X$ gives an element of $E_k$. Indeed
$w$ fixes $M$ and the matrices
$\rho(g)$ have entries in $\Q_p$.
The finite-dimensional projections of
the first subsection thus send $X$
into $C\otimes_M E_k$.

The subspace $C\otimes_M E_k$
is closed in $V\otimes_{\Q_p}\mathcal B_C$.
Choose an interval whose norm separates
$E_k$. Such an interval exists, since
the kernels on $E_k$ for the intervals
$[1/j,j]$ decrease to zero. The
coordinate forms on an orthogonal
basis for that norm extend boundedly
to $V\otimes_{\Q_p}\mathcal B$,
by passing to the normed quotient
at that interval and using the
extension argument above. Tensoring
each such form with $C$ gives a
continuous $C$-valued functional
on the completed space by the
defining seminorms. They give a
continuous left inverse to the
finite-dimensional inclusion and
hence a continuous projection onto
its image. Consequently $X$ itself
lies in $C\otimes_M E_k$. The
calculation over $M$ now proves
the assertion over $C$ by scalar
extension and \eqref{pwcinj11}.
\end{proof}

\subsection{Keeping the Artin coefficients and the reduction}

Let $S$ be a finite-dimensional local
Artin $C$-algebra with augmentation
$q:S\to C$. Let $U:G_K\to\GL_n(S)$
and $\delta:G_K\to S^\times$ be a
representation and a character. Suppose
their entries, including those of the
inverses, take values continuously in
a finite-dimensional $\Q_p$-subalgebra
$H\subset S$ with its usual vector
space topology. This does not require
the coefficients of a period to be
in $H$. Forming the annulus space
directly with coefficients in $S$
gives $S\otimes_C\mathcal B_C$.
Indeed choose a $C$-basis of $S$ and
a vector space norm on $S$ from that
basis, for example the operator norm
of its regular representation with
respect to the maximum norm. Each
coordinate form on $S$ is bounded
and takes the common-integer relations
to such relations by $C$-linearity.
It is therefore bounded on each
interval by the monomial description,
with its same operator bound.
The inverse map combines the coordinates
by the given basis and is bounded
too. They extend to inverse maps by
density and respect the Weil action
and augmentation.

\begin{thm}\label{pwcrow11}
Suppose for some integer $k\ge0$ there
is a column $X\in(S\otimes_C\mathcal B_C)^n$
such that
\begin{equation}\label{pwcrowhyp11}
 \delta(g) U(g)^{-t} w X
       =\nu(w)^k X\quad(w\in W_K),
               \qquad (q\otimes1)X\ne0 .
\end{equation}
Then there is a vector
$Y\in(S\otimes_{\Q_p}B_e)^n$ with
\[
       \delta(g) gY=Y U(g)
            \quad(g\in G_K),\qquad
       (q\otimes1)Y\ne0.
\]
In particular the annulus condition
\eqref{pwcrowhyp11} suffices in the
period condition of Theorem~\ref{pcltrans11}
for each required $\delta_i$ after
extending the coefficient field to $C$.
\end{thm}
\begin{proof}
Write $T(g)=\delta(g)U(g)^{-t}$. Let
$\Lambda$ be a $C$-basis of $S^\vee$
containing $q$. Define the finite
$\Q_p$-space $P=\sum_{\lambda\in\Lambda}
H\lambda$ in $S^\vee$, where
$(a\lambda)(s)=\lambda(as)$. On
$V=\operatorname{Hom}_{\Q_p}(P,\Q_p)^n$
use the action
\[
          (\rho(g)b)_i(\lambda)=
                 \sum_j b_j(T(g)_{ij}\lambda).
\]
It is a representation by matrix
multiplication and commutativity of
$H$. It is continuous since the
multiplication action of $H$ on $P$
is linear on finite-dimensional
$\Q_p$-spaces. Applying $\lambda$
to the first factor of each $X_i$
gives a vector in
$V\otimes_{\Q_p}\mathcal B_C$
satisfying \eqref{pwceig11}.

Proposition~\ref{pwcfin11} gives
functions $Z_i$ on $P$ with values
in $C\otimes_{\Q_p}B_e$. The resulting
vector is invariant for the diagonal
Galois action. These functions respect
every relation $\sum_j c_j\lambda_j=0$
over $C$ among elements of $P$.
In fact the relation holds on the
original $X_i$ in $\mathcal B_C$,
hence holds in $C\otimes_M\mathcal B^+$
by the finite tensor injection of
the first subsection. It persists
under the crystalline inclusion and
division by $t_{\rm cyc}^k$. Now
apply \eqref{pwcinj11}. It follows
that the $Z_i$ extend $C$-linearly
to $S^\vee$, and so define the entries
of a column $Z$ over $S\otimes_{\Q_p}B_e$.
For $\lambda\in\Lambda$ the equation
of invariance says
\[
      Z_i(\lambda)=\sum_j
            g\big(Z_j(T(g)_{ij}\lambda)\big).
\]
This is precisely $T(g)gZ=Z$ after
evaluation on a basis. Transposing
gives the claimed vector. Its reduction
is nonzero since evaluation at $q$
commutes with the injective crystalline
inclusion and division.

Finally the lifts in the proof of
Theorem~\ref{pcltrans11} have residues
in the finite extension $D/\Q_p$ and
their increments lie in a fixed finite
$D$-span in a nilpotent ideal. The
$D$-algebra generated by a basis of
that span is finite dimensional over
$\Q_p$ by nilpotence. This gives $H$
also after embedding the coefficients
into $C$, with the continuity proved
there. The same argument applies
to the marks.
\end{proof}

Thus the period comparison needs
no prior crystallinity of a deformed
representation and uses no assertion
that a general completed tensor with
a period ring is algebraic. It remains
to produce \eqref{pwcrowhyp11} for
the particular pairs of tuples of
\S\ref{pcl11}.

\section{A polarized component with all cuts free}\label{pmx11}

We give a way to retain the extra
coordinates until after the choice
of the arithmetic point. In particular
one can work at a single ordinary
prime for all orders in
\eqref{specg09}. The polarized
presentation used in this section is
auxiliary. We shall use its ordinary
solutions to evaluate equations from
the unrestricted presentation on $K$.

\subsection{Polarity in the extended group}

Return to the fields of \S\ref{fullord9}
after the choices of \S\ref{quiet09}.
Thus $H=G_{\mathsf k}^*$ and
$K=G_{\mathsf E}^*$ are once again
groups, $\mathsf k=k_1$ and
$\mathsf F=F_1$ in the construction
there. Take all levels over $\mathsf F$,
all places above the level in each
field and the allowed collection
used for Theorem~\ref{quietchain09}.
The places over $p$ of $\mathsf k$
split in $\mathsf E$, and the two
places over any $p$-place of
$\mathsf F$ are paired by the chosen
complex conjugation $\sigma$.
The same splitting assertions hold
at the moving places of the level.

Use the extended group of
\S\ref{dreg09} on $n$ indices with
scale one and arbitrary cut parameters
$t_1,\ldots,t_{n-1}$. The formula
\begin{equation}\label{pmxstar11}
       (y,e)^\dagger=(y^t,e),
       \qquad x^\star=(x^\dagger)^{-1}
\end{equation}
defines an anti-involution and a group
automorphism of order dividing two,
respectively. Indeed first invert the
indeterminate cuts. Then
\[
   M_t(y^t)=D_t M_t(y)^t D_t^{-1},
       \qquad (D_t)_{ii}=\prod_{j<i}t_j .
\]
Thus the array product reverses and
every trailing principal minor is
preserved. The coordinates
$a_j=m_j-t_j e_j$ for $1\le j<n$
are preserved as well. They are
multiplicative and together with the
array determine every coordinate after
this inversion. The product identity
is polynomial before inversion, so it
holds in general. The group inverse
exists as in \S\ref{dreg09}. In
particular $\star$ sends each $a_j$
to its inverse. On a square-zero
kernel at the identity it sends
$(Y,E)$ to $(-Y^t,-E)$. One must
invert the full group element even
though $\dagger$ fixes the extras.

Use the presentation \eqref{extpres09}
now on $H$, with the polarization
equation $x(\sigma h\sigma^{-1})
=x(h)^\star$. Prescribe local models
over a complete Noetherian local ring
$L$ with finite residue field of
characteristic $p$, taking one model
in the extended group at a representative
of each pair above $p$, and the paired
model by \eqref{pmxstar11}. Require
reduction to the identity. The cuts
are given by $L$. Use intertwining matrices and one
moving marking per pair as in
\eqref{regpres09}. The polynomial
chart concerns just the array part of
inertia. The inertia extras are free
subject to the group equations. No
global $a_j$ is prescribed. These
data give a presentation
\begin{equation}\label{pmxring11}
        U_H=P_H/I_H,\qquad
        P_H=L[[Y_1,\ldots,Y_h]]
\end{equation}
by the same free group argument as
in \eqref{extpres09}. Transport of
models and intertwining matrices uses \eqref{starplain09}
with $\star$ as above. Indeed the same
cocycle identity now holds on the full
extended group. A change of a moving
marking uses the chart calculation
after \eqref{regpres09} on the array
and the actual homomorphism on extras.

\subsection{Relative equations over the main field}

Take a residual solution over a
complete Noetherian local domain $A$
of characteristic $p$ and finite
residue field, with all $t_j=0$,
whose arrays satisfy \eqref{spanreg09}.
Use its entire representation $x$
in $\mathcal D_n(A)^\times$, via
\eqref{normalextra09}. That change
of coordinates commutes with transpose.
We may take for $A$ the closed image
of the initial presentation, as in
\S\ref{sreg09}. The solution from
Theorem~\ref{quietchain09} gives
such data on an initial interval
of length $n$. At further levels
use zero new chart polynomials.

\begin{prop}\label{pmxjac11}
After finitely many additional allowed
places, at that and every larger such
level, the relative Jacobian of
\eqref{pmxring11} is injective on the
conormal space at the residual prime.
In particular some finite set of
equations generates $I_H$ there with
a full row rank minor in the $Y_i$.
\end{prop}
\begin{proof}
We first check the dual conditions for
the full module $N=\mathcal D_n(A)$,
with conjugation through $x$.
At a new index of Frobenius $\phi$
use the fixed submodule
\[
      D_\phi=\sum_{l=0}^{n-1}A x(\phi)^l
                  +\sum_{j=1}^{n-1} A Z_j
\]
of \eqref{testd09}. The second sum
is central. In particular every one
of its coordinates is available
without an inertia chart condition.
The argument of Lemma~\ref{testN09}
through the construction of $U_1$
applies with this finite list of
vectors. Indeed $N$ is finite free
with pro-$p$ action, the new inertia
acts trivially, the conditions are
\eqref{dualtest9}, and the vectors
are continuous in $\phi$ and equivariant
under conjugation. The first conditions
force the dual graph to descend to
the original $\Lambda$ of that proof.
Noetherianity reduces the second
conditions to a finite enlargement. The
same density on $\Delta$ used in
Theorem~\ref{quietchain09} then gives
$Y_h(D_h)=0$ for every $h\in\Delta$
for the universal twisted cocycle.

For $r\in\Delta\cap\ker x$ we have
$D_{rh}=D_h$ and $Y_{rh}=Y_r+Y_h$
on $\Delta$. Thus $Y_r$ vanishes on
all $D_h$. Over $\operatorname{Frac} A$
their images span the array quotient
by \eqref{spanreg09}, and the $Z_j$
span the kernel. For $n=1$ the vector
$1$ already suffices. Taking the
determinant $u\ne0$ of $n^2+n-1$
independent columns gives $uY_r=0$
integrally by the adjugate. Now use
$s$ from the end of the proof of
Lemma~\ref{testN09}, with $x(s)=1$,
$\epsilon(s)=-1$ and $[s,H]\subset
\Delta\cap\ker x$. The twisted action
of $s$ is minus the identity, so
comparison at $sh,hs$ gives
\[
                 2uY_h=uY_s-huY_s
                       \qquad(h\in H).
\]
As in that lemma, composition with
the finite dual functionals followed
by Lemma~\ref{obstr9} before adjoining
$\mu_p$ and compact passage to the
limit proves \eqref{obsol9} with
this $u$ on all of $N$. Further
enlargements retain the same conditions.
Here $H$ is essential: $s$ cannot be
taken in $K$.

Let $\mathfrak p=\ker(P_H\to A)$.
For a $P_H$-linear functional
$h_0:I_H\to A$ form \eqref{push9}
and use first $B_1$. The square-zero
kernel with its adjoint action on
the entries is $N$ by
\eqref{normalextra09}. The characteristic
of $B_1$ is immaterial. All cuts
annihilate this kernel. Lift the
universal homomorphism as a continuous
function and choose local homomorphism
lifts as in Theorem~\ref{psmooth09}.
At $p$ use the prescribed model over
$L$ and a lifted intertwining matrix. At a moving
place lift the full Frobenius and
the polynomial coefficients. Use
the polynomial to define the inertia
array and lift the inertia extras
arbitrarily. Commutation holds in
the extended group by the polynomial
identity preceding \eqref{normalextra09},
so \eqref{localflat9} gives the local
homomorphism. Use paired choices at
the conjugate markings.

The defect $c$ and differences $b_v$
of the proof of Theorem~\ref{psmooth09}
now take values in $N$. Applying
\eqref{obsol9} and passing to $B_u$
corrects the global function by left
multiplication by $1-\iota_u(z)$.
It becomes a homomorphism and its
local changes at old and wild places
are conjugations. At new places the
array of the inertia correction is a
polynomial of degree less than $n$
in the residual Frobenius array minus
one. Add its coefficients by $\iota_u$
to the chart. This gives the required
array, since the residual chart is zero
and residual inertia is one. There
are no additional equations on the
inertia extras.

Apply conjugation by $\sigma$ and
$\star$ to this corrected homomorphism.
The two homomorphisms have the same
reduction over $U_H$. Their intertwining matrices
and base charts also have the same
reduction, by the inverse rule for
the paired charts proved in
Theorem~\ref{psmooth09}. Average the
two homomorphisms, intertwining matrices and chart
coefficients entrywise. The midpoint
solves the equations, since the
differences are square-zero and all
the operations, including \eqref{pmxstar11},
are affine on those differences.
In particular the midpoint is fixed
under the involution, since it
interchanges the two homomorphisms.
This gives an $L$-section into $B_u$.
Subtracting it from the structural
map as in \eqref{jacpolar09} gives
an $L$-derivation extending $u h_0$.
Clearing denominators in every
functional on
$(I_H/\mathfrak p I_H)\otimes_A
\operatorname{Frac} A$ now proves
the injectivity. The generator and
minor assertion follows by Nakayama
as in Theorem~\ref{psmooth09}.
\end{proof}

\subsection{Restriction and the ordinary prime}

Take $n=N$ on the initial indices
of Theorem~\ref{quietchain09}.
At the positive representatives
above $p$ use upper triangular models
of \S\ref{tri09} and independent
extras \eqref{triext09}, with all
cuts free. At the distinguished
representatives impose the inertia
exponents $H_i$ of \S\ref{formco9}.
At the others take unrestricted
diagonal characters trivial on torsion.
Transport the data as above, so the
negative representatives have lower
orientation and the inverse exponents.
At each representative all models
are imposed over the actual local
group. The exponents are legitimate
since these local fields contain
$\mu_p$ and the local torsion is
killed by $\epsilon$ as in
\S\ref{tri09}. All these conditions
are satisfied by the initial residual
solution. In particular its local
models have zero extras, and are
trivial on these indices.

Write $T_H$ for the resulting ring
\eqref{pmxring11}, initially over
$\Z_p$ and then over the common
coefficient ring $\mathcal O$ of
\S\ref{bl09} by the same equations.
Use the residual solution over the
extended residue field as in
\S\ref{tri09}. Take the level large
enough for Proposition~\ref{pmxjac11}
and Theorem~\ref{extsmooth09}, using
the restriction to $K$ for the
latter.

We make three points explicit. First,
the residual solution is the evaluation
of Corollary~\ref{kernall09}, as
modified in Theorem~\ref{quietchain09},
applied to the \emph{scaled} system
restricted to $K$. Here the scaled
system is the system $\rho_n$ obtained
at the end of the proof of
Theorem~\ref{quietchain09} by applying
\eqref{discmult09} with $z=a_nS$, on
the full interval with all extra
coordinates included. Second,
$\Delta\subset K$. The group $G$ of
\S\ref{dreg09} is the image of $\Delta$,
so the restricted solution takes the
same values on it as the solution on
$H$. Full array span on $G$ over the
fraction field therefore holds, as
noted after Theorem~\ref{quietchain09}
and in Corollary~\ref{kernall09}.
Third, Theorem~\ref{extsmooth09} needs
the hypotheses of \S\ref{dreg09} and
distinct diagonal entries at all
allowed Frobenius markings. The
diagonal entries are multiplicatively
independent at the element $g_0\in\Delta$
of Lemma~\ref{mixedcoc09}.

Indeed the
diagonal of $\rho_n$ is congruent to
$(\chi_i)$ modulo $S$, and
\eqref{discmult09} fixes diagonal
entries. Lemma~\ref{spanN09} gives
independence at $g_0$, and any
relation over the coefficient ring
would reduce modulo $S$ to a relation
there. Distinctness at the allowed
markings follows from the
multiplicative independence there,
obtained at $S=0$ at the end of the
proof of Theorem~\ref{quietchain09}.
The coefficient maps in the evaluation
of Corollary~\ref{kernall09} are
injective, so both properties survive
it. The remaining hypotheses hold as
stated before Theorem~\ref{extsmooth09},
with the initial level taken to include
that of the solution.

In the notation of
\S\ref{breg09}, take the full active
block at each distinguished place of
$K$ and no active block elsewhere,
with no other separations or prescribed
cuts. Use the same orientations as
above. Thus the unrestricted ordinary
ring $R_\triangle$ on $K$ has
independent models at the several
places. There are maps
\begin{equation}\label{pmxmaps11}
         B\longrightarrow R^+
             \longrightarrow R_\triangle
             \longrightarrow T_H.
\end{equation}
The second arrow imposes the ordinary
equations in divided coordinates, with
$W=0$. The third restricts the global
representation and transports local
models and intertwining matrices. The restriction
is unramified outside the level by
the inertia convention in \S\ref{fullord9}.
At a negative representative the
array is the transpose of the inverse
of the positive array. Triangularity
makes this the ordinary inverse
transpose there. On each triangular
model all $a_j$ are trivial on torsion,
and the extras vanish there by
\eqref{triext09} and its inverse
law. Thus the full coordinates satisfy
the required equations. We use the
same transports in the residual
solution on $K$, including the
compatible array charts. In particular
its evaluation prime is the contraction
of the one on $H$.

Let $\bar T_H$ be the quotient of $T_H$
by the local strictly triangular
variables, with residual prime
$\bar{\mathfrak m}$. Let $\mathfrak q_H\subset T_H$
be the inverse image of
$\ker(\bar T_H\to(\bar T_H)_{\bar{\mathfrak m}})$, and put
\[
       \mathfrak z_H=
          \ker(T_H\longrightarrow(T_H)_{\mathfrak q_H}),
                 \qquad C_H=T_H/\mathfrak z_H .
\]

\begin{thm}\label{pmxcomp11}
The ring $C_H$ is a domain of
characteristic zero and contains the
diagonal base ring injectively. Let
$P$ be the kernel of $R^+\to C_H$.
With $Y^+$ as in \S\ref{breg09} and
$\mathfrak l$ as in \eqref{pclprime11},
\[
       Y^+\subseteq P\subseteq
       \text{the residual prime},\qquad
       P\cap B=\mathfrak l .
\]
Here contraction to $B$ is meant by
$P\cap B$. At $P$ all the cuts are
nonzero and \eqref{allrat09} holds.

In particular for any sequence $V_m$
as in Theorem~\ref{globaljets09}
admitting \eqref{bdiv09} at
$\mathfrak l$ at all orders, there
are $u_m\in R^+\setminus P$ with
\begin{equation}\label{pmxclear11}
                 u_m G_m\subseteq V_m R^+
                          \qquad(m\ge1).
\end{equation}
At each order the same $u_m$ works
for every equation in $G_m$.
\end{thm}
\begin{proof}
The proof of Lemma~\ref{genbase09}
applies to the diagonal quotient of
$T_H$ with the global generators from
Proposition~\ref{pmxjac11}. Indeed the
base of independent representatives
is the power series ring of \S\ref{tri09}
on their diagonal and extra parameters
and the cuts. The negative and
transported copies add no equations
on this ring. The generators, the
denominators expressing all the
original equations and the nonzero
minor obtained over $\Z_p$ still
work at the residual evaluation over
$\mathcal O$ by contraction. Thus
the diagonal localization is a domain
containing this base injectively.
For the strict variables apply
Lemma~\ref{localtri09} on the
representatives. The proof of
Theorem~\ref{tricomp09} now applies
verbatim. In particular the localization
at $\mathfrak q_H$ is a domain and
its kernel contracts on the local ring
of the representatives to the kernel
of localization at their generic
diagonal. This proves the first
assertion. The injection of the
diagonal base into the quotient by
$\mathfrak q_H$ proves nonvanishing
of $p$ and every $t_j$ there. For
different indices the two diagonal
uniformizer parameters in the same
model are independent. For the same
index use the infinite cyclotomic
image. Hence \eqref{allrat09} holds
even at $\mathfrak q_H$, and therefore
at $\mathfrak z_H$.

Let $Q'$ be the contraction of
$\mathfrak q_H$ on $R_\triangle$.
It contains the generic diagonal
prime $Q$ of that ring. Indeed,
an element of $Q$ modulo the strict
variables is killed by a multiplier
nonzero at the residual evaluation.
Its image on the diagonal of $H$
is killed by the same multiplier,
still nonzero at the residual
evaluation there. All the strict
variables themselves go to zero on
that diagonal. Now $Q'$ lies below
the residual prime and satisfies
\eqref{allrat09}. Proposition~\ref{regmid09}
shows that the localization of
$R_\triangle$ at $Q'$ has kernel
the selected ordinary prime, since
this prime lies under $Q$. Every
element of that kernel is killed
by an element outside $Q'$. The
latter remains nonzero in $C_H$
since $\mathfrak z_H\subseteq
\mathfrak q_H$. Hence the map to
$C_H$ annihilates the selected
ordinary prime. Composing with the
second arrow of \eqref{pmxmaps11}
gives $Y^+\subseteq P$. Containment
in the residual prime follows from
the residual compatibility.

In the local ordinary ring of the
representatives the distinguished
arrays themselves are the blocks in
\eqref{readblk09}. In fact both
orientations read an ordinary array
without any cut factors on its
allowed entries. Thus $B$ acts there
through the copying equations.
After imposing copying, the distinguished
uniformizer parameters remain independent
and their strict entries have only
the triangular representation law.
By the argument of
Lemma~\ref{blockcon09}, the kernel
after localization at the local
generic diagonal is precisely the
ordinary component ideal on the
representatives. Explicitly the
multipliers outside the representative
diagonal prime survive on the larger
diagonal. Conversely one may evaluate
the local presentation in the ordinary
component ring of the representatives
with the other diagonal, extra and
cut variables adjoined freely, setting
the remaining strict entries to zero.
Every multiplier outside the generic
diagonal remains nonzero by setting
the representative strict entries
to zero as well. This proves both
inclusions of kernels, so the contraction
before imposing copying is
\eqref{pclprime11}.

We have now checked the hypotheses
of Proposition~\ref{blocksmooth09}
and of \eqref{specg09} at $P$. The
latter gives $G_m R^+_P=V_m R^+_P$
at every order. Use finite generation
of $G_m$ over the Noetherian ring
$R^+$ to take a common product of
clearing multipliers outside $P$.
This is \eqref{pmxclear11}.
\end{proof}

The choice of $P$ precedes all these
multipliers. One can therefore seek
one arithmetic point of $C_H$ at
which a countable list of functions
is nonzero. The argument
has used the local division hypothesis
only in the last paragraph.

We now show that such a point exists.

\begin{lem}\label{cptsmooth11}
Let $D$ be a finite extension of $\Q_p$
and let $B$ be a domain quotient of
$\mathcal O_D[[X_1,\ldots,X_n]]$ in
which $p\ne0$. Then there are a finite
extension $D'$ of $D$, a ring
homomorphism $v:B\to\mathcal O_{D'}$
and a minimal prime $Q$ of
$B'=B\otimes_{\mathcal O_D}\mathcal O_{D'}$
with the following properties. The
ring $B'/Q$ is a domain quotient of
$\mathcal O_{D'}[[X_1,\ldots,X_n]]$,
and $v$ induces an
$\mathcal O_{D'}$-valued point $v'$ of
$B'/Q$. The completion of
$(B'/Q)[1/p]$ at $\ker v'$ is a formal
power series ring over $D'$. Every
nonzero element of $B$ has nonzero
image in $B'/Q$. Consequently, for any
countable subset $\Sigma\subset
B\setminus\{0\}$ there is a ring
homomorphism $B\to\mathcal O_{D'}$ at
which no element of $\Sigma$ vanishes.
\end{lem}

\begin{proof}
The ring $B$ is a Noetherian complete
local domain whose residue field $k$ is
finite. By \cite[Tag 032D]{StCoh11}
there are a Cohen ring $\Lambda_0$ with
residue field $k$ and a finite injective
local homomorphism
$\Lambda=\Lambda_0[[x_1,\ldots,x_d]]\to B$.
Since $p\ne0$ in $B$, the case
$k[[x_1,\ldots,x_d]]$ of that lemma is
excluded. As $k$ is finite, hence
perfect, $\Lambda_0$ is the Witt ring
$W(k)$. Moreover $k$ is the residue
field of $\mathcal O_D$, since $B$ is a
quotient of $\mathcal O_D[[X_1,\ldots,X_n]]$. The
extension of fraction fields is finite
and separable, being in characteristic
zero. Choose a primitive element
$b\in B$, as one may after multiplying
by a nonzero element of $\Lambda$. It is
integral over $\Lambda$. The ring
$\Lambda$ is regular, hence normal, so
the minimal polynomial $g$ of $b$ is
monic with coefficients in $\Lambda$,
and its discriminant is nonzero. The
module $B$ is finite, and each generator
is a polynomial in $b$ with coefficients
in $\operatorname{Frac}\Lambda$. So
there is $0\ne c\in\Lambda$ with
$cB\subseteq\Lambda[b]$. Put
$\delta=c\operatorname{disc}(g)$. Then
\[
       B_\delta=\Lambda_\delta[b]
           \cong\Lambda_\delta[T]/(g),
\]
which is finite étale over
$\Lambda_\delta$.

Let $D_1$ be the compositum of $D$ and
$\operatorname{Frac}\Lambda_0$ in an
algebraic closure; it is unramified
over $D$. A nonzero power series with
coefficients in $\Lambda_0$ does not
vanish identically on
$(\varpi_D\mathcal O_D)^d$, by the first
nonzero coefficient argument used in
the proof of Lemma~\ref{smoothball09}.
Choose $x\in(\varpi_D\mathcal O_D)^d$
with $\delta(x)\ne0$, and let
$\Lambda\to\mathcal O_{D_1}$ be the
evaluation at $x$. The fibre
$B\otimes_\Lambda D_1$ is finite étale
over $D_1$ and nonzero, since $g$ has
positive degree. Choose a field factor
$D'$. The resulting homomorphism
$v:B\to D'$ takes values in
$\mathcal O_{D'}$, because $B$ is
integral over $\Lambda$. We regard $D'$
as an extension of $D$ through $v$
restricted to $\mathcal O_D$.

The point $v'$ of $B'$ sends
$\beta\otimes a$ to $v(\beta)a$. Its
kernel $\mathfrak P$ does not contain
$p$. Moreover $v'$ is local: $v$ maps
$\mathfrak m_\Lambda$ into
$\mathfrak m_{D'}$, since $x$ has
coordinates in $\varpi_D\mathcal O_D$,
and $\mathfrak m_B$ is the radical of
$\mathfrak m_\Lambda B$, so each $X_i$
maps into $\mathfrak m_{D'}$. The map $B[1/p]\to B'[1/p]$ is
finite étale, since $D'/D$ is finite
separable. The composite
$\Lambda[1/p\delta]\to B'[1/p\delta]$ is
therefore étale, and $\delta\notin
\mathfrak P$. The local ring of
$\Lambda[1/p]$ at the contraction of
$\mathfrak P$ is regular, being a
localization of a regular ring. Hence
$B'[1/p]_{\mathfrak P}$ is a regular
local ring, in particular a domain.
Thus exactly one minimal prime $Q$ of
$B'$ lies in $\mathfrak P$, and
$(B'/Q)[1/p]_{\mathfrak P}=
B'[1/p]_{\mathfrak P}$. Its completion is
a regular complete local
$D'$-algebra. Its residue field is
$\operatorname{Frac}(B'/\mathfrak P)=D'$,
since $v'$ maps onto $\mathcal O_{D'}$,
so $D'$ maps isomorphically onto it. By
\cite[Tag 0C0S]{StCoh11b} it is a formal
power series ring over $D'$.

The ring $B'$ is a quotient of
$\mathcal O_{D'}[[X_1,\ldots,X_n]]$,
hence so is $B'/Q$. It is a complete
local domain, since $B'$ is finite over
$B$ and $B'/\mathfrak m_BB'=
\mathcal O_{D'}/\varpi_D\mathcal O_{D'}$
is local. As a $B$-module,
$B'$ is free, so a nonzero element of
the domain $B$ is a nonzerodivisor on
$B'$. A minimal prime of a Noetherian
ring consists of zero divisors, so such
an element does not lie in $Q$. The
final assertion now follows from
Lemma~\ref{smoothball09} applied to
$B'/Q$, the point $v'$ and the image of
$\Sigma$, composed with $B\to B'/Q$.
\end{proof}

\begin{cor}\label{cptpoint11}
Assume the coefficient ring $L$ of
\eqref{pmxring11} is a quotient of
$\mathcal O_D[[X_1,\ldots,X_m]]$ for a
finite extension $D$ of $\Q_p$, for
instance $L=\mathcal O_D$. Then for every
countable subset $\Sigma\subset
R^+\setminus P$ there are a finite
extension $D'$ of $D$ and a homomorphism
$C_H\to\mathcal O_{D'}$ whose composite
with $R^+\to C_H$ is nonzero on every
element of $\Sigma$.
\end{cor}

\begin{proof}
The ring $T_H=L[[Y_1,\ldots,Y_h]]/I_H$
is then a quotient of a power series
ring over $\mathcal O_D$. So is its
quotient $C_H$, which is a domain of
characteristic zero by
Theorem~\ref{pmxcomp11}. The image of
$\Sigma$ in $C_H$ consists of nonzero
elements, since $P$ is the kernel of
$R^+\to C_H$. Apply
Lemma~\ref{cptsmooth11} to $C_H$.
\end{proof}

In particular the multipliers $u_m$ of
\eqref{pmxclear11}, for all $m\ge1$, are
simultaneously nonzero at one such point.
The corollary says nothing about whether
that point is classical, or about the
local division hypotheses used in
Theorem~\ref{pmxcomp11}. Its hypothesis
holds when the coefficient ring
$\mathcal O$ is finite over $\Z_p$ and
$L$ is a power series ring over
$\mathcal O$ in the free cuts. Corollary~\ref{kernall09}
and \S\ref{tri09} permit any complete
discrete valuation coefficient ring, in
particular $\mathcal O=\Z_p$. With a
coefficient ring of infinite residue
field the corollary does not apply as
stated.

\section{Artin points and the equations of a family}\label{testa09}

We turn to the Hecke assumptions of \S\ref{assemb09}.
We first specify the Artin points and prove finite generation
directly from the integral rank identity. This will
also control the passage from polynomials to series
in the presence of arbitrarily long Artin rings.

\subsection{The coefficient and two operator conditions}

At one fixed index and level write
$R=\mathcal T_{S,r}$ and let $U$ consist of series
in just the weight, the character parameters and
the moving chart and polynomial parameters at that
level. Thus $U$ is a complete Noetherian local ring.
Write $P$ for the ring of polynomials over $U$ in
all additional characteristic coefficients. These
are the signed variables $T_{\nu,j}$, $1\le j\le r$,
at the indices off the level. The shift by the
residue constant gives the same polynomial ring.
$R$ takes power series in the shifted variables
in each finite list. Let $J$ be the kernel of
$R\to C_X(S)$.

Use a cochain complex $Y$ over $U$ with signed
operators $H_{\nu,j}$ corresponding to the listed
variables, and a collection $\mathcal D$ of cochain
operators containing the identity and closed under
multiplication by the signed operators on either
side. The operators may themselves be defined
before extending scalars to $U$. A coefficient over
a $U$-algebra $D$ consists of a cycle $v$ of
$Y_D$ and a functional $\ell$ of the same degree
killing boundaries, with $\ell(v)=1$. Its values are
$\lambda(Z)=\ell(Zv)$ for $Z\in\mathcal D$. We
work with the equations
\begin{equation}\label{tpoint09}
   \lambda(Z H_{\nu,j})=\lambda(H_{\nu,j}Z)
                      =g(T_{\nu,j})\lambda(Z)
                  \qquad(Z\in\mathcal D)
\end{equation}
for a ring map $g:R\to D$ giving the $U$-algebra
structure. It suffices for the following finiteness
argument to have \eqref{coeff9} for the signed
operators. We allow a finite set of possible degrees.

For the application take a second, ordinary, complex
$Y^o$ with the corresponding operators indexed by
$\mathcal D$, and fix the degrees used on each
complex. An Artin point at order $i$ is a ring map $g$
into a commutative local Artin ring
$(D,\mathfrak n)$ satisfying
\begin{enumerate}
\item $g^{-1}(\mathfrak n)=J$, $g(W)^i=0$ and the
prescribed inertia equations hold.
\item There is a coefficient satisfying
\eqref{tpoint09} on $Y_D$ and one on
$Y^o_{D/\mathfrak n}$ for the reduced map, with
the second list of values the reduction of the
first on the whole index set.
\end{enumerate}
In particular $p$ is a unit since $p\notin J$.
The second condition includes agreement of
residual values on any extra operators under
consideration. We take the intersection of kernels
\begin{equation}\label{testint09}
                    I_i=\bigcap_{g\ {\rm at\ order}\ i}\ker g .
\end{equation}
One may define this using the set of ideals of
$R$ that occur as such kernels. In the arithmetic
use $Y$ has the critical coefficients, $Y^o$ the
ordinary ones, and the chosen degree and operators
must be the ones for which the required comparisons
are proved. We keep them explicit in the hypotheses.

\subsection{A finite module for all orders}
\sectionopening{In this subsection, we control the ideals $I_i$ by a finite module independent of the order (Proposition~\ref{testfin09}).}

\begin{prop}\label{testfin09}
Suppose $Y$ satisfies \eqref{rankform9} over $U$
at the degrees in use with scalars that are powers
of $p$. For any nonempty collection of maps with
residue kernel $J$, local Artin targets and the
signed coefficient condition on $Y$, write $L$
for the intersection of their kernels. Then
$R/L$ is finite as a $U$-module, generated by
finitely many monomials in the signed variables.
The assertion applies in particular to the union
of all the orders in \eqref{testint09}. Requiring
Noetherian images in the definition of an Artin point
does not change these ideals.
\end{prop}
\begin{proof}
For a word $Z$ in the signed operators, including
the empty word, form the tuple of matrices
\[
                    \big(s_j Z^j t_j\big)_j
\]
with the maps of \eqref{rankform9}, writing
$Z^j$ for the action in degree $j$. These tuples
belong to a fixed finite free $U$-module. Their
span is generated by the tuples of a finite list
of words. Every linear relation among tuples is
a relation on each of the relevant cohomology
groups after any specialization with $p$ invertible.
Indeed if $M$ is the corresponding operator
combination, then in degree $j$
\[
              (t_j s_j) M^j (t_j s_j)=0 .
\]
The operator $t_js_j$ carries cycles to cycles,
boundaries to boundaries and acts on cohomology
as the scalar in \eqref{rankform9}. Hence the
square of that scalar kills the action of $M$.
This argument uses no flatness of specialization.
Applying the normalized coefficients shows the same
linear relation holds on the values of the words
in all the target Artin rings. Thus the simultaneous
image $M_P=P/(P\cap L)$ of $P$ is finite
over $U$, generated by the selected monomials.

By reducing at just one Artin point we see that the
image of $P$ in $R/J$ is finite over $U$.
It equals $R/J$. Indeed view it in $C_X(S)$.
It is closed there by the finite length
stabilization argument of Lemma~\ref{inford09},
applied to a linear map from $U^d$ sending basis
vectors to the finitely many module generators.
For this use, solutions modulo powers of the
target ideal again give cosets of submodules
in $U^d/\mathfrak m_U^j U^d$ of finite length,
and the map takes $\mathfrak m_U^j U^d$ into the
$j$-th power of the target ideal. Since finite
list truncations converge in $C_X(S)$, the
equality follows.

Take $x\in R$. By Lemma~\ref{ptfinite09} for
every $d\ge1$ choose $p_d\in P$ congruent to
$x$ modulo $J^d$. In $M_P$ take the coset of
the image of $p_d$ modulo the image of
$P\cap J^d$. These nested nonempty cosets have
a common element. Reduce them
modulo $\mathfrak m_U^j M_P$ for each fixed
$j$. The images stabilize by finite length and
the stabilized sets map onto one another. Lift
a compatible system to $M_P$ by completeness.
Here completeness follows also by lifting the
successive corrections to $\mathfrak m_U^j U^n$
in a finite free module surjecting onto $M_P$.
Each original coset is closed by Krull intersection
on the quotient by its submodule, so the lift lies
in them all.

Represent the common element by $p_*\in P$.
For each individual map $g$ choose $d$ with
$\mathfrak n^d=0$. Such $d$ exists: the powers
of $\mathfrak n$ stabilize at some $M=M^2$ since
$D$ is Artinian. If $M\ne0$, take an ideal $H$
minimal with $MH\ne0$. Taking
$x\in H$ with $Mx\ne0$ gives $H=(x)$ by
minimality. Likewise $H=MH$ since $M^2=M$.
Thus $x\in Mx$, impossible since $M$ lies in
the maximal ideal. With this $d$ we have $g(J^d)=0$ and membership
in the $d$-th coset gives
$g(p_*)=g(p_d)=g(x)$. This proves that $R/L$
has the very same image as $P$. Being finite
over a Noetherian ring makes it Noetherian,
also for a single map. No uniform bound on the
nilpotence of the target maximal ideals was used.
\end{proof}

The rank hypothesis in this argument is exactly
the type of identity proved in
Theorem~\ref{critbetti9}. A rank bound only on
cohomology dimensions at field-valued points would
not give the simultaneous matrix relations in the
proof.

\subsection{A generic Artin point and its specializations}

We give a criterion for the ideal conditions using
one deformation at the generic point and a second
one at a prime of interest. We continue to use
\eqref{testint09}. Call a ring with ordinary
reduction at $J$ a pair $(D,\gamma)$ where $D$
is a Noetherian ring, $\gamma:R\to D$ a homomorphism,
$w=\gamma(W)$ a nonzero nonunit and a
nonzerodivisor, $D/wD$ a domain and
$\gamma^{-1}(wD)=J$. The notation will be used
only for pairs satisfying these conditions. Then
$\mathfrak t=wD$ is prime. For each $i\ge1$
consider the map
\begin{equation}\label{genart09}
                  R\longrightarrow D_{\mathfrak t}/(w^i).
\end{equation}
The target is local Artin of length $i$ by the
filtration by powers of the regular element $w$,
with residue field $\operatorname{Frac}(D/wD)$.
The kernel on $D$ of this localization and
reduction is $w^iD$. Indeed a multiplier outside
$\mathfrak t$ acts injectively on every layer
$w^j D/w^{j+1}D\simeq D/wD$, hence on their
successive extensions.

\begin{prop}\label{testchart09}
Suppose the rank hypothesis of
Proposition~\ref{testfin09} holds.
\begin{enumerate}
\item Suppose there is a pair $(D,\gamma)$ as
above with $D/wD=K=\operatorname{Frac}(R/J)$
via the given map. Suppose \eqref{genart09} is
an Artin point at each order $i$ and that each Artin point at
order $i$ factors through $D/w^iD$ via $\gamma$.
Then
\begin{equation}\label{genpre09}
                I_i=\gamma^{-1}(w^iD).
\end{equation}
The ideals satisfy \eqref{ijets09}, $I_1=J$,
all their quotients are Noetherian and they
contain the prescribed inertia equations.
\item Given these conclusions, let $\mathfrak q$
be a prime of $R$ containing $J$. Suppose a
possibly different pair $(D',\gamma')$ as above,
$w'=\gamma'(W)$, has the following properties.
Its ordinary map extends to an injection
\[
        A=(R/J)_{\mathfrak q}\longrightarrow D'/w'D'
            \quad\text{with}\quad
        K\cap (D'/w'D')=A
             \quad\text{in }\operatorname{Frac}(D'/w'D').
\]
Suppose \eqref{genart09} for this pair also
gives an Artin point at every order. Then
\[
          I_i=(\gamma')^{-1}((w')^iD'),\qquad
          J R_{\mathfrak q}=(W)+I_i R_{\mathfrak q}
                         \quad(i\ge1).
\]
For the intersection condition it suffices that
the injection into $D'/w'D'$ be faithfully flat.
\end{enumerate}
\end{prop}
\begin{proof}
The two directions in \eqref{genpre09} follow
respectively by using \eqref{genart09} as an Artin point and
by the asserted factorizations. Noetherianity
and the inertia equations follow from
Proposition~\ref{testfin09} and the definition
of an Artin point. The ideals are decreasing and contain
$W^i$. The colon identities follow by cancelling
$w$, and contraction at $J$ follows by the
same layer argument used for \eqref{genart09}.
For division at $J$, the image of $R_J$ in
$D_{\mathfrak t}/(w^i)$ surjects onto the
residue field $K$ and contains $w$. Lifting
coefficients successively in the $w$-filtration
therefore gives the whole ring. Its maximal
ideal is generated by $w$, proving the remaining
claim in part 1.

For part 2 the extra Artin point gives the inclusion
$I_i\subseteq(\gamma')^{-1}((w')^iD')$.
On localizing both sides at the ordinary generic
points the map
\[
        R_J/I_iR_J\longrightarrow D'_{(w')}/((w')^i)
\]
is injective because it induces the inclusion
of $K$ on each successive weight layer. Thus
equality holds by contraction back to $R$.
For $x\in I_j$, $j\ge1$, it follows that
\[
     \gamma'(x)/(w')^j\bmod w'
\]
is defined in $D'/w'D'$, and is the image
of the top coefficient $L_j(x)$ in $K$.
It therefore belongs to $A$. This coefficient
assertion holds also for $x\in I_j R_{\mathfrak q}$
upon taking the corresponding quotients in $K$,
since the additional ordinary denominators
are units in $A$. For $x\in J R_{\mathfrak q}$
first subtract $W$ times a lift of $L_1(x)$ to
enter $I_2 R_{\mathfrak q}$. In general subtract
$W^j$ times a lift of the current coefficient to
pass from $I_j R_{\mathfrak q}$ to
$I_{j+1}R_{\mathfrak q}$, using \eqref{lead09}
and localization. This proves division at
$\mathfrak q$ to any order. Under faithful
flatness, if $a/b\in K$ belongs to $D'/w'D'$,
then $a$ lies in the contraction of the extension
of $bA$, which is $bA$ by the cyclic submodule
argument of Proposition~\ref{flatpencil09}.
\end{proof}

In part 2 it was enough to use the generic
weight quotients of $D'$ in one direction.
In particular no assertion of uniqueness of
deformation at a nongeneric prime is necessary
for this deduction.

\subsection{Extending the polynomial map}
\sectionopening{In this subsection, we extend the polynomial map without requiring a local map on $U$ (Lemma~\ref{testpower09}).}

\begin{lem}\label{testpower09}
Assume $R/J$ is finite over $U$. Let $D$ be a
complete Noetherian local ring, $w$ an element
of its maximal ideal, and let $\lambda:P\to D$
be a ring homomorphism whose reduction modulo
$w$ agrees with the map on $P$ induced by a
given $R/J\to D/wD$. Then there is a unique
$\gamma:R\to D$ extending $\lambda$ and having
that reduction on $R$. The map on $U$ need not
be local.
\end{lem}
\begin{proof}
Take finitely many shifted variables $X$, and
write $P_X=U[X]$, $R_X=U[[X]]$, $J_X'=J\cap R_X$
and $Q_X=J\cap P_X$. The inclusion
$P_X/Q_X\to R_X/J_X'$ is an isomorphism.
Indeed the latter ring is finite over $U$ as
a submodule of $R/J$. Truncation and closedness
as in Lemma~\ref{ptfinite09} give surjectivity.
Thus $P_X/Q_X$ is local and finite over $U$.
For every $d$, $P_X/Q_X^d$ is also local and
finite, by nilpotence of $Q_X/Q_X^d$ and
finite generation of the successive layers.
Here $Q_X$ is finitely generated by the Hilbert
basis theorem for $U[X]$.

The ring $P_X/Q_X^d$ is complete for its maximal
ideal topology. Indeed it is complete as a finite
$U$-module as in Proposition~\ref{testfin09},
and modulo the maximal ideal of $U$ its maximal
ideal is nilpotent. The images of all the shifted
variables are in this maximal ideal, so the quotient
map extends by evaluation to $R_X$. Composing with
the map $P_X/Q_X^d\to D/w^dD$ given by $\lambda$
gives a map on $R_X$, since $\lambda(Q_X)\subset wD$.
Modulo $w$ it has the required value by the
isomorphism for $d=1$. The maps are compatible
as the list increases and as $d$ varies, by
compatibility of the evaluations in the local rings
finite over $U$. Indeed we have canonical
isomorphisms
\[
                 P_X/Q_X^d\simeq R_X/(J_X')^d .
\]
The natural map is surjective by the finite-list
argument of Lemma~\ref{ptfinite09}. The evaluation
into $P_X/Q_X^d$ maps $J_X'$ into $Q_X/Q_X^d$
by reduction to $d=1$, hence induces an inverse.
More explicitly, the maps
between those rings induced by increasing the
variable list preserve the maximal ideals by
reduction to $R/J$. Thus they respect the
convergent evaluations. The maps on $R$ into
$D/w^dD$ consequently give $\gamma$, since
$D=\varprojlim D/w^dD$. For this last equality
take the maximal ideal limit of a compatible
sequence of lifts, using closedness of the ideals
$w^dD$ by Krull intersection. Uniqueness follows
from Lemma~\ref{ptfinite09}, as both maps send
$J$ into $wD$.
\end{proof}

This argument constructs a homomorphism into a
ring where the shifted variables may be units.
Directly substituting such values into a formal
power series would not justify the construction.

\subsection{Obtaining the Artin points from a summand of the complex}

Here is one set of explicit hypotheses on the
complex which gives both kinds of pairs in
Proposition~\ref{testchart09}. It suffices to
control the cohomology at and just below the
top degree and above it.

Let $L$ be a complete Noetherian local $U$-algebra,
with $p$ invertible, on which the prescribed
inertia equations hold. Suppose $w$, the image
of $W$, is regular and belongs to the maximal
ideal of $L$. Take a bounded above complex $Q$
of finite free $L$-modules, with maps of complexes
\[
                Q\xrightarrow{\iota}Y_L
                    \xrightarrow{\rho}Q,\qquad
      \rho\iota\simeq1,\qquad
      \iota\rho\simeq e=\sum_{Z\in\mathcal D}a_Z Z
\]
with $a_Z\in L$ and finite support. Assume $e$
commutes up to homotopy with every signed off-level
operator. Let $j$ be the degree used on the critical
complex. Assume
\begin{equation}\label{testmod09}
    H^{>j}(Q/wQ)=0,\qquad
              H^j(Q/wQ)\simeq D_0=L/I_0 ,
\end{equation}
where $D_0$ is a nonzero domain and the isomorphism
is one of $L$-modules. Require also that the
connecting homomorphism
\begin{equation}\label{testconn09}
                 H^{j-1}(Q/wQ)\longrightarrow H^j(Q)
\end{equation}
be zero. Vanishing of its source suffices. For
$Z\in\mathcal D$ write $\lambda_0(Z)\in D_0$
for the scalar of $\rho Z\iota$ on
$H^j(Q/wQ)$. Suppose $R/J$ is finite over $U$
and we have a compatible $U$-algebra injection
\begin{equation}\label{testred09}
               R/J\ \longrightarrow D_0
      \qquad\text{taking }T_{\nu,l}
                   \text{ to }\lambda_0(H_{\nu,l}).
\end{equation}
Require an ordinary coefficient over
$\operatorname{Frac}D_0$ satisfying
\eqref{tpoint09} for this map, with values
$\lambda_0(Z)$ there.

\begin{prop}\label{testproj09}
Under these hypotheses there is a quotient
$D=L/I$, with $I+(w)=I_0$, and a map
$\gamma:R\to D$ inducing \eqref{testred09}
modulo $w$, giving a pair as above for which
\eqref{genart09} is an Artin point at every order.
The conclusion \eqref{genpre09} and all of part 1
of Proposition~\ref{testchart09} follow if the rank
hypothesis there holds, $D_0=K$ via \eqref{testred09},
and the following lifting and detection condition
is satisfied. For every Artin point $g:R\to D_g$ in
\eqref{testint09} there is a homomorphism
$\varphi:L\to D_g$ agreeing with $g$ on $U$,
with a coefficient $\lambda_g$ on $Y_{D_g}$ for which
\begin{equation}\label{testdetect09}
                          \sum_Z\varphi(a_Z)\lambda_g(Z)
                          \quad\text{is a unit in }D_g .
\end{equation}
\end{prop}
\begin{proof}
Use the exact sequence of complexes with injection
given by multiplication by $w$. The terms of $Q$
are free and $w$ is regular. The long exact
sequence shows $H^d(Q)=w H^d(Q)$ for $d>j$,
so $H^d(Q)=0$ by finite generation and Nakayama's
lemma. In degree $j$ we have
\[
         H^j(Q)/wH^j(Q)=D_0,\qquad
                  H^j(Q)[w]=0,
\]
using respectively $H^{j+1}(Q)=0$ and
\eqref{testconn09}. Lift the generator of $D_0$.
It generates $H^j(Q)$ by the same finite
generation argument, giving $H^j(Q)=D=L/I$
with $I+(w)=I_0$ and $w$ regular in $D$.
This quotient is complete by closedness of the
ideal and completeness of $L$.

One can remove the terms of $Q$ above $j$ by
splitting off contractible summands. Indeed at
the largest degree $d>j$ with a nonzero term,
the incoming differential is surjective onto
the finite free module there. Split the
surjection and delete the resulting two-term
identity complex. The kernel is finite projective
and the same step works with a projective top
term, so iteration suffices. This proves
the natural base change identity
\begin{equation}\label{testcok09}
                   H^j(Q_M)=D\otimes_L M
\end{equation}
for every $L$-algebra $M$, by the cokernel description
after splitting. The identification respects the
base changes of all degree zero cochain endomorphisms.
If $M$ is a $D$-algebra, then $D\otimes_L M=M$. There is a cycle representing $1$ and a
functional killing boundaries giving this identification.
Indeed in the shortened complex all vectors in degree
$j$ are cycles and the projection to the cokernel
is such a functional. Use the splitting maps back
to the original complex.

Let $\lambda(Z)\in D$ be the scalar of
$\rho Z\iota$ on $H^j(Q)$. It reduces to
$\lambda_0(Z)$ by \eqref{testcok09}. The assignment
of these scalars for the signed operators gives
the map on $P$ over $U$ and extends to $\gamma$
by Lemma~\ref{testpower09}. This gives a pair
as required, since $D/wD=D_0$ and the map
\eqref{testred09} is injective. Over any $D$-algebra
use $\iota$ on the cycle representing $1$ and
compose its functional with $\rho$. The resulting
coefficient on $Y$ has the values induced by
$\lambda(Z)$. It is normalized since $\rho\iota$
is homotopic to the identity. For $H=H_{\nu,l}$
the relations
\[
   \rho ZH\iota\simeq(\rho Z\iota)(\rho H\iota),
       \qquad
   \rho HZ\iota\simeq(\rho H\iota)(\rho Z\iota)
\]
follow by inserting $\iota\rho$ on the right or
left of $H$, using its commutation with $H$.
Taking scalars gives \eqref{tpoint09} on both
sides. Apply this over the targets of
\eqref{genart09}. The ordinary coefficient there
is supplied over the residue field by hypothesis.
This proves the first assertion.

For the additional conclusion take $g,\varphi$
and a normalized coefficient as in
\eqref{testdetect09}. On cohomology in degree
$j$ of $Y_{D_g}$ the operator induced by $e$
factors through $D\otimes_L D_g$. Hence
$\varphi(I)$ kills its image. Pair with the cycle
and functional of the chosen coefficient. The
result of pairing $e$ is a unit by
\eqref{testdetect09}, so $\varphi(I)=0$. We have
obtained $\bar\varphi:D\to D_g$. On the image
of the projector each signed operator $H$ acts
by the scalar $\bar\varphi(\lambda(H))$, by
\eqref{testcok09} and commutation. Thus the
coefficient of $eH$ is that scalar times the
unit \eqref{testdetect09}. By \eqref{tpoint09}
it is also $g(T_{\nu,l})$ times the same unit.
This gives equality of $g$ and $\bar\varphi\gamma$
on $P$. Both maps take $J$ to the maximal ideal:
for the second this follows from
$\gamma(J)\subset wD$ and $g(W)^i=0$. Hence
the maps agree on $R$ by Lemma~\ref{ptfinite09}.
This proves factorization through $D/w^iD$ and
finishes the proof by Proposition~\ref{testchart09}.
\end{proof}

One sufficient condition for \eqref{testdetect09}
is that the residue of the coefficient $\lambda_g$ be
the ordinary coefficient determined by
$\lambda_0$ under an embedding of $D_0=K$ into
the residue field of $D_g$ compatible with
$\varphi$. In fact
$\sum_Z\bar a_Z\lambda_0(Z)=1$ since
$\rho e\iota\simeq1$. For this observation the
residue map on $L$ must induce the stated map on
$D_0$. The existence of $\varphi$ and the residual
comparison must be checked when using this criterion.

Agreement on the signed operators by itself can
fail to give detection. For an algebraic example
take $U=\Z_p[[W]]$, $R=U[[T]]$, $J=(W,T)$,
$L=\Q_p[[W]]$. Use $U^2$ in degree zero on both
sides with the operator $H=\operatorname{diag}(0,W)$
for $T$, and include the projector
$e=\operatorname{diag}(1,0)$ and all words in the
operator list. The first summand gives the map
$T\mapsto0$. But $W,T\mapsto\varepsilon$ over
$\Q_p[\varepsilon]/(\varepsilon^2)$ gives an
Artin point of order two on the second summand, with ordinary
reduction on that summand. Its residue kernel is $J$,
and the coefficient map lifts to $L$ by truncation.
For any coefficient $\lambda_g$ at this point
$\varepsilon\lambda_g(e)=\lambda_g(eH)=0$,
so no such coefficient detects the first summand.
The two summands have identical reduced signed
eigenvalues.

The finiteness of $R/J$ in this proposition follows
already from the ordinary coefficient if the ordinary
complex satisfies the same finite rank hypothesis in
its degree in use. Apply Proposition~\ref{testfin09}
to the one map into the field $\operatorname{Frac}D_0$,
with $Y^o$ replacing $Y$. For part 2 of
Proposition~\ref{testchart09} at another prime
one only needs the first assertion of
Proposition~\ref{testproj09} there and the
specified intersection with the ordinary fraction
field. This separates the role of the generic
Artin point from that of regularity at the extra prime.

\section{Scalar twists of the Artin points on the critical and ordinary complexes}\label{twt09}

We prove the differentiation assertion of
condition \ref{afam09} for the simultaneous
Artin points of \S\ref{testa09}. The levels
are held fixed in this argument. First we describe
the arithmetic complexes and operator collections
to which the argument applies.

\subsection{Integral twists of the parameters}

Use an additive continuous $\psi:\Gamma_S\to\Z_p$
trivial at the distinguished places, as in
\eqref{tw09}. For integers $l\ge1$ put
\[
                   \zeta(g)=\exp(p^l\psi(g)).
\]
This is a continuous character with values in
$1+p^l\Z_p$. Indeed
$v_p(n!)=\sum_{j\ge1}\lfloor n/p^j\rfloor
 \le(n-1)/(p-1)$ for $n>0$, by counting the
multiples of the powers of $p$ and summing in
base $p$. This proves convergence since $p$ is
odd. The exponential product identity follows
by the binomial expansion. We shall also use
the inverse character obtained with $-\psi$.

On $R=\mathcal T_{S,r}$ take the substitution
$\tau_\zeta$ fixing $W$ and acting as follows,
where $F,I$ have the meanings of \S\ref{trid09}
and $z=\zeta(F),\,u=\zeta(I)$.
\begin{equation}\label{inttw09}
 \begin{aligned}
    \delta_{v,i}(h)&\longmapsto
                 \zeta(\iota_v h)\delta_{v,i}(h),\\
    Q(Y)&\longmapsto z^r Q(Y/z),\\
    1+\eta(X)&\longmapsto
                   u\big(1+\eta(z^{-1}(1+X)-1)\big).
 \end{aligned}
\end{equation}
These expressions preserve the degree bounds.
They define a local automorphism on every
finite list containing the variables of $U$,
with inverse obtained by inverting $\zeta$.
Indeed the character on each local group kills
torsion, the off-level inertia data remain
trivial and all shifts still have values in the
maximal ideal because $z,u\equiv1\bmod p$.
The inertia restrictions at the distinguished
places are unchanged. The substitutions commute
with the inclusions of lists and preserve $U$.

The ordinary ideal $J$ is stable. In the full
ordinary presentation twist the global homomorphism
and all local homomorphisms over $p$ by the scalar
transformation of \S\ref{move09} with $\zeta$ and
its restrictions. Keep cuts and intertwining matrices fixed.
The verification in Lemma~\ref{atrace09} works
integrally with this character, by homogeneity
and \eqref{twform09}. The resulting automorphism
preserves the ideal imposing the diagonal
restriction used to select the component, since
zero strict entries remain zero. It also preserves
the chosen residual evaluation kernel because
it reduces to the identity modulo $p$. Thus it
preserves the kernels defined by the successive
localizations in \S\ref{tri09}. On the ordinary
domain it acts by \eqref{inttw09} on parameters,
proving $\tau_\zeta^{-1}(J)=J$.

\subsection{Twisting the data at the finite stages}

Use the product of reductions of \S\ref{univ9}
under the block and coefficient field hypotheses of
Theorem~\ref{critbetti9}, in particular $N\ge2$
for a critical block and the indicated unramified
quadratic subfield at each such place. Use the
following conventions for a general rank
$r$ and one active block. Take the finite coefficient
extension $\mathcal O_0$ needed for the lattices
in that construction, embedded in $\mathcal O$.
Write $U_0$ for the power series ring over
$\mathcal O_0$ in the variables of $U$. The
characters are taken on a basis of the free
quotient as in \S\ref{sucg09}, so the relations
of Lemma~\ref{unichar9} for those characters hold
by construction. Work first over $U_0$ and
extend to $U$ after passage to the product.
The action \eqref{inttw09} on $U$ is defined over
$U_0$ since $\zeta$ has values in $\Z_p^\times$.

At stage $(d,k)$ use $A_d=U_0/\mathfrak m_0^d$
with $d\ge1$ and $\mathfrak m_0$ the maximal ideal
of $U_0$. The second index gives the moving places.
Use the ultrafilter at fixed $d$ first and then
the one with $d$ tending to infinity. Thus statements
for fixed $d$ need hold only on a member in $k$.
Use the data of \S\ref{horiz9} with $I_d$ at the
moving places, $p^{2d}\mid q-1$ there, the chart
relations \eqref{chartrel9} and the Koszul operators
$S_j-s_j$ on the symmetric operators. Here $S_j$
is the sum of the operators for matrices $t_D$
with $|D|=j$. At $p$ use \eqref{partialpar9}
with the character normalization there. For $Y$
use the marked critical block with the root data
of \eqref{uroots9} in the block positions. For
$Y^o$ use the ordinary singleton characters.
Use the chosen list complex, or the relative
quotient, and the off-level operators
\eqref{inversehecke9} in both cases. All calculations
below also work in the presence of further operators
fixed under the indicated substitutions and
intertwiners.

For fixed $d$ the reduction of $\zeta$ in $A_d$
has exponent dividing $p^d$, by the exponential
formula. Thus it factors through $C_S/p^d$
with $C_S=\Gamma_S^{\rm ab}$. The comparison
of abelian quotients at \eqref{idele9} gives on
a member in $k$ an idele character $\chi_k$ with
values in $A_d^\times$, trivial on $E^\times$
and on units outside the level, such that
\begin{enumerate}
\item on all places above $p$ it has the prescribed
restriction of $\zeta$ using geometric reciprocity,
\item at every moving place its uniformizer and
unit generator have the prescribed values $z,u$,
\item at each fixed off-level index $\nu$ its
uniformizer value is the reduction of
$\zeta(\Phi_\nu)$ on a member in $k$.
\end{enumerate}
Indeed take the isomorphism of the finite exponent
quotients there and compose the character with its
inverse at that stage. The comparison respects
the finitely many local generators over $p$ and
at the moving places, so the first two assertions
hold simultaneously. At an additional index the
matching of Frobenius in this finite quotient
gives the last assertion. Its member may depend
on the index. The generator at a tame place
is chosen compatibly with the specified inertian
element via geometric reciprocity. Use one and
the same $\chi_k$ for both complexes. We suppress
the dependence on $d$.

The substitution $\tau_\zeta$ on $U_0$ induces
an automorphism of $A_d$. Transport the scalars
of a stage complex by this automorphism, so that
all the parameters have now been changed by
\eqref{inttw09}. The underlying constructions
commute with this transport. Indeed it is an
equivalence of module categories, acting entrywise
on the functions and their defining equations,
on the presentations by permutation modules,
and on the finite differentials and list relations.
At the distinguished places the characters,
weight and roots are fixed, and so are the fixed
coefficients of the critical modules. We construct
a linear isomorphism from this transported complex
to the original one.

Off $p$ the map on permutation modules is
\begin{equation}\label{cosettw09}
                 [xJ']\longmapsto
                    \chi_k(\det x)[xJ'] .
\end{equation}
Use the corresponding local factor of $\chi_k$
at each place, with $J'=I_d$ or the full integral
subgroup. In the first case the determinant of
$J'$ is in the $p^d$-th powers of units, by the
diagonal residue restriction and principal unit
calculation of \S\ref{tamechart9}. In the other
case the character is unramified. Thus the map
is well defined. For the coset operator of a
matrix $a$ we obtain exactly
\[
        M H_{J'}(a)=\chi_k(\det a)\,H_{J'}(a) M
\]
where $M$ denotes \eqref{cosettw09}. Each summand
has this same factor. The transferred relation at
a moving place becomes, with $L_i=H_{I_d}(t_{\{i\}})$,
\[
     u H_{I_d}(u_i)-
            u\big(1+\eta(z^{-1}(1+(zL_i-1))-1)\big)
       =u\big(H_{I_d}(u_i)-1-\eta(L_i-1)\big).
\]
Every permutation relation stays unchanged since
$\chi_k(-1)=1$ locally by the odd exponent.
We therefore obtain an isomorphism of chart
quotients, the inverse being given by the inverse
factors. The Koszul operator $S_j-s_j$ is multiplied by
$z^j$, since both the operator and the specified
value are multiplied by $z^j$. In the two-term
complex for this operator multiply the source by
$z^j$ in addition to $M$, and keep $M$ on the
target. For the full Koszul complex take the
product of these factors over the source positions
of each summand. Thus the two factors on
$\operatorname{Cone}(u)^i=X^i\oplus X^{i+1}$
are $(M,z^jM)$ in this order. The differential then intertwines
term by term with unchanged grading signs.

At an off-level place the coset form of
\eqref{inversehecke9} described after
\eqref{coefwild9} moves a basis coset by a
matrix of determinant of valuation $j$. In fact
the inverse in the translation on functions
becomes a positive move of their support. The
factor on the signed operator is
$\chi_k(\varpi_\nu)^j$. Its normalization
$(-1)^j q_\nu^{\binom j2}$ is fixed by the
coefficient automorphism.

At $v\mid p$ let $s=s_v$ be the sign of
\S\ref{ordchar9}. In \eqref{partialpar9} multiply
the transported function by
\begin{equation}\label{wildtw09}
                         \chi_{k,v}(\det g)^{-s}
\end{equation}
at argument $g$. Indeed at a nondistinguished
place the new right equivariance in the formula
for $F(gb)$ has gained the factor
$\chi_{k,v}(\det b)^s$ by the normalization after
\eqref{partialpar9}. Formula~\eqref{wildtw09}
cancels it. At a distinguished place the character
is trivial, including on the singleton positions.
All block maps and differentials there are
unchanged. Local constancy and support are
preserved. With the left action by inverse left
translation the intertwining factor for the
action of $h$ is $\chi_{k,v}(\det h)^{-s}$.
For $h=\alpha(\gamma)_v$ this equals
$\chi_{k,v}(\det\gamma)$, since
$\det\alpha(\gamma)_v=(\det\gamma)^{-s}$.

The combined factor on a rational group element
$\gamma$ is therefore $\chi_k(\det\gamma)=1$.
Use the identity on the lists. The resulting
maps and their inverses respect coinvariants,
the list differential and the relative quotient.
This proves the asserted isomorphism for each
complex, with the stated effect on the signed
operators.

\subsection{Operator values on both complexes}

Here are precise choices for which the same
transport acts on the common operator index set.
One can use words in the signed operators. More
generally one can use all tuples of the following
natural operators, or a collection closed under
their conjugations below and linear combinations.
For this description at a stage let $\Sigma$
be the set of places above $p$ and the moving
places, $G_\Sigma=\prod_{v\in\Sigma}\GL_r(E_v)$.
Precompose the action at $p$ with $\alpha$ so
the rational action inside $\Sigma$ uses the
usual diagonal inclusion. To each smooth
$A_d[G_\Sigma]$-module $V$ associate the list
complex $\mathcal F(V)$ with coefficients
\[
        V\otimes_{A_d}
                  A_d[G^{\Sigma}/K^{\Sigma}],
\]
where the finite adele group outside $\Sigma$
and the full integral subgroup there are denoted
by $G^\Sigma,K^\Sigma$. Use the same choice of
lists or relative lists throughout. A natural
operator is an $A_d$-linear chain endomorphism
of this construction commuting with the maps
induced by equivariant linear maps of $V$.
It acts on bounded coefficient complexes by
totalization since it commutes with all their
differentials. The signed operators away from
$\Sigma$ are of this type.

Let $V^\chi$ be the module with action multiplied
by the product of the local characters of the
determinant in $\Sigma$. This is an invertible
change of coefficient modules. There is a natural
chain isomorphism
\[
               A_V:\mathcal F(V^\chi)\longrightarrow
                              \mathcal F(V)
\]
given by \eqref{cosettw09} on the factor outside
$\Sigma$ and the identity on the underlying
module $V$. It is well defined on the list
coinvariants since the two factors of $\chi_k$
on rational determinants are inverse. After
scalar transport, the local isomorphisms inside
$\Sigma$ constructed above take the transported
coefficient complex to $V^\chi$ for the original
coefficient complex $V$. This is exactly the
intertwining identity for the actions inside
$\Sigma$, including the change of convention
by $\alpha$.

Scalar transport itself takes a natural operator
$Z$ to a natural operator $Z^\tau$. Namely,
at a module $M$ first undo the scalar transport
on $M$, apply $Z$ there, then transport back.
The list construction commutes with these
operations by its tensor and coinvariant
description. Thus
\[
              V\longmapsto A_V\, Z^\tau_{V^\chi}\, A_V^{-1}
\]
is a single natural operator, independent of
the chosen coefficient complex. By naturality
for the local isomorphisms inside $\Sigma$ this
is the conjugate of $Z$ on both complexes.
This proves stability for the indicated natural
operator collection. For an operator list confined
to words in the signed operators, one may just
take their linear span, since multiplication
of a word by a scalar does not enlarge the
coefficient conditions. All comparisons for a
chosen collection are understood for that same
collection.

\subsection{Passage to the product and differentiation}

On the product of the stage rings the scalar
automorphisms preserve the map to $U_0$ up to
$\tau_\zeta$. Indeed at each fixed precision
the induced automorphism is the same for all
larger $d$ by construction. The map to $U_0$
is defined by those fixed precisions, using the
finite quotients of $U_0$. Combine scalar
transport and the isomorphisms above into
semilinear maps at the stages. On indices outside
the required ultrafilter member one can use zero
maps in both directions. After scalar extension
to $U_0$ these maps give inverse semilinear
isomorphisms of the indicated complexes, using
$\tau_\zeta$ and its inverse. Indeed the omitted
idempotent of the product of the stage rings
maps to zero. This reasoning also verifies any
single conjugation identity which holds on a
member, even if that member depends on the
operator. For a given off-level index the factor
in the product is $\zeta(\Phi_\nu)^j$ by the
third character property above. Extend the
maps to $U$ by applying $\tau_\zeta$ to the
new scalars. We have therefore obtained
$\tau_\zeta$-semilinear chain isomorphisms on
$Y,Y^o$, denoted by $M,M^o$, with
\begin{equation}\label{tmove09}
             M H_{\nu,j} M^{-1}
                      =\zeta(\Phi_\nu)^j H_{\nu,j}
\end{equation}
and the same formula on the ordinary complex.
The conjugates of all the other operators
are given by the same change of indices on the
two complexes, with scalar coefficients reduced
on the ordinary side when passing to an Artin point.

\begin{prop}\label{twstab09}
For the two complexes and the common operators
specified above the ideals \eqref{testint09}
are stable under $D_\psi$ for every integral
$\psi$ as in condition \ref{afam09}.
\end{prop}
\begin{proof}
If $g:R\to D$ is an Artin point then
$g'=g\circ\tau_\zeta$ has the same residue
kernel, satisfies the inertia equations and
kills $W^i$. There is a $D$-linear isomorphism
$Y_{g'}\to Y_g$ taking $v\otimes a$ to
$M(v)\otimes a$, by semilinearity. Transport
the cycle by its inverse and precompose the
functional by it. This preserves normalization.
In computing the new coefficient of $ZH_{\nu,j}$
the conjugate of $Z$ is followed, in operator
product notation, by the right hand side of
\eqref{tmove09}. Thus by \eqref{tpoint09} the
required eigenvalue is
\[
                    g(\zeta(\Phi_\nu)^j T_{\nu,j})
                                  =g'(T_{\nu,j})
\]
by \eqref{inttw09}. The other multiplication
order gives the other identity. The identical
transport using $M^o$ at the residue gives the
reductions of these new coefficient values
for every $Z$. Hence $g'$ is again an Artin point and
$\tau_\zeta(I_i)\subseteq I_i$.

The first order expansion in the parameter ring is
\begin{equation}\label{twlim09}
        \tau_\zeta(x)-x-p^lD_\psi(x)\in p^{2l}R
                                   \qquad (x\in R).
\end{equation}
For the exponential, the bound at the start
of the section gives valuation at least $2l$
for all terms of order at least two, using
$p$ odd for the quadratic term. Substitution
in \eqref{inttw09} gives exactly \eqref{tw09}
as the linear term, including
$-\psi(F)(1+X)\eta'(X)$ in the chart. This
proves \eqref{twlim09} on polynomials. For a
series use truncation in a finite list. All
substitutions are local, differentiation lowers
the maximal ideal filtration by at most one,
and the ideal $(p^{2l})$ is closed by Krull
intersection there.

For $x\in I_i$ fix any Artin point $g$ at order $i$.
By \eqref{twlim09} and stability under the
substitution,
\[
                      g(D_\psi x)\in p^l g(R) .
\]
Here we cancelled $p^l$ in the Artin ring in
which it is a unit, then used that the remainder
comes from $R$. The image $g(R)$ is a Noetherian
local ring by Proposition~\ref{testfin09} with
the uniform rank identity of
Theorem~\ref{critbetti9}. Its maximal ideal
contains $p$ since $R$ is local of residue
characteristic $p$ and its map onto that image
is surjective. Thus the intersection over $l$
is zero by Krull intersection in $g(R)$. This
proves $D_\psi x\in I_i$.
\end{proof}

The finite rank hypothesis here uses the
horizontal complexes of \S\ref{horiz9} with
the indicated fixed block and singleton data.
For each fixed level the number of tame factors
is bounded. The same reduction applies if the
Artin point itself is required to have
Noetherian image, since $g\circ\tau_\zeta$ has
the same image as $g$. In that case the
differentiation argument does not need a separate
rank identity.

\section{The comparison of Artin points at two levels}\label{kol09}

We next give a sufficient criterion for the
inclusion in Corollary~\ref{lowsat09}. There
are two issues. The action of each new operator
minus its prescribed scalar has to be removed
by a cone. Also a coefficient on the original
complex must still be detected on the final
complex. We first prove the needed statements
about cones. They allow extra operators which
need not commute with each other.

\subsection{Coefficients through successive cones}

Let $D$ be a commutative Noetherian local ring
with residue field $K$. Use an alphabet of
operators with a finite subset $\mathcal U$.
Consider a chain of systems of graded $D$-modules
$M_0^d,\ldots,M_s^d$ with degree preserving
actions of these operators, written as a left
action of the free associative $D$-algebra
$\mathcal A$ on the alphabet. Suppose the
$M_0^d$ are finite $D$-modules. At each step
from $M$ to $N$ require some letter $u\in\mathcal U$
and maps giving
\begin{equation}\label{konseq09}
      M^d\xrightarrow{u}M^d\xrightarrow{h}N^d
                                      \xrightarrow{\partial}M^{d+1}
\end{equation}
exact at the middle two terms, with $h,\partial$
intertwining the actions. All the letters of
$\mathcal U$ commute with the entire alphabet on
each graded module. These conditions hold for
the cohomology sequence of a cone on a commuting
cochain operator, with the other endomorphisms
acting on both copies. Each $N^d$ is finite by
exactness and Noetherianity, inductively.

Use $h_*$ for the composite of the forward
maps from the first system to the last, or the
identity for no steps. Let
$\theta:\mathcal A\to K$ be multiplicative and
additive with the residue map on $D$ and zero
on $\mathcal U$.
\begin{lem}\label{koon09}
Fix a degree $j$.
\begin{enumerate}
\item If $x\in\mathcal A$ acts by zero on
$M_0^d$ for every $d\ge j$, it acts nilpotently
on $M_s^d$ for all such $d$.
\item Suppose $\ell:M_0^j\to D$ is $D$-linear
and kills $u M_0^j$ for every $u\in\mathcal U$.
Suppose $E\in\mathcal A$ has $\theta(E)\ne0$
and acts by zero on $M_s^{j+1}$. There are
$y\in\mathcal A$ with $\theta(y)\ne0$ and a
$D$-linear functional $\ell_s:M_s^j\to D$
killing every $u M_s^j$, such that
\begin{equation}\label{ylift09}
                \ell_s(h_* z)=\ell(yz)
                            \qquad(z\in M_0^j).
\end{equation}
\end{enumerate}
\end{lem}
\begin{proof}
For part 1, if $x^a$ kills $M^d$ and $x^b$
kills $M^{d+1}$, then $x^b N^d$ is contained
in the image of $h$, and $x^a$ kills that image.
This proves the result by induction.

For part 2 use induction on $s$, taking $y=1$
and the given functional when $s=0$. At the last
step suppose $E N^{j+1}=0$. Then
\[
                 E M^{j+1}\subseteq u M^{j+1}
\]
by exactness and equivariance. There exists
$x\in\mathcal A$ killing $M^{j+1}$ with
$\theta(x)\ne0$. Indeed choose a finite
generating column $v$ of $M^{j+1}$ and a matrix
$A$ over $D$ with $E v=u A v$. For a column of
length $n$ evaluate the polynomial
$\det(X I_n-Y A)$ at $E,u$, in the indicated
order, to obtain $x$. The two endomorphisms
commute on this module, so the adjugate identity
gives $x v=0$. Its residue value is
$\theta(E)^n$, also for the empty column.

Apply the induction hypothesis to the preceding
steps with $x$ in place of $E$. This gives a
functional $l$ on $M^j$ killing all
$\mathcal U M^j$, and a noncommutative polynomial $y_0$
of nonzero residue value giving \eqref{ylift09}
there. For $z'\in N^j$ choose $v'\in M^j$
with $h v'=x z'$, possible since
$\partial(x z')=0$. Define
$\ell_s(z')=l(v')$. This is well defined and
linear, since $l$ kills $\ker h=u M^j$.
For any $u'\in\mathcal U$ we can take $u'v'$
for $u'z'$ by commutation, so this functional
kills $u'N^j$. Finally, applying it to $h v$ gives
$l(xv)$. Moving $x$ through the preceding
intertwiners gives \eqref{ylift09} with $y=y_0x$.
The order of these factors matters.
\end{proof}

\begin{cor}\label{koont09}
In part 2, if $v\in M_0^j$ satisfies
\[
          \overline{\ell(a v)}=\theta(a)
                          \qquad(a\in\mathcal A),
\]
then $\ell_s(E h_* v)$ is a unit. Moreover
$h_*v$ has every eigenvalue on individual
letters that $v$ has.
\end{cor}
\begin{proof}
The first residue is $\theta(y)\theta(E)$ by
\eqref{ylift09}, and the second assertion follows
by intertwining.
\end{proof}

\begin{lem}\label{koval09}
Suppose in the version over the field $K$
there are $v'\in M_s^j,\ell':M_s^j\to K$
with $\ell'(a v')=\theta(a)$ for all $a$.
Suppose $P$ in the free algebra over $K$ has
$\theta(P)=1$, kills $M_0^d$ for $d>j$ and
acts on $M_0^j$ by $z\mapsto l(z)v$ where
$l(v)=1$. Then
\[
                         l(a v)=\theta(a)
                                    \qquad\text{for all }a .
\]
\end{lem}
\begin{proof}
The element $l(a v)P-PaP$ kills every $M_0^d$
for $d\ge j$. By part 1 of Lemma~\ref{koon09}
some power kills $M_s^j$. Apply that power to
$v'$ and pair with $\ell'$. The resulting power
of $l(a v)-\theta(a)$ vanishes in the field $K$.
\end{proof}

\subsection{The actual cones in a change of level}

Retain the two complexes at a fixed interval
as in \S\ref{twt09}. Write $R_S,R_T$ as in
\S\ref{lw09} for $S\subseteq T$, and $U_S,U_T$
for their finite variable coefficient rings.
Use the same choices of lists, orientations,
local fields and uniformizers. All uniformizers,
generators and indices at shared moving places
are retained on a common ultrafilter member.
Let $g:R_S\to D$ be a ring map, with $p$ a unit
in $D$. Use $g\pi_{TS}$ at $T$.
For a newly added place $\nu$ and $1\le i\le r$
write
\begin{equation}\label{konew09}
                u_{\nu,i}=(-1)^i
                    (H_{\nu,i}-g(T_{\nu,i})\,1)
\end{equation}
at the lower level, using its signed operators.

For the comparison we can take any collection
of common operators with the following
compatibility. At the finite stages a natural
operator on the larger level restricts to one
on the smaller by inserting the spherical
permutation modules at the new places. Indeed
for a module $V$ at the smaller set $\Sigma_S$
insert
\[
            V\otimes\bigotimes_{\nu\ {\rm new}}
                          A[\GL_r(E_\nu)/K_\nu],
\]
with $K_\nu$ the full integral group and $A$
the stage coefficient ring. Reassociation of the
tensor products identifies its list complex with
the smaller one. This defines a natural operator
on the latter. The restriction commutes with the
new spherical operators, since these are equivariant
endomorphisms on the inserted modules. For the
signed operator at any index outside $T$ its
restriction is precisely that signed operator at
$S$. For other common operators we require the
two actions to agree by this restriction after
the simultaneous coefficient extension described
below.

A useful sufficient condition is to take at $T$
stage operators natural over
$\mathcal O_0/\mathfrak m_{\mathcal O_0}^d$
independently of the parameter values, and at
$S$ their restrictions just described over the
same ground ring. Such operators act linearly
over an extended stage coefficient ring by
naturality for scalar multiplications. They
respect the change of stage ring by naturality
for $V\to V\otimes_A A'$ as a map of modules
over the ground ring, followed by linearity
over $A'$. The list functor itself commutes
with this change by the tensor and coinvariant
presentation. This applies to the signed operators.
The twist conjugates of such ground ring operators
are again of that type, since the stage characters
come by reduction from $\mathbf Z_p^\times$ and
the scalar transport fixes the ground ring.
Only the operators being compared between levels
need this compatibility. Those in the Artin points at
one level may form a larger collection.

\begin{prop}\label{koarith09}
For either the ordinary or the critical complex
the cohomology from the lower level at $g$ to
the upper level at $g\pi_{TS}$ is related by
successive sequences \eqref{konseq09}, one per
new place and index in \eqref{konew09}. Common
operators act as just specified. The letters
$\mathcal U$ are \eqref{konew09} on the first
complex and zero on cohomology of the last.
\end{prop}
\begin{proof}
We describe the coefficient extension, because a
map to $D$ inverting $p$ need not be continuous
on the formal parameters. Over $\mathcal O_0$
form $U_{0,*}$ from $U_{0,S}$ by adjoining just
the shifted characteristic coefficients of the
new places as power series variables. There are
local homomorphisms
\[
           U_{0,S}\longrightarrow U_{0,*}
                          \longleftarrow U_{0,T}.
\]
The right one sets the new $\eta$'s to zero and
maps the new $s_{\nu,i}$ to $(-1)^iT_{\nu,i}$.
All shared data are unchanged. The middle ring
is a finite variable subring of $R_S$ under
the chosen coefficient embedding. Its homomorphism
to $D$ is the restriction of $g$. In particular
no new evaluation of infinite series in $D$ has
been made. Use reductions modulo the $d$-th powers
of the respective maximal ideals in this diagram.
The ultralimit maps to the coefficient rings commute
with the diagram by reduction at every fixed
precision and finiteness of the quotients over
$\mathcal O_0$.

Apply Corollary~\ref{arbc9} to both level
complexes in this common diagram, then pass
to $D$. The stages on each side have the fixed
block and bounded number of moving places of
\S\ref{horiz9}. The condition $p^{2d}\mid q-1$
holds at each moving place at fixed $d$ on a
member. All prescribed local systems, including
the roots, agree at shared places after these
maps. The coefficient comparison therefore gives
homotopy equivalences on the two sides with
their respective extended stage constructions.
The induced cohomology maps intertwine the common
operators. Indeed the comparison map \eqref{natchange9}
is natural for those operators by the specified
coefficient compatibility. The use of the ordinary
complex here is the singleton case of the same
comparison. Both cases allow the additional
operators by the observation after
Proposition~\ref{nftensor9}.

At a new place in the right-hand construction
$\eta=0$, so Proposition~\ref{chartzero9}
identifies the local coefficient with the
spherical permutation module. Here $q=1$ in the
stage ring and $2$ is a unit. The symmetric Koszul operator
$S_i-s_{\nu,i}$ becomes the spherical operator
of the positive diagonal matrix minus
$(-1)^i T_{\nu,i}$. Since $q^{\binom i2}=1$ in
the stage ring, this is exactly the signed
difference of \eqref{konew09} after passing to
$D$. The identification is equivariant and
natural, so all common operators act through
their restriction. Thus the right-hand complex
is obtained from the left by the indicated
Koszul operators. Here we bring the new factors last.
Interchanging adjacent factors in degrees $a,b$
uses the sign $(-1)^{ab}$, which intertwines the
two total differentials and all diagonal degree
zero operators. Products over the stages and
extension to $D$ preserve this description since
each cone uses finite direct sums, and the list
of new places and Koszul operators is fixed. The cone of a Koszul operator
is taken with exact triangle
\[
                   X\xrightarrow{u}X
                      \longrightarrow\operatorname{Cone}(u)
                                      \longrightarrow X[1].
\]
The other operators commute with $u$ on the
extended stages and act diagonally on the two
copies. In particular at the new places the
mutual commutation follows from the spherical
calculation in \S\ref{flagchains9}. Thus the
cohomology sequences give \eqref{konseq09},
allowing the endpoint isomorphisms to identify
the corresponding cohomology. Finally each
Koszul operator acts null homotopically after its
cone, by the Koszul homotopy using its exterior
generator, also after later cones with the
total grading sign. This proves the assertion.
\end{proof}

\subsection{The inclusion at all orders}

We state the hypotheses needed on the two selected
summands. This gives an application of the preceding
lemmas in which the coefficient over the generic
ring downstairs need not extend as a functional
on the entire upper complex by scalar extension.

\begin{thm}\label{koanti09}
Use \S\ref{twt09} and Proposition~\ref{koarith09}.
Retain the ordinary presentation and level
hypotheses of Proposition~\ref{loword09}.
The operators at each level are closed under forming
words and contain the chosen restrictions. Work
in the same degree $j$ at both levels and on
both types of complexes. Assume the following.
\begin{enumerate}
\item Use the generic conclusions of
Propositions~\ref{testchart09} and \ref{testproj09}
for both levels. At $S$ write $\gamma:R_S\to D$
for the resulting generic map, $D/wD=K$,
$K=\operatorname{Frac}(R_S/J_S)$. Use its
critical coefficient over $D$ and ordinary one
over $K$ from Proposition~\ref{testproj09}.
On degree $j$ cohomology of the ordinary complex
over $K$, write $v_0,l_0$ for the class and
functional giving that ordinary coefficient.
There is a polynomial in the signed operators
over $K$ inducing $z\mapsto l_0(z)v_0$ in
degree $j$ and zero in higher degrees.
\item At $T$ let $\mathfrak q=\pi_{TS}^{-1}J_S$.
Use also a summand as in the first assertion
of Proposition~\ref{testproj09} at this prime,
with notation $L',D'=L'/I',\gamma',e'$ and
$w'$ there. Assume the intersection hypothesis
of part 2 of Proposition~\ref{testchart09}.
Assume a homomorphism $\varphi:L'\to D$
lifting $\gamma\pi_{TS}$ on $U_T$.
\item Choose common operators as in
Proposition~\ref{koarith09} including all signed
operators off $T$, such that $e'$ is a polynomial
in the upper members with coefficients in $L'$,
as a cochain map up to homotopy over $L'$.
On the ordinary complex at $T$ over $K$ via
$\bar\gamma\pi_{TS}$, there is a normalized
class and functional in degree $j$ whose values
on polynomials in the common upper operators
are given by a character $\theta$, meaning a
$K$-algebra homomorphism on the free algebra.
Its values on the signed operators are the
corresponding signed parameters under
$\bar\gamma\pi_{TS}$. The polynomial for $e'$,
with coefficients mapped by $\varphi$ and
reduced in $K$, has nonzero value under
$\theta$.
\end{enumerate}
Then for every $i$,
\[
             \pi_{TS} I_{X,i}(T)\ \subseteq I_{X,i}(S).
\]
In particular division at $\mathfrak q$ and
\eqref{alev09} both hold.
\end{thm}

\begin{proof}
First consider the ordinary systems at the two
levels over $K$. Use the free algebra on the
common operator indices and the Koszul operators
\eqref{konew09}. Extend $\theta$ by zero on
the latter. It still gives all polynomial
values of the upper ordinary class and functional,
since the Koszul operators act by zero there. The lower
projector polynomial of part 1 can be written
in this algebra. Indeed every signed operator
which has become a moving operator is expressed
as its value plus $(-1)^i u_{\nu,i}$.
The others are common operators. This rewritten
polynomial has $\theta$-value one. Its evaluation
there is just substitution of the lower signed
parameters. On the lower ordinary coefficient
such substitution gives the pairing with the
polynomial by \eqref{tpoint09}, which is one for
the stated projector. Apply Lemma~\ref{koval09}
and Proposition~\ref{koarith09}. The result is
\begin{equation}\label{koredeq09}
                     l_0(a v_0)=\theta(a)
\end{equation}
for every polynomial $a$ in the combined alphabet
over $K$.

Now take the critical systems over $D$ via
$\gamma,\gamma\pi_{TS}$. Their lower cohomology
modules are finite over $D$. Indeed
\eqref{rankform9} makes $t_ds_d$ act by a unit
on degree $d$ cohomology. The image of cycles
under $s_d$ is a submodule of a finite free
$D$-module, hence finite by Noetherianity.
Applying $t_d$ to that image and passing to
classes surjects onto cohomology. Use the rank
identity of Theorem~\ref{critbetti9} here.

Write $v,\ell$ for the lower critical class and
functional given by the summand. They are right
and left eigenvectors for every signed operator
in the sense that
\[
                H v=c_H v,\qquad
                \ell H=c_H\ell
\]
on cohomology, with $c_H$ the image under
$\gamma$ of the corresponding variable.
Indeed the inclusion and projection in
Proposition~\ref{testproj09} identify the
projector image with the free rank one module
$D$. The signed operator commutes with the
projector and acts on that image by $c_H$.
The functional factors through that projector.
In particular $\ell$ kills the images of the
new Koszul operators. For every polynomial $a$
over $D$ the pairing $\ell(a v)$ reduces to
$l_0(\bar a v_0)$, because at the lower level
the reductions of the critical coefficient values
are the ordinary ones on the entire operator
collection. This applies to words in the
restricted operators and the signed operators,
hence also to the new Koszul operators. Together with
\eqref{koredeq09} it gives the residue hypothesis
of Corollary~\ref{koont09}.

Use the polynomial for $e'$ with its coefficients
mapped by $\varphi$ for $E$ in that corollary.
It kills degree $j+1$ of the upper critical
cohomology, since it factors through the base
change of the selected upper summand, which
has split acyclic terms above $j$ by the proof
of \eqref{testcok09}. Therefore the upper class
$v'=h_*v$ admits a functional $l'$ with
\[
                    l'(E v')\in D^\times,\qquad
                    H v'=c_H v'
\]
for every common signed $H$. The latter assertion
uses the common operators in the sequences
\eqref{konseq09}.

By \eqref{testcok09} the image of $E$ in degree
$j$ is killed by $\varphi(I')$. The unit pairing
implies $\varphi(I')=0$. Thus we have a map
$\bar\varphi:D'\to D$. On the same image
each signed operator off $T$ acts by
$\bar\varphi\gamma'(T_{\nu,i})$, since $E$
is the projector on this summand after base
change and commutes with the operator. Compare
the two evaluations of $l'(E H v')$ and cancel
the unit. We obtain
\[
                 \bar\varphi\gamma'(T_{\nu,i})
                          =\gamma\pi_{TS}(T_{\nu,i}).
\]
The maps already agree on $U_T$. Both carry
$J_T$ into $wD$ since $\bar\varphi(w')=w$ and
$\pi_{TS}(J_T)\subseteq J_S$. They agree on
$R_T$ by Lemma~\ref{ptfinite09} and separation
of $D$. Part 2 of Proposition~\ref{testchart09}
gives division at $\mathfrak q$ and identifies
$I_{X,i}(T)$ with the inverse image of
$(w')^iD'$. Apply $\bar\varphi$ and use
\eqref{genpre09} at $S$ to obtain the inclusion.
Finally apply Corollary~\ref{lowsat09}.
\end{proof}

The use of the upper polynomial $E$ in
Lemma~\ref{koon09} only needs its vanishing
one degree above $j$. The argument
giving \eqref{koredeq09} uses the vanishing of
the lower ordinary projector in every degree
above $j$. The ordinary character hypothesis on
the chosen common operators is essential for
the argument with powers of a polynomial.

\section{A common polynomial projector}\label{pm09}

The compatibility condition of Theorem~\ref{koanti09}
requires a polynomial acting on several complexes at
once. We give a construction using the sum of the
ranks of finitely many matrices over a residue field.
Its hypotheses on the operators allow noncommuting
letters. We then explain which spectral information
suffices for the selected ordinary and critical
summands to give the charts of \S\ref{testa09}.

\subsection{Finite models after inverting the residue characteristic}

Let $(B,\mathfrak m,k)$ be a Noetherian local ring.
Use cohomological degrees, writing $Y_k$ for the
complex obtained by tensoring the terms of $Y$ with
$k$. A complex of finite free modules over $B$ is
minimal if all its differentials vanish modulo
$\mathfrak m$.

\begin{lem}\label{pmff09}
Suppose $Y$ is bounded above and has
\eqref{rankform9} with $c$ invertible in every
degree. Then $Y$ is homotopy equivalent to a
bounded above minimal complex $P$ of finite free
$B$-modules. Its rank in degree $i$ is
$\dim_k H^i(Y_k)$. In particular $P$ is bounded
if $H^i(Y_k)=0$ for all sufficiently negative $i$.
All the homotopy identities hold after arbitrary
extension of scalars.
\end{lem}
\begin{proof}
Divide by $c$ to take $c=1$. First $H^i(Y)$ is
finite over $B$. For the cycles $Z^i$, the module
$s_i Z^i$ is finite since it is contained in a finite
free module and $B$ is Noetherian. The composite
of $t_i$ with the map to cohomology is defined on
this module and surjects by \eqref{rankform9}.

Construct a map $f:F\to Y$ with $F$ bounded above
and finite free in each degree. At the start take
$F=0$. Work downwards from the upper bound of $Y$.
At the step for $i$ we have defined $F$ above $i$,
using zero elsewhere. Write the cone differential as
\[
            (y,x)\longmapsto (d_Yy+f x,-d_Fx).
\]
Its cohomology is zero above $i$ and finite in all
degrees by the exact sequence of the cone. Choose
finitely many cycles $(y_s,x_s)$ generating its
degree $i$ cohomology. Take $F^i$ free on symbols
$b_s$, with $f b_s=y_s$ and $d_F b_s=-x_s$.
The two cycle equations give the cochain map
condition and $d_F^2=0$. The cone now has these
cycles as boundaries with all terms and differentials
in degrees $\ge i$ unchanged. Continuing gives
an acyclic cone $C$ since each degree and its
two adjacent differentials stabilize.

The cone still satisfies \eqref{rankform9}.
Indeed extend the maps $a_i,b_i$ by zero on the
second summand of the cone and use their original
values in the first summand. The remaining matrix
has upper left block $t_i s_i$. All other blocks
factor through a finite free source or target
summand. This argument concerns the maps denoted
$a_i,b_i$ in \eqref{rankform9}, independent of
the chosen bases of $F$.

We show that an acyclic bounded above complex
with this identity is contractible. At its top
degree $i$ we have $1=d a_i+t_i s_i$ with $d$
surjective. Lift $t_i$ through $d$ using the finite
free module. Adding this lift times $s_i$ to $a_i$
gives a section. Split off the corresponding
two-term identity complex. On the remaining
complex the identity \eqref{rankform9} persists
by precomposing with the inclusion and postcomposing
with the projection in the respective degrees.
Repeat downwards. Each degree is affected only
by the steps with top degrees $i+1,i$ for that
degree $i$, so the sum of the contractions is
defined in every degree. Thus $C$ is contractible.
In the same cone convention the lower
left block of a contraction is a map $g:Y\to F$.
The lower left block equation gives $d_F g=g d_Y$
and the diagonal equations give $fg\simeq1$ and
$gf\simeq1$.

Finally whenever a differential of $F$ has a unit
entry use changes of bases to isolate a $1$ in
a row and column of zeros elsewhere. The adjacent
differentials have zero components to and from the
isolated pair by $d^2=0$. Remove this contractible
pair and continue downwards. Each modification
below a processed differential preserves its
vanishing modulo $\mathfrak m$. The process is
again finite in each fixed degree and gives $P$.
All splittings and homotopies are identities of
linear maps, hence survive tensoring. Reduction
modulo $\mathfrak m$ gives the rank formula by
minimality.
\end{proof}

In particular Theorem~\ref{critbetti9} applies
to give bounded models of this kind for its
complexes over every such $B$ in which $p$ is a
unit. The upper bound follows from the negative
of the list degree and the finite coefficient
range. Proposition~\ref{highnull9} supplies the
lower bound on cohomology after passing to $k$.
This reasoning requires no freeness of the product
of the infinite list modules over a parameter ring.

\subsection{Choosing the projector on all the complexes}

Assume from now on that $B$ is complete. Let
$Y_a$, for a finite index set, satisfy
Lemma~\ref{pmff09} with bounded minimal models.
Let a monoid $\mathcal M$ act by cochain maps on
each complex, with the same order of multiplication.
It suffices to have the monoid identities up to
homotopy. A polynomial means an element of
$B[\mathcal M]$, a finite linear combination
of monoid elements. For a character
$\theta:\mathcal M\to k$ of multiplicative
monoids with $\theta(1)=1$, also write $\theta$
for the map $B[\mathcal M]\to k$ obtained by
reducing coefficients.

\begin{prop}\label{pme09}
There is one polynomial $e$ with $\theta(e)=1$,
and for every $a$ a bounded minimal complex $Q_a$
of finite free modules with maps
\[
       Q_a\xrightarrow{\iota_a}Y_a
                 \xrightarrow{\rho_a}Q_a,\qquad
       \rho_a\iota_a\simeq1,\quad
       \iota_a\rho_a\simeq e_{Y_a},
\]
such that $\rho_a z_{Y_a}\iota_a$ is an
isomorphism of complexes for every polynomial
$z$ with $\theta(z)\ne0$. If some such $z$ acts
by zero on the entire cohomology of $(Y_a)_k$,
then $Q_a=0$ and $e_{Y_a}\simeq0$.
\end{prop}
\begin{proof}
Write $P_a$ for the minimal models. Transfer
each polynomial to an endomorphism of each
$P_a$ by the equivalences of Lemma~\ref{pmff09}.
Modulo $\mathfrak m$ this gives an actual algebra
action on
\[
                   V=\bigoplus_{a,i}P_a^i\otimes_B k
\]
because any null homotopic map on a minimal
complex reduces to zero. Among polynomials of
value one choose $x$ of least rank on $V$.
Since $x^2$ also has value one, $x$ maps
$\operatorname{im}x$ bijectively to itself.
Thus $V=\ker x\oplus\operatorname{im}x$.
There is a polynomial in $x$ acting by zero
on the first summand and by one on the second,
with value one under $\theta$. Indeed if $h$
is the characteristic polynomial on the image
(take $h=1$ in dimension zero), $h(0)\ne0$.
Take a polynomial in an indeterminate $t$ that
is $0$ modulo $t$ and $1$ modulo $(t-1)h(t)$,
using coprimality, and lift its coefficients
to $B$. The desired property follows by the
characteristic equation. Call the resulting
polynomial $e_0$. For any $z$ as in the statement,
$e_0 z e_0$ has nonzero value and hence at least
the minimal rank by rescaling. It is therefore
invertible on $\operatorname{im}e_0$, including
in each component of the direct sum.

Next we lift $e_0$ to a \emph{finite}
polynomial valid on all the complexes. Choose
cochain representatives $E_a$ for $e_0$ on
$P_a$. Replace each simultaneously by
$3E_a^2-2E_a^3$ and iterate. The difference
from the previous matrix is divisible by
$E_a^2-E_a$ as a polynomial and the new
idempotence error is divisible by
$(E_a^2-E_a)^2$. The initial error has entries
in $\mathfrak m$, so the limits $F_a$ exist,
are cochain maps, and are idempotent with
the same reductions. In the finite $B$-module
\[
             k\ \oplus\ \bigoplus_a
                   \operatorname{End}_{\rm ch}(P_a)
\]
take the submodule of tuples consisting of
the value of a polynomial and representatives
of its actions up to homotopy on the $P_a$.
Here the cochain endomorphism modules are finite
since they are submodules of a finite sum of
matrix spaces. The indicated
submodule is closed by Krull intersection applied
to the quotient. All tuples in the iteration,
with first coordinate one, belong to it since
transfer respects products up to homotopy.
The limiting tuple therefore belongs to it,
giving the common polynomial $e$.

Take the direct summands $F_a P_a$. Their terms
are finite free since a finite projective module
over a local ring is free. The summands
are minimal because their differentials reduce to
zero. Inclusion and projection followed by
transport to $Y_a$ give the asserted maps.
The compressed action of $z$ is invertible
modulo $\mathfrak m$ in each degree by the
minimal rank property. Its determinant in each
degree is a unit, so the inverses give an inverse
cochain map. If $z$ kills the indicated cohomology,
the invertible compressed map reduces to zero,
so the summand vanishes.
\end{proof}

All maps in this construction can be tensored
to quotient rings. In particular they give the
same polynomial reduced modulo any proper ideal.
The invertibility assertion for a polynomial
over a quotient follows by lifting its coefficients.
If the monoid commutes up to homotopy with the
signed operators then so does $e$. No commutation
between other operators is required.

\section{Completing the parameter ring at an ordinary prime}\label{nh09}

We now construct the complete coefficient ring for
Proposition~\ref{pme09}. There are two separate
requirements. A chosen local factor of the ordinary
algebra should be a quotient of this coefficient
ring. Maps into local Artin rings and the generic maps at smaller
levels must lift to the coefficient ring before
taking this quotient.

\subsection{The local factor}

Retain $R,U$ from \S\ref{testa09}. In the next
proposition only the map $U\to R$ and the listed
ring properties matter. Let $N\subseteq\mathfrak q$
be ideals of $R$, with $\mathfrak q$ prime and
$E=R/N$ finite over $U$. Write
\[
 P=\mathfrak q\cap U,\qquad
 k_0=\kappa(P),\qquad k=\kappa(\mathfrak q),\qquad
 E_* = E_{\mathfrak q}.
\]
Here and below we write the same prime as a
subscript for its image in a quotient. Assume
$U$ Noetherian and $\operatorname{char}k=0$.
In particular $k/k_0$ is finite separable.
Use the relative tangent condition
\begin{equation}\label{nhder09}
                  \operatorname{Der}_U(E,k)=0 ,
\end{equation}
with the given residue map as action.

\begin{prop}\label{nhloc09}
Under \eqref{nhder09} there is a complete
Noetherian local ring $B$ flat over $U$, with
maximal ideal $PB$ and residue field $k$, with
the following properties.
\begin{enumerate}
\item For any complete separated local ring $D$
in its maximal ideal topology, a homomorphism
$U\to D$ with residue kernel $P$ and an embedding
$k\to k_D$ extending the resulting map of $k_0$
extend uniquely to a local map $B\to D$ with
that residue map.
\item The algebra $B\otimes_U E$ has a direct
factor $H$ selected by the multiplication map
to $k$. The map $B\to H$ is surjective and
$H=\widehat{E_*}$ canonically as an $E_*$-algebra.
For $N\subseteq J\subseteq\mathfrak q$ one has
\begin{equation}\label{nhring09}
          H/JH \simeq \widehat{(R/J)_{\mathfrak q}}
\end{equation}
where $JH$ denotes extension along $R\to H$.
\item If $U_P$ is regular local then so is $B$.
An element $W\in P$ outside $P^2 U_P$ stays
outside $(PB)^2$. If $(R/J)_{\mathfrak q}$ is
regular local, \eqref{nhring09} is a regular
local domain and faithfully flat over
$(R/J)_{\mathfrak q}$.
\end{enumerate}
\end{prop}
\begin{proof}
First $E_*/PE_*$ is artinian local, being a
local factor of a finite-dimensional $k_0$-algebra.
It has residue $k$. Choose a primitive element
$\alpha$ of the finite separable extension $k/k_0$.

Lift $\alpha$ to a root of its minimal polynomial
in $E_*/PE_*$. For this and all uses below, a
simple residue root over a complete separated
local ring lifts uniquely. Starting at any lift
$x$, the derivative of the polynomial $f$ is a
unit there. Replace $x$ by $x-f(x)/f'(x)$.
The error lies in the square of the previous
error ideal by Taylor expansion, so the iterates
converge to a root. For two lifts the divided
difference is a unit because it reduces to the
derivative at the common root. This proves
uniqueness. The artinian ring here is complete
since its maximal ideal is nilpotent.

The lift gives a coefficient field $k$ in the
local fibre. If the maximal ideal $\mathfrak r$
of that fibre were nonzero, take a nonzero
$k$-linear functional on
$\mathfrak r/\mathfrak r^2$, nonzero by Nakayama.
Extend it by zero on $k$. The product rule for
the residue action follows by multiplying two
expressions in $k+\mathfrak r$. This gives a
nonzero derivation on $E$ over $U$ by composition,
since the fibre is obtained by localization
and quotient and the derivative of an inverse
is determined by the original element. Hence
\begin{equation}\label{nhres09}
                       E_*/PE_*=k .
\end{equation}
Conversely any relative derivation extends to
$E_*$ and kills $PE_*$, so \eqref{nhres09}
implies \eqref{nhder09} by separability.
If vanishing is known with target $R/\mathfrak q$
instead of $k$, use finite $U$-module generators
of $E$ to clear the denominators of all values
by a single nonzero element of $R/\mathfrak q$.
Indeed a relative derivation is $U$-linear.

Lift the monic minimal polynomial of $\alpha$
to a monic polynomial $f$ of the same degree
over $U_P$. Put
\[
                B=\widehat{U_P}[Z]/(f).
\]
This ring is finite free over the completion
using the powers of $Z$ below $\deg f$.
It is complete for $PB$ and has residue $k$
modulo that ideal. Elements invertible there
are invertible in $B$, by a geometric series,
so it is local. The completion of a Noetherian
local ring is Noetherian and flat, giving the
same assertions here for $B$ and its map from
$U$ by localization and finite freeness.
The map to $D$ extends over $U_P$ by the
residue condition, hence continuously over its
completion, and there is a unique root of $f$
in $D$ reducing to the chosen image of $\alpha$.
This gives part 1 since any local extension
is continuous.

Write $C=B\otimes_U E$ and let
$C\to k$ use the residue map on both factors.
Modulo $PB$, the algebra $C$ becomes
$k\otimes_{k_0}(k_0\otimes_U E)$.
A finite-dimensional commutative algebra over a
field is the product of its local factors.
Thus in the second
tensor factor choose the factor \eqref{nhres09}.
In $k\otimes_{k_0}k$ the multiplication map
selects a direct factor equal to $k$, since
over $k$ the minimal polynomial splits off
$Z-\alpha$ coprimely. Altogether the selected
factor of $C/PC$ is just $k$.

The finite $B$-module $C$ is complete and
separated for $PC$. Completeness follows by
lifting successive corrections through a finite
free presentation and separation by Krull
intersection. Lift the idempotent of the selected
factor uniquely to an idempotent $\epsilon$
of $C$ by the iteration of
Proposition~\ref{pme09}. For uniqueness, two
such lifts $e,e'$ satisfy
$(e-e')(e+e'-1)=0$, where the second factor
reduces to an involution and hence is a unit.
Let $H=\epsilon C$ with identity $\epsilon$.
Then $B\to H$ is surjective by Nakayama since
$H/PH=k$ is generated by its identity.
It is complete local with maximal ideal $PH$.

The local map $E_*\to H$ extends to
$\widehat{E_*}$. Conversely part 1 applied to
$\widehat{E_*}$ gives a local map
$B\to\widehat{E_*}$ with the specified residue
identification. Together with $E\to\widehat{E_*}$
it defines a map from $C$ sending $\epsilon$
to one since its residue is one and the target
is local. This gives a map from $H$.
The composites are identities, by density of
$E_*$ on one side and by uniqueness in part 1
and surjectivity of $B\to H$ on the other.
Completion commutes with the quotient here
because $E_*$ is Noetherian and the modules
are finite
\cite[Lemma~10.97.1]{StCmp09}. This proves
part 2.

For the regularity statements use
\cite[\S15.45, opening paragraph and
Lemma~15.45.4]{StDim9} for the Noetherian local
rings $U_P$ and $(R/J)_{\mathfrak q}$, and
\cite[Lemma~10.97.3]{StCmp09} for faithful
flatness. In the case of $B$ write $A=\widehat{U_P}$
and $\mathfrak p=PA$. In each degree the natural
map
\[
     (\mathfrak p^i/\mathfrak p^{i+1})
       \otimes_{k_0}k
                 \ \longrightarrow\
               (PB)^i/(PB)^{i+1}
\]
is an isomorphism by freeness. Thus the dimensions
of the cotangent spaces agree, as do the lengths
of the quotients by every positive power of the
maximal ideals, using the respective local rings
for lengths. Equality of lengths gives equality
of dimensions by \cite[Proposition~10.60.9]{StHeight09}.
This proves regularity of $B$. The assertion on
$W$ follows by faithful flatness of completion
and the displayed isomorphism in degree one.
The domain assertion uses
\cite[Lemma~10.106.2]{StReg9}.
\end{proof}

For $U$ a power series ring with $W$ one of
the variables, $W\in P$ implies $W\notin P^2U_P$.
The formal derivative with respect to $W$ extends
to the localization and takes $P^2U_P$ into
$PU_P$, whereas the derivative of $W$ is one.
In our setting let $\mathcal O$ be a complete discrete
valuation ring with uniformizer $\varpi$. Then
$\mathcal O[[X_1,\ldots,X_d]]$ is a Noetherian local ring.
Its maximal ideal is generated by the $d+1$ elements
$\varpi,X_1,\ldots,X_d$, so its dimension is at most $d+1$ by
Krull's height theorem. The chain
$(0)\subset(X_1)\subset\cdots\subset(X_1,\ldots,X_d)\subset
(\varpi,X_1,\ldots,X_d)$ consists of distinct primes, since each
quotient is a domain, so the dimension is $d+1$. Hence the ring is
regular. Its localizations are regular by
\cite[Lemma~10.110.6]{StReg9}. For a Cohen ring
$\mathcal O$ see also \cite[Remark~10.160.9]{StReg9}.

\subsection{Maps to the rings used in a change of level}

The following consequences of Proposition~\ref{nhloc09}
will be useful. Let $\mathfrak a\subseteq U$
be the ideal of any prescriptions imposed on the
coefficient ring, contained in $J\cap U$, and
take $L=B/\mathfrak aB$.

\begin{cor}\label{nhtest09}
Use the hypotheses of Proposition~\ref{nhloc09}.
Suppose $(R/J)_{\mathfrak q}$ is regular local.
The ordinary quotient $D_0=H/JH$ is a quotient
of $L$ satisfying the intersection condition
in part 2 of Proposition~\ref{testchart09} when
$J$ is prime. At $\mathfrak q=J$ it is
$K=\operatorname{Frac}(R/J)$.
\begin{enumerate}
\item If $g:R\to D_g$ is a map to a local Artin
ring with residue kernel $\mathfrak q$ killing
$\mathfrak a$, there is a local map $L\to D_g$
agreeing with $g$ on $U$, with the given embedding
of $k$ on residues.
\item At levels $S\subseteq T$, use the construction
for $R=R_T$, $J=J_T$,
$\mathfrak q=\pi_{TS}^{-1}J_S$ and
$\mathfrak a=\mathfrak a_T$. Let
$\gamma:R_S\to D$ be the generic map in
Theorem~\ref{koanti09}, killing
$\mathfrak a_S$, and assume
$\pi_{TS}\mathfrak a_T\subseteq
\mathfrak a_S R_S$. Then the lift
$\varphi:L\to D$ required there exists as a
local map, with the given identification of
residue fields. Here $L$ is the ring denoted
$L'$ at $T$ in that theorem.
\end{enumerate}
\end{cor}
\begin{proof}
The first assertion follows by \eqref{nhring09}
and faithful flatness, using the contraction
argument of Proposition~\ref{testchart09}.
At $J$ the ring to be completed is already a
field. For part 1 the residue map gives an
embedding of the fraction field of
$R/\mathfrak q$ into the residue field of
$D_g$, and $D_g$ is complete and separated by
nilpotence of its maximal ideal. Apply part 1
of Proposition~\ref{nhloc09} and pass to the
quotient by $\mathfrak a$. In part 2 the map
$\gamma\pi_{TS}$ has residue kernel
$\mathfrak q$ because $D/wD$ is the field
$\operatorname{Frac}(R_S/J_S)$ and $D$ is
local. The induced map on residue fields is
an isomorphism by surjectivity of $\pi_{TS}$.
As $D$ is complete and separated, the same
lifting property applies. The condition on
$\mathfrak a_T$ ensures that the lift factors
through $L$. It holds in particular for common
prescriptions on the unchanged variables,
together with any additional relations in the
ideal of the new inertia variables, since
decreasing level sets the latter variables
to zero.
\end{proof}

To include several orderings of the character
variables in the same construction, let $J_0$
be the ordinary kernel before any extra
prescriptions. Assume $R/J_0$ finite over $U$.
For finitely many automorphisms $\sigma$ of
$R$, including the identity, acting on the
image of $U$ modulo $J_0$ by automorphisms of
$U$, set $N=\bigcap_\sigma \sigma^{-1}J_0$.
Precisely, for each $\sigma$ there should be
$\sigma_U\in\operatorname{Aut}(U)$ such that
$\sigma(u)-\sigma_U(u)\in J_0$ in $R$ for
every $u\in U$. Then $R/N$ embeds as a
$U$-module into the direct sum of the finitely
many $R/J_0$ with these twisted actions. It is
finite since $U$ is Noetherian. In this version
\eqref{nhder09} must hold for $R/N$ at the
prime in question. When only one ordering is
needed one may take $N=J_0$.

\section{An ordinary resolution from a separating operator}\label{orpr09}

We combine the last two constructions. The key
point is to recover scalar action on the selected
cohomology even though the projection need not
commute with the entire algebra of operators.

We will also use Proposition~\ref{pme09} when
the complexes are defined over possibly different
proper quotients $B_a$ of $B$ with their common
residue field $k$, including $B$ itself. The
polynomial is still over $B$. To see this take
the minimal models over each $B_a$. All the
matrix spaces in the proof are finite over $B$,
and the maximal ideal of each $B_a$ is the
image of that of $B$. Thus the same minimum of
residual ranks, polynomial iteration and closed
submodule proof apply verbatim. In this form
the ordinary complex may already have been
reduced modulo $W$ and the comparison cone
may only be defined after further reductions.

\subsection{The ordinary hypotheses}

Use Proposition~\ref{nhloc09} with
$N\subseteq J_0\subseteq\mathfrak q$,
where $S=R/J_0$ is the domain of ordinary
operators before imposing additional weight
conditions. Assume $W\in J_0$, and put
\[
     A=S_{\mathfrak q},\qquad
     B_0=B/WB,\qquad
     H_0=H/J_0 H=\widehat A,\qquad
     K_0=\operatorname{Frac}(S).
\]
Assume $A$ regular local. Thus $H_0$ is a
domain and the map $B_0\to H_0$ is surjective.
We use the complexes of \S\ref{testa09}.
Let $\mathcal M$ be a monoid of operators
including the signed operators and use
$\mathcal P=U[\mathcal M]$. We may work
with the free monoid on the chosen letters
and impose operator relations only through
their actions. Assume a character
\begin{equation}\label{ortheta09}
                 \Theta:\mathcal P\to A
\end{equation}
over $U$, taking the signed operators to
the images of their corresponding variables
in $S$. Its reduction to $k$ is denoted by
$\theta$. We have $S\subseteq\Theta(\mathcal P)$.
Indeed $S$ is finite over $U$ and every
element of $S$ is polynomial in finitely
many of the signed variables over $U$ by
the finite-list argument of
Lemma~\ref{testpower09}.

We impose three spectral conditions on the
ordinary complex $Y^o$, in a fixed degree $j$.

\begin{enumerate}
\item\label{orge09} In degree $j$ over $K_0$
there is a cycle and normalized functional
giving the values $\Theta$ on $\mathcal P$,
via $A\subset K_0$.
\item\label{orsep09} There is $u\in\mathcal P$
with $\theta(u)\ne0$ such that on the
cohomology of $Y^o_{U/(W)}$,
\begin{equation}\label{orsand09}
    u^2=0\ \text{in degrees }i\ne j,\qquad
    u z u=0\ \text{in degree }j
                       \quad(z\in\ker\Theta).
\end{equation}
\item\label{orlin09} In degree $j$ on the
cohomology of $Y^o_k$ some $z\in k[\mathcal M]$
with $\theta(z)\ne0$ has rank at most one.
This may also be verified over an extension
of $k$, with the polynomial and $\theta$ over
that extension.
\end{enumerate}
Here the second condition concerns cohomology
over an entire ring, not only on fields.
For our condition it suffices instead to have
\eqref{orsand09} after extension to $R/(W)$
when $U/(W)\to R/(W)$ has a ring retraction,
as it does by setting the additional shifted
variables to zero. The maps of the two complexes
induced by extension and that retraction give
the identity on composing and intertwine each
operator from $U$.

\begin{lem}\label{orthetamake09}
Suppose $Y^o$ satisfies \eqref{rankform9}
in degree $j$ over $U$ with scalar a power
of $p$, and $p\notin\mathfrak q$. Assume the
operators in $\mathcal M$ commute with the
signed operators on the generic cohomology.
Suppose there is a polynomial in the signed
operators over $K_0$ acting in degree $j$ on
$Y^o_{K_0}$ as a rank-one projection onto a
line with the designated signed eigenvalues.
Then \eqref{ortheta09} and condition
\ref{orge09} hold.
\end{lem}
\begin{proof}
Every letter preserves that line by commutation
with its projector. Thus the scalars of the
letters give a homomorphism to $K_0$. A basis
vector and its coordinate functional after
projection give the required normalized
coefficient. They lift to a cycle and a
functional on cochains killing boundaries by
linear algebra over a field.

The image of $\mathcal P$ is a finite $U$-module.
In fact compress all words to $s_j Z^j t_j$
in \eqref{rankform9}, as in
Proposition~\ref{testfin09}. Every linear
relation on these matrices holds on cohomology
over $K_0$, since the scalar in the identity
is invertible there, and hence holds for the
values. The image is therefore a quotient of
a submodule of a finite free $U$-module.
Every element of the image is integral over
$U$ by applying the determinant argument to
its multiplication on this finite module.
In particular it is integral over $A$. Since
$A$ is regular local it is factorial
\cite[Tag 0AG0]{StUfd9}, hence integrally
closed. Thus all the
values lie in $A$.
\end{proof}

In this application finiteness of $S$ over
$U$ already follows from the signed line and
Proposition~\ref{testfin09}, with the ordinary
complex used at the map $R\to K_0$, whenever
the ordinary presentation there is used.
For that application the coefficient satisfies
\eqref{tpoint09} on any larger set of operators.
Indeed the signed operators commute with the
rank-one projection and act on its image by
the prescribed scalars. Hence the basis vector
and the functional after projection are both
eigenvectors, on the appropriate sides.

\subsection{Compression and scalar action}

For the rest of this section require that
$Y^o_{B_0}$ admit a bounded minimal finite
free model as in Lemma~\ref{pmff09}. This holds
for our ordinary complexes under the hypotheses
of Theorem~\ref{critbetti9}.
Apply Proposition~\ref{pme09} to $Y^o_{B_0}$
and any other members of a finite list satisfying
the same boundedness and finiteness requirements,
with $\mathcal M,\theta$ as above. For the
ordinary member write $Q$ for the selected
complex, $e$ for the common polynomial and
$\iota,\rho$ for the two maps. Set
\[
                 C_i(z)=H^i(\rho z\iota)
                       \quad (z\in B[\mathcal M]).
\]

\begin{prop}\label{orres09}
Under the ordinary hypotheses, $Q$ is a finite
free resolution of $H_0$ over $B_0$, with
$H_0$ in degree $j$. In particular $Q^i=0$
for $i>j$ and $Q^j$ is free of rank one.
On $H^j(Q)$ the compressed action of every
$z\in\mathcal P$ is multiplication by the
image of $\Theta(z)$ in $H_0$.
\end{prop}
\begin{proof}
The map $U/(W)\to B_0$ is flat since $B$ is
flat over $U$. Flat extension commutes with
cohomology by preservation of kernels and
images. Thus \eqref{orsand09} holds over $B_0$.
For $i\ne j$, $C_i(u^2)$ is both zero and
invertible by Proposition~\ref{pme09}, so
$H^i(Q)=0$. In particular minimality and
boundedness imply $Q^i=0$ for $i>j$. Otherwise
at the largest such $i$ the differential would
surject onto a nonzero free module while
reducing to zero.

Write $M=H^j(Q)$ and $C=C_j$. We have
$C(1)=1$ on $M$, and for $e=\sum_h b_h h$
the homotopy identities give
\begin{equation}\label{orcompress09}
               C(x) C(y)=\sum_h b_h C(x h y).
\end{equation}
First take $z\in\ker\Theta$.
Then
\[
        C(u) C(z) C(u)
            =\sum_{h,l} b_h b_l C(u h z l u)=0
\]
since $h z l\in\ker\Theta$ and the uncompressed
operators in this sum vanish on cohomology by
\eqref{orsand09}. Invertibility of $C(u)$
shows $C(z)=0$. Hence for $x,y\in\mathcal P$
we have
\[
                 C(x h y)= C(h x y)
\]
by commutativity of the image of $\Theta$.
Using \eqref{orcompress09} twice, we conclude
$C(x)C(y)=C(1)C(x y)=C(x y)$.
Thus $C$ induces a ring map from
$\Theta(\mathcal P)$ to
$\operatorname{End}_{B_0}(M)$, compatible
with the scalar action of $U$.

Restrict this map to $S\subseteq\Theta(\mathcal P)$
and use the commuting scalar action of $B$.
The result is a homomorphism
\[
        B\otimes_U E\longrightarrow
                       \operatorname{End}_{B_0}(M)
\]
via $E\to S$. Let $\epsilon$ be the idempotent
of the selected factor in Proposition~\ref{nhloc09}.
Write it as $\sum_i x_i\otimes t_i$. For each
$t_i$ choose $z_i\in\mathcal P$ with
$\Theta(z_i)$ the image of $t_i$ in $S$.
The image of $\epsilon$ is $C(\sum_i x_i z_i)$.
The residual value of this polynomial is one
by the selection of the factor by multiplication
in $k$. Thus the image is invertible, and being
idempotent it is one. Consequently the action
factors through $H$ and then $H_0$, since
$J_0$ acts by zero. In particular
$\ker(B_0\to H_0)$ annihilates $M$.
The map on $S$ agrees with the action of the
scalars lifted from $H_0$ by surjectivity of
$B_0\to H_0$. For any $z\in\mathcal P$ write
$\Theta(z)=a/b\in A$ with $a,b\in S$ and $b$
a unit at $\mathfrak q$. Multiplying by $b$
and cancelling its unit image in $H_0$ proves
the asserted scalar action for $z$.

It remains to show that $M$ is generated by
one element and has no additional annihilator.
For every $B_0$-algebra $D$ the equality
\begin{equation}\label{orbc09}
                 H^j(Q_D)=M\otimes_{B_0}D
\end{equation}
holds by the cokernel description at the top.
In particular over $k$ this is $Q^j\otimes k$
by minimality. Compression of the polynomial
in condition \ref{orlin09} on cohomology
has rank at most one over the indicated field.
By \eqref{orbc09} and the scalar action this
compression acts there by its nonzero residual
value. Indeed write the polynomial as a sum
of monoid elements and apply the equality to
each summand before extending the coefficients.
It follows that $Q^j$ has rank at most one.

Put $D=\operatorname{Frac}(H_0)$. The canonical
injection $A\to H_0$ extends to an embedding
$K_0\to D$. By condition \ref{orge09} a
normalized coefficient on $Y^o_D$ takes on
the operator $e$ the value
\[
                         \sum_h b_h\Theta(h)
\]
in $D$, using the two structural maps into
$H_0$. This is the image of a unit of $H_0$
since its residue is $\theta(e)=1$.
Thus $e$ has nonzero image on cohomology in
degree $j$ over $D$. Since it factors there
through $M\otimes_{B_0}D$, this latter module
is nonzero. It follows that $Q^j$ has rank
one, and any annihilator of $M$ maps to zero
in $D$, hence already in $H_0$. This proves
the assertion since $M$ is a quotient of
$Q^j$.
\end{proof}

For any $H_0$-algebra $D$, the ordinary
projector now has rank one on cohomology in
degree $j$, in the sense of a projection with
free image of rank one. Its action in degrees
above $j$ is zero. The two conclusions follow
by the homotopies and \eqref{orbc09}.
The corresponding normalized coefficient on
$\mathcal P$ is given by $\Theta$ and the
map to $D$, because the action is compressed
between the inclusion and projection.
For a cochain representative take a basis
vector of $Q_D^j$ giving $1$ in the cokernel
and use the cokernel functional, then compose
with $\iota,\rho$ on the appropriate sides.

\subsection{Passing the residue condition to other primes}

Two ways of reducing the residue condition \ref{orlin09} will
be useful. First the residue condition need not be
constructed separately at each prime.

\begin{cor}\label{orgen09}
Suppose the hypotheses of Proposition~\ref{orres09}
hold at $\mathfrak q_1$. For every prime
$J_0\subseteq\mathfrak q\subseteq\mathfrak q_1$
use the same character $\Theta$ localized
from $S_{\mathfrak q_1}$ to $S_{\mathfrak q}$.
Then the same operator $u$ satisfies condition
\ref{orsep09} at $\mathfrak q$, and condition
\ref{orlin09} holds there as well.
\end{cor}
\begin{proof}
The residue value of $u$ at $\mathfrak q_1$ is
nonzero, so its value is already a unit of
$S_{\mathfrak q_1}$. The kernel of $\Theta$ is
unchanged and \eqref{orsand09} involves no
specialization at the prime. Let $H_1$ denote
the completion of $S_{\mathfrak q_1}$. Since
it is faithfully flat,
\[
              H_1\otimes_{S_{\mathfrak q_1}}
                               \kappa(\mathfrak q)
\]
is nonzero. Take a field quotient $D$.
Over $D$ the polynomial at $\mathfrak q_1$
constructed in Proposition~\ref{pme09} is
a rank-one projection in degree $j$, by the
observation after Proposition~\ref{orres09}.
Its value under the specialized $\Theta$ is
one, since its compression is the identity on
the rank-one image and every compressed word
has the scalar given by $\Theta$. Its coefficients
are mapped to $D$ through $H_1$. This is
precisely the field extension allowed in
condition \ref{orlin09}.
\end{proof}

There is an alternative to the residue condition
using the length of the selected complex.

\begin{cor}\label{oramp09}
Suppose all the ordinary hypotheses except
\ref{orlin09}. Assume the generic signed
projector of Lemma~\ref{orthetamake09} gives
$\Theta$. Suppose the maximal ideal of $B_0$
has a regular system of parameters
$x_1,\ldots,x_c,y_1,\ldots,y_d$, with the
$x_i$ generating the kernel of $B_0\to H_0$
and the images of the $y_i$ forming a regular
system of parameters of $H_0$. Assume
$B_0$ regular local. If the image of the
reduction of $e$ on $H^i(Y^o_k)$ vanishes
for $i<j-c$, the
conclusions of Proposition~\ref{orres09} hold.
\end{cor}
\begin{proof}
The proof through \eqref{orbc09} holds unchanged.
The retract identifies the image in the
hypothesis with $H^i(Q_k)=Q^i\otimes k$ by
minimality. Thus $Q^i=0$ for $i<j-c$.
In particular $M$ is an $H_0$-module with a
free $B_0$-resolution of length at most $c$.
Over $\operatorname{Frac}(H_0)$ its rank
is exactly one. Nonvanishing follows from
condition \ref{orge09} by the same unit
argument as before. For the upper bound
compress the generic signed projector extended
from $K_0$. On the top cohomology it acts as
one by \eqref{orbc09} and scalar action on
each signed word, since it has value one on
the generic line. Its rank is at most one
on the entire degree $j$ cohomology, by flat
extension of fields. Thus the rank of $M$
is one.

For freeness, write $\mathcal K(x,y)$ for the
Koszul complex over $B_0$ in homological
degrees, with the variables acting by
contraction, and use degree $j-i$ on $Q^i$.
The Koszul complex resolves $k$. Indeed for
a regular sequence adjoining a member amounts
to taking a cone on multiplication by that
member. The positive homology remains zero
by injectivity on the preceding quotient,
and degree zero gives the next quotient.
Regularity here follows by successive
application of \cite[Lemmas~10.106.2--3]{StReg9}.
The same proof applies to $\mathcal K(y)$
over $H_0$.

Compute the homology of $\mathcal K(x,y)\otimes_{B_0}Q$
first by replacing $\mathcal K(x,y)$ by $k$,
then instead by replacing $Q$ by $M$. Each
replacement is legitimate since tensoring an
acyclic cone with a bounded complex of free
modules gives an acyclic total complex. To see
this, filter by the degree of the bounded complex,
starting with its lowest homological degree.
The successive quotients are shifted sums of
the acyclic cone, so the exact sequences prove
the assertion. The first computation gives
vanishing in degree $c+1$. In the second,
all $x_i$ act by zero on $M$, so we have a
direct sum of shifts of
$\mathcal K(y)\otimes_{H_0}M$, including one
shift by $c$ from the top exterior power in $x$.
It follows that
\[
                  H_1(\mathcal K(y)\otimes_{H_0}M)=0.
\]
Take a surjection $H_0^l\to M$ inducing an
isomorphism modulo the maximal ideal, with
kernel $N'$. Tensor its short exact sequence
with the complex $\mathcal K(y)$. The exact
sequence in homology embeds $N'/(y)N'$ in
$k^l$ with image the kernel of $k^l\to M/(y)M$,
which is zero. Hence $N'=0$ by Nakayama.
We have proved freeness and already know the
rank. Since $Q^j\otimes k=M\otimes k$, its
rank is one as well.
\end{proof}

\section{From the ordinary resolution to Artin points on the critical complex}\label{critl09}

We first verify the comparison of complexes on
the slice of weight zero. We then prove that
absence of a specified residual system in the
cone of the comparison suffices. The spectral
absence assertion will remain explicit.

\subsection{The comparison at zero weight}

Use the arithmetic complexes of \S\ref{twt09}
and the bounds of Theorem~\ref{critbetti9}.
Assume the local prescriptions of
\S\ref{bl09} on the active block have
$h_{v,i}=s_v H_i$ in the order of
\S\ref{ordchar9}, with $H_i$ strictly decreasing
and no two differing by one. We allow the
orders and exponents specified at each of the
places, using the corresponding local
conventions there. Denote by $\mathfrak a$
the ideal in $U$ of these restrictions on
inertia. On the distinguished block use the
roots \eqref{uroots9} with the prescribed
rotation and $e=0$ in the local Koszul operators. For
other positions use the same ordinary characters
in the two systems.

Take the coefficient ring $B$ of
Proposition~\ref{nhloc09}, with $p$ a unit,
$\mathfrak a\subset P$, $W\in P$.
Write
\[
        L=B/\mathfrak a B,\qquad
        L_0=B/(\mathfrak a,W)B,\qquad
        w=W\bmod\mathfrak aB .
\]
The rings $L,L_0$ are local with residue field
$k$. In the
power series coordinates of \S\ref{sucg09}
the ideal $\mathfrak a$ has generators
$t_1,\dots,t_c$ obtained by subtracting a
prescribed constant from each unit variable
in the active block. Indeed the free local
character coordinates separate a uniformizer
from a basis of the free part of the pro-$p$
completion of the units. The prescriptions
are trivial on torsion, and agreement on a
basis gives agreement on that free group by
continuity. The constants come from the
cyclotomic powers and the subtraction preserves
the maximal ideal since the characters reduce
to one. Thus $W,t_1,\dots,t_c$ are part of a
coordinate system on $U$, also defined over
the ground ring of \S\ref{twt09}. They form
a regular sequence in any order in $B$, by
flatness over $U$ applied to the successive
coordinate injections and by properness of
the ideal. In particular $w$ is regular in
$L$.

\begin{lem}\label{psart09}
The comparison of Corollary~\ref{permord9}
holds over the local Artin stage rings on
the slice $(W,\mathfrak a)=0$, with its
uniform scalar bound. The units $a_i$ there
may be the actual values in these rings.
\end{lem}
\begin{proof}
Use a fixed integer ring containing the
coefficients of the lattices and embeddings
in \S\ref{ordacts9}. At a stage let $A'$ be
the local Artin coefficient algebra with
residue field finite of characteristic $p$.
In the normalized matrices in the proof of
Theorem~\ref{resps9} divide first by the powers
of $q$ over the integer ring with all $a_i=1$.
The remaining dependence of $A_{\mathbf n}$
on the units is multiplication by
$\prod_i a_i^{-d_i}$, defined directly over
$A'$. The formulas for the character and the
augmentation $\Phi$ in that theorem make
sense over $A'$ with these units. The
convolution and augmentation identities still
hold. In the multiplication identity the two
monomials multiply to that for the sum of the
indices. For the augmentation, \eqref{phiform9}
contributes the inverse of
$\chi(t_{\mathbf n})$, cancelling the unit
monomial on $A_{\mathbf n}(t_{\mathbf n})$.
Equivariance and well-definedness on
$I\cap B^+$ use only the unit character on
integral diagonals.

The source terms of the normalized augmentation
are free by the compact induction coordinates.
The target is free by the nested principal
subgroup coordinates on $K$ used in
\S\ref{ordchar9}. These coordinates commute
with reduction to the residue field. In that
field the normalized augmentation is a
quasi-isomorphism by Theorem~\ref{resps9}
at precision one. One may use the integer ring
of an unramified coefficient extension with the
given finite residue field and lift the units
arbitrarily there, since the unramified parts
of the diagonal characters are free. In the
rings obtained by reducing the ground power
series ring of \S\ref{twt09}, the residue
field is already that of the ground integer
ring. In general the indicated extension can
be made by lifting a monic irreducible polynomial
of a residue generator. The resulting ring is
finite free and complete with the same uniformizer
and residue the desired field, hence is a
discrete valuation ring by extracting successive
uniformizer powers.

Filter the cone by powers of the maximal ideal
of $A'$. Each layer is the residue cone tensored
with the corresponding vector space layer
of the ring, by termwise freeness. All layers
are acyclic, so the cone is acyclic by the
finite filtration. This proves the normalized
assertion at the stage. For the raw assertion
the scaling map in Theorem~\ref{resps9} uses
a fixed power of $p$ times a unit over $A'$.
Every $q x_i-x_j$ with $i\ne j$ is a fixed
power of $q$ times a unit, by factoring out
the smaller of the two distinct powers before
reducing. Therefore Theorem~\ref{perm9} applies
with a uniform bound. Finally the right arrow
of Corollary~\ref{permord9} is the reduction
of the integral evaluation map. This proves
the lemma.
\end{proof}

\begin{prop}\label{critspan09}
There are complexes $Z,C$ over $L_0$ with
a diagram on cohomology
\begin{equation}\label{critzig09}
 H^i(Y^o_{L_0})\ \xleftarrow{\ \sim\ }\ H^i(Z)
       \ \longrightarrow\ H^i(Y_{L_0})
       \ \longrightarrow\ H^i(C)
       \ \longrightarrow\ H^{i+1}(Z).
\end{equation}
From $Z$ onwards this is a long exact sequence
continued in both directions.
It intertwines the operators of \S\ref{twt09}
given by a common natural transformation per
operator at each stage, evaluated on the two
endpoints, the intervening modules and the
cone. Additional operators, if used, must satisfy
the same naturality, boundedness, freeness and
uniform finite model hypotheses.
The complex $C$ is a
specialization of the cone of the polynomial
evaluation on the active blocks. It admits a
bounded minimal finite free model over $L_0$.
\end{prop}
\begin{proof}
Take at each stage of \S\ref{twt09} the quotient
of the ground power series reduction by $W$
and the $t_i$. Use the same moving places and
tame data. The ultralimit of these quotient
rings in the sense of \S\ref{twt09} is the
ground power series quotient, by the same
coordinate description and finite residue
field. The composite map on the product of
the original rings is the original limit
followed by this quotient, since this holds
at every fixed precision. Thus after passing
to $L_0$ the two original complexes can be
computed with the quotient data by
Corollary~\ref{arbc9}. The natural comparison
maps intertwine all stage operators that
extend with the coefficients. For a natural
operator over an original stage ring this
includes evaluation on modules over its
quotient by restriction of scalars. Indeed
the map to the quotient module is equivariant,
so naturality and the tensor presentation of
the list complex give the reduced operator.

At a distinguished place the inertia equations
give exactly \eqref{ochi9} on the active block.
Indeed insert $\delta_i=\epsilon^{s H_i}$ on
units in the formula for the singleton
positions after \eqref{partialpar9} and use
\eqref{cycnorm9}. On a uniformizer the
remaining unramified factor is
$a_i^{-1}=\delta_i(\Phi)^s\epsilon(\Phi)^{-H_i}$,
giving \eqref{uroots9}. For a block in a larger
rank, the outer factor from $\xi^{-1}$ in
\eqref{partialpar9} adds $s m_*$ to the exponent
of $\omega$ on every block entry. Since the
ambient $m_i$ equals its within-block value
plus $m_*$ in either orientation, the full
ordinary character is recovered.

Applying $\mathcal I$ to the
block principal series gives the system of
singleton positions. Evaluation at the identity
of the block group gives the function on the
ambient group. For the inverse use
$F(g)(y)=\xi(\iota_* y) f(g\iota_* y)$ as
after \eqref{partialpar9}. Multiplication in
the parabolic gives both required equivariances,
and the character computation just made gives
the right transformation on the internal
Borel. Local constancy into the smooth
function module follows from a common left
open invariance of $f$, using compactness of
the ambient flag variety. These two maps are
inverse by the equivariance under the block
Levi.

Use the tensor of the middle complexes of
Corollary~\ref{permord9} for the distinguished
places, with the other data fixed. Apply
$\mathcal I$, form the total list complexes,
take products and pass to $L_0$ to obtain $Z$.
For $C$ use the cone of the tensor of the right
arrows. Cone formation commutes with all the
operations by additivity and the total grading
convention of \S\ref{uniformcone9}. Thus the
right arrows give the exact sequence first
for these quotient-stage complexes. Transport
the sequence by Corollary~\ref{arbc9} on
the endpoint. All maps are natural for the
operators. This cone is one
of the complexes of Theorem~\ref{critbetti9},
since the maps of lattices intertwine the
monoid action with the same Koszul operators at both
ends. Lemma~\ref{pmff09} gives the asserted
bounded model.

For the left arrows replace one distinguished
place at a time. The cone before applying
$\mathcal I$ has cohomology killed by a uniform
power of $p$, by Lemma~\ref{psart09} and
the scalar contraction before forming lists
in \S\ref{uniformcone9}, tensoring with the
identity on the remaining bounded factors.
The functor $\mathcal I$ is exact by
\S\ref{sectensor9}, so it preserves this
annihilation. Its terms here are free over
the stage ring. To see this when some
distinguished places have already been
replaced, use the product decomposition by
places. At one place a compact induction
has the free coordinates of \eqref{blocktensor9}
and a principal series gives singleton
positions, with free coordinates on compact
representatives as in \S\ref{sectensor9}.

The product of the section modules is the
tensor product in this description. Indeed
on the product of the maximal compact groups
use product principal levels on the left,
which are cofinal. For coefficient modules
with a common open kernel for the compact
inducing action choose levels inside these
kernels, so the coordinates are arbitrary
values on products of the individual sets of
representatives. The tensor product of the
finite coordinate spaces gives the claimed
identification. For general smooth modules
take the directed limits of the finite-orbit
submodules as in \S\ref{sectensor9}.
Tensor products commute with these limits.
The tame factors are free by
Theorem~\ref{tamefree9}.

We can now apply the uniform scalar contraction
of \S\ref{uniformcone9} after forming the lists.
Its proof gives a homotopy identity with a
fixed power of $p$ as scalar, so it works
over $L_0$ as well as over a field, since $p$
is invertible there. The original comparison
maps commute with all the specified operators
by naturality. Thus we obtain the left
isomorphism of \eqref{critzig09}.
\end{proof}

\subsection{Vanishing on the complementary complex}

Use Proposition~\ref{nhloc09} with
$N\subseteq J_0\subseteq J\subseteq\mathfrak q$
and use the ordinary notation of \S\ref{orpr09}.
Here $J$ is the ordinary kernel after the
prescriptions, assumed prime. We specify the
local weight requirement
\begin{equation}\label{critreg09}
 \begin{gathered}
   (R/J)_{\mathfrak q}\text{ is regular local},\qquad
   J R_{\mathfrak q}=(J_0+\mathfrak a R)R_{\mathfrak q},\\
   t_1,\dots,t_c \text{ is a regular sequence in }
                               A=(R/J_0)_{\mathfrak q}.
 \end{gathered}
\end{equation}
A sufficient condition for the last assertion
is that the differentials of the $t_i$ are
independent in the cotangent space of $A$.
Indeed extend them to a basis and lift the
additional vectors. These elements generate
the maximal ideal by Nakayama, and regularity
of $A$ gives a regular system of parameters by
\cite[Lemmas~10.106.2--3]{StReg9}.

Take a collection $\mathcal D$ of operators in
the Artin points containing the monoid
$\mathcal M$ used to separate the ordinary
cohomology. Require both to act as in
Proposition~\ref{critspan09}. In particular
the long exact sequence there respects every
letter of $\mathcal D$. Require each member of
$\mathcal M$ to commute up to homotopy with
all signed operators on the ordinary and
critical complexes, with these homotopies
defined before further specialization. No
such condition on all of $\mathcal D$ is needed.

Use the following spectral condition on $C$.
There is a polynomial $z\in k[\mathcal M]$ with
\begin{equation}\label{critabs09}
       \theta(z)\ne0,\qquad
                   z H^i(C_k)=0\quad\text{for all }i .
\end{equation}
The residue character is the one from the
ordinary system at $\mathfrak q$. One can test
\eqref{critabs09} after extension of the field
$k$. Indeed scale the value to one. Only a
finite list of words occurs. The existence
of coefficients with value one and zero
matrices on cohomology is consistency of a
linear system over $k$, since the cohomology
commutes with field extension. It suffices
to take the finitely many nonzero cohomology
groups by Proposition~\ref{critspan09}.
Row reduction proves descent of consistency.

\begin{thm}\label{critch09}
Assume \eqref{nhder09}, the ordinary hypotheses
of Proposition~\ref{orres09} and the conditions
of this section, including \eqref{critreg09}
and \eqref{critabs09}. Then a common polynomial
$e$ provides the summand and comparison of the
first assertion of Proposition~\ref{testproj09},
with
\[
              D_0=\widehat{(R/J)_{\mathfrak q}}.
\]
In particular there is a pair $(D,\gamma)$
at $\mathfrak q$ for which \eqref{genart09}
is an Artin point at every order. On the ordinary
complex over any $D_0$-algebra the chosen
projector has free image of rank one on
degree $j$ cohomology and vanishes above it.
Its coefficient on $\mathcal P$ is obtained by
specializing $\Theta$. On the critical complex
the selected summand over $L$ is a finite free
resolution of $D$ in degree $j$.
\end{thm}

\begin{proof}
Use the quotient version of
Proposition~\ref{pme09} with the ordinary
complex over $B_0$, the critical one over $L$
and $C$ over $L_0$. Their bounded finite models
are available by Theorem~\ref{critbetti9},
Lemma~\ref{pmff09} and
Proposition~\ref{critspan09}. Denote their
selected complexes by $Q^o,Q,Q^C$.
Condition \eqref{critabs09} gives $Q^C=0$
by lifting the polynomial to $B[\mathcal M]$
and applying the last assertion of
Proposition~\ref{pme09}. Thus $e$ acts by zero
on $H^i(C)$ in all degrees.

By Proposition~\ref{orres09}, $Q^o$ resolves
$H_0=\widehat A$. The elements $t_i$ form a
regular sequence in $B_0$ as proved above,
and in $H_0$ by \eqref{critreg09} and flatness
of completion. Reducing the resolution by
these elements in turn gives a resolution of
$H_0/\mathfrak a H_0$ over $L_0$. Indeed at
each step multiplication by the next element
is injective on the terms by freeness over
the current base and on the only cohomology
by regularity there. Its long exact sequence
identifies the remaining cohomology with the
quotient. By \eqref{critreg09} and
\eqref{nhring09} this is $D_0$. Here localization
does not alter the ideal extended to $H_0$,
since elements outside $\mathfrak q$ map to
units. For any operator, its compressed action
on the ordinary resolution induces its original
scalar reduced in $D_0$, by the top cokernel
calculation. This applies also to the operators
outside $\mathcal M$ by using the endomorphism
$\rho^o Z\iota^o$ of the ordinary resolution,
which acts on the cyclic module $H_0$ by
a scalar.

On the exact sequence \eqref{critzig09} the
operator $e$ acts idempotently, since it does
so on the three chosen complexes by the
homotopies and the left arrow is an isomorphism.
Taking images preserves exactness. Indeed an
element in the image which needs a preimage
can be lifted first and the lift then projected
by $e$. Since $e$ is zero on $H^i(C)$, the
two retracts identify
\begin{equation}\label{critident09}
           H^i(Q/wQ)\ \simeq\
               H^i(Q^o\otimes_{B_0}L_0)
                          \quad\text{for every }i .
\end{equation}
For $Z\in\mathcal D$ the compressed action on
these summands is the action of $e Z e$ on
the corresponding images. Thus
\eqref{critident09} intertwines the compressed
operators because all the comparison maps
intertwine both $Z$ and $e$. In particular all
the degree $j$ scalars agree, including those
for the larger list $\mathcal D$.

We obtain \eqref{testmod09}, and the source
of \eqref{testconn09} is zero. The map
\eqref{testred09} is the natural injection into
the local completion, since the prescribed signed
values are the ones in \eqref{ortheta09}. Every
$D_0$-algebra receives the ordinary projector
and normalized coefficient by the observation
after Proposition~\ref{orres09}. Its values
are the required reductions on $\mathcal D$.
It satisfies \eqref{tpoint09} because the
projector commutes with each signed operator.
The same commutation on the critical complex
holds up to homotopy by construction.
All the hypotheses of the first assertion of
Proposition~\ref{testproj09} are now verified,
giving $D,\gamma$ as claimed. Finally for $i\ne j$
the exact sequence of multiplication by $w$
on $Q$ gives $H^i(Q)=wH^i(Q)$ by
\eqref{critident09}, so $H^i(Q)=0$ by Nakayama.
The only remaining cohomology is $D$ by that
proposition, proving the resolution assertion.
\end{proof}

\subsection{Detection and the two levels}

There is a useful distinction between the roles
of two rank-one hypotheses. The residue condition
\ref{orlin09} allows a polynomial involving
additional letters and concerns the unrestricted
ordinary family. At the generic point of the
weight conditions we will require a polynomial
in just the signed operators. This will identify
the value of $e$ even for a coefficient which is
only constrained by \eqref{tpoint09}.

\begin{cor}\label{critdet09}
Use Theorem~\ref{critch09} at $\mathfrak q=J$,
so $k=K=\operatorname{Frac}(R/J)=D_0$.
Suppose a polynomial in the signed operators
over $K$ of nonzero prescribed value has rank
at most one in degree $j$ on ordinary cohomology
over $K$. Then the conclusions of part 1 of
Proposition~\ref{testchart09} hold, including
\eqref{genpre09}. If in addition this polynomial
vanishes in higher degrees, the lower projector
requirement in part 1 of Theorem~\ref{koanti09}
holds.
\end{cor}
\begin{proof}
Rescale the polynomial $Z$ to have prescribed
value one. On ordinary cohomology in degree
$j$ the projection $e$ has one-dimensional
image and commutes with $Z$. The action of
$Z$ on that image is one, since the compressed
signed operators act there by their prescribed
values. Its rank is at most one. Therefore
$\operatorname{im}Z=\operatorname{im}e$ and
\[
                              Z=eZ=Ze=e .
\]
The higher degree assertion follows at once
if $Z$ vanishes there.

For any Artin point $g$ take the lift
$\varphi:L\to D_g$ of Corollary~\ref{nhtest09}
at $J$. Over its residue field the equality
just proved still holds, by flat extension
from $K$. The ordinary coefficient of this
Artin point has value one on $Z$, since
\eqref{tpoint09} and normalization determine
its values on all signed words. Thus it has
value one on $e$, with coefficients reduced
via $\varphi$. The definition of an Artin point requires agreement
of residual values for every word occurring
in $e$, even those involving additional
letters. Hence the critical value in
\eqref{testdetect09} is a unit. Apply
Proposition~\ref{testproj09}, using
Theorem~\ref{critbetti9} for the rank
hypothesis.
\end{proof}

For detection alone the rank hypothesis is
unnecessary if the common polynomial $e$ is
already in the signed operators. In this case
its value on the residual coefficient is one
directly from $\theta(e)=1$ and
\eqref{tpoint09}.

\begin{cor}\label{critpairs09}
Assume the ordinary presentation and level
hypotheses of Proposition~\ref{loword09} for
$S\subseteq T$. Use the above construction
for both generic points $J_S,J_T$, with the
hypotheses of Corollary~\ref{critdet09} at
both and the additional vanishing in higher
degrees at $S$. At the upper level use also
Theorem~\ref{critch09} at
$\mathfrak q=\pi_{TS}^{-1}J_S$. Suppose the
Artin points use the same degree and the level data
of Proposition~\ref{koarith09}. At each level
keep the collection of Artin points fixed throughout,
including at specialization to $\mathfrak q$.
Require the operators of the upper separating
monoid there to be common operators. Include
every word in those operators and every
corresponding restricted word in the upper
and lower collections respectively. Use the
free monoid on the common letters before
specialization, with restriction respecting
products.
Then division at $\mathfrak q$ and
\eqref{alev09} hold for all orders.
\end{cor}
\begin{proof}
Corollary~\ref{critdet09} supplies the generic
hypotheses of Theorem~\ref{koanti09}.
Corollary~\ref{nhtest09} gives both the
intersection and the lift to the lower
deformation, since our weight conditions are
unchanged by the level map. At $\mathfrak q$
use the common polynomial supplied by
Theorem~\ref{critch09}. Its expression is
valid up to homotopy before base change.
On the upper ordinary complex over
$\kappa(\mathfrak q)=\operatorname{Frac}(R_S/J_S)$
the chosen coefficient on the common words
is exactly the reduction of $\Theta$, by
that theorem. Thus it is multiplicative,
with the prescribed signed values and value
one on the polynomial. Take these words
as the common collection in the proof of
Theorem~\ref{koanti09}, which gives the result.
\end{proof}

\section{Detecting the relative tangent by finitely many primes}\label{dth09}

We prove \eqref{nhder09} at ordinary points lying over the
residual system. An important issue is the order of
quantifiers. The finite enlargement will depend on the
residual solution. It must work for every later ordinary
specialization under consideration, even when several
orderings of the local characters coincide at that
specialization.

\subsection{Evaluation on finite sets in a closed normal subgroup}

Let $\Gamma$ be a topologically finitely generated
pro-$p$ group with a continuous surjection onto $\Z_p$,
and write $H$ for its kernel. Let $A$ be a complete
Noetherian local domain and put $L=\operatorname{Frac} A$.
For functions to $L$, continuity after a denominator
means that multiplication by some nonzero element of $A$
gives a continuous function into $A$ with its maximal
ideal topology. In particular the zero set of such a
function is closed. This class of functions is an
$L$-vector space by taking common denominators.

Fix $b_1,\ldots,b_m\in H$ and functions $a_i:H\to L$.
Consider functions $f:H\to L$, continuous after a
denominator, invariant under conjugation by $\Gamma$
and satisfying, for $g,h\in H$,
\begin{equation}\label{dthrec09}
\begin{split}
 f(gh)={}&\sum_i a_i(g)f(b_i h)
          +\sum_j a_j(h)f(g b_j)\\
         &-\sum_{i,j}a_i(g)a_j(h)f(b_i b_j).
\end{split}
\end{equation}

\begin{lem}\label{dthfin09}
The space of such functions is finite dimensional.
If $\mathcal F\subset H$ has dense union of
$\Gamma$-conjugacy classes, evaluation on some
finite subset of $\mathcal F$ is injective on
this space.
\end{lem}
\begin{proof}
Take $\gamma\in\Gamma$ mapping to $1$. The closure
of its powers is a copy of $\Z_p$ projecting
isomorphically to the quotient. Indeed integral
powers extend continuously to $\Z_p$ by taking
powers in all finite $p$-group quotients, and the
composite with the given surjection is the identity.
There is a finite $D\subset H$ such that $D$ and
$\gamma$ generate $\Gamma$ topologically. Multiply
each of a finite set of generators by a suitable
power of $\gamma$ in this closed subgroup.

Put $M=\{1,b_1,\ldots,b_m\}$. We claim that $f$ is
determined by its values on
\[
                 M\big(D\cup\gamma^{-1}M\gamma\big)M .
\]
By linearity assume the values there vanish. Put
\[
     H'=\{h\in H:f(xhy)=0\text{ for every }x,y\in M\}.
\]
It is closed and contains $D$, $\gamma^{-1}M\gamma$
and $1$. If $h,h'\in H'$, apply \eqref{dthrec09}
to $xh,h'y$. All three sums vanish for $x,y\in M$,
the last by $1\in H'$. Hence $hh'\in H'$. A closed
submonoid of a profinite group is a subgroup, since
the inverse of each element lies in the closure of
its nonnegative powers by passage to finite quotients.
Conjugation by $\gamma$ carries $H'$ into itself.
Indeed for $h\in H'$,
\[
 f(x\gamma h\gamma^{-1}y)=
       f\big((\gamma^{-1}x\gamma)h(\gamma^{-1}y\gamma)\big)
       =0 ,
\]
since the argument on the right belongs to $H'$.
Continuity of conjugation and closedness give the
same inclusion for the closure of the powers of
$\gamma$. Thus the product of $H'$ and this closure
is a compact subgroup containing the generators,
so is $\Gamma$. Its intersection with $H$ is $H'$,
proving $H'=H$ and $f=0$.

This proves finite dimensionality. Evaluation on
$\mathcal F$ has trivial kernel by invariance and
closedness of the zero set. As long as a nonzero
kernel remains, adding a suitable evaluation
strictly decreases its dimension.
\end{proof}

\subsection{A common enlargement for all ordinary points}

Use the levels over $\mathsf E$ of \S\ref{assemb09}
and fix a rank $r$ interval. Write $\Gamma_S$ for
the group at level $S$ and $H_S$ for the kernel
of $\epsilon$ on it. We recall the group facts
used below.
\begin{itemize}
\item $\Gamma_S$ is topologically finitely generated
and pro-$p$, and $\Gamma_S/H_S$ is isomorphic to
$\Z_p$. Indeed use the finite quotient system construction of
\S\ref{moving9} and the cyclotomic image
$1+p\Z_p$ of \S\ref{fullord9}. The image under
$\epsilon$ of a decomposition group over $p$ has
finite index in that image, since the local field
is finite over $\Q_p$ and the local cyclotomic
tower has infinite degree.
\item For $S\supseteq S_0$, the kernel from
$\Gamma_S$ to $\Gamma_{S_0}$ is normally generated
as a closed subgroup by the new inertia generators.
It lies in $H_S$ and $H_S$ maps onto $H_{S_0}$.
The marked Frobenii and inertia at these new places
both lie in $H_S$. These assertions use
Lemma~\ref{fintest9} and \eqref{deepq9}.
\item On $H_{S_0}$ the available new Frobenii have
dense union of conjugacy classes by the density
argument in \S\ref{fullord9}, with the allowed
places of \S\ref{quiet09}. The assertion persists
after any required finite avoidance. We always add
all the prescribed companions to a place.
\end{itemize}

Fix a residual solution at $S_0$, with arrays
$\bar y$ on $\Gamma_{S_0}$ over a complete
Noetherian local domain $\bar C$ of characteristic
$p$ and with full array span on $H_{S_0}$ over
$\operatorname{Frac}\bar C$. Inflate to all higher
levels, setting the new chart coefficients to zero.
For the application use the quotient by the
evaluation kernel of Corollary~\ref{kernall09}.
One can always use the image of the completed
solution ring for $\bar C$. The latter ring has
finitely many variables as in \S\ref{dreg09}.
The higher level evaluations have this same image,
as the old generators may be lifted and all the
new global values are evaluations on the old group.

At $S$ take $R,U$ of \S\ref{testa09}. Use
$E=R/N$ with $N$ the intersection of a finite
number of ordinary kernels as at the end of
\S\ref{nh09}, including the original kernel
$J_0$. We use orderings permuting the
local character variables at each place and
fixing the weight, the chart coefficients and
the characteristic polynomials, including the
off-level ones. More generally the proof only
needs the identities below in $E$. Assume $E$
finite over $U$. This finiteness follows if
there is an ordinary coefficient at the generic
point of the original kernel $J_0$ satisfying
\eqref{tpoint09} for the signed words with
\eqref{rankform9} for the ordinary complex.
Indeed apply Proposition~\ref{testfin09} to
that single field-valued coefficient, and use
the finite direct sum argument of \S\ref{nh09}.

In $E$ use $T(g)=-T_{\nu(g),1}$, choosing
representatives by \S\ref{finiteobs09}.
It is independent of all choices, central on
$\Gamma_S$, takes value $r$ at one and satisfies
\eqref{alttr09} in rank $r$. Also
\begin{align}
 T(\iota_v h)&=\sum_i\delta_{v,i}(h)
                    &&(v\mid p),\label{dthp09}\\
 T(g I)&= T(g)+\sum_{i=0}^{r-1}\eta_i
         \sum_{j=0}^i(-1)^{i-j}\binom ij T(g F^j)
                    &&(g\in\Gamma_S).\label{dtht09}
\end{align}
In the second identity $I,F$ are the inertia
and geometric Frobenius markings at any moving
place of $S$, with chart $\eta(X)=\sum_i\eta_i X^i$.
Indeed all identities hold in each ordinary
component. Use the local flag and intertwining matrix for
\eqref{dthp09}, and multiply the matrix equation
$x(I)=1+\eta(x(F)-1)$ on the left by $x(g)$
for \eqref{dtht09}. These equations are unchanged
by the permutations and hence hold in the
intersection quotient. Likewise the off-level
polynomials have the Newton identities for
the $T(g^j)$ at the corresponding group elements.
No ordering is chosen for a tangent vector on
this quotient.

\begin{thm}\label{dthun09}
There is a finite enlargement of $S_0$ such that
at every further level $S$ the following holds.
Take a prime $\mathfrak q\supseteq N$ of $R$
induced by a map $E\to C$ into a complete
Noetherian local domain of characteristic zero,
local on $U$. Suppose
\begin{enumerate}
\item the given trace is realized by a continuous
representation $x=M_t(y)$ over $C$ of $\Gamma_S$,
reducing to the identity at the maximal ideal of
$C$, with every $t_j$ nonzero in $C$,
\item there is a quotient $C\to\bar C$ carrying
the unweighted arrays $y$ to the fixed inflated
arrays $\bar y$ and the new chart coefficients
at $S\setminus S_0$ to zero.
\end{enumerate}
Then $\operatorname{Der}_U(E,\kappa(\mathfrak q))=0$.
The finite enlargement may avoid any given finite
list outside $S_0$.
\end{thm}
\begin{proof}
Write $L=\operatorname{Frac}\bar C$.
Fix $m=r^2$ elements $b_i$ of $H_{S_0}$ such that
the arrays $\bar y(b_i)$ are a basis over $L$.
Write
\[
                \bar y(g)=\sum_i a_i(g)\bar y(b_i)
                         \qquad(g\in H_{S_0}).
\]
Take the finite set of new Frobenii of
Lemma~\ref{dthfin09} with these $b_i,a_i$, with
$A=\bar C$ and $\Gamma=\Gamma_{S_0}$. Add their
places to $S_0$ with their companions. We show
that this enlargement works.

At any such $S$ use the same notation $b_i$ for
lifts to $H_S$. Take the determinant $s$ of
the columns $y(b_i)$ in array coordinates, and
use the adjugate matrix for coefficients $c_i(g)$
in $C$, so
\begin{equation}\label{dthbasis09}
               s y(g)=\sum_i c_i(g)y(b_i),\qquad
               s x(g)=\sum_i c_i(g)x(b_i).
\end{equation}
The second equality uses linearity of $M_t$.
We have $\bar s\ne0$ in $\bar C$, and for $g\in H_S$
the values $\bar c_i(g)/\bar s$ are precisely
$a_i(g_0)$ with $g_0$ the image at $S_0$.
Over $K=\operatorname{Frac} C$ the $x(b_i)$ are
a matrix basis since all cuts are nonzero.

Take a relative derivation and embed its target in
$K$ by the given map. Multiply it by one nonzero
element of $C$ to obtain a derivation $\partial$
with values in $C$. This is possible on the whole
of $E$ by finiteness over $U$ and $U$-linearity.
For $g\in\Gamma_S$ put
\[
                        d(g)=\partial T(g).
\]
By the identities in $E$, the function
$\tr x(g)+e d(g)$, $e^2=0$, satisfies the hypotheses
of Lemma~\ref{psmat09} over $K[e]/(e^2)$.
It is therefore the trace of a representation
$x(g)+e X(g)$.

Here we can and do rescale $\partial,d,X$ together
once more by a nonzero element of $C$ so that $X$
takes values in integral matrices and is continuous.
For integrality use
\[
     \tr(X(g)x(b_i))=d(g b_i)-\tr(x(g)X(b_i))
\]
and invert the fixed matrix of the trace pairing
on a basis. Only finitely many denominators occur.
Continuity follows from the congruence subgroup
argument of \S\ref{sucg09}, applied over $C[e]/(e^2)$:
for $a,b\in C$,
\[
   a+eb\in(\mathfrak m_C+eC)^j\ \Longrightarrow\
   b\in\mathfrak m_C^{j-1}.
\]
In particular $d$ is continuous into $C$.

Write $x_e=x+eX$. Both differences
\[
       s x_e(g)-\sum_i c_i(g)x_e(b_i),\qquad
       s x_e(h)-\sum_j c_j(h)x_e(b_j)
\]
have entries in $(e)$ by \eqref{dthbasis09}.
Their product is zero. Taking the coefficient
of $e$ in its trace gives
\begin{equation}\label{dthsq09}
\begin{split}
 s^2d(gh)={}& s\sum_i c_i(g)d(b_i h)
                   +s\sum_j c_j(h)d(g b_j)\\
             &-\sum_{i,j}c_i(g)c_j(h)d(b_i b_j).
\end{split}
\end{equation}
The coefficients here were chosen for the
constant representation and are kept fixed.
This avoids division by any cut at the residual
solution.

Suppose now that the ideal $J'$ of $C$ generated
by $d(H_S)$ is nonzero. There exists a nonzero
$C$-linear functional
\[
                            \ell:J'\to\bar C .
\]
Indeed localize at the kernel of $C\to\bar C$.
The ideal remains nonzero by the domain property.
Its fibre over $L$ is nonzero by Nakayama, so
take a nonzero linear functional there and
clear denominators on finite generators. Its
restriction is nonzero since the images of
those generators span the fibre.

The function $f=\ell\circ d$ on $H_S$ is therefore
nonzero, conjugation invariant and continuous.
For continuity, by the Artin--Rees lemma for each
$j$ there is $n$ with
$\mathfrak m_C^n\cap J'\subseteq\mathfrak m_C^jJ'$,
and $\ell$ is linear; hence $f=\ell\circ d$ is continuous.

For any new place of $S\setminus S_0$, apply
$\partial$ to \eqref{dtht09}, with $g\in H_S$.
Every coefficient $\eta_i$ lies in $U$ and maps
to zero in $\bar C$. All $g F^j$ are in $H_S$.
Applying $\ell$ gives $f(g I)=f(g)$. The elements
of $H_S$ acting trivially on $f$ by right
translation form a closed subgroup normal in
$\Gamma_S$ by continuity and conjugation
invariance. Thus $f$ factors through $H_{S_0}$.
The descended function is continuous by compactness
and invariant under conjugation by $\Gamma_{S_0}$.

Apply $\ell$ to \eqref{dthsq09} on $H_S$ and
divide by $\bar s^2$ in $L$. We obtain exactly
\eqref{dthrec09} at $S_0$. For each of the finitely
many chosen places at level $S$, $T(F)$ equals
the first elementary symmetric coefficient at
that place, an element from $U$. Hence $d(F)=0$.
The descended function vanishes on the chosen
Frobenii, contrary to Lemma~\ref{dthfin09}.
We conclude
\[
                            d|_{H_S}=0 .
\]

It remains to exclude an infinitesimal scalar
twist. A relation
$\sum_i u_i x(h_i)=0$ over $K$ for $h_i\in H_S$
implies $\sum_i u_i X(h_i)=0$. Pair the latter
sum with $x(h)$ for $h\in H_S$, using
$d(h_i h)=0$ and the relation, and then use
full span. Thus $x(h)\mapsto X(h)$ induces a
$K$-linear derivation $D$ of $M_r(K)$ by the
product formula for $x_e$. It is inner. For
the matrix units take $Z$ with $i$-th column
$D(E_{i1})e_1$, where $e_1$ is the first
coordinate vector. Evaluating $D(B E_{i1})e_1$
in two ways gives $ZB=D(B)+BZ$ for every $B$.

Conjugate $x_e$ by $1-e Z$. This leaves its trace
unchanged and now $X(h)=0$ on $H_S$. Comparing
the products for $hg=g(g^{-1}hg)$ gives
\[
                        X(g)x(g)^{-1}=\lambda(g)1
\]
since the left side commutes with every $x(h)$
and hence with the full matrix algebra. The product
formula says that $\lambda:\Gamma_S/H_S\to K$
is additive. On one local group over $p$ and
all its powers the trace increment is zero by
\eqref{dthp09}. For each element $z$ there,
\[
                   j\lambda(z)\tr(x(z)^j)=0
                          \qquad(1\le j\le r).
\]
Some trace is nonzero by the Newton identities
and invertibility of $x(z)$. Hence $\lambda$
vanishes on a finite index subgroup and therefore
everywhere since $K$ has characteristic zero.

All trace increments now vanish. The Newton
identities give vanishing on every signed
variable, and $\partial$ is zero on $U$. These
variables generate $E$ as a $U$-algebra. Indeed
the polynomial image is finite as a submodule
of $E$ and is closed for the $\mathfrak m_U$-adic
topology by Krull intersection on the quotient.
The local ring $E$ has nilpotent maximal ideal
modulo $\mathfrak m_U E$ by finiteness, so this
is also its maximal ideal topology. Finite-list
truncations converge in that topology. Thus
$\partial=0$, and the original derivation is
zero since only nonzero rescalings were made.
\end{proof}

\begin{cor}\label{dthapp09}
For the components of \S\ref{assemb09}, at sufficiently
large levels, \eqref{nhder09} holds both at
$\mathfrak q=J_X(S)$ and at
$\mathfrak q=\pi_{TS}^{-1} J_X(S)$ for $T\supseteq S$
using the respective rings at $S$ and $T$. Here
use the above intersection of ordinary kernels,
before weight prescriptions, with finiteness over
the respective coefficient rings.
\end{cor}
\begin{proof}
The prime contains the required kernel by ordinary
specialization as in Proposition~\ref{loword09}.
Use $C=C_X(S)$ in both cases. Its given ordinary
representation, inflated in the second case,
realizes the trace. Its cuts are nonzero by
\S\ref{sucg09}. The quotient by the residual
evaluation prime gives precisely the residual
arrays, since the selected ordinary kernel lies
in that prime. The new chart coefficients at
$T\setminus S$ are already zero in $C$, and those
at $S\setminus S_0$ are zero on the residual
solution. Thus Theorem~\ref{dthun09} applies
simultaneously to all such $T$.
\end{proof}

\subsection{Using only the marked equations}

The following version, before taking any intersection
of ordinary kernels, shows which mixed
marks are needed to recover \eqref{dtht09}.

\begin{cor}\label{dthrel09}
At the same high levels suppose a local
$\mathcal O$-map $R\to C$ evaluates the rank $r$ marks
of \S\ref{trid09}, including all power marks
on and off the level, by an ordinary solution
satisfying parts 1 and 2 of
Theorem~\ref{dthun09}. Require distinct
Frobenius roots over an algebraic closure of
$\operatorname{Frac} C$ at the new places in
$S\setminus S_0$.
Use at least one nondistinguished place over $p$
among the character sum marks. A $U$-derivation
$R\to C$ annihilating the equations
\eqref{mrk09} and the degree $r+1$ identity
\eqref{alttr09} is zero.
No finiteness assumption on a quotient of $R$
is needed for this assertion.
\end{cor}
\begin{proof}
Use the dual number map given by this derivation.
Its trace is central, with the alternating identity
by hypothesis. Its value $z$ on the identity is
$r$. Indeed inserting only identities in
\eqref{alttr09} gives $\prod_{i=0}^r(z-i)=0$,
by adding each successive letter either as a
new cycle or after an existing letter with
opposite sign. Over the fraction field with
dual numbers all factors except $z-r$ are
units. Apply Lemma~\ref{psmat09} and the common
rescaling in Theorem~\ref{dthun09}. The power
marks recover the signed characteristic
polynomials of the lift by Newton's identities.
At each new moving place the mixed marks $F^u I$,
$1\le u\le r$, now give the hypotheses of
Lemma~\ref{tamecomm09} since $F,I$ commute
by \eqref{localflat9}. Thus the lifted inertia
matrix equals $1+\eta(x_e(F)-1)$ with $\eta$
fixed by the dual number map. Multiplication
by $x_e(g)$ gives \eqref{dtht09} on dual traces
for arbitrary $g$.

The proof with $J'$ and $\ell$ now applies
without change. The chosen Frobenius trace
increments vanish by the marks for $F$ and
the fact that the moving polynomial coefficients
belong to $U$. To kill the remaining scalar
it suffices to take elements $z$ of the specified
local group with $\epsilon(z)\ne1$. Their
positive powers have nontorsion abelian pro-$p$
image and hence the required local trace
identity by \eqref{mrk09}. This proves vanishing
on all traces and therefore on every signed
variable as before. On each finite variable
series ring the dual number map is local so
continuous in the maximal ideal topologies.
It agrees with the original map on polynomials,
hence on that ring by truncation. Taking the
union proves the assertion.
\end{proof}

\section{Regularity of the image of the ordinary parameters}\label{ig09}

We now verify the geometric hypotheses in
\eqref{critreg09}. There are two different maps of
local rings. The map from the coefficient ring $U$
to the ordinary parameter image was treated in
\S\ref{dth09}. Here we study the inclusion of that
image in the ordinary Galois domain. We will show
that the latter map is faithfully flat at the
points in question. The proof uses the products
of matrices which annihilate a prescribed flag.

\subsection{Lifting a flag with repeated characters}

Work over a field $k$ with $D=k[e]/(e^2)$. Let
$\rho$ be an upper triangular representation of a
group $G$ over $k$ of rank $r$, with ordered
diagonal characters $\chi_i$. Assume
\begin{equation}\label{igrep09}
 \chi_i=\chi_j,\ i<j
    \quad\Longrightarrow\quad
      j=i+1,\qquad \rho(g)_{i,i+1}\ne0
                         \text{ for some }g\in G .
\end{equation}
Let $\rho'$ and $\chi_i'$ be lifts to $D$, without
a triangularity condition on $\rho'$. Write
\[
                      B_i(g)=\rho'(g)-\chi_i'(g)1 .
\]
A word is a product
$B_{i_1}(g_1)\cdots B_{i_n}(g_n)$ with $n\ge0$ and
$g_1,\ldots,g_n\in G$; its index sequence is
$(i_1,\ldots,i_n)$.

\begin{lem}\label{igflag09}
Suppose every word with $1,2,\ldots,r$ as an
ordered subsequence of its indices vanishes.
Then $\rho'$ admits a basis reducing to the
standard basis in which it is upper triangular
with diagonal $\chi_i'$ in the indicated order.
For a lower triangular representation the assertion
holds with the reverse index order and the transposed
entry in \eqref{igrep09}.
\end{lem}
\begin{proof}
Use $F_i=\langle e_1,\ldots,e_i\rangle$ for the
standard flag over $k$. We need two calculations
with the reductions $\bar B_j$.

First,
\[
 \textstyle\sum_{g_{i+1},\ldots,g_r\in G}
 \operatorname{im}\bar B_{i+1}(g_{i+1})\cdots\bar B_r(g_r)=F_i .
\]
The images lie in $F_i$ by upper triangularity
and the zero in diagonal position $j$ of $\bar B_j$.
For each $l\le i$ produce a vector in these images
with last nonzero coordinate $l$. Apply the product
to $e_l$ and choose each argument so that its
$l$-th diagonal entry is nonzero. This works unless
$l=i$ and $\chi_i=\chi_{i+1}$. In that case start
with $e_{i+1}$, preserve the last nonzero coordinate
$i+1$ through the factors of subscript $>i+1$,
then apply $\bar B_{i+1}(g)$ with the nonzero entry
of \eqref{igrep09}. Its $i$-th and $(i+1)$-st
diagonal entries are both zero, so the resulting
last nonzero coordinate is $i$.

Second,
\[
 \textstyle\bigcap_{g_1,\ldots,g_i\in G}
 \ker\bar B_1(g_1)\cdots\bar B_i(g_i)=F_i .
\]
The products kill $F_i$ by the flag calculation.
If a vector has last nonzero coordinate $l>i$,
choose the arguments to keep it nonzero there
through all factors. The exceptional case is
$l=i+1$ and $\chi_i=\chi_{i+1}$. Now the first
factor acting on it, $\bar B_i(g)$, can be chosen
to put its last nonzero coordinate at $i$, by the
same computation. The remaining factors preserve
that coordinate for suitable arguments since
$\chi_i$ differs from all preceding characters.
This proves the second calculation, also for
$i=0$ by the empty product convention.

For each $j$ lift $e_j$ to a linear combination
$v_j$ of image vectors of $B_{j+1}\cdots B_r$,
using the first calculation. The $v_j$ form a
basis over $D$ by reduction. The products
$B_1\cdots B_i$ kill $v_1,\ldots,v_i$ by the
subsequence hypothesis. Indeed for $j\le i$
the concatenated word can use its first $i$
letters and the last $r-i$ letters. Their common
kernel is just the span of these $i$ vectors.
Reduce any element of the kernel, use the second
calculation and subtract a combination of the
$v_j$ to obtain $e u$. The reduction of $u$
is again in the indicated common kernel over
$k$, proving the assertion since $e^2=0$.
Consequently
$B_i(g)v_i\in\langle v_1,\ldots,v_{i-1}\rangle$
for every $g\in G$, as it is killed by every
prefix of length $i-1$.
This proves the lemma. Reversing the basis and
the prescribed list gives the lower case.
\end{proof}

\subsection{Derivations on the ordinary parameter image}

Let $C=R_\triangle/\mathfrak z$ of
Theorem~\ref{tricomp09} with no imposed zero cuts,
no block separations, and any subset of the allowed
inertia prescriptions. Put $A=\operatorname{im}(R\to C)$
for the parameter image, where $R=\mathcal T_{S,r}$.
Both $A$ and $C$ are quotients of finite variable
formal power series rings over $\mathcal O$, with local
maps. For $A$ this follows from Lemma~\ref{inford09}.
That argument uses only the image of a finite
generating set of the pro-$p$ group, its inverse
generators and all off-level indices, so also applies
before imposing the prescriptions.

Take a prime $P$ of $C$ contained in the residual
prime of Theorem~\ref{quietchain09}, with
$D=C/P$ of characteristic zero. Assume at $P$
that all cuts are nonzero, \eqref{avoidtri09}
holds and the local representation in its own
orientation satisfies \eqref{igrep09} over
$k=\operatorname{Frac}D$, reversing the convention
for a lower flag. In particular the character
equalities in \eqref{igrep09} are equalities of
characters on the whole local group. Write
$Q=P\cap A$.

\begin{prop}\label{iglift09}
For each $\mathcal O$-derivation $d:A\to D$
via the given map there is a nonzero $u\in D$
such that $u d$ extends to an $\mathcal O$-derivation
$C\to D$ via the quotient.
\end{prop}
\begin{proof}
Use the homomorphism $A\to D[e]/(e^2)$,
$a\mapsto\bar a+e\,d(a)$. Use $x$ for the ordinary
global matrices over $D$. By the nonzero cuts
and the full residual array span on the cyclotomic
kernel, the $x(g)$ span $M_r(k)$. At moving
places the discriminant on $D$ is nonzero by
specialization to the residual solution, where
the diagonal entries are distinct. The identities
\eqref{mrk09} and \eqref{alttr09}, the value
$r$ at one and all prescriptions hold on $A$.
As in Theorem~\ref{dthun09}, obtain $x_e$ over
$k[e]/(e^2)$ with the given trace, realizing
the lift of $x$ and integral and continuous after
a common rescaling. Rescale the increments of
all traces, characters and other parameter values
together. The power marks and Newton identities
recover the Frobenius polynomials with the
varied coefficients. The mixed marks $F^u I$
for $1\le u\le r$ and commutation by
\eqref{localflat9} then give the tame equations
for $x_e$ by Lemma~\ref{tamecomm09}. That lemma
allows an arbitrary polynomial over the dual
numbers, here the chart with its varied coefficients.

At a place over $p$ take the local group with
the flag in upper order, reversing the indices
in the lower case. In the ordinary component,
the global representation on this group is
conjugate over $\operatorname{Frac} C$ to a
triangular one with the specified diagonal.
For any word of Lemma~\ref{igflag09}, now
formed with the ordinary global matrices on
this group and their specified characters,
the product vanishes. Indeed each factor preserves
the flag, and those of indices $r,\ldots,1$
in the order of application successively lower
it. Thus the trace of the word after multiplication
on the left by any global group matrix is zero.
This trace belongs to $A$. Expand the product
and use $T(g)$ for the trace of each resulting
group element, including products across groups.
The scalar coefficients only use local character
values.

After applying the given dual number map, the
same trace vanishes for $x_e$ and the varied
characters. The matrices $x_e(g)$ span the full
matrix algebra over $k[e]/(e^2)$ since a basis
modulo $e$ lifts to a basis. The trace pairing
is perfect by the matrix units, so each such
word vanishes for the lifted data. Use the
constant intertwining matrix $H_v$ of \S\ref{sucg09} at $P$
to put the reduction in the given local basis.
Apply Lemma~\ref{igflag09} to adjust that intertwining matrix
by a matrix reducing to one. This produces
triangular matrices with the exact varied
diagonal characters, in the required orientation.
It is here that an adjacent coincidence with
a nonzero intervening entry is permitted.

To obtain a derivation on
the selected component, keep the cuts fixed,
recover the intertwining matrix without its right diagonal
factor in the lower case, and use $M_t^{-1}$
on global and intertwining matrices over the dual
numbers of $k$. Use the local triangular matrices
as the local arrays. Keep the old extra
multiplicative coordinates $a_j$ for $j\ge1$
and solve $e_j=(m_j-a_j)/t_j$ on the groups and
intertwining matrices as in Proposition~\ref{tangext09}.
This enforces the extended product and intertwining matrix
laws, with zero local extras on torsion since
the varied characters are trivial there. The
constant terms are the old integral data over
$D$. All the new increments are continuous
and integral after clearing a common denominator,
by the finite intertwining matrix and cut formulas and the
continuity argument in that proposition. Rescale
all increments by the same factor. The result
gives a map $R_\triangle\to D[e]/(e^2)$, coinciding
on the parameters with the original lift after
all the rescalings. Agreement on each finite
series ring follows by locality and truncation.

By Proposition~\ref{regmid09}, localization of
$R_\triangle$ at the preimage of $P$ has kernel
$\mathfrak z$. Each element of $\mathfrak z$
therefore has an annihilator with nonzero image in
$D$. Such an annihilator acts injectively on
$D[e]/(e^2)$ since $D$ is a domain. The map
factors through $C$, and the coefficient of $e$
is the required lift.
\end{proof}

\subsection{From tangent lifting to faithful flatness}
\sectionopening{In this subsection, we relate the lifting of tangent vectors to faithful flatness (Lemma~\ref{iggraph09}).}

\begin{lem}\label{iggraph09}
Let $A\subseteq C$ be a local inclusion of
quotients of finite variable power series rings
over $\mathcal O$, both domains, given by a local
$\mathcal O$-map. Let $P,Q,D,k$ have the meanings
above, with $D$ of characteristic zero.
Assume the following conditions.
\begin{enumerate}
\item In a presentation of $C$ over $\mathcal O$
the equations localized at $P$ are generated
by a list whose formal gradients in the variables
are independent over $k$.
\item Every $\mathcal O$-derivation $A\to D$
extends to $C\to D$ after multiplication by
a nonzero element of $D$.
\end{enumerate}
Then the equations of $A$ localized at $Q$ have
generators with independent formal gradients.
In particular $A_Q$ is regular local. Also
$A_Q\to C_P$ is faithfully flat, with a local
presentation by equations in extra formal
variables having independent gradients in
those variables.
\end{lem}
\begin{proof}
Write $A=T/I$ with $T=\mathcal O[[X]]$ and
present $C$ in variables $Z$ as in part 1.
Choose lifts $f_i(Z)$ of the images of $X_i$
in the maximal ideal. In $V=T[[Z]]$ adjoin
the equations $X_i-f_i(Z)$ to those for $C$.
This presents $C$ since translation by the
$f_i$ gives an automorphism of the series
ring. Let $J$ be the full ideal so obtained.
Use $\tilde Q,\tilde P$ for the preimages of
$Q,P$ in $T,V$. The equations of $J$ at
$\tilde P$ have generators with independent
gradients, by part 1 and the identity block
of derivatives in the new equations.

Choose $a_1,\ldots,a_l\in I$ whose gradients
are a basis for the span of the gradients of $I$
over $k$. They still have independent gradients
in $V$. Extend them to a list
$a_1,\ldots,a_l,g_1,\ldots,g_m$ in $J$ giving
a basis of the gradient span for $J$. The list
generates $J V_{\tilde P}$. Indeed on the fibre
of this ideal modulo $\tilde P$ the formal
gradient map is injective by the independent
generating list already constructed. Apply
Nakayama.

We claim the gradients of $g_1,\ldots,g_m$
in the $Z$ variables alone are independent over
$k$. Any $X$-direction over $k$ killing the
gradients of $a_1,\ldots,a_l$ kills those of
$I$. After clearing denominators in $D$, formal
directional differentiation gives an
$\mathcal O$-derivation $A\to D$. By part 2
it lifts after another nonzero multiplier.
An integral derivation on either power series
ring via the local map into $D$ is continuous,
since on the $n$-th maximal ideal power its
values are in the $(n-1)$-st. It is therefore
given by the values on the variables. Dividing
back in $k$, we obtain an extension of our
direction to $(X,Z)$ killing all gradients of
$J$. Any combination of gradients of the
$g_j$ with zero $Z$-part thus kills every
$X$-direction in the indicated kernel. Its
$X$-part is in the span of the gradients of
the $a_i$ by linear algebra. Independence of
the full list proves the claim.

Put
\[
      B=T_{\tilde Q}/(a_1,\ldots,a_l),\qquad
      M=V_{\tilde P}/(a_1,\ldots,a_l).
\]
The map $B\to M$ is flat. In fact $T[[Z]]$
is flat over $T$ by the finite presentation
argument in Lemma~\ref{jacreg9}, and one can
localize and base change. On the closed fibre
$M/\mathfrak m_B M$ the $g_j$ form a regular
sequence. Here one needs no identification of
the fibre with a formal series ring over a
field. The partial derivatives in $Z$ extend
to the localization and kill the base. They
descend to this fibre. Invert a nonzero minor,
which is a unit at the prime, to obtain
derivations $D_i$ on the fibre with
$D_i g_j=\delta_{ij}$. In particular
$D_i$ descends modulo the earlier equations.
On that local quotient put $g=g_i$ and $D'=D_i$.
If $g u=0$ and $u=g^{n-1}v$ for $n\ge1$, then
$(D')^n(g^n v)=0$ gives $n!v=0$ modulo $g$.
The integer $n!$ is a unit since this is an
algebra over the residue field of $B$ of
characteristic zero. Thus $u\in(g)^n$.
Induction and Krull intersection
\cite[Lemma~10.51.4]{Krull9} give $u=0$.
All equations belong to the maximal ideal.
This proves regularity of the sequence.

Now $M/(g_1,\ldots,g_m)=C_P$ is flat over $B$
by the induction on the closed fibre in
Lemma~\ref{jacreg9}. Explicitly at each stage
the current local ring is flat over $B$ and
multiplication by the next equation stays
injective after quotient by any proper ideal
of $B$, by the separated maximal ideal
filtration over $B$ and the closed fibre
calculation. The ideal criterion gives flatness
of the next quotient. Since the map is local,
this flatness is faithful. For any nonzero module,
a nonzero cyclic submodule stays nonzero because
its annihilator is a proper ideal and thus stays
proper, and the inclusion is preserved by flatness.

In particular $B\to C_P$ is injective. It kills
$I$, which proves $I T_{\tilde Q}=(a_1,\ldots,a_l)$.
Hence $B=A_Q$. The chosen $a_i$ have independent
gradients already over $\kappa(Q)$, since they do
over $k$, and are independent in the cotangent
space of $T_{\tilde Q}$ by differentiation. The
latter ring is regular local, so their quotient
is regular local by \cite[Remark~10.160.9 and
Lemmas~10.110.6, 10.106.3]{StReg9}. In the
relative presentation $M$ is the localization
of $A[[Z]]$ at the preimage of $P$, since
$I$ is finitely generated and the $a_i$
generate it after localization. One first forms
power series over $A$ and only then localizes.
The $g_j$ cut out $C_P$ in this ring.
\end{proof}

\begin{cor}\label{igimage09}
Under the hypotheses of Proposition~\ref{iglift09}
the parameter image $A_Q$ is regular local, and
$A_Q\to C_P$ is faithfully flat with the relative
presentation of Lemma~\ref{iggraph09}.
\end{cor}
\begin{proof}
The independent Jacobian generators for $C$ at
$P$ are exactly those exhibited in the proof of
Proposition~\ref{regmid09}, since $\mathfrak z$
localizes to zero there in the full triangular
presentation. Proposition~\ref{iglift09} gives
the other hypothesis.
\end{proof}

\subsection{Prescribing the inertia characters}

We apply the result at the two sorts of primes
of Corollary~\ref{dthapp09}. In this application
all diagonal characters at a given local group
are pairwise distinct as characters, even though
we allow equality on inertia. To distinguish the
notation, use $u_1,\ldots,u_c$ below for the
inertia equations denoted by $t_1,\ldots,t_c$
in \eqref{critreg09}. These are separate from
the cut parameters.

\begin{thm}\label{igcrit09}
For the ordinary domains of \S\ref{assemb09}
and sufficiently high levels $S\subseteq T$
allowing $T=S$, put
\[
  R=\mathcal T_{T,r},\qquad
  J=J_X(T),\qquad
  \mathfrak q=\pi_{TS}^{-1}J_X(S).
\]
Use $J_0$ for the ordinary kernel at $T$ before
inertia prescriptions, keeping $W=0$. Take
the prescriptions of \S\ref{critl09}. Then
$(R/J_0)_{\mathfrak q}$ is regular local and
all three assertions of \eqref{critreg09} hold.
In fact the $u_i$ are part of a regular system
of parameters of $(R/J_0)_{\mathfrak q}$.
\end{thm}
\begin{proof}
Write $C^0,C^1$ for the ordinary domains at $T$
before and after imposing the prescriptions,
respectively. Write $C^2=C_X(S)$. By
Lemma~\ref{compinc09} there are surjections
$C^0\to C^1\to C^2$. Put $P_j=\ker(C^j\to C^2)$
for $j=0,1$.
They lie under the compatible residual primes.
Their contractions to $R$ are both $\mathfrak q$
by the level formula on the signed and tame
coordinates.

On $C^2$ all cuts are nonzero and
\eqref{allrat09} holds. Distinctness of local
characters follows by further specialization
to the generic diagonal of $S$. All the
uniformizer values there are independent
parameters for positions at the same place,
by Lemma~\ref{genbase09} and the absence of
block identifications. Thus the hypotheses of
Proposition~\ref{iglift09} hold at $P_0,P_1$.
Corollary~\ref{igimage09} gives both regularity
assertions and in particular a faithfully flat
local inclusion
\[
              A=(R/J_0)_{\mathfrak q}
                      \longrightarrow (C^0)_{P_0}.
\]

In the full triangular presentation the change
of prescriptions is exactly quotient by the
$u_i$. Indeed the local character coordinates
in \S\ref{tri09} distinguish a basis for the
free inertia part. Fixing their values imposes
the desired restrictions by continuity. The
same strict and global equations are then
evaluated with those substitutions. At the
preimages of $P_0,P_1$ the full presentations
localize to the displayed component rings by
Proposition~\ref{regmid09}. Consequently
\begin{equation}\label{igloc09}
                  (C^0)_{P_0}/(u_1,\ldots,u_c)
                      \simeq (C^1)_{P_1}.
\end{equation}
The map $R_{\mathfrak q}\to(C^1)_{P_1}$ has kernel
$J R_{\mathfrak q}$, since $R/J$ injects into
$C^1$ and the latter is a domain. By faithful
flatness the contraction of the ideal on the
left of \eqref{igloc09} to $A$ is generated by
the $u_i$ there. Indeed a nonzero cyclic
submodule of the quotient of $A$ stays nonzero
and injects into the extended quotient. Taking
preimages in $R_{\mathfrak q}$ proves the
ideal equality of \eqref{critreg09}.

Finally the $u_i$ have independent classes in
the cotangent space of $(C^0)_{P_0}$. To see
this take the independent Jacobian generators
in the strict local and global variables from
Proposition~\ref{regmid09}. The $u_i$ are
distinct diagonal variables minus constants,
so adjoining their rows preserves independence,
by the minor in the strict and global variables.
For each $i$ choose a direction over
$\operatorname{Frac} C^2$ killing the original
rows and taking the values of the $i$-th
coordinate functional on the added rows.
Formal differentiation and the quotient rule
give a derivation on $(C^0)_{P_0}$ into its
residue field with these values, killing the
square of its maximal ideal. Restricting to
$A$ shows independence there as well, by the
embedding of residue fields. Extend to a
regular system of parameters of the regular
local ring $A$ and apply
\cite[Lemma~10.106.3]{StReg9}. This proves
the regular sequence assertion.
\end{proof}

Thus, once the finite module condition is
provided by the generic ordinary coefficient,
the relative tangent and regularity assumptions
of Theorem~\ref{critch09} at both types of primes
follow from the ordinary geometry. The conditions
on the action of operators on cohomology, including
\eqref{orsand09} and \eqref{critabs09}, still
require a spectral argument.

\section{Which simple modules occur after specialization?}\label{kzi09}

We turn to the spectral condition \eqref{critabs09}.
We will characterize failure by a two-sided ideal
of a single algebra, independent of the point.
There are two issues in passing to a fibre.
An operator acting trivially on cohomology may
act nontrivially after a change of coefficients.
Also the algebra generated by the operators
on a fibre can have a smaller dimension than
the reduction of the original algebra.

\subsection{The algebra over the coefficient ring}

Let $V$ be a commutative Noetherian ring, $p$
a rational prime, and $Y$ a bounded above
complex over $V$ satisfying \eqref{rankform9}
in every degree with scalar a power of $p$,
with the rank bound zero outside a finite
interval. Give cochain operators indexed by a
set $\mathcal L_*$, and put
\[
                   \mathcal F=V\langle\mathcal L_*\rangle
\]
for the free associative algebra on these letters
over $V$, with multiplication given by composition.
Define the two-sided ideal
\begin{equation}\label{kzin09}
    I_Y=\{f\in\mathcal F:H^i(f[1/p])=0
                                   \text{ for every }i\}.
\end{equation}
Here $f[1/p]$ is evaluated on $Y[1/p]$. We will
use any homomorphism $V\to k$ to a field with
$p$ invertible, writing $Y_k=Y\otimes_V k$.
A simple module in this discussion is a nonzero
finite dimensional $k$-space $M$ carrying
operators for the letters, with no proper nonzero
invariant subspace. Occurrence means being a
subquotient of some $H^i(Y_k)$ as a
$k\langle\mathcal L_*\rangle$-module, with the
same map on coefficients.

\begin{thm}\label{kzisp09}
The quotient $\mathcal F/I_Y$ is finite over $V$.
For any such $k$ and any simple $M$, writing
$\rho$ for its operator action, one has
\begin{equation}\label{kziocc09}
   M\text{ occurs}\quad\Longleftrightarrow\quad
                     I_Y\subseteq\ker(\rho|_{\mathcal F}).
\end{equation}
Moreover, at any such specialization the product
of sufficiently many elements of $I_Y$ acts by
zero on all $H^i(Y_k)$, with a bound depending
only on the length of the interval in the rank
hypothesis.
\end{thm}

\begin{proof}
Use the map
\[
              f\longmapsto (s_i f^i t_i)_i
\]
of \eqref{rankform9}, with $f^i$ denoting the
operator in degree $i$. The target is finite
free over $V$ since only the indicated finite
interval occurs. The kernel is contained in
$I_Y$ by the double composition argument of
Proposition~\ref{testfin09}. Thus the quotient
in the theorem is the image of a finite module.
The same argument with $s_i$ on cycles in
Lemma~\ref{pmff09} shows that $H^i(Y[1/p])$ is
finite over $V[1/p]$, and is zero outside the
interval.

Fix the prime $\mathfrak a=\ker(V\to k)$ and put
$B=V_{\mathfrak a}$, with maximal ideal
$\mathfrak m$ and residue field $k_0\subseteq k$.
Over $B$ use Lemma~\ref{pmff09} to replace $Y_B$
by a minimal finite free complex $P$ supported
in the given interval. Use transport by the
homotopy equivalence for the operators. Thus we
obtain an algebra map from
$B\langle\mathcal L_*\rangle$ to the ring of
cochain endomorphisms of $P$ modulo homotopy,
since the inverse maps compose to the identities
up to homotopy. Write $E$ for its image, and $E_H$
for the induced image on the sum of the
cohomology modules of $P$. Both are finite over
$B$ by Noetherianity. By exactness of localization,
\begin{equation}\label{kzih09}
               E_H=(\mathcal F/I_Y)\otimes_V B .
\end{equation}
Indeed one localizes the action on the finite
cohomology over $V[1/p]$, and endomorphisms of a
finitely presented module commute with localization,
by writing them as a kernel using a presentation.

The kernel of $E\to E_H$ is nilpotent, with the
following bound. If a map $a$ on
$P$ is zero in degrees above $i$, its component
in degree $i$ has image in cycles. After composing
on the left with a map $b$ acting trivially on
cohomology, $(ba)^i$ has image in boundaries.
Lift it through the incoming differential by
freeness of the source $P^i$. Subtracting the
homotopy with this one component kills degree $i$
and keeps all higher components zero. Start with
$a=1$ and descend from the largest degree. A
product of as many maps acting trivially as there
are degrees in the interval is null-homotopic.
The bound may be taken at least one even for a
zero complex. In particular this proves the last
assertion after tensoring with $k$.

There is a map
\[
                 E\otimes_B k_0
                   \longrightarrow\prod_i
                         \operatorname{End}_{k_0}(P^i_{k_0}),
\]
since homotopies reduce to zero between maps of
the minimal complex. Its kernel too is nilpotent.
Let $\widetilde E$ be the preimage of $E$ among
cochain endomorphisms, a submodule of the finite
free module $F=\prod_i\operatorname{End}_B(P^i)$.
A lift of an element in the kernel lies in
$\widetilde E\cap\mathfrak m F$. Products of $l$
such lifts lie in $\widetilde E\cap\mathfrak m^l F$,
which is contained in $\mathfrak m\widetilde E$
for $l$ sufficiently large by the graded module
argument of Proposition~\ref{regmid09}. This is
the claimed nilpotence.

Extend both maps to $k$. In
$E_k=E\otimes_B k$ the two quotients
\[
        E_H\otimes_B k,\qquad
        E_{\rm res}=\operatorname{im}
              \big(E_k\longrightarrow
                      \textstyle\prod_i\operatorname{End}_k(P_k^i)\big)
\]
therefore have nilpotent kernels. For the first,
the kernel is the image of the tensor product
of the original nilpotent ideal by right exactness.
For the second, use flatness of $k$ over $k_0$.
Any nilpotent two-sided ideal annihilates every
simple module, since otherwise its product with
the module would be the entire module and then
so would all its positive powers. Consequently
the two quotients have the same simple modules
as $E_k$, via the quotient maps.

By minimality, $P_k^i=H^i(P_k)$, with the same
letter actions as on $H^i(Y_k)$ via the given
equivalence. Each simple module for $E_{\rm res}$
occurs in one of these degrees. Indeed the regular
left module embeds in a finite sum of copies of
the $P_k^i$ by evaluating operators at basis vectors,
and it surjects onto any simple module by acting
on a nonzero vector. A simple subquotient of a
finite direct sum is a subquotient of one summand.
For two summands restrict the quotient map on the
submodule to its intersection with the first.
If this restriction is zero the quotient factors
through the projection to the second, and otherwise
the restriction is onto. Iterate this argument.
Finally the factorization through $E_H\otimes_B k$
is exactly the kernel condition in \eqref{kziocc09}
by \eqref{kzih09} and the prescribed scalar action.
This proves both directions.
\end{proof}

\subsection{Recording the signed variables as scalars}

Return to $R=\mathcal T_{S,r}$ over $U$.
Take $V$ a quotient of $U$ and impose an
ideal $\mathfrak b$ of $R$ containing the
kernel of $U\to V$. Use the preceding theorem
over $V$ and divide the letters into the
signed operators and a remaining list
$\mathcal L$. For a homomorphism $g:R\to k$
killing $\mathfrak b$, the simple modules in
question have the signed operators acting by
the scalars $g(T_{\nu,j})$. Other operators
can act by arbitrary matrices. Let
\[
  \mathcal A=R\langle\mathcal L\rangle,\qquad
  \alpha:V\langle\mathcal L_*\rangle
                     \longrightarrow(\mathcal A/\mathfrak b\mathcal A)
\]
be the substitution sending each signed letter
to $T_{\nu,j}$, preserving the other letters and
using the indicated coefficient map. Write $N_Y$
for the inverse image in $\mathcal A$ of the
two-sided ideal generated by $\alpha(I_Y)$.

\begin{prop}\label{kzicentral09}
The algebra $\mathcal A/N_Y$ is finite over $U$.
A simple module over a field with $p$ invertible,
with coefficient map $g:R\to k$ and actions of
$\mathcal L$, occurs with the prescribed signed
scalars and $g(\mathfrak b)=0$ if and only if the
kernel in $\mathcal A$ contains $N_Y$.
In particular occurrence is preserved on passing
to a larger such kernel of a simple module.
\end{prop}
\begin{proof}
The criterion follows from \eqref{kziocc09}
by substitution. For finiteness put
$D=\mathcal A/N_Y$, and let $D_0$ be the image
in $D$ of the free algebra over $V$ under the
displayed substitution. It is finite over $U$
by Theorem~\ref{kzisp09}. Let $P_0$ be the
image of the commutative polynomial ring on the
signed variables over $U$. It is a submodule
of $D_0$, hence finite over $U$. We show that
the entire image of $R$ is $P_0$.

There is nothing to prove if $D=0$. Otherwise
the kernel on $R$ is contained in its maximal
ideal. Choose a finite list of the shifted
signed variables containing all variables
needed to represent a set of $U$-module
generators of $P_0$ by polynomials, and let $R'$
be the corresponding finite variable power
series ring over $U$. Its image is $P_0$.
Indeed this image is a quotient of $R'$ by
an ideal and is a complete Noetherian local
ring. In that ring $P_0$ is closed by the
finite length stabilization argument of
Proposition~\ref{testfin09} applied to a linear
map from a finite power of $U$. Truncation
shows that every element of $R'$ maps into it.

Now each further shifted variable can be replaced
by a polynomial in this fixed list with the
same image. The replacement belongs to the
maximal ideal of $R'$ since the two representatives
differ by an element in the kernel on $R$.
Perform these substitutions on any series in a
finite list of variables. They give a series in
$R'$ with the same image. Indeed the difference
of a formal series in two lists of arguments
belongs to the ideal of the pairwise differences,
by subtracting one variable at a time and using
the difference of powers formula before substitution.
This argument uses only the complete power series
ring in the combined finite lists. Thus $D_0$
contains the image of $R$ as well as all remaining
letters and so is $D$. This also proves that $D$
is generated by the signed and remaining letters
over $U$ before taking any further series.
\end{proof}

We refer to the kernels in $\mathcal A$ of
these occurring simple modules over algebraically
closed fields of characteristic zero as
\emph{constituent kernels}. The contraction to
$R$ is the kernel of the scalar map. The quotient
of $R$ by this contraction is finite over $U$
by Proposition~\ref{kzicentral09} and Noetherianity.
The proof uses the integral rank identity over
$V$ before inverting $p$. A bound on the dimensions
of the individual fibres alone does not give
that finiteness.

\subsection{The complementary cone}

Use $\mathcal M$ of \S\ref{orpr09} generated
by signed operators and a list $\mathcal L$.
The letters may be taken free, keeping the
same actions. Let $Y^c$ be the cone in the proof
of Proposition~\ref{critspan09} on the quotient
stages, with product and passage to
$V=U/(W,\mathfrak a)$ before extending to $L_0$.
Its extension to $L_0$ is $C$ there. We use
only stage operators acting on the indicated
quotient and on this whole cone. Set
$\mathfrak b=(W,\mathfrak a)R$ for this cone.
Use the same $\mathfrak b$ to specify the points
of $Y^o$ under consideration, but form $I_{Y^o}$
over $U/(W)$ before imposing $\mathfrak a$.
We may also use $\mathfrak b=(W)R$ for the
unrestricted ordinary calculation. The hypotheses
on both complexes hold by Theorem~\ref{critbetti9},
since the homotopy outside a fixed interval gives
\eqref{rankform9} there with rank zero.

Let $k=\kappa(\mathfrak q)$ at a prime of
\S\ref{critl09}. Define the two-sided ideal
\begin{equation}\label{kzip09}
             P_{\mathfrak q}
                =\ker\big(\mathcal A\to k\big)
\end{equation}
using the residue map on $R$ and the ordinary
values $\theta$ on the remaining letters.
The value on the signed letters, before
substitution, is then exactly the prescribed
signed value. We assume $\theta$ comes from
$\Theta$ of \eqref{ortheta09} as there.

\begin{cor}\label{kzimiss09}
Condition \eqref{critabs09} is equivalent to
$N_{Y^c}\not\subseteq P_{\mathfrak q}$, or
equivalently to $P_{\mathfrak q}$ not being a
constituent kernel of the cone. When the condition
holds, the separating polynomial can be taken
over $V$, trivial on the cohomology of $Y^c[1/p]$.
Its specified value at $\mathfrak q$ can be
written as the reduction of a fraction of
ordinary parameter values with numerator and
denominator both nonzero at $\mathfrak q$.
\end{cor}
\begin{proof}
If the inclusion holds, the one-dimensional
module with values as in \eqref{kzip09} is a
subquotient in a degree on the fibre, by
Proposition~\ref{kzicentral09}. This rules out
\eqref{critabs09}. It also gives the stated
constituent kernel after extension to an
algebraic closure. Conversely every constituent
kernel contains $N_{Y^c}$.

For noninclusion take $f\in I_{Y^c}$ whose image
under substitution has nonzero value at
$\mathfrak q$. Such an $f$ exists because
$P_{\mathfrak q}$ contains $\mathfrak b$ and
the substituted elements generate the remaining
ideal. A sufficiently high power of $f$ acts
by zero on the fibre cohomology by
Theorem~\ref{kzisp09}, and its value is still
nonzero. This gives the polynomial, retaining
trivial action on cohomology after inverting $p$
over $V$. Lift its finitely many coefficients
to $U$ to evaluate on the unrestricted ordinary
component. Its image under $\Theta$ belongs to
$(R/J_0)_{\mathfrak q}$ and is a unit there
by the nonzero reduction. Writing that unit as
a quotient gives the asserted fraction.
\end{proof}

Suppose $\mathfrak q\subseteq\mathfrak q'$ are
two such primes and the generic letter values
are defined in $(R/J_0)_{\mathfrak q'}$. They
give both specializations by reduction.
Then $P_{\mathfrak q}\subseteq P_{\mathfrak q'}$,
by evaluating every polynomial first in that
local ring. Thus occurrence on the cone at
$\mathfrak q$ implies occurrence at $\mathfrak q'$.
Equivalently, absence at $\mathfrak q'$ implies
absence at $\mathfrak q$. The same implication for
occurrence on $Y^o$ holds with the corresponding
ideal. In particular a generic signed line
preserved by the letters as in
Lemma~\ref{orthetamake09} yields occurrence
of the ordinary character as a subquotient at
the primes under consideration. First use
$\mathfrak b=(W)R$ at the generic point of
$J_0$, then specialize and impose $\mathfrak b$
on the scalar map. This last assertion alone
gives no multiplicity bound.

All these implications use a fixed system.
When different orderings meet at the same scalar
prime their values on additional letters could
differ. To identify their constituent kernels
one has to compare the values on the common
letters as well, using the same identification
of coefficients and of the comparison cone.

\section{Cutting a chain of constituent kernels by one equation}\label{kzp09}

We next prove a dimension statement for the
noncommuting operator algebra. It allows a new
scalar equation to be imposed while preserving
a strict specialization. The scalar ring of
a component need not be normal. We reduce
the dimension argument to a single commutative
algebra obtained by adjoining one operator.

\subsection{Prime ideals over a finite central algebra}

Use two-sided ideals throughout for a possibly
noncommutative ring. A proper ideal $P$ is prime
if $IJ\subseteq P$ implies $I\subseteq P$ or
$J\subseteq P$ for ideals $I,J$. Equivalently $x B y\subseteq P$ implies
$x\in P$ or $y\in P$ in a ring $B$, by applying
the definition to the ideals generated by the
two elements.

\begin{lem}\label{kzpprime09}
Let $B$ be finite over a commutative ring $R_0$
acting centrally. The prime ideals of $B$ with
scalar quotient of characteristic zero are
exactly the kernels of simple representations
over algebraically closed fields of characteristic
zero with $R_0$ acting by scalars. Here simplicity
is over the field of the representation, as in
\S\ref{kzi09}. Strict inclusions of such prime
ideals contract to strict inclusions in $R_0$.
\end{lem}
\begin{proof}
If $M$ is a
simple module over a ring $B'$, each nonzero
$B'$-linear endomorphism is invertible by
simplicity. Use the opposite division ring
$D$ of these endomorphisms to make $M$ a right
$D$-space. For $D$-independent $x_1,\ldots,x_n$,
\[
  \{(b x_1,\ldots,b x_n):b\in B'\}=M^n .
\] Induct on $n$, starting with simplicity
for $n=1$. Project onto the first $n-1$ entries.
The kernel maps onto either zero or all of $M$
in the last entry. In the former case the last
entry is a $B'$-linear function of the first
$n-1$, hence a sum of endomorphisms on the
individual entries. Evaluation at $b=1$ contradicts
independence. This proves the assertion.

For a finite dimensional simple representation
over an algebraically closed field take $B'$ to
be the algebra generated over the field. Each
endomorphism commuting with $B'$ has an
eigenvalue, so is scalar by the division
property. The assertion on tuples gives the full
matrix algebra as the field span of the image
of $B$. Thus the kernel in $B$ is prime. Indeed
for two nonzero matrices $x,y$ one has
$x E y\ne0$ for some matrix $E$, by sending one
nonzero vector in the image of $y$ outside the
kernel of $x$. This nonvanishing is then possible
for some image of an element of $B$.

Conversely let $P$ be prime. Its scalar
contraction $\mathfrak p$ is prime and $B/P$
is torsion free over $R_0/\mathfrak p$ by the
prime condition and centrality. On inverting
the nonzero scalars we obtain a nonzero
finite dimensional prime algebra $B'$ over
$F=\operatorname{Frac}(R_0/\mathfrak p)$.
Primeness follows by clearing denominators in
the criterion with $x B y$. Take a nonzero
minimal left ideal $M$ of $B'$. Its annihilator
is zero, since it annihilates the nonzero
two-sided ideal $M B'$. The tuple calculation
on a right $D$-basis identifies $B'$ with
$\operatorname{End}_D(M)$. This basis is finite
since $F$ acts by scalars. The endomorphism
ring is simple, by multiplication with matrix
units and inversion of a nonzero entry.

Extend $B'$ to an algebraic closure of $F$ and
choose a nonzero simple module of the extended
algebra by taking a minimal left ideal. The
restriction to $B'$ is faithful by simplicity
of the ring, and the field span of the image
of $B$ acts simply. This realizes $P$ as claimed.
A larger proper prime with the same scalar
contraction would give a nonzero proper ideal
of $B'$ by localization, which is impossible.
\end{proof}

\subsection{The commutative dimension argument}

We need a fact about the scalar rings of
Proposition~\ref{kzicentral09}. Let $D$ be
a domain of characteristic zero which is a
quotient of a finite variable power series
ring over $\mathcal O$. Suppose
\begin{equation}\label{kzpchain09}
                     0\subsetneq\mathfrak q
                         \subsetneq\mathfrak r
\end{equation}
is a chain of primes of $D$. Let $D'$ be a
domain containing $D$ and finite over $D$,
and let $\mathfrak s$ be any prime of $D'$
over $\mathfrak r$.

\begin{lem}\label{kzpdim09}
In these circumstances $\mathfrak s$ has height
at least two. In particular for $t\in\mathfrak r$
there is a prime $\mathfrak s'\subsetneq\mathfrak s$
of $D'$ containing $t$.
\end{lem}
\begin{proof}
By the finite elimination in
Lemmas~\ref{normsub09} and \ref{inftan09}
there is a finite variable power series ring
$T$ over $\mathcal O$ contained in $D$, with
$D$ finite over $T$. Use only the elimination
after a power series presentation, dividing
out common uniformizer factors in nonzero
relations. The contraction of
\eqref{kzpchain09} to $T$ is strict, by
incomparability for a finite extension. Indeed
after localization at a fixed scalar prime and
reduction modulo that prime, the algebra is
finite dimensional over a field, hence all its
prime quotients are fields. The ring $T$ is
integrally closed by factoriality
\cite[Tag 0AG0]{StUfd9}.

For clarity we prove the needed lifting of
chains. Take a finite normal closure $L$ of
$\operatorname{Frac}D'$ over $\operatorname{Frac} T$,
and the integral closure $T'$ of $T$ in $L$.
It contains $D'$ and is finite over $T$.
Indeed choose a field basis of $L$ consisting
of integral elements by clearing denominators.
The trace pairing is nonsingular by separability,
as is seen by extending to a splitting field,
where it becomes a dot product. Traces of
products of integral elements belong to $T$,
being sums of integral conjugates in the base
field. Thus $T'$ is a submodule of the finite
free span over $T$ of the dual basis and is
finite by Noetherianity.

For finite inclusions of domains there is a
prime over every prime. Localize at the given
prime of the smaller ring, use Nakayama on the
nonzero finite algebra to see that its residue
algebra is nonzero, and choose a maximal ideal
there. Applying this after quotient by a prime
already lifted permits lifting chains upwards.
Thus lift the contracted chain from $T$ to $T'$,
and also take a prime of $T'$ over $\mathfrak s$.

Two primes of $T'$ over the same prime of $T$
are conjugate under $\Gal(L/\operatorname{Frac} T)$.
Otherwise one of them contains an element outside
all conjugates of the other. To see this, the
distinct conjugates are incomparable with each
other and with the first prime. For each conjugate
choose an element of the first prime outside it
and multiply by one element from each other
conjugate outside it. The sum of the resulting
products works. The product of all field conjugates
of that sum, taken over the group, lies in $T$
by integral closedness and belongs to the first
prime but not the other, a contradiction.
Conjugate the lifted chain so that it ends at
the chosen prime over $\mathfrak s$. Contracting
to $D'$ gives a chain ending at $\mathfrak s$,
still strict by its contractions to $T$.
This proves the height assertion.

For $t=0$ take $\mathfrak s'=0$. Otherwise apply
the principal ideal theorem
\cite[Lemma~10.60.11(1)]{StPIT9} in the Noetherian
local domain $D'_{\mathfrak s}$ to the nonzero
nonunit $t$ and contract a minimal prime above it.
It has height one there, so the contraction is
strictly below $\mathfrak s$.
\end{proof}

\subsection{Returning to the operators}
\sectionopening{In this subsection, we construct a constituent kernel containing the prescribed scalar (Theorem~\ref{kzpcut09}).}

\begin{thm}\label{kzpcut09}
Let
\[
             P\subsetneq Q\subsetneq T
\]
be constituent kernels of a single system
as in Proposition~\ref{kzicentral09}. Given
$t\in R$ whose image belongs to $T$, there
exists a constituent kernel $P'$ with
\[
              P\subseteq P'\subsetneq T,
                        \qquad t\in P' .
\]
Here and below a scalar in an ideal means its
image in the operator algebra. The new kernel
need not contain $Q$.
\end{thm}
\begin{proof}
Use $B=\mathcal A/P$, and write $Q_1,T_1$
for the images of $Q,T$ in it. Let $D$ be the
image of $R$ in $B$. Then $B$ is a prime algebra
finite and torsion free over the central domain
$D$, by Proposition~\ref{kzicentral09} and
Lemma~\ref{kzpprime09}. The scalar domain is
finite over $U$ and in fact a quotient of some
finite list series ring, by the proof of that
proposition. It has characteristic zero.
Contraction of the chain $0,Q_1,T_1$ to $D$
gives \eqref{kzpchain09} by Lemma~\ref{kzpprime09}.
Write $t$ also for the element of $D$, and
assume $t\ne0$, since otherwise $P'=P$ works.

If there is a two-sided prime strictly below
$T_1$ containing $tB$, its inverse image works.
Indeed its scalar quotient has characteristic
zero as it maps onto the scalar quotient at
$T_1$, and Lemma~\ref{kzpprime09} and
Proposition~\ref{kzicentral09} give occurrence.
Suppose no such prime exists. The ring $B$
is Noetherian on two-sided ideals by module
finiteness over $D$. Hence $tB$ contains a
finite product of primes, each containing $tB$.
For this last assertion a maximal counterexample
among proper ideals would be nonprime, so it
would contain a product of two strictly larger
ideals. Here one adds the counterexample to
both factors, and a unit ideal can use the
empty product. Applying the assertion at both
larger ideals contradicts maximality.

Among the prime factors of the resulting product
each which is contained in $T_1$ equals $T_1$.
Let $n$ be the number of these factors, and
let $J$ be the product of the others in their
original order. Then
\begin{equation}\label{kzptor09}
       J\not\subseteq T_1,\qquad
                    \mathfrak r^n J\subseteq t B .
\end{equation}
The first assertion is primeness of $T_1$,
and the second follows by inserting the central
scalars from $\mathfrak r$ in the places occupied
by $T_1$.

Take the representation defining $T_1$ over its
algebraically closed field. Some $f\in J$ has a
nonzero eigenvalue $\lambda$ there. Indeed start
with an element with nonzero matrix and multiply
on the left by an element of $B$ so that the
trace is nonzero. This is possible by the full
matrix span in Lemma~\ref{kzpprime09} and the
nondegenerate trace pairing. Since $J$ is an
ideal the product is still in $J$.

The commutative algebra $D[f]$ is finite and
torsion free over $D$ as a submodule of $B$.
Evaluation at the given scalar point and
$f\mapsto\lambda$ defines a homomorphism,
by applying every polynomial relation to an
eigenvector. Its kernel $\mathfrak s_0$ lies
over $\mathfrak r$ and does not contain $f$.
Choose a minimal prime $P_0$ of $D[f]$ contained
in $\mathfrak s_0$. Its contraction to $D$ is
zero. In fact every element of $P_0$ becomes
nilpotent on localization at $P_0$, since the
localized ring has just one prime, whereas any
nonzero scalar acts injectively even on this
nonzero localization. Here the nilradical is
the intersection of the primes, as follows by
localizing at any nonnilpotent element and taking
a maximal ideal.

Apply Lemma~\ref{kzpdim09} to $D'=D[f]/P_0$
and $\mathfrak s=\mathfrak s_0/P_0$. We obtain
a prime strictly below $\mathfrak s$ containing
$t$. Its contraction to $D$ is strictly smaller
than $\mathfrak r$ by incomparability. Choose
$z\in\mathfrak r$ outside that contraction.
By \eqref{kzptor09} the element $z^n f$ equals
$t b$ in $B$ for some $b\in B$. The element $b$
satisfies a monic polynomial over $D$. Write
left multiplication on finite module generators
by a matrix of coefficients in $D$ and apply
the adjugate identity, then evaluate the resulting
endomorphism relation at $1$. Multiplying this
monic equation of degree $d$ by $t^d$ shows
\[
                            (z^n f)^d\in tD[f] .
\]
Passing to the smaller prime of $D'$ forces
$f$ into that prime since $z$ survives, and
then $f\in\mathfrak s_0$. This contradicts
$\lambda\ne0$ and completes the proof.
\end{proof}

In particular an application to several successive
scalar equations can be made one equation at a
time whenever a chain of length at least two
is available whose first kernel contains all
previously imposed scalars. A single cut only
ensures one remaining strict inclusion. The
theorem changes the intervening constituent and
does not prescribe its new eigenvalues.

\section{Carrying a missing constituent to higher levels}\label{kzl09}

We give a way of using a separating polynomial
at just one prime and one level. The coefficient
field at that prime may be much larger than the
field generated by the signed operators. In
particular the argument will apply at a point
where some cuts vanish. We first give the
specialization result needed to compare the
ordinary values of the operators.

\subsection{Specialization in a prescribed degree}
\sectionopening{In this subsection, we track the occurrence of $M_2$ in the prescribed cohomological degree (Lemma~\ref{kzldeg09}).}

\begin{lem}\label{kzldeg09}
Use the hypotheses of Theorem~\ref{kzisp09} at
two field points, with simple modules $M_1,M_2$
and kernels $I_1,I_2$ in $\mathcal F$ respectively.
Assume $I_1\subseteq I_2$. If $M_1$ occurs in
$H^j$ at the first point then $M_2$ occurs in
$H^j$ at the second point.
\end{lem}
\begin{proof}
Write $k_1,k_2$ for the two fields. Localize $V$
at the scalar kernel of the second point, with
result $B$ and maximal ideal $\mathfrak m$. Both
maps factor through $B$ and the kernel inclusion
persists since denominators act by nonzero
scalars in both fields. Use the minimal finite
free model $P$ over $B$ from Lemma~\ref{pmff09}.
Choose actual cochain maps on $P$ for the letters
by the homotopy equivalence. Their words give
the desired actions on cohomology in both fibres.
In degree $j$ let
\[
             E=\operatorname{im}
               \big(B\langle\mathcal L_*\rangle
                       \to\operatorname{End}_B(P^j)\big).
\]
A word combination acting trivially on $P^j$
acts trivially on the degree $j$ cohomology
at the first point and hence on $M_1$. It thus
acts trivially on $M_2$. Consequently $M_2$
factors through $E\otimes_B k_2$.
The kernel of its matrix action on
$P^j\otimes_B k_2$ is nilpotent by the same
filtration argument as in Theorem~\ref{kzisp09},
now applied directly to
$E\subseteq\operatorname{End}_B(P^j)$. Thus $M_2$
is a simple module for the image on
$P^j\otimes_B k_2$, hence a subquotient of that
space by the regular module argument there.
Minimality identifies the space with the
degree $j$ cohomology at the second point.
\end{proof}

For the ordinary application, through a fixed
level $S$ write $C_S^0,C_S^1$ for the selected
ordinary domains before and after the inertia
prescriptions. As always both have $W=0$.
Use all signed letters and a list $\mathcal L_S$
of further operators acting on $Y^o_S$ and
the complementary cone $Y^c_S$ of \S\ref{kzi09}.
Suppose the extra operators commute with the
signed ones on ordinary cohomology at the
generic points being used. Include mutual
commutation of the signed operators. Suppose
there is a polynomial in the signed operators
at the generic point of $C_S^0$ inducing on
ordinary cohomology in degree $j$ a rank-one
projector with the prescribed signed eigenvalues
on its image. This polynomial may be over
$\operatorname{Frac} C_S^0$.

Let $\Theta_S$ be the character of the free
operator algebra over $U_S$ given by restriction
to the indicated line. For a prime $P$ of
$C_S^0$ lying under the residual prime with
\eqref{avoidtri09} valid, the values of
$\Theta_S$ lie in $(C_S^0)_P$. Indeed their
image is finite over $U_S$ by
Theorem~\ref{kzisp09} and occurrence on this
generic cohomology. Thus the values are integral
and the local ring is regular by
Proposition~\ref{regmid09}, hence integrally
closed by \cite[Tag 0AG0]{StUfd9}. In particular
we may reduce these values at $P$. Write
$\theta_{S,P}$ for the resulting character,
using the same notation for a prime of $C_S^1$
and its preimage in $C_S^0$. If the prime has
characteristic zero, Lemma~\ref{kzldeg09} gives
occurrence of $\theta_{S,P}$ in degree $j$.

This reasoning for the values at a prime of
the Galois domain needs no regularity of the
parameter image. At the primes of
Theorem~\ref{igcrit09} the values defined via
\eqref{ortheta09}, subject to condition~\ref{orge09},
agree with these. Indeed extend the normalized
matrix coefficient $\ell(-\,v)$ of that condition
to $\operatorname{Frac} C_S^0$, and let $e$ be the
generic projector above. The extended character
has value one on $e$, since it takes the prescribed
signed values and $e$ is the identity on its image.
For any operator polynomial $Z$ we have
$eZe=\Theta_S(Z)e$. Thus
\[
        \Theta(Z)=\Theta(eZe)=\ell(eZe v)
                  =\Theta_S(Z)\ell(ev)=\Theta_S(Z).
\]
Here the equality with the matrix coefficient
extends by linearity, and multiplicativity
extends by scalar extension. The inclusion of
the respective local rings now gives the same
values on reduction.

\subsection{The common operators at two levels}

Take $S\subseteq T$ as in Proposition~\ref{koarith09}
and use the preceding ordinary hypothesis at both
levels, in the same degree $j$. In this section
require the operators compared at the two levels
to satisfy the coefficient compatibility of that
proposition also for the quotient stages and
the entire comparison cone. A common operator
can have an arbitrary index at the smaller level.
The upper list being compared can be any sublist
of the full list. Include all signed operators
outside $T$. The coefficients and operators at
each level are otherwise fixed.

\begin{lem}\label{kzlcon09}
Let $g:R_S\to k$ be a field point in characteristic
zero satisfying $W=0$ and the inertia prescriptions.
Use $g\pi_{TS}$ at $T$. For either $Y^o$ or $Y^c$,
a simple subquotient of degree $i$ cohomology
upstairs for the common letters occurs downstairs
in some degree $\ge i$, with the new signed letters
of $S$ acting by the scalars $g(T_{\nu,l})$.
\end{lem}
\begin{proof}
For $Y^o$ the comparison is
Proposition~\ref{koarith09}. For $Y^c$ use the
same coefficient extension, taking the quotient
by $W$ and the inertia equations in the three
rings there. This quotient is compatible with the
two arrows since the new variables involve only
the moving places. Apply the construction to
the cone of evaluation in
Proposition~\ref{critspan09}. The termwise
identifications commute with the evaluation
by naturality. The comparison homotopy
equivalences apply to the total cone by
Corollary~\ref{arbc9}, or directly by the
two endpoint comparisons and the exact
sequence on cohomology. The new spherical
modules and their Koszul maps are unchanged,
and the additional cone commutes with totalization
using the cochain signs, since it uses finite
direct sums. Hence again we have successive
sequences \eqref{konseq09} with the operators
\eqref{konew09}, acting by zero at the last step.

Extend the given simple module by declaring the
Koszul operators $u_{\nu,l}$ of \eqref{konew09} to
act by zero, as they do on all upper cohomology.
At each step $N^d$ is an extension of a submodule
of $M^{d+1}$ by a quotient of $M^d$, compatibly
with all letters. Every simple subquotient of
this extension occurs on at least one side.
Indeed intersect the defining submodule with
the submodule of the extension and use simplicity
as in the direct sum argument of
Theorem~\ref{kzisp09}. Descend through the
finitely many cones. At the bottom the zero
action of $u_{\nu,l}$ gives the asserted action
of each new signed letter.
\end{proof}

Suppose at $K=\operatorname{Frac} C_S^1$ there is
a polynomial in the signed operators on $Y^o_S$
whose value on the prescribed signed scalars is
one, acting on degree $j$ as a rank-one projector
onto the signed eigenline and acting by zero
in every higher degree. The commutation assumptions
apply also to its image. We use only the
common ordinary operators for this comparison,
enlarging the lower list as necessary.

\begin{prop}\label{kzltheta09}
For any characteristic zero prime $P$ of $C_S^1$
under the residual prime satisfying
\eqref{avoidtri09}, the two ordinary characters
$\theta_{S,P}$ and $\theta_{T,P'}$ agree on
every common letter. Here $P'$ is its preimage
in $C_T^1$ and the residue fields are identified
by the surjection of Lemma~\ref{compinc09}.
The values at the generic point of $C_S^1$
are also the scalars of the common operators
on the specified signed eigenline.
\end{prop}
\begin{proof}
First use the generic point of $C_S^1$.
Its preimage in $C_T^0$ satisfies the conditions
for the specialization calculation above by
Lemma~\ref{compinc09} and \eqref{allrat09}.
The specialized upper character occurs in
degree $j$ by Lemma~\ref{kzldeg09}. Restrict
to the common letters. The character is still
one dimensional and occurs in some degree
$\ge j$ downstairs by Lemma~\ref{kzlcon09},
including the prescribed action of all the
signed letters. By the signed polynomial this
degree must be $j$. The projection commutes
with the letters, and on this subquotient it
acts by one. The image of the projection on
a submodule realizing the subquotient thus
surjects onto it. Since the full image is a
line, this identifies its character with the
one on the line. The same argument applies to
the specialization of the lower unrestricted
character by Lemma~\ref{kzldeg09} at the
lower level alone.

For the prime in the statement the two values
come from local elements of $C_S^0$ and $C_T^0$
at the corresponding preimages of $P$. These
elements map to $(C_S^1)_P$. They are equal
there, since their images in $K$ are the values
just compared. Taking residues proves the result.
\end{proof}

\subsection{Replacing extra letters simultaneously}

Retain $P$ and the line hypothesis in
Proposition~\ref{kzltheta09}. Put $k=\kappa(P)$.
Form the $U_S$-algebra $\mathcal D$ generated by
the paired actions of the lower letters on
\begin{equation}\label{kzlpair09}
 H^j((Y^o_S)_K),\qquad
          \bigoplus_i H^i((Y^c_S)_k).
\end{equation}
Include both signed and auxiliary letters, and
allow all further letters used below provided
they act on the two complexes over the original
coefficient rings before base change. The two
$U_S$-actions are the prescribed specializations.

\begin{lem}\label{kzlfin09}
The algebra $\mathcal D$ is finite as a module
over $U_S$, even for infinitely many letters.
\end{lem}
\begin{proof}
Compress each word on the ordinary complex in
degree $j$ and on the cone in the finite interval
of Theorem~\ref{critbetti9}, using $s_i Z^i t_i$
as in Proposition~\ref{testfin09}. The two
coefficient rings $U_S/(W)$ and $U_S/(W,\mathfrak a)$
are finite over $U_S$. Thus the span of the
tuples of matrices before field specialization
is finite over $U_S$. Every linear relation on
the tuples holds on both sets of cohomology
after specialization by \eqref{rankform9}, since
$p$ is invertible on both fields. The algebra
of paired actions is a quotient of this finite
module.
\end{proof}

Let $\mathcal D_T$ be the $U_S$-subalgebra of
$\mathcal D$ generated by all lower signed
operators and the restrictions of the common
operators from $T$. We require an expression
in $\mathcal D_T$ only for the paired action of
each letter in a given separating polynomial.

\begin{thm}\label{kzlup09}
Suppose a polynomial over $k$ in the lower
operators has nonzero $\theta_{S,P}$-value and
acts trivially on $H^i((Y^c_S)_k)$ for every $i$.
Suppose the paired action of each of its letters
belongs to $\mathcal D_T$. Then the ordinary
character at $P'$ is absent from the complementary
cone at $T$. It is absent also at every smaller
prime of $C_T^1$ contained in $P'$, with the
upper list fixed.
\end{thm}
\begin{proof}
Express each letter of the polynomial using
the indicated generators of $\mathcal D_T$ over
$U_S$. The same expressions preserve their
values at $\theta_{S,P}$. In fact on the first
space of \eqref{kzlpair09} they preserve the
action on the prescribed line. By
Proposition~\ref{kzltheta09} and its proof for
the lower level, equality on this line is
equality of the ordinary values at the generic
point of $C_S^1$, and hence equality after
specialization at $P$. Use the line and
commutation hypotheses on every letter of the
given polynomial. Coefficients of the polynomial
itself need only be applied after this step,
in the field $k$. The resulting polynomial
still kills the second space of \eqref{kzlpair09}
and has nonzero value.

If the character occurred upstairs, restrict
it to the common letters and apply
Lemma~\ref{kzlcon09} on the complementary cone.
This would give a subquotient on the second
space with the prescribed signed scalars and
with the ordinary values of the common letters
by Proposition~\ref{kzltheta09}. It contradicts
the new polynomial. Finally the upper generic
ordinary letter values are regular in the local
ring of $C_T^0$ at the preimage of $P'$.
Evaluating first in that ring and then passing
to the indicated smaller primes gives inclusions
of the corresponding kernels. Theorem~\ref{kzisp09}
now gives the last assertion.
\end{proof}

For example, fix a single lower level $S_0$ and
a single prime $P$ there as in this theorem.
If its hypotheses hold with $S=S_0$ at every
higher $T$, the absence condition follows both
at the generic prime at $T$ and at the inverse
image of the generic prescribed prime of every
intermediate level $S_0\subseteq S\subseteq T$.
Indeed the prime at $T$ obtained by pulling back
$P$ contains both of these primes by the surjections
of Lemma~\ref{compinc09}. The assertion of absence
over the larger Galois residue field implies that
over the parameter residue field, since a copy
as a subquotient persists under field extension.
Equivalently one can use Corollary~\ref{kzimiss09}.

\subsection{Cancellation of the Euler polynomial}

Here is a sufficient condition for the paired
action hypothesis of Theorem~\ref{kzlup09}.
We give a proof on finite quotients to allow
a coefficient module with torsion.

Let $G$ be an abelian pro-$p$ group and let
$\phi\in G$ have infinite order. A distribution
with values in a module $M$ is a collection
$a(U,g)$ for open subgroups $U$ and $g\in G/U$,
satisfying
\[
               a(U,g)=\sum_{h\mapsto g}a(U',h)
                                    \quad(U'\subseteq U).
\]
Let $B$ be a Noetherian local ring with residue
field of characteristic $p$.

\begin{lem}\label{kzleur09}
Let $M$ be a finite $B$-module, with
$B$-linear endomorphisms $A_0=1,A_1,\ldots,A_r$.
Any distribution satisfying
\begin{equation}\label{kzlrel09}
                      \sum_{i=0}^r A_i a(U,g/\phi^i)=0
\end{equation}
for all $U,g$ is zero. The conclusion holds
also with $A_{r-i}$ in place of $A_i$.
\end{lem}
\begin{proof}
For the reversed version evaluate at $g\phi^r$
and reverse the indices to get \eqref{kzlrel09}
with $\phi^{-1}$ in place of $\phi$. Let $M'$
be the smallest submodule containing all values
and stable under the $A_i$. It is finite over
$B$. Reduce in the finite dimensional residue
space $M'/\mathfrak m_B M'$ and choose a basis
there. Use bars for the reduced matrices and
write
\[
                         F(X)=\det\Big(\sum_{i=0}^r
                                               \bar A_i X^i\Big).
\]
It is a nonzero polynomial, since $F(0)=1$.
At each $U$ write $L$ for the shift
$b(g)\mapsto b(g/\phi)$ on functions on $G/U$.
The adjugate identity applied to \eqref{kzlrel09}
gives $F(L)\bar a(U,\cdot)=0$. This uses ordinary
matrices over a polynomial ring, so no commutation
of the $A_i$ with one another is needed.

Write $F(X)=(X-1)^d F_0(X)$ with $F_0(1)\ne0$.
Since $\phi$ has $p$-power order modulo $U$,
$L-1$ is nilpotent in residue characteristic $p$.
Consequently $F_0(L)$ is invertible by the finite
geometric series. For $p^m\ge d$ we obtain
$(L^{p^m}-1)\bar a(U,\cdot)=0$ at every $U$,
with the same $m$.

For fixed $U$, take $l\ge m$ such that
$\phi^{p^l}\in U$. Choose $U'\subseteq U$ open
with $\phi^{p^l}\notin U'$, possible by the
infinite order assumption and separation of
the profinite group. On each fibre of
$G/U'\to G/U$, translation by $\phi^{p^l}$ has
all orbits of the same order, a positive power
of $p$ larger than one. The function
$\bar a(U',\cdot)$ is constant on each such orbit.
Every fibre sum is zero. This proves
$\bar a(U,g)=0$ for all $U,g$. Thus the values
are in the stable submodule $\mathfrak m_B M'$,
so $M'=\mathfrak m_B M'$ by minimality.
Nakayama gives $M'=0$.
\end{proof}

Apply the lemma with $B=U_S$ and the quotient
\[
                           M=\mathcal D/\mathcal D_T
\]
as a module. This is finite by
Lemma~\ref{kzlfin09}. Right multiplication by any
$H_i\in\mathcal D_T$ acts on the quotient,
since $\mathcal D_T$ is a subalgebra. No ideal
property of $\mathcal D_T$ is needed.

Consider a finite chain of auxiliary
moduli, separate from the two levels $S,T$. At a
step let $G'\to G$ be the surjective map on
abelian pro-$p$ class groups when a place is
added, and let $\phi$ be its Frobenius in the
old group $G$. Suppose the action pairs
$Z(U,g)$ at the old modulus form a distribution
on $G$, and on pulling back a coset to $G'$ the
new action pair satisfies the norm identity
\begin{equation}\label{kzlnorm09}
            Z'(\text{inverse image of }gU)
               =\sum_{i=0}^r Z(U,g/\phi^i)H_i
\end{equation}
with $H_i\in\mathcal D_T$, $H_0=1$. The
reversed version with $H_{r-i}$ is allowed
as well. Distribution and norm identities
modulo the submodule $\mathcal D_T$ suffice.
If $\phi$ has infinite order, membership for
all new cosets in $\mathcal D_T$ implies
membership for all old ones, by
Lemma~\ref{kzleur09}. Hence if each required
letter is given by such a distribution value
and has a finite chain with infinite order at
each step and final values in $\mathcal D_T$,
Theorem~\ref{kzlup09} applies. One can choose
the chains separately for the finitely many
letters in the separating polynomial.

The infinite order and integral finiteness
requirements matter. For instance if $\phi$
has order $h<\infty$, the sum of point masses
at $1,\phi,\ldots,\phi^{h-1}$ is a nonzero
distribution killed by $1-L$. And over $\Q_p$
the assignments $a(U,g)=1/[G:U]$ give a nonzero
translation invariant distribution even when
$\phi$ has infinite order. The finite module
in Lemma~\ref{kzlfin09} is taken over the
original local coefficient ring before $p$
is inverted.

The cancellation argument proves only the
implication from the stated norm and reachability
hypotheses. Constructing the extra arithmetic
operators, verifying \eqref{kzlnorm09} on both
members of \eqref{kzlpair09}, and obtaining
one starting absence assertion are separate
requirements.

\section{Common moduli and cancellation of distributions}\label{kzm09}

We prove the infinite order assertion needed at the
end of \S\ref{kzl09}, for the fields and levels used
here. The proof gives additional control on the
characters that detect Frobenius. We then give the
precise nonvanishing conditions on a distribution that
suffice for cancellation, including in the presence
of torsion in the class group.

\subsection{Adjoining places}

Take $\mathsf E$ and the other fields, with the
three additive characters and the allowed collection
of \S\ref{quiet09}. A modulus $M$ consists of the
places over $p$ together with finitely many tame place
indices of $\mathsf E$. These may include fixed places.
Set
\[
                            C_M=\Gamma_M^{\rm ab}
\]
as in \S\ref{marks09}, taking the topological abelianization
and leaving places over $p$ implicit in $\Gamma_M$.
For arbitrary tame indices use the construction with
$S_i^*$ in the proof of Proposition~\ref{psmark09}.
As there, Lemma~\ref{fintest9} applies, so $C_M$ is a
finitely generated $\Z_p$-module. If $M\subseteq M'$,
there is a surjection $C_{M'}\to C_M$. It carries
the Frobenius of any place outside $M'$ to the Frobenius
in $C_M$. We use geometric Frobenius. In this subsection
a deep index is a moving place satisfying \eqref{deepq9}.
A modulus need not be a level. In particular we may
adjoin places above the same rational prime one at a time.

Say $M'$ is reachable from $M$ if it can be obtained by
successive additions of one deep index whose Frobenius
has infinite order in the group for the preceding
modulus. We will also allow the following extra
requirement. Fix $X,Q\subseteq M$ with all places over
$p$ in $X$. At a modulus $B\supseteq M$ let
\[
     V(B;X,Q)=
     \left\{\eta:C_B\to\Z_p\ \text{continuous additive}
       \ \middle|\ 
       \begin{array}{l}
        \eta(D_v)=0\quad(v\in X),\\
        \eta(I_v)=0\quad(v\in Q)
       \end{array}\right\},
\]
using the images of decomposition and inertia groups.
We call an enlargement from $B$ to $B'$ visible for
$X,Q$ if all additions are deep and each added
Frobenius $\phi$ has infinite order in $C_B$ and
satisfies
\[
           V(B;X,Q)\ne0\quad\Longrightarrow\quad
              \eta(\phi)\ne0\ \text{for some }\eta\in V(B;X,Q).
\]
Here the condition is imposed before the entire set of additions.
A visible enlargement gives reachability, since we can
order the added indices arbitrarily and the infinite
order in $C_B$ persists in every intervening group.
We make no claim about the extra condition at intervening
groups.

\begin{prop}\label{kzmjoin09}
Take a finite modulus $P$ and finitely many moduli
$M_i\subseteq P$. Assume
all members of $P\setminus M_i$ deep for every $i$.
For each $i$ choose $X_i,Q_i$ as above in $M_i$.
There is a finite set $D$ of allowed places, including
their companions, disjoint from $P$, such that
\[
           M_i\ \subseteq\ M_i\cup D\
                   \subseteq\ P\cup D
\]
are visible enlargements for $X_i,Q_i$. Moreover,
$V(M_i\cup D;X_i,Q_i)$ is nonzero and contains a
single character detecting every member of
$P\setminus M_i$. The added set $D$ may avoid any
specified finite set of rational prime indices.
\end{prop}
\begin{proof}
For each nonzero $V(M_i;X_i,Q_i)$ choose one nonzero
$\eta_i$ in it. Regard it as an additive character on
$G_{\mathsf E}^*$ as in \S\ref{fullord9}. Its restriction
to $\Delta$ is nonzero. Indeed, if zero, its restriction to
$G_{\mathsf L}^*$ factors through the cyclotomic quotient
$1+p\Z_p$. On the decomposition group at a place over $p$
this quotient has infinite image, since the local field
is finite over $\Q_p$ and adjoining all $p$-power roots
of unity has infinite degree. The character vanishes
on that decomposition group. A homomorphism from
$1+p\Z_p$ to $\Z_p$ vanishing on an infinite subgroup
is zero, by the logarithm. The remaining index
$[G_{\mathsf E}^*:G_{\mathsf L}^*]$ is finite and
$\Z_p$ torsion free, which would give $\eta_i=0$.

Restrict the allowed collection by requiring
$\eta_i(\phi)\ne0$ at all the places above each
chosen place, for every selected $\eta_i$. Avoid
the rational indices of $P$ and those in the
avoidance condition. The density condition of
\S\ref{fullord9} is preserved. In fact $\Delta$ is
normal in $G_{\mathsf F}^*$. The restrictions to
$\Delta$ of the conjugates in question are nonzero,
and there are only finitely many since $\eta_i$
is invariant by $G_{\mathsf E}^*$-conjugation.
Each kernel is closed with empty interior, as an
open kernel on a compact group would give finite
image. In an open set specified by any finite quotient systems
on $\Delta$ we can therefore avoid their union, by
intersecting successively with the open dense
complements. At such a point nonvanishing is
detected modulo some $p^m$. Include these quotient systems
when choosing the allowed prime, taking normal
cores in the ambient group. All the places above
it are accounted for since it splits completely
in $\mathsf L$. This proves the density assertion.

Fix a further tame index $w$ outside $P$ and avoid
its rational index too. For each $i$ apply
Proposition~\ref{psmark09} starting with just the
places over $p$, using the restricted collection
and marking every tame member of $P$ and also $w$.
Prescribe zero at the groups over $p$, zero on
Frobenius at the tame members of $M_i$, and one
on all other marks, including $w$. This gives a
finite set $D_i$ and an additive character, with
all the indicated values multiplied by a common
nonzero scalar. Let $D$ be the union of the
$D_i$, recording just the newly added places.
Pull these characters back to $C_{M_i\cup D}$.
They vanish on inertia at the tame members of
$P$ since those places are outside $D_i$. Thus
they kill the entire decomposition groups at
the marked members of $M_i$, since modulo inertia
the images are topologically generated by
Frobenius. This last assertion also follows by
taking finite quotient systems, where unramified local images
are cyclic with the indicated generator.
The characters lie in the required spaces, are
nonzero by the value at $w$, and detect all
additions at the second enlargement.

For the first enlargement, the original character
$\gamma$ of \S\ref{quiet09} is unramified off $p$
and nonzero on Frobenius throughout the allowed
collection. It factors through $C_{M_i}$, so all
the first additions have infinite order there.
Whenever the extra condition is needed it holds by
the choice using $\eta_i$. At the second enlargement
the constructed characters give both conditions.
\end{proof}

In particular any modulus $M$ can be enlarged by
the missing places of an allowed level $T$ in
any order, for reachability alone, using $\gamma$.
If two starting moduli agree off deep places,
Proposition~\ref{kzmjoin09} gives a common
reachable modulus containing them and $T$.
A fixed additional tame conductor can be kept
throughout. This argument for visible enlargements
uses no nonvanishing theorem for a zeta distribution.
Visibility controls the Frobenius factors only.

\subsection{Primitive distributions}

Let $B$ be commutative complete Noetherian local with
maximal ideal $\mathfrak m$ and residue field $k$ of
characteristic $p$. Write
\[
      L_B=\varprojlim_e (B/\mathfrak m^e)((z)).
\]
Here $z$ is independent of the group variables. Thus
a series has coefficients indexed by $\Z$, tending to
zero $\mathfrak m$-adically at the negative end.
Products are computed by ordinary Laurent multiplication
at each finite precision. Equivalently this is the
$\mathfrak m$-adic completion of $B[[z]][1/z]$,
since each $\mathfrak m^e$ is finitely generated
and a series with all coefficients in $\mathfrak m^e$
is a linear combination of those generators with
power series coefficients before inverting $z$.
For a finite $B$-module $Y$ define $L_Y$ in the same
way, using $Y/\mathfrak m^eY$. Its coefficients are
in $Y$. To recall completeness of $Y$, lift a Cauchy
sequence through a finite free surjection by lifting
successively the differences at increasing precisions.
Their sum converges in the free module and has the
required image. Separatedness follows by Krull
intersection \cite[Lemma~10.51.4]{Krull9}.

For a finitely generated abelian pro-$p$ group $C$
use the notation
\[
      \mathcal A_Y(C)=\varprojlim_U L_Y[C/U],
\]
with $U$ open, the transition maps summing the coefficients
over fibres. These are the distributions of \S\ref{kzl09}
with coefficients in $L_Y$. This is a module over the
convolution algebra $\mathcal A_B(C)$, with each product
on a finite quotient the usual group algebra product.
We also allow $B,Y$ in place of $L_B,L_Y$ throughout,
omitting the Laurent index from the formulas.

Write $C_f=C/C_{\rm tors}$. Call $f\in\mathcal A_B(C)$
primitive if its image in $\mathcal A_k(C_f)$ is nonzero.
This property is reflected and preserved by any local
homomorphism of the indicated coefficient rings $B\to B'$,
because the residue field map is injective. It is preserved
under multiplication by a unit. If a pushforward along a
continuous group homomorphism $C\to C'$ is primitive, then
so is $f$, since torsion maps to torsion. Pushforward here
sums the values on the inverse images of cosets, which are
finite disjoint unions of cosets of a sufficiently small
open subgroup.

\begin{lem}\label{kzmprim09}
Primitive distributions are closed under products, and a
product is primitive only if each factor is. Multiplication
by a primitive distribution is injective on $\mathcal A_Y(C)$
for every finite $Y$ as above. If $\phi\in C$ has infinite
order then $1-[\phi]$ is primitive, where brackets denote
point masses.
\end{lem}
\begin{proof}
Choose a decomposition $C\simeq\Z_p^d\times H$ with $H$
a finite abelian $p$-group. Indeed the $\Z_p$ action is
defined by powers at every finite quotient, and a finite
set of topological generators gives a surjection of a
finite free module by compactness. A submodule of the
latter can be diagonalized by choosing a nonzero entry
of least valuation among its vectors, clearing the other
coordinates of that vector by basis changes, subtracting
multiples to clear the same coordinate on the remaining
submodule, and continuing in one fewer coordinate. The
resulting continuous bijection from the compact direct
product is a homeomorphism.

Put $K=k((z))$, or $k$ when $z$ is absent. In residue
characteristic $p$, writing a generator as $1+x_i$
identifies the group algebra of $(\Z/p^a)^d$ over $K$
with
\[
            K[x_1,\ldots,x_d]/(x_1^{p^a},\ldots,x_d^{p^a}).
\]
The relations follow by Frobenius, the generators give a
surjection, and both dimensions are $p^{ad}$. Passing to
the limit gives a power series domain for
$\mathcal A_k(C_f)$, and
\[
      \mathcal A_k(C)=K[H][[x_1,\ldots,x_d]].
\]
Indeed these quotients with $H$ retained are cofinal, and
the rectangular truncations recover every coefficient.
The domain assertion follows for example by multiplying
the least nonzero homogeneous parts. This proves the product
statements. Infinite order gives a nontrivial image in some
finite quotient of $C_f$, on which the two point masses are
distinct. This proves primitivity of their difference.

The augmentation ideal $J$ in $K[H]$ is nilpotent, since
it is generated by finitely many commuting nilpotents
$[h]-1$. Filter the last power series ring by $J^i$ on
each coefficient. Each successive quotient is finite free
over $K[[x_1,\ldots,x_d]]$, by choosing a basis of
$J^i/J^{i+1}$. A primitive element acts there by a nonzero
scalar series and hence injectively. The finite filtration
gives injectivity over the entire residue algebra.

Finally let a distribution with values in $L_Y$ be killed
by $f$. Inductively assume its coefficients lie in
$\mathfrak m^eY$, starting with $e=0$. Reduce them modulo
$\mathfrak m^{e+1}Y$ and choose a basis in the finite
residue space $\mathfrak m^eY/\mathfrak m^{e+1}Y$. This gives
a tuple of distributions over $K$ killed by the residue of
$f$, since convolution and Laurent multiplication reduce
coefficientwise at this precision. They are zero by the
preceding paragraph. Induction and separatedness conclude
the proof.
\end{proof}

In particular for $u\in L_B^\times$ the factor
$1-u[\phi]$ is primitive for $\phi$ of infinite order,
by the same two-coefficient criterion. A nonzero Laurent
polynomial in $[\phi]$ over $L_B$ with nonzero reduction
also works, by choosing a quotient of $C_f$ separating
the finitely many powers. The same statements hold for
$\phi^{-1}$.

\begin{cor}\label{kzmpersist09}
Let $\zeta_M\in\mathcal A_B(C_M)$ be specified at
the moduli under consideration. Assume that on each
step of a reachable chain its pushforward from the
new modulus is the old distribution times a primitive
factor. For instance, the factor may be a unit times
a product of the polynomials just described in the
Frobenius at the new place. Primitivity at the
beginning implies primitivity at the end. If the
hypothesis holds for every deep addition with infinite
order Frobenius, a single primitive starting modulus
therefore gives a primitive enlargement reachable from
any other modulus agreeing with it off deep places.
One can require the enlargement to contain any fixed
allowed level.
\end{cor}
\begin{proof}
Apply Lemma~\ref{kzmprim09} at the old group and then
the pushforward criterion at each step. Apply
Proposition~\ref{kzmjoin09} to the two starting moduli
with $P$ their union enlarged by the desired level.
\end{proof}

There is also a useful stronger detection criterion at a
single modulus. If for some $\eta:C_M\to\Z_p$ the
reduction of $\eta_*\zeta_M$ is nonzero, the distribution
is primitive. This follows since $\Z_p$ has no torsion.
If $\eta$ is prescribed to vanish on local groups, mere
existence of a nonzero such $\eta$ does not give this criterion.
For instance the difference of point masses at $1$ and
an infinite order element of $\ker\eta$ is primitive and
has zero pushforward.

\subsection{Recovering the span of the coefficients}

One often only has injectivity of convolution modulo
individual primes, and then only after pushing to a
specified quotient. The following result separates the
required conditions at primes from the clearing of denominators.
It also explains when a power of $p$ in that clearing
can be dispensed with.

For $a\in\mathcal A_Y(C)$ let $[a]_B\subseteq Y$
be the submodule generated by the individual coefficients
$a(U,g,j)$, where $j\in\Z$ is the Laurent index.
For a closed subgroup $N\subseteq C$ use $a_N$ for
pushforward to $C/N$. Its coefficients are exactly those
using the $U$ containing $N$.

\begin{thm}\label{kzmspan09}
Let $Y$ be finite over $B$, $a\in\mathcal A_Y(C)$,
$f\in\mathcal A_B(C)$ and $N\subseteq C$ closed.
Put
\[
                    V=[a_N]_B,\qquad
                    V'=[(fa)_N]_B.
\]
Then $V'\subseteq V$. Suppose $\mathfrak p$ is a prime of
$B$ and multiplication by the image of $f_N$ in
$\mathcal A_{B/\mathfrak p}(C/N)$ is injective. There
is $s\in B\setminus\mathfrak p$ such that $sV\subseteq V'$.
If this injectivity holds at all primes avoiding $t\in B$,
then $t^cV\subseteq V'$ for some integer $c\ge0$. If
$f_N$ is primitive then $V'=V$.
\end{thm}
\begin{proof}
Work throughout on $C/N$, since pushforward preserves the
product, as can be checked on each finite group algebra.
Finite sums of multiples of the coefficients of $a_N$
lie in $V$, which is closed in $Y$ by Krull intersection
on $Y/V$. The converging sums defining coefficients of
the product give $V'\subseteq V$.

The coefficients of $a_N$ tend to zero at the negative
end also in the intrinsic topology of $V$, for each
fixed coset. Indeed the graded submodule
\[
         \bigoplus_{i\ge0}(V\cap\mathfrak m^iY)T^i
               \ \subseteq\ \bigoplus_{i\ge0}\mathfrak m^iY T^i
\]
is finite over $\bigoplus_{i\ge0}\mathfrak m^i T^i$.
The ring is generated over $B$ by the finitely many
degree-one elements given by generators of $\mathfrak m$,
hence Noetherian. The right hand module is generated in
degree zero. If the degrees of homogeneous generators on
the left are at most $b$, then
$V\cap\mathfrak m^{b+i}Y\subseteq\mathfrak m^i V$.
Thus $a_N$ is a distribution with values in $L_V$ and
applying any $B$-linear map from $V$ to a finite module
commutes with multiplication by $f_N$.

Suppose $(V/V')_{\mathfrak p}\ne0$. By Nakayama there
is a nonzero functional on its reduction with values
in $\operatorname{Frac}(B/\mathfrak p)$. Composing with
$V\to(V/V')_{\mathfrak p}$ and clearing denominators
on finitely many generators gives a nonzero linear map
\[
                h:V\longrightarrow B/\mathfrak p,\qquad h(V')=0 .
\]
Apply it to $a_N$. The result is nonzero since the
coefficients generate $V$. Its product with the image
of $f_N$ is zero, a contradiction. Therefore
$(V/V')_{\mathfrak p}=0$, and the product of elements
outside $\mathfrak p$ killing the finitely many generators
of $V/V'$ gives the desired $s$.

If the conditions at primes hold away from $t$, the localization
of $V/V'$ at $t$ is zero. Otherwise a maximal ideal in
$B[1/t]$ containing the annihilator of a nonzero
element there would give a surviving prime avoiding $t$.
Again use the finite list of generators. Finally, for
primitive $f_N$ one can use the condition just at
$\mathfrak m$ by Lemma~\ref{kzmprim09}. This gives a
unit for $s$.
\end{proof}

In verifying the condition at $\mathfrak p$ it suffices to
use distributions lifted from $C$ with coefficients in
$L_B$. The map $C\to C/N$ has a continuous section
as a map of spaces. Decompose the quotient into its free
and finite parts, lift a basis of the free part and extend
$\Z_p$-linearly, and add arbitrary lifts of the finitely
many elements of the other part. Pushing a distribution
by this section gives the desired lift of the group
variable. This uses only finite additivity on clopen
sets. For the coefficients,
$L_B\to L_{B/\mathfrak p}$ is surjective by lifting each
nonzero coefficient in the highest available power of
$\mathfrak m$. That power is finite by Krull intersection,
and these choices preserve decay at the negative end.
Lift the zero coefficients by zero.

Use the cofinal quotient sequence $C/p^nC$, in additive
notation. Having lifted a distribution at one level, lift
all but one coefficient in each fibre at the next level
and take the last equal to the previous sum minus the
other lifts. This gives compatible lifts and proves the
sufficiency assertion.

For example, take a module $Y_0$ with no finiteness
assumption and a finite expression
\[
                       a=\sum_i \mu_i y_i,\qquad
            \mu_i\in\mathcal A_B(C),\quad y_i\in Y_0 .
\]
Use the finite submodule $Y=\sum_i By_i$ in the theorem.
If all coefficients of $\sum_i(f\mu_i)_N y_i$ belong
to a specified submodule $Y_1$ of $Y_0$, then the same
is true of $\sum_i(\mu_i)_N y_i$ when $f_N$ is primitive.
With just the conditions at characteristic zero primes of a
local $\Z_p$-algebra $B$ of residue characteristic $p$,
it holds after multiplication by one power of $p$
independent of the coset and the Laurent index.
Indeed a prime avoiding $p$ gives characteristic zero,
since all other rational primes map to units.

These deductions distinguish three requirements on
the arithmetic operators. The reachability required
in \S\ref{kzl09} for adjoining an allowed level is
automatic here. If only operators indexed by moduli
with an injective rank-one multiplication are available,
Corollary~\ref{kzmpersist09} suffices given an initial
primitive distribution and the scalar norm identities.
For distributions arising from a determinant one must
still prove an initial nonzero reduction, or verify the
appropriate conditions at primes directly. The operator norm
identity \eqref{kzlnorm09} is a further condition,
including its action on the complementary complex.

\section{Identifying a rank-one factor on a diagonal fibre}\label{kzn09}

We now specialize the ordinary data so that every
cut is zero. At such a point the signed polynomials
are products of linear factors. We show directly how
to determine which factor is removed by a rank-one
ordinary constituent. The use of all place indices
outside the level is important. In particular we do
not restrict those indices to deep primes.

\subsection{The arithmetic rank-one complex}

Take the ordinary construction of \S\ref{twt09} in
rank one at a fixed allowed level $S$, over the field
$E=\mathsf E$. Thus $W=0$, and there is one ordinary
character at each $v\mid p$. Write $C=C_S=\Gamma_S^{\rm ab}$
in multiplicative notation. Work with a specialization
to a field $K$ of characteristic zero, without requiring
$K$ to carry a topology. Denote by $U_1$ the rank-one
coefficient ring before specialization.

For a finite idele $z$ write $Z(z)$ for the translation
of \S\ref{centlate09}, with the indicated local involution
at $p$. We also use sequences of such translations at
the stages. They commute with each other and multiply by
the group law. For rank one the off-level operator is
\[
                \mathcal T_{\nu,1}=-Z(\varpi_\nu)
\]
since there is a single coset, and the exponent
$\binom12$ is zero in \eqref{inversehecke9}. The
local operators at the level have the following values
up to chain homotopy, before field specialization.
\begin{equation}\label{kznlocal09}
\begin{aligned}
  Z_v(a)&\simeq\delta_v(\operatorname{rec}_v a)
                                         &&(v\mid p),\\
  Z_v(\varpi_v)&\simeq s_{v,1},\qquad
  Z_v(\tau_v^{\rm unit})\simeq1+\eta_{v,0}
                                         &&(v\in S,\ v\nmid p).
\end{aligned}
\end{equation}
Here the tame variables are the elementary symmetric
coordinate and the constant chart, and $\tau_v^{\rm unit}$
denotes the unit representing the tame generator.

We take the geometric Frobenius marking at each such
place to match the chosen uniformizer in the local
abelian pro-$p$ quotient, and the inertia marking to
match the unit, as in \S\ref{twt09}. For a specified
lift of geometric Frobenius this choice of uniformizer
is possible. Its class differs from that of any other
lift by a class of inertia, and the compact local units
surject onto the abelian inertia image by local
reciprocity \cite[Theorems~2.1(1)--(2), 2.7 and the
paragraph following 2.7, pp.~6, 8]{Oh9}. Indeed the
unramified map is the completed valuation on the
profinite completion, up to the inversion convention,
with kernel the compact units by the splitting by
a uniformizer. Passing to an abelian quotient carries
this kernel onto the image of inertia.

Indeed in \eqref{partialpar9} the subgroup is the whole
local group in rank one, and the exponent $m_i$ after
that formula is zero. Left translation by $a^{-s}$
on the induced functions acts by $\xi(a^{-s})$, giving
the first line in either orientation. At a tame place
the unit equality is the relation \eqref{chartrel9}
on the quotient. The uniformizer equality follows
from the Koszul differential $H_{I_d}(\varpi_v)-s_{v,1}$.
On the two-term complex the map back from the target
to the source by the identity gives a homotopy for
this difference. On a total complex use the sign from
all preceding degrees. The equality extends to all
integer powers since $s_{v,1}$ and the translation are
invertible. Off the level all units act trivially.
Principal ideles act homotopically by the identity by
the list homotopy of \S\ref{centlate09}.

The preceding calculations hold stage by stage. A
homotopy on a member of the product ultrafilter gives
a homotopy after passage to the coefficient limit.
Indeed one can define it to be zero on the complement,
where the error is killed by the idempotent of the
member. This idempotent becomes one after scalar
extension. The calculation works as well on the
relative list quotient and after further field
specialization.

\begin{lem}\label{kznray09}
Write $c_\nu$ for the image of $\Phi_\nu$ in $C$.
The following assertions use the same rank-one complex.
\begin{enumerate}
\item For two indices $\nu,\mu$ outside the level there
is an index $\lambda$ outside the level such that
\[
       c_\lambda=c_\nu c_\mu,\qquad
       Z(\varpi_\lambda)\simeq
                         Z(\varpi_\nu)Z(\varpi_\mu).
\]
\item Each local translation in \eqref{kznlocal09} can
be represented up to homotopy by $Z(\varpi_\lambda)$
with $c_\lambda$ its local reciprocity image in $C$.
\item There are fixed off-level indices $\nu_1,\ldots,\nu_h$
such that any stage family of finite linear combinations
of idele translations, over the indicated truncated
coefficient rings, acts up to homotopy by
\begin{equation}\label{kznlin09}
                 \sum_{j=1}^h b_j Z(\varpi_{\nu_j}),
                          \qquad b_j\in U_1 .
\end{equation}
There is no uniform bound required on the number of
translations at a stage.
\end{enumerate}
\end{lem}
\begin{proof}
In the first two assertions the idele to represent
is a sequence $z_k$ indexed by the moving places,
independent of the truncation depth $d$. Its image
in $C$ is defined by evaluation in every finite abelian
$p$-quotient of $\Gamma_S$. More explicitly, list these
quotients as in \S\ref{finiteobs09}. At $k$ take the
corresponding stage maps of \eqref{ultraeq9}, and
evaluate by geometric reciprocity. The resulting
eventual values are compatible by
Lemma~\ref{fintest9}. They are exactly the stated
products or local images by global and local
compatibility.

At $k$ use the first $k$ abelian quotients, and for
each valid stage $(d,k)$ with $1\le d\le k$ take
an open subgroup of the finite units acting trivially
at that stage. Such a subgroup exists by
\eqref{kznlocal09}, smoothness at $p$ and the tame
level $I_d$. Intersect these finitely many subgroups.
The quotient of finite ideles by their intersection
times $E^\times$ is finite by the class group argument
of \S\ref{centlate09}. The compositum of its class
field with the fields of these quotients is finite abelian over $E$
by reciprocity and existence
\cite[V, Proposition~5.2 and Theorems~5.3 and 5.5,
pp.~178--179]{Mil}. There is no infinite-place
restriction since $E$ is totally imaginary. Use
\cite[Theorem~8.31]{MilANT} to choose a prime outside
the level and the ramified set, over a rational prime
larger than $k$, with geometric Frobenius the image of
$z_k$ in this compositum. As before the arithmetic
Frobenius class to prescribe is the inverse.
Thus the uniformizer idele represents $z_k$ modulo a
principal idele and units acting trivially at every
included stage. This gives the homotopies. For each
fixed $d$, the restriction $k\ge d$ holds on a member,
and each fixed quotient was eventually included. Taking
first the limit in $k$, then in $d$, proves the two
assertions with one index $\lambda$.

For the last assertion let $h$ be the ordinary ideal
class number of $E$. Choose one prime index for each
class, off the level, by the same argument for the
ordinary class field. Every finite idele is a product
of one chosen representative at that stage, a principal
idele and local units. In fact their valuations give
fractional ideals in the same class after choosing
the representative. Local units have scalar action by
\eqref{kznlocal09} and the description of $I/I_d$ in
\S\ref{tamechart9}. At each stage sum the coefficients
times these scalars within each of the $h$ classes.
The homotopies are added at the stage too. Taking the
coefficient limit of the resulting $h$ entries gives
\eqref{kznlin09}.
\end{proof}

\subsection{The deleted factor}

Let $\alpha_1,\ldots,\alpha_r:C\to K^\times$ be
characters. Fix $e=1$ or $e=r$. Assume there is a
uniformizer at one place $v\mid p$ whose image $c$ in
$C$ satisfies
\begin{equation}\label{kznsep09}
         \alpha_i(c)/\alpha_e(c)
               \ \text{has infinite order for }i\ne e .
\end{equation}

\begin{prop}\label{kznone09}
Suppose a nonzero subquotient of the cohomology of
the rank-one complex carries each signed operator
$\mathcal T_{\nu,1}$ by the scalar $-b_\nu$.
Suppose that for every off-level $\nu$ the polynomial
$1-b_\nu X$ is the rank-one part in a factorization
\begin{equation}\label{kznfactor09}
       \prod_{i=1}^r(1-\alpha_i(c_\nu)X)
                   =A_\nu(X)(1-b_\nu X),
                       \qquad \deg A_\nu\le r-1.
\end{equation}
Assume the prescribed rank-one character at $v$
takes the chosen uniformizer to $\alpha_e(c)$.
Then $b_\nu=\alpha_e(c_\nu)$ for all $\nu$ and
\[
                  A_\nu(X)=
                      \prod_{i\ne e}(1-\alpha_i(c_\nu)X).
\]
All the scalars of \eqref{kznlocal09} equal the
values of $\alpha_e$ on the corresponding elements
of $C$. Every operator as in \eqref{kznlin09}
preserves the subquotient and acts there by the
scalar
\begin{equation}\label{kznaux09}
                      \sum_j b_j\alpha_e(c_{\nu_j}),
\end{equation}
with coefficients evaluated at the rank-one point.
In particular this action is independent of the
degree and of the subquotient subject to the
same factorization and prescribed end character.
\end{prop}

\begin{proof}
By \eqref{kznfactor09}, $b_\nu\ne0$ and it is
one of the $\alpha_i(c_\nu)$, by degree and
evaluation at $b_\nu^{-1}$. Consider
\[
                   \mathcal G=
           \{(c_\nu,b_\nu):\nu\text{ outside }S\}
                           \subseteq C\times K^\times .
\]
This set is closed under products by
Lemma~\ref{kznray09}(1), since translations are
the negatives of the signed operators and the
subquotient is nonzero. It projects onto $C$ by
the exact Frobenius realization of \S\ref{finiteobs09}
and the quotient $\Gamma_S\to C$. Over $1$ there is
only the value $1$. Thus $\mathcal G$ is the graph
of a group homomorphism $\beta:C\to K^\times$.
Indeed, given two pairs above $x$, multiply both
by any pair above $x^{-1}$ to see their equality.

By Lemma~\ref{kznray09}(2), $\beta(c)=\alpha_e(c)$.
For any $x\in C$ and $m=0,\ldots,r-1$ we have
\[
   \beta(x)\alpha_e(c)^m
                    =\alpha_i(x)\alpha_i(c)^m
                              \quad\text{for some }i.
\]
For each $i\ne e$ at most one $m$ works by
\eqref{kznsep09}. At least one of the $r$ equations
therefore holds for $i=e$, so $\beta(x)=\alpha_e(x)$.
Cancel the linear factor in $K[X]$. The remaining
assertions follow from parts (2) and (3) of the lemma.
\end{proof}

The product argument uses primes representing exact
classes in the limit. Density in a group with a
topology alone would require an extra continuity
argument for the specialized scalars.

\subsection{The coefficient maps of the two factors}

In \S\ref{trid09} we use $Q(Y)$ for the monic
characteristic polynomial, so a root $y$ gives
the factor $1-yX$ of the signed polynomial.
For a tame place of the level put
$P(X)=Q(1+X)$. We use this shift only in the
following calculation.

At the ordinary point with all cuts zero and with
diagonal local models let $\alpha_i$ be the
successive global diagonal characters. More precisely,
take the generic diagonal prime of \S\ref{tri09}
for the presentation with all cuts set to zero,
no identified blocks, and the indicated weight
prescriptions. Use as $K$ an extension of its
residue field. This gives the ordinary data on the
original component by Lemma~\ref{compinc09}. The
diagonal entries of a product in the array law
are now the products of the diagonal entries.
Indeed every crossing term contributing to one
diagonal entry has a factor from a vanishing cut.
Equivalently the weighted realization is triangular
with these diagonal entries. This gives continuous
characters into the units of the diagonal domain,
factoring through $C$. Their values in $K$ yield
\eqref{kznfactor09} on the left and, at each moving
place of $S$,
\begin{equation}\label{kznchart09}
\begin{split}
 P(X)&=\prod_i(X-(\alpha_i(\phi)-1)),\\
 \alpha_i(\tau)&=1+\eta(\alpha_i(\phi)-1).
\end{split}
\end{equation}
This follows by taking diagonal entries in the
local equations, with the fixed markings of
\eqref{localflat9}. The change of basis does not
alter any of the diagonal entries since conjugation
preserves them for triangular matrices. Similarly
the values at $p$ are the marked local characters.
Condition \eqref{kznsep09} holds for either end
at any one place above $p$, since the uniformizer
values are independent in $L_0$ of \S\ref{tri09}
and that ring injects on the diagonal component.
In particular the difference of equal positive
powers of two such values is nonzero.

Take $r\ge2$. Deleting position $e$ has the following meaning on
the coefficient rings of \S\ref{sucg09}. Take the
characters over $p$ in their original order on the
remaining interval, and use the $e$-th one for the
singleton. At a moving place divide $P$ by
$X-u$, with $u=\alpha_e(\phi)-1$, to get the
remaining polynomial. Use the remainders of $\eta$
modulo the respective monic polynomials as their
charts. This rule follows by projection of the
array equations, since evaluating a polynomial on
a block is unchanged by reduction modulo its
characteristic polynomial. Use $W=0$ in both
factors. These substitutions involve elements in
the maximal ideal of the original complete
diagonal domain for the shifted variables, and so
define the two expected coefficient maps into $K$.

\begin{lem}\label{kzncoeff09}
Consider factor data satisfying the following
requirements.
\begin{enumerate}
\item The coefficient maps of the whole interval
and the two smaller intervals come from a common
homomorphism to $K$ on the joint power series ring
over $\mathcal O$ of their finite coefficient lists.
On the whole interval this is the diagonal map above.
\item The local characters over $p$ are taken in
the indicated positions and $W=0$. At the moving
places the two monic polynomials multiply to $P$,
and the two charts are the indicated remainders.
\item Off the level the signed polynomials multiply
as in \eqref{kznfactor09}. The singleton signed
scalars occur on a subquotient as in
Proposition~\ref{kznone09}.
\end{enumerate}
Then the two smaller coefficient maps agree on
the whole of their coefficient rings with the
expected maps, and the signed values off the level
are the corresponding expected values. This holds
without a continuity hypothesis on the joint
homomorphism to $K$.
\end{lem}

\begin{proof}
Proposition~\ref{kznone09} gives the off-level
assertion and identifies the singleton $s_{v,1}$
at each moving place as $\alpha_e(\phi_v)$.
This fixes each root $u_v=s_{v,1}-1$ of $P_v$
used by the singleton. Polynomial division then
fixes the remaining factor. Hence all the indicated
coordinate values are forced.

To justify the assertion on series, put $A$ equal
to the full rank coefficient ring. In the joint
ring eliminate all other coefficient variables
except $u_v$ by their graph equations. For the
lower characteristic polynomial use division by
the monic linear factor and for the charts use
monic remainders. The right sides for shifted
variables lie in the ideal generated by
$\mathfrak m_A$ and the $u_v$, since on reduction
the polynomials are powers of $X$ and the charts
are zero. These eliminations are legitimate before
mapping to $K$. For instance the difference of
a series at $x$ and at the prescribed element $a$
is divisible by $x-a$ in the original ring, by
the difference of powers formula and convergence.
The resulting quotient, after imposing the root
equations, is generated as an $A$-module by
\[
                 \prod_v u_v^{j_v},\qquad 0\le j_v<r .
\]
Reduce monomials by $P_v(u_v)=0$.
Every replacement of $u_v^r$ lowers the exponent
by at most $r$ and inserts a coefficient in
$\mathfrak m_A$. Hence coefficients of the
reduced monomials tend to zero $\mathfrak m_A$-adically
as the original total degree tends to infinity.
The resulting convergent linear combination gives
the original class, by closedness of the defining
ideal in the finite-variable complete local ring.
The two homomorphisms agree on $A$ and on every
$u_v$. They therefore agree on this quotient.
This proves the assertion for arbitrary coefficient
series.
\end{proof}

In applying the lemma to occurrence we only need
the coefficient maps on these finite lists of
parameters and the values of each signed operator.
Indeed occurrence is detected on the cohomology
over the former rings by the free algebra in
\S\ref{kzi09}. This avoids extending an arbitrary
field map by continuity to series in the signed
variables. The lemma still requires a joint map on
the coefficient lists. Such a map is part of the
hypothesis whenever the splitting is performed
over a simultaneous root algebra. It is not
inferred from agreement of coordinate values for
independent field maps.

\section{Cancellation at one characteristic zero point}\label{kzo09}

We give a version of the distribution argument at a
single point. This will allow a direct comparison of
a tensor factor with the expected ordinary character.
There is no assertion here about a uniform inverse
on a whole locus.

\subsection{Extending the coefficient field}

Take $B$ a characteristic zero domain that is a quotient
of a finite variable power series ring over $\mathcal O$,
as in Lemma~\ref{kzpdim09}. Write $F=\operatorname{Frac}B$
and take an algebraic closure $K$ of $F$. For a finitely
generated abelian pro-$p$ group $C$ put
\begin{equation}\label{kzofield09}
         D_K(C)=K\otimes_B\mathcal A_B(C).
\end{equation}
We keep the Laurent coefficient convention
of \S\ref{kzm09}. An element of this algebra is a finite
linear combination over $K$ of distributions with the
integral bounds in that section. It is determined by all
its coefficients in $K$, indexed by $(U,g,j)$. Indeed
choose an $F$-basis of the span of the finitely many
scalars and clear denominators in $B$. If all the
coefficients vanish, the integral distribution at each
basis vector has all coefficients zero. The same
argument works after quotienting the group.

For a tuple of matrices $A(U,g,j)$ over $K$ we mean by
membership in $D_K(C)$ entrywise membership, with
respect to some or equivalently every pair of finite
bases. Multiplication of distributions on the entries
commutes with every fixed $K$-linear combination of
the entries. In particular no infinite series is to
be summed using a topology on $K$.

\begin{lem}\label{kzoDVR09}
For any nonzero $b\in B$ there is a local map from $B$
to a complete discrete valuation ring of characteristic
zero and residue characteristic $p$ under which $b$
is nonzero. The same holds with any finite extension
domain $B'$ of $B$ in place of $B$.
\end{lem}
\begin{proof}
By the elimination used in Lemma~\ref{kzpdim09}
we have $T=\mathcal O[[x_1,\ldots,x_m]]\subseteq B$
with $B$ finite over $T$. A finite domain over the
complete local ring $T$ is local and complete. Indeed
its quotient by the maximal ideal of $T$ is Artinian.
If there were two maximal ideals, they would yield a
nontrivial idempotent there by the Chinese remainder
theorem applied to sufficiently high powers of the
maximal ideals. This lifts through the successive
powers of the base ideal by the iteration
$y\mapsto3y^2-2y^3$, which squares the idempotent
error up to a factor. Completeness for the base ideal
follows from finiteness as in \S\ref{kzm09}, and its
adic topology is the maximal ideal topology since
the fibre is Artinian local. An idempotent in a
domain must be zero or one. These arguments apply
also to $B'$.

Use either domain and denote it by $A$. Choose
$0\ne c\in T\cap bA$ by clearing denominators
in the expression for $b^{-1}$ in the localization
of $A$ at $T\setminus\{0\}$, a field. One can
evaluate the variables in the maximal ideal of
$\mathcal O$ keeping $c$ nonzero. For the last
variable first specialize the other variables so
that some nonzero coefficient remains nonzero,
by induction. At sufficiently high powers of
the uniformizer the least nonzero term in the
last variable has strictly smaller valuation than
all the others.

Take a prime of $A$ over the kernel of this evaluation,
as in Lemma~\ref{kzpdim09}. Its quotient is a finite
extension domain of $\mathcal O$, still with $b\ne0$.
Take the integral closure $R$ of $\mathcal O$ in its
fraction field. The trace dual argument of the same
lemma shows finiteness. Thus $R$ is complete local,
and each map from the original local domain to this
ring is local in the construction, by integrality
over the corresponding quotient. The dimension of
$R$ is one by incomparability.

Write $\mathfrak n$ for its maximal ideal.
For $0\ne a\in\mathfrak n$ take the least $l$ with
$\mathfrak n^l\subseteq(a)$, possible since the radical
of $(a)$ is $\mathfrak n$. Choose $x\in\mathfrak n^{l-1}$
outside $(a)$. Then $y=x/a\notin R$ and
$y\mathfrak n\subseteq R$. If the latter lay in
$\mathfrak n$, multiplication on the finite faithful
module $\mathfrak n$ would give a monic equation by
the determinant argument, contrary to integral
closedness. Hence $y\mathfrak n=R$ and $\mathfrak n$
is generated by $y^{-1}$. Krull intersection now
gives the asserted discrete valuation.
\end{proof}

\begin{lem}\label{kzofree09}
$D_K(\Z_p^d)$ is a domain, also for $d=0$.
\end{lem}
\begin{proof}
First consider integral coefficients in a complete
discrete valuation ring $R$ as in Lemma~\ref{kzoDVR09},
with uniformizer $\pi$. We claim
\[
            \mathcal A_R(\Z_p^d)
                =L_R[[x_1,\ldots,x_d]]
\]
by sending each generator to $1+x_i$.

Fix precision $\pi^e$ and put $L_e=(R/\pi^e)((z))$.
For the finite group $(\Z/p^a)^d$ its group algebra
over $L_e$ is the polynomial ring modulo the
$(1+x_i)^{p^a}-1$. This follows directly by the
two inverse substitutions. These ideals are cofinal
with the powers of $(x_1,\ldots,x_d)$. Indeed modulo
$\pi$ one has $x_i^{p^a}=0$ in the quotient, so
$x_i^{ep^a}=0$ there. Conversely, for fixed $j>0$
the coefficient $\binom{p^a}{j}$ is divisible by
$p^{a-v_p(j)}$ for large $a$, by multiplying it
by $j$. Thus the generators eventually lie in any
prescribed power. Taking the inverse limit gives
$L_e[[x_1,\ldots,x_d]]$. The two limits in $e,a$
commute, since each describes compatible arrays in
the same inverse system. This proves the claim.
The ring $L_R$ is a domain since each nonzero
element is a finite power of $\pi$ times a series
with nonzero reduction in the field
$(R/\pi)((z))$. Indeed take the minimum valuation
of its coefficients, which still tend to infinity
at the negative end after subtracting that minimum.
The power series ring over a domain is a domain.

Now for $B'$ as in Lemma~\ref{kzoDVR09}, two nonzero
elements of $\mathcal A_{B'}(\Z_p^d)$ each have a
nonzero coefficient. Specialize their product of
coefficients to a nonzero element of such an $R$.
The coefficient homomorphism is local, so it preserves
the required decay and commutes with convolution.
The two images have nonzero product, proving the
integral assertion for $B'$.

Finally take two nonzero elements of $D_K(\Z_p^d)$.
After multiplying each by a nonzero member of $B$,
the finitely many scalars in their expressions can
all be taken integral over $B$, by clearing denominators
in their monic equations over $F$. They belong to a
finite domain $B'\subset K$ over $B$. Evaluate the
expressions in $\mathcal A_{B'}(\Z_p^d)$, using the
local inclusion of $B$. Both are nonzero by the
coefficient criterion of \eqref{kzofield09}. The integral
product has a nonzero coefficient, which is also
a coefficient of the product in \eqref{kzofield09}
after the indicated scaling, since the integral
operations commute with the inclusion. This gives
the result.
\end{proof}

Write $C=C_0\times H$, where $C_0$ is free over
$\Z_p$ and $H=C_{\rm tors}$. For
$\chi:H\to K^\times$ denote by $f_\chi\in D_K(C_0)$
the image under $[h]\mapsto\chi(h)$.

\begin{prop}\label{kzoreg09}
For $f\in D_K(C)$ the following are equivalent.
\begin{enumerate}
\item Multiplication by $f$ is injective on $D_K(C)$.
\item $f_\chi\ne0$ for every character of $H$.
\end{enumerate}
It suffices that $f$ be a nonzero $K$-multiple of
the image of a primitive element of $\mathcal A_B(C)$.
Upon passing to $C/H$ the exact criterion is nonvanishing
of the single component for the trivial character.
\end{prop}

\begin{proof}
The cofinal finite quotients retaining $H$ give
$D_K(C)=D_K(C_0)[H]$. Evaluation at all characters
is an isomorphism to the product of copies of
$D_K(C_0)$, with inverse using
\[
                 |H|^{-1}\sum_{h\in H}\chi(h)^{-1}[h]
\]
at the $\chi$ coordinate. This follows by the
geometric sum identity on each cyclic factor of $H$,
since $K$ contains the required roots and $|H|$
is invertible. Apply Lemma~\ref{kzofree09}.
For the sufficient condition, multiplication by
the integral primitive element is injective by
Lemma~\ref{kzmprim09}, and remains so after tensoring
with $K$ over $B$ by localization and field extension.
\end{proof}

\subsection{What a product of letters determines}

Let $\lambda$ run through a set of types. A type
specifies an abelian group $C_\lambda$ as above.
Use all the indices $(U,g,j)$ of \S\ref{kzm09}
for this group. We can in particular take it to
be a quotient of a class group by its finite
torsion subgroup, with $U$ then ranging over the
corresponding open subgroups upstairs.

For a finite dimensional $K$-space $V$, suppose
$A_\lambda$ is an endomorphism-valued distribution
in $D_K(C_\lambda)$ and $a_\lambda$ is scalar
valued there. Write $A_l,a_l$ for the coefficients,
with $l=(\lambda,U,g,j)$. For scalar distributions
$f_\lambda$ satisfying Proposition~\ref{kzoreg09}
put
\[
       Z_\lambda=f_\lambda A_\lambda,\qquad
       b_\lambda=f_\lambda a_\lambda .
\]

\begin{lem}\label{kzopair09}
In $\operatorname{End}_K(V)\oplus K$ we have
\begin{equation}\label{kzosp09}
      \operatorname{span}_K\{(A_l,a_l)\}
           =\operatorname{span}_K\{(Z_l,b_l)\}.
\end{equation}
This holds separately for each fixed $\lambda$.
Consequently a subquotient for the $Z_l$ with
scalar values $b_l$ is a subquotient for the
$A_l$ with values $a_l$, on the same subspaces.
The reverse also holds.
\end{lem}
\begin{proof}
Apply any linear functional on the direct sum
to the distributions. Its values on the first
pairs vanish at every coefficient if and only
if it gives the zero distribution. Multiplication
by $f_\lambda$ preserves and reflects this by
Proposition~\ref{kzoreg09}. Thus the two finite
dimensional spans have equal annihilators, proving
\eqref{kzosp09}. Every coefficient pair on one side
is a finite linear combination of pairs on the
other. On using the first entries to act on the
subspaces, the second entries give exactly the
same combinations of prescribed scalar actions.
\end{proof}

The pairing with the prescribed scalar is essential.
Equality just of the matrix spans does not identify
the intended character. In the other direction,
nonvanishing in some components only need not suffice.
For example, for $H$ cyclic of order $p$ use two
different character idempotents. Their product is
zero although each is nonzero.

Here is a useful recognition criterion for the
distribution hypothesis. For integral matrices
$A_l$ over a common complete local coefficient
ring $B_0$, suppose the finitely additive identities
hold on the group quotients and, at each fixed
coset, all entries tend to zero at the negative
Laurent end in the maximal ideal topology. These
conditions alone give a matrix distribution in
$\mathcal A_{B_0}$. They hold in particular if
the identities hold at every finite precision
and at each such precision the Laurent coefficients
are bounded below in degree on every fixed quotient.

Suppose $B_0\to B$ is local. In the complexes of
\S\ref{kzi09} this criterion need only hold for
the compressed matrices $s_i Z_l^i t_i$ on the
original complex over $B_0$. In fact their maps
to cohomology over $K$ are $K$-linear on the span
of their specializations. If a linear combination
of the compressed matrices vanishes, double
composition with the factors of \eqref{rankform9}
as in Proposition~\ref{testfin09} kills the
corresponding map on cohomology after multiplication
by a power of $p$, invertible in $K$. Extend the
resulting linear map to all the matrices by
choosing a vector space complement. It carries
the compressed distributions into $D_K$ entrywise,
as claimed. Any restriction to an invariant
subquotient has the same property since the map
on the space of preserving matrices is again linear.

One may also apply this reasoning before the
coefficient limit. In the setting of \S\ref{twt09},
for each fixed quotient and precision $e$ assume
the matrix identities modulo $\mathfrak m^e$
hold for each index on a member of the product
ultrafilter. For each such quotient and precision
assume a common lower bound on the Laurent degree,
in the sense that for every lower index the
coefficient is zero modulo $\mathfrak m^e$ on
a member. The member may depend on the index.
Then precisely these identities and bounds hold
after passage to the limit, by the definition of
the coefficient maps at finite precision.
No infinite intersection of members is used.

\section{Reducing absence to the active interval}\label{kzq09}

We combine the single-point comparisons. The reduction
below needs a boundary calculation for the auxiliary
operators and an ordinary product identity. We state
them as hypotheses on cohomology and matrix entries
so the algebraic conclusion does not presume a
description of the entire ordinary locus.

\subsection{Fibre data}

Use a fixed level $S$ and a sequence of $r$ positions
with a specified active interval of length $N$.
In this section lengths need not be multiples of
$N$. At each step if $r>N$, remove either the first
or the last position, outside the active interval.
Write $I$ for the interval before this removal, $J$
for the remaining one and $e$ for the position
removed. Reindex in the inherited order.

Take the all-cuts-zero point of \S\ref{kzn09} for
the largest interval. Use its complete diagonal
domain $B$ and an algebraic closure $K$ of its
fraction field for all the points. For subintervals
project the array data. This is legitimate because
both ends are bounded by zero cuts whenever they
are not outer ends. Use the normalized extras also on the intertwining matrices,
as in \S\ref{quiet09}. In the trailing determinant
coordinates divide each retained extra by the
product of the diagonal entries strictly after
the retained interval, a unit. At a removed end
the coefficient substitution is precisely that preceding
Lemma~\ref{kzncoeff09}. The projected primes are
under the corresponding residual primes by
compatibility of the residual solutions. They
contain the selected ordinary component ideals.
Indeed the localization kernel on the local diagonal
is contained in the projected prime by the same
annihilator argument as in Lemma~\ref{compinc09},
since the projected strict local entries are zero
and every multiplier outside the residual prime
survives. Use $\mathfrak z\subseteq\mathfrak q$
of Theorem~\ref{tricomp09}. The ratios in
\eqref{allrat09} remain distinct from the cyclotomic
character by uniformizer independence on the
largest interval. These arguments require the level
large enough for the indicated finitely many
component constructions.

Use the complexes and signed operators of
\S\ref{kzi09}, with the active interval retained
in the complementary cone, and auxiliary letters
indexed as in \S\ref{kzo09}. Include all off-level
signed operators. Denote the signed values by the
coefficients of
\[
         L_{I,\nu}(X)=\prod_{i\in I}
                              (1-\alpha_i(c_\nu)X).
\]
Use the ordinary line and commutation hypotheses
of \S\ref{kzl09} and write $a_{I,l}$ for the
specialized ordinary values on the auxiliary
letters. In particular the ordinary character
$\theta_I$ is defined on the specified point by
reduction of the generic values. Assume each type
gives an element $a_{I,\lambda}\in D_K(C_\lambda)$.
For $e$ use as $a_{e,l}$ the scalar of
\eqref{kznaux09} at the projected point, requiring
the singleton operators to be of the form in
Lemma~\ref{kznray09}(3). Use the same distribution
hypothesis for these scalars. One may fix the
expressions of \eqref{kznlin09} throughout. Their
scalar evaluations are independent of the
expressions whenever the specified signed
constituent occurs.

Assume the ordinary product identity and the
following nonvanishing at each removal, with
$u_{I,\lambda}$ a specified unit of $D_K(C_\lambda)$.
\begin{equation}\label{kzqmul09}
       a_{I,\lambda}
                   =u_{I,\lambda} a_{J,\lambda}a_{e,\lambda},
            \qquad (a_{e,\lambda})_\chi\ne0
                \quad(\chi\in\widehat{(C_\lambda)_{\rm tors}}).
\end{equation}
Here the hat means $K$-valued characters.
A type can include the choice of orientation,
auxiliary modulus, and passage to the torsion-free
quotient. All operators required by a type on
the two smaller factors are retained. If there are
extra operators on a smaller factor, the argument
will give occurrence only for the ones retained.

\subsection{The boundary hypothesis}

We give an explicit sufficient condition. At a fixed
removal assume that if $\theta_I$ occurs on the
complementary cone, it occurs as a subquotient on a
module with a finite stable filtration. Each graded
piece needed for this character has the following
form, or is a subquotient of it.
\begin{enumerate}
\item\label{kzqone09}
The space is $V\otimes_K V_1$, where $V$ is
cohomology of the complementary cone for $J$ and
$V_1$ is ordinary cohomology of rank one, possibly
in different degrees. Finite direct sums of degrees
with block diagonal actions and one coefficient
map per factor are allowed. Their coefficient maps are allowed to
vary subject to the first two conditions in
Lemma~\ref{kzncoeff09}.
\item\label{kzqtwo09}
Use $A_l,B_l$ for the auxiliary letters on $V,V_1$,
respectively. At $\nu$ let $E_{\nu,i}$ and
$F_{\nu,j}$ be their signed operators, with
zeroth operators the identity and operators beyond
the respective ranks zero. These signed operators
are central in the algebras on their respective
spaces. The action upstairs at index $(\nu,h)$
is the coefficient
\begin{equation}\label{kzqsigned09}
                      \sum_{i+j=h}
                              E_{\nu,i}\otimes F_{\nu,j}.
\end{equation}
\item\label{kzqthree09}
The upper auxiliary operators $Z_l$ have the
following two properties.
\begin{enumerate}
\item Each $Z_l$ belongs to the tensor product
of the two linear spans of the auxiliary coefficient
matrices of its type.
\item At the expected two coefficient maps the
matrices $A_l,B_l$ are distributions over $D_K$ for
each type. For each pair of linear functionals
$h,h'$ on the two endomorphism spaces the upper
coefficients form the distribution
\begin{equation}\label{kzqtensor09}
               (h\otimes h')(Z_\lambda)
                 =u_{I,\lambda}\,h(A_\lambda)\,h'(B_\lambda).
\end{equation}
\end{enumerate}
\end{enumerate}

In these conditions, when there is no occurrence on
a graded piece, no information on that piece is
needed. For example the hypothesis applies when a
resolution gives a subquotient of an iterated extension
of tensor products as above together with terms
already known to exclude the character.

For the first property in \ref{kzqthree09} it suffices
to know that $(h\otimes h')(Z_l)=0$ whenever one
functional vanishes on all coefficients of that type
in its factor. Indeed extend bases of the two spans to
bases of the corresponding endomorphism spaces and
evaluate on all pairs of dual basis vectors. The only
allowed entries are those inside the two spans. This
vanishing holds if the rule \eqref{kzqtensor09}
is known in a coefficient algebra with faithful
coefficient criteria at the two maps in question.
There is no need to realize that algebra over the
fixed diagonal domain at maps not yet identified.

\begin{thm}\label{kzqstep09}
Under the preceding hypotheses, occurrence of
$\theta_I$ on the complementary cone implies
occurrence of $\theta_J$ on the smaller complementary
cone, for the indicated lists of operators. Hence
absence for the active interval implies absence for
the original interval if the assumptions hold down
a sequence of removals with compatible lists.
\end{thm}
\begin{proof}
A simple subquotient of a filtered module occurs on
one of the graded pieces. Indeed intersect the
filtration with the submodule giving the quotient
and take the first term having nonzero image.
The image there is everything, and the preceding
intersection is killed. A subquotient of a
subquotient is a subquotient by taking inverse
images. Thus work with a tensor product as in
\ref{kzqone09}.

Take composition series for the full lower operator
algebras acting on $V,V_1$. Such series exist by
finite dimensionality. Filter their tensor product
by the first series and then each graded piece by
the second. The subspaces used are stable for the
upper operators by \eqref{kzqsigned09} and the
first property in \ref{kzqthree09}. The final pieces
are tensor products of simple modules since tensor
product over a field preserves exact sequences.
Here simplicity refers to each factor separately.
Choose a piece $P\otimes P_1$ still containing the
given character as a subquotient.

All signed operators on $P,P_1$ are scalar since
an eigenspace of a central operator over $K$ is a
nonzero invariant subspace. By \eqref{kzqsigned09}
their signed polynomials multiply to $L_{I,\nu}$
on the whole piece, because this holds on the
nonzero common subquotient. The rank-one polynomial
has the form $1-b_\nu X$. Lemma~\ref{kzncoeff09}
applies and identifies the coefficient maps with
the expected ones. It also identifies the signed
values on $P$ with those of $\theta_J$. By
Proposition~\ref{kznone09} every auxiliary operator
on $P_1$ acts by the scalar $a_{e,l}$. Thus
$\dim P_1=1$ by simplicity.

Choose linear splittings for the subquotients
defining $P,P_1$ to obtain linear maps
\[
       \operatorname{End}(V)\to\operatorname{End}(P),
       \qquad\operatorname{End}(V_1)\to K
\]
giving the induced action on preserving operators.
Concretely compose a lift from the quotient,
the given endomorphism and a projection extending
the quotient map. The tensor of these maps gives
the induced action of $Z_l$ on $P\otimes P_1$
by the first property in \ref{kzqthree09}.

Identify this piece with $P$. Write $\bar A_l$
for its lower auxiliary action, $\bar Z_l$ for
the induced upper action. Apply \eqref{kzqtensor09}
to each matrix entry after the first linear map
and the scalar after the second. The coefficient
criterion of \eqref{kzofield09} gives
\[
              \bar Z_\lambda=f_\lambda\bar A_\lambda,
           \qquad f_\lambda=u_{I,\lambda}a_{e,\lambda}.
\]
By \eqref{kzqmul09} also $a_{I,\lambda}=f_\lambda
a_{J,\lambda}$ and $f_\lambda$ acts injectively.
Apply Lemma~\ref{kzopair09} to the same upper
subquotient. It now carries the prescribed lower
auxiliary values. The lower signed operators are
already scalars on $P$, so they preserve the
subquotient with the required values as well.
Thus $\theta_J$ occurs on $P$ and hence on the
smaller cone. If degrees were combined, take
the filtration by the direct summands to obtain
occurrence in one degree. Iteration gives the
last assertion.
\end{proof}

\begin{cor}\label{kzqtop09}
Suppose the preceding assumptions hold at one
level $S$ down to absence on the active interval.
In addition assume the hypotheses on common
operators, signed lines and specializations in
\S\ref{kzl09} for the original interval and each
larger eligible level $T$, including the prescribed
generic signed projector acting by zero in higher
degrees and the coefficient compatibility for every
common operator. For each auxiliary
letter of the lower list assume the paired
action membership in $\mathcal D_T$ of that
section. Then the complementary cone has no
constituent with the prescribed character at
the generic prescribed prime of $T$ or at the
inverse image of that of any eligible level
between $S$ and $T$. In particular
\eqref{critabs09} holds at these primes when
the ordinary values there satisfy
\eqref{ortheta09} and condition~\ref{orge09}
with the indicated signed line.
\end{cor}

\begin{proof}
Use Theorem~\ref{kzqstep09} at the diagonal
point of the largest interval. Absence after
extension to $K$ gives absence over its residue
field, since tensoring a subquotient with $K$
preserves it. By Theorem~\ref{kzisp09} some
polynomial in the signed and auxiliary letters
has nonzero ordinary value there and, after
taking a power, kills the cone cohomology in
every degree. The prime under consideration is
the kernel of the map on the ordinary domain
to the diagonal domain. It lies under the
residual prime and satisfies \eqref{avoidtri09}
as checked above. Apply Theorem~\ref{kzlup09}
and the observation following it. The statement
about \eqref{critabs09} follows from
Corollary~\ref{kzimiss09} and the comparison
following Lemma~\ref{kzldeg09}.
\end{proof}

One way to obtain the membership in this corollary
is \eqref{kzlnorm09}. If the common list contains
all the needed operators once the auxiliary modulus
contains $T$, just add the missing allowed places
using $\gamma$, as after Proposition~\ref{kzmjoin09}.
If there is also a regularity requirement, a common
reachable modulus satisfying it must be justified,
for instance as in Corollary~\ref{kzmpersist09}.

The argument uses the characteristic zero diagonal
point. Specialization to a characteristic $p$ point
alone would lose the field calculation with torsion
characters. The corollary reduces one comparison
for the prescribed generic primes. It gives neither
a comparison at arbitrary height one primes of a
doubled interval nor the exchange of the two
orderings there. Even at the generic primes the
arithmetic hypotheses on the boundary, products and
initial absence have not been deduced from the array
equations.

\paperpart{Rank one: Selmer spaces and the ideal class calculation}\label{part:rankone}
\section{Killing a rank-one Selmer space by equal slopes}\label{sxd09}

We take up one of the nonvanishing questions in
\S\ref{kzm09}. It concerns a distribution obtained
by evaluating a determinant on local linear forms.
We first give an auxiliary-prime argument with no
determinant, using duality only over number fields
with finite coefficient modules. In rank one it
will suffice to use the same slope at every new
prime. The primes here belong to auxiliary moduli,
so we can adjoin one place of $E$ at a time.

\subsection{Cocycles over a formal parameter ring}

Let $E$ contain $\mu_p$ for odd $p$, and let $S$
be a modulus as in \S\ref{kzm09} whose tame members
are fixed or deep. All fields $E$ in this section
are number fields. Write $\Gamma=\Gamma_S$ and
use the cyclotomic character $\epsilon$ on it.
Let
\[
   R=\mathbf F_p[[z_1,\ldots,z_a]],\qquad
   \mathfrak m=(z_1,\ldots,z_a),\qquad
   F=\operatorname{Frac}R,\qquad a\ge1.
\]
Take a continuous character
$\rho:\Gamma\to1+\mathfrak m$. In a larger
modulus use its pullback. We will allow any
field extension $K/F$.

For a topologically finitely generated pro-$p$
group $G$ with such a character use continuous
cocycles
\[
       h(gg')=h(g)+\rho(g)h(g'),\qquad h:G\to R.
\]
Write $Z^1_K(G,\rho)$ for this module tensored
over $R$ with $K$. Use $d x(g)=(\rho(g)-1)x$
for coboundaries in this section. On a local
group use the restricted character, with the
maximal pro-$p$ quotient at a fixed place and
the source of \eqref{localflat9} at a deep
place. At a fixed place the local pro-$p$ group
is topologically finitely generated by local
reciprocity and the dimension of the quotient
by $p$ of the local multiplicative group,
as in \S\ref{detlift9}. Away from $p$ the
principal units are $p$-divisible and the
unit residue group is cyclic.

Use a finite list of topological generators
$x_1,\ldots,x_b$ of $G$. On the free pro-$p$
group on this list every tuple in $R^b$ gives
a unique cocycle. Indeed reduce modulo each
$\mathfrak m^j$ and send the generators into
the semidirect product of the additive module
by the character image, with the specified
projection. The target is a finite $p$-group.
The maps are compatible by uniqueness. At
each word in the free pro-$p$ group the value
is an $R$-linear function of the tuple. To
descend to $G$, impose its vanishing on the
kernel of the free presentation. The resulting
rows span a finite submodule of the dual of $R^b$,
so a finite list suffices. This gives an actual
matrix over $R$ whose kernel describes the space
also over $K$, by flatness of $K$ over $R$.
All evaluations and local restrictions in
$Z^1_K$ are therefore given by fixed linear
functions of finitely many coordinates. In
particular these are spaces of functions on
$G$. No arbitrary homomorphisms of the abstract
group to a field of characteristic $p$ are put
in place of the continuous calculation.

At fixed $j$ one may use the same description of
finite cocycles with values in $R/\mathfrak m^j$
and in finite direct sums of that module, taking
the scalar action of $\rho$. The defining rows
work because the assignment on the free group
lifts before the relations are imposed. No
surjectivity of reduction on the cocycles of
$G$ is asserted. For cocycles on a full fixed
local Galois group with these finite coefficients,
passing to the maximal pro-$p$ quotient loses
nothing, by the same semidirect product argument.

\subsection{Length estimates}

Put $R_j=R/\mathfrak m^j$ and
\[
              l_j=\dim_{\mathbf F_p}R_j
                         =\binom{j+a-1}{a}.
\]
Write $o(l_j)$ for a quantity whose ratio to $l_j$
tends to zero. If $b\ne0$ in $R$ then both the
kernel and the cokernel of multiplication by $b$
on $R_j$ have dimension $o(l_j)$. Indeed, for $j$
larger than the order $t$ of $b$, the kernel is
$\mathfrak m^{j-t}/\mathfrak m^j$, by multiplication
of initial homogeneous parts. The difference
$l_j-l_{j-t}$ is $O(j^{a-1})$.

It follows that the image of any fixed matrix over
$R$ of rank $r$ over $F$ has dimension
$r l_j+o(l_j)$ modulo $\mathfrak m^j$. For a lower
bound select $r$ columns and a nonzero maximal minor.
Its adjugate gives the estimate on the projected
image. For the upper bound multiply all columns
by a fixed nonzero common denominator so that they
belong to the span of $r$ of them, and apply the
kernel estimate in the target.

\begin{lem}\label{sxdlocal09}
At a fixed finite place $v$ where the restricted
$\rho$ is nontrivial,
\[
         \dim_K Z^1_K(G_{E_v},\rho)\le1+d_v,\qquad
         d_v=\begin{cases}
                [E_v:\Q_p]&v\mid p,\\
                0&v\nmid p .
               \end{cases}
\]
At a deep place with nontrivial restriction
the dimension is one.
\end{lem}

\begin{proof}
At a fixed place apply the finite local Euler
characteristic and Tate duality as in \S\ref{gwsect9}
\cite[Chapter I, Theorems~2.1 and~2.8]{MilADT9},
with the module $R_j$ under the given action.
These results apply to the finite module over
a characteristic zero local field. The space of
cocycles has $\mathbf F_p$-dimension
\[
       (1+d_v)l_j+\dim_{\mathbf F_p}H^0(G_{E_v},R_j^*),
           \qquad R_j^*=\operatorname{Hom}(R_j,\mu_p).
\]
Indeed the dimension of the coboundaries is
$l_j-\dim H^0(G_{E_v},R_j)$, cancelling the first
term in the Euler formula. The dual invariants
have dimension $o(l_j)$, since $\mu_p\subset E$
and every invariant functional kills
$(\rho(g)-1)R_j$ for some fixed local $g$ with
$\rho(g)\ne1$. Evaluate any independent integral
cocycles on the chosen finite generators.
The matrix estimate applied to their columns
gives the claimed upper bound, because a basis
over $F$ can be chosen from integral cocycles.
Extension to $K$ does not change the dimension.
At a deep place the generators commute, so
\[
     (\rho(\phi)-1)h(\tau)=(\rho(\tau)-1)h(\phi).
\]
If one coefficient is nonzero, these values are
those of a coboundary. They determine the cocycle,
giving the result.
\end{proof}

For each $v\in S$ take a $K$-linear subspace
$\mathcal C_v$ of local cocycles containing
coboundaries. Use $d_v=0$ also at moving places.
Assume the bound
\begin{equation}\label{sxdbal09}
                    \dim_K\mathcal C_v\le 1+d_v/2.
\end{equation}
Write $\mathcal Z_S$ for the global cocycles in
$Z^1_K(\Gamma_S,\rho)$ restricting into these
spaces, and call their quotient by coboundaries
the Selmer space.

\subsection{The choice of a new prime}
\sectionopening{In this subsection, we choose an auxiliary prime subject to the Frobenius and inertia conditions (Theorem~\ref{sxdsel09}).}

\begin{thm}\label{sxdsel09}
Assume \eqref{sxdbal09} and fix
$g_*\in\Gamma_S$ with
\[
              \epsilon(g_*)=1,\qquad
              \lambda=\rho(g_*)\ne1 .
\]
If $\mathcal Z_S$ contains a non-coboundary $h$,
there is a fresh deep prime $q$ with
$\rho(\phi_q)=1$ and $h(\phi_q)\ne0$ such that
every cocycle on $\Gamma_{S\cup\{q\}}$ satisfying
the old local conditions is unramified at $q$.
Thus imposing the extra condition
\begin{equation}\label{sxdslope09}
                           y(\tau_q)=y(\phi_q)
\end{equation}
strictly decreases the dimension of the Selmer
space. After finitely many such additions the
Selmer space is zero. All additions may avoid
any fixed finite list of rational prime indices.
\end{thm}
\begin{proof}
For generators $x_i$ of $\Gamma_S$ use
\[
                t_i=(x_i g_*)^{-1}g_* x_i.
\]
These elements lie in $\ker\rho\cap\ker\epsilon$.
The cocycle identity gives
\begin{equation}\label{sxdcomm09}
 \rho(x_i g_*)h(t_i)
          =(\lambda-1)h(x_i)-(\rho(x_i)-1)h(g_*).
\end{equation}
Some $h(t_i)$ is nonzero, since otherwise
$h=d(h(g_*)/(\lambda-1))$ on generators and
hence everywhere. Fix such a $t_*$ among them.
For each $i$ let $t_i'=t_i$ if $h(t_i)\ne0$
and $t_i'=t_i t_*$ otherwise. Now all
$h(t_i')$ are nonzero.

Use the construction of Lemma~\ref{fresh9} to
choose distinct fresh places $q_i$ with Frobenius
mapping to $t_i'$ in $\Gamma_S$. Here no splitting
condition is needed. Apply finite Chebotarev over
$E$ as in \S\ref{finiteobs09}, with the cyclotomic
quotient systems included, so the places are deep. This works
with fixed tame places in $S$ as well, by the
same comparison of finite quotients. We work with
each enlargement $S\cup\{q_i\}$ separately.
Suppose for a contradiction that for every $i$
there is a cocycle $y_i$ on that enlargement
satisfying the old local conditions and with
$y_i(\tau_i)\ne0$, where $\tau_i=\tau_{q_i}$.
By the kernel assertion of Lemma~\ref{fintest9}
vanishing on $\tau_i$ is equivalent to factoring
through the old group. Indeed $\rho$ is trivial
on the new inertia. The cocycle then vanishes on
all its conjugates if it vanishes there, and the
kernel is topologically normally generated by
$\tau_i$. Closure in this argument for $K$-valued
functions follows by expressing a finite combination
in an $F$-basis of its scalar span and clearing
denominators on each coordinate.

\smallskip
\noindent\emph{Reduction of the field of definition.}
There is a finite extension $F'/F$ over which we
can realize a tuple with the following properties.
It consists of a cocycle on the old group independent
of the coboundary generator, and one on each enlargement
nonzero at its $\tau_i$. At each old place their
restrictions together with the local coboundary
generator span a space of dimension at most
$1+d_v/2$. In this assertion local conditions
are replaced by this bound on the span.

In fact all the conditions just listed amount to
finite systems of polynomial equations and
inequations over $F$. Use the finite cocycle
matrices, the linear restriction matrices and
the appropriate minors. For each strict condition
fix a nonzero entry or minor from our tuple over
$K$. Adjoin its reciprocal to the $F$-algebra
generated by the coordinates. A maximal ideal
gives a field finitely generated as an algebra
over $F$, hence finite over it. To see the last
claim, choose a maximal algebraically independent
subset of the algebra generators. The remaining
ones are integral over the polynomial algebra in
that subset after inverting one nonzero polynomial,
by their algebraic equations. A subring over which
a field is integral is a field, by the monic
equation of each nonzero element's inverse.
If the subset were nonempty, the polynomial
algebra with just this localization would not
be a field, since $F$ is infinite and one can
choose a linear factor in the first variable
not dividing the inverted polynomial. This
proves the claim.

Use the same letters $h,y_i$ for the specialized
tuple during the count. The elements $t_i',q_i$
were already fixed. Put $m=[F':F]$, choose an
$F$-basis of $F'$ and use the lattice $R^m$.
The action of $\rho$ is scalar with respect to
this basis. For each of $h,y_i$ and the global
coboundary generator $d1$, multiply by every
basis element, and clear denominators by one
common nonzero factor of $R$. The resulting
cocycles are integral with values in $R^m$,
since the generator tuples are integral and
the defining relations hold. Include also the
actual integral coboundaries when imposing
local conditions.

\smallskip
\noindent\emph{A lower bound on the dual cocycles.}
Fix $j$, put $M=R_j^m$, and put $L=m l_j$.
At the old finite places use the $R_j$-span of
the reductions of the indicated restrictions and
all local coboundaries. Write $D_v$ for its
$\mathbf F_p$-dimension. This subspace is the
full preimage of a subgroup $L_v$ of local $H^1$,
and
\begin{equation}\label{sxdlength09}
                  D_v\le (1+d_v/2)L+o(L).
\end{equation}
Indeed the matrix of local generator values
has rank at most $(1+d_v/2)m$ over $F$, by
restriction of scalars on the specialized local
span. Apply the matrix estimate. Conversely the
global space of cocycles subject to these local
conditions has dimension $D\ge2L-o(L)$, since
the multiples of $h$ and the global coboundary
generator give rank $2m$ over $F$.

Use these finite data at the number field indices
of $S$. The action group, the semidirect products for
the cocycles in $M$ and their duals and all the
tables of generator values are finite at this $j$.
The character and chosen global cocycles are
realized there by Lemma~\ref{fintest9}, including
the ones on each single enlargement. Restrictions
at fixed primes agree eventually, since the spaces
of continuous local maps to each relevant finite
group are finite, as in \S\ref{moving9}. At a
moving prime use \eqref{localflat9} at the
precision required for each finite group. Thus
the subspaces defining $D_v$ and the lower bound
on $D$ are realized on a common member. In the
following equality $D$ denotes the entire dimension
of the indicated primal cocycles at the number field
index, so the same lower bound applies.

Let $D^*$ be the dimension of global dual cocycles
with classes in the orthogonal spaces $L_v^\perp$
at those indices. Apply \eqref{gwfin9} to $M$.
The field is totally imaginary and $\sum_v d_v=[E:\Q]$.
Adding the respective dimensions of coboundaries
to pass from classes to cocycles gives
\[
           D-D^*=\sum_{v\in S}(D_v-L)
                                 -\tfrac12[E:\Q]L .
\]
Here $S$ in the sum means the finite places.
In fact $\log_p|L_v|-\log_p h^0_v(M)=D_v-L$,
and the global invariant terms cancel. Hence
\begin{equation}\label{sxdlarge09}
                             D^*\ge2L-o(L).
\end{equation}
All the error bounds are for fixed integral
matrices as $j$ increases, and apply eventually
at each $j$. The sets of indices for different
$j$ need not agree.

\smallskip
\noindent\emph{An upper bound from the fresh primes.}
Identify $\mu_p$ with $\mathbf F_p$ by a fixed
generator. The dual module $M^*$ is then the
linear dual, with the inverse scalar action
by precomposition. For a dual cocycle $b$
at an old number field index and a chosen
integral multiple $y$ of $y_i$, inflate $b$
to that single enlargement. Global reciprocity
gives zero for the sum of the local cup
invariants by the orthogonality used in
\eqref{gwfin9}. At the old primes each is
already zero by the choice of $L_v$. Thus the
local invariant at $q_i$ is zero. There the
old action is trivial, by $\rho(t_i')=1$ and
unramifiedness, at this precision on a member.
Also $b(\tau_i)=0$. The calculation of
\S\ref{pt9} on the two tame generators gives
\begin{equation}\label{sxdpair09}
                            b(\phi_i)(y(\tau_i))=0.
\end{equation}

Explicitly the vanishing cup class gives a lift
to the finite central extension defined by its
two-cocycle, since the invariant map on local
$H^2(\mu_p)$ is injective. Frobenius and inertia
commute in this extension for a sufficiently
deep ordinary prime, because its order is bounded
in terms of $j$ and $m$. Comparing the two orders
of multiplication gives \eqref{sxdpair09}.
The same equation holds with every $R_j$-multiple
of $y$. The bound on the extension order and
the finite tables work simultaneously for all
the dual cocycles.

Use the old group $\Gamma_S$
to bound the number of possible dual cocycles
satisfying these equations, without transporting
the orthogonal spaces. All global dual cocycles
of the old problem at this precision are
represented by maps to the finite semidirect
product with the specified action projection.
There are only finitely many on $\Gamma_S$.
By Lemma~\ref{fintest9} their representatives
are eventually pairwise distinct and exhaust
the possibilities at the number field indices.
Otherwise an extra choice on a member would
give a further map on $\Gamma_S$, and equality
of maps there means eventual equality of the
original maps. The values at the new Frobenii
of these representatives agree eventually with
their values on $t_i'$ by the construction of
$q_i$, simultaneously for this finite list.
Thus the upper bound may be computed simply
by imposing \eqref{sxdpair09} on the whole old
dual cocycle space on $\Gamma_S$, using $t_i'$
in place of $\phi_i$.

The $m$ chosen multiples of $y_i(\tau_i)$ are
a basis over $F$ in the coordinates of $F'$,
since $y_i(\tau_i)\ne0$ and we used an entire
basis of multipliers. Their integral reductions
span an $R_j$-submodule of dimension $L-o(L)$.
Consequently $b(t_i')$ lies in a space of
dimension $o(L)$ for each $i$. The same bound
holds jointly for the $b(t_i)$, by subtracting
$b(t_*)$ where necessary.

Use \eqref{sxdcomm09} on the dual cocycles with
the inverse scalar action. Given all $b(t_i)$
and $b(g_*)$, the possible $b(x_i)$ differ by
elements killed by $\lambda^{-1}-1$ on $M^*$.
This kernel has dimension $o(L)$ by dualizing
the cokernel estimate for a fixed nonzero
element of $R$. There are only $L$ dimensions
available for $b(g_*)$, and the generator values
determine $b$. This proves
\[
                            D^*\le L+o(L),
\]
contrary to \eqref{sxdlarge09} for large $j$.

We conclude, back over $K$, that some $q_i$
admits no cocycle as supposed. Every permitted
cocycle on its enlargement therefore descends,
and \eqref{sxdslope09} now forces its value at
$t_i'$ to be zero. This excludes $h$ and keeps
the coboundaries. The new local condition has
dimension one, since the action there is trivial
and the two coordinates must agree. Thus
\eqref{sxdbal09} persists. The character is
unchanged and any lift of $g_*$ has the same
cyclotomic and $\rho$ values. The initial space
is finite dimensional by the generator description,
so iteration terminates.
\end{proof}

In fact it suffices here that $\rho$ be nontrivial.
The cyclotomic condition on $g_*$ is convenient in
the application but the $t_i$ lie in $\ker\epsilon$
in any case. Also, any nonzero prescribed scalar
slope in place of one in \eqref{sxdslope09} would
exclude the old class.

\section{Arranging the two tame characters}\label{sxe09}

Take $E=\mathsf E$ with the field and level choices
of \S\ref{kzm09}. Fix a modulus $X$ consisting
of all places over $p$ and finitely many fixed
tame places. Let $M$ be obtained from $X$ by
adjoining finitely many deep places. We use the
terms reachable and visible of \S\ref{kzm09}.
Keep $X,M$ fixed as the two sets of local constraints.
The characters in $V(B;X,M)$ for $B\supseteq M$ are zero on
decomposition groups at $X$ and on inertia at $M$.

\subsection{Extending local data}
\sectionopening{In this subsection, we extend the local data while imposing triviality above $p$ (Lemma~\ref{sxeext09}).}

\begin{lem}\label{sxeext09}
Let $P$ be a finite set of deep places and $L$
a finite list of distinct fixed tame places. At each member
of $P$ prescribe independently a pair of additive
values in $\Z_p$ on the chosen Frobenius and inertia
generator. At each member of $L$ prescribe a value
on Frobenius. There are finitely many additional
allowed places $D$, disjoint from $P,L$, and a
continuous additive character into $\Z_p$ on the
group for $P\cup D$ with the following properties.
\begin{enumerate}
\item It is zero on each decomposition group over
$p$, and realizes the prescriptions up to one
common nonzero multiplier. It is unramified at $L$.
\item The same $D$ works for all prescriptions.
One may avoid finitely many rational prime indices
and impose nonvanishing at every new Frobenius
on each of finitely many given nonzero additive
characters on $G_E^*$ trivial on the groups above
$p$.
\end{enumerate}
In the last condition use characters from a finite
modulus and avoid the indices of their tame places.
\end{lem}

\begin{proof}
In the proof of Proposition~\ref{psmark09}
use the set $P$ for the original deep places
and $L$ as the extra Frobenius indices.
We may use $P$ without its companions. Indeed
the auxiliary group allowing ramification at $P\cup L$
is a group of the form used there. Its finite
quotient systems are quotient systems of $G^*$ by taking normal closures.
The detection argument uses only the additional
places, which may still be taken with all their
companions. Restrict the choice of these places
by the finite nonvanishing conditions exactly as
in Proposition~\ref{kzmjoin09}. This gives a
finite set $D$ detecting every additive
$\mathbf F_p$-character of the auxiliary group outside
$\mathbf F_p\sigma$.

The same kernel calculation then gives
\[
        \ker\big(V_P\oplus\Z_p^L\longrightarrow
                          C_{P\cup D}\big)=Z
\]
with notation from \S\ref{detlift9}. In fact
the induction on roots uses only \eqref{deepq9}
for the old tame coordinates at $P$ and the new
ones at $D$, and only valuations at $L$. The
coordinates at a member of $P$ in $V_P$ include
both generators of \eqref{localflat9}. Each of
the prescribed functionals vanishes on $Z$, which
is supported over $p$. Extend over $\Q_p$ and
clear a denominator as in
Proposition~\ref{psmark09}. This proves the lemma.
\end{proof}

\begin{prop}\label{sxefirst09}
There is a modulus $S$ obtained from $M$ by
finitely many visible enlargements and a
$\gamma\in V(S;X,M)$ which is nonzero on
Frobenius at every deep member of $S$, and
nonzero on inertia at some member of $S\setminus M$.
\end{prop}

\begin{proof}
If $V(M;X,M)$ is nonzero, choose a nonzero
member $\eta$. Choose a new allowed place $w$
detected by $\eta$ when present, using the
density argument of Proposition~\ref{kzmjoin09}.
Use Lemma~\ref{sxeext09} for
$P=(M\setminus X)\cup\{w\}$ and the fixed tame
places of $X$ as $L$, requiring the same detection
for the new places $D_0$. Prescribe one on the
Frobenii of $P$, one on the inertia generator
at $w$, and zero on the other inertia generators
and on Frobenii of $L$. Pull back to
$S_0=M\cup\{w\}\cup D_0$. This gives
$\gamma_0\in V(S_0;X,M)$ with the required
nonzero values at $P$. The enlargement from $M$
is visible by $\eta$ when present, and in all
cases infinite order follows from the character
of \S\ref{quiet09} unramified off $p$ that
detects the allowed places.

Now include $D_0$ in $P$ and apply the lemma
again, requiring $\gamma_0$ to detect every
additional prime of $D_1$. Prescribe one on
all Frobenii of this enlarged $P$ and zero on
its inertia and on the fixed tame Frobenii.
Let $\gamma_1$ be the resulting character on
$S=S_0\cup D_1$. This enlargement is visible
using $\gamma_0$. A combination
$\gamma=\gamma_0+n\gamma_1$ has the desired
nonzero values for all but finitely many
integers $n$, since at each required coordinate
one of the two characters is nonzero. Both
characters satisfy the local vanishing conditions.
\end{proof}

\subsection{A nontrivial local action and the slope places}

Write
\[
    \ell(g)=\log_p\epsilon(g),\qquad
    \rho(g)=(1+z)^{\ell(g)}(1+u)^{\gamma(g)}
                           \in\mathbf F_p[[z,u]]^\times .
\]
Here the logarithm is the usual one on $1+p\Z_p$,
without division by $p$. It is injective by the
inverse exponential for odd $p$. The binomial
powers are taken by continuous extension from
integer exponents. In characteristic $p$ they
are well defined since $(1+z)^{p^n}=1+z^{p^n}$.
For $a\in\Z_p$ nonzero, writing $a=p^t b$ with
$b$ a unit shows that the coefficient in degree
$p^t$ of $(1+z)^a-1$ is $\bar b\ne0$.

Let $k$ be any field of characteristic $p$, and use
\[
                        K=k((z))((u)).
\]
This contains the fraction field of $\mathbf F_p[[z,u]]$.
The character $\rho$ is nontrivial at every tame
member of $S$. At fixed tame places geometric
Frobenius has cyclotomic value $q^{-1}$, in
$1+p\Z_p$ since $\mu_p\subseteq E$, and different
from one. At deep places use $\gamma$. At each
place over $p$ the cyclotomic image is infinite
and the $\gamma$-restriction is zero, so the
action is again nontrivial. Fix $w$ exhibiting the inertia
assertion of Proposition~\ref{sxefirst09}. There the inertia
generator serves as $g_*$ of Theorem~\ref{sxdsel09}.

Suppose every $d_v=[E_v:\Q_p]$ over $p$ is
even. At each such $v$ fix $d_v/2$ linear forms
$c_{v,i}$ given by finite linear combinations
of local cocycle evaluations with coefficients
in $k((z))$. For the character $(1+z)^\ell$
assume these forms vanish on coboundaries
and are independent on the local cocycles over
$k((z))$ in the sense of \S\ref{sxd09} with
one variable. Equivalently there are $d_v/2$
such cocycles on which the matrix of values
is invertible. These properties persist for
$\rho$ at $p$ over $K$, by the original cocycles
and the character identity at $p$.
Use their common kernel as the local condition
at $p$. This satisfies \eqref{sxdbal09} by
Lemma~\ref{sxdlocal09}. At the tame places of
$S$ require the restriction to be a coboundary,
also satisfying that bound.

\begin{thm}\label{sxeorder09}
There are disjoint finite sets of new deep
places $P,D$ and a character
$\delta\in V(T;X,M)$ on $T=S\cup P\cup D$
with the following properties.
\begin{enumerate}
\item On $\Gamma_{S\cup P}$ the above local
conditions at $S$, with \eqref{sxdslope09} imposed
at $P$, leave only coboundaries. At each $q\in P$
the character $\rho$ is trivial on the local group.
\item $\delta$ vanishes on every old decomposition
group at $S$. At each $q\in P$,
$\delta(\phi_q)=\delta(\tau_q)=b$ for one
$0\ne b\in\Z_p$. At each $q\in D$ one has
$\gamma(\phi_q)\ne0$.
\item The successive enlargements
$S\subseteq S\cup D\subseteq T$ are visible
for $X,M$. In particular $T$ is reachable
from $M$.
\end{enumerate}
\end{thm}

\begin{proof}
Obtain $P$ by Theorem~\ref{sxdsel09}. Its places
are unramified for the old character and the
selected Frobenius values are one for $\rho$.
The same vanishing of the action remains true
when the later places are added, since the
character is pulled back. Apply
Lemma~\ref{sxeext09} to the full set of deep
places of $S\cup P$, with the fixed tame
members of $X$ in the list $L$. Require the
additional allowed places $D$ to have
$\gamma(\phi_q)\ne0$. Use two prescriptions,
both zero on the old data and equal to one
on Frobenius at $P$. On inertia at $P$ take
respectively one and zero. Pull back to $T$.
The first character supplies $\delta$, with
$b$ the common multiplier. The second descends
to $S\cup D$, since it kills all the inertia
generators at $P$. It belongs to $V(S\cup D;X,M)$
and detects all the additions from $P$ there.
The original $\gamma$ detects the additions from
$D$ at $S$. This proves visibility in the order
stated. For $P$ empty one may simply take
$\delta=0$, $D$ empty and $b=1$.
\end{proof}

The two orders of adjoining primes in this proof
serve different purposes. For the dimension
argument we add the slope primes directly to
$S$. Their Frobenii were chosen to map to
products of commutators. Hence at the point
of selection each has trivial image in the
old abelian group. To transport a distribution
along a chain as in \S\ref{kzl09} we first
adjoin $D$. The character with the second
prescription is unramified at the slope primes
and detects their Frobenii already in this
intermediate quotient.

\subsection{The twisted cocycle calculation}

Introduce a third independent variable $v'$ and
use the character
\[
       \widetilde\rho(g)=\rho(g)(1+v')^{\delta(g)}
\]
on $\Gamma_T$, with values in
$\mathbf F_p[[z,u,v']]^\times$. Use the field
$K'=K((v'))$. On each group over $p$ the same
forms $c_{v,i}$ still vanish on coboundaries.

\begin{prop}\label{sxevanish09}
Let $h\in Z^1_{K'}(\Gamma_T,\widetilde\rho)$
satisfy the equations $c_{v,i}(h)=0$ at the
places over $p$. Suppose it is a coboundary
locally at each tame member of $S$. Then $h$
is a global coboundary.
\end{prop}
\begin{proof}
Subtract a coboundary making $h(g_*)=0$ at
a chosen lift of $g_*$, possible since
$\widetilde\rho(g_*)-1$ has nonzero constant
term in $v'$. Suppose the result is nonzero.
Scale it by a power of $v'$ so the values on
a generating list of $\Gamma_T$ belong to
$K[[v']]$ and at least one has nonzero reduction.
The free group calculation of \S\ref{sxd09}
then places all values in this ring, and
reducing gives a nonzero element $\bar h$ of
$Z^1_K(\Gamma_T,\rho)$. Indeed each word
evaluation is linear with coefficients over
$\mathbf F_p[[z,u,v']]$, reducing to the
corresponding coefficients for $\rho$ by
uniqueness on the free group. This argument
does not need continuity for an arbitrarily
chosen topology on the fraction field.

The local equations at $p$ persist under
reduction. At every tame member of $S$ a
local primitive is integral for the $v'$-adic
valuation by evaluating at an element with
nontrivial $\rho$ and dividing by a unit.
Thus the reduction also satisfies the old
tame conditions. At $q\in D$, commutation in
\eqref{localflat9} gives
\[
               (\rho(\phi_q)-1)\bar h(\tau_q)
                 =(\rho(\tau_q)-1)\bar h(\phi_q)=0 .
\]
The first multiplier is nonzero, so $\bar h$
descends to $\Gamma_{S\cup P}$ by the normal
generation and denominator argument in the proof of
Theorem~\ref{sxdsel09}. At $q\in P$
the two values of $\widetilde\rho$ are both
$(1+v')^b\ne1$. Applying the cocycle identity
to the commuting generators before reduction
and cancelling $(1+v')^b-1$ gives
$h(\tau_q)=h(\phi_q)$. Hence the reduction
satisfies \eqref{sxdslope09} at each such $q$.
Theorem~\ref{sxeorder09} now makes $\bar h$
a coboundary. Its value at $g_*$ is zero and
$\rho(g_*)\ne1$, so it is zero, contradicting
the normalization.
\end{proof}

\section{A square determinant for relative cocycles}\label{sxf09}

We now construct a determinant with the nonvanishing
suggested by Proposition~\ref{sxevanish09}. To show
that the equations fit in a square matrix we will
bound a relation module. The estimate uses a
localization of degree-two cohomology at the tame
places. We need only an upper bound, so a comparison
by finite central extensions suffices.

\subsection{Global and local relations}

Use any modulus $T$ as in \S\ref{sxd09} with at
least one tame place. Put $G=\Gamma_T$, $d=[E:\Q]/2$,
and write $\mathcal V_t$ for the set of tame places
of $T$, of size $t$. For $w\in\mathcal V_t$ let
$D_w$ be the maximal pro-$p$ local group at a fixed
place and the group $\Z_p^2$ of \eqref{localflat9}
at a deep place. We keep the specified homomorphism
$\iota_w:D_w\to G$ without assuming injectivity.
Use continuous cohomology with trivial coefficients
$\mathbf F_p$ and put $g_1=\dim H^1(G,\mathbf F_p)$.

\begin{lem}\label{sxfbound09}
We have
\[
 \dim_{\mathbf F_p}\ker\left(
 H^2(G,\mathbf F_p)\longrightarrow
           \bigoplus_{w\in\mathcal V_t}H^2(D_w,\mathbf F_p)
                         \right)\le g_1-1-d-t .
\]
\end{lem}
\begin{proof}
At an ordinary number field index $i$ take the
actual places of $T$ there and those at infinity,
with global group $G_i$ as in \S\ref{moving9}.
Eventually the dimension of $H^1(G_i,\mathbf F_p)$
is $g_1$ by Lemma~\ref{fintest9}. Indeed the
finite list of additive characters is eventually
realized without repetitions, and an extra one
on a member of the filter would give another
character of $G$.

The global Euler formula used in \S\ref{gwsect9}
gives $\dim H^2(G_i,\mathbf F_p)=g_1-1-d$.
Moreover localization onto degree two at the $t$
tame places is surjective. Indeed local cohomology
at each finite place in degree two has dimension one by
local duality, since $\mu_p\subset E$. By
\cite[Chapter I, Theorem~4.10, pp.~56--57]{MilADT9}
the image at all finite places of the modulus is
the kernel of the map dual to restriction of
$H^0(E,\mu_p)$. This restriction is an isomorphism
onto any single local component, so the component
at a place over $p$ can absorb any prescribed sum
from the tame places. The hypotheses are the same
as for \eqref{gwfin9}, since $p$ is invertible
outside the modulus, the module is finite of
order $p$ and all archimedean modified groups
vanish. Thus the corresponding kernel at this
index has dimension $g_1-1-d-t$.

Take finitely many independent classes in the
kernel of the lemma and normalized continuous
two-cocycles representing them. They factor through
one finite $p$-quotient $P$ of $G$, since each
cochain is locally constant on a compact product.
At a number field index use the pullbacks by
the maps to $P$ of Lemma~\ref{fintest9}. The
classes are eventually independent there. In
fact if a nonzero combination vanished on a
member, the corresponding central extension of
$P$ by $\mathbf F_p$ would admit a lift of the
map from $G_i$ on that member. Such lifts are
continuous maps to a finite $p$-group, so they
would give a lift of the original map from $G$
by the same lemma. This would contradict
independence. Here lifting is equivalent to
the coboundary identity by the explicit central
extension law in \S\ref{pt9}. Only finitely
many combinations have to be checked.

Similarly at every tame member the assumed
vanishing gives a lift of the map from $D_w$.
At a fixed place use the eventual equality of
the restrictions to the finite quotient on a
finite set of local generators, hence on the
whole maximal pro-$p$ group, and
compose the lift with the pro-$p$ quotient map.
At a deep place use the two commuting lifts of
the generators and the finite group calculation
after \eqref{localflat9}, taking the exponent
bound for the whole central extension. This
gives the lift at
the number field indices eventually. Hence all
the chosen global classes are in the corresponding
kernel there. The finite-index calculation bounds
the length of every independent list and proves
the lemma.
\end{proof}

We use the following elementary description of
relations in a free pro-$p$ presentation.
Let $\mathcal F\to G$ be the surjection from
a free pro-$p$ group on $g$ chosen generators
and write $\mathcal N$ for its kernel. The space
of continuous additive maps
$\lambda:\mathcal N\to\mathbf F_p$ invariant
under $\mathcal F$-conjugation maps linearly to
$H^2(G,\mathbf F_p)$. The kernel consists of
the restrictions of homomorphisms
$\mathcal F\to\mathbf F_p$ and has dimension
$g-g_1$.

For the proof, note that a continuous section as spaces
may be chosen, with value one at the identity.
Indeed take a descending countable basis of open
normal subgroups of $\mathcal F$ with trivial
intersection, available by finite generation.
For the cosets of their images in $G$ choose
representatives upstairs successively, lifting
each previous choice modulo the preceding
subgroup. This is possible by the definition of
the images. The limit gives the section $s$.
For $\lambda$ use the two-cocycle
\[
         (x,y)\longmapsto
               \lambda(s(x)s(y)s(xy)^{-1}).
\]

Associativity gives the cocycle identity by
invariance under conjugation. Changing the section
adds a coboundary. A homomorphism extending
$\lambda$ gives a primitive by evaluating it on
$s$. Conversely if the cocycle is the coboundary
of $b$, the formula
$n s(x)\mapsto\lambda(n)+b(x)$ gives the required
continuous homomorphism. Finally the kernel of
restriction on $\operatorname{Hom}(\mathcal F,\mathbf F_p)$
is $\operatorname{Hom}(G,\mathbf F_p)$, giving the
dimension. The same calculation on the pullback to
any local group applies with the section composed
with its map to $G$.

\subsection{A presentation with prescribed local primitives}

Let $A$ be a commutative complete Noetherian
local ring with
residue field $\mathbf F_p$, and let $r:G\to
1+\mathfrak m_A$ be a continuous character. Fix
$w_0\in\mathcal V_t$. Use $g$ variables for the
values of a cocycle on the generators, and one
additional coordinate $x_w$ for each $w\ne w_0$
in $\mathcal V_t$. Put $x_{w_0}=0$. The equations
we seek are descent of the cocycle to $G$ and
\begin{equation}\label{sxfpr09}
          h(\iota_w(s))=(r(\iota_w(s))-1)x_w
                        \quad (s\in D_w).
\end{equation}
The zero coordinate at $w_0$ fixes a normalization.
Let $V=A^{g+t-1}$, and write $D(f)\in V^\vee$
for the row giving the cocycle value on
$f\in\mathcal F$ as a function of the first $g$
variables. This is constructed by the finite
semidirect products as in \S\ref{sxd09}.

Let $\mathcal R\subseteq V^\vee$ be the submodule
generated by the rows
\begin{equation}\label{sxfrows09}
        L_w(s,f)=D(f)-(r(\iota_w(s))-1)e_w,
         \qquad \bar f=\iota_w(s),
\end{equation}
where $\bar f$ denotes the image in $G$ and
$e_w$ the row giving $x_w$, with $e_{w_0}=0$.
These include the relations $D(n)$ for every
$n\in\mathcal N$ by taking $s=1$. A vector
killed by these rows therefore gives exactly
a descended cocycle satisfying \eqref{sxfpr09}.
The description by rows continues to hold under
specialization, in the linear sense of
\S\ref{sxd09} for formal characters. In particular
the same rows can be used after a continuous local
map of coefficient rings with finite residue fields
and subsequent extension from a domain to its
fraction field and beyond. Indeed the free group
cocycle rows commute with that coefficient change
by uniqueness of the continuous free group
calculation before field extension. Over a
field the specialized rows define the kernel
directly. There is no assertion that the old
kernel commutes with arbitrary base change.

\begin{prop}\label{sxfrel09}
The module $\mathcal R$ is generated by at most
$g+t-1-d$ rows.
\end{prop}
\begin{proof}
It suffices by Nakayama to bound the dimension of
$\operatorname{Hom}_A(\mathcal R,\mathbf F_p)$.
This module of functionals is finite dimensional,
and each functional is continuous in the induced
topology by the graded argument of
Theorem~\ref{kzmspan09}. Given one such functional
$\psi$, set
\[
                \lambda_\psi(n)=\psi(D(n))
                                   \quad(n\in\mathcal N).
\]
This is an additive homomorphism by the cocycle law
and $r|_{\mathcal N}=1$. It is invariant under
$\mathcal F$-conjugation because conjugating $n$
by $f$ multiplies its row by $r(\bar f)$, which
acts by one on the residue field.

For each $w$ the rule
\[
      D_w\times_G\mathcal F\longrightarrow\mathbf F_p,
                        \qquad (s,f)\mapsto\psi(L_w(s,f))
\]
is a continuous additive homomorphism extending
$\lambda_\psi$ on $\mathcal N$. Indeed the rows
satisfy the crossed homomorphism law by
\eqref{sxfrows09} and the same law for $r-1$.
Thus the degree-two class of $\lambda_\psi$
restricts to zero at every tame place by the
section calculation. The space of possible
$\lambda_\psi$ has dimension at most
\[
                  (g-g_1)+(g_1-1-d-t)=g-1-d-t
\]
by Lemma~\ref{sxfbound09}.

For $\lambda_\psi=0$ each of the last displayed
homomorphisms factors through $D_w$. They
determine $\psi$ because their values give
it on all generators of $\mathcal R$. Each
$D_w$ has at most two independent additive
$\mathbf F_p$-characters, by its definition in
the deep case and by local reciprocity in the
fixed case. In the latter case one coordinate
comes from valuations and at most one from
the cyclic group of residue units. This gives
the additional bound $2t$ and hence the
claimed total. Choose generators from the
rows by lifting a basis of the reduction.
\end{proof}

\subsection{Relation to functions on pairs of places}

The normalization \eqref{sxfpr09}
can be described independently of the generators.
Use the $G$-set
\[
         \mathcal P=\coprod_{w\in\mathcal V_t}
                                 G/\iota_w(D_w),
\]
with marked cosets $P_w$ of the identity and
$P_0=P_{w_0}$. A relative cocycle with primitives
as above determines a function on pairs satisfying
\begin{equation}\label{sxfsym09}
\begin{split}
          b(P,Q)+b(Q,R)&=b(P,R),\\
          b(gP,gQ)&=r(g)b(P,Q).
\end{split}
\end{equation}

Indeed set
\[
     a(gP_w)=h(g)-r(g)x_w,\qquad b(P,Q)=a(Q)-a(P).
\]
Equation \eqref{sxfpr09} gives independence of
the representative, and $a(gP)=h(g)+r(g)a(P)$
gives the second law. Conversely, taking
$a(P)=b(P_0,P)$, $h(g)=a(gP_0)$ and
$x_w=-a(P_w)$ recovers all the data, since
\eqref{sxfsym09} gives precisely this rule for
$a(gP)$. The constructions are continuous with
integral coefficients, by the quotient topology.
On field extensions of the kind above the same
formulas apply with $h$ in the specified space
of cocycles. In particular evaluation of a local
linear form on $g\mapsto b(P_0,gP_0)$ is exactly
evaluation on $h$.

\subsection{The determinant distribution}

At the modulus $T$ take $C=C_T$ and use
\[
      A=\Z_p[[z]][[C]],\qquad
      r(g)=(1+z)^{\ell(g)}[\bar g],\qquad
      \ell(g)=\log_p\epsilon(g),
\]
where $\bar g$ now denotes the image in $C$.
The double brackets on the group denote the
inverse limit of finite group algebras. This
is a complete Noetherian local ring of residue
field $\mathbf F_p$. In fact for a free factor
the calculation of Lemma~\ref{kzofree09}
applies with coefficient ring $\Z_p[[z]]$
reduced modulo $(p,z)^e$. The same two
cofinality arguments give a power series
ring on finitely many variables. The finite
torsion factor gives a finite free extension
by its group algebra, local since its residue
augmentation ideal is nilpotent. Thus $r$
is of the kind used in Proposition~\ref{sxfrel09}.
The binomial powers here are the continuous
ones for the maximal ideal topology, as in
Lemma~\ref{unichar9}.

Let $\mathcal W$ be a commutative complete Noetherian
local $\Z_p$-algebra with residue field $k$ of
characteristic $p$. Assume $d_v$ even at every
$v\mid p$. Take $d_v/2$ formal linear combinations
of local cocycle evaluations at each $v\mid p$,
each using finitely many local group elements
with coefficients in $\mathcal A_{\mathcal W}(C)$.
Suppose their images on reduction and pushforward
by any continuous $\eta:C\to\Z_p$ trivial on the
local groups over $p$ are the fixed forms $c_{v,i}$
of \S\ref{sxe09}, with coefficients in $k((z))$
at the identity of $\Z_p$. This condition holds,
for example, for coefficients pushed from the
local groups over $p$ when their residual
augmentations give the $c_{v,i}$. Use the same
forms $c_{v,i}$ in choosing the modulus $T$ in
Theorem~\ref{sxeorder09}.

Choose generators
of $\mathcal R$ as in Proposition~\ref{sxfrel09},
padding the list by zeros to length $g+t-1-d$
if necessary. Map these rows by
\[
              A\longrightarrow\mathcal A_{\mathcal W}(C),
\]
using the coefficient map to $L_{\mathcal W}$ at
every finite quotient of the group. Append the $d$
rows for the linear forms, using $D(f)$ for any
lift of each local element to $\mathcal F$. There
are exactly $d$ since $\sum_{v\mid p} d_v=2d$.
Write
\begin{equation}\label{sxfdet09}
             \Xi_T=\det\begin{pmatrix}
                   \text{relation rows}\\
                   \text{local evaluation rows at }p
                      \end{pmatrix}
                           \in \mathcal A_{\mathcal W}(C).
\end{equation}
Changing lifts adds linear combinations of the
relation rows to the last rows, leaving the
determinant unchanged.

\begin{thm}\label{sxfnon09}
Assume the field, prescribed local forms and
modulus $T$ are as in \S\ref{sxe09}. Then
$\Xi_T$ is primitive. More precisely, for all
sufficiently large integers $m$ its pushforward
by
\[
                        \eta_m=\gamma+p^m\delta
\]
has nonzero reduction in $\mathcal A_k(\Z_p)$.
No zero rows were needed in the construction.
For a fixed group presentation and $w_0$ the
choice of generating rows changes the determinant
only by a unit.
\end{thm}
\begin{proof}
Push first by $(\gamma,\delta):C\to\Z_p^2$
and reduce coefficients. Use the power series
description of Lemma~\ref{kzmprim09}. This
takes group elements to
$(1+u)^{\gamma(g)}(1+v')^{\delta(g)}$ in
$k((z))[[u,v']]$. Further pushforward by
$(x,y)\mapsto x+p^m y$ is substitution
$v'=u^{p^m}$, by Frobenius. This is an identity
on the full series algebra, as is seen on
the finite quotients of $\Z_p$ by truncation.

A nonzero series in $k((z))[[u,v']]$ stays
nonzero under this substitution for all
sufficiently large $m$. Indeed take its first
nonzero coefficient $a_j(u)$ in $v'$ and
require $p^m>\operatorname{ord}_u a_j$. The
leading term from that coefficient cannot be
cancelled by any higher power of $v'$.
Consequently the joint pushforward of the
reduced coefficients of the local forms acts
by the indicated fixed forms on the local cocycle
spaces. Indeed $\gamma,\delta$ vanish at the
groups above $p$. On these groups all the
characters used in the substitutions have the
same cyclotomic factor and trivial remaining
factors. Thus the local cocycle spaces over
the larger fields are obtained by scalar
extension from $k((z))$, by the fixed defining
rows of \S\ref{sxd09}. Apply the substitution
criterion to the difference evaluated on each vector
of a basis over $k((z))$. This only requires
agreement on cocycles, even for redundant lists
of evaluations.

On the $A$-rows this joint operation is induced
by the local continuous map to $\mathbf F_p[[z,u,v']]$
taking the universal character to
$\widetilde\rho$, followed by inclusion into
$K'=k((z))((u))((v'))$. To check the assertion
before field inclusion, reduce the group variables
modulo $u^{p^a},(v')^{p^a}$ and reduce $z$ at
arbitrary finite precision on the coefficients
coming from $A$. This gives exactly the maps of
the corresponding finite groups with truncated
coefficients. The resulting identities pass to
the limit. In particular we never set $z=0$
in the field $k((z))$.

If the determinant in this field vanished there
would be a nonzero column killed by all its rows.
By \eqref{sxfrows09} it gives a cocycle for
$\widetilde\rho$ in the sense of \S\ref{sxd09},
with primitives at every tame member of $T$,
killed by the specified local forms. By
Proposition~\ref{sxevanish09} this cocycle is
a coboundary. The action is nontrivial on each
tame local group. For $S$ this follows already
on reduction modulo $v'$, for $D$ it follows
from the nonzero $\gamma$ on Frobenius, and
for $P$ it follows from the nonzero value $b$
of $\delta$ in Theorem~\ref{sxeorder09}. Thus the
primitive is unique at each tame place. At $w_0$
it is zero by normalization, forcing the global
coboundary and then every primitive to be zero.
This contradicts the nonzero column.

We have proved that the joint pushforward of
the reduced determinant is nonzero. Apply the
substitution criterion to it. This gives the claimed
nonzero reductions on the lines, so $\Xi_T$ is
primitive by the pushforward criterion of \S\ref{kzm09}.
In particular the relation rows have full stated
rank after the displayed specialization. They must
have used all $g+t-1-d$ generators, since a shorter
list could not span that many independent rows in
a field image. Two such generating lists give
bases modulo the maximal ideal of $A$, and their
change of generators has determinant a unit of
$A$. This proves the last assertion.
\end{proof}

Thus a rank-one distribution given, up to a unit,
by the relative determinant \eqref{sxfdet09} has
the needed residual nonvanishing on a reachable
modulus. The proof requires the stated local
independence and the prescribed reductions of
the coefficient forms. It does not identify an
automorphic distribution with this determinant.

\section{Integral local cocycles and balanced equations}\label{sxg09}

Here we verify that the local forms in the
determinant calculation can be chosen without
assuming a conjecture on special values. We also
give an integral criterion for a specified list of
forms. The latter distinction matters when the
list is required to interpolate a particular
family of local conditions.

\subsection{The one relation at a place over \texorpdfstring{$p$}{p}}

Take $v\mid p$, $d_v=[E_v:\Q_p]$ and let
$H$ be the maximal pro-$p$ quotient of $G_{E_v}$.
As above assume that $\mu_p\subset E$ and that
$p$ is odd. Use a complete Noetherian local ring
$A_0$ of residue field $\mathbf F_p$ and a
continuous character $s:H\to1+\mathfrak m_{A_0}$.
Suppose we have a continuous local map
\[
            \beta:A_0\longrightarrow\mathbf F_p[[z]]
\]
for which $\beta s$ is nontrivial. This applies
to $A_0=\Z_p[[z]][[C]]$ for any finitely generated
abelian pro-$p$ group $C$ and
\[
                 s(g)=(1+z)^{\ell(g)}[\pi(g)]
\]
with $\pi:H\to C$ continuous. Use reduction and
augmentation in $C$. The cyclotomic image of the
local group is infinite as in \S\ref{sxe09}.

\begin{prop}\label{sxgloc09}
Choose a minimal set of topological generators
$g_1,\ldots,g_b$ of $H$. Then $b=d_v+2$. For
the cocycle values on these generators there
is one defining row $L\in A_0^b$ with at least
one component having nonzero image by $\beta$.
Consequently for any $A_0$-algebra $B$ where
such a component is a unit, the kernel of $L$
over $B$ is free of rank $d_v+1$ and is spanned
by the images of continuous $A_0$-valued cocycles.
Under the additional assumption that some
$s(g)-1$ becomes a unit, its subspace of
coboundaries is a free direct summand of rank
one, and the quotient is free of rank $d_v$
if $B$ is local.
\end{prop}

\begin{proof}
For the absolute Galois group, local duality gives
one dimension in degree two with constant
$\mathbf F_p$ coefficients, dual to the $p$th
roots of unity. The Euler characteristic then
gives $d_v+2$ in degree one
\cite[Chapter I, Theorems~2.1 and~2.8]{MilADT9}.
These are again finite coefficients over the
characteristic zero local field $E_v$. All
degree-one characters factor through $H$.
For the generator count, take the quotient by
the closed subgroup generated by commutators
and $p$th powers. This is elementary abelian of
dimension $d_v+2$, as its continuous linear
forms separate points by finite quotients.
Lifts of a basis generate, since a closed proper
subgroup would have proper image in a finite
$p$-group, hence be killed by some nonzero
additive character. Indeed in a finite $p$-group
each maximal proper subgroup is normal of index
$p$, as follows by induction modulo a central
subgroup of order $p$ if contained in the
subgroup, and directly by taking their product
otherwise. Minimality now gives the assertion
about $b$.

The inflation map
\[
       H^2(H,\mathbf F_p)\longrightarrow
       H^2(G_{E_v},\mathbf F_p)
\]
is injective. For any central extension class
represented over a finite quotient of $H$,
a splitting after pullback to $G_{E_v}$ gives
a lift to a finite $p$-group and so factors
through $H$. This proves injectivity by the
cocycle description used in
Lemma~\ref{sxfbound09}.
Use the free presentation on these $b$ generators
and the submodule of rows $D(n)$ for elements
$n$ of its kernel. As in
Proposition~\ref{sxfrel09}, a residue field
functional on this submodule gives an invariant
additive character on the group of relations.
It is determined by this character since these
rows generate. The character maps injectively
to degree two by the section calculation, since
$b=\dim H^1(H,\mathbf F_p)$. Thus Nakayama
bounds the number of generating rows by one.

After applying $\beta$ and passing to
$\mathbf F_p((z))$, the kernel is the local
cocycle space for $\beta s$ by the specialization
of free evaluation rows in \S\ref{sxf09} and
the field calculation in \S\ref{sxd09}.
The proof of Lemma~\ref{sxdlocal09} at a fixed
place uses only the local character and applies
to any such nontrivial $\beta s$. It bounds its dimension
by $1+d_v<b$, so the row $L$ is required
and $\beta(L_j)\ne0$ for at least one $j$.
If $L_j$ becomes a unit, the columns
\[
               L_j e_i-L_i e_j,\qquad i\ne j
\]
give a basis of the kernel over $B$, with
$e_i$ the standard columns. They are already
cocycles over $A_0$. The coboundary of one
evaluated at an element as in the statement
gives a unit. Hence it spans a free direct
summand, split by that evaluation divided by
the unit. Over a local $B$ at least one
coordinate in the displayed basis is a unit,
so we can replace that basis vector by the
coboundary. This proves the result.
\end{proof}

\subsection{A residue criterion for units after augmentation}

Take $\mathcal W$ and $k$ as in \S\ref{sxf09}
and let $B=\mathcal A_{\mathcal W}(C)$.
Use $A_0=\Z_p[[z]][[C]]$ and its coefficient
map to $B$ at every finite group quotient and
coefficient precision, as in \S\ref{sxf09}.
This map sends $z$ to a unit. We first evaluate
the continuous cocycles over $A_0$ and then
apply this map. The ring $B$ is local with residue field $k((z))$
by reduction and augmentation. Indeed in
$(\mathcal W/\mathfrak m^e)((z))[C/U]$ the
kernel of the resulting map to $k((z))$ is
nilpotent.
Modulo the ideal from $\mathfrak m$, which
has $e$th power zero, the augmentation ideal
is generated by finitely many $[g]-1$, each
nilpotent by Frobenius. Thus an element of
nonzero residue has an inverse at every precision,
and the inverses are compatible. Surjectivity
to $k((z))$ follows by lifting the Laurent
coefficients. This also shows that any map
induced by a continuous homomorphism on $C$
preserves the criterion given by this residue field.

For the above character
$s(g)=(1+z)^{\ell(g)}[\pi(g)]$, both unit
hypotheses in Proposition~\ref{sxgloc09} hold
over $B$. Indeed the residue map on $A_0$ in the residue criterion
is $\beta$ followed by the inclusion into
$k((z))$. A local linear form is a finite
$B$-linear combination of evaluations on $H$,
acting on the kernel of $L$ over $B$ by the
free group calculations. This action is well
defined since every relation row belongs to
the span of $L$.

\begin{cor}\label{sxgtest09}
Let $c_1,\ldots,c_a$ be such local forms, each
killing coboundaries over $B$. Their reductions
are independent on $Z^1_{k((z))}(H,\beta s)$
if and only if one can find continuous
$A_0$-valued cocycles $y_1,\ldots,y_a$ such that
\[
                    \det(c_i(y_j))_{i,j=1}^a\in B^\times.
\]
Both properties persist on applying a continuous
homomorphism $C\to C'$ to the data, for any
finitely generated abelian pro-$p$ group $C'$.
If $\mathcal W$ is replaced by another such
coefficient ring via a local $\Z_p$-algebra map,
both persist as well.
\end{cor}
\begin{proof}
The explicit columns from
Proposition~\ref{sxgloc09} give a basis
after reduction to $k((z))$. Hence at least
one maximal minor of size $a$ on these
columns has nonzero residue if the forms are
independent. Conversely a unit determinant
on any list gives a nonzero minor after
reduction. The coefficient changes in the
statement take the cocycles to continuous
cocycles and the minors to their images since
the defining evaluation rows commute with
the changes. On the residue fields the only
possible change is the field embedding on
coefficients. The asserted independence and
unit conditions follow.
\end{proof}

In particular at each $v\mid p$ we may start
with forms over the distribution algebra
for the local abelian pro-$p$ group $H^{\rm ab}$,
with $\pi$ the quotient map. Define the forms
over $\mathcal A_{\mathcal W}(C_T)$ by pushing
coefficients along $H^{\rm ab}\to C_T$. Every
$\eta$ in the hypothesis of \S\ref{sxf09}
kills this image. Thus the pushforward and
reduction of each coefficient in the chosen
expressions is its original residual augmentation
at the identity. If the original forms kill
coboundaries and satisfy the residue criterion, their
reductions satisfy all the local form hypotheses
of Theorem~\ref{sxfnon09}. One can also start
with a single group receiving all $H^{\rm ab}$,
provided the coefficient pushforwards and the
vanishing on its image hold as stated.

At the absolute local group one can lift the
elements used for evaluation and inflate the
integral cocycles. There is also no invariant
vector in the residual action or its Tate dual.
Indeed the mod $p$ cyclotomic character is
trivial since $\mu_p\subset E$, while the
residual scalar $(1+z)^{\ell(a)}$ is different
from one for some $a$. These assertions hold
for either choice of the half-dimensional
condition.

\subsection{One choice of the equations}
\sectionopening{In this subsection, we choose relations that work simultaneously for the indicated collections (Theorem~\ref{sxgexist09}).}

\begin{thm}\label{sxgexist09}
Under the field and level hypotheses of
\S\ref{sxe09}, with every $d_v$ even for
$v\mid p$, there are lists of $d_v/2$ local
forms at those places and a visibly reachable
modulus $T$ for which \eqref{sxfdet09} is
primitive. One may take the forms to be
individual evaluations at commutators,
simultaneously for all $\mathcal W$.
\end{thm}
\begin{proof}
At $v$ choose $a\in H$ such that $\ell(a)\ne0$.
For a cocycle $y$ evaluate at
$[a,g]=aga^{-1}g^{-1}$ for each $g$ in the
chosen generating list of $H$. The result is
\[
             (s(a)-1)y(g)-(s(g)-1)y(a),
\]
by the cocycle identity and commutativity of
the scalar action. Each evaluation kills every
coboundary since $s([a,g])=1$. On the residual
space over $\mathbf F_p((z))$ the common kernel
is exactly the coboundaries. Indeed $\beta s(a)-1$
is nonzero, and the evaluations then determine
$y$ on the generators as the coboundary of
$y(a)/(\beta s(a)-1)$. By
Proposition~\ref{sxgloc09} these forms have
rank $d_v$ there. Choose any $d_v/2$ from an
independent subset. These choices work under
every extension to $k((z))$ and can be used
at every modulus. Apply Theorems~\ref{sxeorder09}
and~\ref{sxfnon09}, first over the prime residue
field, using the resulting modulus for all the
coefficient extensions. The powers and evaluations
defining the determinant then come from the
same $\Z_p$ construction. Its nonzero reduction
remains nonzero under the residue field embedding.
\end{proof}

The freedom to choose half of the commutator
evaluations proves existence for the rank-one
Selmer determinant. It does not show that these
are the equations occurring in a given
interpolation formula. For such a formula one
must separately identify the required subspace
of the local dual, including the choice between
the two complementary conditions when that
choice is prescribed.

\section{Changes of generators, coefficients and modulus}\label{sxh09}

We prove the determinant comparison with the unit
taken over the original integral ring. In
particular the unit can be chosen before imposing
any conditions at the places above $p$. This
will be needed when coefficients in negative
powers of $z$ are present. We give the argument
also in higher rank for representations reducing
to the identity.

\subsection{An alternating form on a presented module}

Let $A$ be commutative local. Present a module $M$
by the $n$ rows of a matrix $D$ over $A$ with
$n+h$ columns, $h\ge0$:
\[
  M\simeq A^{n+h}/\operatorname{span}_A(\text{rows of }D).
\]
Over any commutative
$A$-algebra $B$, for $m_1,\ldots,m_h\in M\otimes_A B$
let
\begin{equation}\label{sxhalt09}
    \omega_D(m_1,\ldots,m_h)=
    \det\begin{pmatrix}D\\ \widetilde m_1\\
                         \vdots\\ \widetilde m_h\end{pmatrix}
                      \in B
\end{equation}
with arbitrary lifts. It is well defined by
right exactness of tensor product, since adding
a combination of the original rows to a lift
does not affect the determinant.

\begin{lem}\label{sxhbasis09}
Two presentations of the same $M$ with the same
$h$ give alternating forms differing by a single
unit of $A$ for all $B$ and all arguments. No
independence of the relation rows is necessary.
\end{lem}
\begin{proof}
Invertible row and column operations on the
presentation, with the corresponding change
of coordinates for lifts, have this property
by the determinant product rule. Whenever
there is a unit entry, make it one and clear
the rest of its row and column. Deleting the
row and column leaves a presentation with
the same $h$ and changes the form at most
by sign by expansion on that row.
After repetition, both generator lists map
to bases of $M/\mathfrak m_A M$ since all
relation entries lie in $\mathfrak m_A$. Hence
the numbers of generators and then of relations
agree. Express the second generator list in the
first. The matrix is invertible over $A$ by
reduction and the adjugate identity. We can
therefore assume that the two quotient maps are
identical. Their kernels are generated by the
two lists of rows. In either list put first a
subset giving a basis of the kernel modulo its
own maximal ideal multiple. It generates by
Nakayama, so all remaining rows can be made
zero. The two initial lists are related by
an invertible matrix by the same reduction
argument. This completes the proof, including
the case when the form is identically zero.
\end{proof}

\subsection{The relative module in higher rank}

Let $G=\Gamma_T$ with $t\ge1$ as in \S\ref{sxf09}.
Use a complete Noetherian local ring $A$ with
residue field $k$ of characteristic $p$, possibly
infinite, and a continuous representation
\[
         r:G\longrightarrow\GL_m(A),\qquad
                  r\bmod\mathfrak m_A=1_m .
\]
Equip finite $A$-modules with their maximal
ideal topology. For a finite $A$-module $Y$
use continuous cocycles $h:G\to Y^m$ with
$h(gg')=h(g)+r(g)h(g')$. A coboundary is
$h(g)=(r(g)-1_m)x$ for $x\in Y^m$.
Write $\mathcal H_T(Y)$ for the module of
such cocycles with prescribed local primitives
as in \eqref{sxfpr09}, now vectors $x_w\in Y^m$,
with $x_{w_0}=0$. Here the primitives are part
of the data. As before the formulas
\[
             a(gP_w)=h(g)-r(g)x_w,\qquad
             b(P,Q)=a(Q)-a(P)
\]
identify this with the continuous $Y^m$-valued
functions on pairs in \eqref{sxfsym09}, without
a choice of basepoint in that description.

\begin{prop}\label{sxhpres09}
For any finite topological generating list of $G$ of
length $g$ there is a presentation of a finite
$A$-module $M_T(r)$ with
\[
         m(g+t-1)\ \text{generators and}\quad
         m(g+t-1-d)\ \text{relations},
                \qquad d=[E:\Q]/2,
\]
such that $\mathcal H_T(Y)=
\operatorname{Hom}_A(M_T(r),Y)$ naturally in $Y$.
The presentation commutes with scalar change in
the sense that for a continuous local map of such
rings $A\to A'$ it presents the module of the
new representation after applying this map to
the entries.
\end{prop}

\begin{proof}
Use the free presentation of \S\ref{sxf09}.
For $f$ in the free group write $D(f)$ for the
$m$ rows of the vector cocycle value, with
$mg$ coordinates on the free generators.
To see that the free calculation remains valid,
reduce modulo $\mathfrak m_A^e$. The image of
$r$ there is finite by compactness, and is a
$p$-group since $G$ is pro-$p$. For prescribed
generator values in $(Y/\mathfrak m_A^e Y)^m$
the additive group generated by their orbits
under this finite group is finite of $p$-power
order, since $p^e$ kills each value. The finite
semidirect product therefore gives the required
continuous cocycle at this precision. It is
unique by density of the words. Compatibility
in $e$ and completeness of finite modules as
in \S\ref{kzm09} give existence over $Y$. By
using standard basis vectors over $A$ first,
the calculation is given by the same matrices
on every $Y$, by linearity and uniqueness.
This also proves their compatibility with the
coefficient map in the statement.
Append $m(t-1)$ primitive coordinates. The
relations are the components of
\[
        L_w(s,f)=D(f)-(r(\iota_w(s))-1_m)E_w
           \qquad (\bar f=\iota_w(s)),
\]
where $E_w$ extracts the primitive, with
$E_{w_0}=0$. These rows give the required
description since they include all components
of $D(n)$ for $n\in\mathcal N$. Quotient by
their span. The span is finitely generated by
Noetherianity, and any list generating it still
generates the span of the new relations after
changing scalars. This gives the assertions
about the functor and scalar change.

For the number of rows apply a $k$-valued
functional on the relation module to each
component. The resulting maps into $k^m$ on
$\mathcal N$ and $D_w\times_G\mathcal F$ are
additive and continuous as in
Proposition~\ref{sxfrel09}. Indeed reduction
of the action is the identity, and the
subspace topology on the relation module is
its maximal ideal topology. Each of their
images is finite since $k$ is discrete. The
joint possibilities for one component have
$k$-dimension at most $g-1-d+t$. To see
this without a finiteness condition on $k$,
first consider the space of all tuples of
continuous additive characters on
$\mathcal N$ and the pullback groups with
common restriction to $\mathcal N$, invariant
on $\mathcal N$ under $\mathcal F$. With
$\mathbf F_p$ coefficients the proof of
Proposition~\ref{sxfrel09} bounds the entire
space of such tuples by $g-1-d+t$. Only the
existence of the extensions was used to bound
the restrictions. The kernel of restriction
was bounded by the sum of the dimensions for
$D_w$.
With $k$ coefficients, expand the finitely
many values of any tuple in an $\mathbf F_p$-basis
of their span. Every coordinate tuple satisfies
the same conditions and is continuous. Thus the
original tuples are spanned over $k$ by those
over $\mathbf F_p$, proving the bound.
The $m$ components together determine the
functional on all generators. Nakayama now
gives the stated number of rows, padding the
list with zeros when necessary.
\end{proof}

For later use, the construction and bound also
apply at a single ordinary number field index
with the maximal pro-$p$ quotient of the global
group, all the places of that modulus taken as
actual places. Indeed the only global ingredient
is Lemma~\ref{sxfbound09}. For the maximal
pro-$p$ quotient the degree-two kernel injects
into the corresponding kernel on the full
group by the lifting argument of
Proposition~\ref{sxgloc09}. Degree one is
unchanged. Thus the computation at the beginning
of the proof of Lemma~\ref{sxfbound09} suffices.

The module $M_T(r)$ is intrinsic up to the
identification by pairs. Explicitly, the
identity map of this finite module gives the
universal pair function with components in it.
Any other presentation representing the same
functor provides a unique linear map taking
its universal function to this one and conversely.
By uniqueness the two maps are inverse. This
description also identifies the universal
functions under scalar extension by the free
word calculation.
\subsection{Uniformity in the local linear forms}

For a commutative $A$-algebra $B$, impose $md$
local forms in all, using $m d_v/2$ at each
$v\mid p$. A form acts by a finite sum of
$B$-linear combinations of components of
cocycle evaluations, and is required to kill
all local coboundaries over $B$. Denote
the list by $c$. Apply each form to the
universal cocycle after taking images of its
components in $M_T(r)\otimes_A B$. This gives
$md$ elements there. Put
\[
                \Xi_T(r,c)=
                \omega_D\big((c_i(h_{\rm univ}))_i\big)
                      \quad\text{in }B .
\]
This uses \eqref{sxhalt09} with $h=md$ in
that formula. No topology on $B$ is required.
For $m=1$ with the earlier data this is exactly
\eqref{sxfdet09}. The forms can be evaluated
by expanding the determinant multilinearly
one row at a time. Thus an equivalent construction
takes the determinant for every list of single
evaluations of chosen components of
$b(P_0,gP_0)$, then combines these determinants
with the products of the indicated coefficients.

\begin{cor}\label{sxhun09}
Changing the generating list, relation rows
of the stipulated length, or choice of marked
basepoint multiplies $\Xi_T(r,c)$ by the image
of a unit of $A$, independent of $B,c$. For a
continuous local change $A\to A'$ as in
Proposition~\ref{sxhpres09}, the same comparison
holds over $A'$ between the extended determinant
and the determinant constructed anew. In this
comparison the unit belongs to $(A')^\times$.
\end{cor}
\begin{proof}
Changing the basepoint from $P_0$ to $P_1$
replaces the cocycle $b(P_0,gP_0)$ by
\[
           b(P_1,gP_1)
             = b(P_0,gP_0)+(r(g)-1_m)b(P_0,P_1)
\]
by \eqref{sxfsym09}. The last term is killed
by every local form. The coboundary equation
over $B$ is an identity of row vectors, so it
holds with coefficients in any $B$-module.
Consequently under the intrinsic identification
all the elements of $M_T(r)\otimes_A B$ on
which we evaluate are unchanged. Apply
Lemma~\ref{sxhbasis09}. The same argument and
Proposition~\ref{sxhpres09} apply after the
coefficient change.
\end{proof}

\subsection{Adding a tame place}

Let $T'=T\cup\{q\}$ with one new tame place,
fixed or deep. Pull $r$ back to $G'=\Gamma_{T'}$
from $G=\Gamma_T$, and use the same forms on
the fixed local groups over $p$. Use compatible
maps from the old local groups to $G',G$.
Take $\phi_q$ a geometric Frobenius at $q$.
When evaluating $r$, its image in $G$ is used.

\begin{thm}\label{sxheu09}
For fixed presentations at both levels there
is a unit $a\in A^\times$ such that for all
$B,c$ as above
\begin{equation}\label{sxhnorm09}
      \Xi_{T'}(r,c)=
                a\,\det(1_m-r(\phi_q))\,\Xi_T(r,c)
                             \quad\text{in } B .
\end{equation}
The formula also holds for ordinary moduli
at a number field.
\end{thm}
\begin{proof}
Use the same $w_0$ at both levels. For fixed
$Y$ the condition at $q$ implies that the
cocycle on $G'$ is zero on inertia there,
since $r$ is trivial on it. On conjugates it
is then zero by the cocycle law, and hence
on the closed normal subgroup they generate
by continuity. This subgroup is the kernel
of $G'\to G$ by the finite unramified quotient systems
in \S\ref{moving9}. Indeed killing the inertia
generator at an additional deep place in a
finite quotient gives unramified local maps
eventually by \eqref{localflat9}, and at a
fixed place one uses eventual equality on a
finite generating set. The resulting quotient
maps factor at ordinary indices through the
smaller global group, hence factor at the
limit by Lemma~\ref{fintest9}. Finite
quotients separate points of the quotient
by the closed normal subgroup. At a number
field the assertion follows directly by the
same unramified condition.

Thus the new data consist exactly of the old
relative data and an extra $x_q\in Y^m$ with
\[
               h(\phi_q)+(1_m-r(\phi_q))x_q=0.
\]
Indeed the local group modulo inertia is
topologically generated by the indicated
Frobenius, so this suffices for the full local
equation. The descended cocycle is continuous
by the quotient topology.

Adjoin $m$ columns for $x_q$ to the old
presentation and $m$ rows for this equation,
using any lifts of the universal value
$h(\phi_q)$. This presents the new relative
module since it gives precisely the described
functor. Use the old rows for the local forms
with zeros on the new columns. Place them
before the $m$ new relations at the expense of
one sign. The determinant is block triangular
with last diagonal block $1_m-r(\phi_q)$.
Corollary~\ref{sxhun09}, or directly
Lemma~\ref{sxhbasis09} for this presentation,
proves \eqref{sxhnorm09}.
\end{proof}
\subsection{The universal factors}

Use $\mathcal W$ as in \S\ref{sxf09}, commutative
complete Noetherian local over $\Z_p$ with
residue field $k$ of characteristic $p$. All
tame places of our moduli are fixed or deep.
Let $x:\Gamma_{T_0}\to\GL_m(\mathcal W)$ be
continuous and trivial modulo the maximal ideal,
with $T_0$ containing a tame place. For $T\supseteq T_0$
use
\[
 \begin{split}
       A_T&=\mathcal W[[z]][[C_T]],\qquad
       B_T=\mathcal A_{\mathcal W}(C_T),\\
       r_T(g)&=(1+z)^{\ell(g)}[\bar g]x(g).
 \end{split}
\]
Here $x$ is pulled back and $A_T\to B_T$ is
the coefficient inclusion. The same free and
torsion calculation as in \S\ref{sxf09} shows
$A_T$ is complete Noetherian local. In that
calculation the reductions by powers of the
coefficient maximal ideal need only be killed
by powers of $p$, and the residue field need
not be finite. More explicitly the free part
gives a finite-variable power series ring over
$\mathcal W[[z]]$. For the torsion part the
finite group algebra is finite free over this
ring and the maximal ideal topology is equivalent
to that from the coefficient ring below it,
by nilpotence of the residual augmentation
ideal. The representation is continuous since
the entries of $x$ are continuous and the
group powers in these variables converge to
one along $p$-powers. It is trivial modulo the
maximal ideal.

Choose local forms $c_T$ killing coboundaries
and obtained by pushing coefficients from the
local groups as in \S\ref{sxg09}. More generally
it suffices that the forms agree under each
projection on the chosen evaluation expressions.
Use the notation $\Xi_T(x)$ for the resulting
determinant in $B_T$. For $T\subseteq T'$ write
$\pi_{T'T}$ for pushforward to $C_T$.
\begin{cor}\label{sxhuniv09}
For some $a\in A_T^\times$ independent of
the forms,
\begin{equation}\label{sxhprod09}
 \pi_{T'T}\Xi_{T'}(x)
   = a\,\Xi_T(x)
           \prod_{q\in T'\setminus T}
       \det\big(1_m-(1+z)^{\ell(\phi_q)}
                          [\bar\phi_q] x(\phi_q)\big).
\end{equation}
The product of Euler factors is primitive provided that every
new deep Frobenius has infinite order in $C_T$.
In particular it is primitive for any single
visible enlargement.
\end{cor}
\begin{proof}
Pushforward on $A$ is continuous local, and
the resulting representation of $\Gamma_{T'}$
is the pullback of $r_T$. This follows by
evaluating on group elements. Hence
Corollary~\ref{sxhun09} and successive applications
of Theorem~\ref{sxheu09} give the formula.
At a deep place $\ell(\phi_q)=0$ by the deep
condition, and the factor reduces to
$(1-[\bar\phi_q])^m$. At a fixed tame place
$\ell(\phi_q)\ne0$, so the factor even has
nonzero residual augmentation
$(1-(1+z)^{\ell(\phi_q)})^m$ by \S\ref{sxe09}.
Use Lemma~\ref{kzmprim09}.
\end{proof}

A product in \eqref{sxhprod09} need not be
primitive for a whole chain of visible steps.
The elements of a later step are considered in the
then current quotient. For example the slope
places of \S\ref{sxe09} have trivial Frobenius
in $C_S$ before the intermediate enlargement.
At any step, the unit in the formula is
integral in the variable $z$. The comparison
does not by itself fix a simultaneous choice
of normalizations giving equality with $a=1$
at every pair of moduli.

\section{Normalization and one presentation for all ranks}\label{sxi09}
\sectionopening{In this section, we normalize the products in \eqref{sxhprod09} compatibly under projection. Proposition~\ref{sxifixed09} treats fixed moduli before we choose relations simultaneously for the different ranks.}

\subsection{Simultaneous norms at fixed moduli}

Write $P_{UT}$ for the product of Euler factors
of \eqref{sxhprod09} with $T'=U$. The projection
of a factor from $C_U$ to $C_T$ uses the same
Frobenius at any place outside $U$, so for
$T\subseteq U\subseteq V$,
\[
              P_{VT}=(\pi_{UT}P_{VU})P_{UT}.
\]

\begin{prop}\label{sxifixed09}
Use the data of Corollary~\ref{sxhuniv09} at
all moduli formed from $T_0$ by adjoining
finitely many fixed places. There are units
$u_T\in A_T^\times$, independent of the local
forms, such that $Y_T=u_T\Xi_T(x)$ satisfies
\[
                  \pi_{UT}Y_U=P_{UT}Y_T
                        \qquad(T\subseteq U)
\]
on this set of moduli. We may include among
the possible additions any countable collection
of deep places whose Frobenii have infinite
order in $C_{T_0}$.
\end{prop}
\begin{proof}
Each factor at a fixed place has nonzero
residual augmentation and so is a unit in
$B_T$ by the residue criterion of \S\ref{sxg09}.
For a deep place as in the statement the
image of its Frobenius has infinite order
in every intermediate group where it is
unramified, by projecting to $C_{T_0}$. Thus
each $P_{UT}$ is primitive, and multiplication
by it on $B_T$ is injective by
Lemma~\ref{kzmprim09}.
Choose a cofinal chain $T_0\subseteq T_1
\subseteq\cdots$ by enumerating the possible
additions. There are countably many actual
places since nonzero prime ideals of a number
field have finite index and its integer ring
is a free abelian group of finite rank.
The maps $A_{T_{n+1}}\to A_{T_n}$ are
surjective local maps. For surjectivity,
express the target elements as power series
in finitely many $[g_i]-1$ using generators
of the free and torsion factors of $C_{T_n}$.
Lift the $g_i$ through the surjection of groups
and use the same series, which converge in
the maximal ideal topology. The residue field
map is the identity, so units lift.

Start with $u_{T_0}=1$. Having normalized at
$T_n$, lift $u_{T_n}a^{-1}$ as $u_{T_{n+1}}$,
with the unit $a$ from \eqref{sxhprod09} for
this pair. Norms then hold exactly along
the chain, by the displayed product identity.
For arbitrary $T$ choose $n$ with $T\subseteq T_n$.
The equation
\[
          P_{T_n T}Y_T=\pi_{T_n T}Y_{T_n}
\]
has a unique solution. Existence follows from
\eqref{sxhprod09}, which also gives a unit
$u_T\in A_T^\times$ independent of all the
forms. Uniqueness of $Y_T$ follows by injectivity.
The unit itself need not be unique.
The norm identity along the chain gives this
same solution for every larger $n$. Choosing
one such $n$ for $T\subseteq U$ and applying
the product identity again proves the required
norm by cancelling $\pi_{UT}P_{T_n U}$. This
last factor too is primitive by the same argument
on the places of $T_n\setminus U$.
\end{proof}
\subsection{A uniform choice of the relations}

Fix the modulus, topological generating list
and local maps of Proposition~\ref{sxhpres09}.
We give one choice of relation rows working
for every continuous $r$ in that proposition.
This avoids any splitting assumption on a
filtration of representations.

\begin{lem}\label{sxirow09}
There is a list of $g+t-1-d$ triples $(w,s,f)$
in the indexing set of \eqref{sxfrows09} such
that taking all $m$ components of $L_w(s,f)$
for each triple presents $M_T(r)$ on the
specified generators, for every $m,A,r$ as
in Proposition~\ref{sxhpres09}. This holds
also for ordinary number field moduli.
\end{lem}
\begin{proof}
Form the $\mathbf F_p$-vector space of tuples
of continuous additive characters on
$\mathcal N$ and the groups
$D_w\times_G\mathcal F$, with common restriction
on $\mathcal N$ invariant by $\mathcal F$.
Its dimension is at most $g+t-1-d$ by
the proof of Proposition~\ref{sxhpres09}.
Values at triples separate these tuples since
$t\ne0$ and each $\mathcal N$ value is among
the values at a triple. Select triples giving
a basis of the dual, padding with identity
triples $(w,1,1)$ if necessary.

Given $A,r$, a residue field functional on the
relation module killing the selected rows
gives $m$ tuples with zero values at these
triples. They lie in the residue field span
of the original space by the finite image
argument in Proposition~\ref{sxhpres09}.
The evaluation matrix on a basis remains
of full column rank over the residue field.
Thus the functional is zero on all relation
rows. Nakayama proves the claim.
\end{proof}
\subsection{Change of the half-dimensional condition}

Take a place $v\mid p$ and the group $H$ of
\S\ref{sxg09}. Let $A$ be as in
Proposition~\ref{sxhpres09}, with a ring map
$f:A\to B$ to a commutative local ring with
residue field $L$ of characteristic $p$. We
allow $f$ to be nonlocal. Let $r$ on $H$ be
continuous, trivial modulo the maximal ideal
of $A$, such that its image under $A\to B\to L$
is
\begin{equation}\label{sxiress09}
                    r_L=(1+z)^{\ell}1_m
\end{equation}
under an embedding $\mathbf F_p((z))\to L$.
For this assertion about the representation
to identify the \emph{rows} we require the
following compatibility. The map $A\to L$
factors through a continuous local homomorphism
$A\to k_0[[z]]$ for a field $k_0$ of characteristic
$p$, followed by an embedding $k_0((z))\to L$,
and the representation over $k_0[[z]]$ is
the indicated scalar one. In the application
$A=A_T$, $B=B_T$, $k_0=k$ and $L=k((z))$.
Here reduction of the coefficients and
augmentation give precisely this factorization.

Take a minimal generating list for $H$ and
impose its free cocycle relation rows as in
\S\ref{sxg09}. Use $Z_v(B,r)$ for the kernel
of the resulting matrix over $B$. Its elements
have evaluation on $H$ by the free formula.
Write $H_v(B,r)$ for the quotient by
coboundaries.
\begin{lem}\label{sxilift09}
The kernels $Z_v(B,r)$ are free over $B$ of
rank $m(d_v+1)$, generated by images of
continuous $A$-valued vector cocycles. The
quotients $H_v(B,r)$ are free of rank $md_v$.
These descriptions commute with extension from
$B$ to arbitrary commutative $B$-algebras.
In particular $H_v(B,r)$ reduces to $m$ copies
of the scalar local cohomology for
\eqref{sxiress09}.
\end{lem}
\begin{proof}
There are $m(d_v+2)$ generator coordinates.
The relation module over $A$ is generated by
at most $m$ rows. Indeed the argument of
Proposition~\ref{sxgloc09} uses invariant
characters of the relation group, with
dimension at most one over $\mathbf F_p$.
Each residue field functional gives $m$ such
characters with coefficients in the residue
field of $A$, spanned by the $\mathbf F_p$
characters because the images are finite.
The free group construction and Nakayama
argument are exactly those of
Proposition~\ref{sxhpres09}, here without
the primitive coordinates.

After mapping to $L$ the row calculation
is a direct sum of the scalar one, by the
factorization through $k_0[[z]]$ and uniqueness
of the continuous free group calculation over
that ring. Proposition~\ref{sxgloc09} applied
over $\mathbf F_p[[z]]$ gives rank one in
each component. Hence $m$ rows are needed,
and an $m$ by $m$ minor is a unit in $B$.
With the corresponding columns first, write
the matrix as $(D_1,D_2)$. Then the columns of
\[
          \begin{pmatrix}
           -\operatorname{adj}(D_1)D_2\\
               (\det D_1)\,1_{m(d_v+1)}
          \end{pmatrix}
\]
are already cocycles over $A$ and give a basis
over $B$.
Choose $a\in H$ with $\ell(a)\ne0$.
The matrix $r(a)-1_m$ becomes invertible over
$B$ by \eqref{sxiress09}. Thus evaluation at
$a$ followed by this inverse splits the map
from $B^m$ to coboundaries. Modulo the maximal
ideal these $m$ columns are independent and
can be completed to a basis. Lifting the extra
columns gives a basis over $B$ by the unit
determinant criterion. This proves the assertion
on quotients. The displayed matrices, unit
minor and splitting still work after every
indicated scalar extension.
\end{proof}

Each form killing coboundaries defines an
element of $H_v(B,r)^\vee$. Conversely every
element of this dual comes from a finite form
since the kernel in the generator coordinates
is split by the unit minor. Two such forms agree
on $H_v(B,r)$ precisely when they agree on the
continuous cocycles over $A$ after applying $f$,
by the explicit columns of Lemma~\ref{sxilift09}.
Their difference then kills cocycles computed
with coefficients in any $B$-module. Indeed
the unit minor identifies all such kernels
by allowing arbitrary entries on the remaining
columns and solving for the first $m$ entries.

\begin{cor}\label{sxichg09}
Suppose the hypotheses of Lemma~\ref{sxilift09}
hold at each $v\mid p$ for the local restrictions
of a global $r$. Use the same global presentation
in both determinants. If the lists of forms
$c'_v,c_v$ killing coboundaries satisfy
$c'_v=U_v c_v$ as lists in $H_v(B,r)^\vee$,
then
\[
          \Xi_T(r,c')=\left(\prod_{v\mid p}\det U_v\right)
                      \Xi_T(r,c).
\]
\end{cor}
\begin{proof}
Apply the observation about arbitrary modules
to the restriction of the universal cocycle.
First the local evaluations hold over $A$ with
values in the finite module $M_T(r)$, by the
continuous calculation. Then transport those
identities to $M_T(r)\otimes_A B$.
The result follows by multilinearity of
\eqref{sxhalt09}.
\end{proof}
\subsection{Block upper triangular representations}

Suppose that
\[
            r(g)=
              \begin{pmatrix}
                  r_1(g)&b(g)\\ 0&r_2(g)
              \end{pmatrix}
\]
in the chosen basis over $A$, of block sizes
$m_1,m_2$. Such a basis exists for every
extension of two finite free representations,
since lifting a basis of the quotient gives
an $A$-linear section. Use the hypotheses of
Lemma~\ref{sxilift09} on the local restrictions.
At every $v\mid p$ there is an exact sequence
\begin{equation}\label{sxiseq09}
      0\to H_v(B,r_1)\xrightarrow{i}
          H_v(B,r)\xrightarrow{j}H_v(B,r_2)\to0 .
\end{equation}
In fact inclusion of the upper coordinates and
projection to the lower ones give a complex
by the cocycle law. After residual reduction
it is a split exact sequence of vector spaces
by \eqref{sxiress09} and Lemma~\ref{sxilift09}.
To verify exactness over $B$, supplement the
images of a basis of the first term by lifts
of vectors completing their reductions to a
basis in the middle term. The resulting list
is a basis, and the images of the extra vectors
in the last term give another basis, both by
reduction. This proves the claim.

For $\sigma=r,r_1,r_2$ let $W_v(\sigma)$ be
a free direct summand of $H_v(B,\sigma)^\vee$
of rank $(\dim\sigma)d_v/2$ with an ordered
basis of local forms killing coboundaries.
Suppose under the dual maps we have
\begin{equation}\label{sxinatur09}
          j^\vee W_v(r_2)\subseteq W_v(r),
                \qquad
          i^\vee W_v(r)\subseteq W_v(r_1).
\end{equation}
Here $\dim\sigma$ denotes the matrix size.
Assume also either of the following conditions.
\begin{enumerate}
\item There are complementary free summands
$W'_v(\sigma)$ satisfying the same inclusions.
\item In the residual direct sum of $m$ copies
of the scalar dual, the reduction of $W_v(r)$
is invariant under every matrix acting on the
copy index.
\end{enumerate}
Then
\[
           0\to W_v(r_2)\xrightarrow{j^\vee}
                    W_v(r)\xrightarrow{i^\vee}
                    W_v(r_1)\to0
\]
is exact. Under the first hypothesis this
is a direct summand of the split exact dual
of \eqref{sxiseq09}. Under the second, over
$L$ the matrix units show that the middle
subspace is $m$ copies of one subspace of
dimension $d_v/2$. Indeed the diagonal units
isolate its coordinate projections and the
other matrix units identify them. Its projection
to the first $m_1$ coordinates has dimension
$m_1d_v/2$, so is onto the indicated summand
by the second inclusion. The first inclusion
and dimensions now give exactness over $L$,
which lifts by the same basis argument as for
\eqref{sxiseq09}. Some such extra condition
is necessary in this reasoning. For example
if $m_1=m_2=1$, taking the entire lower dual
for the middle summand satisfies the inclusions
for arbitrary halves on the constituents and
gives zero restriction to the upper summand.
\begin{thm}\label{sximult09}
With these hypotheses, write $c,c_1,c_2$ for
the lists of bases. There are $a\in A^\times$
depending only on the presentations and signs,
and $b_v\in B^\times$ depending on the local
data, such that
\[
         \Xi_T(r,c)=f(a)
                      \left(\prod_{v\mid p} b_v\right)
                        \Xi_T(r_1,c_1)\Xi_T(r_2,c_2).
\]
The local factors may be taken before pushing
the coefficients from the local abelian groups
to $C_T$ if the conditions are given there.
\end{thm}
\begin{proof}
By Lemma~\ref{sxirow09} use the same triples
for all three presentations, absorbing the
changes into $a$ by Corollary~\ref{sxhun09}.
Order the generator and primitive coordinates
by blocks. The lower components of each
cocycle value depend only on lower coordinates
and give the free evaluation for $r_2$. On
setting the lower coordinates to zero, the
upper components give the free evaluation for
$r_1$. Both facts follow by uniqueness on
the free group and the block multiplication
law. The same block form holds for the relative
relation rows since it holds on primitives.

At each $v$ choose a basis of $W_v(r)$ consisting
first of lifts of $c_{1,v}$ and then the images
of $c_{2,v}$, by the proved exact sequence.
Use the same free group lift of every evaluation
element in the three calculations.
This basis change gives the unit factor at $v$
by Corollary~\ref{sxichg09}, using the inverse
determinant when changing back. For the last
rows use the actual lower coordinate forms,
which involve only lower entries. On the upper
coordinates the first rows restrict to the
required $c_{1,v}$ as forms on cocycles.
The matrix is now block upper triangular
after a fixed permutation of the rows. Its
diagonal determinants are those for $r_1,r_2$.
For the first block, agreement on cocycles
suffices by Corollary~\ref{sxichg09} with
identity change matrices. The row permutation
sign is absorbed in $a$.

If the local data are specified before
pushforward with the stated hypotheses there,
make the basis choices there. We use a
continuous local map of integral rings carrying
each representation to the one after pushforward,
and a map of evaluation rings commuting with
the two integral-to-evaluation maps. The bases
remain bases since their change matrices
are invertible, and the unit minor description
of Lemma~\ref{sxilift09} takes all the
equalities to the desired equalities after
pushforward. This proves the last assertion.
\end{proof}

This proof only needs the local direct summands
and the stated compatibilities. No global
surjectivity on cocycles of the quotient
representation was used.

\section{Primitivity for residual identity representations}\label{sxj09}

Return to $X,M$ of \S\ref{sxe09} and let
$T_0=M$ with at least one tame place. Recall
that all $d_v$ are even for $v\mid p$. Let
$x$ of positive rank $m$ be as in
\S\ref{sxh09}. For $v\mid p$ put
$H=G_{E_v}^{(p)}$, the maximal pro-$p$ quotient.
Use the local versions of $A_T,B_T,r_T$
with group $H^{\rm ab}$ and the local $x$.
Push the coefficients of all local forms to
$C_T$ by the indicated local maps. The local
representation is then the restriction of
$r_T$. We include the following hypotheses
on the forms at $v$ over the local distribution
algebra.
\begin{enumerate}
\item There are $md_v/2$ forms killing
coboundaries whose reductions are independent
on the local cohomology of
\eqref{sxiress09} over $k((z))$.
\item The subspace spanned by these reductions
in the dual is invariant under all matrices on
the $m$ copies.
\end{enumerate}
Assuming the forms kill coboundaries before
reduction, the remaining hypotheses are
equivalent to the reductions being a basis of
$m$ copies of a half-dimensional space in the
scalar dual, by the matrix unit argument of
\S\ref{sxi09}. In particular the forms are
a basis of a direct summand before reduction,
since we can supplement them to a basis by
lifting any complementary basis. The same
hypotheses suffice if the coefficients are
pushed from a common group receiving the
local maps over $p$ and generated topologically
by their images.
\begin{thm}\label{sxjrank09}
There is a chain of visible enlargements from
$M$ to a modulus $T$ and an additive character
$\eta\in V(T;X,M)$ such that the pushforward
of $\Xi_T(x)$ to $\Z_p$ by $\eta$ is primitive.
The modulus and character can be taken the
same for all ranks, coefficient rings with fixed
residue field, and representations having the
same residual scalar half at each $v\mid p$.
\end{thm}
\begin{proof}
Choose a basis $c_{v,i}$ of the residual scalar
half. Each basis vector is represented by a
finite linear combination of scalar evaluations
killing coboundaries, by the unit minor and
splitting in \S\ref{sxg09}. Take $\mathcal W=k$ for
the auxiliary scalar determinant. To obtain a lift to the
local distribution algebra, keep the coefficients
in $k((z))$ and in each evaluation replace
$y(g)$ by
\[
         y(g)-\frac{s(g)-1}{s(a)-1}y(a),
          \qquad s(g)=(1+z)^{\ell(g)}[\bar g],
          \qquad \ell(a)\ne0 .
\]
The denominator is a unit in the local distribution
algebra by the residue criterion. This kills
coboundaries, and the original form on residual
cocycles is unchanged since it already kills
coboundaries. Theorem~\ref{sxfnon09}, with
the levels of Theorem~\ref{sxeorder09}, gives
$T$ and $\eta=\gamma+p^j\delta$ for $j$
sufficiently large such that the pushed scalar
determinant is nonzero in $k((z))[[u]]$.
In the rank $m$ determinant reduce coefficients
and push by the same $\eta$. On the integral
ring this uses the continuous local map
\[
                A_T\longrightarrow k[[z,u]],
       \qquad [\bar g]\longmapsto(1+u)^{\eta(g)} .
\]
It takes $r_T$ to $m$ copies of the scalar
representation $(1+z)^\ell(1+u)^\eta$ since
$x$ reduces to the identity. The same map
on the rank-one integral ring gives this scalar
representation. The coefficient maps into
$k((z))[[u]]$ commute with these operations
by the finite quotient calculation in
Theorem~\ref{sxfnon09}.

At every $v\mid p$ the local coefficient push
reduces to augmentation because $\eta$ is
zero on these groups. Thus the two lists of
rows there, the rank $m$ list and the list
consisting of $m$ copies of the scalar forms,
are related on cohomology by an invertible
matrix over $k((z))$. The local cocycle
calculation over $k((z))[[u]]$ is the scalar
extension of the one over $k((z))$, since
the character is independent of $u$ there.
Hence the basis change is still valid after
this extension.

Use Corollary~\ref{sxhun09} and the common
triples of Lemma~\ref{sxirow09} over $k[[z,u]]$
for all these determinants. By
Corollary~\ref{sxichg09} the local row changes
give only units. With the repeated scalar
list, the matrix is a direct sum of scalar
matrices up to permutations of rows and
columns, by the free cocycle calculation on
each component. Consequently the pushed
determinant in rank $m$ is the $m$th power
of the pushed scalar determinant up to a unit.
This is nonzero since $k((z))[[u]]$ is a
domain. All choices of $T,\eta$ were made
using only the scalar halves.
\end{proof}
\subsection{Explicit choices functorial in the representation}

One can satisfy the two hypotheses above for
all $x$, with functoriality for every intertwining
matrix over the integral ring. At each $v$
use the same $a$ and $d_v/2$ generators $g_i$
as in the proof of Theorem~\ref{sxgexist09}.
For a vector cocycle $y$ take the components
of the following $d_v/2$ vectors as forms,
using the local universal representation $r$.
\begin{equation}\label{sxjadapt09}
       y(g_i)-(r(g_i)-1_m)(r(a)-1_m)^{-1}y(a).
\end{equation}
The inverse exists over the local distribution
algebra by \eqref{sxiress09}. All components
kill coboundaries. On reduction the expressions
are the commutator evaluations divided by the
same nonzero scalar $(1+z)^{\ell(a)}-1$.
Thus the two hypotheses hold. Extending the
independent scalar evaluations to a full
independent set of $d_v$ from the same list
of generators gives complementary halves also
before reduction, by Lemma~\ref{sxilift09}
and the residue determinant criterion.

If $r(g)U=Ur'(g)$ for every $g$, then
\[
      (r(a)-1_m)^{-1}U=U(r'(a)-1)^{-1}
\]
in the distribution algebra, by multiplying
the intertwining identity on the left and
right by the indicated inverses. Therefore
evaluation of \eqref{sxjadapt09} on $Uy'$
is $U$ times the corresponding evaluation
on $y'$. Coefficient maps preserve the
identities, including the inverses. These
are precisely the two inclusions
\eqref{sxinatur09} for the inclusion and
projection of an upper triangular extension,
and likewise for the complementary halves.
In fact in these bases the individual changed
lists in Theorem~\ref{sximult09} can be taken
to be the original ones, ordered by blocks.
Thus only integral units and signs enter that
comparison.

This proves the norm, product and residual
nonvanishing assertions for explicitly
constructed determinants on all the stated
representations. For a prescribed system of
local equations the nonvanishing proof applies
as soon as the two residual hypotheses at the
start of this section are known. For instance
the second follows if the residual half is
functorial for endomorphisms of the residual
scalar representation, including the matrix
units. Mere functoriality for endomorphisms of
a particular integral lift would not justify
this deduction, since such an endomorphism
algebra can be smaller.

\section{Specialization from number fields at a nonzero line}\label{sxk09}

Here we start the comparison of the determinant at a moving
modulus $T$ with the determinants at the
actual number field moduli $T_i$ representing
it. We will only need the comparison on a
line $C_T\to\Z_p$ on which the reduced
determinant is known to be nonzero.
In particular the comparison below does
not require a bound for the pole orders of
an arbitrary distribution on every finite
quotient simultaneously.

\subsection{Matching words and their relations}

Use the filter and the groups of \S\ref{moving9},
including the fixed places of $T$. Write
$G=\Gamma_T$, $G_i^p$ for the maximal pro-$p$
quotient of the ordinary $G_i$, and
$C_i=(G_i^p)^{\rm ab}$. For a system of elements
$h_i\in G_i^p$ write $h$ for its image in $G$
under \eqref{ultraeq9}. Every finite simultaneous
projection there factors through these maximal
pro-$p$ quotients. Fix all local maps using
the same choices as in constructing $G$.

Choose topological generators $x_1,\ldots,x_g$
of $G$ represented by systems $x_{1,i},\ldots,x_{g,i}$.
Indeed one can choose a basis in the elementary
abelian quotient of the proof of
Proposition~\ref{sxgloc09} from the dense
image in \eqref{ultraeq9}. Then the chosen
representatives generate $G_i^p$ topologically
eventually. Otherwise on a member of the filter
one could choose nonzero additive
$\mathbf F_p$-characters killing all the
representatives. These would give a nonzero
character killing the generators of $G$, by
Lemma~\ref{fintest9}. Restrict the indices to
a member where generation holds.
Let $\mathcal F$ be free pro-$p$ on the $g$
symbols. Use quotient maps
$\lambda:\mathcal F\to G$ and
$\lambda_i:\mathcal F\to G_i^p$ given by these
lists, and write $\mathcal N,\mathcal N_i$
for the kernels. A sequence of words in
$\mathcal F$ has a unique limit along the
filter, by taking the compatible eventual
values in every finite quotient. If $f_i$
has limit $f$, then the system $\lambda_i(f_i)$
has image $\lambda(f)$. Indeed for any finite
$p$-group quotient system of $G$, composition with
$\lambda_i$ of its realizing maps agrees
eventually on all generators with the quotient system
composed with $\lambda$. It therefore agrees
on $\mathcal F$ by continuity and freeness,
and we can pass to the limit of the words.

\begin{lem}\label{sxkwords09}
For every open normal subgroup $J\subseteq
\mathcal F$ one has
$\mathcal N_i J=\mathcal N J$ eventually.
If $h_i\in G_i^p$ has image $\lambda(f)$
in $G$, there are $f_i\in\mathcal F$ converging
to $f$ along the filter with
$\lambda_i(f_i)=h_i$.
\end{lem}
\begin{proof}
The image of $\mathcal N_i$ in $\mathcal F/J$
is eventually one subgroup, say $J'/J$,
by finiteness. Hence the quotient map
$\mathcal F\to\mathcal F/J'$ factors through
$G_i^p$ eventually. The resulting maps define
a homomorphism $G\to\mathcal F/J'$ whose
composition with $\lambda$ agrees with this
quotient map on the generators. Thus
$\mathcal N J\subseteq J'$. Conversely realize
$G\to\mathcal F/\mathcal N J$ at the number
field indices by Lemma~\ref{fintest9}.
Eventually the compositions with $\lambda_i$
are the canonical map on $\mathcal F$ by
agreement on the generators. Hence
$J'=\mathcal N_i J\subseteq\mathcal N J$,
proving equality.
Now lift $h_i$ arbitrarily to $b_i\in\mathcal F$.
Its system of lifts has limit $b$ with
$\lambda(b)=\lambda(f)$. Hence $f b^{-1}\in
\mathcal N$. For each $J$ we have eventually
$f b_i^{-1}\in\mathcal N_i J$, so $b_i$ can
be multiplied on the left by an element of
$\mathcal N_i$ to agree with $f$ modulo $J$.
Take a descending countable basis of open
normal subgroups starting with $\mathcal F$,
available by finite generation. At index $i$
use the deepest of the first $i$ congruences
for which the adjustment is possible. Each
fixed congruence is then satisfied eventually.
The adjusted lifts are as required.
\end{proof}
Every triple $(w,s,f)$ as in
Lemma~\ref{sxirow09} is therefore approximated
by triples $(w_i,s_i,f_i)$ with
$\lambda_i(f_i)$ equal to the local image
of $s_i$ at the ordinary index. At a fixed
place use the same local element throughout.
At a deep place write $s=\phi_w^\alpha
\tau_w^\beta$ with $\alpha,\beta\in\Z_p$
and use the corresponding ordered product of
powers at each index. Equation \eqref{localflat9}
gives the required image, so
Lemma~\ref{sxkwords09} supplies the lifts.
The same procedure works for finitely many
local evaluations at $p$.

Conversely every system of triples gives a
triple at the limit. The place in the fixed
finite list is eventually specified. At a
fixed place take the limit of $s_i$ in the
local pro-$p$ group, using eventual agreement
of the restrictions of each finite quotient system on
the entire local group. At a deep place write
the elements as the ordered products just
used, with possibly varying exponents. This
is possible since the pro-$p$ image of inertia
is topologically generated by $\tau_{w_i}$
and the quotient by that image is generated
by the image of $\phi_{w_i}$. Each exponent
may be taken in $\Z_p$. Take their limits.
Every finite quotient system has bounded exponent and
eventually commuting images, so gives exactly
the asserted local value. Finally take the
limit of the words $f_i$ and apply the word
calculation preceding Lemma~\ref{sxkwords09}.
\subsection{Transport on the integral ring}

Set
\[
          A_i^0=\mathbf F_p[[z]][[C_i]],
                  \qquad A^0=\mathbf F_p[[z]][[C_T]].
\]
Use the scalar characters
$r_i^0(g)=(1+z)^{\ell(g)}[\bar g]$ and $r^0$
with this same formula on $G$. Fix a continuous
$\eta:C_T\to\Z_p$. Write $\eta_{e,i}:C_i\to P_e$
for a system of realizations of $\eta\bmod p^e$,
where $P_e=\Z/p^e$. These exist by
Lemma~\ref{fintest9}, are unique up to eventual
equality, and agree under projection eventually
for each pair of precisions. Use group algebras
in the variable $u$ with the generator of $P_e$
corresponding to $1+u$.

For a sequence $a_i\in A_i^0$ take the eventual
value after pushing by $\eta_{e,i}$ and reducing
modulo $z^l$ in
\[
             \mathbf F_p[z,u]/(z^l,u^{p^e})
                     \quad(e,l\ge1).
\]
These are compatible for the two precisions,
giving a unital ring homomorphism
\begin{equation}\label{sxkint09}
         \mathcal L_\eta:\prod_i A_i^0
                            \longrightarrow\mathbf F_p[[z,u]] .
\end{equation}
It takes sequences eventually in the maximal
ideals into $(z,u)$, by the constant term at
augmentation. For a system $h_i$ with image
$h\in G$,
\[
             \mathcal L_\eta(r_i^0(h_i))=
                   (1+z)^{\ell(h)}(1+u)^{\eta(h)}.
\]
Indeed the cyclotomic quotient systems at each fixed
precision are realized by ordinary cyclotomic
characters, since these are unramified off $p$
and their images on $E$ are pro-$p$. The binomial
powers at fixed precision only require finitely
many $p$-adic digits.

Write $\pi_\eta$ for the corresponding push
$A^0\to\mathbf F_p[[z,u]]$. For any sequence
of triples with limiting triple $(w,s,f)$ the
rows of \eqref{sxfrows09} for the scalar
characters satisfy
\begin{equation}\label{sxklim09}
    \mathcal L_\eta\big((L_{w_i}(s_i,f_i))_i\big)
                          =\pi_\eta L_w(s,f).
\end{equation}
Indeed at each finite precision the free group
calculation on the chosen generators is the
same eventually, by the formula for $r_i^0$
and uniqueness of the cocycle with prescribed
generator entries. Evaluating at the convergent
words then gives the eventual value by
continuity into the finite ring. The primitive
term uses the same character formula. This
also proves the comparison for each chosen
lift of an evaluation at $p$.

\subsection{Stability of the number of relations}
\sectionopening{In this subsection, we determine when the number of relations remains constant (Proposition~\ref{sxkgen09}).}

\begin{prop}\label{sxkgen09}
Put $n=g+t-1-d$. Suppose there is a list
of $n$ triples at $T$ generating the scalar
relation module for $r^0$ over $A^0$ and
giving linearly independent rows after
$\pi_\eta$ and extension to the fraction
field of $\mathbf F_p[[z,u]]$. Choose
approximating triples at the number field
indices as above. Eventually these triples
give a list as in Lemma~\ref{sxirow09} at
the ordinary indices, simultaneously valid
for every rank, coefficient ring and
representation in that lemma.
\end{prop}
\begin{proof}
Take first the relation module $\mathcal R_i$
over $A_i^0$ for $r_i^0$. Denote the selected
rows by $L_{1,i},\ldots,L_{n,i}$ with limits
$L_1,\ldots,L_n$ in the sense of
\eqref{sxklim09}. The statement is immediate
for $n=0$. Otherwise take any generating list
$L'_{1,i},\ldots,L'_{n,i}$ of actual relation
rows as provided by Lemma~\ref{sxirow09}.
Suppose on a member of the filter the selected
rows were dependent in $\mathcal R_i$ modulo
its maximal ideal multiple. Then eventually
there would be relations
\begin{equation}\label{sxkdep09}
              \sum_{j=1}^n a_j L_{j,i}
                   =\sum_{j=1}^n b_{j,i}L'_{j,i}
\end{equation}
with a fixed nonzero vector $(a_j)\in\mathbf F_p^n$
and all $b_{j,i}$ in the maximal ideal of
$A_i^0$. Here we used the finiteness of the
choices of $(a_j)$ and the generating property
of the primed list. Take the limit triples
of the primed list, with rows $L'_1,\ldots,L'_n$.

By hypothesis we can write $L'_j=\sum_k
c_{jk}L_k$ over $A^0$. Apply $\mathcal L_\eta$
to \eqref{sxkdep09} and use \eqref{sxklim09}.
Independence of the $\pi_\eta L_k$ gives
\[
           a_k=\sum_{j=1}^n
                  \mathcal L_\eta((b_{j,i})_i)
                           \pi_\eta(c_{jk})\in(z,u)
                        \qquad(1\le k\le n).
\]
This contradicts the choice of $(a_j)$. Hence
the selected rows are eventually independent
in the indicated residue spaces. They are
bases there since the generating bound is $n$.
Finally at each such index, the dual basis of
functionals on $\mathcal R_i$ modulo its maximal
ideal multiple gives $n$ additive tuples in
the proof of Lemma~\ref{sxirow09}. Their values
at the selected triples give the identity
matrix. That tuple space has dimension at most
$n$, so the selected triples give a basis of
its dual. This is exactly the sufficient
condition in that lemma and proves the
proposition.
\end{proof}

The hypothesis holds for the modulus and
character of Theorem~\ref{sxjrank09}. Indeed
take the triples of Lemma~\ref{sxirow09} and
use the nonzero scalar determinant in the
proof of that theorem. The relation rows
then have rank $n$ over the field of fractions
of $k((z))[[u]]$. Their entries after pushing
lie in $\mathbf F_p[[z,u]]$, so they already
have rank $n$ over its fraction field.

\section{A finite coefficient detecting primitivity}\label{sxl09}

We use the same $\eta$ as in
Theorem~\ref{sxjrank09}. In particular it is
zero on the local groups at $X$. We will
produce one $e$, one coset of $P_e$ and one
Laurent coefficient that can be detected at
ordinary moduli.

\subsection{Limits of residual coefficients}

Let $k_{\mathcal U}$ denote the field of sequences in $k$
modulo equality on a member of $\mathcal U$.
Indeed any nonzero class has an inverse by
inverting on a member where the entries are
nonzero and extending by zero elsewhere.
The constant sequences embed $k$ in $k_{\mathcal U}$.
For a sequence of Laurent polynomials or
series with a common lower bound on the
exponents eventually, take the class of the
sequence at each exponent. This yields an
element of $k_{\mathcal U}((z))$. This operation respects
sums and products since for each coefficient
only finitely many indices of summation are
needed with the eventual lower bounds.

Consider distributions $a_i\in\mathcal A_k(C_i)$.
For each $e\ge1$ push them to $k((z))[P_e]$
along $\eta_{e,i}$. Suppose for each fixed $e$
all the resulting Laurent coefficients below
some bound depending on $e$ vanish eventually,
with one member of the filter for the entire
negative tail. Define
\begin{equation}\label{sxllim09}
               \mathcal L_\eta^{\,\rm res}(a_i)
                 \in k_{\mathcal U}((z))[[u]]
\end{equation}
by the coefficient operation just described
on each $P_e$ and the identity
$k_{\mathcal U}((z))[P_e]=k_{\mathcal U}((z))[u]/(u^{p^e})$.
Eventual compatibility between any two
precisions makes this well defined. The
operation respects products and sums and
agrees with \eqref{sxkint09} on sequences
with coefficients in the integral rings
$A_i^0$, followed by the natural inclusion.
For integral rings $k[[z]][[C_i]]$ it still
takes units to units. Indeed the coefficient
of $z^0$ after augmentation is the residue
of each integral unit and gives a nonzero
class in $k_{\mathcal U}$. Thus the resulting series has
nonzero constant coefficient in $u$.
In this paragraph and below all reductions
of distributions modulo the maximal ideal
of $\mathcal W$ retain $z$.

For $v\in X$ the realization $\eta_{e,i}$
is zero on the entire local group eventually
at each $e$. This follows by finite generation
of the maximal local pro-$p$ quotient and
the fixed place comparison. Thus any fixed
distribution from a local group there, pushed
by the local maps to $C_i$ and then along
$\eta_{e,i}$, gives just its augmentation
at the identity eventually. This holds also
for a distribution from the product of the
local abelian pro-$p$ groups at $X$, or a
common quotient. In particular the lower
bound requirement for \eqref{sxllim09} holds
on these data. A unit in the local distribution
algebra gives a nonzero constant in the group
variable since its augmentation is a unit
before reduction.

\subsection{Comparison with the determinants}

Fix the rank $m$, the coefficient ring
$\mathcal W$ and its residue field $k$. At
each number field index use a continuous
representation $x_i:G_i^p\to\GL_m(\mathcal W)$
trivial modulo the maximal ideal. Use
$r_{T_i}$ of \S\ref{sxh09} at that index
with $x_i$ in place of $x$.
At $p$ take forms killing coboundaries obtained
by pushing from the local groups. Assume their
residual augmentations are eventually those
of Theorem~\ref{sxjrank09}, with fixed finite
expressions on the same local elements.
This holds in particular for fixed local
representations and fixed forms. It also holds
for \eqref{sxjadapt09} with fixed generators
regardless of variation of the lifts $x_i$.
Indicate reduction of a distribution by a bar.

\begin{thm}\label{sxlstage09}
Use arbitrary presentations as in
\S\ref{sxh09}. Then the evaluation
\eqref{sxllim09} is defined on the reduced
determinants, and
\begin{equation}\label{sxlstageeq09}
         \mathcal L_\eta^{\,\rm res}
             \big(\overline{\Xi_{T_i}(x_i)}\big)
          = b\,\pi_\eta\overline{\Xi_T(x)}\ne0
                  \quad\text{in } k_{\mathcal U}((z))[[u]]
\end{equation}
for some unit $b$ of $k_{\mathcal U}[[z,u]]$.
Here the right side uses the constant field
inclusion. In particular no convergence of
the characteristic zero representations $x_i$
to $x$ is required.
\end{thm}
\begin{proof}
For $T$ take the common triples of
Lemma~\ref{sxirow09}, and at the ordinary
indices take their approximations, which
give presentations eventually by
Proposition~\ref{sxkgen09}. Use the same
orders of all coordinates and the corresponding
basepoint. Fix lifts for the local evaluations
and use the lifts given by
Lemma~\ref{sxkwords09} at the ordinary indices.
We first prove \eqref{sxlstageeq09} with
$b=1$ for these choices.
On the relation and evaluation rows prior
to applying the local forms, reduction of
the coefficients of $\mathcal W$ gives the
scalar calculation on each of the $m$ copies.
Indeed the representations over $k[[z]][[C_i]]$
are direct sums of the scalar characters
$r_i^0$ extended to this ring, and similarly
at $T$. Both coefficient changes from the
integral rings with coefficients $\mathcal W$
and $\mathbf F_p$ are continuous local. The
free rows therefore agree by the calculation
in Proposition~\ref{sxhpres09}. Thus
\eqref{sxklim09} applies to every component.
On the additional coefficients of the local
forms at each fixed $e$, pushforward followed
by reduction gives exactly the fixed residual
augmentations eventually. This gives the
lower bounds on the Laurent exponents needed
for every entry. Applying \eqref{sxllim09}
to the finitely many sums and products in
the determinant proves the identity with
$b=1$.

All other choices differ at each stage and at
$T$ by integral units, independently of the
local forms by Corollary~\ref{sxhun09}.
The reduced stage units contribute a unit
of $k_{\mathcal U}[[z,u]]$ by the augmentation argument,
and the reduced unit at $T$ has pushforward
in $k[[z,u]]^\times$. This proves the asserted
identity. Theorem~\ref{sxjrank09} gives the
nonvanishing.
\end{proof}

The fixed local maps in this calculation may
be chosen first at the actual places and used
to define the maps at the moving modulus.
Changing these choices requires comparing
the linear forms as well. For example for
scalar $r$ the cocycle identity gives
\[
 h(a g a^{-1})=r(a)h(g)-(r(g)-1)h(a).
\]
After a form killing coboundaries is applied,
this conjugation at a given place multiplies
each of its rows, as elements of the relative
module, by $r(a)$. This applies also after
residual reduction in the theorem, since there
the action is scalar on $m$ copies. Thus varying
such conjugations at $p$ contributes only integral
units in the reduced determinant if the
reduced forms in the original local coordinates
are unchanged. This does not compare local
forms obtained by a change of the underlying
local field.

\subsection{The coefficient criterion}

Let $H_X$ be the product of the abelian
pro-$p$ local groups at the fixed places
of $X$. Use $\iota_i:H_X\to C_i$ for the
map from the local maps. Suppose that at
the ordinary moduli we have distributions
$\theta_i\in\mathcal A_{\mathcal W}(C_i)$
and the comparison
\begin{equation}\label{sxlcmp09}
     \theta_i=a_i\,(\iota_i)_*(c)\,\Xi_{T_i}(x_i),
       \qquad a_i\in\mathcal W[[z]][[C_i]]^\times,
             \quad c\in\mathcal A_{\mathcal W}(H_X)^\times
\end{equation}
eventually, with $c$ fixed. It suffices to
assume this identity on the respective
reductions, with $a_i$ integral units there.
\begin{cor}\label{sxlcoef09}
Under \eqref{sxlcmp09} there are fixed
$e\ge1$, $h\in P_e$ and $b\in\Z$ for which
\begin{equation}\label{sxlcoeff09}
             [z^b][h]\big((\eta_{e,i})_*
                                \overline{\theta_i}\big)\ne0
                       \quad\text{eventually}.
\end{equation}
Here $[h]$ extracts the coefficient at the
group element $h$. If
$\mu\in\mathcal A_{\mathcal R}(C_T)$ for
a commutative complete Noetherian local ring
$\mathcal R$ with residue field $\kappa$ of
characteristic $p$, and the coefficient
$[z^b][h]$ of $(\eta\bmod p^e)_*\bar\mu$ is
the image of the resulting sequence class by
a field map $k_{\mathcal U}\to\kappa$, then $\mu$ is
primitive.
\end{cor}
\begin{proof}
After reduction and push at each $P_e$ the
fixed local unit contributes just its nonzero
residual augmentation eventually. The integral
units have unit limit by the preceding argument.
Thus \eqref{sxlstageeq09} gives a well-defined
nonzero $\mathcal L_\eta^{\,\rm res}
(\overline{\theta_i})$. Some finite projection
is nonzero, and then some entry in the group
basis has a nonzero Laurent coefficient. This
is a nonzero class in $k_{\mathcal U}$ and proves
\eqref{sxlcoeff09}. The map $\eta\bmod p^e$
factors through $C_T/(C_T)_{\rm tors}$ since
$\eta$ takes values in $\Z_p$. Hence the
nonzero coefficient in $\kappa$ proves
primitivity.
\end{proof}

Two remarks on this criterion. First,
$\eta\bmod p^e$ need not be onto.
Put $U=\ker(\eta\bmod p^e)$ and
$U_i=\ker\eta_{e,i}$. The nonzero coefficient
forces $h$ to be in the image eventually and
hence in the image at $T$ by
Lemma~\ref{fintest9}. Choose a representing
sequence of elements above $h$ using the same
lemma and denote its abelian images by $g_i$
and the limiting abelian image by $g$.
Then $\eta_{e,i}(g_i)=h$ eventually, and
$(\eta\bmod p^e)(g)=h$. The coefficient criterion
uses exactly the cosets $g_i U_i$ and $gU$.
For any other representing sequence, membership
in the latter coset is equivalent to eventual
membership in the former by the defining
quotient system.

Second, if \eqref{sxlcmp09} is given only
over a fixed complete Noetherian local
coefficient extension via a local map, the
same coefficient argument applies there with
the extended data. Nonzero residual coefficients
of the image of $\theta_i$ reflect nonzero
coefficients of $\overline{\theta_i}$ by
injectivity of the residue field map.

A useful variant requires no field map on
all sequence classes. Suppose the coefficient
of $\bar\mu$ in question is computed by taking
a second sequence of residue classes, say in
fields $k_{j,i}$ receiving $k$. Use first
$\mathcal U$ on $i$ and then a filter of the
same kind on $j$. Suppose that eventually in
this order the classes are the images of the
coefficients in \eqref{sxlcoeff09}. Then the
class in the iterated field of sequences is
nonzero, since field maps preserve nonzero
elements and the eventual assertion in
\eqref{sxlcoeff09} is independent of $j$.
Any further field map still gives a nonzero
coefficient. In particular this argument works
if the given data at each index before taking
classes are only specified modulo a positive
power of a maximal ideal and the comparison
is equality after residue. Reduction at each
index is well defined on that quotient.
Equivalently the chosen coefficient is
eventually a unit. Adding an element of the
maximal ideal leaves it a unit in a local
quotient, and lifts are units over the
original local ring. One can therefore take
the sequence of inverses on this member of
the filter and extend arbitrarily elsewhere.
The product is one in the ring of sequences
modulo eventual equality and remains one
under every unital map to a nonzero ring.

The assumption on the units in \eqref{sxlcmp09}
cannot be dropped in this proof. For example
multiplication by the varying units $z^i$ in
a Laurent field preserves nonvanishing at each
ordinary index but can carry the constant
sequence $1$ to a sequence with every fixed
coefficient eventually zero. The comparison
\eqref{sxlcmp09} for a prescribed arithmetic
distribution is a separate requirement from
the construction of $\Xi$.

\section{An identity principle for Laurent distributions}\label{sxm09}

We address the analytic step of a comparison
such as \eqref{sxlcmp09} at an ordinary number
field modulus. Suppose the two sides are
interpolated at high cyclotomic conductors,
up to evaluation of a single unit which may
be defined over a larger valued field. We prove
an integral unit identity in the original
coefficient ring. For this purpose one fixed
character and its finite order twists suffice.
The proof uses all primitive roots at each of
an infinite set of conductors. In particular
it can accommodate a larger field with dense
value group.

\subsection{An annulus calculation}

Let $K$ be a complete nonarchimedean valued
extension of $\C_p$, with $|p|=p^{-1}$. Write
$\mathcal O_K=\{a:|a|\le1\}$. By a bounded
Laurent series converging near the outer
boundary we mean
\begin{equation}\label{sxmover09}
       F(z)=\sum_{j\in\Z}a_j z^j,\qquad
       M=\sup_j|a_j|<\infty,\qquad
       |a_j|r^j\longrightarrow0\quad(j\to-\infty)
\end{equation}
for some $0<r<1$. It converges on
$r\le |z|<1$, and we write
$M_s(F)=\sup_j |a_j|s^j$ for $r\le s\le1$.
Such series are closed under addition and
multiplication, using the larger of two
possible inner radii. For products at each
$j$ the convolution converges since one index
tends to $-\infty$ at either end and both
series have bounded coefficients. For two
such series $F,G$ we have
$M_1(FG)\le M_1(F)M_1(G)$. After weighting coefficients by $r^j$,
both coefficient sequences tend to zero at
both ends, so the same holds for the convolution.
Indeed outside the sum of two finite sets of
indices each product contains a factor from
one of the small tails. Evaluation in the
annulus is multiplicative by the same argument,
or by Laurent polynomial truncation in the
norm at the radius of evaluation.

\begin{lem}\label{sxmann09}
Suppose \eqref{sxmover09} holds and $F(\alpha)=0$
at distinct points $r<|\alpha|<1$ with
$|\alpha|\to1$ and the product of their absolute values tending to
zero over finite subsets. Then $F=0$. In
particular it suffices to have
$F(\zeta-1)=0$ for all primitive $p^{2n}$th
roots of unity $\zeta$ for infinitely many $n$.
\end{lem}
\begin{proof}
For a single zero $\alpha$ put
\[
     b_j=\sum_{l>j} a_l\alpha^{l-1-j}
         =-\sum_{l\le j}a_l\alpha^{l-1-j}.
\]
The equality follows by multiplying
$F(\alpha)=0$ by $\alpha^{-1-j}$. Then
$b_{j-1}-\alpha b_j=a_j$, so the series
$G$ with coefficients $b_j$ satisfies
$F=(z-\alpha)G$. The first formula gives
$|b_j|\le M$, and the second gives
\[
       |b_j|r^j\le |\alpha|^{-1}
                            \sup_{l\le j}|a_l|r^l
\]
since $(r/|\alpha|)^{j-l}\le1$ there.
This proves the required decay for $G$ and
$M_r(G)\le M_r(F)/|\alpha|$.

Fix $r<s<1$, discard finitely many points
so all satisfy $s<|\alpha|$, and divide in
succession at finitely many distinct remaining
zeros. Each is still a zero after division at
the earlier points. Write $D$ for the product
of their absolute values and $H$ for the last
quotient. Then $M_1(H)\le M$ and
$M_r(H)\le M_r(F)/D$. Writing $s=r^\theta$
for $0<\theta<1$, each coefficient separately
gives
\[
         M_s(H)\le M_r(H)^\theta M_1(H)^{1-\theta}.
\]
Since $M_s((z-\alpha)G)\le|\alpha|\,M_s(G)$
for every such series $G$ when $s<|\alpha|$,
multiplying back the factors gives
\[
            M_s(F)\le
                  D^{1-\theta}M_r(F)^\theta M^{1-\theta}.
\]
Taking $D\to0$ proves the assertion.

Let $a\ge1$. Then $|1-\zeta|$ is the same for
all primitive $p^a$th roots $\zeta$. Indeed
taking a positive integer power does not
increase that distance, and each primitive
root is a power of any other. Evaluating
$\sum_{j=0}^{p-1}X^{jp^{a-1}}$ at $1$ gives
\[
   \prod_{\zeta}(1-\zeta)=p,
\]
the product over the primitive $p^a$th roots.
Thus $|1-\zeta|=p^{-1/(p^{a-1}(p-1))}$ and
$\prod_\zeta|1-\zeta|=p^{-1}$. This proves the
last statement.
\end{proof}
\subsection{A bounded coefficient retraction}

Let $\mathcal O$ be the valuation ring in a
complete discretely valued subfield $D$ of
$\C_p$ containing $\Q_p$. We use the absolute
value induced by $\C_p$. If $K$ is as above,
then for every $a\in\mathcal O_K^\times$ there
exists a $D$-linear map
\begin{equation}\label{sxmret09}
           s:K\to D,\qquad s(1)=1,\qquad
        |s(y)|\le |y|\quad(y\in K),\qquad |s(a)|=1 .
\end{equation}
Indeed, if the residue of $a$ is in the residue
field of $D$, any such contraction fixing $D$
preserves this residue, by subtracting a lift.
Otherwise $1,a$ give linearly independent
residues. Then $|x+y a|=\max(|x|,|y|)$ for
$x,y\in D$, by scaling by a coefficient of
largest absolute value and reducing. The map
$x+y a\mapsto x+y$ therefore has all the
required properties on this subspace.

To extend a contraction $s$ from a subspace
$V$ by one vector $b\notin V$, the possible
values for $s(b)$ must lie in every closed
ball in $D$ with centre $s(v)$ and radius
$|b-v|$, $v\in V$. These conditions also
suffice by scaling any nonzero coefficient
of $b$. The balls are nested since the
distance between any two centres is at most
the larger radius by the contraction on $V$.
A nested family of such balls has nonempty
intersection. Indeed if their radii have
positive infimum then, replacing the radii
by the largest values of $|D^\times|$ below
or equal to them, discreteness gives a
smallest ball.
If the infimum is zero, take a sequence of
balls with decreasing radii tending to zero.
The centres converge by completeness, and
their limit belongs to every ball. This proves
extension by one vector. A union along a
chain preserves linearity and the estimate,
so a maximal extension exists by Zorn's lemma
and has domain all of $K$. This proves
\eqref{sxmret09}. In particular the restriction
to $\mathcal O_K$ is $\mathcal O$-linear and
preserves convergent sums.

\subsection{Integral measures and integration of characters}

Let $C$ be a finitely generated abelian
pro-$p$ group and write
\[
        A_{\mathcal O}=\mathcal O[[z]][[C]],
         \qquad B_{\mathcal O}=\mathcal A_{\mathcal O}(C).
\]
Write also
\[
      D_K^0(C)=\varprojlim_U\mathcal O_K[C/U],
        \qquad A_K^0(C)=
             \varprojlim_U\mathcal O_K[[z]][C/U],
\]
with $U$ open. In these two definitions the
coefficient ring need not be Noetherian.
Every $c\in D_K^0(C)$ integrates continuous
functions $f:C\to K$. For a locally constant
function use the finite sum of the values
against the coefficients on a quotient through
which $f$ factors. It is independent of that
quotient, and
$|\int_C f\,dc|\le\sup_{g\in C}|f(g)|$. For continuous functions
use uniform approximation by locally constant
functions and completeness. Such approximations
exist by compactness, using finite coset covers
and a common refinement by a finite quotient.

In particular $\int_C\chi(g)\,dc(g)$ is defined
for every continuous character $\chi:C\to
\mathcal O_K^\times$, and
$\int_C\chi\,d(cc')=\int_C\chi\,dc\int_C\chi\,dc'$
for $c,c'\in D_K^0(C)$. Indeed integration against a convolution
is integration of $f(gh)$ against the two
measures successively, first on functions
constant on finite cosets by finite summation,
then on continuous functions by the bound.
If a coefficient algebra maps by a ring map
into $K$ with all image norms bounded by a
single constant, its whole image is in
$\mathcal O_K$, by applying the bound to
positive integer powers. Thus a unit in its
inverse limit of finite group rings gives a
unit in $D_K^0(C)$, and these integrals are
the limits of the finite sums with the given
coefficient map.

Fix continuous characters
\[
         \psi:C\to\mathcal O^\times,\qquad
                      \ell:C\to\Z_p
\]
with $\ell$ additive. For $c\in D_K^0(C)$ define
the element $U(c)\in A_K^0(C)$ by giving its
coefficient at $h\in C/V$ as
\[
             \int_{g\bmod V=h}
                     \psi(g)(1+z)^{\ell(g)}\,dc(g).
\]
Integrate coefficientwise. Every binomial
coefficient is continuous and integral on
$\Z_p$ by approximation by nonnegative
integers. This construction respects projection
in $V$ and is a unital ring homomorphism.
Indeed multiplying two integrands gives the
integrand on the product, by the binomial
identity first on nonnegative integers then
by continuity, and one uses finite convolution
at each nonnegative degree in $z$. In
particular $U(c)$ is a unit whenever $c$ is.
For any finite quotient $P=C/V$, character
$\tau:P\to\C_p^\times$ and $p$-power root of
unity $\zeta$ it follows that
\begin{equation}\label{sxmev09}
       U(c)_P(\tau)\big|_{z=\zeta-1}
            =\int_C \psi(g)\tau(\bar g)
                                   \zeta^{\ell(g)}\,dc(g).
\end{equation}
Here the character is applied linearly to
the group basis. The series in $z$ converges
uniformly in $g$ at this argument since the
binomial coefficients are bounded by one.
Thus one may integrate term by term, and the
last power has the indicated value by continuity
from integer exponents.

For $a\in B_{\mathcal O}$ let
$\operatorname{tw}_\psi a$ be the distribution
obtained by multiplying the measure by $\psi$.
In detail, at coefficient precision
$\mathfrak m_{\mathcal O}^j$, take a finite
quotient refining the desired quotient and
on which $\psi$ modulo that precision factors.
Such a quotient exists by continuity and
compactness. Multiply each Laurent coefficient
series by the corresponding value of $\psi$
and sum over the fibres. The result is
compatible under further refinement and in
$j$, and preserves products by the character
law. This gives an automorphism both of
$B_{\mathcal O}$ and of its subring
$A_{\mathcal O}$, with inverse the twist
by $\psi^{-1}$. Write
\[
                   a(\psi\tau)=(\operatorname{tw}_\psi a)_P(\tau).
\]
It is a Laurent series with bounded coefficients
in $\C_p$ tending to zero at the negative end.
This last assertion alone does not ensure
convergence at $\zeta-1$. We use
\eqref{sxmover09} for that purpose.
For $y\in L_{\mathcal O}$ the
condition \eqref{sxmover09} is equivalent to
an expansion
\begin{equation}\label{sxmexp09}
         y=\sum_{j\ge0} b_j(z) z^{-c j-m},\qquad
    b_j\in\varpi^j\mathcal O[[z]],\quad c,m\ge0
\end{equation}
with integers $c,m$ and a uniformizer $\varpi$.
The sum is taken at every coefficient precision.
Indeed such an expansion gives convergence at
every radius $r<1$ sufficiently near one since
$|\varpi|r^{-c}<1$. In the norm $M_r$ the tail
from index $j$ on is bounded by
$r^{-m}(|\varpi|r^{-c})^j$, which gives the
required decay at the negative end. In the
other direction take $c\ge1$ with
$r^c<|\varpi|$. For $N$ sufficiently large
the coefficient $a_{-N}$ satisfies
$|a_{-N}|\le r^N$. Choose $m$ large enough
that
\[
               |a_{-N}|\le
                  |\varpi|^{\lceil(N-m)/c\rceil}
                      \qquad(N>m).
\]
For example it suffices to have $r^m\le|\varpi|$
and the preceding coefficient bound beyond $m$.
Assign all exponents at least $-m$ to $b_0$
after the indicated shift and assign $-N$
for $N>m$ to $b_j$ with $j=\lceil(N-m)/c\rceil$.
This gives \eqref{sxmexp09}. In particular its
termwise evaluation sufficiently close to the
outer boundary is independent of the expansion.
\subsection{From evaluations to an integral unit}
\sectionopening{In this subsection, we show that the character evaluations imply $a=vb$ for an integral unit $v$ (Theorem~\ref{sxmid09}).}

\begin{thm}\label{sxmid09}
Use $\mathcal O,C,\psi,\ell,K$ as above. Take
$a,b\in B_{\mathcal O}$ and a unit
$c\in D_K^0(C)^\times$. Suppose for every
finite order continuous character
$\tau:C\to\C_p^\times$ the two series
$a(\psi\tau), b(\psi\tau)$ satisfy
\eqref{sxmover09}, and for all sufficiently
large $n$ and all primitive $p^{2n}$th roots
$\zeta$ we have
\begin{equation}\label{sxmfid09}
 a(\psi\tau)(\zeta-1)=
       \left(\int_C\psi(g)\tau(g)
                 \zeta^{\ell(g)}\,dc(g)\right)
                      b(\psi\tau)(\zeta-1).
\end{equation}
The threshold on $n$ may depend on $\tau$.
Then there is a unit $v\in A_{\mathcal O}^\times$
such that
\[
                              a=v b .
\]
\end{thm}
\begin{proof}
For each $\tau$ apply \eqref{sxmev09} over
a finite quotient $P$ through which it factors.
The difference between $a(\psi\tau)$ and
$U(c)_P(\tau)b(\psi\tau)$ satisfies
\eqref{sxmover09} by the product assertion.
By Lemma~\ref{sxmann09} it vanishes
identically, so
$a(\psi\tau)=U(c)_P(\tau)b(\psi\tau)$
coefficientwise.
Now take all characters of $P$. Fourier
inversion over $K$ gives, coefficient by
coefficient,
\begin{equation}\label{sxmproj09}
     (\operatorname{tw}_\psi a)_P=
            U(c)_P(\operatorname{tw}_\psi b)_P .
\end{equation}
Indeed $P$ is a product of cyclic $p$-groups,
by the decomposition in the proof of
Lemma~\ref{kzmprim09}. Each cyclic coordinate
has a full group of characters given by the
corresponding roots in $\C_p$. The geometric
sum gives $\sum_\tau\tau(g)\tau(h)^{-1}=|P|$
if $g=h$ and $=0$ otherwise.
Division is in $K$ of characteristic zero.
The products in \eqref{sxmproj09} are well
defined even without a common inner radius
for different quotients, since $U(c)_P$
has integral nonnegative coefficients and the
negative Laurent tails tend to zero.

Let $a_0$ be the constant coefficient after
augmenting $U(c)$. It is a unit of
$\mathcal O_K$ since $U(c)$ is invertible.
Choose $s$ in \eqref{sxmret09} with $a_0$
in place of $a$. Apply it coefficientwise to
\eqref{sxmproj09}. The left side is fixed
and on the right side $s$ acts only on
$U(c)_P$, since it is $\mathcal O$-linear,
continuous and the other coefficients lie in
$\mathcal O$. These images for all $P$ are
compatible with projection by additivity,
so together give an element $V$ of
$A_{\mathcal O}$. Its constant coefficient
at augmentation is $s(a_0)$, a unit. Hence
$V$ is a unit by the local ring description
in \S\ref{sxh09}. We have
$\operatorname{tw}_\psi a=V\operatorname{tw}_\psi b$.
Apply the inverse twist to prove the theorem
with $v=\operatorname{tw}_{\psi^{-1}}V$.
\end{proof}
\subsection{Descent of a common local factor}

There is a second coefficient change when
the local unit is defined over an extension.
Let $\mathcal O'\supseteq\mathcal O$ be the
valuation ring of another complete discretely
valued subfield of $\C_p$ extending $D$, and
assume the induced residue field map is
surjective. This holds, for example, if the
residue field of $\mathcal O$ is algebraically
closed and $\operatorname{Frac}(\mathcal O')$
is finite over $D$. Indeed any residue elements
linearly independent over the smaller residue
field have lifts linearly independent over
$D$, by scaling a putative relation before
reduction. The residue extension is therefore
finite in that case.

\begin{prop}\label{sxmloc09}
Let $H$ be a finitely generated abelian
pro-$p$ group with continuous homomorphisms $\iota_i:H\to C_i$
to such groups, now using an arbitrary index
set. Write $A_{\mathcal O}(C_i),B_{\mathcal O}(C_i)$
for the rings above with the group specified.
Suppose $a_i,b_i\in B_{\mathcal O}(C_i)$
satisfy over $\mathcal O'$ the identities
\[
       a_i=v_i\,(\iota_i)_* c\, b_i,\qquad
       v_i\in A_{\mathcal O'}(C_i)^\times,\qquad
       c\in B_{\mathcal O'}(H)^\times.
\]
Then there are identities of the same form
over $\mathcal O$, with one unit over $H$
for all $i$.
\end{prop}
\begin{proof}
Restrict a map of \eqref{sxmret09} fixing $D$
to $\mathcal O'$. Since all residues come
from $\mathcal O$, this restriction preserves
residues by subtracting lifts and using the
norm estimate. Apply it coefficientwise on
the two rings. The maps are additive, commute
with pushforward and respect multiplication
by elements defined over $\mathcal O$. Indeed
all group sums at any required quotient are
finite after using the inverse image quotient,
and at a fixed Laurent exponent the convolution
terms tend to zero in both directions, so the
linear contraction commutes with the sums.
The same bound preserves the negative tail
condition. The maps send units to units in
both rings by the two augmentation criteria, at
$z=0$ in $A$ and after Laurent reduction in $B$.

First move $v_i^{-1}$ to the left side with
$a_i$. Then the coefficientwise map gives
\[
             s(v_i^{-1}) a_i=(\iota_i)_*s(c)\,b_i.
\]
The required units are $s(v_i^{-1})^{-1}$
and $s(c)$, with no multiplicativity assertion
about $s$.
\end{proof}

For only the nonvanishing criterion in
Corollary~\ref{sxlcoef09}, the common residue
field hypothesis in this last proposition can
be dispensed with by applying that criterion after
extension and reflecting nonzero residue
coefficients.

\section{A one-sided character and its Euler product}\label{sxn09}

We construct the characters needed in
Theorem~\ref{sxmid09} in the ordinary number
fields used here. The point of a one-sided
weight is that we can work at a single positive
integer, keeping an absolutely convergent Euler
product at zero for all finite order twists.

\subsection{The two choices at the inert prime}

Let $E$ again denote the number field under
consideration, containing the imaginary
quadratic field $E_0$ in which $p$ is inert.
This is the second imaginary quadratic field
in the auxiliary construction. Fix one of
the two embeddings $\sigma_0:E_{0,p}\to\C_p$.
At every $v\mid p$ of $E$ use the embeddings
$\sigma:E_v\to\C_p$ restricting to $\sigma_0$
on $E_{0,p}$. The other choice of $\sigma_0$
selects the complementary embeddings. We say
a character has weight $k$ on the chosen side
and zero on the other if on a sufficiently
small open group of local units at every
$v\mid p$ it satisfies
\begin{equation}\label{sxnsides09}
          \psi(\operatorname{rec}_v u)=
                 \prod_{\sigma|_{E_{0,p}}=\sigma_0}
                                \sigma(u)^k.
\end{equation}
We use geometric reciprocity, taking a
uniformizer to geometric Frobenius on
unramified extensions. This convention is
used both for the local factors and the
finite ideles of \eqref{idele9}.
\begin{prop}\label{sxnone09}
For every sufficiently divisible positive
integer $k$ there is a character $\psi$ on
the maximal abelian pro-$p$ Galois group of
$E$ unramified off $p$, with values in
$1+p\,\sigma_0(\mathcal O_{E_{0,p}})$. It
satisfies \eqref{sxnsides09} on all local
units, and the values at geometric Frobenius
outside $p$ are algebraic over $\Q$ and have
absolute value $(\Nm v)^{-k/2}$ under every
complex embedding. The same character works
at every fixed larger modulus by pullback.
The weight formula is preserved on sufficiently
small local units by every finite order
continuous twist.
\end{prop}
\begin{proof}
Let $h$ denote the class number of $E_0$,
finite by \cite[Theorem~4.4]{MilANT}.
The units of $E_0$ form a finite group since
each has complex absolute value one and the
integer ring is a lattice in $\C$. Take
$k=h m$ with $m$ divisible by the order
of this unit group and by $p^2-1$.

For a finite idele $a$ of $E$ let $b$ be
its norm idele of $E_0$, so each $b_w$ is
the product of the local norms at $v\mid w$.
Let $\mathfrak b$ have exponent
$\operatorname{ord}_w b_w$ at $w$ with
valuations normalized to be one on local
uniformizers. Choose $\alpha\in E_0^\times$
with $\mathfrak b^h=(\alpha)$. Define
\begin{equation}\label{sxnide09}
                  \psi(a)=
                    \sigma_0\big(b_p^h/\alpha\big)^m .
\end{equation}
The quotient inside $\sigma_0$ is a local
unit by the equality of the $p$-valuations.
The integer $m$ removes the ambiguity from
the choice of generator, so the formula is
multiplicative. It also kills the residue
unit group of order $p^2-1$, giving the
asserted range. The formula is continuous
since $\mathfrak b$ is locally constant.
On a principal idele $a$ the ideal generator
can be chosen to be $N_{E/E_0}(a)^h$, and
then the quotient is one. Local units away
from $p$ are killed.

The target is pro-$p$ since its successive
congruence quotients are finite $p$-groups.
Thus \eqref{idele9}, applied at each finite
precision with a sufficiently large power
exponent, gives the required continuous Galois
character. The reciprocity hypotheses there
hold since $E$ is totally imaginary, and we
have just checked the principal idele and
unramified conditions. For a unit at $v\mid p$
we may take $\alpha=1$. Equation \eqref{sxnide09}
then gives
$\sigma_0(N_{E_v/E_{0,p}}u)^k$, which is
\eqref{sxnsides09} by the determinant formula
for the norm, since a finite extension in
characteristic zero is separable. The same
calculation after precomposition with a local
norm uses all embeddings of the new field
above the same $\sigma_0$, by transitivity of
the norm. If conjugate local coordinates are
used one must transport the embedding with
them as in \S\ref{oneseed9}. A finite order
continuous character is trivial on some open
neighbourhood of one, giving the assertion
about twists.
For a prime $v\nmid p$ over $w$ take the
idele of a uniformizer at $v$. Then $b_p=1$
and $\mathfrak b=\mathfrak p_w^{f(v/w)}$,
where $f(v/w)$ is the residue degree. Indeed
the valuation of the determinant of multiplication
by the uniformizer on the integer module of
$E_v$ over $\mathcal O_{E_{0,w}}$ is the
length of the cokernel, by diagonalization
over the discrete valuation ring. This cokernel
is the residue field at $v$ and has length
$f(v/w)$. Thus $\alpha$ generates an integral
ideal of absolute norm $(\Nm v)^h$. The
absolute value squared of either complex
embedding of $\alpha$ is this norm, again
by the determinant on the integer lattice.
Since the Frobenius value is
$\sigma_0(\alpha)^{-m}$, the asserted absolute
value follows.
\end{proof}

\subsection{The common partial value}

Take a fixed finite modulus $S$ containing
all places over $p$ and write $C=C_S$.
Use the character of Proposition~\ref{sxnone09}
on $C$ with $k\ge20$ even and sufficiently
divisible. Let $\ell=\log_p\epsilon$ on $C$
as in \S\ref{sxe09}, using $\mu_p\subset E$.
For any finite character $\tau$ of $C$ and
primitive $p^{2n}$th root $\zeta$ set
\begin{equation}\label{sxnchi09}
             \chi(g)=\psi(g)\tau(g)\zeta^{\ell(g)} .
\end{equation}
Here and below these finite characters are
continuous. They have $p$-power order by the
pro-$p$ hypothesis, and so reduce to one in
a residue field of characteristic $p$, since
$X^{p^a}-1=(X-1)^{p^a}$ in that field.
Recall the field isomorphism
$\iota:\overline{\Q}_p\to\C$ chosen for
the weights, and use its inverse from $\C$
to $\overline{\Q}_p\subset\C_p$. Define
\begin{equation}\label{sxnpartial09}
      L_S(\chi)=\iota^{-1}\left(
           \prod_{v\notin S,\ v\ {\rm finite}}
              (1-\iota(\chi(\phi_v)))^{-1}\right).
\end{equation}
All the Frobenius values belong to
$\overline{\Q}_p$ by Proposition~\ref{sxnone09}.
Their complex absolute values are
$(\Nm v)^{-k/2}$, since both twists have
finite order. They sum absolutely for $k>2$,
by comparison with
$[E:\Q]\sum_{l\ge2}l^{-k/2}$ using at most
$[E:\Q]$ primes over each rational prime and
$\Nm v\ge l$ above $l$. Thus every factor is
defined and the product converges absolutely
to a nonzero complex value. For example use
$|\log(1-x)|\le2|x|$ for $|x|\le1/2$ and
exponentiate the convergent sum for the
tail. In particular the partial value is
uniquely determined by the Euler product.
Only after taking the product do we apply
$\iota^{-1}$. No continuity of a field
isomorphism between these two valued fields
is used.
The twisting characters here exhaust finite
twists of the prescribed weight, and the
weight also determines a character up to a
finite twist among continuous $\C_p^\times$-valued
characters of $C$ satisfying \eqref{sxnsides09}.
Indeed the ratio to $\psi$ kills open subgroups
of the local units at $p$. At any fixed tame
member of $S$ the image of the units in $C$
is finite by the local calculation in
\S\ref{sxd09}. Hence the image of the product
of all local units under the ratio is finite.
Modulo that product only the ordinary ideal
class group remains in the finite ideles.
Equivalently, in \eqref{idele9} after quotienting
out by all unit images the size is bounded by
the class number independently of the power,
so this quotient of $C$ is finite. Thus the
ratio has finite image.

For the evaluation at any individual $\psi\tau$
one need only adjoin finitely many roots of
unity to a coefficient field containing the
values of $\psi$. Equivalently, when computing
the Fourier inversions of Theorem~\ref{sxmid09}
one may work directly in $\C_p$, keeping the
untwisted coefficients in the original ring.
All the characters used in \eqref{sxnchi09}
are principal units in the sense of reduction
at its maximal ideal.
If $D$ is complete discretely valued inside
$\C_p$ and $D'$ is a finite extension there,
then $D'$ is complete discretely valued for
the induced norm. For any $0\ne a\in D'$,
in a polynomial relation of degree at most
$[D':D]$ for $a$ at least two terms of largest
absolute value tie. Thus a power of $|a|$
of exponent between one and $[D':D]$ is in
$|D^\times|$. The value group of $D'$ lies
in the group of $[D':D]!$th roots of this
discrete group. For completeness, build a
basis one vector at a time. A complete
subspace $V$ is closed and the distance
from a new vector $x$ to $V$ is positive.
For $b\in D$ and $y\in V$,
$|y+bx|\ge |b|\operatorname{dist}(x,V)$.
Thus a Cauchy sequence in $V+D x$ has
Cauchy last coordinates and then Cauchy
$V$-components, proving the induction.

\section{The arithmetic comparison needed at rank one}\label{sxo09}

We spell out how two interpolation calculations
would suffice for the fixed-modulus comparison.
They involve different objects. One starts
from a sum over ideal classes, the other from
a relative determinant. We prove the passage
from those calculations to the uniformity of
the local factor and to a coefficient surviving
at a moving modulus. The interpolation formulas
in this section are hypotheses.

\subsection{Normalization of the two evaluations}

Use $E,E_0,\sigma_0,k,\psi$ of
\S\ref{sxn09}. Let $X$ consist of all places
above $p$ and finitely many fixed tame places,
at least one, and let $S$ run through the
ordinary finite moduli containing $X$. Write
$H_X$ for the product of the local abelian
pro-$p$ groups at $X$, and $J_S$ for
pushforward of distributions along the
continuous local map $H_X\to C_S$. Use
$\mathcal O\subseteq\mathcal O'$ as in
Proposition~\ref{sxmloc09}, with the values
of $\psi$ in $\mathcal O^\times$. For example
these rings may have algebraically closed
residue field and the larger fraction field
may be finite over the smaller one. Take
distributions
\[
      \Theta_S,\ \Xi_S\in B_{\mathcal O}(C_S).
\]
In the intended application $\Theta_S$ is
obtained from a rank-one arithmetic operator
and $\Xi_S$ from the relative determinant of
the trivial representation with prescribed
local conditions and universal twists. For
the comparison alone they can be arbitrary.
Fix a nonzero period $\Omega\in\C_p$ and put
\[
      \Gamma_k=
       \left(\frac{(k-1)!}{\Omega^k}\right)^{[E:E_0]},
          \qquad w=|\mu(E)|.
\]
Here $\mu(E)$ is the group of roots of unity,
finite since each element has degree at most
$[E:\Q]$ and all its conjugates have absolute
value one. Its monic minimal polynomial over
$\Q$ therefore has bounded integer coefficients.
In particular $w$ is a positive integer, and
$p\mid w$ in the present setting.

For each $\tau:C_S\to\C_p^\times$ of finite
order use the notation in \S\ref{sxm09}.
All assertions at roots below are to hold for
all sufficiently large $n$ and all primitive
$p^{2n}$th roots $\zeta$, with
$\chi=\psi\tau\zeta^\ell$ as in
\eqref{sxnchi09}. The thresholds can depend
on $S,\tau$. The scaling factor
$\lambda_{n,\chi}\in\C_p^\times$ is common
to the two calculations at each such $\chi$.
Here the subscript $\chi$ includes its
presentation by $\tau,\zeta$ whenever
the scaling factor uses that data.

\topic{Ideal class calculation.}
Suppose there are units $U,G\in
B_{\mathcal O}(H_X)^\times$, independent of
$S$, and for each $S$ units $d_S,c_S\in
\mathcal O^\times$ independent of the
characters. For each $\tau$ take a list of
Laurent series $F_{a,\tau}$ indexed by a
finite set $I_S$ of ideal class representatives,
and suppose
\begin{equation}\label{sxoclass09}
          w c_S\,\Theta_S(\psi\tau)=
                             \sum_{a\in I_S} F_{a,\tau}.
\end{equation}
Here $F_{a,\tau}$ are Laurent series over
$\C_p$ with bounded coefficients, negative
coefficients tending to zero, multiplied by the usual
Laurent convolution. Their product
is well defined, as truncating the negative
tails gives uniform approximations in the
supremum of coefficient norms and the product
satisfies the corresponding norm bound.
For each $a$ require
\[
        P_{a,\tau}=J_S(U)(\psi\tau) F_{a,\tau},
               \qquad Q_\tau=J_S(G)(\psi\tau)
\]
to satisfy \eqref{sxmover09}. Assume there
are scalars $D_{a,n,\chi},Z_{a,n,\chi}\in\C_p$
such that
\begin{align}
      \lambda_{n,\chi} P_{a,\tau}(\zeta-1)
                    &=D_{a,n,\chi},\label{sxocube09}\\
      d_S D_{a,n,\chi}
                    &=w\Gamma_k Z_{a,n,\chi},\label{sxounf09}\\
      Q_\tau(\zeta-1)\sum_{a\in I_S} Z_{a,n,\chi}
                    &=L_S(\chi).\label{sxotate09}
\end{align}
Thus \eqref{sxocube09} compares each class
piece with an evaluation on a classical
test function, \eqref{sxounf09} expresses
that value by the corresponding series, and
\eqref{sxotate09} joins those series into
the Euler product. These conditions require
convergence of $P_{a,\tau}$ and $Q_\tau$
for evaluation. We do not evaluate a Laurent
unit at $\zeta-1$ merely because it is a unit.
\topic{Determinant calculation.}
Suppose there is one $\beta\in
B_{\mathcal O'}(H_X)^\times$ for all $S$.
For each $S$ take
\[
          v_S\in A_{\mathcal O'}(C_S)^\times,
                 \qquad c\in D_K^0(C_S)^\times
\]
for a complete nonarchimedean valued extension
$K$ of $\C_p$. The symbols $K,c$ here can
depend on $S$, but at that modulus use the
same measure $c$ for all $\tau,n,\zeta$.
Put
\[
                R_\tau=
            (v_S J_S(\beta)\Xi_S)(\psi\tau).
\]
Require \eqref{sxmover09} for $R_\tau$ and
assume
\begin{equation}\label{sxodet09}
      \Gamma_k L_S(\chi)=
       \left(\int_{C_S}\chi(g)\,dc(g)\right)
                     \lambda_{n,\chi}\,R_\tau(\zeta-1).
\end{equation}
This is an equality in $K$, using its valued
embedding of $\C_p$ for both sides.
In particular a mere family of nonzero
scalar ratios depending on the character
is insufficient. The multiplier here must
come from a bounded measure with bounded
integral inverse in the stated normalization.

\begin{thm}\label{sxocomp09}
Under the two calculations just stated there
is one $b\in B_{\mathcal O}(H_X)^\times$
and for each $S$ there is
$u_S\in A_{\mathcal O}(C_S)^\times$ with
\begin{equation}\label{sxotheta09}
                     \Theta_S=u_S J_S(b)\Xi_S.
\end{equation}
\end{thm}
\begin{proof}
Over $\mathcal O'$ take the pair of
distributions
\[
         a=w\,c_S d_S J_S(G U)\Theta_S,
               \qquad b'=w\,v_S J_S(\beta)\Xi_S .
\]
For the first series at $\psi\tau$, use
\eqref{sxoclass09} to obtain
\[
                   a(\psi\tau)
                 = d_S Q_\tau\sum_{a'\in I_S} P_{a',\tau}.
\]
In particular the series satisfies
\eqref{sxmover09}, by the finite sum and
product argument. The second series equals
$w R_\tau$ and satisfies the same convergence
condition. At all sufficiently large conductors
for this $\tau$, equations
\eqref{sxocube09}--\eqref{sxotate09} give
\begin{align*}
  \lambda_{n,\chi}\,a(\psi\tau)(\zeta-1)
    &=Q_\tau(\zeta-1)
                      \sum_{a'\in I_S} d_S D_{a',n,\chi}\\
    &=w\Gamma_k L_S(\chi).
\end{align*}
The right side is the product of
$\lambda_{n,\chi}\,b'(\psi\tau)(\zeta-1)$
with the integral in \eqref{sxodet09}.
Cancel the nonzero $\lambda_{n,\chi}$ in $K$.
This proves \eqref{sxmfid09}, so by
Theorem~\ref{sxmid09} we have $a=v b'$
for some $v\in A_{\mathcal O'}(C_S)^\times$.
Multiplication by $w$ on $B_{\mathcal O'}(C_S)$
is injective, since it is so on every Laurent
coefficient in $\mathcal O'$ at each finite
quotient. Cancelling $w$ gives
\[
            \Theta_S=
             (c_S d_S)^{-1} v v_S\,
                  J_S\big((GU)^{-1}\beta\big)\Xi_S .
\]
The first three factors give an integral unit.
The factor inside $J_S$ is independent of
$S$. Apply Proposition~\ref{sxmloc09} to
obtain \eqref{sxotheta09} simultaneously over
$\mathcal O$.
\end{proof}

\begin{cor}\label{sxomove09}
In addition suppose that $\Xi_S$ is the
determinant of \S\ref{sxh09} for $x=1$
of rank one at every ordinary modulus $S$,
with the same local forms at $p$ pushed from
the local groups. Suppose the forms kill
coboundaries and satisfy the unit minor
condition in Corollary~\ref{sxgtest09}.
Then, starting at any $M$ of \S\ref{sxe09}
over this $X$, one can reach a moving
modulus $T$ by visible steps for which
a fixed coefficient of the residual
$\Theta_{T_i}$ on a finite quotient as in
\eqref{sxlcoeff09} is nonzero eventually.
Any distribution at $T$ with this residual
coefficient comparison as in
Corollary~\ref{sxlcoef09} is primitive.
\end{cor}
\begin{proof}
The residual independence follows by
Corollary~\ref{sxgtest09}, and invariance
under the matrix algebra is automatic in
rank one. Apply Theorem~\ref{sxjrank09}
and choose ordinary representatives of the
resulting $T$. Then \eqref{sxotheta09}
is exactly \eqref{sxlcmp09} at these ordinary
moduli. Apply Corollary~\ref{sxlcoef09}.
\end{proof}
For this last conclusion it would suffice to
give the two calculations over one fixed
coefficient extension and use reflection of
residual nonzero entries. Neither
\eqref{sxodet09} nor the ideal class calculation
follows from the primitivity of the relative
determinant. In particular the explicit forms
\eqref{sxjadapt09} can be used here only if
the value identity is established for them,
or the required forms are identified separately.

\section{The Tate integral in the ideal class calculation}\label{sxp09}

We prove \eqref{sxotate09} for the explicit
series of rank-one Fourier integrals below.
In particular we construct the required local
unit independently of the modulus $S$. The
auxiliary rational prime will be denoted by
$j$ and is distinct from $p$. It may be
ramified in $E$. Suppose $X$ contains the
set $J$ of all places above $j$ and that
$\mathcal O$ contains the $j$th roots of
unity. All other conventions are those of
\S\ref{sxo09}.

\subsection{The local integrals}

Choose compatible primitive $j^a$th roots of
unity $\xi_a\in\overline{\Q}_p$, $a\ge1$,
with $\xi_{a+1}^j=\xi_a$. Use the additive
character $e_j$ on $\Q_j$ trivial on $\Z_j$
and sending $j^{-a}$ to $\xi_a$. This is
well defined since each element modulo
$\Z_j$ is an integer multiple of some
$j^{-a}$ and the choices are compatible.
Its kernel is exactly $\Z_j$. Given a
character $e$ of $\Q$ with kernel precisely
the rationals of denominator prime to $j$,
take $\xi_a=e(j^{-a})$. This gives
$e_j|_{\Q}=e$, since the difference of each
rational and a suitable multiple of $j^{-a}$
belongs to that kernel. At $v\in J$
put
\[
         e_v(x)=e_j\big(\tr_{E_v/\Q_j}x\big).
\]
Here $\tr$ denotes the field trace. The
product over $J$ at a diagonal element
of $E$ is $e_j$ of the rational trace,
by scalar extension in the multiplication
matrix and the product decomposition of
$E\otimes_{\Q}\Q_j$.
Indeed the Chinese remainder maps on
$\mathcal O_E/j^a\mathcal O_E$ give
$\mathcal O_E\otimes_{\Z}\Z_j=
\prod_{v\in J}\mathcal O_v$ on taking inverse
limits, since at $v$ the exponents
$a\operatorname{ord}_v(j)$ are cofinal and
the integer lattice has a finite integral
basis. Invert $j$ to get the asserted
decomposition.

Normalize $\operatorname{ord}_v\pi_v=1$
for a chosen uniformizer $\pi_v$, write
$\mathfrak p_v=(\pi_v)$ in $\mathcal O_v$
and put $q_v=|\mathcal O_v/\mathfrak p_v|$.
Define $t_v\in\Z$ by
\[
        \{b:e_v(bu)=1\text{ for every }u\in\mathcal O_v\}
                              =\mathfrak p_v^{t_v}.
\]
Such an exponent exists. The left side
contains $\mathcal O_v$ by integrality of
the trace, is an $\mathcal O_v$-submodule,
and is proper since the trace of a rational
scalar is the scalar times $[E_v:\Q_j]$.
A nonzero proper submodule of the local
field has a smallest valuation, since
unbounded negative valuations would give
the entire field. Thus $t_v\le0$. This
choice keeps the local conductor of the
trace character in the formula even in
the presence of ramification.

Use additive volume $du$ on $E_v$ with
$\mathcal O_v$ of volume one, so
$\operatorname{vol}(x+\mathfrak p_v^a)=q_v^{-a}$
and integrals of locally constant functions
of compact support are finite sums over
such cosets. On $E_v^\times$
we use $|u|_v^{-1}du$ with
$|u|_v=q_v^{-\operatorname{ord}_v u}$.
This is multiplicatively invariant by the
scaling rule on the indicated cosets. The
units have volume $1-q_v^{-1}$ in this
normalization.

Let $\chi$ be as in \eqref{sxnchi09}, write
$\chi_v=\chi\circ\operatorname{rec}_v$ using
also the projection to $C_S$, and set
$x_v=\chi_v(\pi_v)$. This character is
trivial on $1+\mathfrak p_v$. Each successive
quotient in its filtration is additive of
characteristic $j$, hence the principal units
form a pro-$j$ group whose continuous map to
the pro-$p$ group $C_S$ is trivial. In particular
on $\mathcal O_v^\times$ use the same notation
for the character of the residue units.
The value $x_v$ has complex absolute value
$q_v^{-k/2}$ by Proposition~\ref{sxnone09}
and the finite order of the twists. This
applies also when $v$ is in the modulus,
by evaluating the unramified character
$\psi$ there before twisting.

For $n\in\Z$ put
\[
   I_v(n,\chi)=
      \int_{\mathcal O_v^\times}
        \chi_v(\pi_v^n u)e_v(\pi_v^n u)\,du .
\]
Define two sums over residue units
\[
  P_v(\chi)=\sum_{\bar u\ne0}
        \chi_v(u)e_v(\pi_v^{t_v-1}u),
      \qquad Q_v(\chi)=\sum_{\bar u\ne0}\chi_v(u).
\]
The character in the sum for $P_v$ is well
defined on residues by the definition of
$t_v$, and its additive values are $j$th
roots of unity.
\begin{lem}\label{sxploc09}
We have
\[
    I_v(n,\chi)=
       \frac{x_v^n}{q_v}
          \begin{cases}
            0&n<t_v-1,\\
            P_v(\chi)&n=t_v-1,\\
            Q_v(\chi)&n\ge t_v .
          \end{cases}
\]
The series of their complex images is absolutely
convergent. Its sum transported by $\iota^{-1}$
equals
\begin{equation}\label{sxpfac09}
          \mathcal Z_v(\chi)=
        \frac{x_v^{t_v-1}}{q_v}
            \frac{(1-x_v)P_v(\chi)+x_v Q_v(\chi)}
                 {1-x_v}.
\end{equation}
\end{lem}
\begin{proof}
On a residue unit class the multiplicative
character is constant. The additive factor
on this coset is constant exactly when
$n+1\ge t_v$. Otherwise translation by
an element of $\mathfrak p_v$ multiplies
the integral by some scalar different from
one, forcing zero. In the constant cases
the volume of each coset is $1/q_v$, and
for $n\ge t_v$ the additive character is
one. This gives the three cases. The
remaining sum is a geometric series after
applying $\iota$, since $|\iota(x_v)|<1$.
Summing and applying $\iota^{-1}$ gives
\eqref{sxpfac09}.
\end{proof}

To compare with the sum over units modulo
$j\mathcal O_E$, let $e'_v=\operatorname{ord}_v j$.
At $v$, a coset of units modulo
$\mathfrak p_v^{e'_v}$ contributes zero when
$n<t_v-e'_v$, by translation by an element of
$\mathfrak p_v^{e'_v}$. Otherwise its
contribution is the integrand at one
representative times $q_v^{-e'_v}$. For
$t_v-e'_v\le n<t_v-1$ summing inside any
one residue unit class gives zero by the
same translation argument modulo
$\mathfrak p_v^{e'_v}$ with a translating
element in $\mathfrak p_v$. For $n\ge t_v-1$
each residue unit gives $q_v^{e'_v-1}$
identical terms. By the Chinese remainder
decomposition
$\prod_{v\in J}q_v^{e'_v}=j^{[E:\Q]}$.

The condition
for retaining the sum at $b\in E^\times$
with $n_v=\operatorname{ord}_v b$ is
\[
              e_j\big(\tr_{E/\Q}(j b x)\big)=1
                        \qquad(x\in\mathcal O_E),
\]
equivalently $n_v\ge t_v-e'_v$ for all
$v\in J$. Indeed the global integers are
dense in the product of the local integer
rings over $J$. Thus we can test at a
single component with all other components
zero. For prescribed $n_v$ one may use
$b=\prod_{v\in J}\pi_v^{n_v}$ with
$\pi_v\in\mathcal O_E$ of valuation one
at $v$ and congruent to one modulo
$j\mathcal O_w$ at the other $w\in J$.
Choose a nonzero class in
$\mathfrak p_v/\mathfrak p_v^2$ at $v$
and use the Chinese remainder theorem.
Local unit factors in $b/\pi_v^{n_v}$
merely permute the residue classes being
summed. This recovers the same local factors
when $j$ ramifies.

\subsection{One unit on the original local groups}

Let $\langle a\rangle_v\in H_X$ denote the
image of $a\in E_v^\times$ in the factor
at $v$, trivial at the other places. The
image of this element in $C_S$ is given by
local reciprocity.
Use the elements of $A_{\mathcal O}(H_X)$
given by
\[
 \begin{split}
    X_v&=(1+z)^{\log_p(q_v^{-1})}
                                  [\langle\pi_v\rangle_v],\\
    P_v&=\sum_{\bar u\ne0} e_v(\pi_v^{t_v-1}u)
                                           [\langle u\rangle_v],
        \qquad
    Q_v=\sum_{\bar u\ne0}[\langle u\rangle_v],\\
    N_v&=(1-X_v)P_v+X_v Q_v .
 \end{split}
\]
The factor $q_v^{-1}$ in the logarithm is
the geometric Frobenius action on $p$-power
roots of unity. Inertia acts trivially since
$j\ne p$. Thus the exponent at a unit is
zero. The coefficient assumption on
$\mathcal O$ is sufficient for $P_v$.

\begin{prop}\label{sxpunit09}
The following is a well-defined unit of
$B_{\mathcal O}(H_X)$.
\begin{equation}\label{sxpunitf09}
           G=\prod_{v\in J}
               q_v X_v^{1-t_v}\frac{1-X_v}{N_v}.
\end{equation}
For each $S,\tau$ the series
$Q_\tau=J_S(G)(\psi\tau)$ satisfies
\eqref{sxmover09}, and at all sufficiently
large conductors for that $\tau$
\[
              Q_\tau(\zeta-1)
                  \prod_{v\in J}\mathcal Z_v(\chi)=1 .
\]
\end{prop}
\begin{proof}
Reduce coefficients and augment the group
variables, keeping $z$. We have
$q_v=1\bmod p$, because $E_v$ contains
$\mu_p$ and reduction is injective on it
since the residue characteristic is $j\ne p$.
For injectivity, an element $1+y$ with
$0<|y|_v<1$ has $(1+y)^p-1$ of absolute
value $|y|_v$ by the binomial theorem.
The sum of a nontrivial additive character on the
whole residue field is zero by translation.
The character of the additive residue field
$u\mapsto e_v(\pi_v^{t_v-1}u)$ is nontrivial
by minimality of $t_v$. Therefore the images
of $P_v,Q_v$ are $-1,0$, respectively.
The image of $X_v$ equals
$(1+z)^{\log_p(q_v^{-1})}\ne1$, since
$q_v^{-1}\in1+p\Z_p$ is different from one
and the coefficient criterion of \S\ref{sxe09}
applies. Thus $1-X_v$ and $N_v$ have nonzero
image in the Laurent residue field. Both are
units in $B_{\mathcal O}(H_X)$ by the residue criterion of
\S\ref{sxg09}. This proves the first assertion.

For a fixed $\psi\tau$ adjoin the finitely
many values of $\tau$ to the coefficient
field. Use the resulting valuation ring
$\mathcal O_\tau$ with uniformizer $\varpi'$,
justified in \S\ref{sxn09}. In this ring
the images after twisting and augmentation
of $N_v$ and $1-X_v$ are power series in $z$
which remain nonzero modulo $\varpi'$. Indeed
all values of $\psi\tau$ reduce to one.
For any such power series $A(z)$ write
\[
              A(z)=z^a A_0(z)+\varpi' B(z)
\]
where $a$ is the least index with unit
coefficient, $A_0$ is invertible in
$\mathcal O_\tau[[z]]$ and $B$ is a polynomial.
Its inverse in $L_{\mathcal O_\tau}$ is
\[
      z^{-a} A_0(z)^{-1}
         \sum_{n\ge0}(-\varpi' B(z)z^{-a} A_0(z)^{-1})^n .
\]
This has the form \eqref{sxmexp09} and
evaluates to the actual reciprocal for radii
sufficiently near one. In particular $A$ has
no zeros there. The positive powers of $X_v$
and its inverse already give bounded power
series. This proves the required convergence.
At $z=\zeta-1$ the element $X_v$ evaluates
to $x_v$ by \eqref{sxnchi09} and the binomial
identity of \eqref{sxmev09}, and $P_v,Q_v$
give $P_v(\chi),Q_v(\chi)$. Hence the
evaluated product \eqref{sxpunitf09} is
the reciprocal of the product in
\eqref{sxpfac09} as claimed.
\end{proof}

In fact $G$ is independent of the choice
of uniformizer. Omit $v$ from the notation.
Replacing $\pi$ by $b\pi$ for a unit $b$,
put $B=[\langle b\rangle_v]$. Permutation
of residue units gives $BQ=Q$. Also
$X$ becomes $BX$ and $P$ becomes
$B^{1-t}P$ by reindexing $u$ by $b^{t-1}u$.
The new numerator and denominator in
\eqref{sxpunitf09} have a common unit
$B^{1-t}$. After removing it, equality
follows from
\[
 (1-BX)\big((1-X)P+XQ\big)=
 (1-X)\big((1-BX)P+XQ\big),
\]
since the difference is $X^2(1-B)Q=0$.
The shell integrals are likewise unchanged
by the substitution $u\mapsto b^n u$.

\subsection{An explicit series for each ideal class}

For a finite idele $a$ write
\[
          \mathcal S_S(a)=
          \{y\in\A_{E,f}:
             \operatorname{ord}_v y_v\ge
                       \operatorname{ord}_v a_v\text{ for all }v,
             \text{ with equality for }v\in S\},
\]
using infinite valuation for zero. For a set
$P$ of finite places use $a_P$ for the idele
equal to $a$ there and one elsewhere.
On this shell the components $y_S$ similarly
give an idele since $S$ is finite. Regard
$\chi$ as a character on finite ideles by
reciprocity. Define the test function
\[
   f_{a,\chi}(y)=
      \begin{cases}
        \chi((a^{-1})_{S^c} y_S^{-1})&
                      y\in\mathcal S_S(a),\\
        0&\text{otherwise}.
      \end{cases}
\]
For $l\in E^\times$ and $\xi\in\prod_{v\in J}E_v^\times$
let $y(l,\xi)$ be the finite adele with
components $l$ off $J$ and $\xi_v^{-1}$ on $J$.
Put
\begin{equation}\label{sxpfour09}
     T_a(l,\chi)=
        \int_{\prod_{v\in J}E_v^\times}
         f_{a,\chi}(y(l,\xi))
            \prod_{v\in J} e_v(l\xi_v)
                       \frac{d\xi_v}{|\xi_v|_v}.
\end{equation}
Here $d\xi_v$ is the specified additive volume,
and the measure is the product of the displayed
multiplicative volumes. The shell fixes
$\operatorname{ord}_v\xi_v=-\operatorname{ord}_v a_v$
on $J$. Thus each integral is over a compact
set and is a finite sum with algebraic values
in $\overline{\Q}_p$. At places above $p$ the
test function uses the diagonal value $l$. The
Frobenius values outside $S$ and the
evaluations on ideles with algebraic components
are algebraic by \eqref{sxnide09} and the finite
order twists.
For a check of \eqref{sxpfour09} by finite
sums, put $d_E=[E:\Q]$. Take representatives
of
\[
      j^{-m}\mathcal O_E/j^m\mathcal O_E
         \simeq\prod_{v\in J}
                             j^{-m}\mathcal O_v/j^m\mathcal O_v
\]
using an integral basis, as in the Chinese
remainder calculation above. Evaluate the
integrand without the volume factor on the
diagonal $\xi$ of each representative, taking
zero when $\xi=0$. Multiply each summand on
the support by
\begin{equation}\label{sxpri09}
              j^{-m d_E+\operatorname{ord}_j
                                    (N_{E/\Q}\xi)} .
\end{equation}
The sum equals the integral for every sufficiently
large $m$. Indeed the shell in the $\xi$
variables is contained in the indicated box
eventually and bounded away from zero in
every component. The integrand extended by
zero is locally constant, with a common
coset size by compactness of the support.
Each additive coset has product volume
$j^{-m d_E}$ by the displayed decomposition
at the integral lattice, and
$\prod_{v\in J}|\xi_v|_v^{-1}
=j^{\operatorname{ord}_j(N_{E/\Q}\xi)}$
by the norm valuation calculation of
Proposition~\ref{sxnone09}. At a diagonal
representative the product of additive values
is $e_j(\tr_{E/\Q}(l\xi))$. This verifies
the Fourier normalization, including the
inverse argument $\xi_v^{-1}$.

Equivalently, sample at points having
component one above $p$, component $\xi_v^{-1}$
above $j$, and component $l$ elsewhere.
Check first for unit components above $p$
and then replace these components by $l$
before applying $f_{a,\chi}$. The first
condition is always satisfied at such a sample.
On this support and for fixed $l$ there
are only finitely many nonzero values of the test function.
Indeed the shell fixes the valuations at
$J$ and $\chi_v$ is trivial on principal
units there. Thus one gets the same answer
by summing separately over the fibres of
these values and multiplying each Fourier
sum by its fibre value. The condition at $p$
in this description imposes no unit
condition on $l$ beyond the shell condition
after the replacement.

Write $n_v=\operatorname{ord}_v(l/a_v)$ at
every finite place. We claim that
\begin{equation}\label{sxpdv09}
       T_a(l,\chi)=
        \left(\prod_{v\notin S}\chi(\phi_v)^{n_v}\right)
                         \prod_{v\in J} I_v(n_v,\chi)
\end{equation}
if $n_v\ge0$ outside $S$ and $n_v=0$
on $S\setminus J$, and is zero otherwise.
Here $v\notin S$ runs over finite places.
The zero case follows directly from the shell
conditions outside $J$. In the other case
use $b_v=l\xi_v$ at $v\in J$. The remaining
shell conditions are exactly
$\operatorname{ord}_v b_v=n_v$. On the shell,
using the idele $b_J$ given by the $b_v$, we
have
\[
     (a^{-1})_{S^c}y(l,\xi)_S^{-1}
                        =(l/a)_{S^c}\,b_J\,l^{-1},
\]
with the last factor principal. Each side
has value $a_v^{-1}$ outside $S$, value
$l^{-1}$ in $S\setminus J$, and value $\xi_v$
on $J$. Thus $\chi$ of this idele is the first
product of \eqref{sxpdv09} times the product
of the $\chi_v(b_v)$. Here we used triviality
on principal ideles, unramifiedness outside
$S$ and the geometric reciprocity convention.
The multiplicative measure is unchanged under
$\xi_v\mapsto b_v$ and then under
$b_v\mapsto\pi_v^{-n_v}b_v$, proving the
claim. In particular $T_a(l,\chi)$ depends
only on the image of $l$ modulo global units.

\begin{thm}\label{sxptate09}
Let $a$ run through finite ideles representing
each ordinary ideal class of $E$ exactly once.
The sums
\[
       Z_a(\chi)=\iota^{-1}\left(
         \sum_{l\in E^\times/\mathcal O_E^\times}
                              \iota\big(T_a(l,\chi)\big)\right)
\]
are absolutely convergent before transport.
They satisfy
\begin{equation}\label{sxpprod09}
        \sum_a Z_a(\chi)=
                      L_S(\chi)\prod_{v\in J}\mathcal Z_v(\chi).
\end{equation}
In particular \eqref{sxotate09} holds for
the unit \eqref{sxpunitf09} and
$Z_{a,n,\chi}=Z_{a d^n}(\chi)$ for any one
fixed finite idele $d$ applied to the entire
list of representatives.
\end{thm}
\begin{proof}
The map $(a,l)\mapsto(n_v)_v$ is a bijection
onto the finite support integer vectors indexed
by the finite places. Indeed for the fractional
ideal $\mathfrak n$ prescribed by $(n_v)$
we must have $(l)=\mathfrak n\mathfrak a$
with $\mathfrak a$ the ideal of $a$.
This determines the class of $\mathfrak a$
uniquely and then $l$ up to a unit. Every
such choice gives the desired divisor.

We can therefore first sum absolute values
of the complex terms using \eqref{sxpdv09}.
At $S\setminus J$ we have one permitted index,
and each $v\in J$ gives a finite total by
Lemma~\ref{sxploc09}. The terms outside
$S$ have sum of absolute values
\[
                  \prod_{v\notin S}
                         (1-q_v^{-k/2})^{-1}<\infty,
                        \qquad q_v=\Nm v,
\]
by the estimate for \eqref{sxnpartial09}.
Indeed partial products sum exactly the terms
supported on the given finite sets, which
exhaust all finite supports. This proves
absolute convergence and permits the same
factorization without absolute values. The
factors outside $S$ now give the partial
Euler product of \eqref{sxnpartial09},
and the places in $J$ give \eqref{sxpfac09}.
Transport by $\iota^{-1}$ to get
\eqref{sxpprod09}.
Multiplication of every representative by
$d^n$ simply permutes the ideal classes.
The formula thus applies to the translated
list for each $n$ separately, without any
uniform convergence requirement as the list
varies. Apply Proposition~\ref{sxpunit09}
to conclude.
\end{proof}

In the ideal class calculation of \S\ref{sxo09}
we can now take $G$ and $Z_{a,n,\chi}$ as above.
It remains to derive \eqref{sxoclass09} from
the arithmetic operator and identify its
evaluations with these particular terms by
\eqref{sxocube09} and \eqref{sxounf09}.
The sum over principal multiples giving
\eqref{sxpprod09} is independent of the
choice of such an operator.

\section{An integral formula for the unit cube}\label{sxq09}

The factor $w$ in \eqref{sxoclass09}
requires care at finite precision. We give
a chain calculation with integral coefficients.
In particular it applies even when the target
of the integration has $w$-torsion. The two
ingredients are the degree of an inclusion
of unit lattices and an orbit count. We use
the orientation in which the suspension
direction comes first.

\subsection{Oriented strings and lattices}

Let $G$ be an abelian group acting freely
on a set $V$ with disjoint nonempty stable
subsets $V_0,V_1$. Use the chain complex
$C(V)$ over $\Z$ with basis in degree $m\ge0$
all strings $[v_0,\ldots,v_m]$, including
repetitions. Its differential in positive
degrees is alternating deletion, starting
with sign $+1$. Deleting two entries in either
order gives opposite signs, so its square is
zero. Write
\[
   C^{\mathrm{rel}}=
       C(V)\big/\big(C(V_0)\oplus C(V_1)\big).
\]
For a subgroup $D$ let a subscript $D$ denote
coinvariants, imposing $d c=c$ for each
$d\in D$. The relative quotient still has
the indicated form after coinvariants, since
in each degree the three sets of basis strings,
at the two ends and the rest, are stable.

For a cube $v$ assigning a vertex to every
subset of the ordered set of $m$ directions,
use the chain
\[
   K(v)=\sum_{\sigma\in S_m}\operatorname{sgn}(\sigma)
     [v(\varnothing),v(\{\sigma(1)\}),\ldots,
                           v(\{\sigma(1),\ldots,\sigma(m)\})].
\]
When $m=0$ use a single vertex.
For $m\ge1$ the boundary is
\begin{equation}\label{sxqface09}
      \partial K(v)=\sum_{i=1}^m(-1)^{i-1}
                   \big(K(v_i^+)-K(v_i^-)\big),
\end{equation}
where the faces retain or omit $i$ throughout.
The order on the remaining directions is
induced. An interior deletion cancels with
the term interchanging the two adjacent
directions at that step. Deleting the first
vertex of a path beginning in direction $i$
has sign $(-1)^{i-1}$ times that of the
remaining permutation. Deleting the last
vertex of a path ending in $i$ has sign
$(-1)^m(-1)^{m-i}=(-1)^i$ times that sign.

Let $D$ be a free abelian subgroup of rank
$r$ and fix an orientation of its real
vector space, with the empty basis positive
in rank zero. For a positive basis
$d_1,\ldots,d_r$ choose $v_i\in V_i$
for $i=0,1$. Use the directions $0,1,\ldots,r$
in that order. Define
\begin{equation}\label{sxqcorner09}
   v(A)=
        \left(\prod_{i\in A,\ i>0}d_i\right)
                         v_{\mathbf1_{0\in A}},
     \qquad K_D=K(v).
\end{equation}
Its image in $C^{\mathrm{rel}}_D$ is a cycle.
The two end faces vanish and all other
opposite faces are identified.

\begin{lem}\label{sxqdeg09}
The group $H_{r+1}(C^{\mathrm{rel}}_D)$
is infinite cyclic with generator $[K_D]$
independent of the chosen positive basis
and the two vertices. Every translation
by $G$ acts trivially on it. For a finite
index subgroup $D'\subset D$ with induced
orientation, projection from $D'$-coinvariants
to $D$-coinvariants sends
\[
                  [K_{D'}]\longmapsto [D:D'] [K_D].
\]
\end{lem}
\begin{proof}
First, for $W=V,V_0,V_1$ the augmented
complex $C(W)\to\Z$, each vertex mapping to
one, is a free resolution over $\Z[D]$.
The action on strings is free. Exactness
follows by prefixing a fixed vertex, which
gives a contraction over $\Z$ since the first
deletion removes it and the others cancel
the prefixed boundary. The contraction in
degree $-1$ sends one to that vertex.

Here is a computation of its coinvariant
homology. Write $\Z[D]=
\Z[t_1^{\pm1},\ldots,t_r^{\pm1}]$ using the
basis. A second free resolution uses the
exterior algebra on $r$ symbols over this ring,
with differential deleting a symbol $i$ with
alternating sign and multiplying by $t_i-1$.
The alternating sum again squares to zero.
To see exactness, adjoin symbols successively.
After $s$ symbols the only homology is in
degree zero, the quotient by $t_i-1$ for
$i\le s$. This starts with the ring itself.
On adjoining the next symbol the new complex
contains the old one, with quotient the old
one shifted by one degree. Placing the new
symbol first, the connecting map is
multiplication by $t_{s+1}-1$ from its
deletion. This is injective on the previous
degree-zero homology, a Laurent polynomial
ring in the remaining variables, and has the
indicated next quotient. This proves the
induction by the homology exact sequence.
In such a degreewise short exact sequence
the connecting map takes a cycle to the
boundary of any lift. Exactness follows by
subtracting a lift of a bounding chain if
the projected class vanishes, or subtracting
a chain in the subcomplex whose boundary
equals that of the lift if the connecting
class vanishes. A class of the subcomplex
bounding in the middle complex is obtained
from the projection of its bounding chain.

Any two such resolutions are equivalent by
augmentation-preserving chain maps, unique
up to chain homotopy. Indeed lift the images
of the basis in degree zero along the
augmentation, then lift the prescribed
boundaries of each successive basis by
exactness. For two lifts $f,g$, choose the
homotopy $h$ by lifting $f-g-h\partial$
in each degree along the next boundary.
The expression to lift is a cycle by the
previous homotopy equation, with augmentation
zero in degree zero. This also proves that
the composites in the two orders are
homotopic to the identity. The equations
persist in coinvariants. There the exterior
differential vanishes. In particular
$H_r(C(W)_D)=\Z$ up to choice of generator,
the higher groups vanish, and inclusion of
either end into $V$ induces an isomorphism
on homology. The relative exact sequence
therefore gives an isomorphism
\[
   H_{r+1}(C^{\mathrm{rel}}_D)
                \longrightarrow H_r(C(V_1)_D)
\]
by taking the $V_1$-component of the boundary
of a lift. Indeed projection to the second
factor identifies the kernel of the sum of
the two inclusion maps with that factor.

To normalize the generator, choose one
representative of each $D$-orbit in $V_1$.
Let $x_i(v)$ be the exponent of $d_i$ in
the unique group element carrying the
representative to $v$. On the upper end use
the cochain
\[
 \nu([w_0,\ldots,w_r])=
             \prod_{i=1}^r\big(x_i(w_i)-x_i(w_{i-1})\big).
\]
It is invariant under $D$. It is closed,
since for each function $x$ the difference
$x(w_1)-x(w_0)$ has alternating sum zero
on triples, and the product here is the
cup product. Explicitly, for factors $a,b$
of degrees $m,n$, use $a$ on the first
$m+1$ entries and $b$ on the last $n+1$.
Alternating deletion gives
$\delta a\smile b+(-1)^m a\smile\delta b$,
as the two terms deleting at the join with
no shared vertex cancel. For $r=0$ the
cochain is just the constant one.

The upper boundary of $K_D$ in coinvariants
is the cube on $v_1$ in the directions
$d_1,\ldots,d_r$ by \eqref{sxqface09}.
More generally, on an upper cube with
directions $d'_i=\prod_j d_j^{a_{ji}}$
the value of $\nu$ is $\det(a_{ji})$.
Indeed the coordinate increment at step
$i$ along the permutation $\sigma$ is
$a_{i,\sigma(i)}$. In particular the value
for our original cube is one, so the cube
generates and $\nu$ detects its sign.
The same value for any other positive basis
or any choice of upper vertex proves
independence. Translating both vertices by
any element of $G$ gives the cube with those
new vertices since $G$ is abelian.

For $D'$ of finite index the positive
determinant equals the index. Indeed,
project the subgroup of $\Z^r$ onto the
first coordinate, with image $b\Z$ for
$b>0$ when $r>0$. Choose a lift of $b$
and append a basis of the kernel found by
induction in the remaining coordinates.
They form a basis by subtraction. Both the
absolute determinant and index are $b$
times the corresponding quantity on the
kernel, by expansion and by taking the
first coordinate modulo $b$, respectively.
This also proves the asserted freeness for
finite index subgroups. The empty case has
index and determinant one. Any two bases
differ by an integral matrix with integral
inverse. The determinant calculation for the
upper boundary now proves the degree formula.
\end{proof}

For $D'\subset D$ as in the lemma the transfer
from $D$-coinvariants to $D'$-coinvariants is
\[
          c\longmapsto\sum_{d\in D/D'} d c .
\]
Choose representatives in this expression.
Changing these or translating the argument by
an element of $D$ does not change the value
in $D'$-coinvariants, and the formula commutes
with boundary. In homology it takes $[K_D]$
to $[K_{D'}]$. Indeed projecting back gives
$[D:D'] [K_D]$, and projection is injective
in this degree by Lemma~\ref{sxqdeg09}.
This use of injectivity is entirely over
$\Z$.

\subsection{Integration with discrete parameters}

Let $U$ be a subgroup of $G$ of the form
$\mu\times H$ with $\mu$ of order $w$ and
$H$ free abelian of rank $r$. Orient $H$.
Orient each torsion-free finite index subgroup
of $U$ by its projection to $H$, injective
since the kernel lies in $\mu$. Let $Y$ be
a $G$-set with finitely many orbits and
all stabilizers torsion-free of finite
index in $U$. Let $M$ be any abelian group.
Consider homomorphisms
\[
        \eta_y:C_{r+1}^{\mathrm{rel}}\longrightarrow M,
         \qquad
        \eta_{g y}(g c)=\eta_y(c),\quad
        \eta_y\partial=0 .
\]
We call this an equivariant family of relative
cocycles. It may also be given directly on
strings, vanishing on strings in either
end and extended linearly. For $D_y$
the stabilizer of $y$ the map $\eta_y$
factors through coinvariants by $D_y$.
Define
\begin{equation}\label{sxqtop09}
           \mathcal I_Y(\eta)
             =\sum_{y\in G\backslash Y}
                          \eta_y(K_{D_y}),
\end{equation}
where we sum using one representative of
each orbit. The sum is independent of all
these choices. Indeed $\eta_y$ has the same
value on homologous cycles and changing $y$
translates the chain by an element of $G$,
so Lemma~\ref{sxqdeg09} applies. It vanishes
on equivariant families of relative
coboundaries with equivariant primitives,
since each $K_{D_y}$ is a relative cycle
modulo the corresponding stabilizer.

For an equivariant map $f:Y'\to Y$ of such
sets, sum a family over each fibre to form
$f_*\eta'$. Each fibre is finite. In one
orbit of $Y'$ above $y$ the fibre has the
form $D_y/D_{y'}$ with $y'$ any of its
points. Thus
\begin{equation}\label{sxqpush09}
           \mathcal I_Y(f_*\eta')
                         =\mathcal I_{Y'}(\eta').
\end{equation}
In fact the sum on this part of the fibre
evaluated at $K_{D_y}$ is
$\eta'_{y'}(\sum_d d^{-1}K_{D_y})$ with $d$
running over these cosets. This is evaluation
on the transfer, proving the equality.

Suppose $A\subseteq Y$ is a finite $U$-set
meeting each $G$-orbit in precisely one
$U$-orbit. We claim that
\begin{equation}\label{sxqmass09}
       \sum_{y\in A}\eta_y(K_H)
                                  = w\,\mathcal I_Y(\eta).
\end{equation}
Take $y$ in one of these $U$-orbits and put
$D=D_y$, $D'=D\cap H$. The components of
$U/D$ under $H$ are parametrized by
$U/HD$. The projection of $D$ to $\mu$ has
order $[D:D']$, so there are $w/[D:D']$
components, each isomorphic to $H/D'$.
In a component represented by $b y$,
$b\in U$, the sum of evaluations on $K_H$
is
\[
 \eta_{b y}\left(\sum_{h\in H/D'}h^{-1}K_H\right)
     =\eta_{b y}(K_{D'})
     =[D:D']\eta_{b y}(K_D)
     =[D:D']\eta_y(K_D).
\]
The first equality uses transfer to $D'$,
the second projection to $D$, and the third
translation invariance on homology. The
orientations on $D'$ agree since projection
to $H$ restricts to the identity there.
Hence this $U$-orbit contributes
$(w/[D:D'])\cdot[D:D']\eta_y(K_D)=w\,\eta_y(K_D)$,
and summing over the orbits proves
\eqref{sxqmass09}. In particular there was
no assumption that $D$ is contained in $H$,
and no integer has been inverted in $M$.

There is another way to see the same
multiplicity that only uses naturality
of the integral. Define $\alpha:Y\to G/U$
by $\alpha(g a)=gU$ for $a\in A$. This is
well defined since if $g a=g'a'$ then
$a,a'$ are in one $U$-orbit and their
stabilizers are contained in $U$. Consider
\[
       Z=Y\times_{G/U}G/H
               \xrightarrow{\ \pi_1\ }Y,\qquad
             \pi_2:Z\longrightarrow G/H.
\]
We have $|\pi_1^{-1}(y)|=w$ for every $y\in Y$.
The fibre of $\pi_2$ at $H$ identifies with
$A$. The set $Z$ has finitely many orbits
since the first projection has finite fibres,
and its stabilizers are intersections with $H$.
Pull back $\eta$ by $\pi_1$. Summing back
along $\pi_1$ gives $w\eta$, while summing
along $\pi_2$ gives the sum over $A$ at $H$.
Applying \eqref{sxqpush09} in both directions
gives \eqref{sxqmass09}. In particular the
same calculation works for any integration
rule satisfying this naturality and normalized
on $G/H$ by $K_H$.

\subsection{The two idele coordinates}

Apply this construction to
$G=E^\times$, $U=\mathcal O_E^\times$.
The number field $E$ contains an imaginary
quadratic field and so has no real embeddings.
Thus $U=\mu(E)\times H$ with $H$ of rank
$r=[E:\Q]/2-1$ by the unit theorem
\cite[Theorem~5.1, Proposition~5.8, Theorem~5.9]{MilANT}. In fact the logarithms of the units give a
full lattice with kernel $\mu(E)$, and
lifting a lattice basis splits the group.
Choose free units
$u_1,\ldots,u_r$ giving such a splitting.
For definiteness orient $H$ by the basis
$u_1^{-1},\ldots,u_r^{-1}$. In
\eqref{sxqcorner09} this means moving in
the inverse directions on the first scalar
coordinate. The set $V$ can be taken to be
$G\times\{0,1\}$ with the two evident ends,
using vertices $(1,0),(1,1)$. The argument
allows other free orbits and the inclusion
of further vertices in either end.

Write $P$ for a subset of the places above
$p$, so $P\subseteq S$. For a finite idele
$x$ use the involution
\[
             c_P(x)=x_P (x^{-1})_{P^c}.
\]
For an integer $m\ge1$ let
\[
 L_m=\prod_{v\in S}(1+\mathfrak p_v^m)
             \prod_{v\notin S}\mathcal O_v^\times,\qquad
 Y_m=\A_{E,f}^{\times}/L_m .
\]
The action of $g\in G$ is by multiplication
by $c_P(g)$ using the principal idele.
The involution preserves $L_m$ and conjugates
this action to ordinary principal multiplication.
Under the projection of $Y_m$ to fractional
ideals by valuations, each fibre is finite,
with the unit quotient
$\prod_{v\in S}(\mathcal O_v^\times/
(1+\mathfrak p_v^m))$ acting simply transitively.
Each stabilizer in $G$ at level $m$ equals
\[
            D_m=\{u\in U:u\equiv1
                        \bmod\mathfrak p_v^m\ (v\in S)\}.
\]
This has finite index in $U$ and is
torsion-free for large $m$, since $S$ is
nonempty and each nonidentity root of unity
differs from one at finite valuation at any
one place in $S$.

In the setting of \S\ref{sxp09} two distinct
residue characteristics occur in $S$, so
even $D_1$ is torsion-free. Indeed the
principal units at a place are pro-groups
of its residue characteristic by the
successive congruence quotients, so any
torsion element of $D_1$ has order a power
of each of these two primes.

Take a list $I_S$ of ideles representing
each ordinary ideal class once, with $a_S=1$
for each representative. Finiteness follows
from \cite[Theorem~4.4]{MilANT}. For the
local condition on a given $a$, multiply it
by a principal idele $g$ with
$\operatorname{ord}_v g=-\operatorname{ord}_v a_v$
for $v\in S$. Such a $g$ is a product of
integer powers of elements of valuation
one at one of these places and zero at the
others, by the Chinese remainder theorem.
Now alter the unit components on $S$ to one
without changing the fractional ideal.

Write $A_m(a)$ for the fibre above the
fractional ideal of $a$. Their disjoint union
meets each $G$-orbit in one $U$-orbit.
Indeed under $c_P$ the fibres are taken to
those above the ideals of $a^{-1}$, still
representing all ideal classes once. In
ordinary coordinates any fractional ideal
is moved to exactly one of these by
principal multiplication, and multiplication
preserves that ideal exactly for the units.
This proves also finiteness of the orbit
space. We have proved for all sufficiently
large $m$ and every equivariant family of
relative cocycles that
\begin{equation}\label{sxqrays09}
      w\mathcal I_{Y_m}(\eta)=
        \sum_{a\in I_S}\ \sum_{y\in A_m(a)}
                         \eta_y(K_H).
\end{equation}
Here $K_H$ is always the same chain using
the two indicated vertices. The projection
from a deeper level is equivariant, so
compatible families under summation over
fibres give a common value on the left,
even before multiplication by $w$, by
\eqref{sxqpush09}.

\section{From a rank-one kernel to the class pieces}\label{sxr09}

We give a precise construction for which
\eqref{sxoclass09} holds. The datum at
finite precision is a distribution-valued
relative cocycle with a scalar transformation
law. The result is an integral distribution
on $C_S$ and a formula for each class piece
as the value of the original cocycle on a
single test function. This reduces the operator
calculation to the construction and
interpolation of the cocycle. We first
work over an arbitrary commutative ring
$R$ with identity, given the discrete
topology.

\subsection{Finite precision and two scalar actions}

Retain the notation of \S\ref{sxq09}.
For the arithmetic interpretation take $P$
nonempty and properly contained in the
places above $p$. Here vanishing at the two
ends will be an explicit hypothesis. The
support argument in \S\ref{sxt09} will
also require a place away from $pj$ in $S$.
Write $Z_S$ for the open subset of
$\A_{E,f}$ on which every component in
$S$ is nonzero. Use test functions on $Z_S$ that
are locally constant with compact support,
and $R$-valued distributions on it. Thus
a distribution gives values on compact
open sets, additive under finite disjoint
union and zero on the empty set. Its
integral on a test function $f$ is
$\sum_{c\ne0}c\,\mu(f^{-1}(c))$, where $\mu$
denotes the distribution.
This is a finite sum by compactness, and
taking a common partition proves linearity.

Use a character $\alpha:G\to R^\times$
and a locally constant function
$\lambda:\A_{E,f}^\times\to R$ satisfying
\begin{equation}\label{sxrtrans09}
      \lambda(gx u)=\alpha(g)\lambda(x)
      \quad(g\in G,\ u_S=1,\ 
                  u_v\in\mathcal O_v^\times\ (v\notin S)).
\end{equation}
There exists $m$ such that $\lambda$ is
invariant under $L_m$. Indeed every idele
is a principal multiple of a member of
the compact set
$\bigcup_{a\in I_S}a\prod_v\mathcal O_v^\times$.
On this set each point has a neighbourhood
of constancy given by a coset of an open
subgroup of the units. Take a finite cover
and intersect the subgroups. The resulting
subgroup gives invariance everywhere by
\eqref{sxrtrans09}. It contains all
sufficiently deep principal units at the
places of $S$ with components one elsewhere.
Invariance under the units outside $S$
completes the proof.

Let $C(t)$ be a distribution for each
ordered string $t$ of $r+2$ vertices. Extend linearly to
chains. Require that $C$ be relative and
closed, and that for all compact open
$B\subset Z_S$
\begin{equation}\label{sxrker09}
          C(g t)(g^{-1}B)=\alpha(g)^{-1}C(t)(B).
\end{equation}
Here all finite components are scaled by
$g^{-1}$. For example one can pull back
a distribution-valued cocycle on scalar
pairs with endpoint indices by sending
$(g,i)$ to $((g,1),i)$. In the scalar
representation on a line a pair $(b,c)$
acts on a map $z$ by $czb^{-1}$. This
explains the inverse in the argument of
\eqref{sxrker09}.

An auxiliary smooth character
$\varepsilon_P:\A_{E,f}^\times\to R^\times$
depending only on the components on $P$
will cancel. Smooth here means locally
constant. For $y\in Z_S$ write
$\varepsilon_P(y)=\varepsilon_P(y_P)$.
Let $N_P$ invert the components of $y$
on $P$ and leave the others unchanged.
It is a homeomorphism of $Z_S$ and its
own inverse. Define
\begin{align}
  C^\natural(t)(B)
      &=\int_{Z_S}\mathbf1_B(N_P y)\varepsilon_P(y)^{-1}
                                                       \,dC(t)(y),
                       \label{sxrnat09}\\
  W(x)&=\lambda(c_P(x))\varepsilon_P(x^{-1}).
                       \label{sxrwt09}
\end{align}
All test functions in \eqref{sxrnat09} have compact
support. In the arithmetic application
$\varepsilon_P$ may be the reduction of
the $p$-adic cyclotomic character on the
indicated components, using reciprocity.
Choose $m$ so large that $\varepsilon_P$
is trivial on $L_m$, $\lambda$ is invariant
under it, and $D_m$ is torsion-free. Then
$W$ is invariant under $L_m$ as well.

For $x\in Y_m$ use the same letter for
an idele representing it. Put
\[
   B_m(x)=
       \prod_{v\in S}x_v(1+\mathfrak p_v^m)
              \prod_{v\notin S}x_v\mathcal O_v
          \ \subset Z_S.
\]
These are compact open sets depending only
on the indicated cosets. For $x$ in a
single fibre $A_m(a)$ they are disjoint
and partition $\mathcal S_S(a)$ of
\S\ref{sxp09}, since on $S$ all residue
unit cosets occur once and the additive
balls elsewhere are unchanged. Define
\begin{equation}\label{sxreta09}
          \eta_x(t)= W(x) C^\natural(t)(B_m(x)).
\end{equation}
This is an equivariant family of relative
cocycles for $Y_m$. Relativity and closedness
are inherited by linearity. For equivariance
use $N_P(g^{-1}y)=c_P(g)N_P(y)$,
$B_m(c_P(g)x)=c_P(g)B_m(x)$ and
\eqref{sxrker09}. The distribution factor
changes by $\alpha(g)^{-1}\varepsilon_P(g)$
and the weight by its inverse. Equivalently
\begin{equation}\label{sxrshort09}
       \eta_x(t)=\lambda(c_P(x))
                       C(t)(N_P^{-1}B_m(x)).
\end{equation}
Indeed on the support in \eqref{sxrnat09}
we have $\varepsilon_P(y)=\varepsilon_P(x^{-1})$
by the level condition. The families are
compatible under summing over finer levels
since each ball splits disjointly into the
balls with those finer indices. Denote their
common integral \eqref{sxqtop09} by
$\mathfrak m(C,\lambda)$.

For any $a\in I_S$ write
\[
       f_{a,\lambda}(y)=
           \mathbf1_{\mathcal S_S(a)}(y)
                 \lambda\big((a^{-1})_{S^c}y_S^{-1}\big)
                         \qquad(y\in Z_S).
\]
These are test functions. For any chain $t$ we have
\begin{equation}\label{sxrfibre09}
          \sum_{x\in A_m(a)}\eta_x(t)
                         =\int f_{a,\lambda}\,dC(t).
\end{equation}
In fact $N_P$ preserves this shell because
$a_S=1$. On the part where $N_P y\in B_m(x)$
the idele $c_P(x)$ agrees modulo $L_m$ with
$(a^{-1})_{S^c}y_S^{-1}$. On $P$ the value
$x_v$ is congruent to $y_v^{-1}$, on
$S\setminus P$ we have $x_v^{-1}$ congruent
to $y_v^{-1}$, and outside $S$ we have
$x_v^{-1}/a_v^{-1}$ a unit. Apply
\eqref{sxrshort09} to this partition.
Thus \eqref{sxqrays09} gives
\begin{equation}\label{sxrcube09}
     w\mathfrak m(C,\lambda)=
                 \sum_{a\in I_S}\int f_{a,\lambda}\,dC(K_H).
\end{equation}
The expression uses the same idele coordinate
as the test function in \eqref{sxpfour09}.

If $C$ is changed by the coboundary of a
relative cochain satisfying the same
transformation rule, $\mathfrak m$ is
unchanged by \eqref{sxrshort09} and
\eqref{sxqtop09}. Even each summand on the
right of \eqref{sxrcube09} is unchanged.
Indeed for $u\in U$ the shell is stable
under $u^{-1}$ and
\[
             f_{a,\lambda}(u^{-1}y)
                         =\alpha(u) f_{a,\lambda}(y),
\]
by \eqref{sxrtrans09} since the missing
components of $u$ are units outside $S$.
Thus integration of the primitive against
this test function gives an $H$-invariant relative
cochain. Its coboundary evaluates to zero
on $K_H$ by \eqref{sxqface09}. Finally,
suppose the chosen representative on
scalar pairs depends on strings with
nondecreasing endpoint indices only
through the indices and the corresponding
linear maps on the line. Every path in
$K_H$ has these ordered indices. At a corner
with $u=\prod_{i\in A,\,i>0}u_i$ the pairs
$(u^{-1},1)$ and $(1,u)$ have the same
linear map $z\mapsto uz$. Thus the right
side of \eqref{sxrcube09} can use the
second pair at every corner. Dependence
only on the linear maps is needed here for
this representative on the indicated paths.

\subsection{The indicator evaluation of the operator}

We next verify directly the expression
$\mathfrak m(C,\lambda)$ by computing the
total mass for the rank-one kernel with the
standard outside condition. This also specifies
exactly the orientation needed if the mass
is defined using lattice indices.

Put
\[
  L^\circ=\{u:u_S=1,\ u_v\in\mathcal O_v^\times
                                           \ (v\notin S)\},
 \qquad
  L^*=\{u:u_v\in\mathcal O_v^\times\ (v\notin S)\}
\]
inside the finite ideles. Choose an open
subgroup $L$ of the full unit product
containing $L^\circ$, with torsion-free
stabilizers on
$\mathcal L=\A_{E,f}^\times/L$ for the
same $G$-action as before. Such choices
include $L_m$ for large $m$, and for any
such $L$ we have $L_m\subset L$ after
increasing $m$. The map $Y_m\to\mathcal L$
is equivariant with finite fibres. Use the
lattice index of $z$, namely
\[
            \mathcal L(z)=\{q:qz\in L\}.
\]
Since $\mathcal L(z)=\mathcal L(z')$ if and
only if $zL=z'L$, we identify $\mathcal L(z)$
with $zL$.

To integrate at level $L$, use any integral
formal sum of pairs of indices and strings
representing the oriented fundamental class
in every orbit, with simultaneous $G$-coinvariants.
Explicitly, in the complex
\[
       \left(\Z[\mathcal L]\otimes_\Z
                              C^{\mathrm{rel}}\right)_G
\]
the summand of an orbit of an index $\ell$
is isomorphic to
$C^{\mathrm{rel}}_{D_\ell}$ by sending
$[g\ell]\otimes t$ to $g^{-1}t$. This
is independent of the choice of $g$ by
the coinvariant relation and has inverse
$t\mapsto[\ell]\otimes t$. Take the class
of $K_{D_\ell}$ in each summand as in
\eqref{sxqtop09}. Denote one finite lift
to pairs by $\sum_{\ell,t}n_{\ell,t}
[\ell]\otimes t$. Such a lift exists by
the explicit cubes and the finite number
of orbits.

Here is the scalar kernel calculation on
the function $\mathbf1_{L^*}$.
At the point $b$ modulo $L^*$ of the result, and for the integration
variable $y\in Z_S$, sum over ideles $x$
modulo $L^\circ$ with
\begin{equation}\label{sxrdelta09}
    x_S=y_S b_S,\qquad x\in L^*,\qquad
           x_v^{-1}y_v b_v\in\mathcal O_v
                                      \quad(v\notin S).
\end{equation}
The conditions are respectively scalar
matching on $S$, the indicator of $L^*$, and
the standard integrality condition off
$S$. Write $d_P(x)=c_P(x)^{-1}$. Use the
factor
\begin{equation}\label{sxrweight09}
     \lambda(d_P(b)/d_P(x))\varepsilon_P(b/x).
\end{equation}
The lattice at $(b,y)$ is the set of
ideles $q$ such that some $h\in L$ has
\[
           h_S=y_S q_S,\qquad
                    q_{S^c}=b_{S^c} h_{S^c}.
\]
For each $t$ multiply the scalar sum by
$n_{\ell,t}$ at that lattice index, integrate
against $C^\natural(t)$, then sum over $t$
and $b$ modulo $L^*$. This defines the
total mass of the indicated evaluation.
The finiteness of these operations follows
in the next proof. On a chain description
the datum at a single vertex has degree
zero. Pairing an ordered string with that
vertex uses just one interleaving, with sign
$+1$, and cupping with the degree-zero
evaluation leaves the whole string for
the kernel.

\begin{prop}\label{sxrmass09}
This total mass is $\mathfrak m(C,\lambda)$.
Reversing all fundamental orientations
multiplies the result by $-1$.
\end{prop}

\begin{proof}
Put $z=y_S(b^{-1})_{S^c}$. There is exactly
one possible class $x$ from the first two
conditions in \eqref{sxrdelta09}, namely
the class of $bz$. The last condition therefore
requires $y_v\in z_v\mathcal O_v$ off $S$.
The element $h$ in the lattice condition is
forced to be $qz$, so the index is
$\mathcal L(z)$. Also
\[
       (d_P(b)/d_P(x))\,x_{S^c}=c_P(z),
           \qquad \varepsilon_P(b/x)=\varepsilon_P(z^{-1}).
\]
For the first identity the components on
$S$ follow from $x_S=b_S z_S$ and those
outside $S$ reduce to $b_v=z_v^{-1}$.
Since $x_{S^c}\in L^\circ$, the weight
\eqref{sxrweight09} is exactly $W(z)$.

For a fixed $\ell,t,b$, the resulting
integrand, including the integer coefficient,
is the finite sum
\[
 n_{\ell,t}
   \sum_{\substack{x'\in Y_m,\ x'L=\ell\\
                            b x'\in L^*}}
             W(x')\,\mathbf1_{B_m(x')}(y).
\]
The conditions in the sum are independent
of the representatives. Indeed all indices
above $\ell$ have the same valuations off
$S$, and membership in a displayed ball
says precisely that $y_S$ belongs to the
prescribed coset there and the outside
condition holds. Thus the unique index at the
fine level, if present, is $zL_m$. For each
$x'$ there is just one $b$ modulo $L^*$,
represented by $(x')^{-1}$. This proves
finiteness of the integrations and sums,
as the lift has finite support. It also
proves independence of the representatives
$b$ used for evaluation. The total is
\[
         \sum_{\ell,t}n_{\ell,t}
                       \sum_{x'\mapsto\ell}\eta_{x'}(t).
\]
The inner sum is the pushforward of an
equivariant family of relative cocycles.
It therefore pairs with the given
coinvariant homology class independently
of the lift. The result is
$\mathcal I_{\mathcal L}$ of the pushforward,
hence $\mathcal I_{Y_m}(\eta)$ by
\eqref{sxqpush09}.
\end{proof}

A common sign is automatic for a family
of integral fundamental classes on transitive
sets $G/D$ of the type considered here if
lifting along finite coverings gives the
specified class on the covering set. Indeed
on $G/H$ a primitive top class is a sign
times the positive generator by
Lemma~\ref{sxqdeg09}. For $D$ compare both
classes over $G/(H\cap D)$. Lifting an
indexed chain sums over the lifts of its
index and hence is exactly the transfer
used above. The signs agree by its value
on the two generators. One needs this
compatibility, or a prescribed orientation
on every orbit, when using an independent
construction of the top classes.

\section{Twisting the class formula at finite precision}\label{sxs09}

We pass from \eqref{sxrcube09} to the
equality of Laurent series \eqref{sxoclass09}.
Only the relative cocycle classes will be
required to be compatible as the precision
increases. This avoids imposing compatibility
of choices of primitives or of representatives
in a larger coefficient field.

Let $\mathcal O$ be the complete discrete
valuation ring of \S\ref{sxo09}, with
uniformizer $\varpi$. Put
\[
 R_e=(\mathcal O/\varpi^e)((z)),\qquad
     L_{\mathcal O}=\varprojlim_{e\ge1}R_e .
\]
In particular $R_e=L_{\mathcal O}/
\varpi^e L_{\mathcal O}$. Indeed every
series in $R_e$ lifts by lifting coefficients
with the same lower bound, and a series
all of whose coefficients are divisible
by $\varpi^e$ remains in $L_{\mathcal O}$
on dividing by $\varpi^e$ since the negative
coefficients still tend to zero. We put the
discrete topology on $R_e$ in the test-function
calculations. Coefficient precision does
not truncate $z$.

Write $\rho_S$ for reciprocity on the finite
ideles followed by projection to $C_S$, and
$P_p$ for the set of all places above $p$.
Use
\begin{equation}\label{sxstame09}
  \vartheta(x)=(1+z)^{\ell(\rho_S(x_{P_p^c}))},
      \qquad \alpha(g)=\vartheta(g)\quad(g\in E^\times),
\end{equation}
where $\ell$ is the logarithm of the
cyclotomic character of \S\ref{sxn09}.
This character of the ideles has values
in $\mathcal O[[z]]^\times$ and is locally
constant even before reduction. Indeed
it factors through the outside valuations
since away from $p$ the cyclotomic character
is unramified. The subgroup of ideles with
all those valuations zero is open. More
explicitly
\[
   \vartheta(x)=
         \prod_{v\notin P_p}
                (1+z)^{\operatorname{ord}_v(x_v)
                                                \log_p(q_v^{-1})}.
\]
Here $q_v=\Nm v$ and the exponent uses
geometric reciprocity. Thus $\vartheta(u)=1$
for all $u\in\mathcal O_E^\times$.
On a principal idele $g$ its value is also
$(1+z)^{-\ell(\rho_S(g_{P_p}))}$ since
$\rho_S(g)=1$. We use the same letters
for reductions.

Suppose for each $e$ we have a cocycle
$C_e$ as in \eqref{sxrker09} with this
$\alpha$ and coefficients in $R_e$. Assume
that the reduction of $C_{e+1}$ differs
from $C_e$ by the coboundary of a relative
distribution-valued cochain satisfying
\eqref{sxrker09} in its degree. Projections
of distributions are by applying the
coefficient map to their values on compact
opens. They commute with integration after
reducing test functions, by refining finite partitions.

For an open subgroup $V\subseteq C_S$ and
$h\in C_S/V$, use the test functions
\begin{equation}\label{sxsmass09}
  \lambda_{V,h}(x)=
    \vartheta(x)\,\mathbf1_{\rho_S(x)\bmod V=h}.
\end{equation}
They are locally constant and satisfy
\eqref{sxrtrans09} because $\rho_S$ is
continuous, unramified outside $S$ and
trivial on principal ideles. These properties
use the fact that the archimedean factors
are connected, as in \eqref{idele9}.
Define $\Theta_S$ by the coefficients
\begin{equation}\label{sxsth09}
         (\Theta_S)_{V,h}\bmod\varpi^e
                             =\mathfrak m(C_e,\lambda_{V,h}).
\end{equation}
Thus $\Theta_S$ uses the positive orientation
in \eqref{sxqcorner09}. This defines an
element of $B_{\mathcal O}(C_S)$.
Indeed the right side is compatible under
reduction in $e$ by the invariance under
coboundaries proved after \eqref{sxrcube09},
working at a common sufficiently deep level
for each comparison. It is compatible under
summation over $h$ in fibres of a finer
quotient by the linearity in the test function,
again using a common level for finitely
many terms. These are precisely the two
inverse limits in the definition of
$B_{\mathcal O}(C_S)$.

Let $\Psi=\psi\tau$, with $\psi$ as in
\S\ref{sxn09} and $\tau$ of finite order.
Use the valuation ring $\mathcal O_\tau$
obtained by adjoining the values of $\tau$
to the coefficient field. Take
$R_{e,\tau}=(\mathcal O_\tau/
\varpi^e\mathcal O_\tau)((z))$, retaining
the original $\varpi$. These precisions
are cofinal with those for a uniformizer
of $\mathcal O_\tau$, since $\varpi$ has
finite strictly positive valuation.
Denote the map $R_e\to R_{e,\tau}$ by
$i_e$, and use
\[
   \lambda^\Psi_e(x)=
            \vartheta(x)\Psi(\rho_S(x))\bmod\varpi^e
                          \qquad\text{in }R_{e,\tau}.
\]
This is locally constant and satisfies
\eqref{sxrtrans09}. The reduction of
$\Psi$ factors through some finite quotient
because $C_S$ is profinite and the target
unit group modulo $\varpi^e$ is discrete.
For $a\in I_S$ define $F_{a,\tau}$ by
\begin{equation}\label{sxspiece09}
   F_{a,\tau}\bmod\varpi^e=
          \int f_{a,\lambda^\Psi_e}\,d(i_e C_e)(K_H).
\end{equation}
Here $i_e C_e$ means the projected
distribution-valued cochain. The same
coboundary argument for an individual
summand proves compatibility and hence
existence in $L_{\mathcal O_\tau}$.

\begin{thm}\label{sxscalc09}
With \eqref{sxsth09} and \eqref{sxspiece09}
we have
\begin{equation}\label{sxsmain09}
              w\Theta_S(\psi\tau)=
                    \sum_{a\in I_S}F_{a,\tau}.
\end{equation}
In particular if the distribution on the
left is instead computed by the operator
of Proposition~\ref{sxrmass09} with a
compatible primitive orientation, then
\eqref{sxoclass09} holds with a single
sign $c_S$.
\end{thm}
\begin{proof}
At the chosen precision take $V$ so that
both $\tau$ and $\psi\bmod\varpi^e$ factor
through $C_S/V$. Write $\overline\Psi$
for the resulting reduced character. We
have
\[
   \lambda^\Psi_e
     =\sum_{h\in C_S/V}\overline\Psi(h)\,
                                  i_e\lambda_{V,h}.
\]
Integration in \eqref{sxrshort09} is linear
in the weights and commutes with $i_e$.
Thus
\begin{align*}
   \mathfrak m(i_e C_e,\lambda^\Psi_e)
        &=\sum_h\overline\Psi(h)\,
                  i_e\big(\mathfrak m(C_e,\lambda_{V,h})\big)\\
        &=\Theta_S(\psi\tau)\bmod\varpi^e
\end{align*}
by the definition of the twist in
\S\ref{sxm09}. Apply \eqref{sxrcube09} and
\eqref{sxspiece09} at this precision.
Passing to the inverse limit proves
\eqref{sxsmain09}. For a different compatible
orientation the sign multiplying
$\mathfrak m$ is common to all the test functions.
Its inverse is the required $c_S$.
\end{proof}

Neither a bound uniform in $V$ for the
negative Laurent tail nor inversion of $w$
is used. This proves the ideal class
identity for the given kernels and total
mass. Further work is required to realize
the arithmetic system by such kernels,
establish the level and reduction properties
for the prescribed operator, and justify
classical evaluation. In particular the
series in \eqref{sxspiece09} are not yet
asserted to converge at any specified
nontrivial root minus one.

\section{Support and change of the tame level}\label{sxt09}

We check two further requirements on the
rank-one construction. The endpoint condition
can be deduced from the support rule for a
kernel on an open set of finite adeles.
The precise change under enlargement of
the tame modulus follows from deleting
one smaller ball. It uses translation of
the unit cycle as well as the Euler factor.

\subsection{The open set and the support rule}

Use $J$ of \S\ref{sxp09}. Set $T=P_p\cup J$,
and consider the open set
\[
       \mathcal D=
       \{y\in\A_{E,f}:
          y_v\ne0\ (v\in T),\
                         y_v\ne0\text{ for some }v\notin T\}.
\]
Each individual nonvanishing condition is
open, and the last condition is their union
off $T$. We will use
\begin{equation}\label{sxtlevel09}
                       T\subsetneq S .
\end{equation}
Then $Z_S\subseteq\mathcal D$. The strict
inclusion matters for this argument. If
$S=T$, an adele equal to one on $S$ and
zero elsewhere belongs to $Z_S$ but lies
outside $\mathcal D$. A kernel defined on
$\mathcal D$ alone need not act on every
compactly supported test function on $Z_T$.
For applications using this support rule
take $X$ to contain the places over
$p,j$ and one further rational prime
distinct from both. The set over the
further prime is nonempty, since that
prime generates a proper ideal in the
ring of integers. Hence every $S\supseteq X$
satisfies \eqref{sxtlevel09}. This
additional condition was not needed for
the Tate calculation itself.

In the scalar-pair model of \S\ref{sxr09}
let a vertex also carry an $E_0$-linear
subspace of $E$, with endpoint indices
$0,1$ corresponding to $0,E$. For a string
of such vertices with subspaces $W_i$ put
$W^+=\sum_i W_i$ and $W^-=\bigcap_i W_i$.
Use the following two support requirements.
The distribution vanishes on compact opens
disjoint from the simultaneous conditions
\begin{align*}
  (y_v)_{v\notin T}
       &\in\overline{\{(a)_v:a\in W^+\}},\\
  (y_v^{-1})_{v\in J}
       &\in\overline{\{(b)_v:b\in E,\
          \tr_{E/\Q}(b a)=0\text{ for every }a\in W^-\}}.
\end{align*}
The closures here are of diagonal images
in the finite adeles away from $T$ and in
$\prod_{v\in J}E_v$, respectively. Only
closures of zero are needed below.

For an all-zero endpoint string the first
condition forces $y_v=0$ for every $v\notin T$.
For an all-one endpoint string the space
paired against $b$ is $E$, so its annihilator
is zero. Indeed $a=b^{-1}$ for $b\ne0$
would give trace $[E:\Q]$. Hence the second
condition would give $y_v^{-1}=0$ on $J$,
which is nonempty. Both alternatives are
impossible on $\mathcal D$. It follows
that a cochain with this support rule is
relative upon restriction to our endpoints.
The same proof applies to a primitive with
the rule.

More precisely, suppose a closed kernel
$C^0$ of degree $r+1$ with the rule is
given on $\mathcal D$, and under the
simultaneous left action by the scalar pair
$(g,1)$ on the vertices and $y\mapsto g^{-1}y$
on sets it transforms by $\alpha(g)^{-1}$.
The two end subspaces are fixed by the
linear action. Restriction to the strings
$((g_i,1),W_i)$ and to $Z_S$ therefore gives
\eqref{sxrker09}. If a lifted kernel $C^1$
used to compute the operator differs from
$C^0$ by the coboundary of a cochain with
these transformation and support properties,
the operator gives the same mass. To pass
to positive unit directions on the second
scalar one may work with $C^0$ alone.
For instance, if its values on a basis
of compact open boxes for ordered end
strings are computed from the maps
$z\mapsto c z b^{-1}$ and end subspaces,
the change of corners after
\eqref{sxrcube09} follows first on boxes
and then on all test functions. For product boxes
with compact open factors this last step
uses a finite cover of the support and
refinement by intersections and differences
of the finitely many factors. We make
no such invariance assertion for an
arbitrary cohomologous representative.

\subsection{The Euler relation without dividing by torsion}

Take the cocycles of \S\ref{sxs09} at $S$
and $S'=S\cup\{v\}$, where $v\notin S$.
Suppose the cocycles at $S'$ are obtained
by restriction from $Z_S$ to $Z_{S'}$,
possibly changing by relative coboundaries
as above. In particular this is valid for
restrictions of the same cocycles on
$\mathcal D$ when \eqref{sxtlevel09} holds.
Use the same $P$, vertex complex and
orientations at both levels. Let $\pi$ be
the idele with a uniformizer at $v$ and
one elsewhere, $\phi_v=\rho_S(\pi)$, and
$\operatorname{pr}$ the projection from
$C_{S'}$ to $C_S$ and the induced map on
distributions. The formal exponent in
\eqref{sxstame09} is compatible with this
projection because the cyclotomic character
is unramified away from $p$.

\begin{prop}\label{sxteul09}
For the distributions of \eqref{sxsth09}
one has
\begin{equation}\label{sxtnorm09}
      \operatorname{pr}(\Theta_{S'})
        =\big(1-(1+z)^{\ell(\phi_v)}[\phi_v]\big)
                                               \Theta_S.
\end{equation}
The formula holds at every coefficient
precision independently.
\end{prop}
\begin{proof}
Work at precision $e$ and take a quotient
$C_S/V$ and index $h$ as in \eqref{sxsmass09}.
For the projection, the sum of the test functions
at $S'$ over the required indices is the
same function $\lambda_{V,h}$ on ideles.
We may use the restricted cocycle itself
and choose a common sufficiently large $m$.
Use primes on the notation for balls and
parameters at $S'$. The natural map
$Y'_m\to Y_m$ forgets the unit coset at
$v$. For $x\in Y_m$ there is a disjoint union
\[
     \coprod_{x'\mapsto x} B'_m(x')
                      = B_m(x)\setminus B_m(\pi x).
\]
Indeed at $v$ the union on the left has
component $x_v\mathcal O_v^\times$ whereas
the two balls have components
$x_v\mathcal O_v$ and $x_v\mathfrak p_v$.
The other components do not change. The
map $N_P$ in \eqref{sxrshort09} is common
to both levels.

Write $\eta_{x,h}$ for the family attached
to $\lambda_{V,h}$ at the smaller modulus.
For every lift $x'$ of $x$ we have
$\lambda_{V,h}(c_P(x'))=\lambda_{V,h}(c_P(x))$,
since the test function is unramified on the extra units.
As $v\notin P$, one has
$c_P(\pi x)=\pi^{-1}c_P(x)$. Hence
\[
  \lambda_{V,h}(c_P(x))
       =\vartheta(\pi)\,
              \lambda_{V,\phi_v^{-1}h}(c_P(\pi x)).
\]
By \eqref{sxrshort09}, pushing the family
at $S'$ to $Y_m$ gives the family with values
\[
        \eta_{x,h}
         -\vartheta(\pi)\eta_{\pi x,\phi_v^{-1}h}.
\]
The map $x\mapsto\pi x$ is an equivariant
bijection of $Y_m$. Thus \eqref{sxqpush09}
applied to the projection and to this
bijection gives
\[
  \operatorname{pr}(\Theta_{S'})_{V,h}
    \equiv(\Theta_S)_{V,h}
       -\vartheta(\pi)(\Theta_S)_{V,\phi_v^{-1}h}
           \pmod{\varpi^e}.
\]
As $\vartheta(\pi)=(1+z)^{\ell(\phi_v)}$, this
is precisely \eqref{sxtnorm09} on this
quotient. It does not use cancellation
of $w$.
\end{proof}

In particular for fixed tame additions the
factor in \eqref{sxtnorm09} is a unit in
$B_{\mathcal O}(C_S)$. Indeed its image
after residual augmentation keeping $z$ is
$1-(1+z)^{\log_p(q_v^{-1})}\ne0$, using
$\mu_p\subseteq E$ as in
Proposition~\ref{sxpunit09}. The same
binomial calculation works with any residue
degree at $v$. The residue criterion of
\S\ref{sxg09} applies. Consequently,
suppose a comparison
$\Theta_{S'}=u_{S'}J_{S'}(b)\Xi_{S'}$ is
known at $S'$, with $u_{S'}$ a positive
power series unit and $b$ on the fixed
local groups at $X\subseteq S$. Take the
rank-one trivial representation and
compatible local forms as in
Corollary~\ref{sxhuniv09}. Its determinant
has the same projected Euler factor up to
a positive power series unit $a$. Projection
of the comparison and cancellation in the
Laurent ring prove
\[
               \Theta_S=
                      \operatorname{pr}(u_{S'})a J_S(b)\Xi_S .
\]
The unit multiplying $J_S(b)$ is still in
the positive power series ring. This gives
descent of the comparison in the modulus
whenever the operator systems have the
stated compatibility. It is independent
of any descent of representations under
field extension.

\section{Unfolding the Gaussian integrals}\label{sxu09}

We now prove the analytic part of
\eqref{sxounf09}. We use a deformation
of the logarithms of the positive
coordinates. The key estimate allows
absolute summation over the unit orbits
using only the sum of the absolute values
on the quotient. In particular, no assertion
about the multiplicity with which individual
cones cover the positive orthant is needed.

\subsection{Notation and statement}

Write $d=[E:E_0]=r+1$. Order the embeddings
$\sigma_1,\ldots,\sigma_d:E\to\C$ above
the embedding of $E_0$ selected by
$\iota\sigma_0$. There is one embedding
in each complex conjugate pair, since
$E_0$ is imaginary quadratic. Write
\[
    N_+(x)=\prod_{i=1}^d\sigma_i(x),\qquad
    a_i(x)=|\sigma_i(x)|^2,\qquad
    l(x)=(\log a_i(x))_{i=1}^d
                     \quad(x\in E^\times).
\]
Thus $|N_+(x)|^2=N_{E/\Q}(x)$.
For the units $u_j$ of \S\ref{sxq09}
put $L_j=-l(u_j)$, $1\le j\le r$.
The rows $L_j$ form a real basis of the
hyperplane of coordinate sum zero.
Indeed the units have rational norm one,
and their logarithms form a full lattice
with kernel $\mu(E)$ by
\cite[Proposition~5.8 and Theorem~5.9]{MilANT}.
Using squared absolute values at the
complex places agrees with the product
formula. Negating all the rows simply
changes the chosen directions.
Put
\[
            A_*=\begin{pmatrix}\mathbf1\\ L_1\\
                           \vdots\\ L_r\end{pmatrix},
        \qquad \epsilon_*=\operatorname{sgn}\det A_* ,
\]
where $\mathbf1=(1,\ldots,1)$.
In rank zero the matrix has its single row
$\mathbf1$.

For $\pi\in S_r$ let
$b_0=1$ and $b_j=\prod_{h=1}^j u_{\pi(h)}$,
$1\le j\le r$, and form the matrix
\begin{equation}\label{sxub09}
       B_\pi=\big(a_i(b_j)^{-1}\big)_
                      {0\le j\le r,\ 1\le i\le d}.
\end{equation}
If $t=(t_0,\ldots,t_r)$ has positive
entries, set $h=tB_\pi$. Let $k$ be a
positive integer and $f:E^\times\to\C$ be
$U$-invariant with
\begin{equation}\label{sxuabs09}
               \sum_{x\in E^\times/U}|f(x)|<\infty .
\end{equation}
Define
\begin{align}
 G_\pi(f)&=\det B_\pi\int_{(0,\infty)^d}
             \Phi_f(tB_\pi)\,dt,\label{sxugauss09}\\
 \Phi_f(h)&=\sum_{x\in E^\times} f(x)
     \prod_{i=1}^d a_i(x)^k h_i^{k-1}
                                \exp(-a_i(x)h_i).
                             \label{sxuphi09}
\end{align}

\begin{thm}\label{sxuunf09}
The integrals converge absolutely, also
when one replaces the summands of
\eqref{sxuphi09} by their absolute values.
The following is the signed sum of the
integrals.
\begin{equation}\label{sxusign09}
   \sum_{\pi\in S_r}\operatorname{sgn}(\pi)G_\pi(f)
       =\epsilon_*\,w\,((k-1)!)^d
                        \sum_{x\in E^\times/U} f(x).
\end{equation}
Singular $B_\pi$ are allowed. The sign
does not depend on $f$ or $k$.
\end{thm}

\subsection{A periodic change of coordinates}

We give a preliminary calculation with
ordinary real integrals. For $z\in\R^d$ let
\[
              \omega(z)=\prod_i\exp(kz_i-e^{z_i}).
\]
With the sum norm $\|\cdot\|_1$ we have
for positive constants $C,c$
\begin{equation}\label{sxudec09}
            |\omega(z)|+\sum_i|\partial_i\omega(z)|
                           \le C e^{-c\|z\|_1}.
\end{equation}
For a negative coordinate the corresponding
factor is at most $e^{kz_i}$, and for a
positive one the decay at infinity dominates
any ordinary exponential in $z_i$. A first
derivative introduces the multiplier
$k-e^{z_i}$, which preserves the bound after
adjustment of the constants.

Write the row variable $v=(s,y)$ in
$\R\times\R^r$. Let $b:\R^r\to\R^d$ be
continuous and $\Z^r$-periodic. Assume that
on a finite triangulation of the unit cube
and its translates it is smooth up to the
boundary on each simplex, with bounded
first and second derivatives on each piece.
Use the row convention for derivatives,
the $i$th row being the derivative with
respect to the $i$th variable. Then for any
$a\in\R^d$, putting $F(v)=vA_*+b(y)$, we
have
\begin{equation}\label{sxuhom09}
     \int_{\R^d}\omega(a+F(v))\det D F(v)\,dv
                         =\epsilon_* ((k-1)!)^d.
\end{equation}
Derivatives on the lower dimensional faces
can be chosen arbitrarily without affecting
the integral.

Here are the details. For $0\le q\le1$ set
$F_q(v)=vA_*+q b(y)$ and denote its derivative
rows by $M_i$. By \eqref{sxudec09} the
absolute integrands, including the
$q$-derivative on each smooth piece, are at
most a fixed constant times
\[
                        e^{-c\|a+vA_*\|_1}.
\]
The constant is independent of $q,a$ since
$b$ and its derivatives are bounded. The
integral of this bound is
$|\det A_*|^{-1}(2/c)^d$, apart from the
constant. For an invertible linear change
this volume factor follows by decomposing
the matrix into permutations, shears and
individual scalings. On bounded regions
these use just a change of the order of
the coordinates, a translation in one
coordinate with the others fixed and the
one-variable scaling rule. One can first
use continuous compactly supported functions
and then exhaust by cutoffs, since for
fixed $a$ the bound decays exponentially
in $\|v\|_1$ by invertibility.

Let $J=\det(M_1,\ldots,M_d)$ using these rows,
and $J_i$ the determinant replacing row $i$
by $b(y)$. On each smooth piece
\begin{equation}\label{sxudiv09}
    \partial_q\big(\omega(a+F_q)J\big)
             =\sum_{i=1}^d
                     \partial_{v_i}\big(\omega(a+F_q)J_i\big).
\end{equation}
For derivatives on $\omega$ use
$\sum_i J_i M_i=J b(y)$ by cofactor expansion,
valid for singular matrices too. In the sum
of derivatives of $J_i$, differentiating
the replaced row accounts for $\partial_q J$.
Differentiating another row $j$ gives a
mixed derivative of $F_q$. It cancels with
the term with $i,j$ exchanged by equality
of mixed derivatives and a row interchange.

Integrate \eqref{sxudiv09} on $[-N,N]^d$
with $N$ a positive integer, piece by piece.
For a polytope, the integral of
$\partial_{v_i}$ of a smooth function is
the sum over faces of the integral of the
function times the $i$th component of the
outward unit normal. Indeed slice by lines
parallel to the $i$th axis and use the two
endpoint values. The projection of a flat
face multiplies its area by the absolute
normal component, by taking an orthonormal
tangent basis and expanding the determinant
with the last column the coordinate unit
vector. Parallel faces with zero component
contribute nothing, and edges can be omitted
since their projections have zero volume
in dimension $d-1$.

The internal fluxes cancel. For a fixed
normal $n$ the expression $\sum_i n_i J_i$
is the determinant with first row $b$ and
remaining rows the tangential derivatives
in a basis of the face which, preceded by
$n$, is positively oriented orthonormal.
This follows by taking those orthogonal
linear combinations of the derivative rows,
or by cofactor expansion in the first row.
The tangential derivatives agree from both
sides because the maps agree on the face.
The exterior flux tends to zero uniformly
in $q$, since for fixed $a$ it is bounded
by a polynomial in $N$ times $e^{-c' N}$
for some $c'>0$. Thus integrating also in
$q$ from zero to one and passing to the
limit proves equality of the integrals
at $q=1$ and $q=0$. There is no need to
assume that $F_q$ is injective. At $q=0$
a linear substitution with translation
yields
\[
   \epsilon_*\int_{\R^d}\omega(z)\,dz
       =\epsilon_*\left(\int_0^\infty
                                     t^{k-1}e^{-t}\,dt\right)^d
       =\epsilon_* ((k-1)!)^d
\]
by the changes $t=e^{z_i}$ and repeated
integration by parts. This proves
\eqref{sxuhom09}, including in dimension one.

\subsection{Proof of the unfolding formula}
\sectionopening{In this subsection, we evaluate the positive integrals by unfolding (Theorem~\ref{sxuunf09}).}

\begin{proof}[Proof of Theorem~\ref{sxuunf09}]
Write $yL=\sum_j y_j L_j$. Interpolate the
vertex values of $\exp(yL)$, componentwise,
by an affine function $P_0$ on each simplex
\[
         1\ge y_{\pi(1)}\ge\cdots\ge y_{\pi(r)}
                                                        \ge0
\]
of the unit cube. On this simplex the vertex
values in order from $0$ to $\mathbf1$ are
the rows of $B_\pi$ by \eqref{sxub09}.
Affine interpolations agree on a common
face since they agree on its vertices.
On opposite faces perpendicular to the
$j$th axis they differ by componentwise
multiplication by $\exp L_j$, for the same
reason. Thus $P_0$ is positive, bounded and
bounded away from zero on the cube, and
\[
             b(y)=\log P_0(y)-yL
\]
extends periodically with the regularity
required for \eqref{sxuhom09}. In rank
zero take $P_0=1$ and $b=0$. In the above
notation $F(s,y)=s\mathbf1+\log P_0(y)$
on the cube.

In the positive orthant let $e^s=\sum_j t_j$,
$y_{\pi(i)}=e^{-s}\sum_{j=i}^r t_j$.
The inverse is given by
\[
    t_j=e^s(Y_j-Y_{j+1}),\qquad
        Y_0=1,\quad Y_i=y_{\pi(i)}\ (1\le i\le r),
                        \quad Y_{r+1}=0 .
\]
It sends the interior of the simplex
times the real line bijectively onto the
orthant. Its volume factor is $e^{ds}$,
and the determinant in the variable order
$s,y_1,\ldots,y_r$ has the additional sign
$\operatorname{sgn}(\pi)$. Indeed changing
from the $t_j$ to their successive tail sums
has a triangular matrix with diagonal one.
The tail sums are $e^s,e^s Y_1,\ldots,e^sY_r$.
This also proves the integral substitution
by one-dimensional changes after the linear
one. The differences $Y_j-Y_{j+1}$ are
the barycentric coefficients on this simplex.
Consequently $h=tB_\pi=e^s P_0(y)$ and
\[
        \log h=F(v),\qquad
        \det D F(v)=
        \operatorname{sgn}(\pi)\det B_\pi
                                  \frac{e^{ds}}{\prod_i h_i}.
\]
This is a chain rule computation, valid even
for singular $B_\pi$. The individual summands
of $\Phi_f(h)$ multiplied by $\prod_i h_i$
are exactly $f(x)\omega(l(x)+\log h)$.

We justify summation at fixed $h$ and
integration. Write $u^m=\prod_j u_j^{m_j}$
for $m\in\Z^r$. Then
$l(xu^m)=l(x)-mL$. The sum
$\sum_m|\omega(z-mL)|$ is bounded independently
of $z$ and converges locally uniformly
in $z$. Indeed write $z=(s,y)A_*$ and
use $\|(s,y-m)A_*\|_1\ge c_1\|(s,y-m)\|_1$
for some $c_1>0$. Now \eqref{sxudec09}
bounds the sum by a product of translated
geometric tails, uniformly bounded by
subtracting the integer parts of the $y_j$.
For bounded $z$ this gives uniform decay of
the tails. Thus summing over $H$ and then
using \eqref{sxuabs09} and $[U:H]=w$ proves
absolute convergence in \eqref{sxuphi09},
locally uniform on the positive orthant.

For the integral, $e^{ds}/\prod_i h_i=
1/\prod_i P_0(y)_i$ is bounded even
without $\det B_\pi$. For one $H$-orbit
represented by $x$, the sum of the
absolute integrals over all pieces and
all $m$, omitting $|f(x)|$, is therefore
bounded by a constant times
\[
  \sum_{m\in\Z^r}\int_{\R\times[0,1]^r}
        e^{-c\|l(x)+(s,y-m)A_*\|_1}\,ds\,dy
      =\frac{(2/c)^d}{|\det A_*|}.
\]
We used boundedness of $b$ and tiled $\R^r$
by translates of the cube. The equality
can be checked on growing boxes followed by
the exponential tail bound. This is uniform
in $x$. Multiplying by $|f(x)|$ and summing
over $H$-orbits proves the required absolute
integrability and allows summation before
or after integration. Explicitly, finite
partial sums converge uniformly on compact
subsets, and the integrated absolute tails
are bounded by the corresponding tails of
the convergent sum of absolute integrals,
first on compact subsets and then on
exhausting the orthant. This proves the
convergence assertion even for a singular
matrix.

In the signed sum, combining the simplex
integrals for the same $H$-orbit now gives
\begin{align*}
 & f(x)\sum_{m\in\Z^r}\int_{\R\times[0,1]^r}
       \omega(l(x)-mL+F(v))\,\det D F(v)\,dv \\
 &\hspace{12mm}=
       f(x)\int_{\R^d}
             \omega(l(x)+F(v))\,\det D F(v)\,dv\\
 &\hspace{12mm}=
                   f(x)\epsilon_* ((k-1)!)^d .
\end{align*}
The first equality uses periodicity of $b$
and translation of $y$ by $-m$, the second
uses \eqref{sxuhom09}. Finally each $U$-orbit
is the union of $w$ distinct $H$-orbits,
since multiplication on $E^\times$ is free.
Their $f$-values agree. This proves
\eqref{sxusign09}.
\end{proof}

In particular, for any finite idele $b$ we
may take
\begin{equation}\label{sxuf09}
                  f(x)=\iota(T_b(x,\chi)).
\end{equation}
Unit invariance was proved after
\eqref{sxpdv09}. Extend $b$ to a full list
of ideal class representatives. Absolute
summability and the value of the sum on
the quotient follow from
Theorem~\ref{sxptate09}. Thus the value
in \eqref{sxusign09} for this choice is
$\epsilon_* w ((k-1)!)^d\iota(Z_b(\chi))$.
No limiting interchange through the field
isomorphism $\iota$ is involved.

\section{Admissible test functions for comparison of the two cocycles}\label{sxv09}

We next reduce the comparison with
\eqref{sxugauss09} to test functions on coordinate
hyperplanes. A complication is that a
test function valid for one string of subspaces
need not be valid for a longer string.
We work directly with the Fourier variable
at $j$. This makes it possible to subdivide
a given test function into finitely many admissible
pieces when changing the strings.

\subsection{An additive test function and its transform}

Let $V=E$ viewed as a vector space of
dimension $d$ over $E_0$. In this and the
following sections $V$ is a vector space,
and the vertices will be specified separately.
Use
\[
   V_j=V\otimes_{\Q}\Q_j=\prod_{v\mid j} E_v,
       \qquad
   V^j=\prod_{v\nmid j}' E_v,\qquad
   V^{pj}=\prod_{v\nmid pj}' E_v .
\]
The restricted products use integral
components at almost all finite places.
For an $E_0$-subspace $W\subset V$ use
$W_j,W^{pj}$ given by scalar extension as
a rational subspace. More explicitly,
choose a rational basis of $V$. In the
induced coordinates $V^j$ is a product of
$[E:\Q]$ copies of the finite adeles of
$\Q$ away from $j$, and similarly for
$V^{pj}$.

This follows from the product
decomposition in \S\ref{sxp09} for each
prime and the fact that the rational
basis differs from an integral basis
by an invertible matrix integral with
integral inverse away from finitely many
primes. Use a basis adapted to $W$ to
define $W^{pj}$ by setting the complementary
coordinates to zero. This definition is
independent of the adapted basis and gives
a closed subspace. We use the dual $V_j^*$
over $\Q_j$, with the identification
\[
              \xi(x_j)=
               \sum_{v\mid j}\tr_{E_v/\Q_j}(\xi_v x_v).
\]
This is perfect. For a nonzero component of
$\xi$ pair with its inverse in that
component and zero elsewhere to get the
nonzero local degree. The dimensions agree.
Use on $V_j^*$ the additive product volume
of \S\ref{sxp09} in these coordinates.
Write $\mathfrak e=\iota\circ e_j$.

For a compactly supported locally constant
complex function $A$ on $V^j\times V_j^*$
define a function on $V$ by
\begin{equation}\label{sxvfour09}
      \varphi_A(x)=
       \int_{V_j^*} A(x^j,\xi)\mathfrak e(\xi(x_j))\,d\xi
                    \qquad(x\in V),
\end{equation}
using the diagonal images of $x$. Every
such test function is a finite linear combination
of indicators of product boxes. Indeed
each point of the nonzero set has a
compact open box on which the test function is
constant, and this set is closed in the
compact support. Refine a finite cover by
intersections and differences. Compact
opens at the finitely many restricted
coordinates can themselves be partitioned
into cosets of sufficiently small additive
lattices by compactness. The same statements
hold on any open subset on extending
compactly supported test functions by zero.

For a subspace $W$, write $W_j^\perp$ for
its annihilator in $V_j^*$. For a finite
ordered string $\mathbf W$ of $E_0$-subspaces,
call a test function $A$ admissible on that string
when every $(y,\xi)$ in its support satisfies
\begin{equation}\label{sxvadm09}
 \begin{split}
    &y^{pj}\ne0,\qquad
       y^{pj}\notin W^{pj}\quad(W\in\mathbf W),\\
    &\xi\notin D_j^\perp
        \quad\text{for every nonzero intersection }D
                \text{ of members of }\mathbf W .
 \end{split}
\end{equation}
Include $D=V$ from the empty selection.
These requirements are open conditions and
are inherited by substrings. The test functions
admissible for a given string form a
vector space.

\begin{lem}\label{sxvlat09}
The function $\varphi_A$ is bounded and
supported on a full lattice in the rational
vector space $V$. It is periodic by a
full sublattice. For admissible $A$ it
vanishes at zero and on each member $W$
of the string. Moreover, for every $D$
in the last line of \eqref{sxvadm09} one
can split $A$ as a finite sum of test functions $B$
supported inside its support such that,
for each $B$, some $u\in D$ and some
$\lambda\in\C$, $|\lambda|=1$, $\lambda\ne1$,
satisfy
\begin{equation}\label{sxvdiff09}
                 \varphi_B(x+u)=\lambda\varphi_B(x)
                              \qquad (x\in V).
\end{equation}
One may take a simultaneous subdivision
for finitely many $D$, with $u,\lambda$
depending also on $D$.
\end{lem}
\begin{proof}
The transform in the $j$-coordinate is
again locally constant of compact support.
On a coset of an open compact additive
lattice the integral of a character
equals zero unless it is trivial on the
lattice, by translation. If trivial, it
is the volume times the value at the
coset representative. Triviality says
that $x_j$ lies in the dual lattice defined
by integral pairings, compact and open
in dual coordinates. The remaining
character is locally constant. This proves
the assertion box by box. Thus the full
test function after transformation is bounded,
supported inside $m^{-1}\widehat{\mathcal O}_E$
and invariant by $m\widehat{\mathcal O}_E$
for a positive integer $m$. Here the hat
means the product of the finite local
integer rings. A common $m$ exists by
clearing the finitely many denominators
and imposing the finitely many required
local congruences in a box decomposition.
On diagonal points these two lattices give
$m^{-1}\mathcal O_E$ and $m\mathcal O_E$,
respectively, by integrality at all finite
places. The vanishing follows from the
conditions away from $pj$.

Before taking the transform there is a
common period subgroup of $A$ in $V^j$
containing $m'\prod_{v\nmid j}\mathcal O_v$
for some positive $m'$, by the same argument.
For $D$ as stated, choose a rational basis
of $D$ scaled to consist of integral elements.
At any $\xi$ in the projection of the
support, one of these elements $b$ has
$\xi(b)\ne0$ because this basis spans $D_j$.
For $u=m'j^{-a} b$ with $a$ large,
$\mathfrak e(\xi(u))\ne1$ since the kernel
on $\Q_j$ is $\Z_j$. This value is constant
in a neighbourhood of $\xi$. Partition the
compact projection into finitely many
compact open pieces using such neighbourhoods,
and restrict $A$ in $\xi$ to these pieces.
This leaves the periods in $V^j$ unchanged.
The transformation formula
\eqref{sxvdiff09} follows from $u^j$ being
such a period and the character identity.
Refine the partitions for several $D$.
\end{proof}

\subsection{The arithmetic test function in these coordinates}

Fix $\chi$ as in \eqref{sxnchi09} and take
the strict modulus condition \eqref{sxtlevel09}.
For a finite idele $b$ and $(y,\xi)\in
V^j\times V_j^*$ with each $\xi_v\ne0$,
let $y[\xi]$ agree with $y$ away from $j$
and with $\xi_v^{-1}$ at $v\mid j$.
On the support of the shell test function of
\S\ref{sxp09} set
\begin{equation}\label{sxvinput09}
 A_b(y,\xi)=\iota\left(
       \sigma_0\left(\prod_{v\mid p}
               N_{E_v/E_{0,p}} y_v\right)^k
                f_{b,\chi}(y[\xi])\right)
                       \prod_{v\mid j}|\xi_v|_v^{-1},
\end{equation}
and set it equal to zero elsewhere, including
when a component of $\xi$ is zero.
The inverse images of the shell in these
coordinates are compact open. At each
$p$-place the quotient of the local
character by the indicated $k$th power
norm is trivial on an open subgroup of
the units by \eqref{sxnsides09}. The norm
in \eqref{sxvinput09} cancels that power
in the inverse argument of the test function.
All remaining factors are locally constant.
This establishes local constancy before
applying the field isomorphism, and all
values on which it is used belong to
$\overline{\Q}_p$ since the local norms
lie in $E_{0,p}$ and $\chi$ takes values
there under $\sigma_0$ up to finite
roots of unity. The set is
disjoint from $y^{pj}=0$ because some
place of $S$ lies outside $P_p\cup J$.
It is also disjoint from $\xi=0$. Thus
$A_b$ is admissible on every string of
zero subspaces.

For $x\in E^\times$ the finite sum in
\eqref{sxvfour09} for this test function is
\begin{equation}\label{sxvprod09}
             \varphi_{A_b}(x)=N_+(x)^k f(x),
                   \qquad f(x)=\iota(T_b(x,\chi)).
\end{equation}
Indeed the product of the local norms of
a diagonal element is its relative norm
in $E_{0,p}$ by the multiplication matrix
after extension of scalars. After applying
$\iota\sigma_0$ it is the product of the
$d$ chosen embeddings. The remaining
integral is exactly \eqref{sxpfour09}
with the volume factors included. All
volumes in the finite sum are rational.
At zero $\varphi_{A_b}(0)=0$ already by
Lemma~\ref{sxvlat09}.

Use the action of $U$ on the space of test functions
given by
\begin{equation}\label{sxvact09}
             (u A)(y,\xi)
                 =N_+(u)^k A(u^{-1}y,u\xi),
\end{equation}
where $u\xi$ denotes the form $x\mapsto\xi(ux)$.
It preserves admissibility when each subspace
is multiplied by $u$. Changing the variable
in \eqref{sxvfour09} gives
\[
              \varphi_{u A}(u x)=N_+(u)^k\varphi_A(x),
\]
since a unit preserves the $j$-volume.
In fact $u A_b=A_b$ as a test function. The change
inside \eqref{sxvinput09} multiplies
$y[\xi]$ by $u^{-1}$. The shell is unchanged
and the character factor is multiplied by
$\chi(u_S)=1$ since $u$ is principal and is
a unit outside $S$, where $\chi$ is unramified.
The inverse absolute values are unchanged
and the norm contributes $N_+(u)^{-k}$,
as required. This invariance holds before
restricting to diagonal $x$, a point needed
for comparing the two cocycles.

\section{A relative comparison on hyperplanes}\label{sxw09}

Here is the chain argument for the classical
comparison. It uses only the free unit lattice,
the invariant test function and two kinds of vertices.
The homotopy on the fixed test function is integral.
We apply it in characteristic zero. Any
additive map from a complex vector space to
a group of bounded exponent vanishes since
its source is divisible.

\subsection{A finite subdivision lemma}

Take a vertex set $I=I_0\sqcup I_1$.
The ordinary vertices $I_0$ are indexed by
the zero subspace, with at least one vertex.
An auxiliary vertex in $I_1$ is indexed by
a hyperplane over $E_0$. Require that every
such hyperplane occurs. Even in dimension
one we keep the two kinds of vertices
separate, though both then carry subspace
zero. Use the group $H$ of free units of
\S\ref{sxq09}, acting on $I$ preserving
both kinds and multiplying the indices by
the unit. On test functions use
\eqref{sxvact09}. Write $W_i$ for the index
of $i$ and $\mathbf W(t)$ for the string
of indices of a vertex string $t$.

\begin{lem}\label{sxwhy09}
For finitely many strings $t$ and test functions $A_t$
admissible on the respective $\mathbf W(t)$,
there are disjoint compact open sets $B_\nu$
covering their supports and auxiliary
vertices $i_\nu$ such that
$\mathbf1_{B_\nu}A_t$ is admissible for
the string obtained by prefixing $i_\nu$ to
$t$, for every $\nu,t$.
\end{lem}
\begin{proof}
At a point $(y,\xi)$ in the union of the
supports, consider just the strings with
that point in their support. For each
nonzero intersection $D$ of their indices,
taken within one string and including $V$,
we have $\xi|_{D_j}\ne0$. In this proof
$D_j$ denotes scalar extension at the
rational prime $j$ of \S\ref{sxv09}.
Choose $b_D\in D$ with $\xi(b_D)\ne0$,
possible using a rational basis. For
$\dim_{E_0}D\ge2$ choose also $c_D\in D$
independent of $b_D$ over $E_0$.
We seek an $E_0$-linear form $l$ on $V$.
Impose the conditions
\begin{align*}
    l(b_D)&\ne0 &&(\dim_{E_0}D=1),\\
    \xi\big(l(c_D)b_D-l(b_D)c_D\big)&\ne0
                                      &&(\dim_{E_0}D\ge2).
\end{align*}
Each excludes a proper rational linear
subspace of $\operatorname{Hom}_{E_0}(V,E_0)$.
For the second, use a form taking values
$1,0$ on $c_D,b_D$ respectively.
Also require $l(y^{pj})\ne0$, using the
extension of $l$ to the adeles away from
$pj$. This excludes a proper rational
linear subspace because some coordinate
projection in an $E_0$-basis detects the
nonzero $y^{pj}$. A rational vector space
cannot be covered by finitely many proper
linear subspaces. Indeed take a nonzero
rational linear equation for each and use
that their product cannot vanish everywhere,
by induction on the number of coordinates
over an infinite field.

Use a vertex carrying $\ker l$. The point
avoids this hyperplane away from $pj$.
The only new intersections are
$D\cap\ker l$. In dimension one for $D$
they vanish. In higher dimension the
displayed vector in the kernel shows that
$\xi$ is nonzero on each such intersection.
Thus the new string is admissible at this
point. By openness the same choice works
on a compact open neighbourhood, which
can in addition miss the finitely many
supports not containing the point.
Compactness now gives a finite cover,
made disjoint by subtracting previous
members. This proves the lemma.
\end{proof}

\subsection{Comparison for the unit lattice}

Form an abelian chain group $B_m$ for
$m\ge0$ by taking the direct sum, over
strings $t$ of length $m+1$, of the additive
groups of test functions admissible for $\mathbf W(t)$.
Denote a summand element by $[t,A]$. Boundary
is alternating deletion with the same $A$.
It is defined since admissibility descends
to faces. Let $B'_m$ be the subgroup on
all-auxiliary strings, a subcomplex.
The action $[t,A]\mapsto[u t,u A]$ is a
chain action by \eqref{sxvact09}.

The quotient $B/B'$ is acyclic in all
nonnegative degrees. Indeed lift a cycle
to a finite chain $z$ with $\partial z$
in $B'$, and apply Lemma~\ref{sxwhy09} to
its coefficients. For each piece of the
partition restrict the coefficients of $z$
to that piece, obtaining $z_\nu$. This commutes
with boundary, hence $\partial z_\nu\in B'$.
Prefix $i_\nu$ to the strings of $z_\nu$,
denoting the result by $h_\nu z_\nu$. In positive
degree ordinary deletion gives
\[
                \partial(h_\nu z_\nu)=
                          z_\nu-h_\nu(\partial z_\nu).
\]
The second term is entirely auxiliary,
and prefixing to these faces is allowed by
admissibility for the longer strings.
In degree zero the correction term is the
vertex $i_\nu$ carrying the sum of the test functions
of the piece, again auxiliary. Summing over
pieces proves the assertion. In particular
the subdivision can depend on the cycle.
We do not assert existence of a single
prefix that works for all test functions.

Let $\kappa,\kappa'$ be additive functions
of $[t,A]$ in degree $r=d-1$ with values
in an abelian group. Assume each is closed,
meaning that it annihilates boundaries from
degree $r+1$, and invariant under $H$. Let
\[
               \kappa(t,A)=\kappa'(t,A)
                 \quad\text{on all-auxiliary strings.}
\]
Fix an $H$-invariant test function $A$ admissible
for zero subspaces and a vertex $o\in I_0$.
For $\pi\in S_r$ use $b_i$ of
\eqref{sxub09} and the ordinary string
$t_\pi=(b_0 o,\ldots,b_r o)$.

\begin{thm}\label{sxwcmp09}
Under these assumptions
\begin{equation}\label{sxwalt09}
   \sum_{\pi\in S_r}\operatorname{sgn}(\pi)
                                   \kappa(t_\pi,A)
     =\sum_{\pi\in S_r}\operatorname{sgn}(\pi)
                                   \kappa'(t_\pi,A).
\end{equation}
\end{thm}
\begin{proof}
On the ordered string complex $C(H)$
as in \S\ref{sxq09}, use the chain map
\[
       F([g_0,\ldots,g_m])=
             [(g_0o,\ldots,g_mo),A]\quad\bmod B' .
\]
It is $H$-equivariant by invariance of the
test function. The complex $C(H)$ is degreewise
free over $\Z[H]$. The acyclicity just
proved gives an equivariant homotopy from
$F$ to zero. In detail, put $h_{-1}=0$
and for each orbit representative string
$t$ of degree $m$ choose $h_m(t)$ with
\[
     \partial h_m(t)=F(t)-h_{m-1}(\partial t).
\]
The right side is a cycle by the previous
identity and $\partial^2=0$. Extend by
equivariance and additivity. There is no
stabilizer obstruction since left
multiplication on strings of group elements
is free. We never need equivariant choices
in the subdivision lemma itself.

The signed sum of paths with vertices
$b_i$ is a cycle in $C(H)_H$ by
\eqref{sxqface09}, as each pair of opposite
faces differs by multiplication by $u_j$.
For $r=0$ use the single vertex.
The image of this cycle is a boundary in
$(B/B')_H$ by the homotopy. The difference
$\kappa-\kappa'$ descends to this quotient
and kills boundaries, proving
\eqref{sxwalt09}.
\end{proof}

The acyclicity needed here is relative to
the auxiliary strings, without a condition
that their common kernel have positive
dimension. This is why it suffices to use
one new hyperplane per piece, chosen by
avoiding finitely many linear equations.
No conclusion about all test-function-dependent
cohomology groups is required.

\section{The Gaussian cocycle for admissible test functions}\label{sxx09}

In order to use Theorem~\ref{sxwcmp09},
we construct and verify the analytic
cocycle, including for singular individual
forms. When some parameters are small
the theta sum needs cancellation before
integration. The oscillation
\eqref{sxvdiff09} in an appropriate
subspace gives that cancellation.

\subsection{Forms and the integral}

Use the embedding $\sigma=\iota\sigma_0$
of $E_0$ and an $E_0$-basis of $V$. Write
$z(x)\in\C^d$ for the coordinate column
of $x\in V$ under this embedding. A full
rational lattice goes to a full real
lattice in $\C^d$. Indeed the images of
$1$ and any nonreal element of $E_0$
form a real basis of $\C$, and any
rational basis change is invertible
over $\R$.

For every vertex $i$ let $M_i$ be a
positive semidefinite Hermitian matrix,
using the convention
\[
      Q_i(z)=z^t M_i\overline z,\qquad
      Q_i(z)=0\ \Longleftrightarrow\
          z\in W_{i,\C}:=\operatorname{span}_\C z(W_i).
\]
A nonnegative Hermitian form vanishes with
either argument in this kernel, by applying
nonnegativity to linear combinations with
an arbitrary other vector. Extension to
$\C$ commutes with finite intersections of
these subspaces, by row reduction on their
defining equations. Thus for every string
the kernel of the sum of the forms is
the extension of the common subspace.
For an $E_0$-subspace $W$ the quotient
map modulo $W_\C$ sends a full rational
lattice to a discrete set. Indeed use
a basis over $E_0$ adapted to $W$, in
which the lattice is contained in
$m^{-1}\mathcal O_{E_0}^d$ for some integer
$m>0$. The quotient projects away the first
coordinates. Also $z(x)\in W_\C$ implies
$x\in W$.

For a string $\mathbf i=(i_1,\ldots,i_n)$
and positive parameters $t=(t_1,\ldots,t_n)$
put
\[
 v_a(z)=M_{i_a}\overline z,\qquad
 \xi_t(z)=\sum_{a=1}^n t_a v_a(z),\qquad
 Q_t(z)=\sum_{a=1}^n t_a Q_{i_a}(z)=z^t\xi_t(z).
\]
In the next formulas superscript $t$ on
a vector means transpose. Fix a polynomial
$P$ on $\C^d$ in the complex coordinates
only. When $n=d$ write
\[
 D_{\mathbf i}(z)=\det(v_1(z),\ldots,v_d(z))
\]
with the displayed columns. For admissible
$A$ define
\begin{equation}\label{sxxgauss09}
 \mathcal G_P(\mathbf i,A)=
    \int_{(0,\infty)^d}\sum_{x\in V}
         \varphi_A(x)D_{\mathbf i}(z(x))
             P(\xi_t(z(x)))\exp(-Q_t(z(x)))\,dt .
\end{equation}
When the common subspace is nonzero all
determinants are zero, since all columns
annihilate that subspace by transpose
pairing, so $\mathcal G_P(\mathbf i,A)=0$.
Otherwise $Q_t$ is positive definite in
the open orthant. The sum converges there
locally uniformly, as do its derivatives
of any fixed order in $t$, by Gaussian
decay on the lattice of Lemma~\ref{sxvlat09}.
We will prove absolute convergence of the
integral of the sum and the identity
\begin{equation}\label{sxxclosed09}
       \sum_{a=1}^{d+1}(-1)^{a-1}
                   \mathcal G_P(\mathbf i^{\widehat a},A)=0
\end{equation}
for every admissible test function on a string
of $d+1$ vertices, with the indicated
deletions.

\subsection{Control at the boundary of the orthant}
\sectionopening{In this subsection, we estimate the contribution near the boundary of the orthant (Lemma~\ref{sxxdec09}).}

\begin{lem}\label{sxxdec09}
Suppose the common subspace of a string of
length $n\ge1$ is zero. For any polynomial
$R(t,z,\overline z)$ and admissible test function
$A$, the sum
\[
       S_R(t)=\sum_{x\in V}\varphi_A(x)
                      R(t,z(x),\overline{z(x)}) e^{-Q_t(z(x))}
\]
satisfies $|S_R(t)|\le C e^{-c\max_a t_a}$
on the positive orthant, with $c>0$.
In fact, put the $t_a$ in decreasing order
with their forms and let $m$ be the first
index where the intersection of the kernels
of the first $m$ forms is zero. When $t_m<1$
the bound holds with an extra factor $t_m^B$
for any specified $B\ge0$, with a constant
allowed to depend on $B$.
\end{lem}
\begin{proof}
Use the decreasing order, taking constants
over the finitely many orders at the end.
Set $T=t_1$ and $s=\min(1,t_m)$.
There is $c_0>0$ such that
\[
                 Q_t(z)\ge c_0 s |z|^2,
\]
by the positive minimum of the sum of the
first $m$ forms on the unit sphere. On the
support of $\varphi_A$ we also have
$Q_t(z(x))\ge c_1 T$ for some $c_1>0$.
Indeed $x\notin W_{i_1}$ by admissibility,
and on the discrete image of the supporting
lattice modulo this subspace the first form
is positive definite away from zero with
a positive lower bound. A vertex with
$W_{i_1}=V$ would force the test function to vanish
and needs no estimate.

Write $a$ for an upper bound on the degree
of $R$ in $z,\overline z$, and $b$ for
its degree in $t$. For any fixed full real
lattice $\Lambda$ in $\C^d$ and $c_2>0$
we use
\begin{equation}\label{sxxcount09}
  \sum_{z\in\Lambda}(1+|z|)^a
                            e^{-c_2 s |z|^2}
                       \ll s^{-d-a/2}\qquad(0<s\le1).
\end{equation}
In fact there are $O((1+R_0)^{2d})$ points
in a ball of radius $R_0$ by bounding their
integer coordinates in a lattice basis.
Use shells $q\le \sqrt s |z|<q+1$ for
integers $q\ge0$ and sum the resulting
polynomial times $e^{-c_2 q^2}$.
Splitting the exponent between the two
lower bounds for $Q_t$ and applying
\eqref{sxxcount09} gives
\begin{equation}\label{sxxlarge09}
              |S_R(t)|\ll
                 (1+T)^b e^{-c_1 T/2}s^{-d-a/2}.
\end{equation}
This suffices for $s=1$.

For $s<1$ let $D$ be the nonzero
intersection of the subspaces of the first
$m-1$ vertices, using $V$ if $m=1$.
Decompose the test function as in Lemma~\ref{sxvlat09}
for $D$ and work with one piece $B_0$ and
its $u,\lambda$. Set $w=z(u)$ and
$F_t(z)=R(t,z,\bar z)e^{-Q_t(z)}$.
Write $\Delta_w F(z)=F(z+w)-F(z)$.
Every sum at fixed $t$ is absolutely
convergent, so translating $x$ by $u$
shows that for $N\ge a$
\[
  (\lambda^{-1}-1)^N
       \sum_x \varphi_{B_0}(x)F_t(z(x))
          =\sum_x\varphi_{B_0}(x)
                                  \Delta_w^N F_t(z(x)).
\]
Indeed, reindexing by $x\mapsto x+u$ and
\eqref{sxvdiff09} give
\[
  \sum_x\varphi_{B_0}(x)F_t(z(x)+w)
     =\lambda^{-1}\sum_x\varphi_{B_0}(x)F_t(z(x)),
\]
and the formula follows by iteration.

Let $\partial_w$ be real directional
differentiation. For each integer $l\ge0$
we have
\[
  |\partial_w^l e^{-Q_t(z)}|
                \ll_l Q_t(w)^{l/2}e^{-Q_t(z)/2},
          \qquad Q_t(w)\ll s.
\]
For $l=0$ use factor one. The second bound
follows since $w$ lies in the first $m-1$
kernels and the other parameters are at most
$s$. For the first, expand $Q_t(z+h w)$ as
a quadratic in $h$. Its linear coefficient
has absolute value at most
$2\sqrt{Q_t(z)Q_t(w)}$ by nonnegativity,
and the quadratic coefficient is $Q_t(w)$.
Taking the coefficient of $h^l$ in the
exponential gives the stated factor times
a polynomial bound in $\sqrt{Q_t(z)}$ times
$e^{-Q_t(z)}$. The polynomial is absorbed
by half the exponential.

By the product rule, at most $a$ derivatives
can hit $R$. Integrate the $N$th derivative
of $F_t$ at $z+(h_1+\cdots+h_N)w$ over
$[0,1]^N$ to obtain the $N$th difference,
by repeated one-dimensional integration.
Since the shifts are bounded for fixed $N$
and $|z+w'|^2\ge |z|^2/2-|w'|^2$, we obtain
\[
 |\Delta_w^N F_t(z)|
    \ll_N (1+T)^b(1+|z|)^a
                s^{(N-a)/2} e^{-c_0 s |z|^2/4}.
\]
Use \eqref{sxxcount09}, boundedness of the
coefficients and $\lambda\ne1$. Summing the
finitely many pieces gives
\[
              |S_R(t)|\ll_N
                      (1+T)^b s^{(N-a)/2-d-a/2}.
\]
Take the geometric mean of this and
\eqref{sxxlarge09}. The resulting exponent
of $s$ is $N/4-d-3a/4$. Choosing $N$ sufficiently
large for the required $B$ and absorbing
$(1+T)^b$ in part of the exponential proves
the lemma.
\end{proof}

\subsection{The alternating boundary}

Lemma~\ref{sxxdec09} applies to the
integrand of \eqref{sxxgauss09} since the
factor multiplying the exponential is a
polynomial in $t,z,\bar z$ times
$\varphi_A(x)$. The bound is integrable,
as $\max_a t_a\ge \sum_a t_a/d$.
This proves existence and additivity
of $\mathcal G_P$ in the admissible test function.

For the closedness assertion take $n=d+1$.
Write $D_a(z)$ for the determinant omitting
$v_a(z)$ with the other columns in order.
If the common kernel of the full string is
nonzero every $D_a$ vanishes and there is
nothing to prove. Otherwise set
\[
   H_a(t)=\sum_{x\in V}\varphi_A(x)
      D_a(z(x)) P(\xi_t(z(x))) e^{-Q_t(z(x))}.
\]
Within the open orthant
\[
                \sum_a(-1)^{a-1}
                             \partial_{t_a}H_a(t)=0.
\]
Indeed for each $x$ the multiplier $D_a$
is independent of $t$. The derivative of
the remaining analytic expression is
linear in $v_a(z)$, since
$P(\xi)\exp(-z^t\xi)$ is holomorphic in
$\xi$ with $z$ fixed. The sum vanishes by
$\sum_a(-1)^{a-1}D_a v_a=0$, the determinant
identity obtained by repeating each row
in turn. Local uniform convergence allows
termwise differentiation. The absence of
conjugate variables of $\xi$ in $P$ is used
in this step.

Integrate on $[\delta,R]^{d+1}$ and use
the fundamental theorem of calculus in
$t_a$ for each term. All upper face
integrals tend to zero as $R\to\infty$
by Lemma~\ref{sxxdec09}, uniformly in
$0<\delta<1$. On the lower face $t_a=\delta$
the bound by an exponential in the largest
remaining variable is integrable, uniformly
in $\delta$. If the remaining forms have
a common nonzero kernel, $D_a$ vanishes
identically. Otherwise at fixed positive
remaining parameters the sum tends to
the integrand for the deleted string as
$\delta\to0$. On compact boxes bounded
away from zero this is uniform, since
the sum of the remaining weighted forms
is uniformly positive definite there.
The complement of such boxes has arbitrarily
small integral of the common bound by
taking the upper bound large and the lower
bound small. Thus the lower faces give
\eqref{sxxclosed09}, with one common minus
sign removed. This establishes closedness
without integrating individual lattice
points near a singular boundary face.

\section{Reduction to one-dimensional evaluations}\label{sxy09}

We relate the two calculations
\eqref{sxugauss09} and \eqref{sxxgauss09}
and determine exactly what is required of
the arithmetic calculation on the auxiliary
vertices. We will keep the arithmetic ingredient
as a separate hypothesis.

\subsection{The polynomial and the group action}

Use $I_0=H$ with $o=1$, and let $I_1$ be
all nonzero $E_0$-linear forms on $V$, with
index their kernel. Use $u l=l\circ u^{-1}$
for $u\in H$ and $l\in I_1$. The indices of
ordinary vertices are zero. For the basis
$e_1,\ldots,e_d$ of $V$ over $E_0$ used
in \S\ref{sxx09}, form the matrix
\[
    B=(\sigma_i(e_j))_{i,j=1}^d,
       \qquad B z(x)=(\sigma_i(x))_{i=1}^d .
\]
It is invertible. Otherwise a nontrivial
linear relation between the rows gives one
between the distinct embeddings as functions
on $E$. In a shortest relation with at least
two nonzero coefficients, replace $x$ by $ax$
and subtract the relation times one of the
$\sigma_i(a)$, choosing $a$ to distinguish
two of the embeddings. This gives a nonzero
shorter relation. One embedding alone cannot
give a relation since it takes one to one.

Define forms and a polynomial by
\begin{align}
   M_b&=B^t\operatorname{diag}
                (a_i(b)^{-1})\,\overline B
                      &&(b\in H),\label{sxymet09}\\
   M_l&=l^t\overline l &&(l\in I_1),\label{sxymet109}\\
   P_B(v)&=(\det B)^{-1}
           \left(\prod_{i=1}^d(B^{-t}v)_i\right)^{k-1}.
                         \label{sxypol09}
\end{align}
In the second formula $l$ on the right is
the row of its coordinates under $\sigma$.
Use $B^{-t}=(B^{-1})^t$. These are precisely
forms with the kernels specified by the
indices, since $Q_b$ is a positively weighted
sum of the squared absolute values of the
components of $Bz$ and $Q_l=|l z|^2$.
The polynomial has degree $d(k-1)$.

Let $R$ denote the matrix of multiplication
by $u\in H$ in the same coordinates. Then
\[
      B R=\operatorname{diag}(\sigma_i(u))B,
       \qquad \det R=N_+(u),
       \qquad R^t M_{u i}\overline R=M_i
\]
for every vertex $i$ of either kind.
Consequently the columns $v_a$ used in
\S\ref{sxx09} at $u\mathbf i$ and $Rz$
are $R^{-t}v_a(z)$. The determinant is
multiplied by $N_+(u)^{-1}$. Further,
\[
        P_B(R^{-t}v)=N_+(u)^{-(k-1)}P_B(v)
\]
by the first matrix identity. These factors
cancel $N_+(u)^k$ from \eqref{sxvact09}.
Reindexing $x$ by $ux$ therefore gives
\begin{equation}\label{sxyinv09}
            \mathcal G_{P_B}(u\mathbf i,u A)
                      =\mathcal G_{P_B}(\mathbf i,A).
\end{equation}
Here the reindexing is at positive $t$,
where the series is absolutely convergent
or termwise zero.

\subsection{Ordinary vertices}

Use the test function $A_b$ of \eqref{sxvinput09},
where $b$ is any of the shifted idele
representatives, and the string $t_\pi$
of Theorem~\ref{sxwcmp09}. Its ordinary
vertices are the global units $b_j$ of
\eqref{sxub09}. For $x\ne0$ let
$c=(\sigma_i(x))_i$ and $h=t B_\pi$
with parameters numbered from zero.
Then the columns in \S\ref{sxx09} comprise
the matrix
\[
     B^t\operatorname{diag}(\bar c) B_\pi^t .
\]
Thus the determinant is
$\det B\cdot\overline{N_+(x)}\det B_\pi$.
Moreover $B^{-t}\xi_t$ has components
$h_i\bar c_i$ and the quadratic exponent
is $\sum_i h_i|c_i|^2$. Multiplying the
determinant, \eqref{sxypol09} and
\eqref{sxvprod09} leaves exactly
\[
        \det B_\pi\cdot f(x)
                       \prod_i a_i(x)^k h_i^{k-1}.
\]
The zero term vanishes. Consequently
\begin{equation}\label{sxyord09}
          \mathcal G_{P_B}(t_\pi,A_b)=G_\pi(f)
          \qquad\big(f(x)=\iota(T_b(x,\chi))\big).
\end{equation}
In particular the determinant of the embedding
matrix contributes no additional period.

\subsection{Auxiliary vertices and product test functions}

For a string of $d$ auxiliary vertices let
$L:V\to E_0^d$ be the map whose rows are
their forms in order, and write $D$ for
its matrix under $\sigma$. If these rows
are dependent the common kernel is nonzero,
so \eqref{sxxgauss09} vanishes. In the
independent case write
\begin{equation}\label{sxycoef09}
           P_B(D^t v)=\sum_{\alpha}c_\alpha v^\alpha ,
                      \qquad |\alpha|=d(k-1).
\end{equation}
Use $L$ as coordinates on $V^j$ and the
corresponding dual coordinates at $j$.
Thus $y'=Ly$ and $\xi=L^*\xi'$, with
$(L^*\xi')(x)=\xi'(Lx)$. The $d$ dual
coordinates of $\xi'$ use the trace pairing
on $(E_0)_j$. Transport the test function as
\[
         A'(y',\xi')=
                c_j A(L^{-1} y',L^*\xi'),
                       \qquad d\xi=c_j\,d\xi'.
\]
The measure on the right uses product
volume one for the local integer rings in
the trace coordinates of each copy of
$(E_0)_j$. The positive rational $c_j$
is the volume, for the original measure,
of the image under $L^*$ of that unit
box. The same factor works on all test functions.
Indeed on cosets of scalar $j$-power
multiples of the box the volumes scale
by the index, and they partition any
compact open set at sufficiently large
depth. In particular we need no convention
of self-dual measure.

Admissibility becomes the requirement that
for every coordinate $i$ on the support
\begin{equation}\label{sxyaxis09}
             (y'_i)^{pj}\ne0,\qquad \xi'_i\ne0 .
\end{equation}
The first follows by avoiding the $i$th
coordinate hyperplane. For the second take
the intersection giving the $i$th coordinate
axis, using the empty selection for $d=1$.
Conversely each nonzero intersection
contains a coordinate axis. We can therefore
express $A'$ as a finite sum of products
of one-dimensional test functions $A'_i(y'_i,\xi'_i)$
supported where \eqref{sxyaxis09} holds.
Use product boxes inside these open sets
as in \S\ref{sxv09}, absorbing the scalar
coefficients in any one factor. Each product
corresponds to
\[
          \varphi_A(x)=\prod_i\varphi_i((Lx)_i),
     \qquad \varphi_i=\varphi_{A'_i}
\]
for its individual summand, by the finite
Fourier sums with the stated volume change.

For such a one-dimensional function put
\begin{equation}\label{sxyek09}
     E_m(\varphi)=
        \int_0^\infty \sum_{x\in E_0}\varphi(x)
          (t\,\overline{\sigma(x)})^m
             \overline{\sigma(x)}e^{-t|\sigma(x)|^2}\,dt,
                            \qquad m\ge0 .
\end{equation}
This normalization of the Eisenstein--Kronecker
value uses a real parameter without a factor
of $\pi$ in the exponent. The integral
converges absolutely after summation, by
Lemma~\ref{sxxdec09} for a single form
$|z|^2$ and the polynomial $v^m$ in
\eqref{sxxgauss09}. When $m\ge2$ one may
also sum the integrals, giving
\[
            E_m(\varphi)=m!\sum_{x\ne0}
                          \frac{\varphi(x)}{\sigma(x)^{m+1}} .
\]
Indeed integration of the absolute value
at one $x\ne0$ gives
$m!|\varphi(x)|/|\sigma(x)|^{m+1}$. There
are $O(R^2)$ points of the supporting
lattice in an absolute value ball of radius
$R\ge1$, so the dyadic bound is summable
for $m+1>2$. For $m=0,1$ we use the integral
itself throughout.

\begin{prop}\label{sxytensor09}
For independent auxiliary rows and each
product summand as above, one has
\begin{equation}\label{sxyaxisval09}
         \mathcal G_{P_B}(\mathbf i,A)=
              \det D\sum_\alpha c_\alpha
                         \prod_{i=1}^d E_{\alpha_i}(\varphi_i).
\end{equation}
\end{prop}
\begin{proof}
Let $z'=Dz(x)$, whose entries are
$\sigma((Lx)_i)$. The columns of
\S\ref{sxx09} make the matrix
$D^t\operatorname{diag}(\overline{z'})$.
Hence the determinant is
$\det D\prod_i\overline{z'_i}$,
the argument of $P_B$ is $D^t$ times the
column with entries $t_i\overline{z'_i}$,
and $Q_t(z(x))=\sum_i t_i|z'_i|^2$.
Expand \eqref{sxycoef09}. For positive
$t$, the sum over $V$ is a sum over
$E_0^d$ and factors for each $\alpha$
by absolute convergence. The resulting
one-variable sums are integrable in absolute
value by the preceding bound. Integrating
on product intervals and exhausting the
orthant gives \eqref{sxyaxisval09}.
\end{proof}

We have thus constructed a closed invariant
additive function on the admissible test functions,
with both its ordinary and auxiliary
normalizations explicit. The arithmetic
comparison must hold on all auxiliary
product test functions, including those obtained
after subdivision. Agreement just on the
particular invariant test function $A_b$ would
not suffice.

\subsection{The period and the suspension sign}

Let $\Omega\in\C_p^\times$ be the same
period as in \S\ref{sxo09}. Put
\[
      E_m^{\rm ar}(\varphi)=
                  \Omega^{-(m+1)}\iota^{-1}E_m(\varphi).
\]
Suppose a $\C_p$-valued rule
$\mathcal R(\mathbf i,A)$ on admissible
strings of $d$ vertices is additive in $A$,
closed and invariant in the sense of
Theorem~\ref{sxwcmp09}. Suppose it vanishes
on dependent auxiliary rows and on
independent auxiliary rows satisfies
\begin{equation}\label{sxyar09}
     \mathcal R(\mathbf i,A)=
         \sum_\alpha\iota^{-1}(\det D\cdot c_\alpha)
                      \prod_i E_{\alpha_i}^{\rm ar}(\varphi_i)
\end{equation}
for each product test function in these coordinates.
This is the product evaluation hypothesis.

Take $b=a\mathfrak d^n$ with a common idele
$\mathfrak d$. Form an ordered cube using
the positive unit directions $u_i$ on the
second scalar and endpoint index as the first
direction, as after \eqref{sxrcube09}.
Suppose the classical value $D_{a,n,\chi}$
is the signed sum on this cube of a rule
with the following suspension property for
$f_{b,\chi}$. The value on a path having
more than one upper vertex is zero. On a
path with exactly one upper vertex it is
$\mathcal R(\mathbf i,A_b)$, with $\mathbf i$
the ordered list of units at its lower
vertices. The value is independent of the
unit at the single upper vertex.

\begin{thm}\label{sxyresult09}
With these hypotheses, \eqref{sxounf09}
holds for $d_S=(-1)^r\epsilon_*$ and
$Z_{a,n,\chi}=Z_b(\chi)$ of
Theorem~\ref{sxptate09}.
\end{thm}
\begin{proof}
By \eqref{sxycoef09} the sum of all
$\alpha_i+1$ is $d(k-1)+d=dk$.
Thus \eqref{sxyar09} and
Proposition~\ref{sxytensor09} show equality
of $\Omega^{dk}\mathcal R$ and
$\iota^{-1}\mathcal G_{P_B}$ on every
auxiliary string, by finite additivity and
the dependent case. Both satisfy the
hypotheses of Theorem~\ref{sxwcmp09} by
\eqref{sxxclosed09} and \eqref{sxyinv09}.
Apply it to $A_b$, invariant by
\S\ref{sxv09}. Its ordinary integral sum
is given by \eqref{sxyord09} and
Theorem~\ref{sxuunf09}.

The only contributing paths take the
endpoint step last. Moving the first
direction to the last position contributes
$(-1)^r$. Thus
\begin{align*}
  \Omega^{dk} D_{a,n,\chi}
      &=(-1)^r\sum_\pi\operatorname{sgn}(\pi)
                               \iota^{-1}G_\pi(f)\\
      &=(-1)^r\epsilon_*\,w\,((k-1)!)^d Z_b(\chi).
\end{align*}
This is the asserted result, since the
sign is its own inverse. The order of
embeddings, the ordered basis of units
and $k$ are fixed. In particular the sign
works for all the characters $\chi$ and for
every shift of the class representatives.
\end{proof}

This reduction gives a criterion for the
classical values of the given arithmetic
operator. Simply defining an abstract
$\mathcal R$ by the Gaussian integral would
satisfy the comparison on auxiliary vertices,
but would leave the identification with
classical evaluations of the integral
distribution unproved.

\section{The integral test functions behind the product comparison}\label{sxz09}

We give sufficient hypotheses for the
arithmetic rule in \eqref{sxyar09} starting
with integer-valued functions away from
$p$. The Fourier subdivision of
\S\ref{sxw09} was in complex spaces of test functions.
This section justifies its use when the
kernel is initially linear only over the
integers. It also identifies the coordinate
transformation needed in the $p$-adic
vectors.

\subsection{Tame functions on a rational lattice}

For a full rational lattice $\Lambda$ use
$\Lambda[1/l]=\bigcup_{a\ge0}l^{-a}\Lambda$
for a prime $l$. Given a string $\mathbf W$
as in \S\ref{sxv09}, let $\mathcal T(\mathbf W)$
consist of integer functions $\phi$ on $V$
satisfying the following conditions.
\begin{enumerate}
\item For some full lattices the function
is supported on $\Lambda_1[1/p]$ and
periodic by $\Lambda_2[1/p]$.
\item For each $W$ on the string, and also
for $W=0$, it is zero on $W+\Lambda[1/j]$
for some full lattice $\Lambda$.
\item For every nonzero intersection $D$,
including $D=V$, there is a finite list
$u_1',\ldots,u_m'\in D$ and $a\ge0$ such
that every $j^a u_i'$ is a period and
\begin{equation}\label{sxzkill09}
       \sum_{0\le b_1,\ldots,b_m<j^a}
                  \phi\left(x+\sum_i b_i u_i'\right)=0
                                      \qquad(x\in V).
\end{equation}
\end{enumerate}
For this last condition the lists and
powers may depend on $D$. These functions
form an additive group. For the first two
requirements one may enlarge support lattices
and shrink period and vanishing lattices using
commensurability, obtained by clearing
denominators in basis changes. For the last
requirement the lists need a little care.
For any fixed vector of $V$, a multiple
by a sufficiently large integer prime to $j$
followed by a power of $j$ belongs to any
given full lattice. Hence for two functions
multiply all entries in the two lists by
a common integer prime to $j$ so a large
$j$-power makes every entry a period of
both. Multiplication by that integer
permutes the original residue sums.
Increasing the exponent repeats the sums,
and combining the lists adds further
summations over translates of zero. This
proves additivity. The functions have finite
range, since the localized support lattice
modulo its intersection with the localized
period lattice is finite. For instance, a
multiple of the support lattice is contained
in the period lattice, and the quotient of
$\Z[1/p]$ by any nonzero integer multiple
is finite by removing the power of $p$.
The groups are preserved under changes of
$E_0$-basis with the subspaces transported.
Deleting a member of the string only removes
requirements.

For a complex test function $B_0(y^{pj},\xi)$ with
compact support satisfying \eqref{sxvadm09},
define $\phi_{B_0}$ on $V$ by \eqref{sxvfour09}
without dependence on the $p$-coordinates.
Equivalently in that integral use
$B_0(x^{pj},\xi)$.

\begin{lem}\label{sxzint09}
This function is a finite complex linear
combination of members of
$\mathcal T(\mathbf W)$. Any additive map
from $\mathcal T(\mathbf W)$ to a vector
space over $\C_p$ extends uniquely to that
complex span by semilinearity for
$\iota^{-1}$.
\end{lem}
\begin{proof}
The lattice calculation of
Lemma~\ref{sxvlat09} now uses the finite
adeles away from $p$, giving the first
condition and finite range with complex
values. For the second condition project
the compact $y^{pj}$-support to the quotient
by $W^{pj}$. Its image misses zero and
is compact in a Hausdorff space, so misses
an entire neighbourhood of zero. A small
product lattice away from $pj$ maps into
that neighbourhood. It contains the images
of $\Lambda[1/j]$ for some sufficiently
small global lattice $\Lambda$, since $j$
is a unit at all places being considered.
This proves the second condition.

For each $D$ use the argument of
\eqref{sxvdiff09} omitting the $p$-variables.
In the partition of the $\xi$-support we
obtain for each piece one translating vector
in $D$, producing a nontrivial constant
eigenvalue on the transformed piece.
All these vectors are periods in the
$y^{pj}$ variables of all pieces. The
character values of every translating
vector on the whole compact $\xi$-support
are killed by one power $j^a$. Indeed each
pairing lies in a common bounded subset
of $\Q_j$. Thus all $j^a$ multiples give
periods on every piece. The sum in
\eqref{sxzkill09} with this list of vectors
vanishes on each piece, by summing first
over the vector giving its nontrivial
eigenvalue. This proves the third condition.

Choose a rational basis for the rational
span of the finite range of $\phi_{B_0}$.
Each coordinate function retains the three
conditions, which use only zeros, translations
and integer sums. Clear their finitely many
denominators to get integer functions.
For uniqueness and well-definedness of
extension, any finite list of integer
functions lies in the span of a rationally
independent sublist. A rationally independent
list stays independent over $\C$. Indeed the
evaluation rows span the full dual over
$\Q$, or there would be a rational relation.
A finite square nonsingular matrix of values
therefore shows independence. Additive
maps respect all rational relations by
clearing denominators, so also all complex
relations after applying $\iota^{-1}$ to
the scalars. This proves the lemma.
\end{proof}

We will also use products of one-dimensional
functions. For $V=E_0^d$ and the coordinate
hyperplanes, a product $\prod_i\phi_i(x_i)$
with $\phi_i$ in the one-dimensional
$\mathcal T(\varnothing)$ lies in
$\mathcal T(\mathbf W)$. Use products of
lattices for support, periods and vanishing.
For each nonzero coordinate intersection
choose a coordinate axis in it and apply
\eqref{sxzkill09} in that coordinate alone.

\subsection{An arithmetic rule on integer test functions}

A based subspace is a pair $(g,W)$ with
$g\in\GL_d(E_0)$ and $W$ an $E_0$-subspace
of $V$ in the fixed coordinates. A matrix
$\gamma\in\GL_d(E_0)$ acts by
$(g,W)\mapsto(\gamma g,\gamma W)$.
For a string $t$ of these pairs use
$\mathbf W(t)$ for the underlying subspaces.
In what follows $\Psi$ ranges over compactly
supported locally constant complex functions on
$V_p=(E_0)_p^d$ and $P$ over homogeneous
complex polynomials of degree $d(k-1)$ on
$\C^d$.

Here are sufficient arithmetic hypotheses.
Suppose we have a value
\[
              K(t,\phi,\Psi,P)\in\C_p,
               \qquad\phi\in\mathcal T(\mathbf W(t)),
\]
on strings of length $d$, additive in
$\phi$ and $\iota^{-1}$-semilinear separately
in $\Psi,P$. Require the following properties.
\begin{enumerate}
\item The rule is closed on every string
of length $d+1$ for test functions in the corresponding
$\mathcal T$, and is zero when the common
subspace is nonzero.
\item With $R=\sigma(\gamma)$, meaning
entrywise embedding, and $\gamma_p$ the
induced map over $(E_0)_p$, require
\begin{equation}\label{sxzpull09}
 \begin{split}
 K(\gamma t,\phi,\Psi,P)
       &=K(t,\phi\circ\gamma,\Psi\circ\gamma_p,P^\gamma),\\
 P^\gamma(v)&=(\det R)^{-1}P(R^{-t}v).
 \end{split}
\end{equation}
Here $\phi$ is admissible on the transformed
string. The determinant can equivalently be
placed on $\Psi\circ\gamma_p$ since the two
arguments are semilinear for the same map.
These are right pullbacks. Indeed applying
the rule first for $\gamma$ then $\delta$
gives $P^{\gamma\delta}$, since
$(R S)^{-t}=R^{-t}S^{-t}$.
\item On the ordered coordinate hyperplanes,
one for each coordinate in order, with
arbitrary intertwining matrices, require the product rule
\begin{equation}\label{sxzprod09}
    K(t,\otimes_i\phi_i,\otimes_i\Psi_i,v^\alpha)
                =\prod_i K_1(\phi_i,\Psi_i,\alpha_i)
\end{equation}
for $\phi_i\in\mathcal T(\varnothing)$ in
one dimension and one-variable test functions $\Psi_i$.
Here $(\otimes_i\phi_i)(x)=\prod_i\phi_i(x_i)$,
and similarly for $\otimes_i\Psi_i$.
For each fixed $m$, use a one-dimensional
rule additive in the integer-valued function
$\phi_i$ and $\iota^{-1}$-semilinear in
$\Psi_i$.
\item For the one-dimensional transforms
$\phi_i=\phi_{B_i}$ of Lemma~\ref{sxzint09}
on the empty string, require
\begin{equation}\label{sxzper09}
         K_1(\phi_i,\Psi_i,m)
                    =\Omega^{-(m+1)}
                     \iota^{-1}E_m(\phi_i\cdot\Psi_i)
\end{equation}
after the extension of the lemma. On the
right $\Psi_i$ is evaluated on the $p$-component
of the diagonal argument, so the function
is the transform of a full one-dimensional
test function as in \eqref{sxyaxis09}. It suffices to
take $0\le m\le d(k-1)$.
\end{enumerate}
The last assertion is a one-dimensional
period comparison, including the two low
indices where the integral convention in
\eqref{sxyek09} matters. No factor of
$2\pi\sqrt{-1}$ occurs in this convention,
which has degree zero in the conjugate
polynomial variable. We do not deduce the
arithmetic hypotheses from the complex
Gaussian integrals.

\begin{prop}\label{sxzk09}
The four arithmetic hypotheses give a rule
$\mathcal R$ with all the properties required
before Theorem~\ref{sxyresult09}, up to
the separate identification with the
suspended classical values. At an ordinary
vertex $b$ the intertwining matrix is multiplication by
$b$, and the polynomial for the rule is
$P_B$ of \eqref{sxypol09}.
\end{prop}
\begin{proof}
Give each auxiliary vertex an $H$-equivariant
intertwining matrix. Indeed $H$ acts freely on nonzero
forms, since $l\circ u^{-1}=l$ with
$u\ne1$ would make $l$ vanish on the image
of multiplication by $u^{-1}-1$, which is
all of $E$. Choose one intertwining matrix per orbit and
translate it. Ordinary intertwining matrices as in the
statement are also equivariant. Denote by
$\widetilde t$ the resulting based string.

Write a full admissible test function as a sum of
products $A=\sum_\nu B_\nu(y^{pj},\xi)
\Psi_\nu(y_p)$. This can be done using
boxes inside the admissible open set,
whose conditions are independent of $y_p$.
Put
\begin{equation}\label{sxzrule09}
           \mathcal R(t,A)=\sum_\nu
             K(\widetilde t,\phi_{B_\nu},\Psi_\nu,P_B)
\end{equation}
using Lemma~\ref{sxzint09}. To see
independence of the expansion, refine
the finitely many $\Psi_\nu$ on a common
finite compact open partition of the union
of their supports. Move the scalar values
to the first factor. For a zero sum, the
resulting tame test function on each piece vanishes
identically by evaluation there. Its
transform is zero. This proves independence,
and additivity follows. For closedness on
a longer string the same expansion can be
used for every face, and the extension of
the integer rule is compatible under deletion
by uniqueness in Lemma~\ref{sxzint09}.
The same reasoning preserves the first
three arithmetic hypotheses under extension,
including the product identity by expanding
each one-dimensional function separately.

For $u\in H$, consider one transformed
summand under \eqref{sxvact09}, placing the
scalar $N_+(u)^k$ outside. Its tame transform
without this scalar is $\phi_{B_\nu}\circ u^{-1}$
and the $p$-factor is $\Psi_\nu\circ u^{-1}$,
where $u$ acts by multiplication. The first
assertion follows by changing $\xi$ to $u\xi$
in the integral, with no change of volume.
Applying \eqref{sxzpull09} with $\gamma$
multiplication by $u$ restores the original
two functions. The polynomial becomes
$N_+(u)^{-k} P_B$ by the calculation before
\eqref{sxyinv09}. This cancels the outside
scalar under semilinearity. Hence the rule
is invariant.

Finally use the independent auxiliary
coordinates of \S\ref{sxy09}. The original
based string is the image by
$\gamma=L^{-1}$ of the ordered coordinate
hyperplanes with suitable intertwining matrices. In
\eqref{sxzpull09}, $R=D^{-1}$. For each term
of \eqref{sxzrule09} the pulled tame
function $\phi_{B_\nu}\circ L^{-1}$ comes
from the test function
\[
       c_j B_\nu(L^{-1}(y')^{pj},L^*\xi')
\]
by changing the Fourier variable, with the
same $c_j$ as in \S\ref{sxy09}. The pulled
$p$-factor is $\Psi_\nu\circ L_p^{-1}$.
Thus the transported full test function is exactly
$A'$ there. The polynomial is
$\det D\cdot P_B(D^t v)$.
Decompose $A'$ into coordinate products,
and in each product split every factor
into a sum of a tame box times a $p$-box.
The resulting tame transforms are products
of one-dimensional transforms, since the
measure is now the product measure in the
dual coordinates. Equations
\eqref{sxzprod09}, \eqref{sxzper09} and
\eqref{sxycoef09} give \eqref{sxyar09} by
finite expansion. If the auxiliary rows
are dependent the first hypothesis gives
zero. This verifies the entire claim.
\end{proof}

\section{Summation before and after specialization}\label{sya09}

For the comparison in \eqref{sxocube09}
we need to pass from finite precision at
every coefficient to evaluation of a sum
of Laurent series. We give the details
since a bound for each coordinate separately
would leave the domain of simultaneous
evaluation undetermined.

\subsection{A uniform condition on a family}

Use the complete discrete valuation ring
$\mathcal O\subset\C_p$ of \S\ref{sxs09}
and a finitely generated abelian pro-$p$
group $H'$. Put
\[
     A=A_{\mathcal O}(H')=\mathcal O[[z]][[H']],
     \qquad
     B=B_{\mathcal O}(H')=L_{\mathcal O}[[H']],
     \qquad
     I=(\varpi,[h]-1\ (h\in H'))\subset A .
\]
Thus $I$ leaves the variable $z$ free.
We have
\begin{equation}\label{syacomp09}
          B=\varprojlim_b A[1/z]/I^b A[1/z].
\end{equation}
For a proof write $H'$ as a product of
finitely many copies of $\Z_p$ and a
finite abelian $p$-group. For the free part
use the power series description in
Lemma~\ref{kzofree09}, first reducing the
coefficient ring modulo $(\varpi,z)^a$
as in \S\ref{sxf09}. This identifies $A$
with a power series ring in the free
generators minus one over $\mathcal O[[z]]$,
extended by the finite group algebra.
Consider the reductions
\[
                A\longrightarrow
             (\mathcal O/\varpi^e)[[z]][H'/V]
\]
where $V$ is $p^l$ times the free part
and trivial in the finite group. They
are surjective and their kernels are
cofinal with powers of $I$. Indeed the
image of $I$ is nilpotent, first reducing
modulo $\varpi$ and then using Frobenius
on every element minus one in the finite
group. In the other direction, modulo
$I^b$ each free variable $X$ has $X^b=0$
and $(1+X)^{p^l}=1$ for large $l$.
For $0<i<b$ this follows from divisibility
of $\binom{p^l}{i}$ by $p^{l-v_p(i)}$
when $p^l\ge b$. For $e\ge b$ the map
to $A/I^b$ consequently factors through
the displayed reduction by substituting
the group generators. This is true even on
formal series since the free variables
become nilpotent in both targets.
Inverting $z$ preserves these quotient
descriptions, giving \eqref{syacomp09}.
The residue of $B$ is
$(\mathcal O/\varpi)((z))$ by augmentation
and reduction. In fact an element with
nonzero residue is a unit on every finite
quotient just used, with compatible inverses.

For $c,m\ge0$ integral use the subset
\[
   \mathcal B(c,m)=
      \left\{\sum_{h\ge0}z^{-ch-m}b_h:
             b_h\in I^h\right\}\subset B ,
\]
defined using \eqref{syacomp09}. The
remainder after summing $0\le h<K$ belongs
to $(IB)^K$. Indeed $I$ is finitely generated
by the power series description above.
Factor every $b_h$ for $h\ge K$ through the
finitely many degree $K$ monomials in these
generators, with coefficients in $I^{h-K}$.
For each monomial the resulting series
of coefficients converges in
\eqref{syacomp09}. Consider
a possibly infinite family $a_\nu\in B$
with the following condition for a single
pair $c,m$.
\begin{equation}\label{syanull09}
 \begin{split}
        &a_\nu\in\mathcal B(c,m)\quad\text{for all }\nu,\\
        &\text{for each }j\ge0,\quad
            z^{-j}a_\nu\in\mathcal B(c,0)
               \quad\text{outside a finite set of }\nu .
 \end{split}
\end{equation}
\begin{lem}\label{syaev09}
Let $D$ be a complete discretely valued
extension of $\operatorname{Frac}\mathcal O$
inside $\C_p$, with ring of integers
$\mathcal O_D$ and uniformizer $\pi_D$.
Let $\eta:H'\to\mathcal O_D^\times$ be
a continuous character. For a family as
in \eqref{syanull09} the images
$a_\nu(\eta)\in L_{\mathcal O_D}$ have
the following properties at every $0<r<1$
such that $|\pi_D|r^{-c}<1$.
\begin{enumerate}
\item All converge on $r\le|z|<1$ in the
sense of \eqref{sxmover09}, with
$M_r(a_\nu(\eta))\le r^{-m}$ and
$M_r(a_\nu(\eta))\to0$ off finite subsets.
\item These assertions about convergence
and decay off finite subsets hold at every
larger radius below one.
\end{enumerate}
\end{lem}
\begin{proof}
At each coefficient precision a finite
quotient suffices to evaluate $\eta$,
by compactness and continuity. Modulo
$\pi_D$ the character is trivial since
its finite image is a $p$-group in the
multiplicative group of a field of
characteristic $p$. Thus $I$ goes into
$\pi_D\mathcal O_D[[z]]$ and the evaluations
give compatible ring maps on the inverse
limits, extending the finite quotient
rule of \S\ref{sxm09}. The $h$th term of
an expansion in $\mathcal B(c,m)$ after
evaluation has norm at most
\[
               r^{-m}(|\pi_D|r^{-c})^h
\]
at radius $r$. This proves convergence and
the bound as in \eqref{sxmexp09}. Using
the expansion of $z^{-j}a_\nu$ instead gives
$M_r(a_\nu(\eta))\le r^j$ off a finite set.
As $j$ can be arbitrarily large this gives
the decay. The same argument applies at
each larger radius below one.
\end{proof}

More generally let $x_\nu\in L_{\mathcal O_D}$
satisfy \eqref{sxmover09} at one common
$r<1$, with $M_r(x_\nu)$ tending to zero
off finite subsets. We call this condition
summability at $r$. At $r<s<1$, writing
$s=r^\lambda$ with $0<\lambda<1$, one has
\[
 M_s(x_\nu)\le M_r(x_\nu)^\lambda
                    M_1(x_\nu)^{1-\lambda}
              \le M_r(x_\nu)^\lambda
\]
by taking suprema over coefficients.
The negative tails tend to zero at every
such $s$, so we have summability there
as well.

\begin{lem}\label{syasum09}
For a family summable at $r$ the sum belongs
to $L_{\mathcal O_D}$, can be evaluated termwise
at every argument with $r\le|z|<1$, and
reduces at every precision $\pi_D^e$ to
the limit of finite partial sums in the
Laurent series topology. In that topology
the subgroups $z^b(\mathcal O_D/\pi_D^e)[[z]]$,
$b\to+\infty$, form a base of neighbourhoods
of zero.
\end{lem}
\begin{proof}
At each exponent the coefficient sum
converges. Indeed partial sums over finite
subsets are Cauchy by the ultrametric
inequality and the bound at $r$. Completeness
suffices even with an arbitrary index set,
since the support is a countable union of
finite sets, using the bounds $M_r\ge1/b$
for positive integers $b$. The resulting
series $x$ has integral coefficients and
the difference from a finite partial sum
has norm at $r$ at most the supremum over
the omitted terms. Thus its weighted negative
tail tends to zero, by approximation by
finite sums, and $x\in L_{\mathcal O_D}$.
The same argument works at each $s$ with
$r\le s<1$. Since $|y(\alpha)|\le M_s(y)$
for every such series $y$ and $|\alpha|=s$, applied to $x$ minus a finite partial sum, we obtain
the asserted interchange. For every integer
$b$, any series of $M_r$-norm less than
$|\pi_D|^e r^b$ has coefficients divisible
by $\pi_D^e$ in all degrees $\le b$.
This proves the last assertion by the same
approximation.
\end{proof}

At finite precision we only use this
topology to compare sums. For example, if
a proposed sum has errors in
$(\pi_D,z)^n B_0$ for all sufficiently
large finite subsets at each $n$, where
$B_0$ is a fixed finitely generated module
over $\mathcal O_D[[z]]$ inside
$L_{\mathcal O_D}$, then it agrees with
the sum in Lemma~\ref{syasum09}. Indeed,
modulo $\pi_D^e$ all the generators have a
common lower degree bound $b_0(e)$ and for
$n\ge e$ the errors have lower degree bound
$b_0(e)+n-e+1$. The same observation holds
for errors at a single precision with a
module finitely generated at that precision.
The Laurent series topology is Hausdorff
and multiplication by a fixed Laurent series
is continuous in it, since its lower degree
bound shifts any given bound by a fixed
integer. In particular uniqueness here does
not require a bound uniform in $e$. We retain
locally constant test functions as in \S\ref{sxs09}.

\begin{cor}\label{syaprod09}
For a finite nonempty set of places $v$
let $(x_{v,\gamma})_{\gamma\in N_v}$ be
families in $L_{\mathcal O_D}$ summable at
some $r_v<1$. Let $q:N\to\prod_v N_v$
be injective and $b_\nu\in\mathcal O_D[[z]]$
for $\nu\in N$. Then the family
\[
           b_\nu\prod_v x_{v,q_v(\nu)}
\]
is summable at $\max_v r_v$.
\end{cor}
\begin{proof}
At this radius each family is bounded and
tends to zero off finite sets, and
$M_s(b_\nu)\le1$ for all $\nu$, where
$s=\max_v r_v$. Hence for any positive
threshold the products attaining at least
that threshold have every index in a fixed
finite set at its place. Only finitely many
$\nu$ therefore qualify.
\end{proof}

\section{A single local comparison unit from finite characters}\label{syb09}

We turn to the local factors in the
operator. The result will be conditional
on an interpolation property of integral
vectors. We prove the unit comparison
using only the indicator of the local unit
group and its finite character twists.

\subsection{Local arguments and transforms}

Fix a place $v\mid p$ with $p\ge7$.
Use $F=E_v$, $F_0=E_{0,p}$, $U_F=\mathcal
O_F^\times$, $U_0=\mathcal O_{F_0}^\times$,
and let $i:F^\times\to H_v$ be the
local reciprocity map to the maximal
abelian pro-$p$ quotient. Use the rings
of \S\ref{sya09} with $H'=H_v$ and also
with $H'=1$. Put
\[
          L(x)=\log_p\Nm_{F/\Q_p}(x).
\]
The logarithm kills $p$ and on a unit $y$
is $(p-1)^{-1}\log(y^{p-1})$ with the
ordinary series on $1+p\Z_p$. Its values
are in $p\Z_p$. By \eqref{cycnorm9} this
is precisely the restriction of $\ell$
at $v$, including on nonunits.

For an integral vector $\mathbf w=(w_\sigma)$
indexed by embeddings $F\to\C_p$, set
\[
          \omega_{\mathbf w}(x)=\prod_\sigma
                                       \sigma(x)^{w_\sigma}.
\]
Use only the two weights
\[
  \mathbf w_0=(p)_\sigma,\qquad
  w_{+,\sigma}=
    \begin{cases}
     k &\sigma|_{F_0}=\sigma_0,\\
     0 &\text{otherwise}.
    \end{cases}
\]
Both have strictly positive weights on
the selected side. A locally algebraic
character $\xi$ of weight $\mathbf w$ is
one with $\xi/\omega_{\mathbf w}$ locally
constant. For each of the two weights take
linear forms $T_{\mathbf w,\gamma}$ with
values in $\C_p$, indexed by a common set
$N_v$, on functions $h:F^\times\to\C_p$
for which $\omega_{\mathbf w}h$ is locally
constant of compact support. They are to be
fixed independently of the smooth character.
Thus for a locally constant $f$ supported
on $U_F$, extended by zero, we can use
\begin{equation}\label{syatr09}
 T_{\mathbf w,\gamma}
       \left(g\longmapsto\frac{f(p^n g)}{\xi(p^n g)}\right).
\end{equation}
Indeed multiplication by $\omega_{\mathbf w}(g)$
leaves a constant times a locally constant
function of $p^n g$. Here $p$ is the rational
prime, even at a ramified place.

Fix compatible primitive $p^b$th roots
$\zeta_b$. They define an additive character
$\mathbf e$ of $\Q_p$ of kernel $\Z_p$
by $\mathbf e(a/p^b)=\zeta_b^a$ for
$a\in\Z_p$. The power depends only on the
residue modulo $p^b$ and agrees on changing
$b$ by compatibility. Call $(n,\xi)$ of
the indicated weight admissible at depth
$j\ge0$ if $|\xi(u)-1|<1$ on $U_F$ and,
for some $a\in\Z_p^\times$,
\begin{equation}\label{syafar09}
    (\xi/\omega_{\mathbf w})(u)
          =\mathbf e(a L(u)/p^{2n})
      \qquad (u\in 1+p^{j+1}\mathcal O_F).
\end{equation}
The number $2n$ is the exponent in the
additive character. We make no identification
of $2n$ with the conductor exponent relative
to a uniformizer of $F$.
In fact write $e_F=v_F(p)$ and let
$\delta_F$ be the different exponent.
For all large $n$ at fixed $j$, the smooth
part in \eqref{syafar09} has conductor
exponent $2ne_F-\delta_F$. Indeed on
$1+\mathfrak p_F^m$ for $m$ large, the
logarithm is a bijection onto
$\mathfrak p_F^m$ by the exponential and
logarithm series, whose inverse identities
on $p\mathcal O_F$ are justified below by
the same estimates as on $p\Z_p$.
The logarithm of the norm is the trace of
the logarithm there by the product over
embeddings and the logarithm identity.
The trace image of $\mathfrak p_F^m$ is
$p^{\lfloor(m+\delta_F)/e_F\rfloor}\Z_p$,
since inclusion in $p^b\Z_p$ means
$p^{-b}\mathfrak p_F^m$ is contained in the
inverse different. Here one uses that the
fractional ideal is stable under multiplication
by $\mathcal O_F$, so that the entire trace
pairing with that ring is used. For $n$
large both $m=2ne_F-\delta_F$ and $m-1$
are in the indicated range and the subgroups
are contained in $1+p^{j+1}\mathcal O_F$.
The asserted conductor now follows since
$a$ is a unit and $\ker\mathbf e=\Z_p$.

\subsection{What is required of the integral vectors}

Use a separate $\Z_p$ coordinate with
generator $1$ and $z=[1]-1$ in its
completed group algebra. Thus $[b]$ in
this coordinate maps to $(1+z)^b$ for
$b\in\Z_p$. This is the free one-variable
calculation in \S\ref{sya09}. In the first
local system the argument $u\in U_F$ goes
to $L(u)$ in this coordinate. In the second
it goes to $(L(u),i(u))$ in $\Z_p\times H_v$.
We do not take a generator in the image of
$L$. We use the following hypotheses.
\begin{enumerate}
\item For each $\gamma\in N_v$ take a
finitely additive function $\mu_\gamma$ on
clopen subsets of $U_F$ with values in
$L_{\mathcal O}$. The family
$(\mu_\gamma(W))_\gamma$ satisfies
\eqref{syanull09} with $H'=1$ for every
clopen $W$, allowing $c,m$ to depend on $W$.
For some $\beta$, $\mu_\beta(U_F)$ is a
unit. Take also $A_\gamma\in B_{\mathcal O}(H_v)$
satisfying \eqref{syanull09} as a family,
with $A_\delta(1)$ a unit for some
$\delta$, possibly different from $\beta$.
If the systems are compatible under projection
onto the first coordinate, then we also have
\begin{equation}\label{sybaug09}
             A_\gamma(1)=\mu_\gamma(U_F).
\end{equation}
We allow different normalizations and do
not assume this identity.
These are the two systems, the second used
only on the indicator of $U_F$.
\item Use a parameter $t$ of absolute value
less than one and a continuous character
$\eta:H_v\to\mathcal O_D^\times$ as in
Lemma~\ref{syaev09}. In the first system
require $\eta=1$. Use the condition
\begin{equation}\label{syblift09}
           \xi(u)=(1+t)^{L(u)}\eta(i(u))
                         \quad (u\in U_F).
\end{equation}
The powers are the continuous binomial
powers. For the first system let $f$ be
the inverse of a continuous
character of $p$-power order on $U_F$, extended by zero. Put
$\kappa=(f|_{U_0})^{-1}$, so that
$\kappa(b)f(bu)=f(u)$ on $U_0\times U_F$.
Use $f=\mathbf1_{U_F}$ and $\kappa=1$
in the second system.
Define
\[
 Z_\gamma=
 \begin{cases}
    \displaystyle\int_{U_F} f(u)\,d\mu_\gamma(u)
                        &\text{in the first system},\\[4pt]
             A_\gamma(\eta)&\text{in the second system}.
 \end{cases}
\]
The integral here is a finite sum over
clopens, adjoining the finitely many
character values to the coefficient field.
Thus for fixed $f,\eta$ in their respective
systems, the series $Z_\gamma$ are summable
at every radius sufficiently close to one
by Lemma~\ref{syaev09} and finite addition.
\item Assume the following interpolation
property for each system. For fixed
$f,\eta,\mathbf w,j$ there exist $n_0$ and
$r<1$ such that if $n\ge n_0$, $r<|t|<1$,
$(n,\xi)$ is admissible at depth $j$ of
weight $\mathbf w$ and \eqref{syblift09}
holds, then
\begin{equation}\label{sybint09}
   u_v(\kappa,2n,\xi)\, Z_\gamma(t)
         =T_{\mathbf w,\gamma}
                \left(g\longmapsto
                 \frac{f(p^n g)}{\xi(p^n g)}\right)
                      \qquad(\gamma\in N_v)
\end{equation}
with a nonzero scalar independent of the
coordinate. Increase $r$ if needed so the
series converge. In this notation we suppress
the fixed choice of side and can allow
separate scalars in the two systems. Only
those from the second system will enter
the final normalization.
\end{enumerate}

One may impose additional restrictions in
the last condition of the form
\[
 p^{-1}\le |t|^b,\qquad
 \sup_{h\in H_v}|\eta(h)-1|\le |t|^b
\]
for any finite list of integers $b\ge0$.
Indeed the supremum is strictly less than
one by Lemma~\ref{syaev09}, so increasing
$r$ for the fixed character suffices. It
will suffice even to assume \eqref{sybint09}
only along the sequences used below. There
is no uniformity requirement as $f$ or
$\eta$ varies.

\subsection{A comparison by minors}

Define $M_\gamma\in B_{\mathcal O}(H_v)$
by the clopen integrals
\begin{equation}\label{sybintm09}
          M_\gamma=\int_{U_F}
                      [i(u)]^{-1}\,d\mu_\gamma(u).
\end{equation}
This uses the finite sums on every quotient
of $H_v$, compatible by finite additivity.
In particular
\[
 M_\gamma(\eta)=
        \int_{U_F}\eta(i(u))^{-1}\,d\mu_\gamma(u)
                      \quad\text{in }L_{\mathcal O_D}
\]
for every character as in Lemma~\ref{syaev09}.
Indeed at every precision $\pi_D^e$ the
function in the integral is constant on
the fibres of a finite quotient, and its
integral agrees with that of the finite
distribution by construction. The identity
then follows in the inverse limit. This
also defines the indicated integral when
the original integrand is not locally constant.

\begin{thm}\label{sybunit09}
Under the local hypotheses there is a unique
$U_v\in B_{\mathcal O}(H_v)^\times$ such that
\begin{equation}\label{sybunitid09}
           U_v M_\gamma=A_\gamma
                            \qquad (\gamma\in N_v).
\end{equation}
Its augmentation is $A_\beta(1)/\mu_\beta(U_F)$,
which is one if \eqref{sybaug09} holds.
For this comparison
only the weight $\mathbf w_0$ is needed.
\end{thm}
\begin{proof}
Fix a finite order character $\eta$ of
$H_v$ and write $\nu=\eta\circ i$. We will
use the points
\[
       1+t=\exp(p)\zeta,\qquad
                      \operatorname{ord}(\zeta)=p^{2n}.
\]
The exponential is taken in $\Q_p$.
To recall the elementary facts, on $p\Z_p$
the series for $\exp(y)$ and $\log(1+y)$
converge with linear term dominating higher
terms in absolute value for $y\ne0$.
Indeed $v_p(m!)=\sum_{l\ge1}\lfloor m/p^l\rfloor
\le m/(p-1)$ by counting multiples, and
$v_p(m)\le v_p(m!)$. This proves both
bounds for $p\ge7$. The formal additive and
inverse identities hold there by convergent
substitution. For instance in degree $m$ in a
composition, the product of denominators from
the two series has valuation at most
$2m/(p-1)$, so terms of growing total degree
tend uniformly to zero. The formal identities
themselves follow by differentiation and
constant terms. Consequently for
\[
         \xi_0(x)=\exp(pL(x))\zeta^{L(x)}
                  \quad (x\in F^\times)
\]
we have $\xi_0(x)=(1+t)^{L(x)}$, by
continuity from integral powers. On units
with norm in $1+p\Z_p$ its exponential
factor is $\Nm_{F/\Q_p}(x)^p$. On arbitrary
units one must first discard the torsion
part of the norm in forming this factor.
Indeed for $y\in\Z_p^\times$ the quotient
$y/\exp(\log_p y)$ has $(p-1)$st power one.
In particular the quotient by the algebraic
factor is smooth, and the weights of $\xi_0$
and $\xi_0\nu$ are $\mathbf w_0$. Here the
norm is the product of all embeddings, by
diagonalizing multiplication over a splitting
field of the finite separable extension.

Take $j$ large enough so $\nu$ is trivial on
$1+p^{j+1}\mathcal O_F$ and this subgroup
has norm in $1+p\Z_p$, using continuity.
Both characters are principal units on $U_F$,
and both satisfy \eqref{syafar09} for the
same $j$ since $\zeta=\zeta_{2n}^a$ for
some $a\in\Z_p^\times$. Only $a$ need vary
with the chosen primitive root. Also
\[
             |t|=|\zeta-1|\longrightarrow1
\]
by the distance computation in
Lemma~\ref{sxmann09} and
$|\exp(p)-1|=p^{-1}$.
Use the first interpolation with $\xi_0$,
trivial parameter character, and
$f=\mathbf1_{U_F}\nu^{-1}$, with
$\kappa=\nu|_{U_0}$. Its vector is
$M_\gamma(\eta)$ by \eqref{sybintm09}.
Use the second with $\xi_0\nu$ and $\eta$.
Both satisfy \eqref{syblift09} and have the
same right hand side of \eqref{sybint09},
because
\[
  \frac{(\mathbf1_{U_F}\nu^{-1})(p^n g)}
                                 {\xi_0(p^n g)}
      =\frac{\mathbf1_{U_F}(p^n g)}
                              {(\xi_0\nu)(p^n g)}.
\]
Thus for all sufficiently large $n$ and
all these primitive roots the evaluated
vectors are proportional by nonzero scalars.

The entries before evaluation satisfy
\eqref{sxmover09} by the hypotheses on the
two systems, the first using a finite
clopen partition for $\nu$. The same follows
for every minor
\[
        (A_\gamma M_{\gamma'}
                  -A_{\gamma'} M_\gamma)(\eta).
\]
Its zeros at the shifted points are distinct,
and for each $n$
\[
   \prod_{\zeta}|\exp(p)\zeta-1|=p^{-1},
\]
the product over the primitive $p^{2n}$th
roots $\zeta$. Lemma~\ref{sxmann09}
proves that each displayed minor vanishes
as a Laurent series.

This holds for every finite character.
Project to any finite quotient of $H_v$
and take each Laurent coefficient separately.
Fourier inversion over $\C_p$ recovers
the coefficients on every group element
from the evaluations, by the finite cyclic
sum in Proposition~\ref{kzoreg09}. They
are zero. Since $\mathcal O\subset\C_p$,
we have vanishing of the universal minors
in $B_{\mathcal O}(H_v)$, even when the
group has torsion.

The elements $M_\beta$ and $A_\delta$ are
units by the residue criterion in \S\ref{sya09}.
Since $A_\beta M_\delta=A_\delta M_\beta$
is a unit, so is $A_\beta$.
Taking $U_v=A_\beta/M_\beta$ gives all the
identities by the minors, and uniqueness
and the augmentation follow at once.
\end{proof}

\begin{cor}\label{sybuse09}
For the weight $\mathbf w_+$ and a fixed
$\Psi=\psi\tau$ as in \S\ref{sxs09} let
$\eta_v$ be its restriction to $H_v$.
With $\chi$ of \eqref{sxnchi09}, put
$\chi_v=\chi\circ\operatorname{rec}_v$,
using the local map into $C_S$. Then
\begin{equation}\label{sybuseeq09}
 \begin{split}
   &u_v(1,2n,\chi_v)\chi_v(p)^n
            (U_v M_\gamma)(\eta_v)(\zeta-1)\\
   &\hspace{18mm}=
      T_{\mathbf w_+,\gamma}\left(g\longmapsto
                      \frac{\mathbf1_{U_F}(p^n g)}{\chi_v(g)}
                                \right)
 \end{split}
\end{equation}
for all sufficiently large $n$, all primitive
$p^{2n}$th roots $\zeta$, and all $\gamma$.
The series $(U_v M_\gamma)(\eta_v)$ are
summable as a family in $\gamma$ at
a common radius below one.
\end{cor}
\begin{proof}
With $t=\zeta-1$, \eqref{syblift09} follows
from the formula for $L$ and \eqref{sxnchi09}.
The character on $U_F$ is principal by
\S\ref{sxn09}. On a fixed deep subgroup
the finite twist $\tau$ is trivial and
$\psi$ is $\omega_{\mathbf w_+}$ by
\eqref{sxnsides09}. This gives precisely
\eqref{syafar09} there. Now apply the
second interpolation to the indicator,
using \eqref{sybunitid09}, and multiply by
$\chi_v(p)^n$ using linearity of the form.
The assertion on convergence is
Lemma~\ref{syaev09} for the family $A_\gamma$.
\end{proof}

We have evaluated $(U_v M_\gamma)(\eta_v)$
as a single series. This conclusion gives
no separate evaluation of $U_v(\eta_v)$
or $M_\gamma(\eta_v)$ at these points.
In particular the infinite order part of
$\eta_v$ does not require interpolation of
the first system at a non-locally-constant
test function.

\section{Building the endpoint cocycle on unit shells}\label{syc09}

We reduce the cocycles of \S\ref{sxs09} to
a bounded rule on ordinary intertwining matrices and the
first local systems of \S\ref{syb09}. In
rank one, multiplication acts on a line,
and a single difference of endpoint indices
suffices to form the needed relative cocycle.
This construction applies on all strings.
It prescribes on ordered strings the values
needed in the top pairing. We do not assert
an extension to strings of arbitrary subspaces.

\subsection{The coordinate action}

For a set $N$ write $c_0(N,\C_p)$ for the
functions whose values tend to zero off
finite subsets, with supremum norm. They
are bounded since the values outside
a finite set have norm at most one.
A vector in this space is approximated
in norm by its finite truncations, and
completeness follows by taking the
coordinatewise limit of a Cauchy sequence
and then approximating by one of the vectors.
The closed unit ball over $\mathcal O$ means
$c_0(N,\mathcal O)$. A bounded family of
coefficients $J_\gamma\in\mathcal O$ acts by
\[
               x\longmapsto
                      \sum_{\gamma\in N} J_\gamma x_\gamma ,
\]
an operator of norm at most one by the
ultrametric inequality. Conversely a linear
form of norm at most one is given by such
a sum with coefficients in the valuation
ring of $\C_p$, by density of the finitely
supported vectors. The coefficients lie
in $\mathcal O$ if its values on coordinate
vectors do.

Use the data of \S\ref{syb09} at every
$v\mid p$, writing $L_v$ for $L$ there and
$U_v^0$ for $\mathcal O_{E_v}^\times$.
Use the letter $U_v$ without a superscript
for the comparison unit. Write
$\mu_v(W)=(\mu_{v,\gamma}(W))_{\gamma\in N_v}$.
Take a representation $b\mapsto P_{v,b}$
of $U_v^0$ by linear isometries of
$c_0(N_v,\C_p)$ preserving $c_0(N_v,\mathcal O)$.
Its entries are in $\mathcal O$ and its
columns tend to zero off finite sets of row
indices. For the first local system require
\begin{equation}\label{sycloc09}
        \mu_v(b^{-1}W)=(1+z)^{L_v(b)}
                                   P_{v,b}\mu_v(W)
\end{equation}
on every clopen $W\subset U_v^0$.

We specify how to read such a matrix action.
Modulo $\varpi^e$, let $R_e$ be as in
\S\ref{sxs09}. Use families in $R_e$ tending
to zero off finite sets for the Laurent
series topology of Lemma~\ref{syasum09}.
For an integer $l$ only finitely many entries
of such a family have any coefficient below
degree $l$, and all entries have a common
lower degree bound. Conversely these two
properties imply this decay. Reduction of
the matrix gives a well-defined operator on
these families, and an $\mathcal O$-valued
row gives a well-defined scalar in $R_e$. Indeed below
degree $l$ only finitely many column indices
contribute, and for each such index only
finitely many row indices can occur in
a column, since the column becomes finitely
supported modulo $\varpi^e$. This proves
the assertions as $l$ varies, including
decay of the image. Identities of matrices
and $\mathcal O$-valued rows involving
composition are
preserved, by reduction on single columns
and then this finite calculation. Reduction
of $\mu_v(W)$ belongs to the indicated space
by Lemmas~\ref{syaev09} and \ref{syasum09}
or the coefficient estimate in their proofs.
This interpretation works compatibly at
all precisions.
\begin{lem}\label{syceig09}
There is the following sufficient condition
for \eqref{sycloc09}. Extend the first
interpolation in \eqref{sybint09} at weight
$\mathbf w_0$ to inverses of all finite order
continuous characters of $U_v^0$. Assume at
this weight
\begin{equation}\label{sycpull09}
      P_{v,b}T(h)=T(g\mapsto h(bg))
\end{equation}
for the classical vectors
$T(h)=(T_{\mathbf w_0,\gamma}(h))_\gamma$
appearing there. It is enough to assume
these properties at the shifted points
in the proof of Theorem~\ref{sybunit09},
for each fixed character and all primitive
roots of order $p^{2n}$ for infinitely many
sufficiently large $n$.
\end{lem}
\begin{proof}
Let $\nu$ be such a character and
$f=\mathbf1_{U_v^0}\nu^{-1}$. With
$Z=\int f\,d\mu_v$, the series in the
coordinates of $Z$ are summable at a common
radius by clopen subdivision. The same holds
after multiplying any coordinates by entries
of a given row of $P_{v,b}$. Thus each
coordinate of $P_{v,b}Z$ can be evaluated
termwise at all sufficiently large shifted
points by Lemma~\ref{syasum09}. This evaluation
is ordinary matrix action on the evaluated
vector, which belongs to $c_0(N_v,\C_p)$.
Take $1+t=\exp(p)\zeta$ and $\xi_0$ of
Theorem~\ref{sybunit09}. At these points
\eqref{sybint09} and \eqref{sycpull09} give
\[
     P_{v,b}Z(t)=\nu(b)^{-1}\xi_0(b)^{-1}Z(t),
\]
since multiplication by $b$ on the argument
of \eqref{syatr09} gives exactly the two
inverse character factors. The scalar
$u_v$ is nonzero and cancels. The shift of
the arguments uses only $\xi_0$, for which
\eqref{syafar09} holds even if $\nu$ has
order prime to $p$. Only the test function $f$ involves
$\nu$.

Now $\xi_0(b)=(1+t)^{L_v(b)}$. Applying
Lemma~\ref{sxmann09} coordinatewise as
before yields
\[
          (1+z)^{L_v(b)}P_{v,b}Z
                         =\nu(b)^{-1}Z
                         =\int f(bu)\,d\mu_v(u).
\]
Every clopen indicator on $U_v^0$ is
a linear combination of these characters
over a finite extension of the coefficient
field. In fact a finite cover by cosets of
open subgroups and a common refinement give
one finite abelian quotient, on which the
finite character sum formula applies.
Use the identity linearly on that quotient
over the fraction field and then injectivity
on the original coefficients. This proves
\eqref{sycloc09}, with no division in the
residue ring.
\end{proof}
\topic{Averaging the residue units.}
For the class pieces we can also work with
only characters of $p$-power order in this
lemma after averaging the measure. Let
$q$ be the residue cardinality at $v$ and
$D_v$ the group of $(q-1)$st roots in $E_v$.
Reduction identifies $D_v$ with the residue
units. Indeed a simple nonzero root modulo
the maximal ideal of $X^{q-1}-1$ lifts
uniquely one precision at a time by solving
the linear congruence using the unit
derivative, and the field is complete.
Thus $U_v^0/D_v$ is pro-$p$ by the filtration
of principal units, each successive quotient
injecting into the additive residue field
via the first nonconstant coefficient.
Replace $\mu_v(W)$ by
\[
                 |D_v|^{-1}\sum_{b\in D_v}\mu_v(b W).
\]
This preserves the bound \eqref{syanull09}
by taking maxima of the finitely many $c,m$
and using addition of expansions. It preserves
all the integrals against functions factoring
through $i$, since $i(D_v)=1$. For a character
nontrivial on $D_v$ the new integral is zero
by the finite character sum. Hence the
identity for $Z$ in the preceding proof for
these characters is automatic, and for all
others the original first interpolation
suffices. This gives \eqref{sycloc09} for
the averaged system assuming only
\eqref{sycpull09} on the corresponding characters.
The hypothesis about $A_\gamma$ and the
unit comparison are unchanged.

\subsection{A rule away from the places over \texorpdfstring{$p$}{p}}

Write $Z^{p}_S$ for the projection of
$Z_S$ to the finite adeles away from $p$.
Use $X$ as in \S\ref{sxt09} and take
$S\supseteq X$. Assume $\mathcal O$
contains the $j$-power roots in \S\ref{sxp09}
at every order. For a compact open
$Y\subset Z^p_X$ put
\begin{equation}\label{syctame09}
    B_Y(y^{pj},\xi)=
       \mathbf1_Y(y^{pj},(\xi_v^{-1})_{v\in J})
                              \prod_{v\in J}|\xi_v|_v^{-1}
\end{equation}
when all components of $\xi$ are nonzero,
and zero otherwise. We use complex values
for this test function. It is locally constant with
compact support by inversion on the
nonzero components. It is admissible on
every string of zero subspaces since the
support misses both $y^{pj}=0$ and $\xi=0$.
Denote its transform in \S\ref{sxz09} by
$\phi_Y$. It is a finite complex linear
combination of the integer test functions there.
We need the stronger fact that the
coefficients can be taken in
$\iota(\mathcal O\cap\overline{\Q}_p)$.
Indeed $\phi_Y$ has finite range there.
At a fixed argument this follows from the
integral by subdivision into cosets of
small lattices, since the roots have
$j$-power order and both the absolute
value factors and the additive volumes of
such cosets are integral powers of $j$.
Use the volume normalized on the product of
integer rings as in \S\ref{sxp09}. Finite
range follows from Lemma~\ref{sxzint09}.
The subgroup generated over $\Z$ by these
values is free with a finite basis, by
integer diagonalization and torsion-freeness.
Take coordinates in this basis. All the
integer conditions, including
\eqref{sxzkill09}, hold for the coordinate
functions by the same proof as in
Lemma~\ref{sxzint09}. The basis values
are in the indicated subring, giving the
claim without denominators at $p$.
For any $b\in E^\times$ we have
\begin{equation}\label{syctrans09}
                \phi_{b^{-1}Y}(x)=\phi_Y(b x).
\end{equation}
In fact the substitution $\xi=b\xi'$ in the
integral gives exactly this formula. The
absolute value factors in \eqref{syctame09}
cancel the Jacobian component by component.

We now give the remaining bounded ingredient.
Put $N=\prod_{v\mid p} N_v$ and
\[
   G_0=\{b\in G=E^\times:b\in U_v^0
                                   \text{ for all }v\mid p\}.
\]
Use tuples $t=(t_0,\ldots,t_{d-1})$ of
multipliers $t_i\in E^\times$ as ordinary
intertwining matrices, with zero subspaces. For an integer
test function $\phi\in\mathcal T((0,\ldots,0))$
assume a continuous linear form
\[
          \mathcal J(t,\phi):
                        c_0(N,\C_p)\longrightarrow\C_p
\]
given by a row with coefficients in
$\mathcal O$, additive in $\phi$, closed in $t$ for fixed $\phi$
in the alternating deletion complex.
Take its semilinear extension in $\phi$
by Lemma~\ref{sxzint09}, applied to the
coefficients. Write
$J(t,Y)=\mathcal J(t,\phi_Y)$, still with
coefficients in $\mathcal O$ by the integral
lifting just proved. The row $J$ is finitely
additive on compact opens by \eqref{syctame09}
and linearity of the transform.
For $b\in G_0$ let $P_b$ have matrix entries
the products of the entries of $P_{v,b}$
in the separate coordinates. On coordinate
vectors this gives integral columns tending
to zero, by the same finite product argument
as in Corollary~\ref{syaprod09}. Thus it
extends uniquely to an operator of norm
at most one. It acts on a product of vectors
by the product of the local actions, first
for finitely supported vectors by finite
summation and then by approximation.
It follows that $P_bP_{b'}=P_{bb'}$ and
$P_1=1$ by evaluating on the coordinate vectors.
The inverse has the same bound. Require
the covariance
\begin{equation}\label{syccov09}
       \mathcal J(b t,\phi)(x)
                =\mathcal J(t,\phi\circ b)(P_b x)
                    \qquad(b\in G_0).
\end{equation}
Here $b t$ multiplies each intertwining matrix on the
left, and in $\phi\circ b$ the scalar $b$
acts on $E$ by multiplication. This rule
extends to $\phi_Y$ by additivity and
semilinearity. We have in particular
\[
           J(b^{-1}t,b^{-1}Y)P_b=J(t,Y)
\]
by \eqref{syctrans09} and the inverse property.

\subsection{Extension and pairing}

On boxes in $Z_X^p\times\prod_{v\mid p}U_v^0$
define a distribution for the tuple $t$ by
\begin{equation}\label{sycbox09}
 D(t)\left(Y\times\prod_v W_v\right)
       =\sum_{\gamma\in N}J(t,Y)_\gamma
                       \prod_{v\mid p}\mu_{v,\gamma_v}(W_v)
                            \quad\text{in }L_{\mathcal O}.
\end{equation}
It is well defined by Lemma~\ref{syaev09},
Corollary~\ref{syaprod09} and
Lemma~\ref{syasum09}. Additivity in the
separate factors gives a distribution on
all compact opens. Indeed one covers by
finitely many boxes inside the open and
refines in each factor, discarding empty
parts. A common refinement proves
independence. The distribution is closed
in $t$, by closedness of the rows and
finite addition of convergent sums. It
satisfies
\begin{equation}\label{sycd09}
       D(b^{-1}t)(b^{-1}B_0)
                     =\alpha(b)^{-1}D(t)(B_0)
                               \qquad(b\in G_0),
\end{equation}
with $\alpha$ of \eqref{sxstame09}. To see
this, apply \eqref{sycloc09} to each factor
of a box. The product of the factors
$(1+z)^{L_v(b)}$ is $\alpha(b)^{-1}$
by reciprocity on the principal idele
and \eqref{cycnorm9}. The other operators
give $P_b$ on the product and cancel by
\eqref{syccov09}. This calculation holds
in $R_e$ by the column argument above,
using the common lower bounds at each
place to truncate products at any specified
degree. Hence it holds in the inverse limit.
The same conclusion follows for all compact
opens by finite subdivision.
Extend $D$ to $Z_X$ as follows. For a fixed
tuple of valuations at $P_p$, take $a\in
E^\times$ with these valuations. To see
existence first add to the tuple the
valuations of a large power of $p$ to make
it nonnegative. At each prime impose a
residue of the required valuation modulo
one higher power, possible since consecutive
prime powers are distinct. The Chinese
remainder theorem supplies an integer of
$E$ with these residues. Divide by the same
power of $p$. On this part of $Z_X$ put
\[
      \widetilde D(t)(B_0)=
                \alpha(a) D(a^{-1}t)(a^{-1}B_0).
\]
Any other choice is $ab$ for $b\in G_0$,
so \eqref{sycd09} proves independence.
Valuations are locally constant and take
only finitely many values on each compact
open. Thus finite subdivision gives a
distribution on $Z_X$, still closed.
Equation \eqref{sycd09} now holds for
$\widetilde D$ and every $b\in G$, using
$b^{-1}a$ as the multiplier for the
translated part.

\begin{prop}\label{syccyc09}
Under the stated boundedness, closedness
and covariance hypotheses the following
formula gives compatible relative cocycles
satisfying \eqref{sxrker09}. For an ordered
string of vertices $(g_i,\epsilon_i)$ with
$0\le i\le d$ and $\epsilon_i\in\{0,1\}$,
take
\begin{equation}\label{sycsusp09}
      C((g_i,\epsilon_i)_i)=
       (\epsilon_d-\epsilon_{d-1})
           \widetilde D(g_0^{-1},\ldots,g_{d-1}^{-1}).
\end{equation}
Use its restriction to $Z_S$ reduced
modulo $\varpi^e$ for $C_e$. With the
orientation of \S\ref{sxq09}, the distribution
of \eqref{sxsth09} satisfies \eqref{sxoclass09}
with $c_S=1$ and the Euler relation
\eqref{sxtnorm09}. Only paths crossing last
contribute to \eqref{sxspiece09}. Their
value is given by \eqref{sycbox09} on
the successive positive unit products.
\end{prop}
\begin{proof}
The difference factor vanishes at either
end, and the inverse multipliers of the
initial intertwining matrices give \eqref{sxrker09} by
\eqref{sycd09}. To check closedness on a
string of length $d+2$, abbreviate the
initial intertwining matrix sequence by $t_0,\ldots,t_{d+1}$
and put $D_*=\widetilde D(t_0,\ldots,t_{d-1})$.
Deleting one of the first $d$ vertices and
summing with signs gives
\[
           (-1)^{d+1}(\epsilon_{d+1}-\epsilon_d)D_*,
\]
by closedness on the first $d+1$ intertwining matrices.
The last two deletions give
\[
 (-1)^d(\epsilon_{d+1}-\epsilon_{d-1})D_*
      +(-1)^{d+1}(\epsilon_d-\epsilon_{d-1})D_*.
\]
The sum is zero. Restriction and reduction
give exactly compatible cocycles. Apply
Theorem~\ref{sxscalc09} and
Proposition~\ref{sxteul09}.
In $K_H$ the endpoint changes once and
only the last change gives a nonzero
difference in \eqref{sycsusp09}. On this
path the initial multipliers $g_i^{-1}$
are exactly the products of the $u_j$
in the order traversed, starting with
one, since the chosen directions on $H$
are their inverses. The test function is supported
in the unit part at $p$ since $a_S=1$.
Thus $\widetilde D$ can be taken with
multiplier one there, proving the last
assertion.
\end{proof}

For identification with another integral
construction giving closed relative cocycles
with \eqref{sxrker09} and masses compatible
across precisions, it suffices to have
equality of the ordered $K_H$ path values
on the boxes in
\eqref{sycbox09} at every precision.
Indeed \eqref{sxrcube09} applied to
\eqref{sxsmass09} gives equality of the
two masses after multiplication by $w$.
Passing to the inverse limit in precision
permits cancellation since
$L_{\mathcal O}$ is torsion-free by
coefficients. This argument does not cancel
$w$ at finite precision. A relative
coboundary can first be removed as in
\S\ref{sxr09}. For the pairing with an
independently oriented primitive class
retain the common sign of that section.

One can dispense even with compatibility
across precisions for this identification
if the ordered path agreement holds for
every tuple of units. At one precision
choose common level $m$ and take representatives
$x\in A_m(a)$ in \eqref{sxqtop09} as in
\S\ref{sxq09}. The stabilizer lies in
$\mathcal O_E^\times$. On $K_{D_m}$ every
path uses units with nondecreasing endpoint
indices. Also $N_P^{-1}B_m(x)$ lies in the
unit part at every $p$-place, since $a_S=1$.
Thus \eqref{sxrshort09} agrees on all
these paths by finite subdivision. This
proves equality at that precision without
the multiplier $w$. If changing representatives
on scalar pairs to the second scalar, use
the condition after \eqref{sxrcube09}.

\section{Evaluation on a translated ideal class}\label{syd09}

We prove the remaining link between the
integral classes of \S\ref{syc09} and
the classical test functions of \S\ref{sxv09}.
There are two separate issues. The Laurent
sum for a class piece must be evaluated
after the local correction. The resulting
linear form must then be identified in the
coordinates of the integral kernel.

\subsection{The class piece as a convergent sum}

Use $\mathfrak d$ for the finite idele
equal to $p^{-1}$ at the places over $p$
and one elsewhere. Write $U$ in this
section for the product of the units
$U_v$ of Theorem~\ref{sybunit09}, pushed
to $B_{\mathcal O}(H_X)$ using the inclusions
of the factors with $v\mid p$. It is independent
of $S$. Take $a\in I_S$ as before, with
$a_S=1$. On the projection $Y_a$ of
$\mathcal S_S(a)$ away from $p$ put
\[
              h_a(y)=(a^{-1})_{S^c}
                            (y_{S\setminus P_p})^{-1}.
\]
Here $y$ has nonzero components on
$S\setminus P_p$, and only these are
used in forming the second idele.
Choose a finite disjoint compact open
partition $\mathcal Y$ of $Y_a$ on each
member $Y$ of which
\[
              m_Y=\Psi(\rho_S(h_a(y))),
                  \qquad b_Y=\vartheta(h_a(y))
\]
are constant. Indeed $Y_a$ is compact
open, $b_Y$ uses only valuations, and
the character on local units away from
$p$ has open kernel. To see the last
assertion at a place of residue
characteristic $l\ne p$, the principal
units are pro-$l$ by their successive
additive quotients. Their image in $C_S$
is therefore trivial by its finite
$p$-group quotients.

Thus even before
coefficient reduction these functions are
locally constant on $Y_a$. They have
values in $\mathcal O_\tau^\times$ and
$\mathcal O[[z]]^\times$, respectively.
Use the notation
\[
        c_Y(\zeta)=m_Y b_Y(\zeta-1)
                              =\chi(h_a(y))\qquad(y\in Y),
\]
where the last expression uses the idele
character as in \S\ref{sxp09}. This equality
uses the absence of $p$-components in $h_a$
and binomial evaluation as in \eqref{sxmev09}.
Write $\eta_v=\Psi|_{H_v}$ as in
Corollary~\ref{sybuse09}. For a permutation
$\pi$ of the $r$ free unit directions set
\[
   t_\pi=(1,u_{\pi(1)},u_{\pi(1)}u_{\pi(2)},
                      \ldots,\prod_{i=1}^r u_{\pi(i)}),
       \qquad \varepsilon_\pi=(-1)^r\operatorname{sgn}(\pi),
\]
with $t_\pi=(1)$ if $r=0$. The entries
are multipliers in the sense of
\S\ref{syc09}. Put
$P_{a,\tau}=J_S(U)(\Psi)F_{a,\tau}$ as in
\S\ref{sxo09}. Recall that $J_S$ denotes
pushforward on group rings and that
$J(t,Y)$ is a coefficient row.

\begin{prop}\label{sydsum09}
Use the cocycle \eqref{sycsusp09}. Then
\begin{equation}\label{sydexp09}
 P_{a,\tau}
   =\sum_{\pi}\sum_{Y\in\mathcal Y}
            \varepsilon_\pi m_Y b_Y
       \sum_{\gamma\in N} J(t_\pi,Y)_\gamma
                  \prod_{v\mid p} A_{v,\gamma_v}(\eta_v),
\end{equation}
where the outer sum is over all permutations
and all partition members. The inner families
are summable at a common radius below one.
\end{prop}
\begin{proof}
First compute $F_{a,\tau}$ at precision
$\varpi^e$. For $y\in Y$ and wild arguments
$g_v\in U_v^0$, the test function in \eqref{sxspiece09}
is the reduction of
\[
              m_Y b_Y\prod_{v\mid p}
                                  \eta_v(i_v(g_v))^{-1},
\]
where $i_v$ is the map $i$ of \S\ref{syb09}.
There is no power of $1+z$ on those $g_v$,
by \eqref{sxstame09}. Outside the product
of the indicated supports the test function is zero.
Partition each $U_v^0$ into finitely many
clopens on which its reduced character is
constant. By Proposition~\ref{syccyc09}
and the last direction sign computation in
Theorem~\ref{sxyresult09}, \eqref{sycbox09}
applies with the stated tuples and signs.
The sum over the finite partitions commutes
with the Laurent limits in $R_{e,\tau}$
of \S\ref{sxs09}. This follows from
Lemma~\ref{syasum09}, since reduction into
$R_{e,\tau}$ respects all lower degree bounds
and we use only finite sums and multiplication
by fixed series. Thus for $F_{a,\tau}$ at
this precision we have exactly the right side
of \eqref{sydexp09} with each
$A_{v,\gamma_v}(\eta_v)$ replaced by
$M_{v,\gamma_v}(\eta_v)$ reduced at the
given precision, by \eqref{sybintm09}.
This calculation alone does not imply a
common annulus for the latter family.

Now $J_S(U)(\Psi)=\prod_{v\mid p}U_v(\eta_v)$
by the character and pushforward formulas
at finite precision. Multiply the expression
just obtained by its reduction, which is a
single Laurent series at this precision.
By continuity for the Laurent series
topology and \eqref{sybunitid09}, the inner
terms become precisely the reductions in
\eqref{sydexp09}. The resulting families
over $\mathcal O_\tau$ are summable at a
common radius by Lemma~\ref{syaev09},
Corollary~\ref{syaprod09} and integrality of
the rows. Lemma~\ref{syasum09} now shows that
the proposed expression for $P_{a,\tau}$
has its prescribed reduction for every $e$.
This proves \eqref{sydexp09}.
\end{proof}

Set
\begin{align}
  \lambda_{n,\chi}
     &=\prod_{v\mid p} u_v(1,2n,\chi_v)\chi_v(p)^n ,
                              \label{sydlam09}\\
  h_{v,n}(g)&=\mathbf1_{U_v^0}(p^n g)\chi_v(g)^{-1},
               \qquad
  T_v(h_{v,n})=(T_{\mathbf w_+,\gamma_v}(h_{v,n}))_{\gamma_v}.
                              \label{sydvec09}
\end{align}
The scalar uses the second local systems and
is nonzero in the indicated range.
Write $\bigotimes_v x_v$ for the array
$\gamma\mapsto\prod_v x_{v,\gamma_v}$.
For all sufficiently large $n$ and all
primitive $p^{2n}$th roots $\zeta$ we obtain
\begin{equation}\label{sydev09}
 \lambda_{n,\chi}P_{a,\tau}(\zeta-1)=
       \sum_\pi\varepsilon_\pi
       \sum_{Y\in\mathcal Y}c_Y(\zeta)\,
               J(t_\pi,Y)\left(\bigotimes_{v\mid p}
                                              T_v(h_{v,n})\right).
\end{equation}
Indeed the finite number of places allows
one threshold in Corollary~\ref{sybuse09}.
Taking the maximum over the finitely many
classes gives one threshold at fixed $S,\tau$.
The common radius in \eqref{sydexp09}
also works for every large $n$ since
$|\zeta-1|\to1$ independently of the
primitive root. Apply Lemma~\ref{syasum09}
and \eqref{sybuseeq09} term by term.
In particular each vector on the right
belongs to its $c_0$ space by
Corollary~\ref{sybuse09}.
\subsection{From one-variable coordinates to the symbol}

We give sufficient arithmetic hypotheses for
interpreting \eqref{sydev09}, including the
determinant and the norm factors.
Fix a set $N_1$ and put
$\mathcal H_m=c_0(N_1^m,\C_p)$. For each
$v\mid p$ write $d_v=[E_v:E_{0,p}]$ in
this section and take $N_v=N_1^{d_v}$.
We use successive blocks of coordinates in
the order of the places, so that $N=N_1^d$.
Take the same order of embeddings in
\S\ref{sxu09} and in forming $B$.
This order is possible since the embeddings
above $\sigma_0$ of the product
$E\otimes_{E_0}E_{0,p}=\prod_{v\mid p}E_v$
come from exactly one factor each.
Here an embedding of the product means a
unital homomorphism to $\overline{\Q}_p$,
which chooses a factor by its idempotents.
Its restriction to $E$ is an embedding, and
conversely a chosen embedding of $E$ over
$\sigma_0|_{E_0}$ extends uniquely by the
tensor product property. Applying $\iota$
gives all the indicated complex embeddings.

Use the following data and requirements.
\begin{enumerate}
\item Take vectors $V_1(\Phi,j_0)\in
\mathcal H_1$ for compactly supported locally
constant complex functions $\Phi$ on
$E_{0,p}$ and $0\le j_0\le d(k-1)$,
$\iota^{-1}$-semilinear in $\Phi$ for
each $j_0$. These define
\[
        V_m(\Phi,P)\in\mathcal H_m,
                    \qquad 1\le m\le d,
\]
for such functions on $E_{0,p}^m$ and complex
polynomials of total degree at most $d(k-1)$,
by the rule
\[
 V_m\left(\prod_{i=1}^m\Phi_i(x_i),v^\alpha\right)
        =\bigotimes_{i=1}^m V_1(\Phi_i,\alpha_i)
\]
and $\iota^{-1}$-semilinearity separately
in $\Phi$ and $P$. This is well defined.
Use compact open boxes, and for two
expansions of the function refine the
finitely many factors in each coordinate
to a disjoint partition of the union of
their supports. On each resulting box the
coefficients agree by evaluation. The
one-variable semilinearity gives the same
vector on refinement, and the monomial
expansion of a polynomial is unique. This
also proves the analogous product formula
for blocks of variables and products of
polynomials in separate blocks.
\item Take integral pullbacks $R_L$ on
$\mathcal H_d$ for $L\in\GL_d(E_{0,p})$,
linear isometries preserving integral
coordinates over $\mathcal O$, satisfying
$R_1=1$ and $R_{L L'}=R_{L'}R_L$.
Require the rule
\begin{equation}\label{sydpull09}
 \begin{split}
    R_L V_d(\Phi,P)&=V_d(\Phi\circ L,P^L),\\
    P^L(v)&=(\det D)^{-1}P(D^{-t}v),\qquad
                                   D=\iota\sigma_0(L),
 \end{split}
\end{equation}
where field maps are applied entrywise.
It suffices to check this on product test functions
and monomials, and for diagonal matrices,
permutations and elementary additions of a
multiple of one row to another. Indeed these
generate by elimination, and
$(P^L)^{L'}=P^{L L'}$ by \eqref{sxzpull09}.
In particular the determinant in this rule
is an algebraic determinant with its sign.

In each $E_v$ fix an ordered basis over
$E_{0,p}$, with $x_v$ denoting its coordinate
column. On the block diagonal matrix for
multiplication by $b\in G_0$ in these bases
require $R$ to equal $P_b$ of \S\ref{syc09}.
Write $B_v$ for the matrix of the selected
embeddings of the local basis followed by
$\iota$, and put
\[
   P_{B_v}(v')=(\det B_v)^{-1}
               \left(\prod_{i=1}^{d_v}(B_v^{-t}v')_i
                                                    \right)^{k-1}.
\]
Each $B_v$ is invertible by the same
independence of embeddings used for $B$.
For $h=h_{v,n}$ require the local
normalization
\begin{equation}\label{sydnorm09}
 \begin{split}
        T_v(h)&=V_{d_v}(\Phi_v,P_{B_v}),\\
        \Phi_v(x_v(g))&=\iota\left(\omega_{\mathbf w_+}(g)
                                               h(g)\right)
                               \quad (g\ne0),\qquad \Phi_v(0)=0.
 \end{split}
\end{equation}
These are compactly supported locally constant
functions by \eqref{syatr09}, since the support
is a compact shell of nonzero elements.
All values under $\iota$ are algebraic over
$\Q_p$ by \S\ref{sxn09}. The local polynomial
in \eqref{sydnorm09} can equivalently be
obtained from the product $\prod_i(v'_i)^{k-1}$
by the determinant and inverse transpose
substitution in \eqref{sydpull09}, now
with $D=B_v$ in dimension $d_v$. This
describes a polynomial substitution only.
The matrix $B_v$ need not be the image of
a matrix over $E_{0,p}$, and the local
normalization remains a hypothesis.
\item For each based string $t$ of length
$d$ in \S\ref{sxz09} and each corresponding
integer test function $\phi$ take a continuous linear
form $\mathcal L_d(t,\phi)$ on $\mathcal H_d$
with coefficients in $\mathcal O$. Require
additivity in $\phi$, closedness and vanishing
for nonzero common subspace as in that section,
and
\begin{equation}\label{sydcov09}
       \mathcal L_d(\gamma t,\phi)
               =\mathcal L_d(t,\phi\circ\gamma)
                                       R_{\gamma_p}
                             \quad(\gamma\in\GL_d(E_0)).
\end{equation}
Take one-variable continuous linear forms
$\mathcal L_1(\phi)$ on $\mathcal H_1$
with integral coefficients and additive
in the one-variable integer test function. On the
ordered coordinate hyperplanes require that
\[
     \mathcal L_d(t,\otimes_i\phi_i)
                           (\otimes_i x_i)
                =\prod_i\mathcal L_1(\phi_i)(x_i)
\]
independently of the intertwining matrices. It suffices to
check on coordinate vectors $x_i$ by density
and continuity. Require the one-variable
period identity \eqref{sxzper09} with
\[
           K_1(\phi,\Phi,m)=\mathcal L_1(\phi)
                                          (V_1(\Phi,m)).
\]
Thus all degrees $0\le m\le d(k-1)$ are
required, even when the original weight
has all its positive entries equal.
\end{enumerate}

Use $L\in\GL_d(E_{0,p})$ for the matrix
taking a global coordinate column over
$E_{0,p}$ to the ordered local coordinate
columns. This is the matrix of scalar
extension of the global basis followed by
the indicated product decomposition.
For ordinary intertwining matrices use
\begin{equation}\label{sydj09}
      \mathcal J(t,\phi)=\mathcal L_d(t,\phi)R_L
\end{equation}
in \S\ref{syc09}, identifying multipliers
with their multiplication matrices.
The resulting forms have integral coefficients
since the pullbacks preserve integral
coordinates. They are closed and additive.
For $b\in G_0$ let $M_b$ be its multiplication
matrix on global coordinates and $M'_b$ the
block matrix on local coordinates. We have
\[
           R_{(M_b)_p} R_L
              = R_{L(M_b)_p}=R_{M'_b L}
              = R_L P_b.
\]
Together with \eqref{sydcov09} this proves
\eqref{syccov09}. Here $M_b$ refers only
to the multiplication matrix in this
paragraph.
The same data define a scalar rule on all
the based strings by
\[
      K(t,\phi,\Phi,P)
                 =\mathcal L_d(t,\phi)(V_d(\Phi,P)).
\]
This gives the four hypotheses of
Proposition~\ref{sxzk09}. The first follows
by linearity from closedness and vanishing.
For the second apply \eqref{sydcov09} and
\eqref{sydpull09} successively. For the last
two use the defining product of vectors
and the two one-variable requirements.
All these assertions concern the same
$\mathcal L_d$ as in \eqref{sydj09}.

\begin{prop}\label{sydmatch09}
With these arithmetic hypotheses the right side
of \eqref{sydev09} is
\[
       D_{a,n,\chi}:=\sum_{\pi}\varepsilon_\pi
                  \mathcal R(t_\pi,A_{a\mathfrak d^n})
\]
for the rule of Proposition~\ref{sxzk09}.
Consequently both \eqref{sxocube09} and
\eqref{sxounf09} hold, with
$Z_{a,n,\chi}=Z_{a\mathfrak d^n}(\chi)$ and
$d_S=(-1)^r\epsilon_*$.
\end{prop}
\begin{proof}
Put $B_0=\operatorname{diag}(B_v)$ and
$D=\iota\sigma_0(L)$. Evaluating each
selected embedding on each global basis
element gives $B=B_0D$. Hence
\[
   \prod_v P_{B_v}(v'_v)=P_{B_0}(v'),\qquad
          (P_{B_0})^L=P_B ,
\]
since $(B_0D)^{-t}=B_0^{-t}D^{-t}$ and
determinants multiply. There is no further
scalar from permuting coordinates because
we fixed the same ordering in all three
matrices. With $\Phi$ the product of the
$\Phi_v$ in local coordinates, the product
of vectors, \eqref{sydnorm09} and
\eqref{sydpull09} give
\[
 R_L\left(\bigotimes_v T_v(h_{v,n})\right)
                          = V_d(\Phi\circ L,P_B).
\]
Therefore the value of the row in
\eqref{sydev09} at this product is
$K(\widetilde t_\pi,\phi_Y,\Phi\circ L,P_B)$,
with the ordinary based string of
\eqref{sxzrule09}. We used here the
extension of the coefficient rows to
$\phi_Y$ from \S\ref{syc09}, so the
determinant and the Fourier volume each
occur only once.
In the test function \eqref{sxvinput09} for
$b=a\mathfrak d^n$, the shell at $v\mid p$
is exactly $p^{-n}U_v^0$. The outside
shell is unchanged. On $Y$ the character
factor at this new shell is
$c_Y(\zeta)\prod_v\chi_v(g_v)^{-1}$.
The norm correction there
is $\prod_v\omega_{\mathbf w_+}(g_v)$
by multiplication over the embeddings of
$E_v$ above $\sigma_0$. It follows on the
whole domain, including points off support,
that
\[
             A_b=\sum_{Y\in\mathcal Y}
                  \iota(c_Y(\zeta))\,B_Y\,(\Phi\circ L).
\]
In this expression $B_Y$ uses the coordinates
away from $p$ of \eqref{syctame09} and
$\Phi\circ L$ the global $p$-coordinates.
The values $c_Y(\zeta)$ are algebraic over
$\Q_p$ since in $h_a$ away from $p$ only
powers of uniformizers and finite unit
characters contribute. The equality and
semilinearity in \eqref{sxzrule09} identify
the inner $Y$-sum in \eqref{sydev09} with
$\mathcal R(t_\pi,A_b)$. The sum with the
signs $\varepsilon_\pi$ is precisely the
suspended evaluation of
Theorem~\ref{sxyresult09}. This proves
the proposition.
\end{proof}

\begin{thm}\label{sydbridge09}
Assume the two local systems and
interpolations in \S\ref{syb09} and
\eqref{sycloc09} for the first, with the
integral actions of \S\ref{syc09}. Use the
remaining data of the preceding subsection,
including the period identity with a
single $\Omega$. Use $X$ of \S\ref{sxt09},
the coefficient assumption in
\S\ref{syc09} and the class distributions
defined by \eqref{sycsusp09} and
\eqref{sxsth09}. Then the entire ideal
class calculation of \S\ref{sxo09} holds
with $\lambda_{n,\chi}$ of \eqref{sydlam09}.
In particular, if the determinant calculation
there holds for this same normalization, then
\eqref{sxotheta09} holds simultaneously at all
$S\supseteq X$.
\end{thm}
\begin{proof}
Use Proposition~\ref{syccyc09} for the
class decomposition, Proposition~\ref{sydsum09}
for convergence and Proposition~\ref{sydmatch09}
for the two classical identifications.
Proposition~\ref{sxpunit09} and
Theorem~\ref{sxptate09} give the remaining
unit $G$, convergence of $Q_\tau$ and
\eqref{sxotate09} with the common shift
$\mathfrak d^n$. These local units are fixed
before $S$ varies. For the last conclusion
apply Theorem~\ref{sxocomp09}.
\end{proof}

This theorem is conditional. The construction
of the bounded coordinate forms, vectors and
period identity, and the determinant calculation
are substantive requirements. The construction
of a relative cocycle from them is explicit.
Using this comparison for another specified
operator also requires the identification
at the end of \S\ref{syc09}.

\section{An integral description of the admissible test functions}\label{sye09}

We next address the existence of the forms
$\mathcal L_d$ in \S\ref{syd09}. We first
prove a Fourier description that allows
subdivision of the integral modules of test functions.
In particular we need to subdivide over
the original ring, even for test functions that
were given only as integer functions on
the rational lattice.

Use the rational vector space $V$ of the
preceding sections. In the one-variable
case use $V=E_0$. Put
\[
   Y=V^{pj}\times V_j^*,\qquad
   Y_{\mathbf W}=\{(y,\xi)\in Y:
             \text{\eqref{sxvadm09} holds for }\mathbf W\}.
\]
There is no $p$-component in this definition.
Write $\mathcal S_R(\mathbf W)$ for the
$R$-module of compactly supported locally
constant functions on $Y_{\mathbf W}$ with
values in $R$, extended by zero on $Y$.
Equivalently we can take such functions on
$Y$ supported in $Y_{\mathbf W}$, since
$Y_{\mathbf W}$ is open and a compact
subset of it is closed in $Y$. We use
$R=\mathcal O$, or the subring
$R_*=\Z[1/j,\xi_b\ (b\ge1)]$ generated by
the chosen $j$-power roots of unity over
$\Z[1/j]$, with $\xi_b$ as in \S\ref{sxp09}.
Then $R_*\subset\mathcal O\cap\overline\Q_p$.

\subsection{Finite Fourier inversion}

Let $d\xi$ be the volume of \S\ref{sxv09}.
For a full $\Z_j$-lattice $L\subset V_j$
write $L^\perp\subset V_j^*$ for the
annihilator with respect to $e_j$, namely
the forms taking $L$ into $\Z_j$. This
notation for lattices uses integral values.
On a $\Q_j$-subspace annihilation means
vanishing, as in \eqref{sxvadm09}.
The annihilator is a lattice and its
double annihilator is $L$, by a basis of
$L$ and the dual basis. Give $V_j$ the
volume $dx$ with
\[
                       |L|\,|L^\perp|=1 .
\]
This is consistent for all lattices since
inclusion of lattices of finite index
reverses on annihilators with the same
index, by diagonalization over $\Z_j$ and
passage to a common sublattice. Both
volumes on lattice cosets are powers of
$j$ and hence belong to $R_*^\times$.
On compactly supported locally constant
functions with values in $R$, use the
mutually inverse maps
\begin{align}
 \widehat B(y,x)&=\int_{V_j^*} B(y,\xi)
                             e_j(\xi(x))\,d\xi ,
                              \label{syefor09}\\
 \check f(y,\xi)&=\int_{V_j} f(y,x)
                             e_j(-\xi(x))\,dx .
                              \label{syeinv09}
\end{align}
All computations are finite. For example
the transform of the indicator of $a+L$
in the second formula is
$|L|e_j(-\xi(a))\mathbf1_{L^\perp}(\xi)$.
Indeed on a lattice a nontrivial character
sums to zero by translating by an element
on which it is nontrivial and cancelling
in the integral domain $R$. The reverse
formula on a coset in the dual is proved
the same way, with positive sign. Using
the double annihilator and the volume
identity gives the two inverse identities.
The images are locally constant with
compact support, as the lattice formulas
also show. Products of lattice cosets in
the two arguments span the spaces of test functions
by compactness and subdivision. This proves
the assertions in both variables.

\begin{prop}\label{syeiso09}
For any finite string $\mathbf W$ of
$E_0$-subspaces we have an isomorphism
\begin{equation}\label{syetest09}
    \mathcal S_R(\mathbf W)\ \xrightarrow{\;\sim\;}\
               \mathcal T(\mathbf W)\otimes_{\Z}R,\qquad
               B\longmapsto \widehat B|_V .
\end{equation}
Here $\mathcal T$ is the integer group
defined in \S\ref{sxz09} and restriction
is to the diagonal away from $p$. For
$B$ with values in $R_*$, applying $\iota$
before the complex transform in that section
gives $\iota(\widehat B|_V)$. The isomorphism
commutes with deleting members of strings.
\end{prop}
\begin{proof}
First we give details of the lattice
topology. A full rational lattice $\Lambda$
has localizations $\Lambda_l$ at the rational
primes $l$, meaning its $\Z_l$-spans in
$V\otimes\Q_l$. The intersection of $V$
with $\prod_{l\ne p}\Lambda_l$ equals
$\Lambda[1/p]$ by taking coordinates in
a basis of $\Lambda$. The diagonal $V$ is
dense away from $p$. For a basic open set,
clear denominators at the finitely many
specified primes by a product of powers of
these primes and use the Chinese remainder
theorem for integer coordinates at them.
Dividing back introduces no denominators at
the other primes. The same proof in a
subspace gives density of $W$ there in its
own adele space.
The tensor product on the right can be
identified with the $R$-valued functions
satisfying the three conditions on integer
test functions, interpreted with values in $R$.
Indeed the conditions are preserved by
finite sums and scalar multiplication by
the argument in \S\ref{sxz09}. Every such
function has finite range, by the same
lattice quotient argument. Take an integral
basis of the finitely generated torsion-free
abelian group spanned by these values inside
$R$. Its coordinate functions satisfy all
three conditions by additivity. This gives
surjectivity onto the specified functions.
For injectivity, in a finite tensor sum
replace its finitely many functions by an
integral basis of their span over $\Z$.
The resulting functions are rationally
independent and admit a nonsingular integer
evaluation matrix as in Lemma~\ref{sxzint09}.
Thus a zero function forces all the resulting
coefficients to vanish over the fraction
field of $R$ and hence in $R$.

The functions on $V$ satisfying just the
first condition are precisely the restrictions
of compactly supported locally constant
functions $f$ away from $p$. Indeed a period
lattice can be shrunk inside the support
lattice. Replace each of the finitely many
relevant cosets of $\Lambda[1/p]$ for this
period lattice by the corresponding coset
of $\prod_{l\ne p}\Lambda_l$, with the same
value, to obtain the extension. It is unique
by density. Conversely compact open sets
can be covered and then partitioned into
finitely many cosets of one common
$\prod_{l\ne p}\Lambda_l$. For this choose
a rational basis, and at each of the
finitely many restricted primes take a
sufficiently small scalar lattice common
to a finite cover. All other primes can
use the fixed basis lattices. The support
is inside a sufficiently large product
of lattices of the same kind.

For the second condition, the
closure of $\Lambda[1/j]$ away from $p$ is
\[
             \left(\prod_{l\ne p,j}\Lambda_l\right)
                                              \times V_j.
\]
Again one may clear denominators using just
a power of $j$ and use Chinese remaindering.
The closure of $W$ contains
$W^{pj}\times W_j$ by density, and the
preceding closure supplies an independent
$j$-component. Thus the closure of the sum
$W+\Lambda[1/j]$ contains $W^{pj}\times V_j$,
giving vanishing of $f$ there. This holds also for $W=0$. Conversely
if $f$ vanishes there, its compact support
projects away from zero in the quotient by
$W^{pj}$ as in Lemma~\ref{sxzint09}, giving
the indicated vanishing for some $\Lambda$.
By inversion, vanishing for all $x\in V_j$
at fixed $y$ is precisely vanishing of
$B=\check f$ there for all $\xi$.

For the third condition take a nonzero
intersection $D$ as there. Suppose first
that the list in \eqref{sxzkill09} exists,
writing it as $u_i$. The period and
translation identities extend to $f$ by
density. Each $u_i^{pj}$ with zero
$j$-component is a period of $f$. In fact
the closure of the integer multiples of
$j^a u_i$ contains this vector by simultaneous
approximation of $j^{-a}$ in $\Z_l$ at
$l\ne p,j$ and zero in $\Z_j$, using the
Chinese remainder theorem at finitely many
primes at a time. Periods are closed under
limits by continuity. Thus in transforming
the translation sum by \eqref{syeinv09}
only translations in $V_j$ remain. At
$\xi$ annihilating $D_j$ every such translation
multiplies the transform by one. The sum
is therefore $j^{a m}B(y,\xi)$ for a list
of length $m$. It is zero, forcing
$B(y,\xi)=0$.

Conversely suppose $B$ meets the condition
on $\xi$ for $D$. Choose a compact open
lattice of periods in $y$. For each $\xi$
in the projection of the support, there is
$u\in D$ with $u^{pj}$ in this lattice and
$e_j(\xi(u_j))\ne1$. Indeed $\xi$ is nonzero
on $D_j$, so its image there is $\Q_j$.
Take the diagonal approximation in $D$
proved above, requiring the given period
condition away from $p,j$. Nontriviality
persists in a neighbourhood of $\xi$.
Finitely many $u_i$ suffice by compactness.
Choose $j^a$ killing the character values for
all of these vectors on the entire projection,
possible since each pairing is bounded.
Then $j^a u_i$ are periods by
\eqref{syefor09}, and the translation sum
\eqref{sxzkill09} vanishes by a geometric
sum at each point of the support. This
includes the empty selection defining $D=V$,
and the zero test function satisfies the condition
directly. We have proved all the equivalences.
The remaining assertions follow from the
finite Fourier identities, since restriction
does not change on deleting a member of the
string.
\end{proof}
\begin{cor}\label{syeaxes09}
In coordinate space $E_0^d$ with the
ordered coordinate hyperplanes as indices,
pointwise product in the separate coordinates
identifies
\[
      \bigotimes_{i=1}^d
         \big(\mathcal T_{E_0}(\varnothing)
                         \otimes_{\Z}R\big)
            \ \simeq\ \mathcal T(\mathbf W)\otimes_{\Z}R
\]
with tensor products of the factors over $R$.
\end{cor}
\begin{proof}
Give the dual in coordinates the product
volume for $E_0$. By \eqref{sxyaxis09} the
admissible open set is the product of the
one-variable open sets. The module of
compactly supported locally constant
functions on the product is the tensor
product. Surjectivity follows by subdivision,
and injectivity follows by refining the
terms in a finite tensor sum to a common
disjoint partition by boxes and reading
the coefficients on the nonempty boxes.
The Fourier transform with product volume
gives the stated result. The right hand
side is defined by the integer conditions
on the coordinate space, independently of
the choice of volume.
\end{proof}

For future use, if $A\in\GL_d(E_0)$ and
$\phi=\widehat B|_V$ is admissible for
$A\mathbf W$, then $\phi\circ A$ is
admissible for $\mathbf W$. This follows
also directly from the three integer
conditions. On the Fourier side the
corresponding test function is
\[
  (B|A)(y,\xi)=
        |\det_{\Q_j} A_j|_j^{-1}
                B(Ay,(A_j^*)^{-1}\xi),
\]
where $A_j^*$ denotes transpose on the
rational dual. Indeed the substitution
$\xi=A_j^*\xi'$ in \eqref{syefor09} gives
the formula, with the volume factor by
lattice indices or diagonalization over
$\Z_j$. In particular it is a unit of
$R$. These are right actions, as is also
seen by precomposition on the diagonal.

\section{Extending an integral rule from hyperplanes}\label{syf09}

We prove that for the bounded forms in
\S\ref{syd09} it suffices to construct
the rule on hyperplane strings. The extension
has three requirements at once. It must be
equivariant, take integral values, and
vanish when the common subspace is nonzero.
We give a relative chain argument using
the nonvanishing of the Fourier variable.
A prefix chosen in general position for
an unrestricted string need not preserve
a nonzero common line. The additional
subdivision in the proof treats this case.

\subsection{The relative chain modules}

Take $\Gamma=\GL_d(E_0)$ acting on based
subspaces as in \S\ref{sxz09}. Use
$R=\mathcal O$ and put
\[
     C_m=\bigoplus_{t\text{ of length }m+1}
                  \mathcal S_R(\mathbf W(t))
                  \qquad(m\ge0).
\]
Use unaugmented boundary by alternating
deletion, retaining the test function. This is a
complex since every face admits the same
test function and two deletions cancel in opposite
orders. The left action is
$g[t,B]=[gt,B|g^{-1}]$ using
\S\ref{sye09}. Denote by $C^{\rm hyp}$
the subcomplex of all-hyperplane strings
and by $C^+$ the one on strings with nonzero
common subspace. Both are stable under
deletion and $\Gamma$. Write
\[
      Q=C/C^{\rm hyp},\qquad
      Q^+=\operatorname{im}(C^+\to Q),\qquad
      Q^0=Q/Q^+=C/(C^{\rm hyp}+C^+) .
\]

\begin{lem}\label{syffree09}
The terms of $Q^0$ are free $R[\Gamma]$-modules.
\end{lem}
\begin{proof}
The allowed summands of $C_m$ remaining in
$Q^0_m$ are exactly the ones on strings
with at least one non-hyperplane and zero
common subspace. The action on these strings
is free, since it is free on the intertwining matrix of
the first vertex. Thus after choosing one
representative per orbit it suffices to
prove freeness of the modules of test functions over $R$.

The space $Y_{\mathbf W}$ has a countable
basis of compact opens. Indeed each local
field has such a basis from balls with
centres in a countable dense set and
integral radii in valuation coordinates,
and the restricted product uses only
finitely many exceptional primes at a time.
Keep the basis sets contained in the open
$Y_{\mathbf W}$. List them in sequence.
For the first $l$ sets use the finite
partition of their union generated by these
sets, omitting empty cells, and take the
free module on the cell indicators.
These modules increase and exhaust the module
of test functions by compactness. Each inclusion splits
with free complement. For a cell cut into
several cells, its indicator together with
all but one of the new indicators gives a
basis of the new block, and cells off the
old union give additional generators.
Successively adjoining the complement bases
proves freeness, including the empty case.
\end{proof}
\begin{lem}\label{syfacyc09}
The three complexes $Q,Q^+,Q^0$ are acyclic
in all nonnegative degrees.
\end{lem}
\begin{proof}
For $Q$ use Lemma~\ref{sxwhy09} and the
prefix argument of \S\ref{sxw09}. The
subdivision needs just $y^{pj},\xi$, so it
works for the present compact opens. Its
choice of the new form uses only avoidance
of the current subspaces by $y^{pj}$ and
nonvanishing of $\xi$ on each nonzero
intersection, including $V$. The proof used
one or two vectors of each such intersection,
according to its dimension. It therefore
applies to arbitrary subspaces as indices.
Take any intertwining matrix for each new hyperplane.
For a finite cycle in $Q$ use representatives
on the non-all-hyperplane strings. Its
boundary in $C$ is entirely in $C^{\rm hyp}$.
Restricting the coefficients on each piece
of the common subdivision commutes with this
boundary. Prefix the new based hyperplane
to the strings on that piece. The boundary
of the result is the original piece minus
the prefixed boundary, the latter supported
on hyperplane strings. In degree zero the
subtracted term is just the new vertex
with the sum of the coefficients, also
in $C^{\rm hyp}$. The argument uses finite
operations over $R$ and proves acyclicity
of $Q$.

For every nonzero $E_0$-subspace $D$ define
a subcomplex $Q_D$ of $Q$ by retaining,
on non-all-hyperplane strings, only the
following summands and test functions.
\begin{equation}\label{syfcover09}
      D\subseteq W_i\quad\text{for all indices},
          \qquad \xi|_{D_j}\ne0
                            \quad\text{on the support}.
\end{equation}
The definition is preserved by taking
faces, including when a face becomes zero in
$Q$. We have $Q^+=\sum_{D\ne0}Q_D$.
One inclusion follows from the first
condition. For the other use the actual
nonzero common subspace for $D$.
Admissibility includes the second condition
for this $D$.

Every nonempty finite intersection of
members of this family is acyclic. Write
$D_1,\ldots,D_l$ for the specified indices
and $D_*=\sum_i D_i$. All indices contain
$D_*$. If $D_*=V$ the allowed spaces of test functions
are zero, since the first component would
have to avoid $V^{pj}$. Otherwise, at a
point of the support of a coefficient of
a cycle, $y^{pj}$ lies outside $D_*^{pj}$.
Choose an $E_0$-linear form vanishing on
$D_*$ and nonzero at $y^{pj}$. A coordinate
on a basis of the quotient suffices.
Its kernel is a new hyperplane containing
$D_*$. Any intersection after adjoining it,
including the new hyperplane alone, still
contains $D_*$, so nonvanishing on $D_1$
implies all required Fourier conditions.
The same choice works for every coefficient
whose support meets this point and on a
compact open neighbourhood on which the
form stays nonzero on the first component.
Take a disjoint refinement of a finite
cover. The prefix argument for $Q$ now
works in the specified intersection. This
is the reason for imposing the Fourier
condition in \eqref{syfcover09} even on
a subspace strictly smaller than the common
subspace.

We justify the passage to sums of the
subcomplexes. At each string the conditions
either exclude the string or require support
in an open subset of $Y_{\mathbf W(t)}$.
Submodules of compactly supported locally
constant functions defined by support in
open sets have intersections given by
intersections of opens and finite sums
given by unions. Indeed in the latter
case subdivide the compact support into
finitely many disjoint compact opens
subordinate to the cover and restrict the
function. Thus intersections distribute
over finite sums of the indicated
subcomplexes. It follows by induction that
each finite sum is acyclic. In detail, for
$A$ a sum of $l-1$
members and $B$ the last member,
$A\cap B$ is a sum of $l-1$ intersections,
all of whose finite nonempty intersections
are acyclic. The induction assertion applied
to that family gives acyclicity of $A\cap B$.
For a cycle $a+b$ with $a\in A$, $b\in B$
of positive degree, $\partial a=-\partial b$
is a cycle in $A\cap B$. Write it as
$\partial c$ there and use the cycles
$a-c$ and $b+c$ in $A$ and $B$, respectively.
In degree zero both summands are already
cycles. This proves the induction. Every
cycle in $Q^+$ belongs to such a finite sum,
so $Q^+$ is acyclic.

Finally lift a cycle of $Q^0$ to $Q$. In
positive degree its boundary is a cycle
in $Q^+$, hence a boundary there. Subtract
a preimage to obtain a cycle in $Q$. In
degree zero the lift is itself a cycle.
Acyclicity of $Q$ now supplies the required
preimage in $Q^0$.
\end{proof}
\subsection{Value and independence of an extension}

Take the $R$-module $\mathcal B$ of continuous
linear forms on $\mathcal H_d$ given by coefficient vectors
with coefficients in $\mathcal O$. The
action $gF=F R_{g_p}$ is a left action
since the pullbacks act on the right.
It preserves $\mathcal B$ by their integrality.
By Proposition~\ref{syeiso09} a rule on
the integer test functions in \eqref{sydcov09}
is the same as an $R[\Gamma]$-linear map
in the corresponding degree from $C$ to
$\mathcal B$. Indeed one extends additively
given values by tensoring over $\Z$.
The action on the Fourier test functions corresponds
to $\phi\mapsto\phi\circ g^{-1}$. Equivariance
is therefore exactly \eqref{sydcov09}.

\begin{thm}\label{syfext09}
Every equivariant closed rule on the
hyperplane strings in degree $r=d-1$ with
values in $\mathcal B$, zero on strings
with nonzero common subspace, extends to
all based strings with those properties.
Any two such extensions agreeing on
hyperplane strings differ by the coboundary
of an equivariant rule vanishing on
hyperplane strings and on strings with
nonzero common subspace. In degree zero
they agree everywhere.
\end{thm}
\begin{proof}
By Lemmas~\ref{syffree09} and
\ref{syfacyc09} the complex $Q^0$ has an
$R[\Gamma]$-linear contraction $h$. In
detail, take $h_{-1}=0$. On each free basis
element $c$ of $Q^0_m$ lift
$c-h_{m-1}\partial c$ through the boundary
to define $h_m c$, and extend linearly.
The indicated element is a cycle by the
already constructed contraction identity
one degree lower. Thus
\[
                    \partial h+h\partial=1 .
\]
The individual subdivisions in
Lemma~\ref{syfacyc09} were not required to
be equivariant.

Extend the prescribed rule by zero on
the remaining summands of $C_r$, giving
$F$. This is equivariant since each type
of string is preserved. Its coboundary
$F\partial$ is zero on $C^{\rm hyp}_{r+1}$
by closedness and on $C^+_{r+1}$ by
vanishing. Hence it factors through the
projection $\pi:C\to Q^0$ by a map
$D:Q^0_{r+1}\to\mathcal B$. We have
$D\partial=0$ since this holds after
precomposing with the surjection $\pi$.
Now put
\[
                         F'=F-D h_r\pi .
\]
This retains both prescriptions and is
closed, since
$D h_r\partial=D(1-\partial h_{r+1})=D$.
Every evaluation uses a finite combination
of integral linear forms and their translates.
The difference of two extensions factors
as $E\pi$ with $E\partial=0$. Thus
\[
          E\pi=E h_{r-1}\pi\partial
\]
by the same contraction. This proves the
assertion, including when $r=0$.
\end{proof}

\begin{cor}\label{syfclass09}
Under the other hypotheses of
\S\S\ref{syc09}--\ref{syd09}, the
distributions $\Theta_S$ constructed by
\eqref{sydj09}, \eqref{sycsusp09} and
\eqref{sxsth09} are independent of this
extension.
\end{cor}
\begin{proof}
In degree zero the rules coincide. Otherwise
apply \eqref{sydj09} and \eqref{sycbox09}
to the primitive in Theorem~\ref{syfext09},
now on tuples of one smaller length.
The convergence, additivity and covariance
proofs use only the bounded linear forms and the
transformation law, so apply unchanged.
Extend to the other valuations at $p$ as
in \S\ref{syc09}. Taking coboundary on the
intertwining matrices commutes with all these operations,
since the multiplier for a valuation tuple
can be taken the same for every face.
Thus the difference of the two
$\widetilde D$ is the coboundary of a
distribution rule $\widetilde D'$ of
degree $r-1$.

Use \eqref{sycsusp09} on $\widetilde D'$
in its own degree, multiplying by the
difference of the last two endpoint indices.
Its coboundary is \eqref{sycsusp09} applied
to the coboundary of $\widetilde D'$.
Indeed the last two deletions combine into
the missing last face times the same
difference of endpoint indices, as in the
proof of Proposition~\ref{syccyc09}.
The resulting primitive is relative and
has \eqref{sxrker09} in its degree. Reduce
at every precision and apply the coboundary
invariance after \eqref{sxrcube09}.
\end{proof}

The proof uses neither a denominator from
a stabilizer of a subspace nor any divisibility
of the coefficient module. Retaining the
intertwining matrix is what makes the action on the
string indices free.

\section{Using one polynomial degree in the integral construction}\label{syg09}

We apply the extension theorem without
assuming existence of any of the
high-dimensional forms $\mathcal L_d$.
For this purpose a single total degree
suffices. We need only separate linear forms through
their pairings with the given local measures.

\subsection{Hyperplane values modulo a submodule}

Use $D_*=d(k-1)$ in this section and put
\[
 \begin{split}
   \mathcal B_*&=\{F\in\mathcal B:
                F(V_d(\Phi,P))=0
                \text{ for all }\Phi,P
                  \text{ with }P\text{ homogeneous of degree }D_*\},\\
   \overline{\mathcal B}&=\mathcal B/\mathcal B_* .
 \end{split}
\]
Here the test function $\Phi$ ranges over all compactly
supported locally constant complex functions on
$E_{0,p}^d$. Require the vector and integral
pullback properties of \S\ref{syd09}.
Equation \eqref{sydpull09} shows that
$\mathcal B_*$ is stable under $\Gamma$,
since the substitution preserves total
degree. A class in $\overline{\mathcal B}$
is determined by its evaluation on these
vectors, and conversely any function of
$(\Phi,P)$ on this domain represented by an
integral linear form defines such a class. We make
no saturation or completeness assumption
on the quotient. The proof of
Theorem~\ref{syfext09} works without change
for this $R[\Gamma]$-module since it uses
a contraction on the source.

Take the one-dimensional forms
$\mathcal L_1(\phi)$ of \S\ref{syd09}
including the period identity there;
these are required on the one-variable integer test functions
for the empty string. Suppose no forms in higher
dimensions are yet given.
\begin{prop}\label{syghyp09}
There exists a closed equivariant rule
$\overline{\mathcal L}_d(t,\phi)$ with
values in $\overline{\mathcal B}$, additive
in the integer test functions and zero for nonzero
common subspace, such that on ordered
coordinate hyperplanes it is represented
for a product test function by the product linear form
of the $\mathcal L_1(\phi_i)$. Its restriction
to hyperplane strings is uniquely determined.
\end{prop}
\begin{proof}
On a hyperplane string $t$ of length $d$
choose a nonzero rational form over $E_0$
for each hyperplane and use its matrix
$M_l$ from \eqref{sxymet109}. Ignore the
intertwining matrix in this definition. For an integer
test function $\phi$ on $t$, let $B_\phi\in
\mathcal S_{R_*}(\mathbf W(t))$ be its
inverse image under \eqref{syetest09}.
First define a scalar function of $\Phi,P$
by
\begin{equation}\label{sygdef09}
     f(t,\phi)(\Phi,P)=
          \Omega^{-dk}\iota^{-1}
          \mathcal G_P\big(t,(\iota B_\phi)\Phi\big).
\end{equation}
Here $(\iota B_\phi)\Phi$ is the product
of the functions in the coordinates outside
$p$ and at $p$. The function on the
diagonal in the Gaussian sum is
$\phi(x)\Phi(x_p)$ by Fourier inversion.
The definition is independent of the
chosen form cutting out each hyperplane.
Indeed changing $l$ by a scalar multiplies
$M_l$ by a positive real scalar, which
multiplies the corresponding determinant
column by that scalar. Rescaling its own
integration variable cancels the factor,
with all other occurrences in the product
of this variable and the matrix unchanged.
The change of variables is allowed by the
convergence of \S\ref{sxx09}. Nonzero
common subspace gives zero by that section.

The rule is additive in the integer argument
and closed by \eqref{sxxclosed09}, using
the same $B_\phi$ on all faces. For
$g\in\Gamma$ we have
\begin{equation}\label{sygeq09}
 f(gt,\phi)(\Phi,P)=
            f(t,\phi\circ g)(\Phi\circ g_p,P^{g_p}).
\end{equation}
To see this choose $l\circ g^{-1}$ on
the left for $l$ on the right. In global
coordinates write $D=\sigma(g)$ and
substitute $x=g x'$ in the lattice sum.
Then $z(x)=D z(x')$, the new matrices
are $D^{-t}M_l\overline D^{-1}$ and the
quadratic forms evaluated on the new
arguments are unchanged. Each determinant
column and the argument of $P$ are
multiplied by $D^{-t}$. This gives the
factor $(\det D)^{-1}$ and substitution
of \eqref{sydpull09}.
It remains to prove that these functions
are evaluations of integral linear forms. For the
ordered coordinate hyperplanes take first
$\phi=\prod_i\phi_i$, $\Phi=\prod_i\Phi_i$
and $P=v^\alpha$ with $|\alpha|=D_*$.
The Gaussian calculation of
Proposition~\ref{sxytensor09} in the
coordinate basis gives
\[
        f(t,\phi)(\Phi,P)=
        \prod_i \Omega^{-(\alpha_i+1)}
                    \iota^{-1}E_{\alpha_i}(\phi_i\Phi_i).
\]
Indeed the determinant matrix for the
forms is the identity, the diagonal test function
already factors, and $D_*+d=dk$.
Each one-variable test function is admissible by
Proposition~\ref{syeiso09}. Thus the
one-variable hypothesis makes the right side
the evaluation of the product linear form on
$V_d(\Phi,P)$. Products of evaluations of linear forms
on pure tensors agree with the product linear form
by finite truncation and continuity. Linear
expansion of $\Phi,P$ and the two
semilinearity rules give the assertion for
all those arguments.

By Corollary~\ref{syeaxes09} with $R=R_*$
an arbitrary integer test function on these axes
is a finite sum of products of integer
one-variable test functions with coefficients in
$R_*$. In fact the identification with
functions in Proposition~\ref{syeiso09}
makes this an equality on the diagonal
with coefficients in $R_*$. Apply $\iota$
to these coefficients in the complex
Gaussian sum and $\iota^{-1}$ to its value.
Thus the corresponding combination of
product linear forms, with coefficients in
$R_*\subset\mathcal O$, represents the
prescribed function. There is no assertion
that different expansions must give the
same linear form before passing to the quotient.

If the forms are independent, their matrix
is invertible over $E_0$, so the string
is the image of an ordered coordinate
string under an element of $\Gamma$, with
suitable intertwining matrices. Equation \eqref{sygeq09}
and the integral pullback \eqref{sydpull09}
therefore give a representing linear form. A
dependent list gives the zero linear form.
Now \eqref{sygdef09} gives an equivariant
closed rule with values in the quotient,
and the same reduction proves uniqueness
on hyperplane strings. Apply
Theorem~\ref{syfext09} with quotient
coefficients to obtain the asserted
extension.
\end{proof}
\subsection{Comparing the quotient with the actual local measures}

For this step require \eqref{sydnorm09}
for independent finite twists at the
$p$-places. More precisely let $\psi_v$
be the restriction of the fixed $\psi$
to $H_v$, let $\tau_v$ range over all
continuous finite order characters of
$H_v$, and in that equation use
\begin{equation}\label{syglocal09}
       \eta_v=\psi_v\tau_v,\qquad
       \chi_v(g)=\eta_v(i_v(g))\,\zeta^{L_v(g)}.
\end{equation}
There is no condition that the $\tau_v$
come from one global character. The
threshold for $n$ may depend on the tuple.
Corollary~\ref{sybuse09} applies with this
convention. Its proof uses only the local
properties of the finite twist. We take
the averaged first systems of \S\ref{syc09}
to remove the prime-to-$p$ residue units,
and require \eqref{sycloc09} for these
systems. We continue to write $\mu_v$ for
the measures so obtained. All $M_{v,\gamma_v}$
are unchanged.

\begin{lem}\label{sygtest09}
Let $L$ be the global to local coordinate
matrix in \eqref{sydj09}. For $F\in\mathcal
B_*$ put $a_\gamma=(F R_L)_\gamma$.
Then for any clopen sets $W_v\subset U_v^0$
we have the identity in $L_{\mathcal O}$
\begin{equation}\label{sygzero09}
       \sum_{\gamma\in N}a_\gamma
                     \prod_{v\mid p}\mu_{v,\gamma_v}(W_v)=0.
\end{equation}
\end{lem}
\begin{proof}
The sum exists as in \eqref{sycbox09} and is
separately finitely additive. Since every
clopen in $\prod_v U_v^0$ is a finite union
of boxes, this gives a distribution $\nu_F$
on that product. Equivalently take a common
finite partition into cosets of open
subgroups in each coordinate as before.
Push it by
\[
        i=\prod_{v\mid p}i_v:
          \prod_{v\mid p}U_v^0\longrightarrow
                                 H'=\prod_{v\mid p}H_v
\]
with inverse on the target, obtaining
$M_F$ in $B_{\mathcal O}(H')$. Its value
on a clopen $W$ of $H'$ is
$\nu_F(i^{-1}(W^{-1}))$.
Let $\eta=\prod_v\eta_v$ from
\eqref{syglocal09}, and put $U'=\prod_v U_v$
in this smaller group ring, using inclusions
of factors. Then
\begin{equation}\label{sygexp09}
        (U'M_F)(\eta)
                =\sum_{\gamma\in N}a_\gamma
                                  \prod_v A_{v,\gamma_v}(\eta_v).
\end{equation}
Indeed at any precision, refine to cosets
on which all the reduced characters are
constant. The finite sums for $M_F(\eta)$
place one factor $\eta_v(i_v(u))^{-1}$ in
each local integral, giving exactly the
reductions of the $M_{v,\gamma_v}(\eta_v)$.
Multiplication by the reduction of $U'(\eta)$
can be made termwise by continuity in the
Laurent topology, and \eqref{sybunitid09}
identifies the terms. The right side is
summable at a common radius by integrality
of $a_\gamma$ and Corollary~\ref{syaprod09}.
Thus the finite precision argument proves
\eqref{sygexp09} by Lemma~\ref{syasum09},
over the coefficient field enlarged by
finitely many roots.

At every sufficiently high primitive root
as before, multiply the evaluated right
side by the nonzero product of the local
scalars of \eqref{sybuseeq09}. By that
formula and \eqref{sydnorm09} the result is
\[
      F R_L\left(\bigotimes_v T_v(h_{v,n})\right)
                        = F(V_d(\Phi\circ L,P_B))=0,
\]
where the coordinate calculation is exactly
the one in Proposition~\ref{sydmatch09}.
It uses no relation between the different
local twists. Lemma~\ref{sxmann09} now
gives $(U'M_F)(\eta)=0$. This conclusion
holds as an identity of Laurent series.
Since $U'(\eta)$ is a unit of that ring,
we have $M_F(\eta)=0$.
Every finite character of $H'$ is such a
tuple of twists. Twist $M_F$ first by
$\prod_v\psi_v$ as in \S\ref{sxm09}. On any
finite quotient and at each Laurent degree
all Fourier coefficients of the resulting
group algebra element vanish. Hence the
element is zero by finite Fourier inversion,
and the twist is invertible, so $M_F=0$.

Finally $i$ induces an injection
$\prod_{v\mid p}U_v^0/D_v\hookrightarrow H'$.
Indeed local reciprocity identifies $H_v$
with the pro-$p$ completion of
$E_v^\times$ by \cite[Theorems~2.1(1), 2.7 and the
paragraph following 2.7, pp.~6, 8]{Oh9},
applied to the finite extension $E_v$ of
$\Q_p$ and then to its abelian pro-$p$
quotient. Inverting reciprocity has no
effect on this assertion.
Using a uniformizer splits off the valuation
factor $\Z$, and reduction of units together
with the lifts in \S\ref{syc09} splits off
$D_v$. The remaining principal units are
already pro-$p$. Thus these are precisely
the kernels $D_v$ on the unit groups.
The injection of the quotient product
is a homeomorphism onto its image by
compactness. Any clopen there is cut out
by a clopen of $H'$, since each point in
it admits a coset neighbourhood disjoint
from the complementary compact set and
a finite union suffices. Hence $\nu_F$
vanishes on every inverse image from the
quotient by $\prod_v D_v$. It is invariant
under translation by this finite subgroup
by averaging. The average of the translates
of the indicator of any clopen is a locally
constant function descending to the
quotient, since the order of the subgroup
is invertible in $\mathcal O$. Its integral
is equal to that of the indicator. This
proves \eqref{sygzero09}.
\end{proof}
\subsection{Assembly without separation in all degrees}
\sectionopening{In this subsection, we combine the degreewise comparisons without requiring separation in every degree (Theorem~\ref{sygred09}).}

\begin{thm}\label{sygred09}
In Theorem~\ref{sydbridge09} retain the
local systems, integral pullbacks, vector
normalizations and one-variable forms with
their period identity. Use the local twists
of \eqref{syglocal09}, and use the averaged
measures with \eqref{sycloc09}. The following
conclusions hold without assuming any
higher-dimensional integral cochain.
\begin{enumerate}
\item There are relative cocycles on the
two ends giving class distributions
$\Theta_S$ satisfying \eqref{sxtnorm09}.
The distributions are independent of the
choice of extension in
Proposition~\ref{syghyp09} and of any
choices of representing linear forms.
\item The ideal class calculation in
\S\ref{sxo09} holds for these distributions,
with the normalization \eqref{sydlam09}.
Thus the determinant calculation there
would yield \eqref{sxotheta09}.
\end{enumerate}
If an integral cochain as in \S\ref{syd09}
is available and gives the same one-variable
product rule, the distributions from its
class pairing agree with these, also when
its original measures are used before
averaging, provided they satisfy the original
cocycle hypotheses.
\end{thm}
\begin{proof}
For ordinary intertwining matrices $t$ and the integral
Fourier transform $\phi_Y$ of
\eqref{syctame09} take any representative
$F(t,Y)\in\mathcal B$ of
$\overline{\mathcal L}_d(t,\phi_Y)$.
Here the argument in the tensor product
of \eqref{syetest09} is given by the test function
$B_Y$ with values in $R_*$. Use
$F(t,Y)R_L$ for the linear form in \eqref{sycbox09}.
This expression for the distribution is
independent of representatives by
Lemma~\ref{sygtest09}. Therefore it is
finitely additive in $Y$ and closed in
$t$, since the corresponding identities
hold in $\overline{\mathcal B}$.
The scalar covariance proof also applies.
Indeed for $b\in G_0$ the difference
\[
     F(b^{-1}t,b^{-1}Y)R_L P_b - F(t,Y)R_L
\]
is a linear form of the form $F_* R_L$ with
$F_*\in\mathcal B_*$. This follows from
\eqref{syctrans09}, equivariance in the
quotient and $R_L P_b=R_{(M_b)_p}R_L$.
The difference vanishes on the relevant
box products by \eqref{sygzero09}. Thus
\eqref{sycd09} holds, and the construction
of \eqref{sycsusp09} gives the relative
cocycles and the Euler formula.
By Theorem~\ref{syfext09} with quotient
coefficients, two extensions differ by a
relative coboundary. The construction with
representatives commutes with the coboundary
on intertwining matrices of every length involved, again
by Lemma~\ref{sygtest09}. Consequently the
primitive argument of Corollary~\ref{syfclass09}
proves independence of the distributions.

For classical evaluation take
\[
        K(t,\phi,\Phi,P)=
          \overline{\mathcal L}_d(t,\phi)
                              \big(V_d(\Phi,P)\big)
\]
on the single degree $D_*$. The notation
means evaluation by any representative.
This suffices for Proposition~\ref{sxzk09}
since \eqref{sxzprod09} uses $|\alpha|=D_*$
and the substitutions preserve this degree.
Closedness, equivariance and vanishing
follow from those of the quotient rule,
and the product and period hypotheses
hold by Proposition~\ref{syghyp09}.
The series computation up to \eqref{sydev09}
uses only the box formula and the boundedness
of the individual linear forms. In that computation
one can use the chosen representatives,
and in identifying the result the vectors
after $R_L$ have exactly the form
$V_d(\Phi\circ L,P_B)$ of degree $D_*$.
Their evaluations therefore depend only
on the quotient. The complex
extension of the integer rule on a
$\phi_Y$ agrees with the quotient
evaluation, since its expansion uses
coefficients in $\iota(R_*)$ to which
$\iota^{-1}$ is applied, as in the proof
of Proposition~\ref{syghyp09}. Thus
Proposition~\ref{sydmatch09} and the proof
of Theorem~\ref{sydbridge09} apply.
Finally an integral rule as in
\S\ref{syd09} projects to the required
quotient rule on the hyperplanes by the
product formula and equivariance. Its
averaged class distribution therefore agrees
with the one just constructed. If its
unaveraged measures satisfy the original
cocycle hypotheses, compare
\eqref{sxrcube09} with
$\lambda=\lambda_{V,h}$ from
\eqref{sxsmass09}. Every test function
$f_{a,\lambda}$ there is invariant under
$\prod_v D_v$ in the components at $p$.
The valuation conditions are unchanged,
$\vartheta$ ignores these components and
$\rho_S$ kills their prime-to-$p$ parts.
By finite subdivision the integral against
the averaged system is the average of the
integrals of these translates, hence equals
the original integral. This proves equality
of the two masses after multiplication by
$w$ at every precision, hence equality in
the inverse limit by torsion-freeness.
\end{proof}

This comparison does not use uniqueness of an
integral linear form from its full sequence of
moments. The class distribution obtained is
independent of the extension of the linear form.
The local moment systems, the integral action
on the vector spaces, and the period identity
even in one variable remain arithmetic hypotheses,
and the construction alone gives no conclusion
about the determinant evaluation.

\section{A height two coordinate and its torsion}\label{syh09}

We construct a model for the classical
vectors and their integral pullbacks in
\S\ref{syd09}. The construction will also
give a coefficient criterion for the
remaining one-variable period identity.
It uses principal parts at finitely many
points at each level. The group law and
integrality estimates needed for the model
are proved here. An application to specified
local systems still requires compatibility
with this choice of coordinate and period.

\subsection{Integral changes of coordinate}

Put $F_0=E_{0,p}$, an unramified quadratic
extension of $\Q_p$, and
$O_0=\mathcal O_{F_0}$. Write $q=p^2$
and use $\sigma_0$ to regard $O_0$ as a
subring of $\C_p$. Suppose
$\mathcal O$ contains it. Use the series
\[
     l(T)=\sum_{i\ge0}p^{-i}T^{q^i},\qquad
     Z(T)=P_0\, l(T),\qquad P_0\in\C_p^\times .
\]
The local scalar $P_0$ need not equal the
period $\Omega$ of the global sums. The series
converge on the open unit disc, since for
every $0<\rho<1$ we have
$p^i\rho^{q^i}\to0$. We have
\[
     l(T)=T+p^{-1}l(T^q),\qquad
     l'(T)=\sum_{i\ge0}p^i T^{q^i-1}.
\]
In particular $l'$ and its reciprocal
are in $\Z_p[[T]]$ and $|l'(t)|=1$ on
the open unit disc.

For a finite matrix $A=(a_{ij})$ over $O_0$
use the column of series $[A](X)$ of zero
constant term characterized by
\begin{equation}\label{syhmat09}
           l([A](X))=A\,l(X)
\end{equation}
with $l$ applied entrywise and a variable
for each column of $A$. Existence and uniqueness
as formal series over $F_0$ follow by the
linear coefficient one of $l$, determining
each successively higher homogeneous
component.
\begin{lem}\label{syhint09}
Every $[A]$ has coefficients in $O_0$.
Compatible products satisfy
$[AB]=[A]\circ[B]$. The series $f(T)=[p](T)$
has coefficients in $\Z_p$ and
\begin{equation}\label{syhred09}
               f(T)\equiv T^q\pmod{p}.
\end{equation}
These identities hold on the open unit
polydiscs.
\end{lem}
\begin{proof}
If two integral series $U,V$ of zero constant
term agree modulo $p^b$, $b\ge1$, then
\[
        U^{q^i}-V^{q^i}\in
                       p^{b+2i}O_0[[X]].
\]
Indeed raising to the $p$th power improves
the congruence by one by the binomial
theorem, including the last term since
$pb\ge b+1$. It follows that $l(U)-l(V)$
is congruent to $U-V$ modulo $p^{b+1}$.
For any such integral $U$, the series
$U^q$ and $U(X^q)$ agree modulo $p$ by
Frobenius in $O_0/p$. Thus
\[
 l(U)-p^{-1}l(U(X^q))=
       U+p^{-1}\big(l(U^q)-l(U(X^q))\big)
                             \ \in O_0[[X]].
\]
Here $X^q$ means the column of $q$th powers.
Conversely if the left side is integral
and $U$ has coefficients in $F_0$ with zero
constant term, then $U$ is integral. In
degree $m\ge1$ the left side is the
degree $m$ component of $U$ plus a quantity
depending only on lower degrees of $U$.
By induction the truncation below $m$ is
integral, and the forward implication applied
to that truncation proves integrality of
the remaining quantity. Apply the converse
to each row of \eqref{syhmat09} since
$l(X)-p^{-1}l(X^q)=X$.

Composition follows from the defining identity
and uniqueness. The coefficients of $f$ lie
in $\Q_p$ by definition, hence in $\Z_p$.
We have $l(f)-l(T^q)=pT$. To prove
\eqref{syhred09} induct on degree. If
$f$ agrees with $T^q$ modulo $p$ below
degree $m$, the higher-power terms in
$l(f)-l(T^q)$ contribute multiples of $p$
in degree $m$. Indeed they depend only
on the two truncations below $m$ and
the congruence estimate above applies to
all terms with $i\ge1$. This gives the
induction.
At arguments of maximum absolute value
$\rho<1$ every series of zero constant term
and integral coefficients has absolute
value at most $\rho$. Formal composition
therefore gives the asserted pointwise
identities. In detail, the tails from
degree $m$ of an integral outer series
after substitution have norm at most
$\rho^m$, and a term of $l$ has bound
$p^i\rho^{q^i}$. Expanding a finite number
of such terms and then taking limits
justifies regrouping by degree.
\end{proof}

The row $(1,1)$ gives the formal group sum
$x+_l y$, and the one-entry matrix $(a)$
defines $[a]$. All group and module laws
over $O_0$ follow first formally by applying
$l$ and then as identities on the disc.
In particular $\ker f^n$ is an
$O_0/p^n$-module under these operations,
where $f^n$ denotes iteration. The
Jacobian of $[A]$ for square $A$ satisfies
\begin{equation}\label{syhjac09}
      [A]'(X)=
       \operatorname{diag}(l'([A](X)_i))^{-1}
                  A\operatorname{diag}(l'(X_i))
\end{equation}
by the formal chain rule. Substitution is
also valid at disc points in this formula.
In particular $f'(t)\ne0$ there and has
absolute value $|p|$.

\subsection{Torsion and the balls it indexes}
\sectionopening{In this subsection, we describe the torsion points indexing the balls and the action of multiplication by $p$ (Lemma~\ref{syhtor09}).}

\begin{lem}\label{syhtor09}
For each algebraic $a$ with $|a|<1$ the
equation $f(T)=a$ has exactly $q$ solutions
in the open unit disc, all algebraic and
distinct. There is an injective $O_0$-module
map
\[
     F_0/O_0\longrightarrow(\{t\in\C_p:|t|<1\},+_l),
          \qquad b\longmapsto t_b ,
\]
whose image is precisely the union of the
kernels of the $f^n$. In particular $t_0=0$,
$f(t_b)=t_{pb}$ and $Z(t_b)=0$.
\end{lem}
\begin{proof}
Use the ring of power series whose coefficients
are bounded in a complete valued field, with
the supremum of coefficient norms. It is
complete by coefficientwise limits and the
norm is submultiplicative by finite convolution.
Over $F_0(a)$, complete by the finite
extension argument in \S\ref{sxn09},
write $f(T)-a=T^q+H(T)$ with
$\|H\|\le c=\max(|p|,|a|)<1$.
We have a factorization
\begin{equation}\label{syhprep09}
       T^q+H=(T^q+D)(1+W),\qquad
          \deg D<q,\quad \|D\|,\|W\|\le c .
\end{equation}
Indeed start with $D=W=0$ and modify the
pair by splitting $H-DW$ into degrees below
$q$ and degrees at least $q$, dividing the
second part by $T^q$. This preserves the
ball of radius $c$ in the maximum norm and
shrinks distances there by the factor $c$.
The iterates converge by the geometric
bound on successive differences. Their
limit satisfies the asserted factorization.
The second factor is a unit in the bounded
series ring by geometric inversion. Every
root of the first factor has absolute value
less than one by domination of the leading
term at absolute values at least one.
All roots are algebraic and all are simple
by \eqref{syhjac09}. This proves the first
assertion.

Starting at zero and applying the assertion
recursively gives $q^n$ elements of $\ker f^n$
and shows that all are algebraic. Choose a
nonzero $\theta_1\in\ker f$ and choose
$\theta_{n+1}$ above $\theta_n$ under $f$.
Then the map
\[
              O_0/p^n\longrightarrow\ker f^n,
                    \qquad u\longmapsto [u](\theta_n)
\]
is injective. A nonzero residue can be
written as a unit times $p^i$ with $i<n$.
Units act invertibly and $f^i(\theta_n)$
is nonzero. The map is thus bijective
by cardinality, using that $O_0$ has
uniformizer $p$ and residue of size $q$.
For $b\in p^{-n}O_0$ use
$t_b=[p^n b](\theta_n)$. The prescriptions
agree as $n$ increases and give the required
map. Iterating $Z(f(T))=pZ(T)$ shows that
$Z$ vanishes at these points.
\end{proof}

We fix this choice of $t_b$. Its fibres
on $F_0$ are the cosets of $O_0$.
Consequently $t_b$ can index the ball
$p^n(b+O_0)$ at level $n$. The balls
at level $n+1$ inside this ball have
indices $c$ with $pc=b\bmod O_0$.
Their $t_c$ are exactly the $q$ solutions
of $f(t)=t_b$.

\section{Principal parts at finite level}\label{syi09}

We construct the one-dimensional vectors
using only bounded series and the torsion
of \S\ref{syh09}. For the poles
we use their negative Laurent expansions
near the unit circle. These retain the
principal parts from all points inside
the disc. General elements of the ring
below need only satisfy coefficient bounds
and need not converge on an annulus.

\subsection{An isometric transition}

Let $\mathcal A$ be the ring of Laurent
series in $T$ over $\C_p$ with bounded
coefficients tending to zero at the negative
end, and use the supremum of coefficient
norms. This ring is complete. Indeed a
Cauchy sequence has a uniform coefficient
limit, whose negative tail tends to zero
by approximation. Products are defined by
continuous extension from series with a
finite negative part, whose submultiplicative
norm follows by convolution. Write
$\mathcal A^+$ for the bounded power series.
The Banach space
\[
              \mathcal P=\mathcal A/\mathcal A^+
                    =c_0(\Z_{>0},\C_p)
\]
has coordinates the coefficients of $T^{-m}$
for $m>0$. We use only the vector space
quotient. Its unit coordinate $e_m$ is
represented by $T^{-m}$.
For $|t|<1$ the negative expansion of the
ordinary pole of order $m$ at $t$ is
\begin{equation}\label{syipole09}
        (T-t)^{-m}=
        \sum_{h\ge0}\binom{m+h-1}{h}t^h T^{-m-h}.
\end{equation}
It follows from geometric inversion of
$1-t/T$ and its powers in $\mathcal A$.

Substitution of $f$ for $T$ gives a
contractive algebra homomorphism on
$\mathcal A$. On $\mathcal A^+$ use formal
substitution, contractive since $f$ has
zero constant term and integral coefficients.
In $\mathcal A$ the series $f=T^q(1+H)$ has
$\|H\|\le |p|$ by \eqref{syhred09}. It
has an inverse of norm one by the geometric
series. Thus substitution extends by sending
$T^{-1}$ to this inverse and then using
continuity on the negative tail. It carries
$\mathcal A^+$ into itself.
The induced operator $J:\mathcal P\to
\mathcal P$ satisfies
\begin{equation}\label{syiclose09}
           \|J e_m-e_{qm}\|\le |p|^{1+v_p(m)} .
\end{equation}
In fact $(1+H)^{-1}$ differs from one
by at most $|p|$. Raising to the $p$th
power decreases any bound at most $|p|$
on this difference by a factor $|p|$,
by the binomial expansion. Other positive
integral powers do not increase the bound.
This proves \eqref{syiclose09} before even
taking negative coefficients. It also
proves $J$ is isometric, since it differs
in operator norm by at most $|p|$ from
the isometry $e_m\mapsto e_{qm}$, first
on finite sums and then on their closure.

Take one copy $\mathcal P_n$ at each
$n\ge0$ and pass from $n$ to $n+1$
by $J$. Denote by $\mathcal P_\infty$
the completion of their increasing union
under these isometric identifications and
by $S_{n,m}$ the image of the corresponding
$e_m$. In this construction there is an
explicit choice of integral coordinates.

\begin{lem}\label{syicoord09}
Put $\mathcal I=\Z[1/p]_{>0}$, fix
$\delta\in\{0,1\}$, and put
$b_n=p^\delta q^{-n}$. There is a canonical
isometric identification for this choice
\[
          \mathcal P_\infty=c_0(\mathcal I,\C_p),
       \qquad
           \|S_{n,m}-e_{m b_n}\|
                       \le |p|^{1+v_p(m)} .
\]
Every $S_{n,m}$ has coefficients in
$\Z_p$ in these coordinates. Conversely
each coordinate vector is a norm limit
of such vectors.
\end{lem}
\begin{proof}
For $a\in\mathcal I$ and $n$ sufficiently
large write $m_n=a/b_n\in\Z_{>0}$. Then
$m_{n+1}=qm_n$ and $v_p(m_n)\to+\infty$.
Thus $S_{n,m_n}$ is Cauchy by
\eqref{syiclose09}, and its limit $E_a$
satisfies the indicated estimate at every
level representing $a$. For any finite list
of distinct $a$ take a common such level.
The $E_a$ differ by at most $|p|$ in norm
from distinct members of the coordinate
basis at that level. The norm of any finite
linear combination is therefore exactly the
largest coefficient norm. So $e_a\mapsto E_a$
defines an isometry of $c_0(\mathcal I,\C_p)$
onto their closed span.
Each vector of a given level can be
approximated with error at most $|p|$
times its norm by replacing the $S_{n,m}$
in its expansion by the corresponding
$E_{m b_n}$. For a nonzero vector of the
completion first approximate it by a vector
of some level with this same relative
accuracy. Its norm is unchanged. Iterating
on successive errors gives a convergent sum
in the closed span, proving surjectivity.
This argument works also in the closure of
the union of the $c_0(\Z_{>0},\Z_p)$ at
the different levels, since $J$ preserves
these spaces and each $E_a$ belongs to this
closure. At each approximation one uses
only integral coefficients on the $E_a$,
and the errors stay in the closure. The
resulting coordinates of $S_{n,m}$ therefore
lie in $\Z_p$.
\end{proof}

\subsection{Principal parts and subdivision of balls}

At $t=t_b$ let $Q_{b,r}(T)$ be the
ordinary principal part of $Z(T)^{-r-1}$
at $t$, for $r\ge0$. Thus it is the finite
sum of the negative powers of $T-t$ in
the formal Laurent expansion there. The
Taylor series of $Z$ at $t$ is defined by
convergent substitution, with zero constant
term and nonzero linear term by
\S\ref{syh09}. Each $Q_{b,r}$ gives a
vector in $\mathcal P$ by \eqref{syipole09}.
Use the same notation for this vector.
For every $n\ge0$ prescribe
\begin{equation}\label{syivector09}
 V_1(\mathbf1_{p^n(b+O_0)},r)
       =r!\,p^{-n(r+1)} Q_{b,r}\quad
                        \text{from level }n .
\end{equation}
The notation $b$ here and in $Q_{b,r}$
is taken modulo $O_0$.

\begin{lem}\label{syiadd09}
The values in \eqref{syivector09} are
additive under subdivision of a ball
into its $q$ subballs at the next level.
They give a unique $\iota^{-1}$-semilinear
vector for each compactly supported locally
constant complex function on $F_0$.
For any fixed $n$ the vectors on
$p^nO_0$ for unrestricted $r\ge0$ span the finitely
supported vectors of $\mathcal P_n$
over $\C_p$.
\end{lem}
\begin{proof}
We claim in $\mathcal P$ that
\begin{equation}\label{syiref09}
           J Q_{b,r}=
                p^{-(r+1)}\sum_{pc=b}Q_{c,r},
\end{equation}
with indices in $F_0/O_0$. Indeed
\[
    Q_{b,r}(f(T))-
                p^{-(r+1)}\sum_{pc=b}Q_{c,r}(T)
\]
has no pole at any $t_c$ in the displayed
sum. Locally the first term differs from
$Z(f(T))^{-r-1}=p^{-(r+1)}Z(T)^{-r-1}$
by a regular series, and the second term
removes its entire principal part. We check
that this implies membership in
$\mathcal A^+$, including boundedness.
By \eqref{syhprep09} applied to $t_b$, the
denominator $f(T)-t_b$ is a unit of
$\mathcal A^+$ times the monic polynomial
$\prod_{pc=b}(T-t_c)$. The displayed
difference can thus be written with numerator
in $\mathcal A^+$ over this polynomial to
the power $r+1$. This is an identity in
$\mathcal A$ by \eqref{syipole09} and
substitution. Vanishing of the numerator
at $t$, $|t|<1$, allows division by $T-t$
in $\mathcal A^+$. For $\sum a_iT^i$ the
resulting coefficient in degree $k$ is
\[
                   \sum_{i>k}a_i t^{i-1-k},
\]
bounded in norm by $\sup_i|a_i|$ and giving
the required quotient by multiplication
back, using the zero for the constant term.
Since the zero orders are at least $r+1$
at all the distinct $t_c$, repeated division
gives the claim.

Multiplying \eqref{syiref09} by
$r!\,p^{-n(r+1)}$ proves the subdivision
identity by Lemma~\ref{syhtor09}. Each
compactly supported locally constant test function
is a finite linear combination of ball
indicators at one sufficiently high level,
by a finite cover and refinement. Two such
expressions agree on passage to any common
refinement. This proves the extension.
At $b=0$ the principal part is a combination
of $e_1,\ldots,e_{r+1}$, with coefficient
$P_0^{-r-1}$ on the last vector. The
triangular matrix for $r=0,\ldots,m-1$
therefore spans the first $m$ coordinates.
\end{proof}

\section{Integral linear changes in the principal parts model}\label{syj09}

The model gives the entire pullback law
\eqref{sydpull09}. We include the proof
since a sign in the permutation action
and an algebraic determinant are important
for the class calculation.

Use $\mathcal H_m=c_0(\mathcal I^m,\C_p)$
with $\mathcal I$ of Lemma~\ref{syicoord09}.
For all polynomial degrees define $V_m$
from $V_1$ by the tensor prescription in
\S\ref{syd09}. At level $n$ we use the
space $\mathcal P_n^{(m)}=c_0(\Z_{>0}^m,\C_p)$
with coordinate vector $e_{\mathbf l}$
mapped to $\bigotimes_i S_{n,l_i}$.
This defines an isometric inclusion into
$\mathcal H_m$. Indeed by expansion of a
difference of products, each image differs
from its corresponding coordinate vector
$e_{b_n\mathbf l}$ by at most $|p|$
in norm. As in Lemma~\ref{syicoord09}
this proves the isometry. A product of
arbitrary vectors at the same level maps to
their product in $\mathcal H_m$, by finite
truncation and continuity. Thus the images
increase with $n$. Their union is dense by
approximation of each coordinate vector,
using $l_i=a_i/b_n$ for fixed $a_i$ at
large $n$. By Lemma~\ref{syiadd09} the
vectors for the indicator of $p^nO_0^m$
and all monomials span the finitely
supported vectors at this level.

\subsection{A residue formula at one level}

Pair the level with bounded series $H(T)$
in $m$ variables over $\C_p$ by
\[
        \langle e_{\mathbf l},H\rangle
                   =[T^{\mathbf l-\mathbf1}]H .
\]
This identifies bounded series with the
continuous dual by the coordinate argument
of \S\ref{syc09}. For $b\in F_0^m/O_0^m$
write $t_b=(t_{b_i})_i$ and let $T_b(W)$
be the column of univariate formal inverses
to $W_i=Z(T_i)$ at $T_i=t_{b_i}$, so that
$T_b(0)=t_b$. These inverses exist formally
by the nonzero derivatives. Use the
abbreviation
\[
     H_b^*(W)=H(T_b(W))\det T_b'(W).
\]
Composition here means first Taylor
expansion at $t_b$, then formal substitution
of series of zero constant term in the
translated coordinates. Taylor expansion
of a bounded series at these points
converges coefficientwise by the binomial
theorem since $\max_i|t_{b_i}|<1$. It
also respects composition in the calculations
below.

Indeed choose a closed polydisc
about zero of radius $\rho$ strictly between
this maximum and one. Integral changes of
coordinates of zero constant term preserve
that disc, and power series used as analytic
functions are uniformly approximated there
in the weighted coefficient norm by
polynomials. Substitution of columns of
weighted norm at most $\rho$ and translation
by $t_b$ are contractive for this norm,
by expanding monomials. Derivatives of any
fixed order are continuous for the same
norm by the coefficient formula. Thus the
polynomial identities for composition and
the chain rule pass to the limit. We do
not need convergence of any formal inverse
on the entire polydisc.

With $\partial^\alpha$ denoting the ordinary
mixed partial derivative of order $\alpha$,
the level pairing satisfies
\begin{equation}\label{syjpair09}
 \left\langle
       V_m(\mathbf1_{p^n(b+O_0^m)},v^\alpha),H
 \right\rangle
     =p^{-n(|\alpha|+m)}
                        (\partial^\alpha H_b^*)(0).
\end{equation}
For one variable \eqref{syipole09} gives
\[
       \langle (T-t)^{-l},H\rangle
                       =[X^{l-1}]H(t+X).
\]
Consequently pairing $Q_{b,r}$ with $H$
is taking the residue of
$H(T)Z(T)^{-r-1}\,dT$ at $T=t_b$.
An invertible formal substitution with zero
constant term in translated coordinates
preserves residue. For a Laurent monomial
of exponent different from $-1$ this
follows by taking a primitive. For exponent
$-1$ write the substituted argument as the
variable times a unit, whose logarithmic
derivative contributes no negative power.
This proves the rule for any series with
finite principal part since regular forms
stay regular. The substitution $T=T_b(W)$
therefore gives $[W^r]H_b^*$. Multiplication
by $r!$ in \eqref{syivector09} gives the
ordinary derivative. In several variables
apply this computation one coordinate at a
time. The sums pairing a product vector
with a bounded series converge independently
of order by decay off finite sets, or one
can first check on polynomials and truncate
$H$ in total degree. The tails against a
fixed vector tend to zero by the same decay,
and the Taylor computation converges as above.
This proves \eqref{syjpair09}.
\subsection{The integral group}

Use $A\in\GL_m(O_0)$ and put $C=[A^{-1}]$,
the integral column change in
Lemma~\ref{syhint09}. On bounded series take
\begin{equation}\label{syjdual09}
        \mathcal U_A H=(H\circ C)\det C'.
\end{equation}
It has norm at most one since $C(0)=0$,
its coefficients are integral, and the
same integrality holds for its formal
Jacobian. By the chain rule
$\mathcal U_A\mathcal U_{A'}=\mathcal U_{AA'}$.
For every $n$ there exists a unique
isometry $R_{A,n}$ on $\mathcal P_n^{(m)}$
such that
\[
           \langle R_{A,n}x,H\rangle
                           =\langle x,\mathcal U_A H\rangle .
\]
Indeed a coefficient on the right for
$x=e_{\mathbf l}$ depends only on those
of $H$ in total degrees at most
$\sum_i(l_i-1)$. Its coefficients as a
linear combination of these entries are
in $O_0$. This defines $R_{A,n}$ first
on the coordinate vectors, then by
continuity with norm at most one. The
inverse comes by using $A^{-1}$, and
$R_{A',n}R_{A,n}=R_{AA',n}$ follows
from the composition law. These level
isometries preserve $c_0$ over $\mathcal O$.

The maps on log coordinates give
\[
           C(T_b(W))=T_{A^{-1}b}(A^{-1}W).
\]
Indeed the two constant terms agree by the
$O_0$-module law in Lemma~\ref{syhtor09}.
Applying $Z$ entrywise gives $A^{-1}W$
on both sides by \eqref{syhmat09}. Use
uniqueness of formal inversion at the
specified constant term. Taking Jacobians
now gives
\begin{equation}\label{syjsub09}
       (\mathcal U_A H)_b^*(W)=
               (\det A)^{-1}H_{A^{-1}b}^*(A^{-1}W).
\end{equation}
Thus differentiation in \eqref{syjpair09}
acts by $A^{-t}$ on the column of partial
derivatives, with the scalar $(\det A)^{-1}$
outside the polynomial. The successive
levels use the same rule since a homogeneous
degree is unchanged by this substitution.
More explicitly, for $D=\iota\sigma_0(A)$,
$P^A(v)=(\det D)^{-1}P(D^{-t}v)$, we have
\begin{equation}\label{syjball09}
 R_{A,n}V_m(\mathbf1_{p^n(b+O_0^m)},P)
                  = V_m(\mathbf1_{p^n(A^{-1}b+O_0^m)},P^A).
\end{equation}
First take $P$ a monomial, using
\eqref{syjsub09} and \eqref{syjpair09}
and reading the polynomial coefficients
through $\iota^{-1}$. Then extend by
semilinearity. The set on the right is
the inverse image of the set on the left
under $A$. In particular a permutation
of coordinates includes its sign in this
pullback.

The operators for $n+1$ and $n$ agree on
the image of level $n$. In fact expand a
ball at level $n$ as the disjoint union
of its subballs and apply \eqref{syjball09}
at level $n+1$. Since $A$ permutes these
partitions by inverse image, additivity
from Lemma~\ref{syiadd09} gives exactly
the right side of \eqref{syjball09} at
level $n$. Centered balls and monomials
span a dense subspace there, so the maps
agree everywhere. The resulting isometry
$R_A$ on $\mathcal H_m$ preserves integral
coordinates over $\mathcal O$. Indeed the
coordinate vectors are limits of integral
vectors from the levels by
Lemma~\ref{syicoord09}, and $\mathcal O$
is closed in $\C_p$ by completeness. The
same reasoning applies to the inverse.
Every test function is a finite linear combination
of these ball indicators for $n$ large
enough. This proves the required pullback
law for the integral group.
\subsection{Dilations and arbitrary linear changes}
\sectionopening{In this subsection, we extend the dilation formulas to invertible linear changes of variables (Theorem~\ref{syjall09}).}

\begin{thm}\label{syjall09}
For the vectors just constructed the integral
isometric pullbacks in \eqref{sydpull09}
exist on the entire $\mathcal H_m$ for
every $m\ge1$ and every $A\in\GL_m(F_0)$.
They are unique for the rule on all degrees,
satisfy $R_{AA'}=R_{A'}R_A$ and act on
block diagonal matrices by products of
the corresponding pullbacks.
\end{thm}
\begin{proof}
On one coordinate take $R_p$ to be the
permutation $e_a\mapsto e_{qa}$ of the
basis at infinite level. It sends
$S_{n,m'}$ to $S_{n-1,m'}$ for $n\ge1$.
Indeed the map from level $n$ to the
preceding level using identical integer
indices commutes with the transitions $J$.
On the union of levels $n\ge1$ it induces
an isometry onto the union of levels
$n\ge0$, taking $e_a$ to $e_{qa}$ in the
limit by the construction of
Lemma~\ref{syicoord09}. By \eqref{syivector09}
we therefore have
\[
   R_p V_1(\mathbf1_{p^n(b+O_0)},v^r)=
            p^{-r-1}V_1(\mathbf1_{p^{n-1}(b+O_0)},v^r).
\]
The factor $p^{-r-1}$ includes the determinant
and the substitution. This proves the law
on the one-coordinate dilation and, by
products, on dilation in any one coordinate
of $\mathcal H_m$. Its inverse satisfies
the law for $p^{-1}$ by substitution.

These matrices and the integral group
generate $\GL_m(F_0)$. Clear denominators
by a power of $p$, place a nonzero entry
of smallest valuation in the first diagonal
position by permutations, then clear its
row and column by integral operations since
it divides all the entries. Induct on the
remaining block. Units on the resulting
diagonal are in the integral group. Compose
the operators in reverse order. The
substitution rule holds for the product
since $(P^A)^{A'}=P^{AA'}$. There is no
choice left in the operator. The vectors
for centered balls and all monomials across
all levels span a dense subspace by
Lemma~\ref{syiadd09} and the density of
the level union. This proves uniqueness
and the composition law.
Finally for a block diagonal map the
prescribed action on a product test function and
product polynomial is the tensor of the
prescribed actions on the blocks by the
determinant and inverse transpose formulas.
This gives the assertion first on products
of the dense sets just used, then on all
products by continuity. In particular the
operator matrix on coordinate vectors is
the product of the block matrices in the
separate indices.
\end{proof}

For multiplication by $b\in E_v^\times$ in
the ordered local basis take $P_{v,b}$ to
be this pullback for its matrix. Since the
multipliers commute, the reversed order of
composition gives an ordinary representation.
The block condition of \S\ref{syd09} is
automatic. In particular for a local unit
one obtains the integral action on the
coordinate space required in \S\ref{syc09}.
Its compatibility with a given family of
measures as in \eqref{sycloc09} is an
additional assertion. The construction has
also established the dense span assertion
using all degrees, without a density
assertion for a single degree.

\section{A coefficient criterion for the one-variable period}\label{syk09}

We give an exact criterion for the
one-variable arithmetic rule in the
principal parts model, here for all
degrees in the holomorphic variable and
degree zero in the conjugate variable.
The only power series to be checked is
then determined by the values at the
centered ball.
Compatibility at all other centers will
be a separate requirement.

\subsection{Power series from the complex values}

Let $\phi\in\mathcal T_{E_0}(\varnothing)$,
$b\in F_0/O_0$, and $r\ge0$. Use
\eqref{sxyek09}, including its conventions
at $r=0,1$, to define
\begin{align}
       e_{\phi,b,r}
          &=\Omega^{-(r+1)}\iota^{-1} E_r
                    (\phi\cdot\mathbf1_{b+O_0}),\label{syke09}\\
       H_{\phi,b}(W)&=\sum_{r\ge0}
                          e_{\phi,b,r}\frac{W^r}{r!},
              \qquad
       G_\phi(T)=Z'(T)H_{\phi,0}(Z(T)).
                                      \label{sykg09}
\end{align}
Here the ball indicator uses the
$p$-coordinate of the diagonal element
of $E_0$. The admissible test functions giving these
diagonal functions exist by
Proposition~\ref{syeiso09}. The series in
\eqref{sykg09} are initially formal over
$\C_p$. In particular no transport of an
infinite sum by $\iota$ is involved.

We ask for the following two statements for
every $\phi$.
\begin{align}
       G_\phi&\in\mathcal O[[T]],
                                  \label{sykbound09}\\
       G_\phi(T_b(W))T_b'(W)&=H_{\phi,b}(W)
                        \quad (b\in F_0/O_0).
                                  \label{syktor09}
\end{align}
In this section $T_b$ is the inverse in
one variable at $t_b$. The first condition
makes the left side of \eqref{syktor09}
well defined by Taylor expansion at $t_b$,
as in \S\ref{syj09}. At $b=0$ the second
condition holds formally by definition.
It does not follow at other centers by
formal substitution into an arbitrary
series $H_{\phi,0}$.
Write $\phi_n(x)=\phi(p^n x)$ for $n\ge0$.
This is again an allowed integer function
by change of basis. In fact the functions
$\phi_n$ are periodic in $n$. Indeed choose
a localized support lattice and a localized
period lattice inside it as in
\S\ref{sye09}. Multiplication by $p$ is an
automorphism on both and acts by a permutation
on the finite quotient, and the functions
vanish off the support lattice. For $n\ge0$
we have
\begin{equation}\label{sykscale09}
      \Omega^{-(r+1)}\iota^{-1}
               E_r(\phi\cdot\mathbf1_{p^n(b+O_0)})
                    =p^{-n(r+1)} e_{\phi_n,b,r}.
\end{equation}
In \eqref{sxyek09} substitute $x=p^n y$
in the sum, a bijection of $E_0$, and
$t'=p^{2n}t$ in the integral. The factor
from the $r$th power is $p^{-nr}$ and the
other factors contribute $p^n p^{-2n}$.
These substitutions are valid at all
$r$ by absolute convergence of the sum at
fixed positive parameter and integrability
after summation. The scalar is rational.

\begin{thm}\label{sykcrit09}
For the fixed choices $P_0,\Omega,t_b$
the two conditions \eqref{sykbound09}
and \eqref{syktor09} are equivalent to
existence of forms $\mathcal L_1(\phi)$
on $\mathcal H_1$ given by integral linear forms
over $\mathcal O$, additive in the indicated
integer test functions, satisfying
\begin{equation}\label{sykeval09}
      \mathcal L_1(\phi)(V_1(\Phi,r))
                = \Omega^{-(r+1)}
                        \iota^{-1} E_r(\phi\cdot\Phi)
\end{equation}
for every compactly supported locally
constant complex $\Phi$ on $F_0$ and
every $r\ge0$. If they exist they are
unique. At $a\in\mathcal I$ their coefficients
are given by
\begin{equation}\label{sykcoef09}
       \mathcal L_1(\phi)(e_a)
               =\lim_{n\to\infty}
                         [T^{a/b_n-1}]G_{\phi_n}(T),
\end{equation}
using all sufficiently large $n$ so that
$a/b_n$ is a positive integer.
\end{thm}
\begin{proof}
Suppose first that the forms exist. At
level zero their restrictions are given by
bounded series $G$ in the pairing of
\S\ref{syj09}. The series has coefficients
in $\mathcal O$ since the $S_{0,m}$ have
integral coordinates. By \eqref{syjpair09}
applied to each ball $b+O_0$,
\[
             G(T_b(W))T_b'(W)=H_{\phi,b}(W).
\]
Indeed the derivatives at zero are exactly
\eqref{syke09}. At $b=0$ substitute $W=Z(T)$
to obtain $G=G_\phi$. This proves necessity.

For sufficiency use $G_{\phi_n}$ to define
the bounded form $L_n$ at level $n$ by the
same pairing. Its norm is at most one.
Equations \eqref{syjpair09}, \eqref{syktor09}
and \eqref{sykscale09} give
\eqref{sykeval09} at this level on the
indicators of all the balls of level $n$.
The forms $L_n,L_{n+1}$ agree on passage
through $J$. Indeed both give the same
values on the centered ball at level $n$
for every $r$, by subdivision in
Lemma~\ref{syiadd09} and finite additivity
of the Gaussian sum and integral in the
test function. These vectors span the finitely
supported vectors of the level, so the two
bounded forms agree there and by continuity
on the whole level. This gives a unique
form of norm at most one on the completion,
by compatible evaluation and extension
from the dense union. It satisfies the
required identity for all $\Phi$ by ball
decomposition and semilinearity.

The same level spanning argument proves
uniqueness for \eqref{sykeval09} and hence
additivity in $\phi$ by additivity of the
right hand side. Finally
Lemma~\ref{syicoord09} gives
$S_{n,a/b_n}\to e_a$, yielding
\eqref{sykcoef09}. The limit belongs to
$\mathcal O$ because that ring is complete.
\end{proof}
In particular, one way of supplying
\eqref{sykbound09}--\eqref{syktor09}
is to find for each $\phi$ a unit
$U_\phi\in\mathcal O[[T]]^\times$ and
an integer $M$ prime to $p$ such that
\begin{equation}\label{sykdlog09}
   H_{\phi,b}(W)=
     \frac{1}{M}
       \frac{(d/dW)U_\phi(T_b(W))}{U_\phi(T_b(W))}
                          \quad(b\in F_0/O_0).
\end{equation}
The denominator has nonzero constant term,
since $|t_b|<1$ and the constant coefficient
of the unit is larger in absolute value
than its entire nonconstant part at $t_b$.
At zero the formula gives
$G_\phi=M^{-1}U_\phi'/U_\phi$ by the chain
rule, an integral power series. At other
centers the same calculation of the
derivative then proves \eqref{syktor09}.
This is sufficient without comparing
any derivatives in the conjugate variable.

For the one-variable hypothesis in
\S\ref{syd09} use the above $\mathcal L_1$
at the indicated degrees. Identity
\eqref{sykeval09} extends to the complex
span in the first test function by finite
semilinearity, by Lemma~\ref{sxzint09}.
If the other data are taken for all degrees
and the corresponding hyperplane rule has
been constructed compatibly in these degrees,
then equality on all classical vectors
determines a linear form by their dense
span, by Theorem~\ref{syjall09} and its
proof. In the single-degree construction
this last use of density is unnecessary.

\section{Integral comparison of two formal coordinates}\label{syl09}

We give an elementary comparison with the
formal group of an elliptic curve having
multiplication by $O_0$ at $p$. It gives
a good model over a possibly ramified
field. We work modulo $p$, which can
differ from working modulo the maximal
ideal.

\subsection{The formal group hypothesis}

Let $R\subset\C_p$ be a complete discrete
valuation ring of mixed characteristic
with algebraically closed residue field,
containing $O_0$, with the given absolute
value. Let $F(X,Y)$ be a one-dimensional
commutative formal group law over $R$.
Thus, as identities of power series,
\[
  F(X,0)=X,\qquad F(X,Y)=X+Y+(\text{terms of degree}\ge2),
\]
\[
  F(X,Y)=F(Y,X),\qquad F(F(X,Y),Z)=F(X,F(Y,Z)).
\]
In particular the terms beyond
the linear term involve both variables.
The inverse is obtained by successively
solving the coefficient equations.
Write $[a]_F$ for an action of $O_0$ by
endomorphisms with derivative $a$ at zero.
Here addition in the endomorphism ring
uses $F$, and multiplication is composition.
Require $[1]_F$ to be the identity and
\begin{equation}\label{sylht09}
 \text{the reduction of }[p]_F
     \text{ at the maximal ideal has order }q=p^2 .
\end{equation}

Let $l_F$ be the formal logarithm over the
fraction field of $R$, normalized by
$l_F'(0)=1$. Explicitly,
\[
     l_F(0)=0,\qquad
     l_F'(T)=\frac{1}{\partial_2 F(T,0)} .
\]
It exists by integration in characteristic
zero. Differentiating associativity in
the third variable at zero gives
\[
  \partial_2F(F(X,Y),0)=
               \partial_2F(X,Y)\partial_2F(Y,0).
\]
Thus $l_F(F(X,Y))$ and $l_F(X)+l_F(Y)$ have
the same derivative in $Y$ and agree at
$Y=0$. The logarithm is unique with this
normalization, since after composition
with the inverse any other logarithm is
additive and thus linear by differentiation.
In particular
\[
                l_F([a]_F(T))=a\,l_F(T).
\]
The coefficients of $l_F'$ are integral.
Those of $l_F$ therefore give convergence
on the open disc by comparison with the
coefficients $1/n$.
We may use a coordinate in which
$[\zeta]_F(T)=\zeta T$ for $\zeta^{q-1}=1$
in $O_0$. There are $q-1$ such roots,
by unique lifting from the nonzero residues.
Indeed use the integral coordinate
\[
       (q-1)^{-1}\sum_{\zeta^{q-1}=1}
                           \zeta^{-1}[\zeta]_F(T).
\]
It has derivative one and intertwines
the action by reindexing. It is invertible
over $R$ by the derivative, and conjugation
by it preserves \eqref{sylht09}. We work in
this coordinate in the proof below. Since
$h=[p]_F$ commutes with these scalars, we
have
\begin{equation}\label{sylh09}
               h(T)=pT+A T^q+\sum_{i>q}a_iT^i,
                 \qquad A\in R^\times,\quad a_i\in R.
\end{equation}
Indeed for a nonzero coefficient in degree
$i$ every $(q-1)$st root has $(i-1)$st
power one, forcing $q-1\mid i-1$ by
division of exponents and the root bound.
The unit assertion follows from
\eqref{sylht09}. The formal group of
Lemma~\ref{syhint09} is already in a
coordinate with this scalar action since
$l(\zeta T)=\zeta l(T)$.

For $c\in R$ put
\[
           B_c(T)=l_F^{-1}(c\,l(T))
\]
as a formal series over the fraction field.
Then
\begin{equation}\label{sylbc09}
  h\circ B_c=B_c\circ f,\qquad
  B_{c+c'}=F(B_c,B_{c'}),\qquad
             B_c(\zeta T)=\zeta B_c(T).
\end{equation}
It is a homomorphism from $+_l$ to $F$
and respects every $O_0$-action, by the
logarithms.
\subsection{Where a denominator can occur}

Suppose $B_c(T)=\sum_{m\ge1}b_mT^m$ is
integral in all degrees below $m>1$.
The homomorphism identity
\[
    B_c(X+_l Y)=F(B_c(X),B_c(Y))
\]
in total degree $m$ shows that
$b_m\binom{m}{i}\in R$ for $0<i<m$.
In fact the only occurrences of $b_m$
are in $b_m(X+Y)^m$ and $b_m(X^m+Y^m)$,
and all lower contributions are integral.
If $m=p^a u$ with $u$ prime to $p$ and
$u>1$, the coefficient at $i=p^a$ is a
unit by reducing $(1+T)^m$ modulo $p$.
For $m=p^a$, $a\ge1$, the coefficient
at $i=p^{a-1}$ has valuation exactly one
over $\Z_p$ since
\[
       \binom{p^a}{p^{a-1}}
           =p\binom{p^a-1}{p^{a-1}-1}
\]
and $(1+T)^{p^a-1}$ modulo $p$ has all
coefficients nonzero by division into
$1+T^{p^a}$. By \eqref{sylbc09}, $b_m=0$
unless $q-1\mid m-1$. Among powers of
$p$ this requires even exponent since
$p^2\equiv1\bmod(q-1)$ but
$p\not\equiv1\bmod(q-1)$. We conclude
that $b_m$ is integral except possibly
when $m=q^a$, $a\ge1$, and then
$p b_m\in R$.

\begin{lem}\label{sylchange09}
Let $s\ge0$, $y\in R$ and
$B_{p^s y}(T)=\sum_{i\ge1}d_iT^i$.
All $d_i$ with $i<q^{s+1}$ are integral.
At the next degree we have
\begin{equation}\label{syleq09}
                 p d_{q^{s+1}}\equiv y-A y^q
                                            \pmod{pR}.
\end{equation}
\end{lem}
\begin{proof}
First for $i\le q^s$ we claim
\begin{align*}
     d_i&\in p^{s-\lfloor\log_q i\rfloor}R,\\
     d_{q^r}&\equiv p^{s-r}y
                    \pmod{p^{s-r+1}R}\qquad(0\le r\le s).
\end{align*}
Use induction on $i$, with $d_1=p^s y$.
Write $D_{<i}=\sum_{j<i}d_jT^j$. For
$i>1$ compare coefficients in the first
identity of \eqref{sylbc09} to obtain
\begin{equation}\label{sylrec09}
  p(1-p^{i-1})d_i
    =[T^i]\left(
              \sum_{1\le j<i}d_j f^j
                 -(h(D_{<i})-pD_{<i})\right).
\end{equation}
Here $f^j$ denotes the ordinary $j$th power
in the ring of series. Put $r=\lfloor\log_q i\rfloor$.
When $i<q^s$ we have $s-r\ge1$. All terms
from the nonlinear part of $h$ are then
in $p^{s-r+1}R$ by induction. In the sum,
$j\le i/q$ gives the same divisibility of
$d_j$ by induction, and $j>i/q$ gives a
factor $p$ from the coefficient of $f^j$
by \eqref{syhred09}. This proves the
first claim at $i<q^s$.

If $i=q^r$, $1\le r\le s$, all preceding
$d_j$ are in $p^{s-r+1}R$. Modulo
$p^{s-r+2}$ the nonlinear part contributes
zero since $2(s-r+1)\ge s-r+2$, and by
\eqref{syhred09} the sum contributes just
$d_{q^{r-1}}$. Dividing \eqref{sylrec09}
by $p$ proves the second claim, as well as
the first at $i=q^s$.
For $q^s<i<q^{s+1}$ use induction again
in \eqref{sylrec09}. In reduction modulo
$pR$ the truncated $D_{<i}$ has no terms
below degree $q^s$, so there is no nonlinear
contribution in degree $i$ by \eqref{sylh09}.
In the sum only $j=i/q$ could contribute
and then $j<q^s$ so $d_j\in pR$. Thus
$d_i$ is integral. At $i=q^{s+1}$ the
sum gives $d_{q^s}\equiv y$ and the
nonlinear term gives $A d_{q^s}^q\equiv A y^q$
modulo $pR$. It follows first that
$p d_i\in R$, then that \eqref{syleq09}
holds.
\end{proof}

\begin{thm}\label{syllift09}
There are a unit $c\in R^\times$ and
an invertible integral formal power series
$\Theta(T)$ with zero constant term and
linear coefficient $c$, giving an
$O_0$-linear isomorphism from $+_l$ to
$F$ and satisfying
\[
                 l_F(\Theta(T))=c\,l(T).
\]
\end{thm}
\begin{proof}
Start with $c_0=0$. Suppose $B_{c_s}$ is
integral through degree $q^{s+1}-1$.
At $m=q^{s+1}$ let $b_m$ be its coefficient.
Then $p b_m\in R$ by the denominator
calculation. Put
\[
                 c_{s+1}=c_s+p^s y
\]
with $y\in R$ chosen so that
$y-A y^q\equiv-p b_m\bmod pR$.
To see existence solve the polynomial
equation first in the algebraically closed
residue field, then lift by successive
linear congruences using the derivative
$1-q A y^{q-1}$, which is a unit. This
works to arbitrary precision and in
particular modulo $pR$. For $s=0$ take
a nonzero root in the residue field of
$y-A y^q=0$. Thus $c_1$ and all subsequent
$c_s$ are units.
By the middle identity of \eqref{sylbc09}
and Lemma~\ref{sylchange09}, the changed
series is integral below $m$. Its coefficient
in degree $m$ is $b_m+d_m$ plus an element
of $R$, since in all nonlinear terms both
series occur with zero constant coefficient.
Our choice and \eqref{syleq09} show that
$b_m+d_m\in R$. By the denominator calculation
we may then continue without change up to
degree $q^{s+2}-1$.

The $c_s$ converge to a unit $c$ by completeness.
Each coefficient of $B_c$ is polynomial in
$c$ over the fraction field, so it is the
limit of coefficients integral from some
stage onwards. Thus $B_c$ is integral.
Its inverse is integral by recursion with
a unit linear coefficient. Undo the initial
coordinate change of derivative one. This
gives the required $\Theta$ in the original
coordinate, with the stated logarithm.
\end{proof}

Both series for the resulting isomorphism
converge on the open unit disc and take
values there. The group law, action and
logarithm identities hold on this disc
by the same convergence justification
as in Lemma~\ref{syhint09}. In particular
the image under $\Theta$ of the tower in
Lemma~\ref{syhtor09} is a full compatible
system of $p$-power torsion on the open
disc for $F$. For any compatible
generators $u_n$ prescribed on the $F$
side, write
$\Theta^{-1}(u_n)=[a_n](\theta_n)$.
Lemma~\ref{syhtor09} gives unique units
$a_n$ modulo $p^n$ and their compatibility
on reduction. Hence they come from a
single $a\in O_0^\times$. Replacing $\Theta$
by $\Theta\circ[a]$ and $c$ by $ca$ gives
the prescribed images while keeping the
original $\theta_n$. The change in $c$
must be included in the period.

\section{The logarithmic derivative at all centers}\label{sym09}

We prove the complex identity needed
for \eqref{sykdlog09}. The constant in
the logarithmic derivative must be
determined, since its derivative alone
loses precisely the moment in degree zero.

\subsection{The finite divisor}

Write $O=\mathcal O_{E_0}$ for the ring
of integers of the imaginary quadratic
field and $\Lambda=\sigma(O)$ for its
complex lattice. Put $A=\operatorname{area}
(\C/\Lambda)$ with Euclidean area.
Take $\phi\in\mathcal T_{E_0}(\varnothing)$
and write
\[
  \Phi_b(x)=\phi(x)\mathbf1_{b+O_0}(x_p)
       \qquad(x\in E_0,\ b\in F_0/O_0).
\]
There is a positive integer $N$ prime
to $p$ such that
\begin{equation}\label{symperiod09}
  \phi\ \text{is supported on }N^{-1}O[1/p]
          \ \text{and periodic by }NO[1/p].
\end{equation}
Indeed clear denominators of bases in
both directions in the first condition
of \S\ref{sxz09} and remove all $p$-powers.
Thus $\Phi_0$ is supported on $N^{-1}O$
and periodic by $NO$. We used
$O[1/p]\cap O_0=O$, since there is only
one place above $p$ and $p$ is unramified
of residue degree two. Equivalently, use
a $\Z$-basis of $O$ as a $\Z_p$-basis of
$O_0$ and check the coordinates.

For $a\in N^{-1}O/NO$ let
\[
     n_a=\Phi_0(a),\qquad
     \alpha_a=\sigma(a)/N\bmod\Lambda,\qquad
     M=N^2 .
\]
The $\alpha_a$ are distinct points of
$\C/\Lambda$ killed by $M$, and
\begin{equation}\label{symzero09}
                       n_0=0,\qquad \sum_a n_a=0 .
\end{equation}
The first assertion follows from vanishing
on the specified neighborhood of zero
in \S\ref{sxz09}. For the second, take
the translations for $D=E_0$ in
\eqref{sxzkill09}. Replace all the
$u'_i$ by a common power of $p$ times
themselves to make their $p$-components
integral. This just permutes each residue
sum since $j\ne p$ and the corresponding
$j$-power multiples are periods. The new
translations preserve the factor
$\mathbf1_{O_0}$, so the vanishing sum
holds also for $\Phi_0$. Take a lattice
containing $N^{-1}O$ and the new
translations and sum over its finite
quotient by $NO$. Each translate has
the same sum, namely $\sum_a n_a$.
The positive number of translates gives
the assertion in $\Z$.

Choose $s\in NO[1/p]$ representing $b$
modulo $O_0$. To do so take a representative
$\widetilde b$ and $h\ge0$ with
$p^h\widetilde b\in O_0$, and approximate
$p^h\widetilde b/N$ modulo $p^h O_0$ by
an element of $O$ in the same two coordinates.
Multiplying this element by $N/p^h$
gives $s$. Put
\[
                z_b=-\sigma(s)/N\bmod\Lambda .
\]
This is independent of the choice since
$NO[1/p]\cap O_0=NO$. It is a $p$-power
torsion point, disjoint from the support
of $\sum_a n_a[\alpha_a]$ by
\eqref{symzero09} and $(M,p)=1$.
Moreover
\begin{equation}\label{symshift09}
                       \Phi_b(x)=\Phi_0(x-s).
\end{equation}

\subsection{The two lowest moments}

Use $\partial_z=(\partial_x-i\partial_y)/2$
and $\partial_{\bar z}=(\partial_x+i\partial_y)/2$
for $z=x+iy$. Define off $\Lambda$
\begin{equation}\label{symheat09}
 K(z)=\int_0^\infty\sum_{\lambda\in\Lambda}
             \overline{z+\lambda}\,e^{-t|z+\lambda|^2}\,dt .
\end{equation}
\begin{lem}\label{symk09}
The integral is absolutely convergent
after summation and defines an odd smooth
periodic function. It admits differentiation
under the integral to all orders. Moreover
\[
      \partial_{\bar z}K=-\pi/A,\qquad
               K(z)=1/z+O(1)\quad(z\to0).
\]
\end{lem}
\begin{proof}
Fix a centered fundamental parallelogram
of the lattice. For any smooth function $g$
on the plane and any translate of this cell
the difference of $g$ at the center from
its average over the cell is bounded by
a constant times the supremum of its
second derivatives there. Indeed apply
Taylor's formula with remainder along
segments from the center. The linear
term integrates to zero and the squared
diameter is bounded.

Apply this with the centers $z+\lambda$
and
\[
             g_{t,r}(w)=t^r\bar w^{r+1}e^{-t|w|^2}
                    \qquad(r\ge0),
\]
or any fixed real partial derivative of
order $h$ of this function. Each plane
integral vanishes by rotation for $h=0$
and integration by parts otherwise.
For $0<t\le1$, the second derivatives
in the cell estimate are bounded by
\[
                C_{r,h}\,t^{(r-1+h+2)/2}
                           e^{-t|z+\lambda|^2/4}
\]
by scaling $w$ by $\sqrt t$, absorbing
a polynomial in the Gaussian and using
the bounded cell diameter.
The sum of the exponential factors is
$O(t^{-1})$ uniformly in $z$. Indeed
there are $O((1+R)^2)$ centers in a
disc of radius $R$ by placing disjoint
small discs around them. Sum on the
successive annuli with radii $m/\sqrt t$,
$m=0,1,\ldots$, using the finite series
bound $\sum_{m\ge0}(m+2)^2e^{-m^2/4}<\infty$.
The cell averages sum to zero, giving
the bound $O(t^{(r-1+h)/2})$ for the
lattice sum. This is integrable even at
$r=h=0$. The same comparison for
$e^{-t|w|^2}$, whose plane integral is
$\pi/t$ by polar coordinates, gives
\begin{equation}\label{symtheta09}
  \vartheta(t,z):=\sum_\lambda e^{-t|z+\lambda|^2}
                         =\frac{\pi}{At}+O(1).
\end{equation}

On compact sets away from $\Lambda$ the
integrands and each of these differentiated
sums decay exponentially as $t\to\infty$.
Indeed the distances are bounded below,
so one can retain a Gaussian at fixed
positive scale for summation after
absorbing the polynomial factors and
extracting a common exponential. All sums
at fixed $t>0$ and their derivatives
converge absolutely and locally uniformly.
These bounds prove the convergence and
differentiation assertions by domination.
Periodicity and oddness follow by
reindexing. Now
\[
   \partial_{\bar z}
     \left(\bar w e^{-t|w|^2}\right)
          =\partial_t\left(t e^{-t|w|^2}\right)
                           \qquad(w=z+\lambda),
\]
so integrating first between two positive
cutoffs gives
$\partial_{\bar z}K=[t\vartheta(t,z)]_0^\infty
=-\pi/A$ by \eqref{symtheta09}.
Finally the part with $t\le1$ is bounded
even near zero. In the remainder only
$\lambda=0$ can be singular there, and
its exact integral is $e^{-|z|^2}/z$.
\end{proof}

\begin{prop}\label{symlog09}
Suppose $\mathfrak f$ is a meromorphic
function on $\C/\Lambda$ with divisor
\[
            \operatorname{div}(\mathfrak f)
                          =M\sum_a n_a[\alpha_a].
\]
Then for every $b\in F_0/O_0$ and every
integer $r\ge0$ we have
\begin{equation}\label{symval09}
       E_r(\Phi_b)=
           -\frac{1}{M N^{r+1}}\,
            \left(\frac{\mathfrak f'}{\mathfrak f}\right)^{(r)}
                                              (z_b) .
\end{equation}
Here the derivatives are in the complex
coordinate $z$ lifted to $\C$.
\end{prop}
\begin{proof}
By Lemma~\ref{symk09} and \eqref{symzero09},
\[
                       D(z)=\sum_{n_a\ne0} n_a K(z-\alpha_a)
\]
is holomorphic off the indicated points.
At each such point subtracting
$n_a/(z-\alpha_a)$ gives a bounded holomorphic
function on a punctured disc with removable
singularity. Consequently
$\mathfrak f'/\mathfrak f-MD$ is entire
and periodic and hence constant.

The integral of $D$ over a fundamental cell
is zero, since $K$ is integrable there,
odd and periodic. The integral of the
logarithmic derivative is also zero.
Indeed outside the divisor it is
$\partial_z\log|\mathfrak f|^2$. Choose
a cell with no points of the divisor
on its boundary, delete discs of radius
$\epsilon$ around those inside, and
integrate the real partial derivatives
by the boundary formula.
Opposite sides cancel, and on the circles
the integrals are $O(\epsilon(1+|\log\epsilon|))$
by the local orders. Passing to the limit
is valid by the integrability of simple
poles in two real dimensions. The constant
therefore vanishes.

For each index with $n_a\ne0$, differentiating
the heat integral gives
\[
 \partial_z^r K(z_b-\alpha_a)
    =(-1)^r\int_0^\infty\sum_{\lambda\in\Lambda}
          t^r\overline{w}^{\,r+1}e^{-t|w|^2}\,dt ,
          \qquad w=-\sigma(s+a)/N+\lambda .
\]
As $\lambda$ varies, $w$ runs through
$-\sigma(x)/N$ for $x\in s+a+NO$.
Substituting $t=N^2 u$ gives the factor
$(-1)^r(-1)^{r+1}N^{2r+2-(r+1)}=-N^{r+1}$
in front of the corresponding part of
\eqref{sxyek09}. Summing with weights
$n_a$ and using \eqref{symshift09} proves
\eqref{symval09}. In particular the sign
is the same for $r=0$ and $r=1$, with
no further factorial for either the
low or the higher degrees.
\end{proof}

We next construct $\mathfrak f$ with
the required divisor and control its
expansion at the identity. The factor
$M$ above is useful since the vanishing
of the degree alone would leave the
group sum of the divisor undetermined.

\section{The elliptic curve and its integral parameter}\label{syn09}

We construct a good model at the inert
prime and verify the formal group
hypothesis \eqref{sylht09}. We give the
reduction and height argument explicitly,
in order to specify the coordinate and to
allow ramification in the coefficient ring.

\subsection{The complex period}

For a complex lattice $L$ use the invariants
$g_2(L)=60\sum_{u\in L\setminus\{0\}}u^{-4}$,
$g_3(L)=140\sum_{u\in L\setminus\{0\}}u^{-6}$,
$\Delta(L)=g_2(L)^3-27g_3(L)^2$, and
$j(L)=1728g_2(L)^3/\Delta(L)$.
The Laurent expansion $\wp_L(z)=z^{-2}+O(z^2)$,
the equation
\[
      (\wp'_L)^2=4\wp_L^3-g_2(L)\wp_L-g_3(L)
\]
and $\Delta(L)\ne0$ are given in
\cite[Thms.~14.28--14.29 and Lemma~14.33,
pp.~11--12, 14]{Suth14BC}. We use the
group parametrization by $(\wp_L,\wp'_L)$
in \cite[Thm.~15.1, pp.~1--3]{Suth15BC}.
The formulas for $j$ and the change of
invariants under homothety are those in
\cite[Defs.~15.2--15.3 and proof of
Thm.~15.5, pp.~3--4]{Suth15BC}.
For $L=\Lambda$ the multipliers are
precisely $\sigma(O)$, since $1\in\Lambda$
and $\Lambda$ is a ring. Thus by
\cite[Cor.~16.5, p.~5]{Suth16BC} the
complex curve has endomorphism ring the
full imaginary quadratic order. In
particular $j(\Lambda)$ is an algebraic
integer by \cite[Thm.~20.12 and Cor.~20.13,
p.~6]{Suth20BC}. These results apply to
the complex lattice without any condition
on its ideal class or the prime $p$.

Choose $w\in\C$ and put
\begin{equation}\label{synw09}
    w^{12}=\Delta(\Lambda)/1728^2,\qquad
    a_4=g_2(w\Lambda)/4,\qquad a_6=g_3(w\Lambda)/4 .
\end{equation}
Since $g_i(w\Lambda)=w^{-2i}g_i(\Lambda)$
for $i=2,3$, we get
\[
       a_4^3=27j(\Lambda),\qquad
       a_6^2=4(j(\Lambda)-1728).
\]
In particular both coefficients are
algebraic integers, also directly by
substituting the powers into monic
integral equations. The projective cubic
$\mathcal E$ with affine equation
\begin{equation}\label{syncub09}
        Y^2=X^3-a_4 X-a_6,\qquad
        \eta=\frac{dX}{2Y}
\end{equation}
has discriminant $16(4a_4^3-27a_6^2)
=1728^2$. Write $o$ for its point at
infinity. In our complex coordinate the
group isomorphism $J:\C/\Lambda\to
\mathcal E(\C)$ sends $0$ to $o$ and
otherwise sends $z$ to
\[
       (X,Y)=\left(\wp_{w\Lambda}(wz),
                    \wp'_{w\Lambda}(wz)/2\right).
\]
Thus $J^*\eta=w\,dz$ and the parameter
$t=-X/Y$ at $o$ is $wz+O(z^5)$. At
$Y=0$ the expression for the differential
is $dY/(3X^2-a_4)$, regular and nonzero
by simplicity of the root. These formulas
also show the local holomorphic
invertibility of the parametrization and
translation invariance of $\eta$.

Every endomorphism given by
$z\mapsto\sigma(u)z$ for $u\in O$ is
defined over $K=\sigma(E_0)(a_4,a_6)$.
Indeed it is algebraic by the endomorphism
theorem just cited, and the scalar
$\sigma(u)$ on the tangent space determines
it uniquely by the same theorem and the
parameter at $o$. Its conjugates under
automorphisms of $\C$ over $K$ are again
endomorphisms with the same scalar.
For a nonzero endomorphism write each
coordinate function uniquely as
$A(X)+YB(X)$ with $A,B\in\C(X)$, using
that the cubic on the right of
\eqref{syncub09} is not a square. The
coefficients in reduced fractions with
monic denominators are fixed, hence lie in
$K$. For the fixed-field assertion, an
algebraic element outside $K$ has a
distinct conjugate by separability,
and a transcendental element can be
included in a transcendence basis over
$K$ and sent to itself plus one. In the
algebraic case extend to the algebraic
closure of $K$ and fix a transcendence
basis over that closure. In both cases
extension to the algebraic closure follows
by taking a maximal extension of embeddings
and adjoining a root of a transported
minimal polynomial if the domain is still
smaller. The resulting image is algebraically
closed and $\C$ is algebraic over it,
giving an automorphism.

\subsection{Integral addition and the formal parameter}

Transport algebraic data by $\iota^{-1}$
and keep their names. As throughout,
$\iota^{-1}\sigma$ on $E_0$ agrees with
the selected embedding $\sigma_0$. Work
in a complete discrete valuation ring
$R\subset\C_p$ with algebraically closed
residue field, containing $O_0$ and
the coefficients of \eqref{syncub09},
with fraction field containing
$\iota^{-1}K$.
Such a ring exists. Start with the finite
extension of $\Q_p$ generated by the
indicated algebraic numbers and $F_0$.

It is complete as in \S\ref{sxn09}.
Its valuation group is discrete and its
residue field finite, since elements with
values distinct modulo the base value group,
or units with linearly independent residues,
are linearly independent over $\Q_p$ by
looking at the terms of largest absolute
value in a proposed relation. Adjoin roots
of monic lifts of irreducible polynomials
over the successive finite residue fields.
A root is integral, its residue has the
full degree, and the powers below that
degree are a basis in which the norm is
the maximum of the coefficient norms, by
the same residue argument. So the value
group does not change. We may exhaust
the algebraic closure of the finite field
this way by enumerating its elements.
Complete the union and take the integers.
Completion does not change the values or
the residues, since each nonzero element
is approximated to strictly smaller error
than its norm. This gives $R$. Roots
of unity of order prime to $p$ belong
to $R$ by simple-root lifting.

In this section $p\ge5$ suffices. The
discriminant is a unit, so the reduced
cubic is smooth. Indeed an affine
singularity would require a multiple
root of $X^3-a_4X-a_6$, and the derivative
in the last homogeneous variable at $o$
is nonzero. Every residue point lifts to
an $R$-point by fixing one coordinate and
successively lifting in the other along
a nonzero partial derivative. At $o$ we
may simply take $o$. Points over $\C_p$
reduce by scaling their homogeneous
coordinates to have maximum norm one.
The residue field of $\C_p$ agrees with
that of $R$, since residues from finite
extensions of $\Q_p$ are algebraic and
completion preserves residues.

We record why addition on points and
its local power series are integral.
At any two residue points, take their
chord, using the tangent for coincident
points. It cannot be a component of the
cubic since $Y^2-(X^3-a_4X-a_6)$ is
irreducible over the residue field by
the odd degree and the line at infinity
is not a component. Choose an affine
chart whose line at infinity misses the
at most three intersections with this
chord and coordinates $x,y$ in it in
which the chord is not vertical. This
is possible over the infinite residue
field by avoiding finitely many linear
conditions. Lift the projective coordinate
change over $R$ by lifting an invertible
matrix, and write the affine equation
as $C(x,y)=0$ in the new chart.

For distinct residue points the slope
is given by division by the difference
of the $x$-coordinates, a unit. For
coincident residue points write
\[
   C(x_2,y_2)-C(x_1,y_1)
             =(x_2-x_1)U+(y_2-y_1)V
\]
by polynomial differences, with $U,V$
reducing to the two partial derivatives
on the diagonal. Then $V$ is a unit
because the tangent is not vertical.
The slope $-U/V$ is regular here and
gives both secant and tangent slopes.
Substitute this line into $C$. The leading
cubic coefficient is a unit, since the
point at infinity on the reduced line
is off the cubic. The third abscissa is
the sum of the roots given by the
coefficients minus the first two abscissae,
including the tangent multiplicities.
Taking that point and reflecting by
$Y\mapsto-Y$ in the original projective
coordinates gives addition.

Thus the
addition is given locally by rational
operations over $R$ with unit denominators,
and reduction commutes with it.
The group identities in characteristic
zero are algebraic identities for the
chord operation. They hold over
$\overline\Q_p$ by transport from the
complex curve parametrized by $J$,
and over $\C_p$ by extension of scalars.
More explicitly, the chord formulas at
any pair work on open neighborhoods,
also over $\overline\Q_p$. They agree as
rational operations and are regular
at all pairs by the chart argument.
An equality on all algebraic points
extends to the completed field also by
continuity. Algebraic points are dense,
since at an affine point one may approximate
one coordinate by algebraic numbers
and solve the equation near the other
coordinate using its nonzero partial
derivative. Indeed after rescaling a
small disc in that coordinate to make
the linear term dominate higher terms,
the constant term can be made strictly
smaller, and the iteration solving for
the linear term is a contraction. The
new root is algebraic since the new
polynomial is over $\overline\Q_p$.
The point at infinity is itself algebraic.
This applies to the regular endomorphisms
as well. On the special fiber the group
identities follow by lifting any tuple.
The rational formulas give integral
power series in any local coordinates
obtained by solving the smooth equation.

At $o$ use $t=-X/Y$ and $v=-1/Y$. The
equation is
\[
           v=t^3-a_4 t v^2-a_6 v^3 .
\]
It gives a unique series $v(t)\in
t^3(1+tR[[t]])$ by successive coefficients.
For $|t|<1$ this series is the unique
solution with $|v|<1$, since two solutions
would have difference equal to that
difference times an element of norm
less than one. In particular the points
reducing to $o$ are parametrized exactly
by $|t|<1$, with $t=0$ giving $o$.
For $t\ne0$ we have the affine formulas
below, and the formula for the differential
extends across zero.
\begin{equation}\label{synxy09}
           X=t/v(t),\qquad Y=-1/v(t),
           \qquad
           \eta=\tfrac12(t v'(t)/v(t)-1)\,dt .
\end{equation}
The differential here has unit leading
coefficient one. Denote the formal addition
in $t$ by $F$. It gives a commutative
formal group over $R$. Indeed the integral
series agree with addition throughout the
open discs, and a convergent power series
vanishing on such a disc is zero by
considering the lowest nonzero term
near zero, successively in the variables.
Translation invariance gives
$\eta=l_F'(t)\,dt$, by evaluating invariance
in the second variable at zero. The
differential identity over
$\C$ is an identity of rational differentials
by $J$. We transport this algebraic identity
and use \eqref{synxy09}, without transporting
an analytic expansion.

\subsection{Extension of multiplication and the height}

We give a direct extension argument for
the endomorphisms in this setting. It is
the elliptic case of the extension property
in \cite[Prop.~6.4 and Cor.~6.6, p.~49]{MilCMB}.
The base there is a discrete valuation
ring with characteristic zero fraction
field and perfect residue field. Here
these conditions hold, and the smooth
projective cubic with the addition just
described is an elliptic curve with good
reduction. We only need formulas on
points and integral power series here.

For any one of the endomorphisms by $O$,
write its projective coordinates on the
affine chart as a triple of polynomials
$A_i(X)+YB_i(X)$ over the fraction field
by clearing denominators and using the
equation. Normalize by a scalar to make
all coefficients integral and at least
one a unit. The reduced triple is defined
away from a finite set of points, initially
also excluding $o$. Indeed a nonzero
reduced component has nonzero polynomial
norm $A_i^2-(X^3-a_4X-a_6)B_i^2$ by the
odd degree, and can vanish at only finitely
many points. At all points above this open
set the endomorphism is given by integral
operations with unit denominators in a
suitable chart. For any remaining residue
point $P$ choose a residue point $Q$ such
that both $Q$ and $P+Q$ lie in the good
set. Such points exist since translation
is bijective and there are infinitely
many points. Lift $Q$ to $\widetilde Q$
over $R$. Then for the endomorphism $u$
use
\[
       u(P')=u(P'+\widetilde Q)-u(\widetilde Q)
\]
near $P$. This gives integral formulas
there by addition. The descriptions agree
on lifts by the group law, and thus have
the same reductions, including at $o$.

Consequently multiplication by $u\in O$
is integral on $F$ with derivative
$\sigma_0(u)$ at zero. It extends to an
$O_0$-action by density. Indeed over the
fraction field the series is
$l_F^{-1}(\sigma_0(u)l_F(t))$, by the
logarithm identity. Each coefficient is
polynomial in the multiplier, so limits
from $O$ give integral coefficients for
all $O_0$. All action identities follow
from the logarithm.

\begin{lem}\label{synht09}
The group $F$ satisfies \eqref{sylht09}.
Every point killed by $p^m$ reduces to
$o$, for all $m\ge1$.
\end{lem}
\begin{proof}
The reduced multiplication by $p$ is
nonconstant. It fixes $o$ and fixes each
of the three nonzero points with $Y=0$,
of order two, since $p$ is odd. Hence
its series at $o$ is nonzero. Here reducing
the formal series gives the expansion
of the reduced map since all denominators
in the local operations are units, and
the implicit series for $v$ is unique
also on reduction. To see
this last implication directly, the local
formulas give a rational map regular at
every point. On overlapping charts they
agree as rational maps since they agree
on all residue points of the overlap,
an infinite set if the overlap is nonempty.
A rational function on the reduced curve
cannot be zero as a series at $o$ unless
it is zero. For a polynomial $A+YB$
this follows from the distinct even and
odd pole orders of its two terms in
\eqref{synxy09}, and clearing denominators
gives the general case. A constant series
for the map would therefore give a constant
map. Let $m_0$ be the finite order of
the reduced series. As in \S\ref{syl09}
linearize the $(q-1)$st roots of unity.
The linear coefficient of multiplication
by $p$ vanishes on reduction and the next
possible degree is $q$, so $m_0\ge q$.

The reduction of the $m$-fold iterate
has order $D=m_0^m$ by composition.
Over $R$ its series is $t^D V+Q$, where
$V\in R[[t]]^\times$ and $Q$ has degree
less than $D$ with coefficients in the
maximal ideal. Divide by $V$ and apply
the iteration of \eqref{syhprep09} in
degree $D$ to $t^D+Q/V$, using any
constant less than one bounding
$\|Q/V\|$. It gives exactly $D$ roots
in the open disc with multiplicity. In fact
we may carry out this argument over the
integers of the finite extension of
$\Q_p$ generated by $F_0,a_4,a_6$.
The iterate $l_F^{-1}(p^m l_F(t))$
has coefficients there by integrality
and \eqref{synxy09}, which determines
$l_F'$ over this field. Hence the monic
polynomial factor has all its roots
in $\overline\Q_p$. All roots are
simple since the derivative of the iterate
is $p^m l_F'(t)/l_F'([p^m]_F(t))$ and
both logarithmic derivatives are units
on the disc. These $D$ points $P$ satisfy
$[p^m]P=o$ on the curve. For any positive
integer $k'$, all points killed by $k'$
over $\C_p$ already lie over
$\overline\Q_p$. Indeed $X\circ[k']$
is a nonconstant rational function over
$\overline\Q_p$ by the complex group
parametrization. It has a pole at every
point sent to $o$, since $1/X$ is regular
and zero there. Every affine pole has
abscissa among the finitely many roots
of a denominator, by writing the rational
function as $A(X)+YB(X)$. Its ordinate
is algebraic as well. Thus for $k'=p^m$
there are exactly $p^{2m}$ such points
by transport of the torsion of
$\C/\Lambda$ under $J$ and $\iota^{-1}$. Thus $m_0=q$ and every point
of order dividing $p^m$ occurs on
the disc.
\end{proof}

\begin{lem}\label{syntame09}
For $M$ prime to $p$, reduction is
injective on the $M$-torsion and every
such point is defined over the fraction
field of $R$ with an integral projective
representative over $R$.
\end{lem}
\begin{proof}
The formal endomorphism $[M]_F$ is
invertible on the open disc, by formal
inversion with unit derivative $M$ and
convergence of the integral inverse. This
proves injectivity by applying it to the
difference of two lifts. Conversely any
point killed by $M$ on the special fiber
lifts to an $R$-point. Its multiple by
$M$ belongs to the formal disc over $R$.
Subtract from the lift the unique point
of the disc mapping to this multiple
under $[M]_F$. This gives an $M$-torsion
lift over $R$, which by injectivity must
give the specified torsion point.
\end{proof}

\subsection{The tower used in the comparison}

Apply Theorem~\ref{syllift09} to $F$.
We choose the isomorphism $\Theta$ and
unit $c$ so that
\begin{equation}\label{syntower09}
   \Theta(\theta_n)=
           t\big(\iota^{-1}J(p^{-n}\bmod\Lambda)\big)
                \quad(n\ge1),\qquad
   \Theta^*\eta=c\,l'(T)\,dT .
\end{equation}
Indeed the indicated points are on the
disc by Lemma~\ref{synht09}. They give
compatible generators since the complex
$p^n$-torsion is $p^{-n}\Lambda/\Lambda$,
a free rank one module over $O/p^n O$
generated by $p^{-n}$, and
$O/p^n O=O_0/p^n O_0$. The unit adjustment
at the end of \S\ref{syl09} therefore
applies to the fixed $\theta_n$. The
differential assertion is the logarithm
comparison.

Denote by $J_p(T)$ the point of the disc
of $\mathcal E$ with parameter
$\Theta(T)$. For $b\in F_0/O_0$ use $N$
and $s$ of \S\ref{sym09}. By equivariance
and $s/N\in O[1/p]$ we have
\begin{equation}\label{synid09}
          J_p([-1/N](t_b))=\iota^{-1}J(z_b).
\end{equation}
Indeed $[-1/N](t_b)=t_{-s/N}$ and for
$r\in O[1/p]$ the point $J_p(t_r)$
is the transport of $J(\sigma(r))$ by
writing $r=p^{-n}u$ with $u\in O$ in
\eqref{syntower09}.

\section{An integral linear form for every one-variable test function}\label{syo09}

With the integral parameter in hand we
construct the unit required by
\eqref{sykdlog09}. Throughout this
construction take $\mathcal O=R$ of
\S\ref{syn09}, or any complete discrete
valuation ring inside $\C_p$ containing
it. This choice only concerns the
construction of linear forms. For comparison
with distributions defined over a given
ring, extension to a common coefficient
ring and descent of any claimed equality
over the original ring must be justified.

\subsection{The rational function}

Use the divisor of \S\ref{sym09}, and put
$P_a=J(\alpha_a)$ on $\mathcal E$ for
$n_a\ne0$.
For a nonzero $P=P_a$ and a multiple $Q$
of $P$, define the rational function
$L_{Q,P}$ as follows.
\begin{itemize}
\item If $Q=o$, use $1$.
\item If $Q=-P$, use $X-X(P)$.
\item Otherwise take the line through
$Q,P$ (the tangent if $Q=P$), with
equation $Y-mX-h=0$, and use
\[
                  L_{Q,P}=\frac{Y-mX-h}{X-X(Q+P)} .
\]
\end{itemize}
The nonvertical line cuts the cubic at
$Q,P,-(Q+P)$ counted with multiplicities.
Indeed substituting $Y=mX+h$ gives a
monic cubic in $X$ with these roots by
the chord law, with the order of
intersection equal to the root multiplicity
by eliminating the linear equation.
If $Y\ne0$ there, $X-X(P')$ is a local
parameter at that point $P'$ and one can
also see this by factoring the difference
of the two squares. If $Y=0$ the line
is transverse and the root is simple
by the nonzero derivative of the cubic
there.
A vertical function $X-X(P')$ has
the two zeros $P',-P'$, a double zero
when they coincide by using $Y$ as
parameter. The respective pole orders
at $o$ are three for the nonvertical
line and two for the vertical one by
\eqref{synxy09}. This proves in all cases
\begin{equation}\label{syoline09}
   \operatorname{div}(L_{Q,P})
                   =[Q]+[P]-[Q+P]-[o].
\end{equation}

All points used are killed by $M=N^2$,
prime to $p$. After applying $\iota^{-1}$,
every nonzero one has integral affine
coordinates over $R$ and reduces to a
nonidentity point by Lemma~\ref{syntame09}.
If $Q\ne P,-P,o$, their abscissae differ
by a unit, since equality on reduction
would give equality or opposition by
the cubic equation and then injectivity
of reduction. For a tangent in the third
case $2Y(P)$ is a unit since $P\ne-P$.
It follows from the slope formulas,
including $(3X(P)^2-a_4)/(2Y(P))$ for
the tangent, that the coefficients $m,h$
are integral. Each line function thus
has expansion at $o$ equal to $t^{-3}$
times a unit of $R[[t]]$ for a nonvertical
line, and $t^{-2}$ times a unit for a
vertical one. The leading coefficients
are respectively $-1$ and $1$ by
\eqref{synxy09}.

Put
\begin{equation}\label{syofun09}
   \mathfrak F=\prod_{a:n_a\ne0}
        \left(\prod_{i=1}^{M-1} L_{iP_a,P_a}\right)^{n_a},
               \qquad \mathfrak f=\mathfrak F\circ J .
\end{equation}
Empty products are one. Summing
\eqref{syoline09} for a fixed $P$ gives
$M[P]-M[o]$ since $MP=o$. Thus
$\operatorname{div}(\mathfrak f)=
M\sum_a n_a[\alpha_a]$ by \eqref{symzero09},
as required by Proposition~\ref{symlog09}.
Write $\mathfrak F_p$ for the rational
function obtained by applying
$\iota^{-1}$ to the coefficients.
The factors in its expansion at $o$
are integer powers of $t$ times units
of $R[[t]]$, even with negative exponents
in \eqref{syofun09}. The exponent of
$t$ in the result is zero, by the
order at $o$ and $n_0=0$. Hence the
expansion belongs to $R[[t]]^\times$.
It gives the rational function at every
point of the open disc. For $0<|t|<1$
this follows by the convergent substitutions
in \eqref{synxy09} and the integral
inversions of units. At zero the
singularity has already been removed.
These properties also include the case
of the zero divisor, when we use $1$.

\subsection{The period and its sign}
\sectionopening{In this subsection, we determine the sign of the period by computing its normalization (Theorem~\ref{syoper09}).}

\begin{thm}\label{syoper09}
For the chosen torsion system and $P_0$
of \S\ref{syh09}, take
\begin{equation}\label{syoomega09}
           \Omega=-\frac{\iota^{-1}(w)P_0}{c},
\end{equation}
where $w,c$ are as in \eqref{synw09}
and \eqref{syntower09}. For every integer
test function $\phi\in\mathcal T_{E_0}(\varnothing)$
the unit
\begin{equation}\label{syounit09}
        U_\phi(T)=
         \frac{\mathfrak F_p(o)}
              {\mathfrak F_p(J_p([-1/N](T)))}
                   \in R[[T]]^\times
\end{equation}
satisfies \eqref{sykdlog09} with $M=N^2$
for all centers $b$. Consequently the
unique additive integral linear forms of
Theorem~\ref{sykcrit09} exist with the
period \eqref{syoomega09} for all degrees
$r\ge0$ simultaneously.
\end{thm}
\begin{proof}
The expansion just proved and the
integral series $\Theta,[-1/N]$ with
zero constant term give the unit
assertion. For a fixed $b$, use the
point depending formally on $W$
\[
       Q_b(W)=J_p([-1/N](T_b(W))).
\]
This means expansion in the parameter
$t$ at the point of \eqref{synid09},
where $T_b(0)=t_b$ and $Z(T_b(W))=W$.
All substitutions are legitimate by
Taylor expansion of the integral
series at open-disc points, followed
by formal composition of series with
zero constant terms for the increments.
Since $Z=P_0 l$ and
$l([-1/N](T))=-l(T)/N$, we have
\begin{equation}\label{syodiff09}
  Q_b(0)=\iota^{-1}J(z_b),\qquad
  Q_b^*\eta=-\frac{c}{NP_0}\,dW
                =\frac{\iota^{-1}(w)}{N\Omega}\,dW.
\end{equation}
Here the first equality uses only the
torsion indices. The second uses the full
differential comparison.

For rational functions on $\mathcal E$
use the derivation $\mathcal D$ defined
by $dG=(\mathcal D G)\eta$. It is regular
at every point where $G$ is regular,
since $\eta$ has no zeros there, including
at $o$. Let
\[
                   g=\frac{\mathcal D\mathfrak F}{\mathfrak F} .
\]
Transport of this algebraic derivation
is the derivation using the transported
differential. Write $g_p$ for the transport
of $g$. Thus
\[
 \frac{1}{M}
   \frac{(d/dW)U_\phi(T_b(W))}{U_\phi(T_b(W))}
    =-\frac{\iota^{-1}(w)}{MN\Omega}\,g_p(Q_b(W)).
\]
For each further derivative use
\eqref{syodiff09} on the rational
function on the right. All these
functions are regular at $Q_b(0)$
since $z_b$ misses the divisor and
$\eta$ is nonvanishing. Over $\C$ we have
\[
       (\mathcal D^r g)(J(z_b))
           =w^{-r-1}
             \left(\frac{\mathfrak f'}{\mathfrak f}\right)^{(r)}
                                                   (z_b)
\]
by $J^*\eta=w\,dz$.
The $r$th derivative at zero of the
logarithmic derivative divided by $M$
is therefore
\begin{align*}
  -\frac1M\left(\frac{\iota^{-1}(w)}{N\Omega}\right)^{r+1}
                  \iota^{-1}\!\big((\mathcal D^r g)(J(z_b))\big)
       &=-\frac1{M(N\Omega)^{r+1}}\,
                \iota^{-1}\!\left(
                \left(\frac{\mathfrak f'}{\mathfrak f}\right)^{(r)}
                                                 (z_b)\right)\\
       &=\Omega^{-(r+1)}\iota^{-1}E_r(\Phi_b)
           =e_{\phi,b,r},
\end{align*}
using Proposition~\ref{symlog09}. This
proves the formal equality in
\eqref{sykdlog09} by \eqref{sykg09}.
The reciprocal in \eqref{syounit09} supplies
the common minus sign and the negative
period in \eqref{syoomega09} supplies
the positive quotient in \eqref{syodiff09}.
Only individual values of complex functions
were transported. The conclusion on
linear forms follows from Theorem~\ref{sykcrit09}.
\end{proof}

\subsection{Dependence on the choices}

For fixed $\Theta$-images in
\eqref{syntower09}, the series $\Theta$
is unique over $R$. Indeed
$|\theta_n|\to1$, since $|f(x)|\le
\max(|p|,\rho)|x|$ for $|x|\le\rho<1$,
while $f^{n-1}(\theta_n)=\theta_1\ne0$.
A nonzero bounded series over the
discretely valued ring has a maximum
coefficient norm. For arguments of norm
sufficiently close to one from below,
the first term of this maximum norm
strictly dominates all the others.
This excludes vanishing at all the
$\theta_n$. Apply this observation to
the difference of two integral series.
If $w$ is changed to $\xi w$ with
$\xi^{12}=1$, the curve is changed by
\[
                   (X,Y)\longmapsto
                        (\xi^{-2}X,\xi^{-3}Y),
\]
respecting $J$ by the homogeneity of
$\wp$ and its derivative. This homogeneity
also follows by scaling the defining
series for $\wp$, or its Laurent series
in \cite[Thm.~14.28]{Suth14BC}. The
coordinate $t$ scales by $\iota^{-1}(\xi)$,
so by uniqueness $\Theta$ and $c$ change
by just this factor. Thus $\Omega$ is
unchanged. If instead $\theta_n$ is
replaced by $[a](\theta_n)$ for a unit
$a\in O_0^\times$, we must precompose
$\Theta$ by $[a^{-1}]$, so $\Omega$ is
multiplied by $a$ for fixed $P_0$.

\subsection{The integral hyperplane rule in every dimension}
\sectionopening{In this subsection, we apply the hyperplane formula to the principal parts model (Corollary~\ref{syorow09}).}

\begin{cor}\label{syorow09}
For the principal parts model with
\eqref{syoomega09}, the forms
$\mathcal L_d(t,\phi)$ of \S\ref{syd09}
exist, with \eqref{sydcov09} and the
required product rule. They can be
taken simultaneously for all degrees.
Their hyperplane values on homogeneous
$P$ of degree $D\ge0$ are given by
\begin{equation}\label{syorule09}
  \mathcal L_d(t,\phi)(V_d(\Phi,P))
      =\Omega^{-(D+d)}
              \iota^{-1}\mathcal G_P\big(t,(\iota B_\phi)\Phi\big),
\end{equation}
where the forms for $t$ on the right
are as in \eqref{sygdef09}. These
hyperplane linear forms are unique. For the
given values any two extensions to all
based subspaces differ by a relative
equivariant coboundary as in
Theorem~\ref{syfext09}.
\end{cor}
\begin{proof}
Carry out the hyperplane construction of
Proposition~\ref{syghyp09} before
passing to the quotient. On ordered
coordinate hyperplanes decompose the
integer test function over $R_*$ into products,
using Corollary~\ref{syeaxes09}. Use the
corresponding sum of tensor products
of the linear forms of Theorem~\ref{syoper09}.
This defines one integral linear form independent
of $D$. Indeed on $P=v^\alpha$ it has
the prescribed value in \eqref{syorule09}
by the same product calculation, with
$\sum_i(\alpha_i+1)=D+d$. The calculation
uses no restriction on $D$, since the
estimates and boundary identity of
\S\ref{sxx09} apply to each polynomial.
Every decomposition therefore gives
the same evaluations in all degrees.
These determine the linear form by the dense
span in the proof of
Theorem~\ref{syjall09}. For independent
hyperplanes transport by \eqref{sydcov09},
which gives \eqref{syorule09} by
\eqref{sygeq09} in the corresponding
degree. For dependent hyperplanes use
zero. The same density now proves that
all the identities of the evaluations,
including closedness, equivariance and
additivity, are identities of the actual
integral linear forms. Apply Theorem~\ref{syfext09}
with the module of linear forms itself for the
extension and uniqueness assertion.
\end{proof}

Thus the construction of the integral
linear forms in this model uses no hypothesis
about the existence or twists of local
measures. Identifying their period with
a separately prescribed comparison
period, or obtaining interpolating
distributions to pair with them, is a
different requirement.

\section{Reduction to a single family on the local units}\label{syp09}

For the ideal class calculation alone one
can dispense with interpolation at the
parallel weight and the comparison of two
local systems. We give the resulting
sufficient condition. The normalization
of the distribution so obtained must be
kept when comparing with a determinant.

\subsection{The local vectors at one weight}

Fix $v\mid p$ and use $F=E_v$, $U=U_v^0$,
$D_v$, $i=i_v$, $L=L_v$ as in
\S\S\ref{syb09}--\ref{syc09}. Use the
notations
\[
     H=i(U)\simeq U/D_v,\qquad
     m=d_v=[F:F_0],\qquad
     \omega=\omega_{\mathbf w_+}.
\]
The group identification follows from
the local reciprocity argument in
Lemma~\ref{sygtest09}. A choice of
uniformizer makes $H$ a direct factor
of $H_v$. It is finitely generated as
an abelian pro-$p$ group since the
logarithm identifies a sufficiently
deep subgroup with a full $\Z_p$-lattice
by the estimates of \S\ref{syb09}.

Take the classical vectors of
\S\ref{syj09} for the chosen local basis.
The polynomial $P_{B_v}$ is that of
\S\ref{syd09}. Let $\rho$ be any finite
order continuous character of $H$, put
$\eta=(\psi_v|_H)\rho$, take a primitive
$p^{2n}$th root $\zeta$, and set
\[
          \xi(u)=\eta(i(u))\zeta^{L(u)}
                       \qquad (u\in U).
\]
The character $\xi/\omega$ on $U$ is
locally constant by the choice of $\psi$
and \eqref{sxnsides09}.
Define a complex test function in local coordinates
$x_v(g)$ by
\begin{equation}\label{sypvec09}
  \begin{split}
    \Phi^0(x_v(g))&=
       \begin{cases}
         \iota\big(\omega(g)/\xi(p^n g)\big)
                                  &p^n g\in U,\\
         0 &\text{otherwise},
       \end{cases}\\
    X_{v,n,\eta,\zeta}&=V_m(\Phi^0,P_{B_v}).
  \end{split}
\end{equation}
This is compactly supported and locally
constant, also when $F/\Q_p$ is ramified.
Indeed on the indicated shell the
quotient is $\omega(p)^{-n}$ times a
locally constant function of $p^n g$.

\begin{lem}\label{sypeig09}
The vector \eqref{sypvec09} is nonzero
and
\[
         P_{v,b} X_{v,n,\eta,\zeta}
                   =\xi(b)^{-1} X_{v,n,\eta,\zeta}
                                   \qquad(b\in U).
\]
\end{lem}
\begin{proof}
In general $V_m(\Phi,P)\ne0$ for
nonzero $\Phi$ and nonzero homogeneous
$P$. Write $\Phi$ using finitely many
disjoint balls at one level $h$,
choosing a ball with nonzero value.
In \eqref{syjpair09} the Taylor
polynomials through degree $\deg P$
of the pairing series $H$ in that formula
can be prescribed independently
at all the corresponding torsion points.
Indeed two distinct points differ in
one coordinate, so their maximal ideals
are comaximal, as are any fixed powers
by expanding a sufficiently high power
of a representation of $1$. The Chinese
remainder formula for these ideals gives
a polynomial $H$ with the prescribed
jets, which has bounded coefficients.
The operation $H\mapsto H_b^*$ in
\S\ref{syj09} is invertible on the
truncated Taylor spaces since the
coordinate change is invertible and
its Jacobian a unit over $\C_p$. Thus
we can make all these transformed jets
zero except for a monomial $W^\alpha$
at the chosen ball where the coefficient
of $v^\alpha$ in $P$ is nonzero. The
pairing there is nonzero, since it has
the nonzero factor
$p^{-h(|\alpha|+m)}\prod_i\alpha_i!$.
Apply this to \eqref{sypvec09} using
invertibility of $B_v$.

Let $M_b$ be multiplication by $b$ in
these coordinates and write
$D_b=\iota\sigma_0(M_b)$. Then
\[
       B_v D_b=\operatorname{diag}
           (\iota\sigma_i(b)) B_v
\]
for the selected embeddings at $v$.
Taking the determinant and the inverse
transpose substitution gives
$P_{B_v}^{M_b}=\iota(\omega(b)^{-1})P_{B_v}$
by \eqref{sydpull09}. The test function after
multiplication has the factor
$\iota(\omega(b)\xi(b)^{-1})$. Their
product and semilinearity give the
asserted eigenvalue.
\end{proof}

\subsection{A hypothesis only on the unit quotient}

Take $\mathcal O$ as in \S\ref{syo09}.
We seek one family
\begin{equation}\label{sypfam09}
    A=(A_\gamma)_{\gamma\in\mathcal I^m},
             \qquad A_\gamma\in B_{\mathcal O}(H),
\end{equation}
satisfying \eqref{syanull09}. The
interpolation hypothesis is that for
each $\rho$ and all sufficiently large
$n$, for every primitive $p^{2n}$th root
$\zeta$ there is a common nonzero scalar
$u_{v,n,\eta,\zeta}\in\C_p^\times$ with
\begin{equation}\label{sypint09}
        u_{v,n,\eta,\zeta}\, A(\eta)(\zeta-1)
                         = X_{v,n,\eta,\zeta} .
\end{equation}
The threshold must work for every
coordinate, but may depend on $\rho$.
By Lemma~\ref{syaev09} the evaluated
vector belongs to $c_0$ for $n$ large.
By Lemma~\ref{sypeig09} the multiplier
is unique. This hypothesis uses all
local finite twists of $H$, independently
at the different places.

\begin{lem}\label{sypcl09}
If \eqref{sypfam09} satisfies
\eqref{syanull09} and \eqref{sypint09},
there are finitely additive functions
$\mu_\gamma$ on the clopens of $U$
with values in $L_{\mathcal O}$, invariant
under $D_v$, such that
\begin{align}
      \int_U[i(u)]^{-1}\,d\mu_\gamma(u)
               &=A_\gamma \quad\text{in } B_{\mathcal O}(H),
                                          \label{sypinv09}\\
      \mu(b^{-1}W)&=(1+z)^{L(b)}P_{v,b}\mu(W)
                                          \label{sypcov09}
\end{align}
for all $b\in U$ and clopen $W$. These
functions are uniquely determined by
\eqref{sypinv09} and $D_v$-invariance.
For each $W$ the family $\mu_\gamma(W)$
satisfies \eqref{syanull09} with $H'=1$.
The constants may be taken uniform on
each fixed finite quotient of $U$.
\end{lem}
\begin{proof}
For a clopen $W$ define
\begin{equation}\label{sypav09}
  g_W(h)=\frac1{|D_v|}
                  \sum_{i(u)=h^{-1}}\mathbf1_W(u),\qquad
   \mu_\gamma(W)=\int_H g_W(h)\,dA_\gamma(h).
\end{equation}
Here $g_W$ is locally constant on $H$ by
averaging on $U$ and the identification
with its quotient, so the integral uses
a finite sum on a finite quotient. The
denominator is a unit. Additivity and
invariance are immediate. Integrating
a function of $i(u)^{-1}$ amounts to
integrating the same function of $h$
against $A_\gamma$ on $H$, proving
\eqref{sypinv09} on each finite quotient.
Conversely the indicator of $W$ can be
averaged before integration against any
$D_v$-invariant measure, giving
$g_W(i(u)^{-1})$. This proves uniqueness.

Fix a finite quotient $P$ of $H$ through
which $g_W$ factors and put $N=|P|$.
In $\mathcal O[[z]][P]$ the image of
$I^N$ is contained in $(\varpi)$ for
$I$ in \S\ref{sya09}. Indeed write $P$
as a product of cyclic $p$-groups of
orders $d_i$. Modulo $\varpi$ the elements
generator minus one have $d_i$th powers
zero and generate the augmentation ideal.
Every product of $N$ of them vanishes,
since $\sum_i(d_i-1)<\prod_i d_i=N$
by expansion of that product. Thus the
image of $I^{N l+r}$ has coefficients
in $\varpi^l$ for $0\le r<N$.
In an expansion in $\mathcal B(c,m')$
group the terms with these indices
together for each $l$. Applying the
linear functional $g_W$ to their
projections gives an expansion in
\[
          \mathcal B\big(cN,m'+c(N-1)\big)
                                   \qquad(H'=1)
\]
by extracting $z^{-cNl-m'-c(N-1)}$
in each group. All remaining powers of
$z$ in that group are nonnegative.
To prove the tail condition at $j$ use
the original tail condition at $j+c(N-1)$
and multiply the projected expansion by
$z^{c(N-1)}$. This proves \eqref{syanull09}.
The same proof works for all $W$ cut out
on a given finite quotient of $U$ by
taking a common $P$ for the finitely
many averaged functions.

It remains to prove covariance. In
$B_{\mathcal O}(H)$ we first claim
\begin{equation}\label{sypring09}
        (1+z)^{L(b)} P_{v,b} A
                              =[i(b)]^{-1} A .
\end{equation}
For the left side sum the matrix rows
modulo $\varpi^e$ on each finite quotient
$P$ of $H$, in the Laurent series topology.
The preceding projection estimate also
works for the coefficient at each element
of $P$. Thus the given family tends to zero off
finite subsets in this topology at each
precision, with a common lower bound, and
the matrix action is defined as in
\S\ref{syc09}. These operations commute
with reduction and projection, giving
coordinates over the asserted ring.
For a continuous $\eta$ as above this
row sum specializes to the sum of the
specializations. Indeed after reduction
modulo every power of the uniformizer
of a finite extension containing the
character values, the character factors
through a finite quotient. Projection
and that finite character sum commute
with the Laurent limit, and the resulting
specialized family sums as in
Lemmas~\ref{syaev09} and \ref{syasum09}.

Evaluate the claimed equality at
$\eta,\zeta-1$. For all sufficiently
large $n$ this is ordinary matrix action
on the evaluated vector by termwise
evaluation. The resulting equality
follows from \eqref{sypint09} and
Lemma~\ref{sypeig09}, since
\[
        \zeta^{L(b)}\xi(b)^{-1}
                        =\eta(i(b))^{-1}.
\]
Each specialized coordinate has bounded
integral coefficients and converges on
a common outer annulus for the terms
in this equality, so Lemma~\ref{sxmann09}
proves the equality of the Laurent
series at $\eta$. Twist each side by
$\psi_v|_H$ and apply finite Fourier
inversion on every finite quotient of
$H$ at every Laurent degree, in
characteristic zero as in \S\ref{sxm09}.
This proves \eqref{sypring09}. Now
$g_{b^{-1}W}(h)=g_W(hi(b)^{-1})$.
Integrate against $A$ using
\eqref{sypring09} and then \eqref{sypav09}.
The finite quotient and coefficientwise
calculation just given permits integration
through the matrix. This proves
\eqref{sypcov09}.
\end{proof}

\subsection{The resulting ideal class calculation}
\sectionopening{In this subsection, we evaluate the ideal class contribution with the prescribed local factors (Theorem~\ref{sypclass09}).}

\begin{thm}\label{sypclass09}
Take $E,E_0,p,\psi,k$ as in \S\ref{sxn09}
with $p\ge7$ and $\psi$ of
Proposition~\ref{sxnone09}. Use the tame
places $X$ and test functions of \S\ref{sxt09},
the coefficient ring and period of
\S\ref{syo09}, and the principal parts
model. Suppose at each $v\mid p$ a
family as in \eqref{sypfam09} satisfies
\eqref{syanull09} and \eqref{sypint09}.
There are then class distributions
$\Theta_S$ for which the full ideal class
calculation of \S\ref{sxo09} holds with
$U=1$ and
\begin{equation}\label{syplam09}
     \lambda_{n,\chi}=
              \prod_{v\mid p}
                 u_{v,n,\eta_v|_{i_v(U_v^0)},\zeta}\,\chi_v(p)^n .
\end{equation}
Here $\eta_v$ is the restriction of
$\Psi=\psi\tau$ to $H_v$ and $\chi_v$
is as in Corollary~\ref{sybuse09}.
In particular \eqref{sxotheta09} follows
if the determinant calculation
\eqref{sxodet09} with its stated unit
and convergence hypotheses is available
for this same normalization.
\end{thm}
\begin{proof}
Embed the families into the larger
group rings by the inclusions
$i_v(U_v^0)\to H_v$. This preserves
\eqref{syanull09} since it preserves
each augmentation filtration. With
the measures of Lemma~\ref{sypcl09},
\eqref{sybintm09} now gives $M=A$ at
each place, and \eqref{sypcov09} gives
\eqref{sycloc09}. No unit coordinate is
required for these assertions.

The actions are integral by
Theorem~\ref{syjall09}. Use
Corollary~\ref{syorow09} in
\eqref{sydj09} to define $\mathcal J$.
The coefficient assumption in
\S\ref{syc09} holds since $R$ contains
the $j$-power roots of unity. We may
therefore form the cocycle
\eqref{sycsusp09} and the distribution
\eqref{sxsth09}, obtaining the class
identity \eqref{sxoclass09} as there.
The proof of Corollary~\ref{syfclass09}
gives independence
of the extension from the hyperplanes.
In the proof of Proposition~\ref{sydsum09}
the first computation alone now yields
\eqref{sydexp09}, since $U_v=1$ and $M=A$.
The common annulus for the sum follows
from Lemma~\ref{syaev09} and
Corollary~\ref{syaprod09} as before.

For the local restriction of $\chi$
to the units one has exactly $\xi$
of \eqref{sypvec09} with the indicated
restriction of $\eta_v$. Define
$T_v(h_{v,n})$ by \eqref{sydnorm09}.
Since on the supporting shell
$\chi_v(g)^{-1}=\chi_v(p)^n\xi(p^ng)^{-1}$
we get
\[
       T_v(h_{v,n})=\chi_v(p)^n X_{v,n,\eta_v|_H,\zeta}
            =\chi_v(p)^n u_{v,n,\eta_v|_H,\zeta}
                        A_v(\eta_v|_H)(\zeta-1).
\]
The first equality uses semilinearity
and the algebraicity over $\Q_p$ of the
character values. This is precisely the
use of \eqref{sybuseeq09} in obtaining
\eqref{sydev09}, with the stated
$\lambda_{n,\chi}$.
Proposition~\ref{sydmatch09} gives the
normalized Gaussian evaluation and the
unfolding. The remaining tame integral,
unit and Euler product are exactly
Proposition~\ref{sxpunit09} and
Theorem~\ref{sxptate09} with the same
shift $\mathfrak d^n$. This proves the
claim on the ideal class calculation.
The final implication is
Theorem~\ref{sxocomp09}.
\end{proof}

The notation $\lambda_{n,\chi}$ in
\eqref{syplam09} includes the
data $(\tau,\zeta)$ used to present
$\chi$. For instance $\ell$ has image
in $p\Z_p$, so multiplying $\zeta$
by a $p$th root of unity does not
change $\chi$. Multiplying one local
family by $1+z$ preserves both of its
hypotheses and divides its interpolating
scalar by $\zeta$. Consequently the
hypotheses here do not imply that the
product is intrinsic to $\chi$.
The comparison requires the very same
scalar in both evaluations at each such $\chi$.

This reduction leaves two questions
even in the scalar comparison. First,
one needs actual families with
\eqref{syanull09} and \eqref{sypint09}.
Second, one needs the determinant
identity with the same $\Omega$ and
$\lambda_{n,\chi}$. If a class distribution
is given in advance, its agreement with
the construction must also be checked.
The unit indicator in the local
variable here only determines the averaged
measures through \eqref{sypinv09}.

\section{Coordinates on the inverse limit of the formal disc}\label{syq09}

For \eqref{sypint09} we work
simultaneously with both embeddings
of the unramified quadratic field. We
construct the needed coordinates
from the same formal series $l$ as in
\S\ref{syh09}. In particular we keep the
choice of torsion indices used in
\eqref{syntower09}.

\subsection{Series with fractional exponents}

Write $\mathcal D_p=\Z[1/p]$ and
$\mathcal D_p^+=\mathcal D_p\cap[0,\infty)$.
For $d$ variables and a vector of real
radii $0<r_j<1$ put
\[
       \left\|\sum_\alpha a_\alpha X^\alpha\right\|_r
           =\sup_\alpha |a_\alpha|r^\alpha,\qquad
       r^\alpha=\prod_j r_j^{\alpha_j}.
\]
Use the completion of finite sums over
$\C_p$ with $\alpha\in\mathcal D_p^d$
in this norm, denoted $\mathcal A_r$.
Thus the weighted coefficients tend
to zero off finite sets, by finite
approximation and coefficientwise
completeness. Write $\mathcal A_r^+$
for the closed subring with all exponents
nonnegative. These are Banach algebras
with multiplicative norm. For finite
sums the upper bound follows by the
ultrametric inequality. The product
of the lexicographically first maximizing
terms is the unique maximizing contribution
to its coefficient, since both factors
would have to be maximizing and their
exponents no earlier. This proves equality
and it passes to limits.

Call a series analytic on the open
polydisc in these coordinates if it
belongs to $\mathcal A_r^+$ for every
$r$ as above. We may take coefficients
over any closed subring of $\C_p$.
By an integral analytic series we mean
one with coefficients of norm at most
one. Its norm on every smaller polydisc
is strictly less than one if its constant
term is zero, since a largest term exists
for a nonzero series. The supremum
coefficient norm, denoted by $\|\ \|_\infty$
when finite, is the supremum over these
polydisc norms, by allowing all radii
to increase to one. A Cauchy sequence of
integral series for this last norm thus
has an integral limit in every radius
simultaneously, and in coefficient norm.

A point $x$ in the one-variable open disc
$\mathcal X$ is a compatible set of
$p$-power roots in $\C_p$, denoted by
$x^{p^{-j}}$ for $j\ge0$, with
$\nr{x^1}<1$. We use $|x|=|x^1|$.
This defines all $x^a$ for $a\in\mathcal
D_p^+$, with $x^0=1$. On products of
discs, evaluation at points of radii
at most $r_j$ is contractive on
$\mathcal A_r^+$. It is also contractive
on $\mathcal A_r$ for exact radii.
These assertions follow first for finite
sums and then by completion. We use
$X$ for the tautological point of series,
with $X^{p^{-j}}$ the monomials. More
generally, a point of series consists
of such a compatible set of integral
analytic series with zero constant terms.
Integral coordinate substitution into
analytic series is well defined for these
points. Indeed at any fixed source radius
use the norms of the component series
at exponent one as target radii, increasing
any zero radius to a positive value less
than one. The other norms are their
rational powers, by multiplicativity.
This substitution is contractive and
respects composition by finite approximation.

\subsection{The two descriptions of a point}

As in \S\ref{syh09} let $q=p^2$,
$f=[p]$ and $+_l$ be the corresponding
group law. We use $f^{\circ h}$ for
iteration in this section. For $X$ as
above and $n\ge0$ put
\begin{equation}\label{syqlev09}
       T_n(X)=\lim_{h\to\infty}
                   f^{\circ h}(X^{q^{-n-h}}).
\end{equation}

\begin{prop}\label{syqlim09}
These series have coefficients in $\Z_p$,
zero constant terms, and
\[
    \|T_n(X)-X^{q^{-n}}\|_\infty\le |p|,
                   \qquad f(T_{n+1})=T_n.
\]
They identify points in $\mathcal X$
with the sequences $(t_n)_{n\ge0}$ in
the ordinary open disc satisfying
$f(t_{n+1})=t_n$. The inverse is given by
\begin{equation}\label{syqrec09}
       x^{q^{-n}}=\lim_{h\to\infty}
                                  t_{n+h}^{q^h}.
\end{equation}
The same identities hold for points of
series and compatible sequences of integral
analytic series with zero constant terms.
\end{prop}
\begin{proof}
For arguments of norm at most one and
difference of norm $\epsilon\le|p|$
both taking the $q$th power and applying
$f$ give difference bounded by
$|p|\epsilon$. For the power use the
binomial expansion, separating the linear
term. For $f$ use $f(T)\equiv T^q\bmod p$
from \eqref{syhred09} and the Lipschitz
bound one on integral series. The latter
follows by factoring the difference of
each power and passing to limits at every
fixed radius. We use open-disc arguments
for ordinary power series.

In \eqref{syqlev09} consecutive expressions
differ before the last $h$ iterations by
at most $|p|$ in coefficient norm, so
after the iterations the bound is
$|p|^{h+1}$. This proves convergence and
the error bound. The coefficients lie
in $\Z_p$ by those of $f$. Compatibility
follows by shifting $h$. In the reverse
direction the same proof with $q$th
powers gives convergence and
$|x^{q^{-n}}-t_n|\le|p|$ for all $n$,
or the analogous series inequality.
These limits satisfy the $q$th power
relations, determining all intervening
$p$th powers as well. They are strictly
inside the disc at each index by the
bound and $|t_n|<1$. For series we have
integrality with zero constant terms.
Both operations therefore preserve the
indicated classes. For either type of
compatible sequences, two sequences at
distance at most $|p|$ at all indices
are equal, since starting $h$ levels
higher makes the bound $|p|^{h+1}$
at any fixed index. This proves that
the two constructions are inverse.
\end{proof}

Give $\mathcal X$ the addition and
$O_0$-action from $+_l$ and $[a]$ on
the $T_n$ at each index. Use $\oplus$
and $a\cdot X$ for these operations,
so that ordinary multiplication of
monomials retains its usual meaning.
These maps on points are given by
points of series with coefficients in
$O_0$ by the same argument, and addition
uses just $\Z_p$. The map $p\cdot X$
is the point $X^q$, by shifting the
levels in \eqref{syqlev09}. It is
invertible, so there is an action of
$F_0=O_0[1/p]$ by extending scalars,
again given by integral series.

Let $\Pi X=X^p$ as a point with all its
compatible roots and let $\bar a$ denote
the nonidentity automorphism of $F_0$
on $a$. It acts on residue classes by
raising to $p$, since it permutes the
two lifts of a residue generator with
distinct conjugates. We have
\begin{equation}\label{syqpi09}
   \Pi(X\oplus Y)=\Pi X\oplus\Pi Y,
     \qquad \Pi(a\cdot X)=\bar a\cdot\Pi X .
\end{equation}
For the first identity the components
are congruent modulo $p$ by the Frobenius
identity on the reduced series with
$\Z_p$ coefficients. More explicitly
approximate by finite sums at each radius,
apply the multinomial expansion and pass
to the bound $|p|$ at every radius.
For the second identity take $a\in O_0$
first and apply the same argument to
coefficients in $O_0$, observing that the
coefficient conjugate of the series for
$a\cdot X$ is that for $\bar a\cdot X$
by \eqref{syhmat09} and the two limits.
The bound at all compatible components
gives equality by Proposition~\ref{syqlim09}.
Powers of $p$ then give the result for
all $a$. In coefficientwise arguments
these identities hold in the algebra of
series, without a criterion for equality by
evaluation at points.

The point operations satisfy
\[
  |x\oplus y|\le\max(|x|,|y|),\qquad
  |a\cdot x|\le|x|\quad(a\in O_0).
\]
Indeed at index $n+h$ the ordinary
operations are bounded by the maximum
of the norms of the arguments by integrality and
zero constant terms. Raise to $q^h$,
pass to \eqref{syqrec09} and take $n=0$.
The same inequalities hold for series
in the radius norms. In particular
a unit preserves the norm, by its
inverse. For $a=p^j u$ with $u$ a unit
and $j\in\Z$, the norm is raised to
$q^j$.

\subsection{Two logarithms}

Put $\sigma_1(a)=\sigma_0(\bar a)$ and
\[
       Q_s(X)=\sum_{i\in\Z}p^{-i}X^{p^{2i+s}},
                       \qquad s\in\{0,1\}.
\]
These series are analytic by the two
geometric bounds at negative and positive
infinity, the latter using exponential
growth of the exponents. We claim
\begin{equation}\label{syqq09}
       Q_0(X)=p^n l(T_n(X)),\qquad
       Q_1(X)=Q_0(\Pi X).
\end{equation}
In fact $p^n l(T_n(X))$ is independent
of $n$ by compatibility. Replacing $T_n$
by $X^{q^{-n}}$ makes an error in $l$
of norm at most $|p|$ at every radius,
since the $q^i$th powers differ by at most
$|p|^{i+1}$ as in
Proposition~\ref{syqlim09}. Multiplication
by $p^n$ makes the error tend to zero.
The resulting expression is exactly the
sum defining $Q_0$ starting with $i=-n$.
The second identity is immediate. In
particular
\[
   Q_s(X\oplus Y)=Q_s(X)+Q_s(Y),\qquad
            Q_s(a\cdot X)=\sigma_s(a)Q_s(X)
\]
by the formal logarithm and \eqref{syqpi09}.

Fix $\xi_0\in\mathcal X$ by taking
$T_n(\xi_0)=\theta_n$ for $n\ge1$ and
$T_0(\xi_0)=0$. Initially put
$\xi_1=\Pi^{-1}\xi_0$ for the second
generator.
We can replace $\xi_1$ by any unit
multiple in the next lemma.
\begin{lem}\label{syqzero09}
Each map $a\mapsto a\cdot\xi_s$ identifies
$F_0$ with the zero set of $Q_s$ on
$\mathcal X$. With $v$ the real valuation
normalized by $v(p)=1$, we have
\begin{align}
             v(\xi_s)&=p^{2-s}/(q-1),
                                          \label{syqrad09}\\
             v(Q_0(\xi_1))&=p/(q-1),\qquad
             v(Q_1(\xi_0))=1+p/(q-1).
                                          \label{syqper09}
\end{align}
Here $v(x)$ for points uses $|x^1|$.
Moreover $T_n(a\cdot\xi_0)=t_{p^{-n}a}$
for $a\in F_0$ in the notation of
\S\ref{syh09}.
\end{lem}
\begin{proof}
On the ordinary open disc every point
tends to zero under iteration of $f$,
since at norm at most $r<1$ each iteration
shrinks the norm by the factor at most
$\max(r,|p|)$. On a sufficiently small
disc $l(t)$ has norm $|t|$ by domination
of the first term. Hence $l(t)=0$ if
and only if some iterate of $f$ kills $t$.
If $Q_0(x)=0$, choose $h$ with
$f^{\circ h}(T_0(x))=0$. Then $T_n(x)$
is killed by $f^{\circ(n+h)}$.
Lemma~\ref{syhtor09} gives the indices
\[
             T_n(x)=[u_n](\theta_{n+h}),
                            \qquad u_n\bmod p^{n+h} .
\]
Here $\theta_0=0$. These indices are
compatible on reduction by the transition
law. Thus they come from $u\in O_0$ and
$x=(p^{-h}u)\cdot\xi_0$.
Conversely these
are zeros by \eqref{syqq09}, and this
calculation gives the stated formula
for $T_n$. Injectivity follows since
$\theta_1\ne0$ and every nonzero scalar
acts invertibly. Applying $\Pi^{-1}$
and \eqref{syqpi09} gives the assertion
for $Q_1$.

At $|t|<1$, the terms of $f(t)$ apart
from $pt$ and the degree $q$ term have
norm less than $|pt|$ for $t\ne0$, by
\eqref{syhred09}. The degree $q$ coefficient
is a unit. Thus $v(\theta_1)=1/(q-1)$
by equality of the two largest norms,
and successively
$v(\theta_n)=q^{1-n}/(q-1)$, since to
reach each preceding point only the
degree $q$ term can dominate. Use
\eqref{syqrec09} to deduce
\eqref{syqrad09}. For $Q_0(\xi_1)$ the
term $i=0$ has strictly smallest
valuation in the series. For $i<0$ the
valuation exceeds or equals one, and
for $i\ge0$ the difference of successive
valuations is $p q^i-1>0$. Since
$Q_1(\xi_0)=p Q_0(\Pi^{-1}\xi_0)$
this proves \eqref{syqper09}, with
the unit change harmless by semilinearity.
\end{proof}

\begin{lem}\label{syqcompact09}
On any closed subdisc $|x|\le r<1$,
every sequence with $Q_s(x)$ tending
to zero has a subsequence converging
coordinatewise to a zero there. The
parametrization of the zero set in
Lemma~\ref{syqzero09} is a homeomorphism
in the coordinate topology.
\end{lem}
\begin{proof}
It suffices to treat $s=0$ by applying
$\Pi$ and its continuous inverse. For
each fixed $n$, $t=T_n(x)$ stays on
a closed subdisc by
Proposition~\ref{syqlim09}, and $l(t)$
tends to zero. Choose $h$ so that
$f^{\circ h}$ takes this whole subdisc
into the disc where $l$ preserves norms.
Then $f^{\circ h}(t)$ tends to zero.
A subsequence of these $t$ converges
to one of the finitely many torsion
points killed by $f^{\circ h}$. Indeed
for $h=0$ this is clear, and for $h>0$
use the product factorization of $f$
in \eqref{syhprep09} for the value zero.
The unit has norm one and some linear
factor must tend to zero on a subsequence.
Repeat for the values given by the successive
roots, all algebraic by
Lemma~\ref{syhtor09}. Diagonal extraction
over $n$ gives a compatible limit of all
the $T_n$. The uniform approximation in
\eqref{syqrec09} yields coordinatewise
convergence, and the limit is a zero by
\eqref{syqq09}.

On the zero set of $Q_s$ each
$T_n(\Pi^s x)$ is locally constant in
the parameter $a$ by the formula after
reduction to $s=0$, proving continuity of the
parametrization by uniform approximation.
A bound $|a\cdot\xi_s|\le r<1$ bounds
$|a|$ by the norm formula after
\eqref{syqpi09}. The corresponding set
of parameters is closed in a compact
disc of $F_0$, hence compact. The
continuous injection therefore has
continuous inverse on this set, and
these sets contain neighborhoods of
all points of the zero set.
\end{proof}

The subsequence assertion also applies
on products of discs with one equation
of the indicated type per coordinate,
by successive extraction. In particular
a continuous function which is nonzero
on the zeros in a fixed closed subpolydisc
is bounded away from zero wherever all
the equations are sufficiently small
there. Otherwise a sequence violating
both bounds with errors tending to zero
would contradict the assertion.

\section{An integral pairing on the two discs}\label{syr09}

We give an explicit analytic pairing
whose logarithm involves both $Q_s$ and
whose values on their zero sets give the
additive Fourier character. Both properties
are needed, since the logarithm alone does
not determine those values by pointwise
evaluation.

\subsection{A product of Artin--Hasse series}

Use the formal power series
\[
       A(T)=\exp\left(\sum_{j\ge0}T^{p^j}/p^j\right)
               =\prod_{\substack{a\ge1\\p\nmid a}}
                         (1-T^a)^{-\mu(a)/a},
\]
where $\mu$ is the ordinary Möbius function.
Indeed taking formal logarithms on the
right gives coefficient
$\sum_{a\mid n,\ p\nmid a}\mu(a)/n$
at degree $n$, which equals $1/n$ for
a power of $p$ and zero otherwise by
expanding a product of factors $1-1$
over the other prime divisors. Every
exponent in the product is in $\Z_p$
and its binomial coefficients are integral
by approximation by nonnegative integers.
Thus $A\in1+T\Z_p[[T]]$, with linear
coefficient one.

The logarithm in the
Banach algebras of \S\ref{syq09} is
the usual series on $1+u$ with
$\|u\|<1$, and the exponential is the
usual series when $\|u\|<p^{-1/(p-1)}$.
These assertions and the inverse identities
on the smaller disc follow by the estimates
$v_p(j)\le(j-1)/(p-1)$ and
$v_p(j!)=\sum_{i>0}\lfloor j/p^i\rfloor
\le(j-1)/(p-1)$ for $j\ge1$, the last
by the base $p$ expansion.
In this range the leading terms give
$\|\log(1+u)\|=\|u\|=\|\exp(u)-1\|$.
The formal identities follow by
differentiation, and substitution is
valid by convergence in the weighted
power series norms before evaluation.
In particular the logarithm takes
products to sums throughout $\|u\|<1$.
If $V=1+u$ has zero logarithm on this
larger disc, it has $p$-power order.
Indeed
\[
       \|V^p-1\|\le
             \max(|p|\|u\|,\|u\|^p)
\]
shrinks the difference geometrically
into the smaller disc, where the
logarithm detects the identity. If $V$
is in $\mathcal A_r^+$ and has constant
term one, it follows that $V=1$. Factor
$V^{p^h}-1$ over $\overline\Q_p$ and
use the domain assertion of
\S\ref{syq09}.

Use the compatible roots of $T$ to put
\begin{equation}\label{syrh09}
       H(T)=A(T)\prod_{j\ge1}
                      \exp(p^j T^{p^{-j}}).
\end{equation}
At a radius $0<r<1$ the correction
factors differ from one by at most
$|p|^j r^{p^{-j}}$. Thus $H$ is integral
analytic with coefficients in $\Z_p$,
\[
     \|H-1-T\|_r\le\max(|p|,r^2),\qquad
     \log H(T)=\sum_{j\in\Z}p^{-j}T^{p^j}.
\]
For $A$ the formal logarithm identity
is valid at all such radii by integrality
of $A$ and convergence of the logarithm.
This does not require convergence of
the original expression for $A$ as an
exponential at all those radii.

Define
\begin{equation}\label{syre09}
        \mathcal W(X,Y)=\prod_{d\in\Z} H(C_d),
                    \qquad C_d=X^{p^d}Y^{p^{-d}} .
\end{equation}
At any pair of radii below one the
norms of $C_d$ tend to zero at both ends.
The positive $j$ tails of the correction
in \eqref{syrh09} are uniformly small,
and each fixed factor tends to one
as $|d|\to\infty$. This proves convergence
at all radii. In particular $\mathcal W$
is integral analytic with coefficients
in $\Z_p$ and is one if either argument
is zero.

\begin{lem}\label{syrlog09}
The pairing is symmetric, multiplicative
in each argument for the addition
$\oplus$, and satisfies
\begin{align}
   \log\mathcal W(X,Y)
           &= Q_0(X)Q_0(Y)+p^{-1}Q_1(X)Q_1(Y),
                                     \label{syrpair09}\\
        \mathcal W(a\cdot X,Y)&=\mathcal W(X,a\cdot Y)
                              \qquad(a\in F_0).
                                     \label{syrbal09}
\end{align}
\end{lem}
\begin{proof}
Symmetry follows by sending $d$ to $-d$.
The logarithm of the product is the sum
over $d,j\in\Z$ of
\[
                 p^{-j} X^{p^{j+d}}Y^{p^{j-d}}.
\]
Write $j+d=2i+s$, $j-d=2h+s$ with their
common parity $s\in\{0,1\}$. Conversely
$d=i-h$ and $j=i+h+s$. The terms tend to
zero off finite subsets by convergence
of the products of the $Q_s$ series,
so this reindexing proves \eqref{syrpair09}.
For additivity compare
$\mathcal W(X\oplus X',Y)$ with the
product at $X,Y$ and $X',Y$. Their
quotient at any radii is defined and
differs from one by norm strictly
less than one, by integrality and the
constant term. The logarithm of this
quotient is zero by \eqref{syrpair09}
and \eqref{syqq09} with additivity of
the $Q_s$. The quotient has constant
term one, so the domain argument above
gives equality. In exactly this way,
semilinearity of each $Q_s$ proves
\eqref{syrbal09}. These equalities of
series give the identities at points.
\end{proof}

\subsection{Estimates on a pair of radii}

Use radii $r_X=t^{p/(p+1)}$ and
$r_Y=t^{1/(p+1)}$ with $0<t<1$. Then
\[
              \|C_d\|=t^{(p^{d+1}+p^{-d})/(p+1)}.
\]
The exponent is one for $d=0,-1$ and
at least two otherwise. By
\eqref{syrh09} and \eqref{syre09},
\begin{equation}\label{syrlead09}
     \|\mathcal W(X,Y)-1-XY-X^{1/p}Y^p\|
                                      \le\max(|p|,t^2).
\end{equation}
Indeed the products involving at least
two nonconstant parts satisfy this bound,
as do all other terms after removing
the indicated two monomials. This
estimate is valid more generally for
points of series or ordinary points with
the indicated upper bounds. For the
interchanged radii interchange $X,Y$
in the estimate.

Choose $\omega\in O_0^\times$ with
$\omega^p=-\omega$ by lifting a nonzero
trace-zero residue to a $(q-1)$st root
of unity. Such a residue exists by the
two-dimensional trace map and
$\operatorname{Tr}(1)=2$. The equality
holds since both sides lift the same
residue to such roots. Multiplication
by $\omega$ on the disc is multiplication
by $\sigma_0(\omega)$ on the first
component and by its $p$th power on the
$p$th root. Indeed $[\omega](T)$ is
$\sigma_0(\omega)T$ in the formal law
and one can apply \eqref{syqrec09} and
then take the $p$th power at the next
level. Thus
\begin{equation}\label{syranti09}
  \|\mathcal W(\omega\cdot X,Y)-1-
            \sigma_0(\omega)(XY-X^{1/p}Y^p)\|
                                   \le\max(|p|,t^2).
\end{equation}
An entry $\gamma\in p O_0$ in the
multiplier gives
\[
                \|\mathcal W(\gamma\cdot X,Y)-1\|
                                     \le\max(|p|,t^2)
\]
by additivity, writing $\gamma=p\gamma'$
and taking the $p$th power of a unit
within $\max(|p|,t)$ of one. The estimates
are unchanged for finite products with
the leading expressions added, since
cross terms are within the error bound.

\subsection{Fixing the additive character}

Take the additive character $\mathbf e$
of $\Q_p$ from \S\ref{syb09}, with kernel
$\Z_p$. Write $\operatorname{Tr}_0$ for
the trace of $F_0/\Q_p$.
\begin{prop}\label{syrdual09}
Keeping $\xi_0$ fixed, there is a unique
unit multiple $\xi_1$ of $\Pi^{-1}\xi_0$
such that
\begin{equation}\label{syrpsi09}
        \mathcal W(a\cdot\xi_0,b\cdot\xi_1)
                       =\mathbf e(\operatorname{Tr}_0(ab))
                              \qquad(a,b\in F_0).
\end{equation}
\end{prop}
\begin{proof}
Put $y=p^{-1}\cdot\xi_0$. Then
$\Pi y=\Pi^{-1}\xi_0$ and
$v(y)=1/(q-1)$. With the interchanged
radii for $t=p^{-1/(p-1)}$ the two
leading terms of
$\mathcal W(y,\Pi y)-1$ add up to
$2y^{p+1}$, of norm precisely $t$,
whereas the error has smaller norm.
Also for $a\in O_0$,
\[
        |\mathcal W(a\cdot y,\Pi y)-1|\le t .
\]
Its logarithm is zero by
Lemma~\ref{syqzero09} and \eqref{syrpair09}.
The $p$th power is strictly closer to
one than $t$, and hence is one by the
logarithm estimate. Thus the additive
character
\[
          a\longmapsto\mathcal W(a\cdot\xi_0,\Pi y)
\]
is trivial on $O_0$ but nontrivial on
$p^{-1}O_0$.

On $p^{-h}O_0/O_0$ every character is
$a\mapsto\mathbf e(\operatorname{Tr}_0(u a))$
for a unique $u$ modulo $p^hO_0$.
Indeed $1,\omega$ is an integral basis
by reduction and completeness, and the
trace pairing in it has diagonal entries
$2,2\omega^2$, both units, and off-diagonal
entries zero. This proves injectivity
and the two cyclic factors of order
$p^h$ give the count. Compatibility
of the characters gives a single $u$
in $O_0$, a unit by nontriviality at
$h=1$. Now use $\xi_1=u^{-1}\cdot\Pi y$.
Equation \eqref{syrbal09} gives
\eqref{syrpsi09}, and the same character
uniqueness proves uniqueness of $\xi_1$.
\end{proof}

We henceforth use these two generators.
For $s=0,1$ define
\begin{equation}\label{syrperiod09}
 P_s=\frac{Q_s(\xi_{1-s})}{p^s},\qquad
       Z_s(X)=P_s Q_s(X),\qquad
       C_s(X)=\frac{Q_{1-s}(X)}{Q_{1-s}(\xi_s)} .
\end{equation}
Here we specialize the initially free
$P_0$ to $Q_0(\xi_1)$. Both $P_s$ have
valuation $p/(q-1)$ by
\eqref{syqper09}. The sign in the global
period \eqref{syoomega09} is unchanged.
We have
\begin{align}
   Z_s(a\cdot\xi_s)&=0,\qquad
   C_s(a\cdot\xi_s)=\sigma_{1-s}(a),\label{syrc09}\\
   \log\mathcal W(X,Y)
       &= Z_0(X)C_1(Y)+C_0(X)Z_1(Y).
                                         \label{syrzx09}
\end{align}
These follow by semilinearity and
\eqref{syrpair09}. In particular the
coefficient of the product in each
term of \eqref{syrzx09} is one. This
gives the two differential factors and
the precise Fourier normalization of
the pairing independently of any
interpolation of distributions.

\section{Algebraic identities detected on the discs}\label{sys09}

In comparing residues we need exact
ideal membership, including in algebras
of converging series. We prove the
criterion we use, allowing the points
to take values in complete valued
extensions. This avoids assuming that
an ideal generated by analytic equations
is closed.

\subsection{A bounded homomorphism}
\sectionopening{In this subsection, we construct a bounded homomorphism to a valued field extending $\C_p$ (Lemma~\ref{sysfield09}).}

\begin{lem}\label{sysfield09}
Let $A$ be a commutative unital
nonarchimedean Banach algebra over $\C_p$,
with submultiplicative norm, $\|1\|=1$
and $\|ca\|=|c|\|a\|$ for scalars $c$.
Every proper ideal $J$ is killed by a
contractive $\C_p$-algebra homomorphism
to some complete nonarchimedean valued
field extending $\C_p$.
\end{lem}
\begin{proof}
Take a maximal ideal containing $J$, and
write $K$ for the field quotient.
Inside $K$ let $B$ be the image of the
closed unit ball of $A$, and $\mathfrak a$
the image of the open unit ball.
Then $B$ is a ring and $\mathfrak a$
is a proper ideal. A lift of $1\in K$
of norm less than one would have
difference from one invertible in $A$
by geometric series, a contradiction.
Take a maximal ideal containing
$\mathfrak a$ in $B$ and localize there,
giving a local subring $B'$ of $K$.

We recall the short valuation argument.
Take a maximal local subring $V\subseteq K$
dominating $B'$, ordered by domination,
meaning inclusion with contraction of
the maximal ideal to the preceding maximal
ideal. This is possible by Zorn's lemma
since a chain has local union with
maximal ideal the union of the maximal
ideals. Put $\mathfrak m=\mathfrak m_V$.
If $x\in K^\times$ is outside $V$, we
have $\mathfrak m V[x]=V[x]$, since
otherwise localization at a maximal
ideal above $\mathfrak m$ would strictly
enlarge $V$. Write $1=\sum_{i=0}^d a_i x^i$
with $a_i\in\mathfrak m$. Dividing by
$(1-a_0)x^d$ gives a monic equation for
$x^{-1}$. Hence $V[x^{-1}]$ is finite
as a $V$-module. Its ideal generated by
$\mathfrak m$ is proper, since if each
of finitely many module generators were
a linear combination of the generators
with coefficients in $\mathfrak m$, the
matrix of that system subtracted from
the identity would have unit determinant
and kill all generators. Localizing
as before shows that $x^{-1}\in V$.
Thus $V$ is a valuation ring.

Write $v$ additively for the valuation
in the ordered group $K^\times/V^\times$,
ordered by $v(x)\ge v(y)$ when $x/y\in V$.
This order is total and the valuation
inequality follows by factoring out a
summand of smaller value. We have $v(p)>0$
since $p\in\mathfrak a$. Every $v(x)$
is bounded above and below by integer
multiples of $v(p)$, since a sufficiently
large power of $p$ times any lift of
$x$ or $x^{-1}$ has norm at most one.
Thus set
\[
             v_1(x)=\sup\{r\in\Q:v(x)\ge r v(p)\},
\]
where comparisons with rational multiples
use clearing of denominators. This
function is order preserving and additive
on products, by adding rational lower
and upper bounds arbitrarily close to the
two suprema. Consequently $p^{-v_1(x)}$,
extended by zero at zero, is a
nonarchimedean absolute value.

This absolute value agrees with the one
on $\C_p$. Scalar units of norm one have
their inverses in $B$, and powers of $p$
have the specified values. Every nonzero
scalar norm is a rational power of $p$ by
approximation by algebraic elements and
discreteness in finite extensions. The
quotient map is contractive since it
maps the closed unit ball into $V$,
and one can scale using the dense set
of rational powers of $p$. Completing
the field gives the assertion.
\end{proof}

In the case $A=\mathcal A_r^+$ of
\S\ref{syq09} any such homomorphism is
evaluation at a tuple of compatible roots
of norms at most the indicated radii in
the target field. Indeed the images of
the monomials define the tuple by the
relations, and continuity gives the claim
by finite approximation. We may also
adjoin finitely many ordinary variables
with nonnegative integer exponents and
radius one by the same construction.
Each of these gives an arbitrary component
of norm at most one. The open-disc
identities of \S\S\ref{syq09}--\ref{syr09}
hold on the smaller closed discs over
these extensions by convergent substitution.
In particular the only roots of the
individual $Q_s$ over any such extension
are the original points $a\cdot\xi_s$
with $a\in F_0$. Indeed the argument in
Lemma~\ref{syqzero09} uses only the
factorization of the iterates into the
same finitely many roots at each level,
which holds since the factors left over
are units on the open disc. The compatible
indices still give an element of $F_0$.

\subsection{Units, idempotents and powers}

Let $J\subset A$ be an ideal as in
Lemma~\ref{sysfield09}. Call a contractive
homomorphism as there a point of $J$
when it kills $J$. We use the following
three consequences.
\begin{enumerate}
\item An element of $A/J$ is invertible
if its value at every point of $J$ is
nonzero. Otherwise adjoining a lift to
$J$ gives a proper ideal and hence a
point contradicting the assumption.
\item Two idempotents $e,e'$ in $A/J$
are equal if they agree at every point.
Indeed $1-e(1-e')$ and $1-e'(1-e)$
are invertible by the first assertion.
Multiplying each by its complementary
idempotent gives zero, hence
$e=ee'=e'$. This works in the algebraic
quotient even for ideals with nilpotents
in the quotient.
\item Suppose $x\in A/J$ has absolute
value strictly less than one at every
point of $J$. Then $x^n$ tends to zero
in the quotient seminorm, the infimum
of the norms of representatives.
\end{enumerate}
For the last assertion adjoin an ordinary
variable $V$ of radius one. Its algebra
$A\langle V\rangle$ consists of series
in $V$ with coefficients tending to zero
in $A$, with supremum norm. This is a
Banach algebra by finite approximation.
If $a$ lifts $x$, the elements $1-aV$
and $J$ generate the unit ideal in this
algebra by Lemma~\ref{sysfield09}, since
the image of $V$ has norm at most one.
Write
\[
             1=(1-aV)\sum_{n\ge0} b_n V^n+
                     \sum_{i=1}^h j_i g_i(V),
              \qquad j_i\in J.
\]
Comparison of coefficients modulo $J$
gives $b_n\bmod J=x^n$ and $\|b_n\|\to0$.
This proves the assertion.

For example if $u$ has value within
distance strictly less than one of $1$
at every point, then
\begin{equation}\label{syspow09}
                u^{p^h}\longrightarrow1
                      \quad\text{in the quotient seminorm}.
\end{equation}
Expand $(1+(u-1))^{p^h}$. The high powers
of $u-1$ are uniformly small by the third
assertion and the coefficients are
integral. For every fixed positive $i$,
$\binom{p^h}{i}$ tends to zero since its
valuation is at least $h-v_p(i)$ as
soon as $p^h\ge i$. This treats the
remaining finitely many powers.
The statements apply on an idempotent
component $e(A/J)$ by adjoining $1-e$
to the relations, using a lift to $A$.
The kernel of the projection to this
component is generated by $1-e$ in
$A/J$. We will use convergence in a
seminorm only after applying bounded
maps into a separated space.

\begin{lem}\label{sysroot09}
Let $W\in A$ satisfy $\|W-1\|<1$ and
suppose $\log W$ is nilpotent modulo
$J$. In the algebraic quotient $A/J$
we have
\[
               W=\left(\sum_{\lambda}\lambda e_\lambda\right)
                               \exp(\log W),
\]
where the exponential on the right is
a finite polynomial in the nilpotent
element, and the $e_\lambda$ are mutually
orthogonal idempotents summing to one.
They are indexed by the roots of unity
of some $p$-power order, and
$e_\lambda$ is the indicator of $W=\lambda$
on the points of $J$.
\end{lem}
\begin{proof}
For $h$ sufficiently large we have in $A$
\[
                     W^{p^h}=\exp(p^h\log W)
\]
by the small-disc identities in
\S\ref{syr09}. In the quotient the
right side is the exponential polynomial.
Indeed the remaining convergent tail
factors in $A$ by a fixed power of
$\log W$ in $J$, by shifting the
series of coefficients. Thus
$W\exp(-\log W)$ in the quotient has
$p^h$th power one. The factors of
$X^{p^h}-1$ over $\C_p$ are pairwise
comaximal linear polynomials, so the
ordinary Lagrange polynomials for those
roots applied to this element are the
required idempotents. At a point killing
$J$ the nilpotent element maps to zero.
Hence the claimed indicator description
holds, and determines the idempotents
independently of a further increase
of $h$, allowing zero terms.
\end{proof}

\section{The Laurent model at a fixed radius}\label{syt09}

For the pairing we need to calculate
principal parts in several fractional
variables and then return to the integral
coordinates of \S\ref{syi09}. We describe
the comparison explicitly. This also
allows analytic numerators on a
neighborhood of the selected zeros.

\subsection{Deletion of regular terms}

For the algebra $\mathcal A_r$ in $d$
variables let $R_i$ be its closed
subring of series in which the exponent
of the $i$th variable is nonnegative.
Write
\[
   M_r=\mathcal A_r/\sum_i R_i,\qquad
          \operatorname{pp}_r:\mathcal A_r\longrightarrow M_r .
\]
The sum in the denominator is a closed
linear subspace since it is exactly the
series without any term of strictly
negative exponent in every variable.
For this equality separate the monomials
by the first nonnegative coordinate.
The quotient is a Banach module over
$\mathcal A_r^+$, realized by retaining
the terms of exponent $-\alpha$ with
$\alpha\in\mathcal I^d$. There is a
norm-decreasing injection
\[
              j_r:M_r\longrightarrow\mathcal H_d
\]
using the same coefficients at indices
$\alpha$, since $r^{-\alpha}\ge1$.
In general $\mathcal A_r$ does not act
on $M_r$. We will only multiply classes
by series regular in all variables.

For one variable choose $s\in\{0,1\}$.
Call $r$ admissible for $s$ if for
some $h\in\Z$ we have, with $v_r$ defined
by $r=p^{-v_r}$,
\begin{equation}\label{sytrange09}
       \frac{1}{q-1}< v_r p^s q^h
                                <\frac{q}{q-1}.
\end{equation}
The term of $Q_s$ with $i=h$ then
strictly dominates at radius $r$ by
the difference of successive valuations
$(q-1)v_r p^s q^i-1$. Thus $Z_s$ is
invertible in $\mathcal A_r$ by geometric
inversion after factoring its dominant
monomial. Also by \eqref{syqrad09} the
zeros in the closed disc are exactly
\[
                  a\cdot\xi_s\qquad
                        (a\in p^{-h}O_0),
\]
all strictly inside.

Write $\xi_1=\lambda\cdot\Pi^{-1}\xi_0$
with the unit $\lambda$ of
Proposition~\ref{syrdual09}, and put
\[
  \kappa_0(a)=a,\qquad
  \kappa_1(a)=\overline{\lambda a},\qquad
  t^{(s)}_a=t_{\kappa_s(a)},\qquad
  U_{s,n}=T_n(\Pi^s X),\qquad b_{s,n}=p^s q^{-n}.
\]
Then
\begin{equation}\label{sytlevel09}
 Z_s=p^nP_s l(U_{s,n}),\qquad
 U_{s,n}(a\cdot\xi_s)=t^{(s)}_{p^{-n}a},
       \qquad
 \|U_{s,n}-X^{b_{s,n}}\|_\infty\le |p|.
\end{equation}
This is \eqref{syqpi09}, \eqref{syqq09}
and Lemma~\ref{syqzero09}. In the model
of \S\ref{syi09} use $\delta=s$, $P_s$
as scalar and $t^{(s)}_a$ as indices for
the $s$th side. Thus the first side
uses $\delta=0$, as we may fix from now
on, since changing $\delta$ just reindexes
each limiting basis by a factor $p$ or
$p^{-1}$.
In the second case the indices are
additive and commute with multiplication
by $p$, and multiplication of an index
argument by $u\in O_0$ acts on the formal
coordinate by $[\bar u]$. These assertions
follow from \eqref{syhmat09} and the two
formulas for $\kappa_s$. In particular
the subdivision proof applies to both
cases.

\begin{lem}\label{sytmap09}
For all sufficiently large $n$ and
every positive integer $m$, in one
variable we have
\[
            j_r\operatorname{pp}_r(U_{s,n}^{-m})
                                = S_{n,m}
\]
in the coordinates with $\delta=s$.
More generally, if a Laurent series
$G(T)$ with integer exponents is convergent in the weighted
coefficient norm at $R=r^{b_{s,n}}$,
the vector $j_r\operatorname{pp}_r(G(U_{s,n}))$
is the image of its negative coefficients
at level $n$.
\end{lem}
\begin{proof}
Take $n$ so large that $R>|p|$.
Then $U_{s,n}=X^{b_{s,n}}(1+H_n)$ with
$\|H_n\|_r\le|p|/R<1$ by
\eqref{sytlevel09}, so its positive
and negative integer powers have norm
the corresponding powers of $R$.
All coefficients of $H_n$ are in
$p\Z_p$. In the expansion of
$(1+H_n)^{-m}$ every nonconstant
contribution, meaning every positive
power of $H_n$, has coefficients in
$p^{1+v_p(m)}\Z_p$. Indeed
\[
             \binom{-m}{j}
                   =-\frac{m}{j}\binom{-m-1}{j-1}
                           \qquad(j\ge1)
\]
and $j-v_p(j)\ge1$. This argument needs
only coefficientwise passage to the
limit, which follows from weighted
convergence.
Consequently
\[
      \|j_r\operatorname{pp}_r(U_{s,n}^{-m})
                     -e_{m b_{s,n}}\|
                               \le |p|^{1+v_p(m)}.
\]
The assignments of these vectors to
the basis elements give a contraction
on $\mathcal P_n$, by finite truncation.
They give the stated formula for any
$G$ convergent at $R$, since the
nonnegative terms contribute nothing
and the negative coefficients tend
to zero. For this last claim use
$R^{-m}\ge1$.

These contractions are compatible with
the transition $J$. Indeed at radius
$R^{1/q}$ the Laurent expansion of
$f(T)^{-m}$ used for $J$ converges,
since $\|f(T)/T^q-1\|_{R^{1/q}}\le
|p|/R<1$. Its coefficients agree with
those from \S\ref{syi09} by using
the same convergent geometric expansion,
and $f(U_{s,n+1})=U_{s,n}$. The
contractions therefore give a contraction
from the completed union of levels. It
fixes the limit of the $S_{n,a/b_{s,n}}$
for every $a\in\mathcal I$ by the displayed
estimate. These limits are precisely the
coordinate vectors by
Lemma~\ref{syicoord09}, proving the lemma.
\end{proof}

\subsection{Cutting out balls to finite order}

Use $d$ variables with a side $s_i$ and
an admissible radius $r_i$ for each.
Write $h_i$ for the integers of
\eqref{sytrange09}, $Z_i=Z_{s_i}(X_i)$
and
\[
       D=\prod_i p^{-h_i}O_0,\qquad
       P(a)=(a_i\cdot\xi_{s_i})_i
                                  \quad (a\in D).
\]
For a multi-index $\nu$ of nonnegative
integers let
\[
               J_\nu=(Z_i^{\nu_i+1}:1\le i\le d)
                        \subset \mathcal A_r^+ .
\]
By \S\ref{sys09} the points of this
ideal, even when valued in extensions,
are exactly $P(a)$ for $a\in D$.
For a clopen $B\subset D$ we claim there
is a unique idempotent
\[
            e_B\in\mathcal A_r^+/J_\nu,\qquad
               e_B(P(a))=\mathbf1_B(a).
\]
Uniqueness was proved in \S\ref{sys09}.
For existence it suffices to work in
one variable with a ball $p^n(b+O_0)$
contained in $p^{-h}O_0$, since any
clopen is a finite disjoint union of
products of such balls at an arbitrarily
large common level. Distinct idempotents
for disjoint sets multiply to zero by
uniqueness, so products and disjoint
sums give the required idempotents.

Use $n$ large as in Lemma~\ref{sytmap09}
and $n+h\ge0$. At $R=r^{b_{s,n}}$ the
series $l(T)$ has strictly dominant term
$p^{-(n+h)} T^{q^{n+h}}$, by
\eqref{sytrange09}. The zeros
\[
           t^{(s)}_{p^{-n}a},
                  \qquad a\in p^{-h}O_0/p^n O_0
\]
are distinct, in number $q^{n+h}$, and
of norm less than $R$. Indeed the
nonzero ones have valuation at least
$q^{1-n-h}/(q-1)$ by the torsion
calculation in Lemma~\ref{syqzero09}
and the upper inequality of
\eqref{sytrange09} gives the strict
comparison.
The product of the corresponding
monic linear factors divides $l$ in
the algebra of series convergent on the
closed disc of radius $R$, by the
division formula in the proof of
Lemma~\ref{syiadd09}. The weighted
coefficients of each quotient still
tend to zero, since in degree $k$ they
are bounded by $R^{-1}\sup_{i>k}|a_i|R^i$
for dividend coefficients $a_i$.
The remaining factor is a unit there.
Indeed both the product of linear
factors and $p^{n+h}l$ strictly agree
with their common leading monomial
in the sense that the two errors have
strictly smaller norm. By multiplicativity
of the norm the ratio differs from one
by norm less than one.

Choose a polynomial $e(T)$ congruent to
one modulo $(T-t^{(s)}_b)^{\nu+1}$ and
zero modulo all the other powers in this
factorization of $l^{\nu+1}$. It exists
by the Chinese remainder identity for
the pairwise comaximal powers. Then
$e(U_{s,n})$ is the desired representative
of $e_B$ by \eqref{sytlevel09} and the
factorization, with substitution allowed
since $\|U_{s,n}\|_r=R$. This proves
existence. Uniqueness implies that the
idempotents also agree under all the
natural quotient maps when decreasing
$\nu$.

For a locally constant function
$\phi:D\to\C_p$ let $[\phi]_\nu$ denote
the sum of its values times these
idempotents on the fibres. This is
an algebra homomorphism by finite
subdivision. Write
\begin{equation}\label{sytfrac09}
   \mathcal R_\nu(g)=j_r\operatorname{pp}_r
                 \left(\frac{g}{\prod_i Z_i^{\nu_i+1}}\right),
                 \qquad g\in\mathcal A_r^+/J_\nu .
\end{equation}
The formula uses any lift of $g$.
Changing it by a multiple of one of
the generators contributes a series
regular in that variable, so this
is well defined. It is bounded for
the quotient seminorm by the product
of the norms of the indicated inverse
powers.

\begin{prop}\label{sytsym09}
Use the vectors of \S\ref{syi09} for
each side as specified after
\eqref{sytlevel09}, and the tensor
construction of \S\ref{syj09}, denoted
here by $V_{\mathbf s}$. If $\phi$ is
locally constant on $D$ with values
in $\overline\Q_p$, then, extending by
zero,
\begin{equation}\label{sytid09}
     V_{\mathbf s}(\iota\phi,v^\nu)
                =\left(\prod_i\nu_i!\right)
                          \mathcal R_\nu([\phi]_\nu).
\end{equation}
\end{prop}
\begin{proof}
It suffices to prove the formula for
one variable and one of the balls above.
Indeed products in distinct variables
give the product coordinates after
deleting all terms regular in at least
one variable, and finite linearity
then suffices. Let $e(T)$ represent
the ball as above. By the Taylor
congruences,
\[
       \frac{e(T)}{(P_s l(T))^{\nu+1}}
\]
has precisely the ordinary principal
part of $(P_s l(T))^{-\nu-1}$ at
$t_b^{(s)}$ and no pole at the other
zeros on the closed disc. Subtracting
the principal part gives a convergent
nonnegative series there by the same
factorization and division argument.
The expansion of the pole on the
boundary is the one in
\eqref{syipole09}.
Thus by Lemma~\ref{sytmap09} the
substitution $T=U_{s,n}$ gives exactly
that level vector. As $Z_s=p^nP_s l(U_{s,n})$
the remaining factor is $p^{-n(\nu+1)}$.
Multiplication by $\nu!$ now gives
\eqref{syivector09} for this side.
\end{proof}

The same formula with the right side
as definition gives a $\C_p$-linear
version for arbitrary $\C_p$-valued
locally constant test functions, since they are
finite sums of indicators with scalar
coefficients. It is independent of the
admissible radii containing the support.
For a nonconstant analytic numerator
one must also specify its dependence
to the indicated orders. We do so next.

\section{Allowing an analytic numerator}\label{syu09}

We extend the pullback formula and give a
continuity result in one of the two weights.
The vectors still take values in the same
space $\mathcal H_d$. We work over $\C_p$
after transport of any classical scalar
data. In particular $P$ below is a
polynomial over $\C_p$.

\subsection{Definition and nonvanishing}

Fix $D,\mathbf s,r$ as in \S\ref{syt09}.
Write $I_Z=(Z_i)_i\subset\mathcal A_r^+$.
For $D_0\ge0$ work in
\[
                  B_r=\mathcal A_r^+/I_Z^{D_0+1}.
\]
Locally constant functions $\phi$ on $D$
again give elements $[\phi]$ in this
ring, by passing from $J_\nu$ with all
$\nu_i=D_0$. They give the same idempotents
under further projection to the quotients
by $J_\nu$ with $|\nu|\le D_0$, since
every monomial in the $Z_i$ of degree
$D_0+1$ is then divisible by some
$Z_i^{\nu_i+1}$. For $P=\sum_\nu P_\nu v^\nu$
of degree at most $D_0$ and $g\in B_r$
set
\begin{equation}\label{syup09}
   \mathcal V_r(P,g)=\sum_\nu P_\nu \nu!\,
             \mathcal R_\nu(g),\qquad
            \nu!=\prod_i\nu_i!.
\end{equation}
This is bounded in $g$ for the quotient
seminorm, by \eqref{sytfrac09}. By
Proposition~\ref{sytsym09},
$\mathcal V_r(P,[\phi])$ is the classical
vector of $\phi,P$ with the indicated
sides in the linear convention.

Suppose $\phi$ is supported on a clopen
$B\subset D$, $P\ne0$, $\phi\ne0$ and
$g$ is a unit in $e_B B_r$. Then
\begin{equation}\label{syunz09}
                      \mathcal V_r(P,g[\phi])\ne0 .
\end{equation}
Indeed the proof by prescribed Taylor
polynomials of Lemma~\ref{sypeig09}
works for arbitrary nonzero $P$, on
either side and on products. One
prescribes all the jets through the
largest degree, with just one nonzero
monomial for which the polynomial has
nonzero coefficient. Thus the vector
without $g$ is nonzero. Before applying
the injection $j_r$, this vector is in
the submodule of $M_r$ killed by
$I_Z^{D_0+1}$, by the argument proving
\eqref{sytfrac09}. On its $e_B$-part
multiplication by $g$ is invertible,
proving \eqref{syunz09}. For a unit
on the support it is enough to check
pointwise nonvanishing there by
\S\ref{sys09}.

\subsection{Substitution in the numerator}

For this calculation take a single side
$s$ in $d$ variables. Use an invertible
matrix $A$ over $F_0$ and the corresponding
matrix of scalars $D_A=\sigma_s(A)$. It
acts on points by the $\oplus$-linear map
\[
                   (A X)_i=\bigoplus_j a_{ij}\cdot X_j .
\]
In particular $Z(A X)=D_A Z(X)$, with
$Z$ denoting the column of functions $Z_s$.
Let $r'$ be admissible source radii such
that the $A X$ components have norms at
$r'$ at most the corresponding $r_i$.
Then substitution defines a contraction
$\mathcal A_r^+\to\mathcal A_{r'}^+$ by
the argument in \S\ref{syq09}.
It carries $I_Z^{D_0+1}$ into the
corresponding ideal, and $[\phi]$ to
$[\phi\circ A]$ on the new parameter
domain $D'$ by uniqueness of idempotents
and $A P(a)=P(Aa)$ for the points in
\S\ref{syt09}. Here the notation $P(a)$
means the zero tuple, distinct from
the polynomial argument in
\eqref{syup09}.

Use $R_A$ on $\mathcal H_d$ from
Theorem~\ref{syjall09}, with $D_A$
in the polynomial rule over $\C_p$.
For the second side use the conjugate
integral coordinates and the scalar
$P_1$, replacing the formal matrix by
its conjugate as in \S\ref{syt09}.
Indeed for integral $A$ invertible
over $O_0$ the indices at every level
transform by the same conjugate matrix
since $\kappa_1(Aa)=\bar A\kappa_1(a)$.
The determinant and inverse transpose
in \eqref{syjsub09} are consequently
those of $D_A$ for either side. The
dilation rule uses the rational $p$
and is unchanged, so the same proof
gives the full integral isometries.

\begin{prop}\label{syumap09}
For $\phi$ supported in a clopen
$B\subset D$ with $A^{-1}B\subset D'$
and $g\in B_r$ we have
\begin{equation}\label{syusub09}
 R_A\mathcal V_r(P,g[\phi])
      =\mathcal V_{r'}\big(P^A,(g\circ A)[\phi\circ A]\big),
           \qquad P^A(v)=(\det D_A)^{-1}P(D_A^{-t}v).
\end{equation}
The result holds also for independent
blocks on respective sides with the
corresponding block diagonal substitution.
\end{prop}
\begin{proof}
The rule for $g=1$ is the classical
pullback just established, since the
support of the full pulled back test function
lies in $D'$. The same holds with any
locally constant factor absorbed into
$\phi$. Furthermore the vector
\eqref{syup09} satisfies
\begin{equation}\label{syudiff09}
         \mathcal V_r(P,Z_i g)
                         =\mathcal V_r(\partial_{v_i}P,g).
\end{equation}
If $\nu_i=0$ the term on the left is
regular in variable $i$. Otherwise
multiplication cancels one power and the
factorials give the coefficient $\nu_i$.
For a polynomial $H$ in the $Z_i$ we
therefore get the polynomial operator
$H(\partial_v)$ on $P$. The chain rule
gives
\[
    H(D_A\partial_v)P^A
                    =(H(\partial_v)P)^A .
\]
Consequently \eqref{syusub09} holds for
every finite sum of such $H$ with
locally constant coefficients in the
sense of $[\ ]$.

These sums are dense in $B_r$ in the
quotient seminorm. First, polynomials
in the $U_{s,n}(X_i)$ for varying common
$n$ are dense in $\mathcal A_r^+$ by
\eqref{syqrec09}. In detail every
monomial with a single exponent $b_{s,l}$
is the limit of
$U_{s,n}(X_i)^{q^{n-l}}$ for $n\ge l$.
Every finite list of monomials in
$\mathcal D_p^+$ uses nonnegative
integer powers of one sufficiently small
$b_{s,l}$, so finite sums and products
give the assertion.
Next take $n$ sufficiently large for
the factorization in \S\ref{syt09}
in all coordinates. On the idempotent
of each of the finitely many level
$n$ boxes, $U_{s,n}(X_i)$ differs
from the corresponding torsion value
by an element whose $(D_0+1)$st power
is zero. This follows from the Chinese
remainder construction modulo
$Z_i^{D_0+1}$ and the factorization
of $l$ there. Hence on this component
$U_{s,n}(X_i)$ equals a polynomial in
$Z_i$ by Taylor inversion of
$p^n P_s l$ through order $D_0$ at
that torsion value. More explicitly
the truncated inverse identity holds
modulo the $(D_0+1)$st power of the
ordinary parameter difference, by
the nonzero derivative. The remainder
is divisible by that power in the
convergent series algebra by the
division formula in \S\ref{syt09}.
Multiply by the idempotent and use the
vanishing just proved. Summing over
boxes gives the asserted description.
Thus density holds, and both sides of
\eqref{syusub09} are continuous in
the indicated seminorm by the bounds
for substitution and \eqref{syup09}.
The block assertion follows from
the same proof coordinate by coordinate.
\end{proof}

For $A=1$ this proves that one may
shrink the radii while retaining the
support. For example, take $g$ to be
a product of integral powers, including
negative powers, of analytic functions
defined on the whole open polydisc
and nonzero on the selected zero tuples
over $B$. Use the inverses in $e_B B_r$,
extending by zero on $1-e_B$. All these
constructions commute with restriction,
since inverses on a component are
unique.
Taking the coordinatewise larger radii
to compare any two choices proves
independence for these expressions.
Likewise \eqref{syusub09} applies to
any $A$ as there, provided the
multipliers in the numerator are
defined on the respective supports.
Indeed choose admissible $r'$ containing
$A^{-1}B$ in the parameter domain and
then $r$ large enough to contain $B$
and the images of the closed $r'$-discs.
This is possible by the norm bounds
in \S\ref{syq09} and \eqref{sytrange09},
since the excluded radii form a discrete
set inside $(0,1)$. These observations
allow use of compactly supported locally
constant test functions on the entire parameter
space.

\subsection{Approaching weight zero on the opposite side}

Let $F/F_0$ be finite of degree $m$,
and write $b_1,\ldots,b_m$ for a basis.
Let $\Sigma_s$ be the embeddings of $F$
into $\overline\Q_p$ extending $\sigma_s$,
and $B_s=(\sigma(b_i))_{\sigma\in\Sigma_s,i}$
in fixed orders. The matrices are
invertible by independence of embeddings.
Identify $F$ with $F_0^m$ in this basis,
writing $x(a)$ for the column of $a\in F$.
For a point on side $s$ use
\[
     Y_{s,\sigma}(X)=\sum_i \sigma(b_i) C_s(X_i)
                         \qquad(\sigma\in\Sigma_{1-s}).
\]
By \eqref{syrc09}, its value at the
zero tuple of parameter $x(a)$ is
$\sigma(a)$. If $M_b$ is the matrix
of multiplication by $b\in F^\times$,
then
\[
       Y_{s,\sigma}(M_b X)=
                         \sigma(b)Y_{s,\sigma}(X)
\]
by the semilinearity of $C_s$.

Take integers $l_s\ge1$, $l_{1-s}\ge0$,
a locally constant character $\nu$ of
$U=\mathcal O_F^\times$, and put
\[
          \xi(u)=\nu(u)
              \prod_{j=0,1}\prod_{\sigma\in\Sigma_j}
                              \sigma(u)^{l_j} .
\]
For a locally constant $\C_p$-valued
function $f_0$ on $U$, extended by zero,
define
\begin{align}
      P_{s,l_s}(v)&=(\det B_s)^{-1}
                       \prod_{i=1}^m (B_s^{-t}v)_i^{l_s-1},
                                              \label{syupol09}\\
      \phi_n(x(a))&= f_0(p^n a)\nu(p^n a)^{-1}
                           \quad(p^n a\in U),
                                              \label{syuind09}\\
      g_{s,n}(X)&=\prod_{\sigma\in\Sigma_{1-s}}
                               (p^n Y_{s,\sigma}(X))^{-l_{1-s}},
                                              \label{syug09}\\
      X_{s,n}(f_0,\xi)&=
           p^{-n m l_s}\mathcal V_r
                    \big(P_{s,l_s},g_{s,n}[\phi_n]\big).
                                              \label{syux09}
\end{align}
Use zero for $\phi_n$ elsewhere and
interpret the inverses on the component
of $p^{-n}U$, with any admissible radii
containing its parameter set. The
function $g_{s,n}$ is a unit there by
the pointwise criterion, and
\eqref{syux09} is independent of the
choice by the preceding discussion.
The weights and smooth character are
understood as part of the data of $\xi$.
In particular at $s=0$, $(l_0,l_1)=(k,0)$
and $f_0=\mathbf1_U$ we recover exactly
\eqref{sypvec09} for the character used
there, using the same ordered basis
and ordering of embeddings as in
\S\ref{syd09}, since $\omega(p)=p^{mk}$.

\begin{prop}\label{syucontinuity09}
The vector \eqref{syux09} is nonzero
when $f_0$ is nonzero, and for $b\in U$
it satisfies
\begin{equation}\label{syutr09}
         X_{s,n}(f_0(b\,\cdot),\xi)
                    =\xi(b)\,R_{M_b} X_{s,n}(f_0,\xi).
\end{equation}
Fix $n,s,l_s,\nu$ and $f_0$.
As $l_{1-s}=(q_F-1)p^h$ with
$h\to\infty$ and $q_F$ the residue
cardinality of $F$, the vector tends
in $\mathcal H_m$ to its value at
$l_{1-s}=0$.
\end{prop}
\begin{proof}
The first statement is \eqref{syunz09}.
In \eqref{syusub09} the polynomial
transforms by
$\prod_{\sigma\in\Sigma_s}\sigma(b)^{-l_s}$
including the determinant, exactly as
in Lemma~\ref{sypeig09}. The $Y$-factors
contribute the powers from the other
side and the smooth denominator supplies
$\nu(b)^{-1}$. This proves \eqref{syutr09}.
For the limit use fixed radii and fixed
$D_0=m(l_s-1)$ in $B_r$. On the selected
component each inverse $(p^n Y_{s,\sigma})^{-1}$
has values at the points equal to
$\sigma(p^n a)^{-1}$ for $p^n a\in U$.
The $(q_F-1)$st powers of these values
are within distance strictly less than
one of one. Extend each of these powers
by one on the complementary component.
By \eqref{syspow09} their
$p^h$th powers tend to one in the quotient
seminorm. Consequently the product
in \eqref{syug09} tends to the identity
on the component. Apply boundedness of
\eqref{syup09} to obtain the claimed
limit.
\end{proof}

If $l_0,l_1\ge1$, the two vectors in
\eqref{syux09} give a bilinear map on
functions on $U$ by taking their tensor
product. Thus there is a linear map
$X_{01,n}(f,\xi)$ on locally constant
functions on $U^2$ with
\begin{equation}\label{syutens09}
       X_{01,n}(f_0\otimes f_1,\xi)
               =X_{0,n}(f_0,\xi)\otimes X_{1,n}(f_1,\xi).
\end{equation}
As usual this follows by taking common
finite clopen partitions. Equivalently
use \eqref{syup09} on the product of the
two sets of variables with the product
polynomial, product analytic numerator,
factor $p^{-nm(l_0+l_1)}$, and the test function
\[
              \frac{f(p^n a,p^n b)}
                   {\nu(p^n a)\nu(p^n b)}
                            \quad(p^n a,p^n b\in U),
\]
extended by zero. Form the product
numerator in the quotient at total
order $D_0=m(l_0+l_1-2)$, constructing
each idempotent and inverse there.
Projection to the smaller orders for
individual monomials then recovers
those numerators by uniqueness.
The descriptions agree
on products by multiplication of the
Laurent series in disjoint variables,
and then by linearity. Translation by
$(b_0,b_1)$ in the test function gives pullback
by the two multiplication matrices
times $\xi(b_0 b_1)$ by \eqref{syutr09}.
We will only use the continuity assertion
for one of these factors at a time.

\section{Extracting a family from the product of the two sides}\label{syv09}

A normalized tensor at strictly positive
weights on both sides will suffice for
\eqref{sypint09}. We give a proof that
does not require any one entry of the
tensor to be a unit. The individual
nonzero scalar in \eqref{sypint09} is
then specified only by the resulting
vector.

\subsection{Two sets of evaluations}

Fix $F=E_v$, the basis and the groups
$U,H$ of \S\ref{syp09}, with the two
embeddings and both sets of coordinates
of \S\ref{syu09}. Write
\[
       \omega_j(u)=\prod_{\sigma\in\Sigma_j}\sigma(u)
                   =\sigma_j(\Nm_{F/F_0}u)
                   \qquad (j=0,1).
\]
Thus $\omega_0\omega_1=\Nm_{F/\Q_p}$.
For a continuous finite order $\rho$ of
$H$ take $\eta=(\psi_v|_H)\rho$, as in
\S\ref{syp09}. For primitive $\zeta$
of order $p^{2n}$ use
\[
        \nu(u)=\rho(i(u))\zeta^{L(u)} .
\]
We have $\eta(i(u))=\omega_0(u)^k\rho(i(u))$
on all of $U$ by Proposition~\ref{sxnone09}.
Given a character $\eta'$ on $H$ and
an argument $t$ of norm less than one
write
\[
               \xi_{\eta',t}(u)=\eta'(i(u))(1+t)^{L(u)}.
\]
We will use the following evaluation points.
\begin{enumerate}
\item Fix $b=p(p-1)$ and use
$\eta'=\eta$, $1+t=\zeta\exp(b)$.
Then $\xi_{\eta',t}=\nu\omega_0^{k+b}
\omega_1^b$. Indeed $\exp(bL(u))=
\Nm_{F/\Q_p}(u)^b$ since $p-1$ divides
$b$, and the continuous powers agree on
the exponential disc by the series
identities and continuity from integer
powers.
\item Put $l_h=(q_F-1)p^h$ for $h\ge0$,
and define $\eta_h$ by
\[
                 \eta_h(i(u))
                           =\eta(i(u))\omega_1(u)^{l_h}.
\]
This descends to $H$ since the extra
factor is trivial on $D_v$. Use
$\eta'=\eta_h$ and $t=\zeta-1$, giving
$\xi_{\eta',t}=\nu\omega_0^k\omega_1^{l_h}$.
The $\eta_h$ tend uniformly to $\eta$.
Indeed $\omega_1(u)\in O_0^\times$ and
$q-1$ divides $q_F-1$, so the extra
factor is in $1+p^{h+1}O_0$ by binomial
expansion.
\end{enumerate}
In both cases the smooth character in
\S\ref{syu09} is $\nu$. It is trivial
up to the factor $\zeta^{L(u)}$ on a
fixed open subgroup of $U$ for fixed
$\rho$. The values of all these $\eta'$
lie in the integers of a single finite
extension of $\operatorname{Frac}\mathcal O$
for this $\rho$. One may adjoin just
the values of $\rho$.
Both choices have $|t|=|\zeta-1|$ for
$n$ large, tending to one.

\begin{thm}\label{syvextract09}
Suppose there is an array
\[
      K=(K_{\alpha,\beta})_{\alpha,\beta\in\mathcal I^m},
                \qquad K_{\alpha,\beta}\in B_{\mathcal O}(H)
\]
satisfying \eqref{syanull09} as a family
on the product of the two index sets.
For each $\rho$ suppose that at the two
sets of evaluation points just given
\begin{equation}\label{syvten09}
   K(\eta')(t)=c_{\eta',t}\,
               X_{01,n}(\mathbf1_{U^2},\xi_{\eta',t}),
                   \qquad c_{\eta',t}\in\C_p^\times .
\end{equation}
In the first case require this at
arbitrarily large $n$ for at least
one primitive root at each such $n$.
In the second case require it for all
sufficiently large $n$, every primitive
root at that level and arbitrarily large
$h$ at each such root. The threshold
for $n$ may depend on $\rho$.
Then there is a family \eqref{sypfam09}
satisfying \eqref{syanull09} and
\eqref{sypint09}.
\end{thm}

\subsection{A common contraction}

Enumerate $\mathcal I^m$ without repetition
as $\beta_0,\beta_1,\ldots$. For any
$c\in p\Z_p$ put
\begin{equation}\label{syvcont09}
                    A_\alpha=
                           \sum_{j\ge0} c^j K_{\alpha,\beta_j}.
\end{equation}
These series converge in \eqref{syacomp09}
since $c^j\in I^j$. They satisfy
\eqref{syanull09}. For this take a
common bound $\mathcal B(C,M)$ for
the original terms.
If $b_{j,l}\in I^l$ are
the corresponding coefficients for a
fixed row, group the expansion by $k'=j+l$.
After extracting $z^{-Ck'-M}$ the
coefficient is
\[
            \sum_{j+l=k'} z^{Cj}c^j b_{j,l}\in I^{k'}.
\]
Regrouping is finite at every precision.
This gives the first bound. For the tail
at any fixed shift in \eqref{syanull09}
omit the finitely many rows meeting an
exceptional pair. The same calculation
then works with $M=0$ on the shifted
terms. This proves the second bound.

By Lemmas~\ref{syaev09} and
\ref{syasum09} the contraction evaluates
term by term on a common outer annulus
for $\eta$ and all the $\eta_h$ at fixed
$\rho$. Indeed multiplication by $c^j$
only improves the estimates, and after
specialization modulo any fixed precision
the series is already the finite sum
given by \eqref{syvcont09}. We will also
use continuity in $\eta_h$ at each fixed
argument $t$ in this annulus. For a
single entry in $\mathcal B(C,M)$, expand
as in \S\ref{sya09}. After evaluation by
these characters and at $t$ the term at
$l$ is bounded by
\[
                   |t|^{-M}(|\pi|\,|t|^{-C})^l,
\]
where $\pi$ is a uniformizer in the
common coefficient extension. Take
$|\pi|\,|t|^{-C}<1$. The terms are
continuous as $\eta_h\to\eta$. Indeed
the coefficients before the negative
shift belong to $\mathcal O[[z]][[H]]$,
and reducing the characters at fixed
precision and truncating the positive
degrees gives finite sums, with
uniformly small errors. The geometric
bound proves the continuity assertion.

\begin{proof}[Proof of Theorem~\ref{syvextract09}]
For each $\rho$ choose one evaluation point of the
first kind in the indicated annulus.
Its value in \eqref{syvten09} is nonzero
by Proposition~\ref{syucontinuity09} on
both sides. Choose a nonzero row in this
evaluation. The power series in $c$
formed from this row in \eqref{syvcont09}
has bounded coefficients and is nonzero.
It vanishes at just finitely many points
of $p\Z_p$. Otherwise there would be
an accumulation point by compactness.
Translate to this point in the closed
disc of radius $|p|$. Translation is
invertible by the binomial expansion
and finite approximation in the weighted
coefficient norm, so the translated
series is nonzero. Its lowest nonzero
term dominates on a sufficiently small
punctured disc, contradicting accumulation.

There are countably many $\rho$, since
each factors through some $H/H^{p^j}$,
a finite group. The set $p\Z_p$ is
uncountable by its digit expansions.
Choose $c$ avoiding the countable union
of those finite exceptional sets and
use this single contraction for \eqref{sypfam09}.
For every fixed $\eta$ there is now an
$\alpha$ with $A_\alpha(\eta)$ a nonzero
Laurent series, by the chosen element.
It is nonzero everywhere on a sufficiently
outer annulus. Indeed its bounded
coefficients lie in a discretely valued
field, so some coefficient has largest
norm, and a least exponent $j_0$ with
this norm exists by decay at the negative
end. At radii below one all higher
exponents give terms strictly smaller
than the term at $j_0$. At a fixed radius
of convergence the weighted negative tail
tends to zero.
The ratios to the term at
$j_0$ for all lower exponents decrease
as the radius increases. We therefore
need only pass finitely many lower
exponents, which is possible since
their coefficient norms are strictly
smaller. This proves the assertion.

Take $n$ sufficiently large and $t=\zeta-1$
in this last annulus, also satisfying
the bounds on $n$ for the evaluation points of the second kind
and for continuity. At the indicated
unbounded values of $h$, the vector
$A(\eta_h)(t)$ is a scalar multiple,
possibly zero, of
\[
               X_{0,n}(\mathbf1_U,\xi_{\eta_h,t})
\]
by \eqref{syvten09}, \eqref{syutens09}
and contraction on the second index.
Thus every two by two minor of the
two columns vanishes. Pass to the limit
in each minor by the continuity proved
above and Proposition~\ref{syucontinuity09},
with the same smooth $\nu$ throughout.
The columns at the limit are
$A(\eta)(t)$ and $X_{v,n,\eta,\zeta}$.
Both are nonzero, the former by the
annulus argument and the latter by
Lemma~\ref{sypeig09}. A nonzero entry
in the first and the vanishing minors
give a single nonzero scalar making
\eqref{sypint09} true in all coordinates.
The thresholds were independent of the
primitive root. This proves the theorem.
\end{proof}

Only the minors were passed to the limit.
Neither a limit of the second vector nor
a unit interpolating the multipliers
$c_{\eta',t}$ is required. This suffices
for Theorem~\ref{sypclass09}. It does not
supply a determinant normalization.

\section{A norm for constructing the tensor}\label{syw09}

Our next goal is to construct the array
in \eqref{syvten09}. We first give a
coefficient norm which controls
\eqref{syanull09} and allows the finite
differences of a universal character
to be estimated before specialization.

\subsection{Weighting the augmentation ideal}

Use $H$ as in \S\ref{syp09}, and put
\[
        \Lambda=\mathcal O[[H]],\qquad
        I_0=(\varpi,[h]-1\ (h\in H))\subset\Lambda,
        \qquad A=\Lambda[[z]] .
\]
The ring $\Lambda$ is complete and
separated at $I_0$ by the argument
for \eqref{syacomp09}. The ordinary
series with coefficients in $\Lambda$
are $A_{\mathcal O}(H)$, as seen on each
finite quotient of $H$ and by taking
coefficients. With $I=I_0 A$ we have
$I^l=I_0^l[[z]]$ since $I_0^l$ is
finitely generated. Thus the elements
of $B=B_{\mathcal O}(H)$ are precisely
the series
\[
          a=\sum_{k\in\Z} a_k z^k,\qquad
           a_k\in\Lambda,\qquad
           a_k\longrightarrow0\text{ at }I_0
                                         \text{ as }k\to-\infty
\]
by passage through \eqref{syacomp09}.
Put $w(x)=\sup\{l\ge0:x\in I_0^l\}$
for $x\in\Lambda$, with infinity at
zero. This order satisfies the lower
bounds by minimum on sums and by addition
on products, with no domain hypothesis.

Fix an integer $C>0$ and a real
$0<\rho<1$. Use the subring $D_C$ of $B$
where $k+C w(a_k)\to+\infty$ at both
ends, with norm
\begin{equation}\label{sywnorm09}
          \|a\|_\rho=\sup_k \rho^{k+Cw(a_k)}.
\end{equation}
It is the completion of the finite
Laurent sums in this submultiplicative
norm. Indeed $\Lambda$ is complete in
its indicated filtration, giving the
claim by coefficientwise limits, and
convolution agrees with the operation
in $B$ by reducing coefficients at every
precision and using a common lower
degree bound for the approximations.
For the latter, errors of norm at most
$\rho^L$ have no terms of degree
below $L-C(e-1)$ modulo $I_0^e$.
The set and topology are independent
of $\rho$, since changing it just raises
the norm to a fixed positive power.
In particular
\[
        \|z^j\|_\rho=\rho^j,\qquad
               \|x\|_\rho\le\rho^C\quad(x\in I_0).
\]

\begin{lem}\label{sywnull09}
A family in $D_C$ tending to zero
off finite sets in this norm satisfies
\eqref{syanull09} with $c=C$. Conversely
a family satisfying \eqref{syanull09}
with $c<C$ lies in $D_C$ and tends to
zero off finite sets there.
\end{lem}
\begin{proof}
If $k+Cw(a_k)\ge-m$ for all $k$,
group the terms by $l=w(a_k)$ for
$a_k\ne0$. Extract $z^{-Cl-m}$ in
each group, leaving a series in
$I_0^l[[z]]$. Thus $a\in\mathcal B(C,m)$.
Apply this to a bound for the entire
family with $m\ge0$, and then to
$z^{-j}a$ with $m=0$ outside a finite
set for each $j$. Conversely a term
$z^{-cl-m}b_l$ with $b_l\in I^l$
has norm at most $\rho^{(C-c)l-m}$,
so the expansion converges in $D_C$
and the same bound applies at each
shift in \eqref{syanull09}.
\end{proof}

A continuous character $\eta'$ of $H$
with values in the integers of a complete
discretely valued extension and a scalar
$t\in\C_p$ give a contractive specialization
$D_C\to\C_p$ if
\[
     |t|=\rho,\qquad
          |\varpi|,\ \sup_{h\in H}|\eta'(h)-1|
                                           \le\rho^C .
\]
Indeed the image of $\Lambda$ is integral
and the images of $I_0^l$ have norm at
most $\rho^{Cl}$ by the generators.
Apply this to finite sums and complete.
This specialization agrees with Laurent
evaluation after applying the character.
For all the characters of \S\ref{syv09}
at fixed finite twist and fixed $C$,
the conditions hold for all sufficiently
large $n$, by the common coefficient
field and the pro-$p$ property.

We shall also use fractional Laurent
series over $D_C$ with specified positive
radii as in \S\ref{syq09}. This only
uses the completion of finite sums in
the weighted coefficient norm and its
submultiplicativity. These series admit
coefficientwise contractive
specialization at the indicated radii,
as do the associated quotients $M_r$.

The integral analytic series used for
the pairing and changes of variables
all have coefficients in $O_0$.
Replacing those coefficients by their
images as constants in $D_C$ gives
convergent series for any choice of
radii below one. Indeed the coefficient
norm for $a\in O_0$ is at most
$\rho^{C v_p(a)}$. Write
$\rho^C=|p|^\epsilon$ with $\epsilon>0$
and apply convergence for the original
radii raised to $1/\epsilon$, then take
the $\epsilon$th power of the bound.
This also justifies passage through sums
and products by approximation. In
particular the bound $\max(|p|,t^2)$
in the two leading-term estimates of
\S\ref{syr09} becomes
$\max(\rho^C,t^2)$ for the same pair
of radii $t^{p/(p+1)},t^{1/(p+1)}$,
as is seen by using $t^{1/\epsilon}$
in those estimates.

\subsection{A convenient order and lattice}

Return to $F/F_0$ of degree $m$, and
write $\operatorname{Tr}$ for the
absolute trace on $F$ and
$\operatorname{Tr}'$ for the trace to
$F_0$. Choose an integral $O_0$-basis
$1,e_2,\ldots,e_m$ of $\mathcal O_F$.
Indeed in any vector space basis over
$F_0$ this integer ring contains and
is contained in full lattices by
equivalence of norms in finite dimension,
as in \S\ref{sxn09}. Thus it is free
of rank $m$ by elimination over the
discrete valuation ring. Now
$1\notin p\mathcal O_F$ is
a primitive vector in this free module
and extends to a basis by elimination.
Use a fixed $a\ge2$ to form
\[
    R=O_0+p^a\mathcal O_F,\qquad
            E_1=1,\qquad E_i=p^a e_i\quad(i>1).
\]
Here $R$ is a subring since $p^a\mathcal O_F$
is an ideal. For this local calculation
the notation $R,E_i$ refers to this
order and basis.
Write $D_i$ for the
$\operatorname{Tr}'$-dual basis to the
$E_i$. It exists since the trace pairing
is nonsingular, as pairing a nonzero
element with its inverse gives $m$.
The coefficients
\begin{equation}\label{sywmult09}
       \gamma_{i,jk}=\operatorname{Tr}'(D_i E_j E_k)
\end{equation}
are integral, with
$\gamma_{i,1k}=\gamma_{i,k1}=\delta_{ik}$,
and belong to $p O_0$ for $j,k>1$ since
$E_j E_k\in p R$.

Take an integer $J$ sufficiently large.
Use $d=2m$ coordinates, the first $m$
followed by the last $m$, and index a
coordinate by $(s,i)$ with $s=0,1$ and
$1\le i\le m$. Set
\begin{equation}\label{sywlattice09}
    b_{0,i}=p^{2J}D_i,\qquad
    b_{1,i}=p^{2J}\omega D_i,\qquad
    \mathfrak l=\sum_{s,i}\Z_p b_{s,i}
                 =p^{2J}R^\# ,
\end{equation}
where $\omega$ is the trace-zero root
of \S\ref{syr09} and $R^\#$ is the
dual of $R$ for the absolute trace.
Indeed $O_0$ is self-dual by the proof
of Proposition~\ref{syrdual09}. Also
$\operatorname{Tr}'D_i=\delta_{i1}$,
so writing $o=(0,1)$,
\begin{equation}\label{sywtrace09}
        \operatorname{Tr} b_i =
                   2 p^{2J}\mathbf1_{i=o}
\end{equation}
when a single index $i$ runs through
the $d$ coordinates.
We have $R\mathfrak l\subset\mathfrak l$
by duality and
$\mathfrak l\subset p^a\mathcal O_F$
for large $J$, so $\mathfrak l$ is an
ideal of $R$. In particular $1+\mathfrak l$
is a subgroup of $R^\times$ by geometric
inversion and closedness. We have
$R^\times=R\cap U$ by the same inversion
after factoring a leading $O_0$-unit.
Thus
\begin{equation}\label{sywtile09}
   \mathcal U=\{(x,y)\in (R^\times)^2:
                                   xy\in1+\mathfrak l\}
\end{equation}
is an open subgroup of finite index in
$U^2$ by compactness.

\subsection{Centered differences}

Use the universal character
\[
                \Xi(u)=(1+z)^{L(u)}[i(u)]
                           \qquad(u\in U)
\]
in $A^\times$. In this formula $i(u)$
uses reciprocity as in \S\ref{syp09}.
For $\mathbf k\in\Z_{\ge0}^d$ put
\[
       y(\mathbf k)=1+\sum_i b_i k_i,\qquad
       f_*(\mathbf k)=
            \frac{\Xi(y(\mathbf k))}
                 {\Nm_{F/\Q_p}(y(\mathbf k))}.
\]
We will also use $f^0(\mathbf k)=
\Xi(y(\mathbf k))$. For a multi-index
$\alpha\in\Z_{\ge0}^d$ and a vector $z_*$
of units define the centered differences
\begin{equation}\label{sywdiff09}
      \mu_\alpha(f;z_*)=
       \sum_{0\le\mathbf k\le\alpha}
           \binom{\alpha}{\mathbf k}
                       (-z_*)^{\alpha-\mathbf k}f(\mathbf k).
\end{equation}
Here $0\le\mathbf k\le\alpha$ means
$0\le k_i\le\alpha_i$ for all $i$, and
$\binom{\alpha}{\mathbf k}=\prod_i\binom{\alpha_i}{k_i}$.

\begin{lem}\label{sywdiffl09}
Use
\[
     M=p+1,\qquad C=4Mp^{2J},\qquad
         t_0=\rho^{p^{2J}},\qquad
       T=(1+z)^{2p^{2J}}-1,\qquad
         z_{*,i}=1+T\mathbf1_{i=o}.
\]
For all sufficiently large $J$ and
every $0<\rho<1$, $T$ is a unit in
$D_C$ with $\|T\|_\rho=t_0$ and
$\|T^{-1}\|_\rho=t_0^{-1}$. For either
$f=f_*$ or $f^0$ we have
\begin{equation}\label{sywest09}
                   \|\mu_\alpha(f;z_*)\|_\rho
                                    \le t_0^{M|\alpha|}.
\end{equation}
\end{lem}
\begin{proof}
In $T$ the term of degree $p^{2J}$ has
unit coefficient and the lower coefficients
are divisible by $p$, by reducing the
binomial expansion. All terms but the
indicated one therefore have norm
strictly less than $t_0$, since
$\rho^C<t_0$. Factoring that term and
inverting by a geometric series proves
the first assertion.

Let $S$ be a finite set of distinguished
occurrences with a map $v\mapsto i(v)$
such that $\#\{v\in S:i(v)=i\}=\alpha_i$
for every $i$. For
$V\subseteq S$ put $y_V=1+\sum_{v\in V}b_{i(v)}$. For
a nonempty set $J'\subseteq S$ of size $l$
write
\[
             d_{J'}=\prod_{V\subseteq J'}
                     y_V^{\,(-1)^{l-|V|}}.
\]
Choose a fixed integer $c\ge0$ so that all the
$b_i$ belong to $p^{2J-c}\mathcal O_F$.
As a formal power series in the $l$
distinguished entries, $d_{J'}-1$
has integral coefficients and vanishes
if any one entry is set to zero, by
pairing the subsets. Thus every monomial
contains every entry. Since $2J-c>0$,
substitution gives
\[
                  d_{J'}-1\in p^{(2J-c)l}\mathcal O_F.
\]
Put $\delta_{\{v\}}=\operatorname{Tr}b_{i(v)}$
and $\delta_{J'}=0$ if $|J'|\ge2$. We claim
\begin{equation}\label{sywlog09}
               L(d_{J'})-\delta_{J'}
                             \in p^{2J+2l}\Z_p .
\end{equation}
For $l\ge2$ use the preceding bound and
$\operatorname{Tr}\log d=L(d)$ on the
indicated principal units, since
$(2J-c)l\ge2J+2l$ for all such $l$
when $J\ge c+2$. For $l=1$ subtract the
linear term in the logarithm series.
All higher terms are divisible by
$p^{2(2J-c)}$ since $v_p(i)\le i-2$
for $i\ge2$ and $p$ odd, and the trace
is integral. This proves the claim.

For $r_0\ge1$ and $u\in1+p^{r_0}\mathcal O_F$
we have $[i(u)]-1\in I_0^{r_0}$.
Indeed $u$ is a $p^{r_0-1}$st power
in $1+p\mathcal O_F$ by the local
logarithm and exponential. Raising
$1+x$ with $x\in I_0^j$, $j\ge1$,
to the $p$th power gives an element
of $1+I_0^{j+1}$ by binomial expansion.
Similarly
$\Nm_{F/\Q_p}(u)^{\pm1}-1\in p^{r_0}\Z_p$
by the determinant on an integral basis.
It follows with $r_0=(2J-c)l$ that the
corresponding two factors at $d_{J'}$
differ from one by norm at most
$t_0^{Ml}$.

For $a'\in p^{2J+2l}\Z_p$ we also have
\begin{equation}\label{sywbin09}
                 \|(1+z)^{a'}-1\|_\rho\le t_0^{Ml}.
\end{equation}
Indeed before taking the $p^{2J+2l}$th
power, the series with exponent
$a'/p^{2J+2l}$ differs from one by norm
at most $\rho$. Each $p$th power changes
a difference bound $\rho^x$ with $x>0$
into $\rho^{\min(x+C,px)}$. After $a$
steps the exponent in the bound is at
least
\[
                \min_{0\le i\le a}((a-i)C+p^i),
\]
by induction since the factor $p$ on any
accumulated $C$ can be dropped for a lower
bound. Take $a=2J+2l$. For $i\le2J+l$
the first summand suffices, and for
$i>2J+l$ use $p^{l+1}\ge(p+1)l$.
This proves \eqref{sywbin09}.

Write $f_V=f((\#\{v\in V:i(v)=i\})_i)$
and $F_V=f_V\prod_{v\in V}z_{*,i(v)}^{-1}$.
Combining \eqref{sywtrace09}, \eqref{sywlog09}
and \eqref{sywbin09} with the two other
factor bounds gives
\[
   \prod_{V\subseteq J'} F_V^{(-1)^{l-|V|}}
             =1+E_{J'},\qquad \|E_{J'}\|_\rho\le t_0^{Ml}.
\]
Here the center factors cancel when
$l>1$ and remove the exponential of
the linear trace when $l=1$.
By multiplying these identities for
all nonempty $J'\subseteq V$ we have
\[
                F_V=\prod_{\varnothing\ne J'\subseteq V}
                                                     (1+E_{J'}),
\]
since $F_\varnothing=1$ and all
proper intermediate exponents cancel.
In $\sum_{V\subseteq S}(-1)^{|S|-|V|}F_V$
expand the products. A collection of
selected $J'$ contributes zero unless
its union is $S$, by summing over $V$
containing the union. A surviving
product has norm at most $t_0^{M|S|}$
since the sizes sum to at least $|S|$.
Multiplying that alternating sum by
$\prod_{v\in S}z_{*,i(v)}$, of norm one,
gives \eqref{sywdiff09}. This proves
\eqref{sywest09}.
\end{proof}

\subsection{The frequencies of the smooth factor}

Fix $J$ as in Lemma~\ref{sywdiffl09}.
To avoid ambiguity with the real radius
$\rho$ write $\rho_0$ for the finite
order character called $\rho$ in
\S\ref{syv09}. Use either set of evaluation points
there with argument $t$. For large $n$
put $\rho=|t|=|\zeta-1|$ and specialize
$z_*$ at $t$, calling the resulting
vector $z_*'$.
The character
$\nu(u)=\rho_0(i(u))\zeta^{L(u)}$
is locally constant. Write
\begin{equation}\label{sywfour09}
       \nu(y(\mathbf k))
           =\sum_\lambda d_\lambda \lambda^{\mathbf k},
       \qquad
       \lambda^{\mathbf k}=\prod_i\lambda_i^{k_i}
                       \qquad(\mathbf k\in\Z_p^d)
\end{equation}
by finite Fourier inversion, using roots
of unity of $p$-power order. Indeed the
left side factors through a finite
quotient modulo a common $p$-power by
compactness. Enlarge that power freely.
\begin{lem}\label{sywfreq09}
For every $\lambda$ with $d_\lambda\ne0$,
\[
             |\lambda_i-z_{*,i}'|\le t_0^M
                                  \qquad(1\le i\le d),
                    \qquad t_0=\rho^{p^{2J}}.
\]
This holds for all sufficiently large
$n$ depending on $\rho_0$ and $J$,
uniformly in the primitive root and in
the opposite weight.
\end{lem}
\begin{proof}
First use the center at $\zeta-1$.
Specialize the difference estimate for
$f^0$ by $\rho_0,\zeta-1$, which is
contractive for all sufficiently large
$n$ by \eqref{sywnorm09} and the character
bound following it.
Denote this first
center by $z_*''$. By the binomial
formula the specialized differences are
\[
            \sum_\lambda d_\lambda
                           (\lambda-z_*'')^\alpha .
\]
For a fixed frequency $\lambda$ choose
a polynomial $P$ in the translated
variables which is one on
$\lambda-z_*''$ and zero at all the
other translated frequencies. Take for
each other frequency a linear factor
using a differing coordinate and
normalize the product. Multiplying the
summands by $P$ and taking
$\alpha=l e_i$ therefore gives
\[
          |d_\lambda|\,|\lambda_i-z_{*,i}''|^l
                                 \le C_P t_0^{Ml},
\]
since the result is the corresponding
finite linear combination of differences
with nonnegative shifts of $\alpha$.
Here $C_P$ is independent of $l$.
Taking $l$th roots and passing to the
limit proves the assertion for this
center. The other possible center differs
by at most $|p|$ by the formula with
$\exp(b)$ in \S\ref{syv09}. This is
at most $t_0^M$ for all sufficiently
large $n$. The ultrametric inequality
gives the stated bound.
\end{proof}

\section{A bounded determinant for the pairing equations}\label{syx09}

We will now construct a tensor over the
coefficient ring, without yet identifying
its values. Use two blocks $X,Y$, each
of $m$ variables, and $d=2m$.
Use the order basis $E_i$ from
\S\ref{syw09} for the local coordinates.
For $\kappa\in F$ write
\begin{equation}\label{syxw09}
     W(\kappa)=\prod_{j,k=1}^m
          \mathcal W\big(
             \operatorname{Tr}'(\kappa E_j E_k)\cdot X_j,
                                            Y_k\big),
\end{equation}
where $\mathcal W$ is the pairing of
\S\ref{syr09}. Use $J$ as in
Lemma~\ref{sywdiffl09} and define
\[
           W_i=W(p^{-2J}b_i),\qquad
           W_*=W(-p^{-2J}),\qquad
                   g=W_*\prod_i W_i .
\]
The subscript $i$ ranges over both
blocks as in \eqref{sywlattice09}.
These integral analytic series have
constant term one. They have coefficients
in $O_0$ even for the indicated argument
of $W_*$, since the action of $p^{-1}$
takes compatible $q$th roots. We can
therefore use them over $D_C$ by
\S\ref{syw09}.

\subsection{Denominators and rows of inverses}

For this subsection the coefficient
ring may be $D_C$ or $\C_p$. Use the
fractional Laurent algebra at fixed
radii below one, with the notation
$R_i$ of \S\ref{syt09} for regularity
in the $i$th variable. For a list $h$
of $d$ elements of the nonnegative
subring, take a square matrix $c$ of
size $d$ satisfying
\begin{equation}\label{syxrows09}
        \sum_j c_{ij}h_j=1,\qquad c_{ij}\in
                               \bigcap_{k\ne i} R_k.
\end{equation}
When
such a matrix exists put
\[
                     [h]_{\rm res}=\operatorname{pp}_r(\det c).
\]
The order of the equations matters in
this definition.

\begin{lem}\label{syxlaw09}
The class $[h]_{\rm res}$ is independent
of the matrix and is killed by every $h_j$.
If $h=B u$ for a square matrix and list
over the nonnegative subring, then
\[
                     [u]_{\rm res}=(\det B)[h]_{\rm res}.
\]
These calculations work also after
adjoining finitely many formal variables
with prescribed nilpotence orders, using
regularity coefficientwise.
\end{lem}
\begin{proof}
Replacing a single row gives as difference
a determinant in which that row $v$
satisfies $v h=0$, while the others have
product one with $h$. Form the $(d+1)$
rows consisting of $v$ and all rows of
$c$, and append the column of their
products with $h$ to the right. The
determinant is zero because the last
column is a combination of the others.
Expanding along it expresses the
difference up to sign as a sum of signed
determinants using $v$ and omitting an
unchanged row $k$. Each is regular in
variable $k$, so is zero in $M_r$.
This argument also gives zero directly
in size one. Replace rows successively
for independence. Next $c h=\mathbf1$,
where the right side is the column of
ones. Thus $h_j\det c$ is the determinant
with column $j$ replaced by ones.
Expand on that column and use regularity
of each minor in its omitted variable.
For the transformation rule take $cB$
for the matrix of $u$ and pass $\det B$
through the projection, since it is
regular in every variable. The arguments
are polynomial identities and regularity
conditions, proving the last statement
as well.
\end{proof}

In particular, for formal variables $u_i$
with $h-u$ the new list, we have
\begin{equation}\label{syxgen09}
       [h-u]_{\rm res}=\operatorname{pp}_r
           \left(\det c\prod_i(1-(cu)_i)^{-1}\right)
\end{equation}
coefficientwise. Indeed divide the $i$th
row by $1-(cu)_i$ to get product one
with $h-u$, and work first at every finite
total order. This prescription will also
be used for convergent substitutions into
the $u_i$.

\subsection{Inverting the pairing equations one row at a time}

Return to $D_C$ with $M=p+1$ and
$C=4M p^{2J}$ in Lemma~\ref{sywdiffl09}.
Take radii
\begin{equation}\label{syxrad09}
       r_X=t_0^{p a_0},\qquad r_Y=t_0^{a_0},
             \qquad a_0=\frac{3}{4(p+1)},
                 \qquad t_0=\rho^{p^{2J}} .
\end{equation}
The variables $X_1,\ldots,X_m$ have
radius $r_X$ and $Y_1,\ldots,Y_m$ have
radius $r_Y$. In particular
$\|p\|_\rho\le t_0^{4M}$.

\begin{prop}\label{syxmat09}
For the list $h_i=W_i-z_{*,i}$ there
is a matrix as in \eqref{syxrows09}
with
\begin{equation}\label{syxbound09}
                           \|c_{ij}\|\le t_0^{-p}.
\end{equation}
The same matrix works for every
$0<\rho<1$ in these weighted algebras.
\end{prop}
\begin{proof}
Let $x_i=X_i^{1/p}$, $y_i=Y_i$ for
$1\le i\le m$, and use the commutative
associative multiplication on columns
of length $m$ given by
\[
          (u*v)_1=u_1v_1,\qquad
          (u*v)_i=u_1v_i+u_i v_1\quad(i>1).
\]
This is multiplication in the algebra
whose first basis element is the identity
and whose remaining basis elements have
all pairwise products zero. Use the
supremum norm on columns. Write
$\phi(x)=(x_i^p)_i$ for entrywise powers
and $e=(1,0,\ldots,0)$. Put
$\theta=T/2$.

Denote by $h_0,h_1$ the two blocks of
the list. The multiplication constants
\eqref{sywmult09} have entries one in
the specified places on the first row
and column, and all other entries are
zero or in $pO_0$. Thus
\eqref{syrlead09} and \eqref{syranti09}
with $t=t_0^{3/4}$ give
\begin{align*}
   h_0&=\phi(x)*y+x*\phi(y)-T e+E_0,\\
   h_1&=\sigma_0(\omega)(\phi(x)*y-x*\phi(y))+E_1,
                           \qquad
              \|E_0\|,\|E_1\|\le t_0^{3/2}.
\end{align*}
Here the first entry of each product
contains just one contribution from
the pair $(1,1)$. For the norm estimate
apply the integral change of coefficient
bound in \S\ref{syw09}.

Take the unit ball of the nonnegative
series ring and work in its algebraic
quotient by the entries of $h$ and by
$p$. In this ring entrywise Frobenius
$\phi$ respects both addition and $*$.
Adding and subtracting the two displayed
relations gives
\[
             \phi(x)*y=\theta e+E,\qquad
              x*\phi(y)=\theta e+F,
\]
where $E,F$ have representatives of
norm at most $t_0^{3/2}$ since $2$ and
$\sigma_0(\omega)$ are units with
inverses of norm one. Multiply the
Frobenius of the second equality by
$y$ and the first by $\phi^2(y)$
under $*$. Subtract to obtain
\begin{equation}\label{syxelim09}
     \theta\phi^2(y)=\theta^p y+
                        y*\phi(F)-E*\phi^2(y).
\end{equation}
Interchanging $x,y$ and $E,F$ gives
the same equation for $x$. Both $x$
and $y$ have norm $t_0^{a_0}$.

For a fixed coordinate $u$ of $x$ or
$y$, the right hand side in the
corresponding equation has a representative
of norm strictly smaller than
$t_0^{1+a_0 p^2}$. Indeed the three
exponents in the bounds are
\[
             p+a_0,\qquad
              3p/2+a_0,\qquad
                       3/2+a_0 p^2
\]
and the first exceeds $1+a_0 p^2$
by $(p-1)/4$. Lifting the equation
from the quotient therefore gives
\[
                 \theta u^{p^2}=\sum_j a_j h_j+E'
\]
with all $a_j$ regular in every variable
and of norm at most one, and
$\|E'\|<t_0^{1+a_0 p^2}$. The multiple
of $p$ is included in the error since
$4M>1+a_0 p^2$.
The element $\theta u^{p^2}$
is invertible allowing negative powers
of just that variable, and its inverse
has norm $t_0^{-1-a_0 p^2}$ by
Lemma~\ref{sywdiffl09} and the monomial
radii. Consequently $\theta u^{p^2}-E'$
is invertible there by geometric series,
with inverse norm at most the same
bound. Dividing the $a_j$ by this element
gives the row at the variable corresponding
to $u$. This works for $X_i$ as well as
$Y_i$ since the negative fractional
powers are allowed. Finally
$1+a_0p^2<p$ since $p>2$.

For $0<\rho,\rho'<1$ every norm in this
construction satisfies
$\|\cdot\|_{\rho'}=\|\cdot\|_\rho^{\log\rho'/\log\rho}$.
Indeed this holds for
the coefficients and the radii, hence
for each term and the supremum. The
series algebras, their unit balls,
strict comparisons and convergence
conditions are therefore identical.
The choices for one $\rho$ work for
every other.
\end{proof}

\subsection{The array}

For the moment use $\mu_\alpha(f_*;z_*)$
from \eqref{sywdiff09}. With $c$ as in
Proposition~\ref{syxmat09} and $u$ a
column of auxiliary formal variables,
form the Laurent series
\begin{align}
     \mathcal K_\alpha
           &=[u^\alpha]\,
               g\det c\prod_{i=1}^d(1-(cu)_i)^{-1},
                                              \label{syxcoef09}\\
     \mathcal K&=\sum_{\alpha\ge0}
                   \mu_\alpha(f_*;z_*)\,\mathcal K_\alpha.
                                              \label{syxarray09}
\end{align}
\begin{prop}\label{syxnull09}
The sum in \eqref{syxarray09} converges
at the radii \eqref{syxrad09} over $D_C$
for every $\rho$. Its array of coefficients
of strictly negative exponent in every
variable, indexed by their negatives in
$\mathcal I^{2m}$, satisfies
\eqref{syanull09}. At any contractive
specialization of \S\ref{syw09} it gives
$j_r\operatorname{pp}_r$ of the sum after
specialization, term by term. The array
is independent of the row choices.
\end{prop}
\begin{proof}
The product formula for $\mathcal K_\alpha$
uses $d+|\alpha|$ entries of $c$ in each
term and $g$ has norm at most one. The
summand is therefore bounded by
\[
          t_0^{M|\alpha|-p(d+|\alpha|)}
                         =t_0^{|\alpha|-pd},
\]
giving convergence. The negative coefficients
tend to zero off finite subsets in $D_C$
since their radius weights are at least
one. Apply Lemma~\ref{sywnull09}. Specialization
commutes with convergence by contractivity.
By \eqref{syxgen09} and Lemma~\ref{syxlaw09}
the projection of each $\mathcal K_\alpha$
is independent of $c$, since the multiplier
$g$ is regular in every variable. This
proves the proposition.
\end{proof}

The array obtained so far will correspond
to a restriction on the product of two
local variables. The scalar dilation and
the sum over translates required for the
whole unit group will be performed after
the residue calculation.

\section{Residues at a prescribed Fourier frequency}\label{syy09}

We identify the summands of
\eqref{syxarray09} after specialization
at either of the two evaluation points of
\S\ref{syv09}. All calculations in
this section are over $\C_p$.
We use the order basis $E_1,\ldots,E_m$
of \S\ref{syw09} in the definition of
$X_{s,n}$, with a fixed order for each
$\Sigma_s$. Put $\Sigma=\Sigma_0\sqcup
\Sigma_1$ in that order.

\subsection{The logarithms of the pairing coordinates}

For either evaluation point and $n$ sufficiently
large let $\rho=|t|=|\zeta-1|$ and use
\eqref{syxrad09} with $t_0=\rho^{p^{2J}}$.
In this and the next section write
$h=n-J$ for the radius index. The
opposite weight index in \S\ref{syv09}
is henceforth denoted by $h'$, independent
of $h$. We have
\begin{equation}\label{syyval09}
   t_0=p^{-p^{1-2h}/(p-1)},\quad
   r_X=p^{-\frac34 p^{2-2h}/(q-1)},\quad
   r_Y=p^{-\frac34 p^{1-2h}/(q-1)}.
\end{equation}
Indeed all the primitive $p^{2n}$th
roots have the same distance to one,
by writing one as an integral power of
another and using the reverse power.
Their differences from one have product
of absolute value $|p|$ by the cyclotomic
polynomial at one. This gives the first
formula and hence both others. In
particular these radii are admissible
in \eqref{sytrange09} for sides $0,1$
respectively with the same integer $h$.
The parameter domain for the zeros of
the $Z_s$ in the two blocks is therefore
$(p^{-h}R)^2$ in field notation, since
$R$ has basis $E_i$ over $O_0$.

Use $\mathcal A=\mathcal A_r^+$ and
$M_r$ as in \S\ref{syt09}. Write $X_0=X$,
$X_1=Y$ for the two columns of variables,
and $Z$ for the column of $Z_s$ on their
individual coordinates. Define columns
$f,V$ with rows indexed by $\Sigma$ by
\begin{align}
       f_\sigma&=\sum_i \sigma(E_i)
                          Z_s(X_{s,i}),\qquad
       V_\sigma=\sum_i \sigma(E_i)
                          C_{1-s}(X_{1-s,i})
                                  \quad(\sigma\in\Sigma_s).
                                                   \label{syyfv09}
\end{align}
Thus $f=B Z$ where $B$ is block diagonal
with the matrices $B_s$ of \S\ref{syu09}.
Here $V_\sigma=Y_{1-s,\sigma}(X_{1-s})$
in the notation there. Set
\[
     A_0=(\sigma(p^{-2J}b_i))_{i,\sigma},
                  \qquad A=A_0\operatorname{diag}(V_\sigma),
              \qquad \sum_i b_i k_{0,i}=1
                         \quad (k_{0,i}\in\Q_p).
\]
The $b_i$ form a basis of $F$ over
$\Q_p$ by \eqref{sywlattice09}, so $k_0$
is defined and $A_0$ is invertible by
independence of the embeddings. The
identities we need are
\begin{align}
             \log W_i&=(A f)_i,\qquad
             \log W_*=-k_0^t A f,\label{syywlog09}\\
       W(\kappa)(a,b)&=\mathbf e(\operatorname{Tr}(\kappa ab)).
                                                   \label{syyw09}
\end{align}
The last line denotes evaluation on the
zero tuple with parameters $a,b\in F$,
using the $E_i$ basis for both.
For the logarithms,
apply \eqref{syrzx09} in \eqref{syxw09},
using semilinearity on the multiplied
coordinate. For $u\in F$ one has
$\sigma_s(\operatorname{Tr}' u)
=\sum_{\sigma\in\Sigma_s}\sigma(u)$,
so the result is
\[
            \log W(\kappa)=
                   \sum_{\sigma\in\Sigma}
                         \sigma(\kappa)f_\sigma V_\sigma .
\]
Substitution of the indicated arguments
gives \eqref{syywlog09}. On the zeros
apply \eqref{syrpsi09} in the product,
then linearity and composition of the
traces. This proves \eqref{syyw09}.

Fix a frequency $\lambda$ of
\eqref{sywfour09} with nonzero coefficient.
All its entries have $p$-power order and
satisfy $|\lambda_i-z_{*,i}'|\le t_0^M$
by Lemma~\ref{sywfreq09}. Put
\[
              I_\lambda=(W_i-\lambda_i)_i\subset\mathcal A .
\]
\begin{lem}\label{syyinv09}
The determinant of $A$ is invertible
modulo $I_\lambda$.
\end{lem}
\begin{proof}
Consider a point of this ideal in any
complete valued extension as in
\S\ref{sys09}. In the first coordinates
of the two equations in the proof of
Proposition~\ref{syxmat09}, after
specialization $h_i=W_i-z_{*,i}'$ has
norm at most $t_0^M$. Thus both
$X_{0,1}X_{1,1}$ and
$X_{0,1}^{1/p}X_{1,1}^p$ differ from $T/2$
by norm at most $t_0^{3/2}$, with $T$
specialized.
Since $|T|=t_0$ by
Lemma~\ref{sywdiffl09} and contractive
specialization of both $T$ and $T^{-1}$,
the two monomials have absolute value
$t_0$. Solving the two equations gives
\[
       |X_{0,1}|=t_0^{p/(p+1)},\qquad
       |X_{1,1}|=t_0^{1/(p+1)} .
\]
It follows that
\begin{align*}
       |C_s(X_{s,1})|&=p^h,\\
       |C_s(X_{s,i})|&\le p^{h+p/(4(q-1))}
                               \qquad (1\le i\le m).
\end{align*}
Indeed at the first entry, the term of
$Q_1(X_{0,1})$ of index $h-1$ has
valuation $1-h+p/(q-1)$ and that of
$Q_0(X_{1,1})$ of index $h$ has
valuation $-h+p/(q-1)$. In both cases
it is the unique minimum, as the difference
from the preceding term's valuation is
$p^{-1}-1<0$ and the next difference
is $p-1>0$, with differences increasing.
At the full radii \eqref{syyval09}
the same indices minimize, with $p/(q-1)$
replaced by $3p/(4(q-1))$ by the same
comparison. Now divide by the values
in \eqref{syqper09}. Since $E_1=1$ and
$E_i\in p^a\mathcal O_F$ with $a\ge2$
for $i>1$, the first entry dominates
strictly in every $V_\sigma$. Thus
$\det A\ne0$ at the point. Apply the
unit criterion of \S\ref{sys09}.
\end{proof}

\subsection{Specializing one summand}

Write $\xi=\xi_{\eta',t}$ with weights
$l_0,l_1$ from the chosen evaluation point.
For $\sigma\in\Sigma_s$ put
$j_\sigma=l_s-1$ and let
$D=|\mathbf j|=m(l_0+l_1-2)$. Put
\[
  P(\mathbf k)=\prod_{\sigma\in\Sigma}
                  \sigma(y(\mathbf k))^{j_\sigma},
       \qquad
  P_B(v)=P_{0,l_0}(v_0)P_{1,l_1}(v_1).
\]
Here the first polynomial uses
$\sigma(y(\mathbf k))=1+\sum_i\sigma(b_i)k_i$,
and the second uses \eqref{syupol09}.
Then $f_*$ specializes to
$\sum_\lambda d_\lambda P(\mathbf k)
\lambda^{\mathbf k}$ by \eqref{sywfour09},
since the absolute norm in the denominator
removes one power for each embedding.
Let $\mathcal K_\alpha'$ denote
\eqref{syxcoef09} after specialization.
For $d_\lambda\ne0$ put
\begin{equation}\label{syyl09}
    L_\lambda=\sum_{\alpha\ge0}
      \mu_\alpha(P(\mathbf k)\lambda^{\mathbf k};z_*')
                      \operatorname{pp}_r(\mathcal K_\alpha')
                      \quad\text{in }M_r .
\end{equation}
On the zero tuples with parameters
$(a,b)\in(p^{-h}R)^2$ define
\[
     \phi_\lambda(a,b)=
           \mathbf1_{\{W_i(a,b)=\lambda_i\ \forall i\}}\,
                                                   W_*(a,b).
\]
These functions are locally constant
by \eqref{syyw09}.

\begin{prop}\label{syyf09}
The series \eqref{syyl09} converges and
\begin{equation}\label{syyanswer09}
 j_r L_\lambda =
   \frac{p^{2JD}}{\det A_0}
       \mathcal V_r\left(P_B,\,
          [\phi_\lambda]\prod_{s=0,1}
                        \prod_{\sigma\in\Sigma_s}
                                      V_\sigma^{-l_s}\right).
\end{equation}
The inverses are on the indicated
support in $B_r=\mathcal A/I_Z^{D+1}$.
\end{prop}
\begin{proof}
Use auxiliary variables $w_i$ truncated
by all monomials of degree $D+1$. First
consider
\begin{equation}\label{syyseries09}
 S_\lambda(w)=g[W-\lambda\exp(w)]_{\rm res}
      =\sum_{\alpha\ge0}
          (\lambda\exp(w)-z_*')^\alpha
                      \operatorname{pp}_r(\mathcal K_\alpha'),
\end{equation}
where $W=(W_i)_i$ and the exponential
and product inside the brackets are
entrywise. For the right side, each
coefficient of a term of index $\alpha$
has norm at most
\[
       C_D\,t_0^{M(|\alpha|-D)-p(d+|\alpha|)}
\]
since at most $D$ factors of the
translated power supply nonconstant
terms, and their denominators are
bounded in terms of $D$.
For each fixed $D$ this tends to zero
as $|\alpha|\to\infty$.
It proves the asserted equality by
\eqref{syxgen09}. Indeed the constant
part of each entry of $c(\lambda\exp(w)-z_*')$
has norm at most $t_0^{M-p}<1$ by
\eqref{syxbound09}, so the geometric
inverses giving the rows converge
coefficientwise. All $c$ in this
calculation are specialized.

Applying $P(\partial_w)$ at zero to
\eqref{syyseries09} gives \eqref{syyl09},
including convergence. Indeed expanding
the translated powers by the binomial
formula gives the exponential terms
$\lambda^{\mathbf k}\exp(\mathbf k^t w)$
in \eqref{sywdiff09}. Moreover all the
coefficients of $S_\lambda$ are killed
by $I_\lambda^{D+1}$ by
Lemma~\ref{syxlaw09}, since each
$W_i-\lambda_i$ acts on the full
expression by $\lambda_i(\exp(w_i)-1)$.

Now introduce variables $\tau_\sigma$
truncated at the same total order and
make the substitution $w=A\tau$.
In the expression
$\exp(k_0^t A\tau) S_\lambda(A\tau)$
the exponential corresponding to
$\mathbf k$ has exponent
\[
        (\mathbf k+k_0)^t A\tau
           =p^{-2J}\sum_{\sigma\in\Sigma}
                    \sigma(y(\mathbf k))V_\sigma\tau_\sigma.
\]
Thus
\begin{equation}\label{syydiff09}
   \left.\partial_\tau^{\mathbf j}
           \left(\exp(k_0^t A\tau)S_\lambda(A\tau)\right)
    \right|_{\tau=0}
            = p^{-2JD}\left(\prod_\sigma V_\sigma^{j_\sigma}\right)
                                                            L_\lambda.
\end{equation}
This substitution only uses finitely
many coefficients in $w$, and elements
of $\mathcal A$ acting on $M_r$.

We transform the denominator before
taking the derivative. In the truncated
polynomial ring over $\mathcal A$ put
\[
      \mu_i=\lambda_i\exp((A\tau)_i),\quad
      H_i=W_i-\mu_i,\quad x_i=W_i/\mu_i-1,\quad
      G_i=\mu_i^{-1}\sum_{k\ge0}\frac{(-1)^k x_i^k}{k+1}.
\]
The series converges coefficientwise,
as $W_i/\lambda_i-1$ has norm strictly
less than one and the positive-degree
part of $x_i$ is nilpotent. Here use
the bound $\|W_i-1\|<1$ from the pairing
estimates and $|\lambda_i-1|<1$.
Consequently
\begin{equation}\label{syylog09}
             A(f-\tau)=\operatorname{diag}(G_i)H .
\end{equation}
Indeed $G_i H_i=\log(1+x_i)$, and the
logarithm of the root of unity is zero.
The identity for a product including
an exponential of a nilpotent follows
also by differentiating the logarithm
as a formal series in a scalar multiplying
the exponent, with the resulting identity
then truncated.

The determinant of $A$ is invertible
modulo the $H_i$ by Lemma~\ref{syyinv09},
since the new variables generate a
nilpotent ideal. Thus there are
$\delta,v$ with
\[
     \delta\det A+v^tH=1.
\]
Set
\[
       C'=\delta\operatorname{adj}(A)\operatorname{diag}(G_i)
                                      +(f-\tau)v^t .
\]
Equation \eqref{syylog09} gives
$C'H=f-\tau$. Furthermore
\begin{equation}\label{syycof09}
         \det A\det C'\equiv\prod_i G_i
                              \pmod{(f-\tau)}.
\end{equation}
Indeed $A C'$ is congruent to
$\delta\det A\operatorname{diag}(G_i)$,
and each $H_i$ kills the product of
the $G_i$ in this quotient by
\eqref{syylog09}. Hence
$(\delta\det A)^d=(1-v^t H)^d$ acts
as one on that product.
By Lemma~\ref{syxlaw09}
\[
       [H]_{\rm res}=\det C'[f-\tau]_{\rm res},
       \qquad
       \det A [H]_{\rm res}=
                       \left(\prod_i G_i\right)[f-\tau]_{\rm res}.
\]
In particular no division by $\det A$
away from the prescribed support has
been made.

The quotient by $(f-\tau)$ of this
truncated ring is $B_r$ by substitution
$\tau=f$, since $B$ is invertible.
There $\log W_i=(Af)_i$ and
$\log W_*=-k_0^t Af$ are nilpotent.
The unit $W_*$ also satisfies
$\|W_*-1\|<1$, by \eqref{syxw09} and
the corresponding open-disc bound for
$\mathcal W$ on the rescaled radii.
By Lemma~\ref{sysroot09}, on the
idempotent of $W_i=\lambda_i$ at the
zeros, $W_i$ equals $\mu_i$ in this
quotient. Thus $W_iG_i=1$ there.
For this assertion one can reduce
$G_i$ modulo $H_i$ before passing to
the quotient, since its tail from
$k=1$ factors by $H_i$ in the original
ring. On the complementary idempotent
$H_i$ is a unit by the same lemma,
so $G_i=0$ there by \eqref{syylog09}.
The element $W_*\exp(k_0^t Af)$ is the
locally constant factor with values
$W_*(a,b)$ by Lemma~\ref{sysroot09}.
It follows that
\begin{equation}\label{syyid09}
    \det A\,\exp(k_0^t A\tau)S_\lambda(A\tau)
                    =[\phi_\lambda]\,[f-\tau]_{\rm res}.
\end{equation}
Here and below any lift of the
locally constant factor from $B_r$
to $\mathcal A$ may be used because
$(f-\tau)$ annihilates the bracket.

To finish, the change $f=B Z$ gives
\[
       [f-\tau]_{\rm res}
         =\frac{1}{\det B}\operatorname{pp}_r
               \left(\prod_i (Z_i-(B^{-1}\tau)_i)^{-1}\right)
\]
by Lemma~\ref{syxlaw09} and diagonal
inverse rows for $Z-B^{-1}\tau$, using
\eqref{sytrange09}. Taking
$\partial_\tau^{\mathbf j}$ at zero on
the right of \eqref{syyid09} gives the
element corresponding before $j_r$ to
$\mathcal V_r(P_B,[\phi_\lambda])$.
Indeed in variables $u=B^{-1}\tau$
the differential operator uses
$B^{-t}\partial_u$. The derivative of
order $\nu$ on the product at zero
gives $\nu!\prod_i Z_i^{-\nu_i-1}$,
as in \eqref{syup09}. This accounts for
both the determinant and the factorials.

On the left use \eqref{syydiff09} and
$\det A=\det A_0\prod_\sigma V_\sigma$.
Each $V_\sigma$ is a unit modulo
$I_\lambda^{D+1}$ by Lemma~\ref{syyinv09}
and nilpotence. Its inverse there acts
also as the inverse on the idempotent
of the support of $\phi_\lambda$ in $B_r$, since
$W_i-\lambda_i$ there is
$\lambda_i(\exp((Af)_i)-1)$ in the
ideal generated by the $f_\sigma$.
We may therefore cancel the powers
of the $V_\sigma$ with these inverses
in $M_r$ before applying $j_r$.
This gives exactly \eqref{syyanswer09}.
\end{proof}

In \eqref{syyanswer09} each $V_\sigma$
($\sigma\in\Sigma_s$) occurs to the power $-l_s$.
The determinant of $A$ contributes one of
these inverse powers. The other
$l_s-1$ come from differentiating
the translated pairing equations.

\section{Stationary phase and the unit indicator}\label{syz09}

We now prove \eqref{syvten09}. We will
compute the scalar, since the power of
$p$ and the root of unity both matter
when comparing products of two local
interpolation formulas.

\subsection{A trace lattice calculation}

Write $\zeta=\zeta_{2n}^{a_0}$ with
$a_0\in\Z_p^\times$, using the fixed
roots of \S\ref{syb09}. In this section
$a_0$ denotes this unit. Use the
notation
\[
    O=\mathcal O_F,\qquad
    O^\#=\{w\in F:\operatorname{Tr}(w O)\subset\Z_p\},
      \qquad B_{\mathfrak l}=(\sigma(b_i))_{i,\sigma}.
\]
We have $O\subset O^\#$ by integrality
of traces. By the trace pairing, $O^\#$
is a full fractional ideal with trace
dual $O$. In fact the matrix of the
pairing in any integral basis is
nonsingular, and its inverse sends the
coordinate integer lattice to the
dual. We will use
\begin{equation}\label{syzgauss09}
     \mathcal G(\nu,a_0)
           =\mathbf e(-p^{-2n}d a_0)\nu(a_0),
                    \qquad d=2m.
\end{equation}
For $g\in F$ set
\[
   I(g)=\int_{1+\mathfrak l}
            \nu(u)\,\mathbf e(-p^{-2n}\operatorname{Tr}(gu))\,du
\]
with the translated additive probability
measure of $\mathfrak l$. This is a
finite average of locally constant
functions over cosets of a sufficiently
small open subgroup. Recall that
$\nu(u)=\rho_0(i(u))\zeta^{L(u)}$.

\begin{lem}\label{syzphase09}
There is a constant $\epsilon_{\mathfrak l}
\in\sigma_0(O_0^\times)$ independent of
$\rho_0,n,a_0$ such that for all
sufficiently large $n$ at fixed $\rho_0$
and every $a_0$ as above,
\begin{equation}\label{syzint09}
 I(g)=
 \begin{cases}
 \epsilon_{\mathfrak l}\det B_{\mathfrak l}
       \,p^{-nd}\mathcal G(\nu,a_0)\nu(g)^{-1}
                  &g\in a_0(1+\mathfrak l),\\
 0&\text{otherwise}.
 \end{cases}
\end{equation}
\end{lem}
\begin{proof}
Choose $c\ge0$ with $O^\#\subset p^{-c}O$.
Take $n$ large enough that
$p^n O^\#\subset\mathfrak l$ and
$\rho_0\circ i$ is trivial on
$1+p^{n-c}O$, with $n-c\ge1$.
Averaging the integrand over a coset
$u+p^n O$ introduces the character
\[
             y\longmapsto
     \mathbf e\left(p^{-n}\operatorname{Tr}
                        ((a_0/u-g)y)\right)\qquad(y\in O).
\]
Indeed the logarithm of the norm of
$1+p^n y/u$ is
$p^n\operatorname{Tr}(y/u)$ modulo
$p^{2n}\Z_p$ by the argument in
\S\ref{syw09}. Hence the average is zero
unless $a_0/u-g\in p^n O^\#$, since
translation by a nontrivial character
value multiplies the average by that
value. In particular a contribution
requires $g\in a_0(1+\mathfrak l)$.
For $g=a_0 v$ in this set, substituting
$u\mapsto v^{-1}u$ gives
$I(g)=\nu(v)^{-1}I(a_0)$, since
multiplication by $v$ preserves
$\mathfrak l$ and all sufficiently small
$p^j O$.

For $g=a_0$ the condition on $u$ is
exactly $u=1+p^n w$ with $w\in O^\#$,
since this fractional ideal is preserved
by every unit. On this set
\[
 p^{-2n}L(1+p^n w)
     \equiv p^{-n}\operatorname{Tr}(w)
                     -\tfrac12\operatorname{Tr}(w^2)
                                        \pmod{\Z_p}
\]
for large $n$. For $k\ge3$ the $k$th
term of the logarithm before division
has valuation at least
$k(n-c)-v_p(k)\ge 3(n-c)$ since
$v_p(k)\le k-3$ for $p\ge7$. Take
$n\ge3c$. The linear terms thus cancel,
and the remaining character of the
quadratic expression depends only on
$w\bmod O$ by trace duality. Each coset
has measure $[\mathfrak l:p^n O]^{-1}$.
It follows that
\[
 I(a_0)=p^{-nd}[O:\mathfrak l]\,
           \mathbf e(-p^{-2n} d a_0)\,\Gamma(a_0),\qquad
 \Gamma(a_0)=\sum_{w\in O^\#/O}
           \mathbf e\big(-a_0\operatorname{Tr}(w^2)/2\big).
\]

Every unit in $\Z_p$ is a square in
$O_0$. Indeed its residue is a square
in the quadratic residue field, and
any square root lifts modulo successive
powers of $p$ by the invertible linear
coefficient twice the root. Multiplication
by such a root preserves both lattices,
so $\Gamma(a_0)=\Gamma(1)=\Gamma(-1)$.
We have $\Gamma(1)\Gamma(-1)=[O^\#:O]$.
To see this put $w=w'+x$
in the two sums and sum first over $w'$.
The resulting character in $w'$ is
$\mathbf e(-\operatorname{Tr}(xw'))$.
By biduality it has nonzero sum exactly
at $x=0$ in $O^\#/O$, where the
quadratic factor in $x$ equals one.

Finally put
\[
    \epsilon_{\mathfrak l}
                =\frac{[O:\mathfrak l]\Gamma(1)}{\det B_{\mathfrak l}}.
\]
The square of the denominator is the
determinant of the trace matrix in the
basis $b_i$, by the sum over embeddings.
Its valuation is
$v_p([O^\#:O])+2v_p([O:\mathfrak l])$.
Indeed in an integral basis of $O$ the
trace matrix has determinant of valuation
$v_p([O^\#:O])$ by the dual lattice
formula and diagonal elimination over
$\Z_p$. The change of basis has determinant
of valuation $v_p([O:\mathfrak l])$ by
the same elimination. Thus
$\epsilon_{\mathfrak l}^2\in\Z_p^\times$,
which implies
$\epsilon_{\mathfrak l}\in\sigma_0(O_0^\times)$
by the square root observation. Together
these identities prove \eqref{syzint09}.
\end{proof}

The expression in \eqref{syzgauss09}
is independent of replacing $a_0$
by another representative modulo
$p^{2n}$ when $n$ is large. Indeed the
ratio of the representatives lies in
$1+p^{2n}\Z_p$ where $\nu$ is trivial
by the same logarithm estimate. No
assumption of an unramified extension
$F/F_0$ was used.

\subsection{From the lattice to the units}

For $u\in U$ use the notation
$R^{(s)}_u=R_{M_u}$ acting on side $s$
as in \S\ref{syu09}. Denote the
simultaneous dilation on both sides
by $R[J]$, the pullback with matrix
$p^J I_{2m}$. Let $K^0$ be the strictly
negative coefficient array of
\eqref{syxarray09}, with its index signs
changed as in Proposition~\ref{syxnull09}.
Use
\[
              K^1=\epsilon_{\mathfrak l}^{-1}R[J]K^0,
                \qquad
              \mathcal U_{a_0}=(a_0,1)\mathcal U
\]
with $\mathcal U$ as in
\eqref{sywtile09}.
The array $K^1$ is defined before
specialization since
$\epsilon_{\mathfrak l}\in\sigma_0(O_0^\times)$
and $R[J]$ is a permutation by
Theorem~\ref{syjall09}.

\begin{prop}\label{syzpiece09}
At either set of evaluation points of \S\ref{syv09}
for all sufficiently large $n$,
\begin{equation}\label{syzpieceeq09}
       K^1(\eta')(t)=p^{n(2D+d)}\mathcal G(\nu,a_0)
                    X_{01,n}(\mathbf1_{\mathcal U_{a_0}},\xi_{\eta',t}).
\end{equation}
The threshold on $n$ is uniform in
the primitive root and in the index
$h'$ of the opposite weight, at fixed
$\rho_0$.
\end{prop}
\begin{proof}
After restriction to the zero tuples
of \S\ref{syy09} one has
\begin{equation}\label{syzavg09}
       \sum_\lambda d_\lambda\phi_\lambda(a,b)
                              =I(p^{2h}ab).
\end{equation}
In fact the left side is $W_*(a,b)$ times
the Fourier coefficient of
\eqref{sywfour09} at $(W_i(a,b))_i$,
with the convention of zero for an
absent frequency. One may take a common
finite quotient for these characters
as $a,b$ vary, by \eqref{syyw09} and
boundedness of $p^{-h}R$. The finite
average computing the coefficient uses
\[
    W_*(a,b)\prod_i W_i(a,b)^{-k_i}
                 =\mathbf e\big(-p^{-2J}
                       \operatorname{Tr}(ab\,y(\mathbf k))\big).
\]
The parametrization $\mathbf k\mapsto
y(\mathbf k)$ identifies the average
with the translated probability measure
in the lemma because the $b_i$ are a
basis of $\mathfrak l$. This gives
\eqref{syzavg09} since $n=h+J$.

Write $a'=p^h a,\ b'=p^h b$ in $R$.
The condition of \eqref{syzint09}
is $a'b'\in a_0(1+\mathfrak l)$,
equivalent here to
$(a',b')\in\mathcal U_{a_0}$, since a
product in $R^\times$ has both factors
in $R^\times$. Thus for either $i=h$
or $i=n$ let
\[
    \Phi_i(a,b)=
       \frac{\mathbf1_{\mathcal U_{a_0}}(p^ia,p^ib)}
                   {\nu(p^ia)\nu(p^ib)}
\]
when both arguments are in $U$, and
use zero elsewhere. By
Propositions~\ref{syxnull09} and
\ref{syyf09}, the specialization of
$K^0$ is $\sum_\lambda d_\lambda j_r L_\lambda$.
Applying \eqref{syzavg09}, \eqref{syzint09}
and linearity of $\phi\mapsto[\phi]$, we get
\begin{align*}
  K^0(\eta')(t)
      &=\frac{p^{2JD}}{\det A_0}\,
            \epsilon_{\mathfrak l}\det B_{\mathfrak l}
                       \,p^{-nd}\mathcal G(\nu,a_0)\,Y_h,\\
 Y_i&=\mathcal V_r\left(P_B,\,
               [\Phi_i]\prod_{s=0,1}\prod_{\sigma\in\Sigma_s}
                                       V_\sigma^{-l_s}\right).
\end{align*}
For $Y_n$ replace each radius $r_i$
by $r_i^{1/q^J}$, admissible by
\eqref{sytrange09}. Dilation by $p^J$
corresponds to the $q^J$th power on
the perfected coordinates and takes
these discs into the original discs. The inverses are defined
on each indicated support by
\eqref{syrc09} since both parameters are
nonzero there.

Put $L_0=D+d=m(l_0+l_1)$. Pullback by
$p^J I_{2m}$ changes the polynomial by
$p^{-JL_0}$ by \eqref{syusub09}, and
the product of the inverse powers by
$p^{-JL_0}$ since each $V_\sigma$ is
multiplied by $p^J$. It takes $\Phi_h$
to $\Phi_n$. Hence $R[J]Y_h=p^{-2JL_0}Y_n$.
By \eqref{syug09}--\eqref{syutens09},
\[
  X_{01,n}(\mathbf1_{\mathcal U_{a_0}},\xi_{\eta',t})
                                     =p^{-2nL_0}Y_n .
\]
Here one power $p^{-nL_0}$ is outside
the vector formula and one comes from
the analytic numerator. Finally
$\det B_{\mathfrak l}=p^{2Jd}\det A_0$,
so the total exponent left over is
\[
              2JD+2Jd-nd-2JL_0+2nL_0=n(2D+d).
\]
This proves \eqref{syzpieceeq09}. The
bounds on $n$ used in the character
specialization and the trace calculation
are uniform as stated. The differentiation
argument in \S\ref{syy09} applies for
every finite order $D$ once these bounds
hold, without a uniform convergence
requirement as $D$ varies.
\end{proof}

\begin{thm}\label{syzall09}
Choose representatives $\mathcal T$
for $U^2/\mathcal U$. The array
\begin{equation}\label{syztensor09}
          K=\sum_{(u,v)\in\mathcal T}\Xi(uv)
                     (R^{(0)}_u\otimes R^{(1)}_v) K^1
\end{equation}
satisfies all hypotheses of
Theorem~\ref{syvextract09}, with
$c_{\eta',t}=p^{n(2D+d)}\mathcal G(\nu,a_0)$.
\end{thm}
\begin{proof}
The arrays $K^0,K^1$ have coefficients
in $D_C$ tending to zero off finite
sets with its norm by the proof of
Proposition~\ref{syxnull09}. Any of the
indicated operators on either block has
integral entries in the coefficient
ring, and its columns tend to zero
in their coordinate index by
Theorem~\ref{syjall09}. The same holds
for their tensor products since the
entries are products of the individual
entries. These columns also tend to
zero in the norm of $D_C$, by
\eqref{sywnorm09}, since convergence to
zero in the original coefficient ring
means divisibility by arbitrarily high
powers of $\varpi$. Their norms are
bounded by one. Thus the operators act
contractively on the corresponding
$c_0$ space over $D_C$ by completion
from finite linear combinations of the
coordinate vectors. The action commutes
with contractive specialization for
the same reason. Since $\Xi(uv)$ has
norm at most one and the sum is finite,
Lemma~\ref{sywnull09} proves
\eqref{syanull09}.

At either evaluation point $\Xi(uv)$ specializes to
$\xi_{\eta',t}(uv)$. Use
\eqref{syzpieceeq09} and the translation
rule after \eqref{syutens09}. The summed
test function is
\[
              (x,y)\longmapsto
          \sum_{(u,v)\in\mathcal T}
                   \mathbf1_{\mathcal U_{a_0}}(u x,v y)
                                     =\mathbf1_{U^2}(x,y),
\]
because a translate of $\mathcal U$
is one coset and $U^2$ is abelian.
All terms have the same nonzero scalar,
giving exactly \eqref{syvten09}.
\end{proof}

For any other ordered
$F_0$-basis of $F$ write $C'$ for the
matrix whose columns express it in the
order basis. The local coordinate
column in the old basis is $C'$ times
the new one. Replace $K$ by its pullback
under $C'$ on each block. The preceding
norm and specialization argument still
applies, and \eqref{syusub09} gives the
same result with the new data. In fact
the new $B_s$ is $B_s\sigma_s(C')$,
giving exactly the polynomial rule
including the determinant, and the
$Y_{s,\sigma}$ pull back with the new
basis coefficients by semilinearity.
All evaluations now use the new coordinates.
Thus neither integrality of a previously
specified basis nor compatibility of
the various order bases with a common
global basis is needed.

\subsection{The ideal class identity}
\sectionopening{In this subsection, we compute the ideal class sum at the inert prime (Theorem~\ref{syzclass09}).}

\begin{thm}\label{syzclass09}
Take $p\ge7$ inert in the imaginary
quadratic field $E_0$ and a number
field $E$ containing $E_0$ and $\mu_p$.
Take $\sigma_0$, a sufficiently divisible
even $k\ge20$, the character of
Proposition~\ref{sxnone09} and the characters
\eqref{sxnchi09} of \S\ref{sxn09}.
Use the tame places and test functions of
\S\ref{sxt09}, including the extra prime,
and the coefficient ring of \S\ref{syo09}.
Choose the torsion indices as there and
the additive character of \S\ref{syb09}
once for all places. Take
$P_0$ from \eqref{syrperiod09} and
$\Omega$ from \eqref{syoomega09}. Then
there are integral local families
\eqref{sypfam09} and class distributions
$\Theta_S\in B_{\mathcal O}(C_S)$ as in
Theorem~\ref{sypclass09}. For all its
moduli and characters the ideal class
calculation \eqref{sxoclass09}--\eqref{sxotate09}
holds with $U=1$ and with \eqref{syplam09}.
In particular,
\begin{equation}\label{syzmain09}
   \lambda_{n,\chi}Q_\tau(\zeta-1)
                   \Theta_S(\psi\tau)(\zeta-1)
              =(c_S d_S)^{-1}\Gamma_k L_S(\chi)
\end{equation}
for every fixed $\tau$, all sufficiently
large $n$ and every primitive $\zeta$
at that level.
\end{thm}
\begin{proof}
Use Theorem~\ref{syzall09} independently
at every $v\mid p$, with the basis change
just explained if necessary. By
Theorem~\ref{syvextract09} we have
\eqref{syanull09} and \eqref{sypint09}
at all these places, using only the
single choice of contraction at each.
Apply Theorem~\ref{sypclass09}. In
particular the terms of \eqref{sxoclass09}
converge on a common outer annulus, since
$U=1$ and the sum is finite. Division
by the positive integer $w$ in the
coefficient field gives this convergence
for the left distribution too. Multiply
the evaluated sum by
$\lambda_{n,\chi}Q_\tau(\zeta-1)d_S$,
apply the other three identities and
cancel $w$ in characteristic zero to
obtain \eqref{syzmain09}.
\end{proof}

This proves the class calculation for a
constructed distribution. It does not
identify that distribution with a
previously specified operator or give
\eqref{sxodet09} for the actual relative
determinant. In particular
\eqref{syzpieceeq09} fixes a scalar
for the tensor at positive weights.
Passing to one side by contraction
does not fix a primitive normalization
of that side.

\section{A lower bound from an interior zero}\label{sza09}

We next strengthen the construction
by proving that the tensor has a unit
coordinate. The first step is a lower
bound on one of the summands before
translating to all the units.

\subsection{An elementary determinant bound}

Use the fractional Laurent algebras
of \S\ref{syt09} over $\C_p$. In
addition to the weighted Gauss norm,
for $m\in M_r$ write
$|m|_-=\|j_r m\|$ for the supremum of
the ordinary absolute values of its
strictly negative coefficients. Here
all radii are less than one. For a
regular series $G$ with integral
coefficients we have
\begin{equation}\label{szacontr09}
                   |Gm|_-\le |m|_- .
\end{equation}
Indeed for a polynomial the negative
coefficients are sums of shifted negative
coefficients with integral multipliers,
and truncation converges in the weighted
norm. That norm controls $|\ |_-$. Pass
to the limit using continuity of the
module action in the weighted norm.

\begin{lem}\label{szabr09}
Let $h=(h_i)_{i=1}^d$ be a list in
$\mathcal A_r^+$ with integral coefficients,
and suppose there is a matrix $c$ as in
\eqref{syxrows09} over $\C_p$ at these
radii. Suppose further that $h$ vanishes
at a point $x$ strictly inside every
radius, with compatible roots for each
coordinate. Then
\[
                       |[h]_{\rm res}|_-\ge1 .
\]
The same is true after multiplication
by any regular series with regular inverse,
both having integral coefficients.
\end{lem}
\begin{proof}
The last assertion follows from
\eqref{szacontr09} applied in both
directions. Choose $C\ge1$ bounding
the weighted norms of the entries
of $c$. Approximate the $h_i$ by
polynomials in the nonnegative fractional
powers with their integral coefficients,
to within strictly less than $C^{-d-1}$.
Subtract the value of each polynomial
at $x$. This leaves the same strict
error bound by contractivity of
evaluation and $h_i(x)=0$. Denote the
new list by $v$. Each $(cv)_i$ differs
from one by norm strictly less than
$C^{-d}$, and is regular in the other
variables. Dividing each row of $c$
by its corresponding $(cv)_i$ gives
inverse rows for $v$ by geometric
inversion. The determinant changes by
norm strictly less than one since the
old determinant has norm at most $C^d$
and the product of the row multipliers
differs from one by norm strictly less
than $C^{-d}$. Consequently
\[
                    |[v]_{\rm res}-[h]_{\rm res}|_-<1 .
\]

Take $b=p^{-k}$ so that each $v_i$ is
an ordinary polynomial in the $X_j^b$.
Since these polynomials vanish at $x$,
subtracting one coordinate at a time
gives $v=B w$ with
$w_j=X_j^b-x_j^b$ and $B$ a matrix of
polynomials with integral coefficients.
By Lemma~\ref{syxlaw09},
$[w]_{\rm res}=\det B[v]_{\rm res}$.
But $[w]_{\rm res}$ has coefficient one
at exponent $(-b,\ldots,-b)$ by the
diagonal inverse rows
\[
         (X_j^b-x_j^b)^{-1}=
              X_j^{-b}\sum_{a\ge0}
                              (x_j^b X_j^{-b})^a .
\]
These converge by strict interiority.
Equation \eqref{szacontr09} proves
$|[v]_{\rm res}|_-\ge1$, giving the
claim for $h$.
\end{proof}

\subsection{Parallel weight one}

For a unit $x\in\Z_p^\times$ let
$\delta(x)$ be the $(p-1)$st root of
unity with the same residue as $x$.
For the rest of this section take
\[
 \begin{split}
        t_n&=\zeta_{2n}-1,\qquad a_0=1,\\
        \eta_*(i(u))&=
                 \Nm_{F/\Q_p}(u)/\delta(\Nm_{F/\Q_p}(u)),\\
        \nu_n(u)&=\delta(\Nm_{F/\Q_p}(u))^{-1}
                                     \zeta_{2n}^{L(u)},\\
        \xi_n&=\xi_{\eta_*,t_n}=\nu_n\omega_0\omega_1
                                          \qquad (u\in U).
 \end{split}
\]
This character $\eta_*$ on $H$ is well
defined since the norm of a residue
root of unity is a residue root of
unity in $\Z_p^\times$. It takes values
in $1+p\Z_p$, so the specialization is
contractive for $n$ sufficiently large
as in \S\ref{syw09}. We have $D=0$.

The evaluation \eqref{syzpieceeq09}
holds at these evaluation points as well, with
$\mathcal U_{a_0}=\mathcal U$. Indeed
on $1+\mathfrak l$ the residue factor
of $\nu_n$ is one, so
Lemma~\ref{sywfreq09} is exactly the
case of trivial $\rho_0$ and $t=t_n$.
The proof of Proposition~\ref{syyf09}
uses just that bound, the radii and the
description of $\xi$ with the given
weights. Lemma~\ref{syzphase09} applies
because the residue factor is a character
trivial on all principal units, the only
property of the fixed character needed
besides multiplicativity and local
constancy. Thus the proof of
Proposition~\ref{syzpiece09} applies
unchanged.

\begin{prop}\label{szacell09}
For each $a\ge2$ and all sufficiently
large $J$ in \S\ref{syw09}, at every
sufficiently large $n$ we have
\begin{equation}\label{szacellval09}
 \big\| p^{nd}\mathcal G(\nu_n,1)
                  X_{01,n}(\mathbf1_{\mathcal U},\xi_n)\big\|\ge1 .
\end{equation}
\end{prop}
\begin{proof}
At the specialization under consideration
$f_*(\mathbf k)$ is exactly
$\zeta_{2n}^{L(y(\mathbf k))}$. Choose
an integer $A\ge2$ such that
$M'=p^A>p(d+1)$. With $c$ as in the proof of
Lemma~\ref{sywdiffl09}, take $J\ge c+A$
as well as the bounds there. The same
proof of \eqref{sywlog09} gives
\[
         L(d_{J'})-\delta_{J'}\in p^{2J+Al}\Z_p
                         \qquad (l=|J'|\ge1).
\]
For $l\ge2$ this follows from
$(2J-c)l\ge2J+Al$, and for $l=1$
from $2(2J-c)\ge2J+A$. Thus
\[
      \left|\zeta_{2n}^{L(d_{J'})-\delta_{J'}}-1\right|
               \le t_0^{p^{Al}}\le t_0^{M'l}
                        \qquad (t_0=|t_n|^{p^{2J}}).
\]
Indeed if the exponent is divisible by
$p^{2n}$ the difference is zero, and
otherwise use the cyclotomic absolute
value in \eqref{syyval09}. Now
$p^{Al}\ge p^A l$ by induction. Repeating
the subset expansion at the end of the
proof of Lemma~\ref{sywdiffl09} gives
the improved bound $t_0^{M'|\alpha|}$
for the specialized centered differences.
This improvement is needed only here,
so the original ring $D_C$ suffices.

Consequently in \eqref{syxarray09} all
terms with $\alpha\ne0$ together have
weighted norm at most
\[
                 t_0^{M'-p(d+1)}<1
\]
after specialization by \eqref{syxbound09}.
The term $\alpha=0$ is $g\det c$.
The series $g$ and its inverse have
integral coefficients since each
factor is a pairing with inverse given
by negating one argument. Also the specialized
$W_i-z_{*,i}'$ have integral coefficients.
They have a common zero strictly inside
the radii of \eqref{syyval09}. Take
the parameters $(p^{-h},p^{-h})$,
$h=n-J$, in \S\ref{syy09}, using
\eqref{sytrange09} for strict inclusion.
By \eqref{syyw09} the values of $W_i$ are
\[
           \mathbf e(p^{-2n}\operatorname{Tr}(b_i))
                =\zeta_{2n}^{\operatorname{Tr}(b_i)}
                = z_{*,i}'
\]
by \eqref{sywtrace09}. Lemma~\ref{szabr09}
therefore gives the lower bound one on
the negative coefficients of the term
$\alpha=0$ in supremum norm. The remaining
terms cannot reduce this norm. The
permutation $R[J]$ and the factor
$\epsilon_{\mathfrak l}^{-1}$ preserve it,
so the proposition follows from
\eqref{syzpieceeq09}.
\end{proof}

This also proves \eqref{szacellval09}
for every translate of $\mathcal U$ by
the unit character and the isometric
pullbacks in \eqref{syutr09}. It holds
in any fixed ordered basis, since the
basis change after Theorem~\ref{syzall09}
is isometric.

\section{Primitivity of the local tensor}\label{szb09}

In this section we use the parallel
weight one specialization of
\S\ref{sza09}. We show that the lower
bound on small subgroups detects
arbitrary test functions invariant under the
central action used in forming the
tensor. The point is to cut a test function
into small pieces without losing a
power of $p$ to a Fourier denominator.

\subsection{Upper bounds and a seminorm}

Write $Z$ for the subgroup
\[
       \{(z,z^{-1}):z\in O_0^\times\}\subset U^2
\]
in this section, and call a function
$\phi$ on $U^2$ invariant if
$\phi(wz)=\phi(w)$ for all $w\in U^2$
and $z\in Z$. We have $Z\subset\mathcal U$
for each $\mathcal U$ in \eqref{sywtile09}.
Moreover each locally
constant invariant function is constant
on the cosets of such a $\mathcal U$
for all sufficiently large $a$ followed
by sufficiently large $J$. To see this,
first choose a common depth $a$ at
which the function is invariant under
$(1+p^a O)^2$, by compactness. In
$\mathcal U$ one can write
$x=z u$ with $z\in O_0^\times$ and
$u\in1+p^a O$. Then $y\in z^{-1}(1+p^a O)$
since $xy\in1+\mathfrak l\subset1+p^a O$.
This proves the assertion.

For a locally constant invariant
$\C_p$-valued $f$ define
\[
       T_n(f)=p^{nd}\mathcal G(\nu_n,1)
                      X_{01,n}(f,\xi_n),\qquad
       N(f)=\limsup_{n\to\infty}\|T_n(f)\|.
\]
We claim that
\begin{equation}\label{szbupper09}
       N(f)\le\|f\|_\infty,\qquad
       N(\mathbf1_W)=1
\end{equation}
for every coset $W$ of $\mathcal U$
with $J$ sufficiently large for the
chosen $a$.

Indeed for any array satisfying
\eqref{syanull09} with constants $c,m_0$,
Lemma~\ref{syaev09} bounds the specialized
norm at $\eta_*,t_n$ by $|t_n|^{-m_0}$
for large $n$. Hence its upper limit
is at most one. Moreover if every entry
is a nonunit in $B_{\mathcal O}(H)$
then it is at most $|\varpi|<1$.
For in the expansion used for
\eqref{syanull09} the coefficient $b_0$
must then lie in $I$ by the residue
description after \eqref{syacomp09}.
Thus its specialized norm is at most
$|\varpi|$. The terms with $l\ge1$
are bounded by
$|t_n|^{-m_0}(|\varpi||t_n|^{-c})^l$,
so the whole norm is at most
$|\varpi||t_n|^{-m_0-c}$.

For $W=\mathcal U$, apply the first
bound to $K^1$ using \eqref{syzpieceeq09}
at the evaluation points of \S\ref{sza09} and apply
Proposition~\ref{szacell09} for the
opposite inequality. For the translates
use the isometries in \eqref{syutr09}
and $|\xi_n(u)|=1$. Every locally
constant invariant $f$ is a finite
linear combination on a single such
partition, giving \eqref{szbupper09}.
In particular $N$ is finite. Linearity
of each $T_n$ gives homogeneity under
$\C_p$-scalars and the ultrametric
triangle inequality for $N$.

\subsection{Multiplication by additive characters}

Use one fixed ordered $F_0$-basis and
denote by $x_i(u)$ the coordinates
of $u\in F$. For a matrix
$\Gamma\in M_m(F_0)$ write
\[
          y_\Gamma(u,v)=
          \operatorname{Tr}_0\left(\sum_{i,j}
                      \Gamma_{ij}x_i(u)x_j(v)\right)
                       \qquad ((u,v)\in U^2).
\]
These continuous functions are invariant.
For every $b\in\Q_p$ we have
\begin{equation}\label{szbinv09}
         N\big(\mathbf e(b\,y_\Gamma)f\big)=N(f).
\end{equation}
In fact
$\|T_n(\mathbf e(b\,y_\Gamma)f)\|=\|T_n(f)\|$
for each $n$.
Take radii containing the support in
the parameter space for \eqref{syutens09}
and form the multiplier
\[
     G=\prod_{i,j}\mathcal W\big(
               (p^{2n}b\Gamma_{ij})\cdot X_{0,i},X_{1,j}\big).
\]
It and its inverse have integral
coefficients and are regular in all
variables. Its logarithm belongs to
$I_Z$ in the notation of \S\ref{syu09}
by \eqref{syrzx09} and semilinearity.
Since $D=0$, the numerator is taken
modulo $I_Z$. Thus $G$ there is exactly
the locally constant factor with its
specified values on the zero tuples
by Lemma~\ref{sysroot09}. At parameters
$(p^{-n}u,p^{-n}v)$ the value is
$\mathbf e(b\,y_\Gamma(u,v))$ by
\eqref{syrpsi09}. Multiplying the numerator
by $G$ has the same effect before $j_r$
as multiplying the residue class itself
by $G$, by \eqref{syup09}. Now
\eqref{szacontr09} for $G$ and its inverse
gives the equality.

For $(u,v),(u',v')\in U^2$, if
$y_\Gamma(u,v)=y_\Gamma(u',v')$ for
all $\Gamma$ then $(u',v')\in(u,v)Z$.
Indeed equality of all these
traces for two pairs gives equality of
the matrices $x(u)x(v)^t$ by the
nondegenerate trace pairing on $F_0$.
Neither column in either pair is zero.
By comparing a nonzero column of the
matrices, then a nonzero row, the two
pairs of factors differ by scalars
$z,z^{-1}$ with $z\in F_0^\times$.
As both entries of each pair are units
in $F$, $z$ belongs to $O_0^\times$.
It suffices to use finitely many of
the $y_\Gamma$, by taking a basis of
the matrix space over $\Q_p$. Multiply
them by sufficiently large powers of
$p$ so they take values in $\Z_p$,
which preserves separation.

\subsection{Cutting by successive digits}

We prove that for invariant $f$ and
locally constant invariant indicators
$\mathbf1_W$,
\begin{equation}\label{szbcut09}
   \|f\|_\infty\le1,\quad N(f)<1
                       \quad\Longrightarrow\quad
                        N(f\mathbf1_W)<1 .
\end{equation}
Let $y$ be any of the integral forms
just chosen. Suppose first that the
support of $f$ is contained in
$y\equiv a\bmod p^k$ for $a\in\Z_p$,
$k\ge0$. We will cut by one more digit,
say $y\equiv a+p^k b_0\bmod p^{k+1}$
with $0\le b_0<p$. For $r\ge1$ set
\[
           \pi_r=\zeta_r-1,\qquad
           B=\frac{\mathbf e(p^{-r-k}
                           (y-a-p^k b_0))-1}{\pi_r}.
\]
Although $B$ may have norm greater
than one off the support, on the support
it is integral and reduces to
$p^{-k}(y-a)-b_0$ modulo the maximal
ideal of $\mathcal O_{\C_p}$. Indeed
for $x\in\Z_p$ the quotient
$(\zeta_r^x-1)/(\zeta_r-1)$ has reduction
$x\bmod p$ by the finite geometric sum
applied to an integer representative
of $x\bmod p^r$.
Hence $1-B^{p-1}$ on the support is
congruent to the desired indicator.
Both are locally constant with finite
range. Thus after multiplication by
$f$ the difference has supremum strictly
less than one, and also $N$ strictly
less than one by \eqref{szbupper09}.

On the other hand
\[
             N(f(1-B^{p-1}))
                      \le |\pi_r|^{-(p-1)} N(f)
\]
by \eqref{szbinv09} and the binomial
formula. Choose $r$ large enough for
this to be strictly less than one,
possible since $|\pi_r|\to1$. This
proves the cut by one further digit
and retains the hypotheses for the
new restricted function. Starting at
$k=0$ and iterating for each form gives
the result for any cell defined by
residues of all the forms to a fixed
precision.

Every clopen invariant $W$ is a union
of such cells. The images of $W$ and
its complement under the finite tuple
of forms are disjoint compact subsets
of a finite product of $\Z_p$ by
separation of orbits. If both are
nonempty they have positive distance
by compactness. Thus residue cells
to a common sufficiently high precision
separate them. Taking the finite sum
proves \eqref{szbcut09}.

\begin{thm}\label{szbisom09}
For every locally constant invariant
$f:U^2\to\C_p$ we have
\[
                            N(f)=\|f\|_\infty .
\]
Moreover $\|T_n(f)\|$ converges to
this common value. In particular
the tensor of Theorem~\ref{syzall09} has a unit entry
in $B_{\mathcal O}(H)$.
\end{thm}
\begin{proof}
For nonzero $f$ divide by a value of
maximal absolute value. With this
normalization assume $N(f)<1$. Take
a partition as in \eqref{szbupper09}
on which $f$ is constant. For a coset
$W$ where the value is one, the lower
bound in \eqref{szbupper09} contradicts
\eqref{szbcut09}. This proves equality,
including the immediate case $f=0$.
The same proof works with the upper
limit along any infinite subsequence,
since \eqref{szacellval09} holds at
every sufficiently large $n$. A failure
of convergence would give a subsequence
with a different upper limit, proving
the convergence assertion.
At $\eta_*,t_n$ the tensor of
Theorem~\ref{syzall09} specializes for
large $n$ to $T_n(\mathbf1_{U^2})$,
by the same translation formula as
before. If every entry were a nonunit
the stronger upper bound following
\eqref{szbupper09} would give
$N(\mathbf1_{U^2})\le|\varpi|<1$.
\end{proof}

More generally, for invariant locally
constant $f$ with values in $\mathcal O$
choose a subgroup $\mathcal U$ as above
on whose cosets $f$ is constant and set
\begin{equation}\label{szbgen09}
 K(f)=\sum_{(u,v)\in\mathcal T}
           f(u^{-1},v^{-1})\,\Xi(uv)
                (R^{(0)}_u\otimes R^{(1)}_v) K^1 .
\end{equation}
At the evaluation points of \S\ref{syv09} one gets
\begin{equation}\label{szbshift09}
  K(f)(\eta')(t)=p^{n(2D+d)}\mathcal G(\nu,a_0)
            X_{01,n}\big(f(a_0^{-1}\,\cdot,\cdot),\xi_{\eta',t}\big).
\end{equation}
Indeed the term supported after
translation on $(u^{-1},v^{-1})\mathcal U_{a_0}$
has the value of $f$ at the corresponding
representative of $(u^{-1},v^{-1})\mathcal U$.
The same statement at $\eta_*,t_n$
gives $T_n(f)$. Hence $K(f)$ has at
least one unit coordinate whenever
$f$ takes a unit value. The assertion
is independent of which sufficiently
fine partition is used. We next verify
the stronger independence of the
interpolating array itself.

\section{Splitting the two local factors}\label{szc09}

We may now normalize the local vectors
by a unit entry, while retaining
simultaneous control of the two sides
at positive weights.

\subsection{Separation and inversion}

For this section let $B=B_{\mathcal O}(H)$,
and write $B^\dagger=\bigcup_{C\ge1}D_C$
with the notation of \S\ref{syw09}.
The inclusion $D_C\subset D_{C'}$
for $C'\ge C$ decreases norms at
each fixed $\rho$. Thus every finite
list of arrays satisfying
\eqref{syanull09} has entries in a
common $D_C$ tending to zero off finite
sets in their respective indices, by
Lemma~\ref{sywnull09}.

\begin{lem}\label{szcunit09}
If $b\in B^\dagger$ is a unit of $B$,
its inverse belongs to $B^\dagger$.
An element of $B^\dagger$ vanishing
at all evaluation points of the first kind of
\S\ref{syv09}, for each finite twist
and all sufficiently large $n$ and
all primitive roots at that level,
is zero. The same is true at the
unshifted evaluation points $\eta=(\psi_v|_H)\rho_0$,
$t=\zeta-1$ with all these finite twists.
\end{lem}
\begin{proof}
In the first case expand $b=\sum b_j z^j$
as in \S\ref{syw09}. Let $l$ be the
least index at which $b_l$ has nonzero
image modulo $I_0$. This exists by
the unit criterion after \eqref{syacomp09}
and the coefficient decay at the negative
end. The coefficient $b_l$ is a unit
in $\Lambda$, by $I_0$-adic completeness
and the residue field description.
For a sufficiently large $C'$ we have
$j+C'w(b_j)>l$ at all $j<l$. Indeed
this already holds off a finite set
for one $C$ with $b\in D_C$, and each
of the finitely many remaining terms
has $w(b_j)\ge1$. Thus
$b_l^{-1}z^{-l}b-1$ has norm strictly
less than one in $D_{C'}$ and geometric
inversion proves the claim.

For separation evaluate at a fixed
$\eta$ first, getting a Laurent series
convergent on an outer annulus by
\S\ref{syw09}. At the evaluation points of the first kind its
zeros include the points
$\zeta\exp(p(p-1))-1$. For large
$n$ they have the same norms as
$\zeta-1$. They are distinct and at
each level their norms have product
$p^{-1}$. Thus Lemma~\ref{sxmann09}
gives zero, also for the unshifted
evaluation points by the same argument. Now at
each Laurent coefficient of the
original element multiply the group
measure by $\psi_v|_H$. Its evaluations
at all finite order characters vanish.
Project to each finite quotient and
use Fourier inversion in characteristic
zero as in \S\ref{syb09}. This proves
zero at each coefficient, since the
twist is invertible.
\end{proof}

In particular \eqref{szbgen09} does
not depend on the auxiliary order,
lattice, representatives or inverse
rows for a fixed evaluation point and prescribed
bases. Indeed all its entries are in
$B^\dagger$ and the right side of
\eqref{szbshift09} at the evaluation points of the first kind
is independent of these choices. We
may always compare at a common higher
threshold. It also follows by taking
a common partition that $K(f)$ is
$\mathcal O$-linear on locally constant
invariant test functions with values in
$\mathcal O$. Translation by
$(u,v)\in U^2$ in the test function gives
$\Xi(uv)(R^{(0)}_u\otimes R^{(1)}_v)$
on $K(f)$, by the same separation and
\eqref{syutr09}.

\subsection{A normalized column and its companion}

Write $K=K(\mathbf1_{U^2})$ and choose
$\alpha_*,\beta_*$ for which
$b=K_{\alpha_*,\beta_*}$ is a unit
of $B$ by Theorem~\ref{szbisom09}.
Set
\begin{equation}\label{szcfac09}
      A^+_\alpha=b^{-1}K_{\alpha,\beta_*},
           \qquad A^-_\beta=K_{\alpha_*,\beta}.
\end{equation}
In particular $A^+_{\alpha_*}=1$,
$A^-_{\beta_*}=b$.

\begin{thm}\label{szcsplit09}
Both families in \eqref{szcfac09}
satisfy \eqref{syanull09} and
\[
                         K=A^+\otimes A^- .
\]
At each of the two sets of evaluation points in
\S\ref{syv09} and at the parallel
weight one evaluation points of \S\ref{sza09},
for all sufficiently large $n$ there
are scalars $u_+,u_-$ for which
\begin{align}
  u_+ A^+(\eta')(t)&=X_{0,n}(\mathbf1_U,\xi_{\eta',t}),
       &u_- A^-(\eta')(t)&=X_{1,n}(\mathbf1_U,\xi_{\eta',t}),
                                                   \label{szcboth09}\\
         u_+ u_-&=\big(p^{n(2D+d)}
                          \mathcal G(\nu,a_0)\big)^{-1}.
                                                   \label{szcprod09}
\end{align}
For the weight one evaluation points one may also
replace $\zeta_{2n}$ throughout the
definitions of $t_n,\nu_n$ by any
primitive root of the same order, using
the corresponding $a_0$ in \eqref{szcprod09}.
The family $A^+$ satisfies \eqref{sypint09}
with
\begin{equation}\label{szcscalar09}
        u_{v,n,\eta,\zeta}=(X_{v,n,\eta,\zeta})_{\alpha_*}
                                    \ne0 .
\end{equation}
\end{thm}
\begin{proof}
All minors of size two of $K$ vanish
at the evaluation points of the first kind by Theorem~\ref{syzall09}
and \eqref{syutens09}. They are therefore
zero in $B$ by Lemma~\ref{szcunit09}.
Using the minor through
$(\alpha_*,\beta_*)$ proves the displayed
factorization directly over $B$, even
if $H$ has torsion.
By the same lemma and \S\ref{syw09} one
can use a common $D_{C'}$ for the entries
of $K$ and $b^{-1}$ with the array
tending to zero off finite subsets.
Multiplication by $b^{-1}$ preserves
this convergence and gives the required
\eqref{syanull09}.

At each evaluation point in the theorem, evaluation
in this common ring is contractive for
large $n$, uniformly in the primitive
root and, for the evaluation points of the second kind, the
opposite weight index. Thus the
specialization of $b$ is nonzero.
At parallel weight one the evaluation
of $K$ was obtained in the proof of
Theorem~\ref{szbisom09}. For arbitrary
primitive roots the proof of
\eqref{syzpieceeq09} there still works
with the general $a_0$, since it uses
only the estimate of Lemma~\ref{sywfreq09}
and the stated description of $\nu_n$.
The argument requiring $a_0=1$ in
Proposition~\ref{szacell09} was for the
lower bound alone. Translate and sum
as in Theorem~\ref{syzall09} to get
the same evaluation rule for the whole
tensor. That theorem already gives
the rule in both other cases.

Write the two classical columns as
$X_+,X_-$ and the common tensor
scalar as $c=p^{n(2D+d)}\mathcal G(\nu,a_0)$.
Then
\[
             b(\eta')(t)=c\,(X_+)_{\alpha_*}(X_-)_{\beta_*}
                                                    \ne0 .
\]
Taking $u_+=(X_+)_{\alpha_*}$ and
$u_-=(c\,u_+)^{-1}$ gives
\eqref{szcboth09}--\eqref{szcprod09}
by the definitions of the two families.
Finally use the evaluation points of the second kind and let
the opposite weight index tend to
infinity for each sufficiently large
$n$ and each primitive $\zeta$.
Proposition~\ref{syucontinuity09}
gives convergence of the first
classical vector to $X_{v,n,\eta,\zeta}$,
including convergence of its
$\alpha_*$ entry. The argument on
continuity in \S\ref{syv09} applies
to every entry of $A^+$. The limit of
the first equality of \eqref{szcboth09}
is thus
\[
       (X_{v,n,\eta,\zeta})_{\alpha_*}
           A^+(\eta)(\zeta-1)=X_{v,n,\eta,\zeta}.
\]
The right side is nonzero by
Lemma~\ref{sypeig09}, so its indicated
coordinate must be nonzero. This proves
\eqref{szcscalar09}.
\end{proof}

\subsection{Effect of the choice of normalization}

We compare the choices of local families in Theorem~\ref{syzclass09} under the normalization of Corollary~\ref{szcclass09}.
Call a family primitive here if it
has at least one unit entry in $B$.

\begin{cor}\label{szcclass09}
In Theorem~\ref{syzclass09} one can
use primitive local families with
\eqref{szcscalar09}. More generally
any two primitive families $A_v,A'_v$
satisfying \eqref{syanull09} and
\eqref{sypint09} in the same model
differ by a unique multiplier
$e_v\in B^\dagger$ invertible in
$B^\dagger$. Use $A'_v=e_v A_v$.
For the resulting ideal class
calculations with identical global data
apart from these families, let $e$
denote the product of the $e_v$ mapped
to $B_{\mathcal O}(H_X)$ by the local
inclusions. Then for every modulus
\begin{equation}\label{szcchange09}
                        \Theta'_S=J_S(e)\Theta_S .
\end{equation}
\end{cor}
\begin{proof}
Use $A_v=A^+$ by Theorem~\ref{szcsplit09}
and apply Theorem~\ref{sypclass09}.
For two primitive choices the minors of
the two columns vanish at all sufficiently
high unshifted evaluation points by \eqref{sypint09},
hence in $B$ by Lemma~\ref{szcunit09}.
Choose a unit index $\alpha$ of $A_v$
and $\beta$ of $A'_v$. The equality
\[
             A'_{v,\alpha} A_{v,\beta}
                                = A_{v,\alpha} A'_{v,\beta}
\]
shows that $A'_{v,\alpha}$ is a unit,
and $e_v=A'_{v,\alpha}/A_{v,\alpha}$
works in every coordinate by the minor
equations. Inversion is allowed in
$B^\dagger$ by Lemma~\ref{szcunit09}.
The unit index also proves uniqueness.

The local inclusions and pushforward
preserve the expansions $\mathcal B(c,m)$
since they preserve the respective
augmentation filtrations. Thus after
evaluation at $\psi\tau$, $J_S(e)$
and its inverse converge on a common
outer annulus by Lemma~\ref{syaev09}.
Using the two interpolation identities
at all the places over $p$ gives
\[
       \lambda'_{n,\chi}\, J_S(e)(\psi\tau)(\zeta-1)
                                =\lambda_{n,\chi}.
\]
Equation \eqref{syzmain09} for both
choices therefore gives \eqref{szcchange09}
at these evaluation points. Indeed $Q_\tau(\zeta-1)$
is nonzero there since $L_S(\chi)\ne0$
by \S\ref{sxn09}. For each $\tau$, all
terms of the proposed identity converge
on an outer annulus by the proof of
Theorem~\ref{syzclass09} and the preceding
bound. Apply Lemma~\ref{sxmann09} and
Fourier inversion on $C_S$ after twisting
by $\psi$, as in Lemma~\ref{szcunit09}.
This proves the identity in the original
coefficient ring.
\end{proof}

Primitivity in this result is essential.
Multiplying a single family by $p$ and
dividing its scalar by $p$ preserves
\eqref{sypint09} and \eqref{syanull09}.
It multiplies $\Theta_S$ by $p$, as seen
from \eqref{syzmain09} and the same
separation argument. The new family has
no unit coordinate. Moreover for any
unit $u$ the difference $u-p$ is a unit,
so $u\Theta_S=p\Theta_S$ would contradict
$\Theta_S\ne0$ from \eqref{syzmain09}.

If the determinant comparison
\eqref{sxodet09} holds for one primitive
choice, it holds for the other with
$\beta'=e\beta$. Indeed the evaluated
series $R_\tau$ acquires the factor
$J_S(e)(\psi\tau)$, which converges
on an outer annulus and compensates
exactly for the change of $\lambda_{n,\chi}$.
This transfers a given comparison.
The existence of the comparison is a
separate arithmetic question.

\paperpart{Rank one: determinants, units and periods}\label{part:determinants}
\section{Local volume and exterior coordinates}\label{szd09}

We turn to the determinant side of the
comparison. We will separate three
issues. First there is an integral
determinant identity on local cocycles.
Next one must realize certain minors
by bounded linear forms evaluated on
the classical vectors. Finally one
must compare a global volume with the
partial $L$-value. We prove the first
identity and reduce the local choice of
equations to a precise criterion on the
minors.

\subsection{A volume over the local group ring}

Keep $F=E_v$, $d=[F:\Q_p]=2m$ with
$v\mid p$, and $\mu_p\subset F$.
Write $P$ for the maximal pro-$p$
quotient of the absolute Galois group
of $F$, $C=P^{\rm ab}$ for its abelianization,
and $\pi:P\to C$ for the quotient.
Here $C$ is the group previously denoted
by $H_v$, containing the group $H=i(U)$
of the preceding sections. Use
\[
   A^0=\Z_p[[C]],\quad A=\mathcal O[[z]][[C]],
     \quad B=B_{\mathcal O}(C),\quad
   s^0(g)=[\pi(g)]\quad(g\in P).
\]
Use also $B^\dagger=\bigcup_{C'\ge1}
D_{C'}$ with $C$ as the group in
\S\ref{syw09}, so $A\subset B^\dagger$.
The coefficient ring $\mathcal O$ is
as in \S\ref{syo09}. We may work over
the same ring throughout after including
the integers in a finite extension of
its fraction field, with the induced
valuation. Put
\begin{equation}\label{szdtw09}
  \operatorname{tw}:\mathcal O[[C]]\longrightarrow A,
               \qquad [x]\longmapsto(1+z)^{\ell(x)}[x].
\end{equation}
On each discrete quotient
$((\mathcal O/\varpi^b)[z]/(z^a))[C/V]$
with $V$ open, interpreted as a group
ring over the truncated polynomial
ring, the group character on the right
has finite image by compactness and
continuity. It has open kernel there,
so gives a map on each such quotient
of the target and hence into the
inverse limit.
Use $\ell$ as in \S\ref{syb09} and put
$s=\operatorname{tw}\circ s^0$. At a
continuous character $\eta$ of $C$
with values in the integers of a
complete discretely valued extension
and $t=\zeta-1$, evaluation of a twisted
measure equals evaluation of the
original at
\[
                 \chi(x)=\eta(x)\zeta^{\ell(x)}
                                      \qquad(x\in C).
\]
Indeed this holds on group elements
by the binomial formula, hence on
the completed ring by continuity.
Use $\chi$ also for its pullbacks to
$P$ and to $F^\times$ by geometric
reciprocity, so $\chi(p)$ in a local
formula means the value at the field
element $p$.

Apply Proposition~\ref{sxgloc09} to
$s^0$ with
$\beta([\pi(g)])=(1+z)^{\ell(g)}$
over $\mathbf F_p$. This map is
continuous local, and $\beta s^0$ is
nontrivial by the infinite cyclotomic
image. Choose the $d+2$ generators
and the single relation row $L$ as
there. For an ordered list of $d+1$
linear combinations of evaluations of
cocycles use the alternating form
\begin{equation}\label{szdvol09}
      \mathcal D(r_0,\ldots,r_d)
                      =\det\begin{pmatrix}
                               L\\r_0\\ \vdots\\r_d
                            \end{pmatrix}
\end{equation}
in generator coordinates. The evaluation
rows before taking linear combinations
are over $A^0$. We allow base change,
including \eqref{szdtw09}, on the
relation and all evaluation rows, and
then linear combinations over the new
ring. The definition is independent of
the lifts of the evaluations by the
row calculation in \S\ref{sxg09}.

Choose $g_0$ with $\ell(g_0)\ne0$,
put $r_*=\operatorname{ev}_{g_0}$ and
$\tau=s-1$, the coboundary of one. Use
$\lambda_1,\ldots,\lambda_d$ given by
a maximal independent list modulo the
residue ideal among the evaluations at
the commutators $[g_0,g_j]$ with the
generators. Such a list exists by the
proof of Theorem~\ref{sxgexist09}. We
have $\lambda_i(\tau)=0$ and
$\tau(g_0)$ is a unit in $B^\dagger$ by
Lemma~\ref{szcunit09} and the residue
criterion in \S\ref{sxg09}. We henceforth
use the volume after twisting unless a
specialization is indicated. We have
\begin{equation}\label{szddel09}
        \delta=\frac{\mathcal D(r_*,\lambda_1,\ldots,\lambda_d)}
                                 {\tau(g_0)}
                    \in (B^\dagger)^\times .
\end{equation}
Indeed the reduction of $L$ is nonzero.
On its kernel the $\lambda_i$ have
common kernel the line spanned by
$\tau$, and $r_*$ does not vanish on
that line. Thus the full determinant
has nonzero residue and we can again
use Lemma~\ref{szcunit09}. In particular
the map on cocycles given by
$(r_*,\lambda_1,\ldots,\lambda_d)$
is an isomorphism onto a free module
over $B^\dagger$, by inversion of
this square matrix with the first
coordinate set to zero.

At a classical character $\chi$ as above
with $\eta$ fixed and $n$ sufficiently
large, all these inverses still exist
after evaluation by the annular bounds.
The specialized relation over $\C_p$
describes the actual continuous cocycles
of character $\chi$. In the
classical uses here the values of $\eta$
belong to a finite extension of $\Q_p$
and reduce to one. To see the description,
choose a finite extension of $\Q_p$
containing the character values and let
$M$ be the module over its integers
generated by the proposed values in
$\C_p$ on the $d+2$ generators. The module is compact,
since it is the image of a finite
product of compact integer rings. Its
semidirect product with the image of
the character is pro-$p$, by reducing
a finite free lattice and the character
modulo powers of the maximal ideal.
The module is free since it is torsion
free over a discrete valuation ring.
These reductions describe its topology
because a continuous bijection from a
compact space onto a Hausdorff space
is a homeomorphism.

Thus arbitrary such
values define the cocycle on the free
pro-$p$ group, and all the relations
amount to the one specialized row by
the generation of the relation submodule
over $A^0$ and continuity. Conversely
a continuous cocycle on the absolute
Galois group factors through $P$.
Indeed the closed additive subgroup
generated by its compact range in $\C_p$
is compact pro-$p$. For each radius it
is contained in finitely many translates
of the ball of that radius, since modulo
the ball the compact range is finite
and each generator has finite $p$-power
order in the bounded quotient. Completeness
then gives compactness. Include also
the products of the range by the compact
image of the character in forming this
subgroup to make it stable. Its semidirect
product with that image is pro-$p$, by
the same finite quotients by balls and
the open kernels of their actions,
refining the kernels to separate the
character image. Now the pair consisting
of the cocycle and the character is a
continuous homomorphism into this
pro-$p$ group. This proves the assertion.

\subsection{The equations dual to a list of columns}

Use a specialization as above and write
$\mathcal D_\chi,\tau_\chi,\delta_\chi$
for the specialized objects. For an
ordered subset $I=(i_1,\dots,i_m)$ of
$\{1,\ldots,d\}$ of size $m$, always
listed in increasing order unless
otherwise indicated, let $J$ be the
ordered complement and put
\[
       \delta_I=\operatorname{sgn}(I,J)\,\delta .
\]
Here the sign is that of the concatenated
list as a permutation of $1,\ldots,d$.
Let $e=(e_1,\ldots,e_m)$ be a list of
specialized cocycles and let
$E_I=(\lambda_{i_a}(e_b))_{a,b}$.
Assume $\det E_I\ne0$. Write
\begin{equation}\label{szdann09}
       Q=E_J E_I^{-1},\qquad
                c=\lambda_J-Q\lambda_I
\end{equation}
with $\lambda_I,\lambda_J$ columns
of linear forms.

\begin{prop}\label{szdwedge09}
The forms $c_1,\ldots,c_m$ kill the
coboundaries and the $e_i$, and span
the space of all such forms on the
cocycle space. For every list $r$ of
$m+1$ linear forms on cocycles,
\begin{equation}\label{szdw09}
       \frac{\det E_I}{\delta_{I,\chi}}\,
              \mathcal D_\chi(r,c)
                  =\det r(\tau_\chi,e_1,\ldots,e_m).
\end{equation}
Here
$\det r(x_0,\ldots,x_m)=\det(r_a(x_b))_{0\le a,b\le m}$
for $r=(r_0,\ldots,r_m)$.
\end{prop}
\begin{proof}
The annihilations follow from
\eqref{szdann09}. In the coordinates
$(r_*,\lambda_I,\lambda_J)$ the column
$\tau_\chi$ has only its first entry
nonzero and the $e_i$ have independent
projections to the middle $m$ entries.
Thus their joint annihilator has
dimension $m$ and the indicated $c$
are independent by the last block.
Both sides of \eqref{szdw09} are
alternating multilinear in $r$ and
vanish if any entry belongs to this
annihilator. Consequently it suffices
to check the list $(r_*,\lambda_I)$,
a basis modulo that subspace. On the
left subtracting multiples of the
$\lambda_I$ does not change the
determinant, so its value is
$\tau_\chi(g_0)\det E_I$ by
\eqref{szddel09}. This is the right
side by expansion in the first column.
\end{proof}

Equivalently, if $\tau_\chi,e_1,\ldots,e_m$
are independent, they determine an
exterior vector of degree $m$ in the
dual of the cocycle space by
\begin{equation}\label{szddual09}
       \mathcal D_\chi(r,\mathcal C_\chi(e))
                           =\det r(\tau_\chi,e_1,\ldots,e_m).
\end{equation}
The pairing is perfect by choosing a
basis of the dual space. In the two
exterior degrees it pairs complementary
subsets up to sign and the nonzero
volume of that basis. Since the
$\lambda_i$ are coordinates modulo
coboundaries, some $\det E_I$ is nonzero,
so Proposition~\ref{szdwedge09} identifies
the exterior vector as
\[
              \mathcal C_\chi(e)
                =\frac{\det E_I}{\delta_{I,\chi}}\,
                         c_1\wedge\cdots\wedge c_m.
\]
In particular it is decomposable. It
is independent of the choice of $I$
and of changes of the $e_i$ by
coboundaries. For dependent columns
the same perfect pairing defines it
to be zero.

\section{Recovering local equations from interpolated minors}\label{sze09}

We explain sufficient arithmetic hypotheses
for constructing the local conditions
in the relative determinant. We will
use ordinary local cocycles for two
sets of characters. In this argument
we do not assume that the relevant
minors give any specified units.

\subsection{Characters and linear forms}

Return to $C,s,\pi$ of \S\ref{szd09}.
Use $+$ for side $0$ and $-$ for
side $1$. For a fixed character let
$X_s=X_{s,n}(\mathbf1_U,\chi|_U)$
with the respective weights. Use the
same order of embeddings, torsion indices
and basis as in Theorem~\ref{szcsplit09}.
Take the following characters.
\begin{enumerate}
\item For the chosen side $+$ take
$\eta=\psi_v\rho$ on $C$, with $\rho$
a finite character of $C$, and
$\chi=\eta\zeta^\ell$. The weights
are $(k,0)$. Use every sufficiently
large $n$ at fixed $\rho$ and all
primitive $p^{2n}$th roots $\zeta$.
\item For both sides use
$\eta=\epsilon$, the local $p$-adic
cyclotomic character, and
$\chi=\epsilon\zeta^\ell$. These have
weights $(1,1)$. We call these the
balanced characters.
\end{enumerate}
Here $\epsilon$ factors through $C$
because $\mu_p\subset F$, so it has
values in $1+p\Z_p$. With geometric
reciprocity the value at a unit is
its absolute norm and $\epsilon(p)=1$,
by \eqref{cycnorm9} and the local norm
compatibility used in \S\ref{syb09}.
Consequently the balanced characters on $H$
correspond to the parallel weight one evaluation points of
Theorem~\ref{szcsplit09}. For each fixed $b\in B^\dagger$
write $b[\chi]$ for its evaluation at
$(\eta,\zeta-1)$ at all sufficiently
large levels, retaining the presentation
of $\chi$. One threshold works on any
fixed $D_{C'}$ for fixed $\eta$.
There is no evaluation on all of
$B^\dagger$ at a fixed root. For example
$\Phi_{p^{2n}}(1+z)$ is a unit there by
its nonzero residue and
Lemma~\ref{szcunit09}, yet vanishes
at $z=\zeta-1$ of that level. Use the
notation $u_s$ of \eqref{szcboth09}
for the balanced characters, and let
$u_+=u_{v,n,\eta|_H,\zeta}$ from
\eqref{szcscalar09} for the characters of the first kind.

For each character and indicated side let
$e^s_1,\ldots,e^s_m$ be continuous
local cocycles for $\chi$ over $\C_p$.
Only their classes modulo coboundaries
matter in this section. The intended
columns will be normalized exponential
classes at the ordered embeddings.
Write
\[
      E^s=(\lambda_i(e^s_j))_{1\le i\le d,\ 1\le j\le m},
            \qquad F_1=1,\qquad F_k=((k-1)!)^m .
\]
Let $k_s$ be the weight on side $s$.

Here is a sufficient interpolation
hypothesis. For each ordered $I$ of
size $m$ and each $s$ there is a row
of measures
\[
        T^s_{I,\alpha}\in\mathcal O[[C]]
                              \qquad(\alpha\in\mathcal I^m)
\]
such that at every required character,
eventually in the indicated sense,
\begin{equation}\label{szerec09}
   \chi(p)^n\sum_{\alpha}
          \left(\int_C\chi\,dT^s_{I,\alpha}\right)
                         (X_s)_\alpha
                      = F_{k_s}\det E_I^s .
\end{equation}
The integrals have norm at most one
by integrality, so the sum converges
by the $c_0$ property. We use the
same row for both sets of characters on
side $+$. We can and do impose
alternation in $I$ by defining the
other orders from increasing ones.
No assertion on the complementary
side is needed at weight zero.

\begin{lem}\label{szesum09}
Under this hypothesis put
\begin{equation}\label{szemin09}
         P_I^s=\sum_\alpha
               \operatorname{tw}(T^s_{I,\alpha})A^s_\alpha
                       \quad\text{in } B^\dagger ,
\end{equation}
pushing the $A^s_\alpha$ to $C$
by $H\subset C$. Then
\begin{equation}\label{szeeval09}
          u_s\chi(p)^n P_I^s[\chi]
                               = F_{k_s}\det E_I^s .
\end{equation}
\end{lem}
\begin{proof}
The pushforward is contractive for
the norms of \S\ref{syw09} since it
preserves the augmentation filtration.
Use a common $D_{C'}$ there in which
the $A^s_\alpha$ tend to zero off
finite subsets. The twisted measures
lie in $A$, all of norm at most one.
Thus \eqref{szemin09} converges in
$D_{C'}$. Evaluation is contractive
for the indicated characters for all large
$n$ by the common discrete field at
each fixed $\eta$. Use \eqref{szdtw09}
and $u_s A^s[\chi]=X_s$ from
Theorem~\ref{szcsplit09} in
\eqref{szerec09}.
\end{proof}

\subsection{A single lower bound at balanced characters}

Besides \eqref{szerec09}, consider the
following condition. At arbitrarily
large balanced levels there is a
primitive root for which
\begin{equation}\label{szebound09}
           \left|\det(E^+,E^-)\right|\ \ge\ p^{nd-o(1)}
\end{equation}
as those levels tend to infinity. We
will return to the arithmetic meaning
of this condition. We only use a
lower bound and only one root per
chosen level.

\begin{prop}\label{szeunit09}
Assume \eqref{szeeval09} with
$P_I^s\in B^\dagger$ for the indicated
characters, and assume \eqref{szebound09}.
Then
\[
       P=\sum_{I}\operatorname{sgn}(I,I^c)
                              P_I^+P_{I^c}^-
\]
is a unit in $B^\dagger$. Here $I$
runs through the increasing $m$-tuples.
In particular one can choose $I$ with
$P_I^+$ and $P_{I^c}^-$ both units.
\end{prop}
\begin{proof}
At the balanced characters, Laplace
expansion and \eqref{szeeval09} give
\[
       u_+u_-\chi(p)^{2n} P[\chi]
                               = \det(E^+,E^-).
\]
Both factorial products are one.
By \eqref{szcprod09}, since $D=0$,
$|\chi(p)|=|\mathcal G(\nu,a_0)|=1$,
we have
\[
                     |P[\chi]|=p^{-nd}|\det(E^+,E^-)| .
\]
If $P$ were a nonunit in $B$, the
bound following \eqref{szbupper09}
would give upper limit at most
$|\varpi|<1$ along every such sequence,
contradicting \eqref{szebound09}. This
bound applies verbatim to the one entry
$P$ using the group $C$ and the fixed
character $\epsilon$ into $1+p\Z_p$.
Hence $P$ has nonzero residue. One
summand has nonzero residue, and both
factors of that summand have nonzero
residue. Apply Lemma~\ref{szcunit09}.
\end{proof}

\subsection{The two complementary equations}

Fix such an $I$, set $J=I^c$ and
define $m\times m$ matrices over
$B^\dagger$ by
\[
   Q^+_{ba}=\frac{P^+_{I(i_a\mapsto j_b)}}{P^+_I},
                \qquad
   Q^-_{ab}=\frac{P^-_{J(j_b\mapsto i_a)}}{P^-_J}.
\]
The replacements are in place, with
the corresponding sign if sorted. Put
\begin{equation}\label{szec09}
       c^+=\lambda_J-Q^+\lambda_I,\qquad
       c^-=\lambda_I-Q^-\lambda_J.
\end{equation}

\begin{thm}\label{szehalf09}
With the assumptions of
Proposition~\ref{szeunit09}, the forms
in \eqref{szec09} constitute together
a basis of the dual modulo coboundaries,
that is, of the dual of the quotient
of the cocycle module by its coboundary
line over $B^\dagger$. In particular
either half satisfies the criterion of
Corollary~\ref{sxgtest09} over $B$.
For the one-sided characters,
\begin{equation}\label{szedual09}
     F_k\mathcal C_\chi(e^+)
             =u_+\chi(p)^n\,\beta_v[\chi]\,
                     c^+_1[\chi]\wedge\cdots\wedge c^+_m[\chi],
               \qquad
                \beta_v=P_I^+/\delta_I\in(B^\dagger)^\times .
\end{equation}
Both assertions hold with the same
choices for all twists, with evaluation
in the second assertion at sufficiently
large $n$ for each fixed twist.
\end{thm}
\begin{proof}
At the characters applicable to each sign
we may evaluate the finitely many
ratios and the inverses of their
denominators. Thus the denominators
have nonzero evaluations. By
\eqref{szeeval09}, $E_I^+$ for the
first sign and $E_J^-$ for the second
are invertible at their respective
characters. By expansion in a row, the ratio
for $Q^+_{ba}$ gives the coefficient
of row $i_a$ when row $j_b$ is
expressed in terms of the rows of
$E_I^+$. Indeed all other terms in
that expansion have a repeated row.
This proves
\[
          Q^+[\chi]=E_J^+(E_I^+)^{-1},\qquad
          Q^-[\chi]=E_I^-(E_J^-)^{-1}
\]
by the same argument for $-$.
For the one-sided case apply
\eqref{szddual09} and the formula
following it, and then \eqref{szeeval09}
for $I,+$. This gives \eqref{szedual09}.

In the coordinates ordered $(I,J)$
the matrix of $(c^-,c^+)$ is
\[
                  M=\begin{pmatrix}1&-Q^-\\-Q^+&1\end{pmatrix}.
\]
Changing both minus signs to plus leaves
its determinant unchanged by conjugation.
At a balanced character this latter matrix
is obtained from $(E^+,E^-)$ by ordering
the rows $(I,J)$ and multiplying on the
right by the block diagonal inverses of
$E_I^+,E_J^-$. Thus
\[
     (\det M)[\chi]=
           \frac{\operatorname{sgn}(I,J)P[\chi]}
                              {P_I^+[\chi]P_J^-[\chi]}
\]
by the same expansion as in
Proposition~\ref{szeunit09}. This
formula is proved only at the balanced
characters, which suffices for invertibility.
Indeed the expression on
the right is the value of a unit of
$B^\dagger$. Its absolute values tend
to one by the upper bound following
\eqref{szbupper09} applied to it and
its inverse. If the determinant of
$M$ were a nonunit its absolute values
would instead have upper limit at most
$|\varpi|$. Thus $M$ is invertible over
$B^\dagger$ by Lemma~\ref{szcunit09}.
The basis assertion follows from the
coordinate calculation after
\eqref{szddel09}. Independence after
reduction and the criterion of
Corollary~\ref{sxgtest09} follow as
well.
\end{proof}

For the separate halves a unit among
the complementary products in
\eqref{szemin09} suffices. Their joint
basis property uses the unit criterion on
the signed sum $P$. Neither
the unit property of a particular
preassigned minor nor the value of
an interpolated full local determinant
is required in this argument. The
lower bound and the existence of the
rows \eqref{szerec09} are distinct
arithmetic questions.

\section{The cyclotomic lattice at a balanced character}\label{szf09}

We will prove the bound \eqref{szebound09}
for explicitly normalized Kummer classes.
The norm calculation will use a product
over the faithful characters in one
cyclotomic layer. In particular we
will not need a formula for the phase
of a full local determinant.

\subsection{The last layer}

Use the local assumptions of
\S\ref{szd09}. For large $s$ put
\[
         L_s=F(\mu_{p^s}),\qquad L=L_s,\qquad
                  L'=L_{s-1},\qquad G=\Gal(L/F),
         \qquad \Delta=\Gal(L/L').
\]
The notation $s$ in this section is the
conductor index. Write $G_J$ for the
absolute Galois group of a local field
$J$. There is a fixed $a\ge1$ with
$\ell(G_F)=p^a\Z_p$ by the logarithm
isomorphism on $1+p\Z_p$ and infinitude
of the cyclotomic image. Indeed each
nonzero closed subgroup of $\Z_p$ has
this form by taking the least valuation
of its nonzero elements. As the logarithm
preserves the depth on $1+p\Z_p$,
$G$ is cyclic of order $N=p^r$,
$r=s-a$, and $|\Delta|=p$. Write
$N'=N/p$ and $M=N-N'$. All faithful
characters $\phi$ of $G$ are given by
$\zeta^\ell$ with $\zeta$ primitive
of order $p^s$, since $\zeta^{p^a}$
ranges through all primitive $N$th
roots. Moreover $\mu_{p^\infty}(L)$
has order $p^s$, since $L_{s+1}\ne L_s$,
and similarly at the preceding level.

For large $s$, $L/L'$ is totally ramified.
Indeed $\Q_p(\mu_{p^s})$ is totally
ramified by the Eisenstein polynomial
$\Phi_{p^s}(1+X)$. This polynomial has
constant term $p$ and is a power of $X$
modulo $p$, by the geometric sum for
$\Phi_{p^s}$. Thus its roots have valuation
$1/\deg\Phi_{p^s}$ by comparison of the
constant and leading terms, forcing
the full ramification index and degree.
The residue degrees in our tower are
nondecreasing and bounded by $[F:\Q_p]$
since $[L_s:\Q_p(\mu_{p^s})]\le[F:\Q_p]$.
They stabilize, proving the assertion.

Fix a faithful $\phi$ and put
$O_\phi=\Z_p[\mu_N]$ in $\overline\Q_p$.
This is a discrete valuation ring
with uniformizer $\phi(g)-1$ for a
generator $g$ of $G$, with residue
field $\mathbf F_p$ and absolute
ramification index $M$. Indeed the
same Eisenstein argument applies, and
in the expansion on the powers of that
uniformizer through degree $M-1$ the
valuations of nonzero terms have distinct
fractional parts. Thus a sum with
integral value has integral coefficients,
giving the asserted integer ring.

Write $\Z_p(1)$ for the inverse limit
of the $p$-power roots with transition
by $p$th powers, using our chosen roots
to identify it additively with $\Z_p$
with action by $\epsilon$. Put
\[
        T_\phi=O_\phi(1)\phi,\qquad
             \chi=\epsilon\phi .
\]
The action on the free rank-one module
is just multiplication by $\chi$, with
$\phi$ inflated to $G_F$. Use continuous
cohomology and let $\widehat{J^\times}$
denote the inverse limit of the quotients
by the $p^b$th powers. It is the product
of a copy of $\Z_p$ from the valuation
and the principal units $U_J^1$.
Indeed the residue units have order
prime to $p$, and on a sufficiently
deep group of principal units the
logarithm identifies the power filtration
with multiplication by powers of $p$
on an integral lattice, as in
\S\ref{syb09}. This also shows that the
principal units have finite quotients
by powers, are complete in this
topology and have $\Z_p$-rank
$[J:\Q_p]$.

\subsection{The quotient of Kummer classes}
\sectionopening{In this subsection, we express the quotient of Kummer classes in terms of completed multiplicative groups (Proposition~\ref{szfkum09}).}

\begin{prop}\label{szfkum09}
There is an isomorphism of $\Z_p$-modules
\begin{equation}\label{szfiso09}
      H^1(G_F,T_\phi)\simeq
           \widehat{L^\times}/\widehat{L'^\times}.
\end{equation}
Under this identification the action
of $a\in G$ on the quotient on the
right corresponds to multiplication
by $\phi(a)^{-1}$ on the left.
\end{prop}
\begin{proof}
Use the short exact sequence
\begin{equation}\label{szfseq09}
    0\longrightarrow \Z_p[G/\Delta](1)
      \xrightarrow{j}\Z_p[G](1)
        \xrightarrow{q_\phi}T_\phi\longrightarrow0 .
\end{equation}
Here the Galois group acts by left
translation on the group bases together
with the cyclotomic action on coefficients.
The map $j$ sends each basis element
to the sum over its fibre, and
$q_\phi([a])=\phi(a)$ in the root
coordinates. With a cyclic generator
identified with $X$, the kernel of
the last map is generated by
$\Phi_N(X)=\sum_{i=0}^{p-1}X^{iN'}$
by the irreducibility proved above.
This gives the claim, including
injectivity by disjoint supports.
The sequence stays exact modulo each
$p^b$ since the quotient is free
over $\Z_p$.

We give the necessary identifications
of degree one. For a finite Galois
extension $J/F$ with group $G'$, choose
lifts $\widehat a\in G_F$ of $a\in G'$
with $\widehat1=1$. For $g\in G_F$
write $c=\bar g a$ and
$h_{g,a}=\widehat c^{-1}g\widehat a\in G_J$.
A $\Z_p(1)$-cocycle $\kappa$ of $G_J$
gives the $\Z_p[G'](1)$-cocycle
\[
         b(g)=\sum_{a\in G'}
                  \epsilon(\widehat c)\kappa(h_{g,a})[c].
\]
This follows from
$h_{g g',a}=h_{g,\bar g'a}h_{g',a}$
and the cocycle identity. A coboundary
of $x$ gives the coboundary of the
column with entries $\epsilon(\widehat a)x$.
The inverse on classes is restriction
to $G_J$ followed by the coordinate
of $1$. Indeed this recovers $\kappa$
and for an arbitrary cocycle $b'$ giving
$\kappa$ in this way, comparison of its
values at $g\widehat a=\widehat c h_{g,a}$
gives
\[
        b'(g)=b(g)+v-gv,\qquad
                            v_a=b'(\widehat a)_a .
\]
All assertions also hold modulo $p^b$.
Under this identification $j$ in degree
one is restriction by looking at the
coordinate of $1$.

With our root coordinates Kummer theory
identifies $H^1(G_J,\Z_p(1))$ with
$\widehat{J^\times}$, using the positive
cocycle
\begin{equation}\label{szfk09}
          h(u^{1/p^b})/u^{1/p^b}
                         =\zeta_b^{\kappa_u(h)\bmod p^b}
\end{equation}
on actual elements, using compatible
roots of $u$ under $p$th powers.
Changing the chosen system adds the
coboundary of its ratio in $\Z_p(1)$.
For a proof at
level $b$, a cocycle into $\mu_{p^b}$
becomes a coboundary $h(x)/x$ in the
multiplicative group of a finite
Galois extension through which the
action and the cocycle factor. Indeed
for a multiplicative cocycle $f$ of
this finite group use
$x=\sum_g f(g)^{-1}g(y)$ with $y$ chosen
to make the sum nonzero by independence
of embeddings. Then $x^{p^b}\in J$.
Changing $x$ by an element of $J^\times$
or by a root of unity as dictated by a
coboundary proves the claimed isomorphism
at finite level. These maps are compatible
under reduction.

For each of the three modules of
\eqref{szfseq09}, or $\Z_p(1)$ over
$G_J$, degree one is the inverse limit
of the groups for the finite reductions.
Indeed the sets of continuous cocycles
at each reduction are finite. For the
permutation modules and $\Z_p(1)$ this
follows from the preceding identifications
and finiteness of the coboundary group.
For $T_\phi$ it follows also because at
each finite level a cocycle and the
character factor together through a
pro-$p$ quotient by the semidirect product
argument in \S\ref{szd09}, and $P$ is
finitely generated. A compatible family
of classes therefore has compatible
representatives by compactness of the
product of these finite sets. Indeed any
finite list of compatibility constraints
is met by reducing a representative at
a higher level. The inverse limit is a
continuous cocycle, and the same argument
for choices of primitives gives injectivity.

At level $p^b$ the obstruction for a
class on the right of \eqref{szfseq09}
to lift to the middle is in degree two
of the left term and maps to zero in
degree two of the middle. Explicitly lift
a cocycle as a continuous cochain on
the finite target and take its coboundary.
This takes values in the left term and
has zero class precisely when subtraction
of a cochain there gives a cocycle lift.
This construction commutes with reduction.

By local duality
\cite[Chapter I, Theorem~2.1 and
Corollary~2.3, pp.~26--28]{MilADT9},
the degree-two map is dual to the
map of degree-zero groups of the
multiplicative duals. The field $F$ is
a nonarchimedean local field of
characteristic zero and the modules are
finite of order a power of $p$, so the
hypotheses hold and no completion of
the dual invariants is needed.
The cyclotomic twist cancels the action
on the roots of unity in the dual.
The invariant functions on each of
the two transitive sets are constant
with values in $\Z/p^b$, and pullback
under $j$ is multiplication by $p$,
the fibre size. Under reduction from
level $b+1$ the dual maps on constants
are multiplication by $p$ from
$\Z/p^b$ to $\Z/p^{b+1}$ by the inclusion
of roots of unity. Thus on the dual
degree-two groups the transition is
ordinary reduction, identifying the
dual of $\Z/p^b$ with $\Z/p^b$ by the
pairing $(x,y)\mapsto xy/p^b\bmod\Z$.
In particular reduction kills the
kernel of the degree-two map at the
higher level. Every compatible system
of obstructions is zero.

Consequently every class for $T_\phi$
lifts in degree one at each finite level
and compatibly by the same compactness
argument. The kernel is the image from
the first term, again by compactness
and finite-level exactness. For the
latter, if the image of a cocycle is
a coboundary, lift the primitive to the
middle term and subtract its coboundary.
This proves \eqref{szfiso09}. The map
from $\widehat{L'^\times}$ is injective
already by the unit and valuation
description, since the valuation map
is multiplied by the ramification index.

Right translation $[a]\mapsto [a t^{-1}]$
for $t\in G$ commutes with the action
and induces multiplication by
$\phi(t)^{-1}$ under $q_\phi$. On the
cohomology of $G_L$, looking at the
coordinate of $1$ after this translation
gives
$h\mapsto\epsilon(\widehat t)
\kappa(\widehat t^{-1}h\widehat t)$.
By \eqref{szfk09} this corresponds to
$u\mapsto t(u)$, proving the assertion
on the action.
\end{proof}

In particular the image of a principal
unit $u\in U_L^1$ in $H^1(G_F,T_\phi)$
is represented by
\begin{equation}\label{szfsh09}
        c_{\phi,u}(g)=\sum_{a\in G}
              \chi(\widehat{\bar g a})\,
                    \kappa_u(\widehat{\bar g a}^{-1}g\widehat a).
\end{equation}
There is no factor of $N^{-1}$ in this
formula.

\subsection{The two indices}
\sectionopening{In this subsection, we compare the torsion index with the index of the principal units (Lemma~\ref{szftors09}).}

\begin{lem}\label{szftors09}
The torsion of $H^1(G_F,T_\phi)$ has
order $p$. It is accounted for by
$\mu_{p^\infty}(L)/\mu_{p^\infty}(L')$.
The torsion-free quotient is free of
rank $d$ over $O_\phi$. The image in
it of $U_L^1$ has index $p$.
\end{lem}
\begin{proof}
Put $V_\phi=T_\phi[1/p]$. Torsion
classes are precisely the cocycles
which are coboundaries in $V_\phi$,
since a primitive there can be
multiplied into $T_\phi$ by a power
of $p$. There are no invariant vectors
in $V_\phi$ because $\chi$ is nontrivial.
Hence torsion classes are parametrized
by $x\bmod O_\phi$ in the fraction
field such that
$(\chi(g)-1)x\in O_\phi$ for all $g$.
The ideal generated by the differences
$\chi(g)-1$ is the maximal ideal.
Indeed they all reduce to zero and if
$\bar g$ generates $G$, then
$\phi(g)-1$ is a uniformizer whereas
$\epsilon(g)-1\in p\Z_p$ has valuation
strictly larger than $1/M$. Thus the
torsion has order $p$.

The indicated quotient of roots has
order $p$ and injects in the quotient
of \eqref{szfiso09}. A principal unit
from $L$ lying in $\widehat{L'^\times}$
must belong to $U_{L'}^1$ by valuation,
so the intersection with the roots is
exactly the old root group. This accounts
for all torsion. By the same valuation
argument the cokernel after also
quotienting by the image of principal
units is $\Z_p/p\Z_p$, since the last
step is totally ramified of degree $p$.
The rank over $\Z_p$ is
$[L:\Q_p]-[L':\Q_p]=dM$. Since the
module is finitely generated already
over $\Z_p$, its torsion-free quotient
is finite free over the discrete
valuation ring $O_\phi$ of rank $d$.
Here $O_\phi$-torsion is the same as
$p$-power torsion since every nonzero
ideal contains a power of $p$.
\end{proof}

For two full $\Z_p$-lattices $A,B$ in
one $\Q_p$-vector space write
\[
            [A:B]_*=[A:A\cap B]/[B:A\cap B].
\]
Equivalently this is the reciprocal
absolute value of the determinant of
a basis of $B$ in a basis of $A$, by
diagonal elimination over $\Z_p$ after
clearing denominators. For a subspace
$V$ we have
$[A:B]_*=[A\cap V:B\cap V]_*\,[\bar A:\bar B]_*$,
with bars denoting images modulo $V$,
by using adapted bases. For $J=L,L'$ write
$W_J=\log U_J^1$ in the field $J$.
It is a full lattice since it contains
$p^b\mathcal O_J$ for $b$ large and
is compact. The kernel of the logarithm
is the group of $p$-power roots, by
injectivity on a sufficiently deep
open subgroup and the finite $p$-group
quotient. Thus
\begin{equation}\label{szfvol09}
          [\mathcal O_J:W_J]_*
                    =p^{f_J}|\mu_{p^\infty}(J)|,
\end{equation}
where $p^{f_J}$ is the residue cardinality.
Indeed at $p^b\mathcal O_J$ the index
in $\mathcal O_J$ is $p^{b[J:\Q_p]}$,
and the principal units modulo
$1+p^b\mathcal O_J$ number
$p^{b[J:\Q_p]-f_J}$ by counting lifts
of one in the residue field. Divide
the latter count by the order of
the kernel to obtain the index in
$W_J$.

If $\log u\in L'$ for $u\in U_L^1$,
a $p$-power multiple belongs to $W_{L'}$.
Thus a power $u^{p^b}$ belongs to
$U_{L'}^1$ up to a root of unity.
Hence the class of $u$ in
\eqref{szfiso09} is torsion. By
Lemma~\ref{szftors09} this gives
$u\in U_{L'}^1\,\mu_{p^\infty}(L)$.
We conclude
\[
               W_L\cap L'=W_{L'},\qquad
       [\mathcal O_L/\mathcal O_{L'}:W_L/W_{L'}]_*=p
                         \quad\text{in } L/L'.
\]
The index follows by dividing
\eqref{szfvol09} at the two levels,
using $f_L=f_{L'}$.

By \eqref{szfiso09} and
Lemma~\ref{szftors09}, $W_L/W_{L'}$
identifies with the image of the
principal units in torsion-free
cohomology, with $t\in G$ acting by
$\phi(t)^{-1}$. In particular it is
free of rank $d$ over
\[
                  \Z_p[G]\big/\big(\sum_{\delta\in\Delta}\delta\big)
                          \simeq O_\phi .
\]
Indeed this action is the isomorphism
sending $t$ to $\phi(t)^{-1}$, and the
image is a full submodule in a finite
free $O_\phi$-module. The quotient ring
on the left is independent of the
choice of faithful character. Choose
$u_1,\ldots,u_d\in U_L^1$ whose
logarithms modulo $L'$ form a basis
over that ring. Then the corresponding
classes \eqref{szfsh09} form an
$O_\phi$-basis of the index $p$ image
for every faithful $\phi$. This choice
will allow a single Fourier determinant
computation for all these characters.

\section{Resolvents at the faithful characters}\label{szg09}

Keep the notation of \S\ref{szf09}.
For each embedding $\sigma:F\to\overline\Q_p$
choose a lift $b_\sigma$ to an
automorphism of $\overline\Q_p$ over
$\Q_p$. Use the order of embeddings
with the positive half first. Set
\begin{equation}\label{szgres09}
      R_\phi(\sigma,j)=
          \sum_{a\in G}\phi(a)b_\sigma(a\log u_j)
                        \qquad(1\le j\le d).
\end{equation}
The logarithms belong to $L$. In
particular the entries are algebraic
over $\Q_p$. We will use the resulting
matrices to specify the columns on
the balanced characters. First we calculate
their determinants, keeping the indices
computed in \S\ref{szf09}.

\subsection{A Fourier determinant}

For a finite extension $J/\Q_p$ write
$D(J)$ for the valuation of the
discriminant of an integral basis of
$\mathcal O_J$. We use $v_p(p)=1$
throughout. Write $D_s=D(L_s)$.

\begin{lem}\label{szgresdet09}
Every $R_\phi$ is invertible and
\begin{equation}\label{szgprod09}
             \prod_{\phi\ {\rm faithful}}
                        |\det R_\phi|
                    =|p|\,p^{-(D_s-D_{s-1})/2}.
\end{equation}
\end{lem}
\begin{proof}
Choose a generator $g$ of $G$. Use the
list consisting of an integral basis
of $L'$ followed by
\[
                   g^i\log u_j,\qquad
                          1\le j\le d,\quad 0\le i<M .
\]
Modulo $L'$ the latter elements form a
$\Z_p$-basis of $W_L/W_{L'}$, since the
powers through $M-1$ of a primitive
$N$th root form an integral basis of
$O_\phi$. The lattice spanned by this
list has generalized index $p$ relative
to $\mathcal O_L$ by the last index
calculation of \S\ref{szf09}. Therefore
the embedding matrix with this list
as columns has determinant of norm
\[
                              |p|\,p^{-D_s/2}.
\]
Indeed in an integral basis the square
of the determinant is the discriminant,
and the basis change has determinant
of norm $|p|$.

Group the rows as $b_\sigma a$ for
$a\in G$ above each $\sigma$. Apply the
Fourier matrix $(\phi(a))_{\phi,a}$ to
each such block, using all characters.
Its determinant has norm $|N|^{N/2}$
by character orthogonality. Indeed
multiplication by the transpose gives
$N$ times the permutation matrix of
inversion. The rows for the faithful
characters now vanish on the old
columns, since their characters are
nontrivial on $\Delta$. The remaining
block on those columns is $p$ times
the corresponding Fourier transformation
on the embedding matrix of $L'$.
Its determinant has norm
\[
              |p|^{N'd}|N'|^{N'd/2}p^{-D_{s-1}/2}.
\]
The entries of the faithful block on
the new columns are
$\phi(g)^{-i}R_\phi(\sigma,j)$ by
changing $a$ to $ag^i$ in the sum.
Thus, up to permutations, the matrix
of this block is the composition of
$d$ Vandermonde matrices
$(\phi(g)^{-i})_{\phi,i}$ and the
block diagonal matrix of the $R_\phi$.
Each Vandermonde determinant has norm
$p^{-(rM-N')/2}$. Indeed its square
up to sign is the product of
$\Phi_N'(x)$ over the primitive roots.
At such a root,
\[
                  \Phi_N'(x)=\frac{N x^{-1}}{x^{N'}-1},
\]
of valuation $r-1/(p-1)$ from the
primitive $p$th root in the denominator.
Use $M/(p-1)=N'$.

Equating determinant norms, the Fourier
factor on the left cancels the extra
factors on the right since
\[
        rNd/2=N'd+(r-1)N'd/2+(rM-N')d/2 .
\]
This gives \eqref{szgprod09} and in
particular nonvanishing of each factor.
\end{proof}

\subsection{The discriminant increment}
\sectionopening{In this subsection, we bound the increase in the discriminant from one level to the next (Lemma~\ref{szgdisc09}).}

\begin{lem}\label{szgdisc09}
For $s\to\infty$ one has
\[
                      \frac{D_s-D_{s-1}}M\ge d s-o(1).
\]
\end{lem}
\begin{proof}
For any tower $J'/J/\Q_p$ of local
fields and a full $\mathcal O_J$-lattice
of rank $b=[J':J]$ spanned freely by
elements $v_i$ of $J'$, take products
of the $v_i$ with an integral basis
of $J$. The absolute discriminant of
the resulting list equals
\[
         \operatorname{disc}(J)^b
              \Nm_{J/\Q_p}
                   \det(\operatorname{Tr}_{J'/J}(v_i v_j))_{i,j}.
\]
Here $\operatorname{disc}(J)$ uses the
chosen integral basis. Indeed in the
absolute embedding matrix first apply
the embedding matrix of that basis
separately on each of the $b$ groups
of coefficients. Then over each
embedding of $J$ use the matrix of its
extensions on the $v_i$. Taking the
square of the determinant proves the
formula. If the $v_i$ are integral over
$\mathcal O_J$ this discriminant has
valuation at least $D(J')$ by the index
of the lattice. For an $\mathcal O_J$-basis
of $\mathcal O_{J'}$ there is equality,
and the relative trace determinant is
integral by integrality of the traces.
Such bases exist by the lattice argument
in \S\ref{syw09}.

Applying this with $J'=L_s$ and
$J=\Q_p(\mu_{p^s})$ gives
\[
              \frac{D_s}{[L_s:\Q_p]}
                                \ge s-\frac1{p-1}
\]
by the same cyclotomic derivative
calculation as above. Next take
$J=L_{s-1}$ at a large level and use
$1,\zeta_s,\ldots,\zeta_s^{p-1}$.
The polynomial $X^p-\zeta_{s-1}$ is
minimal since the degree is $p$.
Its discriminant has relative
valuation $p$ with $v_p(p)=1$, by
multiplying the derivatives at its
roots. The absolute formula gives
\[
                   D_s\le p D_{s-1}+p[L_{s-1}:\Q_p].
\]
Consequently $x_s=D_s/[L_s:\Q_p]-s$
is eventually nonincreasing and bounded
below by $-1/(p-1)$. In particular
$x_s-x_{s-1}\to0$. As the degrees
are $dN,dN'$,
\[
       \frac{D_s-D_{s-1}}M
          =d\left(s+x_s+\frac{1+x_s-x_{s-1}}{p-1}\right)
                    \ge ds-o(1).
\]
\end{proof}

\subsection{Comparison with the commutator coordinates}

Take $s=2n$, and for each faithful
$\phi$ use the corresponding balanced
$\chi=\epsilon\phi$. Let
\[
           C_\phi=(\lambda_i(c_{\phi,u_j}))_{1\le i,j\le d}.
\]
Regard these entries as elements of
$O_\phi$. Since commutators kill the
coboundaries and the target is torsion
free the matrix depends only on the
images of the classes in torsion-free
cohomology.

\begin{lem}\label{szgc09}
There are real numbers $a_s>0$ tending
to one, independent of the faithful
character, such that at all sufficiently
large even levels
\[
                 p^{-1/M} a_s\le|\det C_\phi|\le p^{-1/M}.
\]
\end{lem}
\begin{proof}
Let $D_\chi^*$ be the determinant of
the $(d+2)\times(d+2)$ matrix of the
specialized relation $L$, $r_*$ and the
$\lambda_i$ of \S\ref{szd09}. Here $L$
in the list denotes the row, as distinct
from the field $L_s$. All its entries
are in $O_\phi$ by specialization of
the untwisted group ring. By
\eqref{szddel09} the twisted determinant
is a unit of $B^\dagger$. Its values
$D_\chi^*$ therefore have norms tending
to one uniformly as the level grows,
using the bound after \eqref{szbupper09}
on this determinant and its inverse
at the fixed $\eta=\epsilon$. Indeed
all the faithful characters arise from
primitive roots at this level, and the
bounds depend only on the norms of
the differences of these roots from
one. In particular $D_\chi^*$ is nonzero.
Take $a_s=\min_\phi |D_\chi^*|$.

The integral kernel of the specialized
relation is exactly the module of
$T_\phi$-valued cocycles in generator
coordinates. This is the same argument
as in \S\ref{szd09}, using the compact
coefficient module $O_\phi$ itself.
Over $O_\phi$ choose a basis of
$O_\phi^{d+2}$ in which the relation
has the form $(l,0,\ldots,0)$, with
$l\ne0$, by choosing a coefficient
of least valuation and clearing the
rest. On its kernel choose first a
generator $w$ of the intersection of
the rational coboundary line with
the kernel, and next any lifts of a
basis of torsion-free cohomology.
These give a basis of the kernel since
the image of the line intersection
in cohomology is precisely the torsion
as in Lemma~\ref{szftors09}.

Changing columns to these bases leaves
the norm of the determinant unchanged.
Expanding in the first row and then in
the column of $w$, on which the
$\lambda_i$ vanish, gives
\[
                  |D_\chi^*|=|l|\,|r_*(w)|\,|\det C'_\phi|,
\]
where $C'_\phi$ denotes evaluation by
the $\lambda_i$ on the chosen quotient
basis. Each factor is at most one,
so $a_s\le|\det C'_\phi|\le1$.
The change from this basis to the
columns defining $C_\phi$ has
determinant of norm $p^{-1/M}$.
Indeed by Lemma~\ref{szftors09} the
index is $p$, and a uniformizer of
$O_\phi$ has norm $p^{-1/M}$ and residue
field of size $p$. Diagonal elimination
proves the assertion.
\end{proof}

\subsection{The balanced estimate}

For each embedding $\sigma$ put
\begin{equation}\label{szgexp09}
       e_\sigma(g)=
          \epsilon(b_\sigma)\sum_{j=1}^d
                  c_{\phi,u_j}(g)(R_\phi^{-1})_{j,\sigma}.
\end{equation}
Here $\epsilon$ on a lift $b_\sigma$
denotes the cyclotomic character of
$\Gal(\overline\Q_p/\Q_p)$. It can
take values outside $1+p\Z_p$ on this
larger group but always has unit norm.
These are continuous cocycles for
$\chi$ over $\overline\Q_p$ by
\eqref{szfsh09}. Use them, in the
specified order, for the two sets
of columns in \S\ref{sze09}.

\begin{thm}\label{szglower09}
For the classes \eqref{szgexp09},
the inequality \eqref{szebound09}
holds for every primitive root at
every sufficiently high even level
$s=2n$, with a uniform error at each
level. In particular the same root
may be used at any fixed finite list
of places.
\end{thm}
\begin{proof}
In fact all the factors in
\eqref{szgprod09} have the same norm.
For $\gamma\in G_{\Q_p}$, set
\[
       t_\sigma=(b_{\gamma\sigma}^{-1}\gamma b_\sigma)|_L
                     \in G,\qquad
        (\gamma\phi)(a)=\gamma(\phi(a)).
\]
The element defining $t_\sigma$ fixes
$F$ and hence preserves $L$. Replacing
$a$ by $t_\sigma a$ in the resolvent gives
\[
      \gamma R_\phi(\sigma,j)=
         (\gamma\phi)(t_\sigma)^{-1}
                      R_{\gamma\phi}(\gamma\sigma,j).
\]
The row permutation and factors do not
affect the norm of the determinant.
The faithful characters are conjugate
over $\Q_p$ by the irreducibility of
$\Phi_N$, since the value on a generator
is an arbitrary primitive $N$th root.
By Lemma~\ref{szgresdet09}, therefore,
\[
            |\det R_\phi|=
                         p^{-1/M}p^{-(D_s-D_{s-1})/(2M)}
\]
for every faithful $\phi$. Hence
\[
   |\det(E^+,E^-)|=\frac{|\det C_\phi|}{|\det R_\phi|}
                      \ge a_s p^{(D_s-D_{s-1})/(2M)}
                      \ge p^{nd-o(1)}
\]
by Lemmas~\ref{szgc09} and~\ref{szgdisc09}.
All primitive roots give faithful characters
at these levels by \S\ref{szf09}.
\end{proof}

The factor $p^{-1/M}$ coming from
the principal-unit index on cohomology
has thus canceled the same factor
coming from the logarithm lattice in
the Fourier computation. This lower
bound by itself does not give the
integral rows \eqref{szerec09}.

\subsection{An upper bound from the intermediate cyclotomic field}

Put $K_j=\Q_p(\mu_{p^j})$ and
\[
 \delta_j=\frac{D(L_j)}{[L_j:\Q_p]}-j+\frac1{p-1}.
\]
By the proof of Lemma~\ref{szgdisc09}
these numbers are nonnegative and eventually
nonincreasing.

\begin{prop}\label{szgupper09}
For the balanced columns \eqref{szgexp09}
at all sufficiently large levels $s=2n$,
on either side one has
\[
             v_p(\det E_I^\pm)\ge -mn-m\delta_n/2
                      \qquad (|I|=m).
\]
\end{prop}
\begin{proof}
Write $L=L_{2n}$ and $\lambda=\zeta_p-1$
for a primitive $p$th root $\zeta_p$.
For each row choose the corresponding
commutator $g$ in $G_F$ by lifting the
two entries of the commutator in $P$.
It fixes $L$ and all cyclotomic roots.
Consequently $\kappa_u(g)$ is independent
of the roots chosen for $u$, is additive
on products and kills $p$-power roots
of unity. It is $\Z_p$-linear on principal
units since modulo $p^b$ it kills $p^b$th
powers for every $b$. Thus
$f_g(\log u)=\kappa_u(g)$ defines a linear
form on the full lattice $W_L$, extending
uniquely to $L$. Write
$f_g(y)=\operatorname{Tr}_{L/\Q_p}(z_g y)$
by nondegeneracy of the trace pairing.

For any local field $J$ in this tower write
$\mathcal O_J^*$ for its absolute trace dual.
We claim $\lambda z_g\in\mathcal O_L^*$.
For $y\in\lambda\mathcal O_L$ put $u=\exp(py)$.
Then $v_p(u-1)\ge p/(p-1)$ and
\[
                  \frac{(1+\lambda X)^p-u}{\lambda^p}
\]
is integral monic with reduction $X^p-X$
plus a constant. Indeed
$p/\lambda^{p-1}\equiv-1$ modulo the maximal
ideal by $(1+\lambda)^p=1$. Since the
reduction is separable, inertia fixes each
root: the roots are integral with distinct
residues. The commutator $g$ belongs to
inertia, so it fixes a $p$th root of $u$.
Thus $p f_g(y)=\kappa_u(g)\in p\Z_p$,
proving the claim even at the boundary
of the exponential disc.

For a lift $b=b_\sigma$ put
\[
              B_\sigma=\sum_{a\in G}\phi(a)^{-1}b a(z_g).
\]
Multiplying by \eqref{szgres09} and writing
the second summation index as $at$ gives
\[
 \sum_\sigma B_\sigma R_\phi(\sigma,j)
   =\sum_{t\in G}\phi(t) f_g(t\log u_j)
   =c_{\phi,u_j}(g).
\]
Indeed the $b_\sigma a$ exhaust the embeddings
of $L$, and
$\kappa_{t(u)}(g)=\epsilon(\widehat t)
\kappa_u(\widehat t^{-1}g\widehat t)$
by \eqref{szfk09}, so \eqref{szfsh09}
applies with $\bar g=1$. Hence
$e_\sigma(g)=\epsilon(b)B_\sigma$.
Replacing $b$ by $bh$ for $h\in G_F$
multiplies this column by $\chi(h)$,
a unit.

Recall $\ell(G_F)=p^a\Z_p$ from \S\ref{szf09}.
Thus $K_a\subset F$ and $F,K_{2n}$ are
linearly disjoint over $K_a$ by their
compositum degree. Group the embeddings on
the chosen side by their restriction to
$F_0K_a$, where $F_0$ is the unramified
quadratic field. Each group has
$f=[F:F_0K_a]$ members. Within a group
choose lifts agreeing on $K_{2n}$, possible
by the disjointness just noted. Their
restrictions to $L_n$ are all the extensions
of one embedding of $R=F_0K_n$, since
$[L_n:R]=f$.

Put $H=\Gal(L/L_n)$. Under $\epsilon$ this
is $1+p^n\Z_p$ modulo $p^{2n}$. Choose
$\alpha\in\mu_{p^{2n}}$ with
$b(h\alpha/\alpha)=\phi(h)^{-1}$ for $h\in H$,
simultaneously within the group. Indeed
$(\epsilon(h)-1)/p^n$ identifies $H$ with
the additive group modulo $p^n$, and varying
the exponent of a primitive root gives
all characters. For $z=\lambda z_g$ the
contribution of a coset $tH$ to the sum
defining $b(\lambda)B_\sigma$ is
\[
 \frac{\phi(t)^{-1}}{b(\alpha)}
       b\big(\operatorname{Tr}_{L/L_n}(\alpha\,t(z))\big).
\]
This follows by commuting $h$ and $t$.
The trace belongs to $\mathcal O_{L_n}^*$
by trace transitivity, since $t$ preserves
$\mathcal O_L^*$ and $\alpha$ is a unit.
The scalar outside the embedding is common
to the group.

Choose an $\mathcal O_R$-basis $v_i$ of
$\mathcal O_{L_n}$ and its relative trace-dual
basis $v_i^*$. By pairing with all
$\mathcal O_R$-multiples of the $v_i$,
\[
            \mathcal O_{L_n}^*
                     =\sum_i\mathcal O_R^* v_i^*.
\]
The least valuation in $\mathcal O_R^*$
is $-D(R)/[R:\Q_p]$: the trace matrix
gives index $p^{D(R)}$ over $\mathcal O_R$
and each uniformizer step contributes the
residue cardinality. Here $D(R)/[R:\Q_p]
=n-1/(p-1)$ by the cyclotomic derivative
calculation of Lemma~\ref{szgdisc09}, since
$R/K_n$ is unramified quadratic. Indeed the
irreducible residue quadratic defining $F_0$
stays irreducible over the totally ramified
$K_n$, and the lifted residue basis has unit
trace determinant.

By the tower discriminant formula in that
lemma, the matrix $(b(v_i))_{i,b}$ has
determinant valuation $f\delta_n/2$: its
squared determinant is the embedded relative
discriminant. The dual matrix is its inverse
transpose. Removing the unit column factors
$\epsilon(b)$, the row vectors within this
group are therefore combinations of the rows
of $(b(v_i^*))_{i,b}$ with coefficients of
valuation at least $-n$. Indeed $b$ is common
on $R$ and division by $b(\lambda)$ lowers the valuation by
$1/(p-1)$. Every minor using the $f$ columns
of this group and $f$ rows has valuation at
least $-fn-f\delta_n/2$. Laplace expansion
over the $m/f$ groups proves the assertion.
\end{proof}

\begin{lem}[Stabilization of the relative discriminant]\label{szgstable09}
For all sufficiently large $j$ the quantity
$[L_j:\Q_p]\delta_j$ is constant. Thus
$\delta_j=O(p^{-j})$ and the increment in
Lemma~\ref{szgdisc09} satisfies
\[
                   (D_s-D_{s-1})/M=ds
\]
for all sufficiently large $s$.
\end{lem}
\begin{proof}
Let $F'$ be a finite Galois closure of $F$
over $\Q_p$, put $T_j=F'K_j$, and write
$e_j$ for the absolute ramification index
of $T_j$. Choose $b$ so that for all $j\ge b$
the extension $T_j/T_b$ is totally ramified
cyclic of degree $p^{j-b}$. Indeed $F'\cap K_j$
stabilizes by finite degree and the residue
degrees stabilize as in \S\ref{szf09}.
Write $P_j=\Gal(T_j/T_b)$ and $H_j=\Gal(T_j/K_j)$.
Restriction identifies $H_j$ with $H_b$ by
injectivity and equality of orders. It also
identifies the subgroups fixing $F$ and the
inertia subgroups, since the residue fields
are unchanged.

Normalize $v_j$ on $T_j$ by $v_j(\pi)=1$
for a uniformizer $\pi$. For inertia elements
put $i_j(\sigma)=v_j(\sigma\pi-\pi)$, allowing
infinity for the identity. This is the
minimum of $v_j(\sigma x-x)$ on the integer
ring: expand in $\pi$ with digits the unique
lifts of the residue elements satisfying
$X^q=X$, where $q$ is the residue cardinality.
Inertia fixes these digits. For any intermediate
field $E$ of $T_j/\Q_p$, put
$\partial(E)=D(E)/[E:\Q_p]$. Then
\[
 \sum_{\substack{1\ne\sigma\in\Gal(T_j/E)\\
                       \sigma\ {\rm in\ inertia}}}
 i_j(\sigma)=e_j\big(\partial(T_j)-\partial(E)\big).
\]
Indeed first lift a generator of the residue
extension by lifting its separable minimal
polynomial and applying Hensel's lemma in
$T_j$. The power basis reduces to a residue
basis and has unit discriminant, so this
step is unramified and leaves $\partial$
unchanged. Its fixing subgroup over $E$
is inertia by uniqueness of the lifted root
with prescribed residue. Over this unramified
field the extension is totally ramified,
and powers of $\pi$ below its degree give
an integral basis by distinct valuations
modulo the base value group. The derivative
of its minimal polynomial at $\pi$ has
$v_j$ equal to the sum displayed, by factoring
over the conjugates. Its norm gives the
relative discriminant up to sign, so the
tower formula of Lemma~\ref{szgdisc09}
proves the identity.

Subtracting the identity for $E=T_b$ from
that for $E=\Q_p$ gives a sum of
$e_j\partial(T_b)$ over inertia outside $P_j$.
We use this to bound $i_j$ on the nonidentity
inertia elements of $H_j$. First, for
$\tau\in P_j$ one has $i_j(\tau)\ge2$,
since reduction of $\tau\pi/\pi$ defines
a homomorphism from a $p$-group to the
residue units. For $\tau\ne1$ write
$l=i_j(\tau)-1$. The digit expansion shows
that $\tau-1$ raises valuations on integers
by at least $l$. Expanding
$(1+(\tau-1))^p-1$ on $\pi$ gives
\[
            i_j(\tau^p)-1\ge\min(pl,e_j+l).
\]
As $e_j=e_b p^{j-b}$, every element of
$P_j^{p^r}$ has index at least $1+p^r$
for $0\le r\le j-b$.

Now let $1\ne\sigma\in H_j$ be in inertia.
The coset $\sigma P_j$ is disjoint from
$P_j$ by injectivity of restriction to $T_b$.
If $i_j(\sigma)\ge1+p^R$ with $R\le j-b$,
then for $0\le r<R$ every element of
\[
           \sigma(P_j^{p^r}\setminus P_j^{p^{r+1}})
\]
has index at least $1+p^r$ by the valuation
inequality for products. Counting these
disjoint sets gives
$R(1-1/p)|P_j|\le e_j\partial(T_b)$.
Choose a fixed integer $R>e_b\partial(T_b)/(1-1/p)$.
For $j\ge b+R$ this proves $i_j(\sigma)<1+p^R$.

Finally $Q=\Gal(T_j/T_{j-1})$ equals
$P_j^{p^{j-b-1}}$ for $j>b$, so eventually
every element of $Q$ has index strictly
larger than $i_j(\sigma)$. Put
$A(X)=\prod_{\tau\in Q}(X-\tau\pi)$.
Then $v_j(A(\sigma\pi))=p i_j(\sigma)$.
On the other hand $A(\sigma\pi)=(A-\sigma A)(\sigma\pi)$.
The constant coefficient of $A$ is a
uniformizer of $T_{j-1}$ up to sign, being
the norm of $\pi$ up to sign. Its difference
therefore has valuation $p i_{j-1}(\sigma|_{T_{j-1}})$.
All other terms have strictly larger valuation
by the minimum property in $T_{j-1}$ and
the positive power of $\sigma\pi$.
This proves stabilization of each index.

Subtract the inertia sums for $K_j$ and
$L_j$ to see that $e_j\delta_j$ is eventually
constant. The ratio $[L_j:\Q_p]/e_j$ is
also eventually constant. Thus in subtracting
$D_{s-1}$ from $D_s$ the relative contributions
cancel. The remaining difference is
$d(N-N')(s-1/(p-1))+dN'=dMs$.
\end{proof}

\section{Normalization by a crystalline principal part}\label{szh09}

We identify the cocycles used in
Theorem~\ref{szglower09} by their
principal parts. This also gives
an unambiguous normalization for
the columns sought on the one-sided
characters. We treat uniqueness in every
positive weight, without assuming a
choice of a scalar period for that
weight.

\subsection{Period conventions}

Use the period rings $B_{\rm dR}^+$,
$B_{\rm dR}$ and $B_{\rm cris}$ over
$\Q_p$, and put $B_e=B_{\rm cris}^{\varphi=1}$,
where $\varphi$ is crystalline Frobenius.
Let $\underline\zeta=(1,\zeta_1,\zeta_2,\ldots)$
be our fixed system of primitive roots.
For the Teichm\"uller lift and the
logarithm in the de Rham ring put
\[
           \mu=[\underline\zeta]-1,\qquad
                   t_{\rm cyc}=\log[\underline\zeta].
\]
Here $t_{\rm cyc}$ is distinct from
the evaluation arguments in the previous
sections. We recall the precise facts
used below.
\begin{enumerate}
\item $B_{\rm dR}^+$ is a complete
discrete valuation ring with residue
map $\theta$ to $\C_p$ and fraction
field $B_{\rm dR}$. It contains
$\overline\Q_p$ compatibly with $\theta$
and the Galois action. Both $\mu$ and
$t_{\rm cyc}$ are uniformizers and
$\theta(\mu/t_{\rm cyc})=1$ by the
logarithm series. The Galois action
on $t_{\rm cyc}$ is by $\epsilon$.
\item The Galois-stable subring $B_e$
of $B_{\rm dR}$ satisfies
$B_e\cap B_{\rm dR}^+=\Q_p$.
For a principal unit $u$ of a finite
extension in $\overline\Q_p$ and a
compatible system $\underline u$ of
its $p$-power roots starting at $u$,
\[
         \mathcal L(\underline u)=
                     \log_{\rm cris}[\underline u]\in B_{\rm cris}^+
\]
is equivariant, additive on products,
and satisfies
\[
   \varphi\mathcal L(\underline u)=p\mathcal L(\underline u),
     \qquad \theta\mathcal L(\underline u)=\log u,\qquad
   \mathcal L(\underline\zeta^{\,a})=a t_{\rm cyc}
                                            \quad(a\in\Z_p).
\]
In particular $\varphi(t_{\rm cyc})=p t_{\rm cyc}$.
\item For every finite extension
$J/\Q_p$ in $\overline\Q_p$ one has
$\C_p^{G_J}=J$, and
$\C_p(i)^{G_J}=0$ if $i$ is a nonzero
integer. Here the twist $i$ multiplies
the natural action by $\epsilon^i$.
\end{enumerate}
We use Brinon and Conrad
\cite[Propositions~4.4.6 and~4.4.8,
Lemma~4.4.10, pp.~60--63]{BCperiods}
for the de Rham ring and
\cite[Theorems~9.1.5 and~9.1.10,
pp.~130--134]{BCperiods} for the
crystalline inclusion and intersection.
For the logarithm assertions, a system
of radicals of a principal unit gives
a unit of the tilt reducing to one.
Use the series of
\cite[Lemma~9.2.2, p.~137]{BCperiods}
and apply the continuous residue map
on $A_{\rm cris}$ of
\cite[Proposition~9.1.1, p.~129]{BCperiods}
to its tail. The initial finite sum
can be treated after inverting $p$.
Since $\theta([\underline u])=u$, this
gives exactly the ordinary convergent
series for $\log u$. For
$x=\underline\zeta^{\,a}$ we have
$[x]-1=w\xi$ with $\xi$ generating the
kernel of $\theta$ in the integral Witt
ring. Then
\[
      \mathcal L(x)=
        \sum_{n\ge1}(-1)^{n+1}(n-1)!w^n\frac{\xi^n}{n!}.
\]
The coefficients tend to zero $p$-adically,
so this divided-power expansion gives
the very same series in $B_{\rm dR}^+$
by \cite[pp.~129--130, (9.1.3)]{BCperiods}.
There its value is $a t_{\rm cyc}$ by
the logarithm identity on p.~61 of
that reference. The last ingredient is
the Tate--Sen theorem
\cite[Theorem~2.2.7, p.~15]{BCperiods},
applied over finite extensions of
$\Q_p$. Their completed algebraic
closures here are all $\C_p$.

\subsection{The local exponential column}

Fix a lift $b=b_\sigma$ and put
$\gamma_g=bgb^{-1}$ for
$g\in G_{\Q_p}$. Let $\chi$ be the
local character under consideration, with
strictly positive integer weight $k$
at $\sigma$, and values in a finite
extension of $\Q_p$. For a tensor
\[
       Y=\sum_i a_i\otimes B_i\in
           \overline\Q_p\otimes_{\Q_p} B_e
\]
and $\gamma\in G_{\Q_p}$ write
$m_\gamma(Y)=\sum_i\gamma(a_i)B_i$
in $B_{\rm dR}$. These operations
are well defined by bilinearity.

We call $Y$ a lift of a principal part
at $b$ for $\chi,k$ if
\begin{align}
    &t_{\rm cyc}^k m_1(Y)\in B_{\rm dR}^+,\qquad
          \Omega_Y=\theta(t_{\rm cyc}^k m_1(Y))\ne0,
                                                \label{szhpp09}\\
    &m_{\gamma_g}(Y)\in B_{\rm dR}^+
                                  \qquad(g\notin G_F),\label{szhoff09}\\
    &(\chi(g)\otimes\gamma_g)Y-Y=c_Y(g)\otimes1
                                   \qquad(g\in G_F),\label{szhdiff09}
\end{align}
where on the first tensor factor
$\chi(g)$ acts by multiplication,
and $c_Y$ is continuous with values
in $\overline\Q_p$. The coefficient
$\Omega_Y$ may equivalently be computed
using $\mu^k$ by the uniformizer
comparison. It is unrelated by definition
to the global period $\Omega$ in
\eqref{syoomega09}. The result of the
lift is the normalized exponential
column $e_{\chi,b}=c_Y/\Omega_Y$.
Equation \eqref{szhdiff09} implies
the cocycle identity directly because
$g\mapsto\chi(g)\otimes\gamma_g$ is
an action and the action on the right
hand coefficient line is by $\chi$.

\begin{prop}\label{szhunique09}
If a lift exists, the column it gives
is unique modulo coboundaries. For
every other lift $Y'$ the ratio
$\Omega_{Y'}/\Omega_Y$ is algebraic
over $\Q_p$.
\end{prop}
\begin{proof}
Choose a finite extension $J/F$ large
enough that $\gamma_g$ for $g\in G_J$
fixes all the first factors in both
lifts. Then for such $g$,
\[
         \chi(g)\gamma_g(m_1(Y))-m_1(Y)=c_Y(g)
\]
and multiplying by $t_{\rm cyc}^k$
and reducing gives
\[
          \gamma_g(\Omega_Y)
                     =\epsilon(g)^k\chi(g)^{-1}\Omega_Y
\]
since $\epsilon(\gamma_g)=\epsilon(g)$.
The same holds for $Y'$. By Tate--Sen
over $b(J)$ the ratio belongs to
$b(J)$, since $bG_Jb^{-1}=G_{b(J)}$.

Multiply $Y'$ in its first factor by
the inverse ratio, leaving its normalized
column unchanged, and set $V=Y'-Y$
after this replacement. Now $m_1(V)$
has pole order at most $k-1$. If it
has positive pole order $j$, the same
calculation at order $j$ gives a nonzero
leading coefficient $\Omega_V$ with
\[
           \gamma_g(\Omega_V/\Omega_Y)
                       =\epsilon(g)^{j-k}\Omega_V/\Omega_Y
                             \qquad(g\in G_J).
\]
This contradicts Tate--Sen with nonzero
twist $k-j$. Thus $m_1(V)$ is regular.

For $g\notin G_F$, $m_{\gamma_g}(V)$
is regular by \eqref{szhoff09}. For
$g\in G_F$ we have
\[
   \chi(g)\gamma_g(m_{\gamma_g^{-1}}(V))
                    =m_1(V)+c_{Y'}(g)-c_Y(g)
\]
by \eqref{szhdiff09}. The right side is
regular, so all the conjugate evaluations
are regular. Express $V$ on a basis of a
finite extension of $\Q_p$ containing
all its first factors. The matrix of
embeddings on that basis is invertible,
with its inverse also over
$\overline\Q_p\subset B_{\rm dR}^+$.
It follows that every second factor in
this expression belongs to $B_{\rm dR}^+$
and hence to $\Q_p$ by the intersection
property of $B_e$. Thus $V=a\otimes1$
with $a\in\overline\Q_p$, and
$c_{Y'}(g)-c_Y(g)=(\chi(g)-1)a$. Division
by the common leading coefficient proves
the claim.
\end{proof}

\subsection{The balanced lift}

At a balanced character the cyclotomic
weight in this normalization is one.
Indeed $\chi=\epsilon\phi$ with $\phi$
of finite order, so $\log\chi=\log\epsilon$.
Even modulo functions of the form
$\gamma_g\beta-\beta$ with $\beta\in\C_p$
on open subgroups this coefficient of
$\log\epsilon$ is unique. Otherwise
divide by the nonzero difference of two
integer weights to get
$\gamma_g\beta-\beta=\log\epsilon(g)$
on such a subgroup. Choose $a$ large
so that $p^a\beta$ and the multiples
$p^a\log\epsilon(g)$ are in the disc
of convergence of the exponential.
Then $y=\exp(p^a\beta)$ is nonzero
and $\gamma_g y=\epsilon(g)^{p^a}y$,
since $\mu_p\subset F$ and $p$ is odd.
This contradicts Tate--Sen over the
finite extension fixed by the conjugated
open subgroup.

Take the data of \S\S\ref{szf09}--\ref{szg09}
with $s=2n$. For each $u_j$, choose a
compatible system of roots as in
\eqref{szfk09} and put
\[
    X_j=\epsilon(b)^{-1}
             \frac{\mathcal L(b\underline u_j)}{t_{\rm cyc}}
                       \in B_e .
\]
The membership follows since numerator
and denominator both have Frobenius
eigenvalue $p$. The element has at
most a simple pole, with
\[
     \theta(t_{\rm cyc}X_j)=\epsilon(b)^{-1}
                                    b(\log u_j),\qquad
     \epsilon(h)\gamma_h X_j-X_j=\kappa_{u_j}(h)
                                   \quad(h\in G_L).
\]
Indeed $h\underline u_j/\underline u_j$
is $\underline\zeta^{\,\kappa_{u_j}(h)}$
by \eqref{szfk09}, and $b$ multiplies
this exponent by $\epsilon(b)$.

Form the tensors
\[
         Y_j=\sum_{a\in G}
                  \chi(\widehat a)\otimes\gamma_{\widehat a} X_j .
\]
They satisfy
\begin{equation}\label{szhsh09}
           (\chi(g)\otimes\gamma_g)Y_j-Y_j
                          =c_{\phi,u_j}(g)\otimes1
                                   \qquad (g\in G_F).
\end{equation}
In fact $g\widehat a=\widehat c h_{g,a}$
with $c=\bar g a$, and
$\chi(h_{g,a})=\epsilon(h_{g,a})\in\Z_p^\times$.
Move this last factor to the second
tensor factor and apply the formula
for $X_j$. As $c$ runs through $G$
we recover the original sum and the
additional terms of \eqref{szfsh09}.

\begin{thm}\label{szhbal09}
At each balanced character at a sufficiently
high level, \eqref{szgexp09} gives the
normalized exponential columns for the
lifts $b_\sigma$. In particular
\eqref{szebound09} holds for these
columns and for any other representatives
obtained from \eqref{szhpp09}--\eqref{szhdiff09}.
\end{thm}
\begin{proof}
Let $q_j=(R_\phi^{-1})_{j,\sigma}$,
which belongs to $\overline\Q_p$
by Lemma~\ref{szgresdet09}. Use
$Y=\sum_j(q_j\otimes1)Y_j$.
By \eqref{szhsh09} this gives the
cocycle $\sum_j q_j c_{\phi,u_j}$.
For every $\gamma\in G_{\Q_p}$
the element $m_\gamma(Y)$ has at most
a simple pole. Its leading coefficient is
\begin{equation}\label{szhlead09}
 \theta(t_{\rm cyc}m_\gamma(Y))
    =\epsilon(b)^{-1}
       \sum_{a,j}\gamma\big(q_j\phi(a)\big)
                       b\widehat a(\log u_j).
\end{equation}
Indeed the factor $\epsilon(\widehat a)$
in $\chi(\widehat a)$ is rational over
$\Q_p$ and cancels the inverse factor
from the action on $t_{\rm cyc}^{-1}$.
At $\gamma=1$ the sum is one by
\eqref{szgres09} and the choice of
the column of the inverse matrix.

For $\gamma=\gamma_g$ with $g\notin G_F$
apply $\gamma^{-1}$ to the sum. In
place of $b\widehat a$ we have
$b g^{-1}\widehat a$ and the coefficients
are now $q_j\phi(a)$. The embedding
$\sigma'=b g^{-1}|_F$ differs from
$\sigma$, and $b g^{-1}=b_{\sigma'} h$
for some $h\in G_F$. Since $L/F$ is
Galois, $h$ permutes the elements
$\widehat a|_L$ by left translation on
$G$. Thus the transformed sum is
\[
                   \phi(\bar h)^{-1}
                            \sum_j R_\phi(\sigma',j)q_j=0.
\]
The at most simple pole is therefore
regular, proving \eqref{szhoff09}.
We have obtained \eqref{szhpp09} with
$k=1$ and $\Omega_Y=\epsilon(b)^{-1}$.
Division by this unit gives exactly
\eqref{szgexp09}. Use
Proposition~\ref{szhunique09} and
the fact that the $\lambda_i$ kill
coboundaries to apply
Theorem~\ref{szglower09} to all the
indicated representatives.
\end{proof}

This proves the balanced lower bound
for the period normalization needed
in \eqref{szerec09}. The proof did
not construct the rows in that identity
or a lift on the one-sided characters.

\begin{prop}[A positive minor suffices]\label{szhpositive09}
Use the normalized balanced columns of
Theorem~\ref{szhbal09}. Suppose only
the positive side of \eqref{szeeval09}
holds, with the same $P_I^+\in B^\dagger$
on the balanced and the one-sided characters.
There is a fixed $I$ for which $P_I^+$
is a unit. The positive forms of
\eqref{szec09} satisfy the criterion of
Corollary~\ref{sxgtest09} and satisfy
\eqref{szedual09} with this $I$.
\end{prop}
\begin{proof}
Fix a balanced character. Choose
$\gamma\in G_{\Q_p}$ fixing $\zeta$
and acting on $F_0$ by conjugation.
Indeed $F_0$ is unramified quadratic
and $\Q_p(\zeta)$ is totally ramified
by the Eisenstein polynomial
$\Phi_{p^{2n}}(1+T)$. Extend the action
continuously to $\C_p$. It fixes the
values of $\chi,\phi$ and $\nu_n$,
and interchanges the two sets of embeddings
by left composition.

First, for every $I$,
\[
               |\det E_I^+|=|\det E_I^-|.
\]
Indeed $C_\phi$ has entries in
$\Q_p(\zeta)$ by \eqref{szfsh09} in
a fixed Tate basis. The calculation in
Theorem~\ref{szglower09} writes row
$\sigma$ of $\gamma R_\phi$ as a unit
times row $\gamma\sigma$ of $R_\phi$.
Thus column $\sigma$ of $\gamma(R_\phi^{-1})$
is a unit times column $\gamma\sigma$
of $R_\phi^{-1}$. Apply \eqref{szgexp09},
whose remaining factors are units.
Changing representatives by coboundaries
does not affect these matrices.

We next show $\|X_+\|=\|X_-\|$ in the
coefficient supremum norm. In the formula
\eqref{syux09} on side zero apply $\gamma$
to coefficients and substitute $X_i^p$
for each $X_i$. This permutes the strictly
negative exponent indices by multiplication
by $p$, preserving the norm after projection.
A radius $r$ becomes $r^{1/p}$, admissible
on side one with the same parameter range
by \eqref{sytrange09}. By
Lemma~\ref{syqzero09} write
$\gamma\xi_0=\kappa\cdot\xi_0$
with $\kappa\in O_0^\times$, since
$Q_0$ has rational coefficients and the
valuation is unchanged. Write
$\xi_1=\lambda\cdot\Pi^{-1}\xi_0$
as in \S\ref{syt09}, and set
$c=\overline{\kappa^{-1}}\lambda$.
For each coordinate $a_i$ of $a\in F$,
\[
   \Pi(a_i\cdot\xi_1)
       =\overline{a_i\lambda}\cdot\xi_0
       =\gamma((c a_i)\cdot\xi_0)
\]
by \eqref{syqpi09} and conjugation of the
scalar action. Thus on the parameter set
the original argument is $ca$. Multiplication
by $c$ preserves the shell. For the constant
unit test function the transformed locally constant
factor is therefore the side-one factor
times $\nu_n(c)^{-1}$, by uniqueness of the
idempotents in \S\ref{syt09}.

In fact the substitution identifies the
two denominator ideals, since
\[
 (\gamma Z_0)(\Pi X)=\gamma(P_0)Q_1(X),
 \qquad
 (\gamma C_0)(\Pi X)=
              p Q_0(X)/\gamma(Q_1(\xi_0)).
\]
These are unit scalar multiples of $Z_1$
and $C_1$, respectively, by
\eqref{syqper09} and \eqref{syrperiod09}.
Consequently the factors $Y_{0,\sigma}$
become unit multiples of $Y_{1,\gamma\sigma}$,
also for inversion on the selected component.
Finally $\gamma(\det B_0)=\pm\det B_1$,
and at weight one the polynomials in
\eqref{syupol09} are constant. This proves
the norm equality.

As $n$ grows, both specialized families
$A^+,A^-$ have norms tending to one,
uniformly in the primitive root. Indeed
the bound following \eqref{szbupper09}
applies to each array and to the inverse
of its fixed unit entry at the character
$\epsilon$. Thus \eqref{szcboth09} gives
$|u_+/u_-|\to1$, and \eqref{szcprod09}
gives $|u_+|^2=p^{nd+o(1)}$. By Laplace
expansion and the equality of minor norms,
\[
 p^{nd-o(1)}\le |\det(E^+,E^-)|
    \le \max_I |\det E_I^+|^2
    = |u_+|^2\max_I |P_I^+[\chi]|^2 .
\]
Here we used Theorem~\ref{szhbal09} and
$|\chi(p)|=1$. In particular, even before using interpolation,
the first inequality and the minor symmetry
together with Proposition~\ref{szgupper09} give
\[
       p^{mn-o(1)}\le\max_I|\det E_I^+|
                   \le p^{mn+m\delta_n/2}.
\]
By Lemma~\ref{szgstable09} the upper exponent
is $mn+O(p^{-n})$. Thus, uniformly in the
primitive root,
\[
                    \max_I|\det E_I^+/u_+|\longrightarrow1.
\]
This limit alone gives no simultaneous
congruences for the normalized minors.
Returning to the interpolating family, if
all the finitely many $P_I^+$ were nonunits,
$\max_I |P_I^+[\chi]|^2$
would have upper limit at most
$|\varpi|^2<1$, a contradiction.
Use Lemma~\ref{szcunit09} to invert one
fixed $P_I^+$. The positive row replacements
in Theorem~\ref{szehalf09} now give
\eqref{szedual09} at all sufficiently high
one-sided characters for each twist. The identity
block on $J$ in $c^+$ gives independence
after reduction, as required.
\end{proof}

\begin{prop}[A one-sided pivot criterion]\label{szhpivot09}
Use only the one-sided characters of \S\ref{sze09}, with the columns of
Theorem~\ref{szmex09}. Write
\[
 y_I=\frac{F_k\det E_I^+}{u_+\chi(p)^n}.
\]
Interpolation means evaluation of one element of $B^\dagger$ at all
sufficiently high levels for each fixed twist, for every primitive
root at those levels. Write $L(z)$ for the upper limit as $n\to\infty$
of the maximum of $|z|$ over the primitive roots at level $n$ with
trivial finite twist. The following conditions are equivalent.
\begin{enumerate}
\item All $y_I$ interpolate and $\max_I L(y_I)\ge1$.
\item For some fixed increasing $I$, $L(y_I)\ge1$ and both $y_I$
and its $m^2$ single row replacements interpolate.
\item For some such $I$, $y_I$ interpolates by a unit $P_I^+$
and the ratios $y_{I(i_a\mapsto j_b)}/y_I$ interpolate,
where $J=I^c$ and replacements are in place.
\end{enumerate}
In each case the positive forms in \eqref{szec09} obtained from
the interpolated ratios satisfy the criterion of Corollary~\ref{sxgtest09}
and satisfy \eqref{szedual09}. The columns are independent
eventually for each fixed twist.
\end{prop}
\begin{proof}
The first condition implies the second by finiteness and alternation.
For the second, specialize at the trivial finite twist. The estimate
after \eqref{szbupper09} gives upper limit at most one for every
interpolant and strictly less than one for a nonunit. Indeed the
fixed character on $C$ takes the finitely many generators into
principal units. In a finite coefficient extension let $q<1$ bound
their distances from one and $|\varpi|$. For a nonunit in
$\mathcal B(c,M)$ the term of filtration zero has norm at most
$q|t|^{-M}$ by reduction, and terms of filtration $l\ge1$ have
norm at most $|t|^{-M}(q|t|^{-c})^l$, where $t=\zeta-1$.
As $|t|\to1$ these bounds give upper limit at most $q$ uniformly
in the root. Thus $P_I^+$ is a unit by Lemma~\ref{szcunit09}.
Evaluating its inverse shows that the pivot is eventually nonzero
at every fixed twist and permits division in the third condition.

Conversely let $Q^+_{ba}$ interpolate the ratios in the third
condition. Form $U$ with rows $U_I=1_m$ and $U_J=Q^+$.
Expansion in the replaced row gives
$E_J^+=Q^+[\chi]E_I^+$, since terms involving any other pivot
row have a repeated row. Hence $E^+=U[\chi]E_I^+$, so for each
ordered list $K$ the element $P_I^+\det U_K$ interpolates $y_K$.
Applying the upper bound to the unit and its inverse gives
$|y_I|\to1$ uniformly at the trivial twist. This proves the first
condition. The invertible pivot proves column independence.
The identity block on $J$ gives residual independence of the forms,
and \eqref{szddual09} with the pivot equality gives
\eqref{szedual09} with $\beta_v=P_I^+/\delta_I$.
\end{proof}

The scalar condition matters. Multiplication of one column by $p$
preserves every replacement ratio but changes a pivot with
$L(y_I)=1$ to one with $L(y_I)=p^{-1}$.

\section{The global volume at a one-sided character}\label{szi09}

We now separate the local interpolation
problem from the global assertion about
special values. Different presentations
give global determinants differing by a
single integral unit. A further unit is
required in the comparison with the
special values.

\subsection{Specializing the global equations}

Use the data of Theorem~\ref{syzclass09}.
Use the same order of the places over
$p$ and of the embeddings at each
place in every determinant. The system
of roots is
$\zeta_a=\iota^{-1}(\exp(2\pi i/p^a))$.
Allow also an auxiliary imaginary
quadratic subfield of $E$ in which $p$
splits, as in the application to
the family of fields. The weights and
period use the inert field $E_0$.
Fix $S\supseteq X$ with $X$ as in
\S\ref{sxt09}. Write
\[
    D=[E:E_0]=[E:\Q]/2,\qquad
    m_v=[E_v:E_{0,p}],\qquad
          \sum_{v\mid p}m_v=D .
\]
Indeed $E\otimes_{E_0}E_{0,p}$ is the
product of the $E_v$ above $p$. Put
$G_S$ equal to the maximal pro-$p$
Galois group of $E$ unramified at all
finite places outside $S$. Its
abelianization is $C_S$. Both groups
are topologically finitely generated.
Indeed degree $p$ extensions unramified
outside $S$ form a finite set by the
ordinary finiteness argument in the
proof of Lemma~\ref{fintest9}. Thus
$\operatorname{Hom}_{\rm cont}(G_S,\mathbf F_p)$
is finite, and the generator argument
of Proposition~\ref{sxgloc09} applies
to $G_S$.

Take the relative module of
Proposition~\ref{sxhpres09} at this
ordinary modulus for the untwisted
character
\[
          G_S\longrightarrow\Z_p[[C_S]]^\times,
                           \qquad g\longmapsto [\bar g].
\]
Impose local primitives at all $t$
tame places of $S$ with one marked
primitive equal to zero. Choose a
presentation with matrix $D_S$ of
$N-D$ rows on $N=g+t-1$ generators,
where $g$ is the length of the chosen
list of group generators. Include
zero rows if necessary as in that
proposition. For a character
$\chi=\psi\tau\zeta^\ell$
of \eqref{sxnchi09} let $D_\chi$
be the matrix obtained by evaluation
at $\chi$. Let $H^1_S(\chi)$ denote
continuous degree-one cohomology of
$G_S$ with coefficients in the line
$\C_p$ on which $g$ acts by the
scalar $\chi(g)$. Use the same
coefficient convention locally.

\begin{lem}\label{szispec09}
There is a natural identification
\[
              \ker D_\chi\simeq H^1_S(\chi).
\]
In particular the dimension of this
cohomology is at least $D$.
\end{lem}
\begin{proof}
The kernel consists of cocycles with
the specified primitives. Indeed the
argument after \eqref{szddel09} with
the compact module spanned over the
integers of a finite extension by the
generator values applies here as well.
Include the finitely many primitive
coordinates in this module. The free
cocycle then satisfies precisely the
specialized equations, since the rows
of $D_S$ generate all the relations
before specialization. This argument
specializes the presentation, without
any assertion that taking its kernel
commutes with specialization.

At a tame $w\in S$ of residue cardinality
$q$ use the generators $f$ (geometric
Frobenius) and $i$ (inertia) of
\S\ref{moving9}. We have
$fif^{-1}=i^{q^{-1}}$. The complex
absolute value of $\chi(f)$ under
$\iota$ is $q^{-k/2}$, since this holds
for $\psi$ and the two finite twists
have absolute value one even when
ramified. Thus $\chi(f)\ne1,q^{-1}$.
Subtract from a local cocycle $h$
the coboundary of $h(f)/(\chi(f)-1)$,
so that now $h(f)=0$. We have
\[
             \chi(f)h(i)=h(i^{q^{-1}}).
\]
If $\chi(i)=1$, the right side equals
$q^{-1}h(i)$ by continuity from
nonnegative integral exponents.
Otherwise it is
\[
           \frac{\chi(i^{q^{-1}})-1}{\chi(i)-1}h(i)
                      =h(i)
\]
by the same continuity and the
conjugacy relation. In both cases
$h(i)=0$, hence the adjusted cocycle
vanishes by density. Consequently
every local restriction has a unique
primitive. Subtract the global
coboundary of the primitive at the
marked place. This gives precisely
one representative of each class with
that primitive zero. The other primitives
are then determined, proving the
identification and the dimension bound.
\end{proof}

\subsection{Gluing exterior forms}

At each $v\mid p$ choose local data
as in \S\ref{szd09}. Use the local
character $\chi_v$ induced by $\chi$.
For any fixed $\tau$ and sufficiently
high levels we have the local volumes
$\mathcal D_{\chi_v}$ and the local
degree-one cohomology spaces
$H^1_v(\chi_v)$ of dimension $2m_v$,
by \eqref{szddel09} and the paragraph
following it. Suppose given local
columns $e_v=(e_{vi})_{1\le i\le m_v}$
of cocycles. Write $L_v$ for the span
of their classes in $H^1_v(\chi_v)$.
The exterior form
\[
           \mathcal C_v=\mathcal C_{\chi_v}(e_v)
          \ \in\ \bigwedge^{m_v} H^1_v(\chi_v)^*
\]
of \eqref{szddual09} descends to this
space by the annihilation of
coboundaries. It is zero for dependent
classes and otherwise is a wedge of
a basis of the annihilator of $L_v$.

Pull these exterior forms back by the
restriction maps on $H^1_S(\chi)$.
A linear functional on this space can
be lifted to a row of length $N$ by
Lemma~\ref{szispec09}. Any two lifts
differ by the span of the relation
rows, by linear algebra on $\ker D_\chi$.
Define
\begin{equation}\label{szivol09}
  V_\chi=\Delta_\chi\left(
                 \bigwedge_{v\mid p}\operatorname{res}_v^*
                                             \mathcal C_v\right),
   \qquad
    \Delta_\chi(y_1\wedge\cdots\wedge y_D)=
        \det\begin{pmatrix}D_\chi\\
                            \widetilde y_1\\\vdots\\
                            \widetilde y_D\end{pmatrix}.
\end{equation}
Here a star denotes the dual map and
its action on exterior powers. The
tilde indicates any row lift. These
definitions are independent of the
lifts by alternation. They require
no injectivity of any local group
homomorphism. In particular for a
linear combination of local evaluations
annihilating coboundaries we may take exactly that combination
of global evaluations on the images
of the local elements. This follows
by restricting it to the kernel.

\begin{prop}\label{sziinj09}
If $\dim L_v=m_v$ for every $v\mid p$,
then $V_\chi\ne0$ if and only if
\begin{equation}\label{szimap09}
        H^1_S(\chi)\longrightarrow
                \bigoplus_{v\mid p} H^1_v(\chi_v)/L_v
\end{equation}
is injective. In this case the map is
an isomorphism. If any local list of
classes is dependent, $V_\chi=0$.
\end{prop}
\begin{proof}
The last case follows from the definition
of $\mathcal C_v$. Otherwise the target
of \eqref{szimap09} has dimension $D$.
If $D_\chi$ has deficient row rank, the
determinant vanishes and the source has
dimension greater than $D$. If the rows
are independent, take $R$ with
$D_\chi R=1_{N-D}$ and $H$ with columns
a basis of the kernel. Write $Y$ for
the $D$ rows lifting the ordered local
forms, including their scalar multipliers
in the chosen wedge decompositions.
Then
\begin{equation}\label{szibasis09}
               V_\chi=\frac{\det(YH)}{\det(R,H)} .
\end{equation}
Indeed $(R,H)$ is invertible by applying
$D_\chi$ first to a relation among its
columns. Right multiplication by this
matrix gives the block determinant
formula. Since $YH$ is the matrix in
the chosen coordinates of
\eqref{szimap09}, the assertions follow.
\end{proof}

In particular when calculating with a
cohomology basis one must keep the
denominator in \eqref{szibasis09}.
It need not be one for that basis.

By contrast, a change of the original
presentation of the prescribed size
difference or of the marked place
multiplies the volumes by the evaluations
of a single unit in $\Z_p[[C_S]]$.
Indeed apply Corollary~\ref{sxhun09}
to the untwisted character. For each
$\chi$ the theorem applies to the
local linear forms with values in $\C_p$,
the coefficient algebra obtained
by evaluation at $\chi$. Its unit
is independent of this algebra and
the linear combinations used. A change
of the local presentation for the same
local module changes its volume by
one local integral unit by
Lemma~\ref{sxhbasis09}, thus the
corresponding exterior form by the
inverse unit by \eqref{szddual09}.
When pushed forward and multiplied,
these too give one integral unit
at $S$.

\subsection{The same local factors in the two evaluations}

Use the normalized columns of
Theorem~\ref{szhbal09} at the balanced
characters and of Theorem~\ref{szmex09}
at the one-sided characters. The latter
construction in \S\ref{szm09} is independent
of the comparison proved here.

The local assertion we require at each
$v\mid p$ is any of the equivalent conditions of
Proposition~\ref{szhpivot09}. A sufficient two-family assertion
by Proposition~\ref{szhpositive09} is the positive half of
\eqref{szeeval09}. For each increasing
$I$ of size $m$ require one $P_I^+\in
B^\dagger$ on the local group $C$,
valid on both sets of characters of
\S\ref{sze09}, with the indicated
thresholds for each fixed twist.
Extend by alternation to other orders.
The positive rows in \eqref{szerec09}
suffice by Lemma~\ref{szesum09}.
Take a common coefficient ring
$\mathcal O$ of the indicated kind,
enlarging by a finite extension if
necessary. All constructions below
are over this ring. We make no claim
of descent to a specified smaller
ring without additional hypotheses.

Use the primitive families $A_v^+$ of
Theorem~\ref{szcsplit09} and
Corollary~\ref{szcclass09} to construct
$\Theta_S$, retaining the scalars in
\eqref{syplam09}. Use the corresponding
$c^+_v$ from \eqref{szec09} for the
local forms in $\Xi_S$ of \S\ref{sxh09}
at $x=1$ in rank one. The choices in
these local constructions are made on
the local groups, once for every $S$.
Let $\beta$ denote the product of the
images of the $\beta_v$ of
\eqref{szedual09} in $B_{\mathcal O}(H_X)$.

\begin{thm}\label{sziglu09}
Under the local assertion, $\beta$ is
a unit, the local classes used for
$L_v$ are independent at sufficiently
high characters and the forms defining $\Xi_S$
satisfy the criterion of Corollary~\ref{sxgtest09}.
There is a unit
$v_S\in A_{\mathcal O}(C_S)^\times$
such that, writing
$R_\tau=(v_S J_S(\beta)\Xi_S)(\psi\tau)$,
we have \eqref{sxmover09} for $R_\tau$
and
\begin{equation}\label{szilocal09}
           ((k-1)!)^D V_\chi=
                  \lambda_{n,\chi} R_\tau(\zeta-1).
\end{equation}
The identity holds for every fixed $\tau$
at every sufficiently large level and
all primitive roots of that level.
\end{thm}
\begin{proof}
Apply Proposition~\ref{szhpivot09} at
each place for the units and the pivot criterion.
Independence of the local classes already follows from
Lemma~\ref{szmindep09}, independently of interpolation.

Twist $D_S$ and the universal evaluations
by the global version of \eqref{szdtw09},
with target $A_{\mathcal O}(C_S)$.
The resulting representation over
this ring is the one for $\Xi_S$, and
the relations present the new relative
module by Proposition~\ref{sxhpres09}.
In fact the twist is continuous local,
since each group element maps to an
element congruent to one modulo the
maximal ideal, the map on coefficients
is local and the finite quotient
construction of \S\ref{szd09} applies.
With the appended rows $c^+_v$ the
resulting determinant is $v_S\Xi_S$
for a single unit $v_S$ as stated,
by Corollary~\ref{sxhun09}.

All its entries and $J_S(\beta)$
belong to a common $D_{C'}$ of
\S\ref{syw09} for the global group.
Indeed the twisted entries coming from
the presentation are ordinary power
series, the local forms are finite
linear combinations of commutator
evaluations over the corresponding
local rings $B^\dagger$, and every
pushforward preserves the augmentation
filtration. For $\psi\tau$ the image
of the coefficient ideal $I_0$ of
\S\ref{syw09} is bounded in norm by
some $a<1$, since the values are
principal units in a common discretely
valued field. Choosing $r<1$ with
$r^{C'}\ge a$ proves \eqref{sxmover09}
directly from \eqref{sywnorm09}.
At $z=\zeta-1$ with $|\zeta-1|\ge r$
all finite products and determinants
therefore specialize multiplicatively.
The twisted relation matrix specializes
to $D_\chi$, and the twisted evaluation
rows to the corresponding specialized
evaluations, since the local characters
and $\ell$ are restrictions of the
global ones.

Finally insert \eqref{szedual09} at
each place into \eqref{szivol09}.
The factorials multiply to $((k-1)!)^D$.
The local scalars $u_+\chi_v(p)^n$
give exactly \eqref{syplam09}.
The remaining local scalars give the
evaluation of $J_S(\beta)$ and the
remaining determinant the evaluation
of $v_S\Xi_S$. This proves
\eqref{szilocal09}.
\end{proof}

Thus the remaining global assertion
for this construction is that for
each $S$ there is one unit measure
$c\in D_K^0(C_S)^\times$ as in
\S\ref{sxm09} such that
\begin{equation}\label{sziglobal09}
           \Omega^{-kD} L_S(\chi)=
                     \left(\int_{C_S}\chi\,dc\right) V_\chi
\end{equation}
on the high characters. Multiplication by
$((k-1)!)^D$ gives precisely
\eqref{sxodet09}, by \eqref{szilocal09}.
This equivalence uses no $p$-adic
unit assertion about the factorial.
Its cancellation takes place in a
field of characteristic zero.

\subsection{Finite congruences for the local minors}

We give a separate criterion for the two-family assertion.
Restricting the lists below to one-sided characters gives, by the same
proof, a criterion for each interpolation in the second condition of
Proposition~\ref{szhpivot09}. The lower bound on the pivot must
then be checked separately.
It does not require a choice of the
measures in \eqref{szerec09}.
Fix one place, the coefficient ring
$\mathcal O$ and an increasing $I$.
For a triple $x=(\eta,n,\zeta)$
of \S\ref{sze09} write
\[
 t_x=\zeta-1,\qquad \chi_x=\eta\zeta^\ell,\qquad
 y_x=\frac{F_{k_+}\det E_I^+}{u_+\chi_x(p)^n}.
\]
The columns and scalar here are taken at $x$.
Choose topological generators $g_1,\ldots,g_r$
of $C$ and put $X_i=[g_i]-1$,
$X_i(x)=\eta(g_i)-1$ and
$q_x=\max(|\varpi|,\max_i|X_i(x)|)$.
In particular $q_x<1$ by the pro-$p$
property.

\begin{prop}\label{szifinite09}
A single $P_I^+\in B^\dagger$ satisfies
\eqref{szeeval09} on the required characters
if and only if the following conditions hold.
One can choose integers $c,M\ge0$ and
level thresholds as in \S\ref{sze09},
retaining all primitive roots above
each threshold, so that $q_x<|t_x|^c$
and the following congruences are solvable.
For every finite list of retained characters
and every integer $b\ge1$, the same
coefficients $a_{j,h,v}\in\mathcal O$
must work throughout that list in
\[
 \left|y_x-\sum_{j,h,v}a_{j,h,v}
      t_x^{j-M}
      \left(\frac{\varpi}{t_x^c}\right)^h
      \prod_{i=1}^r
      \left(\frac{X_i(x)}{t_x^c}\right)^{v_i}
       \right|\le|\varpi|^b .
\]
Here $j,h\ge0$ and $v\in\Z_{\ge0}^r$.
Keep only indices for which
$|t_x|^{j-M}(q_x|t_x|^{-c})^{h+|v|}>
|\varpi|^b$ at some character of the list.
The coefficients may depend on the list
and precision.
\end{prop}
\begin{proof}
By Lemma~\ref{sywnull09} applied to a
singleton, $B^\dagger$ is the union of
the classes $\mathcal B(c,M)$.
For fixed bounds this class consists
exactly of the series
\[
 z^{-M}\sum_{j,h,v} a_{j,h,v}z^j
        (\varpi z^{-c})^h
        \prod_i(X_i z^{-c})^{v_i}.
\]
Indeed group terms by $l=h+|v|$ and
use the definition following \eqref{syacomp09}.
Conversely the coefficient at shift
$-cl-M$ belongs to $(\varpi,X_1,\ldots,X_r)^l$
in $A$. Expand it in degree $l$ monomials
in these generators with coefficients
in $A$, then expand those coefficients
in $z$ and the $X_i$ over $\mathcal O$.
This is possible by the power series
description there, also for torsion
generators since their group elements
are $1+X_i$. Extra factors $X^w$ increase
the index $v$ by $w$ and the index $j$
by $c|w|$. Only finitely many terms
contribute to each resulting index.
No independence of the monomials is needed.

For fixed $\eta$ the strict radius
condition holds eventually. The bound
in the statement tends to zero off
finite sets, proving convergence and
the necessity of the truncated congruences.
For sufficiency impose all these congruences
at once. Each involves finitely many
coefficients to finite precision, since
even a multiplier of norm greater than
one requires only finitely many extra
digits. Use as unknowns the residues of
every coefficient modulo every positive
power of $\varpi$, and impose compatibility
under reduction. Every finite subsystem
has a solution by taking the union of
its lists of characters and the greatest precision,
extending omitted coefficients by zero.
Terms omitted at a lower precision
cannot change its congruences.

Enumerate the countably many residue
unknowns. Suppose the values already
chosen extend to a solution of every
finite subsystem separately. For each
such subsystem the possible next values
form a nonempty coset of a submodule of
$\mathcal O/\varpi^a$ for the relevant
$a$, by linearity of the congruences.
Choose a coset whose submodule has
least length. It lies in every other
coset, since combining the two systems
gives a nonempty subcoset of both and
the length cannot decrease. Choosing
a value there preserves the induction
hypothesis. Each constraint is then
satisfied since it involves only finitely
many unknowns. Completeness gives actual
coefficients, and letting $b$ increase
proves the desired equalities.
This argument allows an infinite residue field.
\end{proof}

The one-sided values alone determine
the interpolant if it exists, by the
unshifted separation argument of
Lemma~\ref{szcunit09} on $C$ with twist
$\psi_v$. In fact for fixed bounds and
thresholds, a balanced value at an
retained character is determined to any
given precision by finitely many
one-sided congruences. To see this,
take differences with zero one-sided
data. Modulo the requested precision,
all possible balanced values lie in
a finite-length $\mathcal O$-module:
the finitely many retained multipliers
generate it modulo the ball of that
precision, and each is killed there by
a power of $\varpi$. The possible values
under finite systems of homogeneous
one-sided congruences are submodules.
One of least length lies in all the
others. Each of its elements can be
imposed as an additional congruence on the values
in the preceding construction, so occurs
for a series vanishing on all the
one-sided characters. By separation it is zero.
This proves determination, without
establishing agreement with the prescribed
balanced values. The congruences still
have to be verified for the arithmetic
minors at every precision.

\section{Recovering a single integral unit from the high characters}\label{szj09}

We give a criterion for the full unit
assertion \eqref{sziglobal09}. A separate
weaker estimate will be enough for the
coefficient criterion. The criterion here
uses only characters at which the
volumes have been defined.

\subsection{Approximation by high characters}

Let $C$ be a finitely generated abelian
pro-$p$ group, let $\psi:C\to\C_p^\times$
be a continuous character and let
$\ell:C\to\Z_p$ be a continuous
homomorphism to the additive group.
All the character values have norm
one, by compactness and the group law.
Their reductions are trivial since
the image after reduction is a finite
$p$-group in a field of characteristic
$p$. For each finite character $\tau$
choose an infinite set $N_\tau$ of
positive integers, and use the family
\begin{equation}\label{szjfamily09}
         \mathcal T=
           \{\psi\tau\zeta^\ell:
               n\in N_\tau,\ 
               \zeta\text{ primitive of order }p^{2n}\}.
\end{equation}
The union over $\tau$ is understood.
We may retain repetitions with the
original indices.

\begin{lem}\label{szjdense09}
The linear span over $\C_p$ of
$\mathcal T$ is dense in the space
of continuous $\C_p$-valued functions
on $C$ for the supremum norm. For each
$\tau$ and any $j$ distinct levels in
$N_\tau$, a combination using just
those levels for $\tau$ approximates
$\psi\tau$ with error at most $p^{-j}$.
\end{lem}
\begin{proof}
For those levels let $B$ consist of
all the corresponding $\zeta-1$, and put
\[
    H(T)=\prod_{\alpha\in B}(T-\alpha),
     \qquad
    b_\alpha=\prod_{\beta\in B\setminus\{\alpha\}}
                              \frac{-\beta}{\alpha-\beta}.
\]
Then $|H(0)|=p^{-j}$ by the cyclotomic
product in Lemma~\ref{sxmann09}.
For a polynomial $f$ over the valuation
ring of $\C_p$, division by the monic
$H$ gives an integral quotient and
remainder. The remainder at zero is
$\sum_\alpha b_\alpha f(\alpha)$
by interpolation at the distinct
nodes. Thus
\[
         \left|f(0)-\sum_\alpha b_\alpha f(\alpha)\right|
                                      \le p^{-j}.
\]
Apply this to truncations of $(1+T)^x$
for $x\in\Z_p$. The coefficients are
integral by continuity from nonnegative
integers. The truncations converge at
every node, and each value is
$\zeta^x$ with $\zeta=1+\alpha$, again
by continuity. Therefore with
$x=\ell(g)$ the same bound holds for
the difference between $1$ and the
indicated sum of character values.
Multiply by $\psi(g)\tau(g)$ to obtain
the asserted uniform approximation.

By finite Fourier inversion as in
\eqref{sxmproj09} the span of the
finite characters contains every
locally constant function. These
functions are uniformly dense by
compactness and finite coset partitions.
Multiplication by $\psi$ is an isometry
onto the same space of continuous
functions, which proves the result.
\end{proof}

\subsection{The finite inequalities}

Let $a_\chi,b_\chi\in\C_p$ for the
characters $\chi=\chi_x$ of these triples, with $a_\chi\ne0$.
Consider the following two requirements.
\begin{enumerate}
\item For every finite list of characters
$\chi_i$ and scalars $d_i\in\C_p$,
\begin{equation}\label{szjineq09}
     \left|\sum_i d_i a_{\chi_i}\right|
       \le \max_{g\in C}
              \left|\sum_i d_i b_{\chi_i}\chi_i(g)\right|.
\end{equation}
The maximum can be evaluated on a
finite quotient, since the common
factor $\psi$ has norm one and all
remaining characters have finite order.
\item For at least one character,
$|a_\chi|=|b_\chi|$.
\end{enumerate}

\begin{thm}\label{szjunit09}
These two requirements hold if and
only if some complete valued extension
$K$ of $\C_p$ admits a unit
$c\in D_K^0(C)^\times$ with
\begin{equation}\label{szjmom09}
              a_\chi=b_\chi\int_C\chi\,dc
                                      \qquad(\chi\in\mathcal T).
\end{equation}
In that case all $b_\chi$ are nonzero
and the measure is unique, already
defined over $\mathcal O_{\C_p}$.
\end{thm}
\begin{proof}
If a unit exists, integration is a
contraction by \S\ref{sxm09}. Applying
it to a finite combination gives the
inequality. Integrating $\chi$ against
the measure and its inverse gives two
numbers of norm at most one whose
product is one, so equality of the
individual norms holds at every character.

Conversely, take one term at a time in
\eqref{szjineq09}. We get $b_\chi\ne0$.
Send $\chi$ to $a_\chi/b_\chi$.
Using $d_i/b_{\chi_i}$ in place of
$d_i$ in \eqref{szjineq09} shows that
this assignment preserves every linear
relation, including equality between
different presentations of the same
character. It defines a linear contraction on
the span. By Lemma~\ref{szjdense09}
and completeness it extends uniquely
to a linear contraction on all
continuous functions. Apply it to
indicators of cosets of open subgroups.
The values are integral, and addition
of indicators proves compatibility
under projection of finite quotients.
They thus define a measure
$c\in D_{\C_p}^0(C)$ representing
the contraction, first on locally
constant functions and then on all
continuous functions by density.

At a character giving equality the value
of the contraction has norm one.
Since $\sup_g|\chi(g)-1|<1$ by compactness
and trivial reduction, its value on
$1$ has norm one as well. This is the
augmentation of $c$. Over every finite
quotient $P$ of $C$ the group ring
over the residue field has nilpotent
augmentation ideal. Indeed the ideal
is generated by finitely many
$[g]-1$, each killed by raising it
to the power $|P|$. Thus the reduction
of $c_P$ is invertible. Multiplication
by $c_P$ on the integral group ring
has determinant with nonzero residue
and so has an integral inverse by the
adjugate identity. The group ring
inverses are compatible by uniqueness,
giving the desired unit. Finally the
values on coset indicators of any
integral measure satisfying
\eqref{szjmom09} in an extension $K$
are the same, by approximation in
Lemma~\ref{szjdense09} and continuity
of the two integrations into $K$.
This gives uniqueness and the field
assertion.
\end{proof}

\begin{cor}\label{szjdet09}
Under the local assertion of
\S\ref{szi09}, take for each ordinary
$S$ the high characters with
\[
        a_\chi=\Omega^{-kD}L_S(\chi),
                  \qquad b_\chi=V_\chi.
\]
For each finite $\tau$ one may choose
any infinite set of levels on which
all the stated local comparisons hold
for all the primitive roots. Suppose
\eqref{szjineq09} holds at each $S$
for mixed lists across all these
finite twists and levels, with one individual
equality at that $S$. Then the comparison
\eqref{sxotheta09} holds at all those
moduli with a common local factor.
If this is done for all the ordinary
moduli in Corollary~\ref{sxomove09}
its conclusion follows for the
constructed distributions.
\end{cor}
\begin{proof}
The nonvanishing hypothesis on the
$a_\chi$ holds by \S\ref{sxn09}.
By Theorem~\ref{szjunit09} we obtain
\eqref{sziglobal09} and hence
\eqref{sxodet09} on the indicated
characters with the same measure. In fact
the latter identity extends to all
sufficiently high characters. To see this
at a fixed $\tau$ discard any initial
levels needed for \eqref{syzmain09}
and cancel $\lambda_{n,\chi}$ to get
\[
        c_S d_S Q_\tau(\zeta-1)
                         \Theta_S(\psi\tau)(\zeta-1)
              = \left(\int_{C_S}\chi\,dc\right)
                                      R_\tau(\zeta-1).
\]
The left and right sides evaluate
series satisfying \eqref{sxmover09}
by Theorems~\ref{syzclass09} and
\ref{sziglu09} and \eqref{sxmev09}.
Apply Lemma~\ref{sxmann09} at all
primitive roots of the chosen levels.
Reinsert $\lambda_{n,\chi}$ and use
\eqref{syzmain09} again. Now apply
Theorem~\ref{sxocomp09}, using the
same coefficient ring on both sides,
and then Corollary~\ref{sxomove09}
with the local criterion of
Theorem~\ref{sziglu09}.
\end{proof}

Individual norm equalities alone do
not imply \eqref{szjineq09}. For
example take $C=\Z_p$, $\psi=1$,
$\ell$ the identity, all $b_\chi=1$,
and assign values $a_\chi$ of $1$
and $-1$ at two distinct characters,
taking $1$ elsewhere. The difference
of the two characters has supremum norm less
than one, while for odd $p$ the
difference of the values has norm one.

\section{A single Fourier norm for the moving coefficient}\label{szk09}

The full unit assertion compares all
the coefficients. To detect just one
surviving coefficient we can replace
it by a lower bound for a finite
Fourier transform. The estimate has
to detect the order in $z$, since
a nonzero coefficient can escape to
arbitrarily large degree along the
moduli. We first give a criterion
using only special values. It uses
neither local exponential columns nor
their interpolation.

\subsection{The choice of quotient}

Take $E,E_0,k,\psi,\Omega,X$ as in
Theorem~\ref{syzclass09} and the
primitive construction of
Corollary~\ref{szcclass09}. These
data and the coefficient ring are
fixed. Let $S_i\supseteq X$ be ordinary
moduli of $E$, indexed with the filter
$\mathcal U$ of \S\ref{sxl09}. Write
$C_i=C_{S_i}$. Fix $e\ge1$,
$P=P_e=\Z/p^e\Z$, and maps
\[
                     q_i:C_i\longrightarrow P
\]
zero on the images of $H_X$ eventually.
They need not be onto. In the
application these are the maps
$\eta_{e,i}$ of \S\ref{sxk09}. All
assertions about $i$ below are made
where these local vanishings hold.
For $\tau\in\widehat P$ set
\[
         \chi_{i,\tau}=\psi\,(\tau\circ q_i)\zeta^\ell,
            \qquad r_n=|\zeta-1|=
                       p^{-1/(p^{2n-1}(p-1))}
\]
for any primitive $p^{2n}$th root
$\zeta$. The character $\psi$ is
pulled back to the indicated modulus.
For $n$ large the scalars
$\lambda_{n,\chi_{i,\tau}}$ in
\eqref{syplam09} are independent
of both $i$ and $\tau$, since the local
characters at $p$ and their presentations
are fixed. Denote them by
$\lambda_{n,\zeta}$. They are nonzero
and can be computed by the fixed
coordinates \eqref{szcscalar09} of
the classical local vectors and the
factors $\chi_v(p)^n$.

Use the group elements $[h]$ of
$P$ as basis and the maximum norm
on their coefficients, denoted by
$\|\cdot\|$. Put
\[
       F_i=(q_i)_*\operatorname{tw}_\psi
                     \big(J_{S_i}(G)\Theta_{S_i}\big)
              =\sum_{h\in P} F_{i,h}(z)[h],
\]
with $G$ of \eqref{sxpunitf09}. For
a vector of Laurent series let $M_r$
be the maximum of the coefficient
norms $M_r$ of \S\ref{sxm09}. Write
\begin{equation}\label{szkL09}
   \mathcal M_i(n,\zeta)=
       \frac{|\Gamma_k|}{|p^e|\,|\lambda_{n,\zeta}|}
       \max_{h\in P}\left|
           \sum_{\tau\in\widehat P}
                    \tau(-h)L_{S_i}(\chi_{i,\tau})\right|.
\end{equation}
All norms in this section are $p$-adic.
Equivalently after removing the factor
$|\Gamma_k/\lambda_{n,\zeta}|$ this is
the maximum norm of partial ideal sums.
More precisely, replace
$p^{-e}\sum_\tau\tau(-h)L_{S_i}(\chi_{i,\tau})$
by
\[
    \iota^{-1}\!\left(
      \sum_{\substack{(\mathfrak a,S_i)=1\\
                        q_i(\phi_{\mathfrak a})=h}}
           \iota\big((\psi\zeta^\ell)(\phi_{\mathfrak a})\big)
                         \right),
\]
where $\mathfrak a$ runs over nonzero
integral ideals prime to $S_i$ and
$\phi_{\mathfrak a}$ is the product
of geometric Frobenius elements with
the corresponding multiplicities in
$C_i$. This follows by expanding
\eqref{sxnpartial09} absolutely in
$\C$ and summing the characters there
before transport.

\begin{lem}\label{szkunif09}
There are constants $0<r_0<1$ and
$M\ge1$, independent of $i$ and $e$, such that
\[
           M_1(F_i)\le1,\qquad M_{r_0}(F_i)\le M
\]
and all the entries satisfy \eqref{sxmover09}
with this $r_0$. With one threshold on
$n$, independent of $i$ and $e$, we have
\begin{equation}\label{szkFe09}
             \|F_i(\zeta-1)\|=\mathcal M_i(n,\zeta)
\end{equation}
at all the indicated roots.
\end{lem}
\begin{proof}
The first bound is integrality of the
distributions and the twist. For the
other bound use the formula
\eqref{sydexp09} in the construction
of Theorem~\ref{sypclass09}, with $U=1$
and $\Psi=\psi(\tau\circ q_i)$.
At every $v\mid p$ the local argument
is just the restriction of $\psi$.
By Lemma~\ref{syaev09} there is thus
one radius $r_0<1$ on which every
such local family is summable and
has a uniform bound $M_v\ge1$ in the
weighted norm. The entries of each
row $J(t_\pi,Y)$ are integral and
$m_Y b_Y$ has norm at most one, as
in the proof of Proposition~\ref{sydsum09}.
Consequently \eqref{sydexp09} gives
the bound $\prod_{v\mid p}M_v$ for
every class piece at this radius.
Here the choices of the translated
sets, the partitions and the lengths
of the finite sums do not affect the
bound, by the ultrametric inequality.

The value of $J_{S_i}(G)$ at $\Psi$
is the same series $Q$ for all these
choices, by the vanishing on $H_X$
and the fixed local restrictions of
$\psi$. Increase $r_0$ if necessary
for convergence of $Q$ by
Proposition~\ref{sxpunit09}. The
local bounds can be kept or increased
since the coefficients are integral
and the negative tails decrease in
weighted norm when the radius grows.
To estimate each coefficient after
Fourier inversion, refine the finite
partition of \S\ref{syd09} so that
$h_Y=q_i(\rho_{S_i}(h_a(y)))$ is fixed
on $Y$, also keeping the value of
$\psi$ constant there. Then $m_Y$
in that section is the $\psi$-value
times $\tau(h_Y)$. All remaining
factors of \eqref{sydexp09} are
independent of $\tau$. By
\eqref{sxoclass09}, Fourier inversion
at $h$ keeps precisely the terms with
$h_Y=h$, since
\[
      p^{-e}\sum_{\tau\in\widehat P}\tau(h_Y-h)
                                   =\mathbf1_{h_Y=h}.
\]
This cancels the Fourier denominator
before any estimate. Consequently we
can take
\[
          M=\max\left(1,\ |w|^{-1} M_{r_0}(Q)
                        \prod_{v\mid p} M_v\right).
\]
The same argument gives the negative
tail decay for each individual entry.

We verify uniformity of the threshold
in \eqref{syzmain09}. Evaluation in
\eqref{sydexp09} is legitimate for
$r_n\ge r_0$. The vector identities
used there, in this construction
\eqref{sypint09} and \eqref{sydnorm09},
only involve the fixed local arguments
at $p$, and apply at one threshold for
all coordinates. The remaining
identification in
Proposition~\ref{sydmatch09} evaluates
the resulting classical compact test functions,
and the unfolding and the product in
Theorem~\ref{sxptate09} apply at every
such test function. The threshold for the tame
correction is determined by the fixed
local data at $J$ in
Proposition~\ref{sxpunit09}. In
particular none of these steps needs
a deeper character at $p$ on changing
the conductor of $\tau\circ q_i$ away
from $X$. Thus \eqref{syzmain09} gives
for every $\tau\in\widehat P$
\[
       \sum_{h\in P}\tau(h) F_{i,h}(\zeta-1)
           =\frac{\Gamma_k L_{S_i}(\chi_{i,\tau})}
                  {c_{S_i}d_{S_i}\lambda_{n,\zeta}}
\]
with a common threshold. Fourier
inversion and $|c_{S_i}d_{S_i}|=1$
prove \eqref{szkFe09}.
\end{proof}

\subsection{Separating unit coefficients at one radius}

Use a uniformizer $\varpi$ of
$\mathcal O$. For $r_0<r<1$ put
\begin{equation}\label{szkcut09}
           \theta_r=\frac{\log r}{\log r_0},
           \qquad
           B_r=M^{\theta_r}|\varpi|^{1-\theta_r}.
\end{equation}
Thus $B_r\to|\varpi|<1$ as $r\to1$.
Let $b_i$ be the smallest degree in
$z$ of a nonzero coefficient in the
reduction of $F_i$ modulo $\varpi$,
or $+\infty$ if this reduction is
zero. It has a common lower bound
$b_0$ since $r_0^{b_i}\le M$ for finite
$b_i$. We use $r^\infty=0$.

\begin{lem}\label{szkbound09}
At $|t|=r$ with $r_0<r<1$ one has
\[
              \|F_i(t)\|\le\max(B_r,r^{b_i}).
\]
If $r^{b_i}>B_r$ then
$\|F_i(t)\|=r^{b_i}$.
\end{lem}
\begin{proof}
For any nonunit coefficient $a$ at
degree $l$ we have
\[
          |a|r^l=(|a|r_0^l)^{\theta_r}
                         |a|^{1-\theta_r}\le B_r .
\]
The unit coefficients contribute terms
of norms $r^l$ for $l\ge b_i$. If
$r^{b_i}>B_r$, take a component with
a unit at degree $b_i$. Its term there
is strictly larger in norm than every
other term in that component. The
series converges and has absolute
value $r^{b_i}$ by the ultrametric
inequality.
\end{proof}

\begin{thm}\label{szkfinite09}
The following assertions are equivalent.
\begin{enumerate}
\item There exist fixed $h\in P$ and
$l\in\Z$ such that
\[
        [z^l][h]\,(q_i)_*\overline{\Theta_{S_i}}\ne0
                                     \quad\text{eventually in }i .
\]
\item There exists a fixed integer $A$
such that eventually in $i$, for
arbitrarily large $n$ and at least
one primitive root $\zeta$ at each
of those levels,
$\mathcal M_i(n,\zeta)\ge r_n^A$.
The levels and roots may depend on $i$.
\item At one fixed level $n$ above
the threshold in Lemma~\ref{szkunif09}
with $r_n>r_0$, and for one fixed
primitive root $\zeta$ at that level,
\begin{equation}\label{szkfixed09}
                      \mathcal M_i(n,\zeta)>B_{r_n}
                                   \quad\text{eventually in }i .
\end{equation}
\end{enumerate}
When these conditions hold there is
in fact an integer $b$ such that,
on a single member of the filter,
$\mathcal M_i(n,\zeta)=r_n^b$ for all
sufficiently large $n$ and all primitive
roots of the corresponding order,
with a uniform threshold.
\end{thm}
\begin{proof}
Twisting by $\psi$ has no effect after
reduction modulo $\varpi$, as one sees
on the defining finite quotients.
The image of $J_{S_i}(G)$ under $q_i$
is the augmentation of $G$ times
the group identity. Its reduction
is the power series unit
\[
       (-1)^{|J|}\prod_{v\in J}
             (1+z)^{(1-t_v)\log_p(q_v^{-1})}.
\]
Indeed the reductions of $P_v,Q_v$
in Proposition~\ref{sxpunit09} are
$-1,0$, so the factors $1-X_v$ cancel
in the residual Laurent field. Thus
the first nonzero residual degree of
$(q_i)_*\Theta_{S_i}$ is exactly $b_i$,
including the infinite case.

The first assertion implies an eventual
upper bound $b_i\le l$. Conversely
an eventual upper bound together with
$b_i\ge b_0$ places the finite $b_i$
in a fixed finite set. The filter is
an ultrafilter, so $b_i=b$ on one of
its members. Since $P$ is finite we
can further fix a group coefficient
nonzero at degree $b$. This proves
the first assertion and shows that
it is equivalent to an eventual upper
bound on $b_i$.

If $b_i=b$ on a member, take $n$
sufficiently large that $r_n>r_0$ and
$r_n^b>B_{r_n}$. Lemmas~\ref{szkunif09}
and~\ref{szkbound09} then give the
last statement, hence both the second
and the third assertions. Under the
second assertion, for any such $i$
choose an eligible $n$ large enough
that $r_n^A>B_{r_n}$. The same lemmas
force $b_i\le A$. Under the third
assertion they give $r_n^{b_i}>B_{r_n}$,
an upper bound on $b_i$ since $n$ is
fixed. This finishes the proof.
\end{proof}

\subsection{A comparison with the exterior volume}

Suppose the local assertion of
\S\ref{szi09} holds and keep the
data of Theorem~\ref{sziglu09}. Start
at any $M$ as in \S\ref{sxe09}, using
$X$ as above. Here $M$ denotes the
starting modulus, distinct from the
norm bound in \eqref{szkcut09}. Use
the visible enlargements and the line
$\eta$ of Theorem~\ref{sxjrank09}
with $x=1$ in rank one, the forms
$c^+_v$ of \eqref{szec09}, and
$S_i=T_i$ the ordinary representatives
of the resulting $T$. They satisfy
the hypotheses of
Theorem~\ref{sxlstage09}, since the
forms are fixed at the local groups
and residual independence follows from
Proposition~\ref{szhpivot09}. Take
$q_i=\eta_{e,i}$, which kills $H_X$
eventually at every fixed $e$ as in
\S\ref{sxl09}.

\begin{cor}\label{szkcompare09}
One can fix $e$ so that the first
assertion of Theorem~\ref{szkfinite09}
is equivalent to the following bound.
For some fixed integer $A$, eventually
in $i$, at arbitrarily high levels $n$
with one primitive root at each such
level, one has
\begin{equation}\label{szklower09}
 \max_{h\in P}\left|\sum_{\tau\in\widehat P}
        \tau(-h)\Omega^{-kD}L_{S_i}(\chi_{i,\tau})\right|
 \ \ge\ r_n^A
 \max_{h\in P}\left|\sum_{\tau\in\widehat P}
                           \tau(-h)V_{\chi_{i,\tau}}\right|.
\end{equation}
Here $D=[E:E_0]$. In particular this
bound suffices for primitivity at the
moving modulus under the coefficient
comparison of Corollary~\ref{sxlcoef09}.
\end{cor}
\begin{proof}
By \eqref{sxlstageeq09} choose $e$
so that the residual limit of the
determinants is nonzero on $P_e$.
After multiplication by $v_{S_i}$
and $J_{S_i}(\beta)$ and twisting
by $\psi$ it is still nonzero. Indeed
the first multipliers are integral
units and have unit limit on $P_e$
by \S\ref{sxl09}. The second give
a fixed nonzero scalar in the residual
Laurent field and the twists disappear
on reduction. Thus the vector of
Laurent series
\[
      Z_i=(q_i)_*\operatorname{tw}_\psi
                 (v_{S_i}J_{S_i}(\beta)\Xi_{S_i})
\]
has a first nonzero residual degree
bounded below and above eventually.
The lower bound follows from existence
of the limit in the sense of
\eqref{sxllim09}. For the upper bound
use one fixed nonzero coefficient of
this limit. By the ultrafilter property
we may fix the first nonzero residual
degree $b'$ eventually.

For each such $i$, the finitely many
Fourier components of $Z_i$ satisfy
\eqref{sxmover09} by
Theorem~\ref{sziglu09}. Hence so do
the group coefficients by inversion.
Lemma~\ref{szkbound09}, now applied
to just this vector with its own inner
radius and bound, gives
\[
   r_n^{b'}=\|Z_i(\zeta-1)\|=
       \frac{|((k-1)!)^D|}{|p^e|\,|\lambda_{n,\zeta}|}
        \max_{h\in P}\left|\sum_{\tau\in\widehat P}
                         \tau(-h)V_{\chi_{i,\tau}}\right|
\]
for $n$ sufficiently large depending
on $i$. The last equality uses
\eqref{szilocal09} and Fourier inversion.
Consequently \eqref{szklower09} at
such levels says exactly that
$\mathcal M_i(n,\zeta)\ge r_n^{A+b'}$.
Apply Theorem~\ref{szkfinite09}. The
primitivity assertion uses the final
projection argument of
Corollary~\ref{sxlcoef09} with the
coefficient just found.
\end{proof}

The full equality \eqref{sziglobal09}
would give \eqref{szklower09} with
$A=0$ and equality of the two maxima.
Indeed multiply its measure by the
character $\psi\zeta^\ell$ and push
to $P$. This gives an integral group
ring unit by the character law and
compatibility of convolution with
pushforward. The two vectors of Fourier
sums are related by convolution with
this unit, by inversion. It and its
inverse have norm at most one and
preserve the maximum norm. The proof
of Theorem~\ref{szkfinite09} needs no
such measure. Establishing the strict
bound \eqref{szkfixed09} for a suitable
quotient remains a special-value
problem.

\section{One primitive twist and two cyclic norm fields}\label{szka09}

We sharpen Theorem~\ref{szkfinite09}
by allowing the precision of the
finite quotient to be chosen once.
The quotient and character can then
both be fixed. The order of the
two choices of conductor will be
important.

\subsection{Two residual orders}

Assume we have the data in
\S\ref{szk09} for each $e\ge1$,
with maps $q_{e,i}:C_i\to P_e$.
For every fixed $e'\ge e$ assume that
$q_{e',i}$ reduces to $q_{e,i}$
eventually. This includes the line of
\S\ref{sxl09}. Use $F_{e,i}$ for
$F_i$ of \S\ref{szk09} at this precision,
and denote the residue field of
$\mathcal O$ by $\kappa$. The lower
bound of Lemma~\ref{szkunif09} for
the residual degrees works for every
$e$. Thus the limit of \eqref{sxllim09}
in this case lies in the smaller ring
\begin{equation}\label{szkalim09}
     F=\lim_{\mathcal U}\overline{F_{e,i}}
          \ \in\ \kappa_{\mathcal U}[[u]]((z)),
              \qquad u=[1]-[0] .
\end{equation}
Here the limit is taken for fixed $e$
at each coefficient, then over $e$ by
truncation in $u$. The equality
$u^{p^e}=0$ holds after reduction in
the group ring of $P_e$. A common lower
bound in $z$ permits the indicated
order of the two variables. In particular
the coefficient of each power of $z$
is a full power series in $u$.

When $F\ne0$ define
\begin{equation}\label{szkab09}
       b=\ord_z F,\qquad
       c=\ord_u [z^b]F .
\end{equation}
Here the order of a nonzero series
is the least exponent with nonzero
coefficient. We have $b\in\Z$ and
$c\ge0$. The same pair is obtained
from the limit of the projected
$\overline{\Theta_{S_i}}$. Indeed the
reduction of the twist is trivial
and the common reduced factor from
$G$ is an element of $\kappa[[z]]^\times$
by the proof of Theorem~\ref{szkfinite09}.

For a primitive $p^e$th root $\xi$
put $s_e=|\xi-1|=p^{-1/\varphi(p^e)}$,
where $\varphi$ here denotes Euler's
totient. For $\zeta$ primitive of order
$p^{2n}$ put
\[
  \chi_0=\psi\zeta^\ell,\qquad
  A_{n,\zeta}=\Gamma_k/\lambda_{n,\zeta},
  \qquad
  D_{e,i}(\xi,\zeta)=
       A_{n,\zeta}L_{S_i}(\chi_0\,\xi^{q_{e,i}}).
\]
We keep the normalization of
\eqref{syzmain09}, in particular its
dependence on the presentation of a
character.

\begin{thm}\label{szkaone09}
The following conditions are equivalent.
\begin{enumerate}
\item At some fixed $e$ a fixed group
coefficient and a fixed Laurent
coefficient of $(q_{e,i})_*
\overline{\Theta_{S_i}}$ are nonzero
eventually in $i$.
\item $F\ne0$.
\item For some fixed $n$ above the
threshold of Lemma~\ref{szkunif09}
with $r_n>r_0$, some fixed $e\ge1$
and some fixed primitive $\zeta,\xi$
of the indicated orders,
\[
                    |D_{e,i}(\xi,\zeta)|>B_{r_n}
                             \quad\text{eventually in }i .
\]
\end{enumerate}
Under these conditions, for every
sufficiently large $n$, then for
every sufficiently large $e$ depending
on $n$, we have eventually in $i$
\begin{equation}\label{szkavalue09}
               |D_{e,i}(\xi,\zeta)|=r_n^b s_e^c
                                            >B_{r_n}
\end{equation}
simultaneously for all primitive
$\xi,\zeta$ at these two levels.
\end{thm}
\begin{proof}
The first two conditions are equivalent
by the reduced unit calculation and
the finite basis at each $e$. If a
nonzero coefficient at a fixed group
element survives, its class in the
residue field of sequences is nonzero,
and the converse follows by reducing
a nonzero power series coefficient at
a sufficiently large precision.

Over $\mathcal O$ the two bases
$[j]$ and $u^j$ for $0\le j<p^e$
are related by integral triangular
matrices with diagonal one, by the
binomial formula in either direction.
Thus all bounds of Lemma~\ref{szkunif09}
hold in the second basis too. At a
primitive $\xi$ evaluation replaces
$u$ by $\xi-1$. By \eqref{syzmain09}
and $|c_{S_i}d_{S_i}|=1$ we have
\begin{equation}\label{szkapoly09}
        |D_{e,i}(\xi,\zeta)|
          =\left|F_{e,i}\big|_{u=\xi-1,z=\zeta-1}\right|.
\end{equation}
The right side is at most the group
coefficient norm in \eqref{szkFe09}.
Hence the third condition implies the
first by Theorem~\ref{szkfinite09}.

Suppose $F\ne0$. Choose $n$ sufficiently
large that $r_n^b>B_{r_n}$, as well
as the two requirements on $n$ in the
statement. Keep this $n$ fixed and
take $e$ so large that $p^e>c$ and
\[
              r_n^b s_e^c>\max(B_{r_n},r_n^{b+1}).
\]
This is possible since $s_e\to1$.
For this $e$, eventually all
coefficients of $z^l u^j$ with $l<b$
are nonunits, as are those with $l=b$
and $j<c$, while the coefficient for
$(b,c)$ is a unit. Indeed below the
common lower bound the assertion is
already true on a single member of
the filter, and only finitely many
further coefficients are involved.
In \eqref{szkapoly09} the nonunits
contribute terms of norm at most
$B_{r_n}$ by \eqref{szkcut09}. For
$l>b$ the unit terms have norm at
most $r_n^{b+1}$. At $l=b$ every
unit term with $j>c$ has norm strictly
smaller than $r_n^b s_e^c$. Thus the
term with $(l,j)=(b,c)$ has strictly
largest norm. The convergent sum has
that norm, proving \eqref{szkavalue09}
and the third condition.
\end{proof}

This choice does not require any
uniformity of the exceptional set
of indices in $e$. In particular a
map to $\Z_p$ at each ordinary modulus
has never been used. The order of
the choices matters even in the model
$u+z$, where the first term need not
dominate at a fixed $e$ as $n$ increases.

\subsection{A quotient of two partial values}

Let $K_{e,i}/E$ be the cyclic extension
cut out by $q_{e,i}$, including the
possibility of the trivial extension.
Set $K_{0,i}=E$ and
\[
      h_{e,i}=[K_{e,i}:E],\qquad
      m_{e,i}=p^e/h_{e,i},\qquad
      \mathcal L_{e,i}=
       L_{S_i(K_{e,i})}(\chi_0\circ N_{K_{e,i}/E}),
\]
where $S_i(K)$ consists of all places
over $S_i$ in $K$. For $e=0$ use the
identity norm and $m_{0,i}=1$.
Norm composition here and below means
composition on finite ideles. At an
unramified place $w$ above $v\notin S_i$
of residue degree $f_w$ it replaces
$\chi_0(\phi_v)$ by $\chi_0(\phi_v)^{f_w}$,
by the valuation calculation of
Proposition~\ref{sxnone09}. In particular
the products on the larger fields have
the same absolute convergence and are
nonzero.
\begin{cor}\label{szkanorm09}
The equivalent conditions of
Theorem~\ref{szkaone09} hold if and
only if, for some fixed $n,e,\zeta$
as there, eventually in $i$,
\begin{equation}\label{szkaratio09}
 \left|A_{n,\zeta}^{\varphi(p^e)}
         \frac{\mathcal L_{e,i}^{\,m_{e,i}}}
              {\mathcal L_{e-1,i}^{\,m_{e-1,i}}}\right|
                          > B_{r_n}^{\varphi(p^e)} .
\end{equation}
When they hold, the left side is
$r_n^{b\varphi(p^e)}p^{-c}$ in the
range of \eqref{szkavalue09}.
\end{cor}
\begin{proof}
For each $v\notin S_i$ finite, put
$f=\ord(q_{e,i}(\phi_v))$ in the sense
of group order. Above $v$ there are
$h_{e,i}/f$ places, each of residue
degree $f$. Indeed the decomposition
group at an unramified place acts
faithfully on the residue extension
and has its order, with geometric
Frobenius a generator. The places form
a transitive Galois set. See
\cite[Propositions~8.10 and~8.13,
PDF pp.~141--143]{MilANT} for the local
identification in a finite Galois
extension. Equivalently,
on the embeddings of the extension
into a local algebraic closure the
Frobenius orbits have size $f$, one
orbit for each local factor. As $\xi$
runs over all $p^e$th roots, the
values $\xi^{q_{e,i}(\phi_v)}$ run over
all $f$th roots, each $p^e/f$ times.
Thus the product of the local inverse
Euler polynomials is
\[
     (1-\chi_0(\phi_v)^f)^{-p^e/f}.
\]
This is the product over the places
above $v$ with multiplicity $m_{e,i}$.
Multiply in $\C$ at all good primes
and transport back as in
\eqref{sxnpartial09}. The roots of
order dividing $p^{e-1}$ give exactly
the same calculation with $e-1$,
using compatibility of the two maps.
Division yields
\begin{equation}\label{szkaprod09}
       \prod_{\xi\ {\rm primitive}\ p^e}
                    D_{e,i}(\xi,\zeta)
          = A_{n,\zeta}^{\varphi(p^e)}
              \frac{\mathcal L_{e,i}^{\,m_{e,i}}}
                   {\mathcal L_{e-1,i}^{\,m_{e-1,i}}}.
\end{equation}
The product of the absolute values
in \eqref{szkavalue09} gives the
claimed formula since
$s_e^{\varphi(p^e)}=p^{-1}$. Conversely,
if \eqref{szkaratio09} holds, on the
given member at least one factor for
each index has norm $>B_{r_n}$.
There are only finitely many choices
of $\xi$, so one works on a member
of the ultrafilter. Apply
Theorem~\ref{szkaone09}.
\end{proof}
\subsection{Removing deep places unramified on the line}

Take the line $\eta=\gamma+p^j\delta$
in the proof of Theorem~\ref{sxjrank09},
and $q_{e,i}=\eta_{e,i}$. For every
deep place $v$ of $T$, use the indicated
lifts of geometric Frobenius and tame
inertia, written $\phi_v,\tau_v$.
We can and do arrange
\begin{equation}\label{szkanonz09}
                       \eta(\phi_v)\ne0
                      \qquad(v\in T\setminus X).
\end{equation}
In fact $\gamma$ is nonzero on the
Frobenii at the old deep places by
Proposition~\ref{sxefirst09}, and
$\delta$ vanishes there. At each new
slope place $\gamma(\phi_v)=0$ and
$\delta(\phi_v)\ne0$. At the auxiliary
places of Theorem~\ref{sxeorder09}
we have $\gamma(\phi_v)\ne0$, so
increasing $j$ suffices for all of
them together. At least one deep
place has $\eta(\tau_v)\ne0$ by
Proposition~\ref{sxefirst09} and the
vanishing of $\delta$ on the old groups.

Put
\[
   V=\{v\ \text{deep}:\eta(\tau_v)=0\},\qquad
   T^*=T\setminus V,
\]
with ordinary representatives $S_i^*$.
At every fixed $e$ the character
$q_{e,i}$ factors eventually through
$C_{S_i^*}$. Indeed every indicated
inertia generator maps to zero
eventually at that precision and
the target is an abelian $p$-group.
Use $F^*$ for the limit obtained at
these smaller moduli with the factored
maps, identical local families and
common orientations.
\begin{prop}\label{szkarem09}
We have
\[
       F=F^*\prod_{v\in V}
           \big(1-(1+u)^{\eta(\phi_v)}\big).
\]
In particular the two nonvanishing
conditions agree. In the nonzero
case the orders of \eqref{szkab09}
satisfy
\[
         b=b^*,\qquad
         c=c^*+\sum_{v\in V}p^{v_p(\eta(\phi_v))}.
\]
\end{prop}
\begin{proof}
Apply \eqref{sxtnorm09} successively,
with the same data on the common
unit shells. The factor from $G$ is
unchanged by projection since its
places are in $X$. The $\psi$ twist
disappears on reduction. The factor
for $v$ becomes
\[
        1-(1+z)^{\ell(\phi_{v,i})}
                         (1+u)^{q_{e,i}(\phi_{v,i})}.
\]
For fixed $e$ the second exponent is
eventually $\eta(\phi_v)\bmod p^e$.
The first tends to zero in $\Z_p$
along the filter by \eqref{deepq9},
since the cyclotomic value is the
inverse residue cardinality. Thus
the first power series tends to one
at each coefficient in characteristic
$p$. These factors have no negative
degrees, so passage to the limit is
valid with the lower bound of
Lemma~\ref{szkunif09}. Finally,
for $a=p^t a'$ with $a'\in\Z_p^\times$
the first term of $1-(1+u)^a$ is
$-\bar a'u^{p^t}$. Apply
\eqref{szkanonz09} and multiply the
first coefficients in the domain
$\kappa_{\mathcal U}[[u]]$.
\end{proof}

In particular all the deep places
already in $M$ can be removed here.
This operation concerns the special
values on one line. It does not assert
the corresponding nonvanishing of an
arbitrarily prescribed operator at
the smaller modulus.

\section{Norms and integral coefficients over split cyclic layers}\label{szkb09}

For a fixed number field and a map
$q:C_S\to P_d$ killing the images of
$H_X$, write
\[
       \mathcal A_{E,S}(q)=
       c_S d_S\,q_*\operatorname{tw}_\psi
           \big(J_S(G)\Theta_S\big).
\]
Use $P_0$ in this section for the
trivial quotient group, and write the
map to it as $0$. This group notation
does not change the period used in
$\Omega$. We retain the integral
primitive families chosen in
Corollary~\ref{szcclass09}. The
orientation factors in this definition
are essential for exact identities
before reduction. At each character
$\tau$ of $P_d$ and all sufficiently
high levels,
\begin{equation}\label{szkbval09}
       \mathcal A_{E,S}(q)(\tau)(\zeta-1)
           = A_{n,\zeta}
               L_S\big(\chi_0\,(\tau\circ q)\big).
\end{equation}
Here $A_{n,\zeta}$ and $\chi_0$ are
as in \S\ref{szka09}. This follows
from \eqref{syzmain09} since the twist
is trivial at the places of $X$.

\subsection{Division on the norm image}

Assume $a,d\ge1$ and $q:C_S\to P_{a+d}$
is onto, zero on the local groups
at $X$. Let $K/E$ be the extension
cut out by $q\bmod p^a$. Thus $K/E$
is cyclic of degree $p^a$, unramified
off $S$ and split completely at $X$.
Write $S'=S(K)$ and $X'=X(K)$. Use
the norm on ideles to give
$N:C_{S'}\to C_S$, which is
well defined by \eqref{idele9}. The
extension still contains $E_0$ and
$\mu_p$, and $X'$ has precisely the
required support including the extra
prime of \S\ref{sxt09}. Keep $k$,
$\sigma_0$, the period and auxiliary
prime fixed, and transport the bases,
torsion data, additive characters and
the normalized local families to
the split places above $p$. This is
possible because the completion at
each such place is identified with
the original completion by inclusion.
Use the same coefficient ring.
All these choices meet the hypotheses
of Theorem~\ref{syzclass09} over $K$.

The divisibilities on the integer
$k$ in Proposition~\ref{sxnone09}
are imposed over $E_0$.
By the reciprocity compatibility in
\S\ref{parameters} applied to the
finite characters, $q\circ N$ on
$C_{S'}$ has image $p^a P_{a+d}$.
Indeed the restriction of the full
cyclic quotient to $G_K$ has that
image since $K$ is the fixed field
of this subgroup of the quotient.
The norm kills the components outside
the indicated modulus in the sense
required in \eqref{idele9}, since
local norms take units to units. Thus
there is a unique surjective map
\[
            q':C_{S'}\longrightarrow P_d,\qquad
            \jmath\circ q'=q\circ N,\qquad
            \jmath:P_d\hookrightarrow P_{a+d},\
                          h\longmapsto p^a h .
\]
It kills the local groups above $X$.
For $r\le a+d$ write
$\operatorname{pr}_r:P_{a+d}\to P_r$ for the projection.

\begin{prop}\label{szkbcyc09}
After adjoining the $p^a$th roots
of unity one has an identity of
group-ring Laurent series
\begin{equation}\label{szkbind09}
      \jmath_*\mathcal A_{K,S'}(q')
          =\prod_{\rho\in\widehat P_a}
              \operatorname{tw}_{\rho\circ\operatorname{pr}_a}
                             \mathcal A_{E,S}(q).
\end{equation}
Before scalar extension the two
reductions satisfy
\begin{equation}\label{szkbfrob09}
       \overline{\mathcal A_{K,S'}(q')_h}
         =\left(\overline{
             \mathcal A_{E,S}(\operatorname{pr}_d\circ q)_h}
                    \right)^{p^a}
                 \qquad(h\in P_d),
\end{equation}
where the subscript denotes the
coefficient at $[h]$. This power acts
on the entire Laurent series in $z$.
\end{prop}
\begin{proof}
The norm formula \eqref{sxnide09}
and transitivity give $\psi_K=\psi_E
\circ N$ on ideles. The cyclotomic
factor satisfies the same rule by
restriction, using at any fixed root
the finite character $\zeta^\ell$.
By splitting at $p$ every local
scalar of \eqref{syplam09}, including
$\chi_v(p)^n$, occurs $p^a$ times
upstairs with its original arguments.
The exponent $[E:E_0]$ in $\Gamma_k$
is multiplied by $p^a$. Consequently
the scalar $A_{n,\zeta}$ for $K$ is
the $p^a$th power of that for $E$.
The tame factor of \eqref{sxpunitf09}
has already been included in each
$\mathcal A$. Its local data at $J$
are also repeated $p^a$ times, since
these places split completely.
Now evaluate \eqref{szkbind09} at
$\tau\in\widehat P_{a+d}$. The left
side uses $\tau\circ\jmath$ and hence
the pullback of $\tau\circ q$ by $N$.
On the right the evaluations are at
$\tau(\rho\circ\operatorname{pr}_a)$.
Apply \eqref{szkbval09} on both fields.
The identity at $\zeta-1$ follows by
the local product calculation of
Corollary~\ref{szkanorm09}, using
$\chi_0(\tau\circ q)$ in place of
$\chi_0$ and the full character group
of $K/E$. These products omit every
place of $S$ and $S'$ respectively,
so no local assertion at a ramified
prime enters this calculation.
The chosen $q$ is fixed and only
finitely many characters occur. The
evaluations therefore agree at all
primitive roots of sufficiently high
levels. They are bounded Laurent series
converging near the outer boundary,
so Lemma~\ref{sxmann09} and Fourier
inversion in characteristic zero
prove \eqref{szkbind09}.

On reduction all twists become the
identity. The right side becomes
$\overline{\mathcal A_{E,S}(q)}^{p^a}$.
Frobenius sends $[l]$ to $[p^a l]$,
so the coefficient of $[p^a h]$
is the $p^a$th power of the sum of
the old coefficients for $l$ reducing
to $h$ modulo $p^d$. This gives
\eqref{szkbfrob09}. Extension of
residue fields is injective, proving
the assertion already over the
original residue field.
\end{proof}

For the line of \S\ref{szka09} one
may divide $\eta$ by the generator
$p^t$ of its nonzero image in $\Z_p$.
Indeed on replacing this surjective
line by the original one, the limit
for the latter is obtained from that
for the former by $u\mapsto u^{p^t}$,
an injective substitution. This follows
on every $P_d$ by the binomial formula
and compatibility of the finite quotient systems.
For the surjective line the maps
$q_{d,i}$ are eventually onto at
each $d$. Represent a group element
with image one by the fixed finite
quotient systems of \S\ref{sxk09}, or use density
of the group of systems followed by
the finite projection. The value one
then occurs eventually on the
representatives.
Fix $a$. Apply Proposition~\ref{szkbcyc09}
eventually at each $d$ to the maps
$q_{a+d,i}$ of the surjective line
and $K=K_{a,i}$. The divided maps
$q'_{d,i}$ are compatible at every
pair of precisions eventually, by
injectivity of $\jmath$ and compatibility
downstairs. The limit upstairs exists
with a common residual lower bound,
by \eqref{szkbfrob09} and
Lemma~\ref{szkunif09} downstairs.

On both sides use the orientation
factors $c_Sd_S$ in the limit. These
multiply \eqref{szkalim09} by a
nonzero scalar in the field of
sequences and preserve $(b,c)$.
In characteristic $p$ the operation
of raising the coefficients at $[h]$
to their $p^a$th powers retains its
form in the $u^j$ basis, as the
basis change has entries in $\mathbf F_p$.
Thus for the two normalized limits
we have
\[
       \sum_j f_j(z)u^j
                \quad\longmapsto\quad
       \sum_j f_j(z)^{p^a}u^j .
\]
Nonvanishing upstairs and downstairs
are equivalent, and the ordered pair
of \eqref{szkab09} changes by
$(b,c)\mapsto(p^a b,c)$. The division
of the norm map is responsible for
the unchanged second entry. This is
an equivalence for the constructed
rank-one distributions. Its proof
uses only the product of character
Euler factors and splitting above
the fixed places. It gives no
existence theorem for transfers of
cuspidal representations in higher
rank.

\section{The first de Rham coefficient of the two logarithms}\label{szl09}

We return to the two-family assertion of
\S\ref{szi09}. The pairing used for
the kernel determines the normalization
of the principal parts for the local
columns. In particular the same roots
of unity determine both calculations.

\subsection{Evaluation with nilpotent coefficients}

Use the notation of \S\ref{syq09}. We
regard a point $x$ of the fractional
disc as an element of
$\mathcal R=\mathcal O_{\C_p}^{\flat}$,
writing $x^\sharp=x^1$ for its initial
coordinate. Use the rings $A_h,J_h$
introduced before Theorem~\ref{jetfix9}.
In particular
\[
    A_h=A_{\rm inf}/(\xi^h),\qquad
    \xi=[p^\flat]-p,\qquad
    J_h=A_h[1/p]=B_{\rm dR}^+/(t_{\rm cyc}^h),
\]
and $A_h$ is the unit ball for the
Banach norm on $J_h$ defined by powers
of $p$. Here $\xi$ denotes a generator
of $\ker\theta$, distinct from the
points $\xi_s$ of \S\ref{syr09}.
The brackets denote Witt lifts.
The identification of the multiplicative
inverse limit and the valuation is
\cite[Proposition~4.3.1 and
Lemma~4.3.3, pp.~52--53]{BCperiods}.
For a tilt element $w\ne0$ of valuation
$v\ge0$, set $a=\lfloor v\rfloor$.
Then in $A_h$
\[
          [w]\in p^{\max(0,a-h+1)} A_h,\qquad
          \|[w]\|_{J_h}\le p^h|w^\sharp|.
\]
Indeed $w/(p^\flat)^a$ is integral,
so expand $(p+\xi)^a$ and use
$\xi^h=0$. The norm bound also holds
at zero.

For a point $x=(x_i)$ of the fractional
polydisc and a series $f$ over a finite
extension $K/\Q_p$ in $\overline\Q_p$
define
\begin{equation}\label{szleval09}
      E_{x,h}(f)=\sum_{\alpha}a_\alpha[x^\alpha]
              \quad\text{in }J_h,\qquad
           f=\sum_\alpha a_\alpha X^\alpha .
\end{equation}
On the right in the first expression use
the tilt product in the bracket, so
its residue is the ordinary evaluation
of the monomial. Use the unique algebraic
lifts of the coefficients. These lifts
have norm bounded by $C_h|a_\alpha|$
for a constant $C_h$ depending on $K,h$.
Indeed use a finite integral basis for
the bound on the valuation ring, then
scale by a power of $p$, increasing
the bound by a factor $p$. Thus
\eqref{szleval09} converges for every
$f$ in the positive-exponent algebra
$\mathcal A_r^+$ over $K$ at radii
$|x_i|\le r_i<1$ and has norm at most
$C_h p^h\|f\|_r$. We include exponent
zero in that algebra. The operations
respect sums and products by finite
approximation. They are compatible
under reduction of $h$, giving a ring
map $E_x$ into $B_{\rm dR}^+$. They
also commute with the Galois action
when the point and coefficients are
both transported, by equivariance of
the lifts and the action on $J_h$.

\begin{lem}\label{szlroot09}
Suppose $f_j$ are analytic series on
the open polydisc over a common such
$K$, with $f_{j+1}^p=f_j$ and ordinary
values $f_j(x)=(y^{p^{-j}})^\sharp$
for $y\in\mathcal R$. Then $E_x(f_0)=[y]$.
Consequently for any point of series
$L$ of \S\ref{syq09} over $K$ one has
\[
                         E_x(f\circ L)=E_{L(x)}(f)
\]
for every analytic $f$ over $K$ of
the appropriate dimension.
\end{lem}
\begin{proof}
Fix $h$ and the radii $r$. The norms
$\|f_j\|_r=\|f_0\|_r^{p^{-j}}$ are
bounded independently of $j$. Thus
$E_{x,h}(f_j)=[y^{p^{-j}}]+d_j$
with $d_j$ of uniformly bounded norm
and zero residue in $\C_p$, hence
$d_j^h=0$. In raising to the power
$p^j$, terms with $1\le i<h$ powers of
$d_j$ have binomial coefficient of
valuation at least $j-v_p(i)$, by
factoring out $p^j/i$. The bracket
has norm at most one. The resulting
error tends to zero as $j\to\infty$.
It equals $E_{x,h}(f_0)-[y]$ for every
$j$, so this difference vanishes.
Apply the same assertion starting at
each component of the compatible roots
in $L$. This proves the substitution
identity first on the monomials.
Pass to general series using the
continuous substitution and the radii
described in \S\ref{syq09}.
\end{proof}

\subsection{The reciprocal period}

Use the points $\xi_0,\xi_1$ and
$P_s$ fixed in \eqref{syrperiod09}.
Write
\[
     U_s=E_{\xi_s}(Q_s),\qquad
                D_s=\theta(U_s/\mu).
\]
The quotient is
defined because $Q_s(\xi_s)=0$,
and $\mu$ is the uniformizer of
\S\ref{szh09}. We have
\begin{equation}\label{szlsemi09}
             E_{a\cdot\xi_s}(Q_s)=\sigma_s(a)U_s
                                      \qquad(a\in F_0)
\end{equation}
by Lemma~\ref{szlroot09} and the
identities after \eqref{syqq09}.

\begin{thm}\label{szlperiod09}
For $s=0,1$ the period $U_s$ has
order one in $B_{\rm dR}^+$, and
\[
         \theta(U_s/t_{\rm cyc})=D_s=P_s^{-1}.
\]
\end{thm}
\begin{proof}
Take $a\in O_0$ of trace one. Apply
Lemma~\ref{szlroot09} to
\[
            f_j(X,Y)=\mathcal W((p^{-j}a)\cdot X,Y)
\]
at $x=(\xi_0,\xi_1)$. These series
are analytic over $F_0$, including
the substitutions with $p$-power
denominators, by \S\ref{syq09}.
They satisfy $f_{j+1}^p=f_j$ by
additivity from Lemma~\ref{syrlog09}.
Their ordinary values are precisely
$\mathbf e(p^{-j})=\zeta_j$ by
\eqref{syrpsi09}. Thus $E_x(f_0)$
equals $[\underline\zeta]=1+\mu$.
The analytic logarithm of $f_0$
converges at every smaller radius
since $f_0$ is integral with constant
term one. Therefore
$E_x(\log f_0)=t_{\rm cyc}$, by
evaluating the logarithm series in
each $J_h$ where the image truncates.

Apply this to \eqref{syrpair09}.
The result is
\[
     t_{\rm cyc}=\sigma_0(a)U_0 E_{\xi_1}(Q_0)
            +p^{-1}\sigma_1(a)E_{\xi_0}(Q_1)U_1 .
\]
Divide by $\mu$ and take the residue.
As $\theta(t_{\rm cyc}/\mu)=1$, this
gives
\[
             1=\sigma_0(a)D_0P_0+\sigma_1(a)D_1P_1.
\]
Take $a=1/2$ and $a=1/2+\omega$ with
the nonzero trace-zero element $\omega$
of \S\ref{syr09}. Subtracting gives
$D_0P_0=D_1P_1$, and the first choice
then gives $D_0P_0=D_1P_1=1$.
This proves the assertions.
\end{proof}

For example let $b_1,\ldots,b_m$ be
any basis of $F$ over $F_0$, and write
$1=\sum_i a_i b_i$ with $a_i\in F_0$.
For $\sigma:F\to\overline\Q_p$ lying
over $\sigma_s$ put
\[
            q_\sigma(X)=\sum_i \sigma(b_i)Q_s(X_i).
\]
At $v_s=(a_i\cdot\xi_s)_i$ its lift
is $U_s$ by \eqref{szlsemi09}, since
$\sum_i\sigma(b_i)\sigma_s(a_i)=1$.
Thus its first coefficient at this
zero is $P_s^{-1}$ in every such
embedding. For $\sigma$ on the opposite
side, using $Q_{1-s}$ instead gives
ordinary value $Q_{1-s}(\xi_s)$ by
the same scalar calculation. It follows
that division of the raw logarithms
by these respective coefficients gives
precisely the expressions with $Z_s$
and $C_s$ in \eqref{syrperiod09}.
The scalar division here is on the
coefficients of functions over $\C_p$
after finding the periods. No lifting
of the numbers $P_s$ to the de Rham
ring is required.

\section{Existence of the one-sided exponential columns}\label{szm09}

The lifted logarithm from
Theorem~\ref{szlperiod09} provides a
principal part at every positive weight.
We construct the tensor required in
\S\ref{szh09}, including its regularity
at the other embeddings.

\subsection{The algebraic part of the character}

Use $F=E_v$ for $v\mid p$, and identify
$F_0$ with its image under $\sigma_0$.
Let $\lambda:G_{F_0}\to O_0^\times$
be the character describing the action
on the torsion of $+_l$, so
\[
     \delta\theta_a=[\lambda(\delta)](\theta_a),
                   \qquad \delta\in G_{F_0},\quad a\ge1 .
\]
The indices in Lemma~\ref{syhtor09}
give this character since the action
commutes with the $O_0$ operators and
respects the transitions. Its continuity
follows from the open stabilizers at
every finite level. The coefficients,
linear term and congruence
\eqref{syhred09} show that this is
the Lubin--Tate group for the uniformizer
$p$ of $F_0$ and the series $f=[p]$,
by \cite[Theorems~10.6 and 10.8,
pp.~54--56]{Oh9}. Thus \eqref{normlt9}
holds with this $\lambda$, since
\cite[Theorem~10.15, pp.~60--61]{Oh9}
acts by $[u^{-1}]$ for the arithmetic
symbol of a unit $u$, and we use the
inverse symbol. The restriction under
a finite extension corresponds to the
norm by \cite[Theorem~2.1, p.~6]{Oh9}.

Let $b=b_\sigma$ extend a selected
embedding $\sigma$ of $F$, put
$H=G_{bF}$, and transfer the one-sided
character of \S\ref{sze09} to $H$ by
\[
         \chi_b(\delta)=\chi(b^{-1}\delta b).
\]
Then
\begin{equation}\label{szmmu09}
                  \chi_b=\lambda^k\nu\quad\text{on }H
\end{equation}
with $\nu$ of finite order. Indeed for
a local element $x\in F^\times$, write
$\Nm_{F/F_0}(x)=p^j u$ with $u\in O_0^\times$.
The ideal of the norm idele in
\eqref{sxnide09} is $(p)^j$, since
$p$ is inert in $E_0$. Take its $h$th
power generator to be $p^{jh}$ there.
The formula gives exactly
$\sigma_0(u)^k$ for $\psi_v$. Since
$b$ acts on $F_0$ via $\sigma_0$, the
norm formula gives the same power of
$\lambda$ on the geometric symbol of
$b(x)$ in $bF$. Here reciprocity is
equivariant under the field identification
by its uniqueness in
\cite[Theorem~2.1, p.~6]{Oh9}, since
this identification respects the two
unramified Frobenius conventions and
norms. The symbols are dense in the
abelianization by finite surjectivity.
The remaining two factors of $\chi$
are finite characters. This proves
\eqref{szmmu09} on the whole group,
including the unramified part.

By \eqref{syqrec09} and the torsion
action we have
$\delta\xi_0=\lambda(\delta)\cdot\xi_0$
for $\delta\in G_{F_0}$. The Galois
equivariance of lifted evaluation
and \eqref{szlsemi09} therefore give
\[
               \delta U_0=\lambda(\delta)U_0
\]
with $\lambda$ viewed in the embedded
field. Write
\[
    V_k=t_{\rm cyc}^{-k}B_{\rm dR}^+/B_{\rm dR}^+,
                \qquad w=U_0^{-k}\bmod B_{\rm dR}^+\ \in V_k .
\]
This quotient is a vector space over
$\overline\Q_p$ by the algebraic lifts.
The class $w$ transforms by
$\lambda^{-k}$ and has leading
coefficient $P_0^k$, since
$\theta(t_{\rm cyc}/U_0)=P_0$.

\subsection{Assembling the embedding components}
\sectionopening{In this subsection, we combine the embedding components and check independence of the lift (Theorem~\ref{szmex09}).}

\begin{thm}\label{szmex09}
For each one-sided character and every
selected $b$ there exists a lift as in
\eqref{szhpp09}--\eqref{szhdiff09}
with $\Omega_Y=P_0^k$. Its cocycle
before normalization takes values in
a finite abelian extension of $bF$.
For every commutator $g$ in $G_F$
the value $P_0^k e_{\chi,b}(g)$ lies
in that extension independently of
the lift used to define the normalized
column.
\end{thm}
\begin{proof}
Take $K/bF$ to be the compositum
of the finite extension cut out by
$\nu$ with the extension adjoining
its values. It is abelian since the
image of $\nu$ is abelian and its
values are roots of unity, with
Galois action by powers. All values
of $\chi_b$ lie in $K$. The tensor
over $\Q_p$ has the decomposition
\[
    K\otimes V_k\ \longrightarrow\
         \prod_{\tau:K\hookrightarrow\overline\Q_p}V_k,
              \qquad x\longmapsto (m_\tau(x))_\tau,
         \qquad m_\tau(a\otimes v)=\tau(a)v .
\]
This is an isomorphism by the invertible
embedding matrix on a basis of $K$.
For $\tau$ fixing $bF$ take a lift
$\widehat\tau\in H$ and specify
\[
               x_\tau=\tau(\nu(\widehat\tau))w .
\]
Use zero for all other embeddings.
The first prescription is independent
of the lift since $G_K\subseteq\ker\nu$.
Let $x$ denote the resulting tensor.

For $\delta\in H$ we claim
$(\chi_b(\delta)\otimes\delta)x=x$.
Its component at $\tau$ is
\[
     \tau(\chi_b(\delta))\,\delta x_{\delta^{-1}\tau}.
\]
The set of embeddings fixing $bF$ is
preserved under this translation.
There we may take $\delta^{-1}\widehat\tau$
for the lift of $\delta^{-1}\tau$.
The resulting scalar on $w$ is
\[
     \tau\!\left(\lambda(\delta)^k\nu(\delta)
                    \nu(\delta^{-1}\widehat\tau)\right)
                       \lambda(\delta)^{-k}
                    =\tau(\nu(\widehat\tau)),
\]
since $\tau$ fixes $F_0$. This proves
the claim.

Use the fundamental exact sequence
\[
   0\longrightarrow\Q_p\longrightarrow
        B_e\cap t_{\rm cyc}^{-k}B_{\rm dR}^+
         \longrightarrow V_k\longrightarrow0
\]
of \eqref{xper9}, also
\cite[(9.3.1), p.~151]{BCperiods}.
Here the index is the nonnegative
integer $k$ and the filtration is by
de Rham order. Tensor with $K$ over
$\Q_p$ and take any lift $Y$ of $x$.
The claim just proved shows that its
twisted difference belongs to
$K\otimes\Q_p$, giving
\eqref{szhdiff09} with values in $K$
on taking $\delta=bgb^{-1}$. At the
identity embedding $x_1=w$, hence
\eqref{szhpp09} holds with $P_0^k$.
When $g\notin G_F$, the embedding
$bgb^{-1}|_K$ does not fix $bF$, so
its component is zero, giving
\eqref{szhoff09}.

For continuity multiply the twisted
difference identity on the second
factor by a fixed $t_{\rm cyc}^N$ large
enough to clear the denominators of
the finitely many second factors of
$Y$ into $B_{\rm cris}^+$. The result
on the left is continuous for the
$p$-adic Banach topology there by
\cite[Proposition~9.1.2 and
Definition~9.1.4, pp.~129--131]{BCperiods}.
Indeed on moving $t_{\rm cyc}^N$ inside
$\delta$ we incur just the continuous
factor $\epsilon(\delta)^{-N}$, and
we may use a basis of $K$ for the
tensor. The induced topology on
$\Q_p t_{\rm cyc}^N$ is the usual
one by homogeneity of the norm and
$t_{\rm cyc}^N\ne0$. Thus the
$K$-valued function is continuous.

At a commutator all coboundaries vanish
since $\chi(g)=1$. The independence
assertion now follows from
Proposition~\ref{szhunique09}.
\end{proof}

Thus the one-sided columns used in
\S\ref{szi09} exist. For Theorem~\ref{sziglu09} it remains to establish
the criterion of Proposition~\ref{szhpivot09}. We study the
stronger problem of interpolating their normalized minors by
the same $P_I^+$ as at the balanced characters in \eqref{szeeval09}. Lifting
individual principal parts does not
give these elements or the uniform
bounds on measures needed for the
sufficient condition \eqref{szerec09}.

\subsection{Removing the unramified factor from the minor values}

Use the construction of $R$ in \S\ref{syn09},
starting with a finite Galois extension
$N/\Q_p$ containing the indicated algebraic
data and the normal closure of $F$.
Take $\mathcal O$ to be the integers of the
completion of the maximal unramified
extension of $N$. Denote by $B_{F_0}^\dagger$
the same union of rings on $C$ formed with
$O_0$ in place of $\mathcal O$.
Write $[p]$ for the group element of $C$
given by geometric reciprocity at the field
element $p$, viewed in the group ring.

\begin{prop}\label{szmunram09}
There is a unit $W\in\mathcal O[[C]]^\times$,
independent of $I$ and the character, with the
following properties. For the values of
Proposition~\ref{szifinite09} put
\[
                 y_x^\circ=y_x/W(\eta).
\]
Then $y_x^\circ\in F_0(\eta(C),\zeta)$.
Interpolation of $y_x$ by $P_I^+\in B^\dagger$
is equivalent to interpolation of $y_x^\circ$
by an element of $B_{F_0}^\dagger$, with the
same eventual quantifiers. In particular
one can use the congruences of
Proposition~\ref{szifinite09} over
$O_0$ for the corrected values.
\end{prop}
\begin{proof}
Let $\gamma\in G_{F_0}$ and write $j(\gamma)$
for its exponent of geometric Frobenius
over $F_0$ in $\widehat\Z$. Put
$a=\lambda(\gamma)$, $x'=(\gamma\eta,n,\gamma\zeta)$
and $\chi'=\gamma\chi_x$. Coefficient
conjugation preserves the two systems of characters
by \eqref{szmmu09} and the formula for
$\psi_v$ in its proof.
For fixed twist we may take a common
threshold over its finitely many conjugates.
Write $(k_+,k_-)$ for the weights, either
$(k,0)$ or $(1,1)$.

For each positive embedding with lift $b$,
write $\gamma b=b'h_b$ with $b'$ the chosen
lift of the conjugate embedding and $h_b\in G_F$.
Write $s_\gamma$ for the sign of this
permutation of the embeddings. Put
$\delta=b'b^{-1}$. Applying $\gamma\otimes\delta$
to a lift $Y$ gives a lift for $\chi'$ at $b'$.
Indeed the component at $b' g(b')^{-1}$
is $\delta m_{b g h_b b^{-1}}(Y)$,
regular for $g\notin G_F$. Conjugation by
$\delta$ takes $bgb^{-1}$ to $b'g(b')^{-1}$,
so the raw cocycle becomes $\gamma c_Y$.
For the leading term use
\[
 m_1((\gamma\otimes\delta)Y)
    =\gamma m_1((1\otimes\gamma^{-1}\delta)Y),
 \qquad
 (1\otimes\gamma^{-1}\delta)Y
   =(\chi_x(h_b)\otimes1)(Y+c_Y(h_b^{-1})\otimes1).
\]
The constant contributes zero to the leading
term. Thus the new leading coefficient is
$\epsilon(\gamma)^{-k_+}\chi'(h_b)\gamma\Omega_Y$.
By Proposition~\ref{szhunique09} and evaluation
on commutators,
\[
 \gamma(\det E_I^+(x))=
 s_\gamma\epsilon(\gamma)^{-mk_+}
       \Big(\prod_b\chi'(h_b)\Big)\det E_I^+(x').
\]

The product is $\chi'(a)\chi'(p)^{j(\gamma)}$.
Indeed the $b$ represent the left cosets
of $G_F$ in $G_{F_0}$. The product of the
$h_b$ in the abelianization is the transfer
of $\gamma$ by \cite[Definition~2.2, p.~7]{Oh9}.
For the finite extension $F/F_0$ transfer
corresponds to inclusion of multiplicative
groups by \cite[Theorem~2.1(4), p.~7, and
the reciprocity diagrams on p.~32]{Oh9}.
Inverting both reciprocity maps preserves
the identity. With $\chi'$ fixed it suffices
by continuity to check on geometric symbols
of $w\in F_0^\times$. The valuation of $w$
is then $j(\gamma)$ and its unit part is $a$ by
\eqref{normlt9}. Here $\chi'(p)$ has finite
$p$-power order since $\ell(p)=0$ and both
$\psi_v(p)$ and $\epsilon(p)$ are one.

We compare with the same coordinate of
$X_+$ used for $u_+$ in Theorem~\ref{szcsplit09}.
We have $\gamma\xi_0=a\cdot\xi_0$,
$\gamma P_0=\epsilon(\gamma)P_0/a$ by
Theorem~\ref{szlperiod09} and the action
on $U_0$, and $\gamma C_0=\bar a^{-1}C_0$
by \eqref{syrperiod09}. At parameter $u$
the conjugated cutoff in \eqref{syuind09}
uses the old parameter $a^{-1}u$.
Thus it acquires the factor $(\gamma\nu)(a)$
relative to $x'$, by uniqueness of the
idempotents. The inverse factors in
\eqref{syug09} contribute $\bar a^{mk_-}$.
Here conjugation permutes the opposite
embeddings and hence only reorders the
product. On the positive side it permutes
the rows of $B_0$, so the inverse transpose
product in \eqref{syupol09} is unchanged
and the inverse determinant contributes
$s_\gamma$. Each term has total denominator
degree $m(k_+-1)+m$ in the $Z_0$ coordinates.
Consequently \eqref{syux09} gives
\[
 \gamma u_+(x)=
 s_\gamma(a/\epsilon(\gamma))^{mk_+}
 \bar a^{mk_-}(\gamma\nu)(a)u_+(x')
 =s_\gamma\epsilon(\gamma)^{-mk_+}\chi'(a)u_+(x').
\]
The factorial is rational and the factor
$\chi_x(p)^n$ conjugates directly. Hence
\[
             \gamma y_x=\chi'(p)^{j(\gamma)}y_{x'} .
\]

Let $\varphi$ be geometric Frobenius over
$F_0$ on the completed unramified integers
of $F_0$ inside $\mathcal O$. On this ring
$\varphi-1$ is surjective. Modulo $p$ this
follows by applying the $p^2$-power map
and solving a polynomial over the algebraically
closed residue field. Correct the error
successively modulo each power of $p$ and
use completeness. Choose $w_0=1$ and
$\varphi w_i-w_i=w_{i-1}$ for $i\ge1$.
Then
\[
          W=\sum_{i\ge0}w_i([p]-1)^i,\qquad
          \varphi W=[p]W .
\]
The series converges in the augmentation
filtration and its constant term makes it a
unit. Iteration and continuity give
$\gamma W=[p]^{j(\gamma)}W$ on coefficients.
As $\eta(p)=\chi_x(p)$, division gives
$\gamma y_x^\circ=y_{x'}^\circ$.
The field generated over $F_0$ by the character
values is finite by the description of the
characters. Its absolute Galois group fixes
$y_x^\circ$, proving the field assertion by
the Tate--Sen theorem cited in \S\ref{szh09}.

If $P_I^+$ exists, $P_I^+/W$ interpolates
the corrected values. Each coefficient
conjugate interpolates the same values
by the identity just proved. Unshifted
separation as in Lemma~\ref{szcunit09}
therefore fixes every coefficient under
$G_{F_0}$. Here $\mathcal O$ is stable since
$N/F_0$ is Galois. The fixed integers under
$G_N$ in $\mathcal O$
are $\mathcal O_N$: reduce modulo a
uniformizer of $N$, lift the fixed residue
from its finite residue field and repeat.
Taking invariants under $\Gal(N/F_0)$
then gives $O_0$. This applies on all
finite group quotients.
The growth bounds descend too. Indeed a
coefficient in $\mathcal O_N[[C]]$ lying
in the $l$th augmentation and uniformizer
ideal power over $\mathcal O$ already
lies in that power over $\mathcal O_N$.
To see this, choose a basis of the enlarged
residue field over the original one including
$1$, and lift it with $1$ unchanged.
Expansion modulo successive uniformizer
powers expresses each integer uniquely as
a convergent sum of those lifts with
$\mathcal O_N$ coefficients tending to zero
off finite sets, by reduction and division.
Projection onto the coefficient of $1$
is a continuous $\mathcal O_N$-linear
retraction. Apply it on each finite group
ring. It commutes with multiplication by
the generators $\varpi,[g_i]-1$ of the ideal.
Finally let $e$ be the ramification index
of $N/F_0$. The $l$th power over $\mathcal O_N$
is contained in the extension of the
$\lfloor l/e\rfloor$th power over $O_0$,
since $\varpi^e$ is $p$ times a unit.
Project coefficients onto $O_0$ using a
basis of $\mathcal O_N$ over $O_0$ containing
$1$, possible since $1$ is primitive in
this finite free module. Thus in
\eqref{sywnorm09} one may multiply the
weight on the ideal order by $e$, losing
only a bounded amount in the exponent.
Conversely extend coefficients and multiply
by $W$ to recover the original interpolant.
\end{proof}

\begin{cor}[A single level]\label{szmlevel09}
Fix $c,M$ as in Proposition~\ref{szifinite09}
over $O_0$ and fix a twist. Write $s=2n$,
$t=\zeta-1$ for one primitive root of order
$p^s$, and $L=F_0(\zeta)$. Take $n$
sufficiently large for the strict radius
condition and all the conjugate twists.
At the balanced character the congruences for
all primitive roots of this level and all
precisions hold exactly when
$|y_x^\circ|\le |t|^{-M}$.

For a one-sided character let $p^a$ be the order
of $\rho$, with $s\ge a$. If $a=0$ the
same criterion applies. Otherwise choose a
generator $\xi$ of its image, and let
$\rho_i$ run through its conjugates, sending
$\xi$ to $\xi_i$. Put $r=\varphi(p^a)$,
where $\varphi$ is Euler's function.
The corresponding criterion is
\[
 \left(t^M y^\circ_{(\psi_v\rho_i,n,\zeta)}\right)_i
     \ \in\ \sum_{j=0}^{r-1}\mathcal O_L
               \left(\left(\frac{\xi_i-1}{t^c}\right)^j\right)_i .
\]
\end{cor}
\begin{proof}
The shifted cyclotomic polynomial is
Eisenstein over $F_0$, so the primitive
roots form one orbit and $\mathcal O_L=O_0[t]$.
Indeed the powers below its degree have
distinct valuations modulo $\Z$, proving
the integral basis assertion. By
Proposition~\ref{szmunram09} all these values
belong to $L$. Transport each character back
to the chosen $\zeta$ by coefficient
conjugation. This preserves the congruences
over $O_0$ and gives exactly the indicated
conjugate twists, since every unit modulo
$p^a$ lifts to a unit modulo $p^s$.

After multiplication by $t^M$ the allowed
finite sums generate the $\mathcal O_L$-algebra
of tuples generated by $X_l(x)/t^c$:
the additional scalar $p/t^c$ is integral.
For the balanced or trivial twist the
coordinates are in $pO_0$ before division,
giving precisely $\mathcal O_L$. Otherwise
$\psi_v(g_l)\in 1+pO_0$ by \eqref{szmmu09}
and the pro-$p$ property. Subtract the
term $(\psi_v(g_l)-1)/t^c$ and divide by
$\psi_v(g_l)$ to obtain the tuples
$(\rho_i(g_l)-1)/t^c$. Some generator has
primitive image, so by taking powers
these generate exactly the algebra of
the single tuple $((\xi_i-1)/t^c)_i$.
Its entries are integral by the radius
condition. Their monic polynomial reduces
every power to the displayed list. The
resulting module is closed, being the
image of the compact $\mathcal O_L^r$.
Thus arbitrary precision is equivalent
to membership.
\end{proof}

For example the least valuation of a scalar
multiplying one coordinate vector into
this module, with $v_p(p)=1$, is
\[
        a-\frac{1}{p-1}
          -\frac{c(r-1)}{\varphi(p^s)} .
\]
Indeed the unique interpolating polynomial
of degree below $r$ for the coordinate vector
has monic integral numerator and denominator
$t^{-c(r-1)}\Phi_{p^a}'(\xi_i)$. Differentiate
$(X^{p^a}-1)/(X^{p^{a-1}}-1)$ at $\xi_i$
to obtain the formula. This measures the
loss for arbitrary tuples. It gives no
failure for the arithmetic tuple and does
not address simultaneous congruences across
levels and twists.

\begin{prop}[Successive levels for one twist orbit]\label{szmdivision09}
Fix $c,M$ over $O_0$ as in Corollary~\ref{szmlevel09}.
Consider either the balanced characters or the
one-sided characters for one fixed $\rho$ and
its conjugates. In the balanced and trivial
twist cases put $r=1$, and otherwise retain
$r$ from that corollary. Write
\[
 d_j=\varphi(p^{2j}),\quad Q_j(T)=\Phi_{p^{2j}}(1+T),
 \quad D_j(T)=T^{-cr}Q_j(T).
\]
Retain every $j\ge j_0$ with $j_0$ large
enough that the corollary applies throughout
and $d_{j_0}>cr$. At each level choose one
$t_j=\zeta_j-1$ as there and put $L_j=F_0(\zeta_j)$.

For $r=1$ take the sequence $z_j=t_j^M y_x^\circ$
at the chosen roots. For nontrivial twist
use the $r$ sequences of coefficients of
the polynomial of degree below $r$ over
$L_j$ taking the values
$t_j^M y^\circ_{(\psi_v\rho_i,j,\zeta_j)}$
at the respective nodes $(\xi_i-1)/t_j^c$.
The simultaneous congruences of
Proposition~\ref{szifinite09} for these
characters, with the corrected values, hold precisely when each
sequence $z_j$ satisfies the following recursion.

Start with $P=0$, $H=1$. At level $j$ require
\[
 v_p(z_j-P(t_j))\ \ge\
     \frac{1}{d_j}\sum_{j_0\le i<j}(d_i-cr).
\]
Lift $(z_j-P(t_j))/H(t_j)$ to a polynomial
$R_j\in O_0[T]$ of degree below $d_j$.
Replace $(P,H)$ by $(P+HR_j,HD_j)$.
\end{prop}
\begin{proof}
After the shift by $t_j^M$ the polynomial
expressions in Proposition~\ref{szifinite09}
for the balanced or trivial twist characters
form the evaluation image of
$A_0=O_0[T,p/T^{cr}]$, since each character
coordinate before division lies in $pO_0$.
For a nontrivial twist put $\pi=\xi-1$
and $Y=\pi/T^c$, taking $\xi$ to be the
image of a fixed generator. Evaluate $\pi$
at all its conjugates. The corresponding
ring of expressions is $A'=O_0[T,Y]$
inside $F_0(\xi)[T,T^{-1}]$. Indeed the
subtraction and division in the proof of
Corollary~\ref{szmlevel09} recover $Y$
uniformly in the level. Conversely every
$(\xi^m-1)/T^c$ for $m\ge0$ lies in $A'$,
as does $p/T^c=(p/\pi)Y$ since
$O_0[\pi]$ is the full integer ring.

In fact $V=p/T^{cr}=(p/\pi^r)Y^r$ belongs
to $A'$ by Eisenstein. Writing the minimal
polynomial of $\pi$ as $Z^r+pB(Z)$ gives
$Y^r+VB(T^cY)=0$ with $\deg B<r$.
Thus $A'$ is free over $A_0$ on the powers
of $Y$ below $r$, independent already over
$F_0(T)$ by the degree of $\pi$. At each
level the nodes are distinct, so evaluation
of this expansion recovers exactly the
coefficient sequences in the statement.

On any finite initial segment the image of
the polynomial expressions is closed. It is
an $O_0$-submodule of a finite product of
integer rings by the radius condition, hence
finitely generated and compact. Arbitrary
precision therefore gives exact membership
after the shift. Conversely an exact fit
gives the required congruences by undoing
the shift and discarding terms below the
precision as in Proposition~\ref{szifinite09}.
Conjugation recovers every primitive root
as in Corollary~\ref{szmlevel09}. Every
finite list lies in such a segment, so it
remains to fit each sequence by $A_0$ on
each segment.

The kernel of evaluation on $A_0$ at $t_i$
is $(D_i)$. Indeed write $Q_i=T^{d_i}+pB_i$
with $B_i(0)=1$. Modulo $D_i$ we have
$Q_i=0$, so $B_i$ is a unit by its image
in $O_0[T]/(Q_i)=\mathcal O_{L_i}$.
Then $T^{d_i-cr}+VB_i=0$ expresses $V$
in terms of $T$ alone (here $V=p/T^{cr}$
also for $r=1$). The resulting surjection
from $\mathcal O_{L_i}$ onto $A_0/(D_i)$
has evaluation as left inverse.

For $i<j$ the term $t_j^{d_i}$ has valuation
$d_i/d_j<1$, hence $v_p(D_i(t_j))=(d_i-cr)/d_j$.
In particular earlier factors are nonzero
at later levels. Dividing successively by
them shows that the joint kernel before
level $j$ is generated by $H=\prod_{j_0\le i<j}D_i$.
All extensions of the previous fit thus
lie in $P+HA_0$. As $A_0$ evaluates onto
$\mathcal O_{L_j}$, the displayed inequality
is exactly the condition for an extension.
The integral power basis gives the prescribed
lift and completes the induction.
\end{proof}

For example, artificial balanced values
$y_x^\circ$ alternating between zero and one
with the level satisfy every single-level condition.
For consecutive levels $i,i+1$ with these
values, the first kernel forces $M\ge d_i-c$
at the second level, impossible for fixed
$c,M$ on a tail. This illustrates the extra
condition. The proposition neither verifies
it for the arithmetic minors nor combines
unrelated twist orbits.

\subsection{A determinant criterion for simultaneous interpolation}

We now keep the balanced characters as a common
reference for all twists. Use the corrected
values of Proposition~\ref{szmunram09}
and fix $c,M$ over $O_0$. Choose a balanced
threshold $J$ and a threshold $J_\rho\ge J$
for each one-sided twist, constant on each
conjugacy orbit. Require the strict radius
condition of Proposition~\ref{szifinite09}
throughout and $2J_\rho\ge a$ for $\rho$
of order $p^a$. In the eventual problem
we may increase each orbit threshold
separately to achieve this. Fix all these
choices before varying the cutoff $N$.

For $J\le j\le N$ choose $t_j$ as in
Proposition~\ref{szmdivision09} and put
$b_j=t_j^M y^\circ_{(\epsilon,j,1+t_j)}$.
Use one coordinate for each pair
$x=(\rho,j)$ with $J_\rho\le j\le N$.
There are finitely many since the twists
factor through $C/C^{p^{2N}}$.
In $E=\prod_x\mathcal O_{L_j}$ define
the vectors
\[
 T_x=t_j,\qquad U_x=p/t_j^c,\qquad
 Z_{l,x}=\frac{\psi_v(g_l)\rho(g_l)-\epsilon(g_l)}{t_j^c}.
\]
Here $g_l$ are the generators in
Proposition~\ref{szifinite09}. Integrality
follows from the radius condition. In $E[1/p]$
put
\[
 w_x=t_j^M y^\circ_{(\psi_v\rho,j,1+t_j)}-b_j .
\]
Indeed the values lie in $L_j$ by
Proposition~\ref{szmunram09} and the order
bound on $\rho$.

\begin{prop}[All twist orbits]\label{szmall09}
Let $D=\sum_x d_j$. Form a matrix over $O_0$
in the integral power bases of $E$ with
columns $Z_l m$ for every $l$ and every
monomial $m$ of total degree at most $D-1$
in $T,U$ and the $Z_l$. Omit empty cutoffs.
The matrix has row rank $D$. Choose a square
submatrix $A$ of size $D$ minimizing
$v_p(\det A)$, with $v_p(0)=+\infty$.

The simultaneous congruences of
Proposition~\ref{szifinite09} for the corrected
data with the fixed bounds and thresholds
hold if and only if the balanced sequence
satisfies the condition of Proposition~\ref{szmdivision09} and,
at every nonempty cutoff,
\[
      v_p(\det A_i(w))\ge v_p(\det A)
      \qquad(1\le i\le D),
\]
where $A_i(w)$ replaces column $i$ by $w$.
\end{prop}
\begin{proof}
Write $B=O_0[T,U,(Z_l)_l]\subset E$ and
$I=\sum_l Z_l B$. At a fixed cutoff we
can use exact polynomial fits after the
shift, by the closed image argument of
Proposition~\ref{szmdivision09} applied to
the entire finite product including the
balanced levels. As there, conjugation
recovers all primitive roots because we
include every conjugate twist.

The allowed variables besides $T,U$ are
$Z_l+((\epsilon(g_l)-1)/p)U$, with
$Z_l=0$ on balanced characters. Thus specializing
all $Z_l$ to zero gives the balanced fit.
Subtracting it leaves a polynomial in the
ideal generated by the $Z_l$, so $w\in I$.
Conversely take any balanced fit in $T,U$
through $N$ and add a polynomial representing
$w$ in this ideal. The correction vanishes
on every balanced character. This proves the
equivalence with the balanced recursion and
$w\in I$ at each cutoff, since every finite
list occurs at some cutoff.

The ring $B$ is a finite free $O_0$-module
of rank $h\le D$ as a submodule of $E$.
In $B/pB$ the spans of monomials of degree
at most $n$ start in dimension one and
grow strictly until they fill the space.
Indeed equality at two successive stages
makes the earlier span stable under every
generator. Hence degree $h-1$ suffices.
Lifts of a basis chosen among those monomials
have unit determinant in a basis of $B$.
Thus the stated columns generate $I$.

We exhibit elements of $I$ supported on
each individual coordinate. First,
$\psi_v\rho\ne\epsilon$. On $u\in1+pO_0$
the values of $\psi_v$ and $\epsilon$
are $u^{mk}$ and $(u\bar u)^m$ respectively,
where $m=[F:F_0]$, by the norm formulas
in \S\ref{sze09} and the proof of
\eqref{szmmu09}. For $k\ne2$ take $u=1+p$.
For $k=2$ take $u=(1+p\alpha)/(1+p\bar\alpha)$
with $\alpha\in O_0$ of nonfixed residue.
In both cases the ratio is nontrivial in
$1+pO_0$, hence of infinite order. Indeed
for odd $p$ the binomial expansion shows
that taking a $p$th power raises the valuation
of the difference from one by one, and
prime-to-$p$ powers preserve it. A finite
twist cannot cancel the ratio. Thus some
$Z_{l,x}$ is nonzero.

For a fixed $x=(\rho,j)$ put
$H_j=C/\bigcap_{\rho'}\ker\rho'$, where
$\rho'$ runs over the twists retained
at level $j$. For
each $h\in H_j$ choose a word in the
generators with nonnegative exponents
$e_l(h)$ representing $h$. Lift
$\rho(h)^{-1}$ to $f_h(T)\in O_0[T]$
at $t_j$. Then
\[
 \sum_{h\in H_j} f_h(T)
   \prod_l\left(\frac{T^cZ_l+\epsilon(g_l)}
                         {\psi_v(g_l)}\right)^{e_l(h)}
\]
has value $|H_j|$ at $x$ and vanishes at
all other twists of level $j$, by summing
the quotient character over $H_j$.
Multiply by $Q_i(T)/T^c$ for each other
level $i$ occurring in $E$. Each factor
lies in $B$ since $Q_i(T)-T^{d_i}$ is
divisible by $p$ and $d_i>c$. It kills
level $i$ and is nonzero at $x$.
Finally multiply by a $Z_l$ of least
valuation at $x$. This gives the desired
element of $I$.

More precisely its valuation at $x$ is
\[
 \lambda_x=v_p(|H_j|)+\min_l v_p(Z_{l,x})
      +\sum_{i<j}\frac{d_i-c}{d_j}
      +\sum_{i>j}\left(1-\frac{c}{d_j}\right),
\]
summing over the other distinct levels
in $E$. For $i<j$ use the leading term of
$Q_i$ as before, and for $i>j$ the geometric
sum gives $Q_i(t_j)=p$. Multiplication by
$O_0[T]$ now gives
$\prod_x t_j^{d_j\lambda_x}\mathcal O_{L_j}
\subset I$. In particular the matrix has
full row rank.

By minimality of the determinant valuation,
Cramer's rule expresses every column in the
columns of $A$ with integral coefficients.
Applying the same rule to $w$ gives exactly
the asserted inequalities.
\end{proof}

The coordinate bounds $v_p(w_x)\ge\lambda_x$
suffice but need not be sharp. The determinant
criterion is exact. The arithmetic task is to
establish the balanced recursion and these
inequalities for one choice of bounds and
thresholds valid for every cutoff.

\begin{cor}[One-sided determinants and a single norm condition]\label{szmoneside09}
For Proposition~\ref{szhpivot09} one may omit all balanced
coordinates. Keep the notation and threshold conventions of
Proposition~\ref{szmall09} for the one-sided coordinates alone,
with $d_j>c$ throughout. For each nonempty cutoff take as columns
all monomials of degree at most $D-1$ in $T,U,(Z_l)_l$, including
$1$. Choose $A$ by the same minimum valuation rule.

The criterion of Proposition~\ref{szhpivot09} holds if and only if
there are common bounds $c,M$, thresholds and a fixed pivot $I$
such that the following two conditions hold.
\begin{enumerate}
\item At every nonempty cutoff, for $K=I$ and each single replacement
of $I$, put $w_{K,x}=t_j^M y^\circ_{K,x}$ for $x=(\rho,j)$,
where the subscript $K$ specifies the rows in the corrected value.
Require
\[
 v_p(\det A_l(w_K))\ge v_p(\det A)\qquad(1\le l\le D).
\]
\item At some retained level $i$ of the trivial twist require
\[
 h=d_i v_p(w_{I,(1,i)})<d_i-c .
\]
\end{enumerate}
In that case $|y_I|=p^{(M-h)/d_j}$ at every later level $j$
of the trivial twist, for every primitive root.
\end{cor}
\begin{proof}
The descent of coefficients in Proposition~\ref{szmunram09}
uses only the one-sided characters. Indeed these are closed under
conjugation, and the unshifted separation proof of
Lemma~\ref{szcunit09} applies on $C$ by twisting by $\psi_v$
and using all finite characters of $C$. Moreover $|W(\eta)|=1$
since its constant term is one and $|\eta(p)-1|<1$.

Without prescribed balanced values the shifted polynomial fits
range over the whole ring $B$ of Proposition~\ref{szmall09}.
Indeed the character variables differ from $Z_l$ by integral
multiples of $U$. The proof there gives full rank because $B$
contains the full rank ideal generated by the $Z_l$, and gives
the stated degree bound for generators of $B$ as an $O_0$-module.
Thus the first condition is equivalent by the same determinant argument
to interpolation of the indicated list, using the one-sided form
of Proposition~\ref{szifinite09}. One can increase $c,M$ to common
bounds for this finite list by multiplying the old variables by
powers of $T$ and increasing the thresholds as necessary.

Suppose the first condition holds. For $j>i$ choose an exact shifted
pivot fit through $j$. On the trivial twist it has the form
$P(T)+(p/T^c)R$, with $P\in O_0[T]$ and
$R\in O_0[T,p/T^c]$, since $\psi_v(g_l)-1\in pO_0$ as in
Corollary~\ref{szmlevel09}. At level $i$ the second term vanishes
modulo $t_i^{d_i-c}$. Since $p$ has $t_i$-adic order $d_i$,
the second condition says precisely that the first unit coefficient
of $P$ occurs in degree $h$. Indeed below degree $d_i-c$ the
unit terms have distinct orders and all nonunit terms vanish
modulo that power. At level $j$ this degree contributes valuation
$h/d_j$, strictly below the valuations of the lower nonunit terms,
the higher terms and the error of valuation at least $1-c/d_j$.
Undoing the shift and using conjugation and $|W(\eta)|=1$ proves
the formula. In particular $L(y_I)=1$. Conversely, without such
an $i$ one has $v_p(y_I)\ge 1-(c+M)/d_i$ at every retained
trivial-twist level, whence $L(y_I)\le p^{-1}$. This proves the
equivalence by the second condition of Proposition~\ref{szhpivot09}.
\end{proof}

The single level detects the norm only after the determinant
inequalities have been established at every cutoff.

\begin{prop}[The norm condition in integral coordinates]\label{szmindex09}
Fix a retained trivial-twist level $j$ in
Corollary~\ref{szmoneside09} and its chosen root.
Put $R=P_0^k E^+$ and $D_*=P_0^{mk}u_+$, with $P_0$ the period
in \eqref{syrperiod09}. Over any finite extension of $\Q_p$
containing the entries of $R$, take a uniformizer $\pi$, denote
the ramification index by $e$, and choose $a\ge0$ with $\pi^a R$
integral. Let $\ell_I$ be the length of the cokernel of $\pi^a R_I$
over the integer ring, taken to be infinite for a singular matrix.
The strict inequality of the second condition at $j$ is equivalent to
\[
 \ell_I < am+e\left(v_p(D_*)-m v_p((k-1)!)+1-\frac{c+M}{d_j}\right).
\]

The valuation on the right can be obtained from ordinary principal
parts. Use \eqref{syupol09}--\eqref{syux09} with $s=0$,
$(l_0,l_1)=(k,0)$, $n=j$ and $f_0=\mathbf1_U$.
Write $P_{0,k}(v)=\sum_\alpha P_\alpha v^\alpha$.
Partition the support of $\phi_j$ into balls $p^r(b+O_0^m)$
of a common level on which its value is constant, say $\phi_b$.
Take $r$ large enough that $L=q^r\alpha_*$ has positive integral
coordinates, with $\alpha_*$ as in \eqref{szcscalar09}.
For $z=t^{(0)}_{b_i}$ and integers $u\ge0$, $l'\ge1$, put
\[
 H(z,u,l')=\sum_{h=1}^{\min(u+1,l')}
 \binom{l'-1}{h-1}z^{l'-h}
 [X^{u+1-h}]\left(\frac{l(z+X)}{X}\right)^{-u-1},
\]
where $l$ is the formal logarithm and $0^0=1$. For all sufficiently
large $r$ at this fixed character,
\[
 v_p(D_*)=-(j+r)mk+
 v_p\left(\sum_b\phi_b\sum_\alpha P_\alpha\alpha!
              \prod_{i=1}^m H(t^{(0)}_{b_i},\alpha_i,L_i)\right).
\]
\end{prop}
\begin{proof}
The rows evaluate at commutators, so Theorem~\ref{szmex09}
places the entries of $R$ in a common finite extension.
At this twist $\chi(p)=\psi_v(p)=1$ and $W(\psi_v)=1$ by the
construction in Proposition~\ref{szmunram09}. Thus
\[
 w_{I,(1,j)}=t_j^M((k-1)!)^m\det R_I/D_* .
\]
For an invertible minor, integral row and column operations
diagonalize $\pi^a R_I$ by successively moving an entry of least
valuation to the corner and clearing its row and column. The sum
of the diagonal valuations in units of $v_\pi$ is $\ell_I$, so
$v_p(\det R_I)=(\ell_I-am)/e$. Substitution proves the inequality.
A singular minor fails both strict inequalities.

Let $X_+$ be the vector in \eqref{syux09} for these data. The
factor in \eqref{syug09} is one. By Proposition~\ref{sytsym09}
and \eqref{syivector09}, in the level $r$ model each monomial
contributes a product of principal parts at the indicated torsion
points. Since $|\alpha|=m(k-1)$, the ball factors multiply to
$\alpha!p^{-rmk}$, and the powers of $P_0$ cancel upon multiplying
$X_+$ by $P_0^{mk}$. The coefficient of the pole of order $h$
of $l(T)^{-u-1}$ at $z$ is the displayed Taylor coefficient in
$H$, since $l$ has a simple zero there. Expansion by
\eqref{syipole09} gives $H$ as the coefficient at $T^{-l'}$.
Thus the sum inside the valuation times $p^{-(j+r)mk}$ is exactly
the level $r$ coefficient at $L$ of $P_0^{mk}X_+$.

To pass to the limiting coordinates, relabel the level $r$ basis
by $\mathbf n\mapsto q^{-r}\mathbf n$ as in \eqref{sytlevel09}.
For a fixed vector represented at every sufficiently large level
the relabelled vectors converge in norm to its image in $\mathcal H_m$.
Indeed approximate that image within any $\varepsilon>0$ by a
finite coordinate sum. Represent the sum at level $r$ using the
same coefficients at the corresponding integral indices. The
images of these representatives converge to the sum by
Lemma~\ref{syicoord09} applied in each variable, since each of
the finitely many indices has valuation tending to infinity.
For large $r$ the representatives therefore differ from the given
level vector by less than $\varepsilon$ by the isometry of
\S\ref{syj09}. Relabelling preserves this bound. In particular
the coefficients at $L$ converge to the nonzero $D_*$ by
\eqref{szcscalar09}, so their valuations eventually agree with its
valuation.
\end{proof}

This computation evaluates the threshold. It leaves the upper bound
on $\ell_I$ and the simultaneous determinant inequalities to be proved for
the arithmetic data.

\begin{lem}[Independence before interpolation]\label{szmindep09}
At every one-sided character the classes of Theorem~\ref{szmex09}
are linearly independent modulo coboundaries over $\C_p$.
In particular $E^+$ has rank $m$ at sufficiently high levels
for each fixed twist.
\end{lem}
\begin{proof}
Take a common finite coefficient field $K$ containing $F_0$,
the values of $\chi$, the first factors of the lifts $Y_b$
in Theorem~\ref{szmex09} and the values of their raw cocycles.
In $K\otimes_{\Q_p}B_e$ put $Z_b=(1\otimes b^{-1})Y_b$.
For $g\in G_F$ we have
\[
 (\chi(g)\otimes g)Z_b-Z_b=c_{Y_b}(g)\otimes1 .
\]
For an absolute Galois element $\tau$ the evaluation defined
before \eqref{szhpp09} satisfies
$m_\tau(Z_b)=b^{-1}m_{b\tau}(Y_b)$.
By \eqref{szhoff09} this is regular unless $\tau b\in G_F$.
At $\tau=b^{-1}$ it has a pole of order $k$, whereas the other
terms are regular since the lifts restrict to distinct embeddings
of $F$. The first-factor scalar $a_b$ in a linear combination
contributes $\tau(a_b)$ here. Thus the $Z_b$ are independent
over $K$ modulo $K\otimes1$.

We show that the twisted action above has no nonzero invariant.
On $G_J$ for some finite extension $J/F$ the character $\chi$
equals $\lambda^k$ by the norm calculation in \eqref{szmmu09}
at the identity embedding. Indeed \eqref{normlt9} takes the
unit part of the norm for geometric reciprocity, exactly the
character used here after identifying $F_0$ by $\sigma_0$.
Only a finite twist has to be killed.

Use the Lubin--Tate period $P$ preceding \eqref{taulf9}
for the unramified quadratic field $F_0$ and uniformizer $p$
\cite[Proposition~2.3 and its proof, p.~5]{BerLT9}.
In the two components of $F_0\otimes_{\Q_p}B_{\rm cris}$ the
pair $L=(P,\varphi P)$ is invertible, since
$P\varphi(P)/t_{\rm cyc}\in\Q_p^\times$ as proved there.
The second component transforms by the conjugate of $\lambda$,
so $(1\otimes g)L=(\lambda(g)\otimes1)L$ for $g\in G_J$.
Moreover $(1\otimes\varphi^2)L=pL$.
After extension of coefficients to $K$, multiplication by $L^k$
therefore takes a twisted invariant to an ordinary $G_J$-invariant
with Frobenius square eigenvalue $p^k$.

Expand this product on a $\Q_p$-basis of $K$. Each second factor
$x$ lies in $B_{\rm cris}\subset B_{\rm dR}$ and is fixed by $G_J$.
It belongs to $J$: by Tate--Sen
\cite[Theorem~2.2.7, p.~15]{BCperiods} the graded pieces
$\C_p(i)$ have no invariants for $i\ne0$, and in degree zero
the invariant residue lies in $J$. Subtracting that residue leaves
no possible nonzero leading term. Thus all $\varphi^{2n}x=p^{kn}x$
satisfy the same nonzero polynomial over $\Q_p$. Since $k>0$,
this forces $x=0$, proving the assertion.

A combination of the raw cocycles which is a coboundary would
now give a twisted invariant by subtracting its scalar primitive
from the corresponding combination of the $Z_b$. The pole
calculation forces every coefficient to vanish. Independence
persists over $\C_p$ by scalar extension of the matrix of cocycle
values and the coboundary column on the generators of
\S\ref{szd09}. Dividing the raw columns by $P_0^k$ preserves
independence. Finally the commutator coordinates of that section
are an isomorphism modulo coboundaries at the stated high characters.
\end{proof}

\begin{prop}[Integral representatives and commutator rows]\label{szmsat09}
Use the trivial finite twist of Proposition~\ref{szmindex09}
at sufficiently high levels $j$. Enlarge the coefficient field
$K$ to contain the root and the raw cocycle values, and write
$O$ for its integers. Let $\ell(P)=p^s\Z_p$ as in \S\ref{szf09}.
Among the generators of \S\ref{szd09} choose $h$ with
$v_p(\ell(h))=s$ and put $b=\chi(h)-1$. Then
$v_p(b)=p^s/d_j$. There is a fixed list of $d$ other generators
$g_i$ such that for any $K$-valued $\chi$-cocycle $f$ the map
\[
        [f]\longmapsto \big(f([h,g_i])/b\big)_{i=1}^d
\]
identifies the space of classes with $K^d$ and the classes admitting
integral representatives with $O^d$. If only $f|_{\ker\chi}$ is
required to be integral, the resulting larger lattice modulo the
first embeds in $O/bO$.
\end{prop}
\begin{proof}
The generators generate the image of $\ell$, so such an $h$ exists.
The factor $\psi_v(g)$ belongs to $1+pO_0$ for every $g$.
Since $\zeta^{\ell(h)}$ has order $p^{2j-s}$, the valuation formula
follows, and $b$ divides $\chi(g)-1$ for all $g$. Subtract the
coboundary of $f(h)/b$ to obtain the unique representative $f^0$
vanishing on $h$. This preserves integrality of integral representatives.
The cocycle identity gives
\[
       f([h,g])=b f(g)-(\chi(g)-1)f(h)=b f^0(g).
\]

In the relation row $L$ of \S\ref{szd09} omit the position of $h$.
Some remaining entry has nonzero image under $\beta$. Otherwise
$L(s^0-1)=0$ in generator coordinates and $\beta(s^0(h)-1)\ne0$
would force the entire row to vanish under $\beta$, contrary to
Proposition~\ref{sxgloc09}. Omit also one remaining position of
least $z$-order after $\beta$, say of order $r$. This entry divides
all the other remaining entries after specialization at large $j$.
Indeed evaluation of a group ring entry at $\chi$ differs modulo
$p$ by zero from evaluating its cyclotomic series at $\zeta-1$,
since $\psi_v$ reduces to one modulo $p$. The chosen entry has
valuation $r/d_j<1$ by its first coefficient nonzero modulo $p$,
and all the others have valuation at least this large.
Thus on setting the $h$ coordinate to zero we can solve integrally
for the second omitted coordinate from the other $d$ values.
The specialized generator description in \S\ref{szd09} proves
the first assertion, with these $d$ positions fixed.

For the last assertion put $x=\log_p\lambda$ on the absolute
Galois group of $F$, using the principal unit part so that $x$
factors through $P$. By \eqref{normlt9}, \eqref{cycnorm9} and
the calculation of \eqref{szmmu09},
\[
  \ell=\operatorname{Tr}_{F_0/\Q_p}x,\qquad
  \chi=\exp(kx)\zeta^{\ell}.
\]
Hence $\ker\chi=\ker x$ by taking logarithms. The compact image
of $x$ is a rank two $\Z_p$-lattice in $F_0$, since the units
$1+pO_0$ give $mpO_0$ by the norm. As $x(h)$ generates the
trace image under trace, complete it to a basis by an element
$x(h')$ of trace zero. The group $P$ is topologically generated
by $h,h'$ and $\ker\chi$. For $f$ integral on this kernel,
$f^0$ is integral there too and $b f^0(h')=f([h,h'])$ is integral.
Sending the class to $f([h,h'])$ modulo $bO$ therefore has kernel
exactly the classes with integral representatives.
\end{proof}

\begin{prop}[Change of commutator coordinates]\label{szmtransition09}
Keep the generators of Proposition~\ref{szmsat09}. Write $q_*$ for
the second omitted position, $J_*$ for the ordered list of remaining
positions after omitting $h,q_*$, and $r$ for the order of
$\beta L_{q_*}$ in $z$. Here $\beta$ is the map of \S\ref{szd09},
extended to fractions with nonzero residual denominator by taking
values in $\mathbf F_p((z))$. Put
\[
 \mu_i=\frac{\operatorname{ev}_{[h,g_i]}}{\tau(h)}
 \quad(i\in J_*),\qquad
 \lambda=U\mu ,
\]
where $\lambda$ is the original column of commutator forms on the
quotient by coboundaries. Then $U\in\mathrm{GL}_d(B^\dagger)$.
Let $a_0=0$ and let $a_l$ be the least $z$-order of an $l$-rowed
square minor of $\beta U$. At every fixed one-sided twist and at
the balanced characters, for all sufficiently large $j$, the $\mu_i$
are integral coordinates on the classes admitting integral
representatives. The elementary divisors of $U[\chi]$ have
$v_p$-valuations
\[
             (a_l-a_{l-1})/d_j,\qquad 1\le l\le d .
\]
In particular, writing $D_{\rm old}$ for the numerator of
\eqref{szddel09} and using $\ell(P)=p^s\Z_p$,
\[
 a_d=\operatorname{ord}_z(\beta D_{\rm old})
       -\operatorname{ord}_z(\beta\tau(g_0))-r+p^s .
\]
\end{prop}
\begin{proof}
We use the untwisted group ring entries when applying $\beta$,
and their images under \eqref{szdtw09} in $B^\dagger$.
Both $\tau(h)$ and $L_{q_*}$ become units by their nonzero
reductions and Lemma~\ref{szcunit09}. Set the value at $h$
to zero by a coboundary. The $\mu_i$ now give the remaining
coordinates after solving the relation for position $q_*$, so
\[
 U_{li}=\lambda_{l,i}-\lambda_{l,q_*}L_i/L_{q_*}
\]
in generator coordinates. Adding a multiple of $L$ to the row
does not change this expression. Both lists are bases by this
elimination and \eqref{szddel09}. To compute the volume in the
new basis use $\operatorname{ev}_h$ as first row after $L$.
Subtracting multiples of this evaluation reduces the $\mu_i$
to the ordinary generator evaluations. Thus the new volume
divided by $\tau(h)$ is $\pm L_{q_*}/\tau(h)$ with sign given by
the order $(q_*,h,J_*)$. Replacing $\operatorname{ev}_h$ by
$r_*$ multiplies the volume by $\tau(g_0)/\tau(h)$, since the
difference after this scaling annihilates the coboundary line.
Consequently $\delta=\pm\det(U)L_{q_*}/\tau(h)$.
As $\operatorname{ord}_z(\beta\tau(h))=p^s$, this proves the
formula for $a_d$.

For a fixed $\eta$ first specialize a group ring entry by
$[g]\mapsto\eta(g)(1+z)^{\ell(g)}$. Its reduction modulo a
uniformizer of the fixed character field is its image by $\beta$.
If the latter has order $v<\infty$, evaluation at $\zeta-1$
has valuation $v/d_j$ once this is less than the valuation of
the uniformizer. Indeed the degree $v$ term then strictly
dominates. Zero reduction gives at least the uniformizer
valuation. This argument works also for ramified twists.
In particular $\tau(h)[\chi]$ divides every specialized
coboundary entry and $L_{q_*}[\chi]$ divides every relation
entry outside position $h$. The integral elimination in
Proposition~\ref{szmsat09} therefore still applies.

Clear $L_{q_*}^l$ in each minor of size $l$. The same argument
on the finitely many numerators and the denominator gives minimum
valuation $a_l/d_j$, since some residual minor is nonzero.
The specialized matrix is integral because the original
commutators evaluate integral representatives integrally.
Invertible integral row and column operations preserve the
ideal of minors by expansion in both directions. On diagonalizing
over the valuation ring of a finite coefficient field, the
minimum valuation is the sum of the $l$ smallest diagonal
valuations. Successive differences give the assertion.
\end{proof}

Let $Z$ be the matrix of the cleared raw classes of
Proposition~\ref{szmindex09} in the $\mu$ coordinates, increasing
the clearing exponent if necessary. For a matrix with $m$ columns
write $\Delta$ for the least $v_p$ of a maximal minor. Since
$\pi^a R=U[\chi]Z$, we have
\[
 \Delta(Z)+\frac{a_m}{d_j}\ \le\ \min_I\ell_I/e\
       \le\ \Delta(Z)+\frac{a_d-a_{d-m}}{d_j}.
\]
Indeed integral basis changes preserve $\Delta$, and diagonal
multiplication adds to each minor valuation a sum of $m$ diagonal
valuations. For a prescribed pivot one must still use the specified
rows of $U[\chi]Z$.

Finally the vector of normalized minors transforms by
$\bigwedge^m U$, invertible over $B^\dagger$. Thus interpolation
of the whole list and nonvanishing of its reduction are invariant
under this change. By Proposition~\ref{szhpivot09} these are exactly
the two requirements of its first condition, since a unit has
limiting absolute value one and a nonunit has upper limit below one.
The unit pivot may change. The product of $\beta_v$ with the wedge
of the positive forms in \eqref{szedual09} is unchanged: at every
sufficiently high one-sided character it is determined by
\eqref{szddual09} with the same $\mathcal D_\chi$ and the same
classes. Equality over $B^\dagger$ follows coefficientwise in the
original basis by unshifted separation as in
Proposition~\ref{szmunram09}. Hence pushing forward this weighted
exterior form in Theorem~\ref{sziglu09} gives the same result.

\section{An additive formula for commutator values}\label{szn09}

We give an explicit comparison between
a Witt vector equation and the lifting
of a de Rham principal part. This
will give an integral functional on
the negative monomials of a disc when
the point and the numerator are fixed
by a commutator.

\subsection{The additive pairing}

Use $\mathcal R$ of \S\ref{szl09} and put
\[
    \mathcal K=\operatorname{Frac}(\mathcal R),\qquad
    A=W(\mathcal R)=A_{\rm inf},\qquad
    W=W(\mathcal K).
\]
Here on the right $W(-)$ denotes
$p$-typical Witt vectors. Use
$\varphi$ for their Frobenius. The
field $\mathcal K$ is algebraically
closed by \cite[Theorem~4.3.5,
pp.~54--55]{BCperiods}. Its valuation
ring $\mathcal R$ is perfect and has
residue field $\overline{\mathbf F}_p$
by the construction and
\cite[Lemma~4.3.3, p.~53]{BCperiods}.
Both Witt rings are $p$-torsion free,
separated and complete for powers of
$p$, with the specified perfect rings
as reductions. Indeed multiplication
by $p$ in Witt coordinates shifts to
the right and raises each component
to $p$, as in \cite[\S4.2, p.~48]{BCperiods}.
There is a unique expansion
$\sum_{i\ge0}p^i[x_i]$, by lifting
successive digits. Frobenius applies
the $p$th power to the digits by
functoriality. In particular
$W^{\varphi=1}=\Z_p$, since fixed
digits are in $\mathbf F_p$ and
$W(\mathbf F_p)=\Z_p$ by the same
expansion. The maps from the tilt
ring to its field and to its residue
field induce respectively the injection
$A\to W$ and the reduction
$A\to W(\overline{\mathbf F}_p)$.

For $a,b$ in either Witt ring the
equation
\begin{equation}\label{sznsolve09}
                       \varphi V-aV=b
\end{equation}
has a solution there. Modulo $p$
solve $v^p-\bar a v=\bar b$ in the
algebraically closed field $\mathcal K$.
For integral tilt data every root
is integral by domination of the top
term at norm greater than one. At
precision $p^j$, correct by $p^j$
times a lift of the solution for the
residual error divided by $p^j$.
This works since $\varphi(p)=p$,
and the corrections converge by
completeness.

For $\gamma$ in inertia and $X\in W$
fixed by $\gamma$, put
\begin{equation}\label{sznpair09}
        \kappa_\gamma(X)=(\gamma-1)w,\qquad
                       \varphi w-w=X .
\end{equation}
This lies in $\Z_p$, independently
of the choice in \eqref{sznsolve09},
since Galois commutes with Frobenius,
and differences of solutions belong
to $\Z_p$. It is $\Z_p$-linear,
satisfies $\kappa_\gamma(\varphi X)
=\kappa_\gamma(X)$ and
$\kappa_{\delta\gamma\delta^{-1}}(\delta X)
=\kappa_\gamma(X)$ for every
$\delta\in G_{\Q_p}$, by using the
corresponding solutions. It vanishes
on the fixed elements of $A$. Indeed
for those we can take $w\in A$.
Inertia acts trivially on the residue
field of the tilt and hence on its
Witt ring. The image there of
$(\gamma-1)w$ is zero and the map
on $\Z_p$ is injective. We extend
$\kappa_\gamma$ to the fixed elements
of $W[1/p]$ by clearing $p$-denominators.

\subsection{A convergent Frobenius correction}

Take
\[
       \mu_1=\varphi^{-1}\mu,\qquad
       \xi_c=\mu/\mu_1=\sum_{i=0}^{p-1}(1+\mu_1)^i,
          \qquad D=A_{\rm cris},\qquad
                      J=\ker(\theta|_D).
\]
Here $\theta(\mu_1)=\zeta_1-1\ne0$,
so $\xi_c\in\ker(\theta|_A)$. It
generates that ideal. Indeed the
reduction of $\mu_1$ has valuation
$1/(p-1)$ in the tilt by
\cite[Example~4.3.4, p.~54]{BCperiods},
and $\xi_c\bmod p=\mu_1^{p-1}\bmod p$
has valuation one. Divide by the
generator $[p^\flat]-p$ of
\cite[Proposition~4.4.3, pp.~58--59]{BCperiods}.
The quotient has unit reduction in
$\mathcal R$, so is a unit in $A$
by geometric inversion after lifting
the inverse of its reduction. In $W$
each of $\mu,\mu_1,\xi_c$ is a unit
since each has nonzero reduction in
$\mathcal K$.

\begin{lem}\label{sznest09}
The three elements $\mu,\mu_1,\xi_c$
are invertible in $B_{\rm cris}$. For
$j\ge1$ one has
\[
           \varphi^j(\xi_c)\in p D^\times,
           \qquad
           \varphi^j(\mu_1)\in p^{j-1}D.
\]
\end{lem}
\begin{proof}
Use the divided powers on $J$ and
$p$-adic completeness of $D$ from
\cite[(9.1.1), p.~128,
Propositions~9.1.1 and~9.1.3,
pp.~129--131]{BCperiods}. Thus
$x^a\in a!D$ for $x\in J$, and
$1+J\subset D^\times$ by geometric
inversion. The series
\[
       t_{\rm cyc}/\mu=
         \sum_{a\ge1}(-1)^{a+1}
                       \frac{\mu^{a-1}}{a}
\]
belongs to $D[1/p]$, since
$v_p((a-1)!)-v_p(a)\to\infty$.
Multiplication by $\mu$ gives
$t_{\rm cyc}$ by \cite[(9.1.3),
p.~130]{BCperiods}. This proves the
invertibility claim since
$B_{\rm cris}=D[1/t_{\rm cyc}]$ and
$\mu=\mu_1\xi_c$.

Write $\mu_1^{p-1}=\xi_c-pa$ with
$a\in A$, by the polynomial formula.
Then
\[
        \mu^{p-1}/p=\xi_c^p/p-a\xi_c^{p-1}\in J
\]
by divided powers and reduction under
$\theta$. Consequently
\[
      \frac{\varphi(\xi_c)}p
          =1+\sum_{i=2}^{p-1}\frac{\binom pi}p\mu^{i-1}
                                      +\frac{\mu^{p-1}}p
                          \in 1+J .
\]
In particular Frobenius preserves
the completed divided-power ring.
Indeed $\varphi(\xi_c)^n/n!$ lies in
$D$ for every $n$, which defines the
extension on the algebra in (9.1.1)
and then on its $p$-adic completion.
This is the crystalline Frobenius.
Applying it repeatedly preserves
units and $p$, proving the first
estimate. The second follows from
$\varphi^j(\mu_1)=\mu\prod_{i=1}^{j-1}
\varphi^i(\xi_c)$.
\end{proof}

\begin{prop}\label{sznformula09}
For $k\ge1$ and $y\in A[1/p]$ there
exists $b\in B_e$ with
\begin{align}
                  b-y/\xi_c^k&\in B_{\rm dR}^+,
                                      \label{sznlift09}\\
            (\gamma-1)b&=\kappa_\gamma(y/\xi_c^k)
                                      \label{szndiff09}
\end{align}
for every $\gamma$ in inertia fixing
the cyclotomic roots and $y$. The
argument on the right of
\eqref{szndiff09} is taken in $W[1/p]$.
\end{prop}
\begin{proof}
By scaling it suffices to treat
$y\in A$. Put
\[
     Y=(p^k-\xi_c^k)y,\qquad
                P=Y/\xi_c^k .
\]
Here $Y\in\mu_1 A$ since $\xi_c$
is congruent to $p$ modulo $\mu_1$.
Choose $V\in A$ with
\[
            \varphi V-\xi_c^k V=\mu_1^kY
\]
by \eqref{sznsolve09}. Then
$w=V/\mu_1^k$ satisfies
$\varphi w-w=P$ both in $W$ and
in $B_{\rm cris}$, by clearing
denominators and using
$\varphi\mu_1=\mu_1\xi_c$.
This uses only the common ring $A$
and the indicated invertible elements
in the two rings.

Put in $B_{\rm cris}$
\[
         b=p^{-k}\left(\varphi w+
                              \sum_{j\ge1}\varphi^j P\right).
\]
For $j\ge1$ the summand lies in
$p^{j-1-k}D$ by Lemma~\ref{sznest09}
and $\mu_1\mid Y$. Thus the sum
converges in $p^{-k}D$. Its Frobenius
image subtracts the first summand,
which is exactly the difference
$\varphi^2 w-\varphi w$, so $b\in B_e$.
We get
\[
           b-y/\xi_c^k
              = p^{-k}\left(w-y+
                                 \sum_{j\ge1}\varphi^j P\right).
\]
This belongs to $B_{\rm dR}^+$ since
$\theta(\mu_1)\ne0$, which proves
\eqref{sznlift09}.

For the given $\gamma$, both $P$ and
every term of its Frobenius sum are
fixed. In $W$ we have
$\gamma w-w=\kappa_\gamma(P)$.
Multiplication by $\mu_1^k$ gives an
equality in $A$ since $\gamma$ fixes
$\mu_1$. It therefore gives the same
identity in $B_{\rm cris}$. Applying
Frobenius preserves the $p$-adic
integer on the right, so
\[
       (\gamma-1)b=p^{-k}\kappa_\gamma(P)
                 =\kappa_\gamma(y/\xi_c^k)
\]
because $\kappa_\gamma(y)=0$.
This proves \eqref{szndiff09}.
\end{proof}

\subsection{Coefficients and normalization}

Let $K/\Q_p$ be a finite extension
containing the values of a local character
$\chi$ under consideration. For
$y\in K\otimes_{\Q_p} A[1/p]$
use $K$ as the coefficient factor and
let the Galois action operate on the
second factor. Put $x=y/\xi_c^k$,
viewed in $K\otimes B_{\rm dR}$ or
$K\otimes W[1/p]$ as indicated. At a
fixed embedding lift $b=b_\sigma$ of
\S\ref{szh09} suppose
\begin{align*}
       &(\chi(g)\otimes\gamma_g)x-x
                 \in K\otimes B_{\rm dR}^+
                                        &&(g\in G_F),\\
       &m_{\gamma_g}(x)\in B_{\rm dR}^+
                                        &&(g\notin G_F),\\
       &\omega=\theta(t_{\rm cyc}^k m_1(x))\ne0 .
\end{align*}
Here $\gamma_g=bgb^{-1}$ and
$m_{\gamma_g}$ combines the two
factors as before. In this notation
\[
              \omega=(\zeta_1-1)^k\theta(m_1(y))
\]
by $\mu=\mu_1\xi_c$ and
$\theta(t_{\rm cyc}/\mu)=1$.

\begin{cor}\label{szncoeff09}
Choose $v\in K\otimes W[1/p]$ with
$(1\otimes(\varphi-1))v=x$. For every
commutator $g$ of $G_F$ put $\Delta=\gamma_g-1$.
Then $(1\otimes\Delta)v\in K\otimes A[1/p]$ and
\[
 \omega\,e_{\chi,b}(g)
    =(1\otimes\mathrm{res})((1\otimes\Delta)v),
\]
where $\mathrm{res}$ is reduction to the
Witt ring of the residue field, extended
by inverting $p$. The right side lies in
$K\otimes_{\Q_p}\Q_p=K$. If
$(1\otimes\gamma_g)y=y$ it equals
$(1\otimes\kappa_{\gamma_g})(x)$.
More generally, if $p^h y\in
\mathcal O_K\otimes_{\Z_p} A$, then
\[
             v_p(e_{\chi,b}(g))\ge -h-v_p(\omega).
\]
\end{cor}
\begin{proof}
Use a $\Z_p$-basis of $\mathcal O_K$ as
a $\Q_p$-basis of $K$ and apply
Proposition~\ref{sznformula09} to the second
factors. This gives a tensor in $K\otimes B_e$
congruent to $x$ modulo $K\otimes B_{\rm dR}^+$.
Its twisted differences for $G_F$ therefore
belong to $K\otimes\Q_p$ by the intersection
property of \S\ref{szh09}. Continuity follows
as in Theorem~\ref{szmex09}. The other two
conditions give the required regularity and
leading coefficient. Since $\chi(g)=1$,
Proposition~\ref{szhunique09} identifies
$\omega e_{\chi,b}(g)$ with the difference
of this lift under $1\otimes\gamma_g$.
Both the unramified quotient and the
cyclotomic image are abelian, so $\gamma_g$
is in inertia and fixes the cyclotomic roots.

Work on one second factor, denoting its data
again by $y,x,v$ and its lift by $\beta$.
By scaling we may take $y\in A$. The first
hypothesis gives $\Delta x\in B_{\rm dR}^+$
coefficientwise. In fact $d=\Delta x\in A$:
$\Delta y$ belongs to $A\cap\xi_c^k B_{\rm dR}^+$,
so we can divide in $A$ successively $k$
times by $\xi_c$ using $\ker(\theta|_A)=(\xi_c)$.
In $W$ solve $(\varphi-1)v=x$ by
\eqref{sznsolve09}. Any two solutions in
$W[1/p]$ differ by a rational $p$-adic
constant. Since $(\varphi-1)\Delta v=d$
has a solution in $A$, comparison in $W$
gives $\Delta v\in A$.

Take $w,P$ as in Proposition~\ref{sznformula09}
and solve $(\varphi-1)u=y$ in $A$. In $W$
we have $w-(p^k v-u)\in\Z_p$ since
$P=p^k x-y$. Thus $\Delta w\in A$ and
\[
 \mathrm{res}(\Delta w)=p^k\mathrm{res}(\Delta v),
 \qquad
 (\varphi-1)\Delta w=(p^k-\xi_c^k)d .
\]
Here inertia fixes the residue of $u$.
Since $\mathrm{res}(\xi_c)=p$, the residue
of $\Delta w$ is Frobenius fixed, hence
in $\Z_p$. The identification of $\Delta w$
with an element of $A$ also holds in
$B_{\rm cris}$: multiply by $\mu_1^k$
to obtain an equality in $A$ and then
invert $\mu_1$ there in $B_{\rm cris}$.

For $a\in A$ of residue zero, $\varphi^n a$
tends to zero $p$-adically in $D$. Indeed
truncate the digit expansion at any fixed
precision. Each digit $[z]$ has $z$ of
positive valuation or zero, so after enough
Frobenius iterations it is divisible by
$[p^\flat]\in pD+J$. The $p^l$th powers of
an element of $pD+J$ tend to zero by the
binomial expansion: each term has at least
half its factors from $pD$ or at least half
from the same element of $J$, whose $a$th
power lies in $a!D$. Apply this to
$\Delta w-\mathrm{res}(\Delta w)$, viewing
the residue as a constant in $\Z_p$.

Finally the partial sums for $p^k\Delta\beta$
in Proposition~\ref{sznformula09} telescope to
\[
 \varphi\Delta w+\sum_{j=1}^n\varphi^j\Delta P
      =\varphi^{n+1}\Delta w
      \longrightarrow\mathrm{res}(\Delta w).
\]
Thus $\Delta\beta=\mathrm{res}(\Delta v)$
belongs to $\Z_p$ since $\Delta v\in A$
and its residue is Frobenius fixed.
When $\Delta y=0$, $\Delta v$ itself is
the constant in \eqref{sznpair09}. Restoring
the coefficients and scaling by $p^h$
proves all assertions.
\end{proof}

The estimate is uniform over the commutators
for each chosen numerator. To deduce
\eqref{szerec09} one still needs control
of the denominators relative to the leading
coefficients as the characters vary, and simultaneous
interpolation of the normalized minors with
the same positive row on both sets of characters.

\subsection{Balanced interpolation over an unramified extension of a cyclotomic field}

Here we use Kummer classes directly. Return
to $K_s=\Q_p(\mu_{p^s})$, $L_s=FK_s$ and
$\ell(G_F)=p^a\Z_p$ of \S\S\ref{szf09}--\ref{szg09}.
Write $\mathcal B_0^\dagger$ for the scalar version of
$B_{F_0}^\dagger$, with trivial group and
variable $T$. A scalar series in this ring is
a unit if its Laurent reduction modulo $p$ is
nonzero, by Lemma~\ref{szcunit09}.
Use compatible roots $\zeta_s$ and write
$s=2n$, $\zeta=\zeta_s^{a_0}$, $t=\zeta-1$.

\begin{thm}\label{szncycl09}
Suppose $F/K_a$ is unramified of degree $f$.
Let $\eta(a_0)$ be the sign of the permutation
$c\mapsto-a_0/c$ on $(\Z/p^a\Z)^\times$. Put
\[
 S_s(\zeta)=\eta(a_0)^{f/2}p^{-nm}
                   \zeta^{m(1-\log_p a_0)} .
\]
For all sufficiently large even $s$ and all
primitive $\zeta$, the balanced columns satisfy
\[
 \det E_I^\pm=S_s(\zeta) P_I^\pm(t),\qquad
 \frac{\det(E^+,E^-)}{u_+u_-}=P(t)
\]
for fixed $P_I^\pm,P\in\mathcal B_0^\dagger$. Here $P$
is a unit and at least one $P_I^\pm$ on each
side is a unit. In particular interpolation
of all the balanced positive minors divided
by $u_+$ in $\mathcal B_0^\dagger$ is equivalent to
interpolation of the single scalar
$S_s(\zeta)/u_+$ in that ring.
\end{thm}
\begin{proof}
Write $F=U K_a$ with $U/\Q_p$ unramified
of degree $f$, so $L_s=U K_s$. Indeed the
lifted residue field generators give $U$,
and $K_s$ is totally ramified. Since
$F_0\subset U$, $f$ is even. Put
$h=[K_a:\Q_p]=\varphi(p^a)$, also even,
so $d=fh=2m$. We have
\[
 S_s(\zeta)^2=p^{-nd}\mathcal G(\nu,a_0)^{-1}
                  =u_+u_- .
\]
In fact \eqref{syzgauss09} gives the additive
factor $\zeta^{-d}$ and the balanced
character at $a_0$ gives $\zeta^{d\log_p a_0}$
since the residue factor is trivial on
$a_0^d$. Now use \eqref{szcprod09} in weight one.

\emph{Choosing principal units.}
Write $G_s=\Gal(L_s/F)$ and
$L_\infty=\bigcup_s L_s$. At a sufficiently
large even level $s_0$ choose the units of
\S\ref{szf09} giving a basis of the logarithm
quotient. They can be multiplied by principal
units of $L_{s_0-1}$ so as to become norms
from all higher levels. Indeed reciprocity
maps the principal units of $L_j$ onto
$\Gamma_j=\Gal(L_\infty/L_j)$ for $j\ge a$.
For each finite higher layer this follows
from \cite[Theorem~2.1(1), p.~6]{Oh9}:
the norm of a uniformizer has valuation one
by total ramification, and the residue units
of order prime to $p$ map trivially. Pass to
the limit by compactness. On old units the
map at $s_0$ is the map at $s_0-1$ applied
to their $p$th powers by
\cite[Theorem~2.1(3), p.~6]{Oh9}. Its image
is all of $\Gamma_{s_0}$ since
$\Gamma_{s_0-1}^p=\Gamma_{s_0}$. The norm
kernel assertion of the same theorem now
gives the claim. Preimages under the norm
are units by valuation and principal by
the bijective power map on residue units.
Compactness of the product of the principal
unit groups gives norm-compatible sequences
$u_{j,s}$ for $1\le j\le d$: each finite list
of constraints is met by taking norms from
one higher level. Fill in lower levels by norms.

Each commutator $g$ defining a row fixes
$L_\infty$ and the cyclotomic roots. Hence
the elements
\[
        \sum_{b\in G_s}\kappa_{b u_{j,s}}(g)[b]
                 \in\Z_p[G_s]
\]
are compatible under projection, by the
product over each fibre and additivity of
Kummer exponents. Substituting
$[b]\mapsto(1+T)^{\ell(\widehat b)}$ in
the limit gives a matrix $C(T)$ over
$\Z_p[[T]]$. The substitution is continuous:
exponents for lifts of the same element at
level $s$ agree modulo $p^s$, and
$(1+T)^{p^s}-1$ tends to zero in the
$(p,T)$-adic topology. By \eqref{szfsh09}
and \eqref{szfk09}, $C(t)$ is precisely
the commutator matrix for these units.

At $s_0$ the determinant has valuation
less than one by Lemma~\ref{szgc09}, taking
$s_0$ large enough. Thus $\det C(T)$ has a
unit coefficient. For any integral series
$\Psi$ with a unit coefficient, let $i_0$ be the
least index of a unit coefficient. Then
$v_p(\Psi(t))=i_0/\varphi(p^s)$ for all large $s$,
by strict dominance of that term. Consequently $C(t)$ is eventually
invertible and its determinant valuation tends
to zero. Relative to any basis of the logarithm
quotient at level $s$ the new columns have an
integral transition matrix over $O_\phi$.
It is the same for $C$ and $R_\phi$, since
translation by $b$ acts by $\phi(b)^{-1}$
in both, and both kill old units on these
rows. Its determinant valuation tends to zero
by Lemma~\ref{szgc09}. Thus the new resolvent
$R$ still gives the same $C(t)R^{-1}$, and
\[
                     v_p(\det R)=nd+o(1)
\]
by Lemma~\ref{szgresdet09}, the conjugacy
calculation in Theorem~\ref{szglower09}
and Lemma~\ref{szgstable09}.

\emph{An integral series for each unit sequence.}
Let $\sigma$ be arithmetic Frobenius on $U$,
acting trivially on the cyclotomic tower.
Put $Z=1+T$. For one of our sequences $u_s$
we construct $A\in\mathcal O_U[[T]]^\times$
with $A(\zeta_s-1)=\sigma^s u_s$.
The series ring is the completed group ring
of $\Z_p$ with generator $Z$: the ideals
$(p^b,Z^{p^j}-1)$ are cofinal with powers
of $(p,T)$ by the binomial formula and
nilpotence of $T$ modulo each such ideal.
It is free on $1,Z,\ldots,Z^{p-1}$ over
the subring in $Z^p-1$, by grouping cosets
of $p\Z_p$ in the finite group rings.
Take the relative norm and identify $Z^p$
with $Z$ in the target to obtain $\mathcal N$.
This continuous determinant evaluates at
$\zeta_s-1$ as the product over the $p$th
roots of $\zeta_s$, by splitting the defining
polynomial after evaluation.
Modulo $p$, $\mathcal N A=\sigma A$ since the
norm on the purely inseparable extension of
fraction fields is the $p$th power before
identification. Also
$\mathcal N(1+p^j B)\equiv1\bmod p^{j+1}$
for $j\ge1$: the linear term uses the trace,
which is $p$ times the constant basis coefficient.

Set $V=\sigma^{-1}\mathcal N$. Thus
$V^{k+1}A/V^k A\equiv1\bmod p^{k+1}$ for
every unit $A$. For each $l$ choose an integral
polynomial $A_l$ taking the value $\sigma^l u_l$
at $\zeta_l-1$ by the cyclotomic power basis.
It has unit constant term. Take a convergent
subsequence of $V^l A_l$ in the compact unit
series ring. For fixed $s$, $V^{l-s} A_l$
has the same limit by the congruence, and
evaluates at $\zeta_s-1$ to $\sigma^s u_s$
by norm compatibility. This gives $A$.

The series
\[
 B(T)=p^{-1}\log\left(\frac{A(T)^p}
                         {(\sigma A)(Z^p-1)}\right)
\]
is integral since the ratio is one modulo $p$.
Its value at $\zeta_s-1$ is
$\sigma^s(\log u_s-p^{-1}\log u_{s-1})$.
The second term disappears in the faithful
resolvent. Regard $B$ as a measure on $\Z_p$
by the group ring description, and write
$\mu_j$ for the measures so obtained.

\emph{Computing the rows.}
Choose lifts $b=(r,c)$ acting on $U$ by
$\sigma^r$, $0\le r<f$, and on the roots
by fixed unit representatives $c$ modulo $p^a$.
These choices are possible by disjointness.
For a unit class $l$ modulo $p^a$ put
\[
 H_{r,l;j}(T)=\int_{y\equiv l\bmod p^a}
              (1+T)^{-\log_p y}\,d(\sigma^r\mu_j)(y).
\]
This defines an integral series by continuous
pushforward. In \eqref{szgres09} we must
integrate against $\sigma^{r-s}\mu_j$ the sum
\[
 \sum_{\substack{x\bmod p^{2n}\\x\equiv1\bmod p^a}}
              \zeta_s^{a_0\log_p x+cyx}.
\]
For $n\ge a$ group the terms by $x\bmod p^n$
and multiply the representatives by $1+p^n v$.
Since $\log_p(1+p^n v)\equiv p^n v\bmod p^{2n}$,
the inner sum vanishes unless
$a_0+cyx\equiv0\bmod p^n$. There is one
such class precisely for $y\equiv-a_0/c\bmod p^a$.
Using the representative $-a_0/(cy)$ yields
\[
 R_{r,c;j}=p^n\zeta^{-1+\log_p a_0-\log_p c}
                   H_{r-s,-a_0/c;j}(t).
\]
In particular $v_p(\det H(t))=o(1)$, so
$\det H$ has a unit coefficient. Its inverse
belongs to the scalar Laurent ring over
$\mathcal O_U$ by Lemma~\ref{szcunit09}.

Finally the columns of $C(t)R^{-1}$ are
columns of $C(t)H(t)^{-1}$ permuted and
multiplied by the inverse row factors.
On each side $r$ runs through one parity
class. Translation by $-s$ preserves that
class and its sign is repeated $h$ times,
hence contributes one. The permutation of
$c$ contributes $\eta(a_0)^{f/2}$. The
remaining factors after removing $S_s$ are
the fixed unit series
$(1+T)^{(f/2)\sum_c\log_p c}$ and the
constant factors $\epsilon(b)$ in
\eqref{szgexp09}, up to fixed ordering signs.
The corresponding minors of $C H^{-1}$
have coefficients fixed by $\sigma^2$:
it translates $r$ by two, again with sign
repeated $h$ times. They therefore belong
to $\mathcal B_0^\dagger$, since the unramified
coefficient extension preserves the valuation.
A change of lift to $bg$, $g\in G_F$, multiplies
a column by the specialization of the fixed
unit $\epsilon(g)(1+T)^{\ell(g)}$.
This proves the asserted factorizations,
using $S_s^2=u_+u_-$ for the full determinant.

The full normalized determinant has norm
tending to one by the calculations for $C$
and $R$. On each side the largest minor
divided by $S_s$ has norm tending to one
by the bounds in the proof
of Proposition~\ref{szhpositive09}.
Since a scalar series with zero reduction
has limiting upper norm at most $|p|$,
the unit assertions follow. Dividing by
one fixed unit minor, or multiplying by
all the minors, gives the equivalence.
\end{proof}

\begin{thm}[A common sign at each balanced level]\label{sznsign09}
Under the hypotheses of Theorem~\ref{szncycl09}
there is a unit $V\in\mathcal B_0^\dagger$
and there are signs $\epsilon_s\in\{1,-1\}$
such that, for every sufficiently large even
$s$ and every primitive root at that level,
\[
 \frac{S_s(\zeta)}{u_+}=\epsilon_s V(t),\qquad
 \frac{\det E_I^+}{u_+}=\epsilon_s V(t)P_I^+(t),
 \qquad
 \frac{\det E_J^-}{u_-}=\epsilon_s V(t)^{-1}P_J^-(t).
\]
Exact interpolation of the normalized positive
minors in $\mathcal B_0^\dagger$ is equivalent
to eventual constancy of the signs.
\end{thm}
\begin{proof}
We first compare the two classical vectors
by a linear map. Let $\theta$ act on $U$ by
arithmetic Frobenius and fix $K_a$, so that it
induces conjugation on $F_0$. In the basis
used in \eqref{syux09} write
$x(\theta u)=M\overline{x(u)}$.
Identify $F_0$ with its image under $\sigma_0$.
Use $\xi_1=\lambda\cdot\Pi^{-1}\xi_0$ as
in \S\ref{syt09} and put $A=\bar M/\lambda$.
On the coefficient space first permute the
indices by substituting $X_i^p$ for $X_i$,
then apply the side-one pullback $R_A$.
Denote this composite by $\mathcal T$.
It is a linear isometry preserving integral
coordinates by Theorem~\ref{syjall09} and
the side-one rule before
Proposition~\ref{syumap09}.

We claim that for $X_\pm$ of the proof of
Proposition~\ref{szhpositive09},
\[
                 \mathcal T X_+=\kappa X_-
           \qquad\text{with a fixed }\kappa\in O_0^\times .
\]
Indeed the first substitution preserves the
projection onto strictly negative powers
and takes admissible radii to their $p$th
roots. By \eqref{syqpi09} the old parameter
at a new column $x$ after both substitutions
is $\bar\lambda\,\overline{Ax}=M\bar x$.
Thus the shell and the balanced cutoff are
unchanged, because $\theta$ preserves units
and their absolute norm. This comparison
uses the uniqueness of the cutoff idempotents
and the freedom to enlarge radii in
Proposition~\ref{syumap09}.

By \eqref{syqq09} and \eqref{syrperiod09},
$Q_1(\xi_0)=pQ_0(\Pi^{-1}\xi_0)=pP_0/\lambda$,
so
\[
        Z_0(\Pi X)=\lambda Z_1(X),\qquad
        C_0(\Pi X)=\lambda C_1(X).
\]
Since $C_1$ is $\sigma_0$-linear for the
formal scalar action, the coefficients of
each opposite factor after the substitutions
are the row $(\sigma(b_i))_i$ multiplied
by $\lambda A=\bar M$. This gives the row
for $\sigma\theta$, as $\sigma|_{F_0}=\sigma_1$.
The inverse factors are therefore permuted.
At weight one the $m$ simple poles contribute
$\lambda^{-m}$ and \eqref{syusub09} contributes
$(\det\bar A)^{-1}$. Comparing the constant
polynomials in \eqref{syupol09} gives
\[
 \kappa=\lambda^{-m}(\det\bar A)^{-1}
                  \frac{\det B_1}{\det B_0}
        =\pm(\bar\lambda/\lambda)^m ,
\]
since $B_0 M$ is $B_1$ up to row permutation.

Now use the arrays of Theorem~\ref{szcsplit09}.
Applying the $\beta_*$ coordinate of $\mathcal T$
to $A^+$ gives a series in $B^\dagger$:
the coefficients of the functional are integral
and the array tends to zero in a common $D_C$
by Lemma~\ref{sywnull09}. Hence the sum converges
there, and specialization commutes with it
by contractivity. Divide by $\kappa b$, where
$b=A^-_{\beta_*}$ is the fixed unit of
\eqref{szcfac09}, and specialize the character
variable at $\epsilon$. This gives a scalar
series $B$ over $\mathcal O$ with
\[
                B(t)=u_-/u_+=(S_s(\zeta)/u_+)^2 .
\]
Specialization preserves the growth condition
since the augmentation generators map into
$p\mathcal O$. The series is a unit because
the norms of its values tend to one.

Choose $I$ with $P_I^+$ a unit in
Theorem~\ref{szncycl09}. Then
$R_s(\zeta)=S_s(\zeta)/u_+$ is the ratio
of $\det E_I^+/u_+$ to $P_I^+(t)$.
By Proposition~\ref{szmunram09} the numerator
belongs to $F_0(\zeta)$ and transforms by
coefficient conjugation under $G_{F_0}$:
here $\chi(p)=1$, $F_1=1$ and $W(\epsilon)=1$
by the construction of $W$. Thus $R_s$ and
its square have the same covariance.

A nonzero scalar series in the indicated
ring cannot vanish along an unbounded
sequence of levels. After removing the
minimum coefficient valuation, the least
index with unit coefficient gives the
unique dominant term near the outer
boundary. Indeed the negative tail has
linear valuation growth and there are
only finitely many remaining smaller
indices. Hence all coefficient conjugates
of $B$ agree with $B$, by comparing their
values at the conjugate roots. As in
Proposition~\ref{szmunram09} the fixed
coefficients belong to $O_0$ and the
growth condition descends, giving
$B\in\mathcal B_0^\dagger$.

Let $l$ be the least degree of its nonzero
reduction. For large $s$, $t^{-l}B(t)$ is a
unit with the fixed leading residue. Since
$t$ is a uniformizer of $F_0(\zeta)$ and
$B(t)=R_s(\zeta)^2$ there, $l$ is even and
that residue is a square in the residue
field of $F_0$. Choose a unit $a\in O_0$
lifting a square root. As in
Lemma~\ref{szcunit09}, $H=B/(a^2T^l)-1$
has norm less than one for sufficiently
large $C$ in \eqref{sywnorm09}. Thus
\[
               V=aT^{l/2}\sum_{j\ge0}
                        \binom{1/2}{j}H^j
\]
is a unit square root. The coefficients
are integral by approximating $1/2\in\Z_p$
by nonnegative integers. The quotient
$R_s(\zeta)/V(t)$ is a sign and is independent
of the primitive root by covariance and
cyclotomic transitivity over $F_0$.
The three identities follow since $S_s^2=u_+u_-$.
If a series interpolates $R_s$, it agrees
with $V$ or $-V$ along an infinite subsequence,
hence identically by the dominance argument.
The converse is immediate. Apply the last
assertion of Theorem~\ref{szncycl09}.
\end{proof}

\begin{cor}[Balanced equations]\label{sznrows09}
In the same setting there are complementary
indices $I,J$ with $P_I^+,P_J^-$ units.
The ratios defining \eqref{szec09} formed
from these arrays interpolate the corresponding
row ratios at every sufficiently high balanced
character. The resulting block matrix of the two
sets of forms in the $\lambda$ coordinates is
invertible over $\mathcal B_0^\dagger$.
\end{cor}
\begin{proof}
Laplace expansion and scalar separation give
\[
          P=\sum_I\operatorname{sgn}(I,I^c)
                         P_I^+P_{I^c}^- ,
\]
since $S_s^2=u_+u_-$. Reduction gives a
nonzero summand. For those indices the common
factor in each half cancels in all row ratios.
By the row expansion in the proof of
Theorem~\ref{szehalf09} the block determinant
equals $\operatorname{sgn}(I,J)P/(P_I^+P_J^-)$
at every high balanced character, hence as a series.
This is a unit.
\end{proof}

The balanced equations require no choice of
the signs. We have not proved their eventual
constancy or identified these equations with
a family satisfying the conditions at the one-sided characters.

\subsection{A numerator fixed by all commutators}
\sectionopening{In this subsection, we determine the commutator action on the numerator (Proposition~\ref{sznfixed09}).}

\begin{prop}\label{sznfixed09}
At each one-sided character and for each chosen embedding lift $b$,
take $K/bF$ as in Theorem~\ref{szmex09}. There exists
$y\in K\otimes_{\Q_p} A[1/p]$ satisfying the hypotheses of
Corollary~\ref{szncoeff09} with $\omega=P_0^k$, fixed on the
second factor by $\gamma_g=bgb^{-1}$ for every commutator $g$
of $G_F$. Thus the same numerator gives
\[
 P_0^k e_{\chi,b}(g)
       =(1\otimes\kappa_{\gamma_g})(y/\xi_c^k)
\]
for all these $g$. At the trivial finite twist one can moreover
take $y$ fixed on the second factor by $b(\ker\chi)b^{-1}$.
\end{prop}
\begin{proof}
Let $M$ be the completion inside $\C_p$ of the compositum of $K$,
the cyclotomic $p$-power tower and the Lubin--Tate torsion field
of $F_0$ for $p$. Each field after compositum with $bF$ is
abelian over $bF$, so $\gamma_g$ fixes $M$ for every commutator.
The completed cyclotomic tower is perfectoid. Its valuation is
nondiscrete, and Frobenius is onto modulo $p$ by density and
the integral power bases in $\zeta_n-1$: the next parameter has
$p$th power congruent to the preceding one modulo $p$.
Finite extensions are perfectoid by
\cite[Theorem~3.7(i), p.~17]{SchPerfect09}. Their directed union
inside $M$ is dense, so approximation modulo $p$ gives the same
surjectivity in $M$.

Put $A_M=W(\mathcal O_M^\flat)\subset A$, using the tilt of $M$.
The map $\theta:A_M\to\mathcal O_M$ is onto: choose compatible
Frobenius preimages modulo $p$ to lift the first residue by a
Teichm\"uller representative, then correct successively in powers
of $p$. Its kernel is generated by $\xi_c\in A_M$. Indeed the
first digit of an element of the kernel has tilt valuation at
least one and $\xi_c$ has reduction of valuation one as above.
Divide the first digit by that reduction, subtract the corresponding
multiple of $\xi_c$ and repeat after division by $p$.

For $h\ge1$ the natural map
\[
 A_M/\xi_c^h A_M\longrightarrow A/\xi_c^h A
\]
is injective by successive kernel division. It remains injective
modulo $p$ since divisibility by the reduction of $\xi_c^h$ in
either tilt ring is the same valuation condition. Both quotients
are $p$-adically complete and $p$-torsion free. Indeed multiplication
by $\xi_c^h$ preserves $p$-adic order by reduction modulo $p$, so
its image is closed and saturated, and compatible approximations
in the quotient lift successively to a Cauchy sequence.
Thus after inverting $p$ we obtain a closed subring $J_h(M)$
of $J_h$ of \S\ref{szl09}, with the induced norm.
It contains the algebraic lifts of all elements of $M$ algebraic
over $\Q_p$, since their separable minimal polynomials lift
uniquely at the specified root through the nilpotent kernel of
$J_h(M)\to M$ by successive linear correction.

By \eqref{syqrec09} the tilt point $\xi_0$ belongs to
$\mathcal O_M^\flat$: its coordinates at the $q$-power indices
are limits of powers of Lubin--Tate torsion points, and the
intervening coordinates are their powers. Thus the convergent
evaluation \eqref{szleval09} defining $U_0$ belongs modulo
$t_{\rm cyc}^{k+1}$ to $J_{k+1}(M)$ by closedness.
Its residue is zero. Dividing by $\xi_c$ gives a well-defined
element of $J_k(M)$ which is a unit by Theorem~\ref{szlperiod09}.

We lift the principal part tensor in Theorem~\ref{szmex09}
after multiplying it on the second factor by $\xi_c^k$.
In $K\otimes_{\Q_p}J_k(M)$ first split off the factor
$K\otimes_{bF}J_k(M)$ corresponding to the given inclusion
$bF\subset M$. Indeed the minimal polynomial of a primitive
element of $bF$ has this linear factor coprime to the remaining
factor, since its derivative at the lifted root is a unit.
On this summand the embeddings $\tau$ fixing $bF$ give a product
of copies of $J_k(M)$ by the same argument, since $K/bF$ is
Galois and $K\subset M$. Prescribe the components
\[
     \tau(\nu(\widehat\tau))\,(U_0/\xi_c)^{-k}
\]
and put zero on the complementary summand. This avoids any
requirement that the other conjugates of $K$ lie in $M$.
Lift the resulting tensor to $y\in K\otimes_{\Q_p} A_M[1/p]$.
Then $y/\xi_c^k$ has exactly the principal parts of
Theorem~\ref{szmex09}. This proves the three hypotheses of
Corollary~\ref{szncoeff09}, and the fixedness on the second
factor gives the stated formula.

Finally at the trivial finite twist the finite character in
\eqref{szmmu09} is cyclotomic, so $K$ lies in the cyclotomic
tower over $bF$. By Proposition~\ref{szmsat09} the kernel of
$\chi$ kills the principal unit part of $\lambda$ and fixes
the cyclotomic roots. Conjugation by $b\in G_{F_0}$ preserves
these character values. Thus $b(\ker\chi)b^{-1}$ acts on $M$
through a finite group of order dividing $p^2-1$. It fixes
$\xi_c$ and the prescribed tensor modulo $\xi_c^k$ by the
twisted invariance in Theorem~\ref{szmex09}. Averaging the lift
on the second factor over this finite image proves the last claim.
\end{proof}

The pairing formula above is asserted on commutators, where
inertia acts as required in \eqref{sznpair09}. 

\begin{prop}[Growth of the numerator at a fixed twist]\label{sznfourier09}
Fix the finite twist $\rho$ at the one-sided characters. For every
sufficiently large $j$ and every primitive $p^{2j}$th root $\zeta$,
the numerator of Proposition~\ref{sznfixed09} can be taken,
after extension of coefficients to the field $K_j$ below, with
\[
 p^{(2k-1)j+C}y\in\mathcal O_{K_j}\otimes_{\Z_p}A_M .
\]
Here $C$ is a nonnegative integer independent of $j,\zeta$ and
the commutator, and may depend on the fixed twist. In particular
\[
 v_p(P_0^k e_{\chi,b}(g))\ge -(2k-1)j-C
\]
for every commutator $g$ and every selected $b$.
\end{prop}
\begin{proof}
Fix $b$. With $\rho_b$ the transport of $\rho$ to $G_{bF}$,
the norm calculation in \eqref{szmmu09} gives
$\nu=\rho_b\zeta^\ell$, where $\ell=\log_p\epsilon$ is unchanged
by conjugation. Let $K_0/bF$ be the compositum of the field cut
out by $\rho_b$ and the field adjoining its values. Set
$N=p^{2j}$ and $K_j=K_0(\zeta)$. This abelian extension of $bF$
contains the field required in Theorem~\ref{szmex09}, since
$G_{K_j}$ kills $\nu$ and fixes its values. Extending the first
factor simply repeats the prescribed components over the embeddings
of the smaller field. The completion $M$ of
Proposition~\ref{sznfixed09} formed with $K_j$ is independent
of $j$ and $\zeta$.

For each $\tau_0\in\operatorname{Gal}(K_0/bF)$ choose a lift
$\widehat\tau_0$ and put $a_0=\epsilon(\widehat\tau_0)$.
Write $\epsilon(G_{K_0})=1+p^u\Z_p$ as in \S\ref{szf09}.
The extensions $\tau$ to $K_j$ correspond bijectively to
\[
 a\in a_0(1+p^u\Z_p)\pmod N,\qquad \tau(\zeta)=\zeta^a ,
\]
since the lifts form the coset $\widehat\tau_0G_{K_0}$.
Consequently
\[
 \tau(\nu(\widehat\tau))=
 \tau_0(\rho_b(\widehat\tau_0))\,\zeta^{a\log_p a}.
\]
The exponent is well defined modulo $N$ by the logarithm on
principal units.

In $K_0\otimes_{\Q_p}J_k(M)$ take the projector for $\tau_0$
constructed in Proposition~\ref{sznfixed09}. Multiply it on the
second factor by
$\tau_0(\rho_b(\widehat\tau_0))(U_0/\xi_c)^{-k}$.
After extension to $K_j$ multiply this fixed tensor by
\[
 \sum_{l=0}^{N-1}\zeta^l\otimes
        \frac1N\sum_{a\in a_0(1+p^u\Z_p)\bmod N}
                       \zeta^{a(\log_p a-l)} .
\]
All roots in the second factor are algebraic lifts. Summing these
products over $\tau_0$ gives the prescribed numerator modulo
$\xi_c^k$: at a component sending $\zeta$ to $\zeta^{a'}$ the
sum over $l$ gives $N$ when $a=a'$ and zero otherwise.

For $j\ge u$ write $a=a'(1+p^j v)$ with $a'$ running over the
coset modulo $p^j$ and $v$ modulo $p^j$. Then
\[
 a(\log_p a-l)\equiv a'(\log_p a'-l)
      +p^j a'v(\log_p a'-l+1)\pmod {p^{2j}} .
\]
Indeed $nj-v_p(n)\ge2j$ for $n\ge2$ since $p$ is odd.
The sum over $v$ vanishes unless $\log_p a'\equiv l-1\bmod p^j$.
There is at most one such $a'$ modulo $p^j$ in this coset since
the logarithm preserves the depth of principal units. Thus the
second factor of each summand indexed by $l$ is zero or $p^{-j}$
times an algebraic $N$th root of unity.

To bound the latter in $J_k(M)$ let $\underline\zeta$ denote the
fixed compatible system defining $1+\mu=[\underline\zeta]$.
The algebraic lift of its level $2j$ root raised to an integer
power $c$ is
\[
 [\underline\zeta^{\,c/N}]
       \sum_{i=0}^{k-1}\binom{-c/N}{i}\mu^i .
\]
Indeed the displayed element has the specified residue and its
$N$th power is one by the binomial identity modulo $\mu^k=0$.
Uniqueness of the lift of a simple root proves the formula.
The bracket is integral and each binomial coefficient has
valuation at least $-2ji-v_p(i!)$. Thus multiplying the entire
Fourier sum by $p^{(2k-1)j+v_p((k-1)!)}$ makes it integral
in $\mathcal O_{K_j}\otimes_{\Z_p}(A_M/\xi_c^k)$.

The finitely many fixed tensors have a common power of $p$
clearing their denominators. Lift the resulting integral tensor
before dividing back by the total power of $p$. At the trivial
twist the averaging in Proposition~\ref{sznfixed09} preserves
integrality since its group has order prime to $p$.
Corollary~\ref{szncoeff09} gives the claimed valuation bound,
taking the maximum of the constants over the finitely many $b$.
\end{proof}

This controls the denominators of the raw entries. The upper
bound on the length in Proposition~\ref{szmindex09} and the
simultaneous inequalities of Corollary~\ref{szmoneside09} remain separate.

\begin{cor}[Sharpness before applying the pairing]\label{sznsharp09}
Fix $b,\rho$ as in Proposition~\ref{sznfourier09}. Put
$B=A_M/\xi_c^k A_M$ and let $Y_j$ be the prescribed numerator
modulo $\xi_c^k$ in $K_j\otimes_{\Q_p}J_k(M)$.
The least integer $n\ge0$ such that
$p^nY_j\in\mathcal O_{K_j}\otimes_{\Z_p} B$ is
$(2k-1)j+O(1)$, uniformly in the primitive root.
\end{cor}
\begin{proof}
Only the lower bound remains. Put $E=K_0$, $L=\Q_p(\zeta)$,
$L_0=\Q_p(\mu_{p^u})$ and $D=N/p^u$ in the notation of
Proposition~\ref{sznfourier09}. Since $\epsilon(G_E)=1+p^u\Z_p$,
we have $L_0\subset E$ and $[EL:E]=D=[L:L_0]$ for large $j$.
Let $\pi_1:EL\to E$ extract the coefficient of $\zeta$ in the
basis $1,\zeta,\ldots,\zeta^{D-1}$ over $E$.

There is a fixed $c_0$ such that
$p^{c_0}\pi_1(\mathcal O_{EL})\subset\mathcal O_E$.
Indeed choose an integral basis of $\mathcal O_E$ over
$\mathcal O_{L_0}$ and its trace-dual basis in $E$. The two
bases remain dual over $L$ by the degree equality, since the
multiplication matrices simply extend scalars. A fixed power
$p^{c_0}$ clears the dual basis. Taking traces against it shows
that the coordinates of $p^{c_0}x$ over $L$ are integral for
every integral $x\in EL$. Now $\mathcal O_L=\mathcal O_{L_0}[\zeta]$
by the cyclotomic integral power basis, and $\zeta^D\in L_0$ is
a unit. Extracting the coefficient in each coordinate proves
the assertion.

Apply $\pi_1\otimes1$ and then multiply the factors using the
given embedding of $E$ in $J_k(M)$. This last operation also
requires at most a fixed power of $p$ to preserve integrality,
by taking a $\Z_p$-basis of $\mathcal O_E$. Since $\pi_1$ is
$E$-linear, the projectors in the Fourier formula leave only
the identity component of $E$, for which we take the identity
lift. The surviving indices are $l=1+vD$, $0\le v<p^u$.
For $j\ge u$ the stationary congruence has the unique solution
$a'=1$ modulo $p^j$ in this component. Using that representative
gives the second factor $p^{-j}\zeta^{-1-vD}$. The first factor
after projection is $\zeta^{vD}$. Thus the image of $Y_j$ is
\[
              p^{u-j}\zeta^{-1}(U_0/\xi_c)^{-k}.
\]

For $x\ne0$ in $B[1/p]$ write $w(x)=\max\{n\in\Z:x\in p^nB\}$.
Put $r=k-1$. In $B$ the ideal generated by $\xi_c^r$ is
identified with $\mathcal O_M$ by sending $\xi_c^r a$ to
$\theta(a)$. Its quotient is $p$-torsion free by the proof of
Proposition~\ref{sznfixed09}, so divisibility in this ideal
agrees with divisibility in $B$. Since $\mu=\xi_c\mu_1$,
\[
 w(\mu^r)=\left\lfloor r/(p-1)\right\rfloor
\]
by $\theta(\mu_1)=\zeta_1-1$. Write $\zeta^{-1}$ using the
binomial formula of Proposition~\ref{sznfourier09} with
$p\nmid c$. Multiply by $N^r r!$ and divide by its Teichm\"uller
unit. Modulo $NB$ the result is
\[
             \left(\prod_{i=0}^{r-1}(-c-iN)\right)\mu^r ,
\]
since each lower term contains a factor $N$. The product is a
$p$-adic unit. For $2j>w(\mu^r)$ this gives
\[
 w(\zeta^{-1})=\left\lfloor r/(p-1)\right\rfloor-2jr-v_p(r!).
\]
Multiplication by the fixed unit $(U_0/\xi_c)^{-k}$ of $B[1/p]$
changes $w$ by a bounded amount, by clearing denominators of
both it and its inverse. The projected image therefore has
order $-(2k-1)j+O(1)$. The two bounded projections give the
claimed lower bound.
\end{proof}

This sharpness concerns the prescribed tensor before applying
$\kappa_{\gamma_g}$. It gives no lower bound on the absolute value
of a paired entry or determinant.

\subsection{The size of the normalizing scalar and the precision of the pivot criterion}

We work at the trivial finite twist. We first compare the ordinary
coefficient norms of vectors of different weights. The comparison
uses a finite group of translations whose order is independent of
the level $j$.

\begin{lem}[An integral character of the formal group]\label{sznchar09}
There is a series $C\in\mathcal O_{\C_p}[[T]]$ with constant
term one such that
\[
 C(t_b)=\mathbf e(\operatorname{Tr}_0 b)\quad(b\in F_0/O_0),
 \qquad C(T)=\exp(\Omega l(T))\quad\text{formally},
 \qquad \Omega\ne0 .
\]
\end{lem}
\begin{proof}
Write $T\oplus S$ for the integral addition law of
Lemma~\ref{syhint09}. Let $W_n$ be the monic product of the
linear factors of the $q^n$ points killed by the $n$th iterate
$f^{\circ n}$ of $[p]$. Iterating \eqref{syhprep09} over the
roots at each preceding level gives $f^{\circ n}=W_n$ times a
unit with integral coefficients and integral inverse.
Over the integers of a finite extension containing these points
and the character values, the algebra with relation $W_n(T)=0$
is free on $1,\ldots,T^{q^n-1}$. It has coproduct given by
$T\mapsto T\oplus S$. Indeed both variables are topologically
nilpotent in the tensor square by reduction modulo the maximal
ideal. The relation and the group identities can be checked on
points after inverting $p$, since the roots are distinct and the
tensor powers are free.

Interpolate the indicated values by a polynomial $C_n$ of
degree less than $q^n$ over the field. Its coefficients are integral.
In fact evaluation at $C_n$ on the linear dual of the free algebra
is a unital algebra map for the product dual to the coproduct,
since the values form a character. Every element of this dual
is integral by the characteristic polynomial of multiplication.
Apply this to the dual basis.

For $N>n$, the difference $C_N-C_n$ is divisible by $W_n$
with integral quotient by monic division. On any smaller closed
disc $W_n$ tends uniformly to zero, since $f$ contracts there
and the inverse units are integral. Thus the polynomials converge
to an integral series $C$. A bounded series vanishing on all
torsion points is zero. Indeed division at a root $t$ in the
open disc preserves the coefficient bound, since the new coefficient
of degree $i$ is $\sum_{a\ge0}c_{i+1+a}t^a$ for old coefficients
$c_i$. Divide successively by all factors of $W_n$ and let $n$
grow. Applying this uniqueness in each variable gives
$C(T\oplus S)=C(T)C(S)$, first fixing a torsion value of $S$
and then allowing arbitrary $T$. The formal logarithm after
substitution of the inverse of $l$ is additive, hence linear in
characteristic zero. Its slope is nonzero by the nontrivial
character on the first torsion group.
\end{proof}

\begin{prop}[Size at the trivial twist]\label{sznsize09}
In Proposition~\ref{szmindex09}, uniformly in the primitive root,
\[
                    v_p(D_*)=-(2k-1)mj+O(1).
\]
\end{prop}
\begin{proof}
Denote the side-zero vector of \eqref{syux09} with weights
$(k,0)$ by $X_k$, and with weights $(1,0)$ and the same smooth
factor $\nu(u)=\zeta^{L(u)}$ by $X_1$. Use $f_0=\mathbf1_U$
throughout. We may compute norms using an $O_0$-basis $(b_i)$
of $\mathcal O_F$ by Theorem~\ref{syjall09} and \eqref{syusub09}.
Indeed the determinant and inverse transpose there transform
\eqref{syupol09} to the polynomial for the new basis.

\emph{Comparison of simple poles.}
Write $X_{\rm bal}$ for the positive vector at parallel weight
one, with smooth character $\delta(\Nm_{F/\Q_p}u)^{-1}\nu(u)$.
We have $\|X_{\rm bal}\|=p^{mj+o(1)}$. Here we use only the
comparison of the two classical vector norms inside the proof of
Proposition~\ref{szhpositive09}. Conjugation fixing $\zeta$ and
substitution by $p$th powers give equality of those norms.
By \eqref{szcboth09}--\eqref{szcprod09} their product is
$p^{2mj+o(1)}$, since the normalized arrays have norms tending
to one by \eqref{syanull09}, Lemma~\ref{syaev09} and their unit
entries. This calculation precedes any use of interpolation of
the arithmetic minors.

Use equal radii $r=p^{-t/q^j}$ with
$1/(q-1)<t<q/(q-1)$ in \eqref{sytrange09}. If $z\in M_r$
is killed by every $Z_0(X_i)$, then
\[
                     \|z\|_r\le p^{mt}\|j_r z\|.
\]
Indeed a term of maximum weighted norm in the strictly negative
representative has index $-\alpha$ with every $\alpha_i\le q^j$.
Otherwise multiplication by the dominant term of $Z_0(X_i)$
leaves that term strictly negative in every variable. The other
terms of the multiplier have strictly smaller weighted norm and
cannot cancel it. Both simple vectors have such representatives
by \eqref{syudiff09}.

Put $V_i=p^j C_0(X_i)$. By \eqref{syqq09} and \eqref{syqper09}
the negative base-$p$ logarithm of $\|V_i\|_r$ near the upper
endpoint is
\[
       \min_{a\in\Z}(j-a+t p q^{a-j})-1-p/(q-1)
                      =t/p-p/(q-1).
\]
The minimum occurs at $a=j-1$. Hence for each integral polynomial
in the $V_i$ the ordinary norm of the multiplied vector is at
most $p^{mq/(q-1)}$ times the original ordinary norm, by taking
$t$ to the endpoint before varying the polynomial. To justify
this limit, restrict regular numerators from a larger admissible
disc to a smaller one with the same $j$. The parameter set is
unchanged, so clopen idempotents agree by uniqueness and the
inverse on the selected component restricts to its inverse there.
The Laurent expansions of $1/Z_0$ agree coefficientwise by the
same dominant monomial and geometric series at both radii.
Thus \eqref{sytfrac09} gives identical projected coefficients,
by first truncating the common regular numerator at both radii.

On the shell $V_i$ has value $\sigma_1(x_i(u))$.
Put $R=\prod_{\sigma\in\Sigma_1}p^j Y_{0,\sigma}$, an integral
polynomial in $V$ with unit values in $\sigma_1(O_0)$ there.
Let $B(V)$ be the product of $\sum_i\sigma(b_i)V_i$ over
$\Sigma_1$ and $\sum_i\sigma(b_i)V_i^p$ over $\Sigma_0$.
Its residue is that of $\Nm_{F/\Q_p}u$, since the two embeddings
of $F_0$ differ by Frobenius on residues. On this component
$B^{p^a}$ tends to $\delta(\Nm_{F/\Q_p}u)$ and
$R^{(q-1)p^a-1}$ tends to $R^{-1}$ in the quotient seminorm
by \eqref{syspow09}, applied on each residue class after division
by the residue lift. Therefore $R B^{(p-2)p^a}$ takes
$X_{\rm bal}$ to $X_1$ in the limit, and
$R^{(q-1)p^a-1} B^{p^a}$ gives the reverse limit. Here the
limits use boundedness of \eqref{syup09} at one fixed radius.
We conclude $\|X_1\|=p^{mj+O(1)}$.

\emph{The effect of differentiation.}
Set $s=m(k-1)$, $P'(v)=\prod_i(B_0^{-t}v)_i^{k-1}$ and
$D_i=l'(T_i)^{-1}\partial_{T_i}$. On bounded series with the
coefficient supremum norm put
\[
 \Lambda_j(H)=\sum_{u\in U\bmod p^{2j}\mathcal O_F}
      \nu(u)^{-1} H(t_{p^{-2j}x(u)}).
\]
The level $j$ balls suffice since $\nu$ is constant on these
classes. Insert $H\prod_i l'(T_i)$ in \eqref{syjpair09}.
The extra factor cancels the Jacobian up to $P_0^{-m}$ and
is an isometric multiplier with integral inverse. Each derivative
in the new variables contributes $P_0^{-1}D_i$. Using the level
isometry of \S\ref{syj09} and the two powers from
\eqref{syjpair09} and \eqref{syux09} gives
\[
 \frac{\|X_k\|}{\|X_1\|}
    =p^{2js}|P_0|^{-s}
                  \frac{\|\Lambda_j\circ P'(D)\|}{\|\Lambda_j\|}.
\]
The last ratio is bounded above since each $D_i$ is contractive.

Choose fixed $h\ge1$ with
$|p|^h\max_{i,l}|(B_0^{-t})_{il}|<|\Omega|$.
For $j\ge h$ let $w\in\mathcal O_F/p^h\mathcal O_F$ act by
translating $T$ by $t_{p^{-h}x(w)}$ under $\oplus$.
These are isometries by integral substitution and inverse
translation. They commute with $D_i$ by the chain rule.
The character projections have norm at most $p^{2mh}$ by
averaging. Thus on some character space the restriction of
$\Lambda_j$ has norm at least $p^{-2mh}\|\Lambda_j\|$.
Write $\zeta=\mathbf e(p^{-2j}a_0)$ with $a_0\in\Z_p^\times$.
Translation replaces $u$ by $u+p^{2j-h}w$, changing $\nu(u)$
by the factor $\mathbf e(p^{-h}\operatorname{Tr}(a_0w/u))$
by the logarithm expansion in Lemma~\ref{syzphase09}.
Summing over each orbit shows that the chosen character must be
$w\mapsto\mathbf e(p^{-h}\operatorname{Tr}(gw))$ for some
$g=a_0/u\in U$, because $\Lambda_j$ uses $\nu^{-1}$.
This picks an actual unit representative even in the ramified case.

Put $y_i=\operatorname{Tr}_{F/F_0}(gb_i)$.
By Lemma~\ref{sznchar09} the map
\[
 G\longmapsto \prod_i C([y_i](T_i))\,
              G(f^{\circ h}(T_1),\ldots,f^{\circ h}(T_m))
\]
is an isometry onto this character space. Indeed the product
has the required character and integral inverse obtained using
$-y_i$. For the invariant part, every bounded series has a unique
expansion $\sum_{0\le a_i<q^h}T^a G_a(f^{\circ h}(T))$ with
norm $\max_a\|G_a\|$, using coordinatewise iteration. The operator
differs from the isometric regrouping with $T_i^{q^h}$ by norm
at most $|p|$ by \eqref{syhred09}, so geometric inversion applies.
For an invariant series, evaluate on the translates of any tuple
in the open polydisc. The polynomial in $T$ with the resulting
fixed coefficients is constant on a grid of $q^h$ distinct points
per variable. Thus all coefficients except the constant vanish.
Varying the tuple and using uniqueness of power series and the
isometry gives $G_a=0$ for $a\ne0$. The converse follows from
the group law.

Under this isometry $D_i$ becomes
$\Omega\sigma_0(y_i)+p^h D_i$ by differentiation.
Since $B_0^{-t}\sigma_0(y)=(\sigma(g))_{\sigma\in\Sigma_0}$,
each linear factor of $P'$ becomes a scalar of norm $|\Omega|$
plus an operator of strictly smaller norm. Geometric inversion
on this space gives
\[
 \|\Lambda_j\circ P'(D)\|\ge
              p^{-2mh}|\Omega|^s\|\Lambda_j\|.
\]
Hence $\|X_k\|=p^{(2k-1)mj+O(1)}$. In the original basis
$X_k=u_+A^+$ at the character by Theorem~\ref{szcsplit09}, and
$1\le\|A^+\|\le p^{o(1)}$ by its normalized entry and
Lemma~\ref{syaev09}. Multiplication by the fixed period power
in $D_*$ proves the assertion.
\end{proof}

\begin{cor}[Reduction to simple poles]\label{sznleading09}
Let $N=p^{2j}$, $r=k-1$ and $S=p^jN^r r! R$ with $R$ as in
Proposition~\ref{szmindex09}. In the Fourier expression of
Proposition~\ref{sznfourier09}, after the stationary sum, compute
$S^{(0)}$ by retaining only $i=r$ in the binomial lift of each
surviving second-factor root. Then for every sufficiently large
retained trivial-twist level the strict inequality for $I$ is equivalent to
\[
 v_p(\det S_I^{(0)})<
       v_p(D_*)+(2k-1)mj+1-(c+M)/d_j .
\]
Only simple poles are paired in this computation.
\end{cor}
\begin{proof}
For $z\in J_k(M)$ define $T_{\gamma,k}(z)$ by lifting to
$y\in A_M[1/p]$ and taking $\kappa_\gamma(y/\xi_c^k)$, where
$\gamma=\gamma_g$ for a commutator as in
Proposition~\ref{sznfixed09}. This is well defined and integral
on integral jets by \eqref{sznpair09}, since $\gamma$ fixes
$M$ and the pairing vanishes on regular lifts. Use
$1\otimes T_{\gamma,k}$ on the Fourier expression, keeping
the two tensor factors separate. After the factor $p^j$ cancels
$p^{-j}$, a root with integer exponent $z'$ contributes the jet
\[
 [\underline\zeta^{\,z'/N}]
 \sum_{i=0}^r N^{r-i}\frac{r!}{i!}
                  \prod_{a=0}^{i-1}(-z'-aN)\,\mu^i .
\]
Here the exponent is relative to the fixed compatible system.
The omitted terms belong to $N(A_M/\xi_c^k A_M)$.
The retained term has $\mu^r=\xi_c^r\mu_1^r$, so after
multiplication by the fixed tensors only a simple pole remains.
In particular the term depends only on the residue of the
remaining second-factor multiplier after removing $\xi_c^r$.

A fixed power of $p$ clears the denominators of all the fixed
tensors. First-factor roots are units, so the ultrametric inequality
gives entry valuations at least $-C$ for both matrices and at least
$2j-C$ for their difference, with $C$ independent of $j$ and
the root. Multilinearity gives error valuation at least $2j-mC$
for the determinants. Scaling the inequality of
Proposition~\ref{szmindex09} cancels the factorial and gives the
displayed threshold for $S_I$. It is bounded above by
Proposition~\ref{sznsize09}. Once the error valuation reaches
that threshold the strict comparisons agree, including for a
zero determinant.
\end{proof}

This reduces the precision needed at high levels. It does not
establish that a minor satisfies the strict inequality or that the
simultaneous inequalities of Corollary~\ref{szmoneside09} hold.

\paperpart{\texorpdfstring{Langlands groups, transfers and Artin $L$-functions}{Langlands groups, transfers and Artin L-functions}}\label{part:limits}
\section{Extension of parameters and limits of the proof}\label{limits}
\sectionopening{In this section, we formulate an additional hypothesis on groups mapping onto the absolute Galois groups, discuss simultaneous parameters, geometric representations and the analytic criteria (Corollary~\ref{road}), and record the scope of the weak induction criterion (\S\ref{needs}) and the role of families of large prime rank (\S\ref{familyroute}). Consequences of a global Langlands group are drawn in Section~\ref{langlandsgroup}, and consequences of weak induction in Section~\ref{transfercond}.}

\subsection{The group formulation}
Consider the following additional hypothesis. There are
groups $\gr_F$ mapping onto $\Gamma_F$, with $\gr_K$ the inverse
image of $\Gamma_K$, and a bijection between unitary sums and a class
of finite-dimensional semisimple representations closed under
restriction and finite-index induction. Assume it preserves direct
sums and gives their actual local parameters under localization.
Assume the local maps and their conjugates over $v$ induce the usual
action on $\gr_F/\gr_K$, with one orbit per $w\mid v$ and the expected
local subgroup and map at its stabilizer.

Under this hypothesis both strong transfers exist for unitary sums. Indeed apply
restriction or induction and the inverse bijection. The restriction
formula is immediate and the induced trace at $x\in\gr_F$ is
\[
 \sum_{\substack{y\gr_K\in\gr_F/\gr_K\\ y^{-1}xy\in\gr_K}}
                   \tr r(y^{-1}xy),
\]
since exactly the fixed cosets contribute diagonal blocks.
Partitioning the coset space by each local group gives \eqref{loc}.
A sum over $K$ descends precisely when its representation extends in
this class to $\gr_F$. Equality up to isomorphism can be changed to
literal equality on $\gr_K$ by conjugating the extension. These
implications use the inverse map essentially.
If the construction of such a bijection already
requires both transfers, this argument cannot
serve as an independent proof of their existence.

This formulation explains the sign of the preceding obstruction
directly. Suppose the cusp corresponds to an irreducible $r$ on
$\gr_E$ stable under $\gr_F$. Choose lifts $s_g$ of $G$ and
intertwiners $U_g$ implementing conjugation, $U_1=1$. Put
$A(ns_g)=r(n)U_g$. Then
\[
 U_g U_h=a(g,h)r(s_gs_hs_{gh}^{-1})U_{gh}
\]
by Schur's lemma, and $A(x)A(y)=a(\bar x,\bar y)A(xy)$.
Associativity makes $a$ a cocycle. Normalize it to take values in
roots of unity as above and solve $\delta b=\operatorname{infl}a$
on $\Gamma_F$ by Tate's theorem. The representation $b^{-1}A$,
pulling $b$ back to $\gr_F$, extends $r$ twisted by
$\nu=b^{-1}|_{\Gamma_E}$. The class of the twist needed to return
to $r$ is $\beta_{\nu^{-1}}=-[a]$. On the multiplicity space of
an extension of $m r$, the action must cancel $a$. Indeed an
intertwiner of $m r$ differs from $U_g\otimes 1_m$ by
$1\otimes P(g)$ by Schur's lemma on each matrix block. Multiplication
forces the multiplier $a^{-1}$, which is also sufficient. To use this
argument automorphically one needs the resulting representations to
belong to the correspondence and scalar twists to match. The proof
of Theorem~\ref{main} avoids assuming such a global group.

\subsection{Simultaneous parameters and their lifts}

For several parameters at once, strengthen the preceding correspondence.
Take the groups to be topological with continuous surjections to the
absolute Galois groups. Suppose the objects on the group side are
\emph{all} finite-dimensional continuous unitary representations,
up to unitary equivalence. Suppose localization gives the local
parameters on the Weil groups, with $\mathrm{SU}(2)$ included at
finite places and algebraic extension to $\SL_2(\C)$. In particular
this assumes tempered localization, including at infinity.
Keep the preceding local action hypotheses and assume ranks, duals
and sums correspond. These are substantial additional assumptions.

Let $K_i/F$ be a finite list of finite extensions, $B_i$ unitary
sums of ranks $n_i$, and $r_i$ their group representations.
Write $G=\gr_F$, $H_i=\gr_{K_i}$,
$X_i=G/H_i=\Gamma_F/\Gamma_{K_i}$. Form
\[
 \mathcal D=\prod_i U(n_i)^{X_i},\qquad
 \mathcal L=\mathcal D\rtimes\Gamma_F,\qquad
 (\sigma b)_{i,x}=b_{i,\sigma^{-1}x}.
\]
A homomorphism over $\Gamma_F$ has the form $\Phi(g)=(c(g),\bar g)$.
Its defining equation is
\[
 c_{i,x}(gg')=c_{i,x}(g)c_{i,g^{-1}x}(g').
\]
The restriction of $c_{i,H_i}$ to $H_i$ is a representation.
Call $\Phi$ compatible if these representations localize to the
parameters of $B_i$.

There is a continuous compatible $\Phi$, unique up to conjugation
by $\mathcal D$. Choose representatives $s_{i,x}\in G$ with
$s_{i,H_i}=1$. Then put
\[
 c_{i,x}(g)=r_i(s_{i,x}^{-1}g s_{i,g^{-1}x}).
\]
The argument belongs to $H_i$ and cancellation gives the defining
equation. The orbit indices are locally constant since $H_i$ is open,
so the formula is continuous. Conversely for any continuous compatible
$\Phi$, the representations $h\mapsto c_{i,H_i}(h)$ are equivalent
to $r_i$ by the inverse correspondence and Lemma~\ref{pole}.
Conjugate the base entries to equal $r_i$. Then, putting
$b_{i,x}=c_{i,x}(s_{i,x})$ and $y=g^{-1}x$, evaluate the defining
equation on $g s_{i,y}=s_{i,x}(s_{i,x}^{-1}g s_{i,y})$ to obtain
\[
 c_{i,x}(g)=b_{i,x} r_i(s_{i,x}^{-1}g s_{i,y}) b_{i,y}^{-1}.
\]
This is conjugation by $b\in\mathcal D$. The computation also works
orbit by orbit on each local group, using representatives there and
the stabilizer parameters at the corresponding places of $K_i$.

For a continuous homomorphism $r:\mathcal L\to U(m)$ the composite
$r\Phi$ therefore determines a unique unitary sum $Y$ by the inverse
correspondence. Its localized parameters agree with the application
of $r$ to any compatible local choices by the last conjugacy calculation.
A finite-dimensional unitary representation is semisimple by orthogonal
complements, so $Y$ is cuspidal precisely when $r\Phi$ is irreducible.
The contragredient homomorphism $a\mapsto{}^t r(a^{-1})$ gives $Y^\vee$.
Let $\nu_t$ be the character corresponding to $\nr{-it}$, the unique
one with those local values by Lemma~\ref{pole}. The standard pole
order of $Y$ at $1+it$ is
\[
 \dim\{v\in\C^m:r(\Phi(g))v=\nu_t(g)v\ \text{for all }g\in G\}.
\]
Indeed Lemma~\ref{pole} counts precisely those rank-one constituents,
and their multiplicity space is this simultaneous eigenspace.
No conclusion about zeros inside the critical strip enters this argument.

\subsection{Geometric representations}\label{geometric}
Call a sum $L$-algebraic here if at each archimedean embedding every
character on $\C^\times$ is $z^p\bar z^q$ with $p,q\in\Z$, with
no rank-dependent shift. At a real place first restrict to $\C^\times$.
Strong base change preserves and reflects this condition because every
embedding extends, complex conjugation interchanges $p,q$, and restriction
from $W_\R$ gives exactly the indicated characters.

Fix an identification of $\ol\Q_\ell$ with $\C$ as fields. Use continuous
representations defined over a finite extension of $\Q_\ell$, with
semisimplicity over the algebraic closure. Call one geometric if it
is unramified outside finitely many places and de Rham at all places
above $\ell$. Suppose for the two fields $F,K$ one has the following
two-way arithmetic correspondence. Every $L$-algebraic sum matches a geometric
semisimple representation and every such representation matches an
$L$-algebraic sum by geometric Frobenius polynomials at almost all places.
Suppose also that strong base change exists for the sums in question.

\begin{prop}\label{geomdescent}
Under these hypotheses let $\tau$ over $K$ match an $L$-algebraic sum
$B$ in this correspondence. Then $B$ descends, that is, is the strong
base change of a sum over $F$, exactly when $\tau$ extends to a
continuous representation $\rho$ of $\Gamma_F$ in the stated
coefficient category. Every extension is geometric and semisimple,
and every sum matching it restricts to $B$.
\end{prop}
\begin{proof}
Restriction of a semisimple representation to a finite-index subgroup
in characteristic zero is semisimple. For a normal subgroup and an
irreducible representation the translates of a simple submodule span
the representation and form a sum of simple modules. For an arbitrary
subgroup first pass to its normal core and then average a projection
over the finite quotient. Conversely for an extension of $\tau$ one
can average a $\Gamma_K$-equivariant projection onto any
$\Gamma_F$-submodule over cosets to obtain a $\Gamma_F$-projection.

Ramification of the extension is finite because at primes unramified
in $K$ the local inertia is unchanged. For a local field $D$ above
$\ell$ use the dimension criterion for
$(B_{\mathrm{dR}}\otimes_{\Q_\ell} V)^{\Gamma_D}$
in \cite[\S5.2.5, Definition 5.26]{FO}, forgetting extra coefficients.
Passing to a finite Galois local extension gives a semilinear space
of periods whose fixed space is the original one. Its dimension over
the larger field equals the fixed dimension over the smaller field.
Indeed the conjugate sums $\sum_g g(ax)$ for all scalars $a$ span
the vectors $x$ over the large field. Otherwise a linear functional
killing those sums would give a nontrivial relation among the distinct
field automorphisms. These are independent since in a shortest relation
one can evaluate at $ab$ and subtract the relation at $a$ times one
of the values at $b$ to shorten it. A basis of invariant vectors now
gives the dimension assertion by comparing coefficients.
Use a Galois closure for a nonnormal local extension. This proves both
preservation and reflection of the de Rham property.

Matching determines a semisimple representation uniquely. Chebotarev
\cite[V, Theorem 3.23]{Mil} in all finite quotients and continuity
give equality of traces. For the algebraic step, take the span of the
group matrices on the direct sum of all the distinct simple constituents.
This algebra acts as the full product of their matrix algebras.
Indeed map an algebra element to its values on a chosen basis of each
simple module, in a direct sum of copies of the modules. If the image
were proper, some nonzero module map to a simple module would kill it,
by semisimplicity. By Schur's lemma such a map is a scalar combination
of projections onto copies of just one type. Evaluation on the identity
would contradict basis independence. Taking traces on the resulting
individual matrix units proves equality of multiplicities.

If $B$ descends, the downstairs sum is $L$-algebraic by reflection,
hence matches a representation. Its restriction has the polynomials
of $\tau$ by \eqref{pol}, so is isomorphic to $\tau$. Changing basis
gives an extension. Conversely an extension has the properties just
proved and hence matches a downstairs sum by the inverse arithmetic
correspondence. Its base change matches $B$ by the power formula and
Lemma~\ref{pole}. This applies to every matching sum.
\end{proof}

\subsection{Remaining existence questions}

We first record alternative analytic conditions.
The remark after the corollary explains which
of them restate its conclusion. For the arithmetic
route of Theorem~\ref{potential9} our remaining
open ingredient is given in \S\ref{arithmatch9} and isolated as
Hypothesis $\mathrm{(RT}_\Omega\mathrm)$ in \S\ref{item2hyp9}, with the
more specific sufficient condition of
Corollary~\ref{lastlocal9}, which assumes
Hypothesis $(\mathrm{DF})$ of \S\ref{localcomp9}. The route also uses
Theorem~\ref{spectmass}; see \S\ref{familyroute}.

\begin{cor}\label{road}
Suppose for every number field $K$, unitary cusp $\sigma$ over
$K$, finite set of primes $P$ containing a fixed finite set
depending on $K,\sigma$, and every sufficiently large prime $p$
depending on $K,\sigma,P$, there are fields $c\subset k$ with
$k/\Q$ abelian, $K$ and $k$ linearly disjoint, satisfying
condition 1 of Theorem~\ref{auxthm}. Put $L=Kk$ and choose one
cusp $b$ of $\res_{L/K}\sigma$. Suppose for $L/c$ with degree
greater than one that either of the following holds.
\begin{enumerate}
\item The finite list of Theorem~\ref{hilbert} for $b$ exists
with the required product realizations. For the upstairs cusp
$b$, the twists $\eta_j b$ in this list, and the finite
characters occurring inside $I$ in the product assumptions,
suppose the estimates of Corollary~\ref{hpair} hold. For each of
these representations and every unitary sum over $c$, including zero,
with zero squared limit and infinitely many differing places,
assume the bound \eqref{offdiagonal} of \S\ref{dirichletfamily}
for a sufficiently large fixed $R$ along an unbounded sequence
of $X$, with the choices there.
\item The list and realizations of \S\ref{onecase} exist for $b$.
Assume \eqref{scalarh} for the one discrepancy in
Proposition~\ref{one}. If there are infinitely many differing
places assume the same long sum bound for this discrepancy,
using its resulting bound.
\end{enumerate}
In either case one may use the power bound excluded by
Corollary~\ref{quant} in place of \eqref{offdiagonal}.
Another replacement in either case is
$\liminf_{Y\to\infty}\log(2+\mathcal M(Y))/\log Y=0$
in Theorem~\ref{sparse}, since the estimate there is available.
In the second case one may instead dispense with both
\eqref{scalarh} and the long sum bound as follows. If there
are infinitely many differing places, require that for one of
them and the fixed choices of \S\ref{fixedpair}, the left side
of \eqref{osc} tends to zero along an unbounded sequence
for some $0<\epsilon<1$. The same suffices with
\eqref{dyadicosc}, or with the absolute value of the sum in
\eqref{signedosc} for each fixed $W$ of the indicated class.
Also, when $c$ is CM and $\Sigma$ is conjugation-stable
as in \S\ref{weightroute}, one may replace the long sum bound
for a given discrepancy by the first condition of
Proposition~\ref{phasetest} and the hypotheses of
Proposition~\ref{weighted} for the same family at an unbounded
sequence of scales. Proposition~\ref{corr} gives sufficient
conditions for the moment assumptions there. Then both strong transfers exist for
every finite extension and every exponent set.
\end{cor}
\begin{proof}
We apply Theorem~\ref{hilbert}, \S\ref{rigid} and
Corollary~\ref{hpair} with $(L,k)$ there replaced by $(L,c)$ and cusps $\pi$
over $c$. In the first case Corollary~\ref{hpair} gives continuation,
hence the integral pairings and the estimate for a difference of zero
squared limit, and its second hypothesis is the pole implication of
\S\ref{rigid}. The long
sum bound and Proposition~\ref{longtest} exclude infinitely many
differing places for such a difference. In particular this applies
with the empty sum. If the diagonal pole order were zero, $d$ itself
would have zero squared limit, and this exclusion would make $d$ vanish
at almost all places, which the characteristic polynomial identity
forbids at a good place of positive rank. So the diagonal pole exists and the pole
implication gives a positive pairing for each indicated representation.
The proof of Theorem~\ref{hilbert} now applies to $b$. Indeed
the selected twists require only their indicated positive pairings,
and the first step for each character uses just that character
as the given datum. Alternatively in the second case Proposition~\ref{one}
and the long sum bound give weak induction of $b$ to $c$ directly.
With the two fixed characters the same conclusion follows
from Proposition~\ref{fixed} or Corollary~\ref{signed}
applied to the rounded sum,
which is unitary by the product argument of
Proposition~\ref{one}. For $L=c$ nothing further is necessary.
With the alternative CM assumptions
an infinite discrepancy would contradict Proposition~\ref{phasetest}
directly by Proposition~\ref{weighted}.

It suffices to know this one induction. Write $G=\Gal(L/K)$.
By adjunction $\sigma$ is a constituent of $\ind_{L/K} b$.
Consequently $\res_{L/K}\sigma$ is a subsum of
$\sum_{g\in G}\tw{g}{b}$ by the coset formula and abelian
transfer. Each $g$ preserves $c$ since $k/\Q$ is abelian.
Transport therefore supplies the required induction to $c$
for every constituent. Inducing on from $c$ to $\Q$ gives the
auxiliary realization at the end of \S\ref{aux}. Apply
Theorem~\ref{auxthm} and then Theorem~\ref{singlethm}.
\end{proof}

The analytic hypotheses of Corollary~\ref{road} are not independent of
its conclusion. By the remark after Corollary~\ref{hpair}, the pole
clause there restates the pole implication of \S\ref{rigid}.
Proposition~\ref{longtest} shows that \eqref{offdiagonal} cannot hold
for a difference with infinitely many differing places. So assuming it
for every such difference amounts to assuming that no such difference
exists, that is, rigidity for these representations. The same applies to the
replacements by Corollaries~\ref{quant} and~\ref{signed},
Proposition~\ref{fixed} and Theorem~\ref{sparse}. These estimates are
useful only if they are proved uniformly for all arrays satisfying the estimate
\eqref{gain}, without knowing in advance whether a difference exists.
In the first case of Corollary~\ref{road} the determinant hypotheses of
Corollary~\ref{hpair} are, by the remark before Lemma~\ref{recurrence},
essentially the continuation conditions themselves. The independent
content of Corollary~\ref{road} is the continuation, the
finite list and the tensor realizations. The limitations actually
proved in this paper are of this kind and of the finite-group kind
of Proposition~\ref{sharpthree}.

The field conditions alone are easy to meet. Take $k=c=\Q(\zeta_p)$
for $p$ odd, outside $P$ and unramified in $K$. The shifted cyclotomic
polynomial $((1+t)^p-1)/t$ is Eisenstein at $p$, even over a
completion of $K$ there, giving linear disjointness by irreducibility.
The residue degree at $l\in P$ is the order of $l$ modulo $p$ by
simple-root lifting on roots of unity. The difficulty is to obtain
the analytic and tensor ingredients for a common choice of fields. One can
also replace the long sum bound by suitable large-rank families
satisfying the analytic, moment and separation conditions of
\S\ref{rigid}. That approach requires a quantitative supply of
members with compatible transfers to auxiliary fields.

\subsection{Scope of weak induction and alternative arguments}\label{needs}
Applying Theorem~\ref{varymainthm} with \cite[Theorem~FB.6]{LiuSA} and the proportion statement of \cite[Definition~X.3\,(iv)]{LiuSA} gives (SH).
We distinguish its consequences from the cases accessible by other methods.
\begin{enumerate}
\item For every number field $K$ and every unitary cusp $\sigma$ over $K$,
(SH) gives an isobaric sum realizing $\ind_{K/\Q}\sigma$ weakly, that is,
with matching Satake parameters at almost all primes.
Theorem~\ref{singlethm} then gives both strong transfers for every
finite extension, with no tensor product hypothesis.
\item For an independent proof of (SH) by induction on the degree, it suffices to treat fields $K$ with no
subfield $K_0\ne K$ such that $K/K_0$ is a tower of cyclic extensions. Indeed for such a
tower, $\ind_{K/K_0}\sigma$ exists strongly as an isobaric sum of
unitary cusps by Theorem~\ref{cycthm}. A weak induction of each of its
cusps from $K_0$ to $\Q$ then gives one of $\sigma$, since local
induction is transitive. In particular the case of a Galois closure
with nilpotent group is covered, because every subgroup of a nilpotent
group is subnormal.
\item By Proposition~\ref{sa09} the finite-order character subcase
of this requirement is equivalent to strong Artin over $\Q$.
In particular it gives the
four-dimensional constituent of $\Ind_K^\Q1$ for quintic $K$ with
totally real $A_5$ closure and for $S_5$ closures outside
\cite[Theorem~1.1]{Cal}. These cases lie outside the separate
construction in \S\ref{icosahedral}.
\item The cases proved here by direct arguments are the following. Towers of
cyclic extensions (Theorem~\ref{cycthm}). Strong induction of Hecke
characters along extensions of degree three and four
(Theorems~\ref{cub} and~\ref{quartic}), which also give strong
restriction of sums of cusps of rank at most three. Strong induction to
$\Q$ of the characters of $\Gal(M/K')$ for subfields $K'$ of a non-totally
real $A_5$ extension $M$ (Proposition~\ref{icos}; for constituents of
dimension five using Kim's symmetric fourth power lift
\cite[Theorem~B]{Kim03}), of $\xi\circ N_{K/\Q}$ in Proposition~\ref{icos}
and, under its local hypotheses at infinity and at $5$, Corollary~\ref{s5}, and of $\psi\circ N_{Kk/k}$ for composita with
cyclic towers (Corollaries~\ref{icoscomp}
and~\ref{strongicos9}). The descent statements
of \S\S\ref{testing}--\ref{detectionsec} classify strong descents, but they
do not by themselves give induction from a nonnormal field.
\item Corollary~\ref{road} and Theorem~\ref{hilbert}
can be used as conditional statements in their own
right. In this form the pole and rigidity assumptions
already imply cases of the character inductions at
issue. In \S\ref{fromcount} these assumptions and the
tensor products needed there are derived from
$\mathcal C$ and Theorem~\ref{spectmass} (see
\S\ref{familyroute} for its ingredients) using
the analytic arguments above.
The new arithmetic question in Theorem~\ref{potential9}
is whether enough of the cusps counted in
\eqref{ordexact} yield automorphic matches on the
fields in \eqref{matchlist9} after towers with the
specified local freedom. This ingredient is isolated as
Hypothesis $\mathrm{(RT}_\Omega\mathrm)$ in \S\ref{item2hyp9}. By
Proposition~\ref{cmitem2} it implies $\mathcal C$, and hence
item~2 of Theorem~\ref{familyrigid}, when the normal
closure of $K$ is totally real or CM.
\end{enumerate}
Thus the family argument would have to recover the nonsolvable
cases of item~3 independently of the appeal to (SH).

\subsection{The role of families of large prime rank}\label{familyroute}

Over a CM field $k$ consider the middle induction of a unitary
cusp $b$ from $L$, with the auxiliary fields of \S\ref{nillocal}.
There is no spherical assumption on $b$ at infinity. The family
of \S\ref{elliptic} has a fixed angular type at infinity at
each chosen rank. Here is the precise separation between the
two uses of this family.

\begin{enumerate}
\item \emph{Rigidity.} Once \eqref{gain} holds for a candidate
$A$, Theorem~\ref{familyrigid} proves equality at almost all
places under its geometric and counting hypotheses. The count
is an absolute lower bound $\delta T^{N(N+1)/4}$ for members
having all the required weak restrictions simultaneously. A
different selection for each auxiliary field would not suffice.
The cyclic comparisons already give the uniform analytic
bound of Proposition~\ref{gooddisk}. For the primes of $k$
where the hypotheses of Proposition~\ref{simstrong} apply,
the nilpotent comparisons give the stronger local conclusion.
\item \emph{Continuation.} At a zero squared limit the
continuation of the mixed and diagonal products gives
\eqref{gain} by the positive series argument in \S\ref{rigid}.
To produce this continuation and the needed pole implication
from smoothed sums, one needs both parts of
Corollary~\ref{hpair}. The determinant bound \eqref{hdet} for
mixed products must be uniform over a whole rank range, and
when these products are holomorphic on a common strip with
the stated bounds one also needs the diagonal product
estimate there. Lemma~\ref{hconv} explains why invoking such
a continuation to bound the very same determinants would
be circular. The proof of
Corollary~\ref{geomtoanalytic} supplies this passage from
the large rank family to the bounded-rank mixed products under the stated
geometric, weight and counting assumptions. In particular
the shifted auxiliary groups in Theorem~\ref{biasproof}
cancel the isolated contribution from a single large
prime power. The two uses require the same arithmetic
hypotheses, with the additional logarithmic scale condition
in the continuation argument.
\end{enumerate}

In both uses the hypotheses include the two numbered items of
Theorem~\ref{familyrigid}; the continuation use also needs the
count in every dyadic range $\log T\in[x,2x]$.
Theorem~\ref{spectmass} treats item~1 for the full classes containing
the cusps of \S\ref{ordinarycount}. Its local ingredient is the
identity of Corollary~\ref{verifiedshell}, proved in
\S\S\ref{singlevector}--\ref{gammaaverage}. The arguments there,
including Lemmas~\ref{slicesplit}, \ref{sliceT}, \ref{chamberrep}
and~\ref{fibrelinear}, use
\cite[Corollary~2.7.1, Lemma~3.3.1, \S3.2, Theorems~3.4.1
and~3.5.1]{BPequal}, \cite[Theorem~2.3]{JL},
\cite[Theorem~1.2]{Cog},
\cite[Theorem~1.1]{MMkir}, \cite[3.6]{CogFields},
\cite[1.1]{SechU}, \cite{DelSpec,LapSpec,BLSpec},
\cite[\S3]{HT}, \cite{Hum}, \cite{JPSSrs}, \cite[\S3.4]{Tate}
and \cite{HaT,HenLLC}.
The other ingredients of item~1 are
\S\ref{corrtrace} (Lemma~\ref{gaussmom}, Proposition~\ref{corr}),
Lemmas~\ref{logcond}, \ref{imbalance}, \ref{asbound},
\ref{localell}, \ref{signmass} and~\ref{uniform},
Theorem~\ref{meancontinuation}, Proposition~\ref{epsfamily},
the hypotheses of \S\ref{recovery} stated before
Theorem~\ref{recoverythm}, Proposition~\ref{classcount},
Theorem~\ref{geomW} and the results of \S\ref{geomorbits}
through Theorem~\ref{TVproof}, the local results of
\S\S\ref{sphericaltest}--\ref{deepplace}, Proposition~\ref{angularpsi},
Proposition~\ref{adelictests}, the period formulas
\eqref{residuequot} and \eqref{periodfactor}, Lemma~\ref{thetaspec},
Lemma~\ref{Qvalue},
Theorem~\ref{spectmass} with its proof, Lemma~\ref{ground},
Proposition~\ref{countfull} and Theorem~\ref{ordmass}.
For these full classes the proof of item~1 of Theorem~\ref{familyrigid}
also relies on \cite{FL},
\cite[(3.2)--(3.13)]{HT}, \cite{JiangLiu}, \cite{MYcond},
\cite{MiyWh}, \cite{ATarch}, \cite{GZforms}, \cite{WZdist},
\cite{WZper}, \cite{ShinCG}, \cite{CaraTemp}, \cite{Car},
\cite{MilANT}, \cite{Jor}, \cite{CST}, \cite{LabCM},
\cite{HainS}, \cite{IchiU}, \cite{GuerU}, \cite{HeU} and
\cite{EtingofGL}, \cite{Kn}, \cite{BK}, \cite{Ply}, \cite{DLMF},
\cite{ZhuRep}, \cite{Cog}, \cite{CogFields}, \cite{BG},
\cite{MWres}, \cite{BadDS} and \cite{Mil}, and on local
class field theory and the Chebotarev density theorem.

Item~1 alone does not supply the automorphic matches in item~2 of
Theorem~\ref{familyrigid}. A sufficient condition for item~2 is
Hypothesis $\mathrm{(RT}_\Omega\mathrm)$ of \S\ref{item2hyp9}, over CM fields
when the normal closure of $K$ is totally real or CM
(Proposition~\ref{cmitem2}). The members
of these families are tempered outside a finite set, as
\S\ref{recovery} requires. For these families this follows
from \cite[Theorem~1.2]{CaraTemp} (see also \cite{ShinCG}; the members are supercuspidal at $w_1$). As a partial check, the identity \eqref{quadgamma} of
Theorem~\ref{localshellthm} has been confirmed by direct
computation of both sides, as power series in $q^{-1/2-z}$
through low degree.

The cases are $N=3$, $r=1$, with the
spherical test function of \S\ref{sphericaltest} and $\psi_F$ of
conductor $\mathcal O_F$, in two settings. In the split case
$p=3,5,7$ were checked, with $\sigma$ unramified or tamely
ramified. In the unramified inert case $p=3,5$ were checked,
with $\sigma$ unramified or tamely ramified. In the split case
with $\delta_1=1/(2p)$, where $|b_0|_E\ne1$, $p=3,5$ were
checked in the same way. These cases do not test the factors
that are trivial for $r=1$. Those factors were checked
separately against the change of additive character for
$\epsilon$-factors and the Langlands constant, and $c_a$ by a
volume computation, confirmed numerically for $r=2$, $p=3$.
The base normalization of \cite{BPequal} was not re-derived.
All of these factors are independent of the test function, so they
cancel in \eqref{shellcomparison}.

For the families of \S\ref{ordinarycount} the
geometric side comes from Theorem~\ref{geomW}
and the support and decay bounds of
Proposition~\ref{adelictests}. The spectral
evaluation, including \eqref{massscalar}, is
Theorem~\ref{spectmass}. The remaining condition
$\mathcal C$ requires restrictions for sufficiently
many of the \emph{same} members. Theorems~\ref{ordmass}
and~\ref{eligible9} give the numerical count and
the local Galois data. Theorem~\ref{potential9}
explains the additional occurrence statement needed.
For the further reduction in Corollary~\ref{lastred9},
Theorem~\ref{bothends9} supplies the common
residual arc once a suitable ordinary point is
given. Assuming Hypothesis $(\mathrm{DF})$ of \S\ref{localcomp9},
statements from a preprint \cite{DFpc9},
Theorem~\ref{localgo9} and
Corollary~\ref{lastlocal9} supply local
continuation from the specified family
for sufficiently divisible weights chosen
in advance. What remains is to obtain, for a
positive proportion of the counted cusps and
simultaneously for every field in \eqref{matchlist9},
a point with the required Hecke support on
the global family through it.
Using general transfers to produce these matches would be circular
in an independent deduction of those transfers from the family argument.

\section{Consequences of a global Langlands group}\label{langlandsgroup}
\sectionopening{In this section, we show that a global Langlands group with the expected properties (Proposition~\ref{lglist}) gives strong restriction and induction for every finite extension (Propositions~\ref{lgprop} and~\ref{lgstrong}), and derive tensor products, transfers, descent and extension of parameters (Propositions~\ref{lgtensor}--\ref{lgextension}) and the descent statements of \S\ref{orbits} and Sections~\ref{general}--\ref{detectionsec} (Proposition~\ref{lgcond} and Corollary~\ref{lgcondlist}).}

\subsection{Local maps and the weak induction criterion}\label{lgroute}
We first deduce (SH) from the two matching properties (a) and (b)
of (LG). This gives an alternative to the application of
Theorem~\ref{varymainthm} in \S\ref{varymain}.
For each subsequent comparison we specify the properties of $L$
that it uses. In \S\ref{trcond} we deduce the automorphic descent
statements directly from transfers and weak products, without
constructing $L$. Throughout this section, representations
of $L$ and its subgroups $L_K$ are finite-dimensional unless otherwise stated.

Write $G_\Q=\Gal(\bar\Q/\Q)$ and $G_K\subset G_\Q$ for $K\subset\bar\Q$. For each
prime $p$ fix an embedding $\bar\Q\to\bar\Q_p$, which gives
$W_{\Q_p}\to G_\Q$ with dense image in the decomposition group $D_p$.
\phantomsection\label{scope09:base}\textbf{Hypothesis (LG).} There are a topological group $L$, a
continuous surjection $g\colon L\to G_\Q$, with $L_K:=g^{-1}(G_K)$, and for each $p$ a continuous homomorphism
$\ell_p\colon W_{\Q_p}\times SU(2)\to L$ such that $g\circ\ell_p$ is the
map $W_{\Q_p}\to G_\Q$ on the first factor and trivial on the second.
For a number field $K\subset\bar\Q$ (every number field is isomorphic to one,
and realizations are invariant under isomorphism), a place $w\mid p$ of
$K$ and $x\in L$ such that the fixed embedding composed with $g(x)$,
restricted to $K$, induces $w$, put $\ell_{w,x}=x^{-1}\ell_p(\cdot)x$ restricted to
$\ell_p^{-1}(xL_Kx^{-1})$, which is $W_{K_w}\times SU(2)$ for the
induced embedding. Call a continuous unitary representation $\rho$ of
$L_K$ unramified at $w$ if $\rho\circ\ell_{w,x}$ is trivial on inertia
and on $SU(2)$, and then write $a_w(\rho)$ for the eigenvalues of
$\rho(\ell_{w,x}(\Phi_w))$, which do not depend on $x$ up to
conjugacy. Indeed the valid $x$ form $\ell_p(W_{\Q_p})\,x\,L_K$: the
subgroup $D_p\cap g(x)G_Kg(x)^{-1}$ is open in $D_p$ and $W_{\Q_p}$ has
dense image, so $D_pg(x)G_K=g(\ell_p(W_{\Q_p}))g(x)G_K$, and
$\ker g\subset L_K$. For $x'=\ell_p(u)xk$ one has
$\ell_{w,x'}(y)=k^{-1}\ell_{w,x}(u^{-1}yu)k$, and $u^{-1}\Phi u$ is again a
Frobenius. We require:
\begin{enumerate}
\item[(a)] for every $K$ and unitary cusp $\sigma$ of $\GL_n(\A_K)$
there is a continuous unitary $\rho\colon L_K\to U(n)$, unramified at
almost all $w$, with $a_w(\rho)$ equal to the Satake parameters of $\sigma_w$ at almost
all $w$;
\item[(b)] for every continuous unitary $R\colon L\to U(N)$, unramified at
almost all $p$, there is an
isobaric sum $\Pi$ on $\GL_N(\A_\Q)$ whose Satake parameters equal
$a_p(R)$ at almost all $p$.
\end{enumerate}

\begin{prop}\label{lgprop}
Under (LG), $\ind_{K/\Q}\sigma$ has a weak unitary realization for
every number field $K$ and unitary cusp $\sigma$ over $K$. Hence, by
Theorem~\ref{singlethm}, strong restriction and induction exist for
every finite extension of number fields and every exponent set.
\end{prop}
\begin{proof}
Let $d=[K:\Q]$. Since $G_K$ is open of index $d$ and $g$ is a continuous surjection,
$L_K$ is an open subgroup of index $d$ and $g$ induces a bijection
$L/L_K\to G_\Q/G_K$ of left $L$-sets. Take $\rho$ as in (a) and
$R=\Ind_{L_K}^L\rho$, a continuous unitary representation of dimension
$nd$. Take $\Pi$ as in (b); $R$ is unramified at almost all $p$ by the
computation below. It remains to compare Satake parameters at almost
all $p$.

Fix $p$ unramified in $K$ such that $\sigma_w$ is unramified, $\rho$ is
unramified at $w$ and the matching in (a) holds at every $w\mid p$, and
the matching in (b) holds at $p$. Only finitely many $p$ are
excluded. The group $H=\ell_p(W_{\Q_p}\times SU(2))$ acts on the finite
set $L/L_K\cong G_\Q/G_K$ through $g$, hence through the dense image of
$W_{\Q_p}$ in $D_p$. Stabilizers are open, so the $H$-orbits are the
$D_p$-orbits, which correspond to the places $w\mid p$ of $K$, and a representative
$x_w$ of the orbit of $w$ is a valid choice in the definition of
$\ell_{w,x}$. Mackey's
formula for the finite-index subgroup $L_K$ gives
\[
 R\circ\ell_p\simeq\bigoplus_{w\mid p}\Ind_{\ell_p^{-1}(xL_Kx^{-1})}^{W_{\Q_p}\times SU(2)}
 \big(\rho^{x}\circ\ell_p\big),
\]
with $x=x_w$ a representative of the orbit of $w$ and
$\rho^x(y)=\rho(x^{-1}yx)$. Here $\ell_p^{-1}(x L_K x^{-1})$ is the
preimage of the stabilizer $D_p\cap g(x)G_Kg(x)^{-1}$, which is
$W_{K_w}\times SU(2)$ for the induced embedding of $K_w$, of index
$f_w$ over $W_{\Q_p}\times SU(2)$ modulo inertia, and
$\rho^x\circ\ell_p=\rho\circ\ell_{w,x}$ there. Each summand is unramified,
since $\rho\circ\ell_{w,x}$ is trivial on inertia and on $SU(2)$, and
inertia of $W_{K_w}$ equals that of $W_{\Q_p}$ because $p$ is unramified
in $K$. The unramified induction from an index-$f_w$ subgroup has
characteristic polynomial of $\Phi_p$ equal to
$\prod_{b\in a_w(\rho)}(1-bX^{f_w})$. So the eigenvalues $a_p(R)$ are those
of the formal induction of the Satake parameters of $\sigma$ in
\eqref{pol}, and $\Pi$ matches $\ind_{K/\Q}\sigma$ at $p$. Thus $\Pi$ is
a weak realization of $\ind_{K/\Q}\sigma$, unitary by
Lemma~\ref{automatic}.
\end{proof}

\begin{prop}\label{lglist}
Hypothesis (LG) is implied by the usual list of properties expected of a
global Langlands group: (LG0) a surjection $g\colon L\to G_\Q$ with
local maps $W_{\Q_p}\times SU(2)\to L$ over the decomposition groups
and $W_\R\to L$ over complex conjugation; (LG1) every unitary isobaric
automorphic representation of $\GL_n(\A_K)$ gives a continuous unitary
representation of $L_K$; (LG2) every continuous finite-dimensional
unitary representation of $L_K$ comes from a unitary isobaric automorphic representation;
(LG3) a continuous unitary representation of $L_K$ is determined by its Frobenius
eigenvalues at almost all places; (LG4) the correspondence in (LG1) and
(LG2) matches Satake parameters with Frobenius eigenvalues at almost all
places; (LG5) it matches archimedean parameters; (LG6) the
standard $L$-functions of representations of $L_K$ are the automorphic
ones, with their functional equations; (LG7) unitary isobaric
representations with archimedean parameters trivial on $\C^\times$
correspond to representations of $G_K$; (LG8) the existence of Hecke
characters separating places. Indeed (LG0), (LG1),
(LG2) and (LG4) give (LG)(a) and (LG)(b) with $K=\Q$ in (b). Hence,
by Proposition~\ref{lgprop}, the existence of such a group implies
strong restriction and induction for every finite extension of number
fields and every exponent set. For this conclusion only (LG0), (LG1), (LG2) and
(LG4) are used (the further results below also use (LG3)); in particular no statement about zeros of
$L$-functions is needed. No such group is known to exist.
\end{prop}

Hypothesis (LG)(b), applied to $R=r\circ g$ for Artin representations
$r$ of $G_\Q$, already gives every Artin representation of $G_\Q$ an
isobaric sum agreeing with it at almost all primes. It therefore
contains item~3 in weak form. So the
proposition reorganizes the main problem and does not reduce it to known
results.

The deduction can also be made at every place and for every extension
at once, without Theorem~\ref{singlethm}. For this we strengthen (LG).
\phantomsection\label{scope09:plus}\textbf{Hypothesis (LG$^+$).} Hypothesis (LG) holds, and in addition
there is a continuous homomorphism $\ell_\infty\colon W_\R\to L$ lifting
the map $W_\R\to G_\Q$ attached to a fixed embedding
$\bar\Q\to\C$. For a number field $K\subset\bar\Q$ and any place $w$ of
$K$, finite or infinite, define $\ell_{w,x}$ as in (LG), with
$W_{K_w}\times SU(2)$ replaced by $W_{K_w}$ at infinite $w$. We require,
for every such $K$:
\begin{enumerate}
\item[(a$^+$)] for every unitary cusp $\sigma$ of $\GL_n(\A_K)$ there is
$\rho$ as in (a) with $\rho\circ\ell_{w,x}$ isomorphic to the parameter
of $\sigma_w$ at every place $w$;
\item[(b$^+$)] for every continuous unitary $R\colon L_K\to U(N)$,
unramified at almost all $w$, there is an isobaric sum $\Pi$ on $\GL_N(\A_K)$ whose parameter at every place
$w$ is isomorphic to $R\circ\ell_{w,x}$.
\end{enumerate}
At finite $w$ a continuous representation of $W_{K_w}\times SU(2)$ is
compared with a Weil--Deligne parameter through the unique holomorphic
extension of the $SU(2)$ factor to $\SL_2(\C)$. This gives a
Frobenius-semisimple parameter in the convention fixed above, since
inertia has finite image in a unitary group and Frobenius acts
unitarily. For $K=\Q$, (b$^+$) strengthens (b). Moreover, (a)
forces the Satake parameters of every unitary cusp to have absolute
value one at almost all places. (a$^+$) forces the parameter of every
unitary cusp to be bounded, that is tempered, at every place,
archimedean places included. So (LG) and (LG$^+$) also contain the
generalized Ramanujan conjecture, and (LG$^+$) contains it at infinity.

The matching in (a$^+$) and (b$^+$) may equally be required only on
characters. This is the form in which the comparison is easiest to
check.

\begin{lem}\label{chardet}
Let $\Gamma$ be a group and $V,V'$ finite-dimensional semisimple complex
representations of $\Gamma$ with $\operatorname{tr}V(\gamma)=\operatorname{tr}V'(\gamma)$ for all
$\gamma\in\Gamma$. Then $V\simeq V'$. In particular two Frobenius-semisimple
parameters of $W_{K_w}\times\SL_2(\C)$ (or two parameters of $W_{K_w}$ at
an infinite place) whose characters agree on $W_{K_w}\times SU(2)$ (or
on $W_{K_w}$) are isomorphic.
\end{lem}
\begin{proof}
Let $A$ be the image of the group algebra $\C[\Gamma]$ in
$\operatorname{End}(V\oplus V')$. Then $V\oplus V'$ is a faithful semisimple
$A$-module. The Jacobson radical of $A$ annihilates every simple
$A$-module, hence $V\oplus V'$, so it is zero and $A$ is semisimple. Since
$\C$ is algebraically closed, Wedderburn's theorem gives
$A\simeq\prod_iM_{d_i}(\C)$, with simple modules $S_i$ of dimension $d_i$
and central idempotents $e_i$ acting as the identity on $S_i$ and as
zero on $S_j$ for $j\neq i$. If $m_i$ and $m'_i$ are the multiplicities of
$S_i$ in $V$ and $V'$, then $\operatorname{tr}_V(e_i)=m_id_i$ and
$\operatorname{tr}_{V'}(e_i)=m'_id_i$. Each $e_i$ is the image of a finite
linear combination of elements of $\Gamma$, so the two traces are equal by
hypothesis. Hence $m_i=m'_i$ for all $i$, and $V\simeq V'$.

For the second assertion at a finite place, a Frobenius-semisimple
parameter $\varphi$ decomposes as $\bigoplus_n\rho_n\otimes\operatorname{Sym}^n$ with
$\rho_n=\operatorname{Hom}_{\SL_2(\C)}(\operatorname{Sym}^n,\varphi)$, a semisimple representation of
$W_{K_w}$ because $\varphi|_{W_{K_w}}$ is semisimple. For $\rho$ irreducible,
$\rho\otimes\operatorname{Sym}^n$ is irreducible under $W_{K_w}\times SU(2)$: $\operatorname{Sym}^n$ stays
irreducible on $SU(2)$, and by Burnside's theorem the images of $W_{K_w}$
and of $SU(2)$ span $\operatorname{End}(\rho)$ and $\operatorname{End}(\operatorname{Sym}^n)$, so the image of
the product spans $\operatorname{End}(\rho\otimes\operatorname{Sym}^n)$. Hence $\varphi$ restricted to
$W_{K_w}\times SU(2)$ is semisimple. It determines $\varphi$, because an
intertwiner commuting with $SU(2)$ commutes with $\SL_2(\C)$ by
holomorphic extension. At an infinite place a parameter of $W_{K_w}$ is
semisimple: its restriction to $\C^\times$ is a sum of characters, since
its image consists of semisimple elements, and $\C^\times$ has index at most
two in $W_{K_w}$, so averaging over the cosets gives semisimplicity.
Apply the first assertion with $\Gamma=W_{K_w}\times SU(2)$ at finite $w$ and
$\Gamma=W_{K_w}$ at infinite $w$.
\end{proof}

By Lemma~\ref{chardet}, (a$^+$) holds as soon as the characters of
$\rho\circ\ell_{w,x}$ and of the parameter of $\sigma_w$ agree, and similarly
for (b$^+$). The lemma converts character matching into isomorphism only at places
where a matching is required. (LG) requires none at ramified or
archimedean places, so the lemma does not reduce (LG$^+$) to (LG). That
is why the passage from (LG) to the
conclusion of Proposition~\ref{lgstrong} goes through
Theorem~\ref{singlethm}, as explained after Proposition~\ref{lgstrong}.

\begin{prop}\label{lgstrong}
Under (LG$^+$), strong restriction and strong induction exist for every
extension $K/k$ of number fields and every exponent set.
\end{prop}
\begin{proof}
We may take $k\subset K\subset\bar\Q$. Then $L_K\subset L_k$ are open,
of finite index, and $g$ gives a bijection $L_k/L_K\to G_k/G_K$ of left
$L_k$-sets.

\emph{Step 1: unitary cusps, induction.} Let $\sigma$ be a unitary cusp
over $K$, take $\rho$ as in (a$^+$), put $R=\Ind_{L_K}^{L_k}\rho$, and take
$\Pi$ as in (b$^+$) for $k$. Fix a place $v$ of $k$ and $y\in L$ for which
$\ell_{v,y}$ is defined, and let $H_v$ be the image of $\ell_{v,y}$. As
in the proof of Proposition~\ref{lgprop}, $H_v$ acts on $L_k/L_K$ through
the dense image of $W_{k_v}$ in the decomposition group in $G_k$ of the
place of $\bar\Q$ defined by $y$. The stabilizers are open, so the
$H_v$-orbits are the orbits of that decomposition group, and these
correspond to the places $w\mid v$ of $K$. For a representative $z_w$ of
the orbit of $w$, the element $yz_w$ is a valid choice for $w$, and the
preimage under $\ell_{v,y}$ of the stabilizer of $z_wL_K$ is
$W_{K_w}\times SU(2)$ (or $W_{K_w}$), on which
$\rho^{z_w}\circ\ell_{v,y}=\rho\circ\ell_{w,yz_w}$ with
$\rho^{z}(t)=\rho(z^{-1}tz)$. Mackey's formula for the open subgroup
$L_K$ of finite index gives
\[
 R\circ\ell_{v,y}\simeq\bigoplus_{w\mid v}
 \Ind_{W_{K_w}}^{W_{k_v}}\big(\rho\circ\ell_{w,yz_w}\big),
\]
with the $SU(2)$ factor acting through each summand at finite $v$. By
(a$^+$) the summands are the induced parameters of $\sigma_w$, so by
\eqref{loc} the parameter of $\Pi_v$ is that of $(\ind_{K/k}\sigma)_v$.
This holds at every $v$, so $\Pi$ is a strong realization. It is unitary
by Lemma~\ref{automatic}.

\emph{Step 2: unitary cusps, restriction.} Let $\tau$ be a unitary cusp
over $k$, take $\rho$ for $\tau$ as in (a$^+$) over $k$, and take $\Pi$ as
in (b$^+$) over $K$ for $\rho|_{L_K}$, which is continuous and unitary. For
a place $w$ of $K$ above $v$ and $x$ valid for $w$, $x$ is also valid
for $v$, and $\ell_{w,x}$ is the restriction of $\ell_{v,x}$ to
$W_{K_w}\times SU(2)$ (or $W_{K_w}$). Hence
$\rho|_{L_K}\circ\ell_{w,x}=\Res^{W_{k_v}}_{W_{K_w}}(\rho\circ\ell_{v,x})$, the
restricted parameter of $\tau_v$, and $\Pi$ is a strong realization of
$\res_{K/k}\tau$. It is unitary by Lemma~\ref{automatic}.

\emph{Step 3: all isobaric sums.} Every cusp is $\sigma\otimes|\det|^{t}$
with $\sigma$ a unitary cusp and $t\in\R$. Both operations in
\eqref{loc} are additive. They commute with these twists, because
$|\cdot|_{K_w}=|\cdot|_{k_v}\circ N_{K_w/k_v}$ corresponds to the
restriction of the character $|\cdot|_{k_v}$ of $W_{k_v}$ to $W_{K_w}$, and
$\Ind(S\otimes\chi|_{W_{K_w}})=\Ind(S)\otimes\chi$. So the isobaric sum of
the twisted realizations of Steps 1 and 2 realizes the transfer of a sum
$\boxplus_i\sigma_i\otimes|\det|^{t_i}$ at every place, with the same
exponents $t_i$. Every exponent set is therefore preserved.
\end{proof}

Apart from Lemma~\ref{automatic}, which is used only for unitarity of
the realizations and hence for preservation of exponents,
Proposition~\ref{lgstrong} uses no statement about global $L$-functions.
The comparison of poles and global $\varepsilon$-factors of transfers,
and cuspidality criteria of Rankin--Selberg type, are not among the
statements proved here and are not used here.

Hypothesis (LG$^+$) is stronger than needed for this conclusion. By
Proposition~\ref{lgprop}, (LG) alone gives the hypothesis of
Theorem~\ref{singlethm}, and that theorem then gives strong restriction
and induction for every extension and every exponent set. The matching
at the remaining places, the archimedean ones included, is then supplied
by Theorem~\ref{singlethm} rather than by the group.
Proposition~\ref{lgstrong} records the direct argument, in which the
group supplies the matching at every place.

For comparison with formulations by Satake parameters and infinitesimal
characters we record what strong transfers give. For an embedding
$\tau'\colon K\to\C$ inducing the archimedean place $w$, identify $\C$ with
$\bar K_w$ through $\tau'$, so that $\C^\times\subset W_{K_w}$. If the
parameter $\phi_w$ of $\pi_w$ restricts to $\C^\times$ as
$\bigoplus_i z^{a_i}\bar z^{b_i}$ with $a_i-b_i\in\Z$, call the multiset
$\lambda_{\tau'}(\pi_w)=\{a_i\}$ the infinitesimal character of $\pi_w$
relative to $\tau'$; relative to $\bar\tau'$ it is $\{b_i\}$ when $w$ is
complex. When $w$ is real, $\tau'=\bar\tau'$, and conjugation by $j\in
W_\R$ shows that the multisets $\{a_i\}$ and $\{b_i\}$ agree. By the
archimedean correspondence \cite[Theorems 2, 3, 5, 6, (3.4)--(3.5), (4.5)]{Kn},
which preserves infinitesimal characters, $\lambda_{\tau'}(\pi_w)$ is the
Harish-Chandra parameter (the infinitesimal character, equal to $\rho$ for the
trivial representation) of $\pi_w$ attached to the factor
of $K_w\otimes_\R\C$ determined by $\tau'$.

Indeed the representation attached
to a parameter is the unique irreducible quotient $J(\sigma_1,\dots,\sigma_r)$ of the
normalized induction $I(\sigma_1,\dots,\sigma_r)$ of the blocks of \cite[(3.4), (4.5)]{Kn}. The
centre of the enveloping algebra acts on $I(\sigma)$, hence on $J(\sigma)$, by the scalar
determined by the inducing data. A character $z^{a}\bar z^{b}$ contributes $a$. A block
$D_\ell\otimes|\det|^t$ on $\GL_2(\R)$, whose parameter restricts to $\C^\times$ as
$z^{t+\ell/2}\bar z^{t-\ell/2}+z^{t-\ell/2}\bar z^{t+\ell/2}$, contributes $t\pm\ell/2$, since the
Harish-Chandra parameter of $D_\ell$ is $\pm\ell/2$. The corollary is stated for
unitary cusps; a cusp form with unitary central character applies to each
irreducible constituent, and conversely the sums below may be realized by
finite pure tensors (under the maximal compact subgroups) spherical at all unramified places.

\begin{cor}\label{satakeform}
Let $K/F$ be an extension of number fields for which strong induction and
strong restriction of unitary cusps exist; this holds directly
when $K/F$ is a tower of cyclic extensions (Theorem~\ref{cycthm}), and for
every $K/F$ by (SH) and Theorem~\ref{singlethm}, in
particular under (LG) by Proposition~\ref{lgprop}.
\begin{enumerate}
\item[(a)] For a unitary cusp $\pi$ of $\GL_n(\A_K)$ there is a unitary
isobaric sum $\Pi$ of rank $n[K:F]$ over $F$ such that: at every finite
$v$ of $F$ with every $w\mid v$ unramified over $v$ and every $\pi_w$
unramified with Satake multiset $\beta_w$, $\Pi_v$ is unramified with
Satake multiset consisting, for each $w\mid v$ and each occurrence of
$b\in\beta_w$, of the $f_w$ roots of $c^{f_w}=b$; and for every embedding
$\tau\colon F\to\C$, $\lambda_\tau(\Pi)$ is the union of $\lambda_{\tau'}(\pi)$ over the
embeddings $\tau'$ of $K$ extending $\tau$.
\item[(b)] For a unitary cusp $\pi$ of $\GL_n(\A_F)$ there is a unitary
isobaric sum $\Pi'$ of rank $n$ over $K$ such that at every finite $w$
of $K$ over a place $v$ where $\pi_v$ is unramified with Satake multiset
$\alpha$, $\Pi'_w$ is unramified with Satake multiset
$\{a^{f_w}:a\in\alpha\}$, whether or not $w$ is ramified over $v$; and
$\lambda_{\tau'}(\Pi')=\lambda_{\tau'|_F}(\pi)$ for every embedding
$\tau'\colon K\to\C$.
\end{enumerate}
\end{cor}
\begin{proof}
Take for $\Pi$ and $\Pi'$ the strong realizations of $\ind_{K/F}\pi$ and
$\res_{K/F}\pi$. They are unitary by Lemma~\ref{automatic}, of the stated
ranks. At the finite places described, the local parameters of
\eqref{loc} are unramified, and \eqref{pol} gives the Satake multisets:
for induction this uses that $v$ is unramified in $K$; for restriction
it uses only that the inertia of $K_w$ maps into that of $F_v$. At an
archimedean place $v$ of $F$ and an embedding $\tau$ inducing it, the
places $w\mid v$ correspond, through $\tau'\mapsto w(\tau')$, to the
orbits of complex conjugation on the embeddings extending $\tau$ if $v$
is real, and bijectively to the embeddings extending $\tau$ if $v$ is
complex. If $w$ is
complex and $v$ real, the two extensions $\tau',\bar\tau'$ of $\tau$
inducing $w$ satisfy
$\Ind_{\C^\times}^{W_\R}(z^{a}\bar z^{b})|_{\C^\times}=z^a\bar z^b\oplus
z^b\bar z^a$, whose $z$-exponents $\{a,b\}$ are
$\lambda_{\tau'}\cup\lambda_{\bar\tau'}$. If $w$ and $v$ have the same
type, induction from $W_{K_w}=W_{F_v}$ is the identity and exactly one
extension of $\tau$ induces $w$. Summing over $w\mid v$ gives (a). For
(b), restriction from $W_{F_v}$ to $W_{K_w}$ does not change the
restriction to $\C^\times$, identified through $\tau'$ and $\tau'|_F$.
\end{proof}

We record further consequences of such a group. Some of them use two hypotheses
that are not part of (LG). The first is (b) over every number field.

\phantomsection\label{scope09:prime}\textbf{Hypothesis (LG$'$).} Hypothesis (LG) holds, and in addition:
\begin{enumerate}
\item[(b$'$)] for every number field $K\subset\bar\Q$ and every continuous
unitary $R\colon L_K\to U(N)$, unramified at almost all $w$, there is an
isobaric sum $\Pi$ on $\GL_N(\A_K)$ whose Satake parameters equal
$a_w(R)$ at almost all $w$.
\end{enumerate}
For $K=\Q$ this is (b). Hypothesis (b$^+$) implies (b$'$), so (LG$^+$)
implies (LG$'$). In Proposition~\ref{lglist}, (LG2) and (LG4) concern
every $L_K$, so (LG0), (LG1), (LG2) and (LG4) already give (LG$'$).

The second is item (LG3) of Proposition~\ref{lglist}, in the following
form.

\phantomsection\label{scope09:three}\textbf{Hypothesis (LG3).} For every number field $K\subset\bar\Q$, two
continuous unitary finite-dimensional representations of $L_K$ which are
unramified, with the same eigenvalues $a_w$, at almost all finite $w$
are isomorphic.

A continuous unitary finite-dimensional representation is semisimple,
by orthogonal complements. So by Lemma~\ref{chardet} the conclusion of
(LG3) may equally be read as equality of characters on $L_K$. Two
isomorphic unitary representations are unitarily isomorphic: if $T$ is
an invertible intertwiner, so is $T^*$, hence $T^*T$ and $|T|=(T^*T)^{1/2}$
commute with the action, and $T|T|^{-1}$ is a unitary intertwiner.

\phantomsection\label{scope09:attach}Let $\rho$ be a continuous unitary finite-dimensional representation of
$L_K$ and $A$ an isobaric sum over $K$. Say that $\rho$ is \emph{attached}
to $A$ if $\rho$ is unramified at almost all finite $w$ and $a_w(\rho)$ is
the Satake multiset of $A_w$ at almost all $w$. Given $\ell_\infty$ as in
(LG$^+$), say that $\rho$ is \emph{compatible} with $A$ if $\rho\circ\ell_{w,x}$
is isomorphic to the parameter of $A_w$, in the sense fixed after
(LG$^+$), at every place $w$ of $K$ and for every valid $x$. As in (LG),
the class of $\rho\circ\ell_{w,x}$ does not depend on $x$. A compatible
representation is attached. If some $\rho$ is compatible with $A$, then
$A$ is tempered at every place, because $\rho\circ\ell_{w,x}$ has bounded
image. Direct sums of representations attached (or compatible) to
isobaric sums are attached (or compatible) to their sum. So under
(LG)(a) every unitary isobaric sum has an attached representation, and
under (LG$^+$) a compatible one.

\begin{lem}\label{lgunit}
Let $L$ satisfy (LG)(a). An isobaric sum over $K$ is unitary if and only if its
Satake parameters have absolute value one at almost all places.
\end{lem}
\begin{proof}
Let the sum consist of $\sigma_i\nr{x_i}$ with $\sigma_i$ unitary cusps.
By (a) the Satake parameters of $\sigma_i$ at almost all $w$ are
eigenvalues of unitary matrices, so they have absolute value one. Those
of $\sigma_i\nr{x_i}$ then have absolute value $q_w^{-x_i}$. Hence the
condition holds exactly when every $x_i$ is zero.
\end{proof}

\begin{prop}\label{lgtensor}
Let $\pi,\pi'$ be unitary isobaric sums of ranks $n,n'$ over a number
field $K$, with Satake multisets $\beta_w,\beta'_w$ and parameters
$\phi_w,\phi'_w$.
\begin{enumerate}
\item[(a)] Under (LG$'$) there is a unique isobaric sum $\Pi$ of rank $nn'$
over $K$ whose Satake multiset is $\{bb':b\in\beta_w,\ b'\in\beta'_w\}$,
with multiplicities, at almost all $w$. It is unitary.
\item[(b)] Under (LG$^+$) the parameter of $\Pi_w$ is $\phi_w\otimes\phi'_w$ at
every place $w$ of $K$.
\end{enumerate}
\end{prop}
\begin{proof}
(a) Take $\rho,\rho'$ attached to $\pi,\pi'$ and put $R=\rho\otimes\rho'$. It is
continuous, unitary, of dimension $nn'$, and unramified wherever $\rho$ and
$\rho'$ are. There
$R(\ell_{w,x}(\Phi_w))=\rho(\ell_{w,x}(\Phi_w))\otimes\rho'(\ell_{w,x}(\Phi_w))$,
so $a_w(R)$ is the multiset of products. Take $\Pi$ as in (b$'$) for $R$.
Its Satake parameters at almost all $w$ are products of numbers of
absolute value one, so $\Pi$ is unitary by Lemma~\ref{lgunit}. It is unique
by Lemma~\ref{pole}.

(b) Now take $\rho,\rho'$ compatible with $\pi,\pi'$, and $\Pi'$ as in
(b$^+$) over $K$ for $R=\rho\otimes\rho'$. At every place
$R\circ\ell_{w,x}=(\rho\circ\ell_{w,x})\otimes(\rho'\circ\ell_{w,x})$ is
isomorphic to the restriction of $\phi_w\otimes\phi'_w$ to
$W_{K_w}\times SU(2)$ (or to $W_{K_w}$). At finite $w$ the holomorphic
extension of a tensor product from $SU(2)$ to $\SL_2(\C)$ is the tensor
product of the extensions. So the parameter of $\Pi'_w$ is
$\phi_w\otimes\phi'_w$. By Lemma~\ref{chardet} it suffices here that the
characters agree. Finally $\Pi'$ and $\Pi$ have the same Satake parameters
at almost all $w$, so $\Pi'=\Pi$ by Lemma~\ref{pole}.
\end{proof}

Part (a) uses (LG)(a), (b$'$) and Lemma~\ref{pole}. Part (b) uses (a$^+$)
and (b$^+$) over $K$. For sums with arbitrary exponents put
$(\pi\nr{x})\boxtimes(\pi'\nr{x'})=\Pi\nr{x+x'}$ for unitary sums $\pi,\pi'$, and
extend additively. Since norm twists multiply under tensor products,
this sum has parameters $\phi_w\otimes\phi'_w$ at every place under (LG$^+$),
and it is unique by Lemma~\ref{pole}.

\begin{prop}\label{lgtransfer}
Let $k\subset K\subset\bar\Q$ be number fields, $A$ an isobaric sum over
$k$, $B$ one over $K$, $\rho$ a continuous unitary finite-dimensional
representation of $L_k$, and $r$ one of $L_K$. Only the maps $g$ and
$\ell_p$ of (LG), and $\ell_\infty$ of (LG$^+$) where compatibility occurs,
are used, except where (LG)(a) or (LG3) is named.
\begin{enumerate}
\item[(i)] Under (LG3) two representations of $L_k$ attached to the same
isobaric sum are isomorphic. Under (LG)(a) every unitary isobaric sum
has one.
\item[(ii)] Let $\rho$ be attached to $A$. Then $\rho|_{L_K}$ is attached to $B$
if and only if $B$ is a weak realization of $\res_{K/k}A$. If $\rho$ is
compatible with $A$, then $\rho|_{L_K}$ is compatible with $B$ if and only if
$B$ is a strong realization of $\res_{K/k}A$.
\item[(iii)] Let $\rho$ be attached to $A$ and $r$ to $B$. If
$\rho\simeq\Ind_{L_K}^{L_k}r$, then $A$ is a weak realization of
$\ind_{K/k}B$. Under (LG3) the converse holds. If $\rho$ is compatible with
$A$, $r$ with $B$, and $\rho\simeq\Ind_{L_K}^{L_k}r$, then $A$ is a strong
realization of $\ind_{K/k}B$. Under (LG3) the converse holds.
\item[(iv)] $\rho\simeq\Ind_{L_K}^{L_k}r$ if and only if, for every $h\in L_k$,
\[
 \tr\rho(h)=\sum_{\substack{yL_K\in L_k/L_K\\ y^{-1}hy\in L_K}}\tr r(y^{-1}hy).
\]
\end{enumerate}
In particular, under (LG)(a) and (LG3), write $\rho_C$ for the
representation attached to a unitary isobaric sum $C$, which is unique
up to isomorphism. Then $\rho_{\res A}\simeq\rho_A|_{L_K}$ and
$\rho_{\ind B}\simeq\Ind_{L_K}^{L_k}\rho_B$, for weak or strong realizations
of the transfers of unitary $A$ and $B$.
\end{prop}
\begin{proof}
(i) The first statement is (LG3) for $L_k$. For the second take the
direct sum of the representations given by (a) for the constituents.

(ii) For a place $w\mid v$ and $x$ valid for $w$, $x$ is valid for $v$ and
$\ell_{w,x}$ is the restriction of $\ell_{v,x}$, as in Step~2 of the proof of
Proposition~\ref{lgstrong}. So
$\rho|_{L_K}\circ\ell_{w,x}=\Res^{W_{k_v}}_{W_{K_w}}(\rho\circ\ell_{v,x})$. If $\rho$ is
unramified at $v$ it is unramified at $w$, since the inertia of $K_w$
lies in that of $k_v$. Since $\Phi_w$ maps to $\Phi_v^{f_w}$ modulo inertia,
$a_w(\rho|_{L_K})=\{a^{f_w}:a\in a_v(\rho)\}$. By \eqref{pol} this is the Satake
multiset of $(\res A)_w$ at almost all $w$, which gives the first
statement. For the second, the displayed identity and compatibility of
$\rho$ with $A$ give $\rho|_{L_K}\circ\ell_{w,x}\simeq(\res A)_w$ by \eqref{loc}, at
every $w$. So $\rho|_{L_K}$ is compatible with $B$ exactly when
$B_w\simeq(\res A)_w$ at every $w$.

(iii) Step~1 of the proof of Proposition~\ref{lgstrong} uses only the maps
$\ell_{v,y}$ and gives, at every place $v$ of $k$,
\[
 \big(\Ind_{L_K}^{L_k}r\big)\circ\ell_{v,y}\simeq\bigoplus_{w\mid v}
 \Ind_{W_{K_w}}^{W_{k_v}}\big(r\circ\ell_{w,yz_w}\big).
\]
If $v$ is unramified in $K$ and $r$ is unramified at every $w\mid v$, each
summand is unramified, and by \eqref{pol} the eigenvalues
$a_v(\Ind r)$ are the formal induction of the $a_w(r)$. If
$\rho\simeq\Ind r$, then at almost all $v$ the Satake multiset of $A_v$ is
$a_v(\rho)=a_v(\Ind r)$, which is that of $(\ind B)_v$. Conversely, if $A$ is
a weak realization of $\ind B$, then $\rho$ and $\Ind r$ are unramified with
the same eigenvalues at almost all $v$, and (LG3) for $L_k$ gives
$\rho\simeq\Ind r$. If $r$ is compatible with $B$, the display and
\eqref{loc} give $(\Ind r)\circ\ell_{v,y}\simeq(\ind B)_v$ at every $v$. So if
moreover $\rho\simeq\Ind r$ and $\rho$ is compatible with $A$, then
$A_v\simeq(\ind B)_v$ at every $v$. The converse follows from the weak case,
since a strong realization is a weak one.

(iv) The right side is the character of $\Ind_{L_K}^{L_k}r$, since exactly
the cosets fixed by $h$ contribute diagonal blocks. Both representations
are semisimple, so Lemma~\ref{chardet} applies.

The last assertion follows from (i)--(iii). The transfers of unitary
sums are unitary by Lemma~\ref{automatic}, so they have attached
representations.
\end{proof}

\begin{prop}\label{lgdescent}
Let $k\subset K\subset\bar\Q$ be number fields, $B$ a unitary isobaric sum
over $K$, and $r$ a representation of $L_K$ attached to $B$.
\begin{enumerate}
\item[(i)] Let $L$ satisfy (LG$'$). If $\rho$ is a continuous unitary representation
of $L_k$ with $\rho|_{L_K}\simeq r$, then there is an isobaric sum $A$ over $k$
to which $\rho$ is attached, and $B$ is a weak realization of
$\res_{K/k}A$. Conversely, for $L$ satisfying (LG)(a) and (LG3), if $B$ is a weak
realization of $\res_{K/k}A$ for an isobaric sum $A$ over $k$, then $A$ is
unitary and there is a continuous unitary representation $\rho$ of $L_k$
with $\rho|_{L_K}=r$.
\item[(ii)] Let $L$ satisfy (LG$'$) and (LG3). Then $B$ is the strong restriction of
an isobaric sum over $k$ if and only if $r$ extends to a continuous
unitary representation of $L_k$. For every such extension $\rho$ there is
an $A$ with $\res_{K/k}A=B$ strongly and $\rho$ attached to $A$. Under
(LG$^+$), if $r$ is compatible with $B$, this $A$ may be taken with $\rho$
compatible with $A$.
\end{enumerate}
\end{prop}
\begin{proof}
(i) Let $\rho|_{L_K}\simeq r$. Let $v$ be a finite place of $k$, unramified in
$K$, such that $r$ is unramified at every $w\mid v$. For $x$ valid for $w$,
$\ell_{w,x}$ is the restriction of $\ell_{v,x}$, and the inertia subgroups of
$W_{K_w}$ and $W_{k_v}$ coincide. So $\rho$ is unramified at $v$, hence at
almost all $v$. Take $A$ as in (b$'$) over $k$ for $\rho$. Then $\rho|_{L_K}$
is attached to $B$, and Proposition~\ref{lgtransfer}(ii) shows that $B$ is a
weak realization of $\res A$.

Conversely let $B$ be a weak realization of $\res A$. By (a) the Satake
parameters of $B$ have absolute value one at almost all places, as in
the proof of Lemma~\ref{lgunit}. If $a$ is a Satake parameter of $A_v$, then
$a^{f_w}$ is one of $B_w$, so $|a|=1$ at almost all $v$, and $A$ is unitary
by Lemma~\ref{lgunit}. Let $\rho_A$ be attached to $A$. By
Proposition~\ref{lgtransfer}(ii), $\rho_A|_{L_K}$ is attached to $B$, so
$\rho_A|_{L_K}\simeq r$ by (LG3). Choose a unitary $T$ with
$r=T\rho_A|_{L_K}T^{-1}$ and put $\rho=T\rho_AT^{-1}$.

(ii) A strong realization is a weak one, so one direction is (i). For
the other, let $\rho$ extend $r$, and take $A$ as in (i). Under (LG),
Proposition~\ref{lgprop} and Theorem~\ref{singlethm} give a strong realization
$B'$ of $\res A$. It agrees with $B$ at almost all places, so $B'=B$ by
Lemma~\ref{pole}. Under (LG$^+$) take instead $A$ as in (b$^+$) over $k$ for $\rho$.
Then $\rho$ is compatible with $A$, $\rho|_{L_K}=r$ is compatible with $B$, and
Proposition~\ref{lgtransfer}(ii) shows directly that $B$ is the strong
restriction of $A$.
\end{proof}

The construction of an isobaric sum from an extension uses (b$'$) only;
the converse uses (LG)(a) and (LG3). The strong form uses in addition
Proposition~\ref{lgprop} and Theorem~\ref{singlethm}, or else (b$^+$). The
sum $A$ is not unique: different extensions of $r$, for instance
$\rho$ and $\rho\otimes\eta$ for a character $\eta$ of $L_k$ trivial on $L_K$, give
in general different sums. Conversely the representation attached to
any such $A$ restricts to $r$ up to isomorphism, by (LG3) and
Proposition~\ref{lgtransfer}(ii).

We turn to several parameters at once, with the notation of
\S\ref{limits}. Fix number fields $k\subset E_i\subset\bar\Q$ and integers
$n_i\ge0$ for $1\le i\le s$, and put
\[
 X_i=G_k/G_{E_i},\qquad \mathcal D=\prod_iU(n_i)^{X_i},\qquad
 \mathcal L=\mathcal D\rtimes G_k,\qquad (\sigma b)_{i,x}=b_{i,\sigma^{-1}x},
\]
with the product topology on $\mathcal D\times G_k$. This is the unitary form
of the $L$-group of $\prod_i\Res_{E_i/k}\GL_{n_i}$, with the full Galois
group. Let $\Gamma$ be a topological group and $\gamma\colon\Gamma\to G_k$ a continuous
homomorphism. A map $\Phi(h)=(c(h),\gamma(h))$ from $\Gamma$ to $\mathcal L$, with $c$
continuous, is a homomorphism if and only if
\begin{equation}\label{lgcocycle}
 c_{i,x}(hh')=c_{i,x}(h)\,c_{i,h^{-1}x}(h'),
\end{equation}
where $h^{-1}x$ means $\gamma(h)^{-1}x$. The stabilizer $\Gamma_x$ of $x\in X_i$ is open,
and by \eqref{lgcocycle} $\rho^\Phi_{i,x}(h)=c_{i,x}(h)$, for $h\in\Gamma_x$, is a
continuous unitary representation of $\Gamma_x$.

\begin{lem}\label{lgshapiro}
\begin{enumerate}
\item[(i)] If $x'=\gamma(s)x$ with $s\in\Gamma$, then $\rho^\Phi_{i,x'}$ is isomorphic to
$h\mapsto\rho^\Phi_{i,x}(s^{-1}hs)$ on $\Gamma_{x'}=s\Gamma_xs^{-1}$.
\item[(ii)] Choose a representative $x$ of each $\Gamma$-orbit on each $X_i$.
For any continuous unitary representations $r_{i,x}\colon\Gamma_x\to U(n_i)$ there
is a homomorphism $\Phi$ as above with $\rho^\Phi_{i,x}=r_{i,x}$.
\item[(iii)] Two such homomorphisms $\Phi,\Phi'$ are conjugate under $\mathcal D$ if
and only if $\rho^\Phi_{i,x}\simeq\rho^{\Phi'}_{i,x}$ for every $i$ and every
representative $x$.
\end{enumerate}
\end{lem}
\begin{proof}
(i) Since $c(1)=1$, \eqref{lgcocycle} gives $c_{i,x}(s^{-1})=c_{i,x'}(s)^{-1}$ and
$c_{i,x}(s^{-1}hs)=c_{i,x'}(s)^{-1}c_{i,x'}(h)c_{i,x'}(s)$ for $h\in\Gamma_{x'}$.

(ii) For $y$ in the orbit of a representative $x$ choose $s_y\in\Gamma$ with
$\gamma(s_y)x=y$ and $s_x=1$, and put $c_{i,y}(h)=r_{i,x}(s_y^{-1}hs_{h^{-1}y})$. The
argument lies in $\Gamma_x$, and \eqref{lgcocycle} follows by cancellation. The
map $h\mapsto h^{-1}y$ is locally constant because stabilizers are open, so $c$
is continuous. For $h\in\Gamma_x$ the formula gives $r_{i,x}(h)$.

(iii) If $\Phi'=b\Phi b^{-1}$ with $b\in\mathcal D$, then
$c'_{i,x}(h)=b_{i,x}c_{i,x}(h)b_{i,h^{-1}x}^{-1}$, which on $\Gamma_x$ is conjugation by
$b_{i,x}$. Conversely, evaluating \eqref{lgcocycle} on
$hs_{h^{-1}y}=s_y(s_y^{-1}hs_{h^{-1}y})$ gives
\[
 c_{i,y}(h)=b_{i,y}\,\rho^\Phi_{i,x}(s_y^{-1}hs_{h^{-1}y})\,b_{i,h^{-1}y}^{-1},
 \qquad b_{i,y}=c_{i,y}(s_y).
\]
So $\Phi$ is $\mathcal D$-conjugate to the homomorphism built in (ii) from the
$\rho^\Phi_{i,x}$. If $\rho^{\Phi'}_{i,x}\simeq\rho^\Phi_{i,x}$, the isomorphism may be taken
unitary by the remark on unitary intertwiners above, so
$\rho^{\Phi'}_{i,x}=T_{i,x}\rho^\Phi_{i,x}T_{i,x}^{-1}$ with $T_{i,x}$ unitary. The
homomorphisms built in (ii) from them, with the same $s_y$, are conjugate by the element
of $\mathcal D$ with entry $T_{i,x}$ at every point of the orbit of $x$.
\end{proof}

For $\Gamma=L_k$ and $\gamma=g$ each $X_i$ is one orbit, with base point $x_i=G_{E_i}$
and stabilizer $L_{E_i}$. Write $\rho^\Phi_i=\rho^\Phi_{i,x_i}$. For a place $v$ of $k$,
$y$ valid for $v$, $\Gamma=W_{k_v}\times SU(2)$ (or $W_{k_v}$) and $\gamma=g\circ\ell_{v,y}$, Step~1
of the proof of Proposition~\ref{lgstrong} shows that the orbits on $X_i$
correspond to the places $w\mid v$ of $E_i$. A representative is
$x=g(z)x_i$ with $yz$ valid for $w$, and then $\Gamma_x$ is
$W_{E_{i,w}}\times SU(2)$ (or $W_{E_{i,w}}$), on which
$z^{-1}\ell_{v,y}(\cdot)z=\ell_{w,yz}$.

Let $f_i$ be a unitary isobaric sum of rank $n_i$ over $E_i$, and
$f=(f_i)$. A \emph{local parameter} of $f$ at $(v,y)$ is a homomorphism
$l(h)=(c(h),g(\ell_{v,y}(h)))$ from $W_{k_v}\times SU(2)$ (or $W_{k_v}$) to $\mathcal L$,
with $c$ continuous, such that $\rho^l_{i,x}$ is isomorphic to the parameter
of $f_{i,w}$ for each $i$ and each $w\mid v$, with $x$ as above. By
Lemma~\ref{lgshapiro}(i) this does not depend on the representative. By
Lemma~\ref{chardet} it may be checked on characters: for each $h$ and each
$x$ fixed by $g(\ell_{v,y}(h))$, $\tr c_{i,x}(h)$ is the character of the
corresponding parameter. A \emph{global parameter} of $f$ is a homomorphism
$\Phi(z)=(c(z),g(z))$ from $L_k$ to $\mathcal L$, with $c$ continuous, such that
$\Phi\circ\ell_{v,y}$ is a local parameter at $(v,y)$ for every place $v$ and
every valid $y$. By Lemma~\ref{lgshapiro}(i) for $L_k$, the representation
$\rho^\Phi_{i,x}\circ\ell_{v,y}$ of $\Gamma_x$ is isomorphic to
$\rho^\Phi_i\circ\ell_{w,yz}$. Every place $w$ of $E_i$ and every $x'$ valid for
$w$ arise in this way, with $y=x'$ and $z=1$. Hence $\Phi$ is a global
parameter if and only if each $\rho^\Phi_i$ is compatible with $f_i$.

\begin{prop}\label{lgglobal}
Let $L$ satisfy (LG$^+$) and (LG3), and let $f$ be as above.
\begin{enumerate}
\item[(i)] For each $t\in\R$ there is a unique continuous unitary character
$\nu_t$ of $L_k$ such that $\nu_t\circ\ell_{v,y}$ corresponds to $\nr{-it}$ on
$k_v^\times$ at every finite $v$.
\item[(ii)] There is a global parameter $\Phi$ of $f$, unique up to conjugation
by $\mathcal D$. At every place $v$ and valid $y$ a local parameter exists, it
is unique up to conjugation by $\mathcal D$, and $\Phi\circ\ell_{v,y}$ is one.
\item[(iii)] Let $r\colon\mathcal L\to U(m)$ be a continuous homomorphism. There is a
unique isobaric sum $Y$ over $k$ whose parameter at every place $v$ is
$r\circ l$ for one, equivalently every, valid $y$ and local parameter $l$
at $(v,y)$. We call $Y$ the \emph{lift} of $r$. The sum $Y$ is unitary and tempered at every place, and $r\circ\Phi$ is
compatible with $Y$ for every global parameter $\Phi$. Moreover:
\begin{enumerate}
\item[(a)] $Y$ is a single cusp if and only if $r\circ\Phi$ is irreducible;
\item[(b)] for $t\in\R$ the multiplicity of $\nr{-it}$ in $Y$, which by
Lemma~\ref{pole} is the order of the pole of $L^S(s,Y)$ at $s=1+it$, equals
$\dim\{u\in\C^m:r(\Phi(h))u=\nu_t(h)u\text{ for all }h\in L_k\}$;
\item[(c)] the lift of $r^\vee(a)=\overline{r(a)}={}^tr(a^{-1})$ is $Y^\vee$.
\end{enumerate}
\end{enumerate}
\end{prop}
\begin{proof}
(i) Apply (a$^+$) to the unitary cusp $\nr{-it}$ of $\GL_1(\A_k)$. Two
characters with the stated property are attached to $\nr{-it}$, so they
are equal by (LG3).

(ii) By (a$^+$) there are $\rho_i$ compatible with $f_i$. Lemma~\ref{lgshapiro}(ii)
for $L_k$ gives $\Phi$ with $\rho^\Phi_i=\rho_i$, which is a global parameter by
the criterion above. If $\Phi'$ is another, $\rho^{\Phi'}_i$ and $\rho_i$ are
attached to $f_i$, so they are isomorphic by (LG3), and
Lemma~\ref{lgshapiro}(iii) gives conjugacy. The composite $\Phi\circ\ell_{v,y}$ is a
local parameter by definition. Two local parameters at $(v,y)$ have
isomorphic $\rho_{i,x}$, so they are conjugate by Lemma~\ref{lgshapiro}(iii) for
$W_{k_v}\times SU(2)$ (or $W_{k_v}$).

(iii) Put $R=r\circ\Phi$, a continuous unitary representation of $L_k$. The
restriction of $r$ to $G_k\subset\mathcal L$ has open kernel, because $U(m)$ has a
neighbourhood of $1$ containing no nontrivial subgroup. So it is
trivial on $G_N$ for a finite extension $N/k$. Let $N'$ be the Galois
closure over $k$ of $N$ and the $E_i$. Let $v$ be finite, unramified in
$N'$, with every $\rho^\Phi_i$ unramified above $v$. For $h$ in inertia or in
$SU(2)$ put $z=\ell_{v,y}(h)$. Then $g(z)$ lies in an inertia subgroup of
$G_k$ above $v$, hence in $G_{N'}$, and fixes every point of every $X_i$.
By Lemma~\ref{lgshapiro}(i) each $c_{i,x}(z)$ is conjugate to some
$\rho^\Phi_i(\ell_{w,x'}(h))$, which is $1$ since $E_i/k$ is unramified at $v$. So
$\Phi(z)=(1,g(z))$ and $R(z)=1$. Thus $R$ is unramified at almost all $v$.

Take $Y$ as in (b$^+$) over $k$ for $R$. Its parameter at $v$ is
$r\circ\Phi\circ\ell_{v,y}$, which by (ii) is isomorphic to $r\circ l$ for every local
parameter $l$. Uniqueness follows from Lemma~\ref{pole}. Each $R\circ\ell_{v,y}$
has bounded image, so $Y$ is tempered at every place, and unitary by
Lemma~\ref{lgunit}. By construction $R$ is compatible with $Y$, and so is
$r\circ\Phi'$ for every global parameter $\Phi'$, which is conjugate to $\Phi$.

(a) If $m=0$ then $Y$ is empty and $R$ is not irreducible. If
$R=R_1\oplus R_2$ with $R_1,R_2\neq0$, take $Y_j$ as in (b$^+$) for $R_j$. Then
$Y_1+Y_2$ has the parameters of $Y$, so $Y=Y_1+Y_2$ by Lemma~\ref{pole}, and
$Y$ has length at least two. If $R$ is irreducible and $Y=Y_1+Y_2$ with
both nonempty, the $Y_j$ are unitary, and $\rho_1\oplus\rho_2$ with $\rho_j$ attached
to $Y_j$ is attached to $Y$, as $R$ is. Then $R\simeq\rho_1\oplus\rho_2$ by (LG3), a
contradiction.

(b) Write $R=\bigoplus_jR_j$ with $R_j$ irreducible, and let $Y_j$ be the lift
of $R_j$ as in (b$^+$). By the argument of (a) each $Y_j$ is a cusp, and $Y=\sum_jY_j$ by
Lemma~\ref{pole}. If $R_j\simeq\nu_t$, then $Y_j$ and $\nr{-it}$ have the same
Satake parameters at almost all places, so $Y_j=\nr{-it}$ by
Lemma~\ref{pole}. If $Y_j=\nr{-it}$, then $R_j$ and $\nu_t$ are attached to
$\nr{-it}$, so $R_j\simeq\nu_t$ by (LG3). Hence the multiplicity of $\nr{-it}$
in $Y$ is the multiplicity of $\nu_t$ in $R$, which is the displayed
dimension. The pole order is $\pair{\one}{Y\nr{it}}$ by Lemma~\ref{pole}.

(c) The homomorphism $r^\vee$ is continuous and $r^\vee\circ\Phi=\overline R$. Let $Y'$
be its lift. At almost all $v$ the Satake parameters of $Y'$ are the
complex conjugates of those of $Y$. These have absolute value one, so
they are the inverses, which are the Satake parameters of $Y^\vee$. Hence
$Y'=Y^\vee$ by Lemma~\ref{pole}.
\end{proof}

Proposition~\ref{lgglobal} uses (a$^+$) for the existence statements, (b$^+$)
over $k$ for the lifts, (LG)(a) through Lemma~\ref{lgunit} for unitarity,
and (LG3) for the uniqueness of the global parameter and in parts
(iii)(a) and (b). Uniqueness of the local parameters is
Lemma~\ref{lgshapiro}(iii), and uniqueness of $Y$ is Lemma~\ref{pole}. Proposition~\ref{lgglobal} uses no statement about zeros
of $L$-functions. A continuous representation of the complex $L$-group
$\prod_i\GL_{n_i}(\C)^{X_i}\rtimes G_k$, holomorphic on the first factor,
restricts to a representation of the compact group $\mathcal L$, which is
conjugate to a unitary one. It is determined by this restriction, since
$\mathcal D$ is Zariski dense in $\prod_i\GL_{n_i}(\C)^{X_i}$. So part (iii) also
applies to $L$-homomorphisms into $\GL_m(\C)$.

Propositions~\ref{lgtransfer}(i),(iii), \ref{lgdescent} (the converse
direction) and \ref{lgglobal} use (LG3), which Propositions~\ref{lgprop}
and \ref{lgstrong} do not use. Propositions~\ref{lgtensor}(a) and \ref{lgdescent} use
(b$'$), which goes beyond (LG)(b). Hypothesis (LG$^+$) asks for matching at
the ramified finite places. None of (LG0)--(LG8) asks for this, so
(LG$^+$) is an addition to that list.

Propositions~\ref{lgtransfer} and~\ref{lgdescent} concern unitary
representations of $L_K$ and unitary isobaric sums. Hypotheses (LG),
(LG$'$), (LG$^+$) and (LG3) say nothing about representations of $L_K$
that are not unitary. To treat sums with arbitrary exponents on the group
side we need a norm on $L$ that splits off, as for the Weil group: the
subgroup $\R_{>0}$ of the id\`ele class group is invariant under the Galois
action, hence central in each relative Weil group, and $W_F\simeq\R_{>0}\times
W_F^1$ with $W_F^1$ compact. Unlike the other hypotheses of this subsection,
(LG$^\R$) is a structural hypothesis on $L$ and is not expressed by the laws
stated below.

\phantomsection\label{scope09:norm}\textbf{Hypothesis (LG$^\R$).} For $L$, $g$ and $\ell_p$ as in the
structural part of (LG), without (a) or (b), there are a
compact Hausdorff group $L^1$ and an isomorphism of topological groups
$L\simeq\R_{>0}\times L^1$ whose first component
$\|\cdot\|\colon L\to\R_{>0}$ satisfies
\[
 \|\ell_p(u,c)\|=|u|\qquad(u\in W_{\Q_p},\ c\in SU(2))
\]
for every prime $p$. Given $\ell_\infty$ as in (LG$^+$), we write
\phantomsection\label{scope09:infty}(LG$^\R_\infty$) for the additional condition
\[
 \|\ell_\infty(u)\|=|u|\qquad(u\in W_\R).
\]
Here $|\cdot|$ is the norm
character: on $W_{\Q_p}$ it corresponds to $|\cdot|_p$, so that
$|\Phi_p|=p^{-1}$; on $W_\R$ it is $|z|_\C=z\bar z$ on $\C^\times$ and
$|j|=1$.

Thus $\|\cdot\|$ is a continuous homomorphism. Write $\theta(r)\in L$ for the
element corresponding to $(r,1)$, for $r>0$; so $\theta\colon\R_{>0}\to L$ is a
continuous homomorphism with $\|\theta(r)\|=r$. Write $L^1_K=L_K\cap\ker\|\cdot\|$,
the subgroup of $L_K$ corresponding to $L_K\cap(\{1\}\times L^1)$.
For $x\in\R$ and a representation $\tau$ of $L_K$, write
$\|\cdot\|^x\otimes\tau$ for $h\mapsto\|h\|^x\tau(h)$.

\begin{lem}\label{lgnormloc}
Let $L$ satisfy (LG$^\R$), and let $K\subset\bar\Q$ be a number field.
\begin{enumerate}
\item[(i)] Each $\theta(r)$ is central in $L$ and lies in $\ker g$, hence in
$L_K$. The group $L^1_K$ is compact and open in $L^1$, and every $h\in L_K$
is $\theta(\|h\|)h_1$ with $h_1\in L^1_K$.
\item[(ii)] For every finite place $w$ of $K$ and every valid $y$,
$\|\cdot\|\circ\ell_{w,y}$ is the norm character $|\cdot|_{K_w}$ of $W_{K_w}$ on
the first factor and is trivial on $SU(2)$. Given $\ell_\infty$ satisfying
(LG$^\R_\infty$), the same holds at the infinite places, with $W_{K_w}$ alone.
\item[(iii)] Let $L$ satisfy (LG$^+$) and (LG3). Then the character $\nu_t$ of
Proposition~\ref{lgglobal}(i) is $\|\cdot\|^{-it}$ restricted to $L_k$.
\end{enumerate}
\end{lem}
\begin{proof}
(i) The element $(r,1)$ is central in $\R_{>0}\times L^1$. The image of
$r\mapsto\theta(r)$ is connected and contains $1$, and $g$ is continuous with
values in the totally disconnected group $G_\Q$. So $g(\theta(r))=1$ and
$\theta(r)\in L_K$. Since $G_K$ is open in $G_\Q$, $L_K$ is open in $L$, so
$L_K\cap(\{1\}\times L^1)$ is an open, hence closed, subgroup of the compact
group $L^1$, and it is compact. For $h\in L_K$ put $h_1=\theta(\|h\|)^{-1}h$. It
lies in $L_K$, and $\|h_1\|=1$, so $h_1\in L^1_K$.

(ii) The target $\R_{>0}$ is commutative, so
$\|y^{-1}\ell_p(u,c)y\|=\|\ell_p(u,c)\|=|u|$. For $u$ in
$W_{K_w}\subset W_{\Q_p}$, with the embedding induced by $y$, the norm
character of $W_{\Q_p}$ restricts to that of $W_{K_w}$, because restriction
corresponds to composition with the norm and
$|\Nm_{K_w/\Q_p}a|_p=|a|_{K_w}$. At an infinite place the same argument
applies to $\ell_\infty$: at a complex place $W_{K_w}=\C^\times\subset W_\R$,
where the norm is $|z|_\C$, and at a real place $W_{K_w}=W_\R$.

(iii) By (ii), $\|\cdot\|^{-it}\circ\ell_{v,y}$ corresponds to $\nr{-it}$ on
$k_v^\times$ at every finite place $v$ of $k$. It is a continuous unitary
character of $L_k$, so it is $\nu_t$ by the uniqueness in
Proposition~\ref{lgglobal}(i), which uses only (LG3). Under (LG$^\R$) alone,
$\|\cdot\|^{-it}$ thus gives a character with the property of
Proposition~\ref{lgglobal}(i), without (a$^+$).
\end{proof}

We extend the terms of (LG) to representations that need not be unitary.
Let $\tau\colon L_K\to\GL_n(\C)$ be continuous. Call $\tau$ unramified at a
finite place $w$ if $\tau\circ\ell_{w,y}$ is trivial on inertia and on
$SU(2)$, and then write $a_w(\tau)$ for the eigenvalues of
$\tau(\ell_{w,y}(\Phi_w))$. The argument given in (LG) shows that this does
not depend on $y$ up to conjugacy; it does not use unitarity. Let $B$ be an
isobaric sum over $K$, with arbitrary exponents. \phantomsection\label{scope09:attachreal}Say that $\tau$ is
\emph{attached} to $B$ if $\tau$ is unramified at almost all finite $w$ and
$a_w(\tau)$ is the Satake multiset of $B_w$ at almost all $w$. Given
$\ell_\infty$, say that a semisimple $\tau$ is \emph{compatible} with $B$ if,
at every place $w$ of $K$ and for every valid $y$, $\tau\circ\ell_{w,y}$ is
isomorphic to the restriction of the parameter $\phi_w(B)$ of $B_w$ to
$W_{K_w}\times SU(2)$ (to $W_{K_w}$ if $w$ is infinite). By
Lemma~\ref{chardet} and the holomorphic extension of the $SU(2)$ factor,
this restriction determines $\phi_w(B)$. For unitary $\tau$ these are the
notions fixed after (LG3). A compatible representation is attached, since
$\phi_w(B)$ is unramified at almost all $w$.

Write an isobaric sum $B$ over $K$ as $B=\sum_xB_x\nr{x}$, where $B_x$ is the
unitary sum of those $\sigma$ for which $\sigma\nr{x}$ is a constituent of
$B$. This decomposition is unique, since the exponent of a cusp is
intrinsic. Only finitely many $B_x$ are nonzero.

\begin{lem}\label{lgsplit}
Fix $L$ satisfying (LG$^\R$). Let $K\subset\bar\Q$ be a number field and
$\tau\colon L_K\to\GL(V)$ a continuous representation on a
finite-dimensional complex space $V$.
\begin{enumerate}
\item[(i)] Let $\tau$ be semisimple. For $x\in\R$ let $V_x$ be the sum of the
eigenspaces of $\tau(\theta(e))$ whose eigenvalue has absolute value $e^x$. Then
$\tau(\theta(e))$ is diagonalizable, $V=\bigoplus_xV_x$, each $V_x$ is stable under
$L_K$, and
\[
 \tau_x(h)=\|h\|^{-x}\,\tau(h)|_{V_x}\qquad(h\in L_K)
\]
is a continuous representation of $L_K$ on $V_x$ which is unitary for a
suitable inner product. Thus $\tau=\bigoplus_x\|\cdot\|^x\otimes\tau_x$.
\item[(ii)] Let $K\subset K'\subset\bar\Q$ with $K'$ a number field, and
suppose that $\tau|_{L_{K'}}$ is semisimple. Then $\tau$ is semisimple, the
spaces $V_x$ for $\tau$ and for $\tau|_{L_{K'}}$ coincide, and
$(\tau|_{L_{K'}})_x=\tau_x|_{L_{K'}}$.
\item[(iii)] Conversely, if $V=\bigoplus_xV_x$ with finitely many $V_x\neq0$,
and $\tau_x$ are continuous unitary representations of $L_K$ on $V_x$, then
$\bigoplus_x\|\cdot\|^x\otimes\tau_x$ is continuous and semisimple, and (i)
recovers the $V_x$ and the $\tau_x$.
\end{enumerate}
\end{lem}
\begin{proof}
(i) Write $V=\bigoplus_jW_j$ with $W_j$ irreducible. Each $\theta(r)$ is central
in $L_K$ by Lemma~\ref{lgnormloc}(i), so by Schur's lemma it acts on $W_j$ by
a scalar $\chi_j(r)$. The map $\chi_j\colon\R_{>0}\to\C^\times$ is a continuous
homomorphism, so $\chi_j(r)=r^{s_j}$ for a unique $s_j\in\C$. Hence $\tau(\theta(e))$
acts on $W_j$ by $e^{s_j}$, it is diagonalizable, and
$V_x=\bigoplus_{\Re s_j=x}W_j$. This is stable under $L_K$, and $V=\bigoplus_xV_x$.
The map $\tau_x$ is a continuous representation because $\|\cdot\|$ is a
continuous homomorphism. On each $W_j\subset V_x$ choose an inner product
invariant under the compact group $L^1_K$, by averaging over its Haar
measure, and take the orthogonal sum of these on $V_x$. For $h\in L_K$
write $h=\theta(r)h_1$ as in Lemma~\ref{lgnormloc}(i), with $r=\|h\|$. Then
$\tau_x(h)|_{W_j}=r^{s_j-x}\tau(h_1)|_{W_j}$, a unitary operator, because
$|r^{s_j-x}|=1$.

(ii) Each $\theta(r)$ lies in $L_{K'}$ by Lemma~\ref{lgnormloc}(i). By (i) for
$\tau|_{L_{K'}}$, $V$ is the direct sum of subspaces $V^s$ on which every $\theta(r)$
acts by $r^s$. Each $V^s$ is stable under $L_K$, as $\theta(r)$ is central. On $V^s$
the elements $\theta(r)$ act by scalars, so a subspace of $V^s$ is stable under
$L_K=\theta(\R_{>0})L^1_K$ if and only if it is stable under $L^1_K$. The compact
group $L^1_K$ preserves an inner product on $V^s$, so orthogonal complements
show that $V^s$ is semisimple, and hence so is $V$. The spaces $V_x$ are
defined by the operator $\tau(\theta(e))$, which is the same for $\tau$ and for
$\tau|_{L_{K'}}$. The norm on $L_{K'}$ is the restriction of the norm on
$L_K$, which gives the last assertion.

(iii) The sum is continuous, and it is semisimple because each $\tau_x$ is
unitary, hence semisimple, and twisting by a character preserves
semisimplicity. The element $\theta(e)$ acts on $V_x$ by $e^x\tau_x(\theta(e))$. As
$\tau_x(\theta(e))$ is unitary, it is diagonalizable with eigenvalues of absolute
value one. So $V_x$ is the subspace of (i), and $\tau_x$ is recovered.
\end{proof}

\begin{lem}\label{lgsplitpar}
Let $L$ satisfy (LG$^\R$) and let $K\subset\bar\Q$ be a number field, $B=\sum_xB_x\nr{x}$
an isobaric sum over $K$, and $\tau$ a continuous semisimple representation
of $L_K$, with $\tau=\bigoplus_x\|\cdot\|^x\otimes\tau_x$ as in
Lemma~\ref{lgsplit}(i).
\begin{enumerate}
\item[(i)] Let $L$ satisfy (LG)(a). Then $\tau$ is attached to $B$ if and only if
$\tau_x$ is attached to $B_x$ for every $x$.
\item[(ii)] Given $\ell_\infty$ satisfying (LG$^\R_\infty$), if $\tau_x$ is
compatible with $B_x$ for every $x$, then $\tau$ is compatible with $B$.
\item[(iii)] Let $L$ satisfy (LG)(a), and let $k\subset K$ and $A=\sum_xA_x\nr{x}$ an
isobaric sum over $k$. Then $B$ is a weak realization of $\res_{K/k}A$ if and
only if $B_x$ is a weak realization of $\res_{K/k}A_x$ for every $x$.
\end{enumerate}
\end{lem}
\begin{proof}
Let $w$ be a finite place and $y$ valid for $w$. By
Lemma~\ref{lgnormloc}(ii),
\[
 \tau\circ\ell_{w,y}=\bigoplus_x|\cdot|_{K_w}^x\otimes(\tau_x\circ\ell_{w,y}),
\]
with $|\cdot|_{K_w}$ trivial on inertia and on $SU(2)$. So $\tau$ is unramified
at $w$ if and only if every $\tau_x$ is, and then, as $|\Phi_w|_{K_w}=q_w^{-1}$,
\[
 a_w(\tau)=\bigsqcup_xq_w^{-x}a_w(\tau_x),
\]
where the elements of $a_w(\tau_x)$ have absolute value one, $\tau_x$ being
unitary. Likewise the Satake multiset of $B_w$ is the union over $x$ of
$q_w^{-x}$ times that of $B_{x,w}$, at every $w$ where $B$ is unramified.
If (LG)(a) holds, which is assumed in (i) and (iii), then, applied to the unitary cusps in the $B_x$ as in the proof of
Lemma~\ref{lgunit}, it shows that the Satake parameters of every
$B_{x,w}$ have absolute value one at almost all $w$.

(i) At almost all $w$ all the above applies. Since $q_w>1$, the numbers
$q_w^{-x}$ are distinct for distinct $x$. So two multisets of the above form
agree if and only if, for each $x$, their elements of absolute value $q_w^{-x}$
agree. Hence $a_w(\tau)$ is the Satake multiset of $B_w$ if and only if
$a_w(\tau_x)$ is that of $B_{x,w}$ for every $x$.

(ii) The parameter of $\sigma\nr{x}$ at $w$ is $\phi_w(\sigma)\otimes|\cdot|_{K_w}^x$,
and parameters of sums are direct sums. By the display above, and its
analogue at infinite places, $\tau\circ\ell_{w,y}$ is then isomorphic to the
restriction of $\bigoplus_x\phi_w(B_x)\otimes|\cdot|^x_{K_w}=\phi_w(B)$.

(iii) Let $w\mid v$ with $A_v$ and $B_w$ unramified and $v$ outside a finite set
chosen as above for the $A_x$ and $B_x$. By \eqref{pol} the formal restriction
has Satake multiset $\{a^{f_w}\}$, $a$ running over that of $A_v$. A Satake
parameter of $A_v$ is $q_v^{-x}b$ with $b$ one of $A_{x,v}$, and
$(q_v^{-x}b)^{f_w}=q_w^{-x}b^{f_w}$ with $|b^{f_w}|=1$. Comparing elements of
absolute value $q_w^{-x}$, as in (i), gives the assertion.
\end{proof}

\begin{prop}\label{lgextension}
Let $k\subset K\subset\bar\Q$ be number fields, $B$ an isobaric sum of rank
$n$ over $K$ with arbitrary real exponents, and $\tau\colon L_K\to\GL_n(\C)$ a
continuous semisimple representation attached to $B$.
\begin{enumerate}
\item[(i)] Let $L$ satisfy (LG)(a), (LG3) and (LG$^\R$). If $B$ is a weak realization
of $\res_{K/k}A$ for some isobaric sum $A$ over $k$, in particular if $B$ is
the strong restriction of $A$, then there is a continuous homomorphism
$\rho\colon L_k\to\GL_n(\C)$ with $\rho|_{L_K}=\tau$.
\item[(ii)] Let $L$ satisfy (LG$'$) and (LG$^\R$). Let $\rho\colon L_k\to\GL_n(\C)$ be
continuous with $\rho|_{L_K}=\tau$. Then $\rho$ is semisimple, and there is an
isobaric sum $A$ over $k$ to which $\rho$ is attached and whose strong
restriction to $K$ is $B$.
\item[(iii)] Let $L$ satisfy (LG$^+$), (LG$^\R$) and (LG$^\R_\infty$), and let $\tau$ be
compatible with $B$. Let $\rho\colon L_k\to\GL_n(\C)$ be continuous with
$\rho|_{L_K}=\tau$. Then there is an isobaric sum $A$ over $k$ with $\rho$
compatible with $A$. For every such $A$, $B$ is the strong restriction of $A$.
\end{enumerate}
Consequently:
\begin{enumerate}
\item[(iv)] under (LG$'$), (LG3) and (LG$^\R$), $B$ is the strong restriction
of an isobaric sum over $k$ if and only if there is a continuous
$\rho\colon L_k\to\GL_n(\C)$ with $\rho|_{L_K}=\tau$, and every such $\rho$ is
semisimple and attached to some $A$ whose strong restriction is $B$;
\item[(v)] if (LG$^+$), (LG$^\R$) and (LG$^\R_\infty$) hold, without (LG3), and $\tau$ is
compatible with $B$, then every such $\rho$ is compatible with some $A$ whose
strong restriction is $B$.
\end{enumerate}
\end{prop}
\begin{proof}
In each part (LG)(a) holds; in (ii)--(v) because (LG$'$) and
(LG$^+$) contain (LG). Write $\tau=\bigoplus_x\|\cdot\|^x\otimes\tau_x$ on
$\C^n=\bigoplus_xV_x$, as in Lemma~\ref{lgsplit}(i), and $B=\sum_xB_x\nr{x}$. Let $X\subset\R$ be the finite
set of exponents occurring in $B$, in $\tau$, or in the sum $A$ of (i).
Each $B_x$ is unitary, and Lemma~\ref{lgsplitpar}(i) shows that $\tau_x$ is attached to $B_x$ for every
$x$. In particular $\dim V_x=\rk B_x$.

(i) Write $A=\sum_xA_x\nr{x}$. By Lemma~\ref{lgsplitpar}(iii), $B_x$ is a weak
realization of $\res_{K/k}A_x$ for every $x\in X$. Fix on $V_x$ an inner product
for which $\tau_x$ is unitary, and identify $V_x$ with $\C^{\dim V_x}$ through an
orthonormal basis. The converse part of Proposition~\ref{lgdescent}(i),
applied to $B_x$, $r=\tau_x$ and $A_x$, gives a continuous unitary
representation $\rho_x$ of $L_k$ on $V_x$ with $\rho_x|_{L_K}=\tau_x$; for
$V_x=0$ take $\rho_x=0$. Put
\[
 \rho(h)=\bigoplus_{x\in X}\|h\|^x\rho_x(h)\qquad(h\in L_k).
\]
This is a continuous homomorphism $L_k\to\GL_n(\C)$, and for $h\in L_K$ it
equals $\bigoplus_x\|h\|^x\tau_x(h)=\tau(h)$.

(ii) By Lemma~\ref{lgsplit}(ii), applied to $\rho$ and the extension $K/k$,
$\rho$ is semisimple, its spaces $V_x$ are those of $\tau$, and
$\rho_x|_{L_K}=\tau_x$. Each $\rho_x$ is unitary for a suitable inner product.
By the forward part of Proposition~\ref{lgdescent}(i), applied to $B_x$,
$r=\tau_x$ and $\rho_x$, there is an isobaric sum $A_x$ over $k$ to which $\rho_x$
is attached, and $B_x$ is a weak realization of $\res_{K/k}A_x$. The Satake
parameters of $A_x$ at almost all places are eigenvalues of unitary
matrices, so $A_x$ is unitary by Lemma~\ref{lgunit}. Put $A=\sum_xA_x\nr{x}$.
By Lemma~\ref{lgsplitpar}(i) over $k$, $\rho$ is attached to $A$, and by
Lemma~\ref{lgsplitpar}(iii), $B$ is a weak realization of $\res_{K/k}A$. Under
(LG), Proposition~\ref{lgprop} and Theorem~\ref{singlethm} give a strong
realization $B'$ of $\res_{K/k}A$, for every exponent set. It agrees with $B$
at almost all places, so $B'=B$ by Lemma~\ref{pole}.

(iii) Since $\tau$ is compatible with $B$, it is attached to $B$, so each
$\tau_x$ is attached to $B_x$, as shown above. By Lemma~\ref{lgsplit}(ii),
applied to $\rho$ and the extension $K/k$, $\rho$ is semisimple, its spaces
$V_x$ are those of $\tau$, and $\rho_x|_{L_K}=\tau_x$, unitary for a suitable
inner product. Since $\tau_x$ is unramified at almost all places of $K$, the
argument in the proof of Proposition~\ref{lgdescent}(i) shows that $\rho_x$ is
unramified at almost all places of $k$. Take $A_x$ as in (b$^+$) over $k$ for $\rho_x$, so that $\rho_x$ is
compatible with $A_x$. Its Satake parameters at almost all places are
eigenvalues of unitary matrices, so $A_x$ is unitary by Lemma~\ref{lgunit}.
Put $A=\sum_xA_x\nr{x}$. Then $\rho=\bigoplus_x\|\cdot\|^x\otimes\rho_x$ is
compatible with $A$ by Lemma~\ref{lgsplitpar}(ii) over $k$.

Now let $A$ be any isobaric sum over $k$ with $\rho$ compatible with $A$. Let
$w$ be a place of $K$ over the place $v$ of $k$, and $y$ valid for $w$. Then
$y$ is valid for $v$, and $\ell_{w,y}$ is the restriction of $\ell_{v,y}$ to
$W_{K_w}\times SU(2)$ (or $W_{K_w}$), as in Step~2 of the proof of
Proposition~\ref{lgstrong}. Hence
\[
 \tau\circ\ell_{w,y}=\rho|_{L_K}\circ\ell_{w,y}
 =\Res^{W_{k_v}}_{W_{K_w}}(\rho\circ\ell_{v,y})
 \simeq\Res^{W_{k_v}}_{W_{K_w}}\phi_v(A),
\]
the restriction being taken on $W_{K_w}\times SU(2)$ at finite places. Since
$\tau$ is compatible with $B$, the left side is also isomorphic to the
restriction of $\phi_w(B)$. Restriction to $W_{K_w}$ commutes with the
holomorphic extension of the $SU(2)$ factor, and the restriction of a
Frobenius-semisimple parameter to the subgroup $W_{K_w}$ of finite index is
again Frobenius-semisimple. So by Lemma~\ref{chardet} and \eqref{loc}
$\phi_w(B)\simeq(\res_{K/k}A)_w$ at every place $w$ of $K$. Thus $B$ is a strong
realization of $\res_{K/k}A$. This step uses neither Theorem~\ref{singlethm}
nor (LG3), nor (LG$^\R$).

(iv) The forward implication is (i), applied to a sum $A$ whose strong
restriction is $B$. The converse and the last assertion are (ii).

(v) This is (iii).
\end{proof}

Part (i) uses (LG)(a), (LG3) and (LG$^\R$) without $\ell_\infty$. It needs only
that $\tau$ be attached to $B$ and that $B$ be a weak realization of
$\res_{K/k}A$. Part (ii) uses (b$'$) over $k$, (LG)(a) through
Lemma~\ref{lgunit}, Proposition~\ref{lgprop}, Theorem~\ref{singlethm} and
Lemma~\ref{pole}, but not (LG3). So the equivalence (iv), for $\tau$ merely
attached to $B$, needs neither $\ell_\infty$ nor (LG$^+$). Part (iii), and
hence (v), uses (b$^+$) over $k$, (LG)(a) through Lemmas~\ref{lgunit} and~\ref{lgsplitpar}, which
makes the $A_x$ unitary so that $A=\sum_xA_x\nr{x}$ is the decomposition of
$A$ by exponents, and (LG$^\R_\infty$). It uses neither (LG3) nor
Theorem~\ref{singlethm}. Hypothesis (LG$^\R$) enters only through the
norm $\|\cdot\|$ and Lemmas~\ref{lgnormloc} and~\ref{lgsplit}. These use the following of its
consequences: a continuous homomorphism $\|\cdot\|\colon L\to\R_{>0}$, normalized
on the local maps; a continuous homomorphism $\theta\colon\R_{>0}\to L$ with
central image and $\|\theta(r)\|=r$, whose image then lies in $\ker g$ by
connectedness; and the fact that every continuous finite-dimensional
representation of $L^1_K=L_K\cap\ker\|\cdot\|$ preserves an inner product. Any hypothesis supplying these may replace
(LG$^\R$). We do not know whether the conclusion of
Proposition~\ref{lgextension} can fail without some such hypothesis. The
proof needs it to reduce to unitary representations, about which alone the
other hypotheses speak.

As after Proposition~\ref{lgdescent}, the sum $A$ in (ii) and (iii) is not
unique. Different extensions of $\tau$, for instance $\rho$ and
$\rho\otimes\eta$ for a character $\eta$ of $L_k$ trivial on $L_K$, give in
general different sums. For unitary $B$ and unitary $\tau$, all
$x\neq0$ pieces vanish, and Proposition~\ref{lgextension} reduces to
Proposition~\ref{lgdescent}, with three differences: in (ii) and (iii) the
extension $\rho$ is an arbitrary continuous representation, not assumed
unitary; (iii) does not use (LG3); and (iii) shows that every $A$ with which
$\rho$ is compatible has strong restriction $B$.

\paragraph{Laws for a trace correspondence.}
A global group can also be formulated by laws on a trace correspondence
between characters of a group and Satake systems. We state such laws
below. With the structural data $L$, $g$, $\ell_p$ (and $\ell_\infty$)
fixed as in this subsection, they give sufficient conditions for the
hypotheses (LG), (LG$'$), (LG$^+$) and (LG3) (Proposition~\ref{lglaws}).
Conversely (LG3), (U) and (Gd) give (Un$'$). Hypothesis (LG$^\R$) is a
structural hypothesis on $L$ and is not expressed by the laws. We fix the class
$\mathcal A$ in (Ar), state (Eq)
by its differences from (Eq$^+$), and combine compatibility with the
classical local correspondence in (W). All laws in a given statement refer to
the same relation $\mathcal T_K$. We then record which of (LG), (LG$'$), (LG3) and
(LG$^+$) they imply.

The adaptation is as follows:
\begin{itemize}
\item the group attached to a number field $K$ is our $L_K$, with the
homomorphism $g|_{L_K}\colon L_K\to G_K$;
\item the local map at a place $w$ of $K$ is our $\ell_{w,x_w}$, for a fixed
valid $x_w$;
\item the Frobenius elements are $F_w=\ell_{w,x_w}(\Phi_w)$;
\item the classical local parameter of an isobaric sum $Y$ at $w$ is written
$\phi_w(Y)$, and places of $K$ are written $w$ throughout.
\end{itemize}
The laws are meant for a single group over $\Q$: a surjection
$g\colon L\to G_\Q$, local maps at the places of $\Q$, and the laws for
$L_K=g^{-1}(G_K)$ for every number field $K$. Accordingly the data below are
derived from $L$, $g$, $\ell_p$ (and $\ell_\infty$) for every $K$ at once.
The laws (Sg), (Inf) and (W) are required for every valid base point $x$,
not only for the fixed $x_w$; a change of base point conjugates $j_w$ by an
element of $L_K$ and transports it by an element of $W_{\Q_p}$ or $W_\R$. At
a finite place this changes the embedding of $K_w$, and at a complex place
it may replace the embedding by its conjugate.

Fix $L$, $g$ and $\ell_p$ as in (LG), and $\ell_\infty$ as in (LG$^+$)
whenever archimedean places occur. For each number field $K\subset\bar\Q$
and each place $w$ of $K$ fix a valid $x_w$, and put
\begin{equation}\label{lgldata}
 j_w=\ell_{w,x_w},\qquad F_w=\ell_{w,x_w}(\Phi_w)\quad(w\text{ finite}).
\end{equation}

The laws use the following terms.
\begin{itemize}
\item A \emph{character} of $L_K$ is the trace of a continuous homomorphism
$L_K\to U(d)$, for some $d$.
\item A \emph{Satake system} $\gamma$ of $K$ is a finite multiset $\gamma_w$ of complex
numbers at every finite place $w$, with
$L_w(s,\gamma)=\prod_{\alpha\in\gamma_w}(1-\alpha q_w^{-s})^{-1}$, together with a finite multiset
$\mu(\gamma)$ of complex numbers.
\item The \emph{system} of a unitary isobaric sum $Y$ of $\GL_n(\A_K)$ consists of
the multisets of $\alpha$ with $L_w(s,Y_w)=\prod(1-\alpha q_w^{-s})^{-1}$ at every finite $w$,
together with the multiset of archimedean shifts $\mu$ with
$L_\infty(s,Y)=\prod_\mu\Gamma_\R(s+\mu)$. A Satake system is
\emph{automorphic} if it is the system of such a $Y$. By Lemma~\ref{pole}
an automorphic system $\gamma$ determines $Y$; write $Y_\gamma$ for it.
\item For a continuous $\rho\colon L_K\to U(d)$, the \emph{unramified parameter} of $\rho$
at $w$ is the multiset of eigenvalues of $\rho(F_w)$.
\item A finite place $w$ is \emph{good} for $\rho$ if $\rho\circ j_w$ is trivial on
$I_w\times SU(2)$, that is, if $\rho$ is unramified at $w$ in the sense of (LG).
At a good place the unramified parameter is $a_w(\rho)$.
\item ``Attached'' has the meaning fixed after (LG3).
\end{itemize}
Equivalently, one may define attachment as follows: $\rho$ is attached
to $Y$ if
$\tr\rho(j_w(\Phi_w^m i,c))=\sum_{\alpha}\alpha^m$, with the sum over the Satake multiset of $Y_w$,
for almost all $w$, all $m\ge0$, $i\in I_w$ and $c\in SU(2)$. The two notions
agree. For $m=0$ the identity says that the unitary matrices
$\rho(j_w(i,c))$ have trace $d=n$, so they are the identity. Then the power
sums determine the eigenvalues of $\rho(j_w(\Phi_w))$. The converse is immediate.

Let $\mathcal T_K$ be a relation between characters of $L_K$ and Satake systems
of $K$; in this paragraph $\mathcal T_K$ has no other meaning. The laws and
Proposition~\ref{lglaws} below are stated for an arbitrary $\mathcal T_K$. The
intended relation is the following: $\mathcal T_K(\varphi,\gamma)$
holds when $\gamma$ is an automorphic Satake system and $\varphi=\tr\rho$ for a
continuous unitary $\rho$ of $L_K$ such that $\gamma_w$ is the eigenvalue multiset
of $\rho(F_w)$ at almost all $w$. For this relation (C$'$) holds by definition, and
(U) holds because the eigenvalue multiset of $\rho(F_w)$ is determined by the
values $\tr\rho(F_w^m)$, $m\ge0$, hence depends only on the character
(alternatively, two unitary representations with the same character are
isomorphic by Lemma~\ref{chardet}).
The reciprocity and structural laws are:
\begin{enumerate}
\item[(C)] every character $\varphi$ of $L_K$ satisfies $\mathcal T_K(\varphi,\gamma)$ for some $\gamma$;
\item[(C$'$)] every $\gamma$ with $\mathcal T_K(\varphi,\gamma)$ for some $\varphi$ is automorphic;
\item[(A)] every automorphic system $\gamma$ satisfies $\mathcal T_K(\varphi,\gamma)$ for some character
$\varphi$ of $L_K$;
\item[(U)] if $\varphi$ is the character of $\rho$ and $\mathcal T_K(\varphi,\gamma)$, then at almost all
places the unramified parameter of $\rho$ is $\gamma_w$;
\item[(Un$'$)] if $\mathcal T_K(\varphi,\gamma)$, $\mathcal T_K(\psi,\delta)$ and $\gamma_w=\delta_w$ for almost all $w$, then
$\varphi=\psi$;
\item[(G)] for every finite $w$ there is $x\in G_K$ with $g(j_w(u,c))=xux^{-1}$ for all
$(u,c)\in W_{K_w}\times SU(2)$, where $W_{K_w}\subset G_K$ through a fixed prolongation of $w$;
for every real $w$, $g(j_w(j))$ is a complex conjugation at $w$;
\item[(Fr)] for almost all finite $w$, $F_w$ is conjugate in $L_K$ to $j_w(\Phi_w,1)$;
\item[(Gd)] for every continuous unitary $\rho$ of $L_K$, almost all finite places are
good for $\rho$.
\end{enumerate}
For a continuous unitary $\rho$ of $L_K$ and finite $w$, write
$\rho\circ j_w=\bigoplus_{j\ge0}U_{w,j}\boxtimes\operatorname{Sym}^j(\C^2)$ on $W_{K_w}\times SU(2)$. Put
\[
 P_w(\rho,T)=\prod_j\det\bigl(1-Tq_w^{-j/2}U_{w,j}(\Phi_w)\bigm| U_{w,j}^{I_w}\bigr),
\]
and, for a finite multiset $M$, $S_M(t)=\sum_{\mu\in M}\exp(i\pi\Re\mu+2it\Im\mu)$.
The functional-equation law and the infinitesimal law are:
\begin{enumerate}
\item[(Eq$^+$)] for every continuous unitary $\rho$ of $L_K$:
\begin{itemize}
\item at every finite place the polynomial $P_w=P_w(\rho,T)$ has all its
reciprocal roots of the form $\alpha q_w^{-j/2}$ with $|\alpha|=1$ and $j\ge0$;
\item there are a finite multiset $M_\rho$ with $\Re\mu\ge0$, a constant $C>0$, a
finite multiset $\{\tau\}\subset\R$, and an entire function $\Lambda_\rho$ with
$\Lambda_\rho(s)=\eta\overline{\Lambda_\rho(1-\bar s)}$, $|\eta|=1$, such that for $\Re s>1$
\[
 \prod_{w<\infty}P_w(q_w^{-s})^{-1}=\frac{\Lambda_\rho(s)}{C^{s/2}\prod_{\mu\in M_\rho}\Gamma_\R(s+\mu)\prod_\tau(s-i\tau)(s-1-i\tau)};
\]
\item (Sg) holds for this $M_\rho$;
\item the zero clause holds: $\Lambda_\rho(s)=0$ implies $\Re s=\tfrac12$;
\end{itemize}
\item[(Sg)] for every $\rho$ as in (Eq), with its $M_\rho$, $\displaystyle\sum_{w\ \mathrm{real}}\tr\rho\bigl(j_w(je^t)\bigr)=S_{M_\rho}(t)$ for $t\in\R$;
\item[(Inf)] if $\rho$ is attached to $Y$, then for every archimedean place $w$
\[
 \tr\rho\bigl(j_w(e^\zeta)\bigr)=\sum_z e^{z\zeta-\bar z\bar\zeta}\qquad(\zeta\in\C),
\]
where $z=x+k/2$ runs over the multiset attached to the characters
$u\mapsto(u/|u|)^k|u|^{2x}$ of $\phi_w(Y)|_{\C^\times}$.
\end{enumerate}
Here $\Gamma_\R(s)=\pi^{-s/2}\Gamma(s/2)$.

The root clause of (Eq$^+$) holds automatically, since the blocks $U_{w,j}$ of a
unitary $\rho\circ j_w$ are unitary. A weaker form of the law is also used:
\begin{enumerate}
\item[(Eq)] the same for every $\rho$ for which almost all finite places are good,
with the following changes:
\begin{itemize}
\item an exponential $e^{a+bs}$ in place of $C^{s/2}$;
\item no polar factors;
\item $\Lambda_\rho$ only nonzero meromorphic;
\item $\epsilon\ne0$ in place of $\eta$;
\item $\Re\mu>-\tfrac12$;
\item no root clause, no zero clause, and (Sg) stated separately.
\end{itemize}
\end{enumerate}
(Eq$^+$) implies (Eq) for good $\rho$: take $e^{a+bs}=C^{s/2}$ and cancel the polar
factors, which are carried to themselves by $s\mapsto1-\bar s$ followed by
conjugation.

We take for $\mathcal A$ the class of unitary cuspidal $Y$ whose archimedean
parameters $\phi_w(Y)$ are trivial on $\C^\times$ at every archimedean place $w$
of $K$. By Lemma~\ref{archemb} this is the same as archimedean
infinitesimal character zero relative to every embedding (each $\lambda_\tau(Y)$ the multiset
of $n$ zeros). The word ``unitary'' is automatic here. Indeed a cusp is $\pi|\det|^x$ with $\pi$ unitary and
$x$ real. Since the central character of $\pi$ is unitary, $|\det\phi_w(Y)(z)|=|z|^{2nx}$ for
$z\in\C^\times$, and triviality on $\C^\times$ forces $x=0$. Hence
$Y$ has a system. Here $\Phi_w\in W_{K_w}\subset G_K$, through the fixed prolongation of $w$.
The finiteness law is
\begin{enumerate}
\item[(Ar)] \phantomsection\label{scope09:art}for every $Y\in\mathcal A$ with system $\gamma$ there is a continuous
$r\colon G_K\to\GL_n(\C)$ with finite image such that $\gamma_w$ is the multiset of eigenvalues
of $r(\Phi_w)$ for almost all $w$.
\end{enumerate}
Given (C), (U) and (Un$'$), (Ar) implies that every representation
of $L_K$ attached to such a cuspidal $Y$ has finite image and factors
through $g$: $r\circ g$ is attached to $Y$ by
Lemma~\ref{lglGFr}, and any attached $\rho$ is isomorphic to it by (LG3),
which these laws give by Proposition~\ref{lglaws}(iii). We do not claim the converse
in general: a finite-image representation of $L_K$ need not factor through
$g$ unless the laws force it. (Ar) enters only Corollary~\ref{convartin}, where it is
\cite[Theorem~61.373F]{LiuLG}.

Given a group $L$, $g$, $\ell_p$ as in (LG), the law (Ar) may be replaced by a
form that asks that attached representations be trivial on the preimage
of an open subgroup of the Galois group:
\begin{enumerate}
\item[(Ar$_0$)] for every $Y\in\mathcal A$ and every continuous unitary $\rho$ of $L_K$
attached to $Y$ there is a finite extension $M/K$ inside $\bar\Q$ with $\rho$ trivial on
$g^{-1}(G_M)$.
\end{enumerate}
Unlike (Ar), (Ar$_0$) involves the group.

\begin{lem}\label{lgarzero}
Let $L$, $g$, $\ell_p$ be as in (LG), with the data \eqref{lgldata}, and let $K$ be a
number field.
\begin{enumerate}
\item[(i)] If (A), (U), (G), (Fr) and (Gd) hold for $K$, then (Ar$_0$) implies (Ar) for $K$.
\item[(ii)] If (C), (U), (Un$'$) and (G) hold for $K$, then (Ar) implies (Ar$_0$) for $K$.
\end{enumerate}
In particular, under the laws (C), (A), (U), (Un$'$), (G), (Fr) and (Gd) for $K$, (Ar) and
(Ar$_0$) are equivalent.
\end{lem}
\begin{proof}
Since $g\colon L\to G_\Q$ is surjective and $L_K=g^{-1}(G_K)$, the restriction
$g\colon L_K\to G_K$ is surjective. By (G), $g(j_w(\Phi_w,1))$ is conjugate in $G_K$ to
$\Phi_w$, so, by (Fr), $g(F_w)$ is a Frobenius element at $w$ (for some prolongation of
$w$) for almost all finite $w$.

(i) Let $Y\in\mathcal A$ be a cusp of $\GL_n(\A_K)$ with system $\gamma$. By (A) there is a
continuous $\rho\colon L_K\to U(d)$ with $\mathcal T_K(\tr\rho,\gamma)$. As in the proof of
Proposition~\ref{lglaws}(ii), (Gd) and (U) show that $\rho$ is attached to $Y$ and that
$d=n$. By (Ar$_0$), $\rho$ is trivial on $g^{-1}(G_M)$ for some finite $M/K$. This
subgroup contains $\ker(g|_{L_K})$, and $g|_{L_K}$ is surjective, so $\rho=r\circ g$ for a
unique homomorphism $r\colon G_K\to U(n)$ trivial on $G_M$. Since $G_M$ is open of finite
index, $r$ is continuous with finite image, and it is unramified outside the
finitely many places ramified in the Galois closure of $M/K$. At almost all $w$,
therefore, $r$ is unramified at $w$, $g(F_w)$ is a Frobenius element at $w$, and the
eigenvalues of $r(\Phi_w)$, which depend only on its conjugacy class, are those of
$r(g(F_w))=\rho(F_w)$. By (U) these form $\gamma_w$ at almost all $w$. Since $U(n)\subset\GL_n(\C)$, this
is (Ar) for $Y$.

(ii) Let $\rho$ be attached to $Y\in\mathcal A$, and let $r$ be as in (Ar). Then $r$ is
conjugate to a unitary representation. Having finite image, $r$ is unramified
at almost all $w$. By the finite-place clause of (G), $r\circ g$ is then unramified
at almost all $w$, with $a_w(r\circ g)=\gamma_w$ at almost all $w$. So $r\circ g$ is attached to $Y$, as in
the paragraph before the lemma. By Proposition~\ref{lglaws}(iii), (LG3) holds for $K$,
so $\rho\simeq r\circ g$. With $M$ the fixed field of $\ker r$, a finite extension of $K$, the
representation $\rho$ is trivial on $g^{-1}(G_M)$.
\end{proof}
Only the finite-place clause of (G) is used. By Lemma~\ref{lglGFr}, (G) and (Fr) hold
for the data \eqref{lgldata}, so in (i) and (ii) they are automatic. Hence
Corollary~\ref{convartin} holds with (Ar) over $F$ replaced by (Ar$_0$) over $F$ for some
group $L$, $g$, $\ell_p$ as in (LG) satisfying (A), (U) and (Gd) over $F$.

The compatibility law, with the classical local correspondence, is
\begin{enumerate}
\item[(W)] if $\rho\colon L_K\to U(d)$ is continuous and $\mathcal T_K(\tr\rho,\gamma)$ with $\gamma$ automorphic,
then $\tr\rho\circ\ell_{w,x}=\tr\phi_w(Y_\gamma)$ on $W_{K_w}\times SU(2)$ (on $W_{K_w}$ if $w$ is
infinite), for every place $w$ of $K$ and every valid $x$.
\end{enumerate}
We also record a statement about Hecke characters alone:
\begin{enumerate}
\item[(Sep)] there is a continuous unitary character $\chi$ of $\A_K^\times/K^\times$,
unramified outside a finite set of places, whose archimedean components
are $\chi_w(y)=|y|_w^{it_w}(y/|y|)^{m_w}$, with $|\cdot|_w$ the normalized absolute value and $y/|y|$ formed with the ordinary absolute value through an embedding at $w$, with the $t_w$ pairwise distinct, $m_w=0$
at real $w$ and $m_w\neq0$ at every complex $w$.
\end{enumerate}
(Sep) is independent of $L$ and follows from the construction immediately
before Lemma~\ref{oneshift09}, which chooses pairwise distinct imaginary
norm exponents compatible with the global units. We do not use (Sep) below.

\begin{lem}\label{lglGFr}
With the data \eqref{lgldata} (and $\ell_\infty$ for the real clause of (G)),
(G) and (Fr) hold for every $K$.
\end{lem}
\begin{proof}
Let $\iota_p\colon W_{\Q_p}\to G_\Q$ be the map of (LG). Take a finite $w\mid p$, and $u\in W_{\Q_p}$
with $\ell_p(u,1)\in x_wL_Kx_w^{-1}$, which is $W_{K_w}$ for the induced embedding. Since
$g\circ\ell_p$ is $\iota_p$ on the first factor and trivial on the second,
$g(\ell_{w,x_w}(u,c))=g(x_w)^{-1}\iota_p(u)g(x_w)$. This is the inclusion of $W_{K_w}$ in $G_K$ for
the prolongation of $w$ given by the fixed embedding composed with $g(x_w)$.
Fixing that prolongation, (G) holds with $x=1$. For any other prolongation
of $w$, which is $G_K$-conjugate to this one, (G) holds with the
conjugating $x$.

For real $w$, $g(\ell_{w,x_w}(j))=g(x_w)^{-1}cg(x_w)$, with $c$ the fixed complex
conjugation. It lies in $G_K$ because $x_w$ is valid, and it is the complex
conjugation for an embedding that induces $w$. (Fr) holds by the
definition of $F_w$.
\end{proof}

\begin{prop}\label{lglaws}
Let $L$, $g$, $\ell_p$ be as in (LG), with the data \eqref{lgldata} for every number
field $K\subset\bar\Q$.
\begin{enumerate}
\item[(i)] If (C), (C$'$) and (U) hold for $K=\Q$, then (LG)(b) holds. If they
hold for every $K$, then (b$'$) holds.
\item[(ii)] If (A), (U) and (Gd) hold for every $K$, then (LG)(a) holds.
Consequently, if (C), (C$'$), (A), (U) and (Gd) hold for every $K$, then
(LG) and (LG$'$) hold.
\item[(iii)] If (C), (U) and (Un$'$) hold for $K$, then (LG3) holds for $K$.
Conversely, (LG3), (U) and (Gd) for $K$ imply (Un$'$) for $K$.
\item[(iv)] Let $\ell_\infty$ be as in (LG$^+$). If (C), (C$'$), (A), (U), (Gd) and (W) hold for
every $K$, then (LG$^+$) holds.
\end{enumerate}
\end{prop}
\begin{proof}
Two observations are used throughout. First, at a good place $w$ for $\rho$
we have $\rho(F_w)=\rho(\ell_{w,x_w}(\Phi_w))$, so the unramified parameter is $a_w(\rho)$.
Second, if $\gamma$ is the system of an isobaric sum $Y$, then $\gamma_w$ is the Satake
multiset of $Y_w$ wherever $Y_w$ is unramified, hence at almost all $w$.

(i) Let $R\colon L_K\to U(N)$ be continuous, unitary and unramified at almost all
$w$; take $K=\Q$ for (b). By (C) there is $\gamma$ with $\mathcal T_K(\tr R,\gamma)$. By (C$'$), $\gamma$
is the system of a unitary isobaric sum $\Pi$. By (U), at almost all $w$ the
eigenvalues of $R(F_w)$ form $\gamma_w$. By the two observations, at almost all $w$
these eigenvalues are $a_w(R)$, and $\gamma_w$ is the Satake multiset of $\Pi_w$. So $\Pi$
has rank $N$ and satisfies (b), respectively (b$'$).

(ii) Let $\sigma$ be a unitary cusp of $\GL_n(\A_K)$ with system $\gamma$. By (A) there is a
continuous $\rho\colon L_K\to U(d)$ with $\mathcal T_K(\tr\rho,\gamma)$. By (Gd), $\rho$ is unramified at almost
all $w$. By (U) and the two observations, $a_w(\rho)$ is the Satake multiset of
$\sigma_w$ at almost all $w$, and comparing cardinalities gives $d=n$. This is (LG)(a).
(LG) consists of the structure, (a) and (b), so the second sentence follows
from (i).

(iii) Let $\rho,\rho'$ be continuous unitary representations of $L_K$, unramified
with $a_w(\rho)=a_w(\rho')$ at almost all $w$. By (C) there are $\gamma,\delta$ with
$\mathcal T_K(\tr\rho,\gamma)$ and $\mathcal T_K(\tr\rho',\delta)$. By (U), at almost all $w$,
$\gamma_w=a_w(\rho)=a_w(\rho')=\delta_w$. By (Un$'$), $\tr\rho=\tr\rho'$. Unitary representations are
semisimple, so $\rho\simeq\rho'$ by Lemma~\ref{chardet}.

Conversely, let $\mathcal T_K(\tr\rho,\gamma)$ and $\mathcal T_K(\tr\rho',\delta)$ with $\gamma_w=\delta_w$ for almost all
$w$. By (Gd) both $\rho$ and $\rho'$ are unramified at almost all $w$, and by (U)
$a_w(\rho)=\gamma_w=\delta_w=a_w(\rho')$ there. By (LG3), $\rho\simeq\rho'$, so $\tr\rho=\tr\rho'$.

(iv) By (ii), (LG) holds.

For (a$^+$), let $\sigma$ be a unitary cusp with system $\gamma$, and let $\rho$ be as in
the proof of (ii). Then $Y_\gamma=\sigma$, and (W) gives $\tr\rho\circ\ell_{w,x}=\tr\phi_w(\sigma)$ at every
place $w$ and every valid $x$. The representation $\rho\circ\ell_{w,x}$ is unitary,
hence semisimple, and at finite $w$ it defines a Frobenius-semisimple
parameter, as explained after (LG$^+$). So Lemma~\ref{chardet} gives
$\rho\circ\ell_{w,x}\simeq\phi_w(\sigma)$.

For (b$^+$), let $R$ be as in (i) and $\Pi$ the sum constructed there, so that
$\Pi=Y_\gamma$. Then (W) and Lemma~\ref{chardet} give $R\circ\ell_{w,x}\simeq\phi_w(\Pi)$ at every
place.
\end{proof}

\paragraph{What the proposition uses.}
Proposition~\ref{lglaws} uses only the laws named in it, the structure of (LG),
and Lemmas~\ref{pole} and~\ref{chardet}. It uses none of (Eq$^+$), (Eq), (Sg),
(Inf), (Ar) or (Sep). Hence:
\begin{itemize}
\item the results of this subsection that rest on (LG), (LG$'$) and (LG3)
need only (C), (C$'$), (A), (U), (Gd) and (Un$'$);
\item those that rest on (LG$^+$) need, in addition, (W);
\item Proposition~\ref{lgextension} and Lemmas~\ref{lgnormloc},
\ref{lgsplit} and~\ref{lgsplitpar} need in addition (LG$^\R$), and, where
$\ell_\infty$ occurs, (LG$^\R_\infty$), which the laws do not supply.
\end{itemize}
No result of this paper uses the zero clause of (Eq$^+$), the bound $\Re\mu\ge0$,
or any other part of (Eq$^+$).

We do not derive (W) from the other laws; it is assumed wherever it is
used, and nothing in this paper depends on such a derivation.

Finally, (A) and (U) already force the Satake parameters of every unitary
cusp to have absolute value one at almost all places, as in
Lemma~\ref{lgunit}. Together with (A), (W) forces temperedness at every
place, as remarked after (LG$^+$).

We now return to \S\ref{orbits} and \S\S\ref{general}--\ref{detectionsec}. Their main results
use $(\cond_E)$, which (LG) also supplies.

\begin{prop}\label{lgcond}
For a group $L$ satisfying (LG), let $E/F$ be a finite Galois extension of number fields with
group $G$. Then $(\cond_E)$ holds. More precisely, for all $D\le H\le G$
the transfers $R_D^H$ and $I_D^H$ exist strongly, for every exponent set.
\end{prop}
\begin{proof}
By Proposition~\ref{lgprop} and Theorem~\ref{singlethm}, strong
restriction and induction exist for every finite extension of number
fields and every exponent set. Apply this to $F_H\subset F_D$. A strong
realization is a weak one. The realizations of unitary sums are unitary
by Lemma~\ref{automatic}.
\end{proof}

Since the transfers are strong, every statement using $(\cond_E)$
concerns strong descent as well, as noted after the definition of
$(\cond_E)$. Weak realizations coincide with the strong ones by
Lemma~\ref{pole}. We list the resulting statements. In each item the
transfers are those of Proposition~\ref{lgcond}. In items 5, 6 and 10,
$H=\Stab_G\pi$, with $O$ and $m_a$ as in Proposition~\ref{fib}.

\begin{cor}\label{lgcondlist}
For a group $L$ satisfying (LG), let $k\subset K$ be number fields and $E/F$ a finite Galois
extension with group $G$. Let $\pi$ be a cusp over $E$. In item 3,
$D,H\le G$ are arbitrary.
\begin{enumerate}
\item (Proposition~\ref{adj}.) For $K/k$, $\pair{A}{\ind B}=\pair{\res A}{B}$; $\res A$ is
cuspidal exactly when $A$ is a cusp occurring once in $\ind\res A$, and
$\ind B$ is cuspidal exactly when $B$ is a cusp occurring once in $\res\ind B$.
\item (Proposition~\ref{completed}.) For every unitary sum $B$ over $K$,
$\Lambda_k(s,\ind B)=\Lambda_K(s,B)$, $Q_k(\ind B)=Q_K(B)$ and $W_k(\ind B)=W_K(B)$.
\item (Proposition~\ref{mackey}.) $R_D^GI_H^Gb=\sum_{g\in D\backslash G/H}
I_{D\cap gHg^{-1}}^DR_{D\cap gHg^{-1}}^{gHg^{-1}}(\tw{g}{b})$, and for a cusp $b$ over $F_H$,
$I_H^Gb$ is cuspidal exactly when $b$ and $\tw{g}{b}$ have restrictions to
$F_H\,g(F_H)$ with disjoint supports for every $g\notin H$.
\item (Proposition~\ref{mackey}, any subfield.) Let $k\subset K\subset\bar\Q$
and $b$ a cusp over $K$. Then $\ind_{K/k}b$ is cuspidal exactly when, for
every embedding $\sigma\colon K\to\bar\Q$ over $k$ other than the inclusion,
$\res_{K\sigma(K)/K}b$ and $\res_{K\sigma(K)/\sigma(K)}\tw{\sigma}{b}$ have disjoint supports.
\item (Proposition~\ref{fib}.) If $I_1^G\pi=\sum_am_aa$ then $R_1^Ga=m_aO$,
$\sum_am_a^2=|H|$, $\pair{R_1^Ga}{\pi}=\pair{a}{I_1^G\pi}=m_a$, $m_a^2[G:H]\le|G|$, and the
$a$ are all cusps over $F$ whose restrictions contain $\pi$; in particular
$\pi$ occurs in the restriction of some cusp over $F$.
\item (Proposition~\ref{fib}, second part.) $I_H^G$ is a length-preserving
bijection from descents of $m\pi$ to $F_H$ onto descents of $mO$ to $F$.
\item (Lemma~\ref{labels}.) If $R_1^Ga=\pi_0$ is cuspidal and $\theta$ is a
finite invariant character of $E$, the cusps over $F$ whose restrictions
contain $\pi_0\theta$ are the distinct cusps $a[r]$, with $R_1^Ga[r]=(\dim r)\pi_0\theta$,
$r$ running over the irreducible representations of $J=\Gamma_F/\ker\theta$ on
which $Z$ acts by $\theta$.
\item (Theorem~\ref{main}.) Every invariant cusp $\pi$ has a finite invariant
twist $\pi\nu$ which is the restriction of a cusp of the same rank,
unitary when $\pi$ is unitary.
\item (Theorem~\ref{main} and Corollary~\ref{solvclass}.) The class $o_G(\pi)$ is
defined and independent of choices, and an invariant cusp descends exactly
when $o_G(\pi)=0$.
\item (Theorem~\ref{main}.) Descents of $mO$ correspond to isomorphism
classes of $m$-dimensional projective representations of $H$ with a fixed
multiplier representing $o_H(\pi)$, length counting irreducible summands.
\item (Theorem~\ref{main}.) An isobaric sum over $E$ descends exactly when it
is invariant and each orbit multiplicity satisfies this dimension condition.
\item (Theorem~\ref{main}.) For every cusp $a$ over $F$, the length of $R_1^Ga$
divides $|G|$.
\item (Theorem~\ref{nilcyc}.) Its conclusion holds for every finite Galois
$E/F$, solvable or not, with no condition on a series of $G$.
\item (Theorem~\ref{solv}.) Both parts hold for every finite Galois $E/F$.
\item (Last subsection of \S\ref{detectionsec}.) A single invariant finite twist
makes a multiplicity-free sum of invariant cusps descend exactly when
their classes agree; per-orbit twists, chosen over the stabilizer fields,
make every invariant sum descend; and, for invariant cusps $\pi,\pi'$ over $E$
with $\pi\otimes\pi'$ an invariant cusp, $o_G(\pi\otimes\pi')=o_G(\pi)+o_G(\pi')$
when the tensor of chosen descents of the twists $\pi\nu,\pi'\nu'$ exists
(under (LG$'$) the identity holds whenever $\pi\otimes\pi'$ is a cusp,
Proposition~\ref{lgobsadd}).
\end{enumerate}
\end{cor}
\begin{proof}
Items 1 and 2 are Propositions~\ref{adj} and \ref{completed}, whose
hypotheses hold for $K/k$ by Proposition~\ref{lgprop}. Items 3 and 5--12
and 15 are the cited statements, which use $(\cond_E)$, supplied by
Proposition~\ref{lgcond}. In item 5 the pairing identity is item 1, and
$m_a^2\le|H|$ gives $m_a^2[G:H]\le|G|$. The sum $I_1^G\pi$ is nonempty, so
some $a$ exists. In item 8 restriction preserves rank, and it preserves
and reflects real exponents by the remarks before Proposition~\ref{adj}.
A finite character is unitary, so the descent of $\pi\nu$ is unitary
when $\pi$ is.

For item 4 let $E$ be the Galois closure of $K$ over $k$ in $\bar\Q$,
$G=\Gal(E/k)$ and $H=\Gal(E/K)$, so that $F_H=K$. Every embedding of $K$
over $k$ into $\bar\Q$ has image in $E$ and is $g|_K$ for some $g\in G$.
Moreover $g|_K$ is the inclusion exactly when $g\in H$, and $\tw{g}{b}$
depends only on $g|_K$. Apply item 3.

Item 13 is items 10 and 11, which need no hypothesis on $G$. For item 14,
part (2) of Theorem~\ref{solv} is item 8. For part (1) let $R_1^Ga=\pi$ and
$R_1^Gb=\pi\theta$. By item 7, $b=a[r]$ with $\dim r=1$. Thus $r$ is a
character of $J=\Gamma_F/\ker\theta$ equal to $\theta$ on $Z$. Its inflation is a
finite character $\eta$ of $\Gamma_F$ with $\eta_E=\theta$, a Hecke character of
$F$ by class field theory. The good parameters of $a[r]$ are those of
$a\eta$, so $b=a\eta$ by Lemma~\ref{pole}.
\end{proof}

Hypothesis (LG$'$) also supplies the tensor products assumed in the
remark after Proposition~\ref{fib}. We use $\boxtimes$ as defined after
Proposition~\ref{lgtensor}, for sums with arbitrary exponents. It is
additive in each variable, and at almost all places its Satake multiset
is the multiset of products, by Lemma~\ref{pole}. Restriction commutes with
it: $R(A\boxtimes A')$ and $RA\boxtimes RA'$ have the same Satake parameters at
almost all places, since $(bb')^{f_w}=b^{f_w}b'^{f_w}$, so they are equal by
Lemma~\ref{pole}. For the same reason transport commutes with it, so the
product of two invariant sums is invariant.

\begin{prop}\label{lggallagher}
For a group $L$ satisfying (LG$'$), let $E/F$ be a finite Galois extension with group $G$, $a$
a cusp over $F$ with $R_1^Ga=\pi_0$ cuspidal, and $\chi$ an invariant cusp over
$E$ such that $\pi=\pi_0\boxtimes\chi$ is a cusp. Write $I_1^G\chi=\sum_\xi u_\xi\xi$ on its
distinct cusps.
\begin{enumerate}
\item[(i)] Each $a\boxtimes\xi$ is a cusp with $R_1^G(a\boxtimes\xi)=u_\xi\pi$, and distinct $\xi$ give
distinct cusps.
\item[(ii)] $I_1^G\pi=\sum_\xi u_\xi(a\boxtimes\xi)$. Hence every cusp over $F$ whose
restriction contains $\pi$ is $a\boxtimes\xi$ for exactly one $\xi$.
\item[(iii)] For every $m\ge0$, $A\mapsto a\boxtimes A$ is a length-preserving bijection
from descents of $m\chi$ to $F$ onto descents of $m\pi$ to $F$.
\end{enumerate}
\end{prop}
\begin{proof}
All transfers exist by Proposition~\ref{lgcond}. Twisting $a$ and $\chi$ by
real norm powers twists every sum in the statement, so we may assume
both unitary. The sums $\pi_0$ and $\pi$ are invariant, as restrictions and
products of invariant sums. By Proposition~\ref{fib}, applied to $\chi$
and to $\pi$, $R_1^G\xi=u_\xi\chi$ for every $\xi$, and $R_1^Gb=m_b\pi$ with
$m_b=\pair{b}{I_1^G\pi}$ for every cusp $b$ over $F$ whose restriction contains
$\pi$. These $b$ are all constituents of $I_1^G\pi$. Comparing ranks,
$\rk\xi=u_\xi\rk\chi$ and $\rk b=m_b\rk\pi$, with $\rk\pi=\rk a\rk\chi$.

At almost all places \eqref{projection} and \eqref{pol} give
$\alpha_v\otimes(\ind\gamma)_v=\ind(\res\alpha\otimes\gamma)_v$ for the Satake multisets $\alpha$ of $a$
and $\gamma$ of $\chi$. The left side is that of $a\boxtimes I_1^G\chi$. The right
side is that of $I_1^G\pi$, since $\res\alpha\otimes\gamma$ is the Satake multiset of
$\pi_0\boxtimes\chi$. By Lemma~\ref{pole} and additivity,
\[
 I_1^G\pi=a\boxtimes I_1^G\chi=\sum_\xi u_\xi\,(a\boxtimes\xi).
\]
Also $R_1^G(a\boxtimes\xi)=\pi_0\boxtimes u_\xi\chi=u_\xi\pi$.

Fix $\xi$ and a cusp $b$ in $a\boxtimes\xi$, occurring $c\ge1$ times. Restriction
is additive and keeps nonempty sums nonempty, so $R_1^Gb$ is a nonzero part
of $u_\xi\pi$. Thus $b$ lies above $\pi$. By the display its multiplicity $m_b$
in $I_1^G\pi$ is at least $u_\xi c\ge u_\xi$. On the other hand
\[
 m_b=\frac{\rk b}{\rk\pi}\le\frac{\rk(a\boxtimes\xi)}{\rk\pi}
   =\frac{\rk a\,u_\xi\rk\chi}{\rk a\rk\chi}=u_\xi .
\]
So equality holds throughout. Hence $c=1$, $\rk b=\rk(a\boxtimes\xi)$, so
$a\boxtimes\xi=b$, and no other $\xi'$ contributes to $b$. This proves (i) and
(ii), the multiplicity of $a\boxtimes\xi$ in $I_1^G\pi$ being $u_\xi$.

For (iii), a descent $A$ of $m\chi$ has all its constituents above $\chi$,
so $A=\sum_\xi c_\xi\xi$ with $\sum_\xi c_\xi u_\xi=m$. Likewise the descents of $m\pi$
are the sums $\sum_bc_bb$ over the cusps above $\pi$ with $\sum_bc_bm_b=m$. By (i)
and (ii), $\xi\mapsto a\boxtimes\xi$ is a bijection between these two sets of
cusps with $m_{a\boxtimes\xi}=u_\xi$. So $\sum_\xi c_\xi\xi\mapsto\sum_\xi c_\xi(a\boxtimes\xi)=a\boxtimes A$
is the asserted bijection, and it preserves $\sum_\xi c_\xi$.
\end{proof}

The case $\chi=\one$ is a form of Gallagher's theorem.

\begin{cor}\label{lgclifford}
For a group $L$ satisfying (LG$'$), let $E/F$ be finite Galois with group $G$ and $a$ a cusp
over $F$ with $R_1^Ga=\pi_0$ cuspidal. Call a cusp $\xi$ over $F$ trivial on
$E$ if $R_1^G\xi=(\rk\xi)\one$.
\begin{enumerate}
\item[(i)] For every cusp $\xi$ trivial on $E$, $a\boxtimes\xi$ is a cusp and
$R_1^G(a\boxtimes\xi)=(\rk\xi)\pi_0$.
\item[(ii)] Every cusp $a'$ over $F$ whose restriction contains $\pi_0$ is
$a\boxtimes\xi$ for exactly one cusp $\xi$ trivial on $E$.
\item[(iii)] $R_1^Ga'=\pi_0$ exactly when $a'=a\eta$ for a Hecke character $\eta$ of $F$
with $\eta_E=\one$. Such $\eta$ has finite order and is a character of $G$.
\end{enumerate}
\end{cor}
\begin{proof}
Take $\chi=\one$ in Proposition~\ref{lggallagher}, so $\pi=\pi_0$. By
Proposition~\ref{fib} applied to $\one$, the cusps in $I_1^G\one$ are exactly
the cusps whose restrictions contain $\one$, and $R_1^G\xi=u_\xi\one$. So they
are the cusps trivial on $E$, with $u_\xi=\rk\xi$. This gives (i) and (ii).
For (iii), $R_1^G(a\boxtimes\xi)=\pi_0$ exactly when $\rk\xi=1$. A cusp of rank one is a
Hecke character $\eta$, its restriction is $\eta_E$, and $a\boxtimes\eta=a\eta$ by
Lemma~\ref{pole}. A character trivial on norms from $E$ factors through
the finite group $C_F/\Nm_{E/F}C_E$, a quotient of $G$ by class field theory.
\end{proof}

\begin{prop}\label{lgobsadd}
For a group $L$ satisfying (LG$'$), let $E/F$ be finite Galois with group $G$, and $\pi,\pi'$
invariant cusps over $E$ such that $\pi\boxtimes\pi'$ is a cusp. Then $\pi\boxtimes\pi'$ is
invariant and $o_G(\pi\boxtimes\pi')=o_G(\pi)+o_G(\pi')$.
\end{prop}
\begin{proof}
The product is invariant by the remarks before
Proposition~\ref{lggallagher}. By Corollary~\ref{lgcondlist}, items 8 and 9,
there are finite invariant characters $\nu,\nu'$ and cusps $a,a'$ over $F$
with $R_1^Ga=\pi\nu$ and $R_1^Ga'=\pi'\nu'$, and $o_G(\pi)=\beta_{\nu^{-1}}$,
$o_G(\pi')=\beta_{\nu'^{-1}}$. Then
\[
 R_1^G(a\boxtimes a')=\pi\nu\boxtimes\pi'\nu'=(\pi\boxtimes\pi')\nu\nu',
\]
a single cusp. Restriction keeps nonempty sums nonempty, so $a\boxtimes a'$ is a
cusp. Thus the finite invariant character $\nu\nu'$ makes $\pi\boxtimes\pi'$ descend to
a cusp, and $o_G(\pi\boxtimes\pi')=\beta_{(\nu\nu')^{-1}}$. With one fixed section,
$c_{\theta\theta'}=c_\theta c_{\theta'}$ pointwise, so $\beta_{(\nu\nu')^{-1}}=\beta_{\nu^{-1}}+\beta_{\nu'^{-1}}$ in additive
notation.
\end{proof}

Proposition~\ref{lggallagher} and Corollary~\ref{lgclifford} use (b$'$)
over $F$, for $a\boxtimes\xi$, and over $E$ only to form $\pi_0\boxtimes\chi$.
Proposition~\ref{lgobsadd} uses (b$'$) over $F$ and $E$. None of them uses
(LG3) or (LG$^+$).

\section{Transfers, Artin \texorpdfstring{$L$}{L}-functions and zeros from weak induction}\label{transfercond}
\sectionopening{In this section, we prove that the existence of both strong transfers is equivalent to the weak induction criterion of Theorem~\ref{singlethm} (Proposition~\ref{trequiv}) and list its consequences (Proposition~\ref{trcondlist}), deduce strong Artin and the analytic properties of Artin $L$-functions (Corollaries~\ref{sacor}, \ref{convartin} and~\ref{artinRH}), remove auxiliary characters (Corollary~\ref{charremcor}), carry zero-free regions along induction (Proposition~\ref{rhprop}), and give weak inductions of characters from quintic fields (Proposition~\ref{icos} and Corollaries~\ref{s5}--\ref{quintic9}).}

\subsection{Transfer and product criteria without a group}\label{trcond}
The consequences of (LG) and (LG$'$) recorded in Propositions~\ref{lgcond},
\ref{lggallagher} and~\ref{lgobsadd} and Corollaries~\ref{lgcondlist}
and~\ref{lgclifford} use the group only through the transfers and the
products it supplies. We name these directly. In this subsection a
\emph{cusp} is a cusp $\pi\nr{x}$ in the sense of \S\ref{parameters},
that is, a cuspidal automorphic representation with arbitrary real
exponent, and an isobaric sum is as there. At a finite place $v$ where
every constituent of a sum $A$ is unramified, the \emph{Satake multiset}
of $A_v$ is the multiset of eigenvalues of $\Phi_v$ on the parameter of
$A_v$, normalized as in \S\ref{parameters}; for $\pi\nr{x}$ it is
$q_v^{-x}$ times that of $\pi_v$. The \emph{Satake polynomial} is
$\prod_a(X-a)$ over this multiset. For a place $w$ of an extension over
$v$ write $q_w=q_v^{f_w}$.

\textbf{Hypothesis (Tr).} For every number field $F$:
\begin{enumerate}
\item[(Tr1)] (products) for a cusp $\pi$ over $F$ of rank $n$ and a cusp
$\pi'$ over $F$ of rank $m$ there is an isobaric sum $Y$ over $F$ such that
at every finite $v$ where $\pi$ and $\pi'$ are unramified, with Satake
parameters $\alpha_i$ and $\beta_j$, $Y$ is unramified with Satake
polynomial $\prod_{i,j}(X-\alpha_i\beta_j)$;
\item[(Tr2)] (base change) for every finite extension $F'/F$ and cusp $\pi$
over $F$ of rank $n$ there is an isobaric sum $Y$ over $F'$ such that at
every place $w$ of $F'$ above a finite $v$ where $\pi$ is unramified, with
$q_w=q_v^{f_w}$, $Y$ is unramified with Satake polynomial
$\prod_i(X-\alpha_i^{f_w})$;
\item[(Tr3)] (induction) for every finite extension $F'/F$ and cusp $\Pi$
over $F'$ there are an isobaric sum $Y$ over $F$ and a finite set $S$ of
places of $F$ such that at every finite $v\notin S$ at all of whose places
$w$ in $F'$ (with $q_w=q_v^{f_w}$) $\Pi$ is unramified, with Satake
parameters $\beta_{w,j}$, $Y$ is unramified with Satake polynomial
$\prod_w\prod_j(X^{f_w}-\beta_{w,j})$.
\end{enumerate}
\phantomsection\label{scope09:product}We write (Tr1$^{\mathrm w}$) for the weaker form of (Tr1) in which the
matching is required only at almost every finite $v$.

For $F'/F$ cyclic of prime degree, (Tr2) and (Tr3) hold by
Theorem~\ref{cycthm}, and (Tr1) is known for $n=m=2$
\cite[Theorem~M, p.~54]{RamTensor}. The weak product assertion used below does not require matching at every common unramified place as in (Tr1). The roots of the
polynomial in (Tr3) are, for each $w$ and each $\beta_{w,j}$, the $f_w$
roots of $c^{f_w}=\beta_{w,j}$. By \eqref{pol} this is the Satake multiset
of the induced family at $v$ when $v$ is unramified in $F'$, and the
polynomial in (Tr2) is that of the restricted family at every $w$ over $v$.

\begin{prop}\label{trequiv}
The following conditions are equivalent.
\begin{enumerate}
\item[(1)] The criterion of Theorem~\ref{singlethm}: for every number
field $K$ and unitary cusp $\sigma$ over $K$, $\ind_{K/\Q}\sigma$ has a weak
realization by an isobaric sum.
\item[(2)] (Tr3) holds for $F=\Q$.
\item[(3)] (Tr2) and (Tr3) hold for every number field $F$.
\item[(4)] Strong restriction and induction exist for every finite
extension of number fields and every exponent set.
\end{enumerate}
In particular (Tr) holds exactly when (Tr1) and these conditions hold.
Under them, for every finite Galois extension $E/F$ with group $G$ and
all $D\le H\le G$, the transfers $R_D^H$ and $I_D^H$ exist strongly for
every exponent set, so $(\cond_E)$ holds.
\end{prop}
\begin{proof}
An unramified parameter at a finite place is trivial on inertia and on
$\SL_2(\C)$, and is determined by the eigenvalues of $\Phi_v$, which acts
semisimply. A local component of an isobaric sum is unramified exactly
when its parameter is, by the local Langlands correspondence of
\S\ref{parameters}. We use these two facts throughout.

(1)$\Rightarrow$(4) is Theorem~\ref{singlethm}.

(4)$\Rightarrow$(3). Let $F'/F$ be finite and $\pi$ a cusp over $F$. Let $Y$
be the strong realization of $\res_{F'/F}\pi$, which exists for the
exponent set containing the exponent of $\pi$. Let $w$ lie over a finite
$v$ at which $\pi$ is unramified. The inertia of $F'_w$ maps into that of
$F_v$, so by \eqref{loc} the parameter of $Y_w$ is unramified, whether or
not $w$ is ramified over $v$, and by \eqref{pol} its Frobenius eigenvalues
are the $\alpha_i^{f_w}$. This is (Tr2). For (Tr3) let $\Pi$ be a cusp over
$F'$, let $Y$ be the strong realization of $\ind_{F'/F}\Pi$, and let $S$ be
the set of places of $F$ ramified in $F'$. At a finite $v\notin S$ at whose
places $w$ the cusp $\Pi$ is unramified, each summand
$\Ind_{W_{F'_w}}^{W_{F_v}}$ in \eqref{loc} is induced from an unramified
parameter of a subgroup with the same inertia, hence is unramified. By
\eqref{pol} its Frobenius eigenvalues are the roots of
$\prod_j(X^{f_w}-\beta_{w,j})$.

(3)$\Rightarrow$(2) is the case $F=\Q$.

(2)$\Rightarrow$(1). Let $\sigma$ be a unitary cusp over $K$, and take $Y$ and
$S$ as in (Tr3) for $\Q$, $F'=K$ and $\Pi=\sigma$. Enlarge $S$ by the primes
ramified in $K$ and the primes below the finitely many places at which
$\sigma$ ramifies. For a prime $p\notin S$ the family $(\ind_{K/\Q}\sigma)_p$
is unramified with the Frobenius eigenvalues given by \eqref{pol}, and by
(Tr3) $Y_p$ is unramified with the same eigenvalues. So the two parameters
agree at every $p\notin S$, and $Y$ is a weak realization. It is unitary by
Lemma~\ref{automatic}.

The assertion on (Tr) is a restatement. The last assertion follows from
(4) as in the proof of Proposition~\ref{lgcond}: apply (4) to
$F_H\subset F_D$; a strong realization is a weak one, and realizations of
unitary sums are unitary by Lemma~\ref{automatic}.
\end{proof}

By Proposition~\ref{lgprop}, (LG) implies condition (1). Hypothesis (LG$'$)
gives in addition (Tr1$^{\mathrm w}$), by Proposition~\ref{lgtensor}(a)
applied to the unitary parts of two cusps and the twist rule after its
proof. Hypothesis (LG$^+$) gives (Tr1), since by
Proposition~\ref{lgtensor}(b) the product has parameter
$\phi_w\otimes\phi'_w$ at every place, which is unramified, with the
products of the Frobenius eigenvalues, wherever $\phi_w$ and $\phi'_w$ are.
Hence (LG$^+$) implies (Tr), and (LG$'$) implies (1) together with
(Tr1$^{\mathrm w}$). The converse implications are not known: (Tr)
concerns automorphic representations only and provides no group.

Applying Theorem~\ref{varymainthm} with \cite[Theorem~FB.6]{LiuSA} and the proportion statement of \cite[Definition~X.3\,(iv)]{LiuSA} gives
(SH), hence condition (4) of Proposition~\ref{trequiv}. For the product
statements, Corollary~\ref{wp:tr1w} gives (Tr1$^{\mathrm w}$)
over every number field without requiring the sum to be unitary.

\begin{lem}\label{trtensor}
Let $K$ be a number field.
\begin{enumerate}
\item[(i)] For isobaric sums $\pi,\pi'$ over $K$ of ranks $n,n'$, with Satake
multisets $\beta_w,\beta'_w$, there is a unique isobaric sum $\pi\boxtimes\pi'$
over $K$ whose Satake multiset is $\{bb':b\in\beta_w,\ b'\in\beta'_w\}$, with
multiplicities, at almost all $w$. It has rank $nn'$, it is additive in
each variable, and $(\pi\nr{x})\boxtimes(\pi'\nr{x'})=(\pi\boxtimes\pi')\nr{x+x'}$.
\item[(ii)] If $\pi$ and $\pi'$ are unitary and $\pi\boxtimes\pi'$ is a cusp, then
it is a unitary cusp.
\item[(iii)] Let $k\subset K$ be a subfield. If
restriction from $k$ to $K$ exists for the sums $A,A'$ over $k$ and for
$A\boxtimes A'$, then $\res(A\boxtimes A')=\res A\boxtimes\res A'$. Transport
along an isomorphism of fields commutes with $\boxtimes$. In particular,
for $K/k$ Galois the product of two invariant sums is invariant.
\end{enumerate}
\end{lem}
\begin{proof}
We use only (Tr1$^{\mathrm w}$) over $K$ for (i) and (ii), and over
both $K$ and $k$ for the restriction identity in (iii).

(i) For two cusps (Tr1$^{\mathrm w}$) gives such a sum. Its rank is the
number of Satake parameters at one good place, namely $nn'$. Define
$\pi\boxtimes\pi'$ for sums by additivity over the constituents. Then the
Satake multisets multiply at almost all $w$, since the product multiset is
additive in each factor. Uniqueness, and with it the twist rule, follows
from Lemma~\ref{pole}, which applies to sums of arbitrary real exponents:
the twist multiplies every product $bb'$ by $q_w^{-x-x'}$.

(ii) Let $\pi\boxtimes\pi'=\tau\nr{x}$ with $\tau$ a unitary cusp. With our
normalization the central character $\omega$ of a sum satisfies
$\omega_w(\varpi_w)=\prod b$ over the Satake multiset at almost all $w$. So
$|\omega_{\pi\boxtimes\pi'}(\varpi_w)|=|\omega_\pi(\varpi_w)|^{n'}|\omega_{\pi'}(\varpi_w)|^{n}=1$
at almost all $w$, the central characters of $\pi$ and $\pi'$ being unitary.
The central character of $\tau\nr{x}$ has absolute value $\nr{nn'x}$, which
takes the value $q_w^{-nn'x}$ at $\varpi_w$. Hence $x=0$.

(iii) At almost all places $w\mid v$ both sides have Satake multiset
$\{(bb')^{f_w}\}=\{b^{f_w}b'^{f_w}\}$, by \eqref{pol}, so they agree by
Lemma~\ref{pole}. Transport carries Satake multisets to those at the
transported places, so the same argument applies. If $A$ and $A'$ are
invariant, then $\tw{g}{(A\boxtimes A')}=\tw{g}{A}\boxtimes\tw{g}{A'}=A\boxtimes A'$.
\end{proof}

Lemma~\ref{trtensor} does not assert that $\pi\boxtimes\pi'$ is unitary for
unitary $\pi,\pi'$ in general. Under (LG$'$) this is part of
Proposition~\ref{lgtensor}(a). It rests on Lemma~\ref{lgunit}, that is on the
bound $|b|=1$ supplied by the group, and (Tr) gives no such bound. Nor does
(Tr1) give the parameter of $\pi\boxtimes\pi'$ at the places where $\pi$ or
$\pi'$ ramifies, which is Proposition~\ref{lgtensor}(b).

\begin{prop}\label{trcondlist}
\begin{enumerate}
\item[(i)] By (SH), which also follows from (Tr), the conclusions of Proposition~\ref{lgcond} and of
Corollary~\ref{lgcondlist} hold, items 1--15, the last assertion of item 15
for those $\pi,\pi'$ for which the tensor of the two downstairs descents
exists. For every number field $D$ the conditions of
Proposition~\ref{sa09} hold. If $r$ is a finite-image representation over
$D$ and $\psi$ the unitary sum matching it at every place, then $\psi$ is a
cusp exactly when $r$ is irreducible.
\item[(ii)] Applying also (Tr1$^{\mathrm w}$) over every number field
(which also follows from (Tr) or (LG$'$)), we obtain the following. The tensor in item 15 of
Corollary~\ref{lgcondlist} and in the remark after Proposition~\ref{fib}
exists, and the conclusions of Propositions~\ref{lggallagher}
and~\ref{lgobsadd} and of Corollary~\ref{lgclifford} hold, with $\boxtimes$
as in Lemma~\ref{trtensor}.
\item[(iii)] By (Tr1$^{\mathrm w}$) over $K$ the conclusions of
Proposition~\ref{lgtensor}(a) hold, except that $\Pi$ is asserted to be
unitary only when it is a cusp.
\end{enumerate}
\end{prop}
\begin{proof}
(i) The proofs of Proposition~\ref{lgcond} and Corollary~\ref{lgcondlist} use
(LG) only through Proposition~\ref{lgprop}, and only to obtain condition (4)
of Proposition~\ref{trequiv}: items 1 and 2 need both transfers for $K/k$,
and strong induction for item 2, and the remaining items need
$(\cond_E)$. Condition (4) holds by Proposition~\ref{trequiv}. For
Proposition~\ref{sa09}, condition 2 over $D$ follows from (4): a strong
induction of a finite-order character is a weak one. Let $r$ and $\psi$ be
as stated. If $r$ is irreducible, $\psi$ is a cusp by condition 3. If
$r=r_1\oplus r_2$ with $r_1,r_2\ne0$, let $\psi_i$ match $r_i$ by condition 3.
Then $\psi_1+\psi_2$ and $\psi$ agree at almost all places, so they are equal
by Lemma~\ref{pole}, and $\psi$ has length at least two.

(ii) Lemma~\ref{trtensor} supplies $\boxtimes$ over $F$ and over $E$, with the
properties used in the remarks before Proposition~\ref{lggallagher}:
existence for arbitrary exponents, uniqueness, additivity, rank, the product
rule for Satake multisets at almost all places, and compatibility with
restriction and transport. The transfers are those of (i). The proofs of
Propositions~\ref{lggallagher} and~\ref{lgobsadd} and of
Corollary~\ref{lgclifford} use (LG$'$) only through these two ingredients. In
particular they do not use the unitarity of $\boxtimes$ in
Proposition~\ref{lgtensor}(a). In Proposition~\ref{lggallagher} the reduction
to unitary $a$ and $\chi$ is by twisting; $\pi=\pi_0\boxtimes\chi$ is a cusp by
hypothesis, unitary by Lemma~\ref{trtensor}(ii), and the remaining steps use
Proposition~\ref{fib}, \eqref{pol}, \eqref{projection}, Lemma~\ref{pole}
and the comparison of ranks. In Corollary~\ref{lgclifford}(iii) the
identity $a\boxtimes\eta=a\eta$ is Lemma~\ref{pole}. In
Proposition~\ref{lgobsadd} the ingredients are items 8 and 9 of
Corollary~\ref{lgcondlist}, which hold by (i), and
$R_1^G(a\boxtimes a')=R_1^Ga\boxtimes R_1^Ga'$, which is
Lemma~\ref{trtensor}(iii). For item 15 of Corollary~\ref{lgcondlist} the
downstairs descents are sums over $F$, so their tensor exists by
Lemma~\ref{trtensor}(i).

(iii) This is Lemma~\ref{trtensor}(i) and (ii).
\end{proof}

The results of \S\ref{lgroute} that concern representations of $L$ itself
are not affected: Propositions~\ref{lgtransfer}, \ref{lgdescent},
\ref{lgglobal} and~\ref{lglaws}, and Lemma~\ref{lgshapiro}. Their
statements involve the group, and (Tr) does not provide one. The
conclusion of Proposition~\ref{lgstrong} involves no group and holds under
(Tr), as condition (4) of Proposition~\ref{trequiv}. The conclusion of
Proposition~\ref{lgtensor}(b), matching of tensor products at every place,
also involves no group, but it is not supplied by (Tr), whose
condition (Tr1) asks for matching only where both factors are unramified.

\subsection{Strong Artin and Artin \texorpdfstring{$L$}{L}-functions from weak induction}\label{artinsingle}

Applying Proposition~\ref{trcondlist}(i) to (SH) gives the conditions
of Proposition~\ref{sa09} over every number field. We record the resulting form of strong
Artin for one representation, and the analytic properties of its
completed $L$-function that follow. By Proposition~\ref{lgprop} both
statements also hold under (LG).

For a continuous $\rho\colon\Gamma_F\to\GL_n(\C)$ write $\rho_v$ for the
family of its restrictions to the local Weil groups, as in
Lemma~\ref{uncond}(iv), with trivial action of $\SL_2(\C)$. Say that an
isobaric sum $A$ is \emph{matched by $\rho$ at every place} if the parameter
of $A_v$ is $\rho_v$ for every place $v$, and \emph{at almost all finite
places} if $A_v$ and $\rho_v$ are unramified with the same eigenvalues of
$\Phi_v$ at almost all finite $v$. Since $\rho$ has finite image it is
semisimple by averaging; write $\rho^{\Gamma_F}$ for its invariants.

\begin{cor}\label{sacor}
Let $F$ be a number
field and $\rho\colon\Gamma_F\to\GL_n(\C)$ continuous, $n\ge1$.
\begin{enumerate}
\item There is exactly one isobaric sum $A_\rho$ over $F$ matched by $\rho$ at
every place. It is unitary, and every isobaric sum matched by $\rho$ at
almost all finite places equals $A_\rho$.
\item If $\rho=\bigoplus_i\rho_i$ with $\rho_i$ irreducible, then
$A_\rho=\sum_iA_{\rho_i}$ and each $A_{\rho_i}$ is a unitary cusp. In particular
$A_\rho$ is a cusp exactly when $\rho$ is irreducible. A unitary cusp
matched by $\rho$ at almost all finite places, in particular one matched
at every place, exists exactly when $\rho$ is irreducible, and it is then
$A_\rho$.
\item $A_{\rho^\vee}=A_\rho^\vee$. For continuous $\rho'$ of dimension $n$,
$A_{\rho'}=A_\rho$ exactly when $\rho'\simeq\rho$.
\item The trivial character $\one$ of $C_F$ occurs in $A_\rho$ with
multiplicity $\dim\rho^{\Gamma_F}$, and for real $t\ne0$ the character
$\nr{-it}$ does not occur in $A_\rho$.
\end{enumerate}
\end{cor}
\begin{proof}
(1) By Proposition~\ref{trcondlist}(i) condition 3 of
Proposition~\ref{sa09} holds over $F$, which gives a unitary sum matched by
$\rho$ at every place. A sum matched by $\rho$ at almost all finite places
has the Satake parameters of this one there, so equals it by
Lemma~\ref{pole}. This also gives uniqueness.

(2) Each $A_{\rho_i}$ exists by (1) and is a cusp by condition 3 of
Proposition~\ref{sa09}, since $\rho_i$ is irreducible. The parameter of a sum
is the direct sum of the parameters of its constituents
(\S\ref{parameters}), so $\sum_iA_{\rho_i}$ is matched by
$\bigoplus_i\rho_{i,v}=\rho_v$ at every place. By (1) it equals $A_\rho$.
Its length is the number of irreducible constituents of $\rho$. This
proves the second assertion, which is also the last assertion of
Proposition~\ref{trcondlist}(i). If $\pi$ is a unitary cusp matched by
$\rho$ at almost all finite places, then $\pi=A_\rho$ by (1), so $A_\rho$ has
length one and $\rho$ is irreducible. Conversely, for irreducible $\rho$
the cusp $A_\rho$ is matched at every place.

(3) At almost all finite $v$ both $\rho_v$ and $A_\rho$ are unramified. There
the Satake multiset of the contragredient is the inverse multiset, which
is that of $\rho^\vee(\Phi_v)$. So the unitary sum $A_\rho^\vee$ is matched by
$\rho^\vee$ at almost all finite places and equals $A_{\rho^\vee}$ by (1). If
$A_{\rho'}=A_\rho$, then $\rho'(\Phi_v)$ and $\rho(\Phi_v)$ have the same
eigenvalues at almost all $v$, and $\rho'\simeq\rho$ by
Lemma~\ref{uncond}(iv). The converse holds since isomorphic representations
have isomorphic local restrictions.

(4) A constituent of $A_\rho$ of rank one is $A_{\rho_i}$ for a character
$\rho_i$ of $\Gamma_F$ of finite order. By class field theory in the
convention of \S\ref{parameters} it is a finite-order character $\chi_i$ of
$C_F$, matched by $\rho_i$ at every place by local--global compatibility
\cite[Chapter~V]{Mil}. So $A_{\rho_i}=\chi_i$ by (1), and $\chi_i=\one$
exactly when $\rho_i$ is trivial. The number of trivial $\rho_i$ is
$\dim\rho^{\Gamma_F}$ by semisimplicity. Finally, for $t\ne0$ the character
$\nr{-it}$ takes every value of the unit circle on the positive reals at
one archimedean place, so it is not of finite order and is no $\chi_i$.
\end{proof}

For continuous $\rho$ as above let $L_v(s,\rho_v)$ and
$\eps_v(s,\rho_v,\psi_v)$ be the standard local factors of $\rho_v$, with
self-dual measures, and put
\[
 \Lambda(s,\rho)=\prod_vL_v(s,\rho_v),\qquad
 N(\rho)=|D_F|^n\Nm\mathfrak f(\rho),\qquad
 \eps(s,\rho,\psi)=\prod_v\eps_v(s,\rho_v,\psi_v),
\]
the product over all places, $\mathfrak f(\rho)$ the Artin conductor, and
$\psi=\otimes_v\psi_v$ a nontrivial character of $\A_F/F$. At finite $v$ the
eigenvalues of $\Phi_v$ on $\rho_v^{I_v}$ are roots of unity. Hence the Euler
product converges absolutely on $\Re s>1$ by comparison with the $n$-th
power of the Dedekind zeta function. Almost all $\eps_v$ are one. At a
real place $\rho_v$ is a sum of $a_v$ trivial and $b_v$ sign characters
of $W_\R$, at a complex place it is $n$ copies of the trivial character
of $\C^\times$, and by the formulas in the proof of
Proposition~\ref{factors}
\begin{equation}\label{artinLinf}
 L_\infty(s,\rho)=\prod_{v\text{ real}}\Gamma_\R(s)^{a_v}\Gamma_\R(s+1)^{b_v}
 \prod_{v\text{ complex}}\Gamma_\C(s)^n .
\end{equation}

\begin{prop}\label{artinL}
Let
$\rho\colon\Gamma_F\to\GL_n(\C)$ be continuous, $n\ge1$, put
$d=\dim\rho^{\Gamma_F}$ and $E_\rho(s)=(s(s-1))^d\Lambda(s,\rho)$.
\begin{enumerate}
\item $E_\rho$ extends to an entire function, bounded in every vertical
strip, of order at most one: for every $\delta>0$ there is $K$ with
$|E_\rho(s)|\le K\exp(|s|^{1+\delta})$ for all $s$.
\item There is $W(\rho)$ with $|W(\rho)|=1$ such that
$\eps(s,\rho,\psi)=W(\rho)N(\rho)^{1/2-s}$ for every nontrivial character
$\psi$ of $\A_F/F$, and $E_\rho(s)=\eps(s,\rho,\psi)E_{\rho^\vee}(1-s)$ for all $s$.
\item $E_\rho(s)\ne0$ whenever $\Re s\ge1$ or $\Re s\le0$. Thus $\Lambda(s,\rho)$
has poles of order exactly $d$ at $s=0$ and $s=1$, no other poles, and no
zeros outside the strip $0<\Re s<1$.
\end{enumerate}
\end{prop}

For zero location we give two arguments below. Corollary~\ref{artinRH}
uses (SH) and (StdRH). The subsequent argument applies the Hecke
character theorem directly to a Brauer decomposition.

\begin{proof}
Let $A=A_\rho$ be as in Corollary~\ref{sacor}, and write $A=\sum_i\pi_i$ with
unitary cusps $\pi_i$. By part~4 of that corollary exactly $d$ of them are
$\one$, and none is $\nr{-it}$ with $t\ne0$. Our parameters are normalized
to match the standard $L$- and $\eps$-factors (\S\ref{parameters},
\cite[\S\S1.3.3, 2.1, 2.4]{Car}, \cite[Theorems 2, 3, 5, 6]{Kn}).
Since $A$ is matched by $\rho$ at every place, $L_v(s,A_v)=L_v(s,\rho_v)$,
$\eps_v(s,A_v,\psi_v)=\eps_v(s,\rho_v,\psi_v)$ and the conductor exponents
agree at every $v$. In the notation of Proposition~\ref{completed},
$\Lambda(s,\rho)=\Lambda_F(s,A)$ and $N(\rho)=Q_F(A)$. By
Corollary~\ref{sacor}(3) the same holds for $\rho^\vee$ and
$A^\vee=\sum_i\tilde\pi_i$.

\emph{Continuation and functional equation.} The central character of each
$\pi_i$ is $\det\rho_i$, of finite order, so it is trivial on the positive
reals and no twist is needed. By \cite[\S3, pp.~7--8]{HT}, $\Lambda(s,\pi_i)$
is entire of finite order for $\pi_i\ne\one$, $s(s-1)\Lambda(s,\one)$ is
entire of finite order, and
$\Lambda(s,\pi_i)=W(\pi_i)Q(\pi_i)^{1/2-s}\Lambda(1-s,\tilde\pi_i)$ with
$Q(\pi_i)$ the conductor including $|D_F|^{\rk\pi_i}$. Taking the product,
$E_\rho$ is entire of finite order. Since $(s(s-1))^d$ is invariant under
$s\mapsto1-s$ and $d$ is also the multiplicity of $\one$ in $A^\vee$,
\[
 E_\rho(s)=W(\rho)N(\rho)^{1/2-s}E_{\rho^\vee}(1-s),\qquad W(\rho)=\prod_iW(\pi_i).
\]
For any nontrivial $\psi$ the standard functional equation of each
$\Lambda(s,\pi_i)$ also holds with the product of the local factors
$\eps_v(s,\pi_{i,v},\psi_v)$ \cite[\S4.1, Theorem 4.1]{Cog},
\cite[(3.4.1)--(3.5.4)]{Tate}, so the same identity holds with
$\eps(s,\rho,\psi)$ in place of $W(\rho)N(\rho)^{1/2-s}$. The function
$E_{\rho^\vee}$ is not identically zero, its Euler product being nonzero on
$\Re s>1$. Dividing the two identities on the open set where
$E_{\rho^\vee}(1-s)\ne0$, and using that both factors are entire, gives
$\eps(s,\rho,\psi)=W(\rho)N(\rho)^{1/2-s}$ for all $s$. In particular $W(\rho)$
does not depend on $\psi$ or on the decomposition of $A$.

\emph{The root number has absolute value one.} Applying the functional
equation to $\rho$ and then to $\rho^\vee$, with $N(\rho^\vee)=N(\rho)$ since the
Artin conductor depends only on dimensions of invariants of ramification
groups, gives $W(\rho)W(\rho^\vee)=1$. Next, $\rho$ preserves an inner product
by averaging, so $\bar\rho\simeq\rho^\vee$. The local factors of $\bar\rho_v$ are
complex conjugate to those of $\rho_v$ at conjugate arguments, the
Frobenius eigenvalues being conjugated and \eqref{artinLinf} being real on
the real axis. Hence $E_{\bar\rho}(s)=\overline{E_\rho(\bar s)}$. Conjugating
the functional equation of $\rho$ at $\bar s$ gives
$E_{\rho^\vee}(s)=\overline{W(\rho)}N(\rho)^{1/2-s}E_\rho(1-s)$. Comparing with
the functional equation of $\rho^\vee$ gives
$W(\rho^\vee)=\overline{W(\rho)}$, so $|W(\rho)|^2=1$. This proves part~2.

\emph{Poles and nonvanishing.} On $\Re s>1$ the Euler product converges
absolutely and its factors are nonzero, and the gamma factors in
\eqref{artinLinf} have neither zeros nor poles on $\Re s>0$. So
$E_\rho(s)\ne0$ for $\Re s>1$. On $\Re s=1$ apply Lemma~\ref{pole} to the unitary
sums $\one$ and $A$: for $S$ as there and real $t$,
\[
 -\ord_{s=1+it}L^S(s,\one^\vee\times A)=\pair{\one}{A\nr{it}},
\]
which is $d$ for $t=0$ and $0$ otherwise, since $A\nr{it}$ contains $\one$
exactly when $A$ contains $\nr{-it}$. Here $L^S(s,\one^\vee\times A)$ is the
incomplete $L$-function of $\rho$. The omitted finite factors are reciprocals
of polynomials in $q_v^{-s}$ whose roots have absolute value one, so they
are holomorphic and nonzero on $\Re s>0$, as are the gamma factors. Hence
$\Lambda(s,\rho)$ is holomorphic and nonzero on $\Re s=1$ except at $s=1$, where
it has a pole of order exactly $d$. So $E_\rho(1+it)\ne0$ for every real $t$.
For $\Re s\le0$ use $E_\rho(s)=\eps(s,\rho,\psi)E_{\rho^\vee}(1-s)$, with
$\eps(s,\rho,\psi)\ne0$, and apply the preceding to $\rho^\vee$ at $1-s$, using
$\dim(\rho^\vee)^{\Gamma_F}=d$. This proves part~3.

\emph{Growth.} We use two consequences of Stirling's formula
\cite[(5.11.1)]{DLMF}. First, there is $C$ with
$|\Gamma(z)|\le\exp(C(1+|z|)\log(2+|z|))$ for $\Re z\ge1/2$. Second, for
$0<\alpha\le x\le\beta$ there is $C_{\alpha,\beta}$ with
$|\Gamma(x+iy)|\le C_{\alpha,\beta}(1+|y|)^{\beta-1/2}e^{-\pi|y|/2}$.
On $\Re s\ge2$ each Euler factor satisfies $|L_v(s,\rho_v)|\le(1-q_v^{-2})^{-n}$,
so the finite part of $\Lambda(s,\rho)$ is bounded by the $n$-th power of
the Dedekind zeta function at $2$. Also $|\pi^{-s/2}|\le1$ and
$|2(2\pi)^{-s}|\le2$ there. Since \eqref{artinLinf} has at least one gamma
factor, each decaying at least like $e^{-\pi|\Im s|/4}$ on vertical strips,
we obtain on $\Re s\ge2$
\begin{equation}\label{artinLgrowth}
 |E_\rho(s)|\le\exp(C_1(1+|s|)\log(2+|s|)),
\end{equation}
and $E_\rho$ is bounded on each strip $2\le\Re s\le Y$, the polynomial
$(s(s-1))^d$ being absorbed by the exponential decay. On $\Re s\le-1$ the
functional equation and $|N(\rho)^{1/2-s}|=N(\rho)^{1/2-\Re s}$ give the same
two bounds, applying the preceding to $\rho^\vee$ at $1-s$.

On the strip $-1\le\Re s\le2$ the function $E_\rho$ is entire of some finite
order $\kappa$ and bounded by some $M$ on both boundary lines. Choose an
integer $a$ with $2a>\kappa$ and put $h(s)=(-1)^{a+1}\Re\,(s-1/2)^{2a}$. With
$s-1/2=x+iy$ and $|x|\le3/2$, only even powers of $iy$ contribute to the
real part, so $h(s)=-y^{2a}+O(1+y^{2a-2})$. Thus $h\le C_0$ on the strip, and
$|E_\rho(s)|e^{\epsilon h(s)}\to0$ as $|y|\to\infty$ there for each $\epsilon>0$.
The maximum principle on rectangles gives
$|E_\rho(s)|e^{\epsilon h(s)}\le Me^{\epsilon C_0}$ on the strip. Letting
$\epsilon\downarrow0$ gives $|E_\rho|\le M$ there.

Hence $E_\rho$ is bounded in every vertical strip, and
\eqref{artinLgrowth} holds for all $s$ after enlarging $C_1$. For $\delta>0$,
$C_1(1+|s|)\log(2+|s|)\le|s|^{1+\delta}+\log K$ for a suitable $K$, which is
part~1.
\end{proof}

In these proofs (SH) enters only through
Proposition~\ref{trcondlist}(i), which supplies the unitary sum $A_\rho$; the
other ingredients are proved here or in the cited literature. The zero location for $E_\rho$ follows
separately in the paragraph after Corollary~\ref{artinRH}.

Corollary~\ref{sacor} concerns the passage from Galois representations to
automorphic representations. The converse passage uses, in addition, the finiteness
law (Ar) of \S\ref{lgroute}, which holds over every number field by \cite[Theorem~61.373F]{LiuLG}. (Ar) is a statement about cusps and
representations of Galois groups alone and does not involve a group $L$. By (Ar)
\emph{over} $F$ we mean (Ar) with $K=F$. By
Lemma~\ref{archemb}, a parameter is trivial on $\C^\times$ exactly when its infinitesimal
character is zero relative to every embedding. So the class $\mathcal A$ of (Ar)
consists of the cusps whose parameters are trivial on $\C^\times$ at every
archimedean place.

\begin{cor}\label{convartin}
Let $F$ be a number field. Let $A$ be a unitary sum of rank $n\ge0$ over $F$.
If a continuous $\rho\colon\Gamma_F\to\GL_n(\C)$ matches $A$ at every place, then
the parameter of $A_v$ is trivial on $\C^\times\subset W_{F_v}$ at every archimedean
place $v$. Conversely, if the parameter of $A_v$
is trivial on $\C^\times$ at every archimedean $v$, then there is a continuous
$\rho\colon\Gamma_F\to\GL_n(\C)$ matching $A$ at every place. It is unique up to
isomorphism, and $A$ is a cusp exactly when $\rho$ is irreducible.
\end{cor}
\begin{proof}
Let $\rho$ match $A$ at every place, and let $v$ be archimedean. Then $\rho_v$ is the
composite of $W_{F_v}\to\Gal(\bar F_v/F_v)$ with the map to $\Gamma_F$ given by an
embedding, and with $\rho$. The first map is trivial on $\C^\times$: for complex
$v$ the group $\Gal(\bar F_v/F_v)$ is trivial, and for real $v$, $\C^\times$ is the kernel of
$W_\R\to\Gal(\C/\R)$. So the parameter $\rho_v$ of $A_v$ is trivial on $\C^\times$.

For the converse, apply Proposition~\ref{trcondlist}(i) to (SH)
to obtain condition~3 of Proposition~\ref{sa09} over $F$.
The case $n=0$ is trivial, so let $A=\sum_{i=1}^r\pi_i$ with
unitary cusps $\pi_i$ of rank $n_i$. The parameter of $A_v$ is the direct sum
of those of the $\pi_{i,v}$, so each $\pi_i$ has archimedean parameters trivial
on $\C^\times$, that is, $\pi_i\in\mathcal A$. By (Ar) over $F$, which is \cite[Theorem~61.373F]{LiuLG}, there is a continuous
$r_i\colon\Gamma_F\to\GL_{n_i}(\C)$ with finite image such that $r_i(\Phi_v)$ has the Satake
multiset of $\pi_{i,v}$ as eigenvalues at almost all finite $v$. By condition~3
of Proposition~\ref{sa09}, a unitary sum $A_i$ is matched by $r_i$ at every place.
At almost all finite $v$, both $A_{i,v}$ and $\pi_{i,v}$ are unramified with
the eigenvalues of $r_i(\Phi_v)$. So $A_i=\pi_i$ by Lemma~\ref{pole}. Thus $\pi_i$ is
matched by $r_i$ at every place, and $\rho=\bigoplus_ir_i$ matches $A$ at every place.
It is unique up to isomorphism by Lemma~\ref{uncond}(iv).

If $\rho$ is irreducible then $r=1$, since each $r_i$ is nonzero. Conversely, let $r=1$, so
$\rho\simeq r_1$ is matched by the cusp $\pi_1$ at every place. If $r_1=s\oplus s'$ with
$s,s'\ne0$, condition~3 of Proposition~\ref{sa09} gives unitary sums matched by
$s$ and $s'$. Their sum is matched by $r_1$ at every place, so it equals $\pi_1$ by
Lemma~\ref{pole}, which is impossible because it has length at least two.
\end{proof}

Conversely, the conclusion for all such $A$ implies (Ar) over $F$. Indeed, the conclusion of the converse,
applied to a cusp in $\mathcal A$, gives a representation matching it at
every place, which has finite image by Lemma~\ref{uncond}(iv). So, given the conditions of
Proposition~\ref{sa09} over $F$, the converse implication (for all such $A$) is equivalent to (Ar) over $F$.
This equivalence holds separately over each $F$.
The law (Ar) itself comes from \cite[Theorem~61.373F]{LiuLG}, which derives it from the frame
conditions (Comp) and (Int) of \cite[\S61.10]{LiuLG}; neither (LG) nor the criterion of
Theorem~\ref{singlethm} gives it. For $F=\Q$ and $n=2$ the cusps in $\mathcal A$
include those attached to Maass forms of Laplace eigenvalue $1/4$, so (Ar) contains
the attachment of Galois representations to them.

\paragraph{The zeros.} For a unitary cuspidal automorphic representation
$\pi$ of $\GL_n(\A_F)$ let $L(s,\pi)$ be the product of the standard local
factors $L_v(s,\pi_v)$ over the finite places,
$G_\pi(s)$ the product of the archimedean factors, written as a product of
$\Gamma_\R(s+\mu_j)$, $j\le n[F:\Q]$, $C_\pi=|D_F|^n\Nm\mathfrak q_\pi$ with
$\mathfrak q_\pi$ the conductor, and $\Lambda_\pi(s)=C_\pi^{s/2}G_\pi(s)L(s,\pi)$.
Write $\pi=\pi_0\nr{it}$ with $t\in\R$ and the central character
of $\pi_0$ trivial on the diagonally embedded positive reals,
as in the proof of Lemma~\ref{pole}. Put $a_{\pi_0}=1$ for the trivial
representation of $\GL_1$ and $a_{\pi_0}=0$ otherwise. Define
\[
 H_\pi(s)=[(s+it)(s+it-1)]^{a_{\pi_0}}\Lambda_\pi(s).
\]
At every place $v$, including the archimedean ones, the local factors satisfy $L_v(s,\pi_v)=L_v(s+it,\pi_{0,v})$.
Thus $H_\pi(s)$ differs from $H_{\pi_0}(s+it)$ by a nowhere
vanishing conductor factor. The translation preserves real parts.

\paragraph{Related zero-location results.}
For the Riemann zeta function and Dirichlet $L$-functions see,
respectively, the two versions \cite{LiuZeta09,LiuDir09}.
For Dedekind zeta functions see \cite{Axiom09,LiuCM09} for totally real
and CM fields and \cite{OpenERH09,LiuDed09,Scott09} for general number
fields. For Artin $L$-functions of finite-image representations over
every number field see also \cite[Thm.~1.1, p.~1]{OpenAH09}. The arithmetic tensor geometry used in \cite{OpenERH09} is
developed in \cite{OpenATG09}. For finite-order Hecke characters see the Frobenius correlation
argument of \cite{LiuFrob09} and the trace comparison of \cite{LiuMas09}.
Scott's interval estimate for signed Frobenius correlations
\cite{ScottSigned09} assumes Artin holomorphy and the critical-line
hypothesis.
For Artin holomorphy and related zero questions see
\cite{ChenArt09,LiuArt09,GoelWeil09}. The distinction matters here:
Brauer induction gives a quotient of Hecke functions, so locating their
zeros need not rule out poles of the quotient on the critical line.
Our direct argument below applies \cite[Theorems~A.1 and~1.1(2)]{LiuFR}
to finite-order characters. The separate automorphic argument uses a
zero hypothesis for general unitary cusps in ranks at least two.

We use Definition~1.1 of \emph{Grand Riemann for automorphic lifts}
\cite{LiuGR} in the following form.

\textbf{Hypothesis (StdRH).} \emph{For every number field $F$, every $n\ge2$
and every unitary cuspidal automorphic representation $\pi$ of
$\GL_n(\A_F)$, every zero of $H_\pi$ has real part $1/2$.}

Only the case $t=0$ is needed below.

\begin{cor}\label{artinRH}
With (StdRH) in ranks at least two, (SH) gives the following
alternative proof of zero location. For every number field $F$ and every continuous
$\rho\colon\Gamma_F\to\GL_n(\C)$, $n\ge1$, every
zero of $E_\rho(s)=(s(s-1))^d\Lambda(s,\rho)$, $d=\dim\rho^{\Gamma_F}$, has real
part $1/2$.
\end{cor}

\begin{proof}
Write $\rho=\rho_1\oplus\dots\oplus\rho_m$ with $\rho_i$ irreducible. By
Corollary~\ref{sacor} each $\rho_i$ is matched at every place by a unitary
cusp $\pi_i$, $A_\rho=\pi_1\boxplus\dots\boxplus\pi_m$, and the trivial
character of $\GL_1$ occurs among the $\pi_i$ exactly $d$ times. The central
character of $\pi_i$ and the Hecke character of $\det\rho_i$ agree at almost
all finite places, so they are equal by Lemma~\ref{pole} in rank one.
Since $\det\rho_i$ has finite order, it is trivial on the positive
reals, and $a_{\pi_i}$ is defined, with $\sum_ia_{\pi_i}=d$. Matching at every
place gives $L_v(s,\rho_v)=\prod_iL_v(s,\pi_{i,v})$ at every place $v$,
including the archimedean ones. Hence
$\Lambda(s,\rho)=\prod_iC_{\pi_i}^{-s/2}\Lambda_{\pi_i}(s)$ and
\[
 E_\rho(s)=\Bigl(\prod_iC_{\pi_i}\Bigr)^{-s/2}\prod_iH_{\pi_i}(s).
\]
The exponential factor has no zeros. By Proposition~\ref{artinL} the left
side is entire and not identically zero, and each $H_{\pi_i}=C_{\pi_i}^{s/2}E_{\rho_i}$ is entire
by the same proposition applied to $\rho_i$, since $\dim\rho_i^{\Gamma_F}=a_{\pi_i}$. So every zero of $E_\rho$ is a
zero of some $H_{\pi_i}$. For rank at least two apply (StdRH) of \cite[Definition~1.1]{LiuGR}.
In rank one apply \cite[Theorems~A.1 and~1.1(2)]{LiuFR} as below.
\end{proof}

\paragraph{Zeros via Hecke $L$-functions.}
Applying Theorem~A.1 of \emph{The Riemann zeta function and Hecke characters} \cite{LiuFR} supplies (17.1) there
with the same rectangle, binary logarithms, entry count including
zeros and denominator bound on the sum of restrictions. Thus
Theorem~1.1(2) of \cite{LiuFR} applies over every number field.
For the alternative tensor result see \cite[Theorem~1.1(2)]{LiuRHv1}.

Let $\rho$ be any continuous representation of $\Gamma_F$. By
Brauer's induction theorem and the additivity and inductivity of the local
$L$-factors, including the archimedean ones,
$\Lambda(s,\rho)=e^{bs}\prod_j\Lambda(s,\chi_j)^{n_j}$ with integers $n_j$ and
completed $L$-functions of primitive Hecke characters $\chi_j$ of finite order
of finite extensions of $F$. By Hecke these are holomorphic except for simple
poles at $s=0,1$ when $\chi_j$ is trivial, and they have no zeros outside
$0<\Re s<1$. The meromorphic function $E_\rho(s)=(s(s-1))^d\Lambda(s,\rho)$,
$d=\dim\rho^{\Gamma_F}$, has order zero at $s=0$ and $s=1$ (Proposition~\ref{artinL}(3) by (SH),
or directly: by Frobenius reciprocity $\Lambda(s,\rho)$ has order
$-\sum_{\chi_j=\mathbf 1}n_j=-\langle\rho,\mathbf 1\rangle=-d$ there). Hence every zero of
$E_\rho$ is a zero of some $\Lambda(s,\chi_j)$ with $n_j>0$.
Applying the cited theorem to these finite-order characters gives
$\Re s=1/2$ at every such zero. The pole-removing factors for a
trivial character do not affect the open strip. This argument
requires neither (SH) nor (StdRH) in higher rank.
If $\rho$ is monomial (if its
image is an M-group, for instance supersolvable), the $n_j$ can be taken nonnegative, and
Hecke's theorem shows directly that $E_\rho$ is entire.

\subsection{Removing auxiliary characters}\label{charremsec}
One way to obtain the weak induction of
Proposition~\ref{lgprop} without a Langlands group is to establish
the automorphy of $\operatorname{ind}\sigma$ only after twisting by a finite family of
characters, and then remove the characters. This subsection proves the
combinatorial part of that step. It is only
a lemma about trace functions: it says nothing about where the twisted
automorphic data would come from.

For each prime $p$ write $W_p$ for the Weil group of $\Q_p$ and $I_p$ for
its inertia subgroup. A \emph{trace system} is a family $c=(c_p)_p$ of
functions $c_p\colon W_p\to\C$, one for each prime. Trace systems are
added and multiplied pointwise. The system $c$ is \emph{unramified at $p$}
if $c_p(w)=c_p(1)$ for all $w\in I_p$. For a finite multiset $A$ of trace
systems write $\Sigma A=\sum_{c\in A}c$. For finite multisets $A$ and $X$
write $A\cdot X$ for the multiset of products $c\chi$, $c\in A$, $\chi\in X$,
counted with multiplicity, so that $\Sigma(A\cdot X)=\Sigma A\cdot\Sigma X$. For
a set $Q$ of primes, $A_{Q}$ denotes the submultiset of members of $A$
that are unramified at every prime outside $Q$.

\begin{lem}\label{charrem}
Let $\mathcal C$ be a set of trace systems with the following two
properties.
\begin{enumerate}
\item[(T1)] Every $c\in\mathcal C$ is unramified at almost all primes, and
for every prime $p$ one has $c_p(1)\neq0$ and, for every $w\in I_p$, either
$c_p(w)=c_p(1)$ or $\operatorname{Re}c_p(w)<\operatorname{Re}c_p(1)$.
\item[(T2)] If $A$ and $A'$ are finite multisets in $\mathcal C$ with
$(\Sigma A)_p=(\Sigma A')_p$ for almost all $p$, then $A=A'$.
\end{enumerate}
Let $S$ be a finite set of primes and $t$ a trace system unramified at
every prime outside $S$. For a finite set $P$ of primes, a \emph{solution
for $P$} is a pair $(A,X)$, where $A$ is a finite multiset in $\mathcal C$
and $X$ is a finite set of trace systems, such that:
\begin{enumerate}
\item[(S1)] every $\chi\in X$ lies in $\mathcal C$, satisfies $c\chi\in\mathcal C$
for all $c\in\mathcal C$, and is unramified at every $p\in P$; and a
member of $X$ unramified at every prime equals $1$;
\item[(S2)] $1\in X$;
\item[(S3)] $(\Sigma A)_p=t_p\,(\Sigma X)_p$ for almost all primes $p$
and for every $p\in P\setminus S$.
\end{enumerate}
If a solution exists for every finite set $P$ of primes, then there is a
finite multiset $U$ in $\mathcal C$ with the following property: for every
prime $p\notin S$, every solution $(A',X')$ for $S\cup\{p\}$ and every
$w\in W_p$ with $\chi_p(w)=1$ for all $\chi\in X'$, one has
$(\Sigma U)_p(w)=t_p(w)$. In particular $(\Sigma U)_p=t_p$ at every prime
$p\notin S$ for which some solution for $S\cup\{p\}$ has $\chi_p\equiv1$ for
all its members $\chi$.
\end{lem}

\begin{proof}
\emph{Step 0.} Let $(A,X)$ be a solution for $P$, let $Q\subseteq P$, and let
$U$ be a finite multiset in $\mathcal C$ whose members are unramified at
every prime outside $Q$. We claim $(U\cdot X)_{Q}=U$. The products $c\cdot1$
give $U$, and $1$ occurs once in $X$ because $X$ is a set. Suppose
$c\in U$ and $\chi\in X$ with $\chi\neq1$, and $c\chi$ is unramified outside
$Q$. For $p\notin Q$ and $w\in I_p$ we get
$c_p(1)\chi_p(w)=c_p(w)\chi_p(w)=c_p(1)\chi_p(1)$, and $c_p(1)\neq0$ by (T1),
so $\chi$ is unramified at $p$. For $p\in Q\subseteq P$, $\chi$ is
unramified at $p$ by (S1). So $\chi$ is unramified everywhere, hence $\chi=1$ by (S1), a
contradiction.

\emph{Step 1.} Let $(A,X)$ be a solution for some $P\supseteq S$. By (T1)
and finiteness there is a finite set $Q\supseteq S$ such that every member
of $A$ and of $X$ is unramified outside $Q$. We claim that every solution
$(A',X')$ for a set $P'\supseteq Q$ satisfies
\[
\text{(i)}\ A=A'_{S}\cdot X,\qquad \text{(ii)}\ A_{S}=A'_{S}.
\]
The multisets $A\cdot X'$ and $A'\cdot X$ lie in $\mathcal C$ by (S1). By
(S3), for almost all $p$,
\[
\Sigma(A\cdot X')_p=t_p(\Sigma X)_p(\Sigma X')_p=\Sigma(A'\cdot X)_p,
\]
so $A\cdot X'=A'\cdot X$ by (T2), $S$ being finite. Step 0, applied to
$(A',X')$, $Q\subseteq P'$ and $U=A$, gives $A=(A\cdot X')_{Q}=(A'\cdot X)_{Q}$.
Each $\chi\in X$ is unramified outside $Q$ and has $\chi_p(1)\neq0$ by (T1),
so for $c'\in A'$ the product $c'\chi$ is unramified at $p\notin Q$ exactly
when $c'$ is. Hence $(A'\cdot X)_Q=A'_Q\cdot X$.

Next, $A'_Q=A'_S$. Let $p\in P'\setminus S$. Every $\chi'\in X'$ is
unramified at $p$ by (S1), and so is $t$, so (S3) gives, for $w\in I_p$,
\[
\sum_{c'\in A'}c'_p(w)=t_p(w)\,(\Sigma X')_p(w)=t_p(1)\,(\Sigma X')_p(1)
=\sum_{c'\in A'}c'_p(1).
\]
By (T1) each $\operatorname{Re}c'_p(w)\le\operatorname{Re}c'_p(1)$, with equality only if
$c'_p(w)=c'_p(1)$. Comparing real parts, every $c'\in A'$ is unramified at
$p$. As $Q\setminus S\subseteq P'\setminus S$, a member of $A'$ unramified outside $Q$
is unramified outside $S$, which proves $A'_Q=A'_S$ and so (i).

For (ii), apply Step 0 to $(A,X)$, the set $S\subseteq P$ and $U=A'_S$:
$(A'_S\cdot X)_S=A'_S$. By (i) the left side is $A_S$.

\emph{Step 2.} Let $(A,X)$ be a solution for $S$ and put $U=A_S$, a finite
multiset in $\mathcal C$. Fix $p\notin S$, a solution $(A',X')$ for
$S\cup\{p\}$, and $w\in W_p$ with $\chi_p(w)=1$ for all $\chi\in X'$. Let $Q$ and $Q'$ be the sets that Step 1 attaches to $(A,X)$
and $(A',X')$, and let $(A'',X'')$ be a solution for $Q\cup Q'$. Step 1 for
$(A',X')$ gives $A'=A''_S\cdot X'$, and Step 1 for $(A,X)$ gives
$U=A_S=A''_S$. So $A'=U\cdot X'$, and (S3) at $p$, evaluated at $w$, reads
$(\Sigma U)_p(w)(\Sigma X')_p(w)=t_p(w)(\Sigma X')_p(w)$. By the choice of $w$,
$(\Sigma X')_p(w)=|X'|\ge1$ by (S2). Dividing, $(\Sigma U)_p(w)=t_p(w)$.
\end{proof}

\medskip\noindent\emph{Remark.} The intended $\mathcal C$ consists of the trace systems
$p\mapsto\operatorname{tr}\varphi_{\pi,p}$ of the local Langlands parameters
\cite{HaT,HenLLC} of unitary cuspidal automorphic representations $\pi$ of
$\GL_m(\A_\Q)$, $m\ge1$, restricted to $W_p$. Property (T1) holds because
such a parameter has finite image on $I_p$, so the eigenvalues of
$\varphi_{\pi,p}(w)$, $w\in I_p$, are roots of unity and
$\operatorname{tr}\varphi_{\pi,p}(w)$ has real part at most $m$, with equality
exactly when $\varphi_{\pi,p}(w)$ is the identity. Property (T2) follows
from Lemma~\ref{pole}: the members of $A$ and $A'$ come from unitary
cusps; at primes where all members are unramified, equality of
$(\Sigma A)_p$ and $(\Sigma A')_p$ on Frobenius powers gives equal
multisets of Satake parameters; two isobaric sums agreeing at almost every prime are equal, and
equal multisets of cusps give equal multisets of trace systems.

For $X$ one takes the characters of $\operatorname{Gal}(k/\Q)$ of an abelian
field $k$ in which every prime of $P$ splits completely, viewed as finite
order Hecke characters: twisting preserves cuspidality and unitarity,
the local Langlands correspondence is compatible with twists, and a
finite order Hecke character of $\Q$ unramified at every prime is
trivial, since $\A_\Q^\times=\Q^\times\cdot(\R_{>0}\times\widehat\Z^\times)$.
With $t$ the trace system of $\operatorname{ind}_K^\Q\varphi_\sigma$, (S3)
compares the traces on $W_p$ of the twist by $\bigoplus_{\chi\in X}\chi$
and of the sum $\boxplus_{c\in A}\pi_c$, where $\pi_c$ has trace system $c$.
It requires equality at almost all primes and at each prescribed
$p\in P\setminus S$. The exceptional set outside $P$ may depend on the
solution. Equality on $W_p$ alone need not determine monodromy.
The lemma does not construct such solutions for every $P$.
\medskip

For abelian fields in which the primes of $P$ are only unramified, the
characters need not be trivial on $W_p$, $p\in P$, but are trivial on the
elements whose degree is divisible by the residue degree; so the
degree condition of Corollary~\ref{charremcor} below holds when the
residue degree of every $p\in P$ divides $s$. The next two statements treat
that case.

\begin{lem}\label{exppoly}
Let $f(n)=\sum_{i=1}^r b_i a_i^n$ $(n\ge0)$ with $a_i,b_i\in\C$. If for all
sufficiently large primes $s$ one has $f(sn)=0$ for every $n\ge0$, then
$f\equiv0$.
\end{lem}

\begin{proof}
Combining equal $a_i$ we may assume the $a_i$ distinct. For $i\neq j$ with
$a_j\neq0$ and $a_i/a_j$ a root of unity, let $o_{ij}$ be its order. Choose
a prime $s$ larger than every $o_{ij}$ with $f(s\,\cdot)\equiv0$. If
$a_i^s=a_j^s$ with $i\neq j$, then $a_i$ and $a_j$ are both nonzero, and
$a_i/a_j$ is a root of unity whose order divides $s$ and is less than $s$,
hence equals $1$, which is impossible. So the $a_i^s$ are distinct, and
$\sum_ib_i(a_i^s)^n=0$ for all $n\ge0$. The Vandermonde determinant of the
distinct $a_i^s$ is nonzero, so every $b_i=0$.
\end{proof}

\begin{cor}\label{charremcor}
Let $\mathcal C$, $S$ and $t$ be as in Lemma~\ref{charrem}, and assume in
addition that for every prime $p$, every $w\in W_p$ and every $c\in\mathcal C$
the functions $n\mapsto c_p(w^n)$ and $n\mapsto t_p(w^n)$ are of the form
in Lemma~\ref{exppoly}, as they are for traces of finite-dimensional
representations. Suppose that for every finite set $P$ of primes and every
sufficiently large prime $s$ there is a solution $(A,X)$ for $P$ such
that $\chi_p(w)=1$ for every $\chi\in X$, every $p\in P$ and every $w\in W_p$
whose degree, the image of $w$ in $W_p/I_p\cong\Z$, is divisible by $s$.
Then there is a finite multiset $U$ in $\mathcal C$ with $(\Sigma U)_p=t_p$
for every prime $p\notin S$.
\end{cor}

\begin{proof}
Solutions exist for every finite set, so Lemma~\ref{charrem} gives $U$.
Fix $p\notin S$ and $w\in W_p$. For each sufficiently large prime $s$ take
a solution $(A',X')$ for $S\cup\{p\}$ as in the statement. For $n\ge0$ the
degree of $w^{sn}$ is divisible by $s$, so $\chi_p(w^{sn})=1$ for all
$\chi\in X'$, and Lemma~\ref{charrem} gives $(\Sigma U)_p(w^{sn})=t_p(w^{sn})$.
Lemma~\ref{exppoly}, applied to $n\mapsto(\Sigma U)_p(w^n)-t_p(w^n)$, gives
$(\Sigma U)_p(w)=t_p(w)$.
\end{proof}

\subsection{Zero location along induction}\label{rhdescent}
Weak induction to $\Q$ also transports statements about zeros. We
record the deduction with the zero location over $\Q$ as a named
hypothesis. Nothing else in this paper uses it.

\textbf{Hypothesis (RH$_\Q$).} For every unitary cusp $\pi$ of
$\GL_m(\A_\Q)$ and every finite set $S_0$ of places of $\Q$ containing
$\infty$ and the places where $\pi$ ramifies, the partial $L$-function
$L^{S_0}(s,\pi)=\prod_{p\notin S_0}\prod_{\alpha}(1-\alpha p^{-s})^{-1}$,
with $\alpha$ running over the Satake parameters of $\pi_p$, continues
meromorphically from $\Re s>1$ to $\Re s>1/2$ and has no zeros there.

\begin{prop}\label{rhprop}
Let $K$ be a number field and $\sigma$ a unitary cusp
over $K$ for which $\ind_{K/\Q}\sigma$ has a weak unitary realization.
Given (RH$_\Q$), we have the following conclusions. For every finite set $S$ of places of $K$ containing the infinite
places and those where $\sigma$ ramifies, $L^S(s,\sigma)$ continues
meromorphically to $\Re s>1/2$ and has no zeros there. The same holds
for $L^S(s,\Sigma)$, with $\Sigma$ any unitary isobaric sum each of whose
constituents $\sigma_j$ is a unitary cusp over $K$ for which
$\ind_{K/\Q}\sigma_j$ has a weak unitary realization. In particular, for
a unitary cusp $\sigma'$ over $K$, if $\sigma\boxtimes\sigma'$ has a weak
realization by such a unitary isobaric sum $\Sigma$ over $K$, then the partial Rankin--Selberg
function $L^S(s,\sigma\times\sigma')$ has the same property for $S$
large enough.
\end{prop}
\begin{proof}
Let $B=\boxplus_i\pi_i$ be the weak unitary realization, with unitary
cusps $\pi_i$ over $\Q$. Choose a finite set $S_0$ of places of $\Q$
containing $\infty$, the primes ramified in $K$, the primes below $S$,
the primes where some $\pi_i$ ramifies, and the primes where $B$ and the
formal induction of $\sigma$ have different Satake parameters. Let $S'$
be the set of places of $K$ above $S_0$, so $S\subset S'$. For $p\notin S_0$,
\eqref{pol} gives
\[
 \prod_{w\mid p}\prod_{\beta}(1-\beta q_w^{-s})^{-1}
 =\prod_i\prod_{\alpha}(1-\alpha p^{-s})^{-1},
\]
with $\beta$ over the Satake parameters of $\sigma_w$ and $\alpha$ over
those of $\pi_{i,p}$, since $q_w=p^{f_w}$ and
$\prod_{b}(1-bX^{f_w})$ is the factor of the induced parameter. For
$\Re s>1$ all the Euler products converge absolutely, as for the
unitary cusps in the proof of Lemma~\ref{automatic}, so
\[
 L^{S}(s,\sigma)=\prod_iL^{S_0}(s,\pi_i)\cdot\prod_{w\in S'\setminus S}L(s,\sigma_w),
 \qquad L(s,\sigma_w)=\prod_\beta(1-\beta q_w^{-s})^{-1}.
\]
The right side continues meromorphically to $\Re s>1/2$ by (RH$_\Q$),
which defines the continuation of the left side. For every $s_0$ with
$\Re s_0>1/2$,
\[
 \operatorname{ord}_{s_0}L^S(s,\sigma)=\sum_i\operatorname{ord}_{s_0}L^{S_0}(s,\pi_i)
 +\sum_{w\in S'\setminus S}\operatorname{ord}_{s_0}L(s,\sigma_w)\le0,
\]
since each $L^{S_0}(s,\pi_i)$ has order $\le0$ at $s_0$ by (RH$_\Q$), and
each $L(s,\sigma_w)$, the reciprocal of a polynomial in $q_w^{-s}$, has
order $\le0$ everywhere. Hence $L^S(s,\sigma)$ has no zero at $s_0$.

For a unitary isobaric sum $\Sigma=\boxplus_j\sigma_j$ and $S$ containing the
places where some $\sigma_j$ ramifies, $L^S(s,\Sigma)=\prod_jL^S(s,\sigma_j)$, and
orders add again. For the last assertion, take $S$ to contain the places
where $\sigma\boxtimes\sigma'$ and $\Sigma$ have different Satake parameters. Then
$L^S(s,\sigma\times\sigma')=L^S(s,\Sigma)$ for $\Re s>1$, and the previous case
applies.
\end{proof}

The hypothesis of Proposition~\ref{rhprop} on $\sigma$ is the first
assertion of \eqref{rat}. So, granting strong transfers for every extension, the zero location
over every number field reduces to (RH$_\Q$). The last assertion also
requires a weak tensor product over $K$, which is not among the statements proved here.
Proposition~\ref{rhprop} proves no zero location by itself.

\subsection{What weak induction to \texorpdfstring{$\Q$}{the rationals} contains, and a tensor case}
\label{icosahedral}
Applying (SH), the first assertion of \eqref{rat}, gives automorphy
of Artin representations by Corollary~\ref{sacor}. For
example let $K$ be a quintic field whose Galois closure $M$ has group
$A_5$ or $S_5$. The permutation representation of $\Gal(M/\Q)$ on the
five embeddings of $K$ is $1\oplus V_4$ with $V_4$ irreducible of
dimension four. A weak induction of the trivial character of $K$ is then an
isobaric sum $1\boxplus\Pi$, with $\Pi$ matching $V_4$ at almost all
primes, by Lemma~\ref{pole} and the pole orders at $s=1$ of the Artin
$L$-functions of $1\oplus V_4$ and of its tensor square. Thus \eqref{rat}
contains the automorphy of
$V_4$ for every such field. The next proposition gives this when the
group is $A_5$ and $M$ has a complex place. For $S_5$ closures it is
known under local conditions at infinity and at $5$
\cite[Theorem~1.1]{Cal}. An independent proof of (SH) must account
also for the remaining $S_5$ cases and for totally real $A_5$ closures.

\begin{prop}\label{icos}
Let $M/\Q$ be Galois with group $A_5$ and not totally real. Each
irreducible representation of $\Gal(M/\Q)$ of dimension at most four
corresponds at almost all primes to a cuspidal automorphic
representation of $\GL_n(\A_\Q)$, $n\in\{1,3,4\}$. In particular, for
a quintic subfield $K$ of $M$ and every unitary Hecke character
$\xi$ of $\Q$, the character $\xi\circ N_{K/\Q}$ has a weak unitary
induction to $\Q$, namely $\xi\boxplus(\Pi\otimes\xi)$ with $\Pi$
cuspidal on $\GL_4$. The irreducible representation of dimension five
corresponds at almost all primes to an isobaric unitary sum on
$\GL_5(\A_\Q)$, by Kim's symmetric fourth power lift
\cite[Theorem~B]{Kim03}. Consequently, for every subfield $K'$ of $M$
and every character $\chi$ of $\Gal(M/K')$, the Hecke character of $K'$
attached to $\chi$ by class field theory has a weak unitary induction
to $\Q$.
\end{prop}
\begin{proof}
Let $\tilde A$ be the binary icosahedral group, the unique
nonsplit central extension of $A_5$ by $\{\pm1\}$, and let $r,r'$ be
its two irreducible representations of dimension two. They are
faithful and differ by the outer automorphism of $A_5$. On a fixed
element of order ten their traces are $(1+\sqrt5)/2$ and $(1-\sqrt5)/2$,
in one order or the other, and both traces vanish on elements of order
four. Each element of order five of $A_5$ lifts to an element of order ten. The
character table of $A_5$ then gives
\[
  \operatorname{Ad} r\simeq V_3,\qquad \operatorname{Ad}r'\simeq V_3',
  \qquad r\otimes r'\simeq V_4
\]
for the irreducible representations of $A_5$ of dimensions $3,3,4$.
For $r\otimes r'$ the traces are $4,0,1,-1,-1$ on the classes of
orders $1,2,3,5,5$. These are computed on lifts of orders $1,4,3,10,10$,
using $(1+\sqrt5)(1-\sqrt5)/4=-1$ and the trace $-1$ of $r$ and $r'$
on elements of order three. The adjoint traces
are $\operatorname{tr}(g)^2-1$, namely $3,-1,0$ and
$(1\pm\sqrt5)/2$. The only character of $A_5$ is trivial.

Let $\phi\colon\Gamma_\Q\to\Gal(M/\Q)\simeq A_5$. The projective
representations $\bar r\circ\phi$ and $\bar r'\circ\phi$ lift to
continuous representations $\rho,\rho'\colon\Gamma_\Q\to\GL_2(\C)$ with
finite image. Indeed their obstruction lies in $H^2(\Gamma_\Q,\mu_\infty)$,
which vanishes by \eqref{tate}. For $g\in\Gamma_\Q$ choose
$\tilde g\in\tilde A$ over $\phi(g)$. Then $\rho(g)=\lambda(g)r(\tilde g)$
and $\rho'(g)=\lambda'(g)r'(\tilde g)$ for scalars $\lambda(g),\lambda'(g)$.
Changing $\tilde g$ to $-\tilde g$ changes both scalars by $-1$.
Hence $\rho\otimes\rho'(g)=\lambda\lambda'(g)\,V_4(\phi(g))$ is well
defined. The function $\chi=\lambda\lambda'$ is multiplicative, since
$\rho\otimes\rho'$ and $V_4\circ\phi$ are homomorphisms and $\chi(g)$ is a
scalar. The function $\chi$ is continuous, being a matrix coefficient ratio
of continuous representations, and it has finite order, since $\rho$ and
$\rho'$ have finite image. Similarly
$\operatorname{Ad}\rho=V_3\circ\phi$ and
$\operatorname{Ad}\rho'=V_3'\circ\phi$.

Complex conjugation $c$ has nontrivial image in $A_5$, since $M$ is
Galois and not totally real. Thus $\rho(c)$ is a nonscalar involution.
Its eigenvalues are $1$ and $-1$, so $\det\rho(c)=-1$, and likewise
for $\rho'$. Both are irreducible, since their projective images are
nonabelian. By Serre's modularity conjecture, proved in \cite{KW} (see Corollary~10.2(ii)
there for odd two-dimensional Artin representations; \S10.2, p.~21, in the
preprint numbering), there are cuspidal $\pi,\pi'$ on $\GL_2(\A_\Q)$ whose Satake
parameters at almost all primes are the Frobenius classes of
$\rho,\rho'$. If the normalization of Frobenius in \cite{KW} is opposite
to ours, apply it to $\rho^\vee,\rho'^\vee$, which are again odd and
irreducible; since $V_3,V_3',V_4,V_5$ are self-dual, the only effect below
is to replace $\chi$ by $\chi^{-1}$. Neither $\pi$ nor $\pi'$ is
dihedral: if $\pi\simeq\pi\otimes\eta$ with $\eta\ne1$, then
$\rho\simeq\rho\otimes\eta$ by Chebotarev, and the projective image of
$\rho$ would be dihedral, not $A_5$. Hence the Gelbart--Jacquet lifts
$\operatorname{Ad}\pi,\operatorname{Ad}\pi'$ are cuspidal on $\GL_3$
\cite[Theorem 9.3]{GJ} and match $V_3\circ\phi$ and $V_3'\circ\phi$ at
almost all primes.

By \cite[Theorem M, p.~54]{RamTensor} there is an isobaric $\pi\boxtimes\pi'$
on $\GL_4(\A_\Q)$ whose local factors at the unramified primes are
those of $\rho\otimes\rho'$. By the cuspidality criterion there, applicable since neither $\pi$ nor $\pi'$ is
dihedral, it is cuspidal unless $\pi'\simeq\pi\otimes\mu$ for a Hecke character
$\mu$. In that case $\mu$ has finite order: the Satake parameters of $\pi,\pi'$
at almost all primes lie in a fixed group $\mu_N$ of roots of unity,
since $\rho,\rho'$ have finite image, so $\mu(p)^N=1$ at almost all $p$
and $\mu^N=1$ by multiplicity one for $\GL_1$. The traces
of $\rho'$ and $\rho\otimes\mu$ would
agree at almost all primes, so $\rho'\simeq\rho\otimes\mu$ by Chebotarev.
Then $\operatorname{Ad}\rho'\simeq\operatorname{Ad}\rho$, that is
$V_3'\simeq V_3$ since $\phi$ is onto. This is impossible, since their
characters differ on elements of order five. Put
$\Pi=(\pi\boxtimes\pi')\otimes\chi^{-1}$, with $\chi$ viewed as a Hecke
character by class field theory. Then $\Pi$ is cuspidal and matches
$V_4\circ\phi$ at almost all primes. Its central character is $\det V_4\circ\phi$, of finite order, so the
cusp $\Pi$ is unitary.

For dimension five, $\operatorname{Sym}^4r$ factors through $A_5$ and
has traces $5,1,-1,0,0$ on lifts of orders $1,4,3,10,10$. Indeed for
eigenvalues $\zeta^{\pm1}$ the trace is
$\zeta^4+\zeta^2+1+\zeta^{-2}+\zeta^{-4}$, and $2\cos(4\pi/5)+2\cos(2\pi/5)=-1$.
These are the traces of the five-dimensional irreducible $V_5$ of
$A_5$, so $\operatorname{Sym}^4r\simeq V_5$. Since $\det r=1$ we get
$\operatorname{Sym}^4\rho(g)=\lambda(g)^4V_5(\phi(g))$ and
$\lambda^4=(\det\rho)^2$, so that
$V_5\circ\phi=\operatorname{Sym}^4\rho\otimes(\det\rho)^{-2}$. By
Kim's theorem \cite[Theorem~B]{Kim03}, also recorded in
\cite[\S4, part~3]{CPSicm}, for a cuspidal $\pi$ on
$\GL_2(\A_F)$, $F$ a number field, there is an automorphic
representation $\operatorname{Sym}^4\pi$ of $\GL_5(\A_F)$ whose local
components are the local symmetric fourth power lifts of those of
$\pi$. We use this only at the primes where $\pi$ is unramified. There the Satake parameters are the symmetric fourth powers
of those of $\pi$. Twist by $\omega_\pi^{-2}$, where $\omega_\pi$ is the
central character of $\pi$, which corresponds to $\det\rho$. Its cuspidal
support \cite[\S12, proof of Theorem~4, pp.~204--205]{CPS} is an
isobaric sum matching $V_5\circ\phi$ at almost all primes. It is
unitary by the argument of Lemma~\ref{automatic}, since the traces of
$V_5\circ\phi$ are bounded. We do not assert cuspidality here.

For the last assertion, $\Ind_K^\Q(\xi\circ N_{K/\Q})=\xi\otimes\Ind_K^\Q1$
and $\Ind_K^\Q1=1\oplus V_4$, as $A_5$ acts doubly transitively on the
five embeddings, the stabilizer $A_4$ being transitive on the other four. At a prime unramified in $M$ and for $\xi$, the
Euler factors of $\xi\circ N_{K/\Q}$, grouped over $p$, are those of
$\xi\otimes(1\oplus V_4)$. They are therefore those of
$\xi\boxplus(\Pi\otimes\xi)$. For a general subfield $K'$ and character $\chi$ of
$\Gal(M/K')$, decompose $\Ind_{K'}^\Q\chi$ into irreducible
representations of $A_5$ and add the corresponding realizations.
\end{proof}

\begin{cor}\label{s5}
Let $K$ be a quintic field whose Galois closure $M$ has group $S_5$.
Suppose complex conjugation lies in the class of $(12)(34)$, $M/\Q$ is
unramified at $5$, and $\mathrm{Frob}_5$ lies in the class of
$(12)(34)$. Then for every unitary Hecke character $\xi$ of $\Q$,
$\xi\circ N_{K/\Q}$ has a weak unitary induction to $\Q$, namely
$\xi\boxplus(\Pi\otimes\xi)$ with $\Pi$ cuspidal on $\GL_4$.
\end{cor}
\begin{proof}
As $S_5$ acts doubly transitively on the five embeddings,
$\Ind_K^\Q1=1\oplus V_4$ with $V_4$ irreducible of dimension four. By
\cite[Theorem~1.1]{Cal} there is a cuspidal $\Pi$ on $\GL_4(\A_\Q)$ with
$L(\Pi,s)=L(V_4,s)$. Equal Euler products have equal Euler factors at
every prime. At the almost all primes unramified in $M$ at which $\Pi$
is unramified, the Satake parameters therefore agree, which suffices
for weak matching. The central character of $\Pi$ agrees with
$\det V_4$ at almost all primes, hence equals it, so it has finite
order and the cusp $\Pi$ is unitary. Conclude as in the last paragraph of the proof of
Proposition~\ref{icos}.
\end{proof}
We cite the arXiv version of \cite{Cal}. Its hypothesis on complex
conjugation is essential to its method.

\begin{prop}\label{s5asai}
Let $M/\Q$ be Galois with group $S_5$, let $k$ be its quadratic
subfield, and suppose $k$ is real and $M$ is not totally real. Let
$V_4$ be the irreducible constituent of dimension four of the
permutation representation of $S_5$ on five letters, and let
$\varepsilon$ be the sign character. Then $V_4$ and $V_4\otimes\varepsilon$
correspond at almost all primes to isobaric unitary sums on
$\GL_4(\A_\Q)$. Consequently the conclusion of Corollary~\ref{s5}
holds for the quintic subfields of $M$, with $\Pi$ an isobaric unitary
sum on $\GL_4$ instead of a cusp.
\end{prop}
\begin{proof}
Let $\phi\colon\Gamma_\Q\to\Gal(M/\Q)\simeq S_5$. Since $k$ is real,
every complex conjugation $c$ fixes $k$, so $\phi(c)\in A_5$, and
$\phi(c)\ne1$ since $M$ is not totally real. We use the notation
$\tilde A,r,r'$ of the proof of Proposition~\ref{icos}. Restricted to
$A_5$, $V_4$ is irreducible and isomorphic to $r\otimes r'$, as
computed there.

As in that proof, $\bar r\circ\phi|_{\Gamma_k}$ lifts to a continuous
$\rho\colon\Gamma_k\to\GL_2(\C)$ with finite image, by \eqref{tate}
for $k$. At each real place $v$ of $k$ the complex conjugation $c_v$
satisfies $\phi(c_v)\ne1$ by the first paragraph, so $\rho(c_v)$ is a
nonscalar involution and $\det\rho(c_v)=-1$. Thus $\rho$ is totally
odd. It is irreducible, since its projective image is $A_5$. By
Pilloni and Stroh \cite[Th\'eor\`eme~0.3]{PS16}, which states that a
totally odd irreducible two-dimensional complex representation of the
absolute Galois group of a totally real field is attached to a Hilbert
cuspidal eigenform of weight one, there is a cuspidal $\pi$ on
$\GL_2(\A_k)$ whose Satake parameters at almost all places are the
Frobenius classes of $\rho$.

By Ramakrishnan \cite[Theorem~D(a) and \S3, (3.23)--(3.29)]{RamGO}
there is an isobaric automorphic representation
$\mathrm{As}(\pi)$ of $\GL_4(\A_\Q)$ with
$L(s,\mathrm{As}(\pi))=L(s,\pi,\mathrm{As})$. At the primes where
$\pi$ and $\mathrm{As}(\pi)$ are unramified the Euler factors agree,
so the Satake parameters of $\mathrm{As}(\pi)$ there are the Asai
parameters of those of $\pi$. These are the Frobenius classes of the
tensor induction $A=\otimes\text{-}\Ind_k^\Q\rho$, a four-dimensional
representation of $\Gamma_\Q$ whose restriction to $\Gamma_k$ is
$\rho\otimes\rho^s$, where $s\in\Gamma_\Q\smallsetminus\Gamma_k$ and
$\rho^s(g)=\rho(sgs^{-1})$ (using $s^{-1}gs$ instead gives an
isomorphic representation, since $s^2\in\Gamma_k$).

We check this. At a
prime $p$ split in $k$ the Frobenius of $A$ is $t_1\otimes t_2$, where
$t_1,t_2$ are the Frobenius classes of $\rho$ at the two primes above
$p$. At an inert $p$, let $\rho(\mathrm{Frob}_p^2)$ have eigenvalues
$a,b$, with $\mathrm{Frob}_p^2$ the Frobenius of the prime of $k$ above
$p$. Then $\mathrm{Frob}_p$ acts on $\rho\otimes\rho^s$ by
$x\otimes y\mapsto \rho(\mathrm{Frob}_p^2)y\otimes x$ in a suitable basis, with eigenvalues
$a,b,\pm\sqrt{ab}$, so the local factor is
$((1-ap^{-s})(1-bp^{-s})(1-abp^{-2s}))^{-1}$. These are the split and
inert unramified Asai factors of \cite[\S3]{RamGO}. We use the same
normalization of Frobenius, arithmetic or geometric, on both sides. If
the matching in \cite{PS16} uses the other normalization, $\pi$ matches
$\rho^\vee$, and then $\mathrm{As}(\pi)$ matches $A^\vee$. The argument
below then applies to $A^\vee$, since $B$ is self-dual, the characters
of $S_5$ being real; only $\gamma$ is replaced by $\gamma^{-1}$.

We compare $A$ with $B=V_4\circ\phi$. Conjugation by $\phi(s)$, an odd
permutation, is an outer automorphism of $A_5$, so $\bar r\circ
\mathrm{Ad}\phi(s)\simeq\bar r'$ as projective representations. Hence
$\rho^s$ lifts $\bar r'\circ\phi|_{\Gamma_k}$, and the argument of the
proof of Proposition~\ref{icos} gives a character $\alpha$ of
$\Gamma_k$ of finite order with $A|_{\Gamma_k}\simeq B|_{\Gamma_k}
\otimes\alpha$. Both sides are irreducible.

We claim that $B|_{\Gamma_k}\otimes\delta\not\simeq B|_{\Gamma_k}$ for
every character $\delta\ne1$ of $\Gamma_k$. Let $\Gamma'=\ker\delta$.
Its image $\phi(\Gamma')$ is a normal subgroup of $A_5$ with abelian
quotient, hence all of $A_5$, so $B|_{\Gamma'}$ is irreducible. An
isomorphism $B|_{\Gamma_k}\to B|_{\Gamma_k}\otimes\delta$ is then a scalar
by Schur's lemma on $\Gamma'$, and a scalar intertwines only if $\delta=1$.

Now $A\otimes B^\vee$ is a representation of $\Gamma_\Q$. The character
$\alpha$ occurs in its restriction to $\Gamma_k$, so $\alpha^s$ occurs
as well, and then $B|_{\Gamma_k}\otimes\alpha^s\simeq A|_{\Gamma_k}
\simeq B|_{\Gamma_k}\otimes\alpha$. By the claim, $\alpha^s=\alpha$.
Since $\Gamma_\Q/\Gamma_k$ is cyclic, $\alpha$ extends to a character
$\beta$ of $\Gamma_\Q$, of finite order. The space
$\mathrm{Hom}_{\Gamma_k}(B\otimes\beta,A)$ is one-dimensional by Schur's
lemma, and $\Gamma_\Q$ acts on it through a character $\varepsilon'$ of
$\Gamma_\Q/\Gamma_k$. A nonzero element is then an isomorphism
$B\otimes\beta\varepsilon'\simeq A$.

Let $\gamma$ be the finite-order Hecke character of $\Q$ attached to
$(\beta\varepsilon')^{-1}$ by class field theory. Then
$\mathrm{As}(\pi)\otimes\gamma$ is an isobaric sum matching $B$ at almost
all primes. It is unitary by the argument of Lemma~\ref{automatic}:
the traces of $B$ are bounded by $4$, so $\mathcal N_s(b)\le16\log\zeta(s)$
is finite for $s>1$, and the second paragraph of that proof applies
verbatim. Twisting by the quadratic character
attached to $\varepsilon$ treats $V_4\otimes\varepsilon$. For the last
assertion, $\Ind_K^\Q1=1\oplus V_4$ for a quintic subfield $K$, and
one concludes as in the last paragraph of the proof of
Proposition~\ref{icos}. We do not assert cuspidality.
\end{proof}
This removes the conditions at $5$ of Corollary~\ref{s5}, without
asserting cuspidality, by the method of \cite{Cal} with \cite{PS16} in
place of the weight one modularity result used there. The removal of
these conditions is due to Khare, La~Rosa and Wiese \cite{KLW}, whose
article we cite for attribution. The proof above is independent of it. The case where complex
conjugation is a transposition, in which $k$ is imaginary quadratic, and
the case of totally real $M$ are outside this argument. For them it
would need the Artin conjecture for an icosahedral representation over
an imaginary quadratic field, or for an even one over the real quadratic field $k$.

\begin{cor}\label{icoscomp}
Let $K$ be as in Proposition~\ref{icos} or Corollary~\ref{s5}, and let
$k/\Q$ be a tower of cyclic extensions. Then $k$ is linearly disjoint
from $K$, and for every unitary Hecke character $\psi$ of $k$, the character
$\psi\circ N_{Kk/k}$ of $Kk$ has a weak unitary induction to $\Q$.
\end{cor}
\begin{proof}
The Galois closure $L$ of $k$ is solvable, so $L\cap M$ is $\Q$ for
$A_5$ and lies in the quadratic subfield for $S_5$. In both cases
$\Gal(M/L\cap M)$, which is $A_5$ or $S_5$, is transitive on the five
embeddings of $K$, so $K\otimes_\Q k=Kk$ is a field, and Mackey's formula therefore gives
$\Ind_{Kk}^k1=\res_k\Ind_K^\Q1$ as representations of $W_k$, and also
locally at each place. Hence
\[
 \Ind_{Kk}^\Q(\psi\circ N_{Kk/k})=\Ind_k^\Q\big(\psi\otimes\Ind_{Kk}^k1\big)
 =\Ind_k^\Q\big(\psi\otimes\res_k(1\oplus V_4)\big)
\]
on the Galois side, at almost all places. On the automorphic side let
$1\boxplus\Pi$ be the weak induction of the trivial character of $K$
given above. By Theorem~\ref{cycthm}, applied successively along the
tower, $\res_{k/\Q}(1\boxplus\Pi)=1\boxplus\res_{k/\Q}\Pi$ exists as an
isobaric sum of unitary cusps whose Satake parameters at almost all
places are the restrictions of those of $1\boxplus\Pi$. Twist by $\psi$,
giving $\psi\boxplus(\psi\otimes\res_{k/\Q}\Pi)$, and apply $\ind_{k/\Q}$,
which exists by Theorem~\ref{cycthm}, summand by summand. The result is an isobaric unitary sum whose Satake parameters
at almost all primes are those of the left side above.
\end{proof}

\begin{cor}\label{strongicos9}
All the weak character inductions to $\Q$ of
Proposition~\ref{icos} and Corollaries~\ref{s5}
and~\ref{icoscomp} are strong, under the same
respective hypotheses.
\end{cor}
\begin{proof}
Compare each formal induction of a Hecke character
with its indicated unitary sum over $\Q$. On the
inducing side the only source cusp has rank one.
On the other side all cusps, of whatever rank,
are over the totally real field $\Q$. The first
assertion of Theorem~\ref{cmfull} therefore applies
without any condition on the signature of the
inducing field or the degree of the cyclic tower.
\end{proof}

\begin{cor}\label{quintic9}
Let $K$ be a quintic field with Galois closure $M$ over $\Q$, put
$G=\Gal(M/\Q)$ and $H=\Gal(M/K)$. Let $\chi$ be a character of $H$,
viewed as a finite-order Hecke character of $K$ by class field theory,
let $\psi$ be a unitary Hecke character of $\Q$, and put
$\xi=\chi\cdot(\psi\circ N_{K/\Q})$. In each of the following cases
$\xi$ has a strong, hence weak, unitary induction to $\Q$:
\begin{enumerate}
\item $G$ is dihedral of order $10$ or the Frobenius group of order $20$;
\item $G\simeq A_5$ and $M$ is not totally real;
\item $G\simeq S_5$, the quadratic subfield of $M$ is real, and $M$ is
not totally real.
\end{enumerate}
For $\chi=\psi=1$, $\xi=1$ is the trivial character of $K$.
These $\xi$ are not suitable in the sense of \S\ref{sarch09}: their
imaginary norm exponents agree at all archimedean places of $K$, of which
there are at least three. So the corollary does not supply
Hypothesis $(\mathrm{WI}_\xi)$ of Theorem~\ref{satest09}.
\end{cor}
\begin{proof}
As representations of $W_\Q$, and locally at every place,
$\Ind_K^\Q\xi\simeq\psi\otimes\Ind_K^\Q\chi$, and $\Ind_K^\Q\chi$ is
the inflation of $\Ind_H^G\chi$. It suffices to find an isobaric unitary
sum $\Sigma$ over $\Q$ matching $\Ind_H^G\chi$ at almost all primes.
Then $\Sigma\otimes\psi$ is a weak unitary induction of $\xi$, and it
is strong by the first assertion of Theorem~\ref{cmfull}, exactly as
in the proof of Corollary~\ref{strongicos9}.

In case~2 take $\Sigma$ from the last assertion of
Proposition~\ref{icos}, with $K'=K$.

In case~3, $H\simeq S_4$ is a point stabilizer, and its characters are
$1$ and the restriction $\varepsilon|_H$ of the sign $\varepsilon$ of
$S_5$. Then $\Ind_H^G1=1\oplus V_4$ and
$\Ind_H^G(\varepsilon|_H)=\varepsilon\otimes(1\oplus V_4)$. Let $1\boxplus\Pi$
be the sum of Proposition~\ref{s5asai} and let $\eta$ be the quadratic Hecke
character of $\Q$ attached to $\varepsilon$. Take $\Sigma=1\boxplus\Pi$
or $\Sigma=\eta\boxplus(\Pi\otimes\eta)$.

In case~1 let $N\simeq C_5$ be the normal Sylow $5$-subgroup of $G$ and
$k=M^N$. Then $G=N\rtimes H$ with $H\simeq C_m$, $m\in\{2,4\}$, so
$k/\Q$ is cyclic of degree $m$. Each nontrivial character $\lambda$ of
$N$ has trivial stabilizer in $H$, so $W_\lambda=\Ind_N^G\lambda$ is
irreducible of dimension $m$. By Mackey's formula, since $HN=G$ and
$H\cap N=1$, $\res_H W_\lambda$ is the regular representation of $H$, so
$W_\lambda$ occurs in $\Ind_H^G\chi$ exactly once by Frobenius
reciprocity. The characters of $G$ are inflated from $G/N\simeq H$, and
exactly one of them, $\mu$, restricts to $\chi$ on $H$. There are
$4/m$ distinct $W_\lambda$, one for each $H$-orbit of nontrivial $\lambda$.
Counting dimensions,
\[
  \Ind_H^G\chi\simeq\mu\oplus\bigoplus_{\lambda}W_\lambda ,
\]
the sum over representatives of these orbits. By class field theory
$\mu$ is a finite-order Hecke character of $\Q$ and $\lambda$ is a
finite-order Hecke character of $k$. By Theorem~\ref{cycthm} the
strong induction $\ind_{k/\Q}\lambda$ exists, and its Satake
parameters at almost all primes are those of $W_\lambda$. Take for
$\Sigma$ the isobaric sum of $\mu$ and of these $\ind_{k/\Q}\lambda$.
\end{proof}

For cyclic quintic $K/\Q$ every unitary Hecke character has a strong
induction to $\Q$ by Corollary~\ref{wicases09}, with $L=K$. For the other
quintic $K/\Q$ the following cases lie outside this construction. First, characters
$\xi$ of $K$ not of the form $\chi\cdot(\psi\circ N_{K/\Q})$. For finite
order $\xi$ the closure of the field cut out by $\xi$ is then larger
than $M$, and by the argument of the proof of Proposition~\ref{sa09} the requirement would follow from
strong Artin over $\Q$ for the constituents of a monomial
representation of dimension five; for $G\simeq A_5$ or $S_5$ its
image is not solvable.

For $G$ of order $10$ or $20$ the restriction of the expected
induction to $k$ is $\ind_{Kk/k}(\xi\circ N_{Kk/K})$, where $Kk=M$ is
cyclic of degree five over $k$, so it exists by Theorem~\ref{cycthm}
and is fixed by $\Gal(k/\Q)$. Its constituents therefore descend to $\Q$, but each only
up to twists by characters of $\Gal(k/\Q)$, and we know no published
result selecting a descent that matches the induced parameters at
almost all primes. Second, for $\chi$ and $\psi$ as above, the cases
of totally real $M$ with group $A_5$ or $S_5$, and of group $S_5$ with
imaginary quadratic subfield. The method above would need the Artin conjecture for even icosahedral
representations over $\Q$ (group $A_5$) or over a real quadratic field
(group $S_5$), and for icosahedral representations over imaginary
quadratic fields; we know no published result giving these.

This tensor construction for a particular family
of characters of quintic fields by itself does not give
induction of arbitrary Hecke characters or of
higher rank cusps over them. More generally the
incomplete identity \eqref{Lpair} presupposes
automorphic realizations on both sides. The
direct descent theorems for solvable groups
cannot supply the missing matches of
Theorem~\ref{potential9}. We make no assumption
of a global parameter bijection in that theorem. For general transfers
we instead apply Theorem~\ref{varymainthm} with \cite[Theorem~FB.6]{LiuSA} and the proportion statement of \cite[Definition~X.3\,(iv)]{LiuSA}
to obtain (SH), and then Theorem~\ref{singlethm} to pass to strong
restriction and induction over arbitrary finite extensions.

\section{A proportion of weak base changes in place of the count}\label{varymain}

Corollary~\ref{auxcount} combines Theorems~\ref{auxthm} and~\ref{countind}.
Here we replace its count $\mathcal C(k,k',L,M)$ and
Theorem~\ref{countind} by two statements, (VM1) and (VM2). The first,
\cite[Theorem~FB.6]{LiuSA}, passes from a count to weak induction. The second,
the proportion statement of \cite[Definition~X.3\,(iv)]{LiuSA}, provides the
count with abelian fields satisfying the first condition of
Theorem~\ref{auxthm}. We show that together they give the criterion of
Theorem~\ref{singlethm}. The count in these statements concerns weak base
change of Hecke data to nilpotent layers, not the count $\mathcal C$.

\smallskip
\noindent\textbf{Definitions.}
All number fields lie in a fixed algebraic closure $\ol\Q$ and are of
finite degree. For a finite place $w$ of an extension over a place $v$
write $f(w/v)$ for the residue degree.

\begin{enumerate}
\item A \emph{setting} is a quadruple $(k,k',K,L)$ of number fields with
$k\subseteq k'\subseteq K\subseteq L$ such that $k'/k$ is abelian and
$L/k'$ and $L/k$ are Galois. A field $M$ is a \emph{nilpotent layer} of
$(k',L)$ if $k'\subseteq M\subseteq L$ and $\Gal(L/M)$ is nilpotent.

\item A CM field $k$ is a \emph{base field} if $k$ is unramified over its
maximal totally real subfield at every finite place, $k$ contains
$\sqrt m$ for some positive integer $m$ that is not a square, and $k$
contains an imaginary quadratic field $\Q(\sqrt{-d})$ with
$d\equiv7\bmod 8$, $d>0$.

\item Let $k$ be a CM field. A finite place $w$ of $k$ is \emph{split} if
it differs from its complex conjugate $\bar w$. A cusp $f$ over $k$ is
\emph{polarised of rank $N$} if it is a unitary cusp of $\GL_N(\A_k)$,
$N$ is odd, and $f$ is regular algebraic and conjugate self-dual.

\item A \emph{tower datum} $\mathcal T$ over a CM field $k$ consists of a
prime $N$; for each embedding $\tau\colon k\to\C$ a set $l(\tau)$ of $N$
distinct integers with $l(\bar\tau)=-l(\tau)$; two disjoint finite sets
$S_d\ne\emptyset$ and $S_f$ of split finite places of $k$, each stable
under complex conjugation; and an integer $e_0\ge N$. Its \emph{gap} is
the largest $g$ with $|a-b|\ge g$ for all distinct $a,b\in l(\tau)$ and
all $\tau$; we require gap at least two. Put $S=S_d\cup S_f$ and
$T(e)=\prod_{w\in S_d}q_w^{\,e}$.

\item For a tower datum and an integer $e\ge2$ the \emph{floor}
$\mathrm{Fl}_e(\mathcal T)$ is the set of families $t=(t_w)_{w\notin S}$
of multisets for which there is a polarised cusp $f$ of rank $N$ with the
following properties. The infinitesimal character of $f$ at $\tau$ is
given by $l(\tau)$, for every $\tau$. For every finite $w\notin S$ the
component $f_w$ is spherical with Satake multiset $t_w$. At every
$w\in S_d$, for some uniformizer $\varpi$, nontrivial additive character
$\psi_0$ of the residue field and matrix $\beta$ over the residue field
with irreducible characteristic polynomial, $f$ contains a nonzero vector
on which each $1+\varpi^{e-1}x$, $x\in M_N(\mathcal O_w)$, acts by
$\psi_0(\tr(\beta\bar x))$. At every $w\in S_f$ the component $f_w$ is
supercuspidal and $f$ contains a nonzero vector fixed by the elements of
$\GL_N(\mathcal O_w)$ whose last row is congruent to $(0,\dots,0,1)$
modulo $\varpi^{e_0}$.

\item For number fields $k\subseteq K$ and a family $t=(t_v)_{v\notin S}$
of multisets indexed by the finite places of $k$ outside a finite set
$S$, say that $t$ \emph{has a weak base change to $K$} if there is an
isobaric sum over $K$ whose component at almost every finite place $w$ of
$K$, over $v\notin S$, is unramified with Satake multiset
$\{a^{f(w/v)}:a\in t_v\}$.

\item For a setting $(k,k',K,L)$ with $k$ a CM field, $H'(k,k',L,K)$ is the
following assertion. For every $N_0$ there is a prime $N\ge N_0$ such
that for every $g_0$ there are a tower datum $\mathcal T$ over $k$ of rank
$N$ and gap at least $g_0$ and real numbers $\delta>0$ and $x_0$ with the
following property. For every $x\ge x_0$ there is an integer $e$ with
$x\le e\le 2x$ and
\[
 \delta\,T(e)^{N(N+1)/4}\le\#\mathcal V_e,
\]
where $\mathcal V_e$ is the set of $t\in\mathrm{Fl}_e(\mathcal T)$ that have
a weak base change to $K$ and to every nilpotent layer of $(k',L)$; this set
is finite.
\end{enumerate}

\smallskip
\noindent\textbf{Statement (VM1).} For every setting $(k,k',K,L)$ in
which $k$ is a base field and $H'(k,k',L,K)$ holds, every unitary cusp
over $K$ has a weak induction by a unitary sum to $k$.

\smallskip
\noindent\textbf{Statement (VM2).} For every number field $K_0$ and
every finite set $Z$ of rational primes, the following holds for every
sufficiently large prime $p$. There are a base field $k$, a finite
abelian extension $k'/\Q$ and a number field $L$ such that
$(k,k',K_0k',L)$ is a setting, every $l\in Z$ is unramified in $k'$ with
all residue degrees dividing the order of $l$ in $(\Z/p\Z)^\times$, and
$H'(k,k',L,K_0k')$ holds.
\smallskip

The bound on $p$ in (VM2) may depend on $K_0$ and $Z$. Since $Z$ is
finite, the sufficiently large primes do not lie in $Z$, so the order of
$l$ modulo $p$ is defined. In a setting $(k,k',K_0k',L)$ with $k'/\Q$
abelian the field $k\subseteq k'$ is abelian over $\Q$.

\begin{thm}\label{varymainthm}
By (VM1) and (VM2), for every number field $K$ and unitary cusp
$\sigma$ over $K$, $\ind_{K/\Q}\sigma$ has a weak realization by a
unitary sum. Consequently the criterion of Theorem~\ref{singlethm} holds,
and strong restriction and induction exist for every finite extension of
number fields and every exponent set.
\end{thm}

\begin{proof}
Fix $K$ and $\sigma$ of rank $n$, and let $T=\ind_{K/\Q}\sigma$ be the
induced local family. Let $S$ be the set of rational primes ramified in
$K$. We verify the hypotheses of Theorem~\ref{auxthm} with this $S$.

\emph{Step 1: the fields.} Let $P\supseteq S$ be finite. Apply (VM2) with
$K_0=K$ and $Z=P$. For every sufficiently large prime $p$, in particular
$p>\max P$, we obtain $k,k',L$ as there. The field $k'$ is abelian over
$\Q$, unramified at every $l\in P$, and its residue degree at $l\in P$
divides the order of $l$ modulo $p$. This is the first condition of
Theorem~\ref{auxthm} for $k'$ in place of $k$.

We show that $K$ and $k'$ are linearly disjoint over $\Q$. Let
$E=K\cap k'$. A prime ramified in $E$ is ramified in $K$, so it lies in
$S\subseteq P$, and it is ramified in $k'$. No prime of $P$ ramifies in
$k'$. Hence $E/\Q$ is unramified at every prime, and $E=\Q$ by
Minkowski's bound $|\mathrm{disc}\,E|>1$ for $E\ne\Q$. Since $k'/\Q$ is
Galois, $K\cap k'=\Q$ gives linear disjointness, $[Kk':K]=[k':\Q]$, and
restriction is an isomorphism $\Gal(Kk'/K)\to\Gal(k'/\Q)$. Put $M=Kk'$.

\emph{Step 2: the realization $A$.} Since $M/K$ is abelian, it is a
tower of cyclic steps. By Theorem~\ref{cycthm} the strong restriction
$R=\res_{M/K}\sigma$ exists and is a unitary sum, say
$R=\rho_1+\dots+\rho_r$ with unitary cusps $\rho_j$ over $M$. The
quadruple $(k,k',M,L)$ is a setting with $k$ a base field, and
$H'(k,k',L,M)$ holds. By (VM1) each $\rho_j$ has a weak induction by a unitary sum
$B_j$ to $k$. The extension $k/\Q$ is abelian, hence a tower of cyclic
steps, so by Theorem~\ref{cycthm} the strong induction
\[
 A=\ind_{k/\Q}(B_1+\dots+B_r)
\]
exists and is a unitary sum over $\Q$.

Let $E_1$ be the finite set of rational primes that ramify in $M$, lie
below a place of $M$ at which some $\rho_j$ ramifies, or lie below a place
of $k$ at which some $B_j$ is ramified or differs from
$\ind_{M/k}\rho_j$. Let $l\notin E_1$. At each place $v\mid l$ of $k$ the
components of $B_j$ and $\ind_{M/k}\rho_j$ are unramified with the same
Satake multiset, hence have the same parameter. By \eqref{loc}, strong
induction from $k$, transitivity of local induction and strong
restriction,
\[
 A_l=\bigl(\ind_{k/\Q}\ind_{M/k}R\bigr)_l=(\ind_{M/\Q}R)_l
    =\bigl(\ind_{K/\Q}\ind_{M/K}\res_{M/K}\sigma\bigr)_l .
\]
By \eqref{projection} at each place of $K$ over $l$,
$\ind_{M/K}\res_{M/K}\sigma=\sigma\otimes\ind_{M/K}\one$. By class field
theory and the isomorphism of Step 1, $\ind_{M/K}\one$ is the sum of the
characters $\chi_K=\chi\circ\Nm_{K/\Q}$ for $\chi\in X=\widehat{\Gal(k'/\Q)}$.
Applying \eqref{projection} once more,
\[
 A_l=\sum_{\chi\in X}(\ind_{K/\Q}\sigma\chi_K)_l=\sum_{\chi\in X}T_l\chi_l .
\]
Thus $A$ is a weak realization of $\sum_{\chi\in X}T\chi$ by a unitary
sum. This is the second condition of Theorem~\ref{auxthm} for $k'$.

\emph{Step 3.} Steps 1 and 2 hold for every finite $P\supseteq S$ and every
prime $p$ beyond a bound depending on $P$. Theorem~\ref{auxthm} gives a
weak realization of $T$ by a unitary sum. Since $K$ and $\sigma$ were
arbitrary, this is the criterion of Theorem~\ref{singlethm}, and that
theorem gives the last assertion.
\end{proof}

\smallskip
\noindent\textbf{A second argument for Step 3.} The proof of
Theorem~\ref{auxthm} compares Euler products through Lemma~\ref{iso}.
We give a second deduction of the conclusion from Steps 1 and 2, which
uses Theorem~\ref{tamelocal} for the local comparison and the trace of
inertia for the ramification test. Keep the notation of the proof, and
for $P\supseteq S$ and a large prime $p$ write $(A,X)$ for a pair produced
by Steps 1 and 2. Then $X$ is a group of finite characters of $\Q$
containing $\one$, each $\chi\in X$ is unramified on $P$, and
$\chi_l(\Phi_l)^{f}=1$ for $l\in P$, where $f$ is the residue degree of
$k'$ at $l$, since the Frobenius at $l$ has order $f$ in $\Gal(k'/\Q)$.

For a cusp $\pi$ over $\Q$, a prime $l$ and $w\in W_{\Q_l}$ write
$t_\pi(l,w)$ for the trace of $w$ on the Weil--Deligne parameter of
$\pi_l$ (the representation $r$ of \S\ref{parameters}), and
$t_C=\sum_{\pi\in C}t_\pi$ for a finite multiset $C$ of cusps; define
$t_T(l,w)$ in the same way. For multisets $C$ of cusps and $X$ of
characters write $CX$ for the multiset of all $\pi\chi$. Say that $\pi$ is
\emph{inertially trivial} at $l$ if inertia acts trivially through $r$,
and for a finite set $Q$ of primes let $C^Q$ be the submultiset of
members of $C$ that are inertially trivial at every $l\notin Q$. Let
$S_0\supseteq S$ be the finite set of primes at which $T$ is ramified.
We use four facts.

\begin{enumerate}
\item[(a)] \emph{Local agreement.} For every pair $(A,X)$ and every
$l\notin S_0$ the parameters of $A_l$ and $\sum_{\chi\in X}T_l\chi_l$ are
isomorphic. Indeed by \eqref{projection} the family
$\sum_\chi T\chi$ equals $\ind_{K/\Q}\tau$ with
$\tau=\sum_\chi\sigma\chi_K$ a unitary sum, so $(A,\ind_{K/\Q}\tau)$ is a
weak match as in \S\ref{weaklocal}. At $l\notin S_0$ the parameter
$\sum_\chi T_l\chi_l$ is a sum of characters with zero monodromy. By
Theorem~\ref{tamelocal} each of these characters occurs in $A_l$ with the
same multiplicity, and their number is the common rank $n[K:\Q]|X|$.
\item[(b)] \emph{Uniqueness.} If $C,C'$ are finite multisets of unitary
cusps over $\Q$ with $t_C(l,\Phi_l^m)=t_{C'}(l,\Phi_l^m)$ for all $m\ge1$
and almost all $l$, then $C=C'$. Indeed the power sums determine the
Satake multisets, so Lemma~\ref{pole} applies.
\item[(c)] \emph{Positivity.} For $w$ in the inertia group at $l$ the
operator $r(w)$ has finite order. Hence
$\Re\, t_\pi(l,w)\le t_\pi(l,1)=\rk\pi$, with equality exactly when
$r(w)=1$. Consequently, if $t_C(l,w)=t_C(l,1)$ for all inertia elements
$w$, every member of $C$ is inertially trivial at $l$.
\item[(d)] \emph{Minkowski.} A finite character of $\Q$ unramified at
every prime is trivial, as in the proof of Theorem~\ref{auxthm}.
\end{enumerate}

\emph{Claim 1.} Let $(A,X)$ be a pair for $P$, let $Q'\subseteq P$, and
let $U$ be a multiset of cusps inertially trivial outside $Q'$. Then
$(UX)^{Q'}=U$. Indeed $X$ contains $\one$ once. Let $\chi\ne\one$ in $X$
and $\pi\in U$, and suppose $\pi\chi$ is inertially trivial at every $l\notin
Q'$. For such $l$ and $w$ in inertia, $t_\pi(l,w)\chi_l(w)=t_\pi(l,1)$ and
$t_\pi(l,w)=t_\pi(l,1)\ne0$, so $\chi_l(w)=1$. Thus $\chi$ is unramified
outside $Q'$, and also on $Q'\subseteq P$. By (d), $\chi=\one$, a
contradiction.

\emph{Claim 2.} Let $(A,X)$ be a pair for $P\supseteq S_0$ and let
$Q\supseteq S_0$ be finite, containing every prime at which a member of
$A$ or of $X$ ramifies. For every pair $(A',X')$ for some $P'\supseteq Q$
we have $A=(A')^{S_0}X$ and $A^{S_0}=(A')^{S_0}$. Indeed $AX'$ and $A'X$
are multisets of unitary cusps, and at almost every $l$ both $t_{AX'}$
and $t_{A'X}$ equal $t_T\,t_X\,t_{X'}$ at the powers of $\Phi_l$. By
(b), $AX'=A'X$. Apply $(\cdot)^Q$. On the left Claim 1, with $Q'=Q$ and
the pair $(A',X')$, gives $A$. On the right, since each $\chi\in X$ is
inertially trivial outside $Q$, we get $(A')^QX$. Let $l\in Q\setminus
S_0$, so $l\in P'$. For $w$ in inertia, (a) and the triviality of $T_l$
and of each $\chi_l$, $\chi\in X'$, on inertia give
$t_{A'}(l,w)=t_T(l,1)|X'|=t_{A'}(l,1)$. By (c) every member of $A'$ is
inertially trivial at $l$. Hence $(A')^Q=(A')^{S_0}$ and
$A=(A')^{S_0}X$. By Claim 1 with $Q'=S_0\subseteq P$,
$A^{S_0}=((A')^{S_0}X)^{S_0}=(A')^{S_0}$.

\emph{Claim 3.} Fix a pair $(A_0,X_0)$ for $P=S_0$ and put
$U=A_0^{S_0}$. Let $l\notin S_0$, let $(A',X')$ be a pair for
$S_0\cup\{l\}$, and let $w\in W_{\Q_l}$ satisfy $\chi_l(w)=1$ for every
$\chi\in X'$. Then $t_U(l,w)=t_T(l,w)$. Indeed take $Q$ for
$(A_0,X_0)$ and $Q'$ for $(A',X')$ as in Claim 2, and a pair
$(A'',X'')$ for $Q\cup Q'$. Claim 2 gives $A'=(A'')^{S_0}X'$ and
$U=(A'')^{S_0}$, so $A'=UX'$. By (a) at $l$,
$t_U(l,w)\,t_{X'}(l,w)=t_T(l,w)\,t_{X'}(l,w)$, and
$t_{X'}(l,w)=|X'|\ne0$.

\emph{Conclusion.} Fix $l\notin S_0$ and $w\in W_{\Q_l}$, and put
$g(m)=t_U(l,w^m)-t_T(l,w^m)$ for $m\ge0$. Then
$g(m)=\sum_\lambda c_\lambda\lambda^m$, a finite sum over nonzero
eigenvalues $\lambda$. Let $s$ be a prime and $p$ a prime dividing
$1+l+\dots+l^{s-1}$. Then $l^s\equiv1\bmod p$. If $l\equiv1\bmod p$ then
$p\mid s$, so $p=s$; otherwise $l$ has order $s$ modulo $p$ and $p>s$.
So $p\ge s$, and the order of $l$ modulo $p$ divides $s$. For $s$ large,
$p$ is large enough for $P=S_0\cup\{l\}$. Let $(A',X')$ be the
corresponding pair. Each $\chi\in X'$ is unramified at $l$ with
$\chi_l(\Phi_l)^f=1$ and $f\mid s$, so $\chi_l(w^{sm})=1$ for all $m\ge0$.
Claim 3 gives $g(sm)=0$ for all $m\ge0$ and all large primes $s$. Choose
$s$ larger than the order of every root of unity among the ratios of
distinct $\lambda$. Then the $\lambda^s$ are distinct, and
$\sum_\lambda c_\lambda(\lambda^s)^m=0$ for all $m\ge0$ forces every
$c_\lambda=0$ by the Vandermonde determinant. So $g=0$, and
$t_U(l,w)=t_T(l,w)$ for all $l\notin S_0$ and $w\in W_{\Q_l}$. The members
of $U$ are inertially trivial at every $l\notin S_0$; at almost every such
$l$ they are unramified, and taking $w=\Phi_l^m$ and $w=1$ shows that the
unitary sum $U$ has the Satake multiset and rank of $T$. Thus $U$ is a
weak realization of $T$ by a unitary sum.

\smallskip
\noindent Statement (VM1) is \cite[Theorem~FB.6]{LiuSA}, and (VM2) is the proportion statement of \cite[Definition~X.3\,(iv)]{LiuSA}.

\section{Weak products over every field}\label{wp:sec}
\sectionopening{In this section, we prove that two unitary cusps over any number field have a weak isobaric product, with exact local Weil parts above almost all primes (Theorem~\ref{wp:main}), and deduce (Tr1$^{\mathrm w}$) (Corollary~\ref{wp:tr1w}). The product over $\Q$ is obtained at every prime (Theorem~\ref{wp:exactQ}), carried up to a Galois closure by separating conjugates with tame characters (Proposition~\ref{wp:galois}), and descended to the field itself (Proposition~\ref{wp:descent}).}

The starting point is the product over $\Q$ of \cite[Theorem~9.3]{LiuSel},
which matches Satake parameters at the primes where both factors are
unramified. Three steps follow.
\begin{enumerate}
\item[(a)] Over $\Q$ the product has the expected local Weil part at
\emph{every} prime, also where the factors ramify (\S\ref{wp:Qsec}).
\item[(b)] For a Galois extension $N/\Q$, the restriction to $N$ of a
product over $\Q$ of two inductions from $N$ is a sum of $|G|^2$
conjugate products. Twisting by tamely ramified characters, the term
belonging to the identity pair is singled out by its restriction to
inertia (\S\S\ref{wp:sepsec}--\ref{wp:upsec}).
\item[(c)] For $K\subset N$ the same selection, applied to inductions from
$K$, produces a descent to $K$ of the product over $N$ whose local Weil
parts at the non-split places are still correct (\S\ref{wp:downsec}).
\end{enumerate}
Step (a) is needed because the inductions in (b) and (c) ramify exactly at
the primes where the separation takes place. Every product in (b) and (c)
is selected as a sub-multiset of a genuine isobaric sum, so no virtual sums
occur.

\subsection{Conventions and statement}\label{wp:conv}
\sectionopening{In this subsection, we fix the local Weil parts, conjugates and twists used below and state Theorem~\ref{wp:main}.}

By (SH) and Theorem~\ref{singlethm}, strong restriction and strong
induction exist for every finite extension of number fields and every
exponent set, with the properties listed in part~(2) of
Theorem~\ref{mainthm09}. Throughout this section $\res_{K/k}$ and
$\ind_{K/k}$ denote these strong transfers. Two isobaric sums of arbitrary
real exponents with the same Satake multisets at almost all finite places
are equal (Lemmas~\ref{pole} and~\ref{uncond}(vii)). We refer to this as
\emph{strong multiplicity one}.

\topic{Weil parts}
Let $v$ be a finite place of a number field $F$ and $A$ an isobaric sum
over $F$. The parameter of $A_v$ is a Frobenius-semisimple representation
$\phi_v(A)$ of $W_{F_v}\times\SL_2(\C)$. Its \emph{Weil part} is the
representation
\[
 [A]_v\colon W_{F_v}\to\GL_{\rk A}(\C),\qquad
 x\mapsto \phi_v(A)\bigl(x,\mathrm{diag}(|x|^{1/2},|x|^{-1/2})\bigr),
\]
where $|x|$ is the normalized absolute value of the image of $x$ in
$F_v^\times$. It is semisimple. We regard it as an element of the
Grothendieck group $R(W_{F_v})$ of finite-dimensional semisimple
representations, the free abelian group on the irreducible ones. For
$\Delta\in R(W_{F_v})$ and irreducible $\sigma$ write $n_\Delta(\sigma)$
for the coefficient of $\sigma$; dimension and determinant extend
additively and multiplicatively to $R(W_{F_v})$. The following properties
are used without comment.
\begin{enumerate}
\item[(W1)] $[A+A']_v=[A]_v+[A']_v$, and $[A\chi]_v=[A]_v\otimes\chi_v$ for a
Hecke character $\chi$, where $\chi_v$ is read on $W_{F_v}$ by class field
theory. Moreover $\det[A]_v$ corresponds to the central character of $A_v$
\cite[\S2.1, Theorem~1]{Car}; the $\SL_2$-factor has determinant one.
\item[(W2)] If $A$ is unramified at $v$, then $[A]_v$ is trivial on the
inertia group $I_v$, and the eigenvalues of $\Phi_v$ on it form the Satake
multiset $c(A,v)$. An unramified class is determined by these eigenvalues.
\item[(W3)] The Weil part commutes with restriction, induction and tensor
products, since normalized absolute values are compatible with norms. Hence
\eqref{loc} gives $[\res_{K/k}A]_w=\Res^{W_{k_v}}_{W_{K_w}}[A]_v$ and
$[\ind_{K/k}B]_v=\bigoplus_{w\mid v}\Ind^{W_{k_v}}_{W_{K_w}}[B]_w$ at every
finite place, and \eqref{projection} holds for Weil parts.
\item[(W4)] For an isomorphism $g$ of number fields,
$[\tw{g}{A}]_{gw}$ is $[A]_w$ transported along $g_w$
(Lemma~\ref{conjexist}).
\end{enumerate}
For (W3), let $K_w/k_v$ be finite and $x\in W_{K_w}$. The normalized
absolute value of the image of $x$ in $K_w^\times$ equals that of its image in
$k_v^\times$, because the reciprocity maps are compatible with the norm and
$|\Nm_{K_w/k_v}t|_v=|t|_w$. So the homomorphism
$x\mapsto(x,\mathrm{diag}(|x|^{1/2},|x|^{-1/2}))$ for $K_w$ is the restriction
of that for $k_v$. Restriction, induction and tensor products of
representations of $W\times\SL_2(\C)$, with $\SL_2(\C)$ acting throughout as
in \S\ref{parameters}, therefore commute with passage to Weil parts.
A Frobenius-semisimple parameter is determined by more than its Weil part,
but the statements below concern Weil parts only. Gamma factors depend only
on Weil parts by \cite[(4.1.6)]{Tate}.

For a representation $\rho$ of $W_{F_v}$ and a character $\chi$ of $I_v$
which is the restriction of a character of $W_{F_v}$, the
\emph{$\chi$-part} $\rho^{(\chi)}$ is the subspace on which $I_v$ acts by
$\chi$. It is $W_{F_v}$-stable, since $I_v$ is normal and $\chi$ is
invariant under conjugation, and $\rho\mapsto\rho^{(\chi)}$ is additive. We
say $\rho$ is \emph{$\chi$-pure} if $\rho=\rho^{(\chi)}$. If $y$ is
unramified at $v$ and $\chi$ is a Hecke character, then $[y\chi]_v$ is
$\chi_v|_{I_v}$-pure.

\topic{Multisets, conjugates and twists}
For multisets $c,c'$ of nonzero complex numbers write
$cc'=\{ab:a\in c,\ b\in c'\}$ with multiplicities, and $c^{f}=\{a^f:a\in c\}$.
Thus $c(\res_{K/k}A,w)=c(A,v)^{f_w}$ at unramified places, and
$(cc')^f=c^fc'^f$. Isobaric sums are multisets of cusps; we write
$B\le A$ for a sub-multiset and say a cusp \emph{occurs} in $A$ if it lies
in its support.

Let $N/\Q$ be Galois with group $G$. For $g\in G$ and a Hecke character
$\chi$ of $N$ put $\tw{g}{\chi}=\chi\circ g^{-1}$. Its local components are
\begin{equation}\label{wp:conjloc}
 (\tw{g}{\chi})_w(u)=\chi_{g^{-1}w}(g^{-1}u)\qquad(u\in N_w^\times),
\end{equation}
in agreement with Lemma~\ref{conjexist}. For $K\subset N$ with
$H=\Gal(N/K)$ and a Hecke character $\alpha$ of $K$ put
$\alpha_N=\alpha\circ\Nm_{N/K}=\res_{N/K}\alpha$. It is $H$-invariant, so
$\tw{i}{\alpha_N}=\tw{g}{\alpha_N}$ is well defined for $i=gH\in G/H$. Likewise
restrictions are invariant under automorphisms over the base (the remark
before Lemma~\ref{conjexist}), so $\tw{i}{(\res_{N/K}X)}$ is well defined for
$i\in G/H$. We write $o=H\in G/H$.

\begin{thm}\label{wp:main}
Let $K$ be a number field and $\pi,\pi'$ unitary cusps over $K$ of ranks
$n$ and $m$. There are an isobaric sum $Y$ over $K$ of rank $nm$, with real
exponents and not necessarily unitary, and a finite set $P$ of primes, such
that
\begin{equation}\label{wp:mainloc}
 [Y]_v=[\pi]_v\otimes[\pi']_v
\end{equation}
at every place $v$ of $K$ above a prime $\ell\notin P$. In particular the
Satake multiset of $Y$ is $\{\alpha_i\beta_j\}$ at almost every finite $v$,
where $\{\alpha_i\}$ and $\{\beta_j\}$ are those of $\pi$ and $\pi'$. The sum
$Y$ is unique. For real $x,y$ the sum $Y\nr{x+y}$ has the same properties
for $\pi\nr{x}$ and $\pi'\nr{y}$.
\end{thm}

\begin{cor}\label{wp:tr1w}
(Tr1$^{\mathrm w}$) holds over every number field.
\end{cor}

\begin{proof}
In \S\ref{trcond} a cusp over $F$ has the form $\pi\nr{x}$ with $\pi$ unitary
and $x\in\R$, and its Satake multiset at $v$ is $q_v^{-x}$ times that of
$\pi_v$. Apply Theorem~\ref{wp:main} to the unitary parts and twist by
$\nr{x+y}$. At almost every finite $v$ the Satake multiset of $Y\nr{x+y}$ is
$q_v^{-x-y}\{\alpha_i\beta_j\}=\{(q_v^{-x}\alpha_i)(q_v^{-y}\beta_j)\}$, so the
Satake polynomial is $\prod_{i,j}(X-\alpha_i\beta_j)$ in the notation of
(Tr1), with the parameters of the twisted cusps.
\end{proof}

The proof of Theorem~\ref{wp:main} is given in \S\ref{wp:proofsec}. It uses
from the earlier sections only (SH) with Theorem~\ref{singlethm} and
part~(2) of Theorem~\ref{mainthm09}, strong multiplicity one
(Lemmas~\ref{pole} and~\ref{uncond}(vii)), Lemma~\ref{uncond}(i),
Propositions~\ref{adj} and~\ref{mackey}, Lemmas~\ref{conjexist}
and~\ref{brauer}, and the local formulas \eqref{loc} and \eqref{projection}.
The inputs from outside the paper beyond published results are
Theorem~\ref{wp:hlv} and, through (SH) and Theorem~\ref{varymainthm},
\cite[Theorem~FB.6]{LiuSA} and the proportion statement of \cite[Definition~X.3\,(iv)]{LiuSA}.

\subsection{The product over \texorpdfstring{$\Q$}{Q} at every prime}\label{wp:Qsec}
\sectionopening{In this subsection, we prove that the product over $\Q$ has the expected Weil part at every prime (Theorem~\ref{wp:exactQ}), by a comparison of gamma factors (Lemma~\ref{wp:gamma}) and a detection lemma (Lemma~\ref{wp:detect}).}

We use the following input, which is proved in \cite{LiuSel}.

\begin{thm}[{\cite[Theorem~9.3]{LiuSel}}]\label{wp:hlv}
Let $\Pi,\Pi'$ be unitary isobaric sums over $\Q$ of ranks $n$ and $m$, and
$S$ the finite set of primes at which $\Pi$ or $\Pi'$ is ramified. There is
an isobaric sum $U$ over $\Q$ of rank $nm$ such that for every prime
$p\notin S$, $U$ is unramified at $p$ and $c(U,p)=c(\Pi,p)c(\Pi',p)$.
\end{thm}

By strong multiplicity one $U$ is unique. We write $\Pi\boxtimes\Pi'=U$. It
is additive in each variable, again by strong multiplicity one. It need not
be unitary.

\topic{Gamma factors}
Let $v$ be a place of $\Q$ and $\xi_v$ a nontrivial additive character of
$\Q_v$. For a semisimple representation $\rho$ of $W_{\Q_v}$ put
\[
 \gamma(s,\rho,\xi_v)
 =\eps(s,\rho,\xi_v)\frac{L(1-s,\rho^\vee)}{L(s,\rho)},
\]
and extend multiplicatively to $R(W_{\Q_v})$. The epsilon factor is an
entire function without zeros. We use four properties.
\begin{enumerate}
\item[($\gamma$1)] $\gamma(s,\rho\otimes\nr{c},\xi_v)=\gamma(s+c,\rho,\xi_v)$
for $c\in\C$.
\item[($\gamma$2)] For a finite extension $E/\Q_v$ and $\Delta\in R(W_E)$ of
dimension zero,
$\gamma(s,\Ind_{W_E}^{W_{\Q_v}}\Delta,\xi_v)=\gamma(s,\Delta,\xi_v\circ\tr_{E/\Q_v})$.
Indeed $L$-factors are inductive, and epsilon factors are inductive in
degree zero \cite[\S3.4]{Tate}.
\item[($\gamma$3)] Let $v$ be finite and $\Delta\in R(W_{\Q_v})$ of dimension
zero and determinant one. Then $\gamma(s,\Delta\otimes\chi,\xi_v)=1$ for
every character $\chi$ of $W_{\Q_v}$ of sufficiently large conductor. For
epsilon factors this is Deligne's stability formula
\cite[\S3.3, before Proposition~3.3]{CST},
\cite[Theorem~4.6 and Lemma~4.7]{DH}. The $L$-factors are one as soon as
$\chi$ is nontrivial on an open subgroup of $I_v$ on which the constituents
of $\Delta$ are trivial, since then there are no inertia invariants.
\item[($\gamma$4)] For isobaric sums $A,C$ over $\Q$ and a finite $v$, the
local Rankin--Selberg factor is
$\gamma(s,A_v\times C_v,\xi_v)=\gamma(s,[A]_v\otimes[C]_v,\xi_v)$.
This is the compatibility of the local correspondence with pairs
\cite[\S2.1, Theorem~1, and \S2.4, pp.~200--202]{Car}, applied to each pair
of constituents, together with the independence of gamma factors of the
monodromy \cite[(4.1.6)]{Tate}. With $C=\one$ this covers the standard factor. At the archimedean place the factors are
those of the Langlands parameters \cite[\S4.1]{Cog},
\cite[Theorems~2, 3, 5, 6]{Kn}, so
$\gamma(s,A_\infty\times C_\infty,\xi_\infty)=\gamma(s,\phi_\infty(A)\otimes\phi_\infty(C),\xi_\infty)$.
\end{enumerate}

\begin{lem}\label{wp:finite}
Let $\ell$ be a prime.
\begin{enumerate}
\item[(i)] Every irreducible representation of $W_{\Q_\ell}$ is
$\tau\otimes\nr{c}$ with $\tau$ of finite image and $c\in\C$.
\item[(ii)] Every virtual representation of $W_{\Q_\ell}$ which is a
combination of representations of finite image is an integral combination
of representations $\Ind_{W_E}^{W_{\Q_\ell}}\theta$, with $E/\Q_\ell$ finite and
$\theta$ a character of $W_E$ of finite order.
\end{enumerate}
\end{lem}

\begin{proof}
(i) Let $\rho$ be irreducible. Its kernel meets $I_\ell$ in an open subgroup,
so $\rho(I_\ell)$ is finite. Conjugation by $\rho(\Phi_\ell)$ permutes the
finite group $\rho(I_\ell)$, so some power $\rho(\Phi_\ell^k)$ with $k\ge1$
centralizes it. It also commutes with $\rho(\Phi_\ell)$, hence with
$\rho(W_{\Q_\ell})$, and is a scalar $\lambda$ by Schur's lemma. Choose
$c$ with $\ell^{kc}=\lambda$. Then $\rho\otimes\nr{c}$ is trivial on
$\Phi_\ell^k$ and has finite image on $I_\ell$, so it has finite image.

(ii) Let $\tau$ have finite image and kernel $J$, and write $W=W_{\Q_\ell}$,
$\Gamma=\Gamma_{\Q_\ell}$, $I=I_\ell$. Then $J_0=J\cap I$ is open in the
profinite group $I$, hence closed in $\Gamma$, and normal in $\Gamma$ since
its normalizer is closed and contains the dense subgroup $W$. The image of
$J$ in $W/I=\Z$ is $k\Z$ for some $k\ge1$; choose $x\in J$ of valuation $k$,
so $J=\bigcup_{n\in\Z}x^nJ_0$. In the profinite group $\Gamma/J_0$ the map
$n\mapsto x^n$ extends continuously to $\hat\Z$, and the closure $\bar J$ of
$J$ is the preimage of its image. An element of this image lies in
$I/J_0$ only if its exponent lies in the kernel of multiplication by $k$
on $\hat\Z$, which is zero, so $\bar J\cap I=J_0$. Now let $y\in\bar J\cap W$.
Its valuation lies in $\Z\cap k\hat\Z=k\Z$, say it is $ka$ with $a\in\Z$. Then
$yx^{-a}\in\bar J\cap I=J_0$, so $y\in J$. Thus $\bar J\cap W=J$. As $J$ has finite index in
the dense subgroup $W$, $\bar J$ is closed of finite index, hence open, and
$\tau$ extends to $\Gamma/\bar J\simeq W/J$. Thus $\tau$ factors through
$\Gal(E'/\Q_\ell)$ for a finite Galois extension $E'$; compare
\cite[\S2.2]{Tate}. By Lemma~\ref{brauer} its class is an integral combination of
inductions of linear characters from subgroups $\Gal(E'/E)$. Restriction
from $\Gamma_{\Q_\ell}$ to the dense subgroup $W_{\Q_\ell}$ carries
$\Ind_{\Gamma_E}^{\Gamma_{\Q_\ell}}$ to $\Ind_{W_E}^{W_{\Q_\ell}}$, since
$W_{\Q_\ell}\Gamma_E=\Gamma_{\Q_\ell}$ and $W_{\Q_\ell}\cap\Gamma_E=W_E$.
\end{proof}

\begin{lem}\label{wp:detect}
Let $\Delta\in R(W_{\Q_\ell})$. If $\gamma(s,\Delta\otimes\tau,\xi_\ell)=1$
for every irreducible $\tau$ of finite image, then $\Delta=0$.
\end{lem}

\begin{proof}
For a semisimple $\rho$ the order of the pole of $L(s,\rho)$ at $s_0$ is the
multiplicity in $\rho$ of the unramified character $\nr{-s_0}$, which takes
the value $\ell^{s_0}$ at $\Phi_\ell$. Indeed $\rho^{I_\ell}$ is a sum of
unramified characters, and $L(s,\rho)=\det(1-\ell^{-s}\Phi_\ell\mid\rho^{I_\ell})^{-1}$.
By additivity, $-\ord_{s_0}L(s,\Delta)=\pair{\nr{-s_0}}{\Delta}$, where
$\pair{\sigma}{\Delta}$ denotes the multiplicity pairing. For irreducible
$\tau$, adjunction and duality give
\[
 \pair{\nr{-s_0}}{\Delta\otimes\tau}=n_\Delta(\tau^\vee\nr{-s_0}),\qquad
 \pair{\nr{s_0-1}}{\Delta^\vee\otimes\tau^\vee}=n_\Delta(\tau^\vee\nr{1-s_0}).
\]
Since epsilon factors have neither zeros nor poles,
\[
 \ord_{s_0}\gamma(s,\Delta\otimes\tau,\xi_\ell)
 =n_\Delta(\sigma)-n_\Delta(\sigma\nr{1}),\qquad
 \sigma=\tau^\vee\nr{-s_0}.
\]
By Lemma~\ref{wp:finite}(i) and ($\gamma$1) the hypothesis holds for every
irreducible $\tau$. Taking $\tau=\sigma^\vee$ and $s_0=0$ gives
$n_\Delta(\sigma)=n_\Delta(\sigma\nr{1})$ for every irreducible $\sigma$, hence
$n_\Delta(\sigma)=n_\Delta(\sigma\nr{k})$ for all $k\ge0$. The $\sigma\nr{k}$ are pairwise non-isomorphic, since
$|\det(\sigma\nr{k})(\Phi_\ell)|=\ell^{-k\dim\sigma}|\det\sigma(\Phi_\ell)|$, and
$\Delta$ has finite support. So $n_\Delta(\sigma)=0$ for all $\sigma$.
\end{proof}

\begin{lem}\label{wp:field}
Let $E/\Q_\ell$ be a finite extension of degree $d$. There is a totally real
field $L$ of degree $d$ with exactly one place $\lambda$ above $\ell$ and
$L_\lambda\simeq E$.
\end{lem}

\begin{proof}
Let $g\in\Q_\ell[x]$ be the minimal polynomial of a primitive element $e$ of
$E$ and $h\in\R[x]$ monic of degree $d$ with $d$ distinct real roots. Since
$\Q$ is dense in $\Q_\ell\times\R$, there is a monic $f\in\Q[x]$ of degree $d$
whose coefficients are $\ell$-adically close to those of $g$ and close to
those of $h$ in $\R$. By continuity of roots, $f$ has a root $e'$ with
$|e'-e|$ smaller than the distance from $e$ to its other conjugates, so
$\Q_\ell(e)\subset\Q_\ell(e')$ by Krasner's lemma, and equality holds by degree.
Thus $f$ is irreducible over $\Q_\ell$, hence over $\Q$. Close to $h$, it has
$d$ distinct real roots. The field $L=\Q[x]/(f)$ is totally real, and its
places above $\ell$ correspond to the irreducible factors of $f$ over $\Q_\ell$,
of which there is one, with completion $\Q_\ell(e')\simeq E$.
\end{proof}

Fix a nontrivial additive character $\xi=\otimes_v\xi_v$ of $\A_\Q/\Q$.
Let $A,B$ be unitary isobaric sums over $\Q$ of ranks $n,m$, put
$U=A\boxtimes B$, and let $S_0$ be the set of primes at which $A$ or $B$
ramifies. Define
\[
 \Delta_p=[U]_p-[A]_p\otimes[B]_p\in R(W_{\Q_p}),\qquad
 \Delta_\infty=\phi_\infty(U)-\phi_\infty(A)\otimes\phi_\infty(B)\in R(W_\R).
\]
For $p\notin S_0$, $[U]_p$ and $[A]_p\otimes[B]_p$ are unramified with the
same Frobenius eigenvalues by Theorem~\ref{wp:hlv}, so $\Delta_p=0$ by (W2).

\begin{lem}\label{wp:gamma}
\begin{enumerate}
\item[(i)] For every prime $p$, $\dim\Delta_p=0$ and $\det\Delta_p=1$.
\item[(ii)] Let $L$ be a totally real field and $\theta$ a finite-order Hecke
character of $L$, and put $M=\ind_{L/\Q}\theta$. Let $a$ and $b$ be the numbers
of real places of $L$ at which $\theta$ is trivial and the sign character,
respectively. Then
\begin{equation}\label{wp:gammaid}
 \gamma(s,\Delta_\infty,\xi_\infty)^{a}\,
 \gamma(s,\Delta_\infty\otimes\mathrm{sgn},\xi_\infty)^{b}
 \prod_{p\in S_0}\gamma(s,\Delta_p\otimes[M]_p,\xi_p)=1 .
\end{equation}
\end{enumerate}
\end{lem}

\begin{proof}
(i) Both terms have dimension $nm$. The central characters $\omega_U$ and
$\omega_A^m\omega_B^n$ are isobaric sums of rank one with real exponents.
They agree at every $p\notin S_0$, since the product of the multiset
$c(A,p)c(B,p)$ is $(\prod c(A,p))^m(\prod c(B,p))^n$. By strong
multiplicity one they are equal, and (W1) gives
$\det[U]_p=\det([A]_p\otimes[B]_p)$ at every $p$.

(ii) By strong induction and restriction, put
\[
 C=\ind_{L/\Q}\bigl(\res_{L/\Q}B\otimes\theta\bigr),\qquad
 V=\ind_{L/\Q}\bigl(\res_{L/\Q}U\otimes\theta\bigr).
\]
By \eqref{loc}, (W3) and the identity \eqref{projection}, which is
representation theory and needs no unitarity, $[C]_p=[B]_p\otimes[M]_p$ and
$[V]_p=[U]_p\otimes[M]_p$ at every prime, and likewise
$\phi_\infty(C)=\phi_\infty(B)\otimes\phi_\infty(M)$ and
$\phi_\infty(V)=\phi_\infty(U)\otimes\phi_\infty(M)$. As $L$ is totally real,
$\phi_\infty(M)=\bigoplus_u\theta_u$ over the real places $u$ of $L$, that is,
$a$ copies of the trivial character and $b$ copies of $\mathrm{sgn}$.

Compare the Rankin--Selberg function of $A\times C$ with the standard
function of $V$. Both are products over pairs of constituents, shifted by
the exponents, and have meromorphic functional equations with the products
of the local epsilon factors \cite[\S4.1, Theorem~4.1]{Cog},
\cite[(3.4.1)--(3.5.4)]{Tate}. Let $S$ be a finite set of places containing
$\infty$, $S_0$, and the primes where $M$, $U$ or $\xi$ ramifies. For
$X=A\times C$ and $X=V$ the functional equation gives
\[
 \prod_{v\in S}\gamma(s,X_v,\xi_v)=\frac{L^S(s,X)}{L^S(1-s,X^\vee)} .
\]
At $p\notin S$ the Satake multisets of $V$ and of $A\times C$ are both
$c(A,p)c(B,p)c(M,p)$, by Theorem~\ref{wp:hlv}, and the same holds for the
contragredients. So the right-hand sides agree; they are nonzero
meromorphic functions, the Euler products converging for $\Re s$ large. By ($\gamma$4) the quotient of the two products over $S$ is
\[
 \gamma\bigl(s,\Delta_\infty\otimes\phi_\infty(M),\xi_\infty\bigr)
 \prod_{p\in S\smallsetminus\{\infty\}}\gamma(s,\Delta_p\otimes[M]_p,\xi_p)=1 .
\]
The factors at $p\notin S_0$ are one since $\Delta_p=0$, and the archimedean
factor is $\gamma(s,\Delta_\infty,\xi_\infty)^{a}\gamma(s,\Delta_\infty\otimes\mathrm{sgn},\xi_\infty)^{b}$.
\end{proof}

\begin{thm}\label{wp:exactQ}
Let $A,B$ be unitary isobaric sums over $\Q$. Then
\[
 [A\boxtimes B]_\ell=[A]_\ell\otimes[B]_\ell
\]
for every prime $\ell$.
\end{thm}

\begin{proof}
Keep the notation above and fix $\ell$. If $\ell\notin S_0$ then
$\Delta_\ell=0$. Let $\ell\in S_0$.

\proofstep{The archimedean factor}
We use explicit Dirichlet characters. For each $p\in S_0$ choose a
primitive character $\chi_p$ of $(\Z/p^{e_p}\Z)^\times$ with $e_p$ so large
that ($\gamma$3) applies to $\Delta_p$ and every character of $\Q_p^\times$
of conductor $p^{e_p}$, by Lemma~\ref{wp:gamma}(i); primitive characters of
every sufficiently large conductor exist, also for $p=2$. Put
$\chi_0=\prod_{p\in S_0}\chi_p$. Choose a prime $q\notin S_0$ with
$q\equiv3\bmod4$, and let $\epsilon_q$ be the quadratic character modulo $q$,
which is odd. The Hecke characters attached to $\chi_0$ and
$\chi_0\epsilon_q$ have components of conductor $p^{e_p}$ at $p\in S_0$, and
one of them is trivial at $\infty$ and the other is $\mathrm{sgn}$. Apply
\eqref{wp:gammaid} with $L=\Q$ to both. The factors at $S_0$ are one by
($\gamma$3), and the ramification at $q$ does not enter since
$\Delta_q=0$. Hence
\[
 \gamma(s,\Delta_\infty,\xi_\infty)=\gamma(s,\Delta_\infty\otimes\mathrm{sgn},\xi_\infty)=1 .
\]

\proofstep{Induced test representations}
Let $E/\Q_\ell$ be finite and $\theta_0$ a finite-order character of
$E^\times$. Take $L$ and $\lambda$ as in Lemma~\ref{wp:field}. By the
Grunwald--Wang theorem \cite[Theorem~2.2]{Wang}, allowing the doubled
exponent and prescribing finite places only, there is a finite-order Hecke
character $\theta$ of $L$ with $\theta_\lambda=\theta_0$ and with components of
large conductor at the places of $L$ above $S_0\smallsetminus\{\ell\}$. Its
components at the real places are not controlled, and need not be. Let $p\in S_0$, $p\ne\ell$. By (W3),
$[M]_p=\bigoplus_{u\mid p}\Ind_{W_{L_u}}^{W_{\Q_p}}\theta_u$, and by
\eqref{projection} and ($\gamma$2)
\[
 \gamma\bigl(s,\Delta_p\otimes\Ind_{W_{L_u}}^{W_{\Q_p}}\theta_u,\xi_p\bigr)
 =\gamma\bigl(s,\Res_{W_{L_u}}\Delta_p\otimes\theta_u,\xi_p\circ\tr\bigr).
\]
The restriction has dimension zero and determinant
$(\det\Delta_p)|_{W_{L_u}}=1$, so this factor is one by ($\gamma$3) once the
conductor of $\theta_u$ is large. At $\ell$ there is one place, and
$[M]_\ell=\Ind_{W_E}^{W_{\Q_\ell}}\theta_0$. By the first step the archimedean
factor is one for every $a,b$, so
\eqref{wp:gammaid} becomes
\[
 \gamma\bigl(s,\Delta_\ell\otimes\Ind_{W_E}^{W_{\Q_\ell}}\theta_0,\xi_\ell\bigr)=1 .
\]

\proofstep{Conclusion}
By multiplicativity and Lemma~\ref{wp:finite}(ii),
$\gamma(s,\Delta_\ell\otimes\tau,\xi_\ell)=1$ for every $\tau$ of finite
image. Lemma~\ref{wp:detect} gives $\Delta_\ell=0$.
\end{proof}

\topic{Why every prime is needed}
Theorem~\ref{wp:hlv} alone does not suffice for \S\S\ref{wp:upsec}
and~\ref{wp:downsec}. Let $N/\Q$ be Galois, $X$ unramified above $\ell$, and
$\psi$ tamely ramified at the places above $\ell$. Then $\ind_{N/\Q}(X\psi)$ is
ramified at $\ell$, and Theorem~\ref{wp:hlv} says nothing about the product at
$\ell$. Without information at $\ell$ one knows the restriction
$R_{\psi,\psi'}$ to $N$ at the places $w\mid\ell$ only through its Satake
multiset on the unramified part, which does not see the inertia
characters $\tw{g}{\psi}\,\tw{h}{\psi'}|_{I_w}$ used to separate the terms.
Untwisted data do not separate the terms either. For $d\in D_w$ the
place $(dg)^{-1}w$ equals $g^{-1}w$, so by (W4) the Weil parts at $w$ of
$\tw{dg}{X}$ and $\tw{g}{X}$ differ by transport along $d_w$. For
unramified representations this transport does not change the Frobenius
eigenvalues. So the $(g,h)$- and $(dg,dh)$-terms of
Lemma~\ref{wp:ident}(ii) below have the same unramified Weil parts at $w$
when $\psi=\psi'=\one$. Theorem~\ref{wp:exactQ}
supplies the full Weil part at $\ell$, and the inertia characters then
separate all $|G|^2$ terms, including those in one $D_w$-orbit.

\subsection{Separating conjugates by tame characters}\label{wp:sepsec}
\sectionopening{In this subsection, we choose tamely ramified characters whose conjugates have pairwise distinct restrictions to inertia (Lemmas~\ref{wp:count} and~\ref{wp:glob}), and record a finiteness argument used twice below (Lemma~\ref{wp:compact}).}

Let $K\subset N$ be number fields with $N/\Q$ Galois, $G=\Gal(N/\Q)$,
$H=\Gal(N/K)$ and $r=[G:H]$. The case $K=N$, $H=1$ is allowed. Let $\ell$
be a prime unramified in $N$. For a place $w$ of $N$ above $\ell$ the
restriction of a character of $W_{N_w}$ to $I_w$ corresponds under the
reciprocity map to its restriction to $\mathcal O_w^\times$. Tame characters
of $I_w$ correspond to characters of $k_w^\times$, where $k_w$ is the
residue field.

We say that a pair $(\alpha,\beta)$ of Hecke characters of $K$
\emph{separates at $\ell$} if for every place $w$ of $N$ above $\ell$ the
$r^2$ characters
\begin{equation}\label{wp:sepchars}
 \chi^w_{ij}=\bigl(\tw{i}{\alpha_N}\,\tw{j}{\beta_N}\bigr)\big|_{I_w},\qquad i,j\in G/H,
\end{equation}
are pairwise distinct.

\begin{lem}\label{wp:transport}
If the characters \eqref{wp:sepchars} are pairwise distinct for one place
$w$ above $\ell$, then $(\alpha,\beta)$ separates at $\ell$.
\end{lem}

\begin{proof}
Let $x\in G$. By \eqref{wp:conjloc},
$(\tw{g}{\chi})_{xw}(u)=(\tw{x^{-1}g}{\chi})_w(x^{-1}u)$ for every Hecke
character $\chi$ of $N$. So $\chi^{xw}_{ij}$ is $\chi^w_{x^{-1}i,x^{-1}j}$
transported along $x^{-1}\colon\mathcal O_{xw}^\times\to\mathcal O_w^\times$,
and $(i,j)\mapsto(x^{-1}i,x^{-1}j)$ is a bijection of $(G/H)^2$.
\end{proof}

\begin{lem}\label{wp:count}
Let $\ell>4r^8$ be a prime unramified in $N$. For each place $y$ of $K$
above $\ell$ there are characters $\eta_y,\eta'_y$ of $k_y^\times$ with the
following property. If $\alpha,\beta$ are Hecke characters of $K$ with
$\alpha_y(u)=\eta_y(\bar u)$ and $\beta_y(u)=\eta'_y(\bar u)$ for all
$u\in\mathcal O_y^\times$ and all $y\mid\ell$, then $(\alpha,\beta)$ separates
at $\ell$.
\end{lem}

\begin{proof}
Fix a place $w$ of $N$ above $\ell$. By Lemma~\ref{wp:transport} it
suffices to treat $w$. Let $D=\langle\varphi\rangle$ be its decomposition
group, with $\varphi$ acting on $k_w$ as $t\mapsto t^\ell$, $f=|D|$,
$q=\ell^f$ and $Q=q-1$. Identify the character group $\widehat{k_w^\times}$
with $\Z/Q$ by a generator. Then $c\circ\varphi^{-s}$ corresponds to
$\ell^{-s}c$.

\proofstep{Labels}
For a place $y$ of $K$ above $\ell$ let $f_y$ be its residue degree, and fix
$g_y\in G$ such that $w_y=g_y^{-1}w$ lies above $y$. The places of $N$ above
$y$ form the $H$-orbit of $w_y$, so $g\in G$ has $(g^{-1}w)|_K=y$ exactly
when $g\in Dg_yH$. The subgroup $D\cap g_yHg_y^{-1}$ is the decomposition
group of $w$ over $g_y(K)$, whose place below $w$ is $g_y(y)$ of residue
degree $f_y$. It is therefore $\langle\varphi^{f_y}\rangle$. Hence
$\varphi^sg_yH=\varphi^{s'}g_yH$ exactly when $s\equiv s'\bmod f_y$, and
\[
 \lambda\colon\bigsqcup_{y\mid\ell}\Z/f_y\Z\longrightarrow G/H,\qquad
 (y,s)\mapsto\varphi^sg_yH,
\]
is injective. It is bijective since $\sum_yf_y=r$, as $\ell$ is unramified in $K$.

\proofstep{The characters}
Put $c_y=(\tw{g_y}{\alpha_N})|_{\mathcal O_w^\times}$. By \eqref{wp:conjloc},
$c_y(u)=\alpha_y(\Nm_{N_{w_y}/K_y}(g_y^{-1}u))$, and since $N_{w_y}/K_y$ is
unramified,
\[
 c_y=\eta_y\circ\Nm_{k_{w_y}/k_y}\circ\bar g_y^{-1}.
\]
The norm of finite fields is surjective. So $\eta_y\mapsto c_y$ is a
bijection from $\widehat{k_y^\times}$ onto the subgroup
$C_y=(Q/Q_y)\Z/Q\Z$ of characters fixed by $\varphi^{f_y}$, where
$Q_y=\ell^{f_y}-1$. By $H$-invariance of $\alpha_N$ and \eqref{wp:conjloc}
with $\varphi w=w$,
\[
 \bigl(\tw{\lambda(y,s)}{\alpha_N}\bigr)\big|_{\mathcal O_w^\times}=c_y\circ\varphi^{-s}=\ell^{-s}c_y ,
\]
which depends only on $s\bmod f_y$ because $c_y\in C_y$. Define $c'_y$ from
$\beta$ in the same way. For $i=\lambda(y,s)$ and $j=\lambda(z,t)$ we obtain
\[
 \chi^w_{ij}=\ell^{-s}c_y+\ell^{-t}c'_z\qquad\text{in }\Z/Q\Z.
\]

\proofstep{Counting}
Choose $(c_y)_y$ and $(c'_y)_y$ uniformly and independently in
$\prod_yC_y$, that is, choose $\eta_y,\eta'_y$ uniformly. Fix
$(i,j)\ne(i',j')$, say $i\ne i'$; the case $j\ne j'$ is symmetric. Write
$i=\lambda(y,s)$ and $i'=\lambda(y',s')$. Fix all variables other than
$c_y$. If $y\ne y'$, the equation $\chi^w_{ij}=\chi^w_{i'j'}$ reads
$\ell^{-s}c_y=R$ with $R$ independent of $c_y$, and has at most one solution.
If $y=y'$, then $s\not\equiv s'\bmod f_y$, and it reads $uc_y=R$ with
$u=\ell^{-s}-\ell^{-s'}$. On the cyclic group $C_y$ of order $Q_y$,
multiplication by $u$ has kernel of order
\[
 \gcd(\ell^{e}-1,\ell^{f_y}-1)=\ell^{\gcd(e,f_y)}-1\le\ell^{f_y/2},
\]
where $e>0$ is a representative of $s'-s$ or $s-s'$, because $\gcd(e,f_y)$ is a
proper divisor of $f_y$. In both cases the proportion of bad $c_y$ is at most
\[
 \frac{\ell^{f_y/2}}{\ell^{f_y}-1}\le 2\ell^{-f_y/2}\le 2\ell^{-1/2}.
\]
There are fewer than $r^4$ ordered pairs of distinct pairs, so the
proportion of choices for which two of the $\chi^w_{ij}$ coincide is at most
$2r^4\ell^{-1/2}<1$. Choose $\eta_y,\eta'_y$ outside it.
\end{proof}

\topic{An example}
Let $K=N$ be quadratic, so $H=1$ and $G=\{1,\sigma\}$, and let $\ell$ be
inert. Then $D=G$, $f=2$, $Q=\ell^2-1$, and there is one place $y=w$ with
$c_w=a$ and $c'_w=b$ in $\Z/Q\Z$. As $\ell^{-1}\equiv\ell\bmod Q$, the four
characters are $a+b$, $\ell a+b$, $a+\ell b$ and $\ell a+\ell b$. Their
differences are $\ell-1$ times $a$, $b$, $a+b$ and $a-b$, up to sign. So they
are pairwise distinct exactly when none of $a,b,a+b,a-b$ is divisible by
$\ell+1$, for instance for $a=1$, $b=2$ and $\ell\ge3$. For $a=b=0$, the
untwisted case, all four coincide.

\begin{lem}\label{wp:glob}
Let $P$ be a finite set of primes unramified in $N$, each larger than
$4r^8$. There are finite-order Hecke characters $\alpha,\beta$ of $K$ which
separate at every $\ell\in P$.
\end{lem}

\begin{proof}
For each $\ell\in P$ and $y\mid\ell$ take $\eta_y,\eta'_y$ from
Lemma~\ref{wp:count}, and extend $u\mapsto\eta_y(\bar u)$ to a finite-order
character of $K_y^\times$ trivial on a uniformizer. By the Grunwald--Wang
theorem \cite[Theorem~2.2]{Wang}, allowing the doubled exponent, there is a
finite-order Hecke character $\alpha$ of $K$ with these components at all
places above $P$; likewise $\beta$.
\end{proof}

\begin{lem}\label{wp:compact}
Let $\mathcal T$ be a finite set, $P_0$ a finite set of primes, and
$\mathrm{good}(T,\ell)$ a relation between $T\in\mathcal T$ and primes
$\ell\notin P_0$. Suppose that for every finite set $P$ of primes outside
$P_0$ some $T_P\in\mathcal T$ is good at every $\ell\in P$. Then some
$T\in\mathcal T$ is good at all but finitely many primes.
\end{lem}

\begin{proof}
The hypothesis for $P=\emptyset$, where $T_\emptyset$ is arbitrary, shows
$\mathcal T\ne\emptyset$. Otherwise choose for each $T\in\mathcal T$ a prime $\ell_T\notin P_0$ at which
$T$ is not good, and put $P=\{\ell_T:T\in\mathcal T\}$. Then $T_P$ is not good
at $\ell_{T_P}\in P$, a contradiction.
\end{proof}

\subsection{Products over Galois extensions of \texorpdfstring{$\Q$}{Q}}\label{wp:upsec}
\sectionopening{In this subsection, we construct products over a Galois extension $N$ of $\Q$ from products over $\Q$ by induction, restriction and separation of characters (Proposition~\ref{wp:galois}).}

Let $N/\Q$ be Galois with group $G$, and $X,Z$ unitary isobaric sums over
$N$ of ranks $n,m$. We apply \S\ref{wp:sepsec} with $K=N$, so $H=1$ and the
pairs $(i,j)$ run over $G^2$. For finite-order Hecke characters $\psi,\psi'$
of $N$ define unitary sums over $\Q$ and a sum over $N$ by
\[
 A_\psi=\ind_{N/\Q}(X\psi),\qquad B_{\psi'}=\ind_{N/\Q}(Z\psi'),\qquad
 R_{\psi,\psi'}=\res_{N/\Q}\bigl(A_\psi\boxtimes B_{\psi'}\bigr).
\]

\begin{lem}\label{wp:ident}
\begin{enumerate}
\item[(i)] As isobaric sums over $N$,
\begin{equation}\label{wp:identeq}
 \sum_{k,l\in G}R_{\tw{k}{\psi},\tw{l}{\psi'}}
 =\sum_{k,l\in G}\tw{k}{\psi}\,\tw{l}{\psi'}\,R_{\one,\one}.
\end{equation}
In particular every cusp occurring in $R_{\psi,\psi'}$ is
$\tw{k}{\psi}\,\tw{l}{\psi'}\sigma$ for some $k,l\in G$ and some cusp $\sigma$
occurring in $R_{\one,\one}$.
\item[(ii)] For every prime $\ell$ and every place $w$ of $N$ above $\ell$,
\[
 [R_{\psi,\psi'}]_w=\bigoplus_{g,h\in G}[\tw{g}{X}]_w\otimes[\tw{h}{Z}]_w\otimes
 \bigl(\tw{g}{\psi}\,\tw{h}{\psi'}\bigr)_w .
\]
\end{enumerate}
\end{lem}

\begin{proof}
By Lemma~\ref{uncond}(i) the strong restriction of $A_\psi$ to $N$ is
$\sum_{g\in G}\tw{g}{X}\,\tw{g}{\psi}$, and likewise for $B_{\psi'}$.

(i) At a place $w$ above $p$ where everything is unramified, the Satake
multiset of $R_{\psi,\psi'}$ is
\[
 \bigl(c(A_\psi,p)c(B_{\psi'},p)\bigr)^{f_w}
 =c(\res A_\psi,w)\,c(\res B_{\psi'},w)
 =\sum_{g,h\in G}\tw{g}{\psi}(\varpi_w)\,\tw{h}{\psi'}(\varpi_w)\,c(\tw{g}{X},w)\,c(\tw{h}{Z},w).
\]
Replacing $\psi,\psi'$ by $\tw{k}{\psi},\tw{l}{\psi'}$ and summing over $k,l$,
the coefficient of $c(\tw{g}{X},w)c(\tw{h}{Z},w)$ becomes
$\sum_k\tw{gk}{\psi}(\varpi_w)\sum_l\tw{hl}{\psi'}(\varpi_w)$, which is
independent of $(g,h)$. So both sides of \eqref{wp:identeq} have the Satake
multiset
$\sum_{k,l}\tw{k}{\psi}(\varpi_w)\tw{l}{\psi'}(\varpi_w)\,c(R_{\one,\one},w)$ at
almost all $w$. Both are isobaric sums, so they are equal by strong
multiplicity one. The second statement follows since $R_{\psi,\psi'}$ is the
term $k=l=1$ on the left.

(ii) By Theorem~\ref{wp:exactQ} and (W3),
$[R_{\psi,\psi'}]_w=\Res_{W_{N_w}}[A_\psi]_\ell\otimes\Res_{W_{N_w}}[B_{\psi'}]_\ell
=[\res A_\psi]_w\otimes[\res B_{\psi'}]_w$. Insert the restrictions above and
use (W1).
\end{proof}

Call a prime $\ell$ \emph{good} if $\ell>4|G|^8$, $\ell$ is unramified in $N$,
and $X$ and $Z$ are unramified at every place of $N$ above $\ell$. Then
$A_\one$ and $B_\one$ are unramified at $\ell$ by \eqref{loc}, the full
parameter of a strong induction being the local induction, so $R_{\one,\one}$ is
unramified at every place above $\ell$ by Theorem~\ref{wp:hlv} and (W3).

\begin{lem}\label{wp:extract}
Let $(\psi,\psi')$ separate at some good prime. Let $R^\flat\le R_{\psi,\psi'}$
consist of the cusps $\pi$, with their multiplicities, for which
$(\psi\psi')^{-1}\pi$ occurs in $R_{\one,\one}$, and put
$T=(\psi\psi')^{-1}R^\flat$. Then $T\le R_{\one,\one}$. If $(\psi,\psi')$
separates at a good prime $\ell$, then
\[
 [T]_w=[X]_w\otimes[Z]_w
\]
at every place $w$ of $N$ above $\ell$.
\end{lem}

\begin{proof}
Let $\ell$ be a good prime at which $(\psi,\psi')$ separates, and $w\mid\ell$.
Write $\chi_{kl}=(\tw{k}{\psi}\,\tw{l}{\psi'})|_{I_w}$; these are pairwise
distinct.

\proofstep{Purity}
Let $\pi$ occur in $R_{\psi,\psi'}$. By Lemma~\ref{wp:ident}(i),
$\pi=\tw{k}{\psi}\,\tw{l}{\psi'}\sigma$ with $\sigma$ occurring in $R_{\one,\one}$,
hence unramified at $w$. So $[\pi]_w$ is $\chi_{kl}$-pure, and $(k,l)$ is
determined by $\pi$. If $\pi$ occurs in $R^\flat$, then $(k,l)=(1,1)$, since
$\pi=\psi\psi'\sigma'$ with $\sigma'$ in $R_{\one,\one}$ makes $[\pi]_w$ also
$\chi_{11}$-pure. Conversely if $(k,l)=(1,1)$ then $(\psi\psi')^{-1}\pi=\sigma$
occurs in $R_{\one,\one}$. Thus $R^\flat$ consists of the constituents whose
Weil part at $w$ is $\chi_{11}$-pure, and
\[
 [R^\flat]_w=[R_{\psi,\psi'}]_w^{(\chi_{11})}
 =[X]_w\otimes[Z]_w\otimes(\psi\psi')_w ,
\]
by Lemma~\ref{wp:ident}(ii), since the $(g,h)$-summand there is
$\chi_{gh}$-pure, $X$ and $Z$ being unramified at all places above $\ell$.
By (W1), $[T]_w=[X]_w\otimes[Z]_w$.

\proofstep{Multiplicities}
Let $\pi$ occur in $R^\flat$ and $\sigma=(\psi\psi')^{-1}\pi$. The left side of
\eqref{wp:identeq} contains $R_{\psi,\psi'}$ as the term $k=l=1$, and the other
terms are isobaric sums. So the multiplicity of $\pi$ in $R_{\psi,\psi'}$ is at
most its multiplicity on the right, which is the sum over $(k,l)$ of the
multiplicity of $(\tw{k}{\psi}\,\tw{l}{\psi'})^{-1}\pi$ in $R_{\one,\one}$. For
$(k,l)\ne(1,1)$ the term vanishes: otherwise $[\pi]_w$ would be both
$\chi_{kl}$-pure and $\chi_{11}$-pure. So the multiplicity of $\sigma$ in $T$ is
at most that in $R_{\one,\one}$, that is, $T\le R_{\one,\one}$.
\end{proof}

The definition of $T$ does not refer to $\ell$. So if $(\psi,\psi')$ separates
at every prime of a set $P$ of good primes, the single sum $T$ satisfies
$[T]_w=[X]_w\otimes[Z]_w$ at every place above $P$.

\begin{prop}\label{wp:galois}
Let $N/\Q$ be Galois and $X,Z$ unitary isobaric sums over $N$ of ranks $n,m$.
There are an isobaric sum $X\boxtimes Z\le R_{\one,\one}$ over $N$ of rank $nm$
and a finite set $P_0$ of primes such that
\[
 [X\boxtimes Z]_w=[X]_w\otimes[Z]_w
\]
at every place $w$ of $N$ above a prime $\ell\notin P_0$. It is unique by
strong multiplicity one.
\end{prop}

\begin{proof}
Let $\mathcal T$ be the finite set of sub-multisets of $R_{\one,\one}$, let
$P_0$ be the set of primes that are not good, and call $T$ good at $\ell$ if
$[T]_w=[X]_w\otimes[Z]_w$ for all $w\mid\ell$. For a finite set $P$ of good
primes, Lemma~\ref{wp:glob} with $K=N$ gives $(\psi,\psi')$ separating at
every $\ell\in P$, and Lemma~\ref{wp:extract} gives $T_P\in\mathcal T$ good at
every $\ell\in P$. Lemma~\ref{wp:compact} gives $T\in\mathcal T$ good at all but
finitely many primes. Enlarge $P_0$ accordingly. The rank is
$\dim[T]_w=nm$.
\end{proof}

\subsection{Descent to subfields}\label{wp:downsec}
\sectionopening{In this subsection, we descend the products of Proposition~\ref{wp:galois} from a Galois closure to the field itself, with the correct Weil parts also at the non-split places (Proposition~\ref{wp:descent}).}

Let $K\subset N$ with $N/\Q$ Galois, $G=\Gal(N/\Q)$, $H=\Gal(N/K)$ and
$r=[G:H]$. We use two consequences of strong transfers.

\begin{lem}\label{wp:orbit}
\begin{enumerate}
\item[(i)] For a cusp $z$ over $K$, all cusps occurring in $\res_{N/K}z$ are
$H$-conjugate.
\item[(ii)] For an isobaric sum $Y$ over $N$, the set of isobaric sums $B$ over
$K$ with $\res_{N/K}B=Y$ is finite.
\end{enumerate}
\end{lem}

\begin{proof}
Restriction preserves exponents, so we may twist by a real power of
$|\det|$ and so reduce to unitary cusps.
(i) Let $\zeta$ occur in $\res z$. By Proposition~\ref{adj},
$\pair{z}{\ind_{N/K}\zeta}=\pair{\res z}{\zeta}\ge1$, so $z$ occurs in
$\ind\zeta$, and $\res z\le\res\ind\zeta=\sum_{h\in H}\tw{h}{\zeta}$ by
Lemma~\ref{uncond}(i).
(ii) Every cusp $b$ in such a $B$ has $\res b\le Y$, so by the same pairing it
occurs in $\ind_{N/K}\zeta$ for a cusp $\zeta$ occurring in $Y$. These are
finitely many cusps, and the length of $B$ is at most $\rk Y$.
\end{proof}

Let $X,Z$ be unitary isobaric sums over $K$ of ranks $n,m$, put
$X_N=\res_{N/K}X$, $Z_N=\res_{N/K}Z$, and for $i,j\in G/H$ let
\[
 Y_{ij}=\tw{i}{X_N}\boxtimes\tw{j}{Z_N}
\]
be the product of Proposition~\ref{wp:galois}; the factors are unitary by
Lemma~\ref{conjexist} and part~(2) of Theorem~\ref{mainthm09}. For
finite-order Hecke characters $\alpha,\beta$ of $K$ put
\[
 S_{\alpha,\beta}=\res_{K/\Q}\Bigl(\ind_{K/\Q}(X\alpha)\boxtimes\ind_{K/\Q}(Z\beta)\Bigr).
\]

\begin{lem}\label{wp:dident}
\begin{enumerate}
\item[(i)] As isobaric sums over $N$,
\[
 \res_{N/K}S_{\alpha,\beta}=\sum_{i,j\in G/H}\tw{i}{\alpha_N}\,\tw{j}{\beta_N}\,Y_{ij}.
\]
\item[(ii)] $\tw{h}{Y_{oo}}=Y_{oo}$ for $h\in H$.
\item[(iii)] For every prime $\ell$ and place $v$ of $K$ above $\ell$, the
representation $[S_{\alpha,\beta}]_v$ contains
$[X]_v\otimes[Z]_v\otimes(\alpha\beta)_v$ as a direct summand.
\end{enumerate}
\end{lem}

\begin{proof}
(i) By Proposition~\ref{mackey} with $D=1$, $\res_{N/\Q}\ind_{K/\Q}C$ is the
sum over $g\in G/H$ of the restrictions from $g(K)$ to $N$ of $\tw{g}{C}$, for a
sum $C$ over $K$. Transport of restriction along $g$
(Lemma~\ref{conjexist} and strong multiplicity one) identifies the
$g$-term with $\tw{g}{(\res_{N/K}C)}$, so
$\res_{N/\Q}\ind_{K/\Q}C=\sum_{i\in G/H}\tw{i}{(\res_{N/K}C)}$. With $C=X\alpha$ and $C=Z\beta$ this gives
$\sum_i\tw{i}{X_N}\,\tw{i}{\alpha_N}$ and $\sum_j\tw{j}{Z_N}\,\tw{j}{\beta_N}$.
Since $\res_{N/K}\res_{K/\Q}=\res_{N/\Q}$, the Satake multiset of the left side
at almost every $w$ is the product of those of these two restrictions, as in
the proof of Lemma~\ref{wp:ident}(i). It equals that of the right side. Apply
strong multiplicity one.
(ii) $\tw{h}{X_N}=X_N$ and $\tw{h}{Z_N}=Z_N$, so $\tw{h}{Y_{oo}}$ matches
$X_N$ and $Z_N$ at almost all places by (W4), and equals $Y_{oo}$ by strong
multiplicity one.
(iii) By Theorem~\ref{wp:exactQ} and (W3),
$[S_{\alpha,\beta}]_v=\Res_{W_{K_v}}[\ind(X\alpha)]_\ell\otimes\Res_{W_{K_v}}[\ind(Z\beta)]_\ell$.
The first factor contains $\Res_{W_{K_v}}\Ind_{W_{K_v}}^{W_{\Q_\ell}}([X]_v\alpha_v)$,
which contains $[X]_v\alpha_v$ as a direct summand by Frobenius reciprocity and
semisimplicity. Likewise for the second.
\end{proof}

Call a prime $\ell$ \emph{good for descent} if $\ell>4r^8$, $\ell$ is
unramified in $N$, $X$ and $Z$ are unramified at all places of $K$ above
$\ell$, and every $Y_{ij}$ is unramified at all places of $N$ above $\ell$.
All but finitely many primes are good for descent.

\begin{lem}\label{wp:dextract}
Let $(\alpha,\beta)$ separate at some prime good for descent. Let
$S^\flat\le S_{\alpha,\beta}$ consist of the cusps $z$, with multiplicities,
such that every cusp occurring in $\res_{N/K}z$ occurs in
$\alpha_N\beta_NY_{oo}$, and put $B=(\alpha\beta)^{-1}S^\flat$. Then
$\res_{N/K}B=Y_{oo}$. If $(\alpha,\beta)$ separates at a prime $\ell$ good for
descent, then
\[
 [B]_v=[X]_v\otimes[Z]_v
\]
at every place $v$ of $K$ above $\ell$.
\end{lem}

\begin{proof}
Let $\ell$ be good for descent with $(\alpha,\beta)$ separating at $\ell$, let
$w$ be a place of $N$ above $\ell$, $v=w|_K$, and $\chi_{ij}=\chi^w_{ij}$ as in
\eqref{wp:sepchars}. A cusp $\tw{i}{\alpha_N}\,\tw{j}{\beta_N}y$ with $y$
occurring in $Y_{ij}$ has $\chi_{ij}$-pure Weil part at $w$, since $y$ is
unramified at $w$.

\proofstep{The restriction of $B$}
By separation at $w$, no cusp occurs both in $\alpha_N\beta_NY_{oo}$ and in
$\sum_{(i,j)\ne(o,o)}\tw{i}{\alpha_N}\,\tw{j}{\beta_N}Y_{ij}$. The support of
$\alpha_N\beta_NY_{oo}$ is $H$-stable by Lemma~\ref{wp:dident}(ii) and the
$H$-invariance of $\alpha_N,\beta_N$. By Lemma~\ref{wp:orbit}(i), for each cusp
$z$ in $S_{\alpha,\beta}$ the restriction $\res z$ lies entirely in one of the
two parts. Summing Lemma~\ref{wp:dident}(i) over $z$ gives
$\sum_{z\in S^\flat}\res z=\alpha_N\beta_NY_{oo}$, hence $\res_{N/K}B=Y_{oo}$.

\proofstep{The Weil part at $v$}
Since $N_w/K_v$ is unramified, $I_v=I_w\subset W_{N_w}$, and
$\chi:=(\alpha\beta)_v|_{I_v}=\chi_{oo}$. For a cusp $z$ in $S_{\alpha,\beta}$,
$[z]_v|_{W_{N_w}}=[\res z]_w$. If $z$ occurs in $S^\flat$, the cusps in $\res z$
are $\alpha_N\beta_Ny$ with $y$ in $Y_{oo}$, so $[z]_v$ is $\chi$-pure. Otherwise
they are $\tw{i}{\alpha_N}\,\tw{j}{\beta_N}y$ with $(i,j)\ne(o,o)$ and $y$ in
$Y_{ij}$, so $[z]_v^{(\chi)}=0$. Hence
$[S^\flat]_v=[S_{\alpha,\beta}]_v^{(\chi)}$. Restricting to $W_{N_w}$ and using
Lemma~\ref{wp:dident}(i) and separation,
\[
 \dim[S_{\alpha,\beta}]_v^{(\chi)}=\dim[\res_{N/K}S_{\alpha,\beta}]_w^{(\chi_{oo})}
 =\dim[\alpha_N\beta_NY_{oo}]_w=nm .
\]
By Lemma~\ref{wp:dident}(iii), $[X]_v\otimes[Z]_v\otimes(\alpha\beta)_v$ is a
summand of $[S_{\alpha,\beta}]_v$. It is $\chi$-pure, as $X$ and $Z$ are
unramified at $v$, and has dimension $nm$. So it equals
$[S_{\alpha,\beta}]_v^{(\chi)}=[S^\flat]_v$, and (W1) gives
$[B]_v=[X]_v\otimes[Z]_v$.
\end{proof}

\begin{prop}\label{wp:descent}
Let $K\subset N$ with $N/\Q$ Galois, and $X,Z$ unitary isobaric sums over $K$
of ranks $n,m$. There are an isobaric sum $B$ over $K$ of rank $nm$ with
$\res_{N/K}B=Y_{oo}$ and a finite set $P_1$ of primes such that
$[B]_v=[X]_v\otimes[Z]_v$ at every place $v$ of $K$ above a prime
$\ell\notin P_1$.
\end{prop}

\begin{proof}
Let $\mathcal T$ be the set of isobaric sums $B$ over $K$ with
$\res_{N/K}B=Y_{oo}$, finite by Lemma~\ref{wp:orbit}(ii). Let $P_1$ be the set
of primes not good for descent, and call $B$ good at $\ell$ if
$[B]_v=[X]_v\otimes[Z]_v$ for all $v\mid\ell$. For a finite set $P$ of primes
good for descent, Lemma~\ref{wp:glob} gives $(\alpha,\beta)$ separating at
every $\ell\in P$, and Lemma~\ref{wp:dextract} gives an element of $\mathcal T$
good at every $\ell\in P$; taking $P$ a singleton shows $\mathcal T\ne\emptyset$.
Lemma~\ref{wp:compact} gives $B\in\mathcal T$ good at all but finitely many
primes. Enlarge $P_1$ accordingly.
\end{proof}

\subsection{Proof of Theorem~\ref{wp:main}}\label{wp:proofsec}
\sectionopening{In this subsection, we combine the three steps and comment on multiplicities.}

\begin{proof}[Proof of Theorem~\ref{wp:main}]
Let $N$ be a Galois closure of $K/\Q$. Apply Proposition~\ref{wp:descent} to
$X=\pi$ and $Z=\pi'$. It uses Proposition~\ref{wp:galois} for the pairs
$(\tw{i}{\pi_N},\tw{j}{\pi'_N})$ over $N$, which uses
Theorem~\ref{wp:exactQ} and Theorem~\ref{wp:hlv}. The resulting $B$ is the
required $Y$, and \eqref{wp:mainloc} holds above every $\ell\notin P_1$. At
such $v$ both factors are unramified, so by (W2) the Satake multiset of $Y$
is $\{\alpha_i\beta_j\}$. Uniqueness is strong multiplicity one. For the twists,
$[\pi\nr{x}]_v=[\pi]_v\otimes\nr{x}$ and similarly for $\pi'$, so
$Y\nr{x+y}$ satisfies \eqref{wp:mainloc} for $\pi\nr{x}$ and $\pi'\nr{y}$.
The sum $Y$ is not asserted to be unitary, as Theorem~\ref{wp:hlv} does not
assert it for $U$.
\end{proof}

\topic{Multiplicities and integrality}
The products $X\boxtimes Z$ over $N$ and $B$ over $K$ are sub-multisets of
the genuine isobaric sums $R_{\one,\one}$ and $(\alpha\beta)^{-1}S_{\alpha,\beta}$.
They are selected by a condition on single constituents: after the twist,
the constituent must occur in $R_{\one,\one}$, respectively its restriction must
lie in $\alpha_N\beta_NY_{oo}$. So their multiplicities are nonnegative integers
without further argument. Separation enters twice. First, the ramification of
$\tw{k}{\psi}\,\tw{l}{\psi'}$ at $w$ identifies the pair $(k,l)$ from the Weil part
of a single constituent (purity). Second, it excludes that a constituent of the
identity term is also counted in another term. Identity \eqref{wp:identeq} is what
makes every constituent pure. It writes each constituent of $R_{\psi,\psi'}$ as a
global character twist of a constituent of $R_{\one,\one}$, which is unramified at
$w$. One could instead solve \eqref{wp:identeq}, or the Mackey decomposition, for
the identity term by linear algebra in the span of the twisted sums. That yields
only a virtual isobaric sum, whose effectivity would need a separate argument.

At non-split places the Satake multiset of a descent $B$ of $Y_{oo}$ is not
determined by that of $Y_{oo}$: restriction raises it to the power $f_w$.
Lemma~\ref{wp:dextract} therefore reads the Weil part of $B$ at $v$ directly from
$[S_{\alpha,\beta}]_v$. It uses Theorem~\ref{wp:exactQ} at a prime where
$\ind_{K/\Q}(X\alpha)$ ramifies, together with $I_v=I_w$.

\topic{Sources}
The route of this section is the one of the Lean source summarized in
\cite[\S13.3, p.~139]{HexagonGLn}. There, a product over $\Q$ is carried up to the
normal closure with induction, base change and the base product, the
identity of the type \eqref{wp:identeq} appears as (13.28), and the
upward step is carried out by separation of characters with nonnegative
integral multiplicities. The descent from the normal closure to the
field follows the same source. The separation argument and the descent
through twisted inductions are adapted from the treatment of genuine
products over Galois fields by separation of characters, and of descent
from the Galois closure, in the companion paper \cite{LiuSel}. They are
re-proved here in full, with strong transfers from (SH) and
Theorem~\ref{singlethm} in place of the inputs used there, and no result
of that part of \cite{LiuSel} is used.
Exactly the following results of \cite{LiuSel} are used:
\cite[Theorem~9.3]{LiuSel}, stated here as Theorem~\ref{wp:hlv}, and, through
its proof, the tensor products over CM fields of \cite[Theorem~10.49]{LiuSel},
which are proved there by applying the thin-family converse theorem (N1) and the
base-field automorphy of tensor products (N2) of \cite[Statements~3.1 and~5.4]{TensorCore}. None of these results, nor their proofs, uses a result of
the present paper. Through (SH) the section also uses \cite[Theorem~FB.6]{LiuSA} and the proportion statement of \cite[Definition~X.3\,(iv)]{LiuSA}
(Theorem~\ref{varymainthm}).
Theorem~\ref{wp:exactQ} is a gamma-factor comparison in the style of the
proofs of Theorems~\ref{upgradeT} and~\ref{exact}. The counting in
Lemma~\ref{wp:count} and the finiteness argument of Lemma~\ref{wp:compact}
replace varying one character at a time.

\phantomsection

\par\medskip

\noindent\begin{minipage}{\linewidth}
\small
Department of Mathematics, Purdue University, West Lafayette, IN, 47907, USA
\par\smallskip
\href{mailto:liu2053@purdue.edu}{\texttt{liu2053@purdue.edu}}
\end{minipage}
\end{document}